%% file: main.tex
\documentclass[11pt,leqno]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=23mm,bottom=22mm]{geometry}
\usepackage{xcolor}
\input{style.tex}
\usepackage[unicode,bookmarksopen=true,bookmarksnumbered=false,colorlinks=true,linkcolor=Slate,urlcolor=Slate,plainpages=false,pdfpagelabels,hypertexnames=false,hyperfootnotes=false,pageanchor=false,pdfpagemode=UseOutlines,bookmarksopenlevel=0]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Gotthold Eisenstein, Mathematical Papers, 1844–1852. AI-transcribed original German, French and Latin texts with an English AI translation},
pdfsubject={Fifty-four papers from Crelle's journal, the reports of the Berlin academy and Liouville's journal. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Gotthold Eisenstein},pdfcreator={pdfLaTeX},pdfdisplaydoctitle=true,pdfstartview=FitH}
\pdftrailerid{}
\input{glyphtounicode}
\AtBeginDocument{{\EIShyph{german}\hyphenation{ab-ge-than Ab-thei-lung Ab-thei-lun-gen Al-go-rith-mus An-fangs-wer-the An-fangs-wer-then be-mer-kens-wer-the Be-stand-theil Be-stand-thei-le
  Be-stand-thei-len be-ur-thei-len be-ur-theilt dar-ge-than dar-thun dar-zu-thun Dop-pel-wer-the Drit-theil Drit-thei-le
  Ei-gen-thum ei-gen-thüm-lich Ei-gen-thüm-li-che ei-gen-thüm-li-che ei-gen-thüm-li-chen ei-gen-thüm-li-cher ei-gen-thüm-li-ches Ei-gen-thüm-lich-keit Ei-gen-thüm-lich-kei-ten
  ein-ge-theilt ein-thei-len Ein-thei-lung Ein-thei-lungs-grund Ein-thei-lungs-grun-de er-thei-len er-thei-len-den er-theilt Ge-gen-theil
  Gei-stes-thä-tig-keit ge-nug-thut Ge-nug-thu-ung ge-nö-thigt ge-theilt Grenz-wer-the Kreis-thei-lung Kreis-thei-lungs-lö-sung Lem-nis-ca-ten-thei-lung
  mit-ge-theilt mit-ge-theil-te mit-ge-theil-ten mit-thei-le mit-thei-len mit-theil-te Mit-thei-lung mit-zu-thei-len Nicht-thei-ler
  noth-wen-dig noth-wen-di-ge noth-wen-di-gen noth-wen-di-ger Noth-wen-dig-keit Null-wer-the nö-thi-ge nö-thi-gen Ober-flä-chen-theil
  Pa-ren-the-se Prim-thei-ler Prim-thei-lern rath-sam Reich-thum satt-hafte stat-thaft un-nö-thig un-nö-thi-ge
  un-nö-thi-ger un-nö-thi-ger-wei-se un-par-thei-ische un-stat-thaft Ur-thei-le ver-mu-then ver-mu-thet ver-mu-the-te ver-muth-lich
  Ver-mu-thung ver-thei-len ver-theilt Ver-thei-lung Vor-theil Vor-thei-le vor-theil-haft vor-theil-haf-ter Wer-then
  Wer-then-paa-re Wer-then-paa-ren Wer-thes Wur-zel-wer-the zu-er-thei-len Zwi-schen-wer-the}}}
\begin{document}
\frenchspacing
\input{edition.tex}
\ReadBegin
\bookmark[dest=eis-o-E01,level=0]{Part I. AI-transcribed original texts}
\input{original.tex}
\ReadEnd
\renewcommand{\Side}{e}\renewcommand{\OtherSide}{o}\renewcommand{\LangName}{English}\renewcommand{\TwinName}{Original}
\ReadBegin
\bookmark[dest=eis-e-E01,level=0]{Part II. English AI translation}
\input{english.tex}
\ReadEnd
\input{appendix.tex}
\end{document}

%% file: style.tex
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{array,booktabs}
\usepackage{graphicx,adjustbox,tikz}
\usepackage[expansion=false,protrusion=true]{microtype}
\usepackage{xurl,needspace,zref-abspage}

\definecolor{Ink}{HTML}{182D3E}
\definecolor{Slate}{HTML}{335767}
\definecolor{Bronze}{HTML}{84542B}
\colorlet{FlowRule}{Slate!42}

\allowdisplaybreaks

\makeatletter
\newcommand{\Link}[2]{\hyperlink{eis-#1}{\textcolor{Slate}{#2}}}
\newcommand{\Ext}[2]{\href{#1}{\textcolor{Slate}{#2}}}
\newcommand{\Target}[1]{\@ifundefined{eis@t@#1}{\global\@namedef{eis@t@#1}{1}\hypertarget{eis-#1}{}\zref@labelbyprops{eis-#1}{abspage}}{}}
\newcommand{\PageFor}[1]{\zref@extractdefault{eis-#1}{abspage}{--}}

\newmarks\FlowMarks
\newcommand{\Side}{o}\newcommand{\OtherSide}{e}\newcommand{\LangName}{Original}\newcommand{\TwinName}{English}
\newcommand{\CurPaper}{}\newcommand{\CurSource}{}
\newcommand{\ReadingHead}{%
  \begingroup\normalfont\footnotesize\sffamily
  \edef\CurKey{\firstmarks\FlowMarks}\ifx\CurKey\@empty\edef\CurKey{\topmarks\FlowMarks}\fi
  \vbox{\hbox to\textwidth{%
    \hyperlink{eis-opening}{\color{Slate}\bfseries EISENSTEIN}\hspace{11pt}%
    \textcolor{Ink}{\ifx\CurKey\@empty\else\csname eis@h@\CurKey\endcsname\fi}\hfil
    \hyperlink{eis-contents}{\color{Slate}Contents}\quad\textcolor{Ink}{\LangName}%
    \ifx\CurKey\@empty\else\enspace\hyperlink{eis-\OtherSide-\CurKey}{\color{Slate}\bfseries\TwinName\,\(\leftrightarrow\)}\fi
    \makebox[32pt][r]{\color{Ink}\thepage}}\vskip4.4pt{\color{FlowRule}\hrule height .45pt}}\endgroup}
\def\ps@readings{\let\@oddhead\ReadingHead\let\@evenhead\ReadingHead\let\@oddfoot\@empty\let\@evenfoot\@empty}
\newcommand{\ReadBegin}{%
  \newgeometry{left=23mm,right=23mm,top=26mm,bottom=20mm,headheight=16pt,headsep=11pt}%
  \begingroup\pagestyle{readings}\raggedbottom
  \def\baselinestretch{1.055}\normalsize
  \setlength{\parskip}{1.2pt plus .2pt}%
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 1pt}\setlength{\belowdisplayskip}{7pt plus 2pt minus 1pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 1pt}\setlength{\belowdisplayshortskip}{5pt plus 1pt}%
  \@beginparpenalty=1000 \clubpenalty=8000 \widowpenalty=8000 \displaywidowpenalty=5000
  \interfootnotelinepenalty=350 \skip\footins=12pt plus 3pt minus 1pt
  \renewcommand{\footnoterule}{\kern-4pt{\color{FlowRule}\hrule width .25\textwidth height .5pt}\kern3.5pt}%
  \allowdisplaybreaks[1]\lineskiplimit=1pt\lineskip=2pt\ignorespaces}          
\newcommand{\ReadEnd}{\par\clearpage\endgroup\restoregeometry\pagestyle{empty}}
\def\EIS@page#1:#2\@nil{#2}
\newcommand{\Pg}[1]{%
  \expandafter\protected@xdef\csname eis@h@#1\endcsname{\CurPaper\enspace/\enspace\CurSource}%
  \ifhmode\def\TagLift{-9pt}\vadjust{\EIS@tag{#1}}\else\def\TagLift{4pt}\EIS@tag{#1}\nobreak\fi\ignorespaces}
\newcommand{\EIS@tag}[1]{%
  \vbox to0pt{\ifhmode\relax\fi\vskip\TagLift
    \hbox to0pt{\hss\normalfont\sffamily\fontsize{7.5}{9}\selectfont\raisebox{9pt}[0pt][0pt]{\Target{\Side-#1}}%
      \hyperlink{eis-\OtherSide-#1}{\textcolor{Slate}{\EIS@page#1\@nil}}\kern8pt}\vss}\marks\FlowMarks{#1}}

\newcommand{\PO}[1]{\hyperlink{eis-o-#1}{\textcolor{Slate}{\EIS@page#1\@nil}}}
\newcommand{\PE}[1]{\hyperlink{eis-e-#1}{\textcolor{Slate}{\EIS@page#1\@nil}}}

\newcommand{\Paper}[8]{%
  \par\Needspace{16\baselineskip}\addvspace{20pt}\nobreak\setcounter{footnote}{0}%
  \gdef\CurPaper{#1}\gdef\CurSource{#7}%
  \Target{\Side-#1}\bookmark[dest=eis-\Side-#1,level=1]{#1. #8}%
  {\centering{\large\bfseries\color{Bronze}#1\par}\vspace{.45em}{\Large\bfseries #3\par}%
   \if\relax\detokenize{#4}\relax\else\vspace{.5em}{\normalsize #4\par}\fi
   \if\relax\detokenize{#5}\relax\else\vspace{.35em}{\small #5\par}\fi
   \vspace{.5em}{\small\itshape #6\par}}%
  \nobreak\vskip1.1em\relax\@afterindentfalse\@afterheading\ignorespaces}
\newcounter{eissec}
\newif\ifEIS@keep \newcommand{\Keep}{\global\EIS@keeptrue}          
\newcommand{\EIS@room}[1]{\par\ifEIS@keep\nobreak\global\EIS@keepfalse\else\Needspace{#1\baselineskip}\fi}
\newcommand{\EIS@head}[3]{{\centering\interlinepenalty=10000 \let\EIS@cr\\\def\\{\EIS@cr*}#1#2\par}\nobreak\vskip#3\relax\@afterindentfalse\@afterheading\ignorespaces}          
\newcommand{\Sec}[2]{\EIS@room{5}\addvspace{1.25em}\stepcounter{eissec}\Target{sec-\arabic{eissec}}\bookmark[dest=eis-sec-\arabic{eissec},level=2]{#2}\EIS@head{\bfseries}{#1}{.6em}}
\newcommand{\Sub}[1]{\EIS@room{4}\addvspace{.95em}\EIS@head{\itshape}{#1}{.45em}}
\newcommand{\Heading}[1]{\EIS@room{4}\addvspace{.95em}\EIS@head{}{#1}{.45em}}
\newcommand{\EISrule}{\par\nobreak\addvspace{.9em}{\centering\rule{.24\linewidth}{.45pt}\par}\addvspace{.9em}}
\newcommand{\Closing}[1]{\par\nobreak\smallskip\noindent\hspace*{3.1em}#1\par}          
\newcommand{\Signed}[1]{\par\nobreak\noindent\hfill#1\hspace*{3.1em}\par}
\newcommand{\DTitle}[2]{\noindent{\sffamily\small\color{Bronze}\textls[125]{#1}\par}\vspace{6pt}{\huge\color{Ink}#2\par}\vspace{9pt}{\color{Bronze}\hrule height .55pt}\vspace{11pt}}
\newcommand{\DSub}[1]{\par\addvspace{11pt}\noindent{\sffamily\bfseries\color{Slate}#1\par}\nobreak}
\newcommand{\DReturn}{{\small\sffamily\Link{opening}{Title}\quad\Link{contents}{Contents}\quad\Link{notation}{Notation}\quad\Link{glossary}{Glossary}\quad\Link{symbols}{Symbols}\quad\Link{misprints}{Misprints}}}

\newcommand{\NoteText}[1]{\stepcounter{footnote}\footnotetext{#1}}
\newcommand{\NoteMark}{\footnotemark[\value{footnote}]}

\newcommand{\EIShyph}[1]{\ifcsname l@#1\endcsname\language\csname l@#1\endcsname\relax\lefthyphenmin=2\relax\righthyphenmin=2\relax\fi\ignorespaces}

\newcommand{\Ring}{\textcolor{Bronze}{\raisebox{.72ex}{\scalebox{.62}{$\circ$}}}}
\newcommand{\Sic}[1]{\mbox{\raisebox{14pt}[0pt][0pt]{\hypertarget{eis-\Side-sic-#1}{}}\hyperlink{eis-mis-#1}{\Ring}}}

\newcommand{\EISsum}{\mathop{\varSigma}}
\newcommand{\EISprod}{\mathop{\varPi}}
\newcommand{\pdot}{\mathbin{.}}                             
\newcommand{\EISleg}[2]{\left(\frac{#1}{#2}\right)}           
\newcommand{\EIS@dbl}[2]{\setbox0=\hbox{$\mathsurround=0pt#1\genfrac{}{}{0pt}{}#2$}\hbox{\rlap{\kern\nulldelimiterspace$\mathsurround=0pt#1\vcenter{\hrule width\dimexpr\wd0-2\nulldelimiterspace\relax height.35pt\kern.76pt\hrule height.35pt}$}\box0}}
\newcommand{\EISbiq}[2]{\left[\mathpalette\EIS@dbl{{#1}{#2}}\right]}
\newcommand{\EISdots}[1]{\ifmmode\mathinner{\EIS@dots{#1}}\else\EIS@dots{#1}\fi}          
\newcommand{\EIS@dots}[1]{\count@=#1\relax\loop\ifnum\count@>0 .\kern.18em\advance\count@ by-1\repeat}
\newcommand{\EISdotline}{\relax\ifmmode\text{\cleaders\hbox to1em{\hss.\hss}\hskip.4\linewidth}\else\leavevmode\cleaders\hbox to1em{\hss.\hss}\hskip.8\linewidth\relax\fi}
\newcommand{\EISleaders}{\ifmmode\text{\dotfill}\else\dotfill\fi}
\newcommand{\EISeqgt}{\mathrel{\vcenter{\offinterlineskip\hbox{$=$}\vskip1pt\hbox{$>$}}}}          
\newcommand{\EIStabstart}{\relax\ifmmode\else\ifinner\else\ifhmode\par\fi\noindent\fi\fi}
\newcommand{\EIStabend}{\relax\ifmmode\else\ifinner\else\par\noindent\ignorespaces\fi\fi}
\newcommand{\EISform}[2]{\mathord{\setbox0=\hbox{$\displaystyle\underset{\delta=#1}{\begin{pmatrix}#2\end{pmatrix}}$}\ht0=\dimexpr\ht0+2pt\relax\dp0=\dimexpr\dp0+3pt\relax\box0}}
\newenvironment{EIStable}[1][]{\par#1\addvspace{.6em}\centering}{\par\addvspace{.6em}}
\newbox\CFNum \newbox\CFLead \newbox\CFTail
\newdimen\CFWidth \newdimen\CFExtra
\newcommand{\CFstep}[3]{\begingroup
  \setbox\CFNum=\hbox{$\displaystyle #1$}%
  \setbox\CFLead=\hbox{$\displaystyle #2{}$}%
  \setbox\CFTail=\hbox{$\displaystyle #3$}%
  \CFWidth=\dimexpr\wd\CFLead+.85em\relax
  \ifdim\CFWidth<\dimexpr\wd\CFNum+.55em\relax
    \CFWidth=\dimexpr\wd\CFNum+.55em\relax\fi
  \CFExtra=\dimexpr\wd\CFLead+\wd\CFTail-\CFWidth\relax
  \dfrac{\hbox to\CFWidth{\hfil\box\CFNum\hfil}}%
        {\hbox to\CFWidth{\box\CFLead\rlap{\box\CFTail}\hss}}%
  \ifdim\CFExtra>0pt\kern\CFExtra\fi
  \endgroup}
\newcommand{\CFend}[2]{\dfrac{\displaystyle #1}{\displaystyle #2}}
\newcommand{\CFlabel}[1]{\rlap{\hspace{5.7em}\(,\)\hspace{6em}#1}}
\makeatother

%% file: edition.tex
\newcommand{\ConRow}[4]{\par\noindent\parbox[t]{.075\linewidth}{\strut\textcolor{Bronze}{\small #1}}%
  \parbox[t]{.765\linewidth}{\raggedright\strut\Link{e-#1}{\textcolor{Ink}{#2}}\hspace{.5em plus .3em}\mbox{\footnotesize\color{Ink!72}#3}\strut}\hfill
  \parbox[t]{.072\linewidth}{\raggedleft\strut\Link{o-#1}{\PageFor{o-#1}}}%
  \parbox[t]{.08\linewidth}{\raggedleft\strut\Link{e-#1}{\PageFor{e-#1}}}\par\vskip 2pt\goodbreak}
\newcommand{\ConHead}{\par\noindent{\sffamily\footnotesize\bfseries\makebox[.075\linewidth][l]{No.}\makebox[.765\linewidth][l]{Title}\hfill\makebox[.072\linewidth][r]{Original}\makebox[.08\linewidth][r]{English}}\par\vskip 3pt{\color{FlowRule}\hrule height .45pt}\vskip 5pt}
\begingroup
\color{Ink}\parindent=0pt
\hypertarget{eis-opening}{}\bookmark[dest=eis-opening,level=0]{Gotthold Eisenstein, Mathematical Papers}
\vspace*{6mm}
{\sffamily\color{Bronze}\small\textls[160]{1844--1852}\par}
\vspace{16pt}
{\fontsize{25}{28}\selectfont Gotthold Eisenstein\par}
\vspace{7pt}
{\fontsize{44}{50}\selectfont Mathematical Papers\par}
\vspace{16pt}
{\color{Bronze}\hrule height .55pt}
\vspace{16pt}
{\Large Fifty-four papers, problems and letters\par}
\vspace{8pt}
{\large From Crelle's journal, the reports of the Berlin academy and Liouville's journal\par}
\vspace{22pt}
\newcommand{\Rule}{{\color{FlowRule}\hrule height .45pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Bronze}\textls[100]{#1}}}
\newcommand{\ReadingChoice}[4]{%
  \par\vskip 12pt\noindent
  \Link{#1}{\hbox to\linewidth{%
    \vbox{\hbox{\fontsize{20}{24}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}%
    \hfil\raisebox{10pt}{\large\sffamily PDF p.~#4\enspace{\Large\(\longrightarrow\)}}}}%
  \par\vskip 12pt\Rule}
\noindent\Series{READ THE TEXTS}\par\vskip 7pt\Rule
\ReadingChoice{o-E01}{AI-transcribed original texts}{German, French and Latin}{\PageFor{o-E01}}
\ReadingChoice{e-E01}{English translations}{AI translations of the papers, letters and notes}{\PageFor{e-E01}}
\vskip 12pt
A page number in the margin leads to the same page of the print in the other language.\par
\vskip 22pt
\begin{minipage}[t]{.5\linewidth}\raggedright
\Series{CONTENTS}\par\medskip
\large\Link{contents}{Papers and letters}\par\smallskip
\Link{about}{About this edition}
\end{minipage}\hfill
\begin{minipage}[t]{.44\linewidth}\raggedright
\Series{EDITORIAL APPENDIX}\par\medskip
\large\Link{notation}{Notation}\par\smallskip
\Link{glossary}{Glossary}\par\smallskip
\Link{symbols}{Symbols, paper by paper}\par\smallskip
\Link{misprints}{Misprints of the print}\par\smallskip
\Link{provenance}{How this edition was made}
\end{minipage}\par
\vfill
{\color{Bronze}\hrule height .55pt}\medskip
{\small Generated under the coordination of Floris Alderliefste\par}
\clearpage
\endgroup
\begingroup\color{Ink}\parindent=0pt
\hypertarget{eis-contents}{}\bookmark[dest=eis-contents,level=0]{Contents}
\DTitle{CONTENTS}{Papers and letters}
Select a title or one of the two page numbers of this PDF. In the text, a page number in the margin leads to the same page of the print in the other language.\par\medskip
\ConHead
\ConRow{E01}{Theorems on cubic forms, and solution of an equation of the fourth degree in four unknowns}{French, Crelle 27 (1844), pp.~75--79}{}
\ConRow{E02}{On the number of quadratic forms that belong to a real determinant in the theory of complex numbers}{German, Crelle 27 (1844), p.~80}{}
\ConRow{E03}{General solution of the equations of the first four degrees}{German, Crelle 27 (1844), pp.~81--83}{}
\ConRow{E04}{Problems}{German, Crelle 27 (1844), pp.~86--88}{}
\ConRow{E05}{Investigations on cubic forms in two variables}{German, Crelle 27 (1844), pp.~89--104}{}
\ConRow{E06}{On a remarkable identity}{German, Crelle 27 (1844), pp.~105--106}{}
\ConRow{E07}{Remarks on the elliptic and Abelian transcendental functions}{German, Crelle 27 (1844), pp.~185--191}{}
\ConRow{E08}{Remarkable transformations of some series}{French, Crelle 27 (1844), pp.~193--197}{}
\ConRow{E09}{Contributions to cyclotomy}{German, Crelle 27 (1844), pp.~269--278}{}
\ConRow{E10}{Problems and theorems. Arithmetical theorems}{German, Crelle 27 (1844), pp.~281--283}{}
\ConRow{E11}{Elementary derivation of a remarkable relation between two infinite products}{German, Crelle 27 (1844), pp.~285--288}{}
\ConRow{E12}{Proof of the reciprocity law for cubic residues in the theory of the complex numbers composed of cube roots of unity}{German, Crelle 27 (1844), pp.~289--310}{}
\ConRow{E13}{On the number of quadratic forms in the different complex theories}{German, Crelle 27 (1844), pp.~311--316}{}
\ConRow{E14}{A simple algorithm for finding the value of $\EISleg{a}{b}$}{German, Crelle 27 (1844), pp.~317--318}{}
\ConRow{E15}{Properties and relations of the expressions that appear in the solution of the general cubic equations}{German, Crelle 27 (1844), pp.~319--321}{}
\ConRow{E16}{A new and elementary proof of Legendre's law of reciprocity}{German, Crelle 27 (1844), pp.~322--329}{}
\ConRow{E17}{Supplement to the cubic reciprocity law for the complex numbers composed of cube roots of unity. Criteria for the cubic character of the number 3 and its divisors}{German, Crelle 28 (1844), pp.~28--35}{}
\ConRow{E18}{Remarkable transformations of some series}{French, Crelle 28 (1844), pp.~36--40}{}
\ConRow{E19}{The law of reciprocity drawn from Mr.~Gauss's formulas, without first finding the sign of the radical}{French, Crelle 28 (1844), pp.~41--43}{}
\ConRow{E20}{A new proof and a generalization of the binomial theorem}{German, Crelle 28 (1844), pp.~44--48}{}
\ConRow{E21}{Expansion of $\alpha^{\alpha^{\alpha^{\cdot^{\cdot^{\cdot}}}}}$}{German, Crelle 28 (1844), pp.~49--52}{}
\ConRow{E22}{Laws of reciprocity}{French, Crelle 28 (1844), pp.~53--67}{}
\ConRow{E23}{Problems}{German, Crelle 28 (1844), p.~191}{}
\ConRow{E24}{A simple proof and a generalization of the fundamental theorem for biquadratic residues}{German, Crelle 28 (1844), pp.~223--245}{}
\ConRow{E25}{Geometric proof of the fundamental theorem for quadratic residues}{German, Crelle 28 (1844), pp.~246--248}{}
\ConRow{E26}{General investigations on the forms of the third degree in three variables that owe their origin to cyclotomy}{German, Crelle 28 (1844), pp.~289--374}{}
\ConRow{E27}{General investigations on the forms of the third degree in three variables that owe their origin to cyclotomy}{German, Crelle 29 (1845), pp.~19--53}{}
\ConRow{E28}{A theorem}{Latin, Crelle 29 (1845), p.~96}{}
\ConRow{E29}{Applications of algebra to transcendental arithmetic}{French, Crelle 29 (1845), pp.~177--184}{}
\ConRow{E30}{Contributions to the theory of elliptic functions. I. Derivation of the biquadratic fundamental theorem from the theory of the lemniscate functions, with remarks on the multiplication and transformation formulas}{German, Crelle 30 (1846), pp.~185--210}{}
\ConRow{E31}{Contributions to the theory of elliptic functions. II. A new proof of the addition formulas}{German, Crelle 30 (1846), pp.~211--214}{}
\ConRow{E32}{Contributions to the theory of elliptic functions. III. Further remarks on the transformation formulas}{German, Crelle 32 (1846), pp.~59--70}{}
\ConRow{E33}{A note on partial fractions}{German, Crelle 32 (1846), pp.~71--74}{}
\ConRow{E34}{New theorems of higher arithmetic}{German, Crelle 35 (1847), pp.~117--136}{}
\ConRow{E35}{Contributions to the theory of elliptic functions. IV. On a general theorem that contains the addition theorem for elliptic functions as a special case}{German, Crelle 35 (1847), pp.~137--146}{}
\ConRow{E36}{Contributions to the theory of elliptic functions. V. On the differential equations satisfied by the numerator and the denominator in the elliptic transformation formulas}{German, Crelle 35 (1847), pp.~147--152}{}
\ConRow{E37}{Contributions to the theory of elliptic functions. VI. A close investigation of the infinite double products of which the elliptic functions are quotients, and of the double series connected with them}{German, Crelle 35 (1847), pp.~153--274, with a plate}{}
\ConRow{E38}{Problems and theorems}{German, Crelle 35 (1847), pp.~275--276}{}
\ConRow{E39}{Note on the representation of a number as a sum of five squares}{French, Crelle 35 (1847), p.~368}{}
\ConRow{E40}{On the theory of the quadratic decomposition of the primes $8n+3$, $7n+2$, and $7n+4$}{German, Crelle 37 (1848), pp.~97--126}{}
\ConRow{E41}{On the irreducibility and some other properties of the equation on which the division of the whole lemniscate depends}{German, Crelle 39 (1850), pp.~160--179}{}
\ConRow{E42}{Theorems}{German, Crelle 39 (1850), pp.~180--182}{}
\ConRow{E43}{On some general properties of the equation on which the division of the whole lemniscate depends, with applications of them to number theory}{German, Crelle 39 (1850), pp.~224--274}{}
\ConRow{E44}{On some general properties of the equation on which the division of the whole lemniscate depends, with applications of them to number theory}{German, Crelle 39 (1850), pp.~275--287}{}
\ConRow{E45}{On a simple means of finding the higher reciprocity laws and the supplementary theorems that go with them}{German, Crelle 39 (1850), pp.~351--364}{}
\ConRow{E46}{Table of the reduced positive ternary quadratic forms, with the results of new investigations on these forms, especially with a view to computing them in tables}{German, Crelle 41 (1851), pp.~141--190}{}
\ConRow{E47}{Appendix to the ``Table of the reduced positive ternary quadratic forms, etc.'' in the previous issue}{German, Crelle 41 (1851), pp.~227--242}{}
\ConRow{E48}{A new kind of number-theoretic functions that depend on two elements and are defined by certain linear functional equations}{German, Berlin academy, Bericht 1850, pp.~36--42}{}
\ConRow{E49}{Proof of the most general reciprocity laws between real and complex numbers}{German, Berlin academy, Bericht 1850, pp.~189--198}{}
\ConRow{E50}{On the comparison of ternary quadratic forms that have different determinants}{German, Berlin academy, Bericht 1852, pp.~350--389}{}
\ConRow{E51}{Inaugural address in the Berlin Academy}{German, Berlin academy, Bericht 1852, pp.~427--431}{}
\ConRow{E52}{On a general property of the series expansions of all algebraic functions}{German, Berlin academy, Bericht 1852, pp.~441--443}{}
\ConRow{E53}{Extract from a letter to Mr.~Charles Hermite}{French, Liouville 17 (1852), pp.~473--477}{}
\ConRow{E54}{Extract from a letter of Dr.~Eisenstein in Berlin to Professor Richelot in Königsberg, and from a reply of Professor Richelot to Dr.~Eisenstein}{German, Crelle 44 (1852), pp.~261--272}{}
\vfill\DReturn\clearpage\endgroup
\begingroup\color{Ink}\parindent=0pt\parskip=4pt
\hypertarget{eis-about}{}\bookmark[dest=eis-about,level=0]{About this edition}
\DTitle{ABOUT THIS EDITION}{Papers, speakers and texts}
\DSub{The papers}
Gotthold Eisenstein was born in Berlin on April~16, 1823, and died there on October~11, 1852. These 54 pieces appeared within nine years, 48 of them in Crelle's \emph{Journal für die reine und angewandte Mathematik}, five in the reports of the Berlin academy (E48--E52) and one in Liouville's journal (E53). We number the parts of a longer work one by one. The line under each title says where the piece appeared, and gives its number in the \emph{Mathematische Werke} of 1975 where it has one.

\DSub{Where some well-known results stand}
\newcommand{\Wh}[2]{\par\noindent\parbox[t]{.78\linewidth}{\raggedright\strut #1\strut}\parbox[t]{.22\linewidth}{\raggedleft\strut #2\strut}\par\vskip-\parskip}
\begingroup\small
\Wh{The form that a binary cubic form determines, today its Hessian}{E05, \PE{27:89}}
\Wh{A proof of the cubic reciprocity law}{E12, \PE{27:289}}
\Wh{Two proofs of the biquadratic reciprocity law}{E22, \PE{28:53}; E24, \PE{28:223}}
\Wh{The proof of quadratic reciprocity by counting lattice points}{E25, \PE{28:246}}
\Wh{The measure of a class and of a genus of ternary forms, today called the mass}{E34, \PE{35:120}}
\Wh{The series $\sum\frac{1}{(x+m)^k}$ and the elliptic functions built from double series}{E37, \PE{35:191}}
\Wh{Representations by five squares and by seven}{E39, \PE{35:368}; E42, \PE{39:180}}
\Wh{The criterion for irreducible equations}{E41, \PE{39:166}}
\Wh{The table of the reduced positive ternary forms}{E46, \PE{41:141}}
\Wh{Reciprocity between real and complex numbers for higher powers}{E49, \PE{B1850:189}}
\Wh{The denominators in the series of an algebraic function}{E52, \PE{B1852:442}}
\endgroup

\DSub{Who is speaking}
Nearly all of it is Eisenstein's own. Others speak in three places. Johann Franz Encke answers the inaugural address in \Link{e-E51}{E51}, Charles Hermite signs the notes to the letter in \Link{e-E53}{E53}, and Friedrich Julius Richelot replies in the second half of \Link{e-E54}{E54}. The opening sentences of E48 to E52 are the academy's. What other people published on the same pages, such as reports of other members or problems by other authors, is left out.

\DSub{The original texts}
The transcription follows the volumes digitized in \Ext{https://gdz.sub.uni-goettingen.de/id/PPN243919689}{Göttingen}, the academy's own copy of its reports, and \Ext{https://www.numdam.org/item/JMPA_1852_1_17__473_0/}{Numdam}. It keeps the spelling, the signs and the misprints of the time. A small circle\,\Ring\ marks each of the 345 misprints we noticed and leads to the \Link{misprints}{list with the reasons}. The English has the reading that is meant. Words that the print stresses are set in italics.

\DSub{The English}
All of it is an AI translation from the German, French or Latin. Titles of books and journals stay in the original, so that they can be found. A Latin or French phrase used in passing stays too, and our English follows it in square brackets.

\DSub{Rights}
The papers are in the public domain in the European Union and in the United States; the last of their authors, Charles Hermite, died in 1901. We dedicate our rights in the AI transcription, the AI translation, the appendix and the typesetting to the public domain under \Ext{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The edition is made for education and not for profit, and we claim no rights that we do not hold, none in the scans either.
\vfill
\DReturn
\clearpage
\endgroup

%% file: original.tex
\par\Needspace{18\baselineskip}%
\Paper{E01}{2}{Théorèmes sur les formes cubiques et solution d'une équation du quatrième degré à quatre indéterminées.}{(Par Mr. G. \emph{Eisenstein} à Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~75--79 (\emph{Mathematische Werke}, no.~1)}{Crelle 27 (1844)}{Théorèmes sur les formes cubiques et solution d'une équation du quatrième degré à quatre indéterminées.}%
\EIShyph{french}%
\leavevmode \Pg{27:75}Je veux énoncer dans cette note un théorème fort singulier sur les formes \emph{cubiques} qui établit une liaison très remarquable entre la théorie de ces formes et celle de la \emph{multiplication} des formes \emph{quadratiques}.

Je nomme forme cubique toute expression telle que
\[ a x^3 + 3 b x^2 y + 3 c x y^2 + d y^3, \tag*{1.} \]
où $a$, $b$, $c$, $d$ sont des nombres entiers donnés et $x$, $y$ des indéterminées. En formant l'ensemble de toutes les expressions semblables dans lesquelles cette forme se change par l'application de toutes les substitutions de la forme
\[ x = \alpha x' + \beta y', \qquad y = \gamma x' + \delta y' \tag*{2.} \]
les entiers $\alpha$, $\beta$, $\gamma$, $\delta$ étant tels que
\[ \alpha\delta - \beta\gamma = 1, \tag*{3.} \]
nous aurons ce que je nomme \emph{classe} de formes \emph{cubiques} équivalentes, ou \emph{classe cubique.}

Chaque forme cubique a pour correspondante une forme quadratique
\[ \boldsymbol{A} x^2 + 2 \boldsymbol{B} x y + \boldsymbol{C} y^2 = \boldsymbol{F} = (\boldsymbol{A}, \boldsymbol{B}, \boldsymbol{C}) \tag*{4.} \]
dont les coëfficients sont liés avec ceux de la forme cubique par les équations très simples
\[ \boldsymbol{A} = b^2 - ac, \qquad 2\boldsymbol{B} = bc - ad, \qquad \boldsymbol{C} = c^2 - bd, \tag*{5.} \]
et si l'on applique tant à la forme cubique qu'à la forme quadratique une substitution quelconque (2.), la même liaison existera entre les coëfficients des deux nouvelles formes que l'on obtiendra par cette double transformation, ensorte qu'à une classe entière de formes \emph{cubiques} correspondra toujours une classe complète de formes \emph{quadratiques,} et que toutes les \emph{classes cubiques} se distribueront sur diverses \emph{classes quadratiques:} propriété remarquable qui jette un nouveau jour sur la nature des formes cubiques.

Comme ces préliminaires suffiront pour me faire comprendre, voici le théorème qui suit.

\leavevmode \Pg{27:76}„Soit $\boldsymbol{D}$ un déterminant quelconque, mais \emph{sans diviseur carré.} Distinguons parmi les classes du genre principal ceux\Sic{1} qui, par leur \emph{triplication} produisent la \emph{classe principale;} je dis que pour ces classes il existera toujours une classe cubique qui leur correspondra, et que pour chacune d'elles il n'en existera qu'une seule, tandis qn'\Sic{2}aucune classe cubique ne correspondra au reste des classes quadratiques, ni dans le genre principal, ni dans tous les autres genres.”

Il en est différemment si le déterminant a un diviseur carré.

La théorie générale de la distribution des classes cubiques sur les classes quadratiques dépend de la considération des classes qui en général produisent par leur triplication une classe quadratique quelconque donnée $\boldsymbol{K}$ de l'ordre primitif, mais laquelle peut être produite par la triplication. On pourrait désigner ces classes par le symbole $\sqrt[3]{\boldsymbol{K}}$\emph{;} alors si le déterminant est régulier, ce symbole aura une signification réelle et une seule signification pour chaque classe $\boldsymbol{K}$\emph{,} quand le nombre total des classes (proprement primitives) n'est pas divisible par \emph{trois;}\footnote{Mr.~\emph{Lejeune Dirichlet} a désigné le premier ce nombre remarquable par un procédé fort ingénieux. Voyez „Recherches sur diverses applications etc. Vol. 19 et 21 de ce journal.”} mais quand ce nombre est un multiple de \emph{trois,} il y aura un tiers parmi les classes $\boldsymbol{K}$ pour lequel l'expression $\sqrt[3]{\boldsymbol{K}}$ a une valeur réelle et \emph{triple,} tandis que pour les autres classes le symbole $\sqrt[3]{\boldsymbol{K}}$ n'a point de signification réelle.

Le théorème précédent est intimément lié avec la proposition suivante.

La lettre $\boldsymbol{D}$ ayant la même signification comme ci-dessus, l'équation indéterminée à quatre variables:
\[
x_1^2 x_4^2 - 3x_2^2 x_3^2 + 4x_1 x_3^3 + 4x_4 x_2^3 - 6x_1 x_2 x_3 x_4 = 4\boldsymbol{D}
\tag*{6.}
\]
a la propriété, qu'on peut déduire par une formule générale une infinité de solutions d'une seule formule que\Sic{3} l'on suppose connue. En effet, soit donnée une solution de cette équation par le système:
\[
\xi_1, \quad \xi_2, \quad \xi_3, \quad \xi_4,
\tag*{7.}
\]
on aura généralement
\[
\left\{\begin{array}{lclclclcl}
x_1 & = & \alpha^3 \xi\Sic{4} & + & 3\alpha^2\gamma\xi_2 & + & 3\alpha\gamma^2\xi_3 & + & \gamma^3\xi_4, \\
x_2 & = & \alpha^2\beta\xi_1 & + & (\alpha^2\delta + 2\alpha\beta\gamma)\xi_2 & + & (2\alpha\gamma\delta + \beta\gamma^2)\xi_3 & + & \gamma^2\delta\xi_4, \\
x_3 & = & \alpha\beta^2\xi_1 & + & (\beta^2\gamma + 2\alpha\beta\delta)\xi_2 & + & (2\beta\gamma\delta + \alpha\delta^2)\xi_3 & + & \gamma\delta^2\xi_4, \\
x_4 & = & \beta^3\xi_1 & + & 3\beta^2\delta\xi_2 & + & 3\beta\delta^2\xi_3 & + & \delta^3\xi_4,
\end{array}\right.
\tag*{8.}
\]
\Pg{27:77}les entiers $\alpha$, $\beta$, $\gamma$\Sic{5} étant tels que
\[ \alpha\delta - \beta\gamma = 1. \tag*{9.} \]
De cette manière la \emph{totalité} des solutions de l'équation proposée pourra toujours être distribuée dans un nombre de groupes distincts, en comprenant dans un même groupe deux solutions qui se déduisent l'une de l'autre par les équations (8.). Le nombre de ces groupes est exactement celui qui désigne le nombre des classes quadratiques pour le déterminant $\boldsymbol{D}$ qui, par leur triplication produisent la classe principale, nombre qui pour un déterminant régulier est ou \emph{trois} ou \emph{l'unité,} selon que le nombre total des classes est ou n'est pas divisible par \emph{trois,} mais qui peut être assez considérable pour un déterminant irrégulier.

Voici encore un autre théorème sur expression\Sic{6} des nombres par des formes cubiques que j'ai tiré de la même source, et qui n'est pas moins élégant.

„Soit
\[ ax^3 + 3bx^2y + 3cxy^2 + dy^3 = f \tag*{10.} \]
une forme cubique donnée, pour laquelle $bc - ad$ est un nombre \emph{pair;} soit de plus
\[ b^2 - ac = \boldsymbol{A}, \quad bc - ad = 2\boldsymbol{B}, \quad c^2 - bd = \boldsymbol{C}, \quad \boldsymbol{B}^2 - \boldsymbol{A}\boldsymbol{C} = \boldsymbol{D}. \]
Cela posé, si nous désignons par
\[ \boldsymbol{N}, \quad \boldsymbol{N}', \quad \boldsymbol{N}'', \quad \boldsymbol{N}''', \ \mathrm{etc.} \tag*{11.} \]
la série de tous les nombres différents et premiers avec $2\boldsymbol{D}$ qui peuvent être représentés par la forme quadratique
\[ (\boldsymbol{A}, \boldsymbol{B}, \boldsymbol{C}) = \boldsymbol{A}x^2 + 2\boldsymbol{B}xy + \boldsymbol{C}y^2, \tag*{12.} \]
de manière que les valeurs des indéterminées soient premières entre elles: je dis que tous les \emph{nombres premiers à $2\boldsymbol{D}$, exprimables par la forme cubique $f$} et par des valeurs des indéterminées premières entre elles, seront donnés par les \emph{valeurs} de $\boldsymbol{V}$ qui se trouvent parmi les solutions des équations suivantes:
\[ \boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2 = \boldsymbol{N}^3, \quad \boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2 = \boldsymbol{N}'^3, \ \mathrm{etc.}\ \mathrm{etc.} \tag*{13.} \]
$\boldsymbol{U}$ et $\boldsymbol{V}$ étant des nombres premiers entre eux.”

On verra par cet abrégé, que la nouvelle théorie, dont je viens de donner quelques résultats est succeptible\Sic{7} à beaucoup de développements, et quelle\Sic{8} se recommande à l'attention des géomètres.

Peut être communiquerai je plus tard la théorie complète que j'ai formée de cette partie tout-à-fait nouvelle de la théorie des nombres.

\leavevmode \Pg{27:78}Je profite de cette occasion pour donner quelques formules nouvelles sur les fonctions elliptiques, mais qui ne sont que des cas bien particuliers d'une équation très-générale. Les voici. On a
\begin{gather*}
1 + \frac{x}{\boldsymbol{R}} + \frac{x^2}{\boldsymbol{R}^4} + \frac{x^3}{\boldsymbol{R}^9} + \EISdots{4} + \frac{x^n}{\boldsymbol{R}^{n^2}} + \mathrm{in\ inf.} \\
= \CFstep{1}{1 - }{\CFstep{x}{\boldsymbol{R} - }{\CFstep{(1-\boldsymbol{R}^2)\,x}{\boldsymbol{R}^2 - }{\CFstep{x}{\boldsymbol{R}^3 - }{\CFstep{(1-\boldsymbol{R}^4)\,x}{\boldsymbol{R}^4 - }{\CFstep{x}{\boldsymbol{R}^5 - }{\CFend{(1-\boldsymbol{R}^6)\,x}{\boldsymbol{R}^6 - \mathrm{etc.\ in\ inf.}}}}}}}}
\end{gather*}

Soit $m$ un nombre impair et $\varrho$ une racine primitive de l'équation
\[ \boldsymbol{Z}^m = 1, \]
on aura
\begin{gather*}
1 + \varrho\, x + \varrho^4 x^2 + \varrho^9 x^3 + \EISdots{4} + \varrho^{(m-1)^2} x^{m-1} \\
= \CFlabel{\(\textstyle\ \text{fraction continue et \textit{finie}.}\)}\CFstep{1 - x^m}{1 - }{\CFstep{x}{\varrho^{m-1} - }{\CFstep{(1 - \varrho^{m-2})\,x}{\varrho^{m-2} - \mathrm{etc.}\;\ddots\;}{\CFstep{\;}{\varrho^2 - }{\CFstep{(1-\varrho)\,x}{\varrho - }{\CFstep{x}{1 - }{\CFstep{(1 - \varrho^{m-1})\,x}{\varrho^{m-1} - \mathrm{etc.}\;\ddots\;}{\CFstep{\;}{\varrho^3 - }{\CFstep{(1 - \varrho^2)\,x}{\varrho^2 - }{\CFend{x}{\varrho}}}}}}}}}}
\end{gather*}

En posant
\begin{gather*}
\boldsymbol{K} = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k^2 \sin^2 \varphi)}}, \qquad \boldsymbol{K}' = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k'^2 \sin^2 \varphi)}}, \\
k^2 + k'^2 = 1, \qquad p = e^{\pi \frac{\boldsymbol{K}'}{\boldsymbol{K}}},
\end{gather*}
on aura
\Pg{27:79}%
\begin{gather*}
\frac{2\boldsymbol{K}}{\pi} = \left(\vcenter{\hbox{$\displaystyle 1 + \CFstep{2}{p - }{\CFstep{1}{p^2 - }{\CFstep{1 - p^2}{p^3 - }{\CFstep{1}{p^4 - }{\CFstep{1 - p^4}{p^5 - }{\CFend{1}{p^6 - \mathrm{in\ inf.}}}}}}}$}}\right)^2 \\
= 1 + \CFstep{4p}{1 + p^2 - }{\CFstep{p(1 + p^2)^2}{1 + p^4 + }{\CFstep{p^3(1 - p^2)^2}{1 + p^6 - }{\CFstep{p^3(1 + p^4)^2}{1 + p^8 + }{\CFend{p^5(1 - p^4)^2}{1 + p^{10} - \mathrm{etc.}}}}}}
\end{gather*}

Je n'entre pas dans d'autres détails sur ces résultats, en espérant que j'aurai l'occasion d'offrir aux géomètres la théorie entière assez étendue qui alors contiendra leur démonstration.

\Closing{Berlin en Décembre 1843.}

\par\Needspace{20\baselineskip}%
\Paper{E02}{4}{Über die Anzahl der quadratischen Formen, welche in der Theorie der complexen Zahlen zu einer reellen Determinante gehören.}{(Von Hrn. \emph{G. Eisenstein}, Stud. zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), p.~80 (\emph{Mathematische Werke}, no.~2)}{Crelle 27 (1844)}{Über die Anzahl der quadratischen Formen, welche in der Theorie der complexen Zahlen zu einer reellen Determinante gehören.}%
\EIShyph{german}%
\leavevmode \Pg{27:80}Der berühmte Verfasser des Beweises über die unbegrenzte arithmetische Progression ist durch seine vortrefflichen Untersuchungen über die Anzahl der quadratischen Formen in der gewöhnlichen reellen Theorie sowohl, als in der Theorie der complexen Zahlen von der Form $a + b\sqrt{-1}$, neben der vollständigen Lösung des Problems selbst, auch noch auf die Entdeckung eines Satzes geführt worden, welcher ohne Zweifel wegen seiner Einfachheit und Eleganz zu den schönsten Wahrheiten der höhern Arithmetik gerechnet werden kann.

Dieser große Zahlentheoretiker findet nämlich, daß „die Anzahl der quadratischen Formen für eine reelle Determinante $\boldsymbol{D}$ in der Theorie der aus vierten Wurzeln der Einheit zusammengesetzten complexen Zahlen gleich ist dem Product\Sic{9} der beiden Anzahlen quadratischer Formen in der reellen Theorie für die beiden Determinanten $+\boldsymbol{D}$ und $-\boldsymbol{D}$, wenn die unbestimmte Gleichung $t^2 - \boldsymbol{D}u^2 = -1$ in ganzen reellen Zahlen lösbar ist; oder aber gleich der Hälfte\Sic{10} jenes Productes im entgegengesetzten Falle.”

Da ich einen analogen Satz in der Theorie der aus \emph{dritten} Wurzeln der Einheit zusammengesetzten Zahlen vermuthete, so stellte ich die entsprechende Untersuchung für diese complexen Zahlen an und wurde zu dem folgenden Resultate geführt.

„In der Theorie der aus \emph{dritten} Wurzeln der Einheit zusammengesetzten Zahlen ist die Formen-Anzahl für eine reelle Determinante $\boldsymbol{D}$ immer gleich dem halben Producte der Formen-Anzahlen für die beiden Determinanten $\boldsymbol{D}$ und $-3\boldsymbol{D}$ in der reellen Theorie.”

\Closing{Berlin im December 1843.}

\par\Needspace{18\baselineskip}%
\Paper{E03}{5}{Allgemeine Auflösung der Gleichungen von den ersten vier Graden.}{(Von Hrn. Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~81--83 (\emph{Mathematische Werke}, no.~3)}{Crelle 27 (1844)}{Allgemeine Auflösung der Gleichungen von den ersten vier Graden.}%
\EIShyph{german}%
\leavevmode \Pg{27:81}Bei der Auflösung der höhern Gleichungen begnügte man sich gewöhnlich, wie es scheint, mit dem Nachweis ihrer Möglichkeit, indem man sich von der wirklichen Darstellung der Endresultate durch die große Weitläufigkeit der Rechnung abschrecken ließ. Ich gebe hier diese Endresultate für die ersten vier Grade vollständig entwickelt; und zwar nehme ich die Gleichungen ganz allgemein an, da jede Beschränkung der Coëfficienten, wie z. B., daß der erste Coëfficient der Einheit, oder daß der zweite der Null gleich sein soll, nur eine Beeinträchtigung der Eleganz und des wahren Characters der Resultate herbeiführt.

I. Die Gleichung vom ersten Grade $ax + b = 0$ giebt $x = -\frac{b}{a}$.

II. Für die Auflösung der Gleichungen vom 2ten, 3ten und 4ten Grade muß man zwei neue Functionen $\varphi(\lambda)$ und $\psi(\lambda)$ einführen, die respective durch die Gleichungen $\varphi^2 = \lambda$, $\psi^3 = \lambda$ bestimmt werden. Die Function $\varphi(\lambda)$ hat für jedes $\lambda$ zwei Werthe $\pm\varphi(\lambda)$, während die andere $\psi(\lambda)$ drei Werthe annimmt, die sich durch einen derselben auf folgende Weise ausdrücken lassen:
\[ \psi(\lambda), \quad \varrho\psi(\lambda), \quad \varrho^2\psi(\lambda), \]
wo $\varrho$ den Ausdruck $\frac{1}{2}(-1 + \varphi(-3)$ vorstellt.

Bezeichnet man nun noch der Kürze halber durch $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$, $\boldsymbol{E}$, $\boldsymbol{F}$ die nachstehenden homogenen ganzen Functionen:
\begin{align*}
\boldsymbol{A} &= b^2 - ac,\\
\boldsymbol{B} &= 3abc - a^2d - 2b^3,\\
\boldsymbol{C} &= a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd,\\
\boldsymbol{D} &= ae + 3c^2 - 4bd,\\
\boldsymbol{E} &= ad^2 + b^2e - ace - 2bcd + c^3,\\
\boldsymbol{F} &= 27a^2d^4 + 27b^4e^2 + 18a^2c^2e^2 - 36b^2c^2d^2 - 54a^2cd^2e - 54ab^2ce^2\\
&\quad - 108abcd^3 - 108b^3cde + 6ab^2d^2e + 54ac^3d^2 + 54b^2c^3e + 180abc^2de\\
&\quad - 81ac^4e - a^3e^3 + 64b^3d^3 + 12a^2bde^2,
\end{align*}
\Pg{27:82}so sind die Wurzeln der allgemeinen quadratischen Gleichung
\begin{gather*}
ax^2 + 2bx + c = 0: \\
x = \frac{1}{a}\,[-b \pm \varphi(\boldsymbol{A}.)].
\end{gather*}

III. Für die allgemeine cubische Gleichung
\[ ax^3 + 3bx^2 + 3cx + d = 0 \]
findet sich
\[ x = \left\{\begin{array}{l} \dfrac{1}{a}\,[-b + \psi(\alpha) + \psi(\beta)], \\[2ex] \dfrac{1}{a}\,[-b + \varrho\psi(\alpha) + \varrho^2\psi(\beta)], \\[2ex] \dfrac{1}{a}\,[-b + \varrho^2\psi(\alpha) + \varrho\psi(\beta)]; \end{array}\right. \]
wo
\[ \alpha = \tfrac{1}{2}(\boldsymbol{B} + a\varphi(\boldsymbol{C})), \qquad \beta = \tfrac{1}{2}(\boldsymbol{B} - a\varphi(\boldsymbol{C})) \]
und wo die zusammengehörigen Werthe der beiden Functionen $\psi(\alpha)$ und $\psi(\beta)$ vollkommen bestimmt werden durch die Gleichung
\[ \psi(\alpha)\psi(\beta) = \boldsymbol{A} = b^2 - ac. \]

IV. Die allgemeine biquadratische Gleichung
\[ ax^4 + 4bx^3 + 6cx^2 + 4dx + e = 0 \]
giebt
\[ x = \left\{\begin{array}{l} \dfrac{1}{a}\,[-b + \varphi(\gamma) + \varphi(\delta) + \varphi(\varepsilon)], \\[2ex] \dfrac{1}{a}\,[-b + \varphi(\gamma) - \varphi(\delta) - \varphi(\varepsilon)], \\[2ex] \dfrac{1}{a}\,[-b - \varphi(\gamma) + \varphi(\delta) - \varphi(\varepsilon)], \\[2ex] \dfrac{1}{a}\,[-b - \varphi(\gamma) - \varphi(\delta) + \varphi(\varepsilon)]; \end{array}\right. \]
wo
\[ \left.\begin{array}{rcl} \gamma &=& \boldsymbol{A} + \frac{1}{2}a\,[\psi(\zeta) + \psi(\eta)], \\ \delta &=& \boldsymbol{A} + \frac{1}{2}a\,[\varrho\psi(\zeta) + \varrho^2\psi(\eta)], \\ \varepsilon &=& \boldsymbol{A} + \frac{1}{2}a\,[\varrho^2\psi(\zeta) + \varrho\psi(\eta)], \end{array}\right\} \begin{array}{rcl} \zeta &=& \dfrac{9\boldsymbol{E} + \varphi(3\boldsymbol{F})}{9}, \\[2ex] \eta &=& \dfrac{9\boldsymbol{E} - \varphi(3\boldsymbol{F})}{9}. \end{array} \]
Zur Bestimmung der zusammengehörigen Werthe dienen die beiden Gleichungen
\[ \psi(\zeta)\,\psi(\eta) = \tfrac{1}{3}\boldsymbol{D}, \quad \mathrm{und} \quad \varphi(\gamma)\,\varphi(\delta)\,\varphi(\varepsilon) = \tfrac{1}{2}\boldsymbol{B}. \]

Die Wurzeln der allgemeinen Gleichung vom 5ten Grade nehmen eine ganz ähnliche Form an, wenn man außer den Functionen $\varphi(\lambda)$ und $\psi(\lambda)$ noch eine dritte neue Function $\chi(\lambda)$ einführt, die durch die Gleichung\NoteText{$\chi(\lambda) = \lambda - \lambda^5 + 10\,\frac{\lambda^9}{2!} - 15\pdot 14\,\frac{\lambda^{13}}{3!} + 20\pdot 19\pdot 18\,\frac{\lambda^{17}}{4!} - \mathrm{in\ inf.}$ \\ \hfill $= \sqrt[5]{(\lambda - \sqrt[5]{(\lambda - \mathrm{in\ inf.})})}.$}
\Pg{27:83}%
\[ \chi^5 + \chi = \lambda\;\NoteMark \]
gegeben ist. Auf die sehr merkwürdigen Eigenschaften und Umformungen der homogenen Ausdrücke, welche in die Auflösungsformeln der algebraischen Gleichungen eingehen, werde ich bei einer andern Gelegenheit zurückkommen; wo man auch ihren Nutzen in der Zahlentheorie wahrnehmen wird.

\Closing{Berlin, am 1. Januar 1844.}

\Paper{E04}{7}{Aufgaben.}{(Von Hrn. Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~86--88 (\emph{Mathematische Werke}, no.~17)}{Crelle 27 (1844)}{Aufgaben.}%
\EIShyph{german}%
\leavevmode \Pg{27:86}1. Wenn $n$ und $k$ zwei beliebig gegebene ganze Zahlen sind und $k < n$ ist, so kann man die Summe der Reihe
\[ \frac{x^k}{k!} + \frac{x^{k+n}}{(k+n)!} + \frac{x^{k+2n}}{(k+2n)!} + \mathrm{etc.\ in\ inf.} = \varphi(n, k, x) \]
immer durch Exponentialfunctionen ausdrücken. Bezeichnet man nämlich durch $\varrho$ eine primitive Wurzel der Gleichung
\[ z^n = 1, \]
so findet sich
\[ \varphi = \frac{1}{n}\,[e^x + \varrho^{-k}\,e^{\varrho x} + \varrho^{-2k}\,e^{\varrho^2 x} + \EISdots{4} + \varrho^{-(n-1)k}\,e^{\varrho^{n-1} x}]. \]
Man verlangt nun alle reellen und imaginären Werthe von $x$, d. h. alle Werthe von der Form $\alpha + \beta\sqrt{-1}$, für welche die Function $\varphi$ verschwindet. Für den Fall $n = 2$ ist die Aufgabe schon gelöset.

2. Durch Hülfe der \emph{Gauß}schen Formeln kann man ebenfalls die Summe der Reihe
\[ \EISsum_{s=1}^{s=\infty} \EISleg{s}{\boldsymbol{D}} \frac{x^s}{s!} = \psi \]
in Kreisfunctionen ausdrücken, wenn man nämlich unter $\boldsymbol{D}$ eine gegebene ganze Zahl und unter $\EISleg{s}{\boldsymbol{D}}$ das bekannte \emph{Legendre}sche Zeichen, oder die Null versteht, wenn $s$ mit $\boldsymbol{D}$ einen gemeinschaftlichen Theiler hat. Man sucht alle Werthe von $x$, welche $\psi = 0$ machen.

3. Welche Bedingungen müssen erfüllt werden, damit die beiden complementären elliptischen Quadranten
\[ \boldsymbol{K} = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k^2 \sin^2\varphi)}}, \qquad \boldsymbol{K}' = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k'^2 \sin^2\varphi)}}, \]
für welche $k^2 + k'^2 = 1$ ist, ein rationales Verhältniß zu einander haben? Dieser Fall tritt z. B. bei der Lemniscata ein, für welche $k = k' = \sqrt{(\frac{1}{2})}$, also $\boldsymbol{K} = \boldsymbol{K}'$ ist.

4. Wenn $\boldsymbol{D}$ eine positive ganze Zahl von der Form $8n + 5$ ist: welches Criterium läßt sich angeben, um a priori zu entscheiden, ob die \Pg{27:87}Gleichung $p^2 - \boldsymbol{D} q^2 = 4$ in \emph{ungeraden} Zahlen $p$ und $q$ lösbar ist, oder nicht, oder, was auf dasselbe hinauskommt, ob die Anzahl der \emph{uneigentlich\Sic{11}} primitiven Classen quadratischer Formen für die Determinante $\boldsymbol{D}$ das Einfache oder das Dreifache beträgt von der Anzahl der \emph{eigentlich\Sic{12}} primitiven Classen für dieselbe Determinante?

5. Es ist bekannt die Summe der Reihe
\[ \EISsum^{k} \boldsymbol{A}_k x^k = \varphi(x), \]
wo sich das Summenzeichen über eine gewisse endliche oder unendliche Anzahl von Werthen der ganzen Zahl $k$ erstreckt: wie läßt sich die Summe der folgenden Reihe finden
\[ \psi = \EISsum \varrho^{\mathrm{Ind.}\,k} \boldsymbol{A}_k x^k \;\; (k \text{ relative Primzahl zu } p), \]
in welcher $\mathrm{Ind.}\,k$ diejenige Zahl $\mu$ bezeichnet, welche für eine gegebene Primzahl $p$ und eine zu dieser gehörige gegebene primitive Congruenzwurzel $g$ der Congruenz $g^{\mu} \equiv k \;(\mathrm{mod.}\,p)$ genügt, und wo ferner $\varrho$ irgend eine Wurzel der Gleichung $z^p\Sic{13} = 1$ vorstellt?

6. Zu beweisen, daß es unendlich viele Primzahlen von der Form $2^{2^n} + 1$ giebt.

7. Wie kann man für eine gegebene ganze Zahl $p$ die Reihe interpoliren, deren allgemeines Glied $\EISleg{n}{p}$ ist?

8. Ein Criterium anzugeben, um zu erkennen, ob die Anzahl der Classen eigentlich primitiver quadratischer Formen für die Determinante\Sic{14} $\boldsymbol{D}$ durch 3 theilbar sei, oder nicht; und wenn der erste Fall stattfindet, diejenigen Classen anzugeben, welche fähig sind, durch die Triplication anderer Classen erzeugt zu werden.

9. Es sei $\boldsymbol{D}$ eine regelmäßige Determinante, für welche jedes Genus eine doppelzahlige Form (forma ambigua) enthält; $n$ sei die Anzahl der eigentlich primitiven Classen für diese Determinante, und $\mu$ eine beliebige ungerade Zahl. Dann sind zwei Fälle möglich: entweder ist $\mu$ ein Theiler von $n$, oder nicht. Im zweiten Falle hat jede Classe die Eigenschaft, daß sie durch $\mu$faches Zusammensetzen einer andern Classe mit sich selbst, und zwar nur aus einer einzigen, auf diese Art entstehen kann. Ist dagegen $\mu$ ein Theiler von $n$, so giebt es nur $\frac{n}{\mu}$ Classen, welche die Eigenschaft haben, durch Vervielfältigung anderer Classen entstehen zu können. Diese $\frac{n}{\mu}$ Classen, deren jede aus $\mu$ verschiedenen Classen durch $\mu$faches Zusammensetzen entstehen kann, und zu \Pg{27:88}denen immer die Fundamentalclasse mitgehört, zeichnen sich also hierdurch vor allen übrigen Classen aus, und ein näheres Eingehen auf ihre speciellen Eigenschaften und Beziehungen möchte vielleicht zu nicht uninteressanten Resultaten führen. Namentlich scheinen auch diejenigen Classen Aufmerksamkeit zu verdienen, welche durch $\mu$faches Zusammensetzen mit sich selbst die Fundamentalclasse erzeugen, und welche einige Analogie mit den $\mu$ten Wurzeln der Einheit haben.

10. Wenn $a$ und $b$ zwei gegebene \emph{rationale} Ausdrücke vorstellen: die Bedingungen anzugeben, unter welchen zwei andere \emph{rationale} Ausdrücke $\alpha$ und $\beta$ gefunden werden können, so daß
\[\sqrt[3]{(a + \sqrt{(b)})} = \alpha + \beta\sqrt{(b)}\]
ist. \emph{Rational} heiße im Allgemeinen jeder Ausdruck von der Form $p + q\sqrt{-1}$, für welchen $p$ und $q$ reell und zugleich rational sind.

11. \emph{Gauß} hat in seiner Kreistheilung gezeigt, daß für jede Primzahl $n$ das Polynom
\[4(x^{n-1} + x^{n-2} + \EISdots{4} + x + 1) = 4\boldsymbol{X}\]
auf die Form
\[\boldsymbol{Y}^{2} + (-1)^{\frac{1}{2}(n-3)}\boldsymbol{Z}^{2}\Sic{15},\]
gebracht werden kann, wo $\boldsymbol{Y}$ und $\boldsymbol{Z}$ ganze Functionen von $x$ sind. Es fragt sich, ob diese Zerlegung \emph{nur auf eine} Weise, oder ob sie auf mehrere Arten und auf wie viele Arten sie gemacht werden könne. Für $n = 3$ giebt z. B. die Kreistheilung $4(x^2 + x + 1) = (2x + 1)^2 + 3$; es ist aber noch außerdem $4(x^2 + x + 1) = (x - 1)^2 + 3(x + 1)^2$. Die Beantwortung dieser Frage ist von Wichtigkeit für den Beweis des \emph{Fermat}schen Satzes, von welchem \emph{Euler} und \emph{Lejeune Dirichlet} specielle Fälle behandelt haben.

\Closing{Berlin, im December 1843.}

\par\Needspace{22\baselineskip}%
\Paper{E05}{8}{Untersuchungen über die cubischen Formen mit zwei Variabeln.}{(Von Herrn Stud. \emph{Gotth.} \emph{Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~89--104 (\emph{Mathematische Werke}, no.~4)}{Crelle 27 (1844)}{Untersuchungen über die cubischen Formen mit zwei Variabeln.}%
\EIShyph{german}%
\par\Needspace{5\baselineskip}%
\Pg{27:89}%
\Keep\Sec{Erste Abtheilung.}{Erste Abtheilung.}

\EISrule

\Sec{§.~1.}{§ 1}

Jeder Ausdruck von der Form
\[ \tag*{1.} ax^3 + 3bx^2y + 3cxy^2 + dy^3 = (a, b, c, d) = f, \]
in welchem $a, b, c, d$ gegebene, $x, y$ unbestimmte ganze Zahlen vorstellen, heißt eine \emph{cubische Form}.

Bezeichnet man die Coëfficientenverbindungen
\[ \tag*{2.} b^2 - ac,\quad bc - ad,\quad c^2 - bd \]
respective durch
\[ \boldsymbol{A},\qquad\quad \boldsymbol{B},\qquad\quad \boldsymbol{C}, \]
so heißt die quadratische Form
\[ \tag*{3.} \boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2 = \boldsymbol{F} \]
die \emph{determinirende Form} der cubischen Form $f$. Endlich nenne ich die Determinante der quadratischen Form $2\boldsymbol{F}$, nämlich\NoteText{Nach \emph{Gauß} ist $\boldsymbol{D}$ die Determinante der Form $2\boldsymbol{F} = 2\boldsymbol{A}x^2 + 2\boldsymbol{B}xy + 2\boldsymbol{C}y^2$.}
\[ \tag*{4.} \boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C} = \boldsymbol{D},\NoteMark \]
die \emph{Determinante} der cubischen Form $f$. Diese Determinante kann auf folgende Art in die Coëfficienten der cubischen Form ausgedrückt werden:
\begin{align*}
\tag*{5.} \boldsymbol{D} &= (bc - ad)^2 - 4(b^2 - ac)(c^2 - bd) \\
&= a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd.
\end{align*}
Die Determinante $\boldsymbol{D}$ ist genau diejenige Verbindung, von deren Vorzeichen es abhängt, ob die Gleichung
\[ ax^3 + 3bx^2 + 3cx + d = 0 \]
nur eine oder drei reelle Wurzeln hat.

Wird $\omega$ der größte gemeinschaftliche Theiler von $a, b, c, d$ genannt, $\omega_1$ der von $a$, $3b$, $3c$, $d$ und $\varOmega$ der von $\boldsymbol{A}, \boldsymbol{B}, \boldsymbol{C}$, so ist $\omega^2$, wie man aus den Gleichungen (2.) sieht, immer ein Theiler von $\varOmega$, während $\varOmega^2$ und \Pg{27:90}$\omega^4$ wiederum Theiler von $\boldsymbol{D}$ sind. So oft also $\boldsymbol{D}$ keinen biquadratischen Theiler hat, können auch $a, b, c, d$ keinen gemeinschaftlichen Theiler haben.

\Sec{§.~2.}{§ 2}

Wendet man auf die cubische Form
\[ f = ax^3 + 3bx^2y + 3cxy^2 + dy^3 \]
die Substitution
\[ x = dx'\Sic{16} + \beta y', \qquad y = \gamma x' + \delta y' \quad \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \tag*{6.} \]
an, und ordnet das Resultat nach den neuen Variabeln $x'$ und $y'$, so erhält man die neue cubische Form
\[ f' = a'x'^3 + 3b'x'^2y' + 3c'x'y'^2 + d'y'^3, \]
deren Coëfficienten $a', b', c', d'$ auf folgende Art durch die alten Coëfficienten $a, b, c, d$ ausgedrückt werden können:
\[ \setlength{\arraycolsep}{2.2pt}\left\{\begin{array}{@{}rcccccccl@{}}a' & = & a\alpha^3 & + & 3b\alpha^2\gamma & + & 3c\alpha\gamma^2 & + & d\gamma^3, \\ b' & = & a\alpha^2\beta & + & b(\alpha^2\delta + 2\alpha\beta\gamma) & + & c(2\alpha\gamma\delta + \beta\gamma^2) & + & d\gamma^2\delta, \\ c' & = & a\alpha\beta^2 & + & b(\beta^2\gamma + 2\alpha\beta\delta) & + & c(2\beta\gamma\delta + \alpha\delta^2) & + & d\gamma\delta^2, \\ d' & = & a\beta^3 & + & 3b\beta^2\delta & + & 3c\beta\delta^2 & + & d\delta^3. \end{array}\right. \tag*{7.} \]
Die Form $f'$ heißt unter der Form $f$ enthalten, weil jede durch $f'$ darstellbare Zahl auch durch $f$ darstellbar ist; aber nicht umgekehrt.

Die Transformation $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ heißt eine eigentliche oder uneigentliche Transformation, je nachdem $\alpha\delta - \beta\gamma$, welches durch $\varepsilon$ bezeichnet sein mag, positiv oder negativ ist.

Die Gleichungen (6.),
\[ \alpha x' + \beta y' = x \quad \mathrm{und} \quad \gamma x' + \delta y' = y, \]
nach $x$ und $y\Sic{17}$ aufgelöset, geben
\[ x' = \frac{\delta x - \beta y}{\varepsilon}, \qquad y' = \frac{-\gamma x + \delta\Sic{18} y}{\varepsilon}. \]
Ist daher
\[ \alpha\delta - \beta\gamma = \varepsilon = \pm 1, \tag*{7\Sic{19}.} \]
so hat man zugleich eine Transformation von $f'$ in $f$, nämlich die folgende:
\[ \begin{pmatrix} \delta, & -\beta \\ -\beta\Sic{20}, & \alpha \end{pmatrix}. \]
In diesem Falle enthalten also die beiden Formen $f$ und $f'$ einander gegenseitig und heißen aequivalente cubische Formen; und zwar wird ihre Aequivalenz eine eigentliche oder uneigentliche genannt, je nachdem
\[ \alpha\delta - \beta\gamma = +1, \quad \mathrm{oder} \quad \alpha\delta - \beta\gamma = -1 \quad \mathrm{ist}. \]

\leavevmode \Pg{27:91}Es ist nun leicht, foldende\Sic{21} Sätze zu beweisen:

„Wenn die Form $f$ die Form $f'$, und $f'$ die $f''$ enthält, so enthält auch die $f$ die $f''$.”

„Wenn $f$ und $f'$, so wie $f'$ und $f''$ aequivalente Formen sind, so sind auch $f$ und $f''$ aequivalent” u. s. w.

Diese Sätze und ihre Beweise sind durchaus analog den entsprechenden für die quadratischen Formen; ich halte mich deshalb nicht bei denselben auf, da es mir nur besonders darauf ankommt, das den cubischen Formen Eigenthümliche und Characteristische hervorzuheben.

„Sind $f$ und $f'$ aequivalent, welches ich so bezeichne:
\[ f \backsim f', \]
so sind sowohl die $\omega$ als die $\omega_1$ für beide dieselben.” Dies ergiebt sich aus dem bloßen Anblick der Gleichungen (7.) und der ihnen entsprechenden beim Übergange von $f'$ zu $f$.

Eine cubische Form bildet mit der Gesammtheit aller ihr aequivalenter cubischer Formen eine \emph{Classe} cubischer Formen.

Für jede Classe aequivalenter cubischer Formen haben $\omega$ und $\omega_1$ einen ganz bestimmten Werth.

\Sec{§.~3.}{§ 3}

\emph{Lehrsatz}. „Enthält eine cubische Form $f$ eine zweite $f'$, und geht sie durch die Transformation $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ in $f'$ über, so enthält auch die determinirende Form $\boldsymbol{F}$ der cubischen Form $f$, die determinirende Form $\boldsymbol{F}'$ der Form $f'$, und zwar geht $\boldsymbol{F}$ durch die Transformation
\[ \begin{pmatrix} \alpha\varepsilon, & \beta\varepsilon \\ \gamma\varepsilon, & \delta\varepsilon \end{pmatrix} \]
in $\boldsymbol{F}'$ über; und sind die beiden cubischen Formen aequivalent, so sind es auch die determinirenden Formen; und zwar gehen die letzteren durch dieselbe Transformation in einander über; wie die ersteren.”

\emph{Beweis}. Wenn man die Coëfficienten der determinirenden Form $\boldsymbol{F}'$, nämlich
\[ b'^2 - a'c', \quad b'c' - a'd', \quad c'^2 - b'd' \]
vermittels der Gleichungen (7.) in die Coëfficienten der cubischen Form $f$, nämlich $a, b, c, d$ ausdrückt, so findet man, nach den nöthigen Reductionen,
\begin{align*}
b'^2 - a'c' &= \varepsilon^2[(b^2 - ac)\alpha^2 + (bc - ad)\alpha\gamma + (c^2 - bd)\gamma^2], \\
b'c' - a'd' &= \varepsilon^2[2(b^2 - ac)\alpha\beta + (bc - ad)(\alpha\delta + \beta\gamma) + 2(c^2 - bd)\gamma\delta], \\
c'^2 - b'd' &= \varepsilon^2[(b^2 - ac)\beta^2 + (bc - ad)\beta\delta + (c^2 - bd)\delta^2].
\end{align*}
\Pg{27:92}Diese Gleichungen lassen sich, wenn $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$ die Coëfficienten von $\boldsymbol{F}\Sic{22}$ vorstellen, folgendermaaßen schreiben:
\[
\left\{\begin{array}{l}
\boldsymbol{A}' = \phantom{2}\boldsymbol{A}(\alpha\varepsilon)^2 + \boldsymbol{B}\,\alpha\varepsilon\pdot\gamma\varepsilon + \boldsymbol{C}(\gamma\varepsilon)^2, \\
\boldsymbol{B}' = 2\boldsymbol{A}\,\alpha\varepsilon\pdot\beta\varepsilon + \boldsymbol{B}(\alpha\varepsilon\pdot\delta\varepsilon + \beta\varepsilon\pdot\gamma\varepsilon) + 2\boldsymbol{C}\,\gamma\varepsilon\pdot\delta\varepsilon, \\
\boldsymbol{C}' = \phantom{2}\boldsymbol{A}(\beta\varepsilon)^2 + \boldsymbol{B}\,\beta\varepsilon\pdot\delta\varepsilon + \boldsymbol{C}(\delta\varepsilon)^2.
\end{array}\right. \tag*{9.}
\]
Dieselben Gleichungen findet man aber merkwürdigerweise ebenfalls, wenn man auf die Form
\[
\boldsymbol{F} = \boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^3\Sic{23}
\]
die Substitution
\[
x = \alpha\varepsilon\pdot x' + \beta\varepsilon\pdot y', \qquad y = \gamma\varepsilon\pdot x' + \delta\varepsilon\pdot y', \qquad \mathrm{d.\ h.}\ \begin{pmatrix} \alpha\varepsilon, & \beta\varepsilon \\ \gamma\varepsilon, & \delta\varepsilon \end{pmatrix} \tag*{10.}
\]
anwendet und die Coëfficienten der neuen quadratischen Form durch $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$ bezeichnet. Also geht in der That die Form $\boldsymbol{F}$ durch die Substitution
\[
\begin{pmatrix} \alpha\varepsilon, & \beta\varepsilon \\ \gamma\varepsilon. & \delta\varepsilon \end{pmatrix}
\]
in die Form $\boldsymbol{F}'$ über. Ist nun speciell $\varepsilon = 1$, sind also $f$ und $f'$ eigentlich aequivalent, so sind auch $\boldsymbol{F}$ und $\boldsymbol{F}'$ aequivalent und gehen durch die Substitution
\[
\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}
\]
in einander über. Ist hingegen $\varepsilon = -1$, so hat man die Transformation $\begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix}$ beim Übergange von $\boldsymbol{F}$ zu $\boldsymbol{F}'$; und diese kann durch die andere $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ ersetzt werden: folglich sind $\boldsymbol{F}$ und $\boldsymbol{F}'$ mit $f$ und $f'$ zugleich uneigentlich aequivalent.

Bezeichnet man die Determinanten von $f$ und $f'$, nämlich die Verbindungen
\begin{gather*}
a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd \quad \mathrm{und} \\
a'^2d'^2 - 3b'^2c'^2 + 4a'c'^3 + 4d'b'^3 - 6a'b'c'd'
\end{gather*}
durch $\boldsymbol{D}$ und $\boldsymbol{D}'$, so hat man, wie sich aus dem obigen Beweise mit ergiebt, die höchst einfache Relation
\[
\boldsymbol{D}' = (\alpha\delta - \beta\gamma)^6\pdot\boldsymbol{D}, \tag*{11.}
\]
mithin für den Fall der Aequivalenz:
\[
\boldsymbol{D}' = \boldsymbol{D}.
\]

„\emph{Also haben aequivalente cubische Formen aequivalente determinirende Formen und dieselbe Determinante.}”

Der eben bewiesene Satz kann als ein Fundamentalsatz für die Theorie der cubischen Formen angesehen werden, denn er begründet eine höchst einfache Eintheilung und Classificirung sämmtlicher cubischen Formen. In der \Pg{27:93}That: da alle Formen derselben Classe dieselbe Determinante haben, so zerfallen alle möglichen cubischen Formen, die zu einer gegebenen Determinante $\boldsymbol{D}$ gehören, in eine bestimmte Anzahl $\boldsymbol{K}$ von Classen, die auch Null sein könnte, wenn es etwa gar keine cubischen Formen mit der Determinante $\boldsymbol{D}$ geben sollte. Betrachtet man nun wiederum die sämmtlichen zur Determinante $\boldsymbol{D} = \boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C}$ gehörigen quadratischen Formen
\[ \boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2, \]
so constituiren diese ebenfalls eine Anzahl $h$ von Classen
\[ \varGamma_1,\quad \varGamma_2,\quad \varGamma_3,\quad \EISdots{4}\; \varGamma_h, \]
welche nach \emph{Dirichlet}'s genialen Untersuchungen für eine negative Determinante von der Anzahl der Quadratreste für den Modul $\boldsymbol{D}$ abhängt, die unter einer gewissen Grenze liegen, und für eine positive Determinante von dem Exponenten der aus der Kreistheilung sich ergebenden Auflösung der \emph{Pell}schen Gleichung. Da aber die determinirenden Formen aller aequivalenten cubischen Formen in dieselbe Classe gehören, während umgekehrt nicht alle cubischen Formen mit aequivalenten determinirenden Formen aequivalent sein müssen, so wird man für jede der obigen Classen quadratischer Formen $\varGamma_n$ eine zugehörige Anzahl $k_n$ (die auch Null sein kann) von Classen zugehöriger cubischer Formen haben, deren determinirende Formen alle zu der Classe $\varGamma_n$ gehören, und es ist dann
\[ k_1 + k_2 + \EISdots{4} + k_n\Sic{24} = \boldsymbol{K}. \]
Man erhält also auf diesem Wege eine merkwürdige Doppel-Eintheilung sämmtlicher Classen cubischer Formen, indem man zuerst jedesmal alle diejenigen zusammenfaßt, deren determinirende Formen aequivalent sind, und dann auf's Neue jedesmal alle zu derselben Determinante gehörenden zu einer höhern Ordnung vereinigt.

\Sec{§.~4.}{§ 4}

In der Theorie der quadratischen Formen wird gezeigt, daß, wenn zwei Formen aequivalent sind, es gewöhnlich einige, zuweilen unendlich viele Transformationen giebt, durch welche die beiden Formen in einander übergehen können. Dieser Umstand kann bei den cubischen Formen nie eintreten, sondern wenn zwei cubische Formen aequivalent sind, so kann man nur durch \emph{eine einzige Transformation} von der einen zur andern gelangen.

Es seien
\begin{align*}
f &= ax^3 + 3bx^2y + 3cxy^2 + dy^3 = (a,\ b,\ c,\ d) \quad \mathrm{und} \\
f' &= a'x'^3 + 3b'x'^2y' + 3c'x'y'^2 + d\Sic{25}y'^3 = (a', b', c', d')
\end{align*}
\Pg{27:94}zwei aequivalente cubische Formen, und
\[ x = \alpha x' + \beta y', \quad y = \gamma x' + \delta y' \]
eine Transformation von $f$ in $f'$. Um nun den Satz in aller Strenge zu erweisen, daß nämlich keine zweite von der Transformation $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ verschiedene Transformation von $f$ in $f'$ existirt, muß man mehrere Fälle unterscheiden.

Es sei zuerst die Determinante $\boldsymbol{D}$ der beiden cubischen Formen eine positive Zahl. Da in diesem Falle die cubische Gleichung
\[ \boldsymbol{L} = ax^3 + 3bx^2 + 3cx + d = 0, \]
so wie die andere
\[ \boldsymbol{L}' = a'x^3 + 3b'x^2 + 3c'x + d' = 0, \]
eine reelle und zwei imaginäre Wurzeln hat, so sei die reelle Wurzel $\begin{matrix} p \\ p' \end{matrix}$ und die beiden imaginären $\begin{matrix} q + ri, & q - ri \\ b' + ri\Sic{26}, & q' - r'i \end{matrix}$.

Nachdem man diese Wurzeln gefunden, kann man die Formen $f$ und $f$,\Sic{27} in lineare Factoren zerlegen, und setzen:
\[ \left.\begin{array}{l} f = a[x - py][x - (q + ri)y][x - (q - ri)y] \\ f' = a'[x' - p'y'][x' - (q' + r'i)y'][x' - (q' - r'i)y'] \end{array}\right\} i = \sqrt{-1}. \]
Wendet man nun in der That auf $f$ die Substitution $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ an, so kommt
\begin{gather*}
a[(\alpha - \gamma p)x' + (\beta - \delta p)y'][(\alpha - \gamma q - \gamma ri)x' + (\beta - \delta q - \delta ri)y'] \\
\times[(\alpha - \gamma q + \gamma ri)x' + (\beta - \delta q - \delta\Sic{28} ri)y'].
\end{gather*}
Dieser Ausdruck muß also $= f'$ sein. Umgekehrt: setzt man den gefundenen Ausdruck
\[ = f' = a'[x' - p'y'][x' - (q' + r'i)y'][x' - (q' - r'i)y'], \]
so hat man eine Gleichung, welche in Verbindung mit der Gleichung
\[ \alpha\delta - \beta\gamma = 1, \]
nach $\alpha$, $\beta$, $\gamma$, $\delta$ als Unbekannten aufgelöset, alle Transformationen von $f$ in $f'$, wenn es deren mehrere geben sollte, liefern muß.

Es läßt sich nun zeigen, daß sich aus diesen Gleichungen höchstens zwei Systeme für $\alpha$, $\beta$, $\gamma$, $\delta$ bestimmen lassen.

In der That: da man nur den reellen Factor mit dem reellen und die imaginären unter einander vergleichen kann, so darf man nur setzen:
\begin{align*}
a' &= a(\alpha - \gamma p)(\alpha - \gamma q - \gamma ri)(\alpha - \gamma q + \gamma ri), \tag*{1.} \\
\frac{\beta - \delta p}{\alpha - \gamma p} &= -\frac{a'}{a}p', \tag*{2.}
\end{align*}
\Pg{27:95}%
\begin{align*}
\tag*{3.} \frac{\beta - \delta q - \delta r i}{\alpha - \gamma q - \gamma r i} = - \frac{a'}{a}(q' \pm r' i), \quad \mathrm{d.\,h.\ entweder} &= - \frac{a'}{a}(q' + r' i) \\
\mathrm{oder} &= - \frac{a'}{a}(q' - r' i), \\
\tag*{4.} \mathrm{und}\quad \alpha\delta - \beta\gamma = 1.
\end{align*}

Die Gleichung (3.), mit irgend einem der beiden Vorzeichen von $r'$ genommen, repräsentirt jedesmal zwei Gleichungen, da man den reellen Theil mit dem reellen, den imaginären mit dem imaginären vergleichen muß. Auf diese Weise erhält man aus den beiden Gleichungen (2.) und (3.) drei lineare Gleichungen zur Bestimmung der Werthe von
\[ \frac{\alpha}{\beta}, \quad \frac{\gamma}{\beta}, \quad \frac{\delta}{\beta}; \]
also jedesmal, sowohl für $+r'$ als $-r'$, ein einziges System dieser Werthe. Es sei eins dieser beiden Systeme
\[ \lambda, \quad \nu, \quad \varrho, \]
so erhält man aus der Gleichung $\alpha\delta - \beta\gamma = 1$:
\[ \frac{\alpha}{\beta} \cdot \frac{\delta}{\beta} - \frac{\gamma}{\beta} = \frac{1}{\beta^2}, \quad \mathrm{also} \quad \beta^2 = \frac{1}{\lambda\varrho - \nu}. \]
Von den beiden Werthen $\beta$ und $-\beta$, die dieser Gleichung genügen, darf man nur den einen nehmen; denn da man aus jedem dieser beiden Werthe die Werthe von $\alpha$, $\gamma$, $\delta$ vollständig bestimmt, nämlich aus dem Werthe $\beta$, $\alpha = \lambda\beta$, $\gamma = \nu\beta$, $\delta = \varrho\beta$, und aus dem negativen $-\beta$, $\alpha = -\lambda\beta$, $\gamma = -\nu\beta$, $\delta = -\varrho\beta$, so müßte es, sollten beide Werthe der Quadratwurzel zulässig sein, möglich sein, zugleich durch zwei Substitutionen von der Form
\[ \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \quad \begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix} \]
von einer cubischen Form zu einer ihr aequivalenten überzugehen. Da die Unmöglichkeit dieses Letzteren sich aus dem bloßen Anblick der Gleichungen (7.) ergiebt (§.~1\Sic{29}.), so folgt, daß zu jedem der beiden entgegengesetzten Werthe von $r\Sic{30}$ höchstens \emph{ein} System $\alpha$, $\beta$, $\gamma$, $\delta$ gehört, also daß im Ganzen höchstens zwei solcher Systeme existiren können.

Ich habe im Vorhergehenden bewiesen, daß eine cubische Form mit positiver Determinante nie mehr als zwei Transformationen in eine ihr aequivalente zuläßt. Um nun zu zeigen, daß nie zwei, sondern immer nur eine Transformation existirt, beweise ich, daß aus der Annahme zweier Transformationen zwischen zwei aequivalenten Formen sich zwei Formen finden lassen, die durch \emph{drei} verschiedene Transformationen in einander übergehen; \Pg{27:96}was dem Bewiesenen widerstreitet. Angenommen also, es gingen die Formen $f$ und $f'$ durch die beiden verschiedenen Transformationen
\[ \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} = t_1, \qquad \begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix} = t_2 \]
in einander über. Man bilde die reciproke Transformation von $t_1$, nämlich
\[ t_3 = \begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix}, \]
durch welche $f'$ in $f$ übergeht, und verbinde sie mit $t_2$, so erhält man die neue Transformation
\[ \tau_1 = \begin{pmatrix} \alpha'\delta - \beta'\gamma, & -\alpha'\beta + \beta'\alpha \\ \gamma'\delta - \delta'\beta\Sic{31}, & -\gamma'\beta + \delta'\alpha \end{pmatrix}, \]
durch welche $f$ in $f$, d. h. $f$ in sich selbst übergeht. Auf der andern Seite bilde man die reciproke Transformation von $t_2$ und verbinde sie mit $t_1$, so erhält man wiederum eine Transformation
\[ \tau_2 = \begin{pmatrix} \alpha\delta' - \beta\gamma', & -\alpha\beta' + \beta\alpha' \\ \gamma\delta' - \delta\gamma', & -\gamma\beta' + \delta\alpha' \end{pmatrix}, \]
durch welche $f$ in sich selbst übergeht. Da sich zu diesen beiden Transformationen $\tau_1$ und $\tau_2$ noch die evidente
\[ \tau_3 = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix} \]
gesellt, so würde man also \emph{drei verschiedene}\footnote{Daß sie alle drei verschieden sein müssen, läßt sich sehr leicht indirect nachweisen.} Transformationen haben, durch welche $f$ in sich selbst übergehen könnte; was dem Bewiesenen widerstreitet.

Zweitens sei $\boldsymbol{D}$ negativ. Bezeichnen wir die determinirenden quadratischen Formen der beiden cubischen Formen $f$ und $f'$ durch $\boldsymbol{F}$ und $\boldsymbol{F}'$, so muß jede Transformation, durch welche $f$ in $f'$ übergeht, auch $\boldsymbol{F}$ in $\boldsymbol{F}'$ übergehen lassen. Untersuchen wir nun, auf wie viele Arten die beiden quadratischen Formen $\boldsymbol{F}$ und $\boldsymbol{F}'$, oder, was dasselbe ist, die beiden quadratischen Formen
\[ (2\boldsymbol{A}, \boldsymbol{B}, 2\boldsymbol{C}) \quad \mathrm{und} \quad (2\boldsymbol{A}', \boldsymbol{B}', 2\boldsymbol{C}') \]
(nach der Bezeichnung von \emph{Gauß}) in einander übergehen können, so finden wir, daß, mit Ausnahme weniger specieller Fälle, in welchen 4 oder 6 Transformationen stattfinden, und die wir der Kürze halber gegenwärtig bei Seite lassen wollen, die beiden quadratischen Formen nur durch zwei, und zwar durch zwei entgegengesetzte Transformationen \emph{(Gauß Disq. Art. 179.)}
\[ \tau = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \qquad \tau' = \begin{pmatrix} -a\Sic{32}, & -\beta \\ -\gamma, & -\delta \end{pmatrix} \]
\Pg{27:97}in einander übergehen. Bemerken wir nun, daß zwei aequivalente cubische Formen nie durch zwei entgegengesetzte Transformationen zugleich in einander übergehen können, weil die Form $f$ durch die Transformation $\tau'$ in $-f'$ übergeht, sobald sie durch die Transformation $\tau$ in $f'$ verwandelt wird, so findet sich unser Satz auch für diesen Fall erwiesen.

\Sec{§.~5.}{§ 5}

\emph{Lehrsatz}. Der vierfache Cubus des ersten Coëfficienten der determinirenden quadratischen Form einer zur Determinante $\boldsymbol{D}$ gehörigen cubischen Form ist immer durch die quadratische Grundform
\[ \boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2 \]
darstellbar.”

Die cubische Form sei $f = ax^3 + 3bx^2y + 3cxy^2 + dy^3$; alsdann ist der erste Coëfficient ihrer determinirenden quadratischen Form $b^2 - ac = \boldsymbol{A}$, und die Determinante
\[ \boldsymbol{D} = a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd; \]
also hat man die identische Gleichung
\[ \tag*{1.} (3abc - 2b^3 - a^2d)^2 - \boldsymbol{D}a^2 = 4\boldsymbol{A}^3, \]
von deren Richtigkeit man sich durch die Entwickelung überzeugt. In dieser Formel liegt aber der Beweis des Lehrsatzes.

Es sei nun $\boldsymbol{A}'$ eine beliebige, durch die Form
\[ \boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2 = \boldsymbol{F} \]
darstellbare Zahl; dann kann man $\boldsymbol{F}$ in eine zweite quadratische Form transformiren, deren erster Coëfficient $= \boldsymbol{A}'$ ist. Dieselbe sei daher
\[ \boldsymbol{A}'x'^2 + \boldsymbol{B}'x'y' + \boldsymbol{C}'y'^2 = \boldsymbol{F}'. \]
Wendet man nun die nämliche Transformation, durch welche man $\boldsymbol{F}'$ aus $\boldsymbol{F}$ erhielt, auf die cubische Form $f$ an, so erhält man eine zweite cubische Form $f'$, und es wird nach dem in §.~3. Bewiesenen $\boldsymbol{F}'$ die determinirende quadratische Form von der cubischen Form $f'$ sein. Da nun $\boldsymbol{A}'$ der erste Coëfficient von $\boldsymbol{F}'$, und $\boldsymbol{D}$ die Determinante von $f'$ ist, so folgt aus dem obigen Lehrsatze, daß $4\boldsymbol{A}'^3$ durch die quadratische Grundform $\boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2$ darstellbar sein wird. Man hat demnach folgenden allgemeinen Satz.

\emph{Lehrsatz}. „Wenn eine Zahl $\boldsymbol{N}$ durch die determinirende Form einer cubischen Form mit der Determinante $\boldsymbol{D}$ darstellbar ist, so ist ihr vierfacher Cubus $4\boldsymbol{N}^3$ durch die quadratische Grundform
\[ \boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2 \]
darstellbar.”

\leavevmode \Pg{27:98}Auf ganz ähnliche Weise läßt sich auch der folgende Satz beweisen:

\emph{Lehrsatz}. „Wenn eine Zahl durch die determinirende Form $\boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2 = \boldsymbol{F}$ einer cubischen Form $f = (a, b, c, d)$ mit der Determinante $\boldsymbol{D}$ darstellbar ist, so ist ihr \emph{Quadrat} durch die entgegengesetzte Form $\boldsymbol{A}x^2 - \boldsymbol{B}xy + \boldsymbol{C}y^2$ darstellbar.”

Denn wenn $\boldsymbol{A}'$ irgend eine durch die Form $\boldsymbol{F}$ darstellbare Zahl bezeichnet, so läßt sich die Form $\boldsymbol{F}$ in eine aequivalente Form $\boldsymbol{F}'$ transformiren, deren erster Coëfficient der Zahl $\boldsymbol{A}'$ gleich ist; es sei $\boldsymbol{F}' = \boldsymbol{A}'x'^2 + \boldsymbol{B}'x'y' + \boldsymbol{C}'y'^2$. Durch die nämliche Transformation erhält man aber nach §.~3. aus $f$ die neue cubische Form
\[ f' = a'x'^3 + 3b'x'^2y' + 3c'x'y'^2 + d'y'^3, \]
deren determinirende Form die Form $\boldsymbol{F}'$ ist. Man hat nun nach §.~1. die nachstehenden Gleichungen:
\[ \boldsymbol{A}' = b'^2 - a'c', \quad \boldsymbol{B}' = b'c' - a'd', \quad \boldsymbol{C}' = c'^2 - b'd', \]
und aus diesen ergeben sich unmittelbar auf rein algebraischem Wege die folgenden drei:
\begin{align*}
\boldsymbol{A}'^2 &= \boldsymbol{A}'b'^2 - \boldsymbol{B}'a'b' + \boldsymbol{C}'a'^2, \tag*{2.}\\
\boldsymbol{A}'\boldsymbol{C}' &= \boldsymbol{A}'c'^2 - \boldsymbol{B}'b'c' + \boldsymbol{C}'c'^2\Sic{33}, \tag*{3.}\\
\boldsymbol{C}'^2 &= \boldsymbol{A}'d'^2 - \boldsymbol{B}'d'c' + \boldsymbol{C}'c'^2. \tag*{4.}
\end{align*}
Aus der Gleichung (2.) ersieht man aber, daß $\boldsymbol{A}'^2$ durch die Form
\[ \boldsymbol{A}'x^2 - \boldsymbol{B}'xy + \boldsymbol{C}'y^2 \]
repräsentirt werden kann. Da nun diese Form der Form
\[ \boldsymbol{A}x^2 - \boldsymbol{B}xy + \boldsymbol{C}y^2 \]
aequivalent ist, so muß $\boldsymbol{A}'^2$ ebenfalls durch diese letztere Form darstellbar sein; was zu beweisen war.

\Sec{§.~6.}{§ 6}

Mit Hülfe der vorhergehenden Sätze wird es uns möglich sein, einen merkwürdigen Zusammenhang nachzuweisen, der zwischen der Theorie der \emph{cubischen Formen} und der Theorie der \emph{Zusammensetzung} oder \emph{Multiplication} der quadratischen Formen stattfindet. Da jedoch diese Untersuchung in ihrer ganzen Allgemeinheit, d. h. für jede beliebige Determinante, ein näheres Eingehen in die Natur dieser letzteren Theorie erfordert, welche, so viel ich weiß, seit ihrer Entdeckung durch den berühmten Verfasser der „Disquisitiones” noch durch Niemand weiter ausgebildet worden ist, so sei es uns erlaubt, den Gegenstand für’s Erste in einem speciellen Falle zu behandeln.

\leavevmode \Pg{27:99}Wir nehmen den Fall, in welchem die Determinante von der Form $\boldsymbol{D} = -4p$ und $p$ eine positive Primzahl von der Form $4n + 3$ ist, welche, als Determinante einer quadratischen Form angesehen, zu denen gehört, die \emph{Gauß} regelmäßige nennt.

Ich stelle mir jetzt die Aufgabe: alle quadratischen Formen zu finden, welche determinirende Formen zu cubischen Formen mit der Determinante $-4p$ sein können; und da jede quadratische Form, die diese Eigenschaft besitzt, sie mit allen ihr aequivalenten theilt (§.~3.), so wird es genügen, alle nicht aequivalenten quadratischen Formen dieser Gattung aufzusuchen. Es sei
\[ a x^3 + 3 b x^2 y + 3 c x y^2 + d y^3 = f \tag*{1.} \]
eine cubische Form, deren determinirende quadratische Form
\[ \boldsymbol{A} x^2 + \boldsymbol{B} x y + \boldsymbol{C} y^2 = \boldsymbol{F} \tag*{2.} \]
und deren Determinante $= \boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C} = -4p$ ist. Alsdann muß zuerst $\boldsymbol{B}$ eine gerade Zahl sein, weil sonst die Gleichung $\boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C} = -4p$ nicht existiren kann. Es ist also $\boldsymbol{B} = 2\mathrm{B}$, so daß
\[ \mathrm{B}^2 - \boldsymbol{A}\boldsymbol{C} = -p \tag*{3.} \]
ist. Hierauf ist $-p$ die Determinante der quadratischen Formen
\[ (\boldsymbol{A}, \mathrm{B}, \boldsymbol{C}) = \boldsymbol{F}; \tag*{4.} \]
nach der Bezeichnung von \emph{Gauß}.

Nach dem Lehrsatze des vorigen Paragraphen ist nun der vierfache Cubus jeder durch $\boldsymbol{F}$ darstellbaren Zahl durch die Form $x^2 + 4py^2$ darstellbar: also wird der einfache Cubus jeder durch $\boldsymbol{F}$ darstellbaren Zahl durch die Form $x^2 + py^2$, mithin allgemein durch alle Formen der zur Determinante $-p$ gehörigen Hauptclasse darstellbar sein; oder, noch allgemeiner: es werden die Cuben aller Zahlen, welche sich durch diejenige Classe darstellen lassen, welche die Form $\boldsymbol{F}$ enthält, durch die Hauptclasse darstellbar sein.

Unter der für die Primzahl $p$ gemachten Annahme werden sich alle zur Determinante $-p$ gehörigen Classen quadratischer Formen durch successives Zusammensetzen aus einer derselben bilden lassen. Nennen wir $h = 2\lambda + 1$ die Anzahl dieser Classen, welche wir durch $\boldsymbol{K}$ bezeichnen und durch Indices von einander unterscheiden wollen, so lassen sich dieselben immer in folgende Ordnung bringen:
\[ \boldsymbol{K}_{-\lambda},\quad \boldsymbol{K}_{-(\lambda-1)},\quad \EISdots{4}\quad \boldsymbol{K}_{-1},\quad \boldsymbol{K}_0,\quad \boldsymbol{K}_1,\quad \EISdots{4}\quad \boldsymbol{K}_{\lambda-1},\quad \boldsymbol{K}_{\lambda}; \tag*{5.} \]
welche Reihe als in sich zurückkehrend zu betrachten ist, so daß auf $\boldsymbol{K}_{\lambda}$ wieder $\boldsymbol{K}_{-\lambda}$ folgt, und wo jede Classe aus der vorhergehenden und der Classe $\boldsymbol{K}_1$ zusammengesetzt ist, $\boldsymbol{K}_0$ die Hauptclasse vorstellt und entgegengesetzten \Pg{27:100}Classen entgegengesetzte Indices entsprechen. Nun hat Hr. Professor \emph{Lejeune Dirichlet}, der Verfasser des Beweises über die arithmetische Progression, durch eine neue Anwendung seines herrlichen Princips gezeigt, daß jede dieser Classen unendlich viele Primzahlen repräsentirt: wir können uns dieselben daher sämmtlich durch solche Formen repräsentirt vorstellen, deren erste Coëfficienten Primzahlen sind.

Es sei $(\boldsymbol{A}, \mathrm{B}, \boldsymbol{C}) \backsim \boldsymbol{F}_\mu$ und $q$, der erste Coëfficient von $\boldsymbol{F}_\mu$, eine ungerade Primzahl. Da nun $q^3$ durch die Classe $\boldsymbol{K}_0$ darstellbar sein soll, so muß der Index $\mu$ der Bedingung
\[ 3\mu \equiv 0 \;(\mathrm{mod.}\,h) \tag*{6.} \]
genügen. Andere Formen also, als diejenigen, welche diese Bedingung erfüllen, können für den in Rede stehenden Fall nicht determinirende Formen zu cubischen Formen bilden.

Auf der andern Seite werde ich zeigen, daß allen quadratischen Classen, welche die Bedingung (6.) erfüllen, in der That cubische Classen entsprechen; und zwar jeder derselben nur eine einzige.

Es sei also $\boldsymbol{F}_\mu$ eine quadratische Form, deren Index der Congruenz (6.) genügt, oder, was dasselbe ist, welche durch ihre Triplication die Hauptclasse hervorbringt, so daß man
\[ q^3 = \boldsymbol{U}^2 + p\pdot \boldsymbol{V}^2 \tag*{7.} \]
setzen kann; wo $\boldsymbol{U}$ und $\boldsymbol{V}$ relative Primzahlen sind.

Dieses vorausgesetzt, betrachten wir die cubische Form
\[ \boldsymbol{V}x^3 + 3bx^2y + 3\,\frac{b^2 - q}{\boldsymbol{V}}\,xy^2 + \frac{b^3 - 3qb + 2\boldsymbol{U}}{\boldsymbol{V}^2}\,y^3, \tag*{8.} \]
in welcher $b$ eine noch vorläufig unbestimmt gelassene ganze Zahl vorstellt. Diese cubische Form genügt den Bedingungen, daß der erste Coëfficient ihrer determinirenden quadratischen Form $= b^2 - \boldsymbol{V}\pdot \frac{b^2 - q}{\boldsymbol{V}} = q$ und daß ihre Determinante $= 4\,\frac{\boldsymbol{U}^2 - q^3}{\boldsymbol{V}^2} = -4p$ ist. Suchen wir jetzt $b$ so zu bestimmen, daß ihre beiden letzten Coëfficienten ganze Zahlen werden. Zu dem Ende muß den beiden Congruenzen
\begin{gather*}
b^2 - q \equiv 0 \;(\mathrm{mod.}\,\boldsymbol{V}), \tag*{9.} \\
b^3 - 3qb + 2\boldsymbol{U} \equiv 0 \;(\mathrm{mod.}\,\boldsymbol{V}^2) \tag*{10.}
\end{gather*}
genügt werden.

Wenn wir den Ausdruck $b^3 - 3qb + 2\boldsymbol{U}$ durch $\varphi(b)$ bezeichnen, so ist der Differenzialquotient $\frac{d\varphi(b)}{db} = 3(b^2 - q)$; was für die Auflösung der beiden \Pg{27:101}Congruenzen von Wichtigkeit ist. Ferner bemerke ich, daß wegen der Gleichung (7.) $q^3$, also auch $q$ zu $\boldsymbol{V}^2$, mithin auch zu jedem in $\boldsymbol{V}$ enthaltenen Theiler quadratischer Rest sein wird. Beschäftigen wir uns nun mit der Auflösung der beiden Congruenzen.

I. Es sei $l$ die höchste in $\boldsymbol{V}$ aufgehende Potenz einer ungeraden Primzahl. Dann genügen, wie bekannt, der Cougruenz\Sic{34} $b^2 \equiv q \;(\mathrm{mod.}\,l)$ zwei nach dem Modul $l$ incongruente, dem Zeichen nach entgegengesetzte Werthe von $b$, die wir durch $\pm z$ bezeichnen. Bilden wir nun die Reihe der Zahlen
\[ \tag*{11.} z,\quad z+l,\quad z+2l,\quad \EISdots{4}\quad z+(l-1)l, \]
so befindet sich unter denselben eine einzige, welche zugleich der Congruenz $b^2 \equiv q \;(\mathrm{mod.}\,l^2)$ genügt. Wird dieselbe mit $\zeta$ bezeichnet, so ist auch $\zeta^3 \equiv q\zeta \;(\mathrm{mod.}\,l^2)$, also $\varphi(\zeta) \equiv 2(\boldsymbol{U} - q\zeta) \;(\mathrm{mod.}\,l^2)$. Nun folgt aus (7.) $q^3 \equiv \boldsymbol{U}^2 \;(\mathrm{mod.}\,l^2)$, also ist $\boldsymbol{U}^2 - q^2\zeta^2 \equiv 0 \;(\mathrm{mod.}\,l^2)$, d. h. $(\boldsymbol{U} - q\zeta)(\boldsymbol{U} + q\zeta)$ durch $l^2$ theilbar. Da nun diese beiden Factoren keinen in $l$ enthaltenen gemeinschaftlichen Theiler haben können, weil derselbe sonst in ihrer Differenz\Sic{35} $2\boldsymbol{U}$, also in $\boldsymbol{U}$ und $\boldsymbol{V}$ zugleich aufgehen würde, so wird nothwendig einer der beiden Ausdrücke $\boldsymbol{U} \mp q\zeta$ durch $l^2$ theilbar sein, während der andere zu $l$ relative Primzahl ist. Das Zeichen von $\zeta$ kann demnach auf eine und nur auf eine Art so bestimmt werden, daß $\varphi(\zeta) \equiv 0 \;(\mathrm{mod.}\,l^2)$. Der Werth $b = \zeta$ genügt dann den beiden Congruenzen
\[ \tag*{12.} b^2 - q \equiv 0 \;(\mathrm{mod.}\,l) \qquad \mathrm{und} \qquad 13.\quad b^3 - 3qb + 2\boldsymbol{U} \equiv 0 \;(\mathrm{mod.}\,l^2). \]

Ich behaupte aber, daß auch jeder Werth von der Form $\zeta + kl$, also jeder in der Reihe (11.) enthaltene Werth, wenn man das Zeichen von $z$ schicklich wählt, diesen beiden Congruenzen genügen wird. In der That setze man $\zeta + kl$ in den Ausdruck $\varphi(b)$ statt $b$, so erhält man
\[ \varphi(\zeta + kl) \equiv \varphi(\zeta) + kl\,\frac{d\varphi(\zeta)}{d\zeta} \;(\mathrm{mod.}\,l^2), \]
welches durch $l^2$ theilbar sein wird, weil $\varphi(\zeta)$ durch $l^2$ und $\frac{d\varphi(\zeta)}{d\zeta} = 3(\zeta^2 - q)$ durch $l$ theilbar ist.

Als Resultat dieser Untersuchung ergiebt sich also, daß für jede höchste in $\boldsymbol{V}$ enthaltene Potenz $l$ einer ungeraden Primzahl immer eine und nur eine einzige ganze Zahl $z$ existirt, die so beschaffen ist, daß sie, mit allen ihr nach dem Modul $l$ congruenten statt $b$ gesetzt, die sämmtlichen Auflösungen der beiden Congruenzen (12. und 13.) giebt.

\leavevmode \Pg{27:102}II. Es sei für den Fall, daß $\boldsymbol{V}$ eine gerade Zahl ist, $2^{\vartheta} = l$ die höchste in $\boldsymbol{V}$ enthaltene Potenz von 2. Alsdann läßt sich durch ganz ähnliche Betrachtungen zeigen, daß auch für diesen Werth von $l$ den Congruenzen (12. u. 13.) ein einziger Werth von $b$ mit allen ihm nach dem Modul $l$ congruenten genügt. Wenn $\vartheta = 1$ oder $= 2$, also $l = 2$ oder $= 4$ ist, so sieht man sogleich, daß dieser Werth $b = 1$ ist. Es sei $\vartheta \geqq 3$: alsdann existiren vier nach dem Modul $l$ incongruente Werthe von $b$, die der Congruenz $b^2 \equiv q$ $(\mathrm{mod.}\,l)$ genügen; und wenn man einen derselben $z$ nennt, so lassen sie sich auf folgende Art gruppiren:
\[\tag*{14.} +z,\quad -z,\quad z + 2^{\vartheta-1},\quad -z + 2^{\vartheta-1}\quad \text{(\textit{Gauß} Disq. 103).}\]
Von diesen 4 Werthen genügen aber nur zwei $\pm z$ zugleich der Congruenz $b^2 \equiv q$ $(\mathrm{mod.}\,l^2)$. Es sei also $z^2 \equiv q$ $(\mathrm{mod.}\,l^2)$; alsdann folgt wie oben
\[\varphi(z) \equiv 2(\boldsymbol{U} - qz)\;(\mathrm{mod.}\,l^2),\]
und da wegen (7.) $q^3 \equiv \boldsymbol{U}^2$ $(\mathrm{mod.}\,l^2)$, also $\boldsymbol{U}^2 - q^2 z^2 \equiv 0$ $(\mathrm{mod.}\,l^2)$ ist, und die beiden Factoren $\boldsymbol{U} \mp qz$ höchstens den gemeinschaftlichen Theiler 2 haben können, so wird sich das Zeichen von $z$ immer auf eine und nur auf eine Art so bestimmen lassen, daß $\boldsymbol{U} - qz$ durch $\frac{1}{2}l^2$, also $\varphi(z)$ durch $l^2$ theilbar ist. Es bleibt noch zu zeigen, daß der Werth $b = z + 2^{\vartheta-1}$ der Congruenz (13.) nicht genügen kann. Diese Annahme würde auf die Congruenz
\[\varphi(z) + 2^{\vartheta-1}\pdot 3(z^2 - q) + 2^{2\vartheta-2}\pdot z\Sic{36} \equiv 0\;(\mathrm{mod.}\,2^{2\vartheta})\]
führen, welche nicht stattfinden kann, da $q$, also $z$, eine ungerade Zahl ist.

III. Stellt man sich nun $\boldsymbol{V}$ auf die Form
\[\tag*{15.} \boldsymbol{V} = l\pdot l'\pdot l''\EISdots{4}\]
gebracht vor, wo $l$, $l'$, $l''$ etc. Potenzen verschiedener Primzahlen sind, mit Einschluß der 2, so lassen sich die Congruenzen (12. und 13.) nach jedem der Moduln $l$, $l'$, $l''$, \EISdots{4} auflösen, und geben jedesmal eine einzige Lösung. Bezeichnen wir diese Lösungen nach den verschiedenen Moduln der Reihe nach, resp. durch $z$, $z'$, $z''$ etc., und suchen dann eine Zahl, welche zugleich $\equiv z$ $(\mathrm{mod.}\,l)$, $\equiv z'$ $(\mathrm{mod.}\,l')$, $\equiv z''$ $(\mathrm{mod.}\,l'')$ etc. ist, so wird dieselbe, statt $b$ gesetzt, nothwendig den beiden Congruenzen (9. u. 10.) zugleich genügen; und alle anderen Zahlen, welche die nämliche Eigenschaft haben, werden ihr nach dem Modul $\boldsymbol{V}$ congruent sein.

Da nun ferner alle nach dem Modul $\boldsymbol{V}$ congruenten Werthe von $b$, in die cubische Form (8.) gesetzt, lauter aequivalente Formen hervorbringen, die durch Substitutionen von der folgenden Art:
\[\tag*{16.} x = x' + ky',\quad y = 0\pdot x' + y',\]
\Pg{27:103}für welche
\[ 1\pdot 1 - k\pdot 0 = 1 \]
ist, in einander übergehen, so werden wir auf diesem Wege immer zu einer, aber auch nur zu einer einzigen Classe cubischer Formen gelangen, welche allen Bedingungen genügt.

Zweitens läßt sich nachweisen, daß es unmöglich ist, auf anderem Wege eine zweite Classe cubischer Formen zu entdecken, die dieselben Eigenschaften besitzt. Denn man stelle sich irgend eine cubische Form
\[ ax^3 + 3bx^2y + 3cxy^2 + dy^3 = f \]
vor, deren determinirende quadratische Form zum ersten Coëfficienten $q$ hat und deren Determinante $= -4p$ ist. Alsdann läßt sich $f$ durch Zerlegung in lineare Factoren auf die Form
\begin{align*}
f = \frac{1}{a^2} & \left\{ax + [b - \sqrt[3]{(\boldsymbol{E} + a\sqrt{-p})} - \sqrt[3]{(\boldsymbol{E} - a\sqrt{-p})}]y\right\} \tag*{17.} \\
& \times \left\{ax + [b - \varrho\sqrt[3]{(\boldsymbol{E} + a\sqrt{-p})} - \varrho^2\sqrt[3]{(\boldsymbol{E} - a\sqrt{-p})}]y\right\} \\
& \times \left\{ax + [b - \varrho^2\sqrt[3]{(\boldsymbol{E} + a\sqrt{-p})} - \varrho\sqrt[3]{(\boldsymbol{E} - a\sqrt{-p})}]y\right\}
\end{align*}
bringen, wo $\boldsymbol{E}$ eine ganze Zahl ist, die mit $a$ keinen gemeinschaftlichen Theiler hat, $\varrho = \frac{1}{2}(-1 + \sqrt{-3})$ und
\[ \boldsymbol{E}^2 + pa^2 = q^3 \tag*{18.} \]
ist. Da nun die unbestimmte Gleichung $\boldsymbol{U}^2 + p\boldsymbol{V}^2 = q^3$ nur auf eine einzige Art in relativen Primzahlen lösbar ist, so muß $\boldsymbol{E} = \boldsymbol{U}$ und $a = \boldsymbol{V}$ sein. Bemerkt man dies und multiplicirt die drei Factoren in (17.) wirklich in einander, so wird man wieder zu der cubischen Form (8.) geführt, von welcher wir oben ausgegangen waren.

Aus allem diesen ergiebt sich nun Folgendes.

„Wenn $p$ eine Primzahl von der Form $4n + 3$ ist und $-p$ zu den regelmäßigen Determinanten gehört, so entspricht jeder Classe quadratischer Formen mit der Determinante $-p$, welche durch ihre Triplication die Hauptclasse hervorbringt, eine Classe cubischer Formen mit der Determinante $-4p$, während den übrigen quadratischen Classen keine cubischen Classen mit derselben Determinante entsprechen.”

Mit diesem eleganten Satze schließe ich diese erste Abtheilung, in welcher ich nur die Elemente eines ganz neuen Feldes der Zahlenlehre aufstellen wollte. Sollte ich mir schmeicheln dürfen, daß dieser erste Versuch \Pg{27:104}eines Anfängers sich des Beifalls der Mathematiker erfreuen könnte, so würde ich mit Vergnügen die begonnene Arbeit fortsetzen; zumal da ich gerade die interessantesten Resultate zurückhalten mußte, auf welche die vollständige Theorie der Vertheilung der cubischen Classen auf die quadratischen führt, und die auf eine merkwürdige Weise von der Betrachtung derjenigen Formen abhängen, welche ganz allgemein, nicht bloß die Haupt- oder Grundform, sondern eine beliebige gegebene primitive quadratische Form durch ihre Triplication erzeugen.

\Closing{Berlin im December 1843.}

\begin{center}
(Die Fortsetzung folgt.)
\end{center}

\Paper{E06}{9}{Über eine merkwürdige identische Gleichung.}{(Von Hrn. Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~105--106 (\emph{Mathematische Werke}, no.~5)}{Crelle 27 (1844)}{Über eine merkwürdige identische Gleichung.}%
\EIShyph{german}%
\leavevmode \Pg{27:105}Die Function von 4 Variabeln
\[ a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd \tag*{1.} \]
besitzt neben andern merkwürdigen Eigenschaften auch diejenige, daß ihr \emph{Cubus} sich durch die \emph{nämliche Function} ausdrücken läßt, wenn man den Variabeln Werthe giebt, die aus den obigen auf eine sehr einfache Weise zusammengesetzt sind. In der That findet die identische Gleichung
\begin{gather*}
(a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd)^3 = \tag*{2.} \\
\boldsymbol{A}^2\boldsymbol{D}^2 - 3\boldsymbol{B}^2\boldsymbol{C}^2 + 4\boldsymbol{A}\boldsymbol{C}^3 + 4\boldsymbol{D}\boldsymbol{B}^3 - 6\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\boldsymbol{D}
\end{gather*}
Statt, wenn gesetzt wird:
\[ \left\{\begin{array}{l}
\boldsymbol{A} = 3abc - a^2d - 2b^3, \\
\boldsymbol{B} = 2ac^2 - abd - b^2c, \\
\boldsymbol{C} = acd - 2b^2d + bc^2, \\
\boldsymbol{D} = ad^2 - 3bcd + 2c^3.
\end{array}\right. \tag*{3.} \]

Diese Formel kann als eine Art Seitenstück angesehen werden zu der merkwürdigen Gleichung, die \emph{Lagrange} in den Berliner Memoiren aufgestellt hat, und welche sich folgendermaßen schreiben läßt:
\begin{gather*}
[pp'p'' + 2qq'q'' - pq^2 - p'q'^2 - p''q''^2]^2 = \tag*{4.} \\
\boldsymbol{P}\boldsymbol{P}'\boldsymbol{P}'' + 2\boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}'' - \boldsymbol{P}\boldsymbol{Q}^2 - \boldsymbol{P}'\boldsymbol{Q}'^2 - \boldsymbol{P}''\boldsymbol{Q}''^2,
\end{gather*}
wo gesetzt ist:
\[ \left\{\begin{array}{lll}
\boldsymbol{P} = p'p'' - q^2, & \boldsymbol{P}' = pp'' - q'^2, & \boldsymbol{P}'' = pp' - q''^2; \\
\boldsymbol{Q} = q'q'' - pq, & \boldsymbol{Q}' = qq'' - p'q', & \boldsymbol{Q}'' = qq' - p''q''.
\end{array}\right. \tag*{5.} \]

Es scheint, man müsse dieser Gattung von identischen Gleichungen eine um so größere Wichtigkeit zuschreiben, als man keine allgemeine Methode zu ihrer Auffindung besitzt, und weil dieselben namentlich in der Zahlenlehre oft die Grundlage zu ganzen Theorieen bilden; in welcher Hinsicht sich auf die Theorieen der quadratischen und ternären Formen, so wie auf diejenige der Zerlegung einer Zahl in die Summe von vier Quadraten und andere verweisen läßt.

\leavevmode \Pg{27:106}\emph{Nachschrift}. Wenn man aus den vier Ausdrücken $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$ vier neue $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$, $\boldsymbol{D}'$ auf die nämliche Weise zusammensetzt, wie $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$ aus $a$, $b$, $c$, $d$ entstanden sind, d. h. wenn man setzt:
\begin{align*}
\boldsymbol{A}' &= 3\boldsymbol{A}\boldsymbol{B}\boldsymbol{C} - \boldsymbol{A}^2\boldsymbol{D} - 2\boldsymbol{B}^3,\\
\boldsymbol{B}' &= 2\boldsymbol{A}\boldsymbol{C}^2 - \boldsymbol{A}\boldsymbol{B}\boldsymbol{D} - \boldsymbol{B}^2\boldsymbol{C},\\
\boldsymbol{C}' &= \boldsymbol{A}\boldsymbol{C}\boldsymbol{D} - 2\boldsymbol{B}^2\boldsymbol{D} + \boldsymbol{B}\boldsymbol{C}^2,\\
\boldsymbol{D}' &= \boldsymbol{A}\boldsymbol{D}^2 - 3\boldsymbol{B}\boldsymbol{C}\boldsymbol{D} + 2\boldsymbol{C}^3,
\end{align*}
so lassen sich diese neuen Verbindungen $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$, $\boldsymbol{D}'$ auf eine sehr einfache und merkwürdige Weise in die ursprünglichen Elemente $a$, $b$, $c$, $d$ ausdrücken. Man findet nämlich, wenn man die Werthe von $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$ einführt, nach allen Reductionen:
\[ \boldsymbol{A}' = a\varDelta^2, \quad \boldsymbol{B}' = b\varDelta^2, \quad \boldsymbol{C}' = c\varDelta^2, \quad \boldsymbol{D}' = d\Sic{37}\varDelta^2, \]
wo der Kürze halber
\[ \varDelta = a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd \]
gesetzt ist.

\par\Needspace{18\baselineskip}%
\Paper{E07}{12}{Bemerkungen zu den elliptischen und Abelschen Transcendenten.}{(Von Hrn. Stud. G. \emph{Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~185--191 (\emph{Mathematische Werke}, no.~6)}{Crelle 27 (1844)}{Bemerkungen zu den elliptischen und Abelschen Transcendenten.}%
\EIShyph{german}%
\leavevmode \Pg{27:185}Das unendliche Product
\[ \EISprod\left(1 - \frac{x}{\lambda}\right) = \left\{\begin{array}{l} \boldsymbol{P}(0; x) \\ \boldsymbol{P}(1; x) \end{array}\right., \tag*{1.} \]
welches zwei Ausdrücke repräsentirt, je nachdem man den Index $\lambda$ alle geraden oder alle ungeraden Werthe durchlaufen läßt, und in welchem wir uns den Factor $1 + \frac{x}{0}\Sic{38}$ durch $x$ ersetzt denken, hat für jeden reellen und imaginären Werth von $x$ einen ganz bestimmten Werth von der Form $p + q\sqrt{-1}$, der sich leicht durch Exponentialfunctionen, oder, was im Grunde dasselbe ist, durch Kreisfunctionen darstellen läßt; und umgekehrt geben die beiden unendlichen Producte, von welchen wir sprechen, eine vollständige Definition der allgemeinen Sinus und Cosinus oder der einfach-periodischen Functionen.

Die elliptischen Transcendenten, diese merkwürdige Gattung von Functionen, welche die Geometer in der neueren Zeit so vielfach beschäftigt hat, sind nichts anders, als Verbindungen durch die \emph{Division} aus den vier unendlichen \emph{Doppelproducten,} welche sich aus dem Product
\[ \EISprod\left(1 - \frac{x}{\lambda + \lambda' \boldsymbol{A}}\right) \tag*{2.} \]
ergeben, wenn man das Multiplicationszeichen $\EISprod$ über alle geraden oder alle ungeraden Werthe von $\lambda$ und eben so über alle geraden oder alle ungeraden Werthe von $\lambda'$ ausdehnt, während $\boldsymbol{A}$ eine gegebene Constante vorstellt. Bezeichnen wir der Anschaulichkeit halber diese vier Producte durch
\[ \boldsymbol{P}(0, 0; x), \quad \boldsymbol{P}(1, 0; x), \quad \boldsymbol{P}(0, 1; x), \quad \boldsymbol{P}(1, 1; x), \tag*{3.} \]
wo die 0 jedesmal einem geraden, die 1 einem ungeraden Index entsprechen soll, so sind die drei gewöhnlich vorkommenden elliptischen Functionen durch die drei folgenden Quotienten gegeben:
\[ \frac{\boldsymbol{P}(0, 0; x)}{\boldsymbol{P}(0, 1; x)}, \quad \frac{\boldsymbol{P}(1, 0; x)}{\boldsymbol{P}(0, 1; x)}, \quad \frac{\boldsymbol{P}(1, 1; x)}{\boldsymbol{P}(0, 1; x)}, \tag*{4.} \]
welche die merkwürdige Eigenschaft besitzen, doppelt-periodisch zu sein.

\leavevmode \Pg{27:186}Die Constante $\boldsymbol{A}$ darf nie einen reellen Werth erhalten; denn für einen reellen und irrationalen Werth von $\boldsymbol{A}$ würde man auf unendlich viele Arten die ganzen Zahlen $\lambda$ und $\lambda'$ so bestimmen können, daß der Ausdruck
\[ \lambda + \lambda'\boldsymbol{A} \]
kleiner wird, als eine beliebige, noch so kleine gegebene Zahl; und für einen rationalen Werth von $\boldsymbol{A}$ würde man eine Zahl finden können, welcher dieser Ausdruck für unendlich viele ganze Werthe von $\lambda$ und $\lambda'$ gleich wird; in beiden Fällen kann also das unendliche Product nicht convergiren. Man pflegt gewöhnlich $\boldsymbol{A}$ rein imaginär, d. h. von der Form $q\sqrt{-1}$ anzunehmen, wo $q$ reell ist; aber man mag der Constante $\boldsymbol{A}$ einen complexen Werth geben, welchen man will: immer wird das unendliche Doppelproduct (2.) für jeden Werth von $x$ einen ganz bestimmten Werth annehmen.

Aus der Definition, welche so eben von den elliptischen Transcendenten gegeben wurde, und welche umfassender sein dürfte, als die gewöhnliche, lassen sich auf sehr einfachem Wege alle Eigenschaften dieser Functionen herleiten. In kurzen Worten will ich ein Bild von dem Wege entwerfen, welchen man zu dem Ende nehmen könnte.

Zunächst kann man die unendlichen Doppelproducte durch wirkliche Ausführung der Multiplication nach einem der beiden Indices mit Hülfe der bekannten Formeln für die Kreisfunctionen auf eine doppelte Weise in einfache unendliche Producte verwandeln, und man erhält auf diesem Wege die bekannten Entwicklungen der elliptischen Functionen in unendliche Producte (\emph{Evolutio prima; Jacobi Fundamenta nova pag.~86}). Betrachtet man die gewonnenen Resultate näher, so sieht man, daß sie aus den zwei neuen Functionen bestehen:
\[ \left\{\begin{array}{l} \varphi(z) = \left(z + \varepsilon\frac{1}{z}\right)(1 + \varepsilon q^2 z^2)\left(1 + \varepsilon q^2\frac{1}{z^2}\right)(1 + \varepsilon q^4 z^2)\left(1 + \varepsilon q^4\frac{1}{z^2}\right) \text{ in inf.,} \\ \psi(z) = (1 + \varepsilon q z^2)\left(1 + \varepsilon q\frac{1}{z^2}\right)(1 + \varepsilon q^3 z^2)\left(1 + \varepsilon q^3\frac{1}{z^2}\right) \text{ in inf.,} \end{array}\right. \tag*{5.} \]
wo $z$ eine neue Variable vorstellt, die als Exponentialfunction von $x$ erscheint, $q$ eine Constante, die von $\boldsymbol{A}$ abhängt, und $\varepsilon = \pm 1$ ist.

Durch bloße Substitution der Werthe kann man sich nun überzeugen, daß die beiden Functionen $\varphi$ und $\psi$ den Gleichungen
\[ \varphi(z) = \varepsilon q z^2 \varphi(qz) \quad \mathrm{und} \quad \psi(z) = \varepsilon q z^2 \psi(qz) \tag*{6.} \]
genügen, mit deren Hülfe sich sogleich die Entwicklung in Reihen ausführen läßt. Man setze
\Pg{27:187}%
\[ \varphi(z) = \EISsum_{n=-\infty}^{n=\infty} \boldsymbol{K}_{2n+1}\, z^{2n+1}, \qquad \psi(z) = \EISsum_{n=-\infty}^{n=\infty} \boldsymbol{L}_{2n}\, z^{2n}; \]
so erhält man vermöge der Gleichungen (6.) die Coëfficientengleichungen
\begin{align*}
\boldsymbol{K}_{2n+3} &= \varepsilon q^{2n+2} \boldsymbol{K}_{2n+1}, \\
\boldsymbol{L}_{2n+2} &= \varepsilon q^{2n+1} \boldsymbol{L}_{2n};
\end{align*}
aus welchen folgt:
\[ \tag*{7.} \left\{\begin{array}{l} \varphi(z) = \boldsymbol{K}_1 \EISsum_{n=-\infty}^{n=\infty} \varepsilon^n q^{n(n+1)} z^{2n+1}, \\ \psi(z) = \boldsymbol{L}_0 \EISsum_{n=-\infty}^{n=\infty} \varepsilon^n q^{n^2} z^{2n}. \end{array}\right. \qquad \left\{\begin{array}{l} \textit{Evolutio tertia; Fundamenta} \\ \quad \textit{pag. 183.} \end{array}\right\} \]

Es ist sehr merkwürdig, daß jede Potenz von $\varphi$ und $\psi$, ja selbst jede beliebige homogene Function der beiden Functionen $\varphi$ und $\psi$ in eine ganz ähnliche Reihe entwickelt werden kann, wenn sie nur nicht vom 0ten Grade ist. Es sei in der That $\boldsymbol{F}$ eine homogene Function vom $k$ten Grade. Vermöge der Gleichungen (6.) ist
\[ \boldsymbol{F}[\varphi(z), \psi(z)] = \boldsymbol{F}[\varepsilon q z^2 \varphi(qz), \varepsilon q z^2 \psi(qz)], \]
und vermöge der Eigenschaften der homogenen Functionen,
\[ \boldsymbol{F}[\varepsilon q z^2 \varphi(qz), \quad \varepsilon q z^2 \psi(qz)] = \varepsilon^k q^k z^{2k} \boldsymbol{F}[\varphi(qz), \psi(qz)]. \]
Setzt man demnach $\boldsymbol{F}[\varphi(z), \psi(z)] = \boldsymbol{G}(z)$, so hat man die Relation
\[ \tag*{8.} \boldsymbol{G}(z) = \varepsilon^k q^k z^{2k} \boldsymbol{G}(qz), \]
welche als Fundamentalformel für die Entwicklung benutzt werden muß. Durch eine specielle Anwendung des eben angedeuteten Princips gelangt man auch dahin, zu beweisen, daß die Functionen $\varphi$ und $\psi$ einer Differenzialgleichung von der Form
\[ \tag*{9.} \left[\varphi \frac{\partial \psi}{\partial x} - \psi \frac{\partial \varphi}{\partial x}\right]^2 = p\varphi^4 + p'\varphi^3\psi + p''\varphi^2\psi^2 + p'''\varphi\psi^3 + p''''\psi^4 \]
genügen, oder daß der Quotient $y = \frac{\varphi}{\psi}$ der Differentialgleichung
\[ \tag*{10.} \left(\frac{\partial y}{\partial x}\right)^2 = py^4 + p'y^3 + p''y^2 + p'''y + p'''' \]
genugthut, wo $p$, $p'$ etc. Constanten sind, die nur von $\boldsymbol{A}$ abhängen.

\Sec{§.~2.}{§ 2}

Der so eben mit flüchtigen Worten angedeutete Gang möchte sich besonders Denjenigen empfehlen, welche durch die sehr complicirten Betrachtungen der Integralrechnung, von denen man gewöhnlich bei der Theorie der \Pg{27:188}elliptischen Transcendenten auszugehen pflegt, von dem Studium der letzteren abgeschreckt werden. Diese Betrachtungen scheinen sich auch in der That weniger zum Ausgangspuncte für eine so wichtige Theorie zu eignen, und bezeichnen wohl nur mehr den historischen Weg, auf welchem die Resultate gefunden worden sind. Die gewöhnliche Definition, welche man, ganz gegen die Analogie bei den Exponentialfunctionen, von den elliptischen Functionen giebt, ist diejenige, daß sie die umgekehrten Functionen der bekannten Integrale sind, bei welchen die ganze Function unter der Quadratwurzel bis auf den vierten Grad steigt. Aber da schon die deutliche Vorstellung eines solchen Integrals, dessen Differential plötzlich vom Reellen zum Imaginären übergeht, nicht eben leicht ist, so möchte es wohl dem Lernenden fast unmöglich scheinen, sich \emph{a priori} einen klaren Begriff von der Umkehrung einer solchen Integralfunction zu bilden, zumal da hier die geometrische Anschauung gebricht, welche man wenigstens bei den Kreisfunctionen noch zu Hülfe rufen kann. Eine besondere Schwierigkeit bringt die Periodicität hinein. Gehen wir, um nur von einer einfachen Periode zu reden, für einen Augenblick auf die Kreisfunctionen zurück. Wollte man für diese z. B. den Sinus als diejenige Function $y$ von $x$ definiren, welche durch die Gleichung
\[ \int_{0} \frac{\partial y}{\sqrt{(1 - y^2)}} = x \]
gegeben ist, so müßte man, in Übereinstimmung mit den bekannten Eigenschaften der Sinus, behaupten, daß das Integral für jeden gegebenen Werth von $y$ unendlich viele verschiedene Werthe annimmt, obwohl dies mit der gewöhnlichen Bedeutung, welche man einem solchen Integrale (z. B. für $y < 1$) unterlegt, im Widerspruche steht. Auf dieselbe Weise müßte man wegen der doppelten Periodicität von $\mathrm{sin\,am}\,x$ behaupten, daß das elliptische Integral
\[ \int_{0} \frac{\partial y}{\sqrt{(1 - y^2)}\sqrt{(1 - k^2 y^2)}} = x \]
für jeden Werth von $y$ sogar unendlich mal unendlich viele verschiedene Werthe annimmt.

Noch größere Schwierigkeiten zeigen sich bei den Abelschen Integralen. Die umgekehrten Functionen dieser Integrale müssen eine drei- oder mehrfache Periodicität besitzen. Nun darf man aber nur ganz einfach und consequent auf Dasjenige fortbauen, was \emph{Jacobi} im 13ten Bande des gegenwärtigen Journals \emph{(De funct. duarum variab. quadr. per.)} über die dreifache Periodicität sagt, um zu der Überzeugung zu gelangen, daß unter dieser Voraussetzung ein \Pg{27:189}Abelsches Integral mit ganz bestimmter unterer Grenze für irgend einen gegebenen Werth des Variabeln alle möglichen reellen und imaginären Werthe annehmen kann. Geben wir dies zu, so hört das Abelsche Integral überhaupt auf, eine Function seines Variabeln zu sein. Da dies nun ein Widerspruch ist, so kann doch nur folgen, daß das Abelsche Integral entweder keinen analytischen Sinn hat, oder, daß die Definition, die man von einem Integral im Allgemeinen giebt, und aus welcher wir alle diese Folgerungen ableiten, nicht genügend ist. Um diesem Übelstande zu begegnen, führt der berühmte Verfasser der \emph{Fundamenta,} z. B. für die Abelschen Integrale erster Ordnung, zwei Integrale zugleich ein, indem er
\[ \int_{0} \frac{\partial x}{\sqrt{\boldsymbol{X}}} = \varphi(x), \quad \int_{0} \frac{x\,\partial x}{\sqrt{\boldsymbol{X}}} = \varphi_1(x) \tag*{1.} \]
setzt, wo $\boldsymbol{X}$ eine ganze Function von $x$ vom 5ten oder 6ten Grade ist, und betrachtet dann $x$ und $y$ als Functionen der Verbindungen
\[ \left\{\begin{array}{l} u = \varphi(x) + \varphi(y), \\ v = \varphi_1(x) + \varphi_1(y), \end{array}\right. \tag*{2.} \]
so daß man
\[ x = \lambda(u, v); \qquad y = \lambda_1(u, v) \tag*{3.} \]
hat. Aber wenn wir einmal zugeben, daß die Function $\varphi(x)$ für jeden Werth von $x$ alle möglichen Werthe erhalten kann, so wird auch $\varphi(y)$ dieselbe Eigenschaft für jeden Werth von $y$ besitzen: also wird um so mehr die Summe $u$ für jeden gegebenen Werth von $x$ und $y$ alle möglichen Werthe annehmen können. Dasselbe gilt von $v$; man sieht daher nicht deutlich, wie auf diese Weise von einer Abhängigkeit zwischen $u$, $v$, $x$ und $y$ die Rede sein kann. Diesem Einwande ließe sich nur insofern begegnen, als man sagte: zu jedem der unendlich vielen Werthe von $u$ gebe es nur einen einzigen zugehörigen Werth von $v$; aber man müßte erst nachweisen, was unter solchen zusammengehörigen Werthen eigentlich zu verstehen sei. Es ist jedenfalls ebenso interessant, als nothwendig, sich vollkommene Klarheit über die Principien eines so höchst wichtigen Gegenstandes zu verschaffen.

\Sec{§.~3.}{§ 3}

Die Analogie, welche man gewöhnlich verfolgt, indem man von den Exponentialgrößen und elliptischen Transcendenten zu neuen Functionen fortzuschreiten sucht, bezieht sich auf die Form der Integrale, oder, wenn man will, auf die \emph{Form der Differentialgleichungen,} denen die Functionen genügen \Pg{27:190}. Suchen wir jetzt eine andere Art von Analogie auf, indem wir uns wieder zu den Betrachtungen in §.~1. wenden. Zufolge der Bemerkung\Sic{39}, die dort über die einfachen und doppelten unendlichen Producte in Beziehung auf Kreis- und elliptische Functionen gemacht wurden, müssen wir als das Analogon, welches gleichsam um eine Stufe höher steht, die \emph{Quotienten aus den Quotienten} von unendlichen \emph{Tripelproducten} von der Form
\[ \EISprod \left(1 - \frac{x}{\lambda + \lambda' \boldsymbol{A} + \lambda'' \boldsymbol{A}'}\right), \]
wo $\boldsymbol{A}$, $\boldsymbol{A}'$ Constanten und $\lambda$, $\lambda'$, $\lambda''$ Indices nach der gewöhnlichen Bedeutung dieses Wortes sind, annehmen.

Es seien, um zu allgemeineren Betrachtungen überzugehen,
\[ \tag*{1.} \lambda_1, \quad \lambda_2, \quad \lambda_3, \EISdots{4}\, \lambda_n \]
$n$ Indices und
\[ \tag*{2.} \boldsymbol{A}_2, \quad \boldsymbol{A}_3, \quad \boldsymbol{A}_4, \EISdots{4}\, \boldsymbol{A}_n \]
$n - 1$ Constanten. Man setze der Kürze wegen
\[ \tag*{3.} \lambda_1 + \lambda_2 \boldsymbol{A}_2 + \lambda_3 \boldsymbol{A}_3 + \EISdots{4} + \lambda_n \boldsymbol{A}_n = \boldsymbol{N} \]
und betrachte unter dieser Voraussetzung das Product
\[ \tag*{4.} \EISprod \left(1 - \frac{x}{\boldsymbol{N}}\right), \]
in welchem sich das Multiplicationszeichen auf die Werthe von $\lambda_1$, $\lambda_2$ etc. bezieht. In einem solchen Producte dürfen wir, sobald $n > 2$ ist, \emph{nicht} die Indices, unabhängig von einander, alle möglichen Werthe von $-\infty$ bis $+\infty$ durchlaufen lassen, weil das Product, wegen der unendlich vielen Werthe von $\boldsymbol{N}$, deren analytischer Modul unter einer noch so klein gegebenen Grenze liegen würde, nicht convergiren könnte, und weil man außerdem auf Functionen mit drei und mehrfacher Periodicität geführt werden würde. Dasselbe findet sogar schon statt, wenn $n = 2$ für den speciellen Fall eines reellen Werthes der Constante ist. Den mehrfachen Producten würde also nicht mehr, wie den einfachen und doppelten, ein bestimmter analytischer Sinn zukommen, wenn man den Indices alle möglichen Werthe zuertheilen wollte. Nichts hindert jedoch an der Betrachtung dieser mehrfachen Producte, sobald man die Indices gewissen \emph{Beschränkungen} unterwirft, von der Beschaffenheit, daß sie diejenigen Umstände beseitigen, welche die Nichtconvergenz herbeiführen: nemlich gewissen \emph{Ungleichheitsbedingungen,} die man zwischen den Indices $\lambda_1$, $\lambda_2$, \EISdots{4}\, $\lambda_n$ annehmen und dem Producte hinzufügen muß, dergestalt, daß das Multiplicationszeichen sich dann nur auf diejenigen Werthe derselben beziehend \Pg{27:191}gedacht wird, welche diesen Bedingungen genügen, während die übrigen ausgeschlossen bleiben. Ganz im Allgemeinen läßt sich hier über die Wahl dieser Bedingungsgleichungen nichts Näheres sagen. Aber es existirt eine ganze Classe solcher Functionen, welche in sehr enger Beziehung zu gewissen Resultaten der \emph{Zahlentheorie} stehen; und gerade für diese besondere Gattung zeigen die Ungleichheitsbedingungen, von welchen wir reden, eine sehr eigenthümliche Beschaffenheit. Man findet nämlich für diese Fälle immer eine Verbindung aus einer bestimmten Anzahl von Werthen des Ausdrucks $\boldsymbol{N}$, welche einen reellen und \emph{ganzen} Werth annimmt; und die Ungleichheitsbedingungen kommen darauf hinaus, daß sie eine ganze \emph{Gruppe} unendlich vieler Werthe von $\boldsymbol{N}$, für welche dieser Verbindung der nämliche Werth zukommt, und die als die Glieder geometrischer Reihen erscheinen, auf ein einziges $\boldsymbol{N}$ reduciren. Die Functionen, zu welchen man auf diesem Wege geführt wird, scheinen sehr merkwürdige Eigenschaften zu besitzen; sie eröffnen ein Feld, auf dem sich Stoff zu den reichhaltigsten Untersuchungen darbietet, und welches der eigentliche Grund und Boden zu sein scheint, auf welchem die schwierigsten Theile der Analysis und Zahlentheorie in einander greifen.

Übrigens lassen sich ganz ähnliche Betrachtungen, wie an die unendlichen Producte, auch an die \emph{Reihen} knüpfen, zu welchen die Theorie der elliptischen Functionen führt.

\Closing{Berlin am 10. Januar 1844.}

\Paper{E08}{14}{Transformations remarquables de quelques séries.}{(Par Mr. G. \emph{Eisenstein} à Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~193--197 (\emph{Mathematische Werke}, no.~7)}{Crelle 27 (1844)}{Transformations remarquables de quelques séries.}%
\EIShyph{french}%
\leavevmode \Pg{27:193}J'ajoute aux formules présentées dans le premier cahier de ce volume\footnote{Ces formules se trouvent à la fin d'une note ayant pour titre: „Théorèmes sur les formes cubiques etc.”} l'équation suivante qui me parait surtout remarquable:
\[
\frac{\frac{1}{z} - \frac{1}{z^4} + \frac{1}{z^9} - \frac{1}{z^{16}} + \EISdots{4}}{1 - \frac{1}{z} + \frac{1}{z^4} - \frac{1}{z^9} + \EISdots{4}} = \cfrac{1}{z - 1 + \cfrac{z}{z^3 - 1 + \cfrac{z^3}{z^5 - 1 + \cfrac{z^5}{z^7 - 1 + \cfrac{z^7}{z^9 - 1 + \mathrm{etc.}}}}}} \tag*{1.}
\]
De cette formule par un simple changement du signe de $z$ résulte la suivante:
\[
\frac{\frac{1}{z} + \frac{1}{z^4} + \frac{1}{z^9} + \frac{1}{z^{16}} + \EISdots{4}}{1 + \frac{1}{z} + \frac{1}{z^4} + \frac{1}{z^9} + \EISdots{4}} = \cfrac{1}{z + 1 - \cfrac{z}{z^3 + 1 - \cfrac{z^3}{z^5 + 1 - \cfrac{z^5}{z^7 + 1 - \cfrac{z^7}{z^9 + 1 - \mathrm{etc.}}}}}} \tag*{2.}
\]
Les lois de ces séries et des fractions continues sont manifestes.

Les séries et les fractions continues convergent \emph{rapidement,} si l'on suppose, ce que nous faisons ici, que la variable $z$ soit \emph{supérieure à l'unite.}

On voit que dans ce cas les dénominateurs des fractions continues sont toujours supérieurs aux numérateurs. En posant donc $z$ égal à un nombre \emph{entier,} on peut conclure, à l'aide d'un principe connu, que le rapport des deux séries qui composent le premier membre des équations (1.) et (2.) est un nombre \emph{irrationnel} pour toute valeur entière de $z$. Nous tirons de là cette proposition remarquable: \Pg{27:194}\emph{Théorème}. „\emph{La lettre $z$ désignant un entier quelconque positif ou négatif, mais supérieur à l'unité, la série}
\[ 1 + \frac{1}{z} + \frac{1}{z^4} + \frac{1}{z^9} + \frac{1}{z^{16}} + \mathrm{in\ inf.} \]
\emph{aura toujours une valeur \textit{irrationnelle}.}”

On peut tirer le même résultat de la première des formules que j'ai données à l'endroit cité plus haut, c'est à dire de la formule
\[ 1 + \frac{x}{z} + \frac{x^2}{z^4} + \frac{x^3}{z^9} + \frac{x^4}{z^{16}} + \EISdots{4} = \cfrac{1}{1 - \cfrac{x}{z - \cfrac{(1 - z^2)x}{z^2 - \cfrac{x}{z^3 - \cfrac{(1 - z^4)x}{z^4 - \cfrac{x}{z^5 - \mathrm{etc.}}}}}}} \tag*{3.} \]

On peut tirer même de cette formule une conclusion encore beaucoup plus générale que la précédente. La voici:

\emph{Théorème}. „\emph{$z$ désignant un entier quelconque, à l'exception de} $\pm 1$, \emph{et $x$ étant une quantité \textit{rationnelle} quelconque, inférieure ou tout au plus égale à l'unité, je dis que la somme de la série infinie}
\[ 1 + \frac{x}{z} + \frac{x^2}{z^4} + \frac{x^3}{z^9} + \frac{x^4}{z^{16}} + \mathrm{etc.} \]
\emph{aura toujours une valeur \textit{irrationnelle}.}

Pour s'en assurer il suffit de supposer $x = \frac{m}{n}$, $m$ et $n$ étant deux entiers et $n > m$.

Par cette substitution la fraction continue prendra la forme
\[ \frac{n}{m} \cdot \cfrac{m}{n - \cfrac{m}{z - \cfrac{(1 - z^2)m}{nz^2 - \cfrac{m}{z^3 - \cfrac{(1 - z^4)m}{nz^4 - \cfrac{m}{z^5 - \mathrm{etc.},}}}}}} \]
où l'on voit que les dénominateurs finiront par surpasser toujours sans interruption les numérateurs.

Nous supprimons ici un grand nombre d'autres formules et de conséquences analogues.

\leavevmode \Pg{27:195}Mr.~\emph{Clausen} a dit que \emph{la série celèbre de Lambert}
\[ \frac{z}{1-z} + \frac{z^2}{1-z^2} + \frac{z^3}{1-z^3} + \frac{z^4}{1-z^4} + \mathrm{etc.} \]
peut être transformée en celle-ci:
\[ z\,\frac{1+z}{1-z} + z^4\,\frac{1+z^2}{1-z^2} + z^9\,\frac{1+z^3}{1-z^3} + z^{16}\,\frac{1+z^4}{1-z^4} + \mathrm{etc.}: \]
proposition dont Mr.~\emph{Scherk} a donné une démonstration très simple\footnote{Tome IX de ce journal.}.

Je remarque que l'on peut aussi convertir la série de \emph{Lambert} en quotient d'une autre série par un produit composé d'un nombre infini de facteurs, savoir de la manière suivante:
\begin{gather*}
\frac{z}{1-z} + \frac{z^2}{1-z^2} + \frac{z^3}{1-z^3} + \frac{z^4}{1-z^4} + \mathrm{etc.} = \tag*{4.} \\
\frac{\dfrac{z}{1-z} - \dfrac{2z^3}{(1-z)(1-z^2)} + \dfrac{3z^6}{(1-z)(1-z^2)(1-z^3)} - \dfrac{4z^{10}}{(1-z)(1-z^2)(1-z^3)(1-z^4)} + \mathrm{etc.}}{(1-z)(1-z^2)(1-z^3)(1-z^4)(1-z^5)\ \mathrm{in\ inf.}}.
\end{gather*}
Le produit infini $(1-z)(1-z^2)(1-z^3)(1-z^4)$ in inf. est le même dont \emph{Euler} a donné une transformation si remarquable, en démontrant que ce produit est équivalent à la série suivante
\[ 1 - z - z^2 + z^5 + z^7 - z^{12} - \mathrm{etc.} \]
qui a pour terme général
\[ (-1)^n z^{\frac{1}{2}(3n^2 \pm n)}. \]
Cette série peut encore être convertie en celle-ci:
\[ 1 - \frac{z}{1-z} + \frac{z^3}{(1-z)(1-z^2)} - \frac{z^6}{(1-z)(1-z^2)(1-z^3)} + \mathrm{etc.} \tag*{5.} \]

Peut-être fera-t'il plaisir à quelques lecteurs de voir ici le développement de la série de \emph{Lambert} en fraction continue. Voici ce développement. On a
\begin{gather*}
\frac{z}{1-z} + \frac{z^2}{1-z^2} + \frac{z^3}{1-z^3} + \frac{z^4}{1-z^4} + \mathrm{etc.} \tag*{6.} \\
= \cfrac{1}{t-1-\cfrac{(t-1)^2}{t^2-1-\cfrac{t(t-1)^2}{t^3-1-\cfrac{t(t^2-1)^2}{t^4-1-\cfrac{t^2(t^2-1)^2}{t^5-1-\cfrac{t^2(t^3-1)^2}{t^6-1-\cfrac{t^3(t^3-1)^2}{t^7-1-\mathrm{etc.}}}}}}}}
\end{gather*}
où on a supposé pour plus de simplicité $t = \frac{1}{z}$.

\leavevmode \Pg{27:196}La série de \emph{Lambert} est convergente pour toutes les valeurs de $z$ dont le module analytique est inférieur à l'unité, et elle est divergente pour toutes les valeurs de $z$ dont le module est $>1$; on peut s'en convaincre facilement en considérant la limite du quotient de deux termes consécutifs
\[ \frac{z^n}{1-z^n} : \frac{z^{n-1}}{1-z^{n-1}} = z\pdot\frac{1-z^{n-1}}{1-z^n} \]
pour $n=\infty$. Mais pour une valeur de $z$ dont le module est égal à l'unité, cette série se comporte bien singulièrement. En effet, en posant $z=e^{2\alpha\pi i}$, on peut dire que pour une valeur \emph{rationnelle} de $\alpha$ la série aura une valeur infiniment grande, puisqu'elle renferme alors une infinité de termes de la forme $\frac{1}{0}$, mais que pour une valeur \emph{irrationnelle} de $\alpha$ la valeur de la série sera indéterminée, de manière que la somme d'un nombre quelconque de termes sera toujours une expression assignable, mais qui ne convergera pas vers une limite fixe lorsqu'on y fait croître ce nombre au delà de toute limite.

J'ai donné à l'endroit cité le développement en fraction continue de la série finie
\[ 1+\varrho x+\varrho^4 x^2+\varrho^9 x^3+\EISdots{4}+\varrho^{(m-1)^2} x^{m-1}, \]
où $\varrho$ désigne une racine primitive de l'équation
\[ \boldsymbol{Z}^m = 1, \]
$m$ étant un nombre \emph{impair}. Ce développement devient encore plus simple pour une valeur \emph{paire} de l'exposant. Soit $\sigma$ une racine primitive de l'équation
\[ \boldsymbol{Z}^{2m} = 1, \]
on aura
\begin{align*}
\tag*{7.} & 1+\sigma x+\sigma^4 x^2+\sigma^9 x^3+\EISdots{4}+\sigma^{(2m-1)^2} x^{2m-1} \\
& = \cfrac{1-x^{2m}}{1-\cfrac{x}{\sigma^{2m-1}-\cfrac{(1-\sigma^{2m-2})x}{\sigma^{2m-2}-\cfrac{x}{\sigma^{2m-3}-\cfrac{(1-\sigma^{2m-4})x}{\sigma^{2m-4}-\mathrm{etc.}}}}}} \\
& \hspace{18em} \ddots \\
& \hspace{17em} \cfrac{\phantom{x}}{\sigma^3-\cfrac{(1-\sigma^2)x}{\sigma^2-\cfrac{x}{\sigma}}}\,.
\end{align*}
\Pg{27:197}On peut prendre pour exemple $m = 2$, ce qui donne l'équation
\[ 1 + ix + x^2 + ix^3 = \CFstep{1 - x^4}{1 - }{\CFstep{x}{-i - }{\CFstep{2x}{-1 - }{\CFend{x}{i},}}} \]
et se vérifie facilement par le calcul.

\EISrule

Par d'autres moyens je suis parvenu à une formule qui se rapporte aux formes \emph{ternaires} (quadratiques), et qui me parait mériter quelque attention.

Soit
\[ ax^2 + a'x'^2 + a''x''^2 + 2bx'x'' + 2b'xx'' + 2b''xx' = \begin{pmatrix} a, & a', & a'' \\ b, & b', & b'' \end{pmatrix} = f \]
une forme ternaire, où $a$, $a'$, $a''$, $b$, $b'$, $b''$ désignent des nombres entiers donnés, et $x$, $x'$, $x''$ des indéterminées.

En posant
\begin{gather*}
b^2 - a'a'' = \boldsymbol{A}, \qquad b'^2 - aa'' = \boldsymbol{A}', \qquad b''^2 - aa' = \boldsymbol{A}'', \\
ab - b'b'' = \boldsymbol{B}, \qquad a'b' - bb'' = \boldsymbol{B}', \qquad a''b'' - bb' = \boldsymbol{B}'',
\end{gather*}
il en résulte une autre forme ternaire
\[ \begin{pmatrix} \boldsymbol{A}, & \boldsymbol{A}', & \boldsymbol{A}'' \\ \boldsymbol{B}, & \boldsymbol{B}', & \boldsymbol{B}'' \end{pmatrix} = \boldsymbol{F} \]
que nous appelerons d'après Mr.~\emph{Gauss adjointe} à la forme $f$. En représentant de plus par $\boldsymbol{D}$ le nombre
\[ \boldsymbol{D} = ab^2 + a'b'^2 + a''b''^2 - aa'a'' - 2bb'b'', \]
$\boldsymbol{D}$ sera le déterminant de la forme ternaire $f$. Cela posé, si la forme $f$ est positive, c'est-à-dire si les nombres $a$, $a'$, $a''$ sont positifs et $\boldsymbol{A}$, $\boldsymbol{A}'$, $\boldsymbol{A}''$, $\boldsymbol{D}$ négatifs, je dis qu'on aura entre la forme $f$ et son adjointe $\boldsymbol{F}$ cette rélation de reciprocité remarquable:
\[ m\sqrt{m}\,\EISsum e^{f\cdot\frac{m\pi}{n\boldsymbol{D}}} + n\boldsymbol{D}\sqrt{n}\,\EISsum e^{\boldsymbol{F}\cdot\frac{n}{m}\pi} = 0, \tag*{8.} \]
où les séries sont triples et où les sommations indiquées par le signe $\EISsum$ se rapportent à toutes les valeurs entières des indéterminées $x$, $x'$, $x''$ renfermées dans les formes ternaires $f$ et $\boldsymbol{F}$. Quant à $m$ et $n$, elle\Sic{40} désignent deux quantités quelconques positives.

Il existe des rélations analogues pour les formes \emph{quaternaires}, \emph{quinaires} etc.

\par\Needspace{20\baselineskip}%
\Paper{E09}{17}{Beiträge zur Kreistheilung.}{(Von Hrn. Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~269--278 (\emph{Mathematische Werke}, no.~8)}{Crelle 27 (1844)}{Beiträge zur Kreistheilung.}%
\EIShyph{german}%
\par\Needspace{5\baselineskip}%
\Pg{27:269}%
\Keep\Sec{I.}{I.}

Es sei $p$ eine positive ungerade Primzahl, $r$ eine Wurzel der Gleichung
\[ \tag*{1.} \frac{x^p - 1}{x - 1} = 0, \]
$\omega$ eine \emph{primitive} Wurzel der Gleichung
\[ \tag*{2.} x^{p-1} = 1 \]
ist.\Sic{41} Dies vorausgesetzt, kann man bekanntlich die ganze Theorie der \emph{Kreistheilung} oder der Auflösung der Gleichung (1.) auf die Betrachtung der folgenden Reihen zurückführen:
\[ \tag*{3.} \varphi(\alpha, \beta) = \EISsum_{k=1}^{k=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k}\, r^{\beta k} \,, \]
mit denen wir uns hier beschäftigen wollen.

Wenn man die Werthe dieser Reihen für jeden ganzen Werth von $\alpha$ und $\beta$ kennt, so läßt sich alles Übrige leicht daraus ableiten. Die Bestimmung der Perioden von $p$ten Wurzeln der Einheit, so wie die Auffindung der Wurzeln selbst, erfordert dann nur die Auflösung \emph{linearer Systeme} von Gleichungen, bei welchen die Coëfficienten, also auch die Multiplicatoren, $p - 1$te Wurzeln der Einheit sind. (\emph{Gauß disq. arith. Art.} 360.)

Man hat zunächst, wie aus dem bloßen Anblick der Reihen zu sehen,
\[ \tag*{4.} \varphi(\alpha, \beta) = \varphi(\alpha', \beta'), \]
wenn $\alpha \equiv \alpha'\;(\mathrm{mod.}\,p - 1)$ und $\beta \equiv \beta'\;(\mathrm{mod.}\,p)$; ferner
\[ \tag*{5.} \varphi(\alpha, 0) = 0, \]
wenn $\alpha$ nicht durch $p - 1$ theilbar ist und
\[ \tag*{6.} \varphi(0, \beta) = -1, \]
wenn $\beta$ nicht durch $p$ theilbar ist; dagegen
\[ \tag*{7.} \varphi(0, 0) = p - 1. \]
Hieraus folgt, daß nur diejenigen Reihen zu betrachten nöthig sind, in welchen $\alpha$ und $\beta$ die Werthe
\begin{align*}
\alpha &= 1,\ \ 2,\ \ 3,\ \EISdots{4}\ p - 2, \\
\beta &= 1,\ \ 2,\ \ 3,\ \EISdots{4}\ p - 1
\end{align*}
\Pg{27:270}haben. Die Relationen, welche zwischen diesen Reihen stattfinden, sind doppelter Art, je nachdem man $\alpha$ oder $\beta$ sich ändern läßt.

Was zunächst die Functionen $\varphi(\alpha, \beta)$ betrifft, insofern man $\beta$ als variabel ansieht, so behaupte ich, daß sich eine solche Reihe immer auf die einfachere $\varphi(\alpha, 1)$ zurückführen läßt. In der That, wenn man $\beta k = k'$ setzt, so sind die Werthe, welche $k'$ durchläuft, abgesehen von den Vielfachen von $p$, wieder die Glieder der Reihe
\[ 1,\; 2,\; 3,\; \EISdots{4}\, p - 1, \]
wenn auch in anderer Ordnung. Aus $\beta k = k'$ folgt nun
\[ \mathrm{Ind.}\,\beta + \mathrm{Ind.}\,k \equiv \mathrm{Ind.}\,k' \;(\mathrm{mod.}\,p - 1), \]
also hat man
\[ \EISsum_{k=1}^{k=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k}\, r^{\beta k} = \EISsum_{k'=1}^{k'=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k'}\, \omega^{-\alpha\,\mathrm{Ind.}\,\beta}\, r^{k'}, \]
folglich
\[ \tag*{8.} \varphi(\alpha, \beta) = \omega^{-\alpha\,\mathrm{Ind.}\,\beta}\, \varphi(\alpha, 1). \]
Alle Reihen von der Form $\varphi(\alpha, \beta)$ reduciren sich demnach auf die folgenden $p - 2$:
\[ \tag*{9.} \varphi(1, 1), \quad \varphi(2, 1), \quad \EISdots{4} \quad \varphi(p - 2, 1). \]
Wenn $\alpha$ ein Theiler von $p - 1$ ist und man hat $p - 1 = m\alpha$, so ist $\omega^{m\alpha} = 1$, folglich aus der Formel (8.), wenn man dem $\beta$ nach und nach die Werthe
\[ 1,\; 2,\; 3,\; \EISdots{4}\, m \]
giebt:
\[ \varphi(\alpha, 1)\, \varphi(\alpha, 2) \EISdots{4} \varphi(\alpha, m) = \varphi(\alpha, 1)^m = \varphi(\alpha, \beta)^m. \]
Da nun der Ausdruck links offenbar eine symmetrische Verbindung aller Wurzeln der Gleichung (1.) ist, so wird die Potenz $\varphi(\alpha, 1)^m$ eine bloße Function von $\omega^\alpha$ sein, d. h. sie wird einem Ausdrucke von der Form
\[ \tag*{10.} \boldsymbol{A} + \boldsymbol{B}\omega^{\alpha} + \boldsymbol{C}\omega^{2\alpha} + \EISdots{4} + \boldsymbol{L}\omega^{p-\alpha-1} \]
gleich sein, wo $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ etc. \emph{reelle ganze Zahlen} vorstellen. Für den Werth von $\varphi(\alpha t, 1)^m$ wird sogleich hieraus gefunden:
\[ \tag*{11.} \boldsymbol{A} + \boldsymbol{B}\omega^{t\alpha} + \boldsymbol{C}\omega^{2t\alpha} + \EISdots{3} + \boldsymbol{L}\omega^{(p-\alpha-1)t}. \]
Wenn $t$ zu $p - 1$ relative Primzahl ist, so muß man bis zur $p - 1$ten Potenz von $\varphi(t, 1)$ aufsteigen, ehe man zu einem Ausdrucke von der Form (10.) gelangt.

Um neue Relationen zu erhalten, wollen wir die beiden Reihen $\varphi(\alpha, 1)$ und $\varphi(-\alpha, 1)$ mit einander multipliciren. Es ist
\[ \varphi(\alpha, 1)\, \varphi(-\alpha, 1) = \EISsum_{k=1}^{k=p-1} \EISsum_{k'=1}^{k'=p-1} \omega^{\alpha(\mathrm{Ind.}\,k - \mathrm{Ind.}\,k')}\, r^{k+k'}. \]
Da hier für jeden stehenden Werth von $k'$, $k$ die Werthe $1, 2, \EISdots{4}\, p - 1$ \Pg{27:271}durchlaufen soll, so kann man auch $k$ durch $k'\sigma$ ersetzen, wenn man $\sigma$ für jeden Werth von $k'$ dieselben Werthe 1, 2, \EISdots{4}\, $p - 1$ durchlaufen läßt. Wenn man noch bemerkt, daß
\[ \alpha(\mathrm{Ind.}k'\sigma - \mathrm{Ind.}\,k') = \alpha\,\mathrm{Ind.}\,\sigma \]
ist, so zeigt sich, daß die obige Doppelreihe durch diese Substitution in
\[ \EISsum^{\sigma}\EISsum^{k'}\omega^{\alpha\,\mathrm{Ind.}\,\sigma}\,r^{k'(\sigma+1)} \]
übergeht. Die Summation nach $k'$ kann jetzt ausgeführt werden; man hat nämlich für jeden Werth von $\sigma$, mit Ausnahme des Werthes $\sigma = p - 1$,
\[ \EISsum_{k'=1}^{k'=p-1} r^{k'(\sigma+1)} = r + r^2 + \EISdots{4} + r^{p-1} = -1; \]
dagegen für den Werth $\sigma = p - 1$,
\[ \EISsum_{k'=1}^{k'=p-1} r^{k'(\sigma+1)} = \EISsum_{k'=1}^{k'=p-1} r^{k'p} = p - 1; \]
also wird der Werth der Doppelreihe:
\begin{gather*}
-\omega^{\alpha\,\mathrm{Ind.}\,1} - \omega^{\alpha\,\mathrm{Ind.}\,2} - \mathrm{etc.} - \omega^{\alpha\,\mathrm{Ind.}(p-2)} + (p-1)\,\omega^{\alpha\,\mathrm{Ind.}\,(p-1)} \\
= -(\omega^{\alpha} + \omega^{2\alpha} + \EISdots{4} + \omega^{(p-1)\alpha}) + \omega^{\alpha\,\mathrm{Ind.}\,(p-1)}p = \omega^{\alpha\,\mathrm{Ind.}\,(p-1)}p = (-1)^{\alpha}p,
\end{gather*}
weil $\mathrm{Ind.}(p - 1) = \frac{1}{2}(p - 1)$ und $\omega^{\frac{1}{2}(p-1)} = -1$ ist. Man hat daher das merkwürdige Resultat:
\[ \varphi(\alpha, 1)\,\varphi(-\alpha, 1) = (-1)^{\alpha}\pdot p. \tag*{12.} \]

Wir wollen die Anwendbarkeit desselben durch ein Paar Beispiele nachweisen. Es sei zuerst $\alpha = \frac{1}{2}(p - 1)$, also $\omega^{\alpha} = -1$. Da in diesem Fall $\alpha \equiv -\alpha\;(\mathrm{mod.}\,p - 1)$, also $\varphi(\alpha, 1)\Sic{42}\varphi(-\alpha, 1)$ ist, so geht (12.) in
\begin{align*}
\varphi(\tfrac{1}{2}(p-1), 1)^2 &= (-1)^{\frac{1}{2}(p-1)}\pdot p \ \text{ über, woraus} \\
\varphi(\tfrac{1}{2}(p-1), 1) &= \sqrt{((-1)^{\frac{1}{2}(p-1)}\pdot p)}, \ \text{ d. h.} \\
\EISsum_{k=1}^{k=p-1}\EISleg{k}{p}r^{k} &= \sqrt{((-1)^{\frac{1}{2}(p-1)}\pdot p)} \ \text{ folgt;} \tag*{13.}
\end{align*}
welches die bekannte Gaußische Formel ist. Die Gleichung (8.) liefert hierzu noch
\[ \EISsum_{k=1}^{k=p-1}\EISleg{k}{p}r^{\beta k} = \EISleg{\beta}{p}\sqrt{((-1)^{\frac{1}{2}(p-1)}\pdot p)}. \tag*{14.} \]
Das \emph{Zeichen der Quadratwurzel} bleibt, wie zu vermuthen war, \emph{unbestimmt}, und kann auch der Natur der Sache nach nicht durch die Kreistheilung selbst bestimmt werden. Alle andern Unbestimmtheiten können durch angemessene Betrachtungen leicht gehoben werden; aber diejenigen, welche die Wurzelzeichen hineinbringen, erfordern ganz besondere Untersuchungen, und ihre Beseitigung gehört zu den schwierigsten Problemen der Arithmetik. Für den in Rede stehenden Fall haben \emph{Gauß} und \emph{Lejeune Dirichlet} die \Pg{27:272}Schwierigkeit durch höchst eigenthümliche und merkwürdige Betrachtungen überwunden, welche das bewunderungswürdige Genie dieser beiden berühmten Mathematiker ins hellste Licht setzen; aber ihre gleichsam auf diesen speciellen Fall berechneten Principien scheinen bei andern Fällen ihre Anwendbarkeit zu verlieren.

Zweitens sei für den Fall, daß $p$ von der Form $3m + 1$ ist, $\alpha = \frac{1}{3}(p - 1)$, so daß $\omega^{\alpha}$ eine imaginäre dritte Wurzel der Einheit wird, die wir durch $\varrho$ bezeichnen wollen. In diesem Falle giebt die Formel (12.)
\[ \varphi(\tfrac{1}{3}(p - 1), 1)\,\varphi(\tfrac{2}{3}(p - 1), 1) = p. \]
Nun lassen sich die dritten Potenzen der beiden Factoren auf der linken Seite auf die Form
\[ \varphi(\tfrac{1}{3}(p - 1), 1)^3 = \boldsymbol{A} + \boldsymbol{B}\varrho, \qquad \varphi(\tfrac{2}{3}(p - 1), 1)^3 = \boldsymbol{A} + \boldsymbol{B}\varrho^2 \]
bringen, wo $\boldsymbol{A}$ und $\boldsymbol{B}$ reelle ganze Zahlen sind. Von der andern Seite weiß man, daß die Zerlegungen von $p^3$ (als Norm betrachtet) in complexe ganze Zahlen, die aus dritten Wurzeln der Einheit bestehen, sich alle aus den Zerlegungen von $p$ ableiten lassen. Wenn nämlich $p = p_1 p_2$, wo $p_1 = a + b\varrho$, $p_2 = a + b\varrho^2$ und $a$, $b$ ganze Zahlen sind, so kann man nur setzen: entweder
\begin{gather*}
p^3 = p_1^3 \times p_2^3, \quad \mathrm{oder} \\
p^3 = pp_1 \times pp_2.
\end{gather*}
Da nun $\varphi(\frac{1}{3}(p - 1), 1)$ selbst keine complexe ganze Zahl ist, so bleibt die erste Zerlegung ausgeschlossen und man hat also zu setzen:
\[ \boldsymbol{A} + \boldsymbol{B}\varrho = pp_1, \qquad \boldsymbol{A} + \boldsymbol{B}\varrho^2 = pp_2, \]
woraus
\[ \tag*{15.} \EISsum \varrho^{\mathrm{Ind.}k} r^k = \sqrt[3]{(pp_1)}, \qquad \EISsum \varrho^{2\mathrm{Ind.}k} r^k = \sqrt[3]{(pp_2)} \]
folgt. Die Cubikwurzeln bleiben natürlich unbestimmt, aber man hat sie so zu wählen, daß
\[ \sqrt[3]{(pp_1)} : \sqrt[3]{(pp_2)}\Sic{43} = p \quad \text{wird.} \]

Die Unbestimmtheit, welche dadurch entsteht, daß man nicht weiß, welche von den zu derselben Gruppe gehörigen complexen Zahlen für $p_1$ zu nehmen sei, läßt sich leicht durch Betrachtungen beseitigen, von denen später die Rede sein wird.

Wir kehren jetzt wieder zu der allgemeinen Untersuchung zurück, und stellen uns die Aufgabe, den Werth des Productes
\[ \varphi(\alpha, 1)\,\varphi(\beta, 1) \]
zu finden, wo vorausgesetzt wird, daß weder $\alpha$ noch $\beta$, noch ihre Summe \Pg{27:273}$\alpha + \beta$ durch $p - 1$ theilbar ist. Dieser Werth wird durch die Doppelreihe
\[ \EISsum_{k=1}^{k=p-1} \EISsum_{k'=1}^{k'=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k + \beta\,\mathrm{Ind.}\,k'} r^{k+k'} = \boldsymbol{S} \]
gegeben. Ersetzen wir hier, wie oben, $k$ durch $k'\sigma$, was erlaubt ist, weil für jeden stehenden Werth von $k'$ die Reste der Vielfachen $k'\sigma$ nach dem mod. $p$ mit den Werthen von $k$ zusammenfallen, so kommt
\[ \boldsymbol{S} = \EISsum_{\sigma=1}^{\sigma=p-1} \EISsum_{k'=1}^{k'=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k' + \alpha\,\mathrm{Ind.}\,\sigma + \beta\,\mathrm{Ind.}\,k'} r^{k'(\sigma+1)}. \]
Um hier die Summation nach $k'$ auszuführen, bedienen wir uns der beiden Formeln (5. und 8.). Die Formel (5.) zeigt, daß für den Werth $\sigma = p - 1$ die Summe nach $k'$ verschwindet, weil sie
\[ \varphi(\alpha + \beta, p) = \varphi(\alpha + \beta, 0) \]
wird. Für die übrigen Werthe von $\sigma$ hat man
\[ \EISsum^{k'} \omega^{(\alpha+\beta)\,\mathrm{Ind.}\,k'} r^{(\sigma+1)k'} = \varphi(\alpha + \beta, \sigma + 1) = \omega^{-(\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)} \varphi(\alpha + \beta, 1), \text{ nach (8.).} \]
Man erhält also, da jetzt der Ausdruck $\varphi(\alpha + \beta, 1)$, der kein $\sigma$ mehr enthält, als gemeinschaftlicher Factor aller Glieder heraustritt,
\[ \boldsymbol{S} = \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)} \pdot \varphi(\alpha + \beta, 1). \]
Wir werden daher zu der neuen merkwürdigen Fundamentalformel geführt:
\[ \frac{\varphi(\alpha, 1)\varphi(\beta, 1)}{\varphi(\alpha + \beta, 1)} = \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)}. \tag*{16.} \]
Der Ausdruck auf der rechten Seite ist offenbar eine \emph{complexe ganze Zahl,} welche aus den Wurzeln $\omega$ zusammengesetzt ist; also ist der Ausdruck $\dfrac{\varphi(\alpha, 1)\varphi(\beta, 1)}{\varphi(\alpha + \beta, 1)}$ immer einer complexen ganzen, aus $p - 1$ten Wurzeln der Einheit zusammengesetzten Zahl gleich.

Wenn man die beiden Resultate (12. und 16.) verbindet, so erhält man
\begin{gather*}
\frac{\varphi(\alpha, 1)\varphi(\beta, 1)}{\varphi(\alpha + \beta, 1)} \cdot \frac{\varphi(-\alpha, 1)\varphi(-\beta, 1)}{\varphi(-\alpha - \beta, 1)} = \frac{(-1)^{\alpha} p \pdot (-1)^{\beta} p}{(-1)^{\alpha+\beta} p} = \\
\EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)} \times \EISsum \omega^{-\alpha\,\mathrm{Ind.}\,\sigma + (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)},
\end{gather*}
also
\[ p = \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)} \times \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{-\alpha\,\mathrm{Ind.}\,\sigma + (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)}. \tag*{17.} \]

Man sieht hieraus, daß, wenn $m$ irgend ein Theiler von $p - 1$ ist, die Primzahl $p$ sich immer in das Product zweier complexen ganzen Zahlen mit \Pg{27:274}$m$ten Wurzeln der Einheit zerlegen läßt, die übrigens eine aus der andern hervorgehen, wenn man statt der Wurzel ihren reciproken Werth nimmt, so daß die Primzahl $p$ als die \emph{Norm} einer jeden von beiden erscheint.

Durch eine specielle Anwendung dieser Formel auf die beiden Fälle, wo $p$ eine Primzahl von der Form $4n+1$ oder $3n+1$ ist, erhält man, wenn man in beiden Fällen $\alpha$ und $\beta$ durch $n$ theilbar annimmt, die folgenden beiden interessanten Sätze.

\emph{Lehrsatz}. „\emph{Wenn $p$ eine Primzahl von der Form} $4n+1$ \emph{ist, $i$ die Quadratwurzel} $\sqrt{-1}$ \emph{bezeichnet, und man setzt}
\[ \EISsum_{k=1}^{k=p-2} i^{\mathrm{Ind.}(k^2+k)} = \boldsymbol{A}+\boldsymbol{B}i, \]
\emph{so ist}
\[ p = \boldsymbol{A}^2+\boldsymbol{B}^2.\text{”} \]

\emph{Lehrsatz}. „\emph{Wenn $p$ eine Primzahl von der Form} $3n+1$ \emph{ist, $\varrho$ eine imaginäre Cubikwurzel der Einheit bezeichnet, und man setzt}
\[ \EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}(k^2+k)} = \boldsymbol{A}+\boldsymbol{B}\varrho, \]
\emph{so ist}
\[ p = \boldsymbol{A}^2-\boldsymbol{A}\boldsymbol{B}+\boldsymbol{B}^2.\text{”} \]

Man sieht, daß durch diese Sätze nicht allein ein neuer Beweis für die Darstellbarkeit der Primzahl $p$ durch die quadratischen Formen, resp. mit den Determinanten $-1$ und $-3$, gegeben ist, sondern daß auch die \emph{Werthe der Variabeln}, welche dieser Darstellung entsprechen und welche auf den ersten Blick als sehr complicirte numerische Transcendenten erscheinen, durch eine höchst einfache analytische Formel ausgedrückt werden, nach welcher man sie auch, wenn man will, mit großer Leichtigkeit berechnen kann.

Für $p = 13$ z. B. hat man
\[ \begin{array}{rcrrrrrrrrrrrr}
k & = & 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12; \\
\mathrm{Ind.}\,k & = & 0, & 5, & 8, & 10, & 9, & 1, & 7, & 3, & 4, & 2, & 11, & 6; \\
\mathrm{Ind.}(k^2+k) & = & & & & & & & & & & & & \\
\mathrm{Ind.}\,k+\mathrm{Ind.}(k+1) & = & & 5, & 13, & 18, & 19, & 10, & 8, & 10, & 7, & 6, & 13, & 17; \\
\mathrm{Ind.}\,k+\mathrm{Ind.}(k+1) & \equiv & & 1, & 1, & 2, & 3, & 2, & 0, & 2, & 3, & 2, & 1, & 1\;(\mathrm{mod.}\,4);
\end{array} \]
also
\[ \boldsymbol{A}+\boldsymbol{B}i = i^0+4i^1+4i^2+2i^3 = 1+4i-4-2i = -3+2i; \]
also ist
\[ 13 = 3^2+2^2 = 9+4;\ \text{wie in der That.} \]
\Pg{27:275}Die einmal berechneten Werthe von $\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k + 1)$ dienen nun auch gleichfalls, um die Zerlegung
\[ 13 = \boldsymbol{A}^2 - \boldsymbol{A}\boldsymbol{B} + \boldsymbol{B}^2 \]
zu finden. Man muß zu dem Ende, ebenso wie wir oben ihre Reste nach dem $\mathrm{mod.}\,4$ suchten, jetzt die Reste derselben Zahlen nach dem $\mathrm{mod.}\,3$ nehmen. Diese Reste sind
\[ 2,\; 1,\; 0,\; 1,\; 1,\; 2,\; 1,\; 1,\; 0,\; 1,\; 2; \]
folglich ist
\[ \boldsymbol{A} + \boldsymbol{B}\varrho = 2 + 6\varrho + 3\varrho^2 = -1 + 3\varrho, \quad 13 = 1 + 1\pdot 3 + 3^2. \]

Wenn $p - 1 = m\alpha$ und $m > 2$ ist, so hindert nichts, in der Formel (17.) $\beta = -2\alpha$ zu setzen, weil für diesen Werth keine der drei Zahlen $\alpha$, $\beta$, $\alpha + \beta$ durch $p - 1$ theilbar ist. Die Formel wird dann, wenn man noch der Kürze wegen $\omega^\alpha = \zeta$ setzt, so daß $\zeta$ eine \emph{primitive} $m$te Wurzel der Einheit vorstellt,
\[ p = \EISsum_{k=1}^{k=p-2} \zeta^{\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k+1)} \times \EISsum_{k=1}^{k=p-2} \zeta^{-[\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k+1)]}. \tag*{18.} \]
Hieraus zeigt sich, daß man \emph{alle} Zerlegungen einer vorgelegten Primzahl $p$ in complexe ganze Zahlen durch einen \emph{gemeinsamen Algorithmus} finden kann, wenn man ein für allemal für diese Primzahl die \emph{Werthe} von $\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k + 1)$ berechnet; \emph{durch diese Werthe} findet man nach und nach alle Zerfällungen, welche den verschiedenen Theilern $m$ von $p - 1$ entsprechen, wenn man die Reste dieser berechneten Werthe nach jedem einzelnen Theiler $m$ sucht, und dann ganz einfach zählt, wie oft sich unter diesen Resten die Null, wie oft die Eins, die Zwei etc. befindet; die so gefundenen Anzahlen sind dann die Elemente der complexen ganzen Zahl mit $m$ten Wurzeln der Einheit. Auf diese Weise sind z. B. nach dem nachstehenden Schema die Zerfällungen der Primzahl $p = 61$ in das Product aus zwei complexen ganzen Zahlen mit 3ten, 4ten, 5ten und 12ten Wurzeln der Einheit berechnet. Man kann durch dasselbe Schema auch noch die Zerfällungen in complexe ganze Zahlen mit 15ten, 20ten und 60ten Wurzeln der Einheit, also alle überhaupt möglichen Zerfällungen finden. Durch $\varrho$, $i$, $\lambda$ ist resp. eine dritte, vierte und fünfte primitive Wurzel der Einheit bezeichnet.

\begin{EIStable}
\Pg{27:276}\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|c|c|c|c|r||r|r|c|c|c|c|r}
\multicolumn{14}{c}{$p = 61$} \\
\multicolumn{14}{c}{\downbracefill} \\
& & & \multicolumn{4}{c||}{Reste der Zahlen} & & & & \multicolumn{4}{c}{Reste der Zahlen} \\
$k$ & $\mathrm{Ind.}\,k$ & $\mathrm{Ind.}\,k +{}$ & \multicolumn{4}{c||}{$\mathrm{Ind.}\,k + \mathrm{Ind.}(k+1)\;(\mathrm{mod.}\,m)$} & $k$ & $\mathrm{Ind.}\,k$ & $\mathrm{Ind.}\,k +{}$ & \multicolumn{4}{c}{$\mathrm{Ind.}\,k + \mathrm{Ind.}(k+1)\;(\mathrm{mod.}\,m)$} \\
& & $\mathrm{Ind.}(k+1)$ & \multicolumn{4}{c||}{\downbracefill} & & & $\mathrm{Ind.}(k+1)$ & \multicolumn{4}{c}{\downbracefill} \\
& & & $m = 3$ & $m = 4$ & $m = 5$ & $m = 12$ & & & & $m = 3$ & $m = 4$ & $m = 5$ & $m = 12$ \\
\hline
1 & 0 & & & & & & 31 & 59 & 88 & 1 & 0 & 3 & 4 \\
2 & 1 & 1 & 1 & 1 & 1 & 1 & 32 & 5 & 64 & 1 & 0 & 4 & 4 \\
3 & 6 & 7 & 1 & 3 & 2 & 7 & 33 & 21 & 26 & 2 & 2 & 1 & 2 \\
4 & 2 & 8 & 2 & 0 & 3 & 8 & 34 & 48 & 69 & 0 & 1 & 4 & 9 \\
5 & 22 & 24 & 0 & 0 & 4 & 0 & 35 & 11 & 59 & 2 & 3 & 4 & 11 \\
6 & 7 & 29 & 2 & 1 & 4 & 5 & 36 & 14 & 25 & 1 & 1 & 0 & 1 \\
7 & 49 & 56 & 2 & 0 & 1 & 8 & 37 & 39 & 53 & 2 & 1 & 3 & 5 \\
8 & 3 & 52 & 1 & 0 & 2 & 4 & 38 & 27 & 66 & 0 & 2 & 1 & 6 \\
9 & 12 & 15 & 0 & 3 & 0 & 3 & 39 & 46 & 73 & 1 & 1 & 3 & 1 \\
10 & 23 & 35 & 2 & 3 & 0 & 11 & 40 & 25 & 71 & 2 & 3 & 1 & 11 \\
11 & 15 & 38 & 2 & 2 & 3 & 2 & 41 & 54 & 79 & 1 & 3 & 4 & 7 \\
12 & 8 & 23 & 2 & 3 & 3 & 11 & 42 & 56 & 110 & 2 & 2 & 0 & 2 \\
13 & 40 & 48 & 0 & 0 & 3 & 0 & 43 & 43 & 99 & 0 & 3 & 4 & 3 \\
14 & 50 & 90 & 0 & 2 & 0 & 6 & 44 & 17 & 60 & 0 & 0 & 0 & 0 \\
15 & 28 & 78 & 0 & 2 & 3 & 6 & 45 & 34 & 51 & 0 & 3 & 1 & 3 \\
16 & 4 & 32 & 2 & 0 & 2 & 8 & 46 & 58 & 92 & 2 & 0 & 2 & 8 \\
17 & 47 & 51 & 0 & 3 & 1 & 3 & 47 & 20 & 78 & 0 & 2 & 3 & 6 \\
18 & 13 & 60 & 0 & 0 & 0 & 0 & 48 & 10 & 30 & 0 & 2 & 0 & 6 \\
19 & 26 & 39 & 0 & 3 & 4 & 3 & 49 & 38 & 48 & 0 & 0 & 3 & 0 \\
20 & 24 & 50 & 2 & 2 & 0 & 2 & 50 & 45 & 83 & 2 & 3 & 3 & 11 \\
21 & 55 & 79 & 1 & 3 & 4 & 7 & 51 & 53 & 98 & 2 & 2 & 3 & 2 \\
22 & 16 & 71 & 2 & 3 & 1 & 11 & 52 & 42 & 95 & 2 & 3 & 0 & 11 \\
23 & 57 & 73 & 1 & 1 & 3 & 1 & 53 & 33 & 75 & 0 & 3 & 0 & 3 \\
24 & 9 & 66 & 0 & 2 & 1 & 6 & 54 & 19 & 52 & 1 & 0 & 2 & 4 \\
25 & 44 & 53 & 2 & 1 & 3 & 5 & 55 & 37 & 56 & 2 & 0 & 1 & 8 \\
26 & 41 & 85 & 1 & 1 & 0 & 1 & 56 & 52 & 89 & 2 & 1 & 4 & 5 \\
27 & 18 & 59 & 2 & 3 & 4 & 11 & 57 & 32 & 84 & 0 & 0 & 4 & 0 \\
28 & 51 & 69 & 0 & 1 & 4 & 9 & 58 & 36 & 68 & 2 & 0 & 3 & 8 \\
29 & 35 & 86 & 2 & 2 & 1 & 2 & 59 & 31 & 67 & 1 & 3 & 2 & 7 \\
30 & 29 & 64 & 1 & 0 & 4 & 4 & 60 & 30 & 61 & 1 & 1 & 1 & 1
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\Sub{Anzahl der Reste.}

\begin{align*}
&m = 3 \left\{\begin{array}{crrr} \mathrm{Reste} & 0, & 1, & 2 \\ \mathrm{Anzahl} & 20, & 15, & 24 \end{array}\right\}, \quad m = 4 \left\{\begin{array}{crrrr} \mathrm{Reste} & 0, & 1, & 2, & 3 \\ \mathrm{Anzahl} & 17, & 12, & 12, & 18 \end{array}\right\}, \\
&m = 5 \left\{\begin{array}{crrrrr} \mathrm{Reste} & 0, & 1, & 2, & 3, & 4 \\ \mathrm{Anzahl} & 12, & 12, & 6, & 15, & 14 \end{array}\right\}, \\
&m = 12 \left\{\begin{array}{crrrrrrrrrrrr} \mathrm{Reste} & 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11 \\ \mathrm{Anzahl} & 6, & 6, & 6, & 6, & 5, & 4, & 6, & 4, & 6, & 2, & 0, & 8 \end{array}\right\}.
\end{align*}
\Pg{27:277}Also sind die complexen ganzen Zahlen
\begin{align*}
m &= 3, \quad 20 + 15\varrho + 24\varrho^2 = -4 - 9\varrho,\\
m &= 4, \quad 17 + 12i - 12 - 18i = 5 - 6i,\\
m &= 5, \quad 12 + 12\lambda + 6\lambda^2 + 15\lambda^3 + 14\lambda^4 = -6\lambda^2 + 3\lambda^3 + 2\lambda^4,\\
m &= 12, \quad 6 + 6i\varrho + 6i^2\varrho^2 + 6i^3\varrho^3 + 5i^4\varrho^4 + 4i^5\varrho^5 + 6i^6\varrho^6 + 4i^7\varrho^7 + 6i^8\varrho^8\\
&\qquad\qquad + 2i^9\varrho^9 + 8i^{11}\varrho^{11} = \varrho(5 + 6i).
\end{align*}

\EISrule

Wenn $\alpha$ ein Theiler von $p - 1$ und $p - 1 = m\alpha$ ist, so ist die $m$te Potenz von $\varphi(\alpha, 1)$ einer ganzen complexen Zahl mit $m$ten Wurzeln der Einheit gleich. Wir sind jetzt im Stande, diese ganze complexe Zahl \emph{direct hinzuschreiben}. Es sei nämlich der Kürze halber allgemein
\[ \varphi(\alpha, 1) = \psi(\alpha), \quad \EISsum_{k=1}^{k=p-2} \omega^{\alpha\,\mathrm{Ind.}\,k - (\alpha+\beta)\,\mathrm{Ind.}\,(k+1)} = \boldsymbol{S}[\alpha, \beta]; \]
dann nimmt die Gleichung (16.) folgende Gestalt an:
\[ \psi(\alpha)\psi(\beta) = \psi(\alpha + \beta)\boldsymbol{S}[\alpha, \beta], \]
für jeden Werth von $\alpha$ und $\beta$, wenn nur weder diese beiden Zahlen selbst, noch ihre Summe durch $p - 1$ theilbar sind. Setzt man nun in diese Formel nach und nach
\[ \beta = \alpha, \quad 2\alpha, \quad 3\alpha, \quad \EISdots{4} \quad (n - 1)\alpha, \]
multiplicirt alle so entstehenden Gleichungen mit einander und hebt auf beiden Seiten die gemeinschaftlichen Factoren fort, so erhält man
\[ \psi(\alpha)^n = \boldsymbol{S}[\alpha, \alpha]\,\boldsymbol{S}[\alpha, 2\alpha]\,\boldsymbol{S}[\alpha, 3\alpha] \EISdots{4} \boldsymbol{S}[\alpha, (n - 1)\alpha]\,\psi(n\alpha), \tag*{19.} \]
und diese Formel gilt, wenn \emph{keine} der Zahlen
\[ \alpha, \quad 2\alpha, \quad 3\alpha, \quad \EISdots{4} \quad n\alpha \qquad \text{(\textit{A}.)} \]
durch $p - 1$ theilbar ist. Ist also namentlich $\alpha$ ein Theiler von $p - 1$ und $p - 1 = m\alpha$, so kann man $n = m - 1$ nehmen und erhält dann aus der Verbindung von (19.) mit der oben bewiesenen Formel
\[ \psi((m - 1)\alpha)\psi(\alpha) = \psi(-\alpha)\psi(\alpha) = (-1)^\alpha p \]
die folgende:
\[ \psi(\alpha)^m = (-1)^\alpha p\,\boldsymbol{S}[\alpha, \alpha]\,\boldsymbol{S}[\alpha, 2\alpha]\,\boldsymbol{S}[\alpha, 3\alpha] \EISdots{4} \boldsymbol{S}[\alpha, (m - 2)\alpha]. \]
Setzt man daher $\omega^\alpha = \zeta$, so daß $\zeta$ eine \emph{primitive} $m$te Wurzel der Einheit wird, so hat man, wenn $p - 1 = m\alpha$ ist,
\begin{align*}
\psi(\alpha)^m &= (-1)^\alpha p \EISsum \zeta^{\mathrm{Ind.}\,k_1 - 2\,\mathrm{Ind.}\,(k_1+1) + \mathrm{Ind.}\,k_2 - 3\,\mathrm{Ind.}\,(k_2+1) + \EISdots{4} + \mathrm{Ind.}\,k_{m-2} - (m-1)\,\mathrm{Ind.}\,(k_{m-2}+1)} \tag*{20.}\\
&= (-1)^\alpha p \EISsum \zeta^{\mathrm{Ind.}\,[k_1 k_2 \EISdots{4} k_{m-2}] - \mathrm{Ind.}\,[(k_1+1)^2 (k_2+1)^3 \EISdots{4} (k_{m-2}+1)^{m-1}]};
\end{align*}
\Pg{27:278}wo die Summation sich gleichzeitig über alle Werthe von $k_1$, $k_2$, \EISdots{4} $k_{m-2}$ aus der Reihe
\[ 1,\ 2,\ 3,\ \EISdots{4}\, p - 2 \]
erstreckt. Diese Formel ist merkwürdig, wenn man bedenkt, daß durch dieselbe direct gegeben sind:

1. alle Werthe von $\psi(\alpha)$, also auch, wenn man $\zeta$ durch $\zeta^t$ ersetzt, alle Werthe von $\psi(\alpha t)$, wenn $\alpha$ Theiler von $p - 1$ ist, also überhaupt die Werthe von $\varphi(\alpha, 1)$ für jeden Werth von $\alpha$, mithin nach (8.) auch die Werthe der sämmtlichen Reihen $\varphi(\alpha, \beta)$. Also auch

2. alle Perioden von Wurzeln der Gleichung $\frac{x^p - 1}{x - 1} = 0$; folglich

3. die Auflösung aller Hülfsgleichungen und

4. die vollständige Auflösung der Gleichung (1.), wenn man, wie dies gewöhnlich geschieht, die der Gleichung $x^{p-1} = 1$ als bekannt voraussetzt.

Setzt man in der Formel (19.) $\alpha = 1$, so sieht man, daß alle Reihen $\psi(n)$ sich durch die \emph{einzige} $\psi(1)$ \emph{rational,} d. h. nur mit Hülfe von $p - 1$ten Wurzeln der Einheit ausdrücken lassen; also lassen sich überhaupt alle Reihen $\varphi(\alpha, \beta)$ durch die \emph{einzige} $\varphi(1, 1)$ \emph{rational} ausdrücken.

Den Ausdruck $\psi(1)$ findet man nun einfach wie folgt. Nach der Formel (20.) ist die Potenz $\psi(1)^{p-1}$ einer complexen ganzen Zahl mit $p - 1$ten Wurzeln der Einheit gleich, die man leicht mit Hülfe der Tabelle für die Indices berechnen kann, und die wir durch $\boldsymbol{T}$ bezeichnen wollen. Ist nun
\[ p - 1 = a^{\alpha} b^{\beta} c^{\gamma} \EISdots{4}, \]
wo $a$, $b$, $c$ \EISdots{4} \emph{verschiedene} Primzahlen bezeichnen, so kann man setzen:
\[ \frac{1}{p - 1} = \frac{m}{a^{\alpha}} + \frac{m'}{b^{\beta}} + \frac{m''}{c^{\gamma}} + \EISdots{4} \pm t, \]
und dann hat man
\[ \psi(1) = \sqrt[a^{\alpha}]{\boldsymbol{T}^{m}} \pdot \sqrt[b^{\beta}]{\boldsymbol{T}^{m'}} \pdot \sqrt[c^{\gamma}]{\boldsymbol{T}^{m''}} \EISdots{4}\, \boldsymbol{T}^{\pm t}; \tag*{21.} \]
wo $m$, $m'$, $m''$, \EISdots{4} $t$ positive ganze Zahlen vorstellen.

Außer den hier vorkommenden Wurzelgrößen, unter deren verschiedenen Werthen man eine beliebige Wahl treffen kann, erscheinen also bei der ganzen Auflösung der Gleichung $\frac{x^p - 1}{x - 1}$ \emph{keine neuen} Wurzelgrößen; wodurch denn jede Unbestimmtheit verschwindet.

\Closing{Berlin im Februar 1844.}

\Paper{E10}{19}{Aufgaben und Lehrsätze. Théorèmes arithmétiques.}{(Par Mr. \emph{Gotth. Eisenstein} à Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~281--283 (\emph{Mathematische Werke}, no.~16)}{Crelle 27 (1844)}{Aufgaben und Lehrsätze. Théorèmes arithmétiques.}%
\EIShyph{german}%
\EIShyph{french}%
\leavevmode \Pg{27:281}En désignant par $\boldsymbol{E}(\varOmega)$ \emph{l'entier} immédiatement plus petit que $\varOmega$, j'ai trouvé les théorèmes suivants.

I. $\boldsymbol{M}$ et $\boldsymbol{N}$ étant deux \emph{entiers} quelconques dont le second ne divise pas le premier, on aura
\[ \boldsymbol{E}\left(\frac{\boldsymbol{M}}{\boldsymbol{N}}\right) = \frac{\boldsymbol{M}}{\boldsymbol{N}} - \frac{1}{2} + \frac{1}{2\boldsymbol{N}} \EISsum_{k=1}^{k=\boldsymbol{N}-1} \sin\frac{2\boldsymbol{M}k\pi}{\boldsymbol{N}} \cot\frac{k\pi}{\boldsymbol{N}}. \]

II. Le \emph{résidu minimum} de $\boldsymbol{M}$ pour le module $\boldsymbol{N}$ est égal à
\[ \frac{1}{2}\left[\boldsymbol{N} - \EISsum_{k=1}^{k=\boldsymbol{N}-1} \sin\frac{2\boldsymbol{M}k\pi}{\boldsymbol{N}} \cot\frac{k\pi}{\boldsymbol{N}}\right]. \]

III. $\boldsymbol{M}$ et $\boldsymbol{N}$ étant tous les deux \emph{impairs et premiers entre eux}, on a
\[ \EISsum_{k=1}^{k=\frac{1}{2}(\boldsymbol{N}-1)} \boldsymbol{E}\left(\frac{k\boldsymbol{M}}{\boldsymbol{N}}\right) = \frac{\boldsymbol{N}^2-1}{8}\cdot\frac{\boldsymbol{M}}{\boldsymbol{N}} - \frac{\boldsymbol{N}-1}{4} - \frac{1}{2\boldsymbol{N}} \EISsum_{k=1}^{k=\frac{1}{2}(\boldsymbol{N}-1)} \frac{\mathrm{tang}\,\frac{k\boldsymbol{M}\pi}{\boldsymbol{N}}}{\mathrm{tang}\,\frac{2k\pi}{\boldsymbol{N}}}. \]

IV. $p$ étant un nombre \emph{premier}, $a$ un nombre \emph{impair} et non-divisible par $p$, on aura l'équation élégante:
\[ \EISleg{a}{p} = (-1)^{\boldsymbol{T}}, \quad \text{où} \quad \boldsymbol{T} = \frac{1}{2p}\left\{\frac{(a-2)p^2+2p-a}{4} - \EISsum_{k=1}^{k=\frac{1}{2}(p-1)} \frac{\mathrm{tang}\,k\,\frac{a\pi}{p}}{\mathrm{tang}\,k\,\frac{2\pi}{p}}\right\}. \]

V. $\boldsymbol{M}$ et $\boldsymbol{N}$ étant premiers entre eux et tous les deux $\equiv 1\;(\mathrm{mod.}\,\mu)$, on aura
\[ \EISsum_{h=1}^{h=\frac{\boldsymbol{N}-1}{\mu}} \boldsymbol{E}\left(\frac{h\boldsymbol{M}}{\boldsymbol{N}}\right) + \EISsum_{k=1}^{k=\frac{\boldsymbol{M}-1}{\mu}} \boldsymbol{E}\left(\frac{k\boldsymbol{N}}{\boldsymbol{M}}\right) = \frac{(\boldsymbol{M}-1)(\boldsymbol{N}-1)}{\mu^2}. \]

\EISrule

\par\Needspace{5\baselineskip}%
\Pg{27:282}%
\Keep\Sec{Aufgabe. (Von Demselben.)}{Aufgabe. (Von Demselben.)}

\EIShyph{german}%
Aus der bekannten Formel
\[ 1 + 2z + 2z^4 + 2z^9 + 2z^{16} + \mathrm{in\ inf.} = \sqrt{\left(1 + \frac{4z}{1+z^2} + \frac{4z^2}{1+z^4} + \frac{4z^3}{1+z^6} + \mathrm{in\ inf.}\right)} \]
die \emph{Gaußi}schen Formeln für die endlichen Reihen abzuleiten.

\EISrule

\Sec{Lehrsatz. (Von Demselben.)}{Lehrsatz. (Von Demselben.)}

Wenn $p$ eine Primzahl ist, so sind in der Entwicklung des Ausdrucks
\[ \frac{1 + z + z^2 + \EISdots{4} + z^{p-1}}{(1-z)^{p-1}} - 1 \]
sämmtliche Coëfficienten durch $p$ theilbar.

\EISrule

\Sec{Lehrsätze. (Von Demselben.)}{Lehrsätze. (Von Demselben.)}

1. Die Function von zwei Variabeln
\[ \boldsymbol{F}(p, q) = \frac{\mathrm{tang}\,\frac{p\pi}{q}}{\mathrm{tang}\,\frac{2\pi}{q}} + \frac{\mathrm{tang}\,\frac{2p\pi}{q}}{\mathrm{tang}\,\frac{4\pi}{q}} + \EISdots{4} + \frac{\mathrm{tang}\,\frac{\frac{1}{2}(q-1)p\pi}{q}}{\mathrm{tang}\,\frac{(q-1)\pi}{q}} \]
besitzt eine merkwürdige Eigenschaft. Sind nämlich $p$ und $q$ irgend zwei ungerade Zahlen ohne gemeinschaftlichen Theiler, so ist
\[ p\boldsymbol{F}(p, q) + q\boldsymbol{F}(q, p) = -\frac{1}{2\Sic{44}}(p - q)^2. \]

2. Wenn $\varphi$ und $\psi$ irgend zwei Functionen mit beliebig vielen Variabeln sind, die aber für alle Werthe der Variabeln nur \emph{positive} Werthe annehmen; wenn ferner $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$ bezeichnen, für wie viele \emph{ganze} Werthe der Variabeln die drei Functionen resp. $\varphi$, $\psi$, $\varphi\psi$ unter der Grenze $k$ liegen, und $\boldsymbol{K}$, $\boldsymbol{K}'$ für $k = \infty$ resp. von der Ordnung $k^m$, $k^n$ werden, so wird $\boldsymbol{K}''$ von der Ordnung
\[ k^{\frac{mn}{m+n}}. \]

3. Wenn $\varPhi$ eine ganze homogene Function $n$ten Grades mit $n$ Variabeln und reellen Coëfficienten vorstellt, welche so beschaffen ist, daß sie sich in das Product von $n$ linearen Factoren zerlegen läßt, und man bezeichnet die reellen linearen Factoren durch
\[ \boldsymbol{L}, \quad \boldsymbol{L}', \quad \boldsymbol{L}'' \quad \mathrm{etc.} \]
\Pg{27:283}und die reellen Doppelfactoren, welche aus der Vereinigung je zweier imaginären Factoren entstehen, durch
\[ \boldsymbol{M}, \quad \boldsymbol{M}', \quad \boldsymbol{M}'' \]
und unterwirft dann alle diese Factoren, \emph{mit Ausnahme einer einzigen}, Ungleichheitsbedingungen von der Form
\begin{gather*}
a < \boldsymbol{L}^2 < b, \quad a' < \boldsymbol{L}'^2 < b', \quad a'' < \boldsymbol{L}''^2 < b'' \;\; \mathrm{etc.}, \\
c < \boldsymbol{M}' < d, \quad c' < \boldsymbol{M}'' < d' \;\; \mathrm{etc.},
\end{gather*}
wo $a$, $a'\,\EISdots{4}$, $b$, $b'\,\EISdots{4}$, $c$, $c'\,\EISdots{4}$, $d$, $d'\,\EISdots{4}$ beliebige positive Constanten bezeichnen, so ist die Anzahl der Werthe\Sic{45} der Variabeln, für welche der absolute Werth von $\varPhi$ unter der Grenze $k$ liegt, für $k = \infty$ mit $k$ von \emph{derselben} Ordnung des Unendlichen, und das Product $\varrho \EISsum \frac{1}{\varPhi^{1+\varrho}}$ bleibt endlich für $\varrho = 0$.

4. Ist $p$ eine ungerade Primzahl von der Form $4n + 1$, $g$ irgend eine primitive Congruenzwurzel für den $\mathrm{mod.}\,p$, und bezeichnet man durch $a$, $b$, $c$, $d$ resp. die Anzahlen der Glieder in der Reihe doppelter Trigonalzahlen
\[ 2, \; 6, \; 12, \; 20, \; 30, \; \EISdots{4}\; (p - 2)(p - 1), \]
deren Indices von den Formen
\[ 4n, \quad 4n + 1, \quad 4n + 2, \quad 4n + 3 \]
sind, so ist
\[ (a - c)^2 + (b - d)^2 = p. \]

\Closing{Berlin im Febr. 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E11}{20}{Elementare Ableitung einer merkwürdigen Relation zwischen zwei ungleichen\Sic{46} Producten.}{(Von Hrn. Stud. G. \emph{Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~285--288 (\emph{Mathematische Werke}, no.~9)}{Crelle 27 (1844)}{Elementare Ableitung einer merkwürdigen Relation zwischen zwei ungleichen Producten.}%
\EIShyph{german}%
\leavevmode \Pg{27:285}Das fruchtbare Princip, dessen man sich in der Integralrechnung zu bedienen pflegt, um mit Hülfe von Doppel-Integralen die Werthe einfacher bestimmter Integrale zu finden, läßt sich auch mit Erfolg auf die Theorie der Reihen und der unendlichen Producte anwenden. Um Relationen zwischen Reihen oder unendlichen Producten zu erhalten, kann man von unendlichen Doppelreihen oder unendlichen Doppelproducten ausgehen und die Summation oder die Multiplication abwechselnd zuerst nach dem einen und dann nach dem andern Index ausführen. Man gelangt durch dieses Mittel auf ganz elementarem Wege zuweilen zu sehr merkwürdigen Resultaten.

Ein Beispiel statt aller wird genügen, um den Geist dieses Verfahrens anschaulich zu machen.

Es ist bekanntlich für jeden reellen und imaginären Werth von $x$:
\[
\EISprod \left(1 - \frac{x}{\mu}\right) = \tfrac{1}{2}\left(e^{\frac{1}{2}(x\pi i)} + e^{-\frac{1}{2}(x\pi i)}\right),
\]
wenn man die Multiplication auf der linken Seite über alle positiven und negativen \emph{ungeraden} Werthe des Index $\mu$ ausdehnt. Schreibt man in dieser Formel $\frac{z-q}{p}$ statt $x$ und bemerkt, daß
\[
1 - \frac{z-q}{p\mu} = \left(1 + \frac{q}{p\mu}\right)\left(1 - \frac{z}{p\mu+q}\right)
\]
ist, so erhält man
\[
\EISprod \left(1 + \frac{q}{p\mu}\right) \EISprod \left(1 - \frac{z}{p\mu+q}\right) = \tfrac{1}{2}\left(e^{\frac{z-q}{2p}\pi i} + e^{\frac{q-z}{2p}\pi i}\right),
\]
folglich
\[
\EISprod \left(1 - \frac{z}{p\mu+q}\right) = \frac{e^{\frac{z-q}{2p}\pi i} + e^{\frac{q-z}{2p}\pi i}}{e^{-\frac{q\pi i}{2p}} + e^{+\frac{q\pi i}{2p}}}. \tag*{1.}
\]
Man nehme jetzt das unendliche Doppelproduct
\[
\EISprod \left(1 - \frac{z}{\mu \boldsymbol{A} + \mu' \boldsymbol{A}'}\right), \tag*{2.}
\]
in welchem sich die Multiplication über alle positiven und negativen \emph{ungeraden} \Pg{27:286}Werthe der beiden Indices $\mu$ und $\mu'$ erstrecken soll. Die beiden Constanten $\boldsymbol{A}$ und $\boldsymbol{A}'$ können beliebig complex gewählt werden, jedoch mit der Beschränkung, daß der imaginäre Theil \Sic{47}$\frac{\boldsymbol{A}'}{\boldsymbol{A}}$ nicht verschwinden darf. Diese Beschränkung ist nothwendig, weil im entgegengesetzten Falle das unendliche Doppelproduct nicht convergiren würde; wovon man sich leicht überzeugt, wenn man erwägt, daß der analytische Modul des Ausdrucks
\[
\mu \boldsymbol{A} + \mu' \boldsymbol{A}' = \boldsymbol{A}\left(\mu + \mu\Sic{48} \frac{\boldsymbol{A}'}{\boldsymbol{A}}\right)
\]
jeden Grad der Kleinheit erreichen kann, wenn der imaginäre Theil von $\frac{\boldsymbol{A}'}{\boldsymbol{A}}$ verschwindet, oder daß derselbe doch wenigstens einem bestimmten Ausdrucke für unendlich viele Werthe von $\mu$ und $\mu'$ gleich werden kann, im Fall $\frac{\boldsymbol{A}'}{\boldsymbol{A}}$ einen \emph{rationalen} Werth haben sollte; daß dagegen dieser Modul für einen von Null verschiedenen Werth des Quotienten\Sic{49} $\frac{\boldsymbol{A}'}{\boldsymbol{A}}$ einmal immer über einer gewissen von Null verschiedenen Grenze liegt, also ein positives Minimum hat, und ferner auch unter jeder beliebigen größeren Grenze nur für eine endliche Anzahl von Werthen der Indices liegen kann.

Dieses vorausgesetzt, kann man jetzt die Multiplication in dem Producte (2.) nach dem einen Index $\mu$ verrichten, indem man in der Formel (1.) $p = \boldsymbol{A}$, $q = \mu' \boldsymbol{A}'$ setzt. Dadurch geht das unendliche Doppelproduct (2.) in ein einfaches Product über, dessen allgemeiner Factor die Form
\[
\frac{e^{\frac{z - \mu' \boldsymbol{A}'}{2\boldsymbol{A}}\pi i} + e^{\frac{\mu' \boldsymbol{A}' - z}{2\boldsymbol{A}}\pi i}}{e^{-\frac{\mu' \boldsymbol{A}' \pi i}{2\boldsymbol{A}}} + e^{\frac{\mu' \boldsymbol{A}' \pi i}{2\boldsymbol{A}}}}
\]
erhält. In diesem Ausdrucke muß $\mu'$ alle positiven und negativen ungeraden Werthe erhalten; wir wollen daher diejenigen Werthe desselben wirklich mit einander multipliciren, welche entgegengesetzten Werthen des Index entsprechen. Dadurch verwandelt sich der allgemeine Factor in den folgenden:
\[
\frac{1 + \left(e^{\frac{z\pi i}{\boldsymbol{A}}} + e^{-\frac{z\pi i}{\boldsymbol{A}}}\right) e^{\frac{\mu' \boldsymbol{A}' \pi i}{\boldsymbol{A}}} + e^{\frac{2\mu' \boldsymbol{A}' \pi i}{\boldsymbol{A}}}}{\left(1 + e^{\frac{\mu' \boldsymbol{A}' \pi i}{\boldsymbol{A}}}\right)^2},
\]
wo aber $\mu'$ nur positive Werthe bekommen darf. Das unendliche Doppelproduct (2.) findet sich also auf folgende Weise ausgedrückt:
\[
\EISprod \frac{1 + \left(h^2 + \frac{1}{h^2}\right) k^{\mu'} + k^{2\mu'}}{(1 + k^{\mu'})^2}, \tag*{3.}
\]
\Pg{27:287}wo der Kürze wegen $h = e^{\frac{z\pi i}{2\boldsymbol{A}}}$, $k = e^{\frac{\boldsymbol{A}'\pi i}{\boldsymbol{A}}}$ gesetzt ist, und wo das Multiplicationszeichen sich auf alle positiven und ungeraden Werthe von $\mu'$ bezieht.

Geht man nun wieder von dem unendlichen Doppelproducte (2.) aus, verrichtet aber die Multiplication nach dem Index $\mu'$, so wird man, wie es sich auch schon aus dem symmetrischen Verhalten des Products in Beziehung auf die beiden Constanten $\boldsymbol{A}$ und $\boldsymbol{A}'$ schließen läßt, auf ein ganz ähnliches Resultat (3.) geführt; nur mit dem Unterschiede, daß $\boldsymbol{A}$ und $\boldsymbol{A}'$ mit einander vertauscht erscheinen. Wir haben demnach die folgende merkwürdige Relation zwischen zwei unendlichen Producten:
\[ \EISprod\left\{\frac{1+\left(h^2+\frac{1}{h^2}\right)k^{\mu}+k^{2\mu}}{(1+k^{\mu})^2}\right\} = \EISprod\left\{\frac{1+\left(h'^2+\frac{1}{h'^2}\right)k'^{\mu}+k'^{2\mu}}{(1+k'^{\mu})^2}\right\}, \tag*{4.} \]
wo der Kürze wegen
\begin{align*}
h &= e^{\frac{z\pi i}{2\boldsymbol{A}}}, & h' &= e^{\frac{z\pi i}{2\boldsymbol{A}'}},\\
k &= e^{\frac{\boldsymbol{A}'\pi i}{\boldsymbol{A}}}, & k' &= e^{\frac{\boldsymbol{A}\pi i}{\boldsymbol{A}'}}
\end{align*}
gesetzt worden ist, und wo die beiden Multiplicationen links und rechts sich auf alle \emph{positiven ungeraden} Werthe von $\mu$ beziehen.

Man kann auf ähnliche Weise auch von den beiden unendlichen Doppelproducten
\[ z\EISprod\left(1-\frac{z}{\lambda \boldsymbol{A}+\lambda' \boldsymbol{A}'}\right) \quad \mathrm{und} \quad \EISprod\left(1-\frac{z}{\lambda \boldsymbol{A}+\mu \boldsymbol{A}'}\right) \tag*{5.} \]
ausgehen, wo die beiden Indices $\lambda$ und $\lambda'$ alle geraden Zahlen $0$, $\pm 2$, $\pm 4$ etc. repräsentiren, während $\mu$ die Werthe $\pm 1$, $\pm 3$, $\pm 5$ etc. durchläuft; wo jedoch bei dem ersten dieser beiden Producte die Combination $\lambda = 0$, $\lambda' = 0$ ausgeschlossen bleibt. Da die Rechnung der obigen für das Product (2.) sehr ähnlich ist, so wird es genügen, die Resultate hinzuschreiben. Man erhält
\begin{align*}
& \boldsymbol{A}\left(h-\frac{1}{h}\right)\EISprod\left\{\frac{1-\left(h^2+\frac{1}{h^2}\right)k^{\lambda}+k^{2\lambda}}{(1-k^{\lambda})^2}\right\} \tag*{6.}\\
& = \boldsymbol{A}'\left(h'-\frac{1}{h'}\right)\EISprod\left\{\frac{1-\left(h'^2+\frac{1}{h'^2}\right)k'^{\lambda}+k'^{2\lambda}}{(1-k'^{\lambda})^2}\right\},
\end{align*}
\[ \EISprod\left\{\frac{1-\left(h^2+\frac{1}{h^2}\right)k^{\mu}+k^{2\mu}}{(1-k^{\mu})^2}\right\} = \frac{1}{2}\left(h'+\frac{1}{h'}\right)\EISprod\left\{\frac{1+\left(h'^2+\frac{1}{h'^2}\right)k'^{\lambda}+k'^{2\lambda}}{(1+k'^{\lambda})^2}\right\}. \tag*{7.} \]
\Pg{27:288}Die Buchstaben $h$, $h'$, $k$, $k'$ bezeichnen hier genau Dasselbe wie in der Gleichung (4.) und $\lambda$ und $\mu$ erhalten die Werthe
\[ \lambda = 2,\ 4,\ 6\ \mathrm{etc.}; \qquad \mu = 1,\ 3,\ 5\ \mathrm{etc.} \]

Durch einfache Division der in (2. und 5.) aufgestellten Producte erhält man die \emph{elliptischen Functionen}. Die Betrachtung dieser unendlichen Doppelproducte scheint um so wichtiger, weil sich aus ihnen unmittelbar die doppelte Periodicität der elliptischen Functionen, so wie die Werthe der Variabeln ergeben, für welche die letztern verschwinden oder unendlich groß werden, so daß man hier ein vollständiges Bild von dem Gange dieser wichtigen Functionen erhält. Überhaupt scheinen die unendlichen Producte den Character einer Function besser auszusprechen, als jede andere Entwicklung.

Die hier angestellte Untersuchung ist übrigens so elementarer Natur, daß sie sich wohl eignen möchte, den Anfänger in die Theorie der elliptischen Functionen einzuführen.

\Closing{Berlin am 10ten Februar 1844.}

\par\Needspace{20\baselineskip}%
\Paper{E12}{21}{Beweis des Reciprocitätssatzes für die cubischen Reste in der Theorie der aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen.}{(Von Hrn. Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~289--310 (\emph{Mathematische Werke}, no.~10)}{Crelle 27 (1844)}{Beweis des Reciprocitätssatzes für die cubischen Reste in der Theorie der aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen.}%
\EIShyph{german}%
\leavevmode \Pg{27:289}Das Reciprocitätsgesetz für die quadratischen Reste, dessen strenger Beweis trotz der Bemühungen der ausgezeichnetesten Mathematiker früherer Zeit bis auf \emph{Gauß} vergeblich gesucht worden war, ist von dem berühmten Verfasser der \emph{Disquisitiones arithmeticae} auf \emph{sechs} von einander gänzlich verschiedene Arten bewiesen worden. Diese sechs Beweise, von denen jeder ein unschätzbares Kleinod genannt zu werden verdient, und ihre Principien liegen nun als ebenso viele Muster vor, um auf Untersuchungen höherer Art angewendet zu werden. Die Betrachtungen dieses unübertrefflichen und in seiner hohen Genialität so einzig dastehenden Mathematikers sind aber so überaus eigenthümlicher und delicater Natur, daß selbst das bloße Studium derselben nur einer geringen Zahl Bevorzugter vergönnt zu sein scheint, während die weitere Verfolgung und Benutzung seiner Gedanken mit den größten Schwierigkeiten verknüpft ist. Dessenungeachtet lassen sich die in diesen Beweisen niedergelegten Principien ohne Zweifel auch auf schwierigere analoge Untersuchungen anwenden, und dies ist ja eben das unverkennbare Zeichen des Genies, daß es auf den Wegen, welche es einschlägt, nicht allein unfehlbar das vorgesetzte Ziel erreicht, sondern auch zugleich die Mittel zur Besiegung größerer Schwierigkeiten vorbereitet. Indem wir den letzten und merkwürdigsten Beweis des großen Meisters einer aufmerksamen Betrachtung unterwarfen und den Ideengang verfolgten, durch welchen der Verfasser auf denselben geführt worden sein dürfte, bemerkten wir, daß aus einer ähnlichen, aber viel näher liegenden Quelle, eine Reihe sehr allgemeiner Sätze geschöpft werden könne, welche für die Reste der höheren Potenzen dieselbe Stelle ausfüllen, die das bekannte Reciprocitätsgesetz in Beziehung auf die quadratischen Reste einnimmt.

Wir beschränken unsere Untersuchung in der gegenwärtigen Abhandlung auf die cubischen Reste, und werden besonders den schönen Reciprocitätssatz beweisen, welchen Hr. Professor \emph{Jacobi} mitgetheilt hat, von welchem aber, \Pg{27:290}so viel ich weiß, noch Niemand einen Beweis zu geben versucht hat. Da sich demnach hier zum ersten Male allgemeinere Sätze über die Reste der höheren Potenzen und über die Theiler der Ausdrücke höherer Ordnung nicht auf dem Wege der Induction, sondern auf dem der strengen Entwicklung abgeleitet finden, so wagen wir zu hoffen, daß diese Abhandlung für die Zahlentheoretiker von einigem Interesse sein werde.

Die Elementarsätze der Theorie der ganzen \emph{complexen} Zahlen von der Form \[ a + b\varrho, \] wo $\varrho$ eine imaginäre \emph{Cubicwurzel} der Einheit bezeichnet, finden sich zwar noch nirgends aufgezeichnet; indessen glauben wir, wegen der großen Analogie, welche zwischen diesen complexen Zahlen und den gewöhnlich sogenannten complexen Zahlen von der Form \[ a + b\sqrt{(-1)} \] herrscht, diese Sätze, in so weit sie sich auf Theilbarkeit der Zahlen durcheinander, Zerlegbarkeit in einfache Factoren, Theorie der complexen Primzahlen u. s. w. beziehen, hier als bekannt voraussetzen zu dürfen\footnote{Der Mangel eines vollständigen Compendiums der \emph{Zahlentheorie} wird hier recht fühlbar.}. Man vergleiche übrigens die zweite Abhandlung von \emph{Gauß} über die biquadratischen Reste im 7ten Bande der \emph{Commentationes Goettingenses rec.}, so wie die ersten 5 Paragraphen von \emph{Dirichlet's Recherches sur les formes quadratiques à coëfficients et à indéterminées complexes}, im 24sten Bande dieses Journals. Einige weniger einfache Betrachtungen, welche sich speciell auf die Theorie der cubischen Reste beziehen, haben wir in aller Kürze im zweiten Paragraph entwickelt.

\EISrule

\Sec{§.~1.}{§ 1}

Wir schicken unserer Untersuchung die folgenden Hülfssätze voraus.

\Sub{Hülfssätze.}

1. „Wenn $p$ eine ungerade (reelle) Primzahl, $r$ eine imaginäre $p$te Wurzel der Einheit ist, und man hat eine Gleichung von der Form \[ \boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{M}r^{p-2} = 0, \] wo $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} $\boldsymbol{M}$ \emph{rationale} Zahlen sind, so ist nothwendig \[ \boldsymbol{A} = \boldsymbol{B} = \boldsymbol{C} = \EISdots{4} = \boldsymbol{M} = 0.\text{”} \]

\leavevmode \Pg{27:291}Denn fänden diese letzteren Gleichungen nicht statt, so wäre nicht \emph{identisch} für jeden Werth von $x$
\[ \boldsymbol{A} + \boldsymbol{B}x + \boldsymbol{C}x^2 + \EISdots{4} + \boldsymbol{M}x^{p-2} = 0, \]
sondern es wäre $x = r$ eine Wurzel dieser Gleichung. Bezeichnen wir das erste Glied dieser Gleichung durch $\varPhi$, so hätten also die beiden Gleichungen
\[ \varPhi = 0 \quad \mathrm{und} \quad \frac{x^p - 1}{x - 1} = \boldsymbol{X} = 0 \]
wenigstens eine gemeinschaftliche Wurzel. Sucht man auf die gewöhnliche Weise den größten gemeinschaftlichen Theiler $\varPsi$ der beiden Polynome $\varPhi$ und $\boldsymbol{X}$, so müssen, wie aus der Art der Operation selbst erhellt, die Coëfficienten von $\psi\Sic{50}$ nothwendig rational sein. Es hätte also $\boldsymbol{X}$ einen rationalen Theiler $\varPsi$; was ungereimt ist (\emph{Disquisitiones Arithm. Art. 341.}).

2. „Wenn eine ganze Function der $p$ten Wurzeln der Einheit mit ganzen Coëfficienten einer \emph{rationalen} Zahl $\mu$ gleich ist, so ist $\mu$ nothwendig eine \emph{ganze} Zahl.”

Jede ganze Function von der angegebenen Art läßt sich mit Hülfe des \emph{Newton}schen Satzes und der Gleichung $1 + r + r^2 + \EISdots{4} + r^{p-1} = 0$ auf die Form
\[ a + br + cr^2 + \EISdots{4} + mr^{p-2} = \mu \]
bringen, wo $a$, $b$, $c$, \EISdots{4} $m$ \emph{ganze} Zahlen sind; ist nun $\mu$ rational, so schließt man aus
\[ a - \mu + br + cr^2 + \EISdots{4} + mr^{p-2} = 0 \]
nach dem vorigen Satze
\[ a - \mu = 0, \quad b = 0 \quad \mathrm{etc.}: \]
also ist $\mu$ der ganzen Zahl $a$ gleich; was zu beweisen war.

Derselbe Satz läßt sich auch auf complexe Zahlen von der Form $a + b\varrho$ ausdehnen, wenn $\varrho$ eine imaginäre Cubikwurzel der Einheit vorstellt; in folgender Weise.

3. „Wenn eine ganze Function der $p$ten Wurzeln der Einheit mit ganzen complexen Coëfficienten der rationalen complexen Zahl $\mu + \nu\varrho$ gleich ist, und diese Gleichheit für beide Werthe der Cubikwurzel stattfindet, so ist nothwendig $\mu + \nu\varrho$ eine ganze complexe Zahl.”

Denn bringt man die ganze Function auf die Form
\[ a + a'\varrho + (b + b'\varrho)r + (c + c'\varrho)r^2 + \EISdots{4} + (m + m'\varrho)r^{p-2}, \]
wo $a$, $a'$, $b$, $b'$ etc. ganze Zahlen sind, und setzt
\begin{align*}
a + br + cr^2 + \EISdots{4} + mr^{p-2} &= \boldsymbol{U}, \\
a' + b'r + c'r^2 + \EISdots{4} + m'r^{p-2} &= \boldsymbol{V},
\end{align*}
\Pg{27:292}so hat man nach der Annahme,
\[ \boldsymbol{U} + \boldsymbol{V}\varrho = \mu + \nu\varrho, \qquad \boldsymbol{U} + \boldsymbol{V}\varrho^2 = \mu + \nu\varrho^2, \]
also, wenn man addirt und subtrahirt,
\[ 2\boldsymbol{U} - \boldsymbol{V} = 2\mu - \nu, \quad \boldsymbol{V} = \nu, \quad \mathrm{also\ auch} \quad \boldsymbol{U} = \mu; \]
demnach sind, zufolge des vorigen Satzes, $\mu$ und $\nu$ ganze Zahlen.

Sind also $\alpha$ und $\beta$ zwei ganze complexe Zahlen von der Form $a + b\varrho$, und ist ferner $\boldsymbol{W}$ eine ganze Function der $p$ten Wurzeln der Einheit mit ganzen complexen Coëfficienten, so schließt man aus einer Gleichung von der Form
\[ \alpha\boldsymbol{W} = \beta, \]
wenn sie unabhängig von der Wahl der Cubikwurzel $\varrho$ gilt, daß nothwendig $\beta$ durch $\alpha$ \emph{theilbar} sein muß. Dieser Satz läßt sich auch wie folgt aussprechen.

4. „Wenn der Werth einer ganzen Function der $p$ten Wurzeln der Einheit, deren Coëfficienten ganze complexe Zahlen und sämmtlich durch die ganze complexe Zahl $\alpha$ theilbar sind, der ganzen complexen Zahl $\beta$ gleich ist, so findet die Congruenz
\[ \beta \equiv 0 \;(\mathrm{mod.}\,\alpha) \text{ Statt.”} \]

Die Anwendung dieses Satzes ist für das Folgende von besonderer Wichtigkeit.

Außer diesen einfachen Sätzen bedürfen wir noch der folgenden beiden.

5. „Wenn $p$ eine reelle ungerade Primzahl vorstellt, so ist für jede \emph{nicht} durch $p - 1$ theilbare Zahl $m$ die Summe der Potenzen
\[ \EISsum_{\sigma=1}^{\sigma=p-1} \sigma^m \equiv 0 \;(\mathrm{mod.}\,p); \]
dagegen ist dieselbe Summe $\equiv -1 \;(\mathrm{mod.}\,p)$, wenn $m$ durch $p - 1$ theilbar ist.”

Die zweite Behauptung ist durch sich selbst klar, weil man für alle Werthe von $\sigma$, auf welche die Summation sich bezieht, $\sigma^{p-1} \equiv 1 \;(\mathrm{mod.}\,p)$ hat, folglich auch für jede ganze Zahl $\mu$, $\sigma^{\mu(p-1)} \equiv 1$, mithin
\[ \EISsum_{\sigma=1}^{\sigma=p-1} \sigma^{\mu(p-1)} \equiv p - 1 \equiv -1 \;(\mathrm{mod.}\,p) \text{ ist.} \]

Wenn aber $m$ nicht durch $p - 1$ theilbar ist, so bezeichne man durch $g$ irgend eine primitive Congruenzwurzel für den $\mathrm{mod.}\,p$, und durch $\boldsymbol{T}$ den Werth der in Rede stehenden Summe; dann ist offenbar, wegen $\sigma \equiv g^{\mathrm{Ind.}\,\sigma}$,
\[ \boldsymbol{T} \equiv \EISsum_{\sigma=1}^{\sigma=p-1} g^{m\,\mathrm{Ind.}\,\sigma} \quad (\mathrm{mod.}\,p). \]
\Pg{27:293}$\mathrm{Ind.}\,\sigma$ durchläuft, wenn auch in anderer Ordnung, die Werthe
\[ 0,\quad 1,\quad 2,\quad 3,\quad \EISdots{4}\; p-2; \]
also hat man
\[ \EISsum_{\sigma=1}^{\sigma=p-1} g^{m\,\mathrm{Ind.}\,\sigma} = \EISsum_{k=0}^{k=p-2} g^{mk} = \frac{1-g^{m(p-1)}}{1-g^m}; \]
folglich ist
\begin{gather*}
\boldsymbol{T} \equiv \frac{1-g^{m(p-1)}}{1-g^m} \;(\mathrm{mod.}\,p) \quad \mathrm{und} \\
(1-g^m)\boldsymbol{T} \equiv 1-g^{m(p-1)} \;(\mathrm{mod.}\,p).
\end{gather*}

Die rechte Seite dieser Congruenz ist durch $p$ theilbar, wegen $g^{m(p-1)} \equiv 1$ $(\mathrm{mod.}\,p)$. Da nun $m$ nicht durch $p-1$, also $1-g^m$ nicht durch $p$ theilbar ist, so ist nothwendig
\[ \boldsymbol{T} \equiv 0 \;(\mathrm{mod.}\,p). \]
Namentlich ist also für jede ganze Zahl $m$, von 1 bis $p-2$:
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^m \equiv -(p-1)^m \equiv (-1)^{m+1} \;(\mathrm{mod.}\,p). \]

6. „Sind $m$ und $n$ zwei ganze Zahlen $<p-1$ und $>0$, so ist die Summe
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^m(\sigma+1)^n \equiv 0 \;(\mathrm{mod.}\,p), \]
wenn $m+n<p-1$ ist; dagegen
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^m(\sigma+1)^n \equiv -\frac{n!}{(m+n-p+1)!(p-1-m)!} \;(\mathrm{mod.}\,p), \]
wenn $m+n=p-1$ oder $m+n>p-1$ ist.”

Entwickelt man das allgemeine Glied der Reihe nach dem binomischen Lehrsatze und setzt
\[ \sigma^m(\sigma+1)^n = \sigma^{m+n} + n_1\sigma^{m+n-1} + n_2\sigma^{m+n-2} + \mathrm{etc.}, \]
wo
\begin{gather*}
n_1,\quad n_2 \text{ etc. die Binomialcoëfficienten} \\
n,\quad \tfrac{1}{2}(n(n-1)) \text{ vorstellen,}
\end{gather*}
so erhält man die Doppelreihe
\[ \EISsum_{\sigma=1}^{\sigma=p-2}\;\EISsum_{\tau=0}^{\tau=n} n_\tau\,\sigma^{m+n-\tau}. \]

In dieser Doppelreihe wollen wir zuerst die Summation betrachten, welche sich auf $\sigma$ bezieht. Wenn $m+n<p-1$ ist, so sind alle Exponenten $m+n-\tau<p-1$, aber $>0$; folglich hat man in diesem Falle nach dem \Pg{27:294}5ten Hülfssatze für jeden stehenden Werth von $\tau$:
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^{m+n-\tau} \equiv -(p-1)^{m+n-\tau} \;(\mathrm{mod}\,p). \]
Ist dagegen $m+n \geqq p-1$, so existirt ein und nur ein Werth von $\tau$, für welchen $m+n-\tau$ durch $p-1$ theilbar ist, nemlich der Werth $m+n-p+1$. Für diesen besondern Werth von $\tau$ muß also die obige Congruenz, welche für die übrigen Werthe von $\tau$ auch in diesem zweiten Falle richtig bleibt, durch die folgende ersetzt werden:
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^{m+n-\tau} \equiv -(p-1)^{m+n-\tau}-1 \;(\mathrm{mod.}\,p). \]
Es geht daher der Werth unserer Doppelreihe nach Abwerfung der Vielfachen von $p$ in
\[ -\EISsum_{\tau=0}^{\tau=n} n_\tau (p-1)^{m+n-\tau} \]
oder in
\[ -\EISsum_{\tau=0}^{\tau=n} n_\tau (p-1)^{m+n-\tau} - n_{m+n-p+1} \]
über, je nachdem $m+n<p-1$ oder $m+n \geqq p-1$ ist.

Nun ist wieder nach dem binomischen Lehrsatze:
\[ \EISsum_{\tau=0}^{\tau=n} n_\tau (p-1)^{m+n-\tau} = (p-1)^m p^n, \]
also durch $p$ theilbar. Die Reihe, um deren Werth es sich handelt, wird daher je nach den beiden Fällen
\[ \equiv 0 \quad \mathrm{oder} \quad \equiv -n_{m+n-p+1}, \quad \text{w. z. b. w.} \]

\Sec{§.~2.}{§ 2}

Für jede gegebene ganze complexe Zahl $a+b\varrho = l$, als Modul, kann man die Gesammtheit aller ganzen complexen Zahlen in Partialreihen theilen: nach dem Princip, daß man je zwei complexe Zahlen in dieselbe Reihe aufnimmt; oder in verschiedene Reihen, je nachdem ihre Differenz durch den Modul $l$ theilbar ist, oder nicht. Wählt man aus jeder dieser Partialreihen nach Belieben ein Glied, so erhält man ein \emph{vollständiges Restensystem} für den $\mathrm{mod.}\,l$. Die \emph{Anzahl} der Glieder eines solchen Restensystems ist immer gleich der Norm des Moduls $= \boldsymbol{N}(l) = (a+b\varrho)(a+b\varrho^2) = a^2-ab+b^2 = p$; wie sich leicht durch Betrachtungen zeigen läßt, denen ähnlich, welche \emph{Gauß} und \emph{Dirichlet} bei den complexen Zahlen von der Form $a+b\sqrt{-1}$ angewandt haben.

Nehmen wir an, $l$ sei eine von $1-\varrho$ und $1-\varrho^2$ verschiedene \emph{complexe Primzahl} und
\Pg{27:295}%
\[ \boldsymbol{R}_1, \quad \boldsymbol{R}_2, \quad \EISdots{4} \quad \boldsymbol{R}_{p-1} \tag*{1.} \]
ein vollständiges Restensystem für den Modul $l$, mit \emph{Ausschluß} des durch den Modul theilbaren Gliedes. Multiplicirt man sämmtliche Glieder dieses Restensystems mit einer nicht durch $l$ theilbaren ganzen complexen Zahl $\boldsymbol{A}$, so werden die Vielfachen
\[ \boldsymbol{A}\boldsymbol{R}_1, \quad \boldsymbol{A}\boldsymbol{R}_2, \quad \EISdots{4} \quad \boldsymbol{A}\boldsymbol{R}_{p-1} \]
wieder ein Restensystem von derselben Art wie das Restensystem (1.) bilden, und jedes dieser Vielfachen wird in (1.) sein entsprechendes Glied finden, welches ihm congruent ist. Man erhält daher, multiplicando,
\[ \boldsymbol{A}^{p-1}\boldsymbol{R}_1\boldsymbol{R}_2\EISdots{4}\boldsymbol{R}_{p-1} \equiv \boldsymbol{R}_1\boldsymbol{R}_2\EISdots{4}\boldsymbol{R}_{p-1} \;(\mathrm{mod.}\,l); \]
folglich, da das Product
\[ \boldsymbol{R}_1\boldsymbol{R}_2 \;\EISdots{4}\; \boldsymbol{R}_{p-1} \]
nicht durch $l$ theilbar ist,
\[ \boldsymbol{A}^{p-1} \equiv 1 \;(\mathrm{mod.}\,l). \tag*{2.} \]

Die Function $\boldsymbol{A}^{p-1} - 1$, welche also für jeden nicht durch $l$ theilbaren Werth von $\boldsymbol{A}$ durch $l$ theilbar ist, zerlegt sich in das Product von drei Ausdrücken
\[ (\boldsymbol{A}^{\frac{1}{3}(p-1)} - 1)(\boldsymbol{A}^{\frac{1}{3}(p-1)} - \varrho)(\boldsymbol{A}^{\frac{1}{3}(p-1)} - \varrho^2). \tag*{3.} \]

Von diesen drei Ausdrücken können nie zwei zugleich für denselben Werth von $\boldsymbol{A}$ durch $l$ theilbar sein, weil sonst auch die Differenzen $1 - \varrho$, $1 - \varrho^2$ oder $\varrho - \varrho^2$ durch $l$ theilbar sein müßten, was nicht sein kann, da $l$ von $1 - \varrho$ und $1 - \varrho^2$ verschieden ist. Auch kann keiner dieser drei Ausdrücke für mehr als $\frac{1}{3}(p - 1)$ incongruente Werthe von $\boldsymbol{A}$ durch $l$ theilbar werden. Setzt man also in das Product (3.) nach und nach statt $\boldsymbol{A}$ alle Glieder des Restensystems (1.), so wird jeder der drei Factoren \emph{genau} für $\frac{1}{3}(p - 1)$ Werthe von $\boldsymbol{A}$ durch $l$ theilbar werden. Auf diese Weise theilen sich alle Glieder $\boldsymbol{R}$ des Restensystems (1.) in \emph{drei} getrennte Classen. Für die Glieder der ersten Classe wird $\boldsymbol{R}^{\frac{1}{3}(p-1)} \equiv 1 \;(\mathrm{mod.}\,l)$; für die der zweiten $\boldsymbol{R}^{\frac{1}{3}(p-1)} \equiv \varrho \;(\mathrm{mod.}\,l)$, und für die Glieder der dritten Classe $\boldsymbol{R}^{\frac{1}{3}(p-1)} \equiv \varrho^2 \;(\mathrm{mod.}\,l)$; und jede Classe enthält genau $\frac{1}{3}(p - 1)$ Glieder. Dieselbe Classification dehnt sich über alle möglichen ganzen complexen Zahlen aus, in der Art, daß je zwei ganze complexe Zahlen in dieselbe oder in verschiedene Classen gehören, je nachdem sie nach dem Modul $l$ congruent sind, oder nicht.

Wir bezeichnen durch das Symbol
\[ \left[\frac{\boldsymbol{A}}{l}\right] \]
resp. eine der drei complexen Einheiten
\Pg{27:296}%
\[ 1, \quad \varrho \quad \mathrm{oder} \quad \varrho^2, \]
je nachdem man für die complexe Zahl $\boldsymbol{A}$
\[ \boldsymbol{A}^{\frac{1}{3}(p-)}\Sic{51} \equiv 1 \quad \mathrm{oder} \quad \equiv \varrho \quad \mathrm{oder} \quad \equiv \varrho^2 \;(\mathrm{mod.}\,l) \]
hat, während $l$, wie immer, eine complexe Primzahl und $p$ ihre Norm bezeichnet.

Man hat dann in allen Fällen
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \left[\frac{\boldsymbol{A}}{l}\right] \;(\mathrm{mod.}\,l). \tag*{4.} \]
Der \emph{cubische Character} der Zahl $\boldsymbol{A}$ in Beziehung auf den Modul ist derjenige Exponent $k$ von $\varrho$, für welchen
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \varrho^k \;(\mathrm{mod.}\,l) \;\; \mathrm{ist}. \]

Cubische Charactere, welche sich durch Vielfache der Zahl 3 von einander unterscheiden, sind demnach als aequivalent zu betrachten. Die Zahl $\boldsymbol{A}$ erhält den cubischen Character 0, 1 oder 2 in Beziehung auf den Modul $l$, je nachdem sie in die erste, zweite oder dritte der oben bezeichneten Classen gehört, oder, was dasselbe ist, je nachdem
\[ \left[\frac{\boldsymbol{A}}{l}\right] = 1 \quad \mathrm{oder} \quad = \varrho \quad \mathrm{oder} \quad = \varrho^2 \;\; \mathrm{ist}. \]

In Bezug auf die eben eingeführte Bezeichnung ergeben sich unmittelbar die folgenden einfachen Sätze.

„Wenn $\boldsymbol{A} \equiv \boldsymbol{A}' \;(\mathrm{mod.}\,l)$, so hat man
\[ \left[\frac{\boldsymbol{A}}{l}\right] = \left[\frac{\boldsymbol{A}'}{l}\right]. \text{”} \tag*{5.} \]
Denn aus der Annahme $\boldsymbol{A} \equiv \boldsymbol{A}'$ folgt sogleich $\boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \boldsymbol{A}'^{\frac{1}{3}(p-1)}$.

„Alle Werthe von $\boldsymbol{A}$, für welche $\left[\frac{\boldsymbol{A}}{l}\right]$ denselben Werth erhält, sind in $\frac{1}{3}(p-1)$ linearen Formen enthalten.”

„Wenn $\left[\frac{\boldsymbol{A}}{l}\right] = 1$ ist, so ist $\boldsymbol{A}$ \emph{cubischer Rest} für den Modul $l$; und ist umgekehrt $\boldsymbol{A}$ cubischer Rest zu $l$, so hat man nothwendig $\left[\frac{\boldsymbol{A}}{l}\right] = 1$.”

Die zweite Behauptung ist am leichtesten zu beweisen; denn wenn $\boldsymbol{A}$ cubischer Rest zu $l$ ist, so hat man eine Congruenz von der Form
\[ \boldsymbol{A} \equiv z^3 \;(\mathrm{mod.}\,l), \]
wo $z$ eine ganze complexe Zahl ist. Hieraus folgt, wenn man beide Theile zur Potenz $\frac{1}{3}(p-1)$ erhebt,
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv z^{p-1} \equiv 1 \;(\mathrm{mod.}\,l), \]
also $\left[\frac{\boldsymbol{A}}{l}\right] = 1$. Der umgekehrte Satz ergiebt sich, wenn man bedenkt, daß \Pg{27:297}die Anzahl der Glieder in dem Restensysteme (1.), welche cubische Reste für den mod. $l$ sein können, genau $\frac{1}{3}(p-1)$ beträgt. In der That: da je drei associirte complexe Zahlen, wie
\[ \boldsymbol{R}, \quad \varrho\boldsymbol{R}, \quad \varrho^{2}\boldsymbol{R}, \]
incongruent sind, aber zum Cubus erhoben dasselbe Resultat geben, und da umgekehrt aus $\boldsymbol{R}^{3} \equiv \boldsymbol{A}^{3}$ immer nothwendig folgt, entweder $\boldsymbol{A} \equiv \boldsymbol{R}$ oder $\boldsymbol{A} \equiv \varrho\boldsymbol{R}$ oder $\boldsymbol{A} \equiv \varrho^{2}\boldsymbol{R}$, so sieht man, daß die Anzahl der nicht congruenten cubischen Reste sich genau auf den dritten Theil der überhaupt incongruenten (und nicht durch den Modul theilbaren) complexen Zahlen reducirt. Nun ist bereits bewiesen worden, daß für alle cubischen Reste die Gleichung $\left[\frac{\boldsymbol{R}}{l}\right] = 1$ Statt findet: wäre daher auch noch für einen nicht cubischen Rest diese Gleichung erfüllt, so würde es mehr als $\frac{1}{3}(p-1)$ Wurzeln der Congruenz
\[ \boldsymbol{R}^{\frac{1}{3}(p-1)} \equiv 1 \;(\mathrm{mod.}\,l) \]
geben; was nicht möglich ist.

„Die Congruenz und die Gleichung
\[ z^{3} \equiv \boldsymbol{A} \;(\mathrm{mod.}\,l), \quad \left[\frac{\boldsymbol{A}}{l}\right] = 1 \tag*{6.} \]
bedingen sich also gegenseitig.”

„Der cubische Character eines Products ist (abgesehen von Vielfachen der Zahl 3) gleich der Summe der cubischen Charactere der einzelnen Factoren.”

In der That, aus
\begin{gather*}
(\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\EISdots{4})^{\frac{1}{3}(p-1)} = \boldsymbol{A}^{\frac{1}{3}(p-1)}\pdot\boldsymbol{B}^{\frac{1}{3}(p-1)}\pdot\boldsymbol{C}^{\frac{1}{3}(p-1)}\EISdots{4} \quad \mathrm{und} \\
(\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\EISdots{4})^{\frac{1}{3}(p-1)} \equiv \left[\frac{\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\EISdots{4}}{l}\right], \quad \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \left[\frac{\boldsymbol{A}}{l}\right] \;\mathrm{etc.}\;(\mathrm{mod.}\,l)
\end{gather*}
folgt sogleich
\[ \left[\frac{\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\EISdots{4}}{l}\right] = \left[\frac{\boldsymbol{A}}{l}\right]\left[\frac{\boldsymbol{B}}{l}\right]\left[\frac{\boldsymbol{C}}{l}\right]\EISdots{4}; \tag*{7.} \]
worin der Beweis des Satzes liegt.

Kennt man also erst die cubischen Charactere aller complexen \emph{Primzahlen,} so kann man den cubischen Character jeder beliebigen ganzen complexen Zahl leicht finden.

Einige specielle Fälle, welche bei der Operation mit diesen symbolischen Ausdrücken häufig vorkommen, sind die folgenden:
\begin{gather*}
\left[\frac{\boldsymbol{A}^{2}}{l}\right] = \left[\frac{\boldsymbol{A}}{l}\right]^{2} = \frac{1}{\left[\frac{\boldsymbol{A}}{l}\right]}, \\
\left[\frac{\boldsymbol{A}^{3m+n}}{l}\right] = \left[\frac{\boldsymbol{A}^{n}}{l}\right] = \left[\frac{\boldsymbol{A}}{l}\right]^{n}.
\end{gather*}

\leavevmode \Pg{27:298}„Wenn der Modul $l$ \emph{reell}, also einer reellen Primzahl von der Form $3n + 2$ gleich ist, und $\boldsymbol{A}$ ebenfalls \emph{reell} ist, so ist immer $\left[\frac{\boldsymbol{A}}{l}\right] = 1$.”

In diesem Falle hat man $\boldsymbol{N}(l) = l^2$; von der andern Seite läßt sich die Potenz $\boldsymbol{A}^{\frac{1}{3}(l^2-1)}$ so schreiben: $(\boldsymbol{A}^{\frac{1}{3}(l+1)})^{l-1}$; also hat man, weil $\boldsymbol{A}$ reell und $\frac{1}{3}(l+1)$ eine ganze Zahl ist, nach dem \emph{Fermat}schen Satze, $\boldsymbol{A}^{\frac{1}{3}(l^2-1)} \equiv 1 \;(\mathrm{mod.}\,l)$.

„Wenn $a + b\varrho$ irgend eine ganze complexe Zahl und $\alpha + \beta\varrho$ eine nicht in $a + b\varrho$ aufgehende complexe Primzahl ist, so findet die Relation
\[ \left[\frac{a+b\varrho}{\alpha+\beta\varrho}\right] = \left[\frac{a+b\varrho^2}{\alpha+\beta\varrho^2}\right]^2 = \left[\frac{(a+b\varrho^2)^2}{\alpha+\beta\varrho^2}\right] \tag*{8.} \]
Statt.” Denn bezeichnet man durch $p$ die gemeinschaftliche Norm der beiden complexen Primzahlen $\alpha + \beta\varrho$ und $\alpha + \beta\varrho^2$, so ergiebt sich
\begin{align*}
\left[\frac{a+b\varrho}{\alpha+\beta\varrho}\right] = \varrho^k &\equiv (a+b\varrho)^{\frac{1}{3}(p-1)} \;(\mathrm{mod.}\,\alpha+\beta\varrho)\\
&= (a+b\varrho)^{\frac{1}{3}(p-1)} + (m+n\varrho)(\alpha+\beta\varrho),
\end{align*}
folglich auch, wenn man $\varrho$ mit $\varrho^2$ vertauscht,
\begin{align*}
\varrho^{2k} &= (a+b\varrho^2)^{\frac{1}{3}(p-1)} + (m+n\varrho^2)(\alpha+\beta\varrho^2), \quad \mathrm{also}\\
\varrho^{2k} &\equiv (a+b\varrho^2)^{\frac{1}{3}(p-1)} \;(\mathrm{mod.}\,\alpha+\beta\varrho^2),\\
\varrho^{k} &\equiv (a+b\varrho^2)^{\frac{2}{3}(p-1)} \;(\mathrm{mod.}\,\alpha+\beta\varrho^2),
\end{align*}
folglich u. s. w.

Einen Satz, welcher zwar für das Folgende nicht nothwendig ist, wollen wir seiner Merkwürdigkeit wegen nicht übergehen.

„Bringt man die Glieder des Restensystems (1.) in folgende Ordnung:
\[ \begin{array}{c|c|c}
\mathrm{I.} & \mathrm{II.} & \mathrm{III.} \\
\boldsymbol{R}_1 & \varrho \boldsymbol{R}_1 & \varrho^2 \boldsymbol{R}_1 \\
\boldsymbol{R}_2 & \varrho \boldsymbol{R}_2 & \varrho^2 \boldsymbol{R}_2 \\
\boldsymbol{R}_3 & \varrho \boldsymbol{R}_3 & \varrho^2 \boldsymbol{R}_3 \\
\vdots & \vdots & \vdots \\
\boldsymbol{R}_{\frac{1}{3}(p-1)} & \varrho \boldsymbol{R}_{\frac{1}{3}(p-1)} & \varrho^2 \boldsymbol{R}_{\frac{1}{3}(p-1)},
\end{array} \Sic{52}\]
und bezeichnet durch $\alpha$, $\beta$, $\gamma$ resp. die Anzahlen der Glieder der Reihe
\[ \boldsymbol{A}\boldsymbol{R}_1, \quad \boldsymbol{A}\boldsymbol{R}_2, \quad \boldsymbol{A}\boldsymbol{R}_3, \quad \EISdots{4} \quad \boldsymbol{A}\boldsymbol{R}_{\frac{1}{3}(p-1)}, \]
welche ihre congruenten Zahlen in (I.), (II), (III.) haben, so ist
\[ \left[\frac{\boldsymbol{A}}{l}\right] = \varrho^{\beta+2\gamma}.\text{”} \tag*{10.} \]

\leavevmode \Pg{27:299}Um sich von der Möglichkeit einer solchen Anordnung zu überzeugen, nehme man irgend ein Glied $\boldsymbol{R}_1$ aus (1.) und bilde die associirten $\varrho\boldsymbol{R}_1$, $\varrho^2\boldsymbol{R}_1$. Diese werden offenbar unter einander und zu $\boldsymbol{R}_1$ incongruent sein, also beide ihr entsprechendes, von $\boldsymbol{R}_1$ verschiedenes Glied in (1.) finden. Nachdem man diese drei Glieder aus (1.) gestrichen hat, nehme man irgend ein Glied von den übrig bleibenden $\boldsymbol{R}_2$ und bilde die Reste von $\varrho\boldsymbol{R}_2$, $\varrho^2\boldsymbol{R}_2$; die so erhaltenen drei neuen Glieder werden unter einander und von den vorigen drei verschieden sein. Nachdem man sie gestrichen hat, wähle man unter den übrig bleibenden $\boldsymbol{R}_3$, und bilde die Reste von $\varrho\boldsymbol{R}_3$ und $\varrho^2\boldsymbol{R}_3$; die drei neuen Glieder werden unter einander und von allen vorigen verschieden sein. Fährt man auf diese Weise fort, so wird man endlich das Restensystem (1.) vollständig erschöpft haben.

Die Vielfachen $\boldsymbol{A}\boldsymbol{R}_1$, $\boldsymbol{A}\boldsymbol{R}_2$ etc. $\boldsymbol{A}\boldsymbol{R}^{\frac{1}{3}(p-1)}\Sic{53}$ sind alle nach dem mod. $l$ incongruent; ich behaupte aber auch, daß nie zwei derselben ihren Rest in derselben Horizontalreihe des Restensystems (9.) haben können; denn wäre dies der Fall, so müßte eine Congruenz von der Form $\boldsymbol{A}\boldsymbol{R}_\mu \equiv \varrho^k\boldsymbol{A}\boldsymbol{R}_\nu$ Statt finden, während $k$ nicht durch 3 theilbar ist und $\mu$ und $\nu$ verschieden sind und in der Reihe von 1 bis $\frac{1}{3}(p-1)$ liegen. Hieraus würde aber folgen, da $\boldsymbol{A}$ nicht durch $l$ theilbar ist: $\boldsymbol{R}_\mu \equiv \varrho^k\boldsymbol{R}_\nu \;(\mathrm{mod.}\,l)$; was der Natur des Restensystems (9.) widerstreitet. Jene Vielfachen von $\boldsymbol{A}$ theilen sich demnach in drei Gruppen, je nachdem ihre Reste von der Form
\[ \boldsymbol{R}_\lambda, \quad \boldsymbol{R}_{\lambda'}, \quad \boldsymbol{R}_{\lambda''}, \quad \EISdots{4}, \]
oder von der Form
\[ \varrho\boldsymbol{R}_\mu, \quad \varrho\boldsymbol{R}_{\mu'}, \quad \varrho\boldsymbol{R}_{\mu''}, \quad \EISdots{4}, \]
oder endlich von der Form
\[ \varrho^2\boldsymbol{R}_\nu, \quad \varrho^2\boldsymbol{R}_{\nu'}, \quad \varrho^2\boldsymbol{R}_{\nu''}, \quad \EISdots{4} \]
sind; so jedoch, daß alle die Zahlen
\[ \boldsymbol{R}_\lambda, \ \boldsymbol{R}_{\lambda'}, \ \boldsymbol{R}_{\lambda''}, \ \EISdots{4}, \quad \boldsymbol{R}_\mu, \ \boldsymbol{R}_{\mu'}, \ \boldsymbol{R}_{\mu''}, \ \EISdots{4}, \quad \boldsymbol{R}_\nu, \ \boldsymbol{R}_{\nu'}, \ \boldsymbol{R}_{\nu''}, \ \EISdots{4} \]
zusammengenommen wieder die vollständige Reihe
\[ \boldsymbol{R}_1, \quad \boldsymbol{R}_2, \quad \boldsymbol{R}_3, \quad \EISdots{4} \quad \boldsymbol{R}_{\frac{1}{3}(p-1)} \]
bilden. Hieraus folgt, da die Anzahlen der in diesen Gruppen enthaltenen Glieder resp. durch $\alpha$, $\beta$, $\gamma$ bezeichnet worden sind:
\[ \boldsymbol{A}^{\frac{1}{3}\,p-1)}\boldsymbol{R}_1\boldsymbol{R}_2\boldsymbol{R}_3 \;\EISdots{4}\; \boldsymbol{R}_{\frac{1}{3}(p-1)} \equiv \varrho^{\beta+2\gamma}\boldsymbol{R}_1\boldsymbol{R}_2\boldsymbol{R}_3 \;\EISdots{4}\; \boldsymbol{R}_{\frac{1}{3}(p-1)}, \]
folglich, da das Product
\[ \boldsymbol{R}_1\boldsymbol{R}_2\boldsymbol{R}_3 \;\EISdots{4}\; \boldsymbol{R}_{\frac{1}{3}(p-1)} \]
\Pg{27:300}nicht durch den Modul $l$ theilbar ist,
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \varrho^{\beta+2\gamma} \;(\mathrm{mod.}\,l); \]
was zu beweisen war.

\Sec{§.~3.}{§ 3}

Wir beziehen uns jetzt auf einige Formeln, die in einer früheren Abhandlung („\emph{Beiträge zur Kreistheilung}”) bewiesen wurden. Wenn $p$ eine reelle Primzahl ist, $\omega$ und $r$ primitive $p-1$te und $p$te Wurzeln der Einheit vorstellen, Ind. $k$ für eine zur Primzahl $p$ gehörige primitive Congruenzwurzel $g$ diejenige Zahl $\mu$ bezeichnet, welche der Congruenz $g^{\mu} \equiv k \;(\mathrm{mod.}\,p)$ genügt, und man setzt, ganz wie in der citirten Abhandlung,
\begin{gather*}
\varphi(\alpha, \beta) = \EISsum_{k=1}^{k=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k}\, r^{\beta k} \quad \mathrm{und} \tag*{1.} \\
\boldsymbol{S}[\alpha, \beta] = \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)}, \tag*{2.}
\end{gather*}
so wurde gefunden:
\begin{gather*}
\varphi(\alpha, \beta) = \omega^{-\alpha\,\mathrm{Ind.}\,\beta}\, \varphi(\alpha, 1) \quad \mathrm{und} \tag*{3.} \\
\frac{\varphi(\alpha, 1)\,\varphi(\beta, 1)}{\varphi(\alpha+\beta, 1)} = \boldsymbol{S}[\alpha, \beta], \tag*{4.}
\end{gather*}
wenn keine der drei Zahlen $\alpha$, $\beta$ und $\alpha+\beta$ durch $p-1$ theilbar ist; ferner
\[ \boldsymbol{S}[\alpha, \beta]\, \boldsymbol{S}[-\alpha, -\beta] = p; \tag*{5.} \]
und endlich, wenn $\alpha$ ein Theiler von $p-1$ und $p-1 = m\alpha$ ist,
\[ \varphi(\alpha, 1)^{m} = (-1)^{\alpha} p\, \boldsymbol{S}[\alpha, \alpha]\, \boldsymbol{S}[\alpha, 2\alpha] \EISdots{4} \boldsymbol{S}[\alpha, (m-2)\alpha]. \tag*{6.} \]

Die Beweise, welche von diesen Formeln gegeben wurden, waren höchst einfach und setzten nichts aus der Kreistheilung selbst als bekannt voraus. Sie gründeten sich nur auf das Princip, daß für jede, nicht durch $p$ theilbare Zahl $m$ die Reste der Vielfachen
\[ m, \quad 2m, \quad 3m, \quad \EISdots{4}\, (p-1)m \]
die Reihe
\[ 1, \quad 2, \quad 3, \quad \EISdots{4}\, p-1 \]
reproduciren, und darauf, daß man in einer Doppelreihe die Ordnung der Summationen umkehren darf.

Wendet man diese Formeln auf den speciellen Fall an, in welchem $p$ eine Primzahl von der Form $3n+1$, und $\alpha = \frac{1}{3}(p-1)$ ist, so erhält man, weil jetzt $\alpha$ gerade ist und die Potenz $\omega^{\frac{1}{3}(p-1)}$ durch die imaginäre Cubikwurzel $\varrho$ ersetzt werden kann, aus der Formel (6.):
\[ \left(\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k}\, r^{k}\right)^{3} = p \EISsum_{\sigma=1}^{\sigma=p-2} \varrho^{\mathrm{Ind.}\,\sigma + \mathrm{Ind.}\,(\sigma+1)} = p(\mu+\nu\varrho), \tag*{7.} \]
\Pg{27:301}und ebenso, wenn man $\varrho^2$ statt $\varrho$ setzt,
\[
\left(\EISsum_{k=1}^{k=p-1}\varrho^{2\,\mathrm{Ind.}\,k}\,r^k\right)^3 = p\EISsum_{\sigma=1}^{\sigma=p-2}\varrho^{2(\mathrm{Ind.}\,\sigma+\mathrm{Ind.}\,(\sigma+1))} = p(\mu+\nu\varrho^2); \tag*{8.}
\]
wo $\mu$ und $\nu$ reelle Zahlen sind.

Aus (5.) ergiebt sich ferner für diesen Fall
\[
(\mu+\nu\varrho)(\mu+\nu\varrho^2) = p \tag*{9.}
\]
und aus (3.)
\[
\EISsum_{k=1}^{k=p-1}\varrho^{\mathrm{Ind.}\,k}\,r^{\beta k} = \varrho^{2\,\mathrm{Ind.}\,\beta}\EISsum_{k=1}^{k=p-2}\Sic{54}\varrho^{\mathrm{Ind.}\,k}\,r^k. \tag*{10.}
\]

Ich behaupte jetzt, daß die ganzen Zahlen $\mu$ und $\nu$, wie sie sich aus
\[
\EISsum_{\sigma=1}^{\sigma=p-2}\varrho^{\mathrm{Ind.}\,\sigma+\mathrm{Ind.}\,(\sigma+1)} = \mu+\nu\varrho
\]
berechnen lassen, immer den beiden Congruenzen
\[
\mu\equiv 2\;(\mathrm{mod.}\,3), \qquad \nu\equiv 0\;(\mathrm{mod.}\,3). \tag*{11.}
\]
genügen. Entwickelt man in der That nach dem polynomischen Lehrsatze den Cubus der Reihe
\[
\EISsum\varrho^{\mathrm{Ind.}\,k}\,r^k,
\]
welcher $=p(\mu+\nu\varrho)$ ist, und sondert von der ganzen Entwicklung die Cuben der einzelnen Glieder der Reihe ab, nämlich
\[
r^3,\quad r^6,\quad r^9,\quad \EISdots{4}\quad r^{3(p-1)},
\]
so werden die Coëfficienten aller übrig bleibenden Glieder durch 3 theilbar sein, und die Summe dieser übrig bleibenden Glieder wird die Form $3\boldsymbol{W}$ haben, wo $\boldsymbol{W}$ eine ganze Function der $p$ten Wurzeln der Einheit mit ganzen complexen Coëfficienten ist. Da nun
\[
r^3+r^6+r^9+\EISdots{4}+r^{3(p-1)} = -1
\]
ist, so hat man
\[
3\boldsymbol{W} = p\mu+1+p\nu\varrho,
\]
folglich nach dem \emph{vierten Hülfssatze} (§.~1.),
\[
p\mu+1+p\nu\varrho\equiv 0\;(\mathrm{mod.}\,3).\quad \text{Aber es ist}\quad p\equiv 1\;(\mathrm{mod.}\,3),
\]
also ist nothwendig $\mu+1$, und $\nu$ durch 3 theilbar.

Nennen wir jede complexe Primzahl, welche $\equiv 2\;(\mathrm{mod.}\,3)$ ist, \emph{primäre} complexe Primzahl, so sind nach dieser Definition und nach dem eben Bewiesenen $\mu+\nu\varrho$ und $\mu+\nu\varrho^2$ primäre complexe Primzahlen.

Jede reelle Primzahl $p$ von der Form $3n+1$ kann offenbar \emph{nur auf eine Weise} in das Product zweier primären complexen Primzahlen zerlegt werden, wenn man die beiden, durch bloße Permutation aus einander hervorgehenden \Pg{27:302}Zerlegungen $p = (a + b\varrho)(a + b\varrho^2) = p_1 p_2$ und $p = p_2 p_1$ als identisch betrachtet.

Es sei also \emph{a priori} $p$ in das Product der beiden primären complexen Primzahlen $p_1 p_2$ zerlegt. Dann muß nothwendig $\mu + \nu\varrho$ wegen (9.) mit einer der beiden Primzahlen $p_1$ oder $p_2$ zusammenfallen; aber es hängt lediglich von der Wahl der primitiven Congruenzwurzel $g$ ab, ob $\mu + \nu\varrho = p_1$ oder $\mu + \nu\varrho = p_2$ ist.

Um zu bestimmten Resultaten zu gelangen, die von der Wahl der primitiven Wurzel unabhängig sind, wollen wir annehmen, es sei $g$ so gewählt, daß sie der Congruenz
\[ g^{\frac{1}{3}(p-1)} \equiv \varrho \;(\mathrm{mod.}\,p_1) \tag*{12.} \]
genügt. Diese Bedingung ist immer zulässig und sie wird genau von der Hälfte aller primitiven Congruenzwurzeln erfüllt. In der That: zunächst kann nie $g^{\frac{1}{3}(p-1)} \equiv 1 \;(\mathrm{mod.}\,p_1)$ sein, weil sonst $g^{\frac{1}{3}(p-1)} - 1$ durch $p_1$, also, da der Ausdruck reell ist, auch durch $p_2$, folglich durch $p$ theilbar sein würde; was dem Begriff der primitiven Wurzel widerstreitet. Es kann also nur entweder
\begin{align*}
g^{\frac{1}{3}(p-1)} &\equiv \varrho \;(\mathrm{mod.}\,p_1), \quad \mathrm{oder} \tag*{(\textit{A}.)} \\
g^{\frac{1}{3}(p-1)} &\equiv \varrho^2 \;(\mathrm{mod.}\,p_1) \tag*{(\textit{B}.)}
\end{align*}
sein. Da die Congruenzen (\emph{A}.), (\emph{B}.), wenn man beide Seiten zur Potenz $p - 2$ erhebt, resp. Congruenzen von der Form (\emph{B}.) oder (\emph{A}.) hervorbringen, wo nur $g^{p-2}$ statt $g$ steht, und da $g^{p-2}$ ebenfalls eine primitive Congruenzwurzel ist, wenn $g$ es ist, so folgt, daß die Hälfte aller Congruenzwurzeln $g$ der Congruenz (\emph{A}.) und die andere Hälfte der Congruenz (\emph{B}.) genügt.

Unter der Voraussetzung (12.) hat man für jeden Werth $k$, von 1 bis $p - 1$,
\begin{align*}
g^{\frac{1}{3}(p-1)\,\mathrm{Ind.}\,k} &\equiv \varrho^{\mathrm{Ind.}\,k} \;(\mathrm{mod.}\,p_1), \quad \mathrm{also} \\
k^{\frac{1}{3}(p-1)} &\equiv \varrho^{\mathrm{Ind.}\,k} \;(\mathrm{mod.}\,p_1), \tag*{13.} \\
\varrho^{\mathrm{Ind.}\,k} &= \left[\frac{k}{p_1}\right]. \tag*{14.}
\end{align*}

Ich behaupte jetzt, daß nach der in (12.) gemachten Annahme nothwendig
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \varrho^{\mathrm{Ind.}\,\sigma + \mathrm{Ind.}\,(\sigma+1)} = p_1 \]
sein muß und daß dieselbe Summe \emph{nicht} $= p_2$ sein kann.

Da man nur die Wahl zwischen den beiden Werthen $p_1$ und $p_2$ hat, so handelt es sich darum, zu zeigen, daß der Werth $p_2$ unstatthaft ist. Nach \Pg{27:303}der Gleichung (13.) erhält man
\[
\tag*{15.} \EISsum_{\sigma=1}^{\sigma=p-2} \varrho^{\mathrm{Ind.}\,\sigma+\mathrm{Ind.}\,(\sigma+1)} \equiv \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^{\frac{1}{3}(p-1)}(\sigma+1)^{\frac{1}{3}(p-1)} \;(\mathrm{mod.}\,p_1).
\]
Die Reihe auf der rechten Seite ist genau von der Form derjenigen, welche wir in dem 6ten Hülfssatze des ersten Paragraphen betrachtet haben. Es ist hier $m = \frac{1}{3}(p-1)$, $n = \frac{1}{3}(p-1)$ und $m+n = \frac{2}{3}(p-1) < p-1$; also ist nach jenem Satze der Werth der Reihe auf der rechten Seite der Congruenz (15.) durch $p$ und mithin um so mehr durch $p_1$ theilbar. Hieraus folgt, wegen (15.),
\[
\EISsum_{\sigma=1}^{\sigma=p-2} \varrho^{\mathrm{Ind.}\,\sigma+\mathrm{Ind.}\,(\sigma+1)} \equiv 0 \;(\mathrm{mod.}\,p_1).
\]
Wäre nun, gegen die Behauptung, diese Reihe $= p_2$, so würde $p_2$ durch $p_1$ theilbar sein; was unmöglich ist, da $p_2$ eine complexe Primzahl und nicht zu $p_1$ associirt ist; also ist die Reihe nothwendig $= p_1$.

Nachdem wir uns so von der Richtigkeit obiger Behauptung überzeugt haben, wollen wir in den Formeln (7.) und (10.) statt $\varrho^{\mathrm{Ind.}\,k}$ die symbolische Bezeichnung aus der Gleichung (14.) einführen. Geschieht dies, so kommt
\begin{gather*}
\tag*{16.} \left(\EISsum_{k=1}^{k=p-1} \left[\frac{k}{p_1}\right] r^k\right)^3 = p p_1 \quad \mathrm{und} \\
\tag*{17.} \EISsum \left[\frac{k}{p_1}\right] r^{\beta k} = \left[\frac{\beta^2}{p_1}\right] \EISsum \left[\frac{k}{p_1}\right] r^k \left\{\begin{array}{l} k = 1 \;\; \mathrm{bis} \\ k = p-1 \end{array}\right\};
\end{gather*}
und diese beiden Resultate enthalten nichts, was an die Wahl einer primitiven Wurzel erinnern könnte.

Nach diesen Vorbereitungen läßt sich nun zu dem Hauptgegenstande dieser Abhandlung übergehen.

\par\Needspace{15\baselineskip}%
\Sec{§.~4.}{§ 4}

\Keep\Sub{Beweis des cubischen Reciprocitätssatzes.}

\Keep\Sec{Fundamental-Theorem.}{Fundamental-Theorem.}

\emph{„Wenn $l$ und $l'$ irgend zwei primäre complexe Primzahlen mit verschiedener Norm sind} (so daß $l \equiv l' \equiv 2 \;(\mathrm{mod.}\,3)$), \emph{so ist immer der cubische Character der ersten in Bezug auf die zweite gleich dem cubischen Character der zweiten in Bezug auf die erste; oder in Zeichen: es ist immer}
\[
\left[\frac{l}{l'}\right] = \left[\frac{l'}{l}\right]\text{.”}
\]

\par\Needspace{5\baselineskip}%
\Pg{27:304}%
\Keep\Sec{Beweis.}{Beweis.}

Alle primären complexen Primzahlen zerfallen in zwei große Classen. Die Primzahlen von der ersten Classe sind \emph{eingliedrig} und fallen mit den reellen Primzahlen von der Form $3n + 2$ zusammen; ihre Norm ist dem Quadrate der Primzahl gleich. Die Primzahlen zweiter Classe sind \emph{zweigliedrig} und entstehen aus der Zerlegung der reellen Primzahlen von der Form $3n + 1$ in ihre beiden primären complexen Primfactoren; die reelle Primzahl von der Form $3n + 1$ erscheint dann als die gemeinschaftliche Norm ihrer beiden complexen Primfactoren\footnote{So hat man z. B. $7 = (2 + 3\varrho)(2 + 3\varrho^2)$, $13 = (-1 + 3\varrho)(-1 + 3\varrho^2)$, $19 = (5 + 3\varrho)(5 + 3\varrho^2)$ etc., also sind $\begin{array}{lll} 2 + 3\varrho, & -1 + 3\varrho, & 5 + 3\varrho \\ 2 + 3\varrho^2, & -1 + 3\varrho^2, & 5 + 3\varrho^2 \end{array}$ etc. primäre complexe Primzahlen 2ter Classe, während 2, 5, 11, 17 etc. primäre complexe Primzahlen erster Classe sind.}.

Wenn es sich daher, wie hier, um den cubischen Character zweier primären complexen Primzahlen in Bezug auf einander handelt, so sind drei Fälle zu unterscheiden.

I. Wenn beide Primzahlen eingliedrig sind.

II. Wenn die eine Primzahl eingliedrig, die andere zweigliedrig ist; und endlich:

III. Wenn beide Primzahlen zweigliedrig sind.

\Sec{Beweis des ersten Falles.}{Beweis des ersten Falles.}

Wenn $p$ und $q$ zwei reelle Primzahlen $3n + 2$ sind, so hat man nach §.~2.
\[ \left[\frac{p}{q}\right] = 1 \quad \mathrm{und} \quad \left[\frac{q}{p}\right] = 1, \]
also gewiß
\[ \left[\frac{p}{q}\right] = \left[\frac{q}{p}\right]. \quad (\text{Erster Fall.}) \]

\Sec{Beweis des zweiten Falles.}{Beweis des zweiten Falles.}

Es sei $p$ eine reelle Primzahl $3n + 1$, $q$ eine reelle Primzahl $3n + 2$; $p_1$ und $p_2$ seien die beiden primären complexen Primzahlen, in welche $p$ zerlegt werden kann, so daß $p = p_1 p_2$ ist.

Wenn man
\[ \Sic{55}\left[\frac{k}{p_1}\right] r^k = \boldsymbol{T}, \qquad \EISsum \left[\frac{k}{p_1}\right] r^{\beta k} = \boldsymbol{T}_\beta \]
setzt, wo die Summationen sich von $k = 1$ bis $k = p - 1$ erstrecken, und \Pg{27:305}hier $\beta = q^2$ nimmt, so ist nach (16.) und (17.) des vorigen Paragraphen:
\begin{gather*}
\boldsymbol{T}^3 = pp_1, \tag*{(\textit{A}.)}\\
\boldsymbol{T}_{q^2} = \left[\frac{q}{p_1}\right] \boldsymbol{T}. \tag*{(\textit{B}.)}
\end{gather*}
Erhebt man die Formel (\emph{A}.) zur Potenz $\frac{1}{3}(q^2 - 1)$, so kommt
\[ \boldsymbol{T}^{q^2-1} = (pp_1)^{\frac{1}{3}(q^2-1)}. \tag*{(\textit{C}.)} \]
Multiplicirt man ferner die (\emph{C}.) mit $\boldsymbol{T}^3$, die (\emph{B}.) mit $\boldsymbol{T}^2$, und subtrahirt das zweite Resultat vom ersten, so erhält man
\[ \boldsymbol{T}^2(\boldsymbol{T}^{q^2} - \boldsymbol{T}_{q^2}) = \boldsymbol{T}^3\pdot\left\{(pp_1)^{\frac{1}{3}(q^2-1)} - \left[\frac{q}{p_1}\right]\right\}, \tag*{(\textit{D}.)} \]
und wenn man hier nach (\emph{A}.) $\boldsymbol{T}^3$ durch $pp_1$ ersetzt,
\[ \boldsymbol{T}^2(\boldsymbol{T}^{q^2} - \boldsymbol{T}_{q^2}) = pp_1\left\{(pp_1)^{\frac{1}{3}(q^2-1)} - \left[\frac{q}{p_1}\right]\right\}. \tag*{(\textit{E}.)} \]
Die Potenz $\boldsymbol{T}^{q^2}$, nach dem polynomischen Satze entwickelt, giebt lauter durch $q$ theilbare Glieder, mit Ausschluß derjenigen Glieder, welche die $q^2$ten Potenzen der einzelnen Glieder von $\boldsymbol{T}$ selbst repräsentiren, nämlich der Glieder von der Form
\[ \left(\left[\frac{k}{p_1}\right] r^k\right)^{q^2} = \left[\frac{k}{p_1}\right]^{q^2} r^{q^2k} = \left[\frac{k}{p_1}\right] r^{q^2k}. \]
Diese Glieder sind aber gerade diejenigen, welche die Reihe
\[ \boldsymbol{T}_{q^2} \]
zusammensetzen; also sind alle Glieder der Differenz
\[ \boldsymbol{T}^{q^2} - \boldsymbol{T}_{q^2}, \]
folglich auch alle Glieder der entwickelten linken Seite in (\emph{E}.) durch $q$ theilbar. Wir schließen demnach aus (\emph{E}.) nach dem vierten Hülfssatze (§.~1.) die Congruenz
\[ pp_1\cdot\left\{(pp_1)^{\frac{1}{3}(q^2-1)} - \left[\frac{q}{p_1}\right]\right\} \equiv 0 \;(\mathrm{mod.}\,q), \]
folglich, da der Factor $pp_1$ nicht durch $q$ theilbar ist,
\[ (pp_1)^{\frac{1}{3}(q^2-1)} \equiv \left[\frac{q}{p_1}\right] \;(\mathrm{mod.}\,q). \tag*{(\textit{F}.)} \]
Diese Congruenz giebt, wenn wir ihren Sinn auf die symbolische Bezeichnung übertragen,
\[ \left[\frac{pp_1}{q}\right] = \left[\frac{q}{p_1}\right]; \]
folglich, wegen
\begin{gather*}
\left[\frac{pp_1}{q}\right] = \left[\frac{p}{q}\right]\left[\frac{p_1}{q}\right] \quad \mathrm{und} \quad \left[\frac{p}{q}\right] = 1,\\
\left[\frac{p_1}{q}\right] = \left[\frac{q}{p_1}\right]. \quad \text{(Zweiter Fall.)}
\end{gather*}

\par\Needspace{5\baselineskip}%
\Pg{27:306}%
\Keep\Sec{Beweis des dritten Falles.}{Beweis des dritten Falles.}

Es seien $p$ und $q$ zwei verschiedene reelle Primzahlen von der Form $3n + 1$; beide seien in ihre primären complexen Primzahlen zerlegt, nämlich
\[
p = p_1 p_2, \qquad q = q_1 q_2,
\]
so daß $p_1$, $p_2$, $q_1$, $q_2$ zweigliedrige primäre complexe Primzahlen sind.

Setzt man wieder, wie oben,
\[
\EISsum \left[\frac{k}{p_1}\right] r^k = \boldsymbol{T}, \qquad \EISsum \left[\frac{k}{p_1}\right] r^{\beta k} = \boldsymbol{T}_\beta,
\]
wo die Summationen sich ebenfalls von $k = 1$ bis $k = p - 1$ erstrecken, nimmt aber diesmal $\beta = q$, so ist nach (16.) und (17.) (§.~3.)
\begin{gather*}
\boldsymbol{T}^3 = p p_1 \quad \mathrm{und} \tag*{(\textit{A}.)} \\
\boldsymbol{T}_q = \left[\frac{q^2}{p_1}\right] \boldsymbol{T}. \tag*{(\textit{B}.)}
\end{gather*}
Die Gleichung (\emph{A}.), zur Potenz $\frac{1}{3}(q - 1)$ erhoben, giebt
\[
\boldsymbol{T}^{q-1} = (p p_1)^{\frac{1}{3}(q-1)}. \tag*{(\textit{C}.)}
\]
Multiplicirt man (\emph{C}.) mit $\boldsymbol{T}^3$, (\emph{B}.) mit $\boldsymbol{T}^2$, und subtrahirt, so kommt
\[
\boldsymbol{T}^2(\boldsymbol{T}^q - \boldsymbol{T}_q) = \boldsymbol{T}^3 \left\{(p p_1)^{\frac{1}{3}(q-1)} - \left[\frac{q^2}{p_1}\right]\right\}; \tag*{(\textit{D}.)}
\]
folglich, wenn man rechts den Werth $p p_1$ für $\boldsymbol{T}^3$ setzt,
\[
\boldsymbol{T}^2(\boldsymbol{T}^q - \boldsymbol{T}_q) = p p_1 \left\{(p p_1)^{\frac{1}{3}(q-1)} - \left[\frac{q^2}{p_1}\right]\right\}. \tag*{(\textit{E}.)}
\]
Entwickelt man den Ausdruck links nach dem polynomischen Satze, so überzeugt man sich leicht, daß die Coëfficienten aller seiner Glieder durch $q$ theilbar werden. Wir schließen hieraus nach dem 4ten Hülfssatze (§.~1.), daß die Congruenz
\[
p p_1 \left\{(p p_1)^{\frac{1}{3}(q-1)} - \left[\frac{q^2}{p_1}\right]\right\} \equiv 0 \;(\mathrm{mod.}\,q)
\]
Statt findet, oder, da $p p_1$ zum Modul $q$ relative Primzahl ist,
\[
(p p_1)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_1}\right] \;(\mathrm{mod.}\,q). \tag*{(\textit{F}.)}
\]
Da demnach der Ausdruck $(p p_1)^{\frac{1}{3}(q-1)} - \left[\frac{q^2}{p_1}\right]$ durch $q$ theilbar und $q = q_1 q_2$ ist, so wird derselbe Ausdruck um so mehr noch einzeln durch $q_1$ und durch $q_2$ theilbar sein. Die Congruenz (\emph{F}.) zerlegt sich demnach in die beiden folgenden:
\begin{gather*}
(p p_1)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_1}\right] \;(\mathrm{mod.}\,q_1), \tag*{(\textit{G}.)} \\
(p p_1)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_1}\right] \;(\mathrm{mod.}\,q_2). \tag*{(\textit{H}.)}
\end{gather*}
\Pg{27:307}Aus diesen beiden Congruenzen und denjenigen, welche aus ihnen hervorgehen, wenn man $p_1$ mit $p_2$ vertauscht, nämlich
\begin{gather*}
(pp_2)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_2}\right] \;(\mathrm{mod.}\,q_1) \quad \mathrm{und} \tag*{(\textit{I}.)}\\
(pp_2)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_2}\right] \;(\mathrm{mod.}\,q_2), \tag*{(\textit{K}.)}
\end{gather*}
ziehen wir die folgenden Gleichungen:
\begin{gather*}
\left[\frac{pp_1}{q_1}\right] = \left[\frac{pp_1}{q_2}\right] = \left[\frac{q^2}{p_1}\right] = \left[\frac{q}{p_2}\right], \tag*{($\alpha$.)}\\
\left[\frac{pp_2}{q_1}\right] = \left[\frac{pp_2}{q_2}\right] = \left[\frac{q^2}{p_2}\right] = \left[\frac{q}{p_1}\right]. \tag*{($\beta$.)}
\end{gather*}
Vertauschen wir jetzt die reellen Primzahlen $p$ und $q$ mit einander, was offenbar erlaubt ist, da $p$ und $q$ beide von der Form $3n + 1$ sind, und da wir in der ganzen Untersuchung ebensowohl $q$ wie $p$ als die ursprüngliche Primzahl annehmen konnten, so müssen auch $p_1$ und $q_1$, so wie $p_2$ und $q_2$, ihrerseits mit einander verwechselt werden. Die Gleichungen ($\alpha$.) und ($\beta$.) liefern auf diese Weise noch die folgenden beiden:
\begin{gather*}
\left[\frac{qq_1}{p_1}\right] = \left[\frac{qq_1}{p_2}\right] = \left[\frac{p^2}{q_1}\right] = \left[\frac{p}{q_2}\right], \tag*{($\gamma$.)}\\
\left[\frac{qq_2}{p_1}\right] = \left[\frac{qq_2}{p_2}\right] = \left[\frac{p^2}{q_2}\right] = \left[\frac{p}{q_1}\right]. \tag*{($\delta$.)}
\end{gather*}
Multiplicirt man die Gleichung ($\beta$.) mit $\left[\frac{q_1}{p_1}\right]$, so kommt
\[
\left[\frac{pp_2}{q_1}\right]\left[\frac{q_1}{p_1}\right] = \left[\frac{q}{p_1}\right]\left[\frac{q_1}{p_1}\right] = \left[\frac{qq_1}{p_1}\right].
\]
Aber nach ($\gamma$.) ist
\[
\left[\frac{qq_1}{p_1}\right] = \left[\frac{p^2}{q_1}\right], \quad \mathrm{also} \quad \left[\frac{pp_2}{q_1}\right]\left[\frac{q_1}{p_1}\right] = \left[\frac{p^2}{q_1}\right] = \left[\frac{pp_2}{q_1}\right]\left[\frac{p_1}{q_1}\right],
\]
folglich, wenn man auf beiden Seiten den gemeinschaftlichen Factor
\[
\left[\frac{pp_2}{q_1}\right]
\]
wegläßt,
\[
\left[\frac{q_1}{p_1}\right] = \left[\frac{p_1}{q_1}\right]. \quad \text{(Dritter Fall.)}
\]

Das cubische Reciprocitätsgesetz, welches zwischen je zwei primären complexen Primzahlen $a + b\varrho$ Statt findet, ist also hierdurch für alle Fälle bewiesen.

Da $-1$, wegen $(-1)^3 = -1$, zu jedem Modul cubischer Rest ist, so hat man $\left[\frac{-1}{l}\right] = 1$ und $\left[\frac{-1}{l'}\right] = 1$, folglich
\Pg{27:308}%
\[ \left[\frac{-1\Sic{56}}{l'}\right] = \left[\frac{l}{l'}\right], \qquad \left[\frac{-l'}{l}\right] = \left[\frac{l'}{l}\right]; \]
und da das Zeichen des Moduls selbst offenbar ganz gleichgültig ist, so sieht man, daß die oben beim Reciprocitätsgesetze gemachte Bedingung, daß $l$ und $l'$ primär sein sollen, nicht mehr nöthig ist, sondern daß nur
\[ l \equiv \pm 1 \;(\mathrm{mod.}\,3) \quad \mathrm{und} \quad l' \equiv \pm 1 \;(\mathrm{mod.}\,3) \]
erforderlich ist; so daß also für je zwei complexe Primzahlen, bei denen der Coëfficient von $\varrho$ durch 3 theilbar ist und deren Normen verschieden sind, die Gleichung
\[ \left[\frac{l}{l'}\right] = \left[\frac{l'}{l}\right] \]
Statt findet.

\EISrule

Die Folgerungen, welche man aus diesem merkwürdigen Satze ziehen kann, sind sehr zahlreich. Es ergiebt sich unmittelbar aus demselben, daß alle complexen Primtheiler der Ausdrücke von der Form
\[ z^3 - l, \]
wo $z$ eine bestimmte\Sic{57} complexe ganze Zahl vorstellt, in gewissen linearen Formen enthalten, d. h. Glieder complexer arithmetischer Reihen sind, deren Anfangsglieder complexe ganze Zahlen sind und deren Differenz $l$ ist.

So sind z. B. die Theiler des Ausdrucks
\[ z^3 - (2 + 3\varrho) \]
in den beiden Formen
\[ (2 + 3\varrho)(m + n\varrho) + 1, \qquad (2 + 3\varrho)(m + n\varrho) - 1 \]
enthalten, wo $m$ und $n$ alle möglichen reellen ganzen Zahlen vorstellen.

Derselbe Satz läßt sich auch leicht auf zusammengesetzte Zahlen, d. h. allgemein auf Ausdrücke von der Form
\[ z^3 - \boldsymbol{D} \]
ausdehnen, wo $\boldsymbol{D}$ irgend eine gegebene ganze complexe Zahl vorstellt; ganz in derselben Weise, wie man es bei den quadratischen Resten in der reellen Theorie thut.

Die schöne Erweiterung, welche Herr Professor \emph{Jacobi} dem \emph{Legendre}schen Zeichen gegeben hat, läßt sich auch bei den Ausdrücken $\left[\frac{\boldsymbol{A}}{l}\right]$ anbringen, welche bisher nur eine Bedeutung erhalten hatten, wenn $l$ eine Primzahl \Pg{27:309}war. Wenn
\[ \boldsymbol{L} = l l' l'' \EISdots{4} \]
ist, wo $l, l', l'', \EISdots{4}$ gleiche oder ungleiche complexe Primzahlen vorstellen, so sei die Definition des verallgemeinerten Symbols
\[ \left[\frac{\boldsymbol{A}}{\boldsymbol{L}}\right], \]
wo $\boldsymbol{A}$ und $\boldsymbol{L}$ relative Primzahlen zu einander sind, durch folgende Gleichung festgestellt:
\[ \left[\frac{\boldsymbol{A}}{\boldsymbol{L}}\right] = \left[\frac{\boldsymbol{A}}{l}\right]\left[\frac{\boldsymbol{A}}{l'}\right]\left[\frac{\boldsymbol{A}}{l''}\right]\EISdots{4} \]
Dann ist, wenn $\boldsymbol{L}$ und $\boldsymbol{L}'$ irgend zwei ganze complexe Zahlen sind, für welche die Coëfficienten von $\varrho$ durch 3 theilbar und deren Normen relative Primzahlen zu einander sind, ganz wie bei Primzahlen:
\[ \left[\frac{\boldsymbol{L}}{\boldsymbol{L}'}\right] = \left[\frac{\boldsymbol{L}'}{\boldsymbol{L}}\right]. \]
Denn man kann immer
\begin{align*}
\boldsymbol{L} &= l_1 l_2 l_3 \EISdots{4} l_m = \EISprod l_\sigma \quad \mathrm{und} \\
\boldsymbol{L}' &= l'_1 l'_2 l'_3 \EISdots{4} l'_n = \EISprod l'_\tau
\end{align*}
setzen, wo $l_1$ etc., $l'_1$ etc. complexe Primzahlen und sämmtlich $\equiv \pm 1 \;(\mathrm{mod.}\,3)$ sind, und wo keine von den Normen der $l$ mit irgend einer von den Normen der $l'$ identisch ist. Man hat dann nach der Definition, zufolge eines in §.~2. bewiesenen Satzes und nach dem Fundamentaltheorem:
\[ \left[\frac{\boldsymbol{L}}{\boldsymbol{L}'}\right] = \EISprod^{\tau}\left[\frac{\boldsymbol{L}}{l'_\tau}\right] = \EISprod^{\tau}\EISprod^{\sigma}\left[\frac{l_\sigma}{l'_\tau}\right] = \EISprod^{\tau}\EISprod^{\sigma}\left[\frac{l'_\tau}{l_\sigma}\right] = \EISprod^{\sigma}\left[\frac{\boldsymbol{L}'}{l_\sigma}\right] = \left[\frac{\boldsymbol{L}'}{\boldsymbol{L}}\right], \]
\begin{center}
w. z. b. w.
\end{center}

Alle diese Sätze bilden die Grundlage zu einer der schönsten Theorieen der höheren Arithmetik, nämlich zu der Theorie der Theiler der Ausdrücke von der Form
\[ x^3 + \boldsymbol{D}\boldsymbol{D}'y^3 + \boldsymbol{D}\boldsymbol{D}''z^3 - 3\boldsymbol{D}xyz, \]
wo $\boldsymbol{D}, \boldsymbol{D}', \boldsymbol{D}''$ gegebene ganze complexe Zahlen sind und $\boldsymbol{D}'\boldsymbol{D}'' = \boldsymbol{D}$ ist, und wo $x, y, z$ unbestimmte ganze complexe Zahlen vorstellen; über welche Ausdrücke wir Untersuchungen angestellt haben, die wir später auseinanderzusetzen die Ehre haben werden.

Als ein wichtiges Complement zu dieser Theorie dient der Satz, daß jede der linearen Formen, in welchen die Theiler begriffen sind, wirklich unendlich viele Primzahlen darstellt, oder überhaupt, daß jede arithmetische Progression \Pg{27:310}, deren erstes Glied und Differenz ganze complexe Zahlen $a + b\varrho$ ohne gemeinschaftlichen Theiler sind, unendlich viele complexe Primzahlen enthält. Der Beweis dieses Satzes kann mit Hülfe der schönen \emph{Dirichletschen Principien} gegeben werden. Die Reihen, deren man sich bei der betreffenden Untersuchung zu bedienen hat, und welche auch bei der Bestimmung der Anzahl der quadratischen Formen in der Theorie dieser complexen Zahlen erscheinen, hangen mit der Theilung derjenigen elliptischen Functionen zusammen, welche aus unendlichen Doppelproducten bestehen, von der Form
\[ \EISprod\left(1 - \frac{x}{\lambda + \lambda'\varrho}\right), \]
ebenso wie die entsprechenden Reihen in der Theorie der Zahlen $a + b\sqrt{-1}$ von der Theilung der Lemniscate abhangen. Die Theilung der eben erwähnten elliptischen Functionen läßt sich \emph{algebraisch} ausführen, d. h. die Wurzeln der Gleichungen, von denen die Theilung abhangt, lassen sich durch Wurzelzeichen darstellen.

\Closing{Berlin im März 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E13}{22}{Über die Anzahl der quadratischen Formen in den verschiedenen complexen Theorieen.}{(Von Hrn. Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~311--316 (\emph{Mathematische Werke}, no.~12)}{Crelle 27 (1844)}{Über die Anzahl der quadratischen Formen in den verschiedenen complexen Theorieen.}%
\EIShyph{german}%
\leavevmode \Pg{27:311}In einer früheren Note haben wir den Satz mitgetheilt, daß in der Theorie der aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen die Anzahl der quadratischen Formen für eine reelle Determinante $+\boldsymbol{D}$ dem halben Producte der Formen-Anzahlen für die beiden Determinanten
\[ +\boldsymbol{D} \quad \mathrm{und} \quad -3\boldsymbol{D} \]
in der reellen Theorie gleich ist\footnote{Die Fälle, in welchen $\boldsymbol{D}$ ein Quadrat ist, sind natürlich ausgenommen.}.

Die Bestimmung der Formenzahl für diese complexen Zahlen hangt im \emph{Allgemeinen}, d. h. für jede complexe Determinante, von der \emph{Theilung} derjenigen elliptischen Functionen ab, welche Quotienten aus unendlichen Doppelproducten von der Form
\[ \EISprod \left(1 - \frac{x}{\lambda + \lambda'\varrho}\right) \]
sind, wo $\varrho$ eine imaginäre Cubikwurzel der Einheit ist und $\lambda$, $\lambda'$ Indices bezeichnen. (Vergl. „Bemerkungen zu den elliptischen und Abelschen Transcendenten.”)

Der obige Satz bezog sich auf \emph{positive} Determinanten; die negativen Determinanten verhalten sich in dieser Theorie wesentlich anders; für diese Determinanten gilt folgender Satz:

„Für eine negative Determinante $-\boldsymbol{D}$, wo $\boldsymbol{D}$ reell und positiv ist, ist die Anzahl der nicht-aequivalenten quadratischen Formen in der Theorie der Zahlen $a + b\varrho$ gleich dem Einfachen, oder gleich der Hälfte des Products aus den Formen-Anzahlen für die beiden Determinanten
\[ -\boldsymbol{D} \quad \mathrm{und} \quad 3\boldsymbol{D} \]
in der reellen Theorie, je nachdem die unbestimmte Gleichung
\[ \boldsymbol{D}t^2 - 3u^2 = 1 \]
in reellen ganzen Zahlen lösbar ist, oder nicht”\footnote{Ausgenommen werden die Fälle, wenn $3\boldsymbol{D}$ ein Quadrat ist.}.

\leavevmode \Pg{27:312}Zur Auffindung dieser merkwürdigen Resultate bedurfte ich besonders des folgenden Satzes über die Anzahl der zu derselben reellen Zahl als Norm gehörigen complexen Zahlen, als Hülfssatz. Unter \emph{unähnlichen} complexen Zahlen sind solche zu verstehen, welche nicht durch Multiplication mit
\[ \pm 1, \quad \pm\varrho \quad \mathrm{oder} \quad \pm\varrho^2 \]
auseinander entstehen können.

„Ist $\boldsymbol{M}$ eine beliebige, gegebene ganze positive Zahl und $m$ das allgemeine Glied der Reihe ihrer sämmtlichen Theiler, 1 und $\boldsymbol{M}$ incl., so giebt die Reihe
\[ \EISsum\EISleg{-3}{m}, \]
wo $\EISleg{-3}{m} = 0$, 1, oder $-1$ ist, je nachdem der Theiler $m$ die Form $3n$, $3n+1$ oder $3n-1$ hat, die Anzahl der zu der Norm $\boldsymbol{M}$ gehörigen unähnlichen ganzen complexen Zahlen.”

Dieser Satz kann unmittelbar aus den Elementen der complexen Zahlen $a+b\varrho$ abgeleitet werden.

Es bezeichne $\boldsymbol{N}(a+b\varrho)$ die Norm der complexen Zahl $a+b\varrho$; ferner

$\mu$ alle möglichen unähnlichen ganzen complexen Zahlen;

$\lambda$ alle unähnlichen complexen Primzahlen;

$\boldsymbol{M}$ alle positiven ganzen (reellen) Zahlen;

$\boldsymbol{L}$ alle reellen positiven Primzahlen, und unter ihnen

$\boldsymbol{P}$ die Primzahlen $3n+1$,

$\boldsymbol{Q}$ die Primzahlen $3n+2$.

Offenbar läßt sich jede complexe Zahl $\mu$ auf eine, und nur auf eine Art auf die Form
\[ \mu = \lambda_1^{\alpha}\lambda_2^{\beta}\EISdots{4} \]
bringen; es ist daher
\[ \EISsum^{\mu}\frac{1}{\boldsymbol{N}(\mu)^s} = \EISsum\frac{1}{\boldsymbol{N}(\lambda_1^{\alpha}\lambda_2^{\beta}\EISdots{4})^s} = \EISprod^{\lambda}\EISsum_{\alpha=0}^{\alpha=\infty}\frac{1}{\boldsymbol{N}(\lambda)^{\alpha s}} = \EISprod^{\lambda}\frac{1}{1-\frac{1}{\boldsymbol{N}(\lambda)^s}} = \boldsymbol{S}. \]
Nun stellt $\boldsymbol{N}(\lambda)$ offenbar folgende reellen Zahlen dar:

1) Die Zahl 3,

2) Die Quadrate aller reellen Primzahlen $3n+2=\boldsymbol{Q}$,

3) Alle reellen Primzahlen $3n+1=\boldsymbol{P}$, aber jede \emph{zweimal;} folglich hat man
\[ \boldsymbol{S} = \frac{1}{1-\frac{1}{3^s}}\EISprod\frac{1}{1-\frac{1}{\boldsymbol{Q}^{2s}}}\left(\EISprod\frac{1}{1-\frac{1}{\boldsymbol{P}^s}}\right)^2. \]
\Pg{27:313}Zerlegt man diesen Ausdruck in das Product der beiden Factoren
\[\frac{1}{1-\frac{1}{3^s}}\EISprod\frac{1}{1-\frac{1}{\boldsymbol{Q}^s}}\EISprod\frac{1}{1-\frac{1}{\boldsymbol{P}^s}} \quad \mathrm{und} \quad \EISprod\frac{1}{1+\frac{1}{\boldsymbol{Q}^s}}\EISprod\frac{1}{1-\frac{1}{\boldsymbol{P}^s}},\]
so giebt der erste Factor
\[\EISprod\frac{1}{1-\frac{1}{\boldsymbol{L}^s}} = \EISsum\frac{1}{\boldsymbol{M}^s},\]
und der zweite
\[\EISprod\frac{1}{1-\EISleg{-3}{\boldsymbol{L}}\frac{1}{\boldsymbol{L}^s}} = \EISsum\EISleg{-3}{\boldsymbol{M}}\frac{1}{\boldsymbol{M}^s}.\]
Man erhält demnach die Formel
\[\EISsum\frac{1}{\boldsymbol{N}(\mu)^s} = \EISsum\frac{1}{\boldsymbol{M}^s}\pdot\EISsum\EISleg{-3}{\boldsymbol{M}}\frac{1}{\boldsymbol{M}^s},\]
aus welcher sich, wenn man die beiden Reihen zur Rechten wirklich in einander multiplicirt, der obige Satz unmittelbar ergiebt. Mit Hülfe dieses Satzes zerlegte sich das allgemeine Resultat für die Formen-Anzahl für den speciellen Fall einer reellen Determinante in das Product zweier Reihen, welche genau mit denen zusammenfallen, durch welche nach \emph{Dirichlet} die Formen-Anzahl in der reellen Theorie bestimmt wird. Nachdem nun noch die Gleichung $x^2 - \varDelta y^2 = 1$, deren Fundamental-Auflösung in das allgemeine Resultat eingeht, einer besondern Discussion für diesen speciellen Fall unterworfen worden war, ließen sich die mitgetheilten Sätze leicht ableiten. Ich bemerke ausdrücklich, um Mißverständnissen vorzubeugen, daß unter dem bloßen Worte \emph{Formen-Anzahl,} auf eine \emph{negative} Determinante bezogen, immer nur die Anzahl der \emph{positiven} Formen verstanden ist; also die Anzahlen, wie sie sich im 303ten Artikel der \emph{Disquisitiones arithm.} angegeben finden. Aus den mitgetheilten Sätzen kann man als Corollar noch schließen, daß für jede positive Nichtquadratzahl $\boldsymbol{D}$ das Product der Formen-Anzahlen für die beiden Determinanten $\boldsymbol{D}$ und $-3\boldsymbol{D}$ immer eine \emph{gerade} Zahl ist. Obgleich dieser Satz eine Eigenschaft ausspricht, welche sich nur auf die reellen Formen bezieht, so bedarf es doch des Zusammenwirkens der Hauptsätze in der 5ten Section der \emph{Disquisitiones arithm.,} um ihn durch die Principien der reellen Theorie allein zu beweisen. Es ergiebt sich aus diesen Sätzen, daß die Anzahl der \emph{Geschlechter (genera)} für jede reelle Determinante, nach den verschiedenen Formen dieser Determinante in Beziehung auf den Modul 8, entweder \Pg{27:314}$2^{m-1}$, oder $2^{m}$, oder $2^{m+1}$ ist (wo für einen Augenblick durch $m$ die Anzahl der in der Determinante aufgehenden verschiedenen ungeraden Primzahlen bezeichnet worden ist), und zwar
\begin{align*}
2^{m-1},\ \text{wenn die Determinante} &\equiv 1,\ 5 \;(\mathrm{mod.}\,8),\\
2^{m},\ \text{\quad -\quad\quad -\quad\quad -\quad\quad -\quad} &\equiv 2,\ 3,\ 4,\ 6,\ 7 \;(\mathrm{mod.}\,8.),\\
2^{m+1},\ \text{\quad -\quad\quad -\quad\quad -\quad\quad -\quad} &\equiv 0 \;(\mathrm{mod.}\,8)\ \text{ist.}
\end{align*}
Durch Anwendung dieses Resultats auf die beiden Fälle, in welchen die Determinante $\boldsymbol{D}$ und $-3\boldsymbol{D}$ ist, erhält man den in Rede stehenden Satz mit leichter Mühe.

Seit der Zeit, als ich die Untersuchungen hierüber anstellte, habe ich mich auch besonders mit der Theorie der aus 8ten, 16ten, 32sten u. s. w. Wurzeln der Einheit zusammengesetzten complexen Zahlen beschäftigt; welche neue Principien erfordern. Hierbei bin ich in Hinsicht auf die quadratischen Formen zu einer Reihe von Resultaten geführt worden, welche mir sehr merkwürdig zu sein scheinen.

Es bezeichne der Kürze halber $\varphi(\boldsymbol{D})$ die Anzahl der eigentlich primitiven, nicht-aequivalenten quadratischen Formen mit der Determinante $\boldsymbol{D}$ in der \emph{reellen Theorie}.

Schreiben wir die folgenden vier Formen-Anzahlen
\[ \varphi(\boldsymbol{D}),\quad \varphi(-\boldsymbol{D}),\quad \varphi(2\boldsymbol{D}),\quad \varphi(-2\boldsymbol{D}), \]
so hat das Product je zweier, so wie das Product aller vier eine eigenthümliche zahlentheoretische Bedeutung.

Das Product aller vier Anzahlen bestimmt die Formen-Anzahl für die Determinante $\boldsymbol{D}$ in der Theorie der complexen Zahlen aus \emph{achten} Wurzeln der Einheit.

Die beiden Producte $\varphi(\boldsymbol{D})\pdot\varphi(-\boldsymbol{D})$ und $\varphi(2\boldsymbol{D})\pdot\varphi(-2\boldsymbol{D})$ geben die Formen-Anzahlen für die Determinanten resp. $\boldsymbol{D}$ und $2\boldsymbol{D}$ in der Theorie der Zahlen $a+b\sqrt{-1}$; wie schon bekannt.

Die beiden Producte $\varphi(\boldsymbol{D})\pdot\varphi(-2\boldsymbol{D})$ und $\varphi(-\boldsymbol{D})\pdot\varphi(2\boldsymbol{D})$ geben die Formen-Anzahlen für die Determinanten $\boldsymbol{D}$ und $-\boldsymbol{D}$ in der Theorie der Zahlen von der Form $a+b\sqrt{-2}$.

Endlich finden die beiden Producte $\varphi(\boldsymbol{D})\pdot\varphi(2\boldsymbol{D})$ und $\varphi(-\boldsymbol{D})\pdot\varphi(-2\boldsymbol{D})$ ihre Bedeutung in der Theorie der complexen Zahlen $a+b\sqrt{2}$.

Folgender Satz ist allgemeiner.

„Wenn $\varDelta$ eine aus \emph{vierten} Wurzeln der Einheit zusammengesetzte complexe Zahl ist, so ist die Formen-Anzahl für die Determinante $\varDelta$ in der \Pg{27:315}Theorie der aus \emph{achten} Wurzeln der Einheit zusammengesetzten Zahlen bestimmt durch das Product der Formen-Anzahlen für die beiden Determinanten
\[ \varDelta \quad \mathrm{und} \quad \varDelta\sqrt{-1} \]
in der Theorie der aus \emph{vierten} Wurzeln der Einheit zusammengesetzten Zahlen.”

Die Art der Abhängigkeit wird für alle diese Sätze durch einfache Criterien angegeben, welche in der Lösbarkeit oder Nichtlösbarkeit gewisser unbestimmter Gleichungen bestehen.

Es existiren ähnliche Sätze, welche einen Zusammenhang zwischen den aus 16ten und den aus 8ten Wurzeln der Einheit zusammengesetzten Zahlen aussprechen; und so weiter.

Die Entscheidung der Frage, ob nicht alle diese Sätze, wie es scheint, als specielle Fälle in einem weit allgemeineren Satze enthalten sind, kann erst von weiteren Untersuchungen erwartet werden; besonders von solchen, die auch die höheren Formen umfassen.

Die allgemeine Bestimmung der Formen-Anzahlen in den Theorieen der aus 8ten, 16ten u. s. w. Wurzeln der Einheit zusammengesetzten Zahlen hangt von einer ganz neuen Gattung von Functionen ab, welche gewissermaßen auf die elliptischen folgen, und von denen wir bereits in den Bemerkungen zu den elliptischen und \emph{Abel}schen Transcendenten Andeutungen gegeben haben.

Im 19ten Bande dieses Journals hat Herr Prof. \emph{Jacobi} bemerkt, daß sich jede reelle Primzahl von der Form $8n + 1$ oder $12n + 1$ in das Product aus vier ganzen complexen Primzahlen zerlegen läßt, die resp. aus 8ten und 12ten Wurzeln der Einheit zusammengesetzt sind. Ich bin durch meine Untersuchungen auf zwei Sätze geführt worden, welche nicht allein alle reellen Zahlen bestimmen, die sich auf diese Weise zerlegen lassen, sondern auch die Anzahl der Zerlegungen für jede reelle Zahl ergeben. Um diese Sätze deutlicher und kürzer aussprechen zu können, seien einige Definitionen vorausgeschickt. Für jede aus 8ten oder 12ten Wurzeln der Einheit zusammengesetzte complexe Zahl heiße das Product ihrer vier Werthe das \emph{Normalproduct} der complexen Zahl; eine complexe Einheit heiße jede der unendlich vielen ganzen complexen Zahlen, deren Normalproduct $= +1$ ist; \emph{unähnliche} complexe Zahlen mögen solche genannt werden, welche nicht durch Multiplication mit einer complexen Einheit auseinander entstehen können. Die Sätze lauten dann wie folgt.

\leavevmode \Pg{27:316}„Wenn man eine reelle ganze positive Zahl $\boldsymbol{M}$ auf alle mögliche Arten in ein Product von \emph{vier} reellen Factoren zerlegt, wie
\[ \boldsymbol{M} = pqrs, \]
mit der Beschränkung, daß $q$, $r$, $s$ ungerade sein sollen, so giebt die Summe
\[ \EISsum \EISleg{-1}{q} \EISleg{-2}{r} \EISleg{2}{s}, \]
über alle Combinationen $q$, $r$, $s$ ausgedehnt, die Anzahl der unähnlichen, aus 8ten Wurzeln der Einheit zusammengesetzten ganzen complexen Zahlen, welche zu dem Normalproducte $\boldsymbol{M}$ gehören.”

„Wenn man eine reelle ganze positive Zahl $\boldsymbol{M}$ auf alle mögliche Arten in ein Product von vier reellen Factoren zerlegt, wie
\[ \boldsymbol{M} = pqrs, \]
mit der Beschränkung, daß $q$ ungerade, $r$ nicht durch 3 theilbar, und $s$ weder durch 2 noch durch 3 theilbar sein soll, so giebt die Summe
\[ \EISsum \EISleg{-1}{q} \EISleg{-3}{r} \EISleg{3}{s}, \]
über alle Combinationen $q$, $r$, $s$, wie sie so eben definirt wurden, ausgedehnt, die Anzahl der zu demselben Normalproducte $\boldsymbol{M}$ gehörigen unähnlichen, aus 12ten Wurzeln der Einheit zusammengesetzten ganzen complexen Zahlen.”

\Closing{Berlin im März 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E14}{23}{Einfacher Algorithmus zur Bestimmung des Werthes von $\EISleg{a}{b}$.}{(Von Hrn. Stud. G. \emph{Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~317--318 (\emph{Mathematische Werke}, no.~13)}{Crelle 27 (1844)}{Einfacher Algorithmus zur Bestimmung des Werthes von (a/b).}%
\EIShyph{german}%
\leavevmode \Pg{27:317}Wenn $p$ und $p_1$ irgend zwei ungerade Zahlen ohne gemeinschaftlichen Theiler sind, so bilde man das System von Gleichungen
\[
\tag*{(\textit{A}.)}
\left\{\begin{array}{lcl}
p & = & k p_1 + \varepsilon p_2, \\
p_1 & = & k_1 p_2 + \varepsilon_1 p_3, \\
p_2 & = & k_2 p_3 + \varepsilon_2 p_4, \\
\multicolumn{3}{l}{\EISdots{12}} \\
p_n & = & k_n p_{n+1} + \varepsilon_n,
\end{array}\right.
\]
wo $p$, $p_1$, $p_2$, $p_3$ etc. sämmtlich positiv und \emph{ungerade} sind, und wo
\begin{gather*}
\varepsilon = \pm 1, \quad \varepsilon_1 = \pm 1, \quad \varepsilon_2 = \pm 1 \quad \mathrm{etc.}, \\
p > p_1 > p_2 > p_3 \;\mathrm{etc.}
\end{gather*}
ist. Neben jede der so gebildeten Gleichungen
\[
p_\mu = k_\mu p_{\mu+1} + \varepsilon_\mu p_{\mu+2}
\]
schreibe man als \emph{Randzahl} die \emph{Null,} oder die \emph{Eins;} und zwar die Null, wenn $p_{\mu+1}$ und $\varepsilon_\mu p_{\mu+2}$ entweder beide, oder wenigstens eine dieser beiden Zahlen $\equiv 1 \;(\mathrm{mod.}\,4)$ ist, die \emph{Eins} dagegen, wenn sowohl $p_{\mu+1} \equiv -1$, als auch $\varepsilon_\mu p_{\mu+2} \equiv -1 \;(\mathrm{mod.}\,4)$ ist. Die \emph{Summe} aller dieser \emph{Randzahlen} bestimmt dann den Werth von $\EISleg{p}{p_1}$. Jenachdem nämlich diese Summe \emph{gerade} oder \emph{ungerade} ist, hat man
\[
\EISleg{p}{p_1} = +1 \quad \mathrm{oder} \quad \EISleg{p}{p_1} = -1.
\]
In der That, aus dem obigen System von Gleichungen ergeben sich die folgenden:
\[
\tag*{(\textit{B}.)}
\left\{\begin{array}{l}
\EISleg{p}{p_1} = \EISleg{\varepsilon p_2}{p_1} = (-1)^{\frac{1}{2}(p_1-1)\pdot\frac{1}{2}(\varepsilon p_2-1)} \EISleg{p_1}{p_2}, \\
\EISleg{p_1}{p_2} = \EISleg{\varepsilon_1 p_3}{p_2} = (-1)^{\frac{1}{2}(p_2-1)\pdot\frac{1}{2}(\varepsilon_1 p_3-1)} \EISleg{p_2}{p_3}, \\
\EISleg{p_2}{p_3} = \EISleg{\varepsilon_2 p_4}{p_3} = (-1)^{\frac{1}{2}(p_3-1)\pdot\frac{1}{2}(\varepsilon_2 p_4-1)} \EISleg{p_3}{p_4}, \\
\EISdots{16} \\
\EISleg{p_n}{p_{n+1}} = \EISleg{\varepsilon_n}{p_{n+1}} = (-1)^{\frac{1}{2}(p_{n+1}-1)\pdot\frac{1}{2}(\varepsilon_n-1)},
\end{array}\right.
\]
\Pg{27:318}und hieraus erhält man durch successive Substitution die Formel
\[ \EISleg{p}{p_1} = (-1)^{\frac{1}{2}(p_1-1)\pdot\frac{1}{2}(\varepsilon p_2-1)+\frac{1}{2}(p_2-1)\cdot\frac{1}{2}(\varepsilon_1 p_3-1)+\EISdots{4}+\frac{1}{2}(p_{n+1}-1)\cdot\frac{1}{2}(\varepsilon_n-1)}, \]
in welcher der Beweis für die Richtigkeit des Satzes liegt.

Aus den Gleichungen (\emph{A}.) findet sich leicht die folgende:
\[ \frac{p}{p_1} = k + \cfrac{\varepsilon}{k_1 + \cfrac{\varepsilon_1}{k_2 + \cfrac{\varepsilon_2}{\begin{array}{c} \mathrm{etc.} \\ \ddots \\ \hline k_n + \varepsilon_n, \end{array}}}} \]
und da $k$, $k_1$ etc. lauter \emph{gerade} Zahlen sein müssen, so sieht man, daß die Bestimmung des Werthes von $\EISleg{p}{p_1}$ auf die Entwicklung von $\frac{p}{p_1}$ in einen Kettenbruch hinauskommt, dessen Zähler von der Form $\pm 1$, und dessen Nenner sämmtlich gerade Zahlen sind.

\emph{Beispiel}. Es sei der Werth von $\EISleg{773}{343}$ zu finden. Hier gestaltet sich die Rechnung wie folgt:
\[ \begin{array}{rrrrrr}
\multicolumn{1}{r|}{343} & \multicolumn{1}{r|}{773} & 2 & & & \\
 & \multicolumn{1}{r|}{686} & & & & \\ \cline{2-2}
 & \multicolumn{1}{r|}{87} & \multicolumn{1}{r|}{343} & 4 & & \\
 & & \multicolumn{1}{r|}{348} & & & \\ \cline{3-3}
 & & \multicolumn{1}{r|}{-5} & \multicolumn{1}{r|}{87} & 18 & \\
 & & & \multicolumn{1}{r|}{90} & & \\ \cline{4-4}
 & & & \multicolumn{1}{r|}{-3} & \multicolumn{1}{r|}{5} & 2 \\
 & & & & \multicolumn{1}{r|}{6} & \\ \cline{5-5}
 & & & & \multicolumn{1}{r|}{-1} & \\
\end{array} \]
Man bilde hiernach das System
\[ \begin{array}{rcr@{}rcr|c}
 & & & & & \multicolumn{1}{r}{} & \text{Randzahlen.} \\
773 & = & 2\pdot & 343 & + & 87 & 1 \\
343 & = & 4\pdot & 87 & - & 5 & 1 \\
87 & = & 18\pdot & 5 & - & 3 & 0 \\
5 & = & 2\pdot & 3 & - & 1 & 1 \\ \cline{2-7}
\multicolumn{7}{c}{\text{Summe der Randzahlen} = 3}
\end{array} \]
Also ist
\[ \EISleg{773}{343} = -1. \]

\Closing{Berlin im Februar 1844.}

\par\Needspace{20\baselineskip}%
\Paper{E15}{24}{Eigenschaften und Beziehungen der Ausdrücke, welche bei der Auflösung der allgemeinen cubischen Gleichungen erscheinen.}{(Von Herrn Stud. G. \emph{Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~319--321 (\emph{Mathematische Werke}, no.~14)}{Crelle 27 (1844)}{Eigenschaften und Beziehungen der Ausdrücke, welche bei der Auflösung der allgemeinen cubischen Gleichungen erscheinen.}%
\EIShyph{german}%
\leavevmode \Pg{27:319}Als ich im ersten Hefte des 27ten Bandes dieses Journals die allgemeine Auflösung der Gleichungen von den ersten 4 Graden mittheilte, versprach ich, bei einer andern Gelegenheit auf die Eigenschaften der in die Auflösungsformeln eingehenden Ausdrücke zurückzukommen. Vielleicht wird es einigen Lesern nicht unangenehm sein, wenn ich hier dieses Versprechen wenigstens in Beziehung auf die cubischen Gleichungen erfülle.

Die Aufgabe, eine allgemeine cubische Gleichung aufzulösen, ist identisch mit derjenigen, die homogene Function
\[
a x^3 + 3 b x^2 y + 3 c x y^2 + d y^3 = \varPhi
\]
in ihre 3 \emph{linearen} Factoren zu zerfällen. Man kann diese Zerfällung auf doppelte Weise ausführen, je nachdem man nämlich in der Gleichung
\[
\varPhi = 0
\]
entweder $x$ oder $y$ als die Unbekannte ansieht. Im ersten Falle findet man, daß $a^2 \varPhi$ in das Product dreier Factoren zerfällt, von denen jeder die Form
\[
a x + \left(b + \sqrt[3]{\left(\frac{1}{2}\left(a_1 + a \sqrt{\boldsymbol{D}}\right)\right)} + \sqrt[3]{\left(\frac{1}{2}\left(a_1 - a \sqrt{\boldsymbol{D}}\right)\right)}\right) y \tag*{1.}
\]
hat, und wo die Werthe der Cubikwurzeln so zu nehmen sind, daß ihr Product
\[
= \boldsymbol{A} = b^2 - a c
\]
wird.

Im zweiten Falle erhält man die Zerlegung von $d^2 \pdot \varPhi$ in das Product dreier linearer Factoren von der Form
\[
d y + \left(c + \sqrt[3]{\left(\frac{1}{2}\left(d_1 + d \sqrt{\boldsymbol{D}}\right)\right)} + \sqrt[3]{\left(\frac{1}{2}\left(d_1 - d \sqrt{\boldsymbol{D}}\right)\right)} \right. x, \tag*{2.}
\]
wo das Product der Cubikwurzeln
\[
= \boldsymbol{C} = c^2 - b d
\]
sein muß.

\leavevmode \Pg{27:320}Die Werthe von $a_1$, $d_1$, $\boldsymbol{D}$ sind
\begin{align*}
a_1 &= a^2 d - 3abc + 2b^3,\\
d_1 &= d^2 a - 3dcb + 2c^3,\\
\boldsymbol{D} &= a^2 d^2 - 3b^2 c^2 + 4ac^3 + 4db^3 - 6abcd.
\end{align*}
Zu den beiden Ausdrücken $a_1$ und $d_1$ gesellen sich noch die beiden andern
\begin{align*}
b_1 &= abd - 2ac^2 + b^2 c,\\
c_1 &= dca - 2db^2 + c^2 b,
\end{align*}
und zu $\boldsymbol{A}$ und $\boldsymbol{C}$ der folgende:
\[ \boldsymbol{B} = bc - ad. \]
Diese Ausdrücke von $a_1$, $b_1$, $c_1$, $d_1$, $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ und $\boldsymbol{D}$ bilden zusammen mit den Coëfficienten $a$, $b$, $c$, $d$ ein in sich abgerundetes Ganze.

Wenn man aus den Ausdrücken von $-a_1$, $-b_1$, $c_1$ und $d_1$ vier neue auf dieselbe Art entstehen läßt, wie jene aus $a$, $b$, $c$, $d$ entstanden sind, so erhält man resp.
\[ -a\boldsymbol{D}^2, \quad -b\boldsymbol{D}^2, \quad -c\boldsymbol{D}^2, \quad -d\boldsymbol{D}^2. \]
Die Ausdrücke $a_1$, $b_1$, $c_1$, $d_1$ werden aus den \emph{partiellen Differentialquotienten} von $\boldsymbol{D}$ nach $d$, $c$, $b$, $a$ gefunden, wenn man diese letzteren resp. mit
\[ \tfrac{1}{2}, \quad -\tfrac{1}{6}, \quad -\tfrac{1}{6} \quad \mathrm{und} \quad \tfrac{1}{2} \]
multiplicirt.

Die drei Formen
\begin{align*}
ax^3 + 3bx^2y + 3cxy^2 + dy^3 &= \varPhi,\\
-a_1x^3 - 3b_1x^2y + 3c_1xy^2 + d_1y^3 &= \varPhi_1,\\
\boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2 &= \boldsymbol{F}
\end{align*}
hangen auf das innigste mit einander zusammen. Wenn man auf alle drei eine lineare Substitution
\begin{align*}
x &= \lambda x' + \mu y',\\
y &= \nu x' + \varrho y',
\end{align*}
deren Nenner
\[ \lambda\varrho - \mu\nu = 1 \]
ist, anwendet, so wird man das merkwürdige Verhalten wahrnehmen, daß zwischen den Coëfficienten der \emph{drei neuen Formen} $\varPhi'$, $\varPhi'_1$ und $\boldsymbol{F}'$ in $x'$, $y'$ \emph{genau dieselben} Relationen Statt finden, wie zwischen denen von $\varPhi$, $\varPhi_1$, $\boldsymbol{F}$: ein Umstand, der besonders eine wichtige Grundlage für zahlentheoretische Untersuchungen bildet. \Pg{27:321}Der Ausdruck $\boldsymbol{D}$, den man \emph{Determinante} von $\varPhi$ nennen kann, ist zugleich die Determinante von $\boldsymbol{F}$, weil
\[ \boldsymbol{D} = \boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C} \]
ist. Die Determinante von $\varPhi_1$ ist dann $\boldsymbol{D}^3$. Diese Determinante bleibt bei jeder linearen Substitution, deren Nenner $= 1$ ist, \emph{unverändert}.

Bemerkenswerth sind, außer mehreren andern, die folgenden identischen Gleichungen:
\begin{gather*}
4\boldsymbol{A}^3 = a_1^2 - \boldsymbol{D}a^2, \qquad 4\boldsymbol{C}^3 = d_1^2 - \boldsymbol{D}d^2,\\
\begin{aligned}
\boldsymbol{A}^2 &= \boldsymbol{A}b^2 - \boldsymbol{B}ab + \boldsymbol{C}a^2,\\
\boldsymbol{A}\boldsymbol{C} &= \boldsymbol{A}c^2 - \boldsymbol{B}bc + \boldsymbol{C}b^2,\\
\boldsymbol{C}^2 &= \boldsymbol{A}d^2 - \boldsymbol{B}cd + \boldsymbol{C}c^2,
\end{aligned}\\
\boldsymbol{A}c - \boldsymbol{B}b + \boldsymbol{C}a = \boldsymbol{A}d - \boldsymbol{B}c + \boldsymbol{C}b = 0,
\end{gather*}
\begin{align*}
a_1 &= 2\boldsymbol{A}b - \boldsymbol{B}a,\\
b_1 &= \phantom{-}\boldsymbol{A}c - \boldsymbol{C}a = +2\boldsymbol{A}c - \boldsymbol{B}b = +\boldsymbol{B}b - 2\boldsymbol{C}a,\\
c_1 &= -\boldsymbol{A}d + \boldsymbol{C}b = -2\boldsymbol{A}d + \boldsymbol{B}c = -\boldsymbol{B}c + 2\boldsymbol{C}b,\\
d_1 &= -\boldsymbol{B}d + 2\boldsymbol{C}c.
\end{align*}

Interessant ist noch die Aufgabe, \emph{a posteriori} die \emph{Identität} der beiden Zerlegungen (1.) und (2.) nachzuweisen; was ich dem Leser überlasse.

\Closing{Berlin, 3. März 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E16}{25}{Neuer und elementarer Beweis des Legendreschen Reciprocitäts-Gesetzes.}{(Von Herrn Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~322--329 (\emph{Mathematische Werke}, no.~15)}{Crelle 27 (1844)}{Neuer und elementarer Beweis des Legendreschen Reciprocitäts-Gesetzes.}%
\EIShyph{german}%
\leavevmode \Pg{27:322}Nicht leicht möchte die Geschichte eines mathematischen Satzes ein größeres Interesse darbieten, als die des berühmten Fundamentaltheorems für die quadratischen Reste. Man weiß, daß alle Bemühungen der größten Mathematiker vor \emph{Gauß} an dieser steilen Klippe gescheitert sind, bis es endlich diesem Einzigen gelang, den verborgenen Pfad zu entdecken und bis zum Ziele vorzudringen. Er ist aber auch der Einzige geblieben, der in dieser Hinsicht etwas geleistet hat. Seit einer Reihe von fast dreißig Jahren ist den sechs Beweisen, welche \emph{Gauß} von dem Satze gegeben hat, kein neuer hinzugefügt worden; und dies scheint weniger darin seinen Grund gehabt zu haben, daß man den Gegenstand als abgethan betrachtete, sondern vielmehr in der Schwierigkeit, die sich, selbst nach dem bereits Geleisteten, der Auffindung eines neuen Weges entgegenstellte.

Der neue Beweis, den wir in dieser Abhandlung mittheilen wollen, ist ganz elementarer Art. Er dürfte, außer der Einfachheit, besonders Das als einen Vorzug in Anspruch nehmen, daß eine Operation, von deren Ausführbarkeit die Richtigkeit des Satzes abhängt, durch eine rein analytische Transformation allgemein ausführbar gemacht wird.

Wenn nämlich $p$ und $q$ irgend zwei ungerade Primzahlen bezeichnen, und $\EISleg{q}{p}$ das bekannte Legendresche Zeichen ist, so kommt der ganze Beweis darauf hinaus, die angezeigte Division
\[ \frac{(-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}\cdot p^{\frac{1}{2}(q-1)} - \EISleg{q}{p}}{q} \]
wirklich auszuführen, d. h. den Dividendus so umzuformen, daß er in der That durch den Divisor theilbar wird, oder die ganze Zahl $\mathfrak{G}$ allgemein so \Pg{27:323}zu bestimmen, daß der Ausdruck ($\varDelta$)
\[(-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}\pdot p^{\frac{1}{2}(q-1)} - \EISleg{q}{p} = \mathfrak{G}q \quad \text{wird.}\]

I. Es seien $\alpha_1, \alpha_2, \alpha_3, \EISdots{4}\, \alpha_\mu$ allgemeine Glieder der Reihe
\[1,\ 2,\ 3,\ \EISdots{4}\ p-1. \tag*{($\omega$.)}\]
Man bilde den Ausdruck
\[\EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_\mu}{p} = \boldsymbol{E},\]
dessen Werth offenbar nur die \emph{Einheit} mit dem positiven oder negativen Zeichen sein kann, und bezeichne die Summe
\[\EISsum\EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_\mu}{p}, \tag*{2.}\]
welche sich über alle Werthe von
\[\alpha_1,\ \alpha_2,\ \alpha_3,\ \EISdots{4}\ \alpha_\mu \tag*{($\alpha$.)}\]
erstreckt, durch $\psi(\mu)$. Da diese Summe nichts anders ist als die Potenz
\[\left[\EISsum_{\sigma=1}^{\sigma=p-1}\EISleg{\sigma}{p}\right]^{\mu},\]
und da $\EISsum_{\sigma=1}^{\sigma=p-1}\EISleg{\sigma}{p} = 0$ ist, so hat man
\[\psi(\mu) = 0. \tag*{3.}\]

II. Die Glieder der Summe $\psi(\mu)$ lassen sich in eine Anzahl $p$ von Partialgruppen zerlegen. Da nämlich für jedes Glied $\boldsymbol{E}$ derselben die Summe
\[\alpha_1+\alpha_2+\alpha_3+\EISdots{4}+\alpha_\mu = s\]
einer der $p$ Zahlen $0,\ 1,\ 2,\ \EISdots{4}\ p-1$ nach dem $\mathrm{mod.}\,p$ congruent werden muß, so rechnen wir in die erste Partialgruppe alle diejenigen Glieder $\boldsymbol{E}$, für welche $s \equiv 0\;(\mathrm{mod.}\,p)$ ist; in die zweite Partialgruppe alle diejenigen, für welche $s \equiv 1\;(\mathrm{mod.}\,p)$ ist, u. s. w.: allgemein, in die $\nu+1$te Partialgruppe alle diejenigen Glieder $\boldsymbol{E}$, für welche
\[\alpha_1+\alpha_2+\alpha_3+\EISdots{4}+\alpha_\mu \equiv \nu\;(\mathrm{mod.}\,p) \tag*{4.}\]
ist. Wir bezeichnen die $p$ Partialreihen, in welche auf diese Weise $\psi(\mu)$ zerfällt, der Reihe nach durch
\[\psi(\mu,0),\ \ \psi(\mu,1),\ \ \psi(\mu,2),\ \ \EISdots{4}\ \ \psi(\mu,\nu),\ \ \EISdots{4}\ \ \psi(\mu,p-1). \tag*{5.}\]

\leavevmode \Pg{27:324}III. Die Reihen $\psi(\mu, \nu)$ besitzen mehrere merkwürdige Eigenschaften. Man hat zunächst offenbar
\[ \psi(\mu, 0) + \psi(\mu, 1) + \EISdots{4} + \psi(\mu, p - 1) = \psi(\mu) = 0. \tag*{6.} \]
Ich behaupte ferner, daß für jeden \emph{nicht durch $p$ theilbaren} Werth von $k$,
\[ \psi(\mu, k) = \EISleg{k}{p}^{\mu} \psi(\mu, 1) \quad \mathrm{ist.} \tag*{7.} \]
In der That genügt es, in die für $\psi(\mu, k)$ stattfindende Bedingungscongruenz
\[ \alpha_1 + \alpha_2 + \EISdots{4} + \alpha_\mu \equiv k \;(\mathrm{mod.}\,p) \]
und in das allgemeine Glied der Summe selbst,
\[ \alpha_1 \equiv k\beta_1, \quad \alpha_2 \equiv k\beta_2, \quad \EISdots{4} \quad \alpha_\mu \equiv k\beta_\mu \;(\mathrm{mod.}\,p) \]
zu substituiren, und zu bedenken, daß $\beta_1$, $\beta_2$, \EISdots{4} $\beta_\mu$ dann selbst wieder allgemeine Glieder der Reihe ($\omega$.) werden, um sich von der Richtigkeit der Formel (7.) zu überzeugen. Es ergiebt sich hieraus, daß für einen \emph{geraden Werth} von $\mu$,
\[ \psi(\mu, 1) = \psi(\mu, 2) = \mathrm{etc.} \EISdots{4} = \psi(\mu, p - 1), \tag*{8.} \]
also auch, wegen (6.),
\begin{gather*}
\psi(\mu, 0) + (p - 1)\psi(\mu, 1) = 0 \quad \mathrm{und} \tag*{9.} \\
\psi(\mu, 0) - \psi(\mu, 1) = -p\psi(\mu, 1), \tag*{10.}
\end{gather*}
dagegen für einen \emph{ungeraden Werth} von $\mu$,
\begin{gather*}
\psi(\mu, k) = \EISleg{k}{p} \psi(\mu, 1), \tag*{11.} \\
\psi(\mu, 1) + \psi(\mu, 2) + \EISdots{4} + \psi(\mu, p - 1) = 0 \quad \mathrm{und} \tag*{12.} \\
\psi(\mu, 0) = 0 \quad \mathrm{ist.} \tag*{13.}
\end{gather*}

IV. Um den Werth der Summen $\psi(\mu, \nu)$ vollständig bestimmen zu können, bilde man eine Recursionsformel, durch welche die Summen $\psi(\mu, \nu)$ in die einfacheren $\psi(\mu - 1, \nu)$ ausgedrückt werden.

Man erhält nach der Definition:
\begin{align*}
\psi(\mu, \nu) = {} & \EISsum \EISleg{\alpha_1}{p} \EISleg{\alpha_2}{p} \EISdots{4} \EISleg{\alpha_{\mu-1}}{p} \EISleg{\alpha_\mu}{p} \\
& \qquad \{\alpha_1 + \alpha_2 + \EISdots{4} + \alpha_{\mu-1} + \alpha_\mu \equiv \nu \;(\mathrm{mod.}\,p)\}.
\end{align*}
Schreibt man das allgemeine Glied $\boldsymbol{E}$ der Summe so:
\[ \EISleg{\alpha_\mu}{p} \times \EISleg{\alpha_1}{p} \EISleg{\alpha_2}{p} \EISdots{4} \EISleg{\alpha_{\mu-1}}{p}, \]
\Pg{27:325}und die Bedingungscongruenz so:
\[ \alpha_1 + \alpha_2 + \EISdots{4} + \alpha_{\mu-1} \equiv \nu - \alpha_\mu \;(\mathrm{mod.}\,p), \]
so zeigt sich auf der Stelle, daß die Relation
\[ \tag*{14.} \psi(\mu, \nu) = \EISsum \EISleg{\alpha_\mu}{p} \psi(\mu - 1, \nu - \alpha_\mu) \]
Statt findet, wo das $\EISsum$ zur Rechten eine \emph{einfache} Summe anzeigt, die sich auf die Werthe von $\alpha_\mu$ bezieht. Es sei, um diese Recursionsformel anzuwenden, zuerst $\nu = 0$. Für diesen Fall giebt die Formel
\[ \psi(\mu, 0) = \EISsum \EISleg{\alpha_\mu}{p} \psi(\mu - 1, -\alpha_\mu). \]
Da $-\alpha_\mu$ nicht durch $p$ theilbar ist, so hat man nach (7.)
\[ \psi(\mu - 1, -\alpha_\mu) = \EISleg{-\alpha_\mu}{p}^{\mu-1} \psi(\mu - 1, 1). \]
Setzt man diesen Werth hinein, so kommt
\[ \psi(\mu, 0) = \EISsum \EISleg{-\alpha_\mu}{p}^{\mu} \pdot \EISleg{-1}{p} \psi(\mu - 1, 1). \]
Aber $\EISsum \EISleg{-\alpha_\mu}{p}^{\mu}$ ist offenbar $= p - 1$ oder $= 0$, je nachdem $\mu$ \emph{gerade} oder \emph{ungerade} ist: also erhält man endlich
\[ \tag*{15.} \psi(\mu, 0) = \EISleg{-1}{p} (p - 1) \psi(\mu - 1, 1), \quad \mathrm{oder} \quad = 0, \]
je nachdem $\mu$ \emph{gerade} oder \emph{ungerade} ist.

Um ebenso $\psi(\mu, k)$ zu bestimmen, wenn $k$ nicht durch $p$ theilbar ist, bemerke ich, daß für einen \emph{geraden} Werth von $\mu$ diese Summe schon durch (15.) mitgegeben ist. In der That, die Formel (9.) giebt
\[ \psi(\mu, k) = \frac{-1}{p - 1} \psi(\mu, 0), \]
also erhält man aus (15.)
\[ \tag*{16.} \psi(\mu, k) = - \EISleg{-1}{p} \psi(\mu - 1, 1); \quad \mu \text{ \textit{gerade}.} \]
Um endlich den Werth von $\psi(\mu, k)$ auszudrücken, wenn $\mu$ \emph{ungerade} ist, bedienen wir uns wieder der Recursionsformel (14.). Sie giebt
\[ \psi(\mu, k) = \EISsum \EISleg{\alpha_\mu}{p} \psi(\mu - 1, k - \alpha_\mu). \]
Dasjenige Glied der Reihe zur Rechten, welches dem Werthe $\alpha_\mu = k$ entspricht, liefert $\EISleg{k}{p} \psi(\mu - 1, 0)$; für alle übrigen Glieder ist $k - \alpha_\mu$ \emph{nicht} \Pg{27:326}durch $p$ theilbar, und da $\mu - 1$ eine \emph{gerade} Zahl ist, so kann man die Gleichungen (8.) benutzen, und man sieht, daß alle Glieder der obigen Reihe, mit Ausnahme des schon erhaltenen, gefunden werden, wenn man den gemeinschaftlichen Factor $\psi(\mu - 1, 1)$ nach und nach mit
\[ \EISleg{1}{p}, \; \EISleg{2}{p}, \; \EISdots{4}\; \EISleg{k-1}{p}, \; \EISleg{k+1}{p}, \; \EISdots{4}\; \EISleg{p-1}{p} \]
multiplicirt, so daß sich die Reihe folgendermaßen schreiben läßt:
\begin{align*}
\EISleg{k}{p}\psi(\mu - 1, 0) + \EISsum_{\sigma=1}^{\sigma=p-1}\EISleg{\sigma}{p}\psi(\mu - 1, 1) - \EISleg{k}{p}\psi(\mu - 1, 1)& \\
&= \EISleg{k}{p}\pdot[\psi(\mu - 1, 0) - \psi(\mu - 1, 1)] \\
&= -\EISleg{k}{p}p\psi(\mu - 1, 1) \quad (\text{nach (10.)}).
\end{align*}
Wir erhalten also
\[ \psi(\mu, k) = -\EISleg{k}{p}p\psi(\mu - 1, 1); \quad \mu \text{ \textit{ungerade};} \tag*{17.} \]
und namentlich für $k = 1$,
\[ \psi(\mu, 1) = -\EISleg{-1}{p}\psi(\mu - 1, 1), \text{ oder } = -p\psi(\mu - 1, 1), \tag*{18.} \]
je nachdem $\mu$ \emph{gerade} oder \emph{ungerade} ist.

V. Die Formel (18.) liefert nach und nach das System von Gleichungen
\begin{align*}
\psi(2\lambda + 1, 1) &= -p\psi(2\lambda, 1), \\
\psi(2\lambda, 1) &= -\EISleg{-1}{p}\psi(2\lambda - 1, 1), \\
\psi(2\lambda - 1, 1) &= -p\psi(2\lambda - 2, 1), \\
\psi(2\lambda - 2, 1) &= -\EISleg{-1}{p}\psi(2\lambda - 3, 1), \\
\EISdotline \\
\psi(3, 1) &= -p\psi(2, 1), \\
\psi(2, 1) &= -\EISleg{-1}{p}\psi(1, 1).
\end{align*}
Multiplicirt man alle diese Gleichungen mit einander, hebt auf beiden Seiten den gemeinschaftlichen Factor
\[ \psi(2\lambda, 1)\psi(2\lambda - 1, 1)\EISdots{4}\psi(2, 1) \]
heraus, und bemerkt, daß $\psi(1, 1) = \EISleg{1}{p} = 1$ und $\EISleg{-1}{p} = (-1)^{\frac{1}{2}(p-1)}$ ist, \Pg{27:327}so erhält man
\[ \psi(2\lambda + 1, 1) = (-1)^{\frac{1}{2}(p-1)\pdot\lambda}\pdot p^{\lambda}, \tag*{19.} \]
und hieraus noch nach (18.)
\[ \psi(2\lambda, 1) = -(-1)^{\frac{1}{2}(p-1)\pdot\lambda}\pdot p^{\lambda-1}. \tag*{20.} \]

VI. Ist jetzt $q$ eine zweite, von $p$ verschiedene ungerade Primzahl, so hat man nach (19.)
\[ \psi(q, 1) = (-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}\pdot p^{\frac{1}{2}(q-1)}. \tag*{21.} \]

Wir wollen nun untersuchen, ob in der Summe
\begin{gather*}
\psi(q, 1) = \EISsum \EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_q}{p} \\
\{\alpha_1 + \alpha_2 + \EISdots{4} + \alpha_q \equiv 1 \;(\mathrm{mod.}\,p)\}
\end{gather*}
Glieder vorkommen können, für welche gleichzeitig
\[ \alpha_1 = \alpha_2 = \alpha_3 = \mathrm{etc.} = \alpha_q \quad \mathrm{ist.} \tag*{22.} \]
Diese Bedingungen erfordern die folgende,
\[ q\alpha_1 \equiv 1 \;(\mathrm{mod.}\,p): \]
eine Congruenz, welche nur für einen einzigen Werth $\alpha_1 = r$ erfüllt wird. Es existirt also nur ein einziges Glied in $\psi(q, 1)$, für welches alle Elemente $\alpha$ einander gleich sind, und der Werth dieses Gliedes ist
\[ \EISleg{r}{p}^{q} = \EISleg{r}{p} = \EISleg{q}{p}. \]
Schließen wir dieses Glied von der Summe $\psi(q, 1)$ \emph{aus,} so kommt
\[ (-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}\pdot p^{\frac{1}{2}(q-1)} - \EISleg{q}{p} = \varDelta = \EISsum \EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_q}{p}, \tag*{23.} \]
wo in der Summe zur Rechten $\alpha_1$, $\alpha_2$, \EISdots{4}\, $\alpha_q$ sämmtlich allgemeine Glieder der Reihe 1, 2, 3, \EISdots{4}\, $p - 1$ vorstellen, und wo alle Combinationen genommen werden müssen, für welche den beiden Bedingungen genügt wird, daß erstens
\[ \alpha_1 + \alpha_2 + \EISdots{4} + \alpha_q \equiv 1 \;(\mathrm{mod.}\,p), \tag*{24.} \]
und daß zweitens
\[ \text{\emph{nicht gleichzeitig}} \quad \alpha_1 = \alpha_2 = \mathrm{etc.} = \alpha_q \quad \mathrm{sei.} \tag*{25.} \]

Der Ausdruck $\varDelta$ erscheint hier in der \emph{elementarsten} Weise dargestellt, in welcher man überhaupt eine ganze Zahl zerfällen kann; nämlich als \emph{ein Aggregat von positiven und negativen \textit{Einheiten}.} Sehen wir jetzt, ob sich unter dieser Form die \emph{Division} durch die Primzahl $q$ wird verrichten lassen.

\leavevmode \Pg{27:328}VII. Es sei
\[ \alpha_1 = m_1, \quad \alpha_2 = m_2, \quad \EISdots{4} \quad \alpha_q = m_q \]
irgend ein System von Werthen, welches den Bedingungen genügt, denen die Elemente $\alpha$ in (24.) und (25.) unterworfen sind, so daß
\begin{gather*}
m_1 + m_2 + \EISdots{4} + m_q \equiv 1 \;(\mathrm{mod.}\,p), \tag*{26.} \\
\text{\textit{und daß nicht zugleich}}\quad m_1 = m_2 = \mathrm{etc.} = m_q. \tag*{27.}
\end{gather*}
Dann genügen offenbar die folgenden $q$ Systeme, welche durch cyclische Permutation der Elemente aus einander entstehen und von denen das erste das vorgelegte ist, nemlich
\[ \left\{\begin{array}{llllll}
m_1, & m_2, & m_3, & \EISdots{4} & m_{q-1}, & m_q, \\
m_2, & m_3, & m_4, & \EISdots{4} & m_q, & m_1, \\
m_3, & m_4, & m_5, & \EISdots{4} & m_1, & m_2, \\
\multicolumn{6}{l}{\EISdots{13}} \\
m_q, & m_1, & m_2, & \EISdots{4} & m_{q-2}, & m_{q-1},
\end{array}\right. \tag*{28.} \]
allen den Bedingungen (24.) und (25.); wie unmittelbar aus der symmetrischen Natur von (26.) und (27.) in Beziehung auf ihre Elemente klar ist. Diese $q$ Systeme sind alle von einander \emph{verschieden,} weil $q$ eine Primzahl ist und \emph{nicht} alle Elemente einander gleich sind; sie ertheilen aber dem allgemeinen Gliede der Summe (23.) alle genau \emph{denselben} Werth. Es folgt hieraus, daß die Totalsumme (23.) in eine Anzahl von Gruppen getheilt werden kann, so daß jede Gruppe $q$ \emph{einander gleiche} Glieder enthält; und somit ist die Theilbarkeit unseres Ausdrucks $\varDelta$ durch $q$ erwiesen. Es ist leicht, hiernach den Quotienten selbst hinzuschreiben. Derselbe ist
\[ \frac{(-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}\, p^{\frac{1}{2}(q-1)} - \EISleg{q}{p}}{q} = \mathfrak{G} = \EISsum \EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_q}{q\Sic{58}}; \tag*{29.} \]
wo sich die Summe über alle Werthe der verschiedenen $\alpha$ erstreckt, welche den in (24.) und (25.) ausgesprochenen Bedingungen genügen, wo aber noch die Beschränkung hinzutritt, daß von je $q$ Systemen, welche auseinander durch \emph{cyclische} Permutation der Elemente wie in (28.) entstehen, immer \emph{nur ein einziges} genommen werden muß.

VIII. Das Legendresche Reciprocitätsgesetz ist eine unmittelbare Folgerung der eben veranstalteten Umformung. In der That, wie eben gezeigt wurde, ist
\Pg{27:329}%
\[ (-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}\,p^{\frac{1}{2}(q-1)} - \EISleg{q}{p} \quad \text{durch } q \text{ theilbar;} \]
außerdem ist aber
\[ p^{\frac{1}{2}(q-1)} \equiv \EISleg{p}{q} \;(\mathrm{mod.}\,q), \]
folglich ist auch
\[ (-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}\EISleg{p}{q} - \EISleg{q}{p} \]
durch $q$ theilbar, was nicht anders geschehen kann, als wenn
\[ \EISleg{q}{p} = (-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}\EISleg{q}{p\Sic{59}} \tag*{30.} \]
ist; was zu beweisen war.

\Closing{Berlin im April 1844.}

\par\Needspace{22\baselineskip}%
\Paper{E17}{4}{Nachtrag zum cubischen Reciprocitätssatze für die aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen. Criterien des cubischen Characters der Zahl 3 und ihrer Theiler.}{(Von Herrn Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~28--35 (\emph{Mathematische Werke}, no.~11)}{Crelle 28 (1844)}{Nachtrag zum cubischen Reciprocitätssatze für die aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen. Criterien des cubischen Characters der Zahl 3 und ihrer Theiler.}%
\EIShyph{german}%
\leavevmode \Pg{28:28}Wir haben gesehen (4tes Heft 27ten Bandes d. Journ.), daß die Frage nach dem cubischen Character jeder ganzen complexen Zahl immer auf eine einfachere Aufgabe zurückgeführt werden kann, bei welcher es sich nur um den cubischen Character von \emph{Primzahlen} handelt. Ist nemlich $\boldsymbol{M}$ eine beliebig gegebene ganze complexe Zahl, so kann man immer
\[ \boldsymbol{M} = (-1)^{\lambda}\varrho^{\mu}(1-\varrho)^{\nu}f^{\alpha}f'^{\beta}f''^{\gamma}\,\EISdots{4} \]
setzen, wo alle Exponenten positive ganze Zahlen sind, während $f, f', f'', \EISdots{3}$ primäre complexe Primzahlen bezeichnen; und dann hat man, nach einem in der Abhandlung (§.~2.) bewiesenen Satze,
\[ \left[\frac{\boldsymbol{M}}{l}\right] = \left[\frac{-1}{l}\right]^{\lambda}\left[\frac{\varrho}{l}\right]^{\mu}\left[\frac{1-\varrho}{l}\right]^{\nu}\left[\frac{f}{l}\right]^{\alpha}\left[\frac{f'}{l}\right]^{\beta}\left[\frac{f''}{l}\right]^{\gamma}, \]
wo $l$ einen gegebenen Modul bezeichnet, der immer primär, d. h. $\equiv -1 \;(\mathrm{mod.}\,3)$, und nicht in $\boldsymbol{M}$ aufgehend angenommen werden soll. Es bleiben also nur \emph{vier} Fragen zu lösen, nämlich, Criterien des cubischen Characters anzugeben:

1) für die Zahl $-1$,

2) für die complexe Einheit $\varrho$,

3) für $1-\varrho$, und endlich

4) für die primären complexen Primzahlen.

Die erste Aufgabe findet sich sofort gelöset, da, wegen $(-1)^3 = -1$, immer $\left[\frac{-1}{l}\right] = 1$ ist. Die Lösung der zweiten Aufgabe giebt die Formel
\[ \left[\frac{\varrho}{l}\right] = \varrho^{\frac{1}{3}(\boldsymbol{N}(l)-1)}, \]
welche sich unmittelbar aus der Definition des symbolischen Zeichens ergiebt. Sie läßt sich in folgendem Satze aussprechen:

„Der cubische Character von $\varrho$ in Beziehung auf die primäre complexe Primzahl $l$ ist 0, 1 oder 2, je nachdem die Norm von $l$ von der Form $9n+1$, $9n+4$ oder $9n+7$ ist.”

\leavevmode \Pg{28:29}Die vierte der obigen Aufgaben wird durch das Reciprocitätsgesetz gelöset, nemlich durch den Satz:

„Wenn $l \equiv l' \equiv -1 \;(\mathrm{mod.}\,3.)$ zwei primäre complexe Primzahlen mit verschiedener Norm sind, so ist $\left[\frac{l'}{l}\right] = \left[\frac{l}{l'}\right]$.”

Wir haben den strengen und allgemeinen Beweis dieses Satzes gegeben. Aber dieser Satz lehrt nichts in Beziehung auf die Zahl 3 und ihre Theiler. Es bleibt also zur Vervollständigung der Theorie der cubischen Charactere noch die Lösung der dritten Aufgabe übrig, d. h. es ist ein Satz aufzustellen, welcher die Criterien giebt, nach denen auf eine einfache Weise alle primären Primzahlen $l$ in drei Classen getheilt werden können, je nachdem für dieselben $\left[\frac{1-\varrho}{l}\right] = 1$, oder $= \varrho$, oder $= \varrho^2$ ist. Soviel mir bekannt, fehlt noch dieser Satz, obgleich derselbe zu einer vollständigen Theorie unentbehrlich ist; die Primzahl $1 - \varrho$ spielt hier dieselbe Rolle, wie die Zahl 2 in der Theorie der quadratischen Reste. Durch die folgenden Betrachtungen wird man zu dem gewünschten Ziele gelangen. Es ist $(1 - \varrho)^2 = 1 - 2\varrho + \varrho^2 = -3\varrho$, also
\begin{align*}
\left[\frac{1-\varrho}{l}\right]^2 &= \left[\frac{3}{l}\right]\left[\frac{\varrho}{l}\right] = \left[\frac{3}{l}\right]\cdot\varrho^{\frac{1}{3}(\boldsymbol{N}(l)-1)} \quad \mathrm{und} \\
\left[\frac{1-\varrho}{l}\right] &= \left[\frac{3}{l}\right]^2\cdot\varrho^{\frac{2}{3}(\boldsymbol{N}(l)-1)}.
\end{align*}
Ist nun zuerst $l$ eine reelle Primzahl $3n + 2$, so ist $\left[\frac{3}{l}\right] = 1$, also ganz einfach
\[ \left[\frac{1-\varrho}{l}\right] = \varrho^{\frac{2}{3}(\boldsymbol{N}(l)-1)}. \]
Ist aber $l$ eine zweigliedrige primäre Primzahl $= a + b\varrho$, so hängt die Bestimmung des Werths von $\left[\frac{1-\varrho}{l}\right]$ von dem des Ausdrucks $\left[\frac{3}{l}\right]$ ab. Dieser letztere nun wird durch folgenden Lehrsatz gefunden.

„Wenn $l = a + b\varrho$ eine primäre complexe Primzahl ist, so daß also $a \equiv -1 \;(\mathrm{mod.}\,3)$, $b \equiv 0 \;(\mathrm{mod.}\,3)$ ist, so hat man
\[ \left[\frac{3}{a + b\varrho}\right] = \varrho^{\frac{2}{3}b}, \]
oder
\begin{align*}
\left[\frac{3}{l}\right] &= 1 \text{ für } l \equiv 2,\ 5,\ 8 \;(\mathrm{mod.}\,9), \\
\left[\frac{3}{l}\right] &= \varrho, \text{ für } l \equiv 2 + 6\varrho,\ 5 + 6\varrho,\ 8 + 6\varrho \;(\mathrm{mod.}\,9), \\
\left[\frac{3}{l}\right] &= \varrho^2, \text{ für } l \equiv 2 + 3\varrho,\ 5 + 3\varrho,\ 8 + 3\varrho \;(\mathrm{mod.}\,9).\text{”}
\end{align*}
Der Beweis dieses Satzes folgt am Schlusse dieser Abhandlung.

\leavevmode \Pg{28:30}Wenn man nun $a = 3m - 1$, $b = 3n$ setzt, so folgt $\boldsymbol{N}(l) = a^2 - ab + b^2 = 9m^2 - 6m + 1 - 9mn + 3n + 9n^2 \equiv 3(m + n) + 1 \;(\mathrm{mod.}\,9)$, folglich $\frac{1}{3}(\boldsymbol{N}(l) - 1) \equiv m + n \;(\mathrm{mod.}\,3)$. Es ist demnach
\[
\left[\frac{\varrho}{l}\right] = \varrho^{m+n}, \qquad \left[\frac{3}{l}\right] = \varrho^{2n}, \qquad \left[\frac{1-\varrho}{l}\right] = \varrho^{2m+2n} \cdot \varrho^{4n} = \varrho^{2m} = \varrho^{\frac{2}{3}(a+1)}.
\]

„Ist $l$ eine primäre complexe Primzahl $= a + b\varrho$, so ist $\left[\frac{1-\varrho}{a+b\varrho}\right] = \varrho^{\frac{2}{3}(a+1)}$, nämlich
\begin{align*}
\left[\frac{1-\varrho}{l}\right] &= 1, &&\mathrm{wenn}\ l \equiv 8,\ 8 + 3\varrho,\ 8 + 6\varrho \;(\mathrm{mod.}\,9),\\
\left[\frac{1-\varrho}{l}\right] &= \varrho, &&\mathrm{wenn}\ l \equiv 5,\ 5 + 3\varrho,\ 5 + 6\varrho \;(\mathrm{mod.}\,9),\\
\left[\frac{1-\varrho}{l}\right] &= \varrho^2, &&\mathrm{wenn}\ l \equiv 2,\ 2 + 3\varrho,\ 2 + 6\varrho \;(\mathrm{mod.}\,9);
\end{align*}
und dieser Satz gilt auch, wenn $l$ eine eingliedrige Primzahl ist.”

Die bisher für Primzahlen bewiesenen Sätze lassen sich, eben so wie das Reciprocitätsgesetz, auf primäre zusammengesetzte Zahlen ausdehnen. Ist nemlich $\boldsymbol{L} = \boldsymbol{A} + \boldsymbol{B}\varrho$ irgend eine primäre complexe Zahl, so behaupte ich, daß, ganz wie für Primzahlen,
\begin{align*}
\left[\frac{\varrho}{\boldsymbol{L}}\right] &= \varrho^{\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L})-1)}, & \left[\frac{\varrho}{\boldsymbol{L}}\right] &= \varrho^{\frac{1}{3}(\boldsymbol{A}+\boldsymbol{B}+1)},\\
\left[\frac{3}{\boldsymbol{L}}\right] &= \varrho^{\frac{2}{3}\boldsymbol{B}}, & \left[\frac{1-\varrho}{\boldsymbol{L}}\right] &= \varrho^{\frac{2}{3}(\boldsymbol{A}+1)}
\end{align*}
sein wird. Es leuchtet ein, daß diese Formeln bewiesen sein werden, sobald sich zeigen läßt, daß sie für die primäre Zahl $-\boldsymbol{L}\boldsymbol{L}'$ gelten, wenn sie für die beiden primären Zahlen $\boldsymbol{L}$ und $\boldsymbol{L}'$ richtig sind; denn da sie für primäre Primzahlen gelten, so werden sie dann auch für primäre zusammengesetzte Zahlen ihre Gültigkeit behalten. Man nehme also an, daß die obigen Formeln für die beiden Nenner $\boldsymbol{L}$, $\boldsymbol{L}'$ bewiesen seien, und suche sie aus dieser Annahme für den Nenner $-\boldsymbol{L}\boldsymbol{L}'$ abzuleiten. Was die erste Formel betrifft, so ist nach der Annahme
\[
\left[\frac{\varrho}{\boldsymbol{L}}\right] = \varrho^{\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L})-1)}, \quad \left[\frac{\varrho}{\boldsymbol{L}'}\right] = \varrho^{\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L}')-1)},
\]
also, wenn man $\boldsymbol{N}(\boldsymbol{L}) = 3\mu + 1$, $\boldsymbol{N}(\boldsymbol{L}') = 3\mu' + 1$ setzt,
\[
\left[\frac{\varrho}{\boldsymbol{L}}\right]\left[\frac{\varrho}{\boldsymbol{L}'}\right] = \left[\frac{\varrho}{-\boldsymbol{L}\boldsymbol{L}'}\right] = \varrho^{\mu+\mu'}.
\]
Aber es ist $\boldsymbol{N}(\boldsymbol{L})\boldsymbol{N}(\boldsymbol{L}') = 9\mu\mu' + 3\mu + 3\mu' + 1 \equiv 3(\mu + \mu') + 1 \;(\mathrm{mod.}\,9)$, also \Pg{28:31}ist $\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L}\boldsymbol{L}') - 1) \equiv \mu + \mu'\;(\mathrm{mod.}\,3)$, und folglich auch $\left[\frac{\varrho}{-\boldsymbol{L}\boldsymbol{L}'}\right] = \varrho^{\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L}\boldsymbol{L}') - 1)}$; was zu beweisen war.

Um die übrigen Formeln zu beweisen, setze man $\boldsymbol{L} = \boldsymbol{A} + \boldsymbol{B}\varrho$ und $\boldsymbol{L}' = \boldsymbol{A}' + \boldsymbol{B}'\varrho$, so daß $-\boldsymbol{L}\boldsymbol{L}' = \boldsymbol{A}'' + \boldsymbol{B}''\varrho$, $\boldsymbol{A}'' = \boldsymbol{B}\boldsymbol{B}' - \boldsymbol{A}\boldsymbol{A}'$, $\boldsymbol{B}'' = \boldsymbol{B}\boldsymbol{B}' - \boldsymbol{A}\boldsymbol{B}' - \boldsymbol{A}'\boldsymbol{B}$ wird; ferner setze man $\boldsymbol{A} = 3m - 1$, $\boldsymbol{B} = 3n$, $\boldsymbol{A}' = 3m' - 1$, $\boldsymbol{B}' = 3n'$, $\boldsymbol{A}'' = 3m'' - 1$, $\boldsymbol{B}'' = 3n''$, so ist
\begin{align*}
\boldsymbol{A}'' &= 9nn' - 9mm' + 3m + 3m' - 1 \equiv 3(m + m') - 1\;(\mathrm{mod.}\,9),\\
\boldsymbol{B}'' &= 9nn' - 9m'n + 3n - 9mn' + 3n' \equiv 3(n + n')\;(\mathrm{mod.}\,9),
\end{align*}
folglich $m + m' \equiv m''\;(\mathrm{mod.}\,3)$ und $n + n' \equiv n''\;(\mathrm{mod.}\,3)$.

Ist also nach der Voraussetzung
\begin{gather*}
\left[\frac{\varrho}{\boldsymbol{L}}\right] = \varrho^{m+n}, \qquad \left[\frac{\varrho}{\boldsymbol{L}'}\right] = \varrho^{m'+n'},\\
\left[\frac{3}{\boldsymbol{L}}\right] = \varrho^{2n}, \qquad \left[\frac{3}{\boldsymbol{L}'}\right] = \varrho^{2n'},\\
\left[\frac{1 - \varrho}{\boldsymbol{L}}\right] = \varrho^{2m}, \qquad \left[\frac{1 - \varrho}{\boldsymbol{L}'}\right] = \varrho^{2m'},
\end{gather*}
so folgt hieraus
\begin{align*}
\left[\frac{\varrho}{-\boldsymbol{L}\boldsymbol{L}'}\right] &= \varrho^{m+m'+n+n'} = \varrho^{m''+n''},\\
\left[\frac{3}{-\boldsymbol{L}\boldsymbol{L}'}\right] &= \varrho^{2n+2n'} = \varrho^{2n''},\\
\left[\frac{1 - \varrho}{-\boldsymbol{L}\boldsymbol{L}'}\right] &= \varrho^{2m+2m'} = \varrho^{2m''};
\end{align*}
was zu beweisen war.

Es ist gut für die Ausübung, zu bemerken, daß das Reciprocitätsgesetz für Primzahlen auch dann noch gilt, wenn die beiden Primzahlen zweigliedrig sind und zu \emph{derselben Norm} gehören. Sind nämlich $a + b\varrho$, $a + b\varrho^2$ zwei zweigliedrige \emph{conjugirte} complexe Primzahlen, wo $a$ und $b$ von 0 verschieden und, wie immer, $b \equiv 0\;(\mathrm{mod.}\,3)$ vorausgesetzt wird, so hat man $\left[\frac{a + b\varrho}{a + b\varrho^2}\right] = \left[\frac{a + b\varrho^2}{a + b\varrho}\right] = 1$. Um sich davon zu überzeugen, genügt es, die beiden Congruenzen
\[ a(a + b\varrho) \equiv a^2 - b^2\;(\mathrm{mod.}\,a + b\varrho^2), \qquad a(a + b\varrho^2) \equiv a^2 - b^2\;(\mathrm{mod.}\,a + b\varrho) \]
aufzustellen, aus denen nach und nach
\[ \left[\frac{a + b\varrho}{a + b\varrho^2}\right] = \left[\frac{a}{a + b\varrho^2}\right]^2 \left[\frac{a^2 - b^2}{a + b\varrho^2}\right], \qquad \left[\frac{a + b\varrho^2}{a + b\varrho}\right] = \left[\frac{a}{a + b\varrho}\right]^2 \left[\frac{a^2 - b^2}{a + b\varrho}\right], \]
\Pg{28:32}%
\begin{gather*}
\left[\frac{a+b\varrho^2}{a+b\varrho}\right]^2 = \left[\frac{a}{a+b\varrho^2}\right]^2 \left[\frac{a^2-b^2}{a+b\varrho^2}\right], \qquad \left[\frac{a+b\varrho}{a+b\varrho^2}\right]\left[\frac{a+b\varrho^2}{a+b\varrho}\right]^2 = \\
\left[\frac{a}{a+b\varrho^2}\right]\left[\frac{a^2-b^2}{(a+b\varrho^2)^2}\right] = \left[\frac{a+b\varrho^2}{a}\right]\left[\frac{a^2-b^2+(2ab-b^2)\varrho^2}{a^2-b^2}\right] = \\
\left[\frac{b\varrho^2}{a}\right]\left[\frac{(2ab-b^2)\varrho^2}{a^2-b^2}\right] = \left[\frac{\varrho^2}{a}\right]\left[\frac{\varrho^2}{a^2-b^2}\right] = \left[\frac{\varrho}{a^2}\right]\left[\frac{\varrho}{a^2-b^2}\right]^2 = \left[\frac{\varrho}{a^2}\right]^3 = 1
\end{gather*}
folgt. Von der andern Seite ist $\left[\frac{a+b\varrho}{a+b\varrho^2}\right] = \left[\frac{a+b\varrho^2}{a+b\varrho}\right]^2$, folglich $\left[\frac{a+b\varrho}{a+b\varrho^2}\right] = \left[\frac{a+b\varrho^2}{a+b\varrho}\right] = 1$. Bei dem einfachen und folglich auch bei dem verallgemeinerten Reciprocitätssatze kann demnach die Bedingung wegfallen, welche erfordert, daß die \emph{Normen} der beiden complexen Zahlen relative Primzahlen zu einander sein sollen. Wenn also die imaginären Theile der beiden complexen Zahlen $\boldsymbol{P}$ und $\boldsymbol{Q}$ durch 3 theilbar und sie selbst relative Primzahlen zu einander sind, so wird immer $\left[\frac{\boldsymbol{P}}{\boldsymbol{Q}}\right] = \left[\frac{\boldsymbol{Q}}{\boldsymbol{P}}\right]$ sein, die Normen von $\boldsymbol{P}$ und $\boldsymbol{Q}$ mögen gemeinschaftliche Theiler haben, oder nicht. Diese Ergänzung ist nöthig, weil man nun allgemein den Werth von $\left[\frac{\boldsymbol{P}}{\boldsymbol{Q}}\right]$ bloß mit Hülfe eines Divisions-Schemas, d. h. mittels derselben Operation, welche man anwendet, um den größten gemeinschaftlichen Theiler von $\boldsymbol{P}$ und $\boldsymbol{Q}$ zu berechnen, mit der größten Leichtigkeit finden kann, ohne darauf achten zu müssen, ob die Norm jedes Restes zu der Norm des vorhergehenden Divisors relative Primzahl sei. Man vergleiche „Einfacher Algorithmus zur Bestimmung des Werthes von $\EISleg{a}{b}$” im 4ten Hefte des 27ten Bandes dieses Journals

Wir geben jetzt schließlich den Beweis des oben aufgestellten Satzes über die Criterien des cubischen Characters der Zahl 3.

\emph{Beweis}. Wenn $p$ eine reelle Primzahl $3n+1$ ist und $p_1 = a+b\varrho$, $p_2 = a+b\varrho^2$ ihre beiden primären complexen Primfactoren sind, also $p_1 \equiv p_2 \equiv 2 \;(\mathrm{mod.}\,3)$ ist; wenn ferner $r$ eine imaginäre $p$te Wurzel der Einheit und $t$ eine beliebige, nicht durch $p$ theilbare ganze Zahl vorstellt, so hatten wir oben gefunden („Beweis des cubischen Reciprocitätsgesetzes”):
\begin{gather*}
\EISsum_{k=1}^{k=p-1}\left[\frac{k}{p_1}\right] r^k = \eta = \sqrt[3]{(pp_1)}, \qquad \EISsum\left[\frac{k^2}{p_1}\right] r^k = \vartheta = \sqrt[3]{(pp_2)}, \\
\EISsum\left[\frac{k}{p_1}\right] r^{tk} = \left[\frac{t^2}{p_1}\right]\eta, \qquad \EISsum\left[\frac{k^2}{p_1}\right] r^{tk} = \left[\frac{t}{p_1}\right]\vartheta,
\end{gather*}
wo sich alle Summationen von $k = 1$ bis $k = p-1$ erstrecken, und wo die \Pg{28:33}beiden Cubikwurzeln so zu nehmen sind, daß ihr Product $\eta\vartheta = p$ wird. Bezeichnet man durch $\boldsymbol{P}_0$, $\boldsymbol{P}_1$, $\boldsymbol{P}_2$ den Inbegriff derjenigen Wurzeln $r^k$, für welche resp. $\left[\frac{k}{p_1}\right] = 1$, $\varrho$ oder $\varrho^2$ ist, so daß $\boldsymbol{P}_0$, $\boldsymbol{P}_1$, $\boldsymbol{P}_2$ die drei \emph{Perioden} (nach \emph{Gauß}) sind, in welche die Gesammtheit der Wurzeln $\varOmega$ der Gleichung
\[ \frac{x^p - 1}{x - 1} = 0 \]
zerfällt, so kann man die drei Gleichungen aufstellen:
\[ \boldsymbol{P}_0 + \varrho\boldsymbol{P}_1 + \varrho^2\boldsymbol{P}_2 = \eta, \quad \boldsymbol{P}_0 + \varrho^2\boldsymbol{P}_1 + \varrho\boldsymbol{P}_2 = \vartheta, \quad \boldsymbol{P}_0 + \boldsymbol{P}_1 + \boldsymbol{P}_2 = -1. \]
Löset man diese drei Gleichungen nach $\boldsymbol{P}_0$, $\boldsymbol{P}_1$, $\boldsymbol{P}_2$ als den Unbekannten auf, so findet sich
\[ \boldsymbol{P}_0 = \frac{1}{3}[-1 + \eta + \vartheta], \quad \boldsymbol{P}_1 = \frac{1}{3}[-1 + \varrho^2\eta + \varrho\vartheta], \quad \boldsymbol{P}_2 = \frac{1}{3}[-1 + \varrho\eta + \varrho^2\vartheta]. \]
Ebenso findet man, wenn $\boldsymbol{S}_t$ die Summe der $t$ten Potenzen der in der Periode $\boldsymbol{P}_0$ enthaltenen Wurzeln bezeichnet,
\[ \boldsymbol{S}_t = \frac{1}{3}\left[-1 + \left[\frac{t^2}{p_1}\right]\eta + \left[\frac{t}{p_1}\right]\vartheta\right]. \]

Betrachten wir die Gleichung vom Grade $\frac{1}{3}(p - 1)$, deren Wurzeln die in der Periode $\boldsymbol{P}_0$ enthaltenen Wurzeln der Einheit sind. Es sei diese Gleichung
\[ x^{\frac{1}{3}(p-1)} + \boldsymbol{K}_1 x^{\frac{1}{3}(p-1)-1} + \boldsymbol{K}_2 x^{\frac{1}{3}(p-1)-2} + \mathrm{etc.} = 0. \]
Die Coëfficienten dieser Gleichung werden alle von der Form
\[ \boldsymbol{A}\boldsymbol{P}_0 + \boldsymbol{B}\boldsymbol{P}_1 + \boldsymbol{C}\boldsymbol{P}_2 \]
sein, wo $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ \emph{reelle} \emph{ganze} Zahlen sind: also werden sie auch auf die Form
\[ \frac{1}{3}(\boldsymbol{D} + \boldsymbol{E}\eta + \boldsymbol{F}\vartheta), \]
gebracht werden können, wo $\boldsymbol{D}$, $\boldsymbol{E}$, $\boldsymbol{F}$ \emph{complexe} \emph{ganze} Zahlen sind.

Nach dem \emph{Newton}schen Lehrsatze kann man nun die \emph{Coëfficienten} einer Gleichung durch die \emph{Potenzensummen} der Wurzeln ausdrücken. Es ist nach diesem Satze
\begin{gather*}
\boldsymbol{K}_1 = -\boldsymbol{S}_1, \quad 2\boldsymbol{K}_2 = -\boldsymbol{K}_1\boldsymbol{S}_1 - \boldsymbol{S}_2 = \boldsymbol{S}_1^2 - \boldsymbol{S}_2,\\
3\boldsymbol{K}_3 = -\boldsymbol{K}_2\boldsymbol{S}_1 - \boldsymbol{K}_1\boldsymbol{S}_2 - \boldsymbol{S}_3 = \frac{1}{2}(3\boldsymbol{S}_1\boldsymbol{S}_2 - \boldsymbol{S}_1^3 - 2\boldsymbol{S}_3) \text{ u. s. w.}
\end{gather*}
Setzt man allgemein
\[ \boldsymbol{K}_t = \frac{1}{3}(\boldsymbol{D}_t + \boldsymbol{E}_t\eta + \boldsymbol{F}_t\vartheta), \]
führt in die eben erhaltenen Gleichungen statt $\boldsymbol{S}_1$, $\boldsymbol{S}_2$, $\boldsymbol{S}_3$ u. s. w. ihre vorhin gefundenen Werthe ein und bemerkt noch, daß $\eta\vartheta = p$, $\eta^2 = p_1\vartheta$, $\vartheta^2 = p_2\eta$, $\vartheta^3 = pp_1$, $\eta^3\Sic{60} = pp_2$ ist, so kommt
\begin{gather*}
\boldsymbol{D}_1 = 1, \quad \boldsymbol{E}_1 = -1, \quad \boldsymbol{F}_1 = -1,\\
\boldsymbol{D}_2 = \frac{1}{3}(p + 2), \quad \boldsymbol{E}_2 = \frac{1}{6}\left(p_2 - 2 - 3\left[\frac{4}{p_1}\right]\right), \quad \boldsymbol{F}_2 = \frac{1}{6}\left(p_1 - 2 - 3\left[\frac{2}{p_1}\right]\right),
\end{gather*}
\Pg{28:34}%
\begin{gather*}
\boldsymbol{D}_3 = \frac{1}{2\pdot 27}\left\{28 + 6p - pp_1 - pp_2 + 9p\left[\frac{4}{p_1}\right] + 9p\left[\frac{2}{p_1}\right]\right\},\\
\boldsymbol{E}_3 = \frac{1}{2\pdot 27}\left\{-12 - 3p + 3p_2 - 9\left[\frac{4}{p_1}\right] + 9p_2\left[\frac{2}{p_1}\right] - 18\left[\frac{9}{p_1}\right]\right\},\\
\boldsymbol{F}_3 = \frac{1}{2\pdot 27}\left\{-12 - 3p + 3p_1 - 9\left[\frac{2}{p_1}\right] + 9p_1\left[\frac{4}{p_1}\right] - 18\left[\frac{3}{p_1}\right]\right\},\\
\text{u. s. w.}
\end{gather*}

Die Gleichung für $\boldsymbol{F}_2$ beweiset, daß $p_1 - 2 - 3\left[\frac{2}{p_1}\right]$ durch 6 theilbar ist; man hat also $p_1 \equiv 3\left[\frac{2}{p_1}\right] \equiv \left[\frac{2}{p_1}\right] \;(\mathrm{mod.}\,2)$, d. h. es ist $\left[\frac{2}{p_1}\right] = 1$, $\varrho$ oder $\varrho^2$, je nachdem $p_1 \equiv 1$, $\varrho$ oder $\varrho^2 \;(\mathrm{mod.}\,2)$ ist; d. h. es ist $\left[\frac{2}{p_1}\right] = \left[\frac{p_1}{2}\right]$; wie aus dem Reciprocitätsgesetze folgte, aber jetzt auf einem neuen Wege gefunden wurde.

Die Formel für $\boldsymbol{F}_3$ beweiset, daß
\[ -4 - p + p_1 - 3\left[\frac{2}{p_1}\right] + 3p_1\left[\frac{4}{p_1}\right] - 6\left[\frac{3}{p_1}\right] \equiv 0 \;(\mathrm{mod.}\,9). \]
Erwägt man, daß $p_1 \equiv -1 \;(\mathrm{mod.}\,3)$, also $3p_1 \equiv -3 \;(\mathrm{mod.}\,9)$ ist, und daß $\left[\frac{2}{p_1}\right] + \left[\frac{4}{p_1}\right]$ nur entweder $= -1$ oder $= 2$ sein kann, also immer $\equiv -1 \;(\mathrm{mod.}\,3)$ ist, so erhält man $-3\left[\frac{2}{p_1}\right] + 3p_1\left[\frac{4}{p_1}\right] \equiv 3 \;(\mathrm{mod.}\,9)$; folglich geht die obige Congruenz über in:
\begin{gather*}
-1 - p + p_1 - 6\left[\frac{3}{p_1}\right] \equiv 0 \;(\mathrm{mod.}\,9) \quad \mathrm{oder}\\
\tfrac{1}{3}(-1 - p + p_1) \equiv 2\left[\frac{3}{p_1}\right] \;(\mathrm{mod.}\,3), \qquad \left[\frac{3}{p_1}\right] \equiv \tfrac{1}{3}(p + 1 - p_1) \;(\mathrm{mod.}\,3).
\end{gather*}

Setzt man daher $p_1 = a + b\varrho$, $a = 3\Sic{61}a + 2$, $b = 3\beta$, so hat man $\left[\frac{3}{p_1}\right] \equiv \tfrac{1}{3}(p - 1) - \alpha - \beta\varrho \;(\mathrm{mod.}\,3)$. Ferner ist
\[ p = a^2 - ab + b^2 = 9\alpha^2 + 12\alpha + 4 - 9\alpha\beta - 6\beta + 9\beta^2 \equiv 3\alpha + 3\beta + 4 \;(\mathrm{mod.}\,9), \]
also ist
\[ \tfrac{1}{3}(p - 1) \equiv \alpha + \beta + 1 \;(\mathrm{mod.}\,3). \]
Verbindet man diese Congruenz mit der vorigen, so kommt
\[ \left[\frac{3}{p_1}\right] \equiv 1 + \beta(1 - \varrho) \quad (\mathrm{mod.}\,3). \]
Also erhält man, je nachdem $\beta \equiv 0, 1, 2 \;(\mathrm{mod.}\,3)$ ist,
\[ \left[\frac{3}{p_1}\right] \equiv 1,\ \varrho^2,\ \varrho \;(\mathrm{mod.}\,3); \]
was nicht anders geschehen kann, als wenn in den drei Fällen resp. \Pg{28:35}$\left[\frac{3}{p_1}\right] = 1,\ \varrho^2,\ \varrho$ ist: also ist in allen Fällen
\[ \left[\frac{3}{p_1}\right] = \varrho^{2\beta}; \quad \text{was zu beweisen war.} \]

Setzt man die obigen Formeln für die verschiedenen $\boldsymbol{D}$, $\boldsymbol{E}$, $\boldsymbol{F}$ beliebig weiter fort, so kann man auf demselben Wege eine Reihe von beliebig vielen Lehrsätzen ableiten. Das hier angewandte Princip ist aber auch für die Theorie der höheren Potenzenreste von Wichtigkeit und liefert namentlich die Ergänzungssätze, welche in den allgemeinen Reciprocitätsgesetzen nicht enthalten sind. Auf diese Weise erhält man z. B. mit der größten Leichtigkeit den Satz, welchen \emph{Gauß} in den 9 letzten Paragraphen seiner zweiten Abhandlung über die biquadratischen Reste bewiesen hat.

\emph{Anmerkung}. In der Seite 282 drittes Heft 27ten Bandes von mir aufgestellten Formel befindet sich ein \emph{Druckfehler}. Die Formel heißt nemlich:
\begin{align*}
& p\left\{\frac{\mathrm{tang}\,\frac{p\pi}{q}}{\mathrm{tang}\,\frac{2\pi}{q}} + \frac{\mathrm{tang}\,\frac{2p\pi}{q}}{\mathrm{tang}\,\frac{4\pi}{q}} + \EISdots{3} + \frac{\mathrm{tang}\,\frac{\frac{1}{2}(q-1)p\pi}{q}}{\mathrm{tang}\,\frac{(q-1)\pi}{q}}\right\} \\
& + q\left\{\frac{\mathrm{tang}\,\frac{q\pi}{p}}{\mathrm{tang}\,\frac{2\pi}{p}} + \frac{\mathrm{tang}\,\frac{2q\pi}{p}}{\mathrm{tang}\,\frac{4\pi}{p}} + \EISdots{3} + \frac{\mathrm{tang}\,\frac{\frac{1}{2}(p-1)q\pi}{p}}{\mathrm{tang}\,\frac{(p-1)\pi}{p}}\right\} = -\frac{1}{4}(p-q)^2;
\end{align*}
dort steht rechts unrichtigerweise $-\frac{1}{2}(p-q)^2$.

Einen Druckfehler, der sich im zweiten Hefte auf Seite 106 befindet, bitte ich ebenfalls zu verbessern. Dort ist vor $a\varDelta^2$, $b\varDelta^2$, $c\varDelta^2$, $d\varDelta^2$ das Zeichen $-$ weggelassen worden.

\par\Needspace{20\baselineskip}%
\Paper{E18}{5}{Transformations remarquables de quelques séries.}{(Par Mr. G. \emph{Eisenstein} à Berlin.)}{(Suite de l'article No. 14. tome 27. de ce journal. Cet article commence cah. 3. tome 27.)}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~36--40 (\emph{Mathematische Werke}, no.~7)}{Crelle 28 (1844)}{Transformations remarquables de quelques séries.}%
\EIShyph{french}%
\par\Needspace{5\baselineskip}%
\Pg{28:36}%
\Keep\Sec{Nouveaux développements des fonctions elliptiques.}{Nouveaux développements des fonctions elliptiques.}

En posant $\boldsymbol{K} = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k^2 \sin^2 \varphi)}}$, $\boldsymbol{K}' = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k'^2 \sin^2 \varphi)}}$, $k^2 + k'^2 = 1$, $p = e^{\pi \frac{\boldsymbol{K}'}{\boldsymbol{K}}}$, on a les formules très simples:
\begin{gather*}
\sqrt{\left(\frac{2\boldsymbol{K}}{\pi}\right)} = 1 + \cfrac{2}{p - \cfrac{p}{p^3 + 1 - \cfrac{p^3}{p^5 + 1 - \cfrac{p^5}{p^7 + 1 - \mathrm{etc.}}}}}
\\
\sqrt{\left(\frac{2k'\boldsymbol{K}}{\pi}\right)} = 1 - \cfrac{2}{p + \cfrac{p}{p^3 - 1 + \cfrac{p^3}{p^5 - 1 + \cfrac{p^5}{p^7 - 1 + \mathrm{etc.}}}}}
\end{gather*}
On peut donc exprimer \emph{le carré} de la première fraction continue par une autre fraction continue d'une loi également très simple, c'est à dire par la suivante:
\begin{gather*}
1 + 4p : (1 + p^2 - p(1 + p^2)^2 : (1 + p^4 + p^3(1 - p^2)^2 : (1 + p^6 - p^3(1 + p^4)^2
\\
: (1 + p^8 + p^5(1 - p^4)^2 : (1 + p^{10} - \mathrm{etc.}))),
\end{gather*}
dont la valeur est $\frac{2\boldsymbol{K}}{\pi}$.

En donnant aux symboles
\[
\mathrm{sin\,am}, \quad \mathrm{cos\,am}, \quad \varDelta\,\mathrm{am}, \quad \mathrm{tang\,am}
\]
la même signification qu'ils ont dans les „\emph{Fundamenta nova}” de Mr.~\emph{Jacobi}, et en posant pour abréger,
\[
\sqrt{-1} = i, \qquad z = e^{\frac{\pi x}{2\boldsymbol{K}} i}, \qquad p = e^{\frac{\boldsymbol{K}'\pi}{\boldsymbol{K}}} \quad (\text{ce qui suppose } p > 1),
\]
on a
\[
\mathrm{sin\,am}\, x = \frac{2}{\sqrt[4]{p} \cdot \sqrt{k}} \sin \frac{\pi x}{2\boldsymbol{K}} \cdot (\boldsymbol{A}^2 + \boldsymbol{B}^2),
\]
\Pg{28:37}%
\[ \boldsymbol{A}+\boldsymbol{B}i = \cfrac{1}{1-\cfrac{z^2}{1+p-\cfrac{pz^2}{1+p^2-\cfrac{p^2z^2}{1+p^3-\cfrac{p^3z^2}{1+p^4-\cfrac{p^4z^2}{1+p^5-\mathrm{etc.\ in\ inf.}}}}}}} \]

\[ \mathrm{cos\,am}\,x = \frac{2}{\sqrt[4]{p}}\sqrt{\left(\frac{k'}{k}\right)}\cos\frac{\pi x}{2\boldsymbol{K}}\pdot(\boldsymbol{C}^2+\boldsymbol{D}^2), \]

\[ \boldsymbol{C}+\boldsymbol{D}i = \cfrac{1}{1+\cfrac{z^2}{1-p-\cfrac{pz^2}{1+p^2+\cfrac{p^2z^2}{1-p^3-\cfrac{p^3z^2}{1+p^4+\cfrac{p^4z^2}{1-p^5-\mathrm{etc.}}}}}}} \]

\[ \frac{\mathrm{sin\,am}\,x}{\varDelta\,\mathrm{am}\,x} = \frac{2}{\sqrt[4]{p}\,\sqrt{(kk')}}\sin\frac{\pi x}{2\boldsymbol{K}}\pdot(\boldsymbol{E}^2+\boldsymbol{F}^2), \]

\[ \boldsymbol{E}+\boldsymbol{F}i = \cfrac{1}{1-\cfrac{z^2}{1-p+\cfrac{pz^2}{1+p^2-\cfrac{p^2z^2}{1-p^3+\cfrac{p^3z^2}{1+p^4-\cfrac{p^4z^2}{1-p^5+\mathrm{etc.}}}}}}} \]

\[ \frac{\mathrm{cos\,am}\,x}{\varDelta\,\mathrm{am}\,x} = \frac{2}{\sqrt[4]{p}\,\sqrt{k}}\cos\frac{\pi x}{2\boldsymbol{K}}\pdot(\boldsymbol{G}^2+\boldsymbol{H}^2), \]

\[ \boldsymbol{G}+\boldsymbol{H}i = \cfrac{1}{1+\cfrac{z^2}{1+p+\cfrac{pz^2}{1+p^2+\cfrac{p^2z^2}{1+p^3+\cfrac{p^3z^2}{1+p^4+\cfrac{p^4z^2}{1+p^5+\mathrm{etc.}}}}}}} \]

\[ \varDelta\,\mathrm{am}\,x = \sqrt{k'}\pdot(\boldsymbol{P}^2+\boldsymbol{Q}^2), \]

\[ \boldsymbol{P}+\boldsymbol{Q}i = \cfrac{1}{1+\cfrac{2pz^2}{1-p^2-\cfrac{(1-p^4)pz^2}{1-p^4+\cfrac{(1-p^4)p^3z^2}{1-p^6-\cfrac{(1-p^8)p^3z^2}{1-p^8+\cfrac{(1-p^8)p^5z^2}{1-p^{10}-\mathrm{etc.}}}}}}} \]
\Pg{28:38}%
\[
\mathrm{tang\,am}\,x = \frac{1}{\sqrt{k'}}\,\mathrm{tang}\,\frac{\pi x}{2\boldsymbol{K}}\cdot(\boldsymbol{R}^2 + \boldsymbol{S}^2),
\]
\[
\boldsymbol{R} + \boldsymbol{S}i = \cfrac{1}{1 - \cfrac{2z^2}{1 - p^2 + \cfrac{(1 - p^4)z^2}{1 - p^4 - \cfrac{(1 - p^4)p^2z^2}{1 - p^6 + \cfrac{(1 - p^8)p^2z^2}{1 - p^8 - \cfrac{(1 - p^8)p^4z^2}{1 - p^{10} + \mathrm{etc.}}}}}}}
\]

Il existe un grand nombre d’autres développements nouveaux des fonctions elliptiques, que je réserve pour un autre mémoire, où j’essaierai à les expliquer avec leur\Sic{62} principes.

\EISrule

Pour le cas où $n$ est un entier \emph{impair}, $\omega$ désignant une racine \emph{primitive} de l’équation $\omega^n = 1$, Mr.~\emph{Gauß} a donné la formule
\[
1 + \omega^{-1} + \omega^{-3} + \omega^{-6} + \EISdots{4} + \omega^{-\frac{1}{2}(n(n-1))} = (1 - \omega)(1 - \omega^3)(1 - \omega^5)\EISdots{4}(1 - \omega^{n-2}).
\]
En transformant ce produit dans la série suivante
\[
1 + \frac{1 - \omega}{1 - \omega^2} + \frac{(1 - \omega)(1 - \omega^3)}{(1 - \omega^2)(1 - \omega^4)} + \frac{(1 - \omega)(1 - \omega^3)(1 - \omega^5)}{(1 - \omega^2)(1 - \omega^4)(1 - \omega^6)} + \mathrm{etc.}
\]
et en développant celle-ci en fraction continue, je trouve
\[
\cfrac{1}{1 - \cfrac{1}{1 + \omega - \cfrac{\omega}{1 + \omega^2 - \cfrac{\omega^2}{1 + \omega^3 - \EISdots{4} - \cfrac{\omega^{n-2}}{1 + \omega^{n-1}}}}}}.
\]
Cela fournit cette équation remarquable:
\begin{gather*}
1 + \omega^{-1} + \omega^{-3} + \omega^{-6} + \EISdots{4} + \omega^{-\frac{1}{2}(n(n-1))} \\
= \cfrac{1}{1 - \cfrac{1}{1 + \omega - \cfrac{\omega}{1 + \omega^2 - \cfrac{\omega^2}{1 + \omega^3 - \EISdots{4} - \cfrac{\omega^{n-2}}{1 + \omega^{n-1}}}}}}.
\end{gather*}
D’un autre côté on a, comme l’on sait,
\[
1 + \omega^{-1} + \omega^{-3} + \omega^{-6} + \EISdots{4} + \omega^{-\frac{1}{2}(n(n-1))} = \omega^{-\frac{1}{8}(n^2-1)}\sqrt{((-1)^{\frac{1}{2}(n-1)}\pdot n)},
\]
où le signe du radical peut être déterminé par les méthodes connues. On a donc aussi
\Pg{28:39}%
\[
\sqrt{((-1)^{\frac{1}{2}(n-1)}\pdot n)} = \CFstep{\omega^{\frac{1}{8}(n^2-1)}}{1 - }{\CFstep{1}{1 + \omega - }{\CFstep{\omega}{1 + \omega^2 - }{\CFstep{\omega^2}{1 + \omega^3 - \EISdots{4} - }{\CFend{\omega^{n-2}}{1 + \omega^{n-1}}.}}}}
\]

Cette expression en fraction continue et finie du radical $\sqrt{(\pm n)}$, suivant une loi si simple, me parait très remarquable, et je ne crois pas qu’une formule semblable soit déjà connue.

Je remarque encore que l’on a
\begin{gather*}
\left(1 - \frac{z}{p}\right)\left(1 - \frac{z}{p^2}\right)\left(1 - \frac{z}{p^2\Sic{63}}\right) \mathrm{in\ inf.} = \varphi(z) \\
= 1 + \CFstep{z}{1 - p - }{\CFstep{z}{\frac{1 - p^2}{1 - p} + }{\CFstep{p^2 z}{1 - p^3 - }{\CFstep{p z}{\frac{1 - p^4}{1 - p^2} + }{\CFstep{p^4 z}{1 - p^5 - }{\CFend{p^2 z}{\frac{1 - p^6}{1 - p^3} + \mathrm{etc.}}}}}}}
\end{gather*}

Tous les dénominateurs sont ici des fonctions entières de $p$. Soit $z = 1$ et $p$ un nombre entier, tous les dénominateurs et tout\Sic{64} les numérateurs seront des nombres entiers, et les premiers surpasseront toujours les derniers. On conclut de là que la valeur du produit infini $\left(1 - \frac{1}{p}\right)\left(1 - \frac{1}{p^2}\right)\left(1 - \frac{1}{p^3}\right)\EISdots{4}$ est toujours une quantité \emph{irrationnelle,} $p$ étant entier et $> 1$. A l’aide de la formule $\varphi(z) = \left(1 - \frac{z}{p}\right)\varphi\left(\frac{z}{p}\right)$ on peut exprimer rationnellement $\varphi(z)$ par une autre fonction $\varphi(\zeta)$, dont la variable est d’une petitesse arbitraire. En considérant donc attentivement la fraction continue, il sera facile d’en tirer une proposition plus générale; ce que nous laissons au lecteur.

Toutes les fractions continues que nous avons presentées ici, ne sont que des exemples particuliers. Les méthodes que nous avons employées pour y parvenir nous ont fournis\Sic{65} des fractions continues d’une généralité telle, que j’ose assurer qu’elles renferment, outre une foule de résultats nouveaux et très rémarquables comme cas spéciaux, toutes les fractions continues trouvées jusqu’à \Pg{28:40}présent, et surtout toutes celles de Mr.~\emph{Gauß}. C'est ce que nous expliquerons dans une autre occasion.

Ce qui m'a fort intéressé dans ces recherches, ce sont les équations identiques qui se présentent en comparant les résultats. Ainsi, par exemple, parceque la fraction continue dans laquelle nous avons développé la série $1 + \omega^{-1} + \omega^{-3} + \EISdots{3}$ $\EISdots{3} + \omega^{\frac{1}{2}(n(n-1))}\Sic{66}$ se trouve aussi sans le secours de la transformation de Mr.~\emph{Gauß}, il en résulte une nouvelle manière de vérifier cette ingénieuse transformation. Il existe des résultats analogues pour les formules qui se rapportent aux fonctions elliptiques.

\par\Needspace{20\baselineskip}%
\Paper{E19}{6}{La loi de réciprocité tireé des formules de Mr. \emph{Gauss}, sans avoir déterminé préalablement le signe du radical.}{(Par Mr. \emph{G. Eisenstein} à Berlin.)}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~41--43 (\emph{Mathematische Werke}, no.~18)}{Crelle 28 (1844)}{La loi de réciprocité tireé des formules de Mr. Gauss, sans avoir déterminé préalablement le signe du radical.}%
\EIShyph{french}%
\leavevmode \Pg{28:41}Mr.~\emph{Gauss} a déduit la loi de réciprocité entre deux nombres premiers impairs quelconques, des formules remarquables présentées dans son beau mémoire ayant pour titre: „Summatio quarundam serierum singularium.” Cette démonstration, qu’on trouve aussi dans un excellent mémoire de Mr.~\emph{Dirichlet}\footnote{„Sur l’usage des intégrales définies dans la sommation des séries finies ou infinies. Tome XVII. de ce journal.}, est maintenant bien connue, et l’on sait que les considérations de Mr.~\emph{Gauss} exigent nécessairement \emph{la détermination du signe du radical} qui entre dans les formules citées. Mais la détermination de ce signe est un des problèmes les plus difficiles de la science des nombres, et les recherches préliminaires qu’il y a à faire pour vaincre cette difficulté paraissent diminuer beaucoup la simplicité de cette démonstration. Nous ferons voir ici, comment on peut déduire des formules de Mr.~\emph{Gauss}, la loi de réciprocité, \emph{sans avoir déterminé le signe du radical}.

Soient $p$ et $q$ deux nombres premiers impairs, et supposons $q > p$; soit de plus $r$ une racine imaginaire de l’équation $x^p = 1$, et posons pour abréger,
\[ \EISsum_{k=1}^{k=p-1} \EISleg{k}{p} r^k = \boldsymbol{S}, \qquad \EISsum_{k=1}^{k=p-1} \EISleg{k}{p} r^{qk} = \boldsymbol{S}_q. \]
Les formules de Mr.~\emph{Gauss} donnent les deux équations suivantes:
\begin{gather*}
\boldsymbol{S}_q = \EISleg{q}{p} \boldsymbol{S}, \tag*{($\alpha$.)} \\
\boldsymbol{S}^2 = (-1)^{\frac{1}{2}(p-1)} p. \tag*{($\beta$.)}
\end{gather*}
Si l’on élève la seconde de ces deux équations à la puissance $\frac{1}{2}(q+1)$ et que l’on en rentranche\Sic{67} la première après l’avoir multipliée par $\boldsymbol{S}$, on trouve
\[ \boldsymbol{S}^{q+1} - \boldsymbol{S} \boldsymbol{S}_p\Sic{68} = (-1)^{\frac{1}{2}(p-1)\,\frac{1}{2}(q+1)} p^{\frac{1}{2}(q+1)} - \EISleg{q}{p} \boldsymbol{S}^2. \]
Substituant la valeur du quarré $\boldsymbol{S}^2$ fournie par l’equation ($\beta$.), on aura
\Pg{28:42}%
\[ \boldsymbol{S}(\boldsymbol{S}^{p}\Sic{69} - \boldsymbol{S}_q) = (-1)^{\frac{1}{2}(p-1)} p \left((-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} p^{\frac{1}{2}(q-1)} - \EISleg{q}{p}\right). \tag*{($\gamma$.)} \]
Pour abréger, nous désignerons l'expression à gauche\Sic{70} par $\chi$.

En développant la puissance $\boldsymbol{S}^q$, on voit aisément qu'elle renferme: 1) Les $q$ièmes puissances de tous les termes individuels de la série $\boldsymbol{S}$, c'est à dire les termes de la forme $\EISleg{k}{p}^{q} r^{qk} = \EISleg{k}{p} r^{qk}$. La somme de ces termes sera $= \boldsymbol{S}_q$. 2) Un nombre de termes dont les coëfficients sont divisibles par $q$.

On voit donc que l'expression $\boldsymbol{S}(\boldsymbol{S}^q - \boldsymbol{S}_q)$ peut prendre la forme
\[ q(\boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{K}r^{p-2}), \]
où $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} $\boldsymbol{K}$ sont des entiers réels. Donc on a
\[ \chi = q(\boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{K}r^{p-2}). \]

Comme rien n'empêche de remplacer dans tous ces résultats $r$ par ses autres valeurs
\[ r^2,\; r^3,\; r^4,\; \EISdots{4}\; r^{p-1}, \]
on aura aussi
\begin{align*}
\chi &= q(\boldsymbol{A} + \boldsymbol{B}r^2 + \boldsymbol{C}r^4 + \EISdots{4}), \\
\chi &= q(\boldsymbol{A} + \boldsymbol{B}r^3 + \boldsymbol{C}r^6 + \EISdots{4}), \\
\EISdotline \\
\chi &= p\Sic{71}(\boldsymbol{A} + \boldsymbol{B}r^{p-1} + \boldsymbol{C}r^{2(p-1)} + \EISdots{4}).
\end{align*}
La somme de ces $p - 1$ équations est
\[ (p-1)\chi = q((p-1)\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} - \EISdots{4} - \boldsymbol{K}), \]
ce qui prouve que $(p-1)\chi$ est divisible par $q$. De là, $p(p-1)$ n'étant pas divisible par $q$, on conclut
\begin{align*}
(-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} p^{\frac{1}{2}(q-1)} &\equiv \EISleg{q}{p} \;(\mathrm{mod.}\,q), \\
p^{\frac{1}{2}(q-1)} &\equiv (-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} \EISleg{q}{p} \;(\mathrm{mod.}\,q),
\end{align*}
d'où l'on tire
\[ \EISleg{p}{q} = (-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} \EISleg{q}{p}, \]
ce qu'il s'agissait de prouver.

\EISrule

Nous démontrerons par une analyse semblable le théorème rélatif au nombre 2; c'est à dire la formule $\EISleg{2}{q} = (-1)^{\frac{1}{8}(q^2-1)}$.

En combinant les deux équations suivantes
\[ (\EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{\gamma})^2 = 8, \qquad \EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{q\gamma} = (-1)^{\frac{1}{8}(q^2-1)} \EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{\gamma}, \]
\Pg{28:43}où $\zeta$ désigne une racine primitive de l’équation $x^8 = 1$, et où les sommations doivent s’étendre aux quatre entiers $\gamma$ inférieurs et premiers à 8, on obtient facilement
\begin{align*}
&(\EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{\gamma})\,[(\EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{\gamma})^{q} - \EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{q\gamma}] \\
&\qquad = 8\,(8^{\frac{1}{2}(q-1)} - (-1)^{\frac{1}{8}(q^2-1)}).
\end{align*}
On tire de là par les mêmes considérations comme ci-dessus, que le second membre est divisible par $q$, ce qui donne la congruence
\[ 8^{\frac{1}{2}(q-1)} \equiv (-1)^{\frac{1}{8}(q^2-1)} \;(\mathrm{mod.}\,q), \]
donc
\[ \EISleg{8}{q} = \EISleg{2}{q} = (-1)^{\frac{1}{8}(q^2-1)}. \]

\Closing{Berlin, Mai 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E20}{7}{Neuer Beweis und Verallgemeinerung des Binomischen Lehrsatzes.}{(Von Herrn Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~44--48 (\emph{Mathematische Werke}, no.~19)}{Crelle 28 (1844)}{Neuer Beweis und Verallgemeinerung des Binomischen Lehrsatzes.}%
\EIShyph{german}%
\leavevmode \Pg{28:44}\emph{Hülfssatz}. „Wenn $m$ und $n$ zwei ganze positive Zahlen sind, so geht der Ausdruck
\[ \frac{p^m - 1}{p^n - 1} \]
für $p = 1$ in $\frac{m}{n}$ über.”

In der That: dividirt man Zähler und Nenner dieses Ausdrucks durch $p - 1$, so erhält man
\[ \frac{p^{m-1} + p^{m-2} + \EISdots{4} + p + 1}{p^{n-1} + p^{n-2} + \EISdots{4} + p + 1}, \]
und dieser Quotient geht offenbar in $\frac{m}{n}$ über für $p = 1$. Dasselbe ergiebt sich hieraus leicht, wenn $m$ und $n$ beliebig sind.

Man betrachte den Ausdruck
\[ \tag*{1.} \varphi(x, \alpha) = (1 + x)(1 + px)(1 + p^2 x) \EISdots{4} (1 + p^{\alpha-1} x). \]
Derselbe genügt offenbar der Relation
\[ \tag*{2.} (1 + p^\alpha x)\varphi(x) = (1 + x)\varphi(px). \]
Da $\varphi(x, \alpha)$ eine ganze Function $\alpha$ten Grades von $x$ ist, so kann man
\[ \tag*{3.} \varphi(x, \alpha) = \boldsymbol{A}_0 + \boldsymbol{A}_1 x + \boldsymbol{A}_2 x^2 + \EISdots{4} + \boldsymbol{A}_\alpha x^\alpha \]
setzen, und es handelt sich darum, die Coëfficienten $\boldsymbol{A}$ zu bestimmen. Zunächst ist $\boldsymbol{A}_0 = 1$. Setzt man, um allgemein $\boldsymbol{A}_t$ zu bestimmen, die Reihen für $\varphi(x)$ und $\varphi(px)$ in die Relation (2.), so erhält man
\[ (1 + p^\alpha x)\EISsum_{t=0}^{t=\alpha} \boldsymbol{A}_t x^t = (1 + x)\EISsum_{t=0}^{t=\alpha} \boldsymbol{A}_t p^t x^t; \]
folglich ergiebt sich durch Vergleichung der Glieder, welche auf beiden Seiten in dieselbe Potenz von $x$ multiplicirt sind, die Coëfficientengleichung
\[ \boldsymbol{A}_t + p^\alpha \boldsymbol{A}_{t-1} = \boldsymbol{A}_t p^t + \boldsymbol{A}_{t-1} p^{t-1}, \]
und hieraus
\[ \tag*{4.} \boldsymbol{A}_t = \frac{p^\alpha - p^{t-1}}{p^t - 1} \boldsymbol{A}_{t-1}, \]
mithin
\[ \boldsymbol{A}_t = \frac{p^\alpha - p^{t-1}}{p^t - 1} \cdot \frac{p^\alpha - p^{t-2}}{p^{t-1} - 1} \EISdots{4} \frac{p^\alpha - 1}{p - 1} \boldsymbol{A}_0. \]
\Pg{28:45}Erwägt man, daß $\boldsymbol{A}_0 = 1$ und $1 + 2 + 3 + \EISdots{4} + t - 1 = \frac{1}{2}t(t - 1)$ ist, so kann man den Ausdruck für $\boldsymbol{A}_t$ auch wie folgt schreiben:
\[ \boldsymbol{A}_t = \frac{p^\alpha - 1}{p - 1} \cdot \frac{p^{\alpha-1} - 1}{p^2 - 1} \EISdots{4} \frac{p^{\alpha-t+1} - 1}{p^t - 1} \cdot p^{\frac{1}{2}t(t-1)}. \tag*{5.} \]
Man erhält also
\begin{align*}
\varphi(x, \alpha) &= (1 + x)(1 + px)(1 + p^2 x) \EISdots{4} (1 + p^{\alpha-1} x) \tag*{6.} \\
&= \EISsum_{t=0}^{t=\alpha} \boldsymbol{A}_t x^t = \EISsum_{t=0}^{t=\alpha} \frac{p^\alpha - 1}{p - 1} \cdot \frac{p^{\alpha-1} - 1}{p^2 - 1} \EISdots{4} \frac{p^{\alpha-t+1} - 1}{p^t - 1} \, p^{\frac{1}{2}t(t-1)} x^t.
\end{align*}
Setzt man in dieser Formel, welche für jeden Werth von $p$ gilt, $p = 1$, so kommt links $(1 + x)^\alpha$, während rechts der allgemeine Coëfficient $\boldsymbol{A}_t$ nach obigem \emph{Hülfssatze} in
\[ \frac{\alpha}{1} \cdot \frac{\alpha - 1}{2} \cdot \frac{\alpha - 2}{3} \EISdots{4} \frac{\alpha - t + 1}{t} \]
übergeht, so daß
\[ (1 + x)^\alpha = 1 + \frac{\alpha}{1} x + \frac{\alpha(\alpha - 1)}{1\pdot 2} x^2 + \EISdots{3} + x^\alpha \quad \text{ist.} \tag*{7.} \]

Man sieht an diesem Beispiele, wie zweckmäßig es ist, Ausdrücke als \emph{specielle Fälle} von andern, \emph{allgemeineren} zu betrachten. Durch die Einführung der neuen Variabeln $p$ war es möglich, eine Relation von der Form (2.) aufzustellen, die zwar für den speciellen Fall $p = 1$ ebenfalls gültig bleibt, aber dann für die Entwicklung nichts liefert, weil sie identisch wird.

\EISrule

Die Coëfficienten $\boldsymbol{A}_t$, welche im Grunde wieder Functionen von der Form $\varphi(x)$ sind, besitzen ganz ähnliche Eigenschaften wie die Binomialcoëfficienten, und enthalten diese letzteren, wie man sieht, als specielle Fälle in sich. Wenn $\alpha$ und $\beta$ irgend zwei ganze positive Zahlen sind, und man setzt in der Relation
\begin{gather*}
(1 + x)(1 + px) \EISdots{4} (1 + p^{\alpha+\beta-1} x) = \\
(1 + x)(1 + px) \EISdots{4} (1 + p^{\alpha-1} x) \times (1 + p^\alpha x)(1 + p\pdot p^\alpha x) \EISdots{4} (1 + p^{\beta-1}\pdot p^\alpha x),
\end{gather*}
d. h. in
\[ \varphi(x, \alpha + \beta) = \varphi(x, \alpha)\pdot\varphi(p^\alpha x, \beta) \]
die Reihen für die drei Functionen $\varphi$ aus (6.), und vergleicht dann die entsprechenden Glieder, so erhält man
\[ \boldsymbol{C}_t = \boldsymbol{A}_t + \boldsymbol{A}_{t-1} \boldsymbol{B}_1 p^\alpha + \boldsymbol{A}_{t-2} \boldsymbol{B}_2 p^{2\alpha} + \EISdots{4} + \boldsymbol{B}_t p^{t\alpha}. \tag*{8.} \]
Es bedeuten hier $\boldsymbol{B}_t$, $\boldsymbol{C}_t$ resp. Dasjenige, was aus $\boldsymbol{A}_t$ wird, wenn man $\beta$, $\alpha + \beta$ statt $\alpha$ setzt. Stezt\Sic{72} man in (8.) überall $p^\alpha = u$, $p^\beta = v$, so gehen beide Seiten in ganze Functionen von $u$ und $v$ über, und es erscheint nirgends $\alpha$ und $\beta$ \Pg{28:46}mehr, außer implicite in $u$ und $v$. Bringt man nun die Gleichung auf Null, so hat man eine \emph{ganze} Function von $u$ und $v$, die für \emph{unendlich viele} Werthe dieser beiden Variabeln (welche allen ganzen positven\Sic{73} Werthen von $\alpha$ und $\beta$ entsprechen) \emph{verschwindet,} und die also eben deshalb auch nothwendig \emph{identisch} verschwinden muß, d. h. für jeden Werth von $u$ und $v$.\footnote{Eine ganze Function muß schon \emph{identisch} verschwinden, wenn man nur weiß, daß die Anzahl der Werthe der Variabeln, für welche sie verschwindet, ihren Grad um eine Einheit übertrifft.} Es ist hierdurch die Gültigkeit der Formel (8.) für jeden Werth von $\alpha$ und $\beta$ bewiesen. Verallgemeinert man nun die Bedeutung von $\varphi(x, \alpha)$, indem man unter diesem Zeichen für jeden Werth von $\alpha$ die Reihe $\EISsum_{t=\infty}^{t=0}\Sic{74} \boldsymbol{A}_t x^t$ versteht (so oft dieselbe convergirt), so folgt aus dem eben Bewiesenen rückwärts, daß die Relation
\[ \varphi(x, \alpha + \beta) = \varphi(x, \alpha)\pdot\varphi(p^{\alpha} x, \beta) \tag*{9.} \]
nicht bloß für ganze, sondern auch für beliebige Werthe von $\alpha$ und $\beta$ stattfinde; und hieraus folgt wiederum, wenn man $p = 1$ setzt, daß die Reihe
\[ 1 + \frac{\alpha}{1} x + \frac{\alpha(\alpha - 1)}{1\pdot 2} x^2 + \frac{\alpha(\alpha - 1)(\alpha - 2)}{1\pdot 2\pdot 3} x^3 \ \mathrm{etc.} = \psi(\alpha) \]
für jeden Werth von $\alpha$ und $\beta$ der Relation
\[ \psi(\alpha + \beta) = \psi(\alpha)\psi(\beta) \tag*{10.} \]
genügt. Diese Relation liefert sogleich mittels bekannter Schlüsse (deren sich z. B. \emph{Dirichlet} und \emph{Ohm} bedienen) den Beweis des \emph{allgemeinen Binomischen Satzes} für \emph{beliebige} Exponenten.

Die Function $\varphi(x, \alpha)$, wie sie in (1.) definirt wurde, ist nur ein specieller Fall des unendlichen Products
\[ \frac{(1 + x)(1 + px)(1 + p^2 x)\ \mathrm{in\ inf.}}{(1 + p^{\alpha} x)(1 + p^{\alpha+1} x)(1 + p^{\alpha+2} x)\ \mathrm{in\ inf.}}, \]
welches in das dortige $\varphi(x, \alpha)$ übergeht, so oft $\alpha$ eine \emph{positive ganze} Zahl ist. Dieses unendliche Product convergirt immer, wenn man $\Sic{75}(p) < 1$ annimmt; was wir demnach hier thun wollen. Sucht man dasselbe nach dem obigen Princip in eine Reihe nach Potenzen von $x$ zu entwickeln, so findet man genau dieselbe Entwicklung wie für $\varphi(x, \alpha)$, nur daß hier $\alpha$ beliebig ist, und es ist für jeden Werth von $\alpha$:
\[ \frac{(1 + x)(1 + px)(1 + p^2 x)\ \mathrm{in\ inf.}}{(1 + p^{\alpha} x)(1 + p^{\alpha+1} x)(1 + p^{\alpha+2} x)\ \mathrm{in\ inf.}} = \varphi(x, \alpha) = \EISsum_{t=0}^{t=\infty} \boldsymbol{A}_t x^t, \tag*{11.} \]
wo
\[ \boldsymbol{A}_t = \frac{(p^{\alpha} - 1)(p^{\alpha} - p)(p^{\alpha} - p^2)\EISdots{4}(p^{\alpha} - p^{t-1})}{(p - 1)(p^2 - 1)(p^3 - 1)\EISdots{4}(p^t - 1)};\quad \boldsymbol{N}(p) < 1. \]
\Pg{28:47}In dieser Formel ist zugleich ein neuer Beleg für die Richtigkeit der Relation (9.) enthalten.

Die Relation (9.) liefert für specielle Werthe von $\alpha$ und $\beta$ interessante Resultate. Man sieht z. B., daß der Quotient der Einheit durch eine Reihe von der Form $\EISsum \boldsymbol{A}_t x^t$ wieder eine Reihe von ähnlicher Form ist, u. s. w.

Setzt man in (11.) $\alpha = \infty$, so wird $p^{\alpha} = 0$ und man erhält
\[
(1 + x)(1 + px)(1 + p^2 x)\ \mathrm{in\ inf.} = \EISsum_{t=0}^{t=\infty} \frac{(-1)^t p^{\frac{1}{2}t(t-1)}}{(p - 1)(p^2 - 1)\EISdots{4}(p^t - 1)}\, x^t. \tag*{12.}
\]
Die unendliche Reihe zur Rechten gehört zu den wenigen, welche \emph{für alle Werthe von $x$ convergiren.} In der That: der Quotient zweier aufeinanderfolgenden Coëfficienten ist
\[
-\frac{p^t}{p^{t+1} - 1},
\]
welches, wegen $\boldsymbol{N}(p) < 1$, gegen Null convergirt für $t = \infty$.

Setzt man in (8.) $p - 1\Sic{76}$, so erhält man die Relation zwischen den Binomialcoëfficienten, welche auch unter dem Namen des \emph{Binomischen Satzes für Factoriellen} bekannt ist.

Das Product zur Linken in (12.) verschwindet offenbar für die folgenden Werthe von $x$:
\[
x = -1,\quad -\frac{1}{p},\quad -\frac{1}{p^2},\quad -\frac{1}{p^3},\ \mathrm{etc.},
\]
und für keine andern; also giebt dies alle Wurzeln der transcendenten Gleichung
\[
\EISsum_{t=0}^{t=\infty} \frac{(-1)^t p^{\frac{1}{2}t(t-1)}}{(p - 1)(p^2 - 1)\EISdots{4}(p^t - 1)}\, x^t = 0.
\]
Diese Bemerkung liefert eine unendliche Anzahl von Reihen, welche alle $= 0$ sind, z. B.
\begin{gather*}
1 + \frac{1}{p - 1} + \frac{p}{(p - 1)(p^2 - 1)} + \frac{p^3}{(p - 1)(p^2 - 1)(p^3 - 1)} + \mathrm{in\ inf.} = 0,\\
1 + \frac{1}{p - 1}\cdot\frac{1}{p} + \frac{p}{(p - 1)(p^2 - 1)}\cdot\frac{1}{p^2} + \frac{p^3}{(p - 1)(p^2 - 1)(p^3 - 1)}\cdot\frac{1}{p^3} + \mathrm{in\ inf.} = 0,
\end{gather*}
u. s. w., allgemein
\[
\EISsum_{t=0}^{t=\infty} \frac{p^{\frac{1}{2}t(t-1)}}{(p - 1)(p^2 - 1)\EISdots{4}(p^t - 1)}\cdot\frac{1}{p^{mt}} = 0,
\]
für jeden \emph{ganzen positiven} Werth von $m$. Da diese Reihen für jeden Werth von $p$ verschwinden, so muß auch, wenn man sie nach aufsteigenden Potenzen $p$ mit constanten Coëfficienten entwickelt, jeder einzelne Coëfficient verschwinden. Dies giebt eine Reihe ziemlich interessanter Sätze. Z. B. die \Pg{28:48}erste Reihe liefert, wegen
\[ \frac{1}{1-p} = \EISsum_{s=0}^{s=\infty} p^{s}, \qquad \frac{1}{1-p^{2}} = \EISsum_{s=0}^{s=\infty} p^{2s}, \quad \mathrm{etc.}, \]
\begin{gather*} 1 - \EISsum p^{s_1} + p \EISsum p^{s_1+2s_2} - p^{3} \EISsum p^{s_1+2s_2+3s_3} + \EISdots{4} + (-1)^{t} p^{\frac{1}{2}t(t-1)} \EISsum p^{s_1+2s_2+\EISdots{4}+ts_t} \\ + \mathrm{in\ inf.} = 0, \end{gather*}
wo jede der Zahlen $s_1$, $s_2$, \EISdots{4} alle Werthe von 0 bis $\infty$ durchläuft. Bezeichnet man durch $f(k, t)$ die Anzahl der Lösungen der Gleichung
\[ k = s_1 + 2s_2 + 3s_3 + \EISdots{4} + ts_t, \]
so ist der Coëfficient von $p^k$ offenbar
\begin{gather*} = -f(k, 1) + f(k-1, 2) - f(k-3, 3) + f(k-6, 4) - \EISdots{4} \\ \EISdots{4} + (-1)^{t} f(k - \tfrac{1}{2}t(t-1), t) + \mathrm{etc.}, \end{gather*}
also ist
\[ 0 = f(k, 1) - f(k-1, 2) + f(k-3, 3) - f(k-6, 4) + \mathrm{etc.}, \]
bis die Reihe von selbst abbricht.

Allgemein erhält man auf dieselbe Weise:
\[ f(k+m, 1) - f(k+2m-1, 2) + f(k+3m-3, 3) - f(k+4m-6, 4) + \mathrm{etc.} = 0. \]

Ähnliche Folgerungen lassen sich an die allgemeineren Formeln (11.) knüpfen.

\Closing{Berlin, im Mai 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E21}{8}{Entwicklung von $\alpha^{\alpha^{\alpha^{\cdot^{\cdot^{\cdot}}}}}$.}{(Von Hrn. Stud. G. \emph{Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~49--52 (\emph{Mathematische Werke}, no.~20)}{Crelle 28 (1844)}{Entwicklung von α\textasciicircum{}α\textasciicircum{}α….}%
\EIShyph{german}%
\leavevmode \Pg{28:49}Wenn $\alpha$ positiv und $< 1$ ist, so folgt aus
\begin{align*}
\alpha^{\alpha^{\alpha\ \mathrm{in\ inf.}}} &= \beta: \\
\alpha^{\beta} &= \beta,
\end{align*}
folglich ist $\beta$ aus der transcendenten Gleichung
\[ \sqrt[\beta]{\beta} = \alpha \]
zu bestimmen. Statt dieser betrachte man die allgemeinere Gleichung
\[ \tag*{(1.)} x^{x^n} = y. \]
Setzt man $x = e^{\xi}$, $y = e^{\eta}$, welches $\xi = \log x$, $\eta = \log y$ giebt, so geht die Gleichung (1.) in
\[ \tag*{(2.)} \xi e^{n\xi} = \eta \]
über. Um $\xi$, oder allgemeiner $\xi^m$ in $\eta$ auszudrücken, wollen wir
\[ \tag*{(3.)} \xi^m = \eta^m \EISsum_{t=\infty}^{t=0}\Sic{77} \boldsymbol{A}_t \eta^t \]
setzen und die Coëfficienten $\boldsymbol{A}_t$ zu bestimmen suchen. Differenziirt man die Gleichung (3.) auf beiden Seiten nach $\xi$, so kommt
\[ m\xi^{m-1} = \EISsum (t+m) \boldsymbol{A}_t \eta^{t+m-1}\pdot\frac{\partial\eta}{\partial\xi}. \]
Es sei $p$ eine positive ganze Zahl (oder Null), und man multiplicire die letztere Gleichung auf beiden Seiten mit $\eta^{-(m+p)}$, so daß
\begin{gather*}
\tag*{(4.)} m\xi^{m-1}\eta^{-(m+p)} = \EISsum_{t=0}^{t=\infty} (t+m) \boldsymbol{A}_t \eta^{t-p-1}\pdot\frac{\partial\eta}{\partial\xi} \\
= \EISsum_{t=0}^{t=p-1} \frac{t+m}{t-p} \boldsymbol{A}_t \frac{\partial(\eta^{t-p})}{d\xi} + (p+m) \boldsymbol{A}_p \mathbin{:}\Sic{78} \frac{\partial(\log\eta)}{\partial\xi} + \EISsum_{t=p+1}^{t=\infty} \frac{t+m}{t-p} \boldsymbol{A}_t \frac{\partial(\eta^{t-p})}{\partial\xi}.
\end{gather*}
Aus (2.) erhält man
\begin{align*}
\xi^{m-1}\eta^{-(m+p)} &= \xi^{-p-1} e^{-(m+p)n\xi} = \EISsum_{s=\infty}^{s=0}\Sic{79} \frac{(-1)^s n^s (m+p)^s}{s!} \xi^{s-p-1}; \\
\eta^{t-p} &= \xi^{t-p} e^{(t-p)n\xi} = \EISsum_{s=0}^{s=\infty} \frac{n^s (t-p)^s}{s!} \xi^{s+t-p}, \\
\frac{\partial(\eta^{t-p})}{\partial\xi} &= \EISsum_{s=\infty}^{s=0}\Sic{80} (s+t-p) \frac{n^s (t-p)^s}{s!} \xi^{s+t-p-1};
\end{align*}
\Pg{28:50}und endlich $\log\eta = \log\xi + n\xi$, folglich
\[ \frac{\partial(\log\eta)}{\partial\xi} = \xi^{-1} + n. \]
Setzt man alle diese Werthe in die Gleichung (4.), so wird dieselbe nur noch die Variable $\xi$ enthalten, und man erhält
\begin{align*}
\tag*{(5.)} & m \EISsum_{s=0}^{s=\infty} \frac{(-1)^s n^s (m+p)^s}{s!}\,\xi^{s-p-1} \\
& = \EISsum_{t=0}^{t=\infty} \left(\frac{t+m}{t-p} \boldsymbol{A}_t \EISsum_{s=0}^{s=\infty} (s+t-p)\frac{n^s (t-p)^s}{s!}\,\xi^{s+t-p-1}\right) + (p+m)\boldsymbol{A}_p\xi^{-1} + n(p+m)\boldsymbol{A}_p.
\end{align*}
In der Summe zur Rechten ist der Werth $t = p$ auszuschließen. Vergleicht man hier alle diejenigen Glieder, welche auf beiden Seiten mit $\xi^{-1}$ multiplicirt sind, so ergiebt sich
\[ m\frac{(-1)^p n^p (m+p)^p}{p!} = (p+m)\boldsymbol{A}_p, \]
also
\[ \tag*{(6.)} \boldsymbol{A}_p = m\pdot\frac{(-1)^p n^p (m+p)^{p-1}}{p!}, \]
so daß
\[ \tag*{(7.)} \xi^m = \eta^m\Sic{81} \EISsum_{t=0}^{t=\infty} \frac{(-1)^t n^t (m+t)^{t-1}}{t!}\,\eta^t \]
ist. Die Gleichung (5.) liefert noch, nach Einsetzung der Werthe von $\boldsymbol{A}_t$, durch Vergleichung der übrigen Potenzen von $\xi$ unendlich viele Gleichungen, welche für unsern Zweck nicht nöthig sind.

Aus der Gleichung $\xi e^{n\xi} = \eta$ zieht man $e^{\lambda\xi} = \left(\frac{n\Sic{82}}{\xi}\right)^{\frac{\lambda}{n}} = \frac{\xi^{-\frac{\lambda}{n}}}{\eta^{-\frac{\lambda}{n}}}$; aber zufolge Gleichung (7.) ist
\[ \frac{\xi^{-\frac{\lambda}{n}}}{\eta^{-\frac{\lambda}{n}}} = \EISsum_{t=0}^{t=\infty} \lambda\,\frac{(\lambda - nt)^{t-1}}{t!}\,\eta^t, \]
also ist
\[ \tag*{(8.)} x^\lambda = \lambda \EISsum_{t=0}^{t=\infty} \frac{(\lambda - nt)^{t-1}}{t!}\,(\log y)^t \]
für $x^{x^n} = y$.

Diese Reihen sind ziemlich merkwürdig, weil in ihnen die Grundzahlen und Exponenten \emph{zugleich} in arithmetischer Ordnung fortschreiten. Man erhält z. B.
\[ x = 1 + \log y - \frac{(\log y)^2}{2!} + 2^2\frac{(\log y)^3}{3!} + 3^3\Sic{83}\frac{(\log y)^4}{4!} + \mathrm{etc.}, \]
wenn $x^x = y$ ist,
\Pg{28:51}%
\[ x = 1 + \log y + 3^1\frac{(\log y)^2}{2!} + 4^2\frac{(\log y)^3}{3!} + 5^2\Sic{84}\frac{(\log y)^4}{4!} + \mathrm{etc}\;, \]
wenn $\sqrt[x]{x} = y$ ist, u. s. w. Auch sieht man, daß das Product beliebig vieler solcher Reihen wieder eine Reihe von derselben Form hervorbringt.

Um die \emph{Convergenz} der Reihen in (8.) zu untersuchen, wollen wir den Quotienten aus dem $t+1$ten durch den $t$ten Coëfficienten betrachten. Dieser Quotient ist
\[ = \frac{1}{t+1}\cdot\frac{(\lambda - nt - n)^t}{(\lambda - nt)^{t-1}} = \frac{-n}{1+\frac{1}{t}} \times \frac{\left(1 - \frac{\lambda - n}{nt}\right)^t}{\left(1 - \frac{\lambda}{nt}\right)^t\Sic{85}}. \]
Für $t = \infty$ convergirt der erste Factor gegen $-n$, während Zähler und Nenner des zweiten Factors nach einem bekannten Satze resp. gegen $e^{-\frac{\lambda-n}{n}}$ und $e^{-\frac{\lambda}{n}}$ convergiren, so daß die Grenze des ganzen Ausdrucks
\[ = -n\,\frac{e^{-\frac{\lambda-n}{n}}}{e^{-\frac{\lambda}{n}}} = -ne \]
für $t = \infty$ ist.

\emph{Die Reihe} (8.) \emph{convergirt demnach für alle Werthe von} $\log y$, \emph{welche zwischen} $-\frac{1}{ne}$ \emph{und} $+\frac{1}{ne}$ \emph{liegen, also für alle Werthe von} $y$ \emph{zwischen}
\[ \frac{1}{\sqrt[ne]{e}} \quad \textit{und} \quad \sqrt[ne]{e}.\text{”} \]
Dem ersten dieser beiden Grenzwerthe entspricht offenbar der Werth $x = e^{-\frac{1}{n}}$. Es ist merkwürdig, daß dieser Werth mit demjenigen zusammenfällt, für welchen die Curve, deren Gleichung zwischen rechtwinkligen Coordinaten
\[ y = x^{x^n} \]
ist, ein \emph{Minimum} oder \emph{Maximum} hat, je nachdem $n$ resp. \emph{positiv} oder \emph{negativ} ist. Man sehe die Figuren 1. und 2. (Taf. I.).

Wir hatten aus $\alpha^{\alpha^{\alpha^{\cdot^{\cdot^{\cdot}}}}} = \beta$, wenn $\alpha < 1$ ist, $\sqrt[\beta]{\beta} = \alpha$ gefunden, also ergiebt sich jetzt
\[ \alpha^{\alpha^{\alpha\;\mathrm{in\;inf.}}} = 1 + \log\alpha + 3\,\frac{(\log\alpha)^2}{2!} + 4^2\,\frac{(\log\alpha)^2\Sic{86}}{3!} + 5^3\,\frac{(\log\alpha)^4}{4!} + 6^4\,\frac{(\log\alpha)^5}{5!} + \mathrm{etc.}, \]
und dieses Resultat gilt
\[ \textit{von}\quad \alpha = \frac{1}{\sqrt[e]{e}} = 0{,}6922\;(\mathrm{excl.})\quad \textit{bis}\quad \alpha = 1\;(\mathrm{incl.}). \]

\leavevmode \Pg{28:52}Die hier aufgestellten Reihen waren ein erster mathematischer Versuch in meinem funfzehnten Jahre. Ich berechnete damals auch eine kleine Tafel, welche aus der Gleichung $x^x = y$ für ein gegebenes $y$ das zugehörige $x$ bestimmt. Ich will sie hier dem gegenwärtigen Aufsatze beifügen.

\begin{EIStable}
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{rcrcrcrcrc}
$y$ & $x$ & $y$ & $x$ & $y$ & $x$ & $y$ & $x$ & $y$ & $x$ \\
1 & 1,000000 & 11 & 2,555605 & 21 & 2,879069 & 31 & 3,065491 & 50 & 3,287261 \\
2 & 1,559611 & 12 & 2,600295 & 22 & 2,901638 & 32 & 3,080448 & 60 & 3,370040 \\
3 & 1,825456 & 13 & 2,641062 & 23 & 2,923122 & 33 & 3,094912 & 99 & 3,592876 \\
4 & 2,000000 & 14 & 2,678524 & 24 & 2,943622 & 34 & 3,108915 & 100 & 3,597285 \\
5 & 2,129373 & 15 & 2,713164 & 25 & 2,963220 & 35 & 3,122484 & 101 & 3,601647 \\
6 & 2,231829 & 16 & 2,745381 & 26 & 2,981991 & 36 & 3,135642 & 102 & 3,605960 \\
7 & 2,316455 & 17 & 2,775449 & 27 & 3,000000 & 37 & 3,148415 & 103 & 3,610241 \\
8 & 2,388427 & 18 & 2,803663 & 28 & 3,017306 & 38 & 3,160828 & 104 & 3,614468 \\
9 & 2,450954 & 19 & 2,830223 & 29 & 3,033959 & 39 & 3,172894 & 105 & 3,618654 \\
10 & 2,506186 & 20 & 2,855309 & 30 & 3,050009 & 40 & 3,184633 & &
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

Die Curven, deren Gleichung $x^{x^n} = y$ ist, dürften für den Anfänger in der analytischen Geometrie ein instructives Übungsbeispiel darbieten.

\Closing{Berlin, im Mai 1844.}

\Paper{E22}{9}{Lois de réciprocité.}{(Par Mr. G. \emph{Eisenstein} à Berlin.)}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~53--67 (\emph{Mathematische Werke}, no.~21)}{Crelle 28 (1844)}{Lois de réciprocité.}%
\EIShyph{french}%
\leavevmode \Pg{28:53}Nouvelle démonstration du théorème fondamental sur les résidus quadratiques dans la théorie des nombres complexes. Démonstration du théorème fondamental sur les résidus biquadratiques. Le théorème le plus général sur les caractères biquadratiques, qui comprend, comme cas particulier, le théorème fondamental.

\EISrule

Soit $p$ un nombre premier réel $4n+1$, soient $p_1$, $p_2$ les deux\Sic{87} nombres premiers \emph{complexes} de la forme $\alpha+\beta i$ qui, ayant $p$ pour norme commune, sont tels que $p_1 \equiv p_2 \equiv 1 \;(\mathrm{mod.}\,2)$ et $p_1 p_2 = p$. Soit de plus $r$ une racine de l'équation $\frac{x^p-1}{x-1} = 0$, et désignons par le symbole $\EISbiq{k}{p_1}$ la puissance évidemment unique de $i$ qui satisfait la congruence
\[
k^{\frac{1}{4}(p-1)} \equiv \EISbiq{k}{p_1} \;(\mathrm{mod.}\,p_1).
\]

Cela posé, on a comme l'on sait, et comme nous l'avons déjà prouvé,
\begin{gather*}
\left(\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1} r^k\right)^4 = \boldsymbol{S}^4 = p(a+bi)^2; \quad (a+bi)(a-bi) = p,\\
\left(\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}^3 r^k\right)^4 = \boldsymbol{T}^4 = p(a-bi)^2; \quad a+bi \equiv a-bi \equiv 1 \;(\mathrm{mod.}\,2).
\end{gather*}
Je dis que l'on peut poser $a+bi = p_1$. Nous avons prouvé dans une autre occasion\footnote{Voir „Beiträge zur Kreistheilung” cahier 3. vol. 27. de ce journal.} que l'on a
\[
a+bi = \EISsum_{\sigma=1}^{\sigma=p-2}\EISbiq{\sigma}{p_1}\EISbiq{\sigma+1}{p_1}^2, \quad a-bi = \EISsum_{\sigma=1}^{\sigma=p-2}\EISbiq{\sigma}{p_1}^3\EISbiq{\sigma+1}{p_1}^2,
\]
ce qui donne
\begin{align*}
a+bi &\equiv \EISsum_{\sigma=1}^{\sigma=p-2}\sigma^{\frac{1}{4}(p-1)}(\sigma+1)^{\frac{1}{2}(p-1)} \quad (\mathrm{mod.}\,p_1),\\
a-bi &\equiv \EISsum_{\sigma=1}^{\sigma=p-2}\sigma^{\frac{3}{4}(p-1)}(\sigma+1)^{\frac{1}{2}(p-1)} \quad (\mathrm{mod.}\,p_1);
\end{align*}
mais il a été aussi démontré que ces deux dernières sommes sont respectivement
\[
\equiv 0 \;(\mathrm{mod.}\,p), \qquad \equiv -\frac{(\frac{1}{2}(p-1))!}{(\frac{1}{4}(p-1))!\,(\frac{1}{4}(p-1))!} \;(\mathrm{mod.}\,p):
\]
\Pg{28:54}en désignant par $m!$ le produit $1\pdot 2\pdot 3\EISdots{4}m$. On a donc
\[
a+bi \equiv 0 \;(\mathrm{mod.}\,p_1), \qquad a-bi \equiv -\frac{(\frac{1}{2}(p-1))!}{(\frac{1}{4}(p-1))!\,(\frac{1}{4}(p-1))!} \;(\mathrm{mod}\,p_1).
\]
Mais $p_2$ n'étant pas divisible par $p_1$, il faut que $a+bi=p_1$. Celà étant, on obtient encore $a-bi=p_2$, parsuite
\[
p_2 \equiv -\frac{(\frac{1}{2}(p-1))!}{(\frac{1}{4}(p-1))!\,(\frac{1}{4}(p-1))!} \;(\mathrm{mod.}\,p_1),
\]
et de même
\[
p_1 \equiv -\frac{(\frac{1}{2}(p-1))!}{(\frac{1}{4}(p-1))!\,(\frac{1}{4}(p-1))!} \;(\mathrm{mod.}\,p_2),
\]
ce que je remarque en passant.

Dans ce qui suit nous ferons surtout usage de ces deux équations:
\begin{gather*}
\left(\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}r^k\right)^4 = \boldsymbol{S}^4 = pp_1^2, \tag*{(1.)}\\
\left(\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}^3 r^k\right)^4 = \boldsymbol{T}^4 = pp_2^2. \tag*{(2.)}
\end{gather*}

Soit $q$ un nombre premier \emph{réel} de la forme $4n+3$. En élévant les deux membres de l'équation (1.) à la puissance $\frac{1}{4}(q^2+3)$ il vient
\[
\boldsymbol{S}^{q^2+3} = (pp_1^2)^{\frac{1}{4}(q^2+3)}. \tag*{(3.)}
\]
D'un autre côté, on a aussi, comme l'on sait,
\[
\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}r^{q^2k} = \boldsymbol{S}_{q^2} = \EISbiq{q_1\Sic{88}}{p_1}\pdot \boldsymbol{S}. \tag*{(4.)}
\]
En combinant cette équation, après l'avoir multipliée par $\boldsymbol{S}^3$, avec l'équation (1.) on en tire
\[
\boldsymbol{S}^3 \boldsymbol{S}_{q^2} = \EISbiq{q^2}{p_1}pp_1^2. \tag*{(5.)}
\]
Retranchant l'équation (5.) de celle (3.) il vient
\[
\boldsymbol{S}^3\{\boldsymbol{S}^{q^2} - \boldsymbol{S}_{q^2}\} = pp_1^2\left\{(pp_1^2)^{\frac{1}{4}(q^2-1)} - \EISbiq{q^2}{p_1}\right\}. \tag*{(6.)}
\]
Il est aisé de voir que le premier membre de cette dernière équation peut prendre la forme
\[
q(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4})
\]
où $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} sont des \emph{entiers} complexes. On a donc
\[
pp_1^2\pdot\left\{(pp_2^1\Sic{89})^{\frac{1}{4}(q^2-1)} - \EISbiq{q^2}{p_1}\right\} = q(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4}). \tag*{(7.)}
\]
Comme cette équation subsiste quel\Sic{90} que soit la valeur de la racine $r$, elle prouve que l'entier complexe qui compose le premier membre est divisible par $q$\Sic{91}. Si l'on remarque encore que $pp_1^2$ n'est pas divisible par le nombre premier $q$, on a la congruence

\Pg{28:55}\[ (pp_1^2)^{\frac{1}{4}(q^2-1)} \equiv \EISbiq{q^2}{p_1} \;(\mathrm{mod.}\,q), \tag*{(8.)} \]
et cela donne, $q^2$ étant la norme de $q$,
\[ \EISbiq{pp_1^2}{q} = \EISbiq{q^2}{p_1}. \]
Puisque évidemment $\EISbiq{p}{q} = 1$, il vient
\[ \EISbiq{p_1}{q}^2 = \EISbiq{q}{p_1}^2. \tag*{(9.)} \]
Mais $\EISbiq{p_1}{q}^2 = 1$, ou $= -1$, selon que $p_1$ est résidu ou non-résidu quadratique de $q$ (dans la théorie de nombres complexes), et $\EISbiq{q}{p_1}^2 = +1$, ou $= -1$, selon que $q$ est résidu ou non-residu quadratique de $p_1$; et comme l'expression $\EISbiq{p_1}{q}^2$ ne change pas de valeur en remplaçant $p_1$ par $-p_1$, l'équation que nous venons de trouver donne le théorème suivant:

\emph{\textit{Théorème} I. „Etant donnés deux nombres premiers complexes qui sont respectivement de première et de seconde espèce, et dont les parties réelles sont impaires, le premier est ou n'est pas résidu quadratique du second, selon que le second est ou n'est pas résidu quadratique du premier.}

Soit maintenant $h$ un autre nombre premier réel de la forme $4n+1$, différent de $p$, et soient $h_1$, $h_2$ (que l'on suppose $\equiv 1 \;(\mathrm{mod.}\,2)$) les deux nombres premiers complexes conjugués qui ont $h$ pour norme commune. En élevant les deux membres de l'équation (1.) à la puissance $\frac{1}{4}(h+3)$, on aura
\[ \boldsymbol{S}^{h+3} = (pp_1^2)^{\frac{1}{4}(h+3)}. \tag*{(10.)} \]
D'un autre côté on a
\[ \EISsum_{k=1}^{k=p-1} \EISbiq{k}{p_1} r^{hk} = \boldsymbol{S}_h = \EISbiq{h}{p_1}^3 \boldsymbol{S}. \tag*{(11.)} \]
Multipliant par $\boldsymbol{S}^3$ et substituant la valeur de $\boldsymbol{S}^4$ donnée par (1.), il viendra
\[ \boldsymbol{S}^3 \boldsymbol{S}_h = \EISbiq{h}{p_1}^3 pp_1^2. \tag*{(12.)} \]
Enfin les deux équations (10.) et (12.) donnent, en les retranchant l'une de l'autre:
\[ \boldsymbol{S}^3\{\boldsymbol{S}^h - \boldsymbol{S}_h\} = pp_1^2\left\{(pp_1^2)^{\frac{1}{4}(h-1)} - \EISbiq{h}{p_1}^3\right\}. \tag*{(13.)} \]
Le premier membre de cette équation étant développé, peut prendre la forme
\[ h(\boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4}), \]
où $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} sont des \emph{entiers} complexes; de sorte que l'on a

\Pg{28:56}\[ pp_1^2\left\{(pp_1^2)^{\frac{1}{4}(h-1)}-\EISbiq{h}{p_1}^3\right\} = h(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4}). \tag*{(14.)} \]

Comme cette équation subsiste quel\Sic{92} que soit la racine $r$, on en peut conclure que le premier membre est divisible par $h$, et cela, $pp_1^2$ n'ayant pas de facteur commun avec $h$, donne:
\[ (pp_1^2)^{\frac{1}{4}(h-1)} \equiv \EISbiq{h}{p_1}^3 \;(\mathrm{mod.}\,h). \tag*{(15.)} \]
On a donc à plus forte raison
\[ (pp_1^2)^{\frac{1}{4}(h-1)} \equiv \EISbiq{h}{p_1}^3 \;(\mathrm{mod.}\,h_1), \tag*{(16.)} \]
d'où l'on tire, $h$ étant la norme de $h_1$,
\[ \EISbiq{pp_1^2}{h_1} = \EISbiq{h^3}{p_1}. \tag*{(17.)} \]
De même, en échangeant entre eux les nombres premiers réels $p$ et $h$ de la forme $4n+1$, on a
\[ \EISbiq{hh_1^2}{p_1} = \EISbiq{p^3}{h_1}. \tag*{(18.)} \]
Donc
\[ \EISbiq{pp_1^2}{h_1} = \EISbiq{h^3}{p_1} \quad \mathrm{et} \quad \EISbiq{p^3}{h_1} = \EISbiq{hh_1^2}{p_1}, \]
ce qui donne, en multipliant,
\[ \EISbiq{p^4p_1^2}{h_1} = \EISbiq{h^4h_1^2}{p_1}. \]
\[ \mathrm{Or}\; \EISbiq{p^4}{h_1} = \EISbiq{h^4}{p_1} = 1, \quad \mathrm{donc} \]
\[ \EISbiq{p_1}{h_1}^2 = \EISbiq{h_1}{p_1}^2. \tag*{(19.)} \]
Cette équation fournit le théorème suivant:

\emph{\textit{Théorème} II. „Des deux nombres premiers complexes de seconde espèce, dont les parties réelles sont impaires, le premier est ou n'est pas résidu quadratique du second, selon que le second est ou n'est pas résidu quadratique du premier.}”

Si les nombres premiers $q$ et $q'$ sont tous deux de première espèce, c'est à dire $\equiv 3 \;(\mathrm{mod.}\,4)$, on a suivant le théorème de \emph{Fermat} $q'^{\frac{1}{4}(q^2-1)} = (q'^{\frac{1}{4}(q+1)})^{q-1} \equiv 1 \;(\mathrm{mod.}\,q)$, donc on a nécessairement $\EISbiq{q'}{q} = 1$, et de même $\EISbiq{q}{q'} = 1$, et aussi dans ce cas $\EISbiq{q'}{q} = \EISbiq{q}{q'}$, et $\EISbiq{q'}{q}^2 = \EISbiq{q}{q'}^2$. A l'aide de cette remarque \Pg{28:57}nous pouvons réunir dans l'énoncé suivant les deux théorèmes que nous venons de trouver.

\emph{\textit{Théorème} III.} \emph{„Désignant par $\alpha+\beta i$, $\gamma+\delta i$ ($\beta$ et $\delta$ étant pairs et réduisible\Sic{93} à zéro) deux nombres premiers complexes quelconques, le premier est ou n'est pas résidu quadratique du second selon que le second est ou n'est pas résidu quadratique du premier.”}

Ce théorème remarquable qui embrasse presque tout ce qu'il y a à dire sur la théorie des résidus quadratiques est redevable à Mr.~\emph{Gauss}. Il a été démontré pour la première fois par Mr.~\emph{Dirichlet} dans le 9\textsuperscript{ième} vol. de ce journal. La démonstration que donne ce grand géomètre est fondé\Sic{94} sur le théorème analogue dans la théorie réelle, généralement connu sous le nom „Loi de réciprocité de \emph{Legendre},” tandis que la nôtre est entièrement indépendante de cet autre théorème.

Passons aux résidus \emph{biquadratiques}. Toutes les lettres ayant la même signification comme dans ce qui précède, si l'on élève l'équation (1.) à la puissance $\frac{1}{8}(q^2-1)$, on obtient
\[ \boldsymbol{S}^{\frac{1}{2}(p^2-1)}\Sic{95} = p^{\frac{1}{8}(q^2-1)}\, p_1^{\frac{1}{4}(q^2-1)}. \tag*{(20.)} \]
La puissance $\boldsymbol{S}^{\frac{1}{2}(q^2-1)}$ peut s'écrire $(\boldsymbol{S}^{q+1})^{\frac{1}{2}(q-1)}$. L'expression $\boldsymbol{S}^q$ étant développée suivant le théorème polynomial, peut prendre la forme
\[ q(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4})+\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}^q r^{qk}, \]
où $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} sont des entiers complexes. Or $q\equiv 3\;(\mathrm{mod.}\,4)$, donc
\[ \EISbiq{k}{p_1}^q = \EISbiq{k}{p_1}^3, \quad \text{et partant} \quad \EISsum\EISbiq{k}{p_1}^q r^{qk} = \EISsum\EISbiq{k}{p_1}^3 r^{qk} = \EISbiq{q}{p_1}\boldsymbol{T}. \]
Substituant, il vient
\[ \boldsymbol{S}^q = q(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4})+\EISbiq{q}{p_1}\boldsymbol{T}. \]
Multipliant par $\boldsymbol{S}$ et élévant à la puissance $\frac{1}{2}(q-1)$, on a
\begin{align*}
\boldsymbol{S}^{\frac{1}{2}(q^2-1)} &= \boldsymbol{S}^{\frac{1}{2}(q-1)}\left\{q(\boldsymbol{A}'+\boldsymbol{B}'r+\boldsymbol{C}'r^2+\EISdots{4})+\EISbiq{q}{p_1}^{\frac{1}{2}(q-1)}\boldsymbol{T}^{\frac{1}{2}(q-1)}\right\}\\
&= q(\boldsymbol{A}''+\boldsymbol{B}''r+\boldsymbol{C}''r^2+\EISdots{4})+\EISbiq{q}{p_1}^{\frac{1}{2}(q-1)}(\boldsymbol{S}\boldsymbol{T})^{\frac{1}{2}(q-1)}\\
&= q(\boldsymbol{A}''+\boldsymbol{B}''r+\boldsymbol{C}''r^2+\EISdots{4})+\EISbiq{q}{p_1}^{\frac{1}{2}(q-1)} p^{\frac{1}{2}(q-1)}(-1)^{\frac{1}{4}(p-1)\frac{1}{2}(q-1)},
\end{align*}
où $\boldsymbol{A}'$ etc. $\boldsymbol{A}''$ etc. sont également des entiers complexes. Il suit de là et \Pg{28:58}de l'équation (20.), que la différence
\[
p^{\frac{1}{8}(q^2-1)}p_1^{\frac{1}{4}(q^2-1)} - \EISbiq{q}{p_1}^{\frac{1}{2}(q-1)} p^{\frac{1}{2}(q-1)}(-1)^{\frac{1}{4}(p-1)\frac{1}{2}(q-1)}
\]
est \emph{divisible par $q$}. D'un autre côté, en se servant de la notation de \emph{Legendre}, on a
\begin{gather*}
p^{\frac{1}{2}(q-1)} \equiv \EISleg{p}{q} \;(\mathrm{mod.}\,q),\\
p^{\frac{1}{8}(q^2-1)} = (p^{\frac{1}{2}(q-1)})^{\frac{1}{4}(q+1)} \equiv \EISleg{p}{q}^{\frac{1}{4}(q+1)} \;(\mathrm{mod.}\,q),
\end{gather*}
donc, en remarquant que $\frac{1}{2}(q-1)$ est impair, on a
\[
\tag*{(21.)} p_1^{\frac{1}{4}(q^2-1)} \equiv \EISbiq{q}{p_1}^{\frac{1}{2}(q-1)} \EISleg{p}{q}^{\frac{1}{4}(q-3)} (-1)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,q).
\]
Cette congruence donne l'équation
\[
\tag*{(22.)} \EISbiq{p_1}{q} = \EISbiq{q}{p_1}^{\frac{1}{2}(q-1)} \EISleg{p}{q}^{\frac{1}{4}(q-3)} (-1)^{\frac{1}{4}(p-1)}.
\]

Soit en premier lieu $q$ de la forme $8n+3$, on a $\frac{1}{2}(q-1) \equiv 1 \;(\mathrm{mod.}\,4)$ $\frac{1}{4}(q-3) = 0\Sic{96} \;(\mathrm{mod.}\,2)$, donc
\[
\EISbiq{p_1}{q} = \EISbiq{q}{p_1}(-1)^{\frac{1}{4}(p-1)}, \quad \mathrm{or} \quad (-1)^{\frac{1}{4}(p-1)} = \EISbiq{-1}{p_1}, \quad \mathrm{donc} \quad \EISbiq{p_1}{p\Sic{97}} = \EISbiq{-q}{p_1}.
\]

Soit en second lieu $q$ de la forme $8n+7$, on a $\frac{1}{2}(q-1) \equiv 3 \;(\mathrm{mod.}\,4)$, $\frac{1}{4}(q-3) \equiv 1 \;(\mathrm{mod.}\,2)$, donc
\[
\EISbiq{p_1}{q} = \EISbiq{q}{p_1}^3 \EISleg{p}{q} \EISbiq{-1}{p_1}.
\]
Or $p$ étant de la forme $4n+1$, on peut remplacer $\EISleg{p}{q}$ par $\EISleg{q}{p}$. Je dis maintenant que l'on a $\EISleg{q}{p} = \EISbiq{q}{p_1}^2$. En effet, $\EISleg{q}{p} \equiv (q^2)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p)$, donc à plus forte raison $\EISleg{q}{p} \equiv (q^2)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p_1)$, ce qui donne $\EISleg{q}{p} = \EISbiq{q^2}{p_1} = \EISbiq{q}{p_1}^2$. Substituant cette valeur, il vient
\[
\EISbiq{p_1}{q} = \EISbiq{q}{p_1}^5 \EISbiq{-1}{p_1} = \EISbiq{-q}{p_1}.
\]

Les deux cas que nous venons de distinguer conduisant au même résultat, nous pouvons énoncer le théorème suivant:

\emph{\textit{Théorème} IV.} „\emph{Désignant par $q$ un nombre premier réel et positiv\Sic{98}} $4n+3$, \emph{et par $p_1$ un nombre premier complexe de seconde espèce, dont la partie réelle est impaire, le caractère biquadratique de $-q$ par rapport à $p_1$ est toujours le même que le caractère biquadratique de $p_1$ par rapport à $q$.}”

\leavevmode \Pg{28:59}Voilà la première partie du théorème fondamental sur les résidus biquadratiques.

Pour les recherches que nous aurons à exposer encore, il sera convenable de généraliser la signification du symbole $\EISbiq{\boldsymbol{M}}{l}$. Ce symbole, tel que nous l'avons employé jusqu'ici, suppose que $l$ soit un nombre premier complexe impair, $\boldsymbol{M}$ étant un entier complexe quelconque non-divisible par $l$, et nous avons désigné par là la puissance évidemment unique de $i$ qui satisfait à la congruence
\[ \boldsymbol{M}^{\frac{1}{4}(\boldsymbol{N}(l)-1)} \equiv \EISbiq{\boldsymbol{M}}{l} \;(\mathrm{mod.}\,l), \]
$\boldsymbol{N}(l)$ étant la norme de $l$.

Soient $l, l', l'', \EISdots{4}$ des nombres premiers complexes impairs non-diviseurs de $\boldsymbol{M}$, mais d'ailleurs égaux ou inégaux, et soit $l\,l'\,l''\EISdots{4} = \boldsymbol{L}$, nous désignerons désormais par
\[ \EISbiq{\boldsymbol{M}}{\boldsymbol{L}} \]
le produit
\[ \EISbiq{\boldsymbol{M}}{\boldsymbol{L}} = \EISbiq{\boldsymbol{M}}{l}\EISbiq{\boldsymbol{M}}{l'}\EISbiq{\boldsymbol{M}}{l''} \EISdots{4} \tag*{(23.)} \]
L'exposant de la puissance de $i$ qui équivaut à $\EISbiq{\boldsymbol{M}}{\boldsymbol{L}}$ sera nommé le \emph{caractère biquadratique} de $\boldsymbol{M}$ par rapport à $\boldsymbol{L}$.

Par rapport à notre symbole ainsi généralisé, on aura les formules suivantes dont la démonstration se présente d'elle même et dont l'usage est très fréquent:
\begin{gather*}
\EISbiq{\boldsymbol{M}}{\boldsymbol{L}} = \EISbiq{\boldsymbol{P}}{\boldsymbol{L}}, \quad \EISbiq{\boldsymbol{M}\boldsymbol{M}'}{\boldsymbol{L}} = \EISbiq{\boldsymbol{M}}{\boldsymbol{L}}\EISbiq{\boldsymbol{M}'}{\boldsymbol{L}}, \quad \EISbiq{\boldsymbol{M}}{\boldsymbol{L}\boldsymbol{L}'} = \EISbiq{\boldsymbol{M}}{\boldsymbol{L}}\EISbiq{\boldsymbol{M}}{\boldsymbol{L}'}, \tag*{(24.)} \\
\EISbiq{\boldsymbol{M}}{\boldsymbol{L}}^2 = \pm 1, \quad \EISbiq{\boldsymbol{M}}{\boldsymbol{L}}^4 = 1:
\end{gather*}
équations qui supposent, la première, que $\boldsymbol{M}$, toujours sans diviseurs\Sic{99} commun avec l'entier complexe impair $\boldsymbol{L}$, est $\equiv \boldsymbol{P} \;(\mathrm{mod.}\,\boldsymbol{L})$; la seconde que $\boldsymbol{M}$ et $\boldsymbol{M}'$ sont premiers à $\boldsymbol{M}\Sic{100}$, et la troisième que $\boldsymbol{M}$ est premier aux entiers impairs $\boldsymbol{L}$ et $\boldsymbol{L}'$.

\emph{Lemme I.} „$\alpha + \beta i$ et $\gamma + \delta i$ étant deux entiers complexes quelconques sans diviseur commun, on a toujours\NoteText{Ici et dans tout ce qui va suivre on suppose tacitement que les dénominateurs des symboles $[=]$ sont impairs et qu'ils n'ont pas de diviseur commun avec les numérateurs. On suppose aussi que tous les entiers complexes impairs sont pris tels, que leur parties réelles soint\Sic{101} impaires.}
\[ \EISbiq{\alpha + \beta i}{\gamma + \delta i} = \EISbiq{\alpha - \beta i}{\gamma - \delta i}^3\text{.”}\;\NoteMark \]

\leavevmode \Pg{28:60}La vérité du lemme sera évidente, si nous pouvons le vérifier dans les\Sic{102} cas particulier où $\gamma + \delta i$ se réduit à un nombre premier. Avec cette restriction on aura
\[
\EISbiq{\alpha - \beta i}{\gamma - \delta i} \equiv (\alpha - \beta i)^{\frac{1}{4}(\gamma^2 + \delta^2 - 1)} \;(\mathrm{mod.}\,(\gamma - \delta i)),
\]
c'est à dire
\[
\EISbiq{\alpha - \beta i}{\gamma - \delta i} = (m + n i)(\gamma - \delta i) + (\alpha - \beta i)^{\frac{1}{4}(\gamma^2 + \delta^2 - 1)} = i^k
\]
où $m$ et $n$ sont deux entiers réels. De là, en remplaçant partout $i$ par $-i$, il suit
\[
(-i)^k = \EISbiq{\alpha - \beta i}{\gamma - \delta i}^3 \equiv (\alpha + \beta i)^{\frac{1}{4}(\gamma^2 + \delta^2 - 1)} \;(\mathrm{mod.}\,\gamma + \delta i),
\]
ce qu'il s'agissait de prouver.

\emph{Lemme II.} „$\boldsymbol{A}$ et $\boldsymbol{B}$ étant deux entiers \emph{réels} et sans diviseur commun, on a toujours $\EISbiq{\boldsymbol{A}}{\boldsymbol{B}} = 1$.”

Soit d'abord $q$ un nombre premier réel de la forme $4n + 3$ (abstraction faite du signe), on aura évidemment $\EISbiq{\boldsymbol{A}}{q} = 1$, puisque $\EISbiq{\boldsymbol{A}}{q} \equiv (\boldsymbol{A}^{\frac{1}{2}(q+1)}\Sic{103})^{q-1} \equiv 1 \;(\mathrm{mod.}\,q)$, en vertu du théorème de \emph{Fermat}. Soient en second lieu $p_1$ et $p_2$ deux nombres premiers conjugués de seconde espèce qui ont $p$ pour norme commune, on a (Lemme I.), $\boldsymbol{A}$ étant réel,
\[
\EISbiq{\boldsymbol{A}}{p_1} = \EISbiq{\boldsymbol{A}}{p_2}^3, \quad \mathrm{donc} \quad \EISbiq{\boldsymbol{A}}{p_1}\EISbiq{\boldsymbol{A}}{p_2} = \EISbiq{\boldsymbol{A}}{p} = \EISbiq{\boldsymbol{A}}{p_2}^4 = 1.
\]
Si donc on suppose $\boldsymbol{B} = q q' q'' \EISdots{4} p p' p'' \EISdots{4}$, $q, q', q'', \EISdots{4}$ étant des nombres premiers \emph{réels} $4n + 3$, $p, p', p'', \EISdots{4}$ des nombres premiers \emph{réels} $4n + 1$, on a
\[
\EISbiq{\boldsymbol{A}}{\boldsymbol{B}} = \EISbiq{\boldsymbol{A}}{q}\EISbiq{\boldsymbol{A}}{q'}\EISbiq{\boldsymbol{A}}{q''} \EISdots{4} \EISbiq{\boldsymbol{A}}{p}\EISbiq{\boldsymbol{A}}{p'}\EISbiq{\boldsymbol{A}}{p''} \EISdots{4} = 1.
\]

\emph{Lemme III.} „Désignant par $\boldsymbol{A}$ un entier \emph{réel} qui avec son signe est $\equiv 1 \;(\mathrm{mod.}\,4)$, et par $\boldsymbol{L}$ un entier complexe quelconque, je dis qu'on a l'équation $\EISbiq{\boldsymbol{L}}{\boldsymbol{A}} = \EISbiq{\boldsymbol{A}}{\boldsymbol{L}}$.”

L'entier réel $\boldsymbol{A}$ étant $\equiv 1 \;(\mathrm{mod.}\,4.)$, il peut être décomposé dans un nombre de facteurs premiers réels $q$ de la forme $4n + 3$ pris chacun avec \Pg{28:61}le signe \emph{moins}, et dans un nombre de facteurs premiers réels $p$ de la forme $4n+1$ pris chacun avec le signe \emph{plus}. A l'aide de la seconde et de la troisième des équations (24.) tout se réduit donc à prouver que
\[ \EISbiq{\boldsymbol{L}}{-q} = \EISbiq{-q}{\boldsymbol{L}} \quad \mathrm{et} \quad \EISbiq{\boldsymbol{L}}{p} = \EISbiq{p}{\boldsymbol{L}}. \]
En se servant toujours de la seconde et de la troisième formule de décomposition (24.), la première proposition résulte immédiatement du Théorème IV. et du Lemme II. Quant à la seconde, elle se déduit de l'équation (18.), c'est a dire de l'équation $\EISbiq{h_1^3 h_2}{p_1} = \EISbiq{p^3}{h_1}$, où $p$, $h$ sont des nombres prémiers réels $4n+1$, et où $p = p_1 p_2$, $h = h_1 h_2$; $p_1$, $p_2$, $h_1$, $h_2$ étant des nombres premiers complexes de seconde espèce ayant resp. $p$, $h$ pour normes communes. En effet $h_1$, $h_2$ étant conjugués et $p$ étant réel, le Lemme I. donne
\[ \EISbiq{h_1^3}{p_1} = \EISbiq{h_2}{p_2}, \quad \EISbiq{p^3}{h_1} = \EISbiq{p}{h_2}; \]
donc il vient
\[ \EISbiq{h_2}{p_2}\EISbiq{h_2}{p_1} = \EISbiq{h_2}{p} = \EISbiq{p}{h_2}. \]
Or désignant par $\boldsymbol{B}$ le plus grand entier réel qui divise $\boldsymbol{L}$, et par $h_2$, $h'_2$, $h''_2$ etc. les autres facteurs simples de seconde espèce de $\boldsymbol{L}$, on aura
\begin{gather*}
\boldsymbol{L} = \boldsymbol{B} h_2 h'_2 h''_2 \EISdots{4}, \\
\EISbiq{\boldsymbol{L}}{p} = \EISbiq{\boldsymbol{B}}{p}\EISbiq{h_2}{p}\EISbiq{h'_2}{p}\EISbiq{h''_2}{p} \EISdots{4} \\
\EISbiq{p}{\boldsymbol{L}} = \EISbiq{p}{\boldsymbol{B}}\EISbiq{p}{h_2}\EISbiq{p}{h'_2}\EISbiq{p}{h''_2} \EISdots{4};
\end{gather*}
mais $\EISbiq{\boldsymbol{B}}{p} = \EISbiq{p}{\boldsymbol{B}} = 1$ (Lem. II.), et de plus $\EISbiq{h_2}{p} = \EISbiq{p}{h_2}$, $\EISbiq{h'_2}{p} = \EISbiq{p}{h'_2}$, $\EISbiq{h''_2}{p} = \EISbiq{p}{h''_2}$ etc. en vertu de ce que nous venons de trouver: donc aussi
\[ \EISbiq{\boldsymbol{L}}{p} = \EISbiq{p}{\boldsymbol{L}}. \]

\emph{Lemme IV.} „Désignant par $m$ un entier réel impair positif ou négatif, on a $\EISbiq{i}{m} = 1$ pour $m \equiv 1, 7 \;(\mathrm{mod.}\,8)$ et $\EISbiq{i}{m} = -1$ pour $m \equiv 3, 5 \;(\mathrm{mod.}\,8)$, ou, ce qui revient au même, on a toujours $\EISbiq{i}{m} = \EISleg{2}{m}$. De là comme corollaire il suit que

\Pg{28:62}\begin{gather*}
\EISbiq{i}{m}\EISbiq{i}{m'} = 1,\ \text{lorsque}\ m \equiv m' \;(\mathrm{mod.}\,8),\ \text{et}\\
\EISbiq{i}{m}\EISbiq{i'\Sic{104}}{m'} = -1,\ \text{lorsque}\ m \equiv m' + 4 \;(\mathrm{mod.}\,8).\text{”}
\end{gather*}

Soit $p = p_1 p_2$ un nombre premier positif $4n + 1$, on aura (Lemme I.) $\left[\frac{i}{p_2}\right] = \left[\frac{-i}{p_1}\right]^3$; multipliant par $\left[\frac{i}{p_1}\right]$ il vient
\[
\EISbiq{i}{p} = \left[\frac{-i}{p_1}\right]^3\left[\frac{i}{p_1}\right] = \left[\frac{-1}{p_1}\right] = (-1)^{\frac{1}{4}(p-1)};
\]
donc $\EISbiq{i}{p} = +1$ ou $= -1$, selon que $p \equiv 1$ ou $\equiv 5 \;(\mathrm{mod.}\,8)$, et par conséquent $\EISbiq{i}{\pm p} = +1$ ou $= -1$, selon que $p \equiv \pm 1$ ou $p \equiv \pm 5 \;(\mathrm{mod.}\,8)$, c'est à dire selon que $\pm p \equiv 1, 7$ ou $\pm p \equiv 3, 5 \;(\mathrm{mod.}\,8)$. Soit en second lieu $q$ un nombre premier positif $4n + 3$, on aura
\[
\EISbiq{i}{\pm q} = i^{\frac{1}{4}(q^2-1)} = (-1)^{\frac{1}{8}(q^2-1)},\ \text{donc}\ \EISbiq{i}{\pm q} = \EISleg{2}{\pm q}.
\]
Quel que soit donc le nombre premier réel $(\mathrm{a})$ on aura toujours $\EISbiq{i}{\pm \mathrm{a}} = \EISleg{2}{\pm \mathrm{a}}$. Celà étant, on peut toujours supposer
\[
m = \pm \mathrm{a}\,\mathrm{a}'\,\mathrm{a}''\EISdots{4}
\]
où $\mathrm{a}$, $\mathrm{a}'$, $\mathrm{a}''$, \EISdots{4} sont les facteurs simples réels de $m$; il suit donc que
\[
\EISbiq{i}{m} = \EISbiq{i}{\mathrm{a}}\EISbiq{i}{\mathrm{a}'}\EISbiq{i}{\mathrm{a}''}\EISdots{4} = \EISleg{2}{\mathrm{a}}\EISleg{2}{\mathrm{a}'}\EISleg{2}{\mathrm{a}''}\EISdots{4} = \EISleg{2}{m},
\]
ce qu'il s'agissoit de prouver.

Nous considérerons dorénavant avec Mr.~\emph{Gauss} comme nombre \emph{primaire} parmi quatre entiers complexes impairs \emph{associés} qui forment un même groupe, celui $a + bi$, évidemment unique, pour lequel on a
\begin{align*}
\text{ou}\quad a &\equiv 1 \;(\mathrm{mod.}\,4),\quad \text{et en même temps}\quad b \equiv 0 \;(\mathrm{mod.}\,4),\\
\text{ou}\quad a &\equiv 3 \;(\mathrm{mod.}\,4),\quad \text{et en même temps}\quad b \equiv 2 \;(\mathrm{mod.}\,4).
\end{align*}
Mais cette expression ne doit pas être confondue avec ce que Mr.~\emph{Dirichlet} appelle nombre primaire. On conclura aisément de la convention que nous venons de poser, que le produit de deux, et par conséquent d'un nombre quelconque d'entiers primaires est lui même un entier primaire. Tous les entiers primaires peuvent être distribués en deux classes distinctes, en comprenant dans la \emph{première classe} tous ceux qui sont $\equiv 1 \;(\mathrm{mod.}\,4)$ et dans la

\leavevmode \Pg{28:63}\emph{seconde} tous ceux qui sont $\equiv 3 + 2i \;(\mathrm{mod.}\,4)$. Cette distinction est d'une grande utilité dans la théorie des résidus biquadratiques, et il sera bon de l'appliquer à des exemples.

Les entiers \emph{réels} impairs, pour être \emph{primaires,} doivent être pris avec le signe \emph{plus,} ou avec le signe \emph{moins,} selon qu'ils sont, abstraction faite du signe, $\equiv 1 \;(\mathrm{mod.}\,4)$ ou $\equiv 3 \;(\mathrm{mod.}\,4)$. Les entiers réels et primaires appartiennent donc toujours à la première classe, puisque leur partie imaginaire est zéro, et partant $\equiv 0 \;(\mathrm{mod.}\,4)$.

Ces préliminaires posés, soient $a + bi$ et $c + di$ deux entiers complexes primaires premiers entre eux dont les éléments $a$ et $b$, $c$ et $d$ \emph{n'ont pas de diviseur commun.} Cela étant, on aura évidemment la congruence
\[ c^4(a + bi) \equiv c^3(ac + bd) \;(\mathrm{mod.}\,c + di). \tag*{(\textit{A}.)} \]
En effet, la différence des deux membres est $= ac^4 + bc^4 i - ac^4 - bc^3 d = bc^4 i - bc^3 d = bc^3 i(c + di)$ et parsuite divisible par le module $c + di$. Suivant l'hypothèse admise sur les entiers $c$ et $d$, $c$ n'aura pas de diviseur commun avec le module; mais $a + bi$ étant également premier à $c + di$, le premier membre de la congruence (\emph{A}.), et par suite aussi le second, n'auront pas de diviseur commun avec le module. On tirera donc de là l'équation
\[ \EISbiq{a + bi}{c + di} = \EISbiq{c}{c + di}^3 \EISbiq{ac + bd}{c + di}. \tag*{(\textit{B}.)} \]
Les entiers $a$ et $b$ n'ayant pas également de diviseur commun, on aura de même
\[ \EISbiq{c + di}{a + bi} = \EISbiq{a}{a + bi}^3 \EISbiq{ac + bd}{a + bi} \tag*{(\textit{C}.)} \]
et partant (Lemme I.)
\[ \EISbiq{c + di}{a + bi}^3 = \EISbiq{a}{a + bi} \EISbiq{ac + bd}{a - bi}. \tag*{(\textit{D}.)} \]
Multipliant entre elles les équations (\emph{B}.) et (\emph{D}.), il vient
\[ \EISbiq{a + bi}{c + di} \EISbiq{c + di}{a + bi}^3 = \left[\frac{c}{c + di}\right]^3 \EISbiq{a}{a + bi} \EISbiq{ac + bd}{(c + di)(a - bi)}. \tag*{(\textit{E}.)} \]

Pour pouvoir appliquer \emph{le troisième Lemme} au second membre de cette équation, il faut que les numérateurs des symboles qui y entrent soient $\equiv 1 \;(\mathrm{mod.}\,4)$. Soit donc pour abréger $\delta = \pm 1$, $\varepsilon = \pm 1$, où les signes sont pris tels, qu'on ait
\[ a \equiv \delta \;(\mathrm{mod.}\,4), \qquad c \equiv \varepsilon \;(\mathrm{mod.}\,4). \]
Cela posé, on aura $\varepsilon c \equiv 1 \;(\mathrm{mod.}\,4)$, $\delta a \equiv 1 \;(\mathrm{mod.}\,4)$, $\delta\varepsilon(ac + bd) \equiv \delta\varepsilon ac \equiv 1 \;(\mathrm{mod.}\,4)$. Donnons donc au second membre de l'équation (\emph{E}.) la forme

\Pg{28:64}\[ \EISbiq{\varepsilon c}{c+di}^3 \EISbiq{\delta a}{a+bi}\EISbiq{\delta\varepsilon(ac+bd)}{ac+bd+i(ad-bc)}\EISbiq{\varepsilon}{a+bi}\EISbiq{\delta}{c+di}: \tag*{(\textit{F}.)} \]
forme dont la legitimité résulte de ce que $\delta^2 = \varepsilon^2 = 1$. Comme les numérateurs des trois premiers symboles sont ici des entiers réels et $\equiv 1\;(\mathrm{mod.}\,4)$, on pourra (Lemme III.) remplacer ces trois symboles respectivement par les symboles inverses
\[ \EISbiq{c+di}{c}^3, \quad \EISbiq{a+bi}{a}, \quad \EISbiq{ac+bd+i(ad-bc)}{ac+bd}, \tag*{(\textit{G}.)} \]
respectivement équivalents aux suivants:
\[ \EISbiq{di}{c}^3 = \EISbiq{i}{c}^3 = \EISbiq{i}{c}, \quad \EISbiq{bi}{a} = \EISbiq{i}{a}, \quad \EISbiq{i(ad-bc)}{ac+bd} = \EISbiq{i}{ac+bd}, \]
de sorte que la valeur du produit des trois premiers termes qui entrent dans l'expression (\emph{F}.) se réduit à
\[ \EISbiq{i}{ac}\EISbiq{i}{ac+bd}. \tag*{(\textit{H}.)} \]

Il reste encore les deux derniers facteurs du produit (\emph{F}.). Je dis que le produit de ces deux facteurs se réduit toujours à l'unité prise positivement. En effet, comme l'on a $\varepsilon = (-1)^{\frac{1}{2}(c-1)}$, $\delta = (-1)^{\frac{1}{2}(a-1)}$, le produit dont il s'âgit peut s'écrire ainsi:
\[ \EISbiq{-1}{a+bi}^{\frac{1}{2}(c-1)} \left[\frac{-1}{c+di}\right]^{\frac{1}{2}(a-1)}. \]
Or
\[ \EISbiq{-1}{a+bi} = (-1)^{\frac{1}{2}(a-1)}, \quad \EISbiq{-1}{c+di} = (-1)^{\frac{1}{2}(c-1)}, \]
donc
\[ (-1)^{\frac{1}{2}(a-1)\,\frac{1}{2}(c-1)}\pdot(-1)^{\frac{1}{2}(c-1)\,\frac{1}{2}(a-1)} = +1. \]

Toute la valeur du second membre de l'équation (\emph{E}.) se réduit donc à l'expression (\emph{H}.). Cherchons la valeur de cette expression. Lorsque les entiers complexes primaires $a+bi$ et $c+di$ n'appartiennent pas tous deux à la seconde classe, le produit $bd$ sera nécessairement divisible par 8, d'où l'on tire $ac \equiv ac+bd\;(\mathrm{mod.}\,8)$, et l'expression (\emph{H}.) aura la valeur $+1$. Mais si les nombres $a+bi$ et $c+di$ appartiennent tous les deux à la seconde classe, $b$ et $d$ seront de la forme $4n+2$ et par conséquent $bd$ sera de la forme $8n+4$, et parsuite $ac \equiv ac+bd+4\;(\mathrm{mod.}\,8)$, et l'expression (\emph{H}.) se réduira à $-1$ (Lemme IV.).

Or multipliant l'équation (\emph{E}.) de part et d'autre par $\EISbiq{c+di}{c+di\Sic{105}}$ et observant \Pg{28:65}que $\EISbiq{c+di}{a+bi}^4 = 1$, on voit que les deux expressions
\[
\tag*{(\textit{I}.)} \EISbiq{a+bi}{c+di} \quad \mathrm{et} \quad \EISbiq{c+di}{a+bi}
\]
\emph{sont ou égales ou opposées, selon que les deux entiers primaires qui y entrent n'\textit{appartiennent pas} ou appartiennent tous les deux à la seconde classe.}

Pour généraliser encore le résultat que nous venons de trouver, soient
\[
\boldsymbol{A}+\boldsymbol{B}i = \mu(a+bi), \quad \boldsymbol{C}+\boldsymbol{D}i = \nu(c+di)
\]
deux entiers complexes quelconques primaires premiers entre eux, $\mu$ et $\nu$ étant deux entiers réels que nous supposons tous les deux $\equiv 1 \;(\mathrm{mod.}\,4)$, et $a+bi$, $c+di$ ayant la même signification que dans ce qui précède; il n'existe pas de nombre primaire, qui ne soit pas représenté sous cette forme. Cela posé, les équations (24.) donnent
\begin{gather*}
\EISbiq{\boldsymbol{A}+\boldsymbol{B}i}{\boldsymbol{C}+\boldsymbol{D}i} = \EISbiq{\mu}{\nu}\EISbiq{\mu}{c+di}\EISbiq{a+bi}{\nu}\EISbiq{a+bi}{c+di}, \\
\EISbiq{\boldsymbol{C}+\boldsymbol{D}i}{\boldsymbol{A}+\boldsymbol{B}i} = \EISbiq{\nu}{\mu}\EISbiq{c+di}{\mu}\EISbiq{\nu}{a+bi}\EISbiq{c+di}{a+bi}.
\end{gather*}
Or $\EISbiq{\mu}{\nu} = \EISbiq{\nu}{\mu}$ (Lemme II.), $\EISbiq{\mu}{c+di} = \EISbiq{c+di}{\mu}$, $\EISbiq{\nu}{a+bi} = \EISbiq{a+bi}{\nu}$ (Lemme III.), et enfin d'après ce que nous venons de trouver,
\[
\EISbiq{a+bi}{c+di} = -\EISbiq{c+di}{a+bi} \quad \mathrm{ou} \quad = +\EISbiq{c+di}{a+bi},
\]
selon que $a+bi$ et $c+di$ appartiennent ou n'appartiennent pas tous les deux à la seconde classe, ou ce qui revient au même, $\mu$ et $\nu$ étant $\equiv 1 \;(\mathrm{mod.}\,4)$, selon que $\boldsymbol{A}+\boldsymbol{B}i$ et $\boldsymbol{C}+\boldsymbol{D}i$ appartiennent ou n'appartiennent pas tous les deux à la seconde classe. Il vient donc selon ces deux cas
\[
\EISbiq{\boldsymbol{A}+\boldsymbol{B}i}{\boldsymbol{C}+\boldsymbol{D}i} = \mp\EISbiq{\boldsymbol{C}+\boldsymbol{D}i}{\boldsymbol{A}+\boldsymbol{B}i},
\]
c'est à dire
\[
\EISbiq{\boldsymbol{A}+\boldsymbol{B}i}{\boldsymbol{C}+\boldsymbol{D}i} = (-1)^{\frac{1}{2}(\boldsymbol{A}-1)\,\frac{1}{2}(\boldsymbol{C}-1)} \cdot \EISbiq{\boldsymbol{C}+\boldsymbol{D}i}{\boldsymbol{A}+\boldsymbol{B}i}.
\]

\emph{\textit{Théorème fondamental}.} „\emph{Désignant par} $\boldsymbol{A}+\boldsymbol{B}i$ \emph{et} $\boldsymbol{C}+\boldsymbol{D}i$ \emph{deux} \emph{entiers complexes primaires sans diviseur commun, c'est à dire tels que} \emph{l'on ait, ou simultanément} $\boldsymbol{A} \equiv 1$, $\boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,4)$, \emph{ou simultanément} $\boldsymbol{A} \equiv 3$, $\boldsymbol{B} \equiv 2 \;(\textit{mod.}\,4)$, \emph{ou, ce qui revient au même, tels que l'on ait} $\boldsymbol{A}+\boldsymbol{B}i \equiv \boldsymbol{C}+\boldsymbol{D}i \equiv 1 \;(\textit{mod.}\,2+2i)$, \emph{le caractère biquadratique du premier}

\leavevmode \Pg{28:66}\emph{par rapport au second est égal au caractère biquadratique du second par rapport au premier, lorsque ou l’un et l’autre ou du moins l’un des deux est} $\equiv 1\;(\mathrm{mod.}\,4)$; \emph{mais ces caractères biquadratiques diffèrent de deux unités, lorsque $\boldsymbol{A} + \boldsymbol{B}i$ et $\boldsymbol{C} + \boldsymbol{D}i$ sont tous les deux} $\equiv 3 + 2i$ $(\mathrm{mod.}\,4)$.”

On voit que ce théorème comprend comme cas particulier le théorème célèbre de Mr.~\emph{Gauss,} que ce profond analyste a énoncé dans le §.~67. de ses recherches sur les résidus biquadratiques. Voici donc la démonstration rigoureuse et générale de ce théorème celèbre, laquelle l’illustre auteur que nous venons de citer juge sujette à de si grandes difficultés, qu’il la renvoie aux plus profonds mystères de l’arithmétique transcendante\footnote{Voici ses propres mots: „At non obstante summa hujus theorematis simplicitate, ipsius demonstratio inter mysteria arithmeticae sublimioris maxime recondita referenda est, ita ut, saltem ut nunc res est, subtilissimas tantummodo investigationes enodari possit, quae limites praesentis commentationis longe transgrederentur.” La troisième partie de ces recherches, à laquelle l’illustre auteur renvoie sa démonstration, n’a pas encore parue\Sic{106}.}. Néanmoins il y a d’autant plus lieu de s’étonner que personne n’a songé d’en exposer une démonstration, puisque toute la théorie des nombres complexes paraît être inventée, pour ainsi dire, en faveur de ce théorème.

La démonstration que nous venons de présenter est très simple, et quoique elle paraît être un peu longue, on remarquera que nous n’avons presque rien supposé connu, excepté quelques formules fort simples que nous avons prouvées dans un autre lieu déjà cité, et dont la démonstration repose sur ce seul principe qu’un système de résidus, multiplié par un entier premier au module, reproduit un système de résidus. Au reste je suis parvenu encore à une autre démonstration de ce théorème excellent, que j’exposerai plus tard.

Parmi les conséquences nombreuses du théorème que nous venons d’énoncer, nous ne citerons qu’une seule qui est surtout remarquable et dont la démonstration se présente facilement.

„Désignant par $\boldsymbol{L}$ un entier complexe impair donné, par $z$ un entier complexe variable: tous les facteurs complexes simples premier\Sic{107} à $\boldsymbol{L}$ qui divisent la forme $z^4 - \boldsymbol{L}$ sont contenus dans nn\Sic{108} nombre déterminé de formules linéaires telles que $4\boldsymbol{L}y + b$, où $y$ est un entier complexe variable et $b$ un entier complexe déterminé.

\emph{Remarque.} Dans les recherches qui précèdent nous avons souvent employé la conclusion suivante:

\leavevmode \Pg{28:67}„Le produit d'un entier complexe $\alpha$ et d'une fonction entière de $r$ à coëfficients entiers complexes étant égal à un autre entier complexe $\beta$, et cette égalité subsistant quelle que soit la racine $r$ de l'équation $\frac{x^p - 1}{x - 1} = 0$, il suit de là que $\beta$ est nécessairement divisibe\Sic{109} par $\alpha$.”

La légitimité de cette conclusion peut être démontrée aisément comme suit. Chaque fonction entière de $r$, telle que nous venons de définir, peut prendre la forme
\[ \boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{K}r^{p-1}, \]
$\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} $\boldsymbol{K}$ étant des entiers complexes; on a donc suivant l'hypothèse
\begin{align*}
\alpha(\boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{K}r^{p-1}) &= \beta, \\
\alpha(\boldsymbol{A} + \boldsymbol{B}r^2 + \boldsymbol{C}r^4 + \EISdots{4} + \boldsymbol{K}r^{2(p-1)}) &= \beta, \\
\EISdotline \\
\alpha(\boldsymbol{A} + \boldsymbol{B}r^{p-1} + \boldsymbol{C}r^{2(p-1)} + \EISdots{4} + \boldsymbol{K}r^{(p-1)^2}) &= \beta.
\end{align*}
En multipliant ces équations resp. par $r$, $r^2$, \EISdots{4} $r^{p-1}$, et les ajoutant, il vient
\[ \alpha(-\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} - \EISdots{4} + (p - 1)\boldsymbol{K}) = -\beta, \]
donc $\beta$ est divisible par $\alpha$, ce qu'il s'agissait de prouver.

\Closing{Berlin, Juin 1844.}

\Paper{E23}{16}{Aufgaben.}{1. Von Herrn Stud. \emph{Eisenstein.}}{}{Journal für die reine und angewandte Mathematik 28 (1844), p.~191 (\emph{Mathematische Werke}, no.~25)}{Crelle 28 (1844)}{Aufgaben.}%
\EIShyph{german}%
\leavevmode \Pg{28:191}Die beiden Producte
\begin{gather*}
(1 + x \sin \varphi)(1 + x \sin 2\varphi)(1 + x \sin 3\varphi)\EISdots{4}(1 + x \sin n\varphi),\\
(1 + x \cos \varphi)(1 + x \cos 2\varphi)(1 + x \cos 3\varphi)\EISdots{4}(1 + x \cos n\varphi)
\end{gather*}
nach Potenzen von $x$ zu entwickeln.

\par\Needspace{18\baselineskip}%
\Paper{E24}{19}{Einfacher Beweis und Verallgemeinerung des Fundamentaltheorems für die biquadratischen Reste.}{(Von Herrn Stud. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~223--245 (\emph{Mathematische Werke}, no.~22)}{Crelle 28 (1844)}{Einfacher Beweis und Verallgemeinerung des Fundamentaltheorems für die biquadratischen Reste.}%
\EIShyph{german}%
\leavevmode \Pg{28:223}Das Hauptproblem, auf welches sich alle Fragen über biquadratische Reste zurückführen lassen, erfordert für je zwei complexe Primzahlen $a + bi$ und $c + di$, erstere als ungerade vorausgesetzt, die Erforschung des Rests der Potenz $(c + di)^{\frac{1}{4}(a^2 + b^2 - 1)}$ nach dem Modul $a + bi$, d. h. die Bestimmung derjenigen unter den vier complexen Einheiten $1$, $i$, $-1$, $-i$, welcher jene Potenz nach dem Modul $a + bi$ congruent ist. Zur Lösung dieses Problems bietet sich der einfache Gedanke dar, die in Rede stehende Potenz dergestalt analytisch umzuformen, daß in der That die Division durch den Modul allgemein ausgeführt und der Rest der Division direct beurtheilt werden könne. Dieses gelingt, wie man sehen wird, für die einfachsten Fälle, während sich die zusammengesetzteren auf jene reduciren lassen.

Von dieser Haupt-Idee geleitet, stellte ich die hier folgenden Untersuchungen an. Der gegenwärtige Beweis setzt, außer den ersten Elementen der complexen Zahlen, durchaus nichts weiter voraus. Ich habe mich in dieser Abhandlung bemüht, alle Auseinandersetzungen so deutlich zu machen, daß sie selbst dem Minderbewanderten zugänglich sein werden.

\par\Needspace{10\baselineskip}%
\Sec{§.~1.}{§ 1}

\Keep\Sec{Definitionen und einfache Folgerungen.}{Definitionen und einfache Folgerungen.}

Wenn $p_1 = a + bi$ eine ungerade complexe Primzahl (der Fall $b = 0$ nicht ausgeschlossen), $p = a^2 + b^2 = \boldsymbol{N}(a + bi)$ ihre Norm ist, und $\alpha$ irgend eine nicht durch $p_1$ theilbare ganze complexe Zahl vorstellt, so mag der Kürze wegen das Symbol $[\alpha;\, p_1]$ diejenige complexe Einheit bezeichnen, welche $\equiv \alpha^{\frac{1}{4}(p-1)}\;(\mathrm{mod.}\,p_1)$ ist. Wenn $\alpha$ durch $p_1$ theilbar ist, so soll dasselbe Symbol die \emph{Null} bezeichnen, so daß in allen Fällen
\[
\alpha^{\frac{1}{4}(p-1)} \equiv [\alpha;\, p_1]\;(\mathrm{mod.}\,p_1) \text{ ist.}
\]

\leavevmode \Pg{28:224}Wenn während einer Untersuchung der Modul unverändert bleibt, so werde der Bequemlichkeit halber statt des Zeichens $[\alpha; p_1]$ das einfachere $[\alpha]$ mit Hinweglassung des Moduls geschrieben. Dieser Abkürzung haben wir uns, besonders im zweiten Paragraph, durchgängig bedient. Alle dort vorkommenden Symbole beziehen sich auf den Modul $p_1$, und es ist also kein Mißverständniß zu befürchten.

In Beziehung auf die eben aufgestellte Bezeichnung bemerkt man sogleich einige einfache Eigenschaften, welche hier für den spätern Gebrauch zusammengestellt werden mögen. Wenn $\alpha$ nicht durch $p_1$ theilbar ist, so hat man $[\alpha; p_1]^2 = \pm 1 \equiv \alpha^{\frac{1}{2}(p-1)}\;(\mathrm{mod.}\,p_1)$, so daß es also von dem Werthe des Quadrats $[\alpha; p_1]^2$ abhängt, ob $\alpha$ zu $p_1$ \emph{quadratischer} Rest ist, oder nicht; und zwar findet der erste oder der zweite Fall Statt, je nachdem in der eben hingeschriebenen Gleichung das obere oder das untere Vorzeichen gilt; ferner ist immer $[\alpha; p_1]^4 = 1$.

Wenn $\alpha$ und $\beta$ irgend zwei ganze complexe Zahlen sind, so hat man $[\alpha; p_1]\pdot[\beta; p_1] = [\alpha\beta; p_1]$, und aus $\alpha \equiv \beta\;(\mathrm{mod.}\,p_1)$ folgt $[\alpha; p_1] = [\beta; p_1]$. Hiernach ist ferner $[\alpha]^\mu = [\alpha^\mu]$, $[\alpha]^{4\nu+\mu} = [\alpha^\mu]$, wenn $\mu$ und $\nu$ irgend zwei ganze reelle Zahlen vorstellen; $\dfrac{1}{[\alpha]} = [\alpha]^3$ u. s. w.

Man kann den Modul $p_1$ mit einer der complexen Einheiten multipliciren, ohne daß sich der Werth des Symbols $[\alpha; p_1]$ ändert; denn jede Zahl, welche durch $p_1$ theilbar ist, ist es auch durch $i^\mu p_1$, und umgekehrt; es ist folglich $[\alpha; p_1] = [\alpha; i^\mu p_1]$. Man darf jedoch nicht auf dieselbe Weise $[\alpha; p_1]$ mit $[i^\mu \alpha; p_1]$ vertauschen; aber es ist $[i^\mu \alpha; p_1] = [i; p_1]^\mu [\alpha; p_1]$. Es ist daher zweckmäßig, sogleich den Werth von $[i; p_1]$ zu bestimmen. Unmittelbar aus der Definition von $[i; p_1]$ ergiebt sich $[i; p_1] = i^{\frac{1}{4}(p-1)}$. Wählt man, was immer möglich ist, $p_1 = a + bi$ unter den associirten complexen Primzahlen so aus, daß entweder $a \equiv 1\;(\mathrm{mod.}\,4)$, $b \equiv 0\;(\mathrm{mod.}\,4)$, oder daß $a \equiv -1\;(\mathrm{mod.}\,4)$, $b \equiv 2\;(\mathrm{mod.}\,4)$ ist, so hat man im ersten Falle $a = 4\mu + 1$, $b = 4\nu$, $a^2 \equiv 8\mu + 1\;(\mathrm{mod.}\,16)$, $b\Sic{110} \equiv 0\;(\mathrm{mod.}\,16)$, also $p = a^2 + b^2 \equiv 8\mu + 1\;(\mathrm{mod.}\,16)$, $\frac{1}{4}(p - 1) \equiv 2\mu \equiv -2\mu \equiv -\frac{1}{2}(\alpha\Sic{111} - 1)\;(\mathrm{mod.}\,4)$, folglich ist
\[ [i; p_1] = i^{-\frac{1}{2}(a-1)}. \]
Im zweiten Falle hat man $a = 4\mu - 1$, $b = 4\nu + 2$, $a^2 \equiv -8\mu + 1\;(\mathrm{mod.}\,16)$, $b^2 \equiv 4\;(\mathrm{mod.}\,16)$, also $p \equiv -8\mu + 5\;(\mathrm{mod.}\,16)$, $\frac{1}{4}(p - 1) \equiv -2\mu + 1\;(\mathrm{mod.}\,4)$, folglich ebenfalls, wie vorhin, $[i; p_1] = i^{-\frac{1}{2}(a-1)}$. Jede ganze complexe Zahl $a + b\,i$, welche $\equiv 1\;(\mathrm{mod}\,2 + 2i)$, d. h. für welche entweder \Pg{28:225}$a \equiv 1 \;(\mathrm{mod.}\,4)$, $b \equiv 0 \;(\mathrm{mod.}\,4)$, oder $a \equiv -1$, $b \equiv 2 \;(\mathrm{mod.}\,4)$ ist, heißt \emph{primär}. Ist also $a+bi$ eine primäre complexe Primzahl, so hat man $[i; a+bi] = i^{-\frac{1}{2}(a-1)} = i^{\frac{3}{2}(a-1)}$.

Da nach der Definition $[c+di; a+bi] \equiv (c+di)^{\frac{1}{4}(a^2+b^2-1)} \;(\mathrm{mod.}\,a+bi)$ ist, so folgt, wenn man überall $i$ mit $-i$ vertauscht,
\[ [c+di; a+bi]^3 \equiv (c-di)^{\frac{1}{4}(a^2+b^2-1)} \;(\mathrm{mod.}\,a-bi); \]
mithin ist
\[ [c-di; a-bi] = [c+di; a+bi]^3. \]

Wenn $q$ eine eingliedrige complexe Primzahl ist, d. h. eine reelle Primzahl, welche, abgesehen vom Zeichen, die Form $4n+3$ hat, und $\boldsymbol{A}$ reell und nicht durch $q$ theilbar ist, so ist immer $[\boldsymbol{A}; q] = 1$; denn da $q^2$ die Norm von $q$ ist, so hat man $[\boldsymbol{A}; q] \equiv \boldsymbol{A}^{\frac{1}{4}(q^2-1)} \;(\mathrm{mod.}\,q)$, folglich, weil $\frac{1}{4}(q+1)$ eine ganze Zahl ist,
\[ [\boldsymbol{A}; q] \equiv (\boldsymbol{A}^{q-1})^{\frac{1}{4}(q+1)} = 1 \;(\mathrm{mod.}\,q) \]
nach dem \emph{Fermat}schen Satze, also $[\boldsymbol{A}; q] = 1$.

Wenn $\boldsymbol{P}$ irgend eine ganze complexe Zahl ist und $\omega$, $\omega'$, $\omega''$, \EISdots{4} sind complexe Primzahlen in beliebiger Anzahl und gleich oder ungleich, so werde die Bedeutung des Zeichens
\[ [\boldsymbol{P};\ \omega\omega'\omega''\EISdots{4}] \]
dahin ausgedehnt, daß nun darunter das Product
\[ [\boldsymbol{P}; \omega][\boldsymbol{P}; \omega'][\boldsymbol{P}; \omega''] \EISdots{4} \]
zu verstehen sei. Die Bedeutung von $[\boldsymbol{P}; \boldsymbol{Q}]$, wenn $\boldsymbol{P}, \boldsymbol{Q}$ irgend zwei ganze complexe Zahlen sind und $\boldsymbol{Q}$ ungerade ist, ist also dann allgemein festgestellt; der Werth des verallgemeinerten Symbols ist immer noch eine der vier complexen Einheiten, wenn $\boldsymbol{P}$ und $\boldsymbol{Q}$ relative Primzahlen sind; aber Null, wenn $\boldsymbol{P}$ und $\boldsymbol{Q}$ einen gemeinschaftlichen Theiler haben.

Wenn $\boldsymbol{P}$ und $\boldsymbol{Q}$ relative Primzahlen sind, so soll der Exponent derjenigen Potenz von $i$, welche den Werth von $[\boldsymbol{P}; \boldsymbol{Q}]$ angiebt, der \emph{biquadratische Character} von $\boldsymbol{P}$ in Bezug auf $\boldsymbol{Q}$ heißen.

In Hinsicht auf die verallgemeinerten Symbole gelten ähnliche Sätze, wie die obigen. Man hat, wenn $\boldsymbol{P}, \boldsymbol{P}', \boldsymbol{Q}, \boldsymbol{Q}'$ irgend vier complexe Zahlen sind und letztere beide ungerade vorausgesetzt werden, wie leicht zu sehen:
\begin{align*}
[\boldsymbol{P}; \boldsymbol{Q}][\boldsymbol{P}'; \boldsymbol{Q}] &= [\boldsymbol{P}\boldsymbol{P}'; \boldsymbol{Q}],\ [\boldsymbol{P}; \boldsymbol{Q}][\boldsymbol{P}; \boldsymbol{Q}'] = [\boldsymbol{P}; \boldsymbol{Q}\boldsymbol{Q}'],\\
[\boldsymbol{P}\boldsymbol{P}'; \boldsymbol{Q}\boldsymbol{Q}'] &= [\boldsymbol{P}; \boldsymbol{Q}][\boldsymbol{P}'; \boldsymbol{Q}][\boldsymbol{P}; \boldsymbol{Q}'][\boldsymbol{P}'; \boldsymbol{Q}'],\\
[\boldsymbol{P}; i^{\mu} \boldsymbol{Q}] &= [\boldsymbol{P}; \boldsymbol{Q}].
\end{align*}
\Pg{28:226}Aus $\boldsymbol{P} \equiv \boldsymbol{P}' \;(\mathrm{mod.}\,\boldsymbol{Q})$ folgt $[\boldsymbol{P}; \boldsymbol{Q}] = [\boldsymbol{P}'; \boldsymbol{Q}]$. Ferner ist
\[ [\boldsymbol{C} - \boldsymbol{D}i; \boldsymbol{A} - \boldsymbol{B}i] = [\boldsymbol{C} + \boldsymbol{D}i; \boldsymbol{A} + \boldsymbol{B}i]^3. \]

Wenn $\boldsymbol{A} + \boldsymbol{B}i$ primär, d. h. $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$ ist, so ist, übereinstimmend mit der oben für primäre Primzahlen bewiesenen Formel,
\[ [i; \boldsymbol{A} + \boldsymbol{B}i] = i^{\frac{3}{2}(\boldsymbol{A}-1)}; \]
denn setzt man $\boldsymbol{A} + \boldsymbol{B}i = (a + bi)(a' + b'i)(a'' + b''i) \EISdots{4}$, wo $a + bi$ etc. primäre complexe Primzahlen vorstellen, so ist einerseits
\begin{align*}
[i; \boldsymbol{A} + \boldsymbol{B}i] &= [i; a + bi][i; a' + b'i][i; a'' + b''i] \EISdots{4} \\
&= i^{3(\frac{1}{2}(a-1) + \frac{1}{2}(a'-1) + \frac{1}{2}(a''-1) + \EISdots{4})};
\end{align*}
andrerseits aber auch, wie leicht durch das \emph{Kästner}sche Verfahren zu beweisen $\frac{1}{2}(a - 1) + \frac{1}{2}(a' - 1) + \frac{1}{2}(a'' - 1) + \EISdots{4} \equiv \frac{1}{2}(\boldsymbol{A} - 1) \;(\mathrm{mod.}\,4)$; folglich u. s. w.

Man bemerke noch die Formel
\[ [-1; \boldsymbol{A} + \boldsymbol{B}i] = (-1)^{\frac{1}{2}(\boldsymbol{A}-1)}. \]

Wir sahen, daß für eine reelle Primzahl $q$ von der Form $4n + 3$, und für eine reelle, nicht durch $q$ theilbare Zahl $\boldsymbol{A}$, $[\boldsymbol{A}; q] = 1$ ist. Dasselbe gilt auch, wenn $q$ von der Form $4n + 1$ ist: denn setzt man in diesem Falle $q = q_1 q_2$, wo $q_1$ und $q_2$ conjugirte complexe Primzahlen sind, so erhält man, da $\boldsymbol{A}$ reell ist, also sich nicht ändert, wenn man $i$ mit $-i$ vertauscht, $[\boldsymbol{A}; q_2] = [\boldsymbol{A}; q_1]^3$, also $[\boldsymbol{A}; q_1][\boldsymbol{A}; q_2] = [\boldsymbol{A}; q] = [\boldsymbol{A}; q_1]^4 = 1$. Es ist folglich auch allgemein, wenn $\boldsymbol{A}$ und $\boldsymbol{B}$ irgend zwei reelle ganze Zahlen ohne gemeinschaftliche Theiler vorstellen und $\boldsymbol{B}$ ungerade ist, also $\boldsymbol{A}$ und $\boldsymbol{B}$ aus lauter reellen Primzahlen, theils von der Form $4n + 1$, theils von der Form $4n + 3$ zusammengesetzt sind,
\[ [\boldsymbol{A}; \boldsymbol{B}] = 1. \]

Diese vorläufigen Betrachtungen mußten angestellt werden, um den Gang der spätern Untersuchungen nicht zu unterbrechen. Ehe wir dieselben verlassen und dem Hauptgegenstande näher kommen, ist aber noch eine Bemerkung nöthig. Wenn $p_1$ eine complexe Primzahl und $\alpha$ das allgemeine Glied eines vollständigen Restensystems für den Modul $p_1$ vorstellt, d. h. wenn $\alpha$ eine Reihe von $p$ nach dem mod. $p_1$ incongruenter Werthe darstellt, so stellt $\beta\alpha$ ebenfalls $p$ nach dem mod. $p_1$ incongruenter Werthe dar, und ist folglich gleichfalls das allgemeine Glied eines vollständigen Restensystems mod. $p_1$; vorausgesetzt, daß $\beta$ \emph{constant und nicht} durch den Modul $p_1$ theilbar ist. Hat man also einen Ausdruck, dessen Variabeln und Elemente vollständige Restensysteme nach dem mod. $p_1$ durchlaufen, und bleiben die einzelnen Glieder dieses Ausdrucks für congruente Werthe der Variabeln unverändert, so kann man jede der Variabeln \Pg{28:227}resp. mit einer beliebigen constanten, durch $p_1$ nicht theilbaren ganzen complexen Zahl multipliciren, ohne den Werth des in Rede stehenden Ausdrucks zu verändern.

\Sec{§.~2. Betrachtung einer besondern Gattung von Summen.}{§ 2. Betrachtung einer besondern Gattung von Summen.}

Es seien $p_1 = a + bi$, $p_2 = a + b\Sic{112}i$ zwei conjugirte zweigliedrige complexe Primzahlen; ihre gemeinschaftliche Norm sei die reelle Primzahl $p$ von der Form $4n + 1$; $\alpha_1, \alpha_2, \alpha_3, \EISdots{4}\, \alpha_\mu$ seien \emph{allgemeine Glieder eines vollständigen Restensystems} für den mod. $p_1$. Man betrachte den Ausdruck
\[
\EISsum[\alpha_1][\alpha_2][\alpha_3] \EISdots{4} [\alpha_\mu] = \psi(\mu),
\]
in welchem sich die Summationen über die Werthe von $\alpha_1, \alpha_2, \alpha_3 \EISdots{4} \alpha_\mu$ erstrecken, während alle symbolischen Ausdrücke sich auf den Modul $p_1$ beziehen. Da dieser Ausdruck $\psi(\mu)$ offenbar nichts anders ist, als die $\mu$te Potenz von $\EISsum[\alpha_1]$, und da $\EISsum[\alpha_1] = 0$ ist, so hat man
\[
\psi(\mu) = 0.
\]

Für jedes Glied des Ausdrucks $\psi(\mu)$ muß die Summe der Elemente
\[
\alpha_1 + \alpha_2 + \alpha_3 + \EISdots{4} + \alpha_\mu = \boldsymbol{S}
\]
einem der Glieder des vollständigen Restensystems mod. $p_1$ congruent sein. Fasset man jedesmal alle diejenigen Glieder von $\psi(\mu)$ zusammen, für welche $\boldsymbol{S}$ demselben Gliede des Restensystems congruent ist, so erhält man $\psi(\mu)$ in $p$ Partialsummen zerfället, von denen wir diejenige, deren sämmtliche Glieder der Bedingung
\[
\boldsymbol{S} \equiv \beta \;(\mathrm{mod.}\,p_1)
\]
genügen, durch $\psi(\mu, \beta)$ bezeichnen. Man hat für diese Partialsummen, nach der Definition, wenn $\beta$ das allgemeine Glied eines vollständigen Restensystems mod. $p_1$ darstellt, zunächst
\[
\psi(\mu) = \EISsum \psi(\mu, \beta) = 0, \tag*{1.}
\]
wo sich die Summation auf $\beta$ bezieht.

So oft $k$ nicht durch $p_1$ theilbar ist, kann man in der Partialsumme
\[
\psi(\mu, k) = \EISsum_{\{\alpha_1 + \alpha_2 + \alpha_3 + \EISdots{3} + \alpha_\mu \equiv k \;(\mathrm{mod.}\,p_1)\}} [\alpha_1][\alpha_2][\alpha_3] \EISdots{4} [\alpha_\mu]
\]
$\alpha_1, \alpha_2, \alpha_3, \EISdots{4}\, \alpha_\mu$ resp. durch $k\beta_1, k\beta_2, k\beta_3, \EISdots{4}\, k\beta_\mu$ ersetzen und die verschiedenen $\beta$, so weit es sich mit den übrigen Bedingungen verträgt, wiederum vollständige Restensysteme mod. $p_1$ durchlaufen lassen; welches
\[
\EISsum_{\{k\beta_1 + k\beta_2 + k\beta_3 + \EISdots{4} + k\beta_\mu \equiv k \;(\mathrm{mod.}\,p_1)\}} [k\beta_1][k\beta_2][k\beta_3] \EISdots{4} [k\beta_\mu]
\]
\Pg{28:228}giebt. Schafft man die Bedingungscongruenz durch die Division mit $k$\Sic{113} weg und zieht aus dem allgemeinen Gliede der Summe den Factor $[k]^{\mu}$ heraus, so ergiebt sich
\begin{gather*}
[k]^{\mu}\EISsum[\beta_1][\beta_2][\beta_3]\EISdots{4}[\beta_{\mu}],\\
\{\beta_1+\beta_2+\beta_3+\EISdots{4}+\beta_{\mu}\equiv 1\;(\mathrm{mod.}\,p_1)\},
\end{gather*}
folglich, sobald $k$ nicht durch $p_1$ theilbar ist,
\[
\psi(\mu, k) = [k]^{\mu}\psi(\mu, 1). \tag*{2.}
\]
Wegen (1.) folgt hieraus $\psi(\mu, 0)+\EISsum[\beta]^{\mu}\psi(\mu, 1) = 0$ und
\[
\psi(\mu, 0) = -(p-1)\psi(\mu, 1), \quad \mathrm{oder} \quad = 0, \tag*{3.}
\]
je nachdem $\mu$ von der Form $4n$, oder nicht von dieser Form ist.

Zur näheren Bestimmung des Werths der Summen $\psi(\mu, k)$ bilde man die Recursionsformel
\[
\psi(\mu, k) = \EISsum[\alpha]\psi(\mu-1, k-\alpha), \tag*{4.}
\]
in welcher $\alpha$ das allgemeine Glied eines vollständigen Restensystems $\mathrm{mod.}\,p_1$ ist. Die Richtigkeit derselben erhellet aus der Gleichung
\begin{gather*}
\psi(\mu, k) = \EISsum[\alpha_{\mu}]\times[\alpha_1][\alpha_2][\alpha_3]\EISdots{4}[\alpha_{\mu-1}]\\
\{\alpha_1+\alpha_2+\alpha_3+\EISdots{4}+\alpha_{\mu-1}\equiv k-\alpha_{\mu}\;(\mathrm{mod.}\,p_1)\}.
\end{gather*}
Die Recursionsformel liefert zunächst für $\mu = 4n$,
\[
\psi(4n, 0) = \EISsum[\alpha]\psi(4n-1, -\alpha) = \psi(4n-1, 1)\EISsum[\alpha][-\alpha]^{3}
\]
nach (2.), folglich
\[
\psi(4n, 0) = [-1]^{3}(p-1)\psi(4n-1, 1) = (p-1)[-1]\psi(4n-1, 1),
\]
mithin auch nach (3.)
\[
\psi(4n, 1) = -[-1]\psi(4n-1, 1).
\]
Die Recursionsformel giebt ferner, mit Benutzung von (2.) und (3.),
\begin{align*}
\psi(4n+1, 1) &= \EISsum[\alpha]\psi(4n, 1-\alpha) = \psi(4n, 0)+\EISsum[\alpha]\psi(4n, 1)-\psi(4n, 1)\\
&= -p\psi(4n, 1).
\end{align*}
Endlich erhält man für $\mu = 4n+2, 4n+3$,
\begin{align*}
\psi(4n+2, 1) &= \EISsum[\alpha]\psi(4n+1, 1-\alpha) = \psi(4n+1, 1)\EISsum[\alpha][1-\alpha],\\
\psi(4n+3, 1) &= \EISsum[\alpha]\psi(4n+2, 1-\alpha) = \psi(4n+2, 1)\EISsum[\alpha][1-\alpha]^{2}.
\end{align*}

Setzt man der Kürze wegen
\[
\EISsum[\alpha][1-\alpha] = \boldsymbol{P}, \quad \EISsum[\alpha][1-\alpha]^{2} = \boldsymbol{Q} \tag*{5.}
\]
und $\psi(\mu, 1) = \chi(\mu)$, so ergiebt sich
\begin{gather*}
\chi(1) = [1] = 1, \quad \chi(2) = \boldsymbol{P}, \quad \chi(3) = \boldsymbol{P}\boldsymbol{Q}, \quad \chi(4) = -[-1]\boldsymbol{P}\boldsymbol{Q},\\
\chi(5) = p[-1]\boldsymbol{P}\boldsymbol{Q}, \quad \chi(6) = p[-1]\boldsymbol{P}^{2}\boldsymbol{Q}, \quad \chi(7) = p[-1]\boldsymbol{P}^{2}\boldsymbol{Q}^{2},\\
\chi(8) = -p[-1]^{2}\boldsymbol{P}^{2}\boldsymbol{Q}^{2}, \quad \mathrm{u.\ s.\ w.},
\end{gather*}
folglich allgemein
\Pg{28:229}%
\[
\tag*{6.}
\left\{\begin{array}{l}
\psi(4n + 1, 1) = p^n[-1]^n \boldsymbol{P}^n \boldsymbol{Q}^n, \\
\psi(4n + 2, 1) = p^n[-1]^n \boldsymbol{P}^{n+1} \boldsymbol{Q}^n, \\
\psi(4n + 3, 1) = p^n[-1]^n \boldsymbol{P}^{n+1} \boldsymbol{Q}^{n+1}, \\
\psi(4n + 4, 1) = -p^n[-1]^{n+1} \boldsymbol{P}^{n+1} \boldsymbol{Q}^{n+1},
\end{array}\right.
\]
wo $n$ die Null oder irgend eine ganze positive Zahl bezeichnet. Die Werthe von $\psi(\mu, \beta)$, wenn $\beta$ von 1 verschieden ist, findet man hiernach sogleich mit Hülfe von (2) und (3.).

Wir wollen noch die Anzahl der von 0 verschiedenen Glieder suchen, welche die Summe $\psi(\mu, k)$ enthalten\Sic{114}. Bezeichnet man diese Anzahl durch $\boldsymbol{Z}(\mu, k)$, so ist offenbar, wenn $k$ nicht durch $p_1$ theilbar ist, $\boldsymbol{Z}(\mu, k) = (\mu, 1)\Sic{115}$, folglich, wie leicht zu sehen,
\begin{align*}
\boldsymbol{Z}(\mu + 1, 1) &= \boldsymbol{Z}(\mu, 0) + \boldsymbol{Z}(\mu, 2) + \boldsymbol{Z}(\mu, 3) + \EISdots{4} + \boldsymbol{Z}(\mu, p - 1) \\
&= \boldsymbol{Z}(\mu, 0) + (p - 2)\boldsymbol{Z}(\mu, 1), \qquad \mathrm{und} \\
\boldsymbol{Z}(\mu + 1, 0) &= \boldsymbol{Z}(\mu, 1) + \boldsymbol{Z}(\mu, 2) + \EISdots{4} + \boldsymbol{Z}(\mu, p - 1) = (p - 1)\boldsymbol{Z}(\mu, 1).
\end{align*}
Hieraus ergiebt sich $\boldsymbol{Z}(1, 0) = 0$, $\boldsymbol{Z}(1, 1) = 1$, $\boldsymbol{Z}(2, 0) = p - 1$, $\boldsymbol{Z}(2, 1) = p - 2$, $\boldsymbol{Z}(3, 0) = (p - 1)(p - 2)$, $\boldsymbol{Z}(3, 1) = (p - 1) + (p - 2)^2$, $\boldsymbol{Z}(4, 0) = (p - 1)^2 + (p - 1)(p - 2)^2$, $\boldsymbol{Z}(4, 1) = 2(p - 1)(p - 2) + (p - 2)^3$ u. s. w. Es hat keine Schwierigkeit, durch Auflösung der Differenzengleichung
\[
\boldsymbol{Z}(\mu, 1) = (p - 2)\boldsymbol{Z}(\mu - 1, 1) + (p - 1)\boldsymbol{Z}(\mu - 2, 1)
\]
den Werth von $\boldsymbol{Z}(\mu, 1)$ und hieraus auch den von $\boldsymbol{Z}(\mu, 0)$ allgemein zu finden. In der That ergiebt sich $\boldsymbol{Z}(\mu, 1) = \frac{1}{p}((p - 1)^\mu - (-1)^\mu)$.

\par\Needspace{10\baselineskip}%
\Sec{§.~3.}{§ 3}

\Keep\Sec{Über den Rest der Summen $\psi(q, 1)$ (mod.\,$q$).}{Über den Rest der Summen ψ(q, 1) (mod. q).}

Es ist für das Folgende nöthig, den Rest zu bestimmen, welchen für eine reelle Primzahl $q$ die Summe $\psi(q, 1)$ läßt, wenn man sie durch $q$ dividirt. Diese Division läßt sich in der That allgemein verrichten. Es sei $q$ eine von $p$ verschiedene, reelle und ungerade (positive) Primzahl. Untersuchen wir zunächst, ob in der Summe
\begin{align*}
\psi(q, 1) &= \EISsum[\alpha_1][\alpha_2][\alpha_3] \EISdots{4} [\alpha_q] \\
&\qquad\qquad \{\alpha_1 + \alpha_2 + \alpha_3 + \EISdots{4} + \alpha_{p}\Sic{116} \equiv 1 \;(\mathrm{mod.}\,p_1)\}
\end{align*}
Glieder vorkommen können, für welche $\alpha_1 = \alpha_2 = \EISdots{4} = \alpha_q$, nemlich alle Elemente, einander gleich sind. Für alle Glieder, welche dieser letztern Bedingung genügen, ist auch $q\alpha_1 \equiv 1 \;(\mathrm{mod.}\,p_1)$: eine Congruenz, welcher immer ein, aber nur ein einziger Werth von $\alpha_1$ genügt. Wird dieser Werth durch $r$ bezeichnet, so daß $qr \equiv 1 \;(\mathrm{mod.}\,p_1)$ ist, so kommt in $\psi(q, 1)$ das Glied \Pg{28:230}$[r][r][r]\EISdots{4}[r] = [r]^q = [q]^{3q}$ vor (und nur dieses), für welches alle Elemente einander gleich sind. Alle Glieder\Sic{117} erscheinen in Gruppen zu je $q$; denn, ist
\[ [\alpha_1][\alpha_2][\alpha_3] \EISdots{4} [\alpha_{q-2}][\alpha_{q-1}][\alpha_q] \]
irgend eines von diesen Gliedern, für welches also die beiden Bedingungen erfüllt werden, daß die Summe der Elemente $\equiv 1 \;(\mathrm{mod.}\,p_1)$ ist, und daß nicht alle Elemente einander gleich sind, so gesellen sich zu demselben noch die $q - 1$ folgenden Glieder:
\begin{gather*}
[\alpha_2][\alpha_3][\alpha_4] \EISdots{4} [\alpha_{q-1}][\alpha_q][\alpha_1], \\
[\alpha_3][\alpha_4][\alpha_5] \EISdots{4} [\alpha_q][\alpha_1][\alpha_2], \\
[\alpha_4][\alpha_5][\alpha_6] \EISdots{4} [\alpha_1][\alpha_2][\alpha_3], \\
\EISdotline \\
[\alpha_q][\alpha_1][\alpha_2] \EISdots{4} [\alpha_{q-3}][\alpha_{q-2}][\alpha_{q-1}],
\end{gather*}
welche aus jenem durch eine \emph{cyclische} oder \emph{ähnliche} Permutation der Elemente entstehen. Diese $q$ Glieder kommen alle in der Snmme\Sic{118} $\psi(q, 1)$ wirklich vor; keines von ihnen ist mit einem andern identisch, d. h. \emph{keines} von ihnen ist durch ein anderes \emph{schon mit gesetzt:} denn einerseits genügen alle diese Glieder den erforderlichen Bedingungen, und andrerseits können nie zwei ähnliche Permutationen identisch sein, weil $q$ eine Primzahl ist, und nicht alle Elemente einander gleich sind. Je $q$ Glieder der Differenz $\psi(q, 1) - [q]^{3q}$, welche durch eine cyclische Permutation der Elemente aus einander entstehen, lassen sich also zu einer Gruppe vereinigen; und da jedesmal alle Glieder einer und derselben Gruppe einander gleich sind, so läßt sich diese Differenz auf die Form $q\boldsymbol{U}$ bringen, während $\boldsymbol{U}$ eine ganze complexe Zahl ist; nämlich eine Summe von complexen Einheiten, welche man erhält, wenn man in der Summe $\EISsum_{\{\alpha_1+\alpha_2+\EISdots{4}+\alpha_q \equiv 1 \;(\mathrm{mod.}\,p_1)\}} [\alpha_1][\alpha_2] \EISdots{4} [\alpha_q]$ dasjenige Glied \emph{ausschließt,} für welches alle Elemente einander gleich sind, und dann unter den übrigen Gliedern von je $q$ Gliedern, welche durch die cyclische Permutation der Elemente auseinander entstehen, jedesmal nur ein \emph{einziges} nimmt. Wenn man also die Summe $\psi(q, 1)$ durch $q$ dividirt, so erhält man den Quotienten $\boldsymbol{U}$ und den Rest $[q]^{3q}$ oder $[q; p_1]^{3q}$, d. h.
\[ \psi(q, 1) = q\boldsymbol{U} + [q, p_1]^{3q}. \]

Es lassen sich auch a priori die Reste von $\psi(2, 1)$ und $\psi(4, 1)$ nach dem Modul $2 + 2i$ bestimmen. Es ist nemlich $\psi(2, 1) = [2][p-1] + 3\Sic{119}[p-2] + \EISdots{4}$ $\EISdots{3} + [p-1][2] = 2\pdot\{[2][-1] + [3][-2] + \EISdots{4} + [\frac{1}{2}(p-1)][-\frac{1}{2}(p-3)]\} + [\frac{1}{2}(p+1)]^2$. Der Ausdruck innerhalb der Parenthese $\{\}$ ist eine Summe von $\frac{1}{2}(p - 3)$ complexen \Pg{28:231}Einheiten. Da nun $1-1$, $1-i$, $1+1$, und $1+i$ alle vier durch $1+i$ theilbar sind, also jede complexe Einheit $\equiv 1 \;(\mathrm{mod.}\,1+i)$ ist, so ist jener Ausdruck in der Parenthese $\equiv \frac{1}{2}(p-3) \;(\mathrm{mod.}\,1+i)$, folglich $\psi(2, 1) \equiv 2\cdot\frac{1}{2}(p-3)+[\frac{1}{2}(p+1)]^2 \;(\mathrm{mod.}\,2+2i)$. Aber $[\frac{1}{2}(p+1)] = \frac{[1]}{[2]} = [2]^3 = [1+i]^6[-i]^3$, und $p-3 \equiv -2 \;(\mathrm{mod.}\,4.)$, folglich $\psi(2, 1) \equiv -2+[-1] \equiv \pm 2+[-1] \equiv -[-1] \;(\mathrm{mod.}\,2+2i)$.

In der Summe $\psi(4, 1) = \EISsum_{\{\alpha_1+\alpha_2+\alpha_3+\alpha_4 \equiv 1 \;(\mathrm{mod.}\,p_1)\}} [\alpha_1]\,[\alpha_2]\,[\alpha_3]\,[\alpha_4]$ findet sich ein Glied, für welches alle Elemente einander gleich sind, indem die Congruenz $4\alpha_1 \equiv 1 \;(\mathrm{mod.}\,p_1)$ genau eine Auflösung zuläßt; der Werth dieses Gliedes ist $[\alpha_1]^4 = 1$. Alle übrigen Glieder kommen paarweise vor, indem von je vier Gliedern, wie
\begin{gather*}
[\alpha_1]\,[\alpha_2]\,[\alpha_3]\,[\alpha_4], \\
[\alpha_2]\,[\alpha_3]\,[\alpha_4]\,[\alpha_1], \\
[\alpha_3]\,[\alpha_4]\,[\alpha_1]\,[\alpha_2], \\
[\alpha_4]\,[\alpha_1]\,[\alpha_2]\,[\alpha_3],
\end{gather*}
für welche nicht alle Elemente einander gleich sind, entweder alle vier verschieden, oder doch nur höchstens zwei und zwei identisch sein können. Die Summe $\psi(4, 1)$ läßt sich also auf die Form $2\boldsymbol{V}+1$ bringen, wo $\boldsymbol{V}$ eine ganze complexe Zahl ist, die $\frac{1}{2}(\boldsymbol{Z}(4, 1)-1) = (p-1)(p-2)+\frac{1}{2}((p-2)^3-1)$ complexe Einheiten enthält. Es ist folglich, da jede complexe Einheit $\equiv 1$ $(\mathrm{mod.}\,1+i)$ ist, $\boldsymbol{V} = (p-1)\Sic{120}(p-2)+\frac{1}{2}((p-2)^3-1) \;(\mathrm{mod.}\,1+i)$, also $\psi(4, 1) \equiv 2(p-1)(p-2)+(p-2)^3 \;(\mathrm{mod.}\,2+2i) \equiv (p-2)^3 \equiv (-1)^3 \equiv -1 \;(\mathrm{mod.}\,2+2i)$.

Auf einen Umstand ist hier besonders zu sehen, der sogleich eine wichtige Anwendung finden wird. Es ist der, daß für eine von $p$ verschiedene ungerade Primzahl $q$ die complexe Zahl $\psi(q, 1)$ nicht durch $q$ theilbar sein kann; denn $\psi(q, 1)$ läßt, durch $q$ dividirt, den Rest $[q]^{3q}$, welcher eine complexe Einheit ist, also nicht durch $q$ theilbar sein kann; auch kann für den Fall $q \equiv 1 \;(\mathrm{mod.}\,4)$, $\psi(q, 1)$ nicht durch einen der beiden complexen Primfactoren von $q$ theilbar sein, weil sonst auch die complexe Einheit $[q]^{3q}$ durch dieselbe complexe Primzahl theilbar wäre; was unmöglich ist. Auf dieselbe Weise können $\psi(2, 1)$ und $\psi(4, 1)$ nicht durch $1+i$ theilbar sein. Es folgt hieraus noch, daß die Norm von $\psi(q, 1)$ in keinem Falle durch $q$, und daß die Normen von $\psi(2, 1)$ und $\psi(4, 1)$ nicht durch 2 theilbar sind.

\par\Needspace{5\baselineskip}%
\Pg{28:232}%
\Keep\Sec{§.~4.}{§ 4}

\emph{Lemma}. „Wenn $\alpha$ das allgemeine Glied eines vollständigen Restensystems mod. $p_1$ darstellt, und $m$, $n$ zwei positive ganze Zahlen $> 0$ und $< p - 1$ sind, so ist
\[ \EISsum \alpha^m (1-\alpha)^n \equiv 0 \quad \mathrm{oder} \quad \equiv -(-1)^{p-1-m} n_{p-1-m} \;(\mathrm{mod.}\,p_1), \]
je nachdem $m + n < p - 1$ oder $m + n \geqq p - 1$ ist. Das Zeichen $n_\tau$ bedeutet für den Augenblick den Binomialcoëfficienten $\frac{n(n-1)\EISdots{4}(n-\tau+1)}{1\pdot 2\EISdots{4}\tau}$.”

\emph{Beweis}. Der Werth der Summe, deren Rest nach dem mod. $p_1$ zu finden ist, sei $\boldsymbol{T}$. Da es, der Natur der Frage gemäß, offenbar ganz gleichgültig ist, welches Restensystem man $\alpha$ durchlaufen läßt, und da man das durch $p_1$ theilbare Glied ebensowohl weglassen als beibehalten kann, so ist es erlaubt, eine primitive Wurzel $\gamma$ für den mod. $p_1$ zu wählen und dem Summationsbuchstaben $\alpha$ die Werthe
\[ 1,\ \gamma,\ \gamma^2,\ \gamma^3,\ \EISdots{4}\ \gamma^{p-2} \]
zu geben, welches
\[ \boldsymbol{T} \equiv \EISsum_{\sigma=0}^{\sigma=p-2} \gamma^{\sigma m}(1-\gamma^\sigma)^n \;(\mathrm{mod.}\,p_1) \]
giebt. Entwickelt man die Potenz $(1-\gamma^\sigma)^n$ nach dem Binomialtheorem, so findet sich
\[ (1-\gamma^\sigma)^n = \EISsum_{\tau=0}^{\tau=n} n_\tau (-1)^\tau \gamma^{\sigma\tau}, \]
also
\[ \boldsymbol{T} \equiv \EISsum_{\sigma=0}^{\sigma=p-2} \EISsum_{\tau=0}^{\tau=n} n_\tau (-1)^\tau \gamma^{\sigma(m+\tau)} \;(\mathrm{mod.}\,p_1). \]
Es ist aber
\[ \EISsum_{\sigma=0}^{\sigma=p-2} \gamma^{\sigma(m+\tau)} = \frac{1-\gamma^{(p-1)(m+\tau)}}{1-\gamma^{m+\tau}} \equiv 0 \;(\mathrm{mod.}\,p_1), \]
wenn $m + \tau$ \emph{nicht} durch $p - 1$ theilbar ist: dagegen ist
\[ \EISsum_{\varrho=0}^{\varrho=p-2} \mu^{\varrho(m+\tau)}\Sic{121} \equiv 1+1+\EISdots{4}+1 \equiv p-1 \equiv -1 \;(\mathrm{mod.}\,p_1), \]
wenn $m + \tau$ durch $p - 1$ theilbar ist.

Der größte Werth, welchen $m + \tau$ erhalten kann, ist $m + n$. Ist also $m + n$ kleiner als $p - 1$, so giebt es keinen einzigen durch $p - 1$ theilbaren Werth von $m + \tau$, und es ist in diesem Falle $\boldsymbol{T}$ einer Summe von $n + 1$ Nullen congruent; also selbst $\equiv 0 \;(\mathrm{mod.}\,p_1)$. Ist dagegen $m + n \geqq p - 1$, so giebt es einen Werth von $m + \tau$, welcher durch $p - 1$ theilbar ist, nemlich für $m + \tau = p - 1$, also für $\tau = p - 1 - m$, und man erhält
\[ \boldsymbol{T} \equiv -n_{p-1-m}(-1)^{p-1-m} \;(\mathrm{mod.}\,p_1);\quad \text{was zu beweisen war.} \]

\par\Needspace{5\baselineskip}%
\Pg{28:233}%
\Keep\Sec{§.~5. Bestimmung von $\boldsymbol{P}$ und $\boldsymbol{Q}$.}{§ 5. Bestimmung von P und Q.}

Die Werthe der Summen $\psi(\mu, 1)$ wurden oben durch die beiden Summen $\boldsymbol{P}$ und $\boldsymbol{Q}$ ausgedrückt. Wir gehen jetzt zur vollständigen Bestimmung der beiden letztern über. Da
\[ [\alpha] \equiv \alpha^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p_1), \qquad [1-\alpha] \equiv (1-\alpha)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p_1) \]
ist, so hat man
\begin{align*}
\boldsymbol{P} &= \EISsum[\alpha][1-\alpha] \equiv \EISsum\alpha^{\frac{1}{4}(p-1)}(1-\alpha)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p_1), \\
\boldsymbol{Q} &= \EISsum[\alpha][1-\alpha]^2 \equiv \EISsum\alpha^{\frac{1}{4}(p-1)}(1-\alpha)^{\frac{1}{2}(p-1)} \;(\mathrm{mod.}\,p_1).
\end{align*}
Da nun $\frac{1}{4}(p-1)+\frac{1}{4}(p-1)=\frac{1}{2}(p-1)<p-1$ und $\frac{1}{4}(p-1)+\frac{1}{2}(p-1) =\frac{3}{4}(p-1)$ ebenfalls $<p-1$ ist, so sind nach dem eben bewiesenen Lemma die beiden Summen, denen $\boldsymbol{P}$ und $\boldsymbol{Q}$ congruent sind, durch $p_1$ theilbar; folglich sind auch $\boldsymbol{P}$ und $\boldsymbol{Q}$ durch $p_1$ theilbar und es ist
\[ \mathrm{P} \equiv 0 \;(\mathrm{mod.}\,p_1), \qquad \boldsymbol{Q} \equiv 0 \;(\mathrm{mod.}\,p_1). \]
Dies ist der erste Schritt zur Bestimmung von $\boldsymbol{P}$ und $\boldsymbol{Q}$.

Suchen wir jetzt die Normen von $\boldsymbol{P}$ und $\boldsymbol{Q}$ zu finden. Diese Normen können durch keine von $p$ verschiedene Primzahl theilbar sein; denn wären z. B. eine der beiden Normen, oder beide, durch die von $p$ verschiedene ungerade Primzahl $q>1$ theilbar, so müßte auch $\boldsymbol{N}(\psi(q, 1))$, welches nach §.~2. die beiden Factoren $\boldsymbol{N}(\boldsymbol{P})$ und $\boldsymbol{N}(\boldsymbol{Q})$ enthält, durch $q$ theilbar sein; was nicht möglich ist (§.~3. am Schlusse): und wäre $\boldsymbol{N}(\boldsymbol{P})$ oder $\boldsymbol{N}(\boldsymbol{Q})$ durch 2 theilbar, so wäre auch $\boldsymbol{N}(\psi(4, 1))=\boldsymbol{N}(\boldsymbol{P})\boldsymbol{N}(\boldsymbol{Q})$ durch 2 theilbar; was ebenfalls nicht sein kann (§.~3.).

Andrerseits sind $\boldsymbol{P}$ und $\boldsymbol{Q}$ durch $p_1$, also ihre Normen durch $p$ theilbar; es kann daher $\boldsymbol{N}(\boldsymbol{P})$ sowohl als $\boldsymbol{N}(\boldsymbol{Q})$ nur eine Potenz von $p$ sein, mit einem Exponenten $\geqq 1$. Aber $\boldsymbol{P}$ und $\boldsymbol{Q}$ bestehen beide aus $p-2$ complexen Einheiten; und da nun die Norm jeder complexen Einheit $=1$ ist, so ist $\boldsymbol{N}(\boldsymbol{P})\leqq(p-2)^2$; $\boldsymbol{N}(\boldsymbol{Q})\leqq(p-2)^2$;\footnote{Wenn $u$ und $u'$ irgend zwei complexe Zahlen sind, so ist, wie aus den Elementen der Algebra bekannt, $\sqrt{(\boldsymbol{N}(u+u'))}\leqq\sqrt{(\boldsymbol{N}(u))}+\sqrt{(\boldsymbol{N}(u'))}$, folglich auch allgemein $\sqrt{(\boldsymbol{N}(u+u'+u''+\EISdots{4}))} \leqq \sqrt{(\boldsymbol{N}(u))}+\sqrt{(\boldsymbol{N}(u'))}+\sqrt{(\boldsymbol{N}(u''))}+\EISdots{4}$; woraus das im Texte Behauptete folgt.} der Exponent \Sic{122}$p$, von welchem so eben die Rede war, kann also nicht die Einheit übersteigen, und man hat daher $\boldsymbol{N}(\boldsymbol{P})=p$, $\boldsymbol{N}(\boldsymbol{Q})=p$.

Da die eben gemachten Schlüsse etwas eigenthümlich sind, so wird es gut sein, den Gang derselben kurz zu wiederholen. Wir zeigten zuerst, daß $\boldsymbol{P}$ und $\boldsymbol{Q}$ durch $p_1$ theilbar sind; und zwar geschah dies, indem wir Summen \Pg{28:234}aufstellten, welche jenen nach dem mod. $p_1$ congruent, ihrerseits aber durch $p_1$ theilbar sind: die Normen von $\boldsymbol{P}$ und $\boldsymbol{Q}$ sind also durch $p$ theilbar; sie können aber durch keine andere Primzahl theilbar sein, weil sonst andere Summen, welche jene als Factoren enthalten, durch dieselbe Primzahl theilbar wären, wovon wir aber bereits das Gegentheil wissen (§.~3.); es bleibt also für unsere Normen nichts anders übrig, als eine Potenz von $p$; und diese kann nicht höher als die erste sein, weil man eine Grenze angeben kann, welche $\boldsymbol{N}(\boldsymbol{P})$ und $\boldsymbol{N}(\boldsymbol{Q})$ nicht überschreiten, und welche Grenze noch unter $p^2$ liegt.

Da nun also $\boldsymbol{P}$ und $\boldsymbol{Q}$ durch $p_1$ theilbar, und ihre Normen $=p$ sind, so müssen $\boldsymbol{P}$ und $\boldsymbol{Q}$ nothwendig entweder $=p_1$, oder doch zu $p_1$ associirt sein. Es wird in dieser Hinsicht kein Zweifel mehr Statt finden, sobald sich der Rest von $\boldsymbol{P}$ und $\boldsymbol{Q}$ nach dem Modul $2+2i$ bestimmen läßt. Man hat nach §.~3. $\psi(2,1) = \boldsymbol{P} \equiv -[-1]\;(\mathrm{mod.}\,2+2i)$, $\psi(4,1) = -[-1]\boldsymbol{P}\boldsymbol{Q} \equiv -1\;(\mathrm{mod.}\,2+2i)$, folglich auch, substituendo, $\boldsymbol{Q} \equiv -1\;(\mathrm{mod.}\,2+2i)$, also
\[ \boldsymbol{P} \equiv -[-1], \qquad \boldsymbol{Q} \equiv -1\;(\mathrm{mod.}\,2+2i). \]
Da bisher über die Wahl von $p_1$ unter den associirten Zahlen noch nichts festgesetzt ist, so wollen wir übereinkommen, $p_1$ primär, d. h. $\equiv 1\;(\mathrm{mod.}\,2+2i)$ anzunehmen. Unter dieser Voraussetzung findet sich
\[ \boldsymbol{P} = -[-1]\,p_1 \quad \mathrm{und} \quad \boldsymbol{Q} = -p_1, \]
so daß nun die Werthe von $\boldsymbol{P}$ und $\boldsymbol{Q}$ vollständig bestimmt sind.

Substituirt man endlich die eben gefundenen Werthe von $\boldsymbol{P}$ und $\boldsymbol{Q}$ in den Formeln §.~2., so kommt, wegen $[-1]^n \boldsymbol{P}^n \boldsymbol{Q}^n = p_1^{2n}$,
\begin{align*}
\psi(4n+1,1) &= +p^n p_1^{2n}, \\
\psi(4n+2,1) &= -[-1]\,p^n p_1^{2n+1}, \\
\psi(4n+3,1) &= +[-1]\,p^n p_1^{2n+2}, \\
\psi(4n+4,1) &= -p^n p_1^{2n+2};
\end{align*}
und diese Formeln erfordern, daß $p_1$ primär, d. h. $\equiv 1\;(\mathrm{mod.}\,2+2i)$ genommen wird.

\emph{Zusatz}. Da $\EISsum[\alpha][1-\alpha] = -[-1]\,p_1 = -(-1)^{\frac{1}{4}(p-1)}p_1$, so ist auch $\EISsum[\alpha]^3[1-\alpha]^3 = -(-1)^{\frac{1}{4}(p-1)}p_2$. Aber $\EISsum[\alpha]^3[1-\alpha]^3 \equiv \EISsum\alpha^{\frac{3}{4}(p-1)}(1-\alpha)^{\frac{3}{4}(p-1)}\;(\mathrm{mod.}\,p_1)$; und da in dieser letztern Summe, wenn man der Kürze wegen $\frac{1}{4}(p-1) = r$ setzt, mit §.~4. verglichen, $m = 3r$, $n = 3r$, also $m+n = 6r > p-1$ und $p-1-m = r$ ist, so hat man nach dem Lemma (§.~4.):
\begin{gather*}
-(-1)^{\frac{1}{4}(p-1)}p_2 \equiv -\frac{3r\pdot(3r-1)\pdot(3r-2)\EISdots{4}(2r+1)}{1\pdot 2\pdot 3\EISdots{4}r}(-1)^r, \quad \mathrm{folglich} \\
p_2 \equiv \frac{3r\pdot(3r-1)\pdot(3r-2)\EISdots{4}(2r+1)}{1\pdot 2\pdot 3\EISdots{4}r}\;(\mathrm{mod.}\,p_1).
\end{gather*}
\Pg{28:235}Ferner haben wir $\EISsum[\alpha]\,[1 - \alpha]^2 = -p_1$ gefunden, folglich ist auch $\EISsum[\alpha]^3\,[1 - \alpha]^2 = -p_2 \equiv \EISsum\alpha^{\frac{3}{4}(p-1)}(1 - \alpha)^{\frac{1}{2}(p-1}\;(\mathrm{mod.}\,p_1)$. Hier ist $m = 3r$, $n = 2r$, $m + n = 5r > p - 1$, $p - 1 - m = r$, folglich nach §.~4.
\[ p_2 \equiv (-1)^{\frac{1}{4}(p-1)}\,\frac{2r\pdot 2r - 1\pdot 2r - 2\EISdots{4}r + 1}{1\pdot 2\pdot 3\EISdots{4}r}\;(\mathrm{mod.}\,p_1). \]
Das eine Resultat ist übrigens eine unmittelbare Folge des andern.

\Sec{§.~6. Das Fundamentaltheorem in seiner einfachsten Gestalt.}{§ 6. Das Fundamentaltheorem in seiner einfachsten Gestalt.}

Wir kennen jetzt für jede von $p$ verschiedene reelle ungerade Primzahl $q$ die Werthe der Summen $\psi(q, 1)$ und auch ihre Reste nach dem Modul $q$. Durch Verbindung dieser beiden Resultate ergiebt sich Folgendes.

\emph{A.} Wenn $q$ eine Primzahl $4n + 3$ ist, so hat man nach (§.~5.) $\psi(q, 1) = [-1]\,p^{\frac{1}{4}(q-3)}\,p_1^{\frac{1}{2}(q+1)}$, und nach (§.~3.) $\psi(q, 1) \equiv [q; p_1]\;(\mathrm{mod.}\,q)$, weil $3q \equiv 1\;(\mathrm{mod.}\,4)$ ist; also erhält man
\[ [-1]\,p^{\frac{1}{4}(q-3)}\,p_1^{\frac{1}{2}(q+1)} \equiv [q; p_1]\;(\mathrm{mod.}\,q). \tag*{1.} \]

\emph{B.} Ist zweitens $q$ von der Form $4n + 1$, so ist nach (§.~5.) $\psi(q, 1) = p^{\frac{1}{4}(q-1)}\,p_1^{\frac{1}{2}(q-1)}$, und nach (§.~3.) $\psi(q, 1) \equiv [q; p_1]^3\;(\mathrm{mod.}\,q)$, weil jetzt $3q \equiv 3\;(\mathrm{mod.}\,4)$; also ist
\[ p^{\frac{1}{4}(q-1)}\,p_1^{\frac{1}{2}(q-1)} \equiv [q; p_1]^3\;(\mathrm{mod.}\,q), \tag*{2.} \]
und in beiden Formeln (1.) und (2.) läßt sich der Quotient der Division durch $q$ nach (§.~3.) allgemein hinschreiben. Ein Beispiel einer solchen allgemein ausführbaren Division, bei welcher man die numerischen Werthe des Dividendus und Divisors nicht zu kennen braucht, scheint ziemlich merkwürdig zu sein, und bekräftigt die Richtigkeit des Resultats aufs schärfste.

\emph{C.} Wenn wiederum $q = 4n + 3$ ist, so folgt aus (1.), wenn man beide Theile zur Potenz $\frac{1}{2}(q - 1)$ erhebt, und bedenkt, daß $\frac{1}{2}(q - 1)$ ungerade, also $[-1]^{\frac{1}{2}(q-1)} = [-1]$ ist,
\[ [-1]\,p^{\frac{1}{4}(q-3)\cdot\frac{1}{2}(q-1)}\,p_1^{\frac{1}{4}(q^2-1)} \equiv [q, p_1]^{\frac{1}{2}(q-1)}\;(\mathrm{mod.}\,q). \tag*{3.} \]
Nun ist, wenn man sich des aus der Theorie der quadratischen Reste bekannten Legendreschen Zeichens bedient:
\[ p^{\frac{1}{2}(q-1)} \equiv \EISleg{p}{q}\;(\mathrm{mod.}\,q). \]
Da $p \equiv 1\;(\mathrm{mod.}\,4)$, so ist $\EISleg{p}{q} = \EISleg{q}{p}$ (Fundamentaltheorem für die quadratischen Reste); ferner $\EISleg{q}{p} \equiv q^{\frac{1}{2}(p-1)}\;(\mathrm{mod.}\,p)$, also auch $\EISleg{q}{p} \equiv q^{\frac{2}{4}(p-1)}\;(\mathrm{mod.}\,p_1)$, \Pg{28:236}folglich $\EISleg{q}{p} = [q^2; p_1] = [q, p_1]^2$, mithin $\EISleg{p}{q} = [q, p_1]^2$ und
\[ p^{\frac{1}{4}(q-3)\cdot\frac{1}{2}(q-1)} \equiv [q; q_1\Sic{123}]^{\frac{1}{2}(q-3)} \;(\mathrm{mod.}\,q). \]
Substituirt man diesen Werth in die Congruenz (3.) und hebt auf beiden Seiten den gemeinschaftlichen Factor $[q; p\Sic{124}]^{\frac{1}{2}(q-3)}$ heraus, so kommt\NoteText{Diese Formel (4.) läßt sich auf noch viel einfacherem Wege aus (1.) ableiten. Der Gleichung (1.) kann man die Form $p_1^{\frac{1}{4}(3q-1)} p_2^{\frac{1}{4}(q-3)} \equiv [-q, p_1]$ (mod. $q$) geben; erwägt man nun, daß $p_2 \equiv p_1^q$ (mod. $q$) ist, so erhält man hieraus unmittelbar durch Substitution von $p_1^q$ an die Stelle von $p_2$ die Gleichung (4.).}
\begin{gather*}
[-1]\, p_1^{\frac{1}{4}(q^2-1)} \equiv [q; p\Sic{125}] \;(\mathrm{mod.}\,q), \quad \mathrm{oder} \\
p_1^{\frac{1}{4}(q^2-1)} \equiv [-q, p_1] \;(\mathrm{mod.}\,\pm q).\NoteMark \tag*{4.}
\end{gather*}
Da nun $q^2$ die Norm von der reellen und zugleich complexen Primzahl $-q$ ist, und da wir diejenige complexe Einheit, welcher $p_1^{\frac{1}{4}(q^2-1)}$ (mod. $-q$) congruent ist, durch $[p_1; -q]$ bezeichnen, so haben wir aus (4.) die merkwürdige Reciprocitätsformel
\[ [p_1; -q] = [-q; p_1]. \tag*{5.} \]
\emph{„Wenn $p_1$ eine primäre zweigliedrige Primzahl mit der Norm $p$, und $-q$ eine primäre eingliedrige Primzahl ist, d. h. eine reelle Primzahl, welche, abgesehn vom Zeichen, die Form $4n+3$ hat, so ist der Rest der Potenz $p_1^{\frac{1}{4}(q^2-1)}$ durch $-q$ derselbe, wie der Rest der Potenz $(-q)^{\frac{1}{4}(p-1)}$ durch $p_1$.”}

\emph{D.} Wenn wieder wie in (\emph{B.}) $q$ die Form $4n+1$ hat, und $q_1$ und $q_2$ die beiden primären Primfactoren von $q$ sind, so giebt die Congrueuz\Sic{126} (2.)
\[ (p p_1^2)^{\frac{1}{4}(q-1)} \equiv [q; p_1]^3 \;(\mathrm{mod.}\,q_1), \]
folglich, da $q$ die Norm von $q\Sic{127}$ ist,
\[ [p p_2^2; q_1] = [q; p_1]^3, \quad \mathrm{oder} \quad [p_1^3 p_2; q_1] = [q; q_1\Sic{128}]^3 \]
und, wenn man beide Seiten zum Cubus erhebt,
\[ [p_1 p_2^3; q_1] = [q; p_1]. \tag*{6.} \]
Aber nach einer in §.~1. gemachten Bemerkung hat man, da $p_1$ mit $p_2$, $q_1$ mit $q_2$ \emph{conjugirt} ist,
\[ [p_2^3; q_1] = [p_2; q_1]^3 = [p_1, q_2], \]
folglich wegen (6.)
\begin{gather*}
[p_1; q_1][p_1; q_2] = [q; p_1], \quad \mathrm{oder} \\
[p_1; q] = [q; p_1]. \tag*{7.}
\end{gather*}
Dieses Resultat ist demjenigen, welches wir vorhin in (5.) für eine reelle Primzahl $4n+3$ fanden, vollkommen analog. Welche reelle, von $p$ verschiedene \Pg{28:237}primäre Primzahl also auch $l$ bedeuten mag, sie mag positiv und von der Form $4n+1$, oder negativ und abgesehn vom Zeichen von der Form $4n+3$ sein: immer ist
\[ [p_1; l] = [l; p_1]. \tag*{8.} \]

\par\Needspace{10\baselineskip}%
\Sec{§.~7.}{§ 7}

\Keep\Sec{Das Fundamentaltheorem, wenn die eine Zahl \emph{reell} ist.}{Das Fundamentaltheorem, wenn die eine Zahl reell ist.}

Wir gehen zu der Verallgemeinerung und Ergänzung der in dem vorigen Paragraph gefundenen Resultate über. Jede primäre reelle Zahl $\boldsymbol{L}$, d. h. jede reelle Zahl $\boldsymbol{L}$, welche mit ihrem Zeichen $\equiv 1\;(\mathrm{mod.}\,4)$ ist, läßt sich in ein Product von reellen Primzahlen $l_1$, $l_2$, $l_3$, $l_4$, \EISdots{4} zerlegen, welche theils positiv und $\equiv 1\;(\mathrm{mod.}\,4.)$, theils negativ und, abgesehn vom Zeichen, $\equiv 3\;(\mathrm{mod.}\,4)$ sind, und man hat dann
\[ [p_1; \boldsymbol{L}] = \EISprod[p_1; l], \qquad [\boldsymbol{L}; p_1] = \EISprod[l; p_1], \]
wo sich die Multiplicationszeichen $\EISprod$ auf die verschiedenen $l$ erstrecken. Aber nach dem vorigen Paragraphen ist für jedes der eben definirten $l$, welche wir sämmtlich von $p$ verschieden voraussetzen, $[p_1; l] = [l; p_1]$, mithin auch $\EISprod[p_1; l] = \EISprod[l; p_1]$, d. h.
\[ [p_1; \boldsymbol{L}] = [\boldsymbol{L}; p_1]. \]
Die Gleichung $[t; \boldsymbol{L}] = [\boldsymbol{L}; t]$ gilt also, wenn $t$ eine primäre zweigliedrige complexe Primzahl und $\boldsymbol{L}$ eine beliebige primäre \emph{reelle} Zahl ist, in welche $t$ nicht aufgeht; sie gilt aber auch ferner, wenn $t$ eine primäre eingliedrige Primzahl ist, d. h. eine reelle Primzahl $4n+3$, mit dem negativen Zeichen genommen. In der That, in diesem zweiten Falle hat man schon nach (§.~1.) $[t; \boldsymbol{L}] = 1$, $[\boldsymbol{L}; t] = 1$, also gewiß $[t; \boldsymbol{L}] = [\boldsymbol{L}; t]$.

Jede denkbare primäre complexe Zahl $\boldsymbol{T}$ läßt sich auf die Form $t_1$, $t_2$, $t_3$, $t_4$, \EISdots{4}\Sic{129} bringen, wo $t_1$ etc. theils primäre zweigliedrige, theils primäre eingliedrige complexe Primzahlen vorstellen; man kann also
\[ [\boldsymbol{T}; \boldsymbol{L}] = \EISprod[t; \boldsymbol{L}] \quad \mathrm{und} \quad [\boldsymbol{L}, \boldsymbol{T}] = \EISprod[\boldsymbol{L}; t] \]
setzen, und da nach dem eben Bewiesenen $[t; \boldsymbol{L}] = [\boldsymbol{L}; t]$ ist, so folgt
\[ [\boldsymbol{T}; \boldsymbol{L}] = [\boldsymbol{L}; \boldsymbol{T}], \]
wenn $\boldsymbol{T}$ und $\boldsymbol{L}$ keinen gemeinschaftlichen Factor haben.

\emph{„Wenn also $\boldsymbol{T}$ irgend eine primäre complexe Zahl, $\boldsymbol{L}$ irgend eine primäre \textit{reelle} Zahl vorstellt, welche zu jener relative Primzahl ist, so hat man immer $[\boldsymbol{T}; \boldsymbol{L}] = [\boldsymbol{L}; \boldsymbol{T}]$.”}

\leavevmode \Pg{28:238}Es ist kaum nöthig, zu bemerken, daß diese Gleichung auch noch gilt, wenn $\boldsymbol{T}$ und $\boldsymbol{L}$ einen gemeinschaftlichen Factor haben; denn in diesem Falle ist $[\boldsymbol{T}; \boldsymbol{L}] = 0$ und $[\boldsymbol{L}; \boldsymbol{T}] = 0$.

\par\Needspace{10\baselineskip}%
\Sec{§.~8.}{§ 8}

\Keep\Sec{Das allgemeinste Fundamentaltheorem.}{Das allgemeinste Fundamentaltheorem.}

Es bleiben noch zwei zweigliedrige Zahlen mit einander zu vergleichen. Es seien $\boldsymbol{A} + \boldsymbol{B}i$ und $\boldsymbol{C} + \boldsymbol{D}i$ irgend zwei primäre complexe Zahlen (den Fall $\boldsymbol{B} = 0$ oder $\boldsymbol{D} = 0$ nicht ausgeschlossen) ohne gemeinschaftlichen Theiler; $m$ sei der größte primäre gemeinschaftliche Theiler von $\boldsymbol{A}$ und $\boldsymbol{B}$, $n$ der größte primäre gemeinschaftliche Theiler von $\boldsymbol{C}$ und $\boldsymbol{D}$, so daß man
\[ \boldsymbol{A} + \boldsymbol{B}i = m(a + bi), \qquad \boldsymbol{C} + \boldsymbol{D}i = n(c + di) \]
setzen kann, wo $a$ zu $b$ und $c$ zu $d$ relative Primzahl ist, während $m \equiv 1$, $n \equiv 1 \;(\mathrm{mod.}\,4)$, $a + bi \equiv 1$, $c + di \equiv 1 \;(\mathrm{mod.}\,2 + 2i)$ ist. Es ist zunächst
\begin{gather*}
[\boldsymbol{A} + \boldsymbol{B}i; \boldsymbol{C} + \boldsymbol{D}i] = [m; n][m; c + di][a + bi; n][a + bi; c + di], \\
[\boldsymbol{C} + \boldsymbol{D}i; \boldsymbol{A} + \boldsymbol{B}i] = [n; m][n; a + bi][c + di; m][c + di; a + bi].
\end{gather*}
Da nun nach dem bereits Bewiesenen $[m; n] = [n; m]$, $[m; c + di] = [c + di; m]$ und $[a + bi; n] = [n; a + bi]$ ist, so kommt Alles auf die Vergleichung von $[a + bi; c + di]$ mit $[c + di; a + bi]$ an. Hierzu wird die Betrachtung der identischen Gleichung
\[ \tag*{1.} c(a + bi) = ac + bd + bi(c + di) \]
führen. Es folgt aus dieser Gleichung $c(a + bi) \equiv ac + bd \;(\mathrm{mod.}\,c + di)$, und da $c$ mit $d$, also auch mit $c + di$ und $a + bi$ mit $c + di$ keinen gemeinschaftlichen Theiler haben, so folgt weiter
\[ \tag*{2.} [c; c + di][a + bi; c + di] = [ac + bd; c + di]. \]
Ganz auf dieselbe Weise hat man
\[ [a; a + bi][c + di; a + bi] = [ac + bd; a + bi], \]
folglich nach (§.~1.)
\[ \tag*{3.} [a; a - bi][c + di; a + bi]^3 = [ac + bd; a - bi]. \]
Die Gleichungen (2.) und (3.), nach den bekannten Formeln in einander multiplicirt, geben
\begin{gather*}
\tag*{4.} [c; c + di][a; a - bi][a + bi; c + di][c + di; a + bi]^3 \\
= [ac + bd; ac + bd + (ad - bc)i].
\end{gather*}

Um die vorkommenden Symbole für den gegenwärtigen Zweck und für die Anwendung der bereits bewiesenen Sätze passend einzurichten, mögen die \Pg{28:239}Buchstaben $\delta$, $\varepsilon$, $\zeta$ alle drei $\pm 1$ bedeuten, und zwar in der Weise, daß
\[ a \equiv \delta \;(\mathrm{mod.}\,4), \quad c \equiv \varepsilon \;(\mathrm{mod.}\,4), \quad ac + bd \equiv \zeta \;(\mathrm{mod.}\,4) \]
ist. Dann erhält man, da $\delta a$, $\varepsilon c$, $\zeta(ac + bd)$ primär und reell sind,
\[ [\delta a; a - bi] = [a - bi; a] = [-bi; a] = [i; a], \]
weil $a - bi \equiv -bi \;(\mathrm{mod.}\,a)$ und $-b$ reell ist. Eben so
\begin{gather*}
[\varepsilon c; c + di] = [c + di; c] = [di; c] = [i; c], \\
[\zeta(ac + bd); ac + bd + i(ad - bc)] = [ac + bd + i(ad - bc); ac + bd] \\
= [i(ad - bc); ac + bd] = [i; ac + bd].
\end{gather*}
Durch Benutzung dieser Werthe läßt sich aus (4.) die folgende Gleichung ableiten:
\begin{gather*}
[i; ac][\zeta; ac + bd + i(ad - bc)][a + bi; c + di][c + di; a + bi]^3 \tag*{5.} \\
= [\delta; a - bi][\varepsilon; c + di][i; ac + bd].
\end{gather*}
Aber $b$ und $d$ sind beide gerade, folglich ist $ac + bd \equiv ac \;(\mathrm{mod.}\,4)$ und $\zeta = \delta\varepsilon$. Dies giebt
\[ [\zeta; ac + bd + i(ad - bc)] = [\delta; a - bi][\delta; c + di][\varepsilon; a - bi][\varepsilon; c + di], \]
und bemerkt man noch, daß nach (§.~1.)
\begin{gather*}
[\delta; c + di] = \delta^{\frac{1}{2}(c-1)} = (-1)^{\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)}, \quad [\varepsilon; a - bi] = \varepsilon^{\frac{1}{2}(a-1)} = (-1)^{\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)}, \\
[i, ac] = \frac{1}{[i; ac]}, \quad [c + di; a + bi]^3 = \frac{1}{[c + di; a + bi]}
\end{gather*}
ist, so kann man der Gleichung (5.) die einfachere Form
\[ [a + bi; c + di] = [c + di; a + bi][i; ac(ac + bd)] \tag*{6.} \]
geben. Da nun $ac(ac + bd) = a^2c^2 + abcd$, welche Zahl wir für einen Augenblick durch $e$ bezeichnen wollen, $\equiv 1 \;(\mathrm{mod.}\,4)$, also primär ist, so hat man $[i; e] = i^{\frac{3}{2}(e-1)} = (-1)^{\frac{1}{4}(e-1)}$, also $= +1$ oder $= -1$, je nachdem $e \equiv 1$, oder $\equiv 5 \;(\mathrm{mod.}\,8)$ ist. Der erste Fall findet Statt, wenn die geraden Zahlen $b$ und $d$ entweder beide durch 4 theilbar sind, oder wenn wenigstens eine von ihnen es ist; und in diesem Falle hat man $[a + bi; c + di] = [c + di; a + bi]$. Ist aber sowohl $b$ als auch $d \equiv 2 \;(\mathrm{mod.}\,4)$, so hat man $e \equiv 5 \;(\mathrm{mod.}\,8)$, also $[i, e] = -1$, und in diesem Falle ist aus (6.)
\[ [a + bi; c + di] = -[c + di; a + bi]. \]

Die beiden Fälle, welche wir eben betrachtet haben, lassen sich in der folgenden Formel vereinigen:
\[ [a + bi; c + di] = (-1)^{\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)}[c + di; a + bi], \tag*{7.} \]
denn diese beiden Fälle lassen sich auch so characterisiren, daß in dem einen die ungeraden Zahlen $a$ und $c$ beide, oder doch wenigstens eine von ihnen $\equiv 1 \;(\mathrm{mod.}\,4)$, dagegen in dem andern $a$ und $c$ beide $\equiv 3 \;(\mathrm{mod.}\,4)$ sind.

\leavevmode \Pg{28:240}Um wieder auf die complexen Zahlen $\boldsymbol{A}+bi$ und $\boldsymbol{C}+d\Sic{130}i$ zurückzukommen, verbinden wir die Gleichungen (7.) mit den im Anfange dieses Paragraphs aufgestellten Gleichungen, welches
\[ [\boldsymbol{A}+\boldsymbol{B}i; \boldsymbol{C}+\boldsymbol{D}i] = (-1)^{\frac{1}{2}(a-1)\cdot\frac{1}{2}(c-1)}[\boldsymbol{C}+\boldsymbol{D}i; \boldsymbol{A}+\boldsymbol{B}i] \]
giebt, oder auch, da $m$ und $n\equiv 1\;(\mathrm{mod.}\,4)$, also $\boldsymbol{A}\equiv a$ und $\boldsymbol{C}\equiv c\;(\mathrm{mod.}\,4)$ ist:
\[ [\boldsymbol{A}+\boldsymbol{B}i; \boldsymbol{C}+\boldsymbol{D}i] = (-1)^{\frac{1}{2}(\boldsymbol{A}-1)\cdot\frac{1}{2}(\boldsymbol{C}-1)}[\boldsymbol{C}+\boldsymbol{D}i; \boldsymbol{A}+\boldsymbol{B}i]. \tag*{8.} \]
Diese Formel umfaßt alle Fälle und enthält das allgemeinste Reciprocitätsgesetz, welches sich in der Theorie der biquadratischen Reste aufstellen läßt.

„\emph{Wenn $\boldsymbol{A}+\boldsymbol{B}i$ und $\boldsymbol{C}+\boldsymbol{D}i$ irgend zwei ganze complexe Zahlen} $\equiv 1\;(\mathrm{mod.}\,2+2i)$ \emph{bezeichnen, so ist}
\[ [\boldsymbol{A}+\boldsymbol{B}i; \boldsymbol{C}+\boldsymbol{D}i] = [\boldsymbol{C}+\boldsymbol{D}i; \boldsymbol{A}+\boldsymbol{B}i](-1)^{\frac{1}{2}(\boldsymbol{A}-1)\cdot\frac{1}{2}(\boldsymbol{C}-1)}, \]
\emph{oder der biquadratische Character der ersten in Bezug auf die zweite} \emph{ist identisch mit dem biquadratischen Character der zweiten in Bezug} \emph{auf die erste, wenn entweder die eine und die andere, oder wenigstens eine von ihnen} $\equiv 1\;(\mathrm{mod.}\,4)$ \emph{ist; sind aber beide complexe} \emph{Zahlen} $\equiv 3+2i\;(\mathrm{mod.}\,4)$, \emph{so unterscheiden sich jene beiden biquadratischen Charactere um zwei Einheiten.}”

Durch ganz ähnliche Betrachtungen, wie die hier angestellten, läßt sich auch das Reciprocitätsgesetz für die cubischen Reste beweisen.

\par\Needspace{10\baselineskip}%
\Sec{§.~9.}{§ 9}

\Keep\Sec{Criterien für die complexe Zahl $1+i$.}{Criterien für die complexe Zahl 1+i.}

Um für die Theorie der biquadratischen Reste nichts zu wünschen übrig zu lassen, wollen wir noch mit Hülfe derselben Principien, welche bisher in dieser Abhandlung angewandt wurden, die Criterien des biquadratischen Characters der complexen Zahl $1+i$ behandeln.

Betrachten wir zuerst den Fall, wenn der Modul reell ist. Es sei $a$ eine reelle Primzahl $\equiv 1\;(\mathrm{mod.}\,4)$, und es sei der Werth von $[1+i; a]$ zu finden. Es sind zwei Fälle zu unterscheiden, je nachdem entweder $a=p=p_1p_2$, wo $p$ eine positive Primzahl $4n+1$ ist, oder $a=-q$ ist, wo $q$ eine positive Primzahl $4n+3$ bedeutet. Im ersten Falle findet man
\begin{align*}
[1+i; p] &= [1+i; p_1][1+i; p_2] = [1+i; p_1][1-i; p_1]^3 \\
&= [-4; p_1][i; p_1] = [i; p_1],
\end{align*}
weil $-4=(1+i)^4$, also ein Biquadrat ist. Aber $[i; p_1]=i^{\frac{1}{4}(p-1)}$, also kommt für $a=p$:
\[ [1+i; a] = i^{\frac{1}{4}(a-1)}. \]

\leavevmode \Pg{28:241}Im zweiten Falle, d. h. für $a = -q$, hat man
\[ [1+i; -q] \equiv (1+i)^{\frac{1}{4}(q^2-1)} \;(\mathrm{mod.}\,q). \]
Da nun wegen $q \equiv 3 \;(\mathrm{mod.}\,4)$ offenbar
\begin{align*}
(1+i)^{q} &\equiv 1-i \;(\mathrm{mod.}\,q), \quad \text{also} \\
(1+i)^{q-1} &\equiv \frac{1-i}{1+i} \equiv -i \;(\mathrm{mod.}\,q)
\end{align*}
ist, so erhält man
\[ [1+i; -q] \equiv (1+i)^{(q-1)\pdot\frac{1}{4}(q+1)} \equiv (-i)^{\frac{1}{4}(q+1)} \;(\mathrm{mod.}\,q); \]
also kommt, eben wie im ersten Falle,
\[ [1+i; a] = (-i)^{\frac{1}{4}(q+1)} = i^{\frac{1}{4}(a-1)}. \]

Es seien nun $a, a', a'', \EISdots{4}$ reelle und primäre Primzahlen, gleich oder ungleich, in beliebiger Anzahl, als theils reelle Primzahlen $4n+1$ mit dem positiven, theils reelle Primzahlen $4n+3$ mit dem negativen Zeichen genommen, und es sei $aa'a''\EISdots{4} = \boldsymbol{A}$. Setzt man
\[ \frac{1}{4}(a-1) = \mu, \quad \frac{1}{4}(a'-1) = \mu', \quad \frac{1}{4}(a''-1) = \mu'', \quad \mathrm{etc.}, \]
so ist
\[ a = 4\mu+1, \quad a' = 4\mu'+1, \quad a'' = 4\mu''+1, \quad \mathrm{etc.} \]
Multiplicirt man alle diese Gleichungen in einander, so kommt
\[ aa'a''\EISdots{4} = 1+4(\mu+\mu'+\mu''+\EISdots{4})+ \text{ einer Summe von Gliedern,} \]
die alle durch 16 theilbar sind. Hieraus folgt
\begin{gather*}
\frac{1}{4}(aa'a''\EISdots{4}-1) \equiv \mu+\mu'+\mu''+\EISdots{4} \;(\mathrm{mod.}\,4), \quad \text{d. h.} \\
\frac{1}{4}(\boldsymbol{A}-1) \equiv \frac{1}{4}(a-1)+\frac{1}{4}(a'-1)+\frac{1}{4}(a''-1)+\EISdots{4} \;(\mathrm{mod.}\,4).
\end{gather*}

Von der andern Seite hat man, dem oben Bewiesenen zufolge,
\[ [1+i; a] = i^{\mu}, \quad [1+i; a'] = i^{\mu'}, \quad [1+i; a''] = i^{\mu''}, \quad \mathrm{etc.}; \]
folglich durch Multiplication, und mit Rücksicht auf die eben abgeleitete Congruenz:
\[ [1+i; \boldsymbol{A}] = i^{\mu+\mu'+\mu''+\EISdots{4}} = i^{\frac{1}{4}(\boldsymbol{A}-1)}. \]
Aber $\boldsymbol{A}$ stellt jede beliebige reelle primäre Zahl vor: mithin haben wir folgenden Satz über den biquadratischen Character der Zahl $1+i$ in Bezug auf reelle Zahlen:

„\emph{Wenn $\boldsymbol{A}$ irgend eine reelle und primäre Zahl vorstellt, so ist der biquadratische Character von} $1+i$ \emph{in Bezug auf $\boldsymbol{A}$, gleich} $\frac{1}{4}(\boldsymbol{A}-1)$.”

Wir gehen zu der Vergleichung von $1+i$ mit einer \emph{zweigliedrigen} primären Zahl $a+bi$ über und nehmen zuerst an, daß $a$ und $b$ keinen gemeinschaftlichen Theiler haben. Ganz wie bei dem Übergange in §.~8. ergiebt sich mit Hülfe der bereits bewiesenen Sätze auch hier Alles aus der Betrachtung einer identischen Gleichung, nämlich der folgenden:\NoteText{Es ist zu bemerken, daß die vier Zahlen $a$, $1+i$, $a+b$, $a+bi$, zu je zweien genommen, keinen gemeinschaftlichen Theiler haben. Dies folgt unmittelbar daraus, daß $a$ ungerade ist, und daß $a$ als zu $b$ relative Primzahl vorausgesetzt wird.}
\Pg{28:242}%
\[ a(1+i)-(a+b) = i(a+bi).\NoteMark \tag*{($\alpha$.)} \]

Diese Gleichung liefert die beiden folgenden Congruenzen:
\begin{gather*}
a(1+i) \equiv a+b \;(\mathrm{mod.}\,a+bi), \tag*{($\beta$.)} \\
a+bi \equiv -ai(1+i) \;(\mathrm{mod.}\,a+b). \tag*{($\gamma$.)}
\end{gather*}
Die Congruenz ($\beta$.) giebt $[a; a+bi][1+i; a+bi] = [a+b; a+bi]$. Da $a+bi$ primär, folglich $a+b \equiv 1 \;(\mathrm{mod.}\,4)$ ist, so folgt aus dem Lehrsatze §.~7. $[a+b; a+bi] = [a+bi; a+b]$, und die Congruenz ($\gamma$.) liefert wiederum $[a+bi; a+b] = [-ai; a+b][1+i; a+b]$, welches nach den Sätzen in §.~1. und nach dem vorhin bewiesenen Satze $= i^{\frac{3}{2}(a+b-1)} \pdot i^{\frac{1}{4}(a+b-1)} = i^{\frac{3}{4}(a+b-1)}$ ist; also kommt, durch Einsetzung dieses Werthes:
\[ [a; a+bi][1+i; a+bi] = i^{\frac{3}{4}(a+b-1)}. \tag*{($\delta$.)} \]
Ist nun zuerst $a+bi \equiv 1 \;(\mathrm{mod.}\,4)$, also $a \equiv 1$, $b \equiv 0 \;(\mathrm{mod.}\,4)$, so hat man nach dem Lehrsatze §.~7. und nach den Sätzen §.~1.
\[ [a; a+bi] = [a+bi; a] = [bi; a]\Sic{131}[i; a] = i^{\frac{3}{2}(a-1)}, \]
also geht ($\delta$.) in
\[ [1+i; a+bi] = i^{\frac{3}{4}(a+b-1)} \pdot i^{-\frac{2}{4}(a-1)}, \tag*{($\varepsilon$.)} \]
d. h., weil $b$ durch 4 theilbar ist, in
\[ [1+i; a+bi] = i^{\frac{1}{4}(a-b-1)}, \qquad (a+bi \equiv 1 \;(\mathrm{mod.}\,4)) \tag*{(I.)} \]
über. Wenn aber $a+bi \equiv 3+2i \;(\mathrm{mod.}\,4)$ ist, also $a \equiv 3$, $b \equiv 2 \;(\mathrm{mod.}\,4)$, so ist $-a \equiv 1 \;(\mathrm{mod.}\,4)$, folglich $[a; a+bi] = [-1; a+bi][-a; a+bi] = -[a+bi; -a] = -[bi; -a] = -[i; -a] \equiv -i^{\frac{3}{2}(-a-1)}\Sic{132}$. Substituirt man diesen Werth in der Gleichung ($\delta$.), zieht die Exponenten von $i$ zusammen und bemerkt dabei, daß $b-2$ durch 4 theilbar ist, so erhält man
\[ [1+i; a+bi] = i^{\frac{1}{4}(a-b-5)}, \qquad (a+bi \equiv 3+2i \;(\mathrm{mod.}\,4)). \tag*{(II.)} \]
Diese beiden Resultate (I.) und (II.), welche sich leicht in den Ausdruck
\[ [1+i; a+bi] = i^{\frac{1}{4}(a-b-b^2-1)} \tag*{(III.)} \]
vereinigen lassen, sind dieselben, welche \emph{Gauß} für Primzahlen in No.~63. seiner Untersuchungen über die biquadratischen Reste durch Induction gefunden und in den 9 letzten Nummern derselben Abhandlung auf einem von dem gegenwärtigen gänzlich verschiedenen Wege bewiesen hat.

Um zu dem allgemeinsten Falle überzugehen, sei $\boldsymbol{A}+\boldsymbol{B}i = m(a+bi)$, $m$ reell und $\equiv 1 \;(\mathrm{mod.}\,4)$, $a+bi$ von derselben Form wie vorhin, nämlich \Pg{28:243}primär und $a$ und $b$ seien ohne gemeinschaftlichen Theiler. Dann hat man
\[ [1+i;\, \boldsymbol{A}+\boldsymbol{B}i] = [1+i;\, m][1+i;\, a+bi]. \]
Aber dem bereits Bewiesenen zufolge ist
\[ [1+i;\, m] = i^{\frac{1}{4}(m-1)}, \quad [1+i;\, a+bi] = i^{\frac{1}{4}(a-b-b^2-1)}. \]
Da nun offenbar
\[ \tfrac{1}{4}(m-1)+\tfrac{1}{4}(a-b-b^2-1) \equiv \tfrac{1}{4}(am-bm-b^2m^2-1) \;(\mathrm{mod.}\,4) \]
ist, so erhält man, analog mit der Formel (III.) und diese als speciellen Fall umfassend:
\[ [1+i;\, \boldsymbol{A}+\boldsymbol{B}i] = i^{\frac{1}{4}(\boldsymbol{A}-\boldsymbol{B}-\boldsymbol{B}^2-1)}, \tag*{(IV.)} \]
für jede primäre complexe Zahl $\boldsymbol{A}+\boldsymbol{B}i$.

\emph{„Für jede primäre complexe Zahl $\boldsymbol{A}+\boldsymbol{B}i$, den Fall $\boldsymbol{B}=0$ nicht ausgeschlossen, ist also der biquadratische Character von $1+i$ in Bezug auf $\boldsymbol{A}+\boldsymbol{B}i$ gleich $\frac{1}{4}(\boldsymbol{A}-\boldsymbol{B}-\boldsymbol{B}^2-1)$.”}

\Sec{§.~10. Algorithmus.}{§ 10. Algorithmus.}

Da jede ganze complexe Zahl $\boldsymbol{Q}$ sich auf die Form
\[ i^{\alpha}\pdot(1+i)^{\beta}\pdot\boldsymbol{P} \]
bringen läßt, wo $\boldsymbol{P}$ primär ist, und man in jedem Symbol von der Form $[\boldsymbol{Q};\, \boldsymbol{R}]$, unbeschadet der Allgemeinheit, $\boldsymbol{R}$ als primär voraussetzen darf, so lassen sich vermittels des Fundamentaltheorems und der Sätze über die complexen Zahlen $i$ und $1+i$ alle Fragen über biquadratische Charactere lösen.

Mit Hülfe der vier Gleichungen
\begin{align*}
[\boldsymbol{A}+\boldsymbol{B}i;\, \boldsymbol{C}+\boldsymbol{D}i] &= (-1)^{\frac{1}{2}(\boldsymbol{A}-1)\pdot\frac{1}{2}(\boldsymbol{C}-1)}[\boldsymbol{C}+\boldsymbol{D}i;\, \boldsymbol{A}+\boldsymbol{B}i], \tag*{(1.)}\\
[i;\, \boldsymbol{A}+\boldsymbol{B}i] &= i^{\frac{3}{2}(\boldsymbol{A}-1)}, \tag*{(2.)}\\
[1+i;\, \boldsymbol{A}+\boldsymbol{B}i] &= i^{\frac{1}{4}(\boldsymbol{A}-\boldsymbol{B}-\boldsymbol{B}^2-1)}, \tag*{(3.)}\\
[\boldsymbol{L};\, \boldsymbol{M}] &= [\boldsymbol{L}';\, \boldsymbol{M}], \tag*{(4.)}
\end{align*}
in denen $\boldsymbol{A}+\boldsymbol{B}i$, $\boldsymbol{C}+\boldsymbol{D}i$ als primär und $\boldsymbol{L}\equiv\boldsymbol{L}'\;(\mathrm{mod.}\,\boldsymbol{M})$ vorausgesetzt werden, läßt sich ein einfacher Algorithmus angeben, vermittels dessen man den biquadratischen Character für je zwei vorgelegte complexe Zahlen in Bezug auf einander bestimmen kann. Nennen wir in dem Symbole $[\boldsymbol{Q};\, \boldsymbol{R}]$ die Zahlen $\boldsymbol{Q}$ und $\boldsymbol{R}$ die \emph{Elemente,} und denjenigen Factor, welcher herausgesetzt werden muß (wie z. B. in (1.) $(-1)^{\frac{1}{2}(\boldsymbol{A}-1)\pdot\frac{1}{2}(\boldsymbol{C}-1)}$), damit man die Elemente mit einander vertauschen oder das Symbol \emph{umkehren} könne, den \emph{Modularfactor,} so besteht dieser Algorithmus, mit zwei Worten characterisirt, in einem fortwährenden Umkehren, Heraussetzen des Modularfactors und Bestimmung des kleinsten \Pg{28:244}Restes des ersten Elements in Bezug auf das zweite als Divisor; immer mit Anwendung der Gleichungen (1.) bis (4.), bis man zu den kleinsten complexen Zahlen gelangt.

Es seien $\boldsymbol{P}$ und $\boldsymbol{P}_1$ zwei gegebene \emph{primäre} complexe Zahlen, und es sei der Werth von $[\boldsymbol{P}, \boldsymbol{P}_1]$ zu finden: denn auf diesen Fall lassen sich alle übrigen sogleich vermittels (2.) und (3.) zurückführen. Man bilde ein Divisionsschema von der Form
\begin{align*}
\boldsymbol{P} &= k_1\boldsymbol{P}_1 + \varepsilon_1\boldsymbol{P}_2,\\
\boldsymbol{P}_1 &= k_2\boldsymbol{P}_2 + \varepsilon_2\boldsymbol{P}_3,\\
\boldsymbol{P}_2 &= k_3\boldsymbol{P}_3 + \varepsilon_3\boldsymbol{P}_4,\\
&\EISdotline\quad (\varphi.) \tag*{($\varphi$.)}\\
\boldsymbol{P}_{\mu-2} &= k_{\mu-1}\boldsymbol{P}_{\mu-1} + \varepsilon_{\mu-1}\boldsymbol{P}_{\mu},\\
\boldsymbol{P}_{\mu-1} &= k_{\mu}\boldsymbol{P}_{\mu},
\end{align*}
wo $\boldsymbol{P}, \boldsymbol{P}_1, \boldsymbol{P}_2, \boldsymbol{P}_3$ etc. lauter \emph{primäre} complexe Zahlen vorstellen; $\varepsilon_1, \varepsilon_2, \varepsilon_3$ etc. sind sämmtlich von der Form $i^{\alpha}(1+i)^{\beta}$, während $\varepsilon_1\boldsymbol{P}_2$, $\varepsilon_2\boldsymbol{P}_3$, $\varepsilon_3\boldsymbol{P}_4$, etc. die absolut kleinsten Reste sind von resp. $\boldsymbol{P}$ in Beziehung auf den Divisor $\boldsymbol{P}_1$, $\boldsymbol{P}_1$ in Beziehung auf den Divisor $\boldsymbol{P}_2$, $\boldsymbol{P}_2$ in Beziehung auf den Divisor $\boldsymbol{P}_3$, u. s. w. Man findet den absolut kleinsten Rest, z. B. von $\boldsymbol{P}$ in Bezug auf den Divisor $\boldsymbol{P}_1$, wenn man für den Quotienten $\frac{\boldsymbol{P}}{\boldsymbol{P}_1}$ die ganze complexe Zahl $k_1$ so bestimmt, daß in der Differenz $\frac{\boldsymbol{P}}{\boldsymbol{P}_1} - k_1$ der reelle Theil, so wie der Coëfficient von $i$, $\leqq\frac{1}{2}$ ist und dann $\varepsilon_1\boldsymbol{P}_2 = \boldsymbol{P} - k_1\boldsymbol{P}_1$ setzt. Diese Operation wird in dem Schema $(\varphi.)$ nothwendig zu einer letzten Gleichung $\boldsymbol{P}_{\mu-1} = k_{\mu}\boldsymbol{P}_{\mu}$ führen, in welcher der Rest $= 0$ ist: denn die Norm jedes Restes ist nicht größer als die halbe Norm des vorhergehenden Divisors, so daß die Normen der Reste eine stark abnehmende Reihe bilden, deren Endglied die Null sein muß. Nun ist entweder $\boldsymbol{P}_{\mu} = 1$, oder nicht $= 1$. Im zweiten Fall haben $\boldsymbol{P}$ und $\boldsymbol{P}_1$ einen gemeinschaftlichen Factor und man erhält $[\boldsymbol{P}; \boldsymbol{P}_1] = 0$. Im ersten Falle hat man zur Bestimmung von $[\boldsymbol{P}; \boldsymbol{P}_1]$ folgende Reihe von Gleichungen:
\begin{align*}
[\boldsymbol{P}; \boldsymbol{P}_1] &= [\varepsilon_1\boldsymbol{P}_2; \boldsymbol{P}_1] = [\varepsilon_1; \boldsymbol{P}_1][\boldsymbol{P}_1; \boldsymbol{P}_2]\,\mathfrak{M}(\boldsymbol{P}_1, \boldsymbol{P}_2),\\
[\boldsymbol{P}_1; \boldsymbol{P}_2] &= [\varepsilon_2\boldsymbol{P}_3; \boldsymbol{P}_2] = [\varepsilon_2; \boldsymbol{P}_2][\boldsymbol{P}_2; \boldsymbol{P}_3]\,\mathfrak{M}(\boldsymbol{P}_2, \boldsymbol{P}_3),\\
[\boldsymbol{P}_2; \boldsymbol{P}_3] &= [\varepsilon_3\boldsymbol{P}_4; \boldsymbol{P}_3] = [\varepsilon_3; \boldsymbol{P}_3][\boldsymbol{P}_3; \boldsymbol{P}_4]\,\mathfrak{M}(\boldsymbol{P}_3, \boldsymbol{P}_4),\\
&\EISdotline\\
[\boldsymbol{P}_{\mu-2}; \boldsymbol{P}_{\mu-1}] &= [\varepsilon_{\mu-1}; \boldsymbol{P}_{\mu-1}];
\end{align*}
wo allgemein durch $\mathfrak{M}(\boldsymbol{A}+\boldsymbol{B}i, \boldsymbol{C}+\boldsymbol{D}i)$ der Modularfactor $(-1)^{\frac{1}{2}(\boldsymbol{A}-1)\pdot\frac{1}{2}(\boldsymbol{C}-1)}$ \Pg{28:245}bezeichnet wird; und hieraus ergiebt sich
\begin{gather*}
[\boldsymbol{P}; \boldsymbol{P}_1] = [\varepsilon_1, \boldsymbol{P}_1][\varepsilon_2; \boldsymbol{P}_2][\varepsilon_3; \boldsymbol{P}_3] \EISdots{4} [\varepsilon_{\mu-1}, \boldsymbol{P}_{\mu-1}] \\
\times \mathfrak{M}(\boldsymbol{P}_1, \boldsymbol{P}_2)\mathfrak{M}(\boldsymbol{P}_2, \boldsymbol{P}_3)\mathfrak{M}(\boldsymbol{P}_3, \boldsymbol{P}_4) \EISdots{4} \mathfrak{M}(\boldsymbol{P}_{\mu-2}, \boldsymbol{P}_{\mu-1}).
\end{gather*}

Die Werthe von $[\varepsilon_1; \boldsymbol{P}_1]$, $[\varepsilon_2; \boldsymbol{P}_2]$ u. s. w. ergeben sich unmittelbar aus den Gleichungen (2.) und (3.), während man zur Bestimmung des Productes der Modularfactoren $\mathfrak{M}$ nur zu zählen braucht, für wie viele von ihnen zwei \emph{aufeinanderfolgende} $\boldsymbol{P}$ beide zugleich $\equiv 3 + 2i\;(\mathrm{mod.}\,4)$ sind. So erhält man den Werth von $[\boldsymbol{P}; \boldsymbol{P}_1]$ durch den bloßen Anblick der complexen Zahlen $\boldsymbol{P}$, $\boldsymbol{P}_1$, $\boldsymbol{P}_2$, $\boldsymbol{P}_3$, etc. Durch die Bildung eines Divisionsschemas ($\varphi$.), welches in den andern Theilen der Zahlentheorie so wesentliche Dienste leistet, indem es die Verwandlung eines gewöhnlichen Bruchs in einen Kettenbruch, den größten gemeinschaftlichen Theiler zweier Zahlen, die Auflösung der Congruenzen ersten Grades giebt, kann also auch der biquadratische Character jeder complexen Zahl auf die einfachste Weise bestimmt werden. Durch diesen einfachen Algorithmus wird gewissermaßen der Theorie der biquadratischen Reste die letzte Vollendung gegeben.

Es ist fast überflüssig, zu bemerken, daß durch die Theorie der biquadratischen Reste auch die der quadratischen Reste für die complexen Zahlen vollständig absolvirt ist.

\par\Needspace{18\baselineskip}%
\Paper{E25}{20}{Geometrischer Beweis des Fundamentaltheorems für die quadratischen Reste.}{(Von Herrn Stud. \emph{Gotth. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~246--248 (\emph{Mathematische Werke}, no.~23)}{Crelle 28 (1844)}{Geometrischer Beweis des Fundamentaltheorems für die quadratischen Reste.}%
\EIShyph{german}%
\leavevmode \Pg{28:246}Es sei $p$ eine positive ungerade Primzahl, $a$ der Complexus aller \emph{geraden} Zahlen $<p$ und $>0$, also $a = 2, 4, \EISdots{4}\, 6\Sic{133}, p - 1$; $q$ sei irgend eine durch den Modul $p$ nicht theilbare ganze Zahl. Bezeichnet man durch $r$ das allgemeine Glied der Reste der Vielfachen $qa$ nach dem mod. $p$, so werden offenbar die Zahlen der Reihe, deren allgemeines Glied $(-1)^{r}\pdot r$ ist, mit den Zahlen der Reihe $a$ bis auf Vielfache von $p$ übereinstimmen; also wird man die beiden Congruenzen haben:
\[
q^{\frac{1}{2}(p-1)} \EISprod a \equiv \EISprod r \;(\mathrm{mod.}\,p), \qquad \mathrm{und} \qquad \EISprod a \equiv (-1)^{\EISsum r} \EISprod r \;(\mathrm{mod.}\,p),
\]
woraus folgt
\[
q^{\frac{1}{2}(p-1)} \equiv (-1)^{\EISsum r} \;(\mathrm{mod.}\,p), \qquad \mathrm{also} \qquad \EISleg{q}{p} = (-1)^{\EISsum r}.
\]

Bedeutet $\boldsymbol{E}\left(\frac{qa}{p}\right)$ die größte in dem Bruche $\frac{qa}{p}$ steckende ganze Zahl, so ist offenbar $\EISsum qa = p \EISsum \boldsymbol{E}\left(\frac{qa}{p}\right) + \EISsum r$; und da alle $a$ \emph{gerade} sind, und $p \equiv 1 \;(\mathrm{mod.}\,2)$ ist, so folgt hieraus $\EISsum r \equiv \EISsum \boldsymbol{E}\left(\frac{qa}{p}\right) \;(\mathrm{mod.}\,2)$; also ist auch
\[
\EISleg{q}{p} = (-1)^{\EISsum \boldsymbol{E}\left(\frac{qa}{p}\right)}.
\]

Wenn $q = 2$ ist, so giebt diese Formel sogleich den Werth von $\EISleg{2}{p}$: ist dagegen $q$ ungerade, also $q - 1$ gerade, so findet man durch eine leichte Transformation
\begin{align*}
\EISsum \boldsymbol{E}\left(\frac{qa}{p}\right) &\equiv - \boldsymbol{E}\left(\frac{a}{p}\right) + \boldsymbol{E}\left(\frac{2a}{p}\right) - \boldsymbol{E}\left(\frac{3a}{p}\right) + \EISdots{4} \pm \boldsymbol{E}\left(\frac{\frac{1}{2}(q - 1)a}{p}\right) \\
&\equiv \quad \boldsymbol{E}\left(\frac{a}{p}\right) + \boldsymbol{E}\left(\frac{2a}{p}\right) + \boldsymbol{E}\left(\frac{3a}{p}\right) + \EISdots{4} + \boldsymbol{E}\left(\frac{\frac{1}{2}(q - 1)a\Sic{134}}{p}\right) \;(\mathrm{mod.}\,2).
\end{align*}
Wird letztere Summe durch $\mu$ bezeichnet, so hat man auch $\EISleg{q}{p} = (-1)^{\mu}$.

Man stelle sich jetzt in der Ebene ein rechtwinkliges Coordinatensystem $(x, y)$ und die ganze Ebene durch Parallelen mit den Axen in den Abständen $= 1$ von einander in lauter Quadrate von den Dimensionen $= 1$ getheilt vor. \Pg{28:247}\emph{Gitterpuncte} sollen alle Eckpuncte von Quadraten heißen, welche nicht in den beiden Coordinaten-Axen liegen (Taf. II. Fig. 1. 2.).

Nimmt man auf irgend einer senkrechten Parallele einen Punct an, dem die Ordinate $y$ entspricht, so wird $\boldsymbol{E}(y)$ die Anzahl der Gitterpuncte ausdrücken, welche zwischen diesem Puncte und der wagerechten Axe liegen; und nimmt man auf irgend einer wagerechten Parallele einen Punct an, dem die Abscisse $x$ entspricht, so wird $\boldsymbol{E}(x)$ die Anzahl der Gitterpuncte ausdrücken, welche zwischen diesem Puncte und der senkrechten Axe liegen. Zeichnet man daher in der Ebene irgend eine Curve, deren Gleichung $y = \varphi(x)$ ist (Fig. 1.), so wird die Summe
\[ \boldsymbol{E}\varphi(1) + \boldsymbol{E}\varphi(2) + \boldsymbol{E}\varphi(3) + \boldsymbol{E}\varphi(4) + \mathrm{etc.} \]
die Anzahl der Gitterpuncte geben, welche zwischen dieser Curve und der Axe der $x$ liegen, diejenigen Gitterpuncte mitgerechnet, welche etwa zufällig auf der Curve selbst liegen sollten.

Es sei nun, um wieder auf unsern Gegenstand zu kommen, $\boldsymbol{AB}$ (Fig. 2.) diejenige gerade Linie, deren Gleichung $y = \frac{q}{p}x$ ist, wo $p$ und $q$ jetzt beide als positive ungerade \emph{Primzahlen} vorausgesetzt werden. $\boldsymbol{AD} = \boldsymbol{FB}$ sei $= p$, $\boldsymbol{AF} = \boldsymbol{DB} = q$, $\boldsymbol{AC} = \boldsymbol{EG} = \frac{1}{2}(p-1)$, $\boldsymbol{AE} = \boldsymbol{CG} = \frac{1}{2}(q-1)$. Bezeichnet man durch $\mu$ die Anzahl der Gitterpuncte zwischen $\boldsymbol{AB}$ und $\boldsymbol{AD}$, bis zur Ordinate $\boldsymbol{CG}$ incl. (welche in der Figur durch Sternchen ($*$) ausgezeichnet sind), so wird man nach dem oben Bewiesenen $\EISleg{q}{p} = (-1)^{\mu}$ haben. Da die Gleichung unserer Geraden auch so geschrieben werden kann: $x = \frac{p}{q}y$, so wird man auf dieselbe Weise, wenn $\nu$ die Anzahl der Gitterpuncte bezeichnet, welche zwischen $\boldsymbol{AB}$ und $\boldsymbol{AF}$ bis zur Abscisse $\boldsymbol{EG}$ incl. liegen (welche durch kleine Nullen (${}^{\circ}$) ausgezeichnet sind), $\EISleg{p}{q} = (-1)^{\nu}$ haben. Offenbar erschöpfen aber alle mit $*$ und alle mit ${}^{\circ}$ bezeichneten Gitterpuncte zusammengenommen, d. h. alle Gitterpuncte \emph{rechts} und alle Gitterpuncte \emph{links} von $\boldsymbol{AB}$, \emph{sämmtliche} Gitterpuncte des Rechtecks $\boldsymbol{AEGC}$, deren Anzahl $\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)$ ist; also ergiebt sich $\mu + \nu = \frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)$, und
\[ \EISleg{q}{p}\EISleg{p}{q} = (-1)^{\mu+\nu} = (-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}; \]
was zu beweisen war.

\leavevmode \Pg{28:248}Übrigens läßt sich die obige Transformation $\EISsum\boldsymbol{E}\left(\frac{qa}{p}\right) \equiv \mu \;(\mathrm{mod.}\,2)$ ebenfalls durch eine sehr einfache geometrische Betrachtung nachweisen, wenn man bedenkt, daß $\EISsum\boldsymbol{E}\left(\frac{qa}{p}\right)$ nichts anders ist, als die Anzahl der Gitterpuncte, welche auf den \emph{geraden} Ordinaten (denen die Abscissen $x = 2, 4, 6, \EISdots{4} p - 1$ entsprechen) zwischen $\boldsymbol{AB}$ und $\boldsymbol{AD}$ bis zu $\boldsymbol{BD}$ liegen, und daß jede Ordinate, von der Axe $\boldsymbol{AD}$ bis zu $\boldsymbol{FB}$ excl. hin, $q - 1$, also eine gerade Anzahl Gitterpuncte enthält; so wie, daß die beiden Dreiecke $\boldsymbol{BAD}$ und $\boldsymbol{ABF}$ congruent sind und daß dieses in Bezug auf $\boldsymbol{BF}$ und $\boldsymbol{BD}$ genau ebenso liegt, wie jenes in Bezug auf $\boldsymbol{AD}$ und $\boldsymbol{AF}$; wovon die Ausführung dem Leser überlassen bleiben mag.

\emph{Anmerkung}. Es giebt Figuren, für welche man durch einfache Formeln die Anzahl der innerhalb derselben liegenden Gitterpuncte bestimmen kann. Stellt man sich z. B. einen Kreis vor, dessen Mittelpunct im Anfangspuncte der Coordinaten liegt und dessen Radius $= \sqrt{m}$ ist, so wird die Anzahl der Gitterpuncte $\boldsymbol{S}$, welche dieser Kreis umschließt, die auf den Axen liegenden mitgerechnet, durch folgende Formel gegeben:
\[ \boldsymbol{S} = 1 + 4(\boldsymbol{E}(m) - \boldsymbol{E}(\tfrac{1}{3}m) + \boldsymbol{E}(\tfrac{1}{5}m) - \boldsymbol{E}(\tfrac{1}{7}m) + \EISdots{4}), \]
bis die Reihe von selbst abbricht. Wie leicht zu sehen, drückt diese Gleichung eine Relation zwischen der Anzahl der Gitterpuncte eines \emph{Kreises} und der Anzahl der Gitterpuncte eines zwischen zwei \emph{Hyperbeln} eingeschlossenen Segments aus. Setzt man in der Formel
\[ \frac{1}{m}\boldsymbol{S} = \frac{1}{m} + 4\left(\frac{1}{m}\boldsymbol{E}(m) - \frac{1}{m}\boldsymbol{E}(\tfrac{1}{3}m) + \frac{1}{m}\boldsymbol{E}(\tfrac{1}{5}m) - \mathrm{etc.}\right), \]
$m = \infty$, so verwandelt sich die linke Seite in $\pi$, während die rechte Seite in $4(1 - \frac{1}{3} + \frac{1}{5} - \mathrm{etc.})$ übergeht, so daß man hier die \emph{Leibnitz}'sche Formel für $\pi$ erhält. Es giebt ähnliche Formeln für die Anzahl der Gitterpuncte eines Systems von Ellipsen oder Hyperbelsectoren; auch finden ähnliche Relationen im Raume und in Fällen mit mehr als 3 Dimensionen Statt. Wir werden auf diesen wichtigen Gegenstand, der aufs genauste mit den Eigenschaften der höheren Formen zusammenhängt, bei einer andern Gelegenheit zurückkommen.

\Closing{Berlin, im Juli 1844.}

\par\Needspace{24\baselineskip}%
\Paper{E26}{24}{Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Enstehung\Sic{135} verdanken.}{(Von Herrn Stud. \emph{Gotth. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~289--374 (\emph{Mathematische Werke}, no.~24)}{Crelle 28 (1844)}{Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Enstehung verdanken.}%
\EIShyph{german}%
\par\Needspace{10\baselineskip}%
\Pg{28:289}%
\Keep\Heading{Darstellung des Ausdrucks $27\pdot\frac{x^p - 1}{x - 1}$ durch eine cubische Form mit drei Variabeln.}

\Keep\Sec{§.~1.}{§ 1}

Es ist bekannt, daß für jede Primzahl $p$ der Ausdruck
\[
\boldsymbol{X} = \frac{x^p - 1}{x - 1} = x^{p-1} + x^{p-2} + \EISdots{4} + x + 1 \tag*{(1.)}
\]
auf die Form
\[
\tfrac{1}{4}[\boldsymbol{Y}^2 - (-1)^{\frac{1}{2}(p-1)} p \boldsymbol{Z}^2], \tag*{(2.)}
\]
gebracht werden kann, wo $\boldsymbol{Y}$ und $\boldsymbol{Z}$ ganze Functionen von $x$ mit ganzen Coëfficienten sind; und man weiß, daß diese Zerfällung von der Zerlegung der Gesammtheit $\varOmega$ der Wurzeln der Gleichung
\[
\frac{x^p - 1}{x - 1} = 0 \tag*{(3.)}
\]
in zwei Perioden abhängt. --- Wir wollen uns in dieser Abhandlung zuerst mit einer neuen Zerfällung desselben Ausdrucks $\boldsymbol{X}$ beschäftigen, welche der Zerlegung von $\varOmega$ in \emph{drei} Perioden für eine Primzahl $p$ von der Form $3m + 1$ ihre Entstehung verdankt. Die Form dieser neuen Zerfällung, unabhängig von der Art ihrer Entstehung aufgefaßt, wird später auf eine ganze Reihe von neuen und umfassenden Resultaten führen.

Wenn $p$ eine Primzahl von der Form $3m + 1$ ist, so sind bekanntlich diese drei Perioden die Wurzeln der cubischen Gleichung
\[
y^3 + y^2 - \tfrac{1}{3}(p - 1) y - \boldsymbol{C} = 0,
\]
wo
\begin{gather*}
4p = \boldsymbol{M}^2 + 3\boldsymbol{N}^2, \qquad \boldsymbol{N} \equiv 0 \;(\mathrm{mod.}\,3) \quad \mathrm{und} \\
\boldsymbol{C} = \frac{1}{27}\left(3p - 1 + \EISleg{\boldsymbol{M}}{3} \boldsymbol{M} p\right)
\end{gather*}
gesetzt ist. Diese Gleichung vereinfacht sich, wenn man
\[
z = 3y + 1
\]
\Pg{28:290}setzt, und man erhält die folgende Gleichung in $z$:
\[ z^3 = 3pz + \EISleg{\boldsymbol{M}}{3}\boldsymbol{M}p. \]

Diese reducirte cubische Gleichung, auf die gewöhnliche Weise aufgelöset, würde die Werthe der drei Perioden liefern. Indessen bedürfen wir gar nicht der Kenntniß der cubischen Gleichung, zu welcher man nur auf einem ziemlich complicirten Wege gelangt, sondern man kann durch höchst einfache Betrachtungen, wie wir sie schon in den „Beiträgen zur Kreistheilung” und in dem „Beweise des cubischen Reciprocitätsgesetzes” angestellt haben, die Werthe der drei Perioden \emph{a priori} bestimmen.

In der That: es sei $r$ eine Wurzel der Gleichung (3.), $\varrho$ eine imaginäre Cubikwurzel der Einheit und man setze
\begin{gather*}
\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k} r^{\alpha k} = \varphi(\alpha), \\
\EISsum_{k=1}^{k=p-1} \varrho^{2\pdot\mathrm{Ind.}\,k} r^{\alpha k} = \psi(\alpha),
\end{gather*}
wo $\mathrm{Ind.}\,k$ sich auf die Primzahl $p$ und auf eine nach Belieben angenommene primitive Congruenzwurzel $g$ bezieht, und wo $\alpha$ irgend eine nicht durch $p$ theilbare ganze Zahl vorstellt. Setzt man
\begin{gather*}
\alpha k \equiv t \;(\mathrm{mod.}\,p), \quad t < p, \quad \mathrm{woraus} \\
\mathrm{Ind.}\,\alpha + \mathrm{Ind.}\,k \equiv \mathrm{Ind.}\,t \;(\mathrm{mod.}\,p - 1) \quad \mathrm{folgt,\ so\ wird} \\
r^{\alpha k} = r^t, \quad \varrho^{\mathrm{Ind.}\,k} = \varrho^{-\mathrm{Ind.}\,\alpha}\varrho^{\mathrm{Ind.}\,t}, \quad \varrho^{2\,\mathrm{Ind.}\,k} = \varrho^{-2\,\mathrm{Ind.}\,\alpha}\varrho^{2\,\mathrm{Ind.}\,t},
\end{gather*}
während $t$ wiederum die Werthe
\[ 1,\ \ 2,\ \ 3\ \EISdots{4}\ p - 1\,(\mu) \]
durchläuft: also erhält man
\begin{align*}
\varphi(\alpha) &= \varrho^{-\mathrm{Ind.}\,\alpha} \EISsum_{t=1}^{t=p-1} \varrho^{\mathrm{Ind.}\,t} r^t = \varrho^{2\,\mathrm{Ind.}\,\alpha}\varphi(1), \tag*{(4.)} \\
\psi(\alpha) &= \varrho^{-2\,\mathrm{Ind.}\,\alpha} \EISsum_{t=1}^{t=p-1} \varrho^{2\,\mathrm{Ind.}\,t} r^t = \varrho^{\mathrm{Ind.}\,\alpha}\psi(1).
\end{align*}
Das Product der beiden Reihen $\varphi(1)$ und $\psi(1)$ ist
\[ \varphi(1)\psi(1) = \EISsum_{s=1}^{s=p-1} \EISsum_{t=1}^{t=p-1} \varrho^{\mathrm{Ind.}\,s - \mathrm{Ind}\,t} r^{s+t}. \]
Stellt man sich in dieser Doppelsumme unter $s$ auf einen Augenblick einen stehenden Werth vor und setzt $t \equiv sk \;(\mathrm{mod.}\,p)$, $k < p$, woraus $\mathrm{Ind.}\,s - \mathrm{Ind.}\,t \equiv -\mathrm{Ind.}\,k \;(\mathrm{mod.}\,p - 1)$ folgt, so erhält man, weil nun $k$ selbst wieder für jeden Werth von $s$ die Werthe $(\mu)$ durchläuft,
\[ \varphi(1)\psi(1) = \EISsum_{s=1}^{s=p-1} \EISsum_{k=1}^{k=p-1} \varrho^{-\mathrm{Ind.}\,k} r^{s(1+k)}. \]

\leavevmode \Pg{28:291}Die Summation nach $s$ läßt sich jetzt ausführen, und man erhält für jeden Werth von $k$, mit Ausnahme des einzigen $k = p - 1$:
\[ \EISsum_{s=1}^{s=p-1} r^{s(1+k)} = r + r^2 + \EISdots{4} + r^{p-1} = -1; \]
dagegen für $k = p - 1$, weil in diesem speciellen Falle $1 + k = p$, also $r^{1+k} = 1$ ist,
\[ \text{dieselbe Summe} = 1 + 1 + \EISdots{4} + 1 = p - 1. \]
Im Ganzen erhält man also
\[ \varphi(1)\psi(1) = -\EISsum_{k=1}^{k=p-1} \varrho^{-\mathrm{Ind.}\,k} + p\pdot\varrho^{-\mathrm{Ind.}\,(p-1)}. \]
Die Summe nach $k$ verschwindet, weil $\mathrm{Ind.}\,k$ die Werthe $0, 1, 2, \EISdots{4}\, p - 4$, $p - 3$, $p - 2$ durchläuft; außerdem ist $\mathrm{Ind.}(p - 1) = \frac{1}{2}(p - 1)$ durch 3 theilbar, also $\varrho^{-\mathrm{Ind.}\,(p-1)} = 1$, folglich giebt die eben erhaltene Gleichung
\[ \tag*{(5.)} \varphi(1)\psi(1) = p. \]

Man bilde ferner das Quadrat der Reihe $\varphi(1)$, nämlich:
\[ \varphi(1)^2 = \EISsum_{s=1}^{s=p-1} \EISsum_{t=1}^{t=p-1} \varrho^{\mathrm{Ind.}\,s + \mathrm{Ind.}\,t} r^{s+t}. \]
Stellt man sich unter $s$ einen stehenden Werth vor, setzt $t \equiv sk \;(\mathrm{mod.}\,p)$, $k < p$, woraus $\mathrm{Ind.}\,t \equiv \mathrm{Ind.}\,s + \mathrm{Ind.}\,k \;(\mathrm{mod.}\,p - 1)$ folgt, und bedenkt, daß nun $k$ für jeden Werth von $s$ die Werthe $(\mu)$ durchläuft, so geht die Gleichung in
\[ \varphi(1)^2 = \EISsum_{s=1}^{s=p-1} \EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,s + \mathrm{Ind.}\,k} r^{s(1+k)} \]
über. Aber nach (4.) ist $\EISsum_{s=1}^{s=p-1} \varrho^{2\,\mathrm{Ind.}\,s} r^{(k+1)s} = \varrho^{\mathrm{Ind.}\,(k+1)} \psi(1)$, für alle Werthe von $k$; nur nicht für $k = p - 1$; in welchem Falle dieselbe Summe offenbar verschwindet. Es tritt daher $\psi(1)$ als gemeinschaftlicher Factor aller Glieder heraus und man erhält
\[ \varphi(1)^2 = \psi(1) \EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}\,k + \mathrm{Ind.}(k+1)}. \]

Die Reihe $\EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}\,k + \mathrm{Ind}\,(k+1)}$ läßt sich offenbar auf die Form $a + b\varrho$ bringen, wo $a$ und $b$ reelle ganze Zahlen sind; sie ist also einer ganzen complexen Zahl gleich, welche aus dritten Wurzeln der Einheit zusammengesetzt ist, und man erhält
\[ \tag*{(6.)} \frac{\varphi(1)^2}{\psi(1)} = \EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k+1)} = a + b\varrho. \]
Auf dieselbe Weise kommt
\[ \tag*{(7.)} \frac{\psi(1)^2}{\varphi(1)} = \EISsum_{k=1}^{k=p-2} \varrho^{2\,\mathrm{Ind.}\,k + 2\,\mathrm{Ind.}\,(k+1)} = a + b\varrho^2. \]
\Pg{28:292}Multiplicirt man diese beiden Resultate (6.) und (7.) mit einander und bemerkt, daß nach (5.) $\varphi(1)\psi(1) = p$ ist, so erhält man
\[ \tag*{(8.)} (a + b\varrho)(a + b\varrho^2) = p, \]
woraus zu ersehen, daß die reelle Primzahl $p$ von der Form $3m + 1$ sich in das Product zweier ganzen complexen Zahlen aus dritten Wurzeln der Einheit zerlegen läßt. Die beiden ganzen complexen Zahlen $a + b\varrho$ und $a + b\varrho^2$ sind durch die Bedingung, daß ihre gemeinschaftliche Norm $= p$ ist, noch nicht vollständig bestimmt. Um sie vollständig zu bestimmen, bemerke man, daß nach (6.) $\varphi(1)^3 = \varphi(1)\psi(1)(a + b\varrho) = p(a + b\varrho)$ ist. Entwickelt man den Cubus der Reihe $\varphi(1)$ nach dem polynomischen Satze, so giebt diese Entwicklung erstlich die Cuben aller einzelnen Glieder der Reihe, und dann noch Glieder, deren Coëfficienten sämmtlich durch 3 theilbar sind. Die Summe der Cuben der einzelnen Glieder ist, wegen $\varrho^3 = 1$, $= \EISsum_{k=1}^{k=p-1} r^{3k} = -1$, und man erhält eine Gleichung von der Form
\[ -1 + 3\boldsymbol{L} = p(a + b\varrho), \quad \mathrm{wo} \quad \boldsymbol{L} = \boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 \EISdots{4} \mathrm{ist} \]
und $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} ganze complexe Zahlen sind. Es folgt hieraus die Congruenz\NoteText{Da $\boldsymbol{L}$ eine ganze Function der Wurzeln der Gleichung (3.) mit ganzen complexen Coëfficienten ist, und da zugleich $\boldsymbol{L}$ einer rationalen complexen Zahl gleich wird, so muß $\boldsymbol{L}$ nothwendig einer ganzen complexen Zahl gleich sein. Man sehe deshalb die Hülfssätze zu dem „Beweise des cub. Reciprocitätsgesetzes.”}
\begin{gather*}
p(a + b\varrho) \equiv -1 \;(\mathrm{mod.}\,3), \quad \mathrm{aber} \quad p \equiv 1 \;(\mathrm{mod.}\,3), \quad \mathrm{folglich} \\
\tag*{(9.)} a + b\varrho \equiv -1 \;(\mathrm{mod.}\,3), \quad \mathrm{ebenso} \quad a + b\varrho^2 \equiv -1 \;(\mathrm{mod.}\,3).\NoteMark
\end{gather*}

Jede ganze complexe Zahl von der Form $\boldsymbol{A} + \boldsymbol{B}\varrho$ ($\boldsymbol{A}$ und $\boldsymbol{B}$ reell und ganz), welche $\equiv -1 \;(\mathrm{mod.}\,3)$ ist, heiße eine \emph{primäre} complexe Zahl. Da jede ganze complexe Zahl $l$, welche nicht durch 3 und auch nicht durch $1 - \varrho$ theilbar ist, nur einer der sechs Einheiten
\[ 1, \quad \varrho, \quad \varrho^2, \quad -1, \quad -\varrho, \quad -\varrho^2 \]
nach dem mod. 3 congruent sein kann, so sieht man, daß sich unter sechs associirten complexen Zahlen, wie
\[ l, \quad \varrho l, \quad \varrho^2 l, \quad -l, \quad -\varrho l, \quad -\varrho^2 l, \]
immer eine und nur eine \emph{primäre} befinden wird. Zerlegt man also die Primzahl $p$ in das Product $p_1 p_2$ ihrer beiden primären complexen Primfactoren $p_1$ und $p_2$, so geben diese letzteren die Werthe von $a + b\varrho$ und $a + b\varrho^2$. Es bleibt nur noch zu entscheiden, welche von den beiden complexen Zahlen $a + b\varrho$ \Pg{28:293}und $a + b\varrho^2$ gleich $p_1$, und welche gleich $p_2$ zu setzen sei. Zu dem Ende bezeichne man durch $p_1$ denjenigen der beiden primären Primfactoren, in welche man $p$ \emph{a priori} zerlegt hat und für welchen die Congruenz $k^{\frac{1}{3}(p-1)} \equiv \varrho^{\mathrm{Ind.}\,k}\;(\mathrm{mod.}\,p_1)$ erfüllt wird, während dann für den andern $k^{\frac{1}{3}(p-1)} \equiv \varrho^{2\,\mathrm{Ind.}\,k}\;(\mathrm{mod.}\,p_2)$ sein wird.

Unter dieser Voraussetzung erhält man
\[ a + b\varrho = \EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}\,k}\varrho^{\mathrm{Ind.}\,(k+1)} \equiv \EISsum_{k=1}^{k=p-2} k^{\frac{1}{3}(p-1)}(k + 1)^{\frac{1}{3}(p-1)}\;(\mathrm{mod.}\,p_1). \]
Aber der Werth der zweiten Summe ist eine reelle ganze Zahl und durch $p$ theilbar, wovon man sich leicht überzeugt, wenn man in der Summe
\[ \EISsum_{k=1}^{k=p-1} k^{\frac{1}{3}(p-1)}(k + 1)^{\frac{1}{3}(p-1)}, \]
welche sich von der obigen nur durch Vielfache von $p$ unterscheidet, $(k + 1)^{\frac{1}{3}(p-1)}$ nach dem binomischen Satze entwickelt; worauf jede der einzelnen Partialsummen, in die hierdurch die Summe zerfällt, durch $p$ theilbar ist. Die obige Summe ist also um so mehr noch durch $p_1$ theilbar; folglich ist auch $a + b\varrho$ durch $p_1$ theilbar. Wäre nun $a + b\varrho = p_2$, so müßte $p_2$ durch $p_1$ theilbar sein; was unmöglich ist, da $p_1$ und $p_2$ conjugirte complexe Primzahlen sind\footnote{Nur die beiden conjugirten complexen Primzahlen $1 - \varrho$ und $1 - \varrho^2$, deren gemeinschaftliche Norm die Zahl 3 ist, theilen sich gegenseitig.}; also ist nothwendig $a + b\varrho = p_1$.

Man erhält daher
\begin{gather*}
\varphi(1)^3 = pp_1, \quad \psi(1)^3 = pp_2, \quad \mathrm{folglich} \\
\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k} r^k = \sqrt[3]{(pp_1)}, \tag*{(10.)} \\
\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k} r^k = \sqrt[3]{(pp_2)}; \tag*{(11.)}
\end{gather*}
wo die beiden Cubikwurzeln so zu wählen sind, daß ihr Product
\[ \sqrt[3]{(pp_1)}\sqrt[3]{(pp_2)} = \varphi(1)\psi(1) = p \quad \mathrm{wird}. \]
Diese beiden Gleichungen werden nun sogleich die Werthe der drei Perioden liefern.

Man bezeichne durch $\boldsymbol{P}$ die Summe aller Wurzeln $e^{\frac{2k\pi}{p}i}$ der Gleichung (3.), für welche $\mathrm{Ind.}\,k$ durch 3 theilbar ist; durch $\boldsymbol{P}'$ die Summe derjenigen Wurzeln derselben Gleichung, für welche $\mathrm{Ind.}\,k \equiv -1\;(\mathrm{mod.}\,3)$ ist; endlich durch $\boldsymbol{P}''$ die Summe aller der Wurzeln $e^{\frac{2k\pi}{p}i}$, für welche $\mathrm{Ind.}\,k \equiv 1\;(\mathrm{mod.}\,3.)$ ist. \Pg{28:294}Setzt man $r = e^{\frac{2\pi}{p}i}$, so lassen sich die Gleichungen (10.) und (11.) folgendermaßen schreiben:
\begin{gather*}
\boldsymbol{P} + \varrho^2\boldsymbol{P}' + \varrho\boldsymbol{P}'' = \sqrt[3]{(pp_1)},\\
\boldsymbol{P} + \varrho\boldsymbol{P}' + \varrho^2\boldsymbol{P}'' = \sqrt[3]{(pp_2)}.
\end{gather*}
Da sich zu diesen beiden Gleichungen noch die folgende gesellt:
\[ \boldsymbol{P} + \boldsymbol{P}' + \boldsymbol{P}'' = -1, \]
so haben wir jetzt ein System von lineären Gleichungen, welches sich nach $\boldsymbol{P}$, $\boldsymbol{P}'$, $\boldsymbol{P}''$ als Unbekannten auflösen läßt. Die Auflösung dieser Gleichungen liefert folgendes Resultat:

\Sub{Lehrsatz 1.}

\emph{„Wenn man die reelle Primzahl $p$ von der Form $3m + 1$ in das Product ihrer beiden primären, aus dritten Wurzeln der Einheit zusammengesetzten complexen Primfactoren zerlegt und denjenigen von beiden, welcher für eine vorher nach Belieben angenommene primitive Congruenzwurzel $g$ die Congruenz $g^{\frac{1}{3}(p-1)} \equiv \varrho$ $(\mathrm{mod.}\,p_1)$ erfüllt, durch $p_1$, den andern durch $p_2$ bezeichnet, so sind die drei Perioden $\boldsymbol{P}$, $\boldsymbol{P}'$, $\boldsymbol{P}''$ durch die folgenden Gleichungen gegeben:}
\begin{align*}
3\boldsymbol{P} &= -1 + \sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)},\\
3\boldsymbol{P}' &= -1 + \varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)},\\
3\boldsymbol{P}'' &= -1 + \varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)};
\end{align*}
\emph{wo die beiden Cubikwurzeln so zu wählen sind, daß ihr Product reell und der Primzal\Sic{136} $p$ gleich wird.”}

Bezeichnet man durch das Symbol $\left[\frac{k}{p_1}\right]$ diejenige Potenz von $\varrho$, welche $\equiv k^{\frac{1}{3}(p-1)}\;(\mathrm{mod.}\,p_1)$ ist, so hat man $\varrho^{\mathrm{Ind.}\,k} = \left[\frac{k}{p_1}\right]$, und man kann jetzt aus dem Resultate die primitive Cougruenzwurzel\Sic{137} und die Indices vollständig eliminiren und demselben folgende unabhängige Form geben.

„Die reelle Primzahl $p \equiv 1\;(\mathrm{mod.}\,3)$ sei in das Product ihrer beiden primären complexen Primfactoren $p_1$ und $p_2$ zerlegt; man bezeichne durch
\[ \boldsymbol{P},\quad \boldsymbol{P}',\quad \boldsymbol{P}'' \]
die Summe aller derjenigen Wurzeln $e^{\frac{2k\pi i}{p}}$ der Gleichung (3.), für welche respective
\Pg{28:295}%
\[ \left[\frac{k}{p_1}\right] = 1, \quad \left[\frac{k}{p_1}\right] = \varrho^2, \quad \left[\frac{k}{p_1}\right] = \varrho \]
ist: so hat man
\begin{align*}
3\boldsymbol{P} &= -1 + \sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)}, \\
3\boldsymbol{P}' &= -1 + \varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)}, \\
3\boldsymbol{P}'' &= -1 + \varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)};
\end{align*}
wo die beiden Cubikwurzeln $\sqrt[3]{(pp_1)}$ und $\sqrt[3]{(pp_2)}$ so zu wählen sind, daß ihr Product $= p$ wird.”

Wir denken uns $p_1$ immer so bestimmt, daß der Coëfficient von $\varrho$ \emph{positiv,} also der Coëfficient von $\varrho^2$ in $p_2$ ebenfalls \emph{positiv} ist. (Vergl. die Tabelle §.~3.)

\Sec{§.~2.}{§ 2}

Nachdem die Werthe der drei Perioden $\boldsymbol{P}, \boldsymbol{P}', \boldsymbol{P}''$ gefunden sind, können wir die Function $\boldsymbol{X} = \frac{x^p - 1}{x - 1}$ in das Product dreier ganzen Functionen $\xi$, $\eta$, $\zeta$ von $x$ zerfällen, deren Coëfficienten aus $\boldsymbol{P}, \boldsymbol{P}', \boldsymbol{P}''$ \emph{linear} zusammengesetzt sind. Ordnet man diese drei Factoren, statt nach den Potenzen von $x$, vielmehr auf die Weise, daß man alle Glieder zusammenfaßt, welche respective mit $\boldsymbol{P}, \boldsymbol{P}', \boldsymbol{P}''$ multiplicirt sind, so nehmen sie die Form
\[ \xi = \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P} + \boldsymbol{C}\boldsymbol{P}' + \boldsymbol{D}\boldsymbol{P}'' \]
an, wo $\boldsymbol{A}, \boldsymbol{B}, \boldsymbol{C}, \boldsymbol{D}$ ganze Functionen von $x$ mit ganzen reellen Coëfficienten sind, und es folgt aus der von \emph{Gauß} gegebenen Theorie, daß, wenn $\xi$ diesen Werth hat, die Werthe von $\eta$, $\zeta$ sogleich hieraus durch cyclische Permutation von $\boldsymbol{P}, \boldsymbol{P}', \boldsymbol{P}''$ gefunden werden, nämlich:
\begin{align*}
\eta &= \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P}' + \boldsymbol{C}\boldsymbol{P}'' + \boldsymbol{D}\boldsymbol{P}, \\
\zeta &= \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P}'' + \boldsymbol{C}\boldsymbol{P} + \boldsymbol{D}\boldsymbol{P}'.
\end{align*}
Man kann mit Hülfe der identischen Gleichung
\[ 1 + \boldsymbol{P} + \boldsymbol{P}' + \boldsymbol{P}'' = 0 \]
einen beliebigen der vier Coëfficienten herausschaffen. Will man z. B. $\boldsymbol{D}$ eliminiren, so subtrahire man von den obigen Ausdrücken für $\xi$, $\eta$, $\zeta$ den folgenden:
\[ 0 = \boldsymbol{D} + \boldsymbol{D}\boldsymbol{P} + \boldsymbol{D}\boldsymbol{P}' + \boldsymbol{D}\boldsymbol{P}'', \]
und man erhält
\begin{align*}
\xi &= \boldsymbol{A} - \boldsymbol{D} + (\boldsymbol{B} - \boldsymbol{D})\boldsymbol{P} + (\boldsymbol{C} - \boldsymbol{D})\boldsymbol{P}', \\
\eta &= \boldsymbol{A} - \boldsymbol{D} + (\boldsymbol{B} - \boldsymbol{D})\boldsymbol{P}' + (\boldsymbol{C} - \boldsymbol{D})\boldsymbol{P}'', \\
\zeta &= \boldsymbol{A} - \boldsymbol{D} + (\boldsymbol{B} - \boldsymbol{D})\boldsymbol{P}'' + (\boldsymbol{C} - \boldsymbol{D})\boldsymbol{P};
\end{align*}
\Pg{28:296}so daß also $\xi$, $\eta$, $\zeta$ immer auf die Form
\[
\xi = \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P} + \boldsymbol{C}\boldsymbol{P}', \quad \eta = \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P}' + \boldsymbol{C}\boldsymbol{P}''; \quad \zeta = \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P}'' + \boldsymbol{C}\boldsymbol{P} \tag*{(1.)}
\]
gebracht werden können, wo $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ ganze Functionen von $x$ mit ganzen reellen Coëfficienten sind.

Setzt man nun in diese Ausdrücke die Werthe der drei Perioden, wie sie sich oben ergeben haben, nämlich:
\begin{align*}
\boldsymbol{P} &= \frac{1}{3}(-1 + \sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)}), \\
\boldsymbol{P}' &= \frac{1}{3}(-1 + \varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)}), \\
\boldsymbol{P}'' &= \frac{1}{3}(-1 + \varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)}),
\end{align*}
so erhält man
\begin{align*}
3\xi &= 3\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} + \boldsymbol{B}(\sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)}) + \boldsymbol{C}(\varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)}), \\
3\eta &= 3\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} + \boldsymbol{B}(\varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)}) + \boldsymbol{C}(\varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)}), \\
3\zeta &= 3\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} + \boldsymbol{B}(\varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)}) + \boldsymbol{C}(\sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)});
\end{align*}
welches sich auch folgendermaßen schreiben läßt:
\[
\left\{\begin{array}{l}
3\xi = \boldsymbol{U} + \boldsymbol{Y}\sqrt[3]{(pp_1)} + \boldsymbol{Z}\sqrt[3]{(pp_2)}, \\
3\eta = \boldsymbol{U} + \boldsymbol{Y}\varrho\sqrt[3]{(pp_1)} + \boldsymbol{Z}\varrho^2\sqrt[3]{(pp_2)}, \\
3\zeta = \boldsymbol{U} + \boldsymbol{Y}\varrho^2\sqrt[3]{(pp_1)} + \boldsymbol{Z}\varrho\sqrt[3]{(pp_2)}, \\
\quad\boldsymbol{Y} = \boldsymbol{V} + \boldsymbol{W}\varrho, \quad \boldsymbol{Z} = \boldsymbol{V} + \boldsymbol{W}\varrho^2;
\end{array}\right. \tag*{(2.)}
\]
wo $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ drei ganze Functionen von $x$ mit ganzen reellen Coëfficienten sind. Multiplicirt man die drei Ausdrücke $3\xi$, $3\eta$, $3\zeta$ wirklich ineinander, mit Hülfe der Formel
\[
(\lambda + \mu + \nu)(\lambda + \varrho\mu + \varrho^2\nu)(\lambda + \varrho^2\mu + \varrho\nu) = \lambda^3 + \mu^3 + \nu^3 - 3\lambda\mu\nu,
\]
und bemerkt, daß $\sqrt[3]{(pp_1)}\cdot\sqrt[3]{(pp_2)} = p$ ist, so kommt
\[
27\xi\eta\zeta = \boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\,\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z}. \tag*{(3.)}
\]

\Sub{Lehrsatz 2.}

\emph{„Für jede Primzahl} $p$ \emph{von der Form} $3m + 1$ \emph{läßt sich also der Ausdruck}
\[
27(x^{p-1} + x^{p-2} + \EISdots{4} + x + 1)
\]
\emph{auf die Form}
\[
\boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\,\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z},
\]
\emph{bringen, wo} $\boldsymbol{Y} = \boldsymbol{V} + \boldsymbol{W}\varrho$, $\boldsymbol{Z} = \boldsymbol{V} + \boldsymbol{W}\varrho^2$ \emph{ist und} $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ \emph{ganze Functionen von} $x$ \emph{mit ganzen reellen Coëfficienten sind.}”

Ich bemerke noch, daß man immer
\[
\boldsymbol{U} + \boldsymbol{V} + \boldsymbol{W} \equiv 0 \;(\mathrm{mod.}\,3)
\]
hat; denn es ist $\boldsymbol{U} + \boldsymbol{V} + \boldsymbol{W} = 3\boldsymbol{A}$.

\leavevmode \Pg{28:297}\emph{Beispiele}. Für $p = 7$ ist $p_1 = 2 + 3\varrho$, $p_2 = 2 + 3\varrho^2$, $\boldsymbol{U} = 3x^2 + x + 3$, $\boldsymbol{V} = -x$, $\boldsymbol{W} = 0$.

Für $p = 13$ ist $p_1 = -1 + 3\varrho$, $p_2 = -1 + 3\varrho^2$, $\boldsymbol{U} = 3x^4 + x^3 + 5x^2 + x + 3$, $\boldsymbol{V} = -x^3 - x^2 - x$, $\boldsymbol{W} = -x^2$.

Mit Hülfe des Newtonschen Satzes über die Potenzsummen der Wurzeln einer Gleichung kann man durch Anwendung des symbolischen Zeichens $\left[\frac{k}{p_1}\right]$ allgemein die Coëfficienten der drei Polynome $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ durch analytische Formeln ausdrücken. Ein Umstand, auf den ich bei dieser Entwicklung im Vorbeigehn aufmerksam mache, besteht darin, daß die Coëfficienten, wie sie die Formeln liefern, als Brüche erscheinen, ohne daß man sieht, wie die Nenner durch die Zähler aufgehoben werden. Da man aber \emph{a priori} weiß, daß diese Coëfficienten ganze Zahlen sein müssen, so erhält man hieraus eine Reihe merkwürdiger Sätze über die Symbole von der Form $\left[\frac{k}{p_1}\right]$, welche in ihrer Verbindung zu dem cubischen Reciprocitätsgesetze und den Criterien des cubischen Characters der Zahl 3 führen, also die ganze Theorie der cubischen Reste implicite enthalten.

\par\Needspace{10\baselineskip}%
\Sub{Eigenschaften der Ausdrücke von der Form $\varPhi$.}

\Keep\Sec{§.~3.}{§ 3}

Die Ausdrücke von der Form
\[
u^3 + pp_1 y^3 + pp_2 z^3 - 3puyz = \varPhi, \tag*{(1.)}
\]
in welchen wir $y = v + w\varrho$, $z = v + w\varrho^2$ und $u$, $v$, $w$ als reelle ganze Zahlen voraussetzen, und welche unter dieser Annahme nur reelle ganze Zahlen darstellen können, besitzen merkwürdige Eigenschaften. Die Fundamental-Eigenschaft derselben besteht darin, daß je zwei Ausdrücke von dieser Form, mit einander multiplicirt, wieder einen Ausdruck von der nämlichen Form reproduciren. Es seien
\begin{align*}
\varPhi &= u^3 + pp_1 y^3 + pp_2 z^3 - 3puyz,\\
\varPhi' &= u'^3 + pp_1 y'^3 + pp_2 z'^3 - 3pu'y'z'
\end{align*}
zwei Ausdrücke von dieser Form. Um nun das Product $\varPhi\varPhi' = \varPhi''$ zu bilden, schreibe man $\varPhi$ und $\varPhi'$ wie folgt:
\begin{align*}
\varPhi &= (u + y\sqrt[3]{(pp_1)} + z\sqrt[3]{(pp_2)})(u + y\varrho\sqrt[3]{(pp_1)} + z\varrho^2\sqrt[3]{(pp_2)})\\
&\qquad\qquad\qquad\qquad \times (u + y\varrho^2\sqrt[3]{(pp_1)} + z\varrho\sqrt[3]{(pp_2)}),\\
\varPhi' &= (u' + y'\sqrt[3]{(pp_1)} + z'\sqrt[3]{(pp_2)})(\mathrm{etc.})(\mathrm{etc.}),
\end{align*}
\Pg{28:298}und multiplicire je zwei übereinander stehende Factoren wirklich mit einander. Auf diese Weise erhält man offenbar einen Ausdruck, der genau dieselbe Gestalt hat, wie $\varPhi$ und $\varPhi'$, aber mit neuen Variabeln $u''$, $y''$, $z''$, nämlich:
\[ \tag*{(2.)} \left\{\begin{array}{rcl} u'' & = & uu' + pyz' + pzy', \\ y'' & = & uy' + yu' + p_2zz', \\ z'' & = & uz' + zu' + p_1yy', \end{array}\right. \]
und man sieht, daß man, wenn $y = v + w\varrho$, $z = v + w\varrho^2$, $y' = v' + w'\varrho$, $z' = v' + w'\varrho^2$ gesetzt wird, $y'' = v'' + w''\varrho$, $z'' = v'' + w''\varrho^2$ erhält, und daß $u''$, $v''$, $w''$ ebenfalls ganze Zahlen sein werden.

Man kann hieraus sogleich einige interessante Folgerungen ziehen. Wenn die unbestimmte Gleichung
\[ \tag*{(3.)} u^3 + pp_1y^3 + pp_2z^3 - 3puyz = 1, \]
für $y = v + w\varrho$, $z = v + w\varrho^2$, in reellen ganzen Zahlen $u$, $v$, $w$ lösbar ist (mit Ausnahme der evidenten Lösung $u = 1$, $y = z = 0$), so lassen sich, wie bei der bekannten \emph{Pell}schen Gleichung, \emph{aus einer Lösung unendlich viele}, und hier sogar \emph{doppelt} unendlich viele, ableiten. In der That: wenn $u$, $y$, $z$ irgend ein System ist, welches der Gleichung (3.) genügt, so darf man nur
\begin{gather*}
\tag*{(4.)} (u + y\sqrt[3]{(pp_1)} + z\sqrt[3]{(pp_2)})^m (u + y\varrho\sqrt[3]{(pp_1)} + z\varrho^2\sqrt[3]{(pp_2)})^n \\
= \boldsymbol{U} + \boldsymbol{Y}\sqrt[3]{(pp_1)} + \boldsymbol{Z}\sqrt[3]{(pp_2)}
\end{gather*}
setzen, wo $m$ und $n$ irgend welche positive oder negative ganze Zahlen vorstellen, und alle diese Systeme
\[ \boldsymbol{U}, \quad \boldsymbol{Y}, \quad \boldsymbol{Z}, \]
welche den verschiedenen Werthen von $m$ und $n$ entsprechen, werden ebenfalls der Gleichung (3.) Genüge thun.

Wenn $\boldsymbol{M}$ eine ganze Zahl vorstellt, welche durch die Form $\varPhi$ repräsentirt werden kann, und man kennt alle Auflösungen der Gleichung (3.), so lassen sich aus einer Darstellung unendlich viele ableiten. Hat man z. B.
\[ \boldsymbol{M} = \alpha^3 + pp_1\beta^3 + pp_2\gamma^3 - 3p\alpha\beta\gamma, \]
und stellen
\[ \boldsymbol{U}, \quad \boldsymbol{Y}, \quad \boldsymbol{Z} \]
alle Systeme vor, welche der Gleichung (3.) genügen, so setze man
\begin{gather*}
\tag*{(5.)} (\alpha + \beta\sqrt[8]{(pp_1)}\Sic{138} + \gamma\sqrt[3]{(pp_2)})(\boldsymbol{U} + \boldsymbol{Y}\sqrt[3]{(pp_1)} + \boldsymbol{Z}\sqrt[3]{(pp_2)}) \\
= \boldsymbol{A} + \boldsymbol{B}\sqrt[3]{(pp_1)} + \varGamma\sqrt[3]{(pp_2)},
\end{gather*}
und es ist dann ebenfalls
\[ \boldsymbol{M} = \boldsymbol{A}^3 + pp_1\boldsymbol{B}^3 + pp_2\varGamma^3 - 3p\boldsymbol{A}\boldsymbol{B}\varGamma. \]
\Pg{28:299}Zugleich sieht man, daß sich alle Darstellungen, die man auf diese Weise erhält und die wir als eine \emph{Gruppe} von Darstellungen bezeichnen, $\boldsymbol{A}$, $\boldsymbol{B}$, $\varGamma$ in eine derselben $\alpha$, $\beta$, $\gamma$ lineär ausdrücken lassen; man darf zu dem Ende nur die linke Seite der Formel (5.) entwickeln, den reellen Theil dem reellen Theile und die Coëfficienten von resp. $\sqrt[3]{(pp_1)}$, $\sqrt[3]{(pp_2)}$ einander gleich setzen. Bei diesen Rechnungen hat man immer die einfachen Gleichungen
\[ \eta\vartheta = p, \quad \eta^2 = p_1\vartheta, \quad \vartheta^2 = p_2\eta, \quad \eta^3 = pp_1, \quad \vartheta^3 = pp_2, \quad p_1p_2 = p \]
im Auge zu behalten, wo hier, wie im Folgenden, der Kürze halber die häufig vorkommenden Cubikwurzeln $\sqrt[3]{(pp_1)}$, $\sqrt[3]{(pp_2)}$ resp. durch $\eta$, $\vartheta$ bezeichnet werden.

Wenn die beiden ganzen Zahlen $\boldsymbol{M}$ und $\boldsymbol{M}'$ durch die Form $\varPhi$ darstellbar sind, so ist ihr Product $\boldsymbol{M}\boldsymbol{M}'$ ebenfalls durch $\varPhi$ darstellbar. Bedeuten überhaupt $\boldsymbol{M}$, $\boldsymbol{M}'$, $\boldsymbol{M}''$, etc. eine Reihe von ganzen, durch die Form $\varPhi$ darstellbaren Zahlen, so giebt es in dem Ausdrucke
\[ \boldsymbol{M}^m \boldsymbol{M}'^{m'} \boldsymbol{M}''^{m''} \EISdots{4}, \]
in welchem die Exponenten die Null und alle positiven ganzen Zahlen vorstellen, unendlich viele ganze Zahlen, welche durch die Form $\varPhi$ dargestellt werden können.

Dies ist ungefähr Alles, was sich bei der Erforschung der Eigenschaften der Formen $\varPhi$ gewissermaßen an der Oberfläche darbietet. Indem wir uns nun zu schwierigeren und tiefer liegenden Untersuchungen wenden, beginnen wir mit derjenigen über die Natur der Theiler der durch die Form $\varPhi$ darstellbaren Zahlen.

Es heiße eine ganze Zahl $q$ \emph{Theiler der Form}
\[ \varPhi = u^3 + pp_1(v + w\varrho)^3 + pp_2(v + w\varrho^2)^3 - 3pu(v + w\varrho)(v + w\varrho^2), \]
wenn eine Zahl $\boldsymbol{M}$ existirt, in die $q$ aufgeht und welche durch die Form $\varPhi$ darstellbar ist, ohne daß die Variabeln $u$, $v$, $w$ einen gemeinschaftlichen Theiler hätten; diese letztere Bedingung ist darum nothwendig, weil sonst das Characteristische der Theiler verloren ginge und jede Zahl Theiler der Form $\varPhi$ sein könnte. Im entgegengesetzten Falle, d. h. wenn keine solche Zahl $\boldsymbol{M}$ existirt, die durch $\varPhi$ in relativen Primzahlen darstellbar und $\equiv 0 \;(\mathrm{mod.}\,q)$ ist, heiße $q$ \emph{Nichttheiler} der Form $\varPhi$.

Wenn eine ganze Zahl Theiler der Form $\varPhi$ ist, so ist, wie man sogleich sieht, jeder ihrer Primfactoren ebenfalls ein Theiler der Form $\varPhi$. Wir wollen also zuerst alle Primzahlen aufsuchen, welche Theiler dieser Form sein können.

\leavevmode \Pg{28:300}Es sei $q$ eine reelle positive Primzahl, für welche $\varPhi \equiv 0 \;(\mathrm{mod.}\,q)$ ist, während $u$, $v$, $w$ relative Primzahlen, d. h. nicht alle drei durch ein und dieselbe Zahl theilbar sind; wir setzen $q$ von 3 und von $p$ verschieden voraus, weil $q = 3$, $q = p$ immer Theiler von $\varPhi$ sind. Sehen wir nun, welche Folgerungen sich aus einer solchen Annahme ziehen lassen. Setzt man $v + w\varrho = y$, $v + w\varrho^2 = z$, so können auch $u$, $y$, $z$ keinen gemeinschaftlichen Factor haben; außer vielleicht den Factor $1 - \varrho$: diese letzteren Variabeln können also nicht alle drei mit $q$ denselben gemeinschaftlichen Theiler haben; aber auch nicht zwei von ihnen, weil sonst vermittelst der Congruenz $\varPhi \equiv 0 \;(\mathrm{mod.}\,q)$ Dasselbe auch für den dritten gelten würde. Es sei $\delta$ entweder $= q$, wenn $q$ von der Form $3n + 2$, oder $\delta$ gleich einem der beiden complexen Primfactoren $q_1$ von $q$, wenn $q = 3n + 1$ ist. Es sind nun zwei Fälle denkbar: entweder ist eine der drei Variabeln $u$, $y$, $z$ durch $\delta$ theilbar, oder sie sind alle drei \emph{nicht} durch $\delta$ theilbar. Es sei $u$ durch $\delta$ theilbar; dann sind $y$ und $z$ nicht durch $\delta$ theilbar, und man kann statt $\varPhi \equiv 0 \;(\mathrm{mod.}\,\delta)$ einfacher $pp_1 y^3 + pp_2 z^3 \equiv 0 \;(\mathrm{mod.}\,\delta)$ schreiben. Dies giebt
\begin{gather*}
\left[\frac{pp_1 y^3}{\delta}\right] = \left[\frac{-pp_2 z^3}{\delta}\right], \qquad \left[\frac{pp_1}{\delta}\right] = \left[\frac{pp_2}{\delta}\right],\\
\left[\frac{pp_1}{\delta}\right]^2 = \left[\frac{p^3}{\delta}\right] = 1, \quad \left[\frac{pp_2}{\delta}\right]^2 = \left[\frac{p^3}{\delta}\right] = 1, \quad \text{folglich} \quad \left[\frac{pp_1}{\delta}\right] = \left[\frac{pp_2}{\delta}\right] = 1.
\end{gather*}
Dasselbe Resultat erhält man, wenn $y$ oder $z$ durch $\delta$ theilbar ist; denn in diesem Falle hat man entweder $u^3 + pp_2 z^3 \equiv 0$, oder $u^3 + pp_1 y^3 \equiv 0 \;(\mathrm{mod.}\,\delta)$, folglich resp. $\left[\frac{pp_2}{\delta}\right] = 1$ oder $\left[\frac{pp_1}{\delta}\right] = 1$; und von diesen beiden letztern Gleichungen ist jede eine Folge der andern.

Es bleibt der Fall zu betrachten, wenn $u$, $y$, $z$ alle drei nicht durch $\delta$ theilbar sind. In diesem Falle setze man
\[ \varPhi' = u'^3 + pp_1 y'^3 + pp_2 z'^3 - 3pu'y'z', \]
und suche die \emph{complexen} ganzen Zahlen $u'$, $y'$, $z'$ so zu bestimmen, daß das Product
\[ \varPhi\varPhi' = \mathfrak{u}^3 + pp_1 \mathfrak{y}^3 + pp_2 \mathfrak{z}^3 - 3p\,\mathfrak{u}\mathfrak{y}\mathfrak{z} \]
die einfachste Gestalt annimmt. Die Werthe von $\mathfrak{u}$, $\mathfrak{y}$, $\mathfrak{z}$ sind
\[ \mathfrak{u} = uu' + pyz' + pzy', \quad \mathfrak{y} = uy' + yu' + p_2 zz', \quad \mathfrak{z} = uz' + zu' + p_1 yy'. \]
Es lassen sich nun zwei Wege einschlagen, indem man entweder $\mathfrak{z} = 0$ oder $\mathfrak{y} = 0$ setzt: welcher von beiden in jedem Falle vorzuziehen sei, wird sogleich die Rechnung zeigen. Setzt man $\mathfrak{z} = 0$, so hat man die beiden Gleichungen
\[ uy' + yu' = -p_2 zz' + \mathfrak{y}, \qquad p_1 yy' + zu' = -uz', \]
\Pg{28:301}welche, nach $y'$ und $u'$ aufgelöset,
\begin{gather*}
(uz - p_1y^2)y' = (uy - p_2z^2)z' + z\mathfrak{y} \quad \mathrm{und} \\
(uz - p_1y^2)u' = (pyz - u^2)z' - p_1y\mathfrak{y}
\end{gather*}
geben. Ist nun die Determinante $uz - p_1y^2$ nicht durch $\delta$ theilbar, so setze man $z' = \mathfrak{y} = uz - p_1y^2$, und man wird für $y'$ und $u'$ \emph{ganze} Werthe aus obigen Gleichungen erhalten, und $\mathfrak{y}$ wird nicht durch $\delta$ theilbar sein; man kann also dann $\varPhi'$ so bestimmen, daß $\mathfrak{z} = 0$ und $\mathfrak{y}$ nicht durch $\delta$ theilbar sind; da aber $\varPhi\varPhi' \equiv 0\;(\mathrm{mod.}\,\delta)$ ist, so hat man $\mathfrak{u}^3 + pp_1\mathfrak{y}^3 \equiv 0\;(\mathrm{mod.}\,\delta)$, folglich $\left[\frac{pp_1}{\delta}\right] = 1$.

Ist aber $uz - p_1y^2$ durch $\delta$ theilbar, so muß man auf dieses System von Gleichungen ganz verzichten und muß $\mathfrak{y} = 0$ setzen; diese Annahme liefert
\[ (uy - p_2z^2)z' = (uz - p_1y^2)y' + y\mathfrak{z}, \quad (uy - p_2z^2)u' = (pyz - u^2)y' - p_2z\mathfrak{z}. \]
Ist nun $uy - p_2z^2$ nicht durch $\delta$ theilbar, so darf man nur $y' = \mathfrak{z} = uy - p_2z^2$ setzen, und man wird $z'$, $u'$ in ganzen Zahlen, $\mathfrak{z}$ \emph{nicht} durch $\delta$ theilbar, und $\mathfrak{u}^3 + pp_2\mathfrak{z}^3 \equiv 0\;(\mathrm{mod.}\,\delta)$ erhalten; letztere Congruenz liefert folglich $\left[\frac{pp_2}{\delta}\right] = 1$.

Wenn aber zu gleicher Zeit die beiden Congruenzen
\[ uz - p_1y^2 \equiv 0, \qquad uy - p_2z^2 \equiv 0\;(\mathrm{mod.}\,\delta) \]
Statt finden, so führt gerade die Verbindung dieser beiden Congruenzen zu derjenigen Folgerung, welche dieselben auf anderem Wege zu ziehen nicht erlauben. In der That: multiplicirt man die erste mit $2py$, die zweite mit $pz$ und addirt, so erhält man
\[ 3puyz - pp_1y^3 - pp_2z^3 - pp_1y^3 \equiv 0\;(\mathrm{mod.}\,\delta), \quad \mathrm{oder} \quad u^3 - pp_1y^3 - \varPhi \equiv 0; \]
aber $\varPhi \equiv 0\;(\mathrm{mod.}\,\delta)$, folglich $u^3 \equiv pp_1y^3\;(\mathrm{mod.}\,\delta)$; und da nun $y$ nicht durch $\delta$ theilbar ist, so folgt $\left[\frac{pp_1}{\delta}\right] = 1$.

Man sieht also, daß in allen Fällen die beiden Gleichungen
\[ \left[\frac{pp_1}{\delta}\right] = 1, \quad \left[\frac{pp_2}{\delta}\right] = 1, \tag*{(6.)} \]
von denen jede eine unmittelbare Folge der andern ist, die nothwendige Bedingung enthalten, damit $q$ ein Theiler von $\varPhi$ sei. Ich behaupte, daß diese Bedingung auch hinreichend ist. In der That, wenn die beiden Gleichungen (6.) erfüllt sind, so giebt es zwei reelle ganze Zahlen $\alpha$ und $\beta$ von der Art, daß $\alpha + \beta\varrho^2$ zu $p$ relative Primzahl ist und daß $(\alpha + \beta\varrho^2)^3 \equiv pp_1\;(\mathrm{mod.}\,\delta)$, oder daß
\[ (\alpha + \beta\varrho^2 - \eta)(\alpha + \beta\varrho^2 - \varrho\eta)(\alpha + \beta\varrho^2 - \varrho^2\eta) \]
durch $\delta$ theilbar ist; die Norm dieses Ausdrucks wird also durch $q$ theilbar \Pg{28:302}sein. Die Norm des ersten Factors ist $= (\alpha + \beta\varrho^2 - \eta)(\alpha + \beta\varrho - \vartheta) = \alpha^2 - \alpha\beta + \beta^2 - p\Sic{139} - (\alpha + \beta\varrho)\eta - (\alpha + \beta\varrho^2)\vartheta$, und die Normen der beiden andern Factoren werden hieraus erhalten, wenn man statt $\eta$, $\vartheta$ resp. $\varrho\eta$, $\varrho^2\vartheta$; $\varrho^2\eta$, $\varrho\vartheta$ schreibt. Das Product dieser drei Normen, d. h. die Norm des ganzen obigen Ausdrucks, erscheint also in der Form $\varPhi$, und $\varPhi$ ist somit durch $q$ theilbar. Es bleibt noch zu zeigen, daß die Variabeln $u = \alpha^2 - \alpha\beta + \beta^2 - p\Sic{140}$, $v = -\alpha$, $w = -\beta$ keinen gemeinschaftlichen Theiler haben: ein solcher gemeinschaftlicher Theiler müßte auch $p$ theilen, also auch $\alpha + \beta\varrho^2$ und $p$; was gegen die Annahme ist.

Wir kommen jetzt zu der Umformung der Gleichungen (6.) mit Hülfe des Reciprocitätsgesetzes für die cubischen Reste, welches wir im 27ten Bande dieses Journals (Seite 289) bewiesen haben. Wenn zuerst $q = 3n + 2$ und $\delta = q$ ist, so hat man $\left[\frac{pp_1}{q}\right] = \left[\frac{q}{p_1}\right]$ (Vergl. a. a. O. Seite 305). Wenn zweitens $q = 3n + 1 = q_1 q_2$ und $\delta = q_1$ ist, so hat man $\left[\frac{pp_2}{q_1}\right] = \left[\frac{q}{p_1}\right]$ (a. a. O. Seite 307 ($\alpha$.)). In allen Fällen lassen sich also die Bedingungen (6.) durch die folgende ersetzen:
\[ \left[\frac{q}{p_1}\right] = 1. \tag*{(7.)} \]
Wenn die Bedingung (7.) erfüllt ist, so ist $q$ cubischer Rest zu $p_1$, d. h. es existirt ein Cubus $\lambda^3$ (welcher immer reell angenommen werden darf), der $\equiv q \;(\mathrm{mod.}\,p_1)$ ist. Der \emph{reelle} Ausdruck $\lambda^3 - q$ kann aber nicht anders durch $p_1$ theilbar sein, als wenn derselbe auch durch $p$ theilbar ist: folglich ist $q$ cubischer Rest zu $p$. Folgendes ist also das Resultat der Untersuchung:

\Sub{Lehrsatz 3.}

„\emph{Alle Primzahlen $q$, welche zu $p$ cubische Reste sind} (in der reellen Theorie), \emph{und nur diese, können Theiler der Form $\varPhi$ sein; die nichtcubischen Reste sind die Nichttheiler.}”

Wenn also irgend eine zusammengesetzte Zahl $\boldsymbol{M}$, welche relative Primzahl zu $3p$ ist, Theiler der Form $\varPhi$ ist, so müssen nothwendig ihre sämmtlichen Primfactoren cubische Reste zu $p$ sein. Es ist leicht, mit Hülfe der bis jetzt benutzten Principien zu beweisen, daß diese Bedingung auch hinreichend ist, und daß die Formel
\[ q^{\alpha} q'^{\beta} q''^{\gamma} \EISdots{4} \]
in der That alle Theiler der Form $\varPhi$ darstellt (die zu $3p$ relative Primzahlen sind), wenn $q$, $q'$, $q''$, \EISdots{4} alle möglichen Primzahlen vorstellen, welche \Pg{28:303}cubische Reste zu $p$ sind; was jedoch der Kürze halber dem Leser überlassen bleibt.

Das eben ausgesprochene Resultat enthält die wichtige Wahrheit, daß, ebenso wie bei den quadratischen Formen $x^2 \pm py^2$, auch alle Primtheiler der Form $\varPhi$ in einer bestimmten Anzahl, nämlich $\frac{1}{3}(p - 1)$, \emph{linearer Formen} enthalten sind. Nach Anleitung unseres Satzes haben wir nachstehende kleine Tabelle für die Primtheiler der Formen $\varPhi$ construirt.

\Heading{Primtheiler der Form dritten Grades $u^3 + pp_1y^3 + pp_2z^3 - 3puyz = \varPhi$,\\ wo $y = v + w\varrho$, $z = v + w\varrho^2$ ist und $u$, $v$, $w$ reelle ganze Zahlen sind.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|r|l}
$p =$ & \multicolumn{1}{c|}{$p_1 =$} & \multicolumn{1}{c|}{$p_2 =$} & \multicolumn{1}{c}{Formen der Primtheiler von $\varPhi$.} \\
\hline
7 & $2 + 3\varrho$ & $2 + 3\varrho^2$ & $7n \pm 1$. \\
13 & $-1 + 3\varrho$ & $-1 + 3\varrho^2$ & $13n \pm 1$, $\pm 5$. \\
19 & $5 + 3\varrho$ & $5 + 3\varrho^2$ & $19n \pm 1$, $\pm 7$, $\pm 8$. \\
31 & $5 + 6\varrho$ & $5 + 6\varrho^2$ & $31n \pm 1$, $\pm 2$, $\pm 4$, $\pm 8$, $\Sic{141}15$. \\
37 & $-4 + 3\varrho$ & $-4 + 3\varrho^2$ & $37n \pm 1$, $\pm 6$, $\pm 8$, $\pm 10$, $\pm 11$, $\pm 14$. \\
43 & $-1 + 6\varrho$ & $-1 + 6\varrho^2$ & $43n \pm 1$, $\pm 2$, $\pm 4$, $\pm 8$, $\pm 11$, $\pm 16$, $\pm 21$. \\
61 & $5 + 9\varrho$ & $5 + 9\varrho^2$ & $61n \pm 1$, $\pm 3$, $\pm 8$, $\pm 9$, $\pm 11$, $\pm 20$, $\pm 23$, $\pm 24$, \\
 & & & \quad $\pm 27$, $\pm 28$. \\
67 & $2 + 9\varrho$ & $2 + 9\varrho^2$ & $67n \pm 1$, $\pm 3$, $\pm 5$, $\pm 8$, $\pm 9$, $\pm 14$, $\pm 15$, $\pm 22$, \\
 & & & \quad $\pm 24$, $\pm 25$, $\pm 27$. \\
73 & $8 + 9\varrho$ & $8 + 9\varrho^2$ & $73n \pm 1$, $\pm 3$, $\pm 7$, $\pm 8$, $\pm 9$, $\pm 10$, $\pm 17$, $\pm 21$, \\
 & & & \quad $\pm 22$, $\pm 24$, $\pm 27$, $\pm 30$. \\
79 & $-7 + 3\varrho$ & $-7 + 3\varrho^2$ & $79n \pm 1$, $\pm 8$, $\pm 10$, $\pm 12$, $\pm 14$, $\pm 15$, $\pm 17$, $\pm 18$, \\
 & & & \quad $\pm 21$, $\pm 22$, $\pm 27$, $\pm 33$, $\pm 38$. \\
97 & $11 + 3\varrho$ & $11 + 3\varrho^2$ & $97n \pm 1$, $\pm 8$, $\pm 12$, $\pm 18$, $\pm 19$, $\pm 20$, $\pm 22$, $\pm 27$, \\
 & & & \quad $\pm 28$, $\pm 30$, $\pm 33$, $\pm 34$, $\pm 42$, $\pm 45$, $\pm 46$, $\pm 47$. \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\par\Needspace{10\baselineskip}%
\Sec{§.~4.}{§ 4}

\Keep\Sub{Theorie der Gleichung $\varPhi = 1$.}

Da die Theorie der unbestimmten Gleichung $\varPhi = 1$ für das Folgende von großer Wichtigkeit ist, und da sich dieselbe unmittelbar an das im §.~2. Gesagte anschließt, so wollen wir in diesem Paragraphen zuerst zeigen, daß diese Gleichung immer ganze Lösungen $u$, $v$, $w$ hat, für welche die drei lineären Factoren von $\varPhi$ irrational sind, und sodann das gemeinsame Band aufsuchen, welches alle ihre unendlich vielen Lösungen verknüpft.

\leavevmode \Pg{28:304}I. Zunächst werde bemerkt, daß, wenn man der Kürze halber
\begin{gather*}
u + (v + w\varrho)\eta + (v + w\varrho^2)\vartheta = \psi(u, v, w), \\
u + (v + w\varrho)\varrho\eta + (v + w\varrho^2)\varrho^2\vartheta = \psi'(u, v, w), \\
u + (v + w\varrho)\varrho^2\eta + (v + w\varrho^2)\varrho\vartheta = \psi''(u, v, w)
\end{gather*}
setzt, zwei Ausdrücke wie $\psi(u, v, w)$, $\psi(u', v', w')$, in denen die Variabeln als \emph{ganze} oder auch nur als \emph{rationale} Zahlen vorausgesetzt werden, nur dann einander gleich sein können, wenn $u = u'$, $v = v'$, $w = w'$ ist. Um dies zu beweisen, haben wir zu zeigen, daß aus der Annahme $\psi(u, v, w) = 0$ nothwendig $u = v = w = 0$ folgt. Wäre dies letztere nicht der Fall, so würden die beiden algebraischen Gleichungen nach $\eta$
\[
u + (v + w\varrho)\eta + \frac{v + w\varrho^2}{p_1}\eta^2 = 0 \qquad \mathrm{und} \qquad \eta^3 - pp_1 = 0,
\]
mit rationalen complexen Coëfficienten, eine gemeinschaftliche Wurzel $\eta = \sqrt[3]{(pp_1)}$ haben. Daraus würde vermittelst der Operation des größten gemeinschaftlichen Theilers weiter folgen, daß $\sqrt[3]{(pp_1)}$ einer rationalen complexen Zahl gleich sein müßte: also müßte $pp_1$ ein rationaler Cubus, folglich als ganze Zahl ein ganzer (complexer) Cubus sein; was ungereimt ist, da in $pp_1 = p_1^2 p_2$ nicht die Exponenten der complexen Primfactoren durch 3 theilbar sind. Aus der Annahme $\psi(u, v, w) = \psi(u', v', w')$ folgt aber $\psi(u - u', v - v', w - w') = 0$, folglich $u - u' = 0$, $v - v' = 0$, $w - w' = 0$; was zu beweisen war. Natürlich gilt derselbe Satz auch in Beziehung auf die beiden andern lineären Ausdrücke $\psi'$ und $\psi''$. Übrigens lassen sich $\psi'$ und $\psi''$ immer auf die Form $\psi$ bringen; denn es ist, wie man sieht,
\begin{align*}
\psi'(u, v, w) &= \psi(u, -w, v - w), \\
\psi''(u, v, w) &= \psi(u, w - v, -v).
\end{align*}
Da diese letztere Umformung so einfach ist, so wird sie später immer stillschweigend vorausgesetzt werden. Wenn also der Werth von $\psi$ gegeben ist, so sind dadurch die \emph{rationalen} Zahlen $u, v, w$ vollkommen bestimmt, und durch $\psi$ sind auch $\psi'$, $\psi''$ vollkommen mitgegeben; vorausgesetzt, daß einem solchen Werthe von $\psi$ in der That rationale Werthe von $u, v, w$ entsprechen: denn daß man dem Ausdrucke $\psi$ unendlich viele Werthe ertheilen kann, für welche $u, v, w$ auf keine Weise rational bestimmt werden können, leidet keinen Zweifel. Es folgt auch hieraus, daß $\psi$ nur dann einen \emph{rationalen} Werth erhalten kann, wenn $v$ und $w$ verschwinden; und dieser rationale Werth ist dann immer $= u$. In Beziehung auf die Gleichung $\varPhi = 1$ ist folglich $u = 1$, $v = 0$, $w = 0$ die einzige Lösung, für welche $\psi$ einen rationalen Werth erhält; für alle übrigen \Pg{28:305}Lösungen, so viele es deren auch geben mag, sind $\psi$, $\psi'$, $\psi''$ alle drei irrational, und $v$, $w$ können nicht beide zugleich verschwinden. Es ist gut, hier sogleich zu bemerken, daß für reelle Werthe $u$, $v$, $w$ die drei lineären Factoren $\psi$, $\psi'$, $\psi''$ von $\varPhi$ immer reelle Werthe annehmen, und daß, wenn die Gleichung $\varPhi = 1$ erfüllt wird, nur entweder alle drei positiv, oder einer positiv, die beiden andern negativ sein können.

II. Wir haben in §.~2. gesehen, daß sich die ganze Function $27\frac{x^p - 1}{x - 1}$ auf die Form
\begin{align*}
\tag*{(1.)} & 27(x^{p-1} + x^{p-2} + \EISdots{4} + x + 1) \\
& = \boldsymbol{U}^3 + pp_1(\boldsymbol{V} + \boldsymbol{W}\varrho)^3 + pp_2(\boldsymbol{V} + \boldsymbol{W}\varrho^2)^3 - 3p\boldsymbol{U}(\boldsymbol{V} + \boldsymbol{W}\varrho)(\boldsymbol{V} + \boldsymbol{W}\varrho^2) \\
& = \psi(\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W})\psi'(\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W})\psi''(\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W})
\end{align*}
bringen läßt, wo $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ ganze Functionen von $x$ mit ganzen reellen Coëfficienten sind. Substituirt man in der Gleichung (1.) $x = 1$, so erhält man links $27p$; die Polynome $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ gehen in reelle ganze Zahlen über, die wir resp. durch $\boldsymbol{U}_1$, $\boldsymbol{V}_1$, $\boldsymbol{W}_1$ bezeichnen, und man erhält
\[ \tag*{(2.)} 27p = \psi_1\psi'_1\psi''_1; \]
wo der Kürze wegen $\psi_1$ u. s. w. statt $\psi(\boldsymbol{U}_1, \boldsymbol{V}_1, \boldsymbol{W}_1)$ u. s. w. gesetzt ist. Der Ausdruck $\psi_1$ ist nothwendig \emph{irrational:} denn wäre $\psi_1$ rational, so hätte man nach dem in der vorigen Nummer Bewiesenen $\psi_1 = \boldsymbol{U}_1$ und auch $\psi'_1 = \psi''_1 = \boldsymbol{U}_1$, folglich $27p = \boldsymbol{U}_1^3$; was ungereimt ist, da $p$ eine Primzahl, folglich $27p$ keinem Cubus gleich sein kann. Die ganze Zahl $\boldsymbol{U}_1$ ist nothwendig durch $p$ theilbar, wie man aus der Gleichung
\[ 27p = \boldsymbol{U}_1^3 + pp_1\boldsymbol{Y}_1^3 + pp_2\boldsymbol{Z}_1^3 - 3p\boldsymbol{U}_1\boldsymbol{Y}_1\boldsymbol{Z}_1 \]
ersieht, wo $\boldsymbol{Y}_1 = \boldsymbol{V}_1 + \boldsymbol{W}_1\varrho$, $\boldsymbol{Z}_1 = \boldsymbol{V}_1 + \boldsymbol{W}_1\varrho^2$ gesetzt ist. Dividirt man daher jeden der drei Factoren $\psi_1$, $\psi'_1$, $\psi''_1$ durch $\sqrt[3]{p}$, so erhält man die Zahl 27 durch eine cubische Form dargestellt, welche sich in das Product aus drei lineären Factoren zerfällen läßt, von denen der erste folgender ist:
\[ \boldsymbol{T}_1\sqrt[3]{p^2} + \boldsymbol{Y}_1\sqrt[3]{p_1} + \boldsymbol{Z}_1\sqrt[3]{p_2}, \]
wo $\boldsymbol{U}_1 = p\boldsymbol{T}_1$; während die andern beiden hieraus hervorgehen, wenn man statt der beiden Cubikwurzeln $\sqrt[3]{p_1}$, $\sqrt[3]{p_2}$ ihre übrigen Werthe setzt, immer mit der Beschränkung, daß das Product beider reell sein muß. Erhebt man den eben geschriebenen Ausdruck zum \emph{Cubus,} so erhält man einen Ausdruck von der Form
\[ 3\psi(u, v, w), \]
\Pg{28:306}wo
\begin{align*}
u &= \tfrac{1}{3}(p^2\boldsymbol{T}_1^3 + p_1\boldsymbol{Y}_1^3 + p_2\boldsymbol{Z}_1^3 + 6p\,\boldsymbol{T}_1\boldsymbol{Y}_1\boldsymbol{Z}_1),\\
v + w\varrho = y &= p\,\boldsymbol{T}_1^2\boldsymbol{Y}_1 + p_2\boldsymbol{T}_1\boldsymbol{Z}_1^2 + \boldsymbol{Y}_1^2\boldsymbol{Z}_1,\\
v + w\varrho^2 = z &= p\,\boldsymbol{T}_1^2\boldsymbol{Z}_1 + p_1\boldsymbol{T}_1\boldsymbol{Y}_1^2 + \boldsymbol{Y}_1\boldsymbol{Z}_1^2
\end{align*}
gesetzt ist; erhebt man auf dieselbe Weise die beiden andern linearen Factoren zum Cubus, so erhält man $3\psi'(u, v, w)$, $3\psi''(u, v, w)$. Daß $u$ eine ganze Zahl ist, ergiebt sich daraus, daß $p^2\boldsymbol{T}_1^3 + p_1\boldsymbol{Y}_1^3 + p_2\boldsymbol{Z}_1^3 - 3\boldsymbol{T}_1\boldsymbol{Y}_1\boldsymbol{Z}_1 = 27$, folglich $u = \frac{1}{3}(27 + (3 + 6p)\boldsymbol{T}_1\boldsymbol{Y}_1\boldsymbol{Z}_1)$ ist. Ich behaupte jetzt, daß $u$, $v$ und $w$ durch 3 theilbar sind. Um dies zuerst für $v$ und $w$ zu beweisen, oder, was dasselbe ist, für $y$ und $z$, bemerke man zunächst, daß aus den Congruenzen $p^2\boldsymbol{T}_1^3 + p_1\boldsymbol{Y}_1^3 + p_2\boldsymbol{Z}_1^3 \equiv 0 \;(\mathrm{mod.}\,3)$, $p \equiv 1$, $p_1 \equiv p_2 \equiv -1$, $\boldsymbol{T}_1^3 \equiv \boldsymbol{T}_1$, $\boldsymbol{Y}_1^3 \equiv \boldsymbol{Z}_1^3 \equiv \boldsymbol{V}_1 + \boldsymbol{W}_1 \;(\mathrm{mod.}\,3)$ die folgende sich ergiebt: $\boldsymbol{T}_1 - 2\boldsymbol{V}_1 - 2\boldsymbol{W}_1 \equiv 0 \;(\mathrm{mod.}\,3)$, oder $\boldsymbol{T}_1 + \boldsymbol{V}_1 + \boldsymbol{W}_1 \equiv 0 \;(\mathrm{mod.}\,3)$, oder, wie hieraus sogleich folgt, wegen $\boldsymbol{Y}_1 + \boldsymbol{Z}_1 = 2\boldsymbol{V}_1 - \boldsymbol{W}_1$, $\boldsymbol{T}_1 \equiv \boldsymbol{Y}_1 + \boldsymbol{Z}_1 \;(\mathrm{mod.}\,3)$; von der andern Seite erhält man aus den obigen Ausdrückeu\Sic{142} für $y$ und $z$
\[
y \equiv \boldsymbol{T}_1^2\boldsymbol{Y}_1 - \boldsymbol{T}_1\boldsymbol{Z}_1^2 + \boldsymbol{Y}_1^2\boldsymbol{Z}_1, \qquad z \equiv \boldsymbol{T}_1^2\boldsymbol{Z}_1 - \boldsymbol{T}_1\boldsymbol{Y}_1^2 + \boldsymbol{Y}_1\boldsymbol{Z}_1^2 \;(\mathrm{mod.}\,3).
\]
Substituirt man nun in diesen Ausdrücken für $\boldsymbol{T}_1$, $\boldsymbol{T}_1 \equiv \boldsymbol{Y}_1 + \boldsymbol{Z}_1 \;(\mathrm{mod.}\,3)$, so erhält man die folgenden:
\[
\boldsymbol{Y}_1^3 + 3\boldsymbol{Y}_1^2\boldsymbol{Z}_1 - \boldsymbol{Z}_1^3, \qquad \boldsymbol{Z}_1^3 + 3\boldsymbol{Y}_1\boldsymbol{Z}_1^2 - \boldsymbol{Y}_1^3.
\]
Da nun $\boldsymbol{Y}_1^3 \equiv \boldsymbol{Z}_1^3 \;(\mathrm{mod.}\,3)$ ist, so sieht man, daß in der That $y$ und $z$, also auch $v$ und $w$, durch 3 theilbar sind. Um dasselbe für $u$ nachzuweisen, bemerke man, daß
\[
u^3 = 27^2 - pp_1y^3 - pp_2z^3 + 3upyz
\]
ist; alle Glieder auf der rechten Seite sind hier durch 27 theilbar, folglich ist auch $u^3$ durch 27, mithin $u$ durch 3 theilbar. Es sind also $\frac{1}{3}u$, $\frac{1}{3}v$, $\frac{1}{3}w$ ganze Zahlen und geben eine Lösung der Gleichung $\varPhi = 27$. Um nicht zu viel neue Buchstaben einzuführen, seien diese drei ganzen Zahlen wiederum bloß durch $u$, $v$, $w$ bezeichnet.

Wir wollen jetzt zeigen, wie man durch Cubirung aus dieser Lösung eine neue Lösung der Gleichung $\varPhi = 27$ ableiten kann. Erhebt man den Ausdruck $\psi(u, v, w)$ zum Cubus, so erhält man wiederum einen Ausdruck von der Form $\psi$, für welchen $\psi\psi'\psi'' = 27^3$ ist; ich behaupte, daß die neuen Variabeln alle drei durch 9 theilbar sind, so daß man durch $9\pdot 9\pdot 9 = 27^2$ dividiren kann und in der That eine neue Lösung der Gleichung $\varPhi = 27$ erhält. Nachdem diese Behauptung bewiesen ist, erhellet, daß man auf diese Weise fortfahren und immer aufs Neue aus jeder bereits gefundenen Lösung \Pg{28:307}durch Cubirung eine neue, also unendlich viele Lösungen der Gleichung $\varPhi = 27$ ableiten kann. Die Werthe der neuen Variabeln sind in den Formeln
\begin{align*}
u' &= u^3 + pp_1y^3 + pp_2z^3 + 6puyz = 27 + 9puyz,\\
y' &= v' + w'\varrho = 3(u^2y + p_2uz^2 + py^2z),\\
z' &= v' + w'\varrho^2 = 3(u^2z + p_1uy^2 + pyz^2)
\end{align*}
enthalten. In Bezug auf $u'$ ist also nichts zu beweisen, und von $y'$ und $z'$ sieht man wenigstens, daß sie den Factor 3 enthalten. Es bleibt noch zu zeigen, daß $\frac{1}{3}y' \equiv \frac{1}{3}z' \equiv 0 \;(\mathrm{mod.}\,3)$ ist. Hiervon überzeugt man sich aber sogleich, wenn man die Congruenzen $p \equiv 1$, $p_1 \equiv p_2 \equiv -1 \;(\mathrm{mod.}\,3)$, $u^3 \equiv u$, $y^3 \equiv z^3 \equiv v + w \;(\mathrm{mod.}\,3)$ und die aus ihrer Verbindung mit der Gleichung $\varPhi = 27$ folgende Congruenz $u \equiv y + z \;(\mathrm{mod.}\,3)$ zu Hülfe nimmt und dieselben in den Formeln für $\frac{1}{3}y'$ und $\frac{1}{3}z'$ substituirt; die obige Behauptung ist also außer Zweifel gestellt. Die zuletzt angedeutete Rechnung ist übrigens der schon oben ausgeführten ganz ähnlich, und eine Wiederholung daher überflüssig.

Alle Lösungen der Gleichung $\varPhi = 27$, welche man auf diese Weise durch fortgesetzte Cubirung eine aus der andern ableiten kann, sind in der Formel
\[
u + y\eta + z\vartheta = 3\left(\frac{\boldsymbol{U}_1 + \boldsymbol{Y}_1\eta + \boldsymbol{Z}_1\vartheta}{3\sqrt[3]{p}}\right)^{3^n} \tag*{(3.)}
\]
enthalten, wo $\boldsymbol{U}_1$, $\boldsymbol{Y}_1$, $\boldsymbol{Z}_1$ dieselbe Bedeutung haben wie oben; nämlich die Werthe der Polynome $\boldsymbol{U}$, $\boldsymbol{Y}$, $\boldsymbol{Z}$ aus §.~2. für $x = 1$, während $n$, der Exponent vom Exponenten 3, alle ganzen positiven Werthe durchläuft. Diese Formel liefert, wie aus dem Bewiesenen erhellet, immer ganze Werthe für $u$, $y = v + w\varrho$, $z = v + w\varrho^2$, also auch für $v$ und $w$. Natürlich muß man bei der Anwendung dieser Formel, wie immer bei Formeln solcher Gattung mit irrationalen Ausdrücken, je zwei entsprechende Glieder mit einander vergleichen, so daß die Formel implicite \emph{drei} Gleichungen darstellt; auch muß man sich hierbei der Gleichungen $\eta^3 = pp_1$, $\vartheta^3 = pp_2$, $\eta\vartheta = p$, $\eta^2 = p_1\vartheta$, $\vartheta^2 = p_2\eta$ erinnern, welche bewirken, daß jede Entwicklung dieser Art sich immer auf drei und nicht mehr wesentlich verschiedene Glieder reducirt.

Es bleibt noch zu zeigen, daß alle in der Formel (3.) enthaltenen Lösungen der Gleichung $\varPhi = 27$ von einander verschieden sind. Zu dem Ende ist nur zu beweisen, daß der Ausdruck $\dfrac{\boldsymbol{U}_1 + \boldsymbol{Y}_1\eta + \boldsymbol{Z}_1\vartheta}{3\sqrt[3]{p}}$, welcher immer reell ist, einen von der \emph{Einheit} verschiedenen Werth hat; denn verschiedene Potenzen eines reellen und von der Einheit verschiedenen Ausdrucks sind \Pg{28:308}immer verschieden. Es seien der Kürze wegen $\boldsymbol{U}_1 + \boldsymbol{Y}_1\eta + \boldsymbol{Z}_1\vartheta = \boldsymbol{A}$, und $\boldsymbol{B}$, $\boldsymbol{C}$ seien die \emph{correspondirenden}\footnote{Die correspondirenden Ausdrücke eines Ausdrucks von der Form $u + y\eta + z\vartheta$ mögen ein für allemal die Ausdrücke $u + y\varrho\eta + z\varrho^2\vartheta$, $u + y\varrho^2\eta + z\varrho\vartheta$ genannt werden, welche aus jenen entstehen, wenn man statt der Cubikwurzeln $\eta$, $\vartheta$ die andern einführt, deren Product ebenfalls reell und $= p$ ist. Es ist zu bemerken, daß, wenn $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, ebenso wie $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$, correspondirende Ausdrücke sind und $\boldsymbol{A} = \boldsymbol{A}'$ ist, daraus nothwendig $\boldsymbol{B} = \boldsymbol{B}'$, $\boldsymbol{C} = \boldsymbol{C}'$ folgt; wie unmittelbar aus (I.) folgt, vorausgesetzt, daß die Variabeln rational sind, wie dies auch in gegenwärtigen Untersuchungen nie anders der Fall ist. Diese beiden abgeleiteten Relationen heißen die \emph{correspondirenden} Relationen.} Ausdrücke von $\boldsymbol{A}$. Wäre nun, gegen die Voraussetzung, $\boldsymbol{A} = 3\sqrt[3]{p}$, so wäre auch $\boldsymbol{A}^3 = 27p$; von der andern Seite ist $\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}$ ebenfalls $= 27p$ (2.), also $\boldsymbol{A}^2 = \boldsymbol{B}\boldsymbol{C}$, folglich auch $\boldsymbol{B}^2 = \boldsymbol{A}\boldsymbol{C}$, $\boldsymbol{C}^2 = \boldsymbol{A}\boldsymbol{B}$; welches die correspondirenden Relationen sind. Hieraus folgt
\[ \boldsymbol{A}^4 = \boldsymbol{B}^2\boldsymbol{C}^2 = \boldsymbol{A}\boldsymbol{C}^3, \qquad \boldsymbol{A}^8 = \boldsymbol{A}^2\boldsymbol{C}^6 = \boldsymbol{A}^5\boldsymbol{B}^3, \]
mithin $\boldsymbol{A}^3 = \boldsymbol{B}^3$. Da aber $\boldsymbol{A}$ und $\boldsymbol{B}$ reell sind, so giebt dies $\boldsymbol{A} = \boldsymbol{B}$, folglich, wegen $\boldsymbol{A}^2 = \boldsymbol{B}\boldsymbol{C}$, auch $\boldsymbol{A} = \boldsymbol{C}$. Addirt man die drei Gleichungen $\boldsymbol{A} = \boldsymbol{A}$, $\boldsymbol{A} = \boldsymbol{B}$, $\boldsymbol{A} = \boldsymbol{C}$, so erhält man $3\boldsymbol{A} = 3\boldsymbol{U}_1$, $\boldsymbol{A} = \boldsymbol{U}_1$, folglich wäre $\boldsymbol{A}$ rational; gegen das oben Bewiesene. Die Formel (3.) giebt also in der That lauter verschiedene Lösungen.

III. Es wurde in der vorigen Nummer gezeigt, daß die Gleichung $\varPhi = 27$ immer unendlich viele Lösungen hat. Sehen wir jetzt, wie sich Lösungen der Gleichungen\Sic{143} $\varPhi = 1$ aus jenen ableiten lassen. Wir nennen der Kürze halber zwei complexe Ausdrücke, wie $u + y\eta + z\vartheta$, $u' + y'\eta + z'\vartheta$, nach dem Modul $\mu$ congruent, wenn zu gleicher Zeit die drei Congruenzen $u \equiv u'$, $y \equiv y'$, $z \equiv z' \;(\mathrm{mod.}\,\mu)$ erfüllt sind; im entgegengesetzten Falle heißen sie incongruent. Da es, wenn der Modul $= 27$ gesetzt wird, nur $27^3$ nach demselben incongruente complexe Ausdrücke geben kann, so werden sich unter je $27^3 + 1$ solchen Ausdrücken wenigstens zwei congruente befinden. Entlehnt man also der Formel (3.), welche unendlich viele verschiedene Lösungen der Gleichung $\varPhi = 27$ giebt, nur $27^3 + 1$ solche Lösungen, so folgt, daß sich unter denselben gewiß zwei congruente $\boldsymbol{P} \equiv \boldsymbol{Q} \;(\mathrm{mod.}\,27)$ befinden werden. Es seien $\boldsymbol{P}'$, $\boldsymbol{P}''$ die zu $\boldsymbol{P}$ und $\boldsymbol{Q}'$, $\boldsymbol{Q}''$ die zu $\boldsymbol{Q}$ correspondirenden Ausdrücke; dann wird man, wenn man die eben geschriebene Congruenz auf beiden Seiten mit $\boldsymbol{Q}'\boldsymbol{Q}''$ multiplicirt,
\[ \boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}'' \equiv \boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}'' \;(\mathrm{mod.}\,27) \]
haben. Aber $\boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}'' = 27$, folglich $\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}'' \equiv 0 \;(\mathrm{mod.}\,27)$; also sind in dem Ausdrucke $\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}''$ die drei Variabeln durch 27 theilbar; man erhält \Pg{28:309}mithin, wenn man durch 27 dividirt, in dem Ausdrucke
\[ \frac{\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}''}{27} = u + y\eta + z\vartheta = \frac{\boldsymbol{P}}{\boldsymbol{Q}} \]
eine Lösung der Gleichung $\varPhi = 1$. In der That ist $u$ eine reelle ganze Zahl, $y$, $z$ sind conjugirte complexe ganze Zahlen, und von der andern Seite sind die correspondirenden Ausdrücke von $\frac{\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}''}{27}$ die folgenden: $\frac{\boldsymbol{P}'\boldsymbol{Q}''\boldsymbol{Q}}{27}$, $\frac{\boldsymbol{P}''\boldsymbol{Q}\boldsymbol{Q}'}{27}$, und das Product aller drei ist $= \frac{\boldsymbol{P}\boldsymbol{P}'\boldsymbol{P}''\pdot \boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}''\pdot \boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}''}{27^3} = 1$; wie zu beweisen war. Aber diese Lösung ist auch nothwendig irrational; denn wäre es anders, so müßte man $\frac{\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}''}{27} = 1$ haben, d. h. $\frac{\boldsymbol{P}}{\boldsymbol{Q}} = 1$, $\boldsymbol{P} = \boldsymbol{Q}$, und die beiden Lösungen $\boldsymbol{P}$ und $\boldsymbol{Q}$ wären nicht verschieden, wie doch angenommen wurde.

IV. Nachdem man sich auf diese Weise überzeugt hat, daß die Gleichung $\varPhi = 1$ immer in ganzen reellen Zahlen $u$, $v$, $w$ lösbar ist, für welche die drei lineären Factoren von $\varPhi$ irrationale Werthe annehmen, kommt man zu der weit schwierigeren Untersuchung, welche die wirkliche Angabe aller Lösungen und die passende Anordnung unter denselben betrifft. Die \emph{Pell}sche Gleichung bietet bis jetzt das einzige Beispiel einer solchen Anordnung von unendlich vielen Lösungen dar; aber unsere Gleichung, wiewohl in mehreren Puncten jener sehr ähnlich, zeigt in dieser Hinsicht so wenig Analogie, daß es mir, trotz der, wie man sehen wird, großen Einfachheit und Eleganz des Resultats, erst nach vielen mühsamen Versuchen gelungen ist, das Gesetz zu entdecken.

Wenn $u$, $v$, $w$ irgend eine Lösung der Gleichung $\varPhi = 1$ ist, für welche der erste Linearfactor $\boldsymbol{A} = u + (v + w\varrho)\eta + (v + w\varrho^2)\vartheta$ einen irrationalen Werth hat, und $\boldsymbol{B}$, $\boldsymbol{C}$ die dem $\boldsymbol{A}$ correspondirenden Factoren sind, so behaupte ich, daß nie irgend eine ganze Potenz von $\boldsymbol{A}$ irgend einer ganzen Potenz von $\boldsymbol{B}$ gleich sein kann, d. h., daß die Gleichung $\boldsymbol{A}^m = \boldsymbol{B}^n$ nie durch irgend welche positive oder negative ganze Werthe von $m$ und $n$ ($m = n = 0$ ausgeschlossen) erfüllt werden kann. Denn existirte wirklich, gegen die Behauptung, eine Gleichung von dieser Form, so sind nur zwei Fälle denkbar. Entweder man hat $m = n$, also $\boldsymbol{A}^m = \boldsymbol{B}^m$, folglich auch die correspondirenden Relationen $\boldsymbol{B}^m = \boldsymbol{C}^m$, $\boldsymbol{C}^m = \boldsymbol{A}^m$, d. h. $\boldsymbol{A}^m = \boldsymbol{B}^m = \boldsymbol{C}^m$; da man aber auch $\boldsymbol{A}^m \boldsymbol{B}^m \boldsymbol{C}^m = 1$ hat, so würde hieraus $\boldsymbol{A}^m = 1$, $\boldsymbol{A} = 1$ folgen, und $\boldsymbol{A}$ gegen die Voraussetzung irrational\Sic{144}. Oder $m$ und $n$ sind verschieden; aus $\boldsymbol{A}^m = \boldsymbol{B}^n$ folgen die correspondirenden Relationen $\boldsymbol{B}^m = \boldsymbol{C}^n$, $\boldsymbol{C}^m = \boldsymbol{A}^n$; erhebt man die \Pg{28:310}erste dieser drei Gleichungen zur Potenz $m^2$, und benutzt die zweite und dritte, so erhält man
\[ \boldsymbol{A}^{m^3} = \boldsymbol{B}^{m^2 n} = \boldsymbol{C}^{mn^2} = \boldsymbol{A}^{n^3}, \qquad \mathrm{also} \qquad \boldsymbol{A}^{m^3} = \boldsymbol{A}^{n^3}; \]
was offenbar unmöglich ist, da $\boldsymbol{A}$ reell und von der Einheit verschieden ist, also zwei verschiedene Potenzen von $\boldsymbol{A}$, nämlich die $m^3$te und $n^3$te nicht einander gleich sein können. Da beide Fälle nicht stattfinden können, so ist die Behauptung erwiesen. --- Es wird in der Folge häufig die Rede von dem natürlichen Logarithmen des \emph{absoluten} Werthes eines reellen Ausdrucks sein; wir wollen uns zu diesem Behufe des Zeichens $\mathrm{Log}$ bedienen, so daß für irgend einen reellen Werth $k$, $\mathrm{Log}\,k = \log k$ ist, wenn $k$ positiv, dagegen $\mathrm{Log}\,k = \log(-k)$, wenn $k$ negativ ist, oder, wenn man will, in allen Fällen $\mathrm{Log}\,k = \frac{1}{2}\log(k^2) = \log(+\sqrt{k^2})$. Wir haben schon in (I.) gesehen, daß jede Lösung $u$, $v$, $w$ der Gleichung $\varPhi = 1$ durch den Werth von $\boldsymbol{A}$ vollkommen bestimmt ist; sie ist es aber auch durch den Werth von $\mathrm{Log}\,\boldsymbol{A}$; denn durch $\mathrm{Log}\,\boldsymbol{A}$ ist $\boldsymbol{A}$ in so weit bestimmt, daß man nur über das Vorzeichen zweifelhaft sein könnte; jedoch von den beiden Linearfactoren $\pm \boldsymbol{A}$ kann nur einer die Gleichung erfüllen, während der andere, für welchen die Variabeln $u$, $v$, $w$ in $-u$, $-v$, $-w$ übergehen, die Gleichung $\varPhi = -1$ befriedigt, also ist auch das Vorzeichen von $\boldsymbol{A}$ vollkommen bestimmt.

Für alle Lösungen unserer Gleichung, mit Ausnahme der einzigen $u = 1$, $v = w = 0$, ist der Werth von $\frac{\mathrm{Log}\,\boldsymbol{A}}{\mathrm{Log}\,\boldsymbol{B}}$ immer nothwendig irrational; denn wäre $\frac{\mathrm{Log}\,\boldsymbol{A}}{\mathrm{Log}\,\boldsymbol{B}} = \frac{n}{m}$, wo $m$ und $n$ ganze Zahlen sind, so wäre $m\,\mathrm{Log}\,\boldsymbol{A} = n\,\mathrm{Log}\,\boldsymbol{B}$, also indem man von den Logarithmen zu den Zahlen übergeht, $(\pm \boldsymbol{A})^m = (\pm \boldsymbol{B})^n$ und $\boldsymbol{A}^{2m} = \boldsymbol{B}^{2n}$; gegen das oben Bewiesene, daß keine Potenz von $\boldsymbol{A}$ einer Potenz von $\boldsymbol{B}$ gleich sein kann. Es folgt hieraus unmittelbar, nach einem bekannten und wichtigen Satze, auf welchen auch \emph{Jacobi} seine Untersuchungen über mehrfache Periodicität gegründet hat, daß es immer unendlich viele ganze Zahlen $m$ und $n$ giebt, für welche der absolute Werth des Ausdrucks
\[ m\,\mathrm{Log}\,\boldsymbol{A} + n\,\mathrm{Log}\,\boldsymbol{B} = \mathrm{Log}\,\boldsymbol{A}\Sic{145}\left(m\frac{\mathrm{Log}\,\boldsymbol{A}}{\mathrm{Log}\,\boldsymbol{B}} + n\right) \]
unter einer beliebig gegebenen, noch so kleinen positiven Grenze $\varepsilon$ liegt. Wir können jetzt den Satz beweisen:

\emph{Daß es immer unendlich viele Lösungen unserer Gleichung giebt, für welche der absolute Werth des ersten Linearfactors von $\varPhi$ der Einheit so nahe kommt, als man will.}

\leavevmode \Pg{28:311}In der That: wenn für irgend eine bereits bekannte (irrationale) Lösung unserer Gleichung, $\boldsymbol{A}$ der Werth des ersten Linearfoctors\Sic{146} ist, $\boldsymbol{B}$ und $\boldsymbol{C}$ die beiden andern Linearfactoren sind, und man setzt $\boldsymbol{A}' = \boldsymbol{A}^m \boldsymbol{B}^n$, so giebt $\boldsymbol{A}'$ für alle ganzen Werthe von $m$ und $n$ Lösungen unserer Gleichung. Für positive Werthe von $m$ und $n$ ist dies von selbst klar, und für negative Werthe der Exponenten darf man nur $\frac{1}{\boldsymbol{A}}$, $\frac{1}{\boldsymbol{B}}$ resp. durch $\boldsymbol{B}\boldsymbol{C}$, $\boldsymbol{A}\boldsymbol{C}$ ersetzen. Nun ist $\mathrm{Log}\,\boldsymbol{A}' = m\,\mathrm{Log}\,\boldsymbol{A} + n\,\mathrm{Log}\,\boldsymbol{B}$, also kann man über $m$ und $n$ auf unendlich viele Arten so disponiren, daß der absolute Werth von $\mathrm{Log}\,\boldsymbol{A}' < \varepsilon$ wird, und folglich kann man für unendlich viele Lösungen den absoluten Werth von $\mathrm{Log}\,\boldsymbol{A}'$ der Null, mithin den absoluten Werth von $\boldsymbol{A}'$ der Einheit so nahe rücken, als man will.

\emph{Hingegen giebt es nur eine endliche Anzahl von Lösungen, oder vielleicht gar keine, für welche zugleich die beiden Bedingungen} $\pm\,\mathrm{Log}\,\boldsymbol{A} < \varepsilon$, $\pm\,\mathrm{Log}\,\boldsymbol{B} < \varepsilon'$ \emph{erfüllt werden}, \emph{wo} $\varepsilon$ \emph{und} $\varepsilon'$ \emph{irgend zwei gegebene positive Constanten sind.}

Die Richtigkeit hiervon kann zwar leicht analytisch nachgewiesen werden, indem man Grenzen für die Variabeln $u$, $v$, $w$ selbst angiebt, welche den gemachten Bedingungen entsprechen: aber am deutlichsten wird der Gegenstand wenn man eine geometrische Anschauung zu Hülfe nimmt. In der That: wenn man alle Puncte des Raumes durch rechtwinklige Coordinaten $u$, $v$, $w$ ausdrückt, und $\boldsymbol{A}$, $\boldsymbol{B}$, so wie $\varPhi$ als Functionen derselben betrachtet, so sieht man durch die einfachsten Sätze der analytischen Geometrie ein, daß alle Puncte des Raumes, für welche die beiden oben aufgestellten Ungleichheitsbedingungen und die dritte $0 < \varPhi \leqq 1$ erfüllt sind, einen vollkommen begrenzten und von allen Seiten eingeschlossenen Körper ausmachen. Theilt man den unendlichen Raum durch gleich weit entfernte Ebenen parallel mit den Axen in lauter gleiche Würfel mit den Dimensionen $= 1$, so entsprechen den Eckpuncten dieser Würfel die ganzen Werthe von $u$, $v$, $w$; aber offenbar können innerhalb des endlichen Körpers und auf dem ihn begrenzenden Theil der Oberfläche $\varPhi = 1$ nur eine \emph{endliche} Anzahl von Würfeleckpuncten liegen; folglich ist unsere Behauptung außer Zweifel gestellt.

\emph{Folglich giebt es auch nur eine endliche Anzahl von Lösungen, für welche}\NoteText{Unter der Norm eines complexen Ausdrucks $\mu + \nu i$, $\boldsymbol{N}(\mu + \nu i)$, verstehen wir immer den Ausdruck $(\mu + \nu i)(\mu - \nu i) = \mu^2 + \nu^2$, wenn $\mu$ und $\nu$ reell sind.}
\[
\tag*{(4.)} \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) < \varepsilon \quad \textit{ist}.\NoteMark
\]

\leavevmode \Pg{28:312}Denn die Bedingung (4.) ist gleichbedeutend mit dieser: $(2\,\mathrm{Log}\,\boldsymbol{A} + \mathrm{Log}\,\boldsymbol{B})^2 + 3(\mathrm{Log}\,\boldsymbol{B})^2 < 4\varepsilon$, oder auch mit dieser: $(2\,\mathrm{Log}\,\boldsymbol{B} + \mathrm{Log}\,\boldsymbol{A})^2 + 3(\mathrm{Log}\,\boldsymbol{A})^2 < 4\varepsilon$, welche die beiden folgenden nach sich ziehen: $(\mathrm{Log}\,\boldsymbol{B})^2 < \frac{4}{3}\varepsilon$, $(\mathrm{Log}\,\boldsymbol{A})^2 < \frac{4}{3}\varepsilon$; so daß wir auf den vorigen Satz zurückkommen.

Läßt man demnach die positive Constante $\varepsilon$ stetig abnehmen, so wird man einmal zu einem so kleinen Werthe von $\varepsilon$ gelangen, daß es durchaus keine irrationale Lösung der Gleichung $\varPhi = 1$ giebt, für welche die Bedingung (4.) erfüllt ist. Steigt man von einem solchen Werthe von $\varepsilon$ wiederum stetig aufwärts, so muß man einmal zu einer Lösung gelangen, für welche genau $\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) = \varepsilon$ ist, ohne daß diesem vollkommen bestimmten Werthe von $\varepsilon$, den wir durch $\sigma$ bezeichnen, irgend eine andere der Bedingung (4.) genügende Lösung entspricht. Es kann mehrere Lösungen geben, für welche
\[ \tag*{(5.)} \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) = \sigma \]
ist, aber wenigstens wird man auf diesem Wege überzeugt, daß es außer der Lösung $u = 1$, $v = w = 0$, welche wir immer von der Betrachtung ausschließen, keine andere giebt, für welche
\[ \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) < \sigma \quad \text{wäre.} \]

Alle Lösungen, welche dem \emph{Minimum} von $\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$ entsprechen, d. h. welche der Gleichung (5.) genügen, heißen \emph{Fundamental-Auflösungen} der Gleichung $\varPhi = 1$.

V. Wenn $\boldsymbol{A}, \boldsymbol{B}, \boldsymbol{C}$ die drei Linearfactoren von $\varPhi$ sind, welche einer beliebigen, aber bestimmten \emph{Fundamental-Auflösung} entsprechen, so behaupte ich, daß alle möglichen Lösungen unserer Gleichung in der Formel
\[ \tag*{(6.)} u + (v + w\varrho)\eta + (v + w\varrho^2)\vartheta = \boldsymbol{A}' = \boldsymbol{A}^m\boldsymbol{B}^n \]
enthalten sind; wo $m, n$ alle möglichen positiven und negativen ganzen Zahlen und die Null zu Werthen erhalten müssen.

Erstlich sind in der That alle Werthe von $u, v, w$, welche die Formel (6.) ergiebt, Lösungen der Gleichung $\varPhi = 1$; denn einerseits giebt die Formel nur ganze Werthe für die Variabeln, und andrerseits sind die dem $\boldsymbol{A}'$ correspondirenden Linearfactoren
\[ \boldsymbol{B}' = \boldsymbol{B}^m\boldsymbol{C}^n, \qquad \boldsymbol{C}' = \boldsymbol{C}^m\boldsymbol{A}^n, \]
folglich ist das Product aller drei
\[ \boldsymbol{A}'\boldsymbol{B}'\boldsymbol{C}' = (\boldsymbol{A}\boldsymbol{B}\boldsymbol{C})^{m+n} = 1. \]

Zweitens entsprechen verschiedenen Werthen der Exponenten verschiedene Lösungen; denn aus der Annahme $\boldsymbol{A}^m\boldsymbol{B}^n = \boldsymbol{A}^{m'}\boldsymbol{B}^{n'}$ folgt $\boldsymbol{A}^{m-m'} = \boldsymbol{B}^{n'-n}$, \Pg{28:313}was nach dem schon in (IV.) Bewiesenen nicht sein kann, außer wenn $m - m' = 0$, $n' - n = 0$, also $m = m'$, $n = n'$ ist, d. h. wenn die Exponenten übereinstimmen.

Für alle Lösungen der Formel (6.) hat man
\[ \boldsymbol{A}' = \boldsymbol{A}^m \boldsymbol{B}^n, \qquad \boldsymbol{B}' = \boldsymbol{B}^m \boldsymbol{C}^n = \frac{\boldsymbol{B}^m}{\boldsymbol{A}^n \boldsymbol{B}^n} = \boldsymbol{A}^{-n} \boldsymbol{B}^{m-n}, \]
folglich
\[ \mathrm{Log}\,\boldsymbol{A}' = m\,\mathrm{Log}\,\boldsymbol{A} + n\,\mathrm{Log}\,\boldsymbol{B}, \qquad \mathrm{Log}\,\boldsymbol{B}' = -n\,\mathrm{Log}\,\boldsymbol{A} + (m - n)\,\mathrm{Log}\,\boldsymbol{B}. \tag*{(7.)} \]
Aus der Verbindung dieser beiden Gleichungen erhält man die merkwürdige Formel
\[ \mathrm{Log}\,\boldsymbol{A}' - \varrho\,\mathrm{Log}\,\boldsymbol{B}' = (m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}); \tag*{(8.)} \]
alle Werthe von $\mathrm{Log}\,\boldsymbol{A}' - \varrho\,\mathrm{Log}\,\boldsymbol{B}'$ werden also aus dem einzigen $\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}$, welcher der Fundamental-Auflösung, also dem Minimum entspricht, \emph{durch Multiplication mit allen möglichen complexen ganzen Zahlen $m + n\varrho$ gefunden.} Der Kürze wegen soll für jede Lösung der Ausdruck $\mathrm{Log}\,\boldsymbol{A}' - \varrho\,\mathrm{Log}\,\boldsymbol{B}'$ der \emph{Regulator} genannt werden.

Die Gleichung (8.) ist eine nothwendige Folge der Gleichung (6.); aber umgekehrt ist auch (6.) eine nothwendige Folge von (8.); denn da $\mathrm{Log}\,\boldsymbol{A}'$ und $\mathrm{Log}\,\boldsymbol{B}'$ reell sind, so zerlegt sich die Gleichung (8.) in \emph{zwei} Gleichungen, welche genau die Gleichungen (7.) sind, von denen wiederum die erste nur eine andere Form der Gleichung (6.) darstellt. Wenn man also, was jetzt noch übrig bleibt, zeigen will, daß es keine andern Lösungen der Gleichung $\varPhi = 1$ giebt, als die in (6.) enthaltenen, so läßt sich dieses Problem sogleich auf ein anderes reduciren, welches zu beweisen verlangt, daß der Regulator jeder Lösung in der Form $(m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$ enthalten sei.

Es seien $a, b, c$ die Linearfactoren, welche irgend einer Lösung entsprechen, die man auf irgend eine Weise gefunden hat. Setzt man
\[ a' = a\boldsymbol{A}^m \boldsymbol{B}^n, \qquad b' = b\boldsymbol{B}^m \boldsymbol{C}^n, \qquad c' = c\boldsymbol{C}^m \boldsymbol{A}^n, \]
so sind $a', b', c'$ die correspondirenden Linearfactoren für ebenso viele neue Lösungen, als man den Exponenten $m, n$ ganze Werthe giebt. Da aus $a' = a\boldsymbol{A}^m \boldsymbol{B}^n$, $b' = b\boldsymbol{B}^m \boldsymbol{C}^n = b\boldsymbol{A}^{-n} \boldsymbol{B}^{m-n}$,
\begin{align*}
\mathrm{Log}\,a' &= \mathrm{Log}\,a + m\,\mathrm{Log}\,\boldsymbol{A} + n\,\mathrm{Log}\,\boldsymbol{B} \quad \mathrm{und} \\
\mathrm{Log}\,b' &= \mathrm{Log}\,b - n\,\mathrm{Log}\,\boldsymbol{A} + (m - n)\,\mathrm{Log}\,\boldsymbol{B}
\end{align*}
folgt: so erhält man den Regulator aller dieser neuen Lösungen wie folgt ausgedrückt:
\[ \mathrm{Log}\,a' - \varrho\,\mathrm{Log}\,b' = \mathrm{Log}\,a - \varrho\,\mathrm{Log}\,b + (m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}), \]
\Pg{28:314}welches
\[ \tag*{9.} \frac{\mathrm{Log}\,a' - \varrho\,\mathrm{Log}\,b'}{\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}} = \frac{\mathrm{Log}\,a - \varrho\,\mathrm{Log}\,b}{\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}} + m + n\varrho \quad \text{giebt.} \]

Nun sind zwei Fälle denkbar: entweder ist der Quotient $\frac{\mathrm{Log}\,a - \varrho\,\mathrm{Log}\,b}{\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}}$, welchen wir $= \alpha + \beta\varrho$ setzen, einer complexen \emph{ganzen} Zahl gleich: oder dies ist nicht der Fall. Der erste Fall entspricht unserer Behauptung. Im zweiten Falle kann man immer die ganzen Zahlen $m$ und $n$ so bestimmen, daß die absoluten Werthe der beiden reellen Zahlen $\alpha + m$ und $\beta + n$ unter der Grenze $\frac{1}{2}$ liegen; d. h. daß die absoluten Werthe des reellen Theils sowohl, als des Coëfficienten von $\varrho$ in dem Ausdrucke (9.), unter der Grenze $\frac{1}{2}$ liegen, ohne daß beide Theile Null sein können, weil eben nicht $\alpha$ und $\beta$ zugleich ganze Zahlen sein sollen. Für solche Werthe von $m$ und $n$ wird die Norm des Ausdrucks (9.) $\leqq \frac{3}{4}$, aber $> 0$. In diesem zweiten Falle würde es also eine Lösung geben, für welche die Norm des Regulators
\[ > 0 \text{ und zugleich } \leqq \frac{3}{4}\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) \text{ wäre.} \]
Dies ist aber offenbar unmöglich und widerspricht der Definition der Fundamental-Auflösung, nach welcher sie gerade diejenige sein sollte, für welche die Norm des Regulators ein Minimum ist. Da der zweite Fall nicht Statt finden kann, so ist die Behauptung bewiesen.

Als eine Anwendung des eben gefundenen Resultats, wollen wir alle Fundamental-Auflösungen aufsuchen. Fundamental-Auflösungen sind alle diejenigen, für welche die Norm des Regulators $= \sigma$ ist. Da alle Regulatoren in der Formel $(m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$ enthalten sind, so ist $\boldsymbol{N}(m + n\varrho)\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) = \sigma$ zu setzen; aber $\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$ ist selbst $= \sigma$, also ist $\boldsymbol{N}(m + n\varrho) = 1$ zu setzen; für $m + n\varrho$ sind also alle complexe Einheiten zu nehmen; welches die folgenden sechs Systeme von Werthen für $m$ und $n$ giebt: $1, 0$; $0, 1$; $-1, -1$; $-1, 0$; $0, -1$; $1, 1$. Es giebt also genau \emph{sechs} Fundamental-Auflösungen; es sind diejenigen, welchen die folgenden Werthe des ersten Linearfactors von $\varPhi$ entsprechen:
\begin{gather*}
\boldsymbol{A}, \quad \boldsymbol{B}, \quad \boldsymbol{A}^{-1}\boldsymbol{B}^{-1}, \\
\boldsymbol{A}^{-1}, \quad \boldsymbol{B}^{-1}, \quad \boldsymbol{A}\boldsymbol{B},
\end{gather*}
oder, was dasselbe ist, die folgenden:
\begin{gather*}
\boldsymbol{A}, \quad \boldsymbol{B}, \quad \boldsymbol{C}, \\
\frac{1}{\boldsymbol{A}}, \quad \frac{1}{\boldsymbol{B}}, \quad \frac{1}{\boldsymbol{C}}.
\end{gather*}

Das Resultat der ganzen Untersuchung läßt sich wie folgt aussprechen:

\par\Needspace{5\baselineskip}%
\Pg{28:315}%
\Keep\Sub{Lehrsatz 4.}

\emph{„Die Gleichung $\varPhi = 1$ hat immer sechs Fundamental-Auflösungen, von denen je drei durch bloße cyclische Permutation der correspondirenden Linearfactoren $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ entstehen, und für welche die Norm des Regulators $\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$ zu einem Minimum $\sigma > 0$ gemacht wird. Sind für eine dieser Fundamental-Auflösungen $\boldsymbol{A}$ und $\boldsymbol{B}$ zwei correspondirende Linearfactoren, so giebt die Formel $\boldsymbol{A}^m \boldsymbol{B}^n$, oder die Formel $(m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$, alle Lösungen der Gleichung $\varPhi = 1$.”}

Es wäre noch übrig, einen einfachen Algorithmus anzugeben, durch welchen man für jeden Werth von $p$ eine Fundamental-Auflösung der Gleichung $\varPhi = 1$ mit Leichtigkeit bestimmen könnte. Indessen, da diese Frage für die Theorie von weniger Interesse ist, und da die Methode, welche wir gefunden haben, noch viel für die Praxis zu wünschen übrig läßt, so bleibt die Lösung dieser Aufgabe für eine spätere Gelegenheit vorbehalten, und wir begnügen uns, hier die Möglichkeit und die Existenz der Fundamental-Auflösungen nachgewiesen zu haben (Vergl. §.~9. am Schlusse).

\par\Needspace{10\baselineskip}%
\Sub{Von den associirten Formen.}

\Keep\Sec{§.~5.}{§ 5}

I. Die wichtigsten Eigenschaften der Form $\varPhi$ können nicht vollständig erkannt und streng bewiesen werden, ohne daß man ein ganzes Gebiet von neuen Formen hinzunimmt und diese in Gemeinschaft mit der Form $\varPhi$ betrachtet. Wenn man auf die Form $\varPhi$, deren drei lineare Factoren wir durch $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ bezeichnen, eine Substitution von der Form
\[
\tag*{(1.)}
\left\{\begin{array}{rcl}
u & = & \alpha\mathfrak{u} + \alpha'\mathfrak{v} + \alpha''\mathfrak{w}, \\
v & = & \beta\mathfrak{u} + \beta'\mathfrak{v} + \beta''\mathfrak{w}, \\
w & = & \gamma\mathfrak{u} + \gamma'\mathfrak{v} + \gamma''\mathfrak{w},
\end{array}\right.
\qquad
\left\{\begin{array}{l}
\alpha,\ \alpha',\ \alpha'' \\
\beta,\ \beta',\ \beta'' \\
\gamma,\ \gamma',\ \gamma''
\end{array}\right\}
\]
anwendet, deren Coëfficienten reelle ganze Zahlen sind und deren Determinante
\[
\tag*{(2.)}
\alpha\beta'\gamma'' - \alpha\beta''\gamma' + \alpha'\beta''\gamma - \alpha'\beta\gamma'' + \alpha''\beta\gamma' - \alpha''\beta'\gamma = \varDelta
\]
ist, so geht die Form $\varPhi$ in eine neue cubische Form mit den drei Variabeln $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$ und mit ganzen Coëfficienten über, welche, mit Ausschluß derer von $\mathfrak{u}^3$, $\mathfrak{v}^3$, $\mathfrak{w}^3$, alle durch 3 theilbar sind. Der Linearfactor $\boldsymbol{A}$ geht durch diese Substitution in
\begin{align*}
\tag*{(3.)}
& \{\alpha + (\beta + \gamma\varrho)\eta + (\beta + \gamma\varrho^2)\vartheta\}\mathfrak{u} + \{\alpha' + (\beta' + \gamma'\varrho)\eta + (\beta' + \gamma'\varrho^2)\vartheta\}\mathfrak{v} \\
& \qquad + \{\alpha'' + (\beta'' + \gamma''\varrho)\eta + (\beta'' + \gamma''\varrho^2)\vartheta\}\mathfrak{w} = \mathfrak{A}
\end{align*}
\Pg{28:316}über, während die beiden andern Linearfactoren $\boldsymbol{B}$, $\boldsymbol{C}$ sich in die dem $\mathfrak{A}$ correspondirenden Ausdrücke verwandeln, welche wir durch $\mathfrak{B}$, $\mathfrak{C}$ bezeichnen. Setzt man der Kürze wegen
\begin{align*}
\alpha + (\beta + \gamma\varrho)\eta + (\beta + \gamma\varrho^2)\vartheta &= \boldsymbol{P},\\
\alpha + (\beta + \gamma\varrho)\varrho\eta + (\beta + \gamma\varrho^2)\varrho^2\vartheta &= \boldsymbol{Q},\\
\alpha + (\beta + \gamma\varrho)\varrho^2\eta + (\beta + \gamma\varrho^2)\varrho\vartheta &= \boldsymbol{R},
\end{align*}
$\boldsymbol{PQR}$, welches eine reelle ganze Zahl ist, $= a$, und multiplicirt $\mathfrak{A}$ mit $\boldsymbol{QR}$, $\mathfrak{B}$ mit $\boldsymbol{PR}$, $\mathfrak{C}$ mit $\boldsymbol{PQ}$, so nehmen die drei Producte $\boldsymbol{QR}\mathfrak{A}$, $\boldsymbol{PR}\mathfrak{B}$, $\boldsymbol{PQ}\mathfrak{C}$ die Formen
\[
\left\{\begin{array}{l}
\boldsymbol{QR}\mathfrak{A} = a\mathfrak{u} + \{b + (c + d\varrho)\eta + (c + d\varrho^2)\vartheta\}\mathfrak{v} + \{b' + (c' + d'\varrho)\eta + (c' + d'\varrho^2)\vartheta\}\mathfrak{w},\\
\boldsymbol{PR}\mathfrak{B} = a\mathfrak{u} + \{b + (c + d\varrho)\varrho\eta + (c + d\varrho^2)\varrho^2\vartheta\}\mathfrak{v} + \{b' + (c' + d'\varrho)\varrho\eta + (c' + d'\varrho^2)\varrho^2\vartheta\}\mathfrak{w},\\
\boldsymbol{PQ}\mathfrak{C} = a\mathfrak{u} + \{b + (c + d\varrho)\varrho^2\eta + (c + d\varrho^2)\varrho\vartheta\}\mathfrak{v} + \{b' + (c' + d'\varrho)\varrho^2\eta + (c' + d'\varrho^2)\varrho\vartheta\}\mathfrak{w}
\end{array}\right. \tag*{(4.)}
\]
an, so daß die neue Form $\boldsymbol{F}$, in welche $\varPhi$ übergeht, so geschrieben werden kann:
\begin{gather*}
\frac{1}{a^2}\left(a\mathfrak{u} + \{b + (c + d\varrho)\eta + (c + d\varrho^2)\vartheta\}\mathfrak{v} + \{b' + (c' + d'\varrho)\eta + (c' + d'\varrho^2)\vartheta\}\mathfrak{w}\right) \tag*{(5.)}\\
(\mathrm{etc.})\,(\mathrm{etc.}),
\end{gather*}
nämlich als das Product der drei Ausdrücke zur Rechten in (4.), dividirt durch $a^2$. Die Buchstaben
\[
a,\ b,\ c,\ d,\ b',\ c',\ d' \tag*{($5\textsuperscript{a}$.)}
\]
bezeichnen reelle ganze Zahlen. Sehen wir, welche Eigenschaften diese ganzen Zahlen (5\textsuperscript{a}.) besitzen. Zuerst zeigt sich, daß wenn man das Product der drei Factoren in den Klammern (5.) entwickelt und nach Potenzen und Producten der Variabeln $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$ ordnet, jeder Coëfficient durch $a^2$ theilbar sein wird: denn wenn man jeden Coëfficienten wirklich durch $a^2$ dividirt, so erhält man genau die Form $\boldsymbol{F}$; welche offenbar ganze Coëfficienten hat. Wenn man die Ausdrücke für $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ als ein lineäres System von Gleichungen mit den Unbekannten $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$ ansieht ($\boldsymbol{S}$.), so ist dieses System offenbar aus dem System
\[
\left\{\begin{array}{rcl}
\boldsymbol{A} &=& u + (v + w\varrho)\eta + (v + w\varrho^2)\vartheta,\\
\boldsymbol{B} &=& u + (v + w\varrho)\varrho\eta + (v + w\varrho^2)\varrho^2\vartheta,\\
\boldsymbol{C} &=& u + (v + w\varrho)\varrho^2\eta + (v + w\varrho^2)\varrho\vartheta
\end{array}\right. \tag*{(6.)}
\]
und aus dem System (1.) zusammengesetzt. Das System (6.) kann seinerseits wiederum als aus den beiden Systemen
\[
\left.\begin{array}{rcl}
\boldsymbol{A} &=& u + \eta y + \vartheta z,\\
\boldsymbol{B} &=& u + \varrho\eta y + \varrho^2\vartheta z,\\
\boldsymbol{C} &=& u + \varrho^2\eta y + \varrho\vartheta z,
\end{array}\right\}
\;\mathrm{und}\;
\left\{\begin{array}{rcl}
u &=& u,\\
y &=& v + w\varrho,\\
z &=& v + w\varrho^2
\end{array}\right.
\]
\Pg{28:317}zusammengesetzt betrachtet werden, d. h. aus den beiden Systemen
\[ \left\{\begin{array}{lll} 1, & \eta, & \vartheta \\ 1, & \varrho\eta, & \varrho^2\vartheta \\ 1, & \varrho^2\eta, & \varrho\vartheta \end{array}\right\} \qquad \mathrm{und} \qquad (8.) \quad \left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & 1, & \varrho \\ 0, & 1, & \varrho^2 \end{array}\right\}. \tag*{(7.)} \]

Die \emph{Determinante} des Systems (\emph{S}.) ist folglich nach einem bekannten Satze gleich dem Producte der drei Determinanten der drei Systeme (7.), (8.) und (1.). Die Determinante von (7.) ist offenbar $= \eta\vartheta(\varrho^2 - \varrho + \varrho^2 - \varrho + \varrho^2 - \varrho) = 3p(\varrho^2 - \varrho)$; die von (8.) ist $= \varrho^2 - \varrho$, und die von (1.) ist $= \varDelta$; folglich ist die des Systems (\emph{S}.), $= -9p\varDelta$, mithin die Determinante des Systems (4.), $= -9a^2p\varDelta$, weil das System (4.) aus (\emph{S}.) entsteht, indem man die drei Horizontalreihen des letztern resp. mit $\boldsymbol{QR}$, $\boldsymbol{PR}$, $\boldsymbol{PQ}$ multiplicirt.

Das System (4.) kann man sich aber noch auf eine ganz andere Art entstanden vorstellen, nämlich aus Zusammensetzung von (7.), (8.) und
\[ \left\{\begin{array}{lll} a, & b, & b' \\ 0, & c, & c' \\ 0, & d, & d' \end{array}\right\}. \tag*{(9.)} \]
Da die Determinante dieses letztern Systems offenbar $= a(cd' - c'd)$ ist, so erhält man für die des Systems (4.) auch
\[ = -9ap(cd' - c'd). \]
Vergleicht man diesen Ausdruck mit dem vorhin für dieselbe Determinante gefundenen, so ergiebt sich
\[ cd' - c'd = a\varDelta. \tag*{(10.)} \]
Dieser Gleichung genügen also immer die in den Linearfactoren der neuen Form vorkommenden ganzen Zahlen $c$, $c'$, $d$, $d'$. Ist namentlich $\varDelta = 1$, so hat das umgekehrte System von (1.), welches die neuen Variabeln durch die alten ausdrückt, ebenfalls ganze Coëfficienten; denn dieses umgekehrte System wird dann
\[ \left\{\begin{array}{lll} \beta'\gamma'' - \beta''\gamma', & \alpha''\gamma' - \alpha'\gamma'', & \alpha'\beta'' - \alpha''\beta' \\ \beta''\gamma'\Sic{147} - \beta\gamma'', & \alpha\gamma'' - \alpha''\gamma, & \alpha''\beta - \alpha\beta'' \\ \beta\gamma' - \beta'\gamma, & \alpha'\gamma - \alpha\gamma', & \alpha\beta' - \alpha'\beta \end{array}\right\}, \]
durch welches man rückwärts die Form $\boldsymbol{F}$ in die Form $\varPhi$ transformiren kann. In diesem Falle nennen wir die beiden Formen $\varPhi$ und $\boldsymbol{F}$ \emph{aequivalent}, und man hat dann bloß
\[ cd' - c'd = a. \tag*{(11.)} \]

II. Wenn man alle in (I.) entwickelten Eigenschaften derjenigen Formen zusammenfaßt, welche der Form $\varPhi$ aequivalent sind, und bloß davon \Pg{28:318}abstrahirt, daß diese Formen aus $\varPhi$ durch eine Substitution (1.) hervorgingen, gelangt man zu folgender Definition derjenigen Formen, welche wir \emph{associirte Formen der Form} $\varPhi$ nennen.

\Sub{Definition.}

\emph{„Jede homogene ganze Function dritten Grades mit drei Variabeln $u$, $v$, $w$ und reellen ganzen Coëfficienten ohne gemeinschaftlichen Theiler, welche die Form}
\[ au^3+3bu^2v+3b'u^2w+3kuv^2+3k'uvw+3k''uw^2+lv^3+3l'v^2w+3l''vw^2+l'''w^3 \]
\emph{hat, und welche, wenn man sie mit dem Quadrate ihres ersten Coëfficienten $a^2$ multiplicirt, sich als ein Product von drei correspondirenden Linearfactoren darstellen läßt, wie}
\begingroup\medmuskip=1.5mu\begin{gather*}
au+\{b+(c+d\varrho)\sqrt[3]{(pp_1)}+(c+d\varrho^2)\sqrt[3]{(pp_2)}\}v+\{b'+(c'+d'\varrho)\sqrt[3]{(pp_1)}+(c'+d'\varrho^2)\sqrt[3]{(pp_2)}\}w,\\
au+\{b+(c+d\varrho)\varrho\sqrt[3]{(pp_1)}+(c+d\varrho^2)\varrho^2\sqrt[3]{(pp_2)}\}v+\{b'+(c'+d'\varrho)\varrho\sqrt[3]{(pp_1)}+(c'+d'\varrho^2)\varrho^2\sqrt[3]{(pp_2)}\}w,\\
au+\{b+(c+d\varrho)\varrho^2\sqrt[3]{(pp_1)}+(c+d\varrho^2)\varrho\sqrt[3]{(pp_2)}\}v+\{b'+(c'+d'\varrho)\varrho^2\sqrt[3]{(pp_1)}+(c'+d'\varrho^2)\varrho\sqrt[3]{(pp_2)}\}w,
\end{gather*}\endgroup
\emph{in welchem $a$, $b$, $c$, $d$, $b'$, $c'$, $d'$ reelle ganze Zahlen sind, die der Bedingung}
\[ cd'-c'd = a \tag*{(11.)} \]
\emph{genügen, heißt eine der Form $\varPhi$ \textit{associirte Form}.”}

\emph{„Je zwei homogene Functionen dritten Grades mit 3 Variabeln und ganzen Coëfficienten heißen \textit{aequivalent}, wenn man von der einen zur andern vermittelst einer Substitution} (1.) \emph{übergehen kann, deren Determinante $\varDelta$ der Einheit $= +1$ gleich ist. Diese Beziehung ist immer eine gegenseitige.”}

Man bemerke, daß dasjenige lineare System, welches die Linearfactoren einer associirten Form in die Variabeln der Form ausdrückt, aus den drei folgenden Systemen zusammengesetzt betrachtet werden kann:
\[ \left\{\begin{array}{lll} 1, & \eta, & \vartheta \\ 1, & \varrho\eta, & \varrho^2\vartheta \\ 1, & \varrho^2\eta, & \varrho\vartheta \end{array}\right\}, \qquad \left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & 1, & \varrho \\ 0, & 1, & \varrho^2 \end{array}\right\} \qquad \mathrm{und} \qquad \left\{\begin{array}{lll} a, & b, & b' \\ 0, & c, & c' \\ 0, & d, & d' \end{array}\right\}, \]
wo wir wieder der Kürze halber $\sqrt[3]{(pp_1)}=\eta$, $\sqrt[3]{(pp_2)}=\vartheta$ gesetzt haben, und wo immer $\eta\vartheta=p$ vorausgesetzt wird. Die Determinante des dritten Systems ist
\[ = a(cd'-c'd) = a^2. \]

Jede der Form $\varPhi$ associirte Form
\[ \boldsymbol{F} = au^3+3bu^2v+3b'u^2w+3kuv^2+3k'uvw+3k''uw^2+lv^3+3l'v^2w+3l''vw^2+l'''w^3 \]
läßt sich auf die Form
\Pg{28:319}%
\[ \boldsymbol{F} = \frac{1}{a^2}\{au + \lambda'v + \lambda''w\}\{au + \mu'v + \mu''w\}\{au + \nu'v + \nu''w\} \]
bringen, wo
\begin{gather*}
\begin{aligned}
\lambda' &= b + e\eta + f\vartheta, & \qquad \lambda'' &= b' + e'\eta + f'\vartheta,\\
\mu' &= b + e\varrho\eta + f\varrho^2\vartheta, & \qquad \mu'' &= b' + e'\varrho\eta + f'\varrho^2\vartheta,\\
\nu' &= b + e\varrho^2\eta + f\varrho\vartheta, & \qquad \nu'' &= b' + e'\varrho^2\eta + f'\varrho\vartheta,
\end{aligned}\\
e = c + d\varrho; \quad e' = c' + d'\varrho, \quad f = c + d\varrho^2, \quad f' = c' + d'\varrho^2
\end{gather*}
ist, während $b, c, d, b', c', d'$ ganze Zahlen sind und die Gleichung $cd' - c'd = a$ erfüllt ist. Entwickelt man den Ausdruck des Products für $\boldsymbol{F}$ in der zweiten Form und vergleicht diese Entwicklung mit der ersten Form, so zeigt sich, daß die sieben folgenden Congruenzen
\[ \left\{\begin{array}{c}
b^2 \equiv p\,ef \;(\mathrm{mod.}\,a), \quad 2bb' \equiv p(ef' + e'f), \quad b'^2 \equiv pe'f' \;(\mathrm{mod.}\,a);\\
b^3 + pp_1e^3 + pp_2f^3 - 3pbef \equiv 0 \;(\mathrm{mod.}\,a^2),\\
b^2b' + pp_1e^2e' + pp_2f^2f' \equiv p(bef' + be'f + b'ef) \;(\mathrm{mod.}\,a^2),\\
bb'^2 + pp_1ee'^2 + pp_2ff'^2 \equiv p(be'f' + b'ef' + b'e'f) \;(\mathrm{mod.}\,a^2),\\
b'^3 + pp_1e'^3 + pp_2f'^3 - 3pb'e'f' \equiv 0 \;(\mathrm{mod.}\,a^2)
\end{array}\right. \tag*{(12.)} \]
erfüllt sind.

Entwickelt man das Product der drei Factoren
\[ \{au + \lambda'v + \lambda''w\}\{au + \mu'v + \mu''w\}\{au + \nu'v + \nu''w\} \tag*{(13.)} \]
und ordnet die Entwickluug\Sic{148} nach Potenzen und Producten der Variabeln, so ist $a^2$ gemeinschaftlicher Theiler aller Coëfficienten, aber zugleich ihr größter gemeinschaftlicher Theiler; denn sonst hätten auch die Coëfficienten der Form $\boldsymbol{F}$ einen gemeinschaftlichen Theiler; gegen die Voraussetzung.

Die sieben Congruenzen (12.), zusammen mit der Gleichung $cd' - c'd = a$, welche mit $ef' - e'f = (\varrho^2 - \varrho)a$ gleichbedeutend ist, enthalten das Characteristische der associirten Formen. Letztere Gleichung läßt sich auch so aussprechen, daß die Determinante desjenigen linearen Systems, welches sich aus den 9 Coëfficienten der drei lineären Factoren von $a^2\boldsymbol{F}$ bilden läßt, $= -9pa^2$ ist.

Wenn irgend zwei ternäre cubische Formen aequivalent sind, so ist der größte gemeinschaftliche Theiler der Coëfficienten der einen gleich dem größten gemeinschaftlichen Theiler der Coëfficienten der andern. Denn da die beiden Formen aequivalent sind, so hat man ein lineäres System (1.), welches die erste in die zweite, und ein umgekehrtes, welches die zweite in die erste transformirt; und da von der andern Seite bei jeder Transformation die Coëfficienten der neuen Form als lineäre homogene Functionen der Coëfficienten der alten Form dargestellt werden können, folglich jeder gemeinschaftliche \Pg{28:320}Theiler, welchen diese hat, auch in jenen enthalten sein muß, so wird nothwendig bei zwei aequivalenten Formen jeder gemeinschaftliche Theiler der Coëfficienten irgend einer von beiden auch ein gemeinschaftlicher Theiler der Coëfficienten der andern sein. Haben daher die Coëfficienten der einen von beiden \emph{keinen} gemeinschaftlichen Theiler, so findet Dasselbe auch für die andere Statt.

Die Coëfficienten der Form $\varPhi$ haben keinen gemeinschaftlichen Theiler: folglich gilt dasselbe auch für jede der Form $\varPhi$ aequivalente Form. Hieraus und aus dem im Anfange dieses Paragraphen Gesagten folgt, \emph{daß die Form $\varPhi$ sich selbst associirt und daß jede der Form $\varPhi$ aequivalente Form eine associirte Form ist;} aber es kann außer diesen auch noch andere associirte Formen geben.

\Sub{Lehrsatz 5.}

„\emph{Wenn von zwei aequivalenten ternären cubischen Formen die} \emph{erste der Form $\varPhi$ associirt ist, so ist auch die zweite eine} \emph{associirte Form.}”

\emph{Beweis}. Es sei $\boldsymbol{F}$ eine associirte Form, welche durch die Substitution (1.), deren Determinante $\varDelta = 1$ vorausgesetzt wird, in die Form $\boldsymbol{G}$ übergeht: es ist zu beweisen, daß $\boldsymbol{G}$ eine associirte Form ist. Zuerst ist klar, daß die Form $\boldsymbol{G}$ lauter ganze Coëfficienten haben wird; daß, wie die Substitution selbst zeigt, alle diese Coëfficienten, mit Ausschluß derer, welche in die Cuben der neuen Variabeln multiplicirt sind, durch 3 theilbar sein werden, und daß sämmtliche Coëfficienten, wie aus dem vorhin Gesagten erhellet, keinen gemeinschaftlichen Theiler haben werden. Es bleibt nur noch zu zeigen, daß $\boldsymbol{G}$ auf die den associirten Formen eigenthümliche Form gebracht werden kann.

Da $\boldsymbol{F}$ durch die Substitution (1.) in $\boldsymbol{G}$ übergeht, so geht $a^2\boldsymbol{F}$, wenn $a$ den ersten Coëfficienten von $\boldsymbol{F}$ vorstellt, durch dieselbe Substitution in $a^2\boldsymbol{G}$ über; aber $a^2\boldsymbol{F}$ ist nach der Voraussetzung gleich dem Producte dreier correspondirenden Factoren wie die in (13.): sehen wir, wie diese drei lineären Factoren sich bei der Substitution (1.) verhalten. Die drei Factoren gehen durch die erwähnte Substitution offenbar in ebenso viele neue lineäre Ausdrücke mit den neuen Variabeln der Form $\boldsymbol{G}$ über; diese letzteren Ausdrücke besitzen aber nicht mehr die Eigenschaft derer in (13.), daß die Coëfficienten des ersten Variabeln ganze Zahlen sind, sondern in ihnen sind sämmtliche neun Coëfficienten von derselben Form, wie die Ausdrücke $\lambda'$, $\mu'$, $\nu'$. Bezeichnet man resp. durch $\lambda$, $\mu$, $\nu$ die ersten Coëfficienten, d. h. die Coëfficienten des \Pg{28:321}ersten neuen Variabeln, in diesen drei neuen lineären Ausdrücken, so ist das Product $\lambda\mu\nu$ offenbar nichts anders, als der erste Coëfficient der Form $\boldsymbol{G}$, welchen wir mit $a_1$ bezeichnen, multiplicirt mit $a^2$, so daß man also $\lambda\mu\nu = a^2 a_1$ setzen kann. Multiplicirt man jetzt den ersten der drei neuen correspondirenden Ausdrücke mit $\mu\nu$, den zweiten mit $\lambda\nu$, den dritten mit $\lambda\mu$, so erhält man ein drittes System von lineären Ausdrücken; diese werden wieder dieselbe Eigenschaft haben, wie die lineären Ausdrücke in (13.), daß die Coëfficienten der ersten Variabel ganze Zahlen sind. In der That: in allen dreien ist der Coëfficient der ersten Variabel $= a^2 a_1$, weil $\lambda\mu\nu = a^2 a_1$ ist; und überhaupt wird dieses dritte System genau von derselben Form sein, wie das in (13.). Dieses dritte System sei daher
\[
\left\{\begin{array}{l}
a^2 a_1 \mathfrak{u} + \lambda'_1 \mathfrak{v} + \lambda''_1 \mathfrak{w} \\
a^2 a_1 \mathfrak{u} + \mu'_1 \mathfrak{v} + \mu''_1 \mathfrak{w} \\
a^2 a_1 \mathfrak{u} + \nu'_1 \mathfrak{v} + \nu''_1 \mathfrak{w},
\end{array}\right. \tag*{(14.)}
\]
wo gesetzt sein mag:
\begin{align*}
\lambda'_1 &= b_1 + e_1 \eta + f_1 \vartheta, & \lambda''_1 &= b'_1 + e'_1 \eta + f'_1 \vartheta, \\
\mu'_1 &= b_1 + e_1 \varrho \eta + f_1 \varrho^2 \vartheta, & \mu''_1 &= b'_1 + e'_1 \varrho \eta + f'_1 \varrho^2 \vartheta, \\
\nu'_1 &= b_1 + e_1 \varrho^2 \eta + f_1 \varrho \vartheta, & \nu''_1 &= b'_1 + e'_1 \varrho^2 \eta + f'_1 \varrho \vartheta,
\end{align*}
\[
e_1 = c_1 + d_1 \varrho, \qquad f_1 = c_1 + d_1 \varrho^2, \qquad e'_1 = c'_1 + d'_1 \varrho, \qquad f'_1 = c'_1 + d'_1 \varrho^2.
\]
Das Product dieser drei Factoren in (14.) ist $= \lambda^2 \mu^2 \nu^2 a^2 \boldsymbol{G} = a^6 a_1^2 \boldsymbol{G}$, folglich hat man
\[
a_1^2 \boldsymbol{G} = \left\{a_1 \mathfrak{u} + \frac{\lambda'_1}{a^2} \mathfrak{v} + \frac{\lambda''_1}{a^2} \mathfrak{w}\right\} \left\{a_1 \mathfrak{u} + \frac{\mu'_1}{a^2} \mathfrak{v} + \frac{\mu''_1}{a^2} \mathfrak{w}\right\} \left\{a_1 \mathfrak{u} + \frac{\nu'_1}{a^2} \mathfrak{v} + \frac{\nu''_1}{a^2} \mathfrak{w}\right\}.
\]

Es sind jetzt zwei Behauptungen zu beweisen: erstlich, daß
\[
\frac{b_1}{a^2}, \quad \frac{c_1}{a^2}, \quad \frac{d_1}{a^2}, \quad \frac{b'_1}{a^2}, \quad \frac{c'_1}{a^2}, \quad \frac{d'_1}{a^2}
\]
\emph{ganze} Zahlen sind, und zweitens, daß
\[
\frac{c_1}{a^2} \cdot \frac{d'_1}{a^2} - \frac{c'_1}{a^2} \cdot \frac{d_1}{a^2} = a_1
\]
ist. Man sieht, daß, sobald diese beiden Behauptungen bewiesen sein werden, die Richtigkeit des Satzes außer Zweifel gestellt sein wird. Wir beginnen mit dem Beweise der zweiten Behauptung.

Dieselbe verlangt nichts anders zu beweisen, als daß die Determinante des lineären Systems
\Pg{28:322}%
\[ \left\{\begin{array}{lll} a_1, & \frac{\lambda'_1}{a^2}, & \frac{\lambda''_1}{a^2} \\[1ex] a_1, & \frac{\mu'_1}{a^2}, & \frac{\mu''_1}{a^2} \\[1ex] a\;,\Sic{149} & \frac{\nu'_1}{a^2}, & \frac{\nu''_1}{a^2} \end{array}\right\} = (\boldsymbol{S}.), \]

$= -9pa_1^2$ ist. Diese Determinante des Systems $(\boldsymbol{S}.)$, deren Werth wir suchen und welche für den Augenblick durch $\boldsymbol{D}$ bezeichnet werden mag, ist offenbar $= \frac{1}{a^6}$ mal die Determinante desjenigen Systems, welches aus den 9 Coëfficienten der drei correspondirenden Ausdrücke (14.) gebildet werden kann. Diese letztere Determinante ist ihrerseits gleich $\lambda^2\mu^2\nu^2$ mal die Determinante desjenigen Systems, in welches die drei correspondirenden Factoren von $a^2\boldsymbol{F}$ durch die Substitution (1.) übergehen: eines Systems, welches folglich aus den beiden Systemen
\[ \left\{\begin{array}{lll} a, & \lambda', & \lambda'' \\ a, & \mu', & \mu'' \\ a, & \nu', & \nu'' \end{array}\right\} = (\boldsymbol{T}.) \]
und (1.) zusammengesetzt ist. Da nun die Determinante von (1.) $= 1$ und die von $(\boldsymbol{T}.)$ nach der Voraussetzung $= -9pa^2$ ist, so erhält man $\boldsymbol{D} = \frac{1}{a^6}\pdot\lambda^2\mu^2\nu^2\pdot(-9pa^2)$. Aber $\lambda^2\mu^2\nu^2 = a^4a_1^2$, folglich $\boldsymbol{D} = -9pa_1^2$; was zu beweisen war.

Um die erste Behauptung zu beweisen, entwickle ich das Product der drei Factoren (14.), von welchem Product, da es $= a^6a_1^2\boldsymbol{G}$ ist, nach Potenzen und Producten der Variabeln $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$ geordnet, alle Coëfficienten, selbst abgesehen von den numerischen Multiplicatoren 3, durch $a^6a_1^2$ theilbar sein werden. Betrachtet man in der Entwicklung dieses Products namentlich die Coëfficienten von $\mathfrak{u}^2\mathfrak{v}$, $\mathfrak{u}\mathfrak{v}^2$ und $\mathfrak{v}^3$, so zeigt sich, daß die folgenden drei Congruenzen:
\begin{gather*}
b_1 \equiv 0 \;(\mathrm{mod.}\,a^2), \qquad b_1^2 \equiv pe_1f_1 \;(\mathrm{mod.}\,a^4), \\
b_1^3 + pp_1e_1^3 + pp_2f_1^3 - 3pb_1e_1f_1 \equiv 0 \;(\mathrm{mod.}\,a^6)
\end{gather*}
Statt finden, von denen die erste schon zeigt, daß $b_1$ durch $a^2$ theilbar ist. Vermöge der ersten und zweiten nimmt die dritte Congruenz die einfachere Gestalt
\[ pp_1e_1^3 + pp_2f_1^3 \equiv 0 \;(\mathrm{mod.}\,a^6) \quad \text{an.} \tag*{(15.)} \]

Ich behaupte, daß die complexen Zahlen $e_1$ und $f_1$ beide durch $a^2$ theilbar sind. In der That: es sei $\omega$ irgend ein \emph{complexer} Primfactor von $a^2$, und $\omega^n$ die höchste in $a^2$ aufgehende Potenz von $\omega$. Wäre nun z. B. \Pg{28:323}$e_1$ nicht durch $\omega^n$, sondern nur durch eine niedrigere Potenz von $\omega$ theilbar, so müßte der Exponent der höchsten in $e_1^3$ aufgehenden Potenz von $\omega$ wenigstens um 3 Einheiten kleiner sein als $3n$, also müßte für $pp_1e_1^3$ dieser Exponent wenigstens um eine Einheit kleiner sein als $3n$, folglich müßte wegen der Congruenz (15.), welche auch nach dem Modul $\omega^{3n}$ Statt findet, auch der höchste Exponent von $\omega$ für $pp_2f_1^3$ wenigstens um 1 kleiner sein als $3n$; und um so mehr gilt dies also von $f_1^3$.\footnote{Da $pp_1 = p_1^2p_2$ ist, so kann dieser Factor höchstens das Quadrat von $\omega$ hinzubringen, nämlich $\omega^2$, wenn $\omega = p_1$, $\omega$, wenn $\omega = p_2$ und gar kein neues $\omega$, wenn $\omega$ von $p_1$ sowohl als von $p_2$ verschieden ist.} Da also der höchste Exponent von $\omega$ in $e_1$ sowohl als in $f_1$ kleiner als $n$ wäre, so müßte er im Producte $e_1f_1$ wenigstens um 2, also in $pe_1f_1$ wenigstens um eine Einheit unter $2n$ liegen\footnote{Der Factor $p = p_1p_2$ bringt ein einziges neues $\omega$ hinzu, wenn $\omega = p_1$ oder $= p_2$; in andern Fällen bringt dieser Factor gar kein neues $\omega$ hinzu.}. Dies letztere widerstreitet aber der Congruenz $pe_1f_1 \equiv 0 \;(\mathrm{mod.}\,a^4)$, welche aus den beiden ersten der oben aufgestellten Congruenzen folgt. Mithin ist die obige Annahme falsch, und es ist in der That $e_1$ durch $\omega^n$ theilbar; folglich ist, da dieses Raisonnement für jeden complexen Primfactor von $a^2$ gilt, auch $e_1$ durch $a^2$ theilbar. Aber $e_1 = c_1 + d_1\varrho$, und $a^2$ ist reell, folglich sind auch $c_1$ und $d_1$ durch $a^2$ theilbar. Untersucht man statt der Coëfficienten von $\mathfrak{u}^2\mathfrak{v}$, $\mathfrak{u}\mathfrak{v}^2$, $\mathfrak{v}^3$ die von $\mathfrak{u}^2\mathfrak{w}$, $\mathfrak{u}\mathfrak{w}^2$, $\mathfrak{w}^3$, und wendet wörtlich dieselben Schlußfolgen an, mit dem einzigen Unterschiede, daß man die Buchstaben $b_1$, $e_1$, $f_1$ accentuirt, so zeigt sich, daß $b'_1$, $c'_1$, $d'_1$ durch $a^2$ theilbar sind. Der Satz ist also vollständig bewiesen.

Wir bemerken, daß Alles, was der Lehrsatz behauptet, auch durch Rechnung, d. h. durch wirkliche Substitution von (1.) abgeleitet werden kann. Da jedoch diese Rechnung sehr mühsam und weitläufig ist, und jedes durch Rechnung gewonnene Resultat mehr oder weniger den Schein des Zufälligen an sich trägt, so glaubten wir besser zu thun, wenn wir den Beweis des Satzes bloß auf eine Reihe von Schlüssen gründeten.

An den eben bewiesenen Fundamentalsatz, durch welchen erst eine Behandlung der associirten Formen möglich wird, schließen sich folgende Betrachtungen an.

Wenn sich unter einer Reihe von beliebig vielen \emph{aequivalenten} ternären cubischen Formen eine einzige \emph{associirte} Form befindet, so sind sie alle associirte Formen; und umgekehrt, wenn irgend eine derselben der Form $\varPhi$ \emph{nicht associirt} ist, so kann es auch keine derselben sein.

\leavevmode \Pg{28:324}Wenn eine associirte Form einer zweiten und diese einer dritten aequivalent ist, so ist auch die erste der dritten aequivalent. Es gehe die Form $\boldsymbol{F}$ durch eine Substitution $\boldsymbol{S}$, deren Determinante $=1$ ist, in die Form $\boldsymbol{G}$ über, und es gehe $\boldsymbol{G}$ durch eine Substitution $\boldsymbol{T}$, deren Determinante ebenfalls $=1$ ist, in die Form $\boldsymbol{H}$ über: sodann geht offenbar $\boldsymbol{F}$ in $\boldsymbol{H}$ über, durch die aus $\boldsymbol{S}$ und $\boldsymbol{T}$ zusammengesetzte Substitution, welche wir durch $\boldsymbol{S}\times\boldsymbol{T}$ bezeichnen; die Coëfficienten dieser neuen Substitution sind nothwendig ganze Zahlen, weil die von $\boldsymbol{S}$ und $\boldsymbol{T}$ als solche vorausgesetzt werden, und ihre Determinante ist gleich dem Producte der Determinanten der beiden Substitutionen $\boldsymbol{S}$ und $\boldsymbol{T}$, also $=1$; folglich sind die beiden Formen $\boldsymbol{F}$ und $\boldsymbol{H}$ in der That aequivalent.

Wenn in einer Reihe von beliebig vielen associirten Formen jede ihrer folgenden aequivalent ist, so ist auch die erste der letzten und jede beliebige Form dieser Reihe jeder beliebigen andern derselben Reihe aequivalent.

Alle der Form $\varPhi$ associirten Formen können folglich in \emph{Classen} eingetheilt werden, wenn man je zwei associirte Formen in dieselbe oder in verschiedene Classen aufnimmt, je nachdem sie aequivalent sind, oder nicht. Die Form $\varPhi$ selbst, mit allen ihren aequivalenten Formen, bildet die erste Classe. Sind nun noch außerdem associirte Formen vorhanden, so nehme man irgend eine von ihnen; sie bildet mit allen ihr aequivalenten Formen die zweite Classe. Von den dann noch vorhandenen nehme man wiederum irgend eine und vereinige sie mit allen ihr aequivalenten in die dritte Classe, und so weiter fort, bis alle associirten Formen erschöpft sind. Wenn man, nachdem diese Classification ausgeführt ist, aus jeder Classe \emph{eine} Form nach Belieben herausnimmt, so wird ein solches System offenbar die doppelte Eigenschaft haben, daß jede associirte Form einer, aber auch nur einer von ihnen aequivalent ist.

III. Wenn man aus einer associirten Form $\boldsymbol{F}$ zwei andere bildet, indem man von den drei lineären Factoren, in welche sich $a^2\boldsymbol{F}$ zerlegen läßt, den \emph{zweiten} zum \emph{ersten} (also auch den dritten zum zweiten, den ersten zum dritten), oder den \emph{dritten} zum \emph{ersten} (also auch den ersten zum zweiten, den zweiten zum dritten) macht, so heißen, $\boldsymbol{F}$ mitgerechnet, diese drei Formen \emph{correspondirende Formen;} das Schema für correspondirende Formen ist, wenn man die drei lineären Formen von $a^2\boldsymbol{F}$ durch 1, 2, 3 bezeichnet,
\[ \begin{array}{ccc} 1, & 2, & 3 \\ \hline 2, & 3, & 1 \\ \hline 3, & 1, & 2 \\ \hline \end{array} \]
\Pg{28:325}Obgleich correspondirende Formen in Beziehung auf ihre Coëfficienten vollkommen mit einander übereinstimmen, so werden sie doch in der gegenwärtigen Theorie als \emph{verschiedene} Formen angesehen. Damit zwei associirte Formen als \emph{identisch} betrachtet werden können, ist nöthig, daß man sich die Producte aus den Formen in die Quadrate ihrer ersten Coëfficienten auf die Weise in Factoren zerlegt vorstellt, daß der erste Factor mit dem ersten Factor, der zweite mit dem zweiten, der dritte mit dem dritten übereinstimmt. In demselben Sinne ist Alles zu nehmen, was später über Transformation der associirten Formen gesagt werden wird. Wenn wir z. B. von Transformationen sprechen, welche eine associirte Form $\boldsymbol{F}$ in sich selbst übergehen lassen, so meinen wir immer solche, welche, abgesehen von constanten Multiplicatoren, jeden der drei lineären Factoren in sich selbst verwandeln, während die übrigen Substitutionen (wenn es deren geben sollte), welche eine Vertauschung der Linearfactoren bewirken, nicht sowohl als Transformationen von $\boldsymbol{F}$ in sich selbst, sondern vielmehr als Transformationen von $\boldsymbol{F}$ in eine ihrer correspondirenden Formen betrachtet werden. Eben so: wenn die associirte Form $\boldsymbol{F}$ in die Form $\boldsymbol{G}$ durch die Substitution $\boldsymbol{S}$ übergeht und wir suchen alle Substitutionen, welche dieselbe Wirkung hervorbringen, so meinen wir nur solche, welche den zu $\boldsymbol{G}$ gehörigen Linearfactoren \emph{dieselbe} Ordnung bewahren, die sie durch die Substitution $\boldsymbol{S}$ erhalten haben, während die übrigen vielmehr als Substitutionen von $\boldsymbol{F}$ in eine der $\boldsymbol{G}$ correspondirende Form angesehen werden. Die Wichtigkeit dieser Unterscheidung zeigt sich besonders bei der Classification der associirten Formen, und ihre Vernachlässigung kann zu großen Verwirrungen Anlaß geben. Bei den quadratischen Formen ist eine solche Unterscheidung überflüssig, weil \emph{nie} eine quadratische Form sich selbst in dem Sinne (eigentlich) aequivalent sein kann, daß ihre Linearfactoren bei der Substitution eine Vertauschung erlitten (verglichen\Sic{150} \emph{Dirichlet}, „Sur les formes quadratiques. §.~11. Remarque.” im 24ten Bande dieses Journals), so daß je zwei Formen, welche durch Permutation der beiden Linearfactoren aus einander entstehen, immer in verschiedene Classen gehören würden und daß man also auf nichts anders hinauskäme, als jede Classe doppelt zu schreiben; was gar keinen Vortheil gewähren würde. Ganz anders verhält es sich hier bei den cubischen Formen; für gewisse associirte Formen können die drei correspondirenden Formen aequivalent sein, während dies für andere associirte Formen nicht der Fall ist; in gewissen Fällen können also drei correspondirende Formen in dieselbe Classe gehören, während sie in andern Fällen in drei verschiedene \Pg{28:326}Classen gerechnet werden müssen. Die Form $\varPhi$ z. B. befindet sich immer in dem ersten Falle, denn sie geht in ihre correspondirenden Formen durch die Substitutionen resp.
\[
\left\{\begin{array}{rrr} 1, & 0, & 0 \\ 0, & 0, & -1 \\ 0, & 1, & -1 \end{array}\right\}, \qquad
\left\{\begin{array}{rrr} 1, & 0, & 0 \\ 0, & -1, & 1 \\ 0, & -1, & 0 \end{array}\right\}
\]
über, welche beide die Determinante $= +1$ haben. Wir verbreiten uns über diesen Gegenstand ausführlich, weil er eine Unterscheidung betrifft, die in den frühern Gebieten der Zahlentheorie kein Analogon findet und welche für die gesammte Theorie der höhern Formen von Wichtigkeit ist. Sie ist einfach genug; aber die Unterlassung derselben muß, wie schon bemerkt, zu Verwirrungen führen, indem sie Classen von Formen zusammenfallen läßt, die ihrer Natur nach getrennt dastehen.

Der Einfachheit wegen bleiben von unserer Untersuchung alle diejenigen associirten Formen als \emph{uneigentliche Formen} ausgeschlossen, in welchen die Coëfficienten von $u^3$, $v^3$, $w^3$, $uvw$ sämmtlich gerade und wo zugleich in jeder der drei binären cubischen Formen, welche man erhält, wenn man nach und nach $u = 0$, $v = 0$, $w = 0$ setzt, die beiden mittleren Coëfficienten entweder beide zugleich gerade, oder beide zugleich ungerade sind; solche uneigentliche Formen können für alle möglichen Werthe der Variabeln nur ausschließlich \emph{geraden} Zahlen gleich werden, während die übrigen Formen, welche wir als \emph{eigentlich} bezeichnen, sowohl geraden als ungeraden Zahlen gleich werden können. Es folgt hieraus, daß jede einer uneigentlichen Form aequivalente Form ebenfalls eine uneigentliche Form sein muß; alle uneigentlichen Formen sind also in gewissen Classen enthalten, während die übrigen Classen, zu denen immer die Classe der Grundform $\varPhi$ (die Fundamentalclasse) gehört, die eigentlichen Formen enthalten. Wir betrachten nur die eigentlichen Formen; und wenn wir in der Folge bloß von associirten Formen reden, so meinen wir solche, in denen \emph{nicht} zugleich die Bedingungen erfüllt sind, daß die Coëfficienten von $u^3$, $v^3$, $w^3$, $uvw$ sämmtlich gerade und in jeder der oben bezeichneten binären Formen die mittleren Coëfficienten beide gerade oder beide ungerade sind. Wir empfehlen übrigens Dem, welcher diese Untersuchungen üben will, die Behandlung der uneigentlichen associirten Formen.

\par\Needspace{10\baselineskip}%
\Pg{28:327}%
\Keep\Sub{Von der Darstellung der Zahlen durch associirte Formen.}

\Keep\Sec{§.~6.}{§ 6}

Nachdem in dem vorigen Paragraph die einfachsten Eigenschaften der associirten Formen behandelt worden sind, gehen wir zu der Theorie der Darstellung von ganzen Zahlen durch associirte Formen über.

Eine reelle ganze Zahl $\boldsymbol{M}$ heißt durch eine associirte Form $\boldsymbol{F}$ \emph{darstellbar,} wenn man ihren Variabeln solche reelle ganze Werthe $u = \alpha$, $v = \beta$, $w = \gamma$ geben kann, daß für dieselben der Werth der Form $= \boldsymbol{M}$ wird. Die Darstellung heißt eine \emph{eigentliche,} wenn die Werthe der Variabeln $\alpha$, $\beta$, $\gamma$ keinen gemeinschaftlichen Theiler haben; im entgegengesetzten Falle eine \emph{uneigentliche}. Wenn $\boldsymbol{M}$ durch $\boldsymbol{F}$ darstellbar ist, so ist auch $-\boldsymbol{M}$ durch $\boldsymbol{F}$ darstellbar, und auf eben so viele Arten; denn man braucht den Variabeln nur entgegengesetzte Werthe $-\alpha$, $-\beta$, $-\gamma$ zu geben. Wir betrachten zuerst die eigentlichen, später die uneigentlichen Darstellungen.

I. \emph{Hülfssatz.} „Wenn $\alpha$, $\beta$, $\gamma$ drei gegebene ganze Zahlen ohne gemeinschaftlichen Theiler sind, so kann man immer auf unendlich viele Arten 6 ganze Zahlen $\alpha'$, $\beta'$, $\gamma'$, $\alpha''$, $\beta''$, $\gamma''$ finden, von der Art, daß die Determinante des lineären Systems
\[
\tag*{(1.)} \left\{\begin{array}{lll} \alpha, & \alpha', & \alpha'' \\ \beta, & \beta', & \beta'' \\ \gamma, & \gamma', & \gamma'' \end{array}\right\} = \boldsymbol{S}
\]
der positiven Einheit gleich wird.”

Wir bezeichnen das eben geschriebene lineäre System durch $\boldsymbol{S}$, seine Determinante
\[
\alpha(\beta'\gamma'' - \beta''\gamma') + \beta(\alpha''\gamma' - \alpha'\gamma'') + \gamma(\alpha'\beta'' - \alpha''\beta')
\]
durch $\varDelta$; dann sind $\alpha'$ etc. so zu bestimmen, daß $\varDelta = 1$ wird. Nach \emph{Gauß} „Disquisitiones arithm. No.~40.” kann man, da $\alpha$, $\beta$, $\gamma$ keinen gemeinschaftlichen Theiler haben, drei ganze Zahlen $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ so bestimmen, daß $\alpha\boldsymbol{A} + \beta\boldsymbol{B} + \gamma\boldsymbol{C} = 1$ wird, und nach Disq. arithm. No.~279. kann man ganze Werthe für $\alpha'$, $\beta'$ etc. finden, welche den Gleichungen $\beta'\gamma'' - \beta''\gamma' = \boldsymbol{A}$, $\alpha''\gamma' - \alpha'\gamma'' = \boldsymbol{B}$, $\alpha'\beta'' - \alpha''\beta' = \boldsymbol{C}$ genügen: folglich kann man in der That ganze Werthe von $\alpha'$, $\beta'$ etc. bestimmen, welche $\varDelta = 1$ machen. Alles kommt also nur darauf an, aus \emph{einer} Lösung des Problems alle möglichen abzuleiten. Setzen wir zu dem Ende ein bestimmtes der Systeme $\boldsymbol{S}$, in denen die ersten Coëfficienten der drei Horizontalreihen resp. $\alpha$, $\beta$, $\gamma$ sind, mit \Pg{28:328}dem Systeme
\[ \left\{\begin{array}{lll} \boldsymbol{I}, & \boldsymbol{K}, & \boldsymbol{L} \\ \boldsymbol{I}', & \boldsymbol{K}', & \boldsymbol{L}' \\ \boldsymbol{I}'', & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} = \boldsymbol{T} \]
zusammen, und sehen welche Bedingung die Coëfficienten des Systems $\boldsymbol{T}$ erfüllen müssen, damit das aus der Zusammensetzung entstehende System ebenfalls resp. $\alpha$, $\beta$, $\gamma$ zu ersten Coëfficienten seiner drei Horizontalreihen hat. Diese Bedingung ist ausgesprochen durch die folgenden drei Gleichungen:
\[ \alpha\boldsymbol{I} + \alpha'\boldsymbol{I}' + \alpha''\boldsymbol{I}'' = \alpha, \quad \beta\boldsymbol{I} + \beta'\boldsymbol{I}' + \beta''\boldsymbol{I}'' = \beta, \quad \gamma\boldsymbol{I} + \gamma'\boldsymbol{I}' + \gamma''\boldsymbol{I}'' = \gamma, \]
welche für $\boldsymbol{I}, \boldsymbol{I}', \boldsymbol{I}''$ die vollkommen bestimmten Werthe $\boldsymbol{I} = 1$, $\boldsymbol{I}' = 0$, $\boldsymbol{I}'' = 0$ liefern. Damit aber die Determinante des zusammengesetzten Systems ebenfalls $= 1$ wird, ist nöthig, daß die Determinante des Systems $\boldsymbol{T}$, nämlich die des Systems
\[ \tag*{(2.)} \left\{\begin{array}{lll} 1, & \boldsymbol{K}, & \boldsymbol{L} \\ 0, & \boldsymbol{K}', & \boldsymbol{L}' \\ 0, & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} = \boldsymbol{T}, \]
$= 1$, also daß $\boldsymbol{K}'\boldsymbol{L}'' - \boldsymbol{K}''\boldsymbol{L}' = 1$ ist. Wenn man daher nach und nach statt $\boldsymbol{K}$ und $\boldsymbol{L}$ alle möglichen ganzen Zahlen und statt $\boldsymbol{K}'$, $\boldsymbol{L}'$, $\boldsymbol{K}''$, $\boldsymbol{L}''$ alle ganzen Zahlen setzt, welche der Bedingung
\[ \tag*{(3.)} \boldsymbol{K}'\boldsymbol{L}'' - \boldsymbol{K}''\boldsymbol{L}' = 1 \]
genügen, und mit allen diesen unendlich vielen Systemen $\boldsymbol{T}$ das ursprüngliche System $\boldsymbol{S}$ zusammensetzt, so erhält man lauter neue Systeme, welche alle der Bedingung genügen, daß ihre drei ersten Coëfficienten $\alpha$, $\beta$, $\gamma$ sind und daß ihre Determinante $= 1$ ist. Umgekehrt behaupte ich, daß man auf diese Weise alle Systeme erhält, welche den beiden eben erwähnten Bedingungen genügen; und keines derselben doppelt. Um diese Behauptung zu erweisen, ist nur nöthig, zu zeigen, daß man, wenn $\boldsymbol{S}'$ irgend ein zweites von $\boldsymbol{S}$ verschiedenes System bezeichnet, dessen erste Coëfficienten (und wir verstehen darunter immer die drei Coëfficienten der ersten Verticalreihe) $\alpha$, $\beta$, $\gamma$ sind, und dessen Determinante $= 1$ ist, immer ein System von der Form $\boldsymbol{T}$ (2.) und nur ein einziges aufstellen kann, welches mit $\boldsymbol{S}$ zusammengesetzt das System $\boldsymbol{S}'$ hervorbringt. Bildet man das umgekehrte System des Systems $\boldsymbol{S}$, welches nicht unpassend durch $\frac{1}{\boldsymbol{S}}$ bezeichnet werden kann, so wird dieses System ganze Coëfficienten und die Einheit zur Determinante haben, weil die Determinante von $\boldsymbol{S}$ der Einheit gleich ist; dieses letztere System mit $\boldsymbol{S}'$ zusammengesetzt giebt ein drittes System, ebenfalls mit ganzen Coëfficienten und \Pg{28:329}der Determinante $= 1$, welches durch $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$ bezeichnet sein wird. Das System $\boldsymbol{S}$, mit diesem dritten Systeme zusammengesetzt, bringt das System $\boldsymbol{S}'$ hervor. In der That ist
\[
\boldsymbol{S} \times \left(\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'\right) = \boldsymbol{S} \times \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}' = \left\{\begin{array}{l} 1, 0, 0 \\ 0, 1, 0 \\ 0, 0, 1 \end{array}\right\} \times \boldsymbol{S}' = \boldsymbol{S}'.
\]
Aber es giebt auch nur dies einzige System, mit welchem $\boldsymbol{S}$ zusammengesetzt $\boldsymbol{S}'$ hervorbringt; denn es sei $\boldsymbol{X}$ irgend ein noch unbekanntes System, welches der Bedingung $\boldsymbol{S} \times \boldsymbol{X} = \boldsymbol{S}'$ genügt: setzt man $\frac{1}{\boldsymbol{S}}$ mit beiden Seiten dieser Gleichung zusammen und bemerkt, daß $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S} \times \boldsymbol{X} = \boldsymbol{X}$ ist, so erhält mau\Sic{151} $\boldsymbol{X} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$. Es bleibt also nur noch zu zeigen, daß das System $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$ in der Form (2.) enthalten ist. Es sei dieses System $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}' = \left\{\begin{array}{lll} \boldsymbol{I}, & \boldsymbol{K}, & \boldsymbol{L} \\ \boldsymbol{I}', & \boldsymbol{K}', & \boldsymbol{L}' \\ \boldsymbol{I}'', & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\}$; da $\boldsymbol{S}$ mit dem eben geschriebenen Systeme zusammengesetzt $\boldsymbol{S}'$ hervorbringt, also ein System, dessen erste Coëfficienten $\alpha$, $\beta$, $\gamma$ sind, so folgt, wie oben, $\boldsymbol{I} = 1$, $\boldsymbol{I}' = 0$, $\boldsymbol{I}'' = 0$; und da die Determinante des Systems $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$ der Einheit gleich ist, so hat man nothwendig $\boldsymbol{K}'\boldsymbol{L}'' - \boldsymbol{K}''\boldsymbol{L}' = 1$. Unsere Behauptung ist also jetzt vollständig erwiesen.

Da das System (2.) seinerseits in die beiden Systeme
\[
\left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & \boldsymbol{K}', & \boldsymbol{L}' \\ 0, & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} \times \left\{\begin{array}{lll} 1, & \boldsymbol{K}, & \boldsymbol{L} \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{array}\right\}
\]
zerlegt werden kann, so können wir das Resultat der Untersuchung in folgendem Satze aussprechen:

„Es giebt immer unendlich viele lineäre Systeme dritter Ordnung, d. h. mit drei Variabeln und ganzen Coëfficienten, deren drei erste Coëfficienten $\alpha$, $\beta$, $\gamma$ sind und deren Determinante $= 1$ ist; und bezeichnet man durch $\boldsymbol{S}$ irgend eines derselben, so erhält man sie alle nach der Reihe, wenn man das System $\boldsymbol{S}$ mit den beiden Systemen
\[
\left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & \varphi, & \chi \\ 0, & \psi, & \omega \end{array}\right\} \times \left\{\begin{array}{lll} 1, & m, & n \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{array}\right\} \tag*{(4.)}
\]
zusammensetzt, in welchen $\varphi$, $\chi$, $\psi$, $\omega$ alle ganzen Zahlen, die der \Pg{28:330}Gleichung $\varphi\omega - \chi\psi = 1$ genügen, und $m$, $n$ alle möglichen ganzen Zahlen vorstellen.”

II. \emph{Aufgabe.} „Wenn $a$ eine gegebene ganze Zahl ist: alle ganzen Zahlen $c$, $c'$, $d$, $d'$ zu finden, welche der Bedingung $cd' - c'd = a$ genügen.”

Die Aufgabe kommt darauf hinaus, alle lineären Systeme zweiter Ordnung $\left\{\begin{array}{ll} c, & c' \\ d, & d' \end{array}\right\}$ zu finden, deren Coëfficienten ganz sind und deren Determinante $= a$ ist. Es ist leicht, die Existenz solcher Systeme einzusehen; denn man braucht nur $c$, $c'$ ganz beliebig anzunehmen, doch so, daß ihr größter gemeinschaftlicher Theiler in $a$ aufgeht, und kann dann immer $d$, $d'$ auf unendlich viele Arten dazu bestimmen. Wenn man eines dieser Systeme $\left\{\begin{array}{ll} c, & c' \\ d, & d' \end{array}\right\}$ mit allen möglichen Systemen $\left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\}$ zusammensetzt, deren Determinante $\varphi\omega - \chi\psi = 1$ ist, so erhält man unendlich viele Systeme, deren Determinante $= a$ ist; alle auf diese Weise entstehenden Systeme $\left\{\begin{array}{ll} \boldsymbol{C}, & \boldsymbol{C}' \\ \boldsymbol{D}, & \boldsymbol{D}' \end{array}\right\}$ bezeichnen wir als eine \emph{Gruppe} von Systemen. Alle Systeme einer Gruppe sind folglich in den Formeln
\begin{align*}
\boldsymbol{C} &= c\varphi + c'\psi, & \boldsymbol{C}' &= c\chi + c'\omega, \\
\boldsymbol{D} &= d\varphi + d'\psi, & \boldsymbol{D}' &= d\chi + d'\omega
\end{align*}
enthalten. Es sei $t$ der größte gemeinschaftliche Theiler der beiden Zahlen $c$ und $c'$, so daß, wegen der Gleichung $cd' - c'd = a$, $t$ ein Factor von $a$ sein wird; es sei $a = tt'$. Da $\frac{c}{t}$, $\frac{c'}{t}$ relative Primzahlen sind, so hat die Gleichung $\frac{c}{t}\varphi + \frac{c'}{t}\psi = 1$, d. h. die Gleichung $\boldsymbol{C} = t$, unendlich viele Auflösungen $\varphi$ und $\psi$; wird eine dieser Auflösungen durch $\varphi_0$, $\psi_0$ bezeichnet, so ist die allgemeine Auflösung der Gleichung $\boldsymbol{C} = t$:
\[ \varphi = \varphi_0 - k\frac{c'}{t}, \quad \psi = \psi_0 + k\frac{c}{t}. \]
Soll nun nach\Sic{152} $\boldsymbol{C}' = 0$ sein, so muß man, damit die Gleichung $\varphi\omega - \chi\psi = 1$ erfüllt werde, nothwendig $\chi = -\frac{c'}{t}$, $\omega = \frac{c}{t}$ setzen. Die eben geschriebenen Werthe von $\varphi$ und $\psi$, in den Ausdruck für $\boldsymbol{D}$ gesetzt, geben
\[ \boldsymbol{D} = d\varphi_0 + d'\psi_0 + k\frac{cd' - c'd}{t} = d\varphi_0 + d'\psi_0 + kt'; \]
woraus man sieht, daß immer ein, aber auch nur ein Werth von $k$, also immer ein, aber auch nur ein System $\varphi$, $\psi$ existirt, für welches $\boldsymbol{D}$ der Bedingung
\Pg{28:331}%
\[ 0 \leqq \boldsymbol{D} < t' \]
genügt. Die Werthe von $\chi$ und $\omega$ in den Ausdruck für $\boldsymbol{D}'$ gesetzt, geben
\[ \boldsymbol{D}' = \frac{cd' - c'd}{t} = \frac{a}{t} = t'. \]
Hieraus ergiebt sich, daß immer ein System, aber nur ein System $\left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\}$ existirt, mit welchem $\left\{\begin{array}{ll} c, & c' \\ d, & d' \end{array}\right\}$ zusammengesetzt ein System von der Form
\[ \left\{\begin{array}{ll} t, & 0 \\ \xi, & t' \end{array}\right\} \tag*{(5.)} \]
hervorbringt, in welchem $t$ der größte gemeinschaftliche Theiler von $c$ und $c'$, $t' = \frac{a}{t}$ und $\xi$ eine ganze Zahl aus der Reihe
\[ 0,\ 1,\ 2,\ 3,\ \EISdots{4}\, t' - 1 \]
ist. Jede Gruppe enthält also ein System von dieser Form (5.), welches dazu dienen kann, die ganze Gruppe zu characterisiren; und bedenkt man, daß irgend ein System von der Form $\left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\}$, mit allen Systemen dieser Form zusammengesetzt, wiederum alle Systeme dieser Form hervorbringt, so sieht man, daß die Formel
\[ \left\{\begin{array}{ll} t, & 0 \\ \xi, & t' \end{array}\right\} \times \left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\} \tag*{(6.)} \]
alle Systeme derjenigen Gruppe ausdrückt, in welcher das System (5.) enthalten ist.

Von der andern Seite sieht man, daß alle Systeme, welche (5.) enthält, wenn man nach und nach statt $t$ alle Factoren der Zahl $a$, $t' = \frac{t}{a}\Sic{153}$, und zu jedem Werthe von $t$ nach und nach für $\xi$ alle Glieder der Reihe 0, 1, 2, 3, \EISdots{4}\, $t' - 1$ einführt, der Bedingung genügen, daß ihre Determinante $= a$ wird; denn diese Determinante ist $= tt' - 0\pdot\xi = a$. Jedem dieser Systeme (5.) entspricht also wirklich eine Gruppe von Systemen; so daß die Anzahl der Gruppen von Systemen, deren Determinante $= a$ ist, gleich ist der Anzahl der Systeme (5.), und daß man alle Gruppen von Systemen erhält, wenn man in die Formel (6.) statt $t$ alle Factoren von $a$ und zu jedem Factor für $\xi$ alle Zahlen der Reihe 0, 1, 2, 3, \EISdots{4}\, $t' - 1$ einführt. Es folgt hieraus, daß die Anzahl der Gruppen gleich ist der \emph{Summe der Factoren} der Zahl $a$; nämlich $= \EISsum t'$. Die in (5.) enthaltenen $\EISsum t'$ Systeme heißen \emph{reducirte Systeme mit der Determinante $a$.}

\leavevmode \Pg{28:332}Nach diesen vorbereitenden Untersuchungen kommen wir zur Darstellung der Zahlen.

III. Es sei $a$ eine reelle positive ganze Zahl, welche durch die associirte Form $\boldsymbol{G}$ darstellbar ist, wenn man den Variabeln die Werthe resp. $\alpha$, $\beta$, $\gamma$ giebt, welche ohne gemeinschaftlichen Theiler vorausgesetzt werden. Wählt man 6 ganze Zahlen $\alpha'$, $\beta'$, $\gamma'$, $\alpha''$, $\beta''$, $\gamma''$, welche der Bedingung genügen, daß die Determinante des Systems (1.) $= 1$ wird, und wendet auf die Form $\boldsymbol{G}$ die Substitution (1.) an, so erhält man eine neue, der $\boldsymbol{G}$ aequivalente Form $\boldsymbol{F}$; \emph{der erste Coëfficient dieser neuen Form wird $= a$ sein;} denn dieser erste Coëfficient ist nichts anders als der Werth der Form $\boldsymbol{G}$, wenn man statt der Variabeln resp. $\alpha$, $\beta$, $\gamma$ substituirt. Da man nach dem Obigen $\alpha'$, $\beta'$ etc. auf unendlich viele Arten bestimmen kann, so wollen wir sehen, welche Beziehung alle die unendlich vielen neuen Formen unter einander haben, in welche $\boldsymbol{G}$ durch Anwendung aller der Substitutionen übergeht, deren erste Verticalreihe $\begin{array}{c} \alpha \\ \beta \\ \gamma \end{array}$ und deren Determinante $= 1$ ist. Da alle Substitutionen dieser Art aus irgend einer von ihnen gefunden werden, wenn man diese letztere mit allen möglichen in der Formel (4.) enthaltenen Substitutionen zusammensetzt, so werden auch alle neuen Formen, deren Inbegriff wir durch ($\mathfrak{F}$) bezeichnen, aus einer derselben $\boldsymbol{F}$ hervorgehen, wenn man auf diese nach der Reihe alle Substitutionen (4.) anwendet. Da die Substitution (4.) eine zusammengesetzte ist, so wollen wir die beiden Substitutionen, in welche sie zerlegt werden kann, nach einander anwenden; also erst die Substitution
\[ v = \varphi v_1 + \chi w_1, \qquad w = \psi v_1 + \omega w_1, \tag*{(7.)} \]
in welcher $\varphi\omega - \chi\psi = 1$ ist, und dann die Substitution
\[ u = u_1 + m v_1 + n w_1, \tag*{(8.)} \]
in welcher $m$ und $n$ alle möglichen ganzen Zahlen vorstellen. Es sei, da $\boldsymbol{F}$ eine associirte Form ist und den ersten Coëfficienten $a$ hat:
\begin{gather*}
a^2 \boldsymbol{F} = (au + \lambda v + \lambda' w)(au + \mu v + \mu' w)(au + \nu v + \nu' w), \\
\lambda = b + (c + d\varrho)\eta \;\; + (c + d\varrho^2)\vartheta, \qquad \lambda' = b' + (c' + d'\varrho)\eta \;\; + (c' + d'\varrho^2)\vartheta, \\
\mu = b + (c + d\varrho)\varrho\eta + (c + d\varrho^2)\varrho^2\vartheta, \quad \mu' = b' + (c' + d'\varrho)\varrho\eta + (c' + d'\varrho^2)\varrho^2\vartheta, \\
\nu = b + (c + d\varrho)\varrho^2\eta + (c + d\varrho^2)\varrho\vartheta, \quad \nu' = b' + (c' + d'\varrho)\varrho^2\eta + (c' + d'\varrho^2)\varrho\vartheta,
\end{gather*}
wo $b$, $c$, $d$, $b'$, $c'$, $d'$ ganze Zahlen sind und $cd' - c'd = a$ ist. Es gehe $\boldsymbol{F}$ durch die Substitution (7.) in $\boldsymbol{F}_1$, und $\boldsymbol{F}_1$ durch die Substitution (8.) in die associirte Form $\boldsymbol{F}_2$ über: dann werden $a^2 \boldsymbol{F}_1$, $a^2 \boldsymbol{F}_2$ genau dieselbe Form \Pg{28:333}haben, wie $a^2\boldsymbol{F}$, indem nur andere ganze Werthe an die Stelle von $b$, $c$, $d$, $b'$, $c'$, $d'$ treten. In Beziehung auf $a^2\boldsymbol{F}_1$ gehen diese ganzen Zahlen $b$, $c$, etc. resp. in
\begin{align*}
b_1 &= b\varphi + b'\psi, & c_1 &= c\varphi + c'\psi, & d_1 &= d\varphi + d'\psi,\\
b'_1 &= b\chi + b'\omega, & c'_1 &= c\chi + c'\omega, & d'_1 &= d\chi + d'\omega
\end{align*}
über. Betrachtet man die Werthe von $c_1$, $c'_1$, $d_1$, $d'_1$ näher, so sieht man, daß das System $\left\{\begin{array}{ll} c_1, & c'_1 \\ d_1, & d'_1 \end{array}\right\}$ als zusammengesetzt aus den beiden Systemen
\[
\left\{\begin{array}{ll} c, & c' \\ d, & d' \end{array}\right\} \times \left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\}
\]
betrachtet werden kann; und da $cd' - c'd = a$ ist, so erhellet aus dem oben über die Gruppen von Systemen mit der Determinante $a$ Gesagten, daß sich unter allen den Substitutionen (7.) eine, aber auch nur eine befindet, für welche
\[
c_1 = t, \quad c'_1 = 0, \quad d_1 = \xi, \quad d'_1 = t' \tag*{($\mathfrak{A}$.)}
\]
ist, wo $tt' = a$ und $\xi$ eine Zahl aus der Reihe $0, 1, 2, 3, \EISdots{4}\, t' - 1$ ist. Wählen wir unter allen Substitutionen (7.) gerade diese bestimmte aus und wenden sie auf die Form $\boldsymbol{F}$ an, so haben in der Form $\boldsymbol{F}_1$ die Zahlen $c_1$, $c'_1$, $d_1$, $d'_1$ genau die eben geschriebenen Werthe.

Die Substitution (8.), zu welcher wir jetzt übergehen, auf die Form $\boldsymbol{F}_1$ angewandt, welche sie in $\boldsymbol{F}_2$ transformirt, läßt offenbar $c_1$, $c'_1$, $d_1$ und $d'_1$ unverändert, so daß
\[
c_2 = c_1 = t, \qquad c'_2 = c'_1 = 0, \qquad d_2 = d_1 = \xi, \qquad d'_2 = d'_1 = t'
\]
ist, während $b_1$, $b'_1$ resp. in
\[
b_2 = b_1 + ma, \qquad b'_2 = b'_1 + na \tag*{($\mathfrak{B}$.)}
\]
übergehen. In diesen letztern Formeln giebt es einen Werth von $m$, und nur einen, für welchen $0 \leqq b_2 < a$, und ebenso einen, und nur einen Werth von $n$, für welchen $0 \leqq b'_2 < a$ ist: folglich giebt es eine, und nur eine Substitution unter den unendlich vielen (8.), welche $\boldsymbol{F}_1$ in eine Form übergehen läßt, in der die beiden eben geschriebenen Bedingungen erfüllt sind.

Aus dieser Discussion folgt, daß unter der Gesammtheit der Formen ($\mathfrak{F}$.) \emph{immer eine,} und \emph{nur eine} gefunden werden kann, für welche man gleichzeitig
\[
0 \leqq b < a, \quad c = t, \quad 0 \leqq d < t', \quad 0 \leqq b' < a, \quad c' = 0, \quad d' = t' \tag*{(9.)}
\]
hat. Jede associirte Form, deren erster Coëfficient $a$ ist, und für welche die eben geschriebenen 6 Bedingungen erfüllt sind, während $tt'$ irgend eine Zerlegung der Zahl $a$ in das Product zweier (reellen) Factoren vorstellt, heißt \Pg{28:334}eine \emph{reducirte Form mit dem ersten Coëfficienten $a$,} oder eine \emph{zu $a$ gehörige reducirte Form.}

Unter der Gesammtheit der Formen ($\mathfrak{F}$.) befindet sich folglich immer eine \emph{reducirte Form,} und nur eine.

Das eben gefundene Resultat läßt sich auch so aussprechen: \emph{daß unter Voraussetzung einer eigentlichen Darstellung $\alpha$, $\beta$, $\gamma$ der Zahl $a$ durch die Form $\boldsymbol{G}$ immer eine und nur eine zu $a$ gehörige reducirte Form aufgestellt werden könne, welche der Form $\boldsymbol{G}$ aequivalent ist, und in welche $\boldsymbol{G}$ durch eine Substitution übergeht, deren drei erste Coëfficienten resp. $\alpha$, $\beta$, $\gamma$ sind.}

Umgekehrt: \emph{wenn die Form $\boldsymbol{G}$ irgend einer zu $a$ gehörigen reducirten Form $\boldsymbol{R}$ aequivalent ist, so liefert jede Transformation, welche $\boldsymbol{G}$ in $\boldsymbol{R}$ übergehen läßt, eine Darstellung der Zahl $a$ durch die Form $\boldsymbol{G}$, indem man die Variabeln der Form $\boldsymbol{G}$ den drei ersten Coëfficienten dieser Transformation resp. gleich setzt; und alle Darstellungen, welche man auf diese Weise aus Substitutionen von $\boldsymbol{G}$ in $\boldsymbol{R}$ ableiten kann, sind verschieden.}

In der That: wenn z. B. $\boldsymbol{G}$ durch die Substitution (1.) in $\boldsymbol{R}$ übergeht, so überzeugt man sich durch die Transformation, daß der erste Coëfficient von $\boldsymbol{R}$ genau demjenigen Werthe gleich wird, welchen $\boldsymbol{G}$ annimmt, wenn man für ihre Variabeln die Werthe resp. $\alpha$, $\beta$, $\gamma$ setzt; der erste Coëfficient von $\boldsymbol{R}$ ist aber nach der Voraussetzung $= a$, folglich liefern $\alpha$, $\beta$, $\gamma$, d. h. die drei ersten Coëfficienten der Substitution wirklich eine Darstellung der Zahl $a$ durch die Form $\boldsymbol{G}$. Wäre es ferner möglich, daß sich unter den Darstellungen, welche man auf diese Weise aus den verschiedenen Transformationen von $\boldsymbol{G}$ in $\boldsymbol{R}$ ableiten kann, zwei identische befänden, so müßte es zwei verschiedene Systeme geben, in denen die drei ersten Coëfficienten des einen resp. den drei ersten Coëfficienten des andern gleich sind, und welche beide die Form $\boldsymbol{G}$ in die Form $\boldsymbol{R}$ übergehen lassen. Dies widerstreitet aber dem oben Bewiesenen, nach welchem unter den unendlich vielen, in der Zusammensetzung der Systeme (7.), (8.) enthaltenen Systemen \emph{nur ein einziges} existirt, durch welches man zu einer \emph{reducirten} Form gelangen kann. Da $\alpha$, $\beta$, $\gamma$ keinen gemeinschaftlichen Theiler haben können, weil sonst die Determinante der Transformationssysteme nicht der Einheit gleich sein könnte, so sind alle so gefundenen Darstellungen \emph{eigentliche}.

\leavevmode \Pg{28:335}Alle Darstellungen, welche man auf diese Weise aus einer bestimmten, der Form $\boldsymbol{G}$ aequivalenten reducirten Form $\boldsymbol{R}$ ableiten kann, indem man alle Substitutionen von $\boldsymbol{G}$ in $\boldsymbol{R}$ aufsucht, bilden \emph{eine \textit{Gruppe} zu der reducirten Form $\boldsymbol{R}$ \textit{gehöriger} Darstellungen}.

Nach dem bisher Erörterten läßt sich folgende allgemeine Regel zur Auffindung aller eigentlichen Darstellungen einer gegebenen positiven Zahl $a$ durch eine vorgelegte associirte Form $\boldsymbol{G}$ aufstellen.

„Man suche alle reducirten Formen mit dem ersten Coëfficienten $a$, welche der Form $\boldsymbol{G}$ aequivalent sind; dieselben seien
\[ \boldsymbol{R}, \quad \boldsymbol{R}', \quad \boldsymbol{R}'', \quad \EISdots{4} \]
Man bestimme alle möglichen Transformationen von $\boldsymbol{G}$ in $\boldsymbol{R}$; die drei ersten Coëfficienten jeder dieser Transformationen (die erste Verticalreihe) liefern eine Darstellung von $a$ durch $\boldsymbol{G}$. Man bestimme darauf alle möglichen Transformationen von $\boldsymbol{G}$ in $\boldsymbol{R}'$; die drei ersten Coëfficienten jeder dieser Transformationen liefern eine Darstellung; und so weiter fort, bis man alle der $\boldsymbol{G}$ aequivalenten reducirten Formen erschöpft hat; andere eigentliche Darstellungen, als die so gefundenen, kann es nicht geben.”

Alle diese Darstellungen sind verschieden; denn für Darstellungen derselben Gruppe ist dies schon bewiesen; und Darstellungen verschiedener Gruppen können eben so wenig identisch sein, weil es sonst zwei Substitutionen mit denselben drei ersten Coëfficienten gäbe, durch welche $\boldsymbol{G}$ in \emph{zwei} verschiedene \emph{reducirte} Formen überginge; was dem oben Bewiesenen widerstreitet.

Die Darstellung der Zahlen hängt von der Auffindung der reducirten Formen und von der Transformation der Formen ab. Diese beiden Gegenstände werden wir in den beiden folgenden Paragraphen behandeln.

\Sec{§.~7.}{§ 7}

I. „Durch jede gegebene associirte Form können immer Zahlen dargestellt werden, welche zu einer beliebig gegebenen Zahl $\boldsymbol{K}$ relative Primzahlen sind.”

Beweisen wir zuerst, daß man in jeder binären cubischen Form
\[ kx^3 + 3lx^2y + 3mxy^2 + ny^3 \]
den Variabeln $x$, $y$ solche reelle ganze Werthe geben kann, daß der Werth der Form durch eine gegebene Primzahl $q$ nicht theilbar wird: vorausgesetzt, \Pg{28:336}daß $k$, $3l$, $3m$, $n$ nicht alle vier durch $q$ theilbar und daß nicht zugleich $k$ und $n$ gerade, $l$ und $m$ ungerade sind, wenn $q = 2$ genommen wird.

Für $q = 2$ ist entweder einer der äußersten Coëfficienten z. B. $k$ ungerade; dann nehme man $x = 1$, $y = 0$: oder beide äußere Coëfficienten $k$ und $n$ sind gerade; in diesem Falle ist nothwendig eine der beiden Zahlen $l$ und $m$ gerade, die andern sind\Sic{154} ungerade; also nehme man $x = 1$, $y = 1$.

Für $q = 3$ können $k$ und $n$ nicht beide durch 3 theilbar sein. Ist $k$ durch 3 theilbar, so nehme man $x = 0$, $y = 1$: ist $n$ durch 3 theilbar, so nehme man $x = 1$, $y = 0$; und sind $k$ und $n$ beide nicht durch 3 theilbar, so passen beide Systeme.

Für $q > 3$ ist entweder einer (oder auch beide) der beiden äußern Coëfficienten z. B. $k$ nicht durch $q$ theilbar; dann nehme man $x = 1$, $y = 0$, und der Werth der Form wird nicht durch $q$ theilbar sein: oder $k$ und $n$ sind beide durch $q$ theilbar; in diesem zweiten Falle können $l$ und $m$ nicht beide durch $q$ theilbar sein. Es sei $l$ z. B. nicht durch $q$ theilbar, $m$ mag übrigens durch $q$ theilbar sein, oder nicht. Da das erste und vierte Glied der Form für jeden Werth der Variabeln durch $q$ theilbar ist, so kommt Alles darauf an, die Variabeln so zu bestimmen, daß das Product der drei Factoren
\[ x \cdot y(lx + my) \]
nicht $\equiv 0 \;(\mathrm{mod.}\,q)$ wird. Da $l$ nicht durch $q$ theilbar ist, so giebt es unter den $q^2$ Systemen, welche man erhält, wenn man $x$ und $y$ beide alle Werthe der Reihe
\[ 0,\quad 1,\quad 2,\quad 3,\quad \EISdots{4}\quad q - 1 \]
durchlaufen läßt, nur $q$ Systeme, für welche der Ausdruck $lx + my$ durch $q$ theilbar wird; denn für jedes gegebene $y$ genügt der Congruenz $lx + my \equiv 0$ $(\mathrm{mod.}\,q)$ nur ein einziges $x$; unter den $q^2$ Systemen giebt es also $q^2 - q$ solche, für welche $lx + my$ nicht durch $q$ theilbar ist. Von der andern Seite befinden sich unter den $q^2$ Systemen überhaupt nur $2q - 1$ Systeme, für welche einer der beiden Variabeln, oder beide $\equiv 0 \;(\mathrm{mod.}\,q)$ sind: aber $q^2 > 3q$, folglich um so mehr $q^2 - q > 2q - 1$; mithin bleiben immer noch Systeme übrig, für welche alle drei Factoren $x$, $y$, $lx + my$, also ihr Product nicht durch $q$ theilbar sind.

Es sei jetzt $\boldsymbol{F}$ eine gegebene associirte Form und ihre Variabeln $u$, $v$, $w$ seien so zu bestimmen, daß $\boldsymbol{F}$ nicht durch die Primzahl $q$ theilbar wird. Aus der Form $\boldsymbol{F}$ kann man drei binäre cubische Formen mit den Variabeln resp. $v$, $w$; $u$, $w$; $u$, $v$ bilden, wenn man nach und nach erst $u = 0$, dann \Pg{28:337}$v = 0$, dann $w = 0$ setzt. Es sind zwei Fälle möglich: entweder sind wenigstens in einer dieser drei binären Formen nicht alle vier Coëfficienten durch $q$ theilbar, oder in allen dreien sind sämmtliche Coëfficienten durch $q$ theilbar; in diesem zweiten Falle ist nothwendig der Coëfficient von $uvw$ nicht durch $q$ theilbar, denn sonst würden alle 10 Coëfficienten der associirten Form den gemeinschaftlichen Theiler $q$ haben; also braucht man nur $u = v = w = 1$ zu nehmen und es ist dann $\boldsymbol{F} \equiv$ dem Coëfficienten von $uvw\;(\mathrm{mod.}\,q)$, also nicht durch $q$ theilbar; wie verlangt wird. In dem ersten Falle nehme man diejenige von den drei binären Formen, oder eine von denjenigen, für welche nicht alle vier Coëfficienten durch $q$ theilbar sind und bestimme nach dem Obigen die Werthe ihrer beiden Variabeln dergestalt, daß der Werth der binären Form nicht durch $q$ theilbar wird; die dritte Variable der associirten Form setze man $= 0$, so wird der Werth der ganzen associirten Form dem der binären Form gleich, also ebenfalls nicht durch $q$ theilbar sein. Für den Fall $q = 2$ ist namentlich zu bemerken, daß unter den drei binären Formen immer nothwendig wenigstens eine ist, in welcher nicht zugleich beide äußern Coëfficienten gerade und beide mittlern Coëfficienten ungerade sind, weil sonst die associirte Form $\boldsymbol{F}$ eine \emph{uneigentliche} wäre, welche von den Untersuchungen ausgeschlossen wurde; also kann man auch für diesen speciellen Fall $q = 2$ wenigstens eine der drei binären Formen durch $q$ nicht-theilbar, nämlich ungerade machen.

Setzt man nun $\boldsymbol{K} = q^{n} q'^{n'} q''^{n''}\EISdots{4}$, wo $q$, $q'$, $q''$, \EISdots{4} verschiedene Primzahlen sind, und bezeichnet durch $\alpha$, $\beta$, $\gamma$; $\alpha'$, $\beta'$, $\gamma'$; $\alpha''$, $\beta''$, $\gamma''$; etc. etc. Systeme von Werthen von $u$, $v$, $w$, für welche resp. $\boldsymbol{F}$ nicht durch $q$, $\boldsymbol{F}$ nicht durch $q'$, $\boldsymbol{F}$ nicht durch $q''$ theilbar ist, u. s. w., so darf man nur zu gleicher Zeit $u$ den Zahlen $\alpha$, $\alpha'$, $\alpha''$, \EISdots{4} resp. nach den Moduln $q$, $q'$, $q''$, \EISdots{4}, $v \equiv \beta$, $\beta'$, $\beta''$, \EISdots{4}, $w \equiv \gamma$, $\gamma'$, $\gamma''$, \EISdots{4} resp. nach denselben Moduln congruent setzen, was nach \emph{Disq. arithm.} 33. immer möglich ist; für solche Werthe von $u$, $v$, $w$ wird der Werth der Form $\boldsymbol{F}$ weder durch $q$, noch durch $q'$, noch durch $q''$ u. s. w. theilbar, folglich zu $\boldsymbol{K}$ relative Primzahl sein. Es läßt sich immer annehmen, daß die Darstellung eine \emph{eigentliche} ist, denn im entgegengesetzten Falle braucht man nur mit dem Cubus des größten gemeinschaftlichen Theilers von $u$, $v$, $w$ zu dividiren.

II. „Wenn $\boldsymbol{I}$, $\boldsymbol{K}$, $\boldsymbol{L}$, $\boldsymbol{I}'$, $\boldsymbol{K}'$, $\boldsymbol{L}'$, $\boldsymbol{I}''$, $\boldsymbol{K}''$, $\boldsymbol{L}''$ neun ganze Zahlen sind, $q$ eine Primzahl $> 3$ ist, und in dem entwickelten und nach Potenzen und Producten der Variabeln geordneten Producte der drei Linearfactoren
\[ (\boldsymbol{I}u + \boldsymbol{K}v + \boldsymbol{L}w)(\boldsymbol{I}'u + \boldsymbol{K}'v + \boldsymbol{L}'w)(\boldsymbol{I}''u + \boldsymbol{K}''v + \boldsymbol{L}''w) \tag*{(10.)} \]
\Pg{28:338}sämmtliche 10 Coëfficienten durch $q^n$ theilbar sind, so kann dies nicht anders geschehen, als wenn die $n$ Factoren $q$ sich dergestalt auf die drei Linearfactoren vertheilen, daß in dem ersten alle drei Coëfficienten $\boldsymbol{I}$, $\boldsymbol{K}$, $\boldsymbol{L}$ durch $q^\alpha$, in dem zweiten alle drei Coëfficienten $\boldsymbol{I}'$, $\boldsymbol{K}'$, $\boldsymbol{L}'$ durch $q^\beta$, in dem dritten alle drei Coëfficienten $\boldsymbol{I}''$, $\boldsymbol{K}''$, $\boldsymbol{L}''$ durch $q^\gamma$ theilbar sind, und daß
\[ \alpha + \beta + \gamma = n \]
ist; wobei übrigens eine oder zwei von den ganzen Zahlen $\alpha$, $\beta$, $\gamma$ der Null gleich sein können.”

In einem Ausdrucke von der Form $\boldsymbol{I}u + \boldsymbol{K}v + \boldsymbol{L}w$, dessen Coëfficienten nicht alle drei durch $q$ theilbar sind, giebt es unter den $q^3$ Systemen $u$, $v$, $w$, welche man erhält, wenn man jede der drei Variabeln die Glieder der Reihe
\[ 0,\ 1,\ 2,\ 3,\ \EISdots{4}\ q - 1 \]
durchlaufen läßt, und deren Inbegriff wir durch $\varOmega$ bezeichnen, nur $q^2$ solche, für welche dieser Ausdruck $\equiv 0 \;(\mathrm{mod.}\,q)$ wird; denn zu jedem gegebenen Werthe von $v$ und $w$, deren $q^2$ sind, giebt es, wenn z. B. $\boldsymbol{I}$ nicht durch $q$ theilbar ist, nur einen einzigen Werth von $u$, der den Ausdruck $\equiv 0 \;(\mathrm{mod.}\,q)$ macht; oder wenn $\boldsymbol{K}$ nicht durch $q$ theilbar ist, so giebt es zu jedem Werthenpaare von $u$ und $w$ nur einen Werth von $v$; oder wenn $\boldsymbol{L}$ nicht durch $q$ theilbar ist, so giebt es zu jedem Werthenpaare $u$, $v$ nur ein zugehöriges $w$.

Hiernach behaupte ich zuerst, daß, unter der in dem Lehrsatze gemachten Voraussetzung, wenigstens von einem der drei Factoren (10.) die drei Coëfficienten durch $q$ theilbar sein werden. In der That, wäre dies nicht der Fall, so könnte es für jeden der drei Factoren (10.) unter den Systemen $\varOmega$ nur $q^2$ solche geben, welche ihn durch $q$ theilbar machen; also könnte es überhaupt höchstens $3q^2$ solche geben, für welche irgend einer dieser drei Factoren $\equiv 0 \;(\mathrm{mod.}\,q)$ wird; mithin gäbe es höchstens $3q^2$ Systeme unter denen $\varOmega$, welche das Product der drei Factoren (10.) $\equiv 0 \;(\mathrm{mod.}\,q)$ machen. Von der andern Seite wird aber dies Product für alle $q^3$ Systeme $\varOmega$ durch $q$ theilbar, da nach der Voraussetzung seine sämmtlichen Coëfficienten $\equiv 0 \;(\mathrm{mod.}\,q)$ sind: also müßte nothwendig
\[ 3q^2 \geqq q^3 \]
sein; was der Voraussetzung $q > 3$ widerstreitet.

Da also nothwendig in einem von den drei Linearfactoren in (10.) alle Coëfficienten durch $q$ theilbar sind, so dividire man in demselben die letzteren durch $q$ weg und schreibe den auf diese Weise erhaltenen Ausdruck an die \Pg{28:339}Stelle des alten. In dem Producte der drei Factoren, welche sich nach dieser Operation finden, werden immer noch offenbar alle 10 Coëfficienten durch $q^{n-1}$ theilbar sein; es wird also wieder einer der drei Factoren seine drei Coëfficienten durch $q$ theilbar haben; dividirt man sie durch $q$ weg und setzt den neuen Ausdruck an die Stelle des alten, so werden in dem Product der drei Ausdrücke, welche man jetzt erhält, alle 10 Coëfficienten noch durch $q^{n-2}$ theilbar sein; folglich wird wieder einer der drei Factoren seine drei Coëfficienten durch $q$ theilbar haben, welche man abermals durch $q$ wegdividiren kann; und so weiter. Setzt man diese Operation fort, bis alle $n$ Factoren $q$ erschöpft sind, so werden sich, wie leicht zu sehen, diese $n$ Factoren $q$ wirklich in der Weise auf die drei Linearfactoren (10.) vertheilen müssen, wie es der Lehrsatz behauptet. In der That liefert jeder Schritt dieser Operation für einen der drei Ausdrücke (10.) einen entsprechenden Factor $q$: entsprechen also diesen drei Ausdrücken resp. $\alpha$, $\beta$, $\gamma$ Factoren $q$, so ist $\alpha + \beta + \gamma = n$, weil die Operation aus $n$ Schritten besteht.

Dehnt man den so eben für Potenzen von Primzahlen bewiesenen Satz auf zusammengesetzte Zahlen mit mehreren Primfactoren aus, indem man ihn für jeden Primfactor besonders anwendet, so lautet er wie folgt.

„Wenn von dem Product der drei Linearfactoren in (10.) die sämmtlichen 10 Coëfficienten durch
\[ a = q^{n} q'^{n'} q''^{n''} \EISdots{4} \]
theilbar sind, wo $q$, $q'$, $q''$, \EISdots{4} verschiedene Primzahlen $> 3$ bedeuten, so ist die allgemeinste Annahme, die man machen kann,
\begin{gather*}
\boldsymbol{I}, \quad \boldsymbol{K}, \quad \boldsymbol{L} \quad \mathrm{durch} \quad q^{\alpha} q'^{\alpha'} q''^{\alpha''} \EISdots{4}, \\
\boldsymbol{I}', \quad \boldsymbol{K}', \quad \boldsymbol{L}' \quad \mathrm{durch} \quad q^{\beta} q'^{\beta'} q''^{\beta''} \EISdots{4}, \\
\boldsymbol{I}'', \quad \boldsymbol{K}'', \quad \boldsymbol{L}'' \quad \mathrm{durch} \quad q^{\gamma} q'^{\gamma'} q''^{\gamma''} \EISdots{4}
\end{gather*}
theilbar zu setzen, während
\[ \alpha + \beta + \gamma = n, \quad \alpha' + \beta' + \gamma' = n', \quad \alpha'' + \beta'' + \gamma'' = n'', \quad \textnormal{etc.\ ist.”} \]

III. „Für jede reelle ganze Zahl $a$, welche zu $3p$ relative Primzahl ist, und deren sämmtliche \emph{complexe} Primfactoren $\delta$, $\delta'$, $\delta''$, \EISdots{4} den Bedingungen
\[ \left[\frac{pp_1}{\delta}\right] = 1, \quad \left[\frac{pp_1}{\delta'}\right] = 1, \quad \left[\frac{pp_1}{\delta''}\right] = 1, \quad \mathrm{etc.}, \]
also auch den Bedingungen
\[ \left[\frac{pp_2}{\delta}\right] = 1, \quad \left[\frac{pp_2}{\delta'}\right] = 1, \quad \left[\frac{pp_2}{\delta''}\right] = 1, \quad \mathrm{etc.} \]
genügen, lassen sich zwei \emph{conjugirte} complexe Zahlen $\zeta_1$ und $\zeta_2$ finden, welche \Pg{28:340}die drei Congruenzen
\[ \zeta_1^3 \equiv pp_1, \quad \zeta_2^3 \equiv pp_2, \quad \zeta_1\zeta_2 \equiv p \;(\mathrm{mod.}\,a) \]
befriedigen.”

Man sieht leicht ein, daß die Richtigkeit unseres Satzes im Allgemeinen, d. h. für irgend einen Werth von $a$, von der des speciellen Falles abhängt, wenn $a$ Potenz einer reellen Primzahl ist; denn wenn $a$ und $a'$ zwei reelle Zahlen ohne gemeinschaftlichen Theiler sind, und
\begin{gather*}
\zeta_1^3 \equiv pp_1, \quad \zeta_2^3 \equiv pp_2, \quad \zeta_1\zeta_2 \equiv p \;(\mathrm{mod.}\,a) \quad \mathrm{und} \\
\zeta_1'^3 \equiv pp_1, \quad \zeta_2'^3 \equiv pp_2, \quad \zeta_1'\zeta_2' \equiv p \;(\mathrm{mod.}\,a')
\end{gather*}
ist, wo $\zeta_1$ mit $\zeta_2$ und $\zeta_1'$ mit $\zeta_2'$ conjugirt ist, so braucht man nur $\zeta_1''$ so anzunehmen, daß sie zugleich $\equiv \zeta_1 \;(\mathrm{mod.}\,a)$ und $\equiv \zeta_1' \;(\mathrm{mod.}\,a')$ wird, und $\zeta_2''$ der conjugirten Zahl von $\zeta_1''$ gleich zu setzen, so daß, weil $a$, $a'$ reell sind, $\zeta_2''$ zugleich $\equiv \zeta_2 \;(\mathrm{mod.}\,a)$ und $\equiv \zeta_2' \;(\mathrm{mod.}\,a')$ wird, und man wird
\[ \zeta_1''^3 \equiv pp_1 \;(\mathrm{mod.}\,aa'), \quad \zeta_2''^3 \equiv pp_2 \;(\mathrm{mod.}\,aa'), \quad \zeta_1''\zeta_2'' \equiv p \;(\mathrm{mod.}\,aa') \]
haben; also läßt sich der Gegenstand immer auf Potenzen reeller Primzahlen zurückführen.

Es sei $q$ eine von $p$ verschiedene reelle Primzahl $> 3$, und $a = q^n$. Es sei zuerst $q \equiv 2 \;(\mathrm{mod.}\,3)$, also $q$ zugleich complexe Primzahl. Da $\left[\frac{pp_1}{q}\right] = 1$ ist, so existirt eine complexe Zahl $\zeta_1$, für welche $\zeta_1^3 \equiv pp_1 \;(\mathrm{mod.}\,q^n)$ ist (Vergl. „Beweis des Reciprocitätssatzes für die cubischen Reste. §.~2.” im 27ten Bande dieses Journals), und man kann durch Hinzufügung von Vielfachen des Moduls den Fall immer so einrichten, daß $\zeta_1$ zu $p$ relative Primzahl ist\footnote{Man findet zunächst $\zeta_1$ so, daß $\zeta_1^3 \equiv pp_1 \;(\mathrm{mod.}\,q)$ ist, und dann steigt man nach einer bekannten Methode zu den höhern Potenzen des Moduls auf. (Vergl. \emph{Gauss}, Disq. arithm. 88, 101, oder \emph{Dirichlet}, Recherches sur les formes quadr. §.~9.)}. Bedeutet $\zeta_2$ die der $\zeta_1$ conjugirte Zahl, so hat man auch, da $q^n$ reell ist, $\zeta_2^3 \equiv pp_2 \;(\mathrm{mod.}\,q^n)$. Aus den beiden eben geschriebenen Congruenzen folgt durch Multiplication, wenn man $\zeta_1\zeta_2 = \psi$ setzt, so daß $\psi = \boldsymbol{N}(\zeta_1)$ \emph{reell} ist, $\psi^3 \equiv p^3 \;(\mathrm{mod.}\,q^n)$, oder
\[ (\psi - p)(\psi^2 + p\psi + p^2) \equiv 0 \;(\mathrm{mod.}\,q^n). \]
Der zweite Factor, welcher eine quadratische Form mit der Determinante $-3$ ist, kann nicht durch die Primzahl $q$ von der Form $3m + 2$ theilbar sein; mithin ist nothwendig $\psi \equiv p \;(\mathrm{mod.}\,q^n)$, d. h. $\zeta_1\zeta_2 \equiv p \;(\mathrm{mod.}\,q^n)$.

Es sei zweitens $q \equiv 1 \;(\mathrm{mod.}\,3)$ und $q = \delta_1\delta_2$, wo $\delta_1$, $\delta_2$ conjugirte complexe Primzahlen sind. Da
\Pg{28:341}%
\[ \left[\frac{pp_1}{\delta_1}\right] = 1 \quad \mathrm{und} \quad \left[\frac{pp_1}{\delta_2}\right] = 1 \]
ist, so läßt sich den beiden Congruenzen
\[ z^3 \equiv pp_1 \;(\mathrm{mod.}\,\delta_1^n), \qquad z'^3 \equiv pp_1 \;(\mathrm{mod.}\,\delta_2^n) \]
genügen; und zwar durch reelle Werthe von $z$ und $z'$. Diese beiden Congruenzen geben, wenn man überall $\varrho$ mit $\varrho^2$ vertauscht, noch die beiden folgenden:
\[ z^3 \equiv pp_2 \;(\mathrm{mod.}\,\delta_2^n), \qquad z'^3 \equiv pp_2 \;(\mathrm{mod.}\,\delta_1^n). \]
Multiplicirt man die erste mit der vierten und setzt $zz' = \psi$, so ergiebt sich
\[ \psi^3 \equiv p^3 \;(\mathrm{mod.}\,\delta_1^n), \quad \mathrm{oder} \quad (\psi - p)(\psi - \varrho p)(\psi - \varrho^2 p) \equiv 0 \;(\mathrm{mod.}\,\delta_1^n). \]
Von diesen drei Factoren können nicht zwei zugleich durch $\delta_1$ theilbar sein, weil sonst auch ihre Differenz $(1 - \varrho)p$ oder $(1 - \varrho^2)p$ oder $(\varrho - \varrho^2)p$ durch $\delta_1$ theilbar wäre, der über $q$ gemachten Voraussetzung zuwider: also ist nothwendig einer der drei Factoren durch den ganzen Modul $\delta_1^n$ theilbar, und man wird $z$ und $z'$ immer so annehmen können, daß dies der \emph{erste} ist; denn da $\varrho$ und $\varrho^2$ selbst reellen Zahlen nach dem Modul $\delta_1^n$ congruent sind, so kann man, wenn die gefundenen Werthe von $z$ und $z'$ nicht schon den ersten Factor $\psi - p$ durch $\delta_1^n$ theilbar machen, dies dadurch bewirken, daß man an die Stelle von $z'$ die der complexen Zahl $\varrho^2 z'$, oder die der complexen Zahl $\varrho z'$ congruente reelle Zahl setzt. Wählt man, nachdem dies geschehen, eine complexe Zahl $\zeta_1$, welche zugleich $\equiv z \;(\mathrm{mod.}\,\delta_1^n)$ und $\equiv z' \;(\mathrm{mod.}\,\delta_2^n)$ ist, und nimmt für $\zeta_2$ ihre conjugirte Zahl, so werden die drei Congruenzen
\[ \zeta_1^3 \equiv pp_1 \;(\mathrm{mod.}\,q^n), \qquad \zeta_2^3 \equiv pp_2 \;(\mathrm{mod.}\,q^n), \qquad \zeta_1 \zeta_2 \equiv p \;(\mathrm{mod.}\,q^n) \]
erfüllt werden. In der That ist $\zeta_1 \equiv z \;(\mathrm{mod.}\,\delta_1^n)$, also $\zeta_1^3 \equiv z^3 \equiv pp_1 \;(\mathrm{mod.}\,\delta_1^n)$, und $\zeta_1 \equiv z' \;(\mathrm{mod.}\,\delta_2^n)$, also $\zeta_1^3 \equiv z'^3 \equiv pp_1 \;(\mathrm{mod.}\,\delta_2^n)$; folglich ist die Differenz $\zeta_1^3 - pp_1$ durch die beiden relativen Primzahlen $\delta_1^n$ und $\delta_2^n$, mithin auch durch ihr Product $q^n$ theilbar. Ferner hat man, da $\zeta_2$ zu $\zeta_1$ conjugirt und $z$, $z'$ reell, also sich selbst conjugirt sind,
\[ \zeta_2 \equiv z \;(\mathrm{mod.}\,\delta_2^n), \qquad \zeta_2 \equiv z' \;(\mathrm{mod.}\,\delta_1^n), \]
folglich
\[ \zeta_2^3 \equiv z^3 \equiv pp_2 \;(\mathrm{mod.}\,\delta_2^n), \qquad \zeta_2^3 \equiv z'^3 \equiv pp_2 \;(\mathrm{mod.}\,\delta_1^n), \]
mithin auch
\[ \zeta_2^3 \equiv pp_2 \;(\mathrm{mod.}\,q^n). \]
Endlich hat man $\zeta_1 \zeta_2 \equiv zz' \;(\mathrm{mod.}\,\delta_1^n)$, also $\zeta_1 \zeta_2 \equiv \psi \equiv p \;(\mathrm{mod.}\,\delta_1^n)$: aber $\zeta_1 \zeta_2$ und $p$ sind reell, folglich kann die Differenz $\zeta_1 \zeta_2 - p$ nicht anders durch $\delta_1^n$ theilbar sein, als wenn sie zugleich durch $q^n$ theilbar ist; was zu beweisen war.

\leavevmode \Pg{28:342}Es würde nicht schwer sein, die Anzahl der Auflösungen der Congruenzen zu bestimmen; aber da die Kenntniß dieser Anzahl keinen Vortheil für unsern Zweck hat, so übergehen wir ihre Bestimmung der Kürze wegen und wenden uns zu dem Hauptgegenstande dieses Paragraphen, der Auffindung der reducirten Formen.

IV. Die bisherigen Untersuchungen dieses Paragraphen führen zu der Lösung des folgenden wichtigen Problems:

\emph{Alle reducirten Formen zu finden, deren erster Coëfficient $a$ eine gegebene positive ganze Zahl ist, die mit $2(pp_1 - pp_2)$ keinen gemeinschaftlichen Theiler hat.}

Es sei allgemein $\boldsymbol{F}$ irgend eine associirte Form mit dem ersten Coëfficienten $a$. Man setze
\[ a^2\boldsymbol{F} = (au + \lambda v + \lambda' w)(au + \mu v + \mu' w)(au + \nu v + \nu' w), \tag*{(11.)} \]
\[ \lambda = b + (c + d\varrho)\eta + (c + d\varrho^2)\vartheta, \quad \lambda' = b' + (c' + d'\varrho)\eta + (c' + d'\varrho^2)\vartheta \;\; \text{u. s. w.,} \]
wie in §.~6., während
\[ b, \;\; c, \;\; d, \;\; b', \;\; c', \;\; d' \tag*{(12.)} \]
reelle ganze Zahlen sind, die der Bedingung
\[ cd' - c'd = a \tag*{(13.)} \]
genügen. Das Problem verlangt offenbar nichts anders, als die ganzen Zahlen (12.) auf alle möglichen Arten so zu bestimmen, daß

1) in dem entwickelten und geordneten Producte der drei Factoren auf der rechten Seite in (11.) alle 10 Coëfficienten den größten gemeinschaftlichen Theiler $a^2$ haben (\emph{A}.),

2) daß die Bedingung (13.) erfüllt wird (\emph{B}.) und

3) daß den Bedingungen (9.) genügt wird, nemlich daß
\[ 0 \leqq b < a, \quad c = t, \quad 0 \leqq d < t', \quad 0 \leqq b' < a, \quad c' = 0, \quad d' = t' \tag*{(9.)} \]
ist, während $tt'$ jede mögliche Zerfällung der Zahl $a$ in das Product zweier Factoren vorstellen kann (\emph{C}).

Berücksichtigen wir zuerst hauptsächlich die Bedingung (\emph{A}.). Da in dem entwickelten Producte der drei Factoren (11.) alle Coëfficienten durch $a^2$ theilbar sein sollen, so wird dies namentlich auch von den Coëfficienten von $v^3$ und $w^3$ gelten, welche folgende sind:
\[ \left\{\begin{array}{l} b^3 + pp_1(c + d\varrho)^3 + pp_2(c + d\varrho^2)^3 - 3pb(c + d\varrho)(c + d\varrho^2), \\ b'^3 + pp_1(c' + d'\varrho)^3 + pp_2(c' + d'\varrho^2)^3 - 3pb'(c' + d'\varrho)(c' + d'\varrho^2). \end{array}\right. \tag*{(14.)} \]
Es sei $q$ irgend ein reeller Primfactor von $a$ und $q^n$ sei die höchste in $a$ aufgehende Potenz von $q$, so werden die beiden Ausdrücke in (14.) durch \Pg{28:343}$q^{2n}$ theilbar sein. Da wegen der Gleichung (13.) die höchste in die vier Zahlen $c$, $d$, $c'$, $d'$ zugleich aufgehende Potenz von $q$ nothwendig $\leqq \sqrt{q^n}$ sein muß, so wird entweder für die beiden Zahlen $c$, $d$, oder für die beiden Zahlen $c'$, $d'$ die höchste in beide aufgehende Potenz von $q$ nothwendig $\leqq \sqrt{q^n}$ sein. Es sei dies z. B. für die beiden Zahlen $c$ und $d$ der Fall; dann wird um so mehr die höchste Potenz von $q$, welche in die drei Zahlen $b$, $c$, $d$ zugleich aufgeht und welche wir durch $q^{\mu}$ bezeichnen, $\leqq \sqrt{q^n}$ sein. Dividirt man folglich die erste der beiden Formen (14.) durch $q^{3\mu}$, welches $\leqq \sqrt{q^{3n}}$ also gewiß $< q^{2n}$ ist, und durch die Cuben der übrigen gemeinschaftlichen Factoren von $b$, $c$, $d$ fort, so wird die nach dieser Operation übrig bleibende Form immer noch durch $q$ theilbar sein. Hätte man angenommen, daß für $c'$, $d'$ die höchste Potenz von $q$, welche beide theilt, $\leqq \sqrt{q^n}$ sei, so würde man dasselbe Resultat für die zweite Form (14.) erhalten. Wir schließen hieraus nach §.~3., daß die Primzahl $q$ ein Theiler der Form $\varPhi$ sein muß und daß folglich für jeden complexen Primfactor $\delta$ von $a$ die Bedingung
\[
\left[\frac{pp_1}{\delta}\right] = \left[\frac{pp_2}{\delta}\right] = 1, \tag*{(15.)}
\]
oder, was nach dem cubischen Reciprocitätssatze dasselbe besagt, daß für jeden reellen Primfactor $q$ von $a$ die Bedingung
\[
\left[\frac{q}{p_1}\right] = 1 \quad \text{erfüllt werden muß.} \tag*{(16.)}
\]

\emph{Wenn also nicht für jeden Primfactor von $a$ die Bedingungen} (15.), (16.) \emph{erfüllt werden, so giebt es gar keine zu $a$ gehörigen reducirten Formen.}

Nehmen wir also an, daß die Zahl $a$ allen in der Gleichung (15.) oder (16.) enthaltenen Bedingungen genügt. Da jeder complexe Primfactor $\delta$ von $a$ der Gleichung (15.) genügt, so lassen sich nach III. zwei conjugirte complexe Zahlen $\zeta_1$ und $\zeta_2$ finden, welche die drei Congruenzen
\[
\zeta_1^3 \equiv pp_1, \quad \zeta_2^3 \equiv pp_2, \quad \zeta_1\zeta_2 \equiv p \quad (\mathrm{mod.}\,a^3) \tag*{(17.)}
\]
erfüllen. Setzt man der Kürze wegen
\begin{align*}
au + bv + b'w &= \boldsymbol{U},\\
cv + c'w &= \boldsymbol{V},\\
dv + d'w &= \boldsymbol{W},
\end{align*}
\[
\boldsymbol{V} + \boldsymbol{W}\varrho = \boldsymbol{Y}, \quad \boldsymbol{V} + \boldsymbol{W}\varrho^2 = \boldsymbol{Z},
\]
so nimmt das entwickelte Product der drei Factoren in (11.) die Form
\begin{gather*}
(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta)(\boldsymbol{U} + \boldsymbol{Y}\varrho\eta + \boldsymbol{Z}\varrho^2\vartheta)(\boldsymbol{U} + \boldsymbol{Y}\varrho^2\eta + \boldsymbol{Z}\varrho\vartheta) \tag*{(18.)}\\
= \boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z}
\end{gather*}
\Pg{28:344}an. Wegen der Congruenzen (17.) ist dieser Ausdruck (18.) congruent dem folgenden Ausdrucke $(\mathrm{mod.}\,a^3)$
\[
\boldsymbol{U}^3 + \zeta_1^3 \boldsymbol{Y}^3 + \zeta_2^3 \boldsymbol{Z}^3 - 3\, \boldsymbol{U}\zeta_1 \boldsymbol{Y}\zeta_2 \boldsymbol{Z}, \tag*{(19.)}
\]
unabhängig von den Werthen, welche man den Variabeln $u, v, w$ giebt; und ordnet man sowohl (18.) als (19.) nach $u, v, w$, so werden in diesen beiden Ausdrücken je zwei entsprechende Coëfficienten nach dem Modul $a^3$ congruent sein. Da nun alle zehn Coëfficienten des geordneten Ausdrucks (18.) durch $a^2$ theilbar sein sollen, so ist es nöthig und hinreichend, daß dasselbe auch für den Ausdruck (19.) der Fall ist; der Ausdruck (19.) ist gleich dem Producte der drei reellen und \emph{rationalen} Factoren
\[
(\boldsymbol{U} + \boldsymbol{Y}\zeta_1 + \boldsymbol{Z}\zeta_2)(\boldsymbol{U} + \boldsymbol{Y}\varrho\zeta_1 + \boldsymbol{Z}\varrho^2\zeta_2)(\boldsymbol{U} + \boldsymbol{Y}\varrho^2\zeta_1 + \boldsymbol{Z}\varrho\zeta_2), \tag*{(20.)}
\]
folglich ist es nöthig und hinreichend, daß in dem entwickelten und nach $u, v, w$ geordneten Producte der drei Factoren (20.) alle zehn Coëfficienten durch $a^2$ theilbar sind. Das Problem ist also jetzt darauf zurückgeführt, die ganzen Zahlen (12.) auf alle möglichen Arten so zu bestimmen, daß in dem entwickelten und nach den Variabeln $u, v, w$ geordneten Producte (20.) alle zehn Coëfficienten durch $a^2$ theilbar sind und daß die Bedingungen (\emph{B}.) und (\emph{C}.) erfüllt werden. Die Bedingung, daß $a^2$ nicht bloß gemeinschaftlicher Theiler, sondern größter gemeinschaftlicher Theiler der Coëfficienten des entwickelten Productes (11.) sein soll, wird dann schon von selbst erfüllt; wie wir später sehen werden.

V. Da in dem nach $u, v, w$ geordneten Producte (20.), welches wir durch
\[
(au + \boldsymbol{K}v + \boldsymbol{L}w)(au + \boldsymbol{K}'v + \boldsymbol{L}'w)(au + \boldsymbol{K}''v + \boldsymbol{L}''w) \tag*{(21.)}
\]
bezeichnen und wo
\begin{align*}
\boldsymbol{K} &= b + (c + d\varrho)\zeta_1 + (c + d\varrho^2)\zeta_2; & \boldsymbol{L} &= b' + (c' + d'\varrho)\zeta_1 + (c' + d'\varrho^2)\zeta_2;\\
&= b + c(\zeta_2\Sic{155} + \zeta_2) + d(\varrho\zeta_1 + \varrho^2\zeta_2); & &= b' + c'(\zeta_1 + \zeta_2) + d'(\varrho\zeta_1 + \varrho^2\zeta_2);\\
\boldsymbol{K}' &= b + c(\varrho\zeta_1 + \varrho^2\zeta_2) + d(\varrho^2\zeta_1 + \varrho\zeta_2); & \boldsymbol{L}' &= b' + c'(\varrho\zeta_1 + \varrho^2\zeta_2) + d'(\varrho^2\zeta_1 + \varrho\zeta_2);\\
\boldsymbol{K}'' &= b + c(\varrho^2\zeta_1 + \varrho\zeta_2) + d(\zeta_1 + \zeta_2); & \boldsymbol{L}'' &= b' + c'(\varrho^2\zeta_1 + \varrho\zeta_2) + d'(\zeta_1 + \zeta_2)
\end{align*}
gesetzt wird, alle neun Coëfficienten der drei Factoren reelle ganze Zahlen sind, so schließen wir nach II., daß die allgemeinste Annahme, die man machen kann, damit das Product, entwickelt, alle zehn Coëfficienten durch
\[
a^2 = q^{2n} q'^{\,2n'} q''^{\,2n''} \EISdots{4}
\]
theilbar habe, die folgende ist:
\[
\left\{\begin{array}{llll}
a, & \boldsymbol{K}, & \boldsymbol{L} & \mathrm{theilbar\ durch}\ q^{\alpha} q'^{\,\alpha'} q''^{\,\alpha''} \;\EISdots{4},\\
a, & \boldsymbol{K}', & \boldsymbol{L}' & \mathrm{theilbar\ durch}\ q^{\beta} q'^{\,\beta'} q''^{\,\beta''} \;\EISdots{4},\\
a, & \boldsymbol{K}'', & \boldsymbol{L}'' & \mathrm{theilbar\ durch}\ q^{\gamma} q'^{\,\gamma'} q''^{\,\gamma''} \;\EISdots{4},
\end{array}\right. \tag*{(\textit{D}.)}
\]
\Pg{28:345}wo
\[ \alpha + \beta + \gamma = 2n, \quad \alpha' + \beta' + \gamma' = 2n', \quad \alpha'' + \beta'' + \gamma'' = 2n'' \;\; \mathrm{etc.\ ist.} \]
Sehen wir, welche Werthe den Exponenten $\alpha$, $\beta$, $\gamma$ u. s. w. gegeben werden können.

Das lineäre System
\[ \left\{\begin{array}{lll} a, & \boldsymbol{K}, & \boldsymbol{L} \\ a, & \boldsymbol{K}', & \boldsymbol{L}' \\ a, & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} \tag*{(22.)} \]
ist offenbar aus den drei Systemen
\[ \left\{\begin{array}{lll} 1, & \zeta_1, & \zeta_2 \\ 1, & \varrho\,\zeta_1, & \varrho^2\zeta_2 \\ 1, & \varrho^2\zeta_1, & \varrho\,\zeta_2 \end{array}\right\}, \qquad \left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & 1, & \varrho \\ 0, & 1, & \varrho^2 \end{array}\right\} \quad \mathrm{und} \quad \left\{\begin{array}{lll} a, & b, & b' \\ 0, & c, & c' \\ 0, & d, & d' \end{array}\right\} \]
zusammengesetzt, deren Determinanten resp. die folgenden sind:
\[ 3(\varrho^2 - \varrho)\zeta_1\zeta_2; \quad \varrho^2 - \varrho; \quad a(cd' - c'd) = a^2: \]
also ist die Determinante des Systems (22.)
\[ = -9a^2\zeta_1\zeta_2, \]
folglich die des Systems
\[ \left\{\begin{array}{lll} 1, & \boldsymbol{K}, & \boldsymbol{L} \\ 1, & \boldsymbol{K}', & \boldsymbol{L}' \\ 1, & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\}, \quad = -9a\zeta_1\zeta_2. \tag*{(23.)} \]

Aber da $a$ zu $2(pp_1 - pp_2)$ relative Primzahl und $p_1 - p_2$ durch 3 theilbar ist, so ist auch $a$ zu 9 relative Primzahl. Ebenso ist $a$ zu $\zeta_1\zeta_2$ relative Primzahl; denn wenn es anders wäre, so müßte wegen der dritten der drei Congruenzen (17.) auch $p$ mit $a$ einen gemeinschaftlichen Theiler haben; gegen die Voraussetzung. Die Determinante des Systems (23.) kann also keinen der Primfactoren von $a$ in einer höhern Potenz enthalten, als in welcher derselbe in $a$ vorkommt; also ist diese Determinante durch $q^n$, $q'^{n'}$ etc. theilbar, aber durch keine höhere Potenz von $q$, $q'$, etc. Andrerseits erhellet aus dem Bildungsgesetze der Determinante, daß, wenn z. B. für den Primfactor $q$, $\alpha$ die größte der drei Zahlen $\alpha$, $\beta$, $\gamma$, oder wenigstens nicht kleiner als irgend eine von den beiden andern ist, diese Determinante nothwendig durch $q^{\beta+\gamma}$ theilbar sein muß. In der That enthält diese Determinante sechs Glieder, von denen jedes aus drei Factoren besteht, nemlich aus einer Einheit, aus einer der Horizontalreihen genommen, aus einem $\boldsymbol{K}$ ($\boldsymbol{K}'$, $\boldsymbol{K}''$) und einem $\boldsymbol{L}$ ($\boldsymbol{L}'$, $\boldsymbol{L}''$), aus den beiden andern Verticalreihen\Sic{156} genommen. Jedes der 6 Glieder \Pg{28:346}muß also durch eine der drei Potenzen
\[q^{\alpha+\beta}, \quad q^{\alpha+\beta}\Sic{157}, \quad q^{\beta+\gamma}\]
theilbar sein. Da nun $q^{\beta+\gamma}$ die kleinste der drei Potenzen ist, so theilt die letztere die beiden andern, folglich alle sechs Glieder der Determinante. Es folgt hieraus und aus dem vorhin Bemerkten:
\[\beta + \gamma \leqq n.\]
Von der andern Seite ist $\alpha \leqq n$, weil $a$ durch $q^{\alpha}$ theilbar ist; und aus der zuerst geschriebenen Ungleichung folgt $\alpha + \beta + \gamma \leqq \alpha + n$, also, wegen $\alpha + \beta + \gamma = 2n$, $2n \leqq \alpha + n$, $n \leqq \alpha$. Es muß also zugleich $n \geqq \alpha$ und $n \leqq \alpha$ sein, welches
\[\alpha = n\]
erfordert. \emph{Unter den drei Zahlen $\alpha$, $\beta$, $\gamma$ ist demnach nothwendig eine $= n$, während die Summe der beiden andern ebenfalls $= n$} ist. Ebenso wird bewiesen, daß unter den Zahlen $\alpha'$, $\beta'$, $\gamma'$ nothwendig eine $= n'$ und die Summe der beiden andern $= n'$ ist; und so weiter (\emph{E}.).

Durch die Bedingung (\emph{E}.) wird die Anzahl der möglichen Combinationen bedeutend beschränkt. Ich behaupte aber jetzt, daß alle diese Combinationen $\alpha, \beta, \gamma;\ \alpha', \beta', \gamma';$ etc., welche der Bedingung (\emph{E}.) genügen, in (\emph{D}.) wirklich vorkommen können und daß jeder derselben \emph{eine} und \emph{nur eine reducirte Form} entspricht.

VI. Um diese Behauptung zu beweisen, wollen wir die Werthe $c = t$, $c' = 0$, $d' = t'$ aus (9.) in die Ausdrücke für $\boldsymbol{K}$, $\boldsymbol{L}$ u. s. w. einführen. Man erhält dadurch
\[\left\{\begin{array}{rl|rl}
\boldsymbol{K} & = b + t(\zeta_1 + \zeta_2) + d(\varrho\zeta_1 + \varrho^2\zeta_2), & \boldsymbol{L} & = b' + t'(\varrho\zeta_1 + \varrho^2\zeta_2), \\
\boldsymbol{K}' & = b + t(\varrho\zeta_1 + \varrho^2\zeta_2) + d(\varrho^2\zeta_1 + \varrho\zeta_2), & \boldsymbol{L}' & = b' + t'(\varrho^2\zeta_1 + \varrho\zeta_2), \\
\boldsymbol{K}'' & = b + t(\varrho^2\zeta_1 + \varrho\zeta_2) + d(\zeta_1 + \zeta_2), & \boldsymbol{L}'' & = b' + t'(\zeta_1 + \zeta_2);
\end{array}\right. \tag*{(24.)}\]
und alles kommt darauf an, zu zeigen, daß es immer ein, und nur ein System von Werthen $b$, $b'$, $t$, $t'$, $d$ giebt, für welche $b$ und $b'$ in der Reihe
\[0,\ 1,\ 2,\ 3,\ \EISdots{4}\, a - 1\]
liegen, $tt' = a$ ist, $d$ in der Reihe
\[0,\ 1,\ 2,\ 3,\ \EISdots{4}\, t' - 1\]
liegt, und für welche den Congruenzen
\begin{gather*}
\boldsymbol{K} \equiv \boldsymbol{L} \equiv 0 \;(\mathrm{mod.}\,q^{\alpha} q'^{\alpha'} q''^{\alpha''} \EISdots{4}), \\
\boldsymbol{K}' \equiv \boldsymbol{L}' \equiv 0 \;(\mathrm{mod.}\,q^{\beta} q'^{\beta'} q''^{\beta''} \EISdots{4}), \\
\boldsymbol{K}'' \equiv \boldsymbol{L}'' \equiv 0 \;(\mathrm{mod.}\,q^{\gamma} q'^{\gamma'} q''^{\gamma''} \EISdots{4})
\end{gather*}
genügt wird, wo $\alpha$, $\beta$, $\gamma$ irgend eine gegebene Combination von (nicht negativen \Pg{28:347}) ganzen Zahlen ist, von denen eine $= n$ und die Summe der beiden andern ebenfalls $= n$ ist, ferner $\alpha', \beta', \gamma'$ irgend eine gegebene Combination von ganzen Zahlen ist, von denen eine, und die Summe der beiden andern $= n'$, u. s. w.

Unter der großen Anzahl von Fällen, welche sich hier unterscheiden lassen, wollen wir einen \emph{ad libitum} nehmen, welcher das beste Licht über den Gegenstand verbreiten kann; es wird dann leicht sein, nach diesem Muster die Untersuchung für die übrigen Fälle anzustellen.

Es seien drei Primzahlen $q$, $q'$, $q''$ vorhanden. Von den drei Exponenten $\alpha$, $\beta$, $\gamma$ sei $\alpha$ der kleinste, $\gamma = n$ und $\alpha + \beta = n$; von den drei Exponenten $\alpha'$, $\beta'$, $\gamma'$ sei $\beta'$ der kleinste, $\alpha' = n'$, $\beta' + \gamma' = n'$; von den drei Exponenten $\alpha''$, $\beta''$, $\gamma''$ sei $\gamma''$ der kleinste, $\beta'' = n''$, $\alpha'' + \gamma'' = n''$. Dies ist einer der Fälle, welche die größte Mannigfaltigkeit darbieten.

Löset man die drei Gleichungen für $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$ nach $b$, $t$, $d$, als den Unbekannten, nach der bekannten Methode der Determinante auf, so erhält man, da $-9\zeta_1\zeta_2$ die Determinante des Systems ist,
\[ -9\zeta_1\zeta_2 b, \qquad -9\zeta_1\zeta_2 t, \qquad -9\zeta_1\zeta_2 d \]
als lineäre Functionen von $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$ mit ganzen Coëfficienten ausgedrückt. Da nun $-9\zeta_1\zeta_2$ relative Primzahl zu $a$ ist, so wird jeder in $a$ aufgehende gemeinschaftliche Theiler von $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$ in $b$, $t$, $d$ zugleich aufgehen. Da von der andern Seite $q^{\alpha}$ die kleinste unter den drei Potenzen $q^{\alpha}$, $q^{\beta}$, $q^{n}$ ist, also alle drei theilt, da $q'^{\beta'}$ die kleinste unter den drei Potenzen $q'^{n'}$, $q'^{\beta'}$, $q'^{\gamma'}$ ist, also alle drei theilt, da endlich $q''^{\gamma''}$ die kleinste unter den drei Potenzen $q''^{\alpha''}$, $q''^{n''}$, $q''^{\gamma''}$ ist, also alle drei theilt, so müssen nothwendig $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$ alle drei, also auch $b$, $t$, $d$ alle drei, durch
\[ q^{\alpha}\, q'^{\beta'}\, q''^{\gamma''} \]
theilbar sein.

Löset man die beiden Gleichungen für $\boldsymbol{L}'$ und $\boldsymbol{L}''$ nach $b'$ und $t'$ auf, so erhält man
\[ (1-\varrho^2)(\zeta_1-\varrho\zeta_2)\pdot b', \qquad (1-\varrho^2)(\zeta_1-\varrho\zeta_2)\pdot t' \]
als lineäre Functionen von $\boldsymbol{L}'$, $\boldsymbol{L}''$. Ebenso erhält man, wenn man die Gleichungen für $\boldsymbol{L}$, $\boldsymbol{L}''$, für $\boldsymbol{L}$, $\boldsymbol{L}'$ nach $b'$, $t'$ auflöset,
\[ (1-\varrho)(\zeta_1-\varrho^2\zeta_2)\pdot b', \qquad (1-\varrho)(\zeta_1-\varrho^2\zeta_2)\pdot t' \]
als lineäre Functionen von $\boldsymbol{L}$, $\boldsymbol{L}''$ und
\[ (\varrho^2-\varrho)(\zeta_1-\zeta_2)\pdot b', \qquad (\varrho^2-\varrho)(\zeta_1-\zeta_2)\pdot t' \]
als lineäre Functionen von $\boldsymbol{L}$, $\boldsymbol{L}'$. Ich behaupte, daß die drei Multiplicatoren
\[ (1-\varrho^2)(\zeta_1-\varrho\zeta_2), \qquad (1-\varrho)(\zeta_1-\varrho^2\zeta_2), \qquad (\varrho^2-\varrho)(\zeta_1-\zeta_2) \]
\Pg{28:348}zu $a$ relative Primzahlen sind. In der That: da $1 - \varrho$, $1 - \varrho^2$, $\varrho^2 - \varrho$ nicht in $a$ aufgehen, so ist nur zu zeigen, daß $\zeta_1$ keiner der drei Zahlen $\zeta_2$, $\varrho\zeta_2$, $\varrho^2\zeta_2$ nach einem Theiler von $a$ congruent sein kann; wäre das letztere möglich, so müßte auch $\zeta_1^3 \equiv \zeta_2^3$ nach demselben Theiler sein: aber $\zeta_1^3 \equiv pp_1$, $\zeta_2^3 \equiv pp_2 \;(\mathrm{mod.}\,a)$, also müßte auch $pp_1 - pp_2$ einen gemeinschaftlichen Theiler mit $a$ haben, gegen die Voraussetzung.

Da nun $\boldsymbol{L}'$ und $\boldsymbol{L}''$ beide durch $q^{\beta}$, $\boldsymbol{L}$ und $\boldsymbol{L}''$ beide durch $q'^{\gamma'}$, $\boldsymbol{L}$ und $\boldsymbol{L}'$ beide durch $q''^{\alpha''}$ theilbar sein sollen, so müssen $b'$ und $t'$ beide durch
\[ q^{\beta}\, q'^{\gamma'}\, q''^{\alpha''} \]
theilbar sein. Aber das Product von
\[ q^{\alpha}\, q'^{\beta'}\, q''^{\gamma''} \quad \mathrm{und} \quad q^{\beta}\, q'^{\gamma'}\, q''^{\alpha''} \quad \mathrm{ist} \quad = a, \]
und von der andern Seite ist $tt' = a$, also kann nur
\[ t = q^{\alpha}\, q'^{\beta'}\, q''^{\gamma''}, \qquad t' = q^{\beta} = q^{\beta}\Sic{158}\, q'^{\gamma'}\, q''^{\alpha''} \]
gesetzt werden. \emph{Mithin haben nothwendig $t$ und $t'$ die beiden eben geschriebenen Werthe, $b$, $d$ sind durch $t$, und $b'$ ist durch $t'$ theilbar.}

Die Congruenzen
\[ \boldsymbol{K} \equiv 0 \;(\mathrm{mod.}\,q^{\alpha}), \qquad \boldsymbol{L} \equiv 0 \;(\mathrm{mod.}\,q^{\alpha}), \qquad \boldsymbol{L}' \equiv 0 \;(\mathrm{mod.}\,q^{\beta}), \]
und ebenso die Congruenzen
\begin{gather*}
\boldsymbol{K}' \equiv 0 \;(\mathrm{mod.}\,q'^{\beta'}), \quad \boldsymbol{L}' \equiv 0 \;(\mathrm{mod}\,q'^{\beta'}), \quad \boldsymbol{L}'' \equiv 0 \;(\mathrm{mod.}\,q'^{\gamma'}), \quad \mathrm{und} \\
\boldsymbol{K}'' \equiv 0 \;(\mathrm{mod.}\,q''^{\gamma''}), \quad \boldsymbol{L}'' \equiv 0 \;(\mathrm{mod.}\,q''^{\gamma''}), \quad \boldsymbol{L} \equiv 0 \;(\mathrm{mod.}\,q''^{\alpha''})
\end{gather*}
sind durch diese Annahme schon befriedigt; es bleiben also für jede der drei Primzahlen noch drei Congruenzen zu lösen.

Zunächst ist jetzt $b'$ so zu bestimmen, daß
\[ \boldsymbol{L}'' \equiv 0 \;(\mathrm{mod.}\,q^{n}), \qquad \boldsymbol{L} \equiv 0 \;(\mathrm{mod.}\,q'^{n'}), \qquad \boldsymbol{L}' \equiv 0 \;(\mathrm{mod.}\,q''^{n''}) \]
werde. Der ersten dieser drei letzteren Congruenzen genügt offenbar ein, und nur ein Werth von $b'$, für welchen $0 \leqq b' < q^{n}$ ist; der zweiten genügt ein, und nur ein Werth von $b'$, für welchen $0 \leqq b' < q'^{n'}$ ist; endlich genügt der dritten ein, und nur ein Werth von $b'$, für welchen $0 \leqq b' < q''^{n''}$ ist: folglich genügt nach \emph{Disq. arithm.} 33. allen dreien zugleich ein, und nur ein Werth von $b'$, für welchen
\[ 0 \leqq b' < q^{n}\, q'^{n'}\, q''^{n''}, \quad \mathrm{d.\ h.} \quad 0 \leqq b' < a \;\; \mathrm{ist.} \]
Für $b'$, eben wie für $t$ und $t'$, stimmt also das Resultat mit der Behauptung vollkommen überein. Es bleibt noch die Betrachtung von $b$ und $d$ übrig, welche den drei folgenden Systemen von Congruenzen genügen müssen:
\[ \left\{\begin{array}{l|l|l}
\boldsymbol{K}' \equiv 0 \;(\mathrm{mod.}\,q^{\beta}), & \boldsymbol{K} \equiv 0 \;(\mathrm{mod.}\,q'^{\alpha'}), & \boldsymbol{K} \equiv 0 \;(\mathrm{mod.}\,q''^{\alpha''}), \\
\boldsymbol{K}'' \equiv 0 \;(\mathrm{mod.}\,q^{\gamma}), & \boldsymbol{K}'\Sic{159} \equiv 0 \;(\mathrm{mod.}\,q'^{\gamma'}), & \boldsymbol{K}' \equiv 0 \;(\mathrm{mod.}\,q''^{\beta''}).
\end{array}\right. \tag*{(25.)} \]

\leavevmode \Pg{28:349}Wir wollen besonders das erste dieser drei Systeme untersuchen; die beiden andern geben Veranlassung zu ganz ähnlichen Betrachtungen. Da $\gamma = n \geqq \beta$ ist, so wird die Congruenz $\boldsymbol{K}'' \equiv 0$ auch nach dem Modul $q^{\beta}$ erfüllt werden. Eliminirt man erst $b$, dann $d$ aus den beiden Congruenzen $\boldsymbol{K}' \equiv 0 \;(\mathrm{mod.}\,q^{\beta})$, $\boldsymbol{K}'' \equiv 0 \;(\mathrm{mod.}\,q^{\beta})$, und bemerkt, daß nach dieser Elimination der Multiplicator von $b$ und $d$ zu $a$ relative Primzahl ist, so erhellet, daß durch dieselben $b$, $d$ nach dem Modul $q^{\beta}$ vollständig bestimmt sind; man kann also $d$ der Bedingung $0 \leqq d < q^{\beta}$ genügen lassen; ebenso kann man $b = b_0 + k q^{\beta}$ setzen, wo $0 \leqq b_0 < q^{\beta}$ und $k$ eine unbestimmte ganze Zahl vorstellt; und $d$ und $b_0$ werden vollkommen bestimmt sein. Es bleibt noch die Congruenz $\boldsymbol{K}'' \equiv 0 \;(\mathrm{mod.}\,q^{\gamma})$ zu erfüllen, d. h. die Congruenz
\[ b_0 + k q^{\beta} + t(\varrho^2 \zeta_1 + \varrho \zeta_2) + d(\zeta_1 + \zeta_2) \equiv 0 \;(\mathrm{mod.}\,q^{\gamma} = q^{n}) \]
oder
\[ k \equiv -\frac{b_0 + t(\varrho^2 \zeta_1 + \varrho \zeta_2) + d(\zeta_1 + \zeta_2)}{q^{\beta}} \;(\mathrm{mod.}\,q^{n-\beta} = q^{\alpha}), \]
welche, da der Bruch zur Rechten dem Vorigen zufolge einer ganzen Zahl gleich ist, einen vollkommen bestimmten Werth für $k$ liefert, für welchen $0 \leqq k < q^{\alpha}$ ist. Dadurch aber ist auch $b$ vollkommen und der Bedingung $0 \leqq b < q^{n}$ genügend bestimmt.

Durch das erste der drei Systeme (25.) sind also $b$, $d$ vollkommen nach den Moduln resp. $q^{n}$, $q^{\beta}$ bestimmt; ebenso sind durch die beiden andern Systeme (25.) $b$, $d$ respective nach den Moduln $q'^{\alpha'} = q'^{n'}$, $q'^{\gamma'}$; $q''^{\beta''} = q''^{n''}$, $q''^{\alpha''}$ vollkommen bestimmt; da also $b$ und $d$ allen drei Systemen zugleich genügen sollen, so ist

$b$ vollkommen nach den Moduln $q^{n}$, $q'^{n'}$, $q''^{n''}$ bestimmt, also auch nach ihrem Producte $a$;

$d$ ist vollkommen nach den Moduln $q^{\beta}$, $q'^{\gamma'}$, $q''^{\alpha''}$ bestimmt, also auch nach ihrem Producte $q^{\beta} q'^{\gamma'} q''^{\alpha''} = t'$:

folglich giebt es nur einen Werth von $b$ und nur einen Werth von $d$, für welche
\[ 0 \leqq b < a, \quad 0 \leqq d < t' \]
ist, und welche den sechs Congruenzen (25.) genügen.

Dasselbe Resultat erhält man, wie groß man auch die Anzahl der verschiedenen Primfactoren von $a$, und welche Combination (\emph{E}.) der Exponenten man auch nehmen mag. Um uns verständlicher zu machen, nennen wir den kleinsten Factor die kleinste von dreien Potenzen, wie $q^{\alpha}$, $q^{\beta}$, $q^{\gamma}$; ebenso den \Pg{28:350}größten und mittleren Factor die größte und mittlere von solchen drei Potenzen; und analog, wenn alle Buchstaben beliebig oft accentuirt sind. Wie groß nun auch die Anzahl der Primfactoren von $a$ sein mag, und welche Combinationen der Exponenten man auch bilden mag: immer wird sich durch dieselben Betrachtungen wie oben zeigen lassen, \emph{daß $t$ gleich sein muß dem Producte aller kleinsten, $t'$ gleich dem Producte aller mittleren Factoren, und daß $b$, $d$ durch $t$, und $b'$ durch $t'$ theilbar sein müssen.} Durch diese Annahmen wird schon der einen Hälfte aller zu erfüllenden Congruenzen genügt, während von der andern Hälfte ein Drittheil die Zahl $b'$ nach allen größten Factoren als Moduln, also auch nach ihrem Producte $a$ vollständig bestimmt, und die andern zwei Drittheile die Zahlen $b$, $d$ nach allen resp. größten, mittleren Factoren, als Moduln, also auch nach $a$ resp. $t'$ vollständig bestimmen. Jeder Combination entspricht also ein vollständig bestimmtes $t$ und $t'$, und ein, aber auch nur ein System von Werthen für $b$, $d$ und $b'$, für welche
\[ 0 \leqq b < a, \qquad 0 \leqq d < t', \qquad 0 \leqq b' < a \quad \text{ist.} \]

Alle die so gefundenen Systeme genügen der Bedingung (\emph{B}.), denn es ist $cd' - c'd = tt' - 0\pdot d = tt' = a$.

Könnte man also noch zeigen, daß für alle diese Systeme die 10 Coëfficienten des entwickelten Products (18.) zwar durch $a^2$, aber außerdem durch keine andere Zahl theilbar sind, so würde unsere Behauptung vollständig erwiesen sein. Welches auch der größte gemeinschaftliche Theiler $h$ dieser 10 Coëfficienten sein mag, immer muß er ein Theiler von $a^3$ sein; denn $a^3$ ist der erste der 10 Coëfficienten. Aber das Product der drei Factoren in (20.) ist in Bezug auf alle zehn Coëfficienten dem Producte (18.) nach dem Modul $a^3$ congruent, folglich ist auch $h$ größter gemeinschaftlicher Theiler der Coëfficienten des Products (20.). Ginge nun irgend ein Primfactor von $a$, z. B. $q$, von einer höhern Potenz in $h$ auf, als in welcher er in $a^2$ enthalten ist, so müßte sich diese Potenz von $q$ nach II. dergestalt auf die drei Linearfactoren (20.) vertheilen, daß der erste, zweite, dritte seine drei Coëfficienten resp. durch $q^{\alpha}$, $q^{\beta}$, $q^{\gamma}$ theilbar haben müßte, während $\alpha + \beta + \gamma > 2n$ wäre. Aus dieser Annahme schließt man, ganz wie oben in V., daß die Summe der beiden kleinsten von den drei Zahlen $\alpha$, $\beta$, $\gamma$, z. B. $\beta + \gamma \leqq n$ sein muß, also auch $\alpha + \beta + \gamma \leqq n + \alpha$: aber jetzt ist nicht wie oben $2n = \alpha + \beta + \gamma$, sondern $2n < \alpha + \beta + \gamma$, also folgt $2n < n + \alpha$, $n < \alpha$; aber auch $n \geqq \alpha$, weil $a$ durch $q^{\alpha}$ theilbar sein soll, folglich ist zu gleicher Zeit $n < \alpha$ und $n \geqq \alpha$, was sich widerspricht; also ist nothwendig $h = a^2$; denn \Pg{28:351}daß die höchste in $h$ enthaltene Potenz irgend eines Primfactors $q$ von $a$ auch nicht $< q^{2n}$ sein kann, erhellet schon aus der obigen Bestimmung der Werthe von $b$, $d$, $b'$, $t$, $t'$.

VII. Da jeder Combination aus nicht-negativen ganzen Zahlen
\[
\tag*{(\textit{E}.)}
\left\{\begin{array}{lll}
\alpha, & \beta, & \gamma, \\
\alpha', & \beta', & \gamma', \\
\alpha'', & \beta'', & \gamma'', \\
\alpha''', & \beta''', & \gamma''', \\
\multicolumn{3}{l}{\EISdots{10},}
\end{array}\right.
\]
wo in der ersten Horizontalreihe ein Element und die Summe der beiden andern $= n$, in der zweiten Horizontalreihe ein Element und die Summe der beiden andern $= n'$ ist u. s. w., eine und nur eine reducirte Form entspricht, und da alle diese reducirten Formen verschieden sind (denn für jede gegebene reducirte Form sind die drei Factoren des Products (20.) vollkommen bestimmt, und da sämmtliche Coëfficienten dieses Products durch $a^2$ und nur durch $a^2$ theilbar sind, so entspricht jeder reducirten Form nur eine vollkommen bestimmte Vertheilung der Factoren von $a^2$ auf die drei Factoren des Products (20.) also auch eine und nur eine vollkommen bestimmte Combination (\emph{E}.)): so ist die \emph{Anzahl aller reducirten Formen gleich der Anzahl der möglichen Combinationen} (\emph{E}). Man erhält die Anzahl dieser letzteren offenbar, wenn man einzeln die Anzahl der Combinationen $\alpha$, $\beta$, $\gamma$, die Anzahl der Combinationen $\alpha'$, $\beta'$, $\gamma'$, die Anzahl der Combinationen $\alpha''$, $\beta''$, $\gamma''$, u. s. w. bestimmt und das Product aller dieser einzelnen Combinationszahlen bildet. Alle Combinationen $\alpha$, $\beta$, $\gamma$ sind in dem folgenden Schema enthalten:
\[
\begin{array}{ccc|ccc|ccc}
\alpha, & \beta, & \gamma & \alpha, & \beta, & \gamma & \alpha, & \beta, & \gamma \\
n, & 0, & n & n, & n, & 0 & 0, & n, & n \\
n, & 1, & n-1 & n-1, & n, & 1 & 1, & n-1, & n \\
n, & 2, & n-2 & n-2, & n, & 2 & 2, & n-2, & n \\
n, & 3, & n-3 & n-3, & n, & 3 & 3, & n-3, & n \\
\EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} \\
\EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} \\
n, & n-2, & 2 & 2, & n, & n-2 & n-2, & 2, & n \\
n, & n-1, & 1 & 1, & n, & n-1 & n-1, & 1, & n;
\end{array}
\]
ihre Anzahl ist folglich $= 3n$; ebenso ist $3n'$ die Anzahl der Combinationen $\alpha'$, $\beta'$, $\gamma'$, $3n''$ die Anzahl der Combinationen $\alpha''$, $\beta''$, $\gamma''$, u. s. w.; mithin ist die Anzahl aller Combinationen (\emph{E}.)
\Pg{28:352}%
\[ = 3n\pdot 3n'\pdot 3n''\pdot 3n'''\EISdots{4}: \]
ebenso groß ist also auch die Anzahl der reducirten Formen.

Folgendes ergiebt sich demnach als Resultat der Untersuchung:

„\emph{Damit es reducirte Formen mit dem ersten Coëfficienten} $a$ \emph{gebe, welcher relative Primzahl zu} $2(pp\Sic{160} - pp_2)$ \emph{vorausgesetzt wird, ist es nöthig und hinreichend, daß jeder reelle Primfactor von} $a$ \emph{cubischer Rest zu} $p$ \emph{sei. Wenn diese Bedingung erfüllt wird, so lassen sich alle reducirten Formen nach Anweisung von IV., V. und VI. finden; und setzt man}
\[ a = q_1^{n_1}\, q_2^{n_2}\, q_3^{n_3} \EISdots{4} q_\mu^{n_\mu}; \]
\emph{so wird die Anzahl der zu} $a$ \emph{gehörigen reducirten Formen durch die Formel}
\[ 3^{\mu}\pdot n_1\pdot n_2\pdot n_3 \EISdots{4} n_\mu \]
\emph{ausgedrückt, also durch das Product aller Exponenten der verschiedenen Primfactoren von} $a$, \emph{multiplicirt mit einer Potenz von} 3, \emph{deren Exponent gleich ist der Anzahl dieser Primfactoren.}”

Man bemerke wohl, daß das Resultat seine Gültigkeit in dem Falle $a = 1$ nicht verliert; in diesem speciellen Falle sind gar keine Primfactoren $q > 1$ vorhanden, also giebt unsere Formel $3^0 = 1$; und in der That existirt nur eine reducirte Form mit dem ersten Coëfficienten 1, nämlich die Grundform $\varPhi$, für welche $b = 0$, $c = 1$, $d = 0$, $b' = 0$, $c' = 0$, $d' = 1$, $t = t' = 1$ ist.

Wir gehen zu der Transformation der associirten Formen über.

\par\Needspace{10\baselineskip}%
\Sec{§.~8.}{§ 8}

\Keep\Sub{Theorie der Transformation der associirten Formen.}

I. „Wenn zwei lineäre Systeme mit 3 Variabeln, $\boldsymbol{S}$ und $\boldsymbol{T}$, deren Determinante wir $= 1$ voraussetzen, durch ihre Zusammensetzung das System $\boldsymbol{S}'$ hervorbringen, so behaupte ich Folgendes: 1) Sind die Coëfficienten beider Systeme $\boldsymbol{S}$ und $\boldsymbol{T}$ ganze Zahlen, so sind die Coëfficienten des Systems $\boldsymbol{S}'$ ganze Zahlen. 2) Sind die Coëfficienten eines der zusammensetzenden Systeme und die des zusammengesetzten Systems ganze Zahlen, so findet dies auch für das zweite zusammensetzende System Statt. 3) Sind die Coëfficienten des einen zusammensetzenden Systems ganze Zahlen und die des andern Brüche mit dem Nenner $m$, welcher wenigstens in einem Coëfficienten keine weitere Reduction zuläßt, so können auch die Coëfficienten von $\boldsymbol{S}'$ nicht sämmtlich ganze Zahlen sein, sondern einige oder alle werden den Nenner $m$ haben, aber auch keinen andern Nenner, und wenigstens ein Coëfficient des Systems $\boldsymbol{S}'$ wird ein irreducibler Bruch sein. 4) Wenn $\boldsymbol{S}$ und $\boldsymbol{S}'$ gegebene Systeme \Pg{28:353}mit ganzen Coëfficienten sind, so läßt sich immer ein, und nur ein System $\boldsymbol{T}$ mit ganzen Coëfficienten aufstellen, welches mit $\boldsymbol{S}$ zusammengesetzt $\boldsymbol{S}'$ hervorbringt; und sind $\boldsymbol{T}$ und $\boldsymbol{S}'$ mit ganzen Coëfficienten gegeben, so läßt sich immer ein, und nur ein System $\boldsymbol{S}$ aufstellen, welches mit $\boldsymbol{T}$ zusammengesetzt $\boldsymbol{S}'$ hervorbringt; oder, mit andern Worten: in der symbolischen Gleichung zwischen Systemen mit ganzen Coëfficienten
\[ \boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}' \]
ist jedes der drei Systeme durch die beiden andern vollständig bestimmt.”

Alle diese Behauptungen folgen mit Leichtigkeit aus dem Umstande, daß die Coëfficienten eines zusammengesetzten Systems lineäre Functionen sind, sowohl in Beziehung auf die Coëfficienten des einen, als auf die des andern der beiden zusammensetzenden Systeme. Hieraus ergiebt sich die erste Behauptung unmittelbar. Was die zweite Behauptung betrifft, so bemerke man, daß die Determinante des Systems $\boldsymbol{S}$, so wie die des Systems $\boldsymbol{T}$, der Einheit gleich ist; daß folglich die umgekehrten Systeme von $\boldsymbol{S}$, $\boldsymbol{T}$, welche wir resp. durch $\frac{1}{\boldsymbol{S}}$, $\frac{1}{\boldsymbol{T}}$ bezeichnen, mit resp. $\boldsymbol{S}$, $\boldsymbol{T}$ zugleich ganze Coëfficienten haben. Da nun offenbar $\boldsymbol{S} = \boldsymbol{S}' \times \frac{1}{\boldsymbol{T}}$, $\boldsymbol{T} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$ ist, so findet sich die zweite Behauptung auf die erste zurückgeführt. Da ferner aus der lineären Beschaffenheit der Coëfficienten von $\boldsymbol{S}'$ folgt, daß, unter Voraussetzung ganzer Coëfficienten für eines der beiden Systeme $\boldsymbol{S}$ oder $\boldsymbol{T}$, der Generalnenner der Coëfficienten des andern durch den Generalnenner derer von $\boldsymbol{S}'$ theilbar sein muß, und da umgekehrt, wegen $\boldsymbol{S} = \boldsymbol{S}' \times \frac{1}{\boldsymbol{T}}$, oder wegen $\boldsymbol{T} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$, auf ähnliche Art folgt, daß der erste Generalnenner ein Theiler des zweiten sein muß, so theilen diese beiden Generalnenner sich gegenseitig, und sind folglich einander gleich; und somit ist auch die dritte Behauptung erwiesen. Die vierte Behauptung ist ebenfalls leicht zu beweisen. Wenn die beiden Systeme $\boldsymbol{S}$ und $\boldsymbol{T}$ gegeben sind, so ist dadurch $\boldsymbol{S}'$ vollkommen bestimmt; und haben die beiden ersteren ganze Coëfficienten, so wird dies nach 1) auch für das letztere der Fall sein. Es sei $\boldsymbol{T}$ ein noch unbekanntes System, welches der Gleichung $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$ genügt: da die beiden Systeme zur Linken und zur Rechten dieser Gleichung identisch sein sollen, so wird diese Identität nicht aufhören, wenn man das System $\frac{1}{\boldsymbol{S}}$ mit beiden zusammensetzt; wodurch man $\boldsymbol{T} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$ erhält; so daß also für $\boldsymbol{T}$ dieses, und nur dieses vollkommen bestimmte System genommen werden muß. Ebenso erhält man, wenn $\boldsymbol{T}$ und $\boldsymbol{S}'$ \Pg{28:354}gegeben sind, durch Zusammensetzung beider Seiten der Gleichung $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$ mit dem System $\frac{1}{\boldsymbol{T}}$, für $\boldsymbol{S}$ das vollkommen bestimmte System
\[ \boldsymbol{S} = \boldsymbol{S}' \times \frac{1}{\boldsymbol{T}}. \]

Alles dieses gilt auch für lineare Systeme mit $n$ Variabeln, deren Determinante $= 1$ ist. Man kann hierauf beiläufig einen Algorithmus der Rechnung mit linearen Systemen gründen; welcher darin besteht, daß man auf symbolische Gleichungen zwischen linearen Systemen die gewöhnlichen Regeln für die Operationen des Multiplicirens, Dividirens und Potenziirens anwendet; was immer richtige symbolische Gleichungen erhält und wobei man nur die einzige Rücksicht zu nehmen hat, daß die Ordnung der Factoren, d. h. die Ordnung der zusammensetzenden Systeme, \emph{nicht} verändert werden darf.

Es seien $\boldsymbol{F}, \boldsymbol{G}, \boldsymbol{F}'$ drei aequivalente associirte Formen; $\boldsymbol{S}$ sei eine bestimmte Transformation, durch welche $\boldsymbol{F}$ in $\boldsymbol{G}$ übergeht, und $\boldsymbol{T}$ stelle alle möglichen Transformationen vor, durch welche $\boldsymbol{G}$ in $\boldsymbol{F}'$ übergeht: dann behaupte ich, daß $\boldsymbol{S}'$, welches durch die symbolische Gleichung $\boldsymbol{S}' = \boldsymbol{S} \times \boldsymbol{T}$ gegeben ist, alle möglichen Transformationen von $\boldsymbol{F}$ in $\boldsymbol{F}'$ vorstellen wird. Denn einerseits geht $\boldsymbol{F}$ in $\boldsymbol{G}$ durch $\boldsymbol{S}$, $\boldsymbol{G}$ in $\boldsymbol{F}'$ durch $\boldsymbol{T}$, also $\boldsymbol{F}$ in $\boldsymbol{F}'$ durch die zusammengesetzte Substitution $\boldsymbol{S}'$ über; und andrerseits entspricht jedem $\boldsymbol{S}'$ ein vollkommen bestimmtes $\boldsymbol{T}$, welches der obigen Gleichung genügt und durch welches $\boldsymbol{G}$ in $\boldsymbol{F}'$ übergeht; man zieht aus obiger Gleichung für $\boldsymbol{T}$ das vollkommen bestimmte System $\boldsymbol{T} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$, und durch diese Substitution geht in der That $\boldsymbol{G}$ in $\boldsymbol{F}'$ über; denn durch die Substitution $\frac{1}{\boldsymbol{S}}$ geht $\boldsymbol{G}$ in $\boldsymbol{F}$ und durch die Substitution $\boldsymbol{S}'$ geht nach der Annahme $\boldsymbol{F}$ in $\boldsymbol{F}'$ über, also geht durch die zusammengesetzte Substitution $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$ die Form $\boldsymbol{G}$ in $\boldsymbol{F}'$ über. Umgekehrt: wenn $\boldsymbol{S}$ eine bestimmte Substitution von $\boldsymbol{F}$ in $\boldsymbol{G}$, und $\boldsymbol{S}'$ nach der Reihe alle möglichen Substitutionen von $\boldsymbol{F}$ in $\boldsymbol{F}'$ vorstellt, so liefert die Gleichung $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$ für $\boldsymbol{T}$ alle Substitutionen, durch welche $\boldsymbol{G}$ in $\boldsymbol{F}'$ übergeht; denn diese Gleichung liefert für jedes $\boldsymbol{T}$ ein ganz bestimmtes $\boldsymbol{S}'$ und für jedes $\boldsymbol{S}'$ ein ganz bestimmtes $\boldsymbol{T}$, welches, wie schon bewiesen, $\boldsymbol{G}$ in $\boldsymbol{F}\Sic{161}$ transformirt. Setzt man demnach statt $\boldsymbol{S}'$ alle möglichen Substitutionen, welche $\boldsymbol{F}$ in $\boldsymbol{F}'$ transformiren, so liefert die Gleichung für jede derselben eine, und nur eine Substitution $\boldsymbol{T}$, welche $\boldsymbol{G}$ in $\boldsymbol{F}'$ transformirt; es kann auch keine andere Transformation von $\boldsymbol{G}$ in $\boldsymbol{F}'$ geben, welche sich nicht auf diese Art vermöge der Gleichung aus einer Transformation von $\boldsymbol{F}$ in $\boldsymbol{F}'$ ableiten ließe; denn \Pg{28:355}es sei, wenn es möglich ist, $\boldsymbol{T}$ eine von diesen andern Transformationen; da $\boldsymbol{G}$ durch $\boldsymbol{T}$ in $\boldsymbol{F}'$ und $\boldsymbol{F}$ in $\boldsymbol{G}$ durch $\boldsymbol{S}$ übergeht, so geht $\boldsymbol{F}$ in $\boldsymbol{F}'$ durch $\boldsymbol{S} \times \boldsymbol{T}$ über; also ist doch wieder $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$ eine von den Transformationen, durch welche $\boldsymbol{F}$ in $\boldsymbol{F}'$ übergeht. Ganz auf dieselbe Weise beweiset man folgende Sätze. Wenn in der symbolischen Gleichung $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$ durch $\boldsymbol{S}$ alle möglichen Transformationen von $\boldsymbol{F}$ in $\boldsymbol{G}$ und durch $\boldsymbol{T}$ eine bestimmte Transformation von $\boldsymbol{G}$ in $\boldsymbol{F}'$ vorgestellt werden, so giebt $\boldsymbol{S}'$ alle möglichen Transformationen von $\boldsymbol{F}$ in $\boldsymbol{F}\Sic{162}$; und umgekehrt: bezeichnet $\boldsymbol{S}'$ alle möglichen Transformationen von $\boldsymbol{F}$ in $\boldsymbol{F}'$, während $\boldsymbol{T}$ dieselbe Bedeutung behält, so giebt $\boldsymbol{S}$ alle möglichen Transformationen von $\boldsymbol{F}$ in $\boldsymbol{G}$. Wenn endlich in der oft geschriebenen Gleichung $\boldsymbol{S}$ alle möglichen Transformationen von $\boldsymbol{F}$ in $\boldsymbol{G}$ und $\boldsymbol{S}'$ eine bestimmte Transformation von $\boldsymbol{F}$ in $\boldsymbol{F}'$ bezeichnet, so giebt $\boldsymbol{T}$ alle möglichen Transformationen von $\boldsymbol{G}$ in $\boldsymbol{F}'$; und bezeichnet $\boldsymbol{T}$ alle möglichen Transformationen von $\boldsymbol{G}$ in $\boldsymbol{F}'$ und $\boldsymbol{S}'$ eine bestimmte Transformation von $\boldsymbol{F}$ in $\boldsymbol{F}'$, so giebt $\boldsymbol{S}$ alle möglichen Transformationen von $\boldsymbol{F}$ in $\boldsymbol{G}$. Alle diese Resultate lassen sich kurz wie folgt aussprechen.

„Wenn in der symbolischen Gleichung
\[ \boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}' \]
irgend einer der drei Buchstaben alle seine Werthe durchläuft, während ein zweiter constant bleibt, so durchläuft der dritte ebenfalls alle seine Werthe.”

Nimmt man in den eben gewonnenen Resultaten irgend zwei von den drei Formen als identisch an, d. h. setzt man entweder $\boldsymbol{F} = \boldsymbol{G}$, oder $\boldsymbol{G} = \boldsymbol{F}'$, oder $\boldsymbol{F} = \boldsymbol{F}'$, so erhält man die folgenden. Alle Substitutionen einer Form $\boldsymbol{F}$ in eine Form $\boldsymbol{G}$ ergeben sich, wenn man irgend eine bestimmte von denselben mit allen Substitutionen von $\boldsymbol{G}$ \emph{in sich selbst} zusammensetzt, oder auch, wenn man mit ersterer alle Substitutionen von $\boldsymbol{F}$ in sich selbst zusammensetzt; und umgekehrt: bezeichnet $\boldsymbol{S}$ alle Substitutionen von $\boldsymbol{F}$ in $\boldsymbol{G}$ und $\boldsymbol{S}_0$ eine bestimmte von ihnen, so findet man alle Substitutionen von $\boldsymbol{F}$ in sich selbst, wenn man zu jeder Substitution $\boldsymbol{S}$ eine zugehörige sucht, die, mit $\boldsymbol{S}_0$ zusammengesetzt, $\boldsymbol{S}$ hervorbringt, und alle Substitutionen von $\boldsymbol{G}$ in sich selbst, wenn man zu jeder $\boldsymbol{S}$ eine solche sucht, mit welcher $\boldsymbol{S}_0$ zusammengesetzt $\boldsymbol{S}$ hervorbringt.

Allgemeiner ist folgende Betrachtung. Es sind fünf aequivalente associirte Formen
\[ \boldsymbol{F},\ \ \boldsymbol{G},\ \ \boldsymbol{H},\ \ \boldsymbol{I},\ \ \boldsymbol{K} \]
vorgelegt; man kennt eine Transformation $\mathfrak{A}$ von $\boldsymbol{F}$ in $\boldsymbol{G}$, eine $\mathfrak{B}$ von $\boldsymbol{F}$ \Pg{28:356}in $\boldsymbol{H}$, eine $\mathfrak{C}$ von $\boldsymbol{F}$ in $\boldsymbol{I}$, eine $\mathfrak{D}$ von $\boldsymbol{F}$ in $\boldsymbol{K}$, außerdem aber noch alle möglichen Transformationen $\boldsymbol{S}$ von $\boldsymbol{I}$ in $\boldsymbol{K}$: es sollen aus diesen Daten alle Substitutionen von $\boldsymbol{G}$ in $\boldsymbol{H}$ gefunden werden.
\begin{EIStable}
\EIStabstart\begin{adjustbox}{max width=\linewidth}\renewcommand{\arraystretch}{1.3}\begin{tabular}{r|l}
Es geht über: & durch die Substitution \\
\hline
$\boldsymbol{F}$ in $\boldsymbol{G}$ & $\mathfrak{A}$, \\
also $\boldsymbol{G}$ in $\boldsymbol{F}$ & $\frac{1}{\mathfrak{A}}$; \\
$\boldsymbol{F}$ in $\boldsymbol{I}$ & $\mathfrak{C}$, \\
also $\boldsymbol{G}$ in $\boldsymbol{I}$ & $\frac{1}{\mathfrak{A}} \times \mathfrak{C}$; \\
$\boldsymbol{I}$ in $\boldsymbol{K}$ & $\boldsymbol{S}$, \\
also $\boldsymbol{G}$ in $\boldsymbol{K}$ & $\frac{1}{\mathfrak{A}} \times \mathfrak{C} \times \boldsymbol{S}$; \\
$\boldsymbol{K}$ in $\boldsymbol{F}$ & $\frac{1}{\mathfrak{D}}$, \\
also $\boldsymbol{G}$ in $\boldsymbol{F}$ & $\frac{1}{\mathfrak{A}} \times \mathfrak{C} \times \boldsymbol{S} \times \frac{1}{\mathfrak{D}}$; \\
$\boldsymbol{F}$ in $\boldsymbol{H}$ & $\mathfrak{B}$, \\
also $\boldsymbol{G}$ in $\boldsymbol{H}$ & $\frac{1}{\mathfrak{A}} \times \mathfrak{C} \times \boldsymbol{S} \times \frac{1}{\mathfrak{D}} \times \mathfrak{B} = \boldsymbol{T}$. \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}
Diese letztere Formel liefert also Transformationen von $\boldsymbol{G}$ in $\boldsymbol{H}$, und wenn man denselben Weg rückwärts einschlägt, so zeigt sich, daß jedem $\boldsymbol{T}$ ein ganz bestimmtes $\boldsymbol{S}$ entspricht und daß also $\boldsymbol{T}$ \emph{alle} Transformationen von $\boldsymbol{G}$ in $\boldsymbol{H}$ liefert.

Man sieht demnach, daß alle Probleme über Transformationen von Formen auf die Transformation irgend zweier beliebigen Formen aus derselben Classe in einander, oder, da diese beiden letzteren identisch angenommen werden können, auf die Transformation irgend einer beliebigen Form derselben Classe, in sich selbst zurückgeführt werden können.

II. \emph{Aufgabe}. „Alle Transformationen (mit ganzen Coëfficienten) zu finden, durch welche eine associirte Form in sich selbst übergeht.”

Es sei $\boldsymbol{F}$ die gegebene associirte Form, $a$ ihr erster Coëfficient,
\[ a^2\boldsymbol{F} = (au + \lambda v + \lambda' w)(au + \mu v + \mu' w)(au + \nu v + \nu' w) = \varphi(u, v, w)\,\psi(u, v, w)\,\chi(u, v, w), \]
\begin{align*}
\lambda &= b + e\eta + f\vartheta, & \lambda' &= b' + e'\eta + f'\vartheta,\\
\mu &= b + e\varrho\eta + f\varrho^2\vartheta, & \mu' &= b' + e'\varrho\eta + f'\varrho^2\vartheta,\\
\nu &= b + e\varrho^2\eta + f\varrho\vartheta, & \nu' &= b' + e'\varrho^2\eta + f'\varrho\vartheta,
\end{align*}
\Pg{28:357}%
\begin{gather*}
e = c + d\varrho, \qquad f = c + d\varrho^2,\\
e' = c' + d'\varrho, \qquad f' = c' + d'\varrho^2,\\
cd' - c'd = a; \qquad \eta = \sqrt[3]{(pp_1)}, \qquad \vartheta = \sqrt[3]{(pp_2)}.
\end{gather*}
Wenn die Form $\boldsymbol{F}$ durch die Substitution
\[
\left\{\begin{array}{l} \alpha,\ \alpha',\ \alpha'' \\ \beta,\ \beta',\ \beta'' \\ \gamma,\ \gamma',\ \gamma'' \end{array}\right\} \tag*{(1.)}
\]
in sich selbst übergeht, so bleibt auch $a^2\boldsymbol{F}$ durch diese Substitution unverändert; und umgekehrt. Wir haben also alle Substitutionen (1.) zu suchen, durch welche $a^2\boldsymbol{F}$ unverändert bleibt. Durch die Substitution (1.) gehen die drei Linearfactoren von $a^2\boldsymbol{F}$ in
\[
(\boldsymbol{I}u + \boldsymbol{K}v + \boldsymbol{L}w), \qquad (\boldsymbol{I}'u + \boldsymbol{K}'v + \boldsymbol{L}'w), \qquad (\boldsymbol{I}''u + \boldsymbol{K}''v + \boldsymbol{L}''w)
\]
über, wo man
\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
\boldsymbol{I} = a\alpha + \lambda\beta + \lambda'\gamma = \varphi(\alpha,\beta,\gamma), \;\; \boldsymbol{K} = a\alpha' + \lambda\beta' + \lambda'\gamma' = \varphi(\alpha',\beta',\gamma'), \;\; \boldsymbol{L} = a\alpha'' + \lambda\beta'' + \lambda'\gamma'' = \varphi(\alpha'', \beta'', \gamma''),\\
\boldsymbol{I}' = a\alpha + \mu\beta + \mu'\gamma = \psi(\alpha,\beta,\gamma), \;\; \boldsymbol{K}' = a\alpha' + \mu\beta' + \mu'\gamma' = \psi(\alpha',\beta',\gamma'), \;\; \boldsymbol{L}' = a\alpha'' + \mu\beta'' + \mu'\gamma'' = \psi(\alpha'', \beta'', \gamma''),\\
\boldsymbol{I}'' = a\alpha + \nu\beta + \nu'\gamma = \chi(\alpha,\beta,\gamma), \;\; \boldsymbol{K}'' = a\alpha' + \nu\beta' + \nu'\gamma' = \chi(\alpha',\beta',\gamma'), \;\; \boldsymbol{L}'' = a\alpha'' + \nu\beta'' + \nu'\gamma'' = \chi(\alpha'', \beta'', \gamma'')
\end{gathered}$}\]
hat. Das Product dieser drei Factoren muß also dem Producte der drei ursprünglichen Factoren von $a^2\boldsymbol{F}$ identisch gleich werden. Da wir nur alle Substitutionen suchen, durch welche $\boldsymbol{F}$ \emph{in sich selbst,} und \emph{nicht} zugleich alle diejenigen, durch welche $\boldsymbol{F}$ in eine ihrer \emph{correspondirenden Formen} übergeht, so haben wir nach dem in §.~5. III. Bemerkten nur folgende Annahmen zu machen: erstlich
\[
\frac{\boldsymbol{I}}{a} \pdot \frac{\boldsymbol{I}'}{a} \pdot \frac{\boldsymbol{I}''}{a} = 1, \tag*{(2.)}
\]
und zweitens
\[
\frac{\boldsymbol{I}}{a} = \frac{\boldsymbol{K}}{\lambda} = \frac{\boldsymbol{L}}{\lambda'}; \qquad \frac{\boldsymbol{I}'}{a} = \frac{\boldsymbol{K}'}{\mu} = \frac{\boldsymbol{L}'}{\mu'}; \qquad \frac{\boldsymbol{I}''}{a} = \frac{\boldsymbol{K}''}{\nu} = \frac{\boldsymbol{L}''}{\nu'}; \tag*{(3.)}
\]
wo offenbar alle Nenner von Null verschieden sind; und diese Annahmen sind erforderlich und hinreichend für die Identität unserer beiden Producte. Man sieht übrigens, daß das erste System von Gleichungen in (3.) das zweite und dritte als correspondirende Relationen implicite enthält, so daß also nur jenes zu berücksichtigen ist. Die Aufgabe besteht jetzt darin, alle ganzen Werthe der Transformationscoëfficienten in (1.) zu finden, welche den Gleichungen (2.) und (3.) genügen und welche die Determinante des Systems (1.) der Einheit gleich machen.

Setzt man, was offenbar erlaubt ist,
\Pg{28:358}%
\begin{align*}
\frac{\boldsymbol{I}}{a} &= \boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta = \boldsymbol{A},\\
\frac{\boldsymbol{I}'}{a} &= \boldsymbol{U} + \boldsymbol{Y}\varrho\eta + \boldsymbol{Z}\varrho^2\vartheta = \boldsymbol{B},\\
\frac{\boldsymbol{I}''}{a} &= \boldsymbol{U} + \boldsymbol{Y}\varrho^2\eta + \boldsymbol{Z}\varrho\vartheta = \boldsymbol{C},
\end{align*}
wo $\boldsymbol{Y} = \boldsymbol{V} + \boldsymbol{W}\varrho$, $\boldsymbol{Z} = \boldsymbol{V} + \boldsymbol{W}\varrho^2$ und $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ im Allgemeinen \emph{rationale} und reelle Zahlen vorstellen, so geht die Gleichung (2.) in
\[
\boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z} = 1 \quad \text{über,} \tag*{(4.)}
\]
und das erste System von Gleichungen in (3.) liefert
\[
\boldsymbol{I} = a\boldsymbol{A}, \quad \boldsymbol{K} = \lambda \boldsymbol{A}, \quad \boldsymbol{L} = \lambda' \boldsymbol{A}. \tag*{(5.)}
\]
Vergleicht man in jeder dieser letzteren drei Gleichungen einzeln die reellen Theile und die Coëfficienten von $\eta$ und von $\vartheta$, so erhält man die folgenden neun:
\[
\left.\begin{array}{r@{\qquad}r@{\;}l}
\text{(6.)} & a\alpha + b\beta + b'\gamma & = a\boldsymbol{U},\\
\text{(7.)} & e\beta + e'\gamma & = a\boldsymbol{Y},\\
\text{(8.)} & f\beta + f'\gamma & = a\boldsymbol{Z},
\end{array}\right\}\quad (\mathfrak{A}.)
\]
\[
\left.\begin{array}{r@{\qquad}r@{\;}l}
\text{(9.)} & a\alpha' + b\beta' + b'\gamma' & = b\boldsymbol{U} + pf\boldsymbol{Y} + pe\boldsymbol{Z},\\
\text{(10.)} & e\beta' + e'\gamma' & = e\boldsymbol{U} + b\boldsymbol{Y} + p_2f\boldsymbol{Z},\\
\text{(11.)} & f\beta' + f'\gamma' & = f\boldsymbol{U} + p_1e\boldsymbol{Y} + b\boldsymbol{Z},
\end{array}\right\}\quad (\mathfrak{B}.)
\]
\[
\left.\begin{array}{r@{\qquad}r@{\;}l}
\text{(12.)} & a\alpha'' + b\beta'' + b'\gamma'' & = b'\boldsymbol{U} + pf'\boldsymbol{Y} + pe'\boldsymbol{Z},\\
\text{(13.)} & e\beta'' + e'\gamma'' & = e'\boldsymbol{U} + b'\boldsymbol{Y} + p_2f'\boldsymbol{Z},\\
\text{(14.)} & f\beta'' + f'\gamma'' & = f'\boldsymbol{U} + p_1e'\boldsymbol{Y} + b'\boldsymbol{Z}.
\end{array}\right\}\quad (\mathfrak{C}.)
\]

Diese neun Gleichungen dienen zur Bestimmung der 9 Transformationscoëfficienten; sie ordnen sich in drei Systeme zu je dreien, indem (6.), (7.), (8.) bloß $\alpha$, $\beta$, $\gamma$; (9.), (10.), (11.) bloß $\alpha'$, $\beta'$, $\gamma'$, und (12.), (13.), (14.) bloß $\alpha''$, $\beta''$, $\gamma''$ enthalten. Es sind also jetzt alle rationalen Werthe von $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ zu bestimmen, welche der Gleichung (4.) genügen und welche, in die Gleichungen (6.) bis (14.) gesetzt, bewirken, daß diese letzteren nach $\alpha$, $\beta$, $\gamma$, $\alpha'$, $\beta'$, $\gamma'$, $\alpha''$, $\beta''$, $\gamma''$ aufgelöset 1) \emph{ganze} Werthe für diese Transformationscoëfficienten ergeben, und 2) solche Werthe, für welche die Determinante des Systems (1.) der Einheit gleich wird. Um zuerst diese zweite Bedingung zu erledigen, seien $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ beliebige bestimmte rationale Werthe, die der Gleichung (4.) genügen, und die Systeme ($\mathfrak{A}$.), ($\mathfrak{B}$.), ($\mathfrak{C}$.) seien nach den Transformationscoëfficienten aufgelöset, für welche sie vollkommen bestimmte Werthe liefern, indem die Determinante dieser drei Systeme $= a(ef' - e'f) = a(\varrho^2 - \varrho)(cd' - c'd) = (\varrho^2 - \varrho)a^2$, also von Null verschieden ist: ich behaupte, \Pg{28:359}daß die so gefundenen Werthe die Determinante von (1.) immer $=1$ machen werden. Es sei für einen Augenblick diese Determinante durch $\varDelta$ vorgestellt. Das System
\[ \left\{\begin{array}{lll} \boldsymbol{I}, & \boldsymbol{K}, & \boldsymbol{L} \\ \boldsymbol{I}', & \boldsymbol{K}', & \boldsymbol{L}' \\ \boldsymbol{I}'', & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} = \boldsymbol{S}, \]
dessen Determinante wir durch $\varDelta'$ bezeichnen, ist offenbar zusammengesetzt aus dem System
\[ \left\{\begin{array}{lll} a, & \lambda, & \lambda' \\ a, & \mu, & \mu' \\ a, & \nu, & \nu' \end{array}\right\} = \boldsymbol{T}, \]
dessen Determinante $=\varDelta''$ sei, und aus (1.); also hat man $\varDelta'=\varDelta\pdot\varDelta''$. Dividirt man die drei Horizontalreihen des Systems $\boldsymbol{S}$ resp. durch $\frac{\boldsymbol{I}}{a}$, $\frac{\boldsymbol{I}'}{a}$, $\frac{\boldsymbol{I}''}{a}$, so ergiebt sich das System
\[ \left\{\begin{array}{lll} a, & \dfrac{a\boldsymbol{K}}{\boldsymbol{I}}, & \dfrac{a\boldsymbol{L}}{\boldsymbol{I}} \\[2ex] a, & \dfrac{a\boldsymbol{K}'}{\boldsymbol{I}'}, & \dfrac{a\boldsymbol{L}'}{\boldsymbol{I}'} \\[2ex] a, & \dfrac{a\boldsymbol{K}''}{\boldsymbol{I}''}, & \dfrac{a\boldsymbol{L}''}{\boldsymbol{I}''} \end{array}\right\} = \boldsymbol{S}', \]
dessen Determinante offenbar gleich $\frac{a}{\boldsymbol{I}}\cdot\frac{a}{\boldsymbol{I}'}\cdot\frac{a}{\boldsymbol{I}''}\cdot\varDelta' = \frac{a}{\boldsymbol{I}}\cdot\frac{a}{\boldsymbol{I}'}\cdot\frac{a}{\boldsymbol{I}''}\cdot\varDelta\pdot\varDelta''$ sein wird. Da nun die Gleichungen (6.) bis (14.) und die Gleichung (4.) als erfüllt angenommen werden, so werden auch die Gleichungen (3.) und die Gleichung (2.) erfüllt sein; die Gleichungen (3.) zeigen, daß die beiden Systeme $\boldsymbol{S}'$ und $\boldsymbol{T}$ vollkommen identisch sind und daß also auch ihre Determinanten identisch sind; folglich hat man
\[ \varDelta'' = \frac{a}{\boldsymbol{I}}\cdot\frac{a}{\boldsymbol{I}'}\cdot\frac{a}{\boldsymbol{I}''}\pdot\varDelta\pdot\varDelta'', \]
mithin, wegen (2.), $\varDelta=1$; was zu beweisen war. Da sich also die zweite der oben gedachten Bedingungen immer erfüllt findet, so ist nur noch die erste zu befriedigen. Zu dem Ende stellen wir die beiden folgenden Behauptungen auf:

1) \emph{Damit die Gleichungen} (6.) \emph{bis} (14.) \emph{\textit{ganze} Werthe für alle neun Transformationscoëfficienten liefern, ist erforderlich, daß $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ selbst \textit{ganze} Zahlen sind,} und \Pg{28:360}2) \emph{Wenn $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ irgend welche \textit{ganze} Zahlen vorstellen, die der Gleichung} (4.) \emph{genügen, so liefern die Gleichungen} (6.) \emph{bis} (14.) \emph{immer \textit{ganze} Werthe für alle 9 Transformationscoëfficienten.}

Wir sind für den Augenblick noch nicht im Stande, diese beiden Behauptungen vollständig zu beweisen, deren Richtigkeit sich erst weiter unten mit Evidenz ergeben wird, sondern müssen uns für jetzt mit folgenden Bemerkungen begnügen. Aus den Gleichungen $(\mathfrak{A}.)$ folgt, daß ganzen Werthen der Transformationscoëfficienten immer ganze Werthe von $a\boldsymbol{U}$, $a\boldsymbol{V}$, $a\boldsymbol{W}$ entsprechen und daß man sich folglich umgekehrt, um ganze Werthe der ersteren zu erhalten, keiner andern Werthe von $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ bedienen darf, als solcher, die in den Formeln
\[ \boldsymbol{U} = \frac{\boldsymbol{U}'}{a}, \quad \boldsymbol{V} = \frac{\boldsymbol{V}'}{a}, \quad \boldsymbol{W} = \frac{\boldsymbol{W}'}{a} \tag*{(15.)} \]
enthalten sind, wo $\boldsymbol{U}'$, $\boldsymbol{V}'$, $\boldsymbol{W}'$ ganze Zahlen sind. Löset man die Gleichungen (6.) bis (14.) nach $\alpha$, $\beta$, $\gamma$; $\alpha'$, $\beta'$, $\gamma'$; $\alpha''$, $\beta''$, $\gamma''$ auf, so zeigt sich, selbst ohne diese Operation wirklich auszuführen, daß in die Formeln für diese Unbekannten keine andern Nenner eingehen können, als erstlich der schon in $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ enthaltene Nenner $a$, und zweitens die Determinante der Systeme $(\mathfrak{A}.)$, $(\mathfrak{B}.)$, $(\mathfrak{C}.)$, deren Werth wie schon bemerkt $= a(ef' - e'f) = (\varrho^2 - \varrho)a^2$ ist; und da $\varrho^2 - \varrho$ offenbar weggeschafft werden kann (am besten sieht man dies letztere ein, wenn man die Gleichungen (6.) bis (14.) so zerfället, daß sie nur reelle Größen enthalten), so sieht man, daß die so erhaltenen Werthe von $\alpha$, $\beta$ u. s. w. höchstens $a^3$ oder einen Theiler von $a^3$ zum Generalnenner haben können.

Aus diesem Allen läßt sich wenigstens Folgendes schließen. „Es giebt keine andern Transformationen von $\boldsymbol{F}$ in sich selbst, als solche, die in den Gleichungen (5.), d. h. in den die neun Gleichungen (6.) bis (14.) implicite vorstellenden Gleichungen
\[ \varphi(\alpha, \beta, \gamma) = a\pdot\boldsymbol{A}; \quad \varphi(\alpha', \beta', \gamma') = \lambda\pdot\boldsymbol{A}; \quad \varphi(\alpha'', \beta'', \gamma'') = \lambda'\pdot\boldsymbol{A} \tag*{(16.)} \]
enthalten sind, wo
\[ \boldsymbol{A} = \boldsymbol{U} + (\boldsymbol{V} + \boldsymbol{W}\varrho)\eta + (\boldsymbol{V} + \boldsymbol{W}\varrho^2)\vartheta \;\;\text{ist,} \]
$\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ alle rationalen Zahlen mit dem Nenner $a$ oder einem Theiler von $a$ bezeichnen, die der Gleichung (4.) genügen. Und alle Systeme von $\alpha$, $\beta$ u. s. w., welche sich zu den verschiedenen Systemen $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ durch Auflösung von (16.) ergeben, und von denen nur die \emph{ganzen} als Lösungen des Problems zugelassen werden dürfen, können, wenn auch Brüche, doch keinen andern Generalnenner haben, als $a^3$, oder einen Theiler von $a^3$.”

\leavevmode \Pg{28:361}Wir wiederholen nochmals, um der vollkommenen Strenge nichts zu vergeben und um jedes Mißverständniß zu verhüten, daß es nach dem Bisherigen möglich sein könnte, daß vielleicht die Formel (16.) für alle Werthe von $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$, deren Generalnenner ein Theiler von $a$ ist, kein einziges ganzes Transformationssystem (1.) lieferte; indessen wissen wir bestimmt, daß es keine andern Transformationen von $\boldsymbol{F}$ in sich selbst geben kann, die nicht durch (16.) geliefert würden, und daß die gebrochenen Werthe von $\alpha$, $\beta$ u. s. w., welche (16.) giebt, keinen andern Generalnenner haben können, als einen solchen, der in $a^3$ aufgeht; und alle diese Resultate gelten für jede zweite, von $\boldsymbol{F}$ verschiedene Form, wenn man an die Stelle von $a$ den ersten Coëfficienten dieser neuen Form und an die Stelle von $\varphi$ den ersten Linearfactor dieser neuen Form setzt.

III. „Es sind zwei aequivalente associirte Formen $\boldsymbol{F}_1$ und $\boldsymbol{F}$, so wie eine Transformation (natürlich mit ganzen Coëfficienten)
\[
\left\{\begin{array}{l}
\alpha_1, \;\; \alpha'_1, \;\; \alpha''_1 \\
\beta_1, \;\; \beta'_1, \;\; \beta''_1 \\
\gamma_1, \;\; \gamma'_1, \;\; \gamma''_1
\end{array}\right\} \tag*{(17.)}
\]
von $\boldsymbol{F}_1$ in $\boldsymbol{F}$ gegeben: man soll alle Transformationen finden, welche dieselbe Wirkung hervorbringen.”

Es sei $a^2\boldsymbol{F}$ auf dieselbe Form gebracht, wie oben in II.; es sei $a_1$ der erste Coëfficient von $\boldsymbol{F}_1$, und
\begin{align*}
a_1^2\boldsymbol{F}_1 &= (a_1u_1 + \lambda_1v_1 + \lambda'_1w_1)(a_1u_1 + \mu_1v_1 + \mu'_1w_1)(a_1u_1 + \nu_1v_1 + \nu'_1w_1) \\
&= \varphi_1(u_1, v_1, w_1)\,\psi_1(u_1, v_1, w_1)\,\chi_1(u_1, v_1, w_1),
\end{align*}
wo $\lambda_1$, $\lambda'_1$ u. s. w. eben so aus $b_1$, $c_1$ u. s. w. zusammengesetzt sein sollen, wie oben $\lambda$, $\lambda'$ u. s. w. aus $b$, $c$ u. s. w. Man erhält nach I. dieses Paragraphen alle gesuchten Substitutionen, und jede nur einmal, wenn man das System (17.) mit allen Substitutionen von $\boldsymbol{F}$ in sich selbst zusammensetzt, also mit allen Systemen (1.), welche sich aus den Formeln (16.) als ganze Systeme (d. h. als Systeme mit ganzen Coëfficienten) ergeben; ferner erhellet aus I., daß, wenn man bei dieser Zusammensetzung den Formeln (16.) nicht bloß die ganzen, sondern alle Systeme (1.) entlehnen wollte, der Generalnenner des zusammengesetzten Systems (d. h. der Generalnenner seiner Coëfficienten) gleich sein würde dem Generalnenner des angewandten Systems (1.), also ebenfalls, wie dieser, ein Theiler von $a^3$. Da nach der Voraussetzung $\boldsymbol{F}_1$ in $\boldsymbol{F}$ durch (17.) übergeht, so kann man, wie aus dem Beweise des Lehrsatzes 5. in §.~5. hervorgeht, $a$, $\lambda$, $\lambda'$, wie folgt ausdrücken:
\Pg{28:362}%
\begin{align*}
a &= \frac{\varphi_1(\alpha_1, \beta_1, \gamma_1)\psi_1(\alpha_1, \beta_1, \gamma_1)\chi_1(\alpha_1, \beta_1, \gamma_1)}{a_1^2}, \\
\lambda &= \frac{\varphi_1(\alpha'_1, \beta'_1, \gamma'_1)\psi_1(\alpha_1, \beta_1, \gamma_1)\chi_1(\alpha_1, \beta_1, \gamma_1)}{a_1^2}, \\
\lambda' &= \frac{\varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\psi_1(\alpha_1, \beta_1, \gamma_1)\chi_1(\alpha_1, \beta_1, \gamma_1)}{a_1^2}.
\end{align*}

Substituirt man diese Werthe in den Formeln (16.), so ergiebt sich
\[
\left\{\begin{array}{l}
\varphi_1(\alpha_1, \beta_1, \gamma_1)\alpha + \varphi_1(\alpha'_1 + \beta'_1 + \gamma'_1\Sic{163})\beta + \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\gamma = \varphi_1(\alpha_1, \beta_1, \gamma_1)\cdot\boldsymbol{A}, \\
\varphi_1(\alpha_1, \beta_1, \gamma_1)\alpha' + \varphi_1(\alpha'_1 + \beta' + \gamma'_1\Sic{164})\beta' + \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\gamma' = \varphi_1(\alpha'_1, \beta'_1, \gamma'_1)\cdot\boldsymbol{A}, \\
\varphi_1(\alpha_1, \beta_1, \gamma_1)\alpha'' + \varphi_1(\alpha'_1 + \beta'_1 + \gamma'_1\Sic{165})\beta'' + \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\gamma'' = \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\cdot\boldsymbol{A}.
\end{array}\right. \tag*{(18.)}
\]
Die Zusammensetzung der Systeme (17.) und (1.) liefert das folgende System:
\[
\left\{\begin{array}{lll}
\alpha_2, & \alpha'_2, & \alpha''_2 \\
\beta_2, & \beta'_2, & \beta''_2 \\
\gamma_2, & \gamma'_2, & \gamma''_2
\end{array}\right\}, \tag*{(18$^{a}$.)}
\]
wo
\[
\left\{\begin{array}{lll}
\alpha_2 = \alpha_1\alpha + \alpha'_1\beta + \alpha''_1\gamma, & \alpha'_2 = \alpha_1\alpha' + \alpha'_1\beta' + \alpha''_1\gamma', & \alpha''_2 = \alpha_1\alpha'' + \alpha'_1\beta'' + \alpha''_1\gamma'', \\
\beta_2 = \beta_1\alpha + \beta'_1\beta + \beta''_1\gamma, & \beta'_2 = \beta_1\alpha' + \beta'_1\beta' + \beta''_1\gamma', & \beta''_2 = \beta_1\alpha'' + \beta'_1\beta'' + \beta''_1\gamma'', \\
\gamma_2 = \gamma_1\alpha + \gamma'_1\beta + \gamma''_1\gamma, & \gamma'_2 = \gamma_1\alpha' + \gamma'_1\beta' + \gamma''_1\gamma', & \gamma''_2 = \gamma_1\alpha'' + \gamma'_1\beta'' + \gamma''_1\gamma''
\end{array}\right. \tag*{(19.)}
\]
ist. Es kommt also jetzt darauf an, die Buchstaben $\alpha, \beta, \gamma, \alpha', \beta', \gamma', \alpha'', \beta'', \gamma''$ aus den Gleichungen (18.) zu bestimmen und ihre Werthe in (19.) zu setzen, oder, was auf dasselbe hinauskommt, die eben geschriebenen Buchstaben auf irgend eine Weise zwischen den Gleichungen (18.) und (19.) zu eliminiren. Diese Elimination ist leicht; denn jene Buchstaben fallen von selbst aus (18.) heraus, wenn man überall links die Multiplication ausführt, und man erhält die einfachen Formeln
\begin{align*}
a_1\alpha_2 + \lambda_1\beta_2 + \lambda'_1\gamma_2 &= \varphi_1(\alpha_1, \beta_1, \gamma_1)\cdot\boldsymbol{A}, \\
a_1\alpha'_2 + \lambda_1\beta'_2 + \lambda'_1\gamma'_2 &= \varphi_1(\alpha'_1, \beta'_1, \gamma'_1)\cdot\boldsymbol{A}, \\
a_1\alpha''_2 + \lambda_1\beta''_2 + \lambda'_1\gamma''_2 &= \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\cdot\boldsymbol{A},
\end{align*}
oder
\[
\left\{\begin{array}{l}
\varphi_1(\alpha_2, \beta_2, \gamma_2) = \varphi_1(\alpha_1, \beta_1, \gamma_1)\cdot\boldsymbol{A}, \\
\varphi_1(\alpha'_2, \beta'_2, \gamma'_2) = \varphi_1(\alpha'_1, \beta'_1, \gamma'_1)\cdot\boldsymbol{A}, \\
\varphi_1(\alpha''_2, \beta''_2, \gamma''_2) = \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\cdot\boldsymbol{A}.
\end{array}\right. \tag*{(20.)}
\]

Diese höchst einfachen Formeln, welche neun Gleichungen repräsentiren, liefern, nach $\alpha_2$, $\beta_2$ u. s. w. aufgelöset, alle Transformationen von $\boldsymbol{F}_1$ in $\boldsymbol{F}$, in eine derselben ausgedrückt. Es erhellet aus dem Gange der Rechnung, daß $\boldsymbol{A}$ in diesen Formeln dieselbe Bedeutung hat, wie in (16.), und daß alle Werthe von $\boldsymbol{A}$, welche in (16.) ganze Systeme geben, auch hier in (20.) ganze \Pg{28:363}Systeme liefern werden, während alle Werthe von $\boldsymbol{A}$, welche dort gebrochene Systeme geben, auch hier gebrochene Systeme, und zwar mit demselben Generalnenner, wie dort, geben werden; so daß also dieser letztere immer ein Theiler von $a^3$ sein wird; endlich, daß es keine andern Transformationen von $\boldsymbol{F}_1$ in $\boldsymbol{F}$ giebt, als die in den Formeln (20.) enthaltenen.

Wir wollen jetzt mit Hülfe der Formeln (20.) alle Substitutionen suchen, durch welche \emph{die Form $\boldsymbol{F}_1$ in sich selbst} übergeht. Offenbar lassen sich nach I. alle diese Substitutionen finden, wenn man alle Substitutionen von $\boldsymbol{F}_1$ in $\boldsymbol{F}$ (und diese sind durch (20.) gegeben) mit irgend einer bestimmten Substitution von $\boldsymbol{F}$ in $\boldsymbol{F}_1$ zusammensetzt. Nun ist eine Substitution von $\boldsymbol{F}$ in $\boldsymbol{F}_1$ gegeben, nämlich die umgekehrte von (17.), d. h. die folgende:
\[
\left\{\begin{array}{lll}
\beta'_1\gamma''_1 - \beta''_1\gamma'_1, & \alpha''_1\gamma'_1 - \alpha'_1\gamma''_1, & \alpha'_1\beta''_1 - \alpha''_1\beta'_1 \\
\beta''_1\gamma_1 - \beta_1\gamma''_1, & \alpha_1\gamma''_1 - \alpha''_1\gamma_1, & \alpha''_1\beta_1 - \alpha_1\beta''_1 \\
\beta_1\gamma'_1 - \beta'_1\gamma_1, & \alpha'_1\gamma_1 - \alpha_1\gamma'_1, & \alpha_1\beta'_1 - \alpha'_1\beta_1
\end{array}\right\}
=
\left\{\begin{array}{lll}
\alpha_3, & \alpha'_3, & \alpha''_3 \\
\beta_3, & \beta'_3, & \beta''_3 \\
\gamma_3, & \gamma'_3, & \gamma''_3
\end{array}\right\},
\]
welche offenbar ganze Coëfficienten hat. Die Substitutionen (18$^a$.), mit der eben geschriebenen zusammengesetzt, geben
\[
\left\{\begin{array}{lll}
\alpha_4, & \alpha'_4, & \alpha''_4 \\
\beta_4, & \beta'_4, & \beta''_4 \\
\gamma_4, & \gamma'_4, & \gamma''_4
\end{array}\right\};
\]
wo die Gleichungen für $\alpha_4$, $\alpha'_4$ u. s. w., welche wir zur Erleichterung des Druckes nicht hinschreiben, leicht nach dem Schema (19.) gebildet werden können; man findet z. B.
\[
\alpha_4 = \alpha_2(\beta'_1\gamma''_1 - \beta''_1\gamma'_1) + \alpha'_2(\beta''_1\gamma_1 - \beta_1\gamma''_1) + \alpha''_2(\beta_1\gamma'_1 - \beta'_1\gamma_1)
\]
u. s. w. Es handelt sich jetzt darum, aus den eben erwähnten Gleichungen, von denen bloß die erste hingeschrieben ist, und aus den Gleichungen (20.) die Buchstaben $\alpha_2$, $\beta_2$ u. s. w. und, wo möglich, auch die Buchstaben $\alpha_1$, $\beta_1$ u. s. w. zu eliminiren. Diese Elimination ist eben so leicht, wie die weiter oben ausgeführte. In der That: wenn man von den Formeln (20.), d. h. von den Formeln
\begin{align*}
a_1\alpha_2 + \lambda_1\beta_2 + \lambda'_1\gamma_2 &= \boldsymbol{A}(a_1\alpha_1 + \lambda_1\beta_1 + \lambda'_1\gamma_1), \\
a_1\alpha'_2 + \lambda_1\beta'_2 + \lambda'_1\gamma'_2 &= \boldsymbol{A}(a_1\alpha'_1 + \lambda_1\beta'_1 + \lambda'_1\gamma'_1), \\
a_1\alpha''_2 + \lambda_1\beta''_2 + \lambda'_1\gamma''_2 &= \boldsymbol{A}(a_1\alpha''_1 + \lambda_1\beta''_1 + \lambda'_1\gamma''_1)
\end{align*}
die erste mit $\alpha_3$, die zweite mit $\beta_3$, die dritte mit $\gamma_3$ multiplicirt, addirt und bei dieser Addition die einfachsten Eigenschaften der Determinante (des Systems (17.)) berücksichtigt, so erhält man einfach:
\[
a_1\alpha_4 + \lambda_1\beta_4 + \lambda'_1\gamma_4 = a_1\boldsymbol{A}.
\]
\Pg{28:364}Multiplicirt man dagegen die erste, zweite, dritte der drei Gleichungen resp. mit $\alpha'_3$, $\beta'_3$, $\gamma'_3$ und addirt, so kommt
\[ a_1\alpha'_4 + \lambda_1\beta'_4 + \lambda'_1\gamma'_4 = \lambda_1\boldsymbol{A}; \]
und multiplicirt man endlich jene drei Gleichungen resp. mit $\alpha''_3$, $\beta''_3$, $\gamma''_3$ und addirt, so ergiebt sich
\[ a_1\alpha''_4 + \lambda_1\beta''_4 + \lambda'_1\gamma''_4 = \lambda'_1\boldsymbol{A}. \]
Durch diese drei Formeln, in welchen alle überflüssigen Buchstaben von selbst herausgefallen sind, und welche sich kürzer so schreiben lassen:
\[ \left\{\begin{array}{l} \varphi_1(\alpha_4,\, \beta_4,\, \gamma_4) = a_1\boldsymbol{A}, \\ \varphi_1(\alpha'_4,\, \beta'_4,\, \gamma'_4) = \lambda_1\boldsymbol{A}, \\ \varphi_1(\alpha''_4,\, \beta''_4,\, \gamma''_4) = \lambda'_1\boldsymbol{A}, \end{array}\right. \tag*{(21.)} \]
werden also, wenn man sie nach $\alpha_4$ u. s. w. auflöset, alle Substitutionen von $\boldsymbol{F}_1$ in sich selbst gegeben. In diesen Formeln hat $\boldsymbol{A}$ dieselbe Bedeutung, wie in (20.) und in (16.), und es gilt überhaupt von (21.) Alles, was oben von (20.) gesagt wurde. Man wird bemerken, daß die Formeln (21.) von der Form $\boldsymbol{F}$, deren wir zu ihrer Erlangung bedurften, ganz unabhängig sein würden, wenn sie nicht noch durch die Werthe, welche man dem $\boldsymbol{A}$ zu geben hat, mit den Formeln (16.) verknüpft wären. Dieser letztere merkwürdige Umstand wird jetzt dazu dienen, die beiden oben in II. gemachten Behauptungen vollständig zu erweisen und dadurch alle Resultate von der Unsicherheit zu befreien, mit welcher sie bis jetzt behaftet waren, und welche darin bestand, daß man nicht genau wußte, welche Werthe $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$, also auch $\boldsymbol{A}$, in den Gleichungen (16.) erhalten müssen, damit diese Gleichungen ganze Werthe für die Transformationscoëfficienten $\alpha$, $\beta$ u. s. w. liefern.

In der That: da wir bisher gar keine weitere Annahme über die Form $\boldsymbol{F}_1$ gemacht haben, als daß dieselbe der Form $\boldsymbol{F}$ aequivalent sein soll, und da nach §.~7. I. immer Zahlen durch $\boldsymbol{F}$ dargestellt werden können, welche zu einer beliebigen Zahl z. B. $a$ relative Primzahlen sind: da folglich nach §.~6. $\boldsymbol{F}$ immer in eine aequivalente Form transformirt werden kann, deren erster Coëfficient zu $a$ relative Primzahl ist: so kann man annehmen, \emph{daß $a_1$ zu $a$ relative Primzahl ist.} Diese Annahme werde gemacht. Bestimmen wir jetzt, ohne alle Rücksicht auf das Vorhergehende und unabhängig von den Formeln (21.), bloß nach Anleitung von II. dieses Paragraphen, alle Substitutionen von $\boldsymbol{F}_1$ in sich selbst, so findet sich, daß dieselben in den folgenden Formeln enthalten sind:
\Pg{28:365}%
\[ \left\{\begin{array}{rcl} \varphi_1(\alpha_4, \beta_4, \gamma_4) & = & a_1\boldsymbol{A}_4, \\ \varphi_1(\alpha'_4, \beta'_4, \gamma'_4) & = & \lambda_1\boldsymbol{A}_4, \\ \varphi_1(\alpha''_4, \beta''_4, \gamma''_4) & = & \lambda'_1\boldsymbol{A}_4, \end{array}\right. \tag*{(22.)} \]
wo $\boldsymbol{A}_4 = \boldsymbol{U}_4 + (\boldsymbol{V}_4 + \boldsymbol{W}_4\varrho)\eta + (\boldsymbol{V}_4 + \boldsymbol{W}_4\varrho^2)\vartheta$, und $\boldsymbol{U}_4$, $\boldsymbol{V}_4$, $\boldsymbol{W}_4$ alle rationalen Zahlen mit dem Nenner $a_1$ oder einem Theiler von $a_1$ vorstellen, die der Gleichung (4.) genügen. Wäre es nun, gegen unsere erste oben in II. aufgestellte Behauptung, möglich, daß gebrochene Werthe von $\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W}$ (mit dem Nenner $a$ oder einem Theiler von $a$) in den Formeln (16.) ganze Systeme lieferten, so müßten auch in den Gleichungen (21.) dieselben gebrochenen Werthe von $\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W}$ ganze Systeme für $\alpha_4$, $\beta_4$ u. s. w. geben; diese speciellen ganzen Systeme können aber offenbar in den Gleichungen (22.) nicht enthalten sein, weil dort $\boldsymbol{U}_4$, $\boldsymbol{V}_4$, $\boldsymbol{W}_4$ nur Nenner erhalten, welche Theiler von $a_1$ sind, und $a$ und $a_1$ keinen gemeinschaftlichen Theiler haben; also müßte es ganze Systeme für $\alpha_4$, $\beta_4$ u. s. w. geben, die in den Formeln (22.) nicht enthalten wären; was dem oben in II. Bewiesenen widerspricht. Es müssen also nothwendig von den Formeln (16.), also auch von den Formeln (20.) und (21.), alle gebrochenen Werthe von $\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W}$ ausgeschlossen werden: also müssen auch von den Formeln (22.) alle gebrochenen Werthe von $\boldsymbol{U}_4$, $\boldsymbol{V}_4$, $\boldsymbol{W}_4$ ausgeschlossen werden. Zweitens ist zu beweisen, daß für alle ganzen Werthe von $\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W}$ die Formel (16.) immer ganze Werthe der Transformationscoëfficienten liefert. Wäre es möglich, daß einem bestimmten Systeme ganzer Werthe von $\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W}$ in (16.) gebrochene Werthe der Transformationscoëfficienten entsprächen, so könnte der Generalnenner dieser letzteren doch nur ein Theiler von $a^3$ sein, und derselbe Generalnenner müßte sich zu demselben System $\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W}$, für die Transformationscoëfficienten $\alpha_4$, $\beta_4$ u. s. w. aus (21.) ergeben. Aber wenn man, was erlaubt ist, in den Formeln (22.) $\boldsymbol{U}_4 = \boldsymbol{U}$, $\boldsymbol{V}_4 = \boldsymbol{V}$, $\boldsymbol{W}_4 = \boldsymbol{W}$, d. h. diesem speciellen Systeme gleichsetzt, welches wir jetzt gerade im Auge haben, so folgt aus diesen Formeln (22.) nach II., daß der Generalnenner von $\alpha_4$, $\beta_4$ u. s. w. nur ein Theiler von $\alpha_1^3\Sic{166}$ sein kann; es müßte also der Generalnenner dieser Zahlen $\alpha_4$, $\beta_4$ u. s. w. zugleich ein Theiler von $a^3$, nach (21.), und zugleich, nach (22.), ein Theiler von $a_1^3$ sein; was sich widerspricht, da $a$ und $a_1$ relative Primzahlen sind.

Da die beiden Behauptungen in II. jetzt unzweifelhaft bewiesen sind, so können wir die gewonnenen Resultate vervollständigen, indem wir hinzufügen, daß in den Formeln (16.), (20.), (21.), (22.) $\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W}$ nur ganze Werthe vorstellen und daß alle ganzen Systeme $\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W}$, welche der Gleichung \Pg{28:366}(4.) genügen, nach und nach in diese Formeln gesetzt, immer ganze Werthe der Transformationscoëfficienten liefern. Nach dieser Bemerkung fallen die Formeln (21.) und (22.) als identisch zusammen und drücken nichts anderes für die Form $\boldsymbol{F}_1$ aus, als was durch (16.) schon für die Form $\boldsymbol{F}$ gegeben ist, während die Formeln (20.) ihrerseits wieder (16.) als speciellen Fall enthalten, wenn man für das System (17.) das folgende annimmt:
\[ \left\{\begin{array}{l} 1,\ 0,\ 0 \\ 0,\ 1,\ 0 \\ 0,\ 0,\ 1 \end{array}\right\}, \]
durch welches jede Form in sich selbst übergeht. Wir können daher folgenden merkwürdigen Fundamentalsatz für die Transformation der associirten Formen aufstellen.

\Sub{Lehrsatz 6.}

\emph{„Wenn zwei aequivalente Formen} $\boldsymbol{F}$ \emph{und} $\boldsymbol{G}$ \emph{durch die Substitution} $\left\{\begin{array}{l} \alpha,\ \alpha',\ \alpha'' \\ \beta,\ \beta',\ \beta'' \\ \gamma,\ \gamma',\ \gamma'' \end{array}\right\}$ \emph{in einander übergehen, und man setzt}
\[ a^2\boldsymbol{F} = \varphi(u, v, w)\,\psi(u, v, w)\,\chi(u, v, w), \]
\emph{so erhält man alle möglichen Substitutionen von} $\boldsymbol{F}$ \emph{in} $\boldsymbol{G}$ \emph{aus den Formeln}
\begin{gather*}
\left\{\begin{array}{l} \varphi(\alpha_1,\ \beta_1,\ \gamma_1) = \varphi(\alpha,\ \beta,\ \gamma)(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta), \\ \varphi(\alpha'_1,\ \beta'_1,\ \gamma'_1) = \varphi(\alpha',\ \beta',\ \gamma')(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta), \\ \varphi(\alpha''_1,\ \beta''_1,\ \gamma''_1) = \varphi(\alpha'',\ \beta'',\ \gamma'')(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta), \end{array}\right. \tag*{(I.)} \\
\boldsymbol{Y} = \boldsymbol{V} + \boldsymbol{W}\varrho, \qquad \boldsymbol{Z} = \boldsymbol{V} + \boldsymbol{W}\varrho^2,
\end{gather*}
\emph{wenn man nach und nach in diese Formeln statt} $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ \emph{alle reellen ganzen Zahlen einführt, die der Gleichung}
\[ \boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z} = 1 \tag*{(II.)} \]
\emph{genügen (deren allgemeine Lösung in §.~4. gegeben wurde), und wenn man für jedes System von Lösungen dieser unbestimmten Gleichung aus den neun in} (I.) \emph{implicite enthaltenen Gleichungen die Werthe von} $\alpha_1$, $\beta_1$ \emph{u. s. w. bestimmt, welche sich aus diesen neun Gleichungen immer als ganze Zahlen ergeben.”}

Vermöge dieses Resultats läßt sich die Lösung aller bisher behandelten Fragen vervollständigen. Dies wird der Gegenstand des folgenden Paragraphen sein.

\Sec{§.~9.}{§ 9}

Wir beschäftigen uns zuerst mit derjenigen Frage, welche die Darstellung der Zahlen betrifft. Damit eine gegebene positive Zahl $\boldsymbol{M}$ durch eine \Pg{28:367}ebenfalls gegebene associirte Form $\boldsymbol{F}$ (eigentlich) darstellbar sei, ist es nach §.~6. erforderlich und hinreichend, daß eine reducirte Form mit dem ersten Coëfficienten $\boldsymbol{M}$ existirt, die der Form $\boldsymbol{F}$ aequivalent ist; und aus jeder reducirten Form dieser Art leitet man eine Gruppe von Darstellungen ab, indem man nach und nach die Variabeln der Form $\boldsymbol{F}$ resp. den drei ersten Coëfficienten in allen möglichen Substitutionen gleich setzt, welche $\boldsymbol{F}$ in diese bestimmte reducirte Form verwandeln. Es sei $\alpha$, $\beta$, $\gamma$ eine specielle Darstellung von $\boldsymbol{M}$ durch $\boldsymbol{F}$, so daß also nothwendig $\boldsymbol{F}$ durch eine Substitution, deren erste Coëfficienten $\alpha$, $\beta$, $\gamma$ sind, in eine reducirte Form mit dem ersten Coëfficienten $\boldsymbol{M}$ übergeht. Um alle Darstellungen derselben Gruppe zu finden, ist nur nöthig, alle Substitutionen aufzusuchen, welche dieselbe Wirkung hervorbringen, oder vielmehr, nur alle ersten Coëfficienten dieser Substitutionen. Diese ersten Coëfficienten sind nach dem vorigen Paragraphen durch die folgende Formel gegeben:
\[ \varphi(\alpha_1, \beta_1, \gamma_1) = \varphi(\alpha, \beta, \gamma)(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta), \tag*{(1.)} \]
wo, wie oben,
\[ a^2\boldsymbol{F} = \varphi(u, v, w)\,\psi(u, v, w)\,\chi(u, v, w) \;\; \mathrm{ist}. \]
Diese Formel, welche implicite 3 Gleichungen enthält, liefert, durch die Auflösung dieser 3 Gleichungen nach $\alpha_1$, $\beta_1$, $\gamma_1$ für jede Lösung der unbestimmten Gleichung $\varPhi = 1$ (II.), alle Darstellungen $\alpha_1$, $\beta_1$, $\gamma_1$ einer Gruppe, in eine specielle $\alpha$, $\beta$, $\gamma$ derselben Gruppe ausgedrückt.

Setzt man der Kürze wegen
\[ \boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta = \boldsymbol{A} \]
und die beiden correspondirenden Ausdrücke $= \boldsymbol{B}$ und $= \boldsymbol{C}$, und bezeichnet diejenigen Werthe von $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, welche einer Fundamental-Auflösung der Gleichung $\varPhi = 1$ entsprechen, durch
\[ \mathfrak{A}, \quad \mathfrak{B}, \quad \mathfrak{C}, \]
so sind nach §.~4. alle Werthe von $\boldsymbol{A}$ durch die Formel
\[ \boldsymbol{A} = \mathfrak{A}^m\,\mathfrak{B}^n \]
gegeben; wo $m$ und $n$ alle ganzen Werthe von $-\infty$ bis $+\infty$ durchlaufen: also erhält man
\[ \varphi(\alpha_1, \beta_1, \gamma_1) = \varphi(\alpha, \beta, \gamma)\,\mathfrak{A}^m\,\mathfrak{B}^n = \varphi(\alpha, \beta, \gamma)\,\boldsymbol{A}. \tag*{(2.)} \]
Es werde, um abzukürzen,
\begin{align*}
\varphi(\alpha_1, \beta_1, \gamma_1) &= \varphi, & \psi(\alpha_1, \beta_1, \gamma_1) &= \psi, & \chi(\alpha_1, \beta_1, \gamma_1) &= \chi, \\
\varphi(\alpha, \beta, \gamma) &= \varphi_0, & \psi(\alpha, \beta, \gamma) &= \psi_0, & \chi(\alpha, \beta, \gamma) &= \chi_0
\end{align*}
gesetzt. Bedient man sich der Characteristik Log in demselben Sinne, wie in \Pg{28:368}§.~4., nämlich um den natürlichen Logarithmen des absoluten Werthes einer reellen Zahl auszudrücken, so geben die Gleichung
\begin{gather*}
\varphi = \varphi_0\pdot\boldsymbol{A} \quad\text{und ihre correspondirende}\quad \psi = \psi_0\pdot\boldsymbol{B}\text{:}\\
\mathrm{Log}\,\varphi - \varrho\,\mathrm{Log}\,\psi = \mathrm{Log}\,\varphi_0 - \varrho\,\mathrm{Log}\,\psi_0 + \mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}.
\end{gather*}
Aber alle Werthe von $\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}$ sind nach §.~4. durch die Formel
\[
\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B} = (m + n\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})
\]
gegeben, also kommt
\[
\mathrm{Log}\,\varphi - \varrho\,\mathrm{Log}\,\psi = \mathrm{Log}\,\varphi_0 - \varrho\,\mathrm{Log}\,\psi_0 + (m + n\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})
\]
oder
\[
\tag*{(3.)} \frac{\mathrm{Log}\,\varphi - \varrho\,\mathrm{Log}\,\psi}{\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}} = m + n\varrho + \frac{\mathrm{Log}\,\varphi_0 - \varrho\,\mathrm{Log}\,\psi_0}{\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}}.
\]
Die Gleichung (3.) ist eine nothwendige Folge von (2.); aber ebenso ist umgekehrt (2.) eine nothwendige Folge von (3.); folglich giebt (3.), ebensowohl wie (2.), alle Darstellungen einer Gruppe von $\boldsymbol{M}$ durch $\boldsymbol{F}$, und jede nur einmal.

Stellt man sich die beiden Quotienten rechts und links in (3.) auf die Form $\mu + \nu\varrho$ gebracht vor, so sieht man, daß ein, und nur ein Werth von $m$, und ein, und nur ein Werth von $n$ existirt, welcher macht, daß der reelle Theil sowohl, als der Coëfficient von $\varrho$ in dem Quotienten links, $\geqq 0$ und $< 1$ wird; es giebt also \emph{eine} und \emph{nur eine} Darstellung in jeder Gruppe, für welche diese letztere Bedingung erfüllt wird.

Wenn man, ehe man die Logarithmen nimmt, die Gleichungen $\varphi = \varphi_0\pdot\boldsymbol{A}$, $\psi = \psi_0\pdot\boldsymbol{B}$ erst mit einer beliebigen positiven Constante $k$ multiplicirt, so erhält man statt der Gleichung (3.) die folgende:
\[
\tag*{(4.)} \frac{\mathrm{Log}(k\varphi) - \varrho\,\mathrm{Log}(k\psi)}{\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}} = m + n\varrho + \frac{\mathrm{Log}(k\varphi_0) - \varrho\,\mathrm{Log}(k\psi_0)}{\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}};
\]
und in dieser Gleichung giebt es ebenfalls immer ein, und nur ein System $m$, $n$, für welches der reelle Theil und der Coëfficient von $\varrho$ des Quotienten links $\geqq 0$ und $< 1$ ist. Nun sind der reelle Theil und der Coëfficient von $\varrho$ in diesem Quotienten resp. gleich
\begin{gather*}
\frac{1}{\sigma}\,[(\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\,\mathrm{Log}(k\varphi) + \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}(k\psi)],\\
\frac{1}{\sigma}\,[\mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}(k\varphi) - \mathrm{Log}\,\mathfrak{A}\pdot\mathrm{Log}(k\psi)],
\end{gather*}
wo
\[
\sigma = (\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})(\mathrm{Log}\,\mathfrak{A} - \varrho^2\,\mathrm{Log}\,\mathfrak{B}) = \boldsymbol{N}(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})
\]
wie in §.~4. die Norm des Regulators der Fundamental-Auflösungen der Gleichung $\varPhi = 1$ bezeichnet, also das \emph{Minimum} unter allen Werthen, welche \Pg{28:369}$\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$ erhalten kann. Diese vollkommen bestimmte, immer positive und nur von dem Werthe der Primzahl $p$ abhängige Constante $\sigma$ wird oft in den nachfolgenden Untersuchungen erscheinen. Wir schließen hieraus folgenden Satz.

\Sub{Lehrsatz 7.}

„\emph{Unter der Totalität der Darstellungen einer Gruppe befindet sich immer eine, und nur eine, für welche die Bedingungen}
\[ \tag*{(5.)} \left\{\begin{array}{l} 0 \leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\,\mathrm{Log}\,(k\varphi) + \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,(k\psi) < \sigma, \\ 0 \leqq \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,(k\varphi) - \mathrm{Log}\,\mathfrak{A}\pdot\mathrm{Log}\,(k\psi) < \sigma \end{array}\right. \]
\emph{erfüllt werden, während $k$ eine beliebige positive Constante bezeichnet.}”

Es ist gut, zu bemerken, daß die Constante $k$, obwohl unabhängig von den Variabeln der Form $\boldsymbol{F}$, doch als eine Function von $\boldsymbol{M}$ und von beliebigen andern Zahlen angesehen werden kann, und daß die Darstellung, welche vermöge der Ungleichheitsbedingungen (5.) aus ihrer ganzen Gruppe herausgehoben wird, mit dem Werthe von $k$ \emph{variirt}.

Man betrachte noch einmal die Gleichung (4.). Außer dem vorhin berücksichtigten System $m$, $n$ giebt es noch ein anderes, welches ebenfalls eine merkwürdige Eigenschaft hat; nämlich dasjenige, welches bewirkt, daß der reelle Theil und der Coëfficient von $\varrho$ links beide ihrem \emph{absolutem\Sic{167}} Werthe nach $\leqq \frac{1}{2}$ werden; für dieses System $m$, $n$ wird offenbar die Norm des Quotienten links in (4.) $\leqq \frac{3}{4}$, also kommt
\[ \tag*{(6.)} \boldsymbol{N}(\mathrm{Log}\,(k\varphi) - \varrho\,\mathrm{Log}\,(k\psi)) \leqq \frac{3}{4}\sigma. \]
Es giebt also immer Darstellungen in jeder Gruppe, für welche dieser letzteren Bedingung (6.) genügt wird, obgleich sich nicht behaupten läßt, daß es nur eine solche Darstellung giebt: diesen Vorzug besitzen nur die Bedingungen (5.), während es in Hinsicht auf (6.) je nach der Natur der Gruppe \emph{eine}, \emph{zwei}, oder \emph{drei}, aber nie mehr, ihr genügende Darstellungen geben kann. Dieser Umstand hängt mit einer Eigenschaft einer Ellipse zusammen, deren Gleichung zwischen rechtwinkligen Coordinaten $x^2 + xy + y^2 = \frac{3}{4}$ ist, nemlich, daß sie, auf ein \emph{Gitter}, wie es in der Abhandlung „Geometrischer Beweis u. s. w.” definirt wurde, in verschiedenen Lagen und Verschiebungen gezeichnet, bald \emph{einen}, bald \emph{zwei}, bald \emph{drei} Gitterpuncte, aber nie mehr, in ihre Fläche aufnehmen kann. Es wäre interessant, im Allgemeinen die \emph{Wahrscheinlichkeit} anzugeben, welche jeder dieser drei Fälle hat.

\emph{Aufgabe}. „Es ist eine positive ganze Zahl $\boldsymbol{M}$ und eine associirte Form $\boldsymbol{F}$ gegeben: man soll entscheiden, ob $\boldsymbol{M}$ durch $\boldsymbol{F}$ darstellbar sei, oder \Pg{28:370}nicht; und man soll im ersten dieser beiden Fälle alle Darstellungen angeben, deren $\boldsymbol{M}$ durch diese Form fähig ist.”

Nach dem Lehrsatze 7. kommt die Aufgabe offenbar darauf hinaus, zu untersuchen, ob es ganze Werthe ohne gemeinschaftlichen Theiler der Variabeln der Form giebt, für welche die Bedingung
\[ \varphi\psi\chi = a^2\boldsymbol{M} \tag*{(7.)} \]
und zugleich die Bedingungen (5) erfüllt werden: existiren gar keine solchen Werthe, so giebt es auch keine Darstellungen von $\boldsymbol{M}$ durch $\boldsymbol{F}$; im entgegengesetzten Falle liefert jedes diesen Bedingungen genügende System von Werthen der Variabeln, statt $\alpha$, $\beta$, $\gamma$ in die Formel (2.) gesetzt, eine Gruppe von Darstellungen; alle diese Gruppen werden verschieden sein, und es kann keine Gruppen geben, die nicht auf diese Art gefunden würden. Alles kommt also darauf an, den Bedingungen (5.) und (7.) gleichzeitig zu genügen.

Die Ungleichheiten (5.) geben
\[ \boldsymbol{N}(\mathrm{Log}(k\varphi) - \varrho\,\mathrm{Log}(k\psi)) < 2\sigma. \]
Da diese Bedingung sich auch auf die beiden folgenden Arten schreiben läßt:
\begin{gather*}
\{\mathrm{Log}(k\varphi) + 2\,\mathrm{Log}(k\psi)\}^2 + 3\,\mathrm{Log}(k\varphi)^2 < 8\sigma, \\
\{2\,\mathrm{Log}(k\varphi) + \phantom{2}\,\mathrm{Log}(k\psi)\}^2 + 3\,\mathrm{Log}(k\psi)^2 < 8\sigma,
\end{gather*}
so hat man um so mehr noch
\[ \mathrm{Log}(k\varphi)^2 < \tfrac{8}{3}\sigma, \qquad \mathrm{Log}(k\psi)^2 < \tfrac{8}{3}\sigma, \]
folglich
\[ -\sqrt{(\tfrac{8}{3}\sigma)} < \mathrm{Log}(k\varphi) < \sqrt{(\tfrac{8}{3}\sigma)}, \qquad -\sqrt{(\tfrac{8}{3}\sigma)} < \mathrm{Log}(k\psi) < \sqrt{(\tfrac{8}{3}\sigma)}. \]
Durch diese letzteren Bedingungen sind ganz bestimmte untere und obere Grenzen für die \emph{absoluten} Werthe (d. h. ohne Rücksicht auf das Vorzeichen) von $\varphi$ und $\psi$ gegeben, also auch für den absoluten Werth von $\frac{1}{\varphi\psi}$; aber aus (7.) folgt $\chi = \frac{a^2\boldsymbol{M}}{\varphi\psi}$, mithin liegt auch $\pm\chi$ zwischen einer ganz bestimmten untern und obern Grenze. Diese Grenzen seien für den absoluten Werth von $\varphi$ der Kürze wegen durch $\lambda$, $\lambda'$, für den von $\psi$ durch $\mu$, $\mu'$, für den von $\chi$ durch $\nu$, $\nu'$ bezeichnet, wo dann $\lambda$, $\lambda'$, $\mu$, $\mu'$, $\nu$, $\nu'$ vollkommen bestimmte positive Constanten und zwar Exponentialfunctionen von $\sigma$ sein werden. Da nun $\varphi\psi\chi = a^2\boldsymbol{M}$, also immer positiv ist, so lassen sich für $\varphi$, $\psi$, $\chi$ nur folgende Zeichencombinationen denken:
\[ +,\ +,\ +;\quad +,\ -,\ -;\quad -,\ +,\ -;\quad -,\ -,\ +. \]
Also sind folgende vier Systeme von Ungleichheiten zu berücksichtigen:
\Pg{28:371}%
\[
\begin{array}{c|c|c|c}
\lambda < \varphi < \lambda' & \lambda < \varphi < \lambda' & -\lambda' < \varphi < -\lambda & -\lambda' < \varphi < -\lambda \\
\mu < \psi < \mu' & -\mu' < \psi < -\mu & \mu < \psi < \mu' & -\mu' < \psi < -\mu \\
\nu < \chi < \nu' & -\nu' < \chi < -\nu & -\nu' < \chi < -\nu & \nu < \chi < \nu';
\end{array}
\]
und da alle vier dieselbe Behandlung zulassen, so betrachten wir nur das erste. Da $\varphi, \psi, \chi$ offenbar lineare homogene Functionen der Variabeln von der Form $\boldsymbol{F}$ mit \emph{reellen} Coëfficienten sind, so kommt jetzt Alles darauf an, eine Regel anzugeben, nach welcher sich aus einem System von Ungleichheiten von der Form
\[
\left\{\begin{array}{l}
\lambda < \alpha u + \alpha'v + \alpha''w < \lambda', \\
\mu < \beta u + \beta'v + \beta''w < \mu', \\
\nu < \gamma u + \gamma'v + \gamma''w < \nu'
\end{array}\right. \tag*{($\varOmega$.)}
\]
alle ganzen Werthe für $u$, $v$, $w$ finden lassen, welche demselben genügen; $\alpha$, $\alpha'$, $\alpha''$, $\beta$ u. s. w. sind gegebene reelle Werthe. Man sieht zunächst, daß die Anzahl dieser ganzen Systeme $u$, $v$, $w$ immer endlich sein wird: denn betrachtet man das Problem als ein geometrisches, so sieht man, daß alle Puncte $u$, $v$, $w$ (auf rechtwinklige Coordinaten bezogen), für welche diese drei Bedingungen erfüllt sind, innerhalb eines \emph{Parallelepipedums} liegen, dessen parallele Seiten-Ebenen durch die Gleichungen
\begin{align*}
\alpha u + \alpha'v + \alpha''w &= \lambda \quad \mathrm{und} \quad = \lambda', \\
\beta u + \beta'v + \beta''w &= \mu \quad \mathrm{und} \quad = \mu', \\
\gamma u + \gamma'v + \gamma''w &= \nu \quad \mathrm{und} \quad = \nu'
\end{align*}
resp. gegeben sind; so daß also weiter nichts verlangt wird, als alle innerhalb dieses Parallelepipedums liegenden Würfelpuncte (vergl. §.~4. IV.) zu finden. Man könnte hierauf eine Lösung gründen, indem man nach geometrischen Principien die am weitesten hinausliegenden Puncte des Parallelepipedums nach oben und nach unten, nach vorn und nach hinten, nach rechts und nach links suchte, und daraus Grenzen für $u$, $v$, $w$ selbst erhielte; aber wir wollen das Problem rein analytisch behandeln. Man eliminire aus den obigen Ungleichheiten, ganz auf dieselbe Weise wie bei einem linearen System von Gleichungen, vermittels der bekannten Methode der Multiplicatoren nach und nach je zwei von den drei Variabeln, wobei man nur die Vorsicht zu beobachten hat, daß man, wenn ein Multiplicator \emph{negativ} ist, alle Zeichen $<$ in $>$ verwandele, oder, was für die practische Ausführung am bequemsten ist, daß man in diesem Falle die drei Glieder, aus denen die Ungleichheit zusammengesetzt ist, in umgekehrter Ordnung schreibe, so daß man z. B., wenn man $v$ und $w$ eliminiren will, und der Multiplicator $\beta'\gamma'' - \beta''\gamma'$ negativ ist, als erste Zeile
\[
(\beta'\gamma'' - \beta''\gamma')\lambda' < (\beta'\gamma'' - \beta''\gamma')\alpha u + \mathrm{etc.} < (\beta'\gamma'' - \beta''\gamma')\lambda
\]
\Pg{28:372}zu schreiben hat. Beobachtet man dieses Verfahren, indem man jede der drei Ungleichheiten mit geeigneten Multiplicatoren multiplicirt, und addirt dann jedesmal die Resultate, so wird man zu drei Ungleichheiten von der Form
\[
\varLambda < u < \varLambda', \qquad \varLambda_1 < v < \varLambda'_1, \qquad \varLambda_2 < w < \varLambda'_2
\]
geführt, welche eine nothwendige Folge der obigen sind; so daß nun die ganzen Werthe von $u, v, w$ in vollkommen bestimmte Grenzen eingeschlossen sind. Man beachte, daß diese Methode ebenso auf lineare Ungleichheiten mit beliebig vielen Variabeln angewandt werden kann, und daß auch hier, wie bei den Gleichungen, die hinreichende Bedingung der Möglichkeit der Lösung darin besteht, daß die Determinante des Systems einen von Null verschiedenen Werth haben muß; diese Bedingung wird bei unsern vier obigen Systemen erfüllt, weil ihre Determinante, wie schon öfter bemerkt, $= -9pa^2$ ist.

Von den auf diese Weise aus den vier obigen Systemen gefundenen ganzen Werthen für $u, v, w$ müssen zuerst diejenigen ausgeschlossen werden, welche einen gemeinschaftlichen Theiler haben; alle übrigen müssen in die beiden Bedingungen (5.) und (7.) eingesetzt werden; alle diejenigen von ihnen, welche diesen beiden Bedingungen zugleich genügen, geben ebenso viele Lösungen der Aufgabe; alle übrigen sind zu verwerfen. --- Wir kommen jetzt zu der Aequivalenz der Formen.

\emph{Aufgabe}. „Es sind zwei associirte Formen $\boldsymbol{F}$ und $\boldsymbol{G}$ gegeben: man soll entscheiden, ob dieselben aequivalent sind, oder nicht, und im ersten Falle alle Transformationen von $\boldsymbol{F}$ in $\boldsymbol{G}$ suchen.”

Es sei $a$ der erste Coëfficient von $\boldsymbol{F}$; man verwandle nach Anleitung von §.~6. $\boldsymbol{F}$ in eine reducirte Form mit dem ersten Coëfficienten $a$; diese sei $\boldsymbol{R}$. Je nachdem nun $\boldsymbol{G}$ und $\boldsymbol{R}$ aequivalent sind, oder nicht, werden auch $\boldsymbol{F}$ und $\boldsymbol{G}$ aequivalent sein, oder nicht. Damit aber $\boldsymbol{G}$ und $\boldsymbol{R}$ aequivalent seien, ist nach §.~6. erforderlich und hinreichend, daß es eine Darstellung von $a$ durch $\boldsymbol{G}$ gebe, deren Gruppe zu der reducirten Form $\boldsymbol{R}$ gehört. Man suche folglich nach der vorigen Aufgabe alle Gruppen von Darstellungen der Zahl $a$ durch die Form $\boldsymbol{G}$, oder vielmehr aus jeder Gruppe eine dieser Darstellungen; zu jeder der so gefundenen Darstellungen $\alpha, \beta, \gamma$, deren Anzahl offenbar endlich ist, bestimme man nach §.~6. sechs ganze Zahlen $\alpha', \beta', \gamma', \alpha'', \beta'', \gamma''$, von der Art, daß die Determinante des Systems
\[
\left\{\begin{array}{lll} \alpha, & \alpha', & \alpha'' \\ \beta, & \beta', & \beta'' \\ \gamma, & \gamma', & \gamma'' \end{array}\right\}
\]
\Pg{28:373}der Einheit gleich wird, und daß $\boldsymbol{G}$ durch die eben geschriebene Substitution in eine reducirte Form mit dem ersten Coëfficienten $a$ übergeht. Diese Operation, der Reihe nach auf alle gefundenen Darstellungen angewandt, liefert offenbar nach §.~6. alle zu $a$ gehörigen und der Form $\boldsymbol{G}$ aequivalenten reducirten Formen. Wir haben also nur noch zu untersuchen, ob sich unter diesen reducirten Formen eine befindet, welche mit $\boldsymbol{R}$ identisch ist. Ist dies der Fall, so liefert die hiernach bereits bekannte Substitution $\boldsymbol{S}$ von $\boldsymbol{G}$ in $\boldsymbol{R}$, in Verbindung mit der ebenfalls bekannten $\boldsymbol{T}$ von $\boldsymbol{F}$ in $\boldsymbol{R}$, eine Substitution von $\boldsymbol{F}$ in $\boldsymbol{G}$, nämlich die Substitution $\boldsymbol{T} \times \frac{1}{\boldsymbol{S}}$, aus welcher sich vermöge der Formeln des §.~8. alle übrigen berechnen lassen. Im entgegengesetzten Falle, d. h. wenn \emph{keine} der zuletzt erwähnten reducirten Formen mit $\boldsymbol{R}$ identisch ist, können auch $\boldsymbol{F}$ und $\boldsymbol{G}$ nicht aequivalent sein.

Man sieht, daß die Beantwortung aller eben behandelten Fragen von der Kenntniß einer Fundamental-Auflösung der Gleichung $\varPhi = 1$, d. h. der Gleichung
\begin{gather*}
u^3 + pp_1 y^3 + pp_2 z^3 - 3puyz = 1, \tag*{(8.)} \\
y = v + w\varrho, \qquad z = v + w\varrho^2,
\end{gather*}
abhängt. Es wird daher gut sein, eine, wenigstens theoretisch ausführbare, wenn auch nicht in practischer Hinsicht zweckmäßige Operation anzugeben, durch welche man eine Fundamental-Auflösung dieser Gleichung finden kann.

Es sei $u, v, w$ irgend eine Lösung der Gleichung (8.), welche man auf einem beliebigen Wege, z. B. durch die Principien der Kreistheilung, nach §.~4. III. suchen kann, deren Auffindung also immer möglich ist; es seien $\boldsymbol{A}_0$, $\boldsymbol{B}_0$, $\boldsymbol{C}_0$ die dieser speciellen Auflösung entsprechenden Werthe der drei correspondirenden Linearfactoren von $\varPhi$, und es werde der hiernach vollkommen bekannte Ausdruck
\[ \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A}_0 - \varrho\,\mathrm{Log}\,\boldsymbol{B}_0), \quad = \tau \]
gesetzt. Um nun eine Fundamental-Auflösung zu finden, haben wir zufolge der Definition derselben nichts anders zu thun, als diejenigen ganzen Werthe von $u, v, w$ zu suchen, für welche erstlich die Norm des Regulators $\leqq \tau$, also
\[ \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) \leqq \tau \tag*{(9.)} \]
wird; welche Werthe zweitens der Gleichung (8.) genügen, so daß also
\[ \boldsymbol{A}\boldsymbol{B}\boldsymbol{C} = 1 \tag*{(10.)} \]
ist, und für welche außerdem drittens die Norm des Regulators ein \emph{Minimum} wird. Eine nothwendige Folge der Bedingung (9.) ist $(\mathrm{Log}\,\boldsymbol{A})^2 < \frac{4}{3}\tau$, $(\mathrm{Log}\,\boldsymbol{B})^2 < \frac{4}{3}\tau$, folglich
\[ -\sqrt{(\tfrac{4}{3}\tau)} < \mathrm{Log}\,\boldsymbol{A} < \sqrt{(\tfrac{4}{3}\tau)}, \qquad -\sqrt{(\tfrac{4}{3}\tau)} < \mathrm{Log}\,\boldsymbol{B} < \sqrt{(\tfrac{4}{3}\tau)}. \]
\Pg{28:374}Dadurch ergeben sich, wenn man von den Logarithmen zu $\boldsymbol{A}$ und $\boldsymbol{B}$ selbst übergeht, ganz bestimmte positive obere und untere Grenzen für die absoluten Werthe von $\boldsymbol{A}$ und $\boldsymbol{B}$; also wegen $\boldsymbol{C} = \frac{1}{\boldsymbol{A}\boldsymbol{B}}$ ergeben sich auch ganz bestimmte untere und obere Grenzen für den absoluten Werth von $\boldsymbol{C}$. Diese Grenzen sind für $\boldsymbol{A}$ und $\boldsymbol{B}$ dieselben, nämlich $e^{-\sqrt{(\frac{4}{3}\tau)}}$, $e^{\sqrt{(\frac{4}{3}\tau)}}$, und $e^{\mp 4\sqrt{(\frac{1}{3}\tau)}}$ für $\boldsymbol{C}$, wo $e$ für einen Augenblick die Basis der natürlichen Logarithmen bezeichnet. Man erhält hieraus für $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ selbst vier Systeme von Ungleichheiten, die alle von der Form derer in ($\varOmega$.) sind und folglich nach der obigen Regel aufgelöset werden können. Hieraus ergeben sich Grenzen für $u$, $v$, $w$, und alle zwischen ihnen enthaltenen ganzen Werthe dieser Variabeln müssen nach und nach in (8.) gesetzt werden. Nachdem man alle diejenigen, für welche letztere Gleichung nicht erfüllt wird, verworfen hat, bilde man die Normen der Regulatoren für alle übrigen; die \emph{kleinste} unter diesen Normen wird $= \sigma$ sein, und die ihr entsprechenden Lösungen sind die Fundamental-Auflösungen.

\begin{center}
(Der Schluß folgt.)
\end{center}

\par\Needspace{24\baselineskip}%
\Paper{E27}{2}{Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Enstehung\Sic{168} verdanken.}{(Von Herrn Stud. \emph{Gotth. Eisenstein} zu Berlin.)}{(Schluß des Aufsatzes No. 24. im vierten Hefte 28ten Bandes.)}{Journal für die reine und angewandte Mathematik 29 (1845), pp.~19--53 (\emph{Mathematische Werke}, no.~24)}{Crelle 29 (1845)}{Allgemeine Untersuchungen über die Formen dritten Grades mit drei Variabeln, welche der Kreistheilung ihre Enstehung verdanken.}%
\EIShyph{german}%
\par\Needspace{10\baselineskip}%
\Pg{29:19}%
\Keep\Sub{Von der Classification der associirten Formen.}

\Keep\Sec{§.~10.}{§ 10}

I. Wie schon bemerkt, besteht das Princip der Classification der associirten Formen darin, je zwei Formen in dieselbe oder in verschiedene Classen aufzunehmen, je nachdem dieselben aequivalent sind, oder nicht. Wir wollen zuerst durch eine rein arithmetische Betrachtung nachweisen, daß die Anzahl dieser Classen immer \emph{endlich} ist; später, bei der Aufsuchung des allgemeinen Gesetzes, welches zwischen der Primzahl $p$ und der Anzahl der Classen stattfindet, wird die Wahrheit dieses wichtigen Satzes durch einen analytischen Beweis aufs neue bekräftigt werden. Es lassen sich jedoch, der nothwendigen Kürze wegen, hier nur die Grundzüge des Beweises geben und es muß die weitere Ausführung dem Leser überlassen bleiben.

1. \emph{„Die \textit{kleinste} positive Zahl, welche durch eine gegebene associirte Form darstellbar ist, ist immer} $< \frac{8}{3}p$.”

Es sei $\boldsymbol{G}$ eine gegebene associirte Form und $a$ die kleinste durch sie darstellbare positive Zahl, also auch $-a$ die kleinste durch sie darstellbare negative Zahl. Da die Darstellung nothwendig eine eigentliche sein wird, so kann man nach §.~6. unendlich viele der $\boldsymbol{G}$ aequivalenten Formen mit dem ersten Coëfficienten $a$ finden, für welche $b, c, d$ in den Formeln
\[ b = b_0\varphi + b'_0\psi + ma, \quad c = c_0\varphi + c'_0\psi, \quad d = d_0\varphi + d'_0\psi \]
enthalten sind, wo $m$ und $n$ alle\Sic{169} möglichen ganzen Zahlen, $\varphi$ und $\psi$ alle ganzen Zahlen ohne gemeinschaftlichen Theiler vorstellen. Da $2\boldsymbol{N}(c + d\varrho)$, nach $\varphi$ und $\psi$ geordnet, einer \emph{quadratischen Form} mit den Variabeln $\varphi$ und $\psi$ \Pg{29:20}und reellen ganzen Coëfficienten gleich wird, deren Determinante offenbar $= -3(c_0 d'_0 - c'_0 d_0)\Sic{170} = -3a^2$ ist, so kann man (nach Disq. arithm. art.~171.) über $\varphi$ und $\psi$ so disponiren, daß $\boldsymbol{N}(c + d\varrho)$, also auch $\boldsymbol{N}(c + d\varrho^2)$, $< a$ wird. (Unter dem Zeichen $<$ ist hier immer die Gleichheit mitverstanden.) Ferner kann man über $m$ so disponiren, daß $\boldsymbol{N}(b) < \frac{1}{4}\boldsymbol{N}(a)$ wird. Es sei der Kürze halber $c + d\varrho = e$, $c + d\varrho^2 = f$. Wir können demnach eine der $\boldsymbol{G}$ aequivalente Form finden, in welcher $\boldsymbol{N}(b) < \frac{1}{4}a^2$; $\boldsymbol{N}(e) = \boldsymbol{N}(f) < a$ ist. Da $a$ die kleinste durch diese Form darstellbare Zahl ist, so wird der Coëfficient von $v^3$ in derselben, der ebenfalls durch diese Form \emph{darstellbar} ist, absolut genommen, nothwendig $> a$ sein, so daß
\[ \boldsymbol{N}(a^3) < \boldsymbol{N}(b + e\eta + f\vartheta)\, \boldsymbol{N}(b + e\varrho\eta + f\varrho^2\vartheta)\, \boldsymbol{N}(b + e\varrho^2\eta + f\varrho\vartheta), \]
also um so mehr, nach einem bekannten Satze und wegen $\boldsymbol{N}(\eta) = \boldsymbol{N}(\vartheta) = p$:
\begin{gather*}
\boldsymbol{N}(a^3) < \{\boldsymbol{N}(b) + 2p\boldsymbol{N}(e)\}^3, \\
\boldsymbol{N}(a) < \boldsymbol{N}(b) + 2p\boldsymbol{N}(e)
\end{gather*}
sein wird. Hieraus folgt, wegen $\boldsymbol{N}(b) < \frac{1}{4}a^2$ und $\boldsymbol{N}(e) < a$:
\[ a^2 < \tfrac{1}{4}a^2 + 2pa, \quad a < \tfrac{1}{4}a + 2p, \quad \tfrac{3}{4}a < 2p, \quad a < \tfrac{8}{3}p; \ \text{was zu beweisen war.} \]

2. Da demnach jede associirte Form wenigstens eine positive Zahl darstellt, die $< \frac{8}{3}p$ ist, so kann man jede associirte Form in eine aequivalente \emph{reducirte} Form (§.~6.) verwandeln, deren erster Coëfficient $< \frac{8}{3}p$ ist. Bildet man demnach alle reducirten Formen, deren erster Coëfficient $< \frac{8}{3}p$ ist, so wird die Anzahl derselben größer sein als die Anzahl der Classen, wenn sich unter ihnen aequivalente befinden. Aber aus der Definition der reducirten Formen (§.~6. (9.)) folgt, daß die Anzahl derselben endlich ist: folglich ist um so mehr \emph{die Anzahl der Classen endlich,} und es ist zugleich eine Methode gegeben, um ein vollständiges System nicht aequivalenter Formen zu construiren. Wäre es gestattet, länger bei dem eben gefundenen, höchst wichtigen Resultate zu verweilen, so würden sich auf dasselbe neue und elegante Lösungen der Probleme des §.~4. und §.~9. gründen lassen; wir behalten es übrigens vor, auf diesen Gegenstand zurückzukommen. Wie schon bemerkt, wird sich weiter unten ein analytischer Beweis des Satzes ergeben; es ist daher vorläufig das bisher Entwickelte zu ignoriren.

II. Es sei
\[ \tag*{(1.)} \boldsymbol{F}, \quad \boldsymbol{F}', \quad \boldsymbol{F}'', \quad \boldsymbol{F}''' \quad \mathrm{etc.} \]
ein System von nicht aequivalenten associirten Formen, welche also die Eigenschaft haben, daß jede associirte Form einer und nur einer von ihnen aequivalent ist. Man suche alle ganzen Zahlen auf, welche durch die Formen (1.) \Pg{29:21}dargestellt werden können und bestimme für jede von ihnen die Anzahl der eigentlichen Darstellungen, deren dieselbe durch die Gesammtheit der Formen (1.) fähig ist. Damit eine ganze positive Zahl $\boldsymbol{M}$, welche zu $2(pp_1 - pp_2)$ relative Primzahl vorausgesetzt wird, durch eine der Formen (1.) darstellbar sei, ist nöthig, daß eine reducirte Form mit dem ersten Coëfficienten $\boldsymbol{M}$ existire, welche einer jener Form aequivalent ist: folglich ist nach §.~7. erforderlich, daß jeder Primfactor von $\boldsymbol{M}$ zu $p$ \emph{cubischer Rest} sei. Diese Bedingung ist aber auch hinreichend, und ich behaupte, daß wenn man
\[
\boldsymbol{M} = q_1^{n_1}\, q_2^{n_2}\, q_3^{n_3} \EISdots{4}\, q_\mu^{n_\mu}
\tag*{(2.)}
\]
setzt, wo $q_1$, $q_2$ u. s. w. verschiedene Primfactoren von $\boldsymbol{M}$ und sämmtlich zu $p$ cubische Reste sind, die Anzahl der Gruppen von Darstellungen von $\boldsymbol{M}$ durch die Gesammtheit der Formen (1.) endlich und durch die Formel
\[
3n_1 \pdot 3n_2 \pdot 3n_3 \EISdots{4}\, 3n_\mu
\tag*{(3.)}
\]
ausgedrückt sein wird. In der That: unter der für die Primfactoren $q$ von $\boldsymbol{M}$ gemachten Annahme bezeichnet die eben geschriebene Formel (3.) nach §.~7. die Anzahl der reducirten Formen, deren erster Coëfficient $\boldsymbol{M}$ ist; und da jede dieser reducirten Formen einer und nur einer von den Formen (1.) aequivalent ist, so entspricht nach §.~6. jeder dieser reducirten Formen eine und nur eine Gruppe von Darstellungen der Zahl $\boldsymbol{M}$ durch die Gesammtheit der Formen (1.). Giebt es z. B. unter den reducirten Formen $\alpha$ solche, welche $\boldsymbol{F}$ aequivalent sind, $\beta$ solche, welche $\boldsymbol{F}'$ aequivalent sind u. s. w., so hat man $\alpha$ Gruppen von Darstellungen von $\boldsymbol{M}$ durch $\boldsymbol{F}$, $\beta$ Gruppen von Darstellungen von $\boldsymbol{M}$ durch $\boldsymbol{F}'$ u. s. w. Da nun $\alpha + \beta + \EISdots{4}$ dem Ausdrucke in (3.) gleich ist, so giebt die Formel (3.) die Anzahl der Gruppen von Darstellungen, welche $\boldsymbol{M}$ durch die Gesammtheit der Formen (1.) zuläßt.

Es lassen sich jetzt nach dem vorigen Paragraphen die Variabeln jeder associirten Form Bedingungen unterwerfen, durch welche alle Darstellungen einer Gruppe auf eine dieser Darstellungen zurückgeführt werden. Diese Bedingungen sind für die Form $\boldsymbol{F}$, wenn man $a$ den ersten Coëfficienten von $\boldsymbol{F}$ vorstellen läßt und $a^2\boldsymbol{F} = \varphi\psi\chi$ setzt,
\[
\left\{\begin{array}{l}
0 \leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B}) \pdot \mathrm{Log}\,(k\varphi) + \mathrm{Log}\,\mathfrak{B} \pdot \mathrm{Log}\,(k\psi) < \sigma, \\
0 \leqq \mathrm{Log}\,\mathfrak{B} \pdot \mathrm{Log}\,(k\varphi) - \mathrm{Log}\,\mathfrak{A} \pdot \mathrm{Log}\,(k\psi) < \sigma,
\end{array}\right.
\tag*{(4.)}
\]
und von ähnlicher Gestalt für die übrigen Formen. Man sieht also, daß, wenn man in den Formen (1.) den Variabeln nur solche Werthe in relativen Primzahlen giebt, welche den Bedingungen (4.) genügen, die Anzahl der \Pg{29:22}Darstellungen von $\boldsymbol{M}$ durch die Formen (1.) endlich und durch die Formel (3.) ausgedrückt sein wird.

Bildet man demnach zwei Reihen von Zahlen, indem man einerseits in den Formen (1.) die Variabeln alle möglichen ganzen Werthe durchlaufen läßt, welche erstlich keinen gemeinschaftlichen Theiler haben, zweitens den Bedingungen (4.) genügen, und welche endlich drittens den Formen (1.) Werthe geben, die zu $2(pp_1 - pp_2)$ relative Primzahlen und positiv sind: und indem man andrerseits alle ganzen Zahlen $\boldsymbol{M}$ hinschreibt, deren sämmtliche Primfactoren zu $p$ cubische Reste sind, und zwar jedes $\boldsymbol{M}$ \emph{so oft}, als die Formel (3.) anzeigt: so werden diese beiden Reihen vollkommen identisch sein und sich durch nichts anderes unterscheiden, als durch die Anordnung ihrer Glieder; und diese Identität wird nicht aufhören, wenn man in beiden Reihen von jedem ihrer Glieder eine ganz beliebige Function nimmt. Es ist demnach leicht, die Richtigkeit der folgenden allgemeinen Formel einzusehen, welche wir jetzt schreiben wollen, und in welcher zwei Fälle unterschieden sind, je nachdem die Anzahl der Glieder der Reihe (1.) endlich oder unendlich groß angenommen wird:\NoteText{Obgleich der zweite von diesen beiden Fällen unstatthaft ist, ignoriren wir doch jetzt das in I. Gesagte, und müssen ihn daher so lange mitgelten lassen, bis die Überzeugung von seiner Unmöglichkeit analytisch gegeben sein wird.}
\[ \tag*{(5.)} \EISsum \frac{3n_1 \pdot 3n_2 \EISdots{4} 3n_\mu}{\boldsymbol{M}^{\varepsilon}} \EISeqgt \EISsum \frac{1}{\boldsymbol{F}^{\varepsilon}} + \EISsum \frac{1}{\boldsymbol{F}'^{\varepsilon}} + \EISsum \frac{1}{\boldsymbol{F}''^{\varepsilon}} + \mathrm{etc.}\;\NoteMark \]
In dieser Formel bezeichnet der Exponent $\varepsilon$ eine beliebige Constante $> 1$. Das Zeichen $=$ bezieht sich auf den Fall, wenn man zugiebt, daß die Anzahl der Formen (1.) \emph{endlich} ist, das Zeichen $>$ auf den andern Fall, wenn man das Gegentheil behauptet: in beiden Fällen soll die Anzahl der Partialsummen rechts \emph{endlich} und $= \boldsymbol{H}$ angenommen werden, während $\boldsymbol{H}$ im ersten der beiden eben unterschiedenen Fälle die Anzahl der Formen (1.), im zweiten Falle eine \emph{beliebig große} ganze Zahl bezeichnet. Die Summe zur Linken erstreckt sich über alle positiven ganzen Zahlen $\boldsymbol{M}$, welche zu $\frac{2(pp_1 - pp_2)}{\varrho - \varrho^2} = \boldsymbol{E}$ relative Primzahlen sind und deren sämmtliche Primfactoren $q$ der Bedingung
\[ \tag*{(6.)} \left[\frac{q}{p_1}\right] = 1 \]
genügen, während $\mu$ für jedes dieser unendlich vielen eben definirten $\boldsymbol{M}$ die Anzahl seiner Primfactoren und $n_1$, $n_2$, \EISdots{4} $n_\mu$ die Exponenten derselben \Pg{29:23}bezeichnen. Die Summen zur Rechten beziehen sich auf alle ganzen Werthe der Variabeln der Formen $\boldsymbol{F}$, $\boldsymbol{F}'$, \EISdots{4}\, $\boldsymbol{F}^{(\boldsymbol{H}-1)}$, welche keinen gemeinschaftlichen Theiler haben, den Bedingungen (4.) genügen und den Formen Werthe geben, die zu $\boldsymbol{E}$ relative Primzahlen und positiv sind. Die Richtigkeit der Formel ergiebt sich aus der Identität der beiden oben betrachteten Reihen und aus dem Umstande, daß die Summe zur Linken aus lauter positiven Gliedern besteht und einen vollkommen bestimmten und, wie hieraus folgt, von der Anordnung ihrer Glieder unabhängigen Werth hat, so lange nur die Constante $\varepsilon$ über der Einheit liegt. Wenn zuerst die Anzahl der Formen (1.) endlich und $= \boldsymbol{H}$ ist, so entspricht in (5.) jedem Gliede links ein und nur ein Glied rechts, und umgekehrt jedem Gliede rechts ein und nur ein Glied links. Da nun die Summe links von der Aufeinanderfolge ihrer Glieder unabhängig ist, so sind in diesem ersten Falle die beiden Theile der Formel einander vollkommen gleich. Ist hingegen die Anzahl der Formen (1.) unendlich groß, so werden rechts noch nicht so viele Glieder stehen, als links; und da alle Glieder positiv sind, so wird offenbar die Summe links den Complex der $\boldsymbol{H}$ Summen rechts an Größe übertreffen: denn wenn man aus einer Summe von selbst unendlich vielen positiven Gliedern, welche einen ganz bestimmten und von der Anordnung ihrer Glieder unabhängigen Werth hat, eine Anzahl von Gliedern herausfallen läßt, so wird der Werth der Summe dadurch verringert werden.

Behandeln wir zuerst die Reihe auf der linken Seite von (5.). Bezeichnet man durch $q$ das allgemeine Glied aller reellen Primzahlen, welche nicht in $\boldsymbol{E}$ anfgehen\Sic{171} und welche der Bedingung (6.) genügen, und bedenkt man, daß jede ganze Zahl $\boldsymbol{M}$ eine und nur eine Zerfällung in Primfactoren wie in (2.) zuläßt, so ist leicht zu sehen, daß die Reihe links in (5.) sich auf die Form des unendlichen Productes
\[ \EISprod\left(1 + \frac{3\pdot 1}{q^{\varepsilon}} + \frac{3\pdot 2}{q^{2\varepsilon}} + \frac{3\pdot 3}{q^{3\varepsilon}} + \frac{3\pdot 4}{q^{4\varepsilon}} + \frac{3\pdot 5}{q^{5\varepsilon}} + \mathrm{in\ inf.}\right) \]
bringen läßt, in welchem $\EISprod$ sich auf alle $q$ bezieht.

Da allgemein
\[ 1 + 3z + 3\pdot 2z^2 + 3\pdot 3z^3 + 3\pdot 4z^4 + 3\pdot 5z^5 + \mathrm{in\ inf.} = \frac{1+z+z^2}{(1-z)^2} = \frac{1-z^3}{(1-z)^3} \]
ist, so ist obiges Product so viel als
\[ \frac{\EISprod\left(1 - \frac{1}{q^{3\varepsilon}}\right)}{\EISprod\left(1 - \frac{1}{q^{\varepsilon}}\right)^3} = \frac{\EISprod\left(\frac{1}{1 - \frac{1}{q^{\varepsilon}}}\right)^3}{\EISprod\left(\frac{1}{1 - \frac{1}{q^{3\varepsilon}}}\right)}. \]
\Pg{29:24}Alle möglichen Primzahlen $g$, welche nicht in $\boldsymbol{E}$ aufgehen, zerfallen in drei Classen. Die der ersten Classe, welche bereits durch $q$ bezeichnet wurde, genügen der Bedingung (6.), während die der beiden andern Classen, die resp. durch $r$ und $s$ bezeichnet wurden, resp. den Bedingungen
\[ \left[\frac{r}{p_1}\right] = \varrho, \quad \left[\frac{s}{p_1}\right] = \varrho^2 \tag*{(7.)} \]
genügen, also die nichtcubischen Reste zu $p$ sind; und man sieht, daß alle $q$, alle $r$ und alle $s$ zusammengenommen alle $g$ erschöpfen. Multiplicirt man jetzt Zähler und Nenner des eben geschriebenen Productes mit
\[ \EISprod\left(\frac{1}{1-\frac{1}{r^{3\varepsilon}}}\right)\EISprod\left(\frac{1}{1-\frac{1}{s^{3\varepsilon}}}\right), \]
und bedenkt, daß
\begin{align*}
\left(1-\frac{1}{q^{\varepsilon}}\right)^3 &= \left(1-\frac{1}{q^{\varepsilon}}\right)\left(1-\frac{1}{q^{\varepsilon}}\right)\left(1-\frac{1}{q^{\varepsilon}}\right), \\
1-\frac{1}{r^{3\varepsilon}} &= \left(1-\frac{1}{r^{\varepsilon}}\right)\left(1-\frac{\varrho}{r^{\varepsilon}}\right)\left(1-\frac{\varrho^2}{r^{\varepsilon}}\right), \\
1-\frac{1}{s^{3\varepsilon}} &= \left(1-\frac{1}{s^{\varepsilon}}\right)\left(1-\frac{\varrho^2}{s^{\varepsilon}}\right)\left(1-\frac{\varrho}{s^{\varepsilon}}\right),
\end{align*}
so erhält man
\begin{gather*}
\EISprod\frac{1}{1-\frac{1}{q^{\varepsilon}}}\EISprod\frac{1}{1-\frac{1}{r^{\varepsilon}}}\EISprod\frac{1}{1-\frac{1}{s^{\varepsilon}}}\times\EISprod\frac{1}{1-\frac{1}{q^{\varepsilon}}}\EISprod\frac{1}{1-\frac{\varrho}{r^{\varepsilon}}}\EISprod\frac{1}{1-\frac{\varrho^2}{s^{\varepsilon}}} \\
\times\EISprod\frac{1}{1-\frac{1}{q^{\varepsilon}}}\EISprod\frac{1}{1-\frac{\varrho^2}{r^{\varepsilon}}}\EISprod\frac{1}{1-\frac{\varrho}{s^{\varepsilon}}} \qquad \mathrm{dividirt\ durch} \qquad \EISprod\frac{1}{1-\frac{1}{g^{3\varepsilon}}},
\end{gather*}
oder auch, was wegen (6.) und (7.) Dasselbe ist, wenn man erwägt, daß
\[ \left[\frac{g}{p_1}\right] = 1 \quad \mathrm{oder} \quad = \varrho \quad \mathrm{oder} \quad = \varrho^2 \]
ist, je nachdem $g = q$ oder $= r$ oder $= s$ ist:
\[ \frac{\EISprod\frac{1}{1-\frac{1}{g^{\varepsilon}}}\EISprod\frac{1}{1-\left[\frac{g}{p_1}\right]\frac{1}{g^{\varepsilon}}}\EISprod\frac{1}{1-\left[\frac{g}{p_1}\right]^2\frac{1}{g^{\varepsilon}}}}{\EISprod\frac{1}{1-\frac{1}{g^{3\varepsilon}}}}. \]

Es sind jetzt vier Producte zu betrachten, von welchen drei den Zähler und eines den Nenner des eben geschriebenen Ausdrucks bilden. Von diesen vier Producten läßt sich jedes in eine merkwürdige und sehr einfache \Pg{29:25}Reihe transformiren, wenn man sein allgemeines Glied nach der Formel
\[ \frac{1}{1 - z} = 1 + z + z^2 + z^3 + \;\mathrm{in\ inf.} \]
entwickelt und dann die sich über alle $g$ erstreckenden Multiplicationen wirklich ausführt. In der That: bedenkt man, daß jedes Product aus Primzahlen, wie $g$, eine ganze Zahl $m$ hervorbringt, die mit $\boldsymbol{E}$ keinen gemeinschaftlichen Theiler hat, und daß umgekehrt jede positive ganze Zahl $m$, die dieser letztern Bedingung genügt, sich auf eine, und nur auf eine Art in Primzahlen $g$ zerlegen läßt, und berücksichtigt man außerdem die allgemeine Formel (Vergl. „Beweis des cubischen Recipr. Ges.”)
\[ \left[\frac{g_1}{p_1}\right]^{n_1} \left[\frac{g_2}{p_1}\right]^{n_2} \EISdots{4} = \left[\frac{g_1^{n_1} g_2^{n_2} \EISdots{4}}{p_1}\right], \]
so erhält man offenbar, wenn $m$ das allgemeine Glied aller positiven ganzen Zahlen bezeichnet, welche zu $\boldsymbol{E}$ relative Primzahlen sind,
\begin{align*}
\tag*{(8.)} \EISprod \frac{1}{1 - \dfrac{1}{g^{\varepsilon}}} &= \EISsum \frac{1}{m^{\varepsilon}}, \\
\tag*{(9.)} \EISprod \frac{1}{1 - \left[\dfrac{g}{p_1}\right] \dfrac{1}{g^{\varepsilon}}} &= \EISsum \left[\frac{m}{p_1}\right] \frac{1}{m^{\varepsilon}}, \\
\tag*{(10.)} \EISprod \frac{1}{1 - \left[\dfrac{g}{p_1}\right]^2 \dfrac{1}{g^{\varepsilon}}} &= \EISsum \left[\frac{m}{p_1}\right]^2 \frac{1}{m^{\varepsilon}}, \\
\tag*{(11.)} \EISprod \frac{1}{1 - \dfrac{1}{g^{3\varepsilon}}} &= \EISsum \frac{1}{m^{3\varepsilon}}.
\end{align*}
Hiernach nimmt die ursprüngliche Reihe in (5.), um deren Transformation es sich handelte, die Form
\[ \frac{\EISsum \dfrac{1}{m^{\varepsilon}} \cdot \EISsum \left[\dfrac{m}{p_1}\right] \dfrac{1}{m^{\varepsilon}} \EISsum \left[\dfrac{m}{p_1}\right]^2 \dfrac{1}{m^{\varepsilon}}}{\EISsum \dfrac{1}{m^{3\varepsilon}}} \]
an, wo sich jede der vier Summen über alle positiven ganzen Zahlen erstreckt, die mit $\boldsymbol{E} = \frac{2(pp_1 - pp_2)}{\varrho - \varrho^2}$ keinen gemeinschaftlichen Theiler haben. Fasset man jetzt wieder (5.) ins Auge und multiplicirt dort mit dem Nenner des eben geschriebenen Ausdrucks nach rechts hinüber (was offenbar erlaubt ist, da der Werth dieses aus lauter positiven Gliedern bestehenden Nenners positiv ist), \Pg{29:26}so erscheint links das Product der drei Reihen im Zähler des eben geschriebenen Ausdrucks, während man rechts einen Complex von $\boldsymbol{H}$ Termen erhält, von welchen sich jeder auf folgende Weise umformen läßt. Der erste Term wird offenbar, wenn man die Multiplication ausführt, der Quadrupelreihe
\[
\EISsum \frac{1}{(m^3 \boldsymbol{F})^{\varepsilon}}
\]
gleich. Nun ist $\boldsymbol{F}$ eine homogene Function dritten Grades der drei Variabeln $u$, $v$, $w$; folglich ist $m^3 \boldsymbol{F}$ nichts anders, als Das, was man aus $\boldsymbol{F}$ erhält, wenn man an die Stelle der ursprünglichen Variabeln $mu = u_1$, $mv = v_1$, $mw = w_1$ setzt. Da $m$ offenbar von den Werthen von $u$, $v$, $w$ ganz unabhängig ist, so ist es erlaubt, in den Ungleichheiten (4.) die Constante $k$ als eine Function von $m$ zu betrachten. Es sei dort $km$ an die Stelle von $k$ gesetzt, und es werde das neue $k$ als von $m$ nnabhängig\Sic{172} betrachtet. Dadurch gehen $k\varphi$, $k\psi$ resp. in $km\varphi$, $km\psi$ über. Aber da $\varphi$, $\psi$ lineare Functionen von $u$, $v$, $w$ sind, so ist $m\varphi$ nichts anders als $\varphi(u_1, v_1, w_1)$ und $m\psi$ nichts anders als $\psi(u_1, v_1, w_1)$; folglich behalten die Bedingungen (4.) nach dieser neuen Annahme genau dieselbe Form, welche sie vor derselben hatten, während an die Stelle von $u$, $v$, $w$ die neuen Variabeln $u_1$, $v_1$, $w_1$ treten. Sehen wir jetzt, welches die Natur dieser neuen Systeme $u_1$, $v_1$, $w_1$ sei. Da $u$, $v$, $w$ keinen gemeinschaftlichen Theiler haben, so ist $m$ der größte gemeinschaftliche Theiler von $u_1$, $v_1$, $w_1$: aber $m$ stellt jede positive ganze Zahl vor, die zu $\boldsymbol{E}$ relative Primzahl ist, und da $\boldsymbol{F}$ zu $\boldsymbol{E}$ relative Primzahl werden soll, so ist es nöthig und hinreichend, daß $m^3 \boldsymbol{F}$, d. h. $\boldsymbol{F}$, wenn man statt $u$, $v$, $w$ resp. $u_1$, $v_1$, $w_1$ setzt, zu $\boldsymbol{E}$ relative Primzahl werde. Nun können nur solche Werthe von $u_1$, $v_1$, $w_1$ den Werth von $\boldsymbol{E}$ zu einer zu $\boldsymbol{F}\Sic{173}$ relativen Primzahl machen, deren größter gemeinschaftlicher Theiler zu $\boldsymbol{E}$ relative Primzahl ist. Also repräsentiren $u_1$, $v_1$, $w_1$ alle möglichen ganzen Systeme, welche, in $\boldsymbol{F}$ statt der Variabeln gesetzt, $\boldsymbol{F}$ zu einer zu $\boldsymbol{E}$ relativen Primzahl und positiv machen, und in $\varphi$, $\psi$ statt der Variabeln gesetzt, die Bedingungen (4.) erfüllen. Nachdem so die Natur dieser neuen Systeme gefunden ist, können wir wieder $u$, $v$, $w$ statt $u_1$, $v_1$, $w_1$ schreiben. Dieses giebt
\[
\EISsum \frac{1}{\boldsymbol{F}^{\varepsilon}},
\]
wo sich die Summation über alle ganzen Werthe von $u$, $v$, $w$ erstreckt, die $\boldsymbol{F}$ zu einer zu $\boldsymbol{E}$ relativen Primzahl und positiv machen und den Bedingungen (4.) genügen. Da die $\boldsymbol{H} - 1$ übrigen Termen einer ganz ähnlichen Reduction fähig \Pg{29:27}sind, so ergiebt sich aus (5.) folgendes Resultat:
\[
\EISsum\frac{1}{m^{\varepsilon}}\pdot\EISsum\frac{\varrho^{\mathrm{Ind.}\,m}}{m^{\varepsilon}}\pdot\EISsum\frac{\varrho^{2\,\mathrm{Iud.}\,m}\Sic{174}}{m^{\varepsilon}} \EISeqgt \EISsum\frac{1}{\boldsymbol{F}^{\varepsilon}} + \EISsum\frac{1}{\boldsymbol{F}'^{\varepsilon}} + \EISsum\frac{1}{\boldsymbol{F}''^{\varepsilon}} + \;\mathrm{etc.},
\tag*{(12.)}
\]
wo statt $\left[\frac{m}{p_1}\right]$ der gleichbedeutende Ausdruck $\varrho^{\mathrm{Ind.}\,m}$ geschrieben, und wo es ganz gleichgültig ist, auf welche primitive Wurzel man $\mathrm{Ind.}\,m$ bezieht, da die Annahme einer andern höchstens eine Vertauschung der zweiten und dritten Reihe links in (12.) zur Folge haben kann, also den Werth ihres Productes nicht ändert. Die drei Summationen links erstrecken sich über alle positiven ganzen Zahlen $m$, welche mit $\boldsymbol{E}$ keinen gemeinschaftlichen Theiler haben; während rechts in jeder der $\boldsymbol{H}$ Formen $\boldsymbol{F}$ u. s. w. die Variabeln alle ganzen Werthe durchlaufen, welche den Werth der entsprechenden Form positiv und zu einer zu $\boldsymbol{E}$ relativen Primzahl machen, und welche den jeder Form entsprechenden Bedingungen (4.) genügen.

Die Formel (12.) wird jetzt dazu dienen, die Anzahl der Classen zu bestimmen. Um diesen Zweck zu erreichen, bedienen wir uns der von \emph{Dirichlet} eingeführten, sehr expeditiven und ungemein fruchtbaren Grenzbetrachtungen. Man setze $1 + \varepsilon$ an die Stelle von $\varepsilon$ und multiplicire beide Seiten der Formel mit $\varepsilon$. Für alle Werthe von $\varepsilon > 0$ wird, je nach den beiden Fällen, die zu unterscheiden sind, die Gleichheit oder Ungleichheit unverändert bleiben. Kann man nun zeigen, daß jede der beiden Seiten der so umgewandelten Formel eine vollkommen \emph{stetige} Function von $\varepsilon$ ist, die auch für $\varepsilon = 0$ ihre Stetigkeit nicht verliert, so folgt, daß auch für $\varepsilon = 0$ die Gleichheit oder Ungleichheit besteht, und daß im zweiten Falle wenigstens das Zeichen $>$ nicht in $<$, sondern höchstens in $=$ übergehen kann. Die Function $\varepsilon\EISsum\frac{1}{m^{1+\varepsilon}}$ ist stetig für alle abnehmenden positiven Werthe von $\varepsilon$ bis $\varepsilon = 0$ \emph{inclusive}, und nimmt für $\varepsilon = 0$ einen vollkommen bestimmten endlichen Werth an, vorausgesetzt, daß man die Werthe von $m$ in ihrer natürlichen Reihenfolge, d. h. nach ihrer Größe geordnet, auf einander folgen lasse. Unter derselben Voraussetzung sind die Reihen $\EISsum\frac{\varrho^{\mathrm{Ind.}\,m}}{m^{1+\varepsilon}}$ und $\EISsum\frac{\varrho^{2\,\mathrm{Ind.}\,m}}{m^{1+\varepsilon}}$ sogar bis $\varepsilon = -1$ (exclusive) stetig und nehmen für $\varepsilon = 0$ ebenfalls endliche Werthe an. Endlich sind die Functionen
\[
\varepsilon\EISsum\frac{1}{\boldsymbol{F}^{1+\varepsilon}}, \qquad \varepsilon\EISsum\frac{1}{\boldsymbol{F}'^{1+\varepsilon}}, \quad \mathrm{u.\ s.\ w.}
\]
bis $\varepsilon = 0$ \emph{inclusive} stetig und werden für $\varepsilon = 0$ endlich und alle \emph{einander} \Pg{29:28}\emph{gleich,} so daß ihre Summe für $\varepsilon = 0$ zu einem Product aus $\boldsymbol{H}$ und einem endlichen Ausdrucke wird. Es folgt hieraus weiter, mit Evidenz, daß die Anzahl der Formen in (1.) nicht unendlich groß sein kann: denn wäre dies möglich, so würde man, während $\boldsymbol{H}$ eine beliebig große ganze Zahl vorstellt, aus der Formel für $\varepsilon = 0$ eine Formel von folgender Gestalt herleiten können:
\[ \boldsymbol{L} \geqq \boldsymbol{H}\pdot\boldsymbol{L}', \]
während $\boldsymbol{L}$ und $\boldsymbol{L}'$ vollkommen bestimmte endliche positive Werthe sind. Eine solche Formel enthält aber offenbar einen Widerspruch, da von vorn herein $\boldsymbol{H} > \dfrac{\boldsymbol{L}}{\boldsymbol{L}'}$ angenommen werden konnte.

\emph{„Die Anzahl der Classen, in welche sich alle associirten Formen eintheilen lassen, ist also immer endlich.”}

Diese Art zu schließen ist derjenigen ganz ähnlich, durch welche \emph{Dirichlet} bewiesen hat, daß für die quadratischen Formen alle \emph{möglichen} Genera wirklich existiren.

\par\Needspace{10\baselineskip}%
\Sub{Ausdruck der Anzahl der Classen durch das Product zweier conjugirten unendlichen Reihen.}

\Keep\Sec{§.~11.}{§ 11}

I. Um die am Schlusse des vorigen Paragraphen angedeuteten Untersuchungen auszuführen, ist zu erforschen, was jede der oben erwähnten Functionen wird, wenn man $\varepsilon$ gegen seine Grenze Null convergiren läßt. Die beiden Reihen $\EISsum \dfrac{\varrho^{\mathrm{Ind.}\,m}}{m^{1+\varepsilon}}$ und $\EISsum \dfrac{\varrho^{2\,\mathrm{Ind.}\,m}}{m^{1+\varepsilon}}$ machen keine Schwierigkeit, denn sie verwandeln sich geradezu in diejenigen Reihen, welche man aus ihnen erhält, wenn man $\varepsilon = 0$ setzt, also in die Reihen
\[ \tag*{(13.)} \frac{\varrho^{\mathrm{Ind.}\,m}}{m}\Sic{175} \quad \mathrm{und} \quad \EISsum \frac{\varrho^{2\,\mathrm{Ind.}\,m}}{m}. \]
(Vergl. \emph{Dirichlet} „Recherches sur diverses applications de l'analyse infinitésimale etc.” im 19ten Bande dieses Journals Seite 330.)

Um den Werth der Function $\varepsilon \EISsum \dfrac{1}{m^{1+\varepsilon}}$ für $\varepsilon = 0$ zu finden, bemerke man, daß alle Werthe von $m$ in eine endliche Anzahl von Gruppen getheilt werden können, deren allgemeine Glieder die Form
\[ m'\boldsymbol{E} + \alpha = \boldsymbol{E}m_1 \]
haben, wo $m'$ alle positiven ganzen Zahlen und $\alpha$ eine bestimmte ganze Zahl \Pg{29:29}$< \boldsymbol{E}$ vorstellt, so daß $m_1$ das allgemeine Glied einer arithmetischen Reihe mit der Differenz 1 wird. Bezeichnet man durch $f_1$, $f_2$, \EISdots{4} alle in $\boldsymbol{E}$ aufgehenden Primzahlen, so wird die Anzahl dieser Gruppen durch
\[ \boldsymbol{E}\left(1-\frac{1}{f_1}\right)\left(1-\frac{1}{f_2}\right)\EISdots{4} = \boldsymbol{E}\EISprod\left(1-\frac{1}{f}\right) \]
ausgedrückt; denn $\alpha$ erhält nach und nach alle Werthe, die $< \boldsymbol{E}$ und zu $\boldsymbol{E}$ relative Primzahlen sind. Hiernach zerfällt die Summe $\varepsilon\EISsum\frac{1}{m^{1+\varepsilon}}$ in eben so viele Partialsummen von der Form
\[ \frac{1}{\boldsymbol{E}^{1+\varepsilon}}\pdot\varepsilon\EISsum\frac{1}{m_1^{1+\varepsilon}}, \]
und da $\frac{1}{\boldsymbol{E}^{1+\varepsilon}}$ für $\varepsilon = 0$ in $\frac{1}{\boldsymbol{E}}$ übergeht, so ist nur noch zu untersuchen, was $\varepsilon\EISsum\frac{1}{m_1^{1+\varepsilon}}$ wird. Dies geschieht nach dem von \emph{Dirichlet} aufgestellten Satze (R. s. d. a. etc. Seite 327). Die Anzahl der Werthe von $m_1$, welche $< \boldsymbol{K}$ sind, wenn $\boldsymbol{K}$ eine beliebig hohe positive Grenze bezeichnet, liegt immer zwischen $\boldsymbol{K}$ und $\boldsymbol{K}+1$; also ist das Verhältniß dieser Anzahl zu $\boldsymbol{K}$, wenn $\boldsymbol{K} = \infty$ wird, $=1$; mithin ist auch nach dem \emph{Dirichlet}schen Satze der Werth der Partialsumme $= \frac{1}{\boldsymbol{E}}\pdot 1 = \frac{1}{\boldsymbol{E}}$ für $\varepsilon = 0$; folglich ist der Werth der ganzen Summe für $\varepsilon = 0$,
\[ \tag*{(14.)} = \EISprod\left(1-\frac{1}{f}\right), \]
nämlich gleich einem endlichen Producte, in welchem sich die Multiplication über alle reellen Primfactoren $f$ von $\boldsymbol{E} = \frac{2(pp_1 - pp_2)}{\varrho - \varrho^2}$ erstreckt.

II. \emph{Aufgabe}. „Alle Systeme von Werthen der Variabeln zu finden, welche eine associirte Form zu einer zu $\boldsymbol{E}$ relativen Primzahl machen.”

Gehen wir zuerst von einer allgemeineren Voraussetzung aus, und nehmen an, daß $\boldsymbol{G}$ eine beliebige ternäre cubische Form mit ganzen Coëfficienten sei. Da congruente Werthe der Variabeln (mod. $\boldsymbol{E}$) der Form $\boldsymbol{G}$ selbst congruente Werthe geben, so werden sich offenbar alle Systeme von Werthen der Variabeln $u$, $v$, $w$, welche $\boldsymbol{G}$ zu einer zu $\boldsymbol{E}$ relativen Primzahl machen, durch eine endliche Anzahl von Congruenzen von der Form
\[ u \equiv u_0, \quad v \equiv v_0, \quad w \equiv w_0 \;(\mathrm{mod.}\,\boldsymbol{E}) \]
darstellen lassen, während $u_0$, $v_0$, $w_0$ aus irgend einem bestimmten Restensysteme (mod. $\boldsymbol{E}$) genommen sind und ebenfalls der Bedingung genügen. Wir nennen je zwei Systeme \emph{congruent} oder \emph{incongruent}, je nachdem sie in \Pg{29:30}einer und derselben, oder in verschiedenen dieser Formeln enthalten sind. Ich behaupte jetzt, daß, wenn die Form $\boldsymbol{G}'$ in $\boldsymbol{G}$ durch eine Substitution
\[
\left\{\begin{array}{l}
\alpha u + \alpha'v + \alpha''w = u', \\
\beta u + \beta'v + \beta''w = v', \\
\gamma u + \gamma'v + \gamma''w = w'
\end{array}\right. \tag*{(15.)}
\]
übergeht, deren Coëfficienten ganz sind, und deren Determinante $\varDelta$ zu $\boldsymbol{E}$ relative Primzahl ist, die Anzahl der der Bedingung genügenden incongruenten Systeme für $\boldsymbol{G}'$ genau eben so groß sein wird, wie für $\boldsymbol{G}$. In der That: betrachtet man die eben geschriebenen Gleichungen (15.) als Congruenzen (mod. $\boldsymbol{E}$), und löset sie durch Elimination nach $u$, $v$, $w$ auf, so erhält man ein System Congruenzen von der Form
\[
\left\{\begin{array}{l}
\varDelta u \equiv \alpha_1u' + \alpha'_1v' + \alpha''_1w' \;(\mathrm{mod.}\,\boldsymbol{E}), \\
\varDelta v \equiv \beta_1u' + \beta'_1v' + \beta''_1w' \;(\mathrm{mod.}\,\boldsymbol{E}), \\
\varDelta w \equiv \gamma_1u' + \gamma'_1v' + \gamma''_1w' \;(\mathrm{mod.}\,\boldsymbol{E});
\end{array}\right. \tag*{(16.)}
\]
und da $\varDelta$ zu $\boldsymbol{E}$ relative Primzahl ist, so sieht man aus (16.), daß jedem Systeme $u'$, $v'$, $w'$ ein, und nur ein vollkommen bestimmtes System $u$, $v$, $w$ entspricht; und aus (15.) sieht man, daß jedem System $u$, $v$, $w$ ein vollkommen bestimmtes System $u'$, $v'$, $w'$ entspricht. Andrerseits hat man, wenn man die Variabeln von $\boldsymbol{G}$ und $\boldsymbol{G}'$ durch (15.) oder durch (16.) verknüpft sich vorstellt, in allen Fällen $\boldsymbol{G} \equiv \boldsymbol{G}'$ (mod. $\boldsymbol{E}$): folglich entspricht jedem Systeme $u$, $v$, $w$, welches $\boldsymbol{G}$ zu einer zu $\boldsymbol{E}$ relativen Primzahl macht, auch ein solches $u'$, $v'$, $w'$, welches $\boldsymbol{G}'$ zu einer zu $\boldsymbol{E}$ relativen Primzahl macht; und umgekehrt: jedem Systeme $u'$, $v'$, $w'$, welches $\boldsymbol{G}'$ zu einer zu $\boldsymbol{E}$ relativen Primzahl macht, entspricht ein solches $u$, $v$, $w$, welches $\boldsymbol{G}$ zu einer zu $\boldsymbol{E}$ relativen Primzahl macht; immer abgesehn von Vielfachen des Moduls: folglich ist die Anzahl der incongruenten Systeme von Variabeln, welche $\boldsymbol{G}'$ zu einer zu $\boldsymbol{E}$ relativen Primzahl machen, gleich der Anzahl der incongruenten Systeme, welche $\boldsymbol{G}$ zu einer zu $\boldsymbol{E}$ relativen Primzahl machen.

Nach §.~7. und §.~6. kann man jede associirte Form in eine aequivalente transformiren, deren erster Coëfficient zu $\boldsymbol{E}$ relative Primzahl ist; und nach dem Vorigen wird die Anzahl der incongruenten Systeme, welche die neue Form zu einer zu $\boldsymbol{E}$ relativen Primzahl machen, dieselbe sein, wie für die alte Form; denn die Determinante des Transformationssystems ist hier $= 1$, also gewiß relative Primzahl zu $\boldsymbol{E}$. Es sei also $\boldsymbol{F}$ eine associirte Form, deren erster Coëfficient $a$ zu $\boldsymbol{E}$ relative Primzahl ist, so ist es offenbar nöthig und hinreichend für unsere Bedingung, daß $a^2\boldsymbol{F}$ zu $\boldsymbol{E}$ relative Primzahl sei. Zerlegt \Pg{29:31}man $a^2\boldsymbol{F}$ auf die häufig in dieser Abhandlung vorkommende Weise, so sieht man aus §.~5., daß $a^2\boldsymbol{F}$ aus der einfachen Grundform
\[ u^3 + pp_1(v + w\varrho)^3 + pp_2(v + w\varrho^2)^3 - 3pu(v + w\varrho)(v + w\varrho^2) = \varPhi \]
durch eine Substitution gefunden werden kann, deren Determinante $= a^2$, also zu $\boldsymbol{E}$ relative Primzahl ist. Wir können also wieder den vorhin bewiesenen Satz anwenden und sehen nun, daß Alles jetzt darauf ankommt, die Anzahl incongruenter Systeme $u$, $v$, $w$ zu finden, für welche $\varPhi$ zu $\boldsymbol{E}$ relative Primzahl wird. Es sei
\[ \boldsymbol{E} = f_1^{n_1} f_2^{n_2} f_3^{n_3} \EISdots{4} \]
Bestimmen wir einzeln die Anzahl von Systemen $(\mathrm{mod.}\,f_1^{n_1})$, $(\mathrm{mod.}\,f_2^{n_2})$ etc, für welche $\varPhi$ resp. zu $f_1^{n_1}$, $f_2^{n_2}$ etc. relative Primzahl ist. Das Product aller dieser einzelnen Anzahlen wird die gesuchte Anzahl geben; denn jede Combination der nach jenen einzelnen Moduln gefundenen Systeme liefert ein System nach dem Modul $\boldsymbol{E}$. Um aber alle nach dem Modul $f^n$ incongruenten Systeme zu finden, für welche $\varPhi$ zu $f^n$ relative Primzahl wird, hat man nur aus allen möglichen $f^{3n}$ nach $(\mathrm{mod.}\,f^n)$ incongruenten Systemen diejenigen auszuscheiden, für welche $\varPhi \equiv 0 \;(\mathrm{mod.}\,f)$ wird. Es seien $\mu$ Systeme vorhanden, deren Variabeln in der Reihe
\[ 0,\ 1,\ 2,\ 3,\ \EISdots{4}\, f - 1 \]
liegen und welche dieser letzteren Congruenz genügen. Aus jedem derselben kann man offenbar durch Hinzufügung von Vielfachen von $f$ $f^{3(n-1)}$ Systeme ableiten, welche in der Reihe
\[ 0,\ 1,\ 2,\ 3,\ \EISdots{4}\, f^n - 1 \]
liegen; folglich giebt es nach dem Modul $f^n$ überhaupt $\mu\pdot f^{3(n-1)}$ Systeme, für welche $\varPhi \equiv 0 \;(\mathrm{mod.}\,f)$ wird, und mithin giebt die Differenz $f^{3n} - \mu f^{3(n-1)} = f^{3n}\left(1 - \frac{\mu}{f^3}\right)$ die Anzahl aller nach dem Modul $f^n$ incongruenten Systeme, für welche $\varPhi$ zu $f^n$ relative Primzahl ist. Überhaupt ist also die gesuchte Anzahl
\[ = f_1^{3n_1}\left(1 - \frac{\mu_1}{f_1^3}\right) f_2^{3n_2}\left(1 - \frac{\mu_2}{f_2^3}\right)\EISdots{4} = \boldsymbol{E}^3\left(1 - \frac{\mu_1}{f_1^3}\right)\left(1 - \frac{\mu_2}{f_2^3}\right)\EISdots{4}, \]
wo $\mu_1$, $\mu_2$, \EISdots{4} resp. die Anzahlen der nicht congruenten Lösungen von $\varPhi \equiv 0 \;(\mathrm{mod.}\,f)$, $\varPhi \equiv 0 \;(\mathrm{mod.}\,f_1\Sic{176})$ u. s. w. bezeichnen. Es handelt sich jetzt darum, für jeden Primfactor $f$ von $\boldsymbol{E}$ das zugehörige $\mu$ zu finden.

Für $f = 2$ hat man $(v + w\varrho)^3 \equiv v^3 + v^2w\varrho + vw^2\varrho^2 + w^3 \equiv v + w + vw(\varrho + \varrho^2) \equiv v + w + vw \;(\mathrm{mod.}\,2)$; eben so $(v + w\varrho^2)^3 \equiv v + w + vw \;(\mathrm{mod.}\,2.)$; ferner $u^3 \equiv u$, $(v + w\varrho)(v + w\varrho^2) \equiv v + w + vw$, und $p \equiv 1$, $-3p \equiv 1 \;(\mathrm{mod.}\,2)$; also ergiebt sich $\varPhi \equiv u + (p_1 + p_2 + u)(v + w + vw) \;(\mathrm{mod.}\,2)$. \Pg{29:32}Es kommt also darauf an, alle Systeme $u$, $v$, $w$ aus der Reihe 0, 1 zu finden, für welche der zuletzt geschriebene Ausdruck gerade wird. Ist nun erstens $p_1 + p_2$, oder, was dasselbe besagt, $p_1 - p_2$ \emph{gerade,} so hat man bloß $u(1 + v + w + vw) = u(1 + v)(1 + w) \equiv 0 \;(\mathrm{mod.}\,2)$ zu machen. Setzt man $u = 0$, so können $v$ und $w$ jeden Werth haben; und setzt man $u = 1$, so kann man für $v$, $w$ resp. 0, 1; 1, 0; 1, 1 nehmen: also erhält man im Ganzen \emph{sieben} Systeme, die der Bedingung genügen. Ist zweitens $p_1 \pm p_2$ \emph{ungerade,} so wird der Ausdruck $u + (p_1 + p_2 + u)(v + w + vw)$ immer ungerade, wenn man $u = 1$ setzt; und für $u = 0$ hat man $v + w + vw$ gerade zu machen, welches $v = 0$, $w = 0$ erfordert; mithin existirt in diesem zweiten Falle nur \emph{ein einziges} System $u = 0$, $v = 0$, $w = 0$, welches $\varPhi \equiv 0 \;(\mathrm{mod.}\,2)$ macht. Also hat man $\mu = 7$ oder $\mu = 1$, je nachdem $p_1 - p_2$ gerade oder ungerade ist.

Für $f = 3$ hat man $pp_1 \equiv -1 \equiv pp_2 \;(\mathrm{mod.}\,3)$, $u^3 \equiv u$, $(v + w\varrho)^3 \equiv v^3 + w^3 \equiv v + w \;(\mathrm{mod.}\,3)$; eben so $(v + w\varrho^2)^3 \equiv v + w$: also ist $\varPhi \equiv u + v + w$ $(\mathrm{mod.}\,3)$ und folglich giebt es zu jedem Werthe von $v$ und $w$ aus 0, 1, 2 einen, und nur einen für $u$, welcher $\varPhi \equiv 0 \;(\mathrm{mod.}\,3)$ macht. Also ist $\mu = 9$.

Für $f = p$ hat man offenbar $\varPhi \equiv u^3 \;(\mathrm{mod.}\,p)$; also muß man nothwendig $u = 0$ setzen, und $v$ und $w$ können dann beliebige Werthe aus $0, 1, 2, \EISdots{4}\, p - 1$ bekommen. Dies giebt $\mu = p^2$.

Andere, von 2, 3 und $p$ verschiedene Primfactoren $f$ von $\boldsymbol{E}$, welche also Theiler von $\frac{p_1 - p_2}{\varrho - \varrho^2}$, d. h. Theiler des Coëfficienten von $\varrho$ in $p_1$ sind, kommen entweder gar nicht, oder nur in geringer Anzahl vor, wenn $p$ nicht eine sehr beträchtliche Größe hat. Wirft man z. B. den Blick auf die kleine Tabelle am Ende des §.~3., so sieht man, daß für alle Werthe von $p$, unter Hundert, der Coëfficient von $\varrho$ in $p_1$ keinen einzigen von 2 und 3 verschiedenen Theiler hat. Ich behaupte jetzt, daß alle diese Theiler, wenn sie vorkommen, zu $p$ \emph{cubische Reste} sind. Denn da für jeden dieser Theiler $f$, $p_1 \equiv p_2 \;(\mathrm{mod.}\,f)$ ist, so folgt, wenn man auf beiden Seiten mit $p_1^2$ multiplicirt, $p_1^3 \equiv pp_1 \;(\mathrm{mod.}\,f)$, folglich, wenn $f \equiv 2 \;(\mathrm{mod.}\,3)$ ist, $\left[\frac{pp_1}{f}\right] = 1$, und wenn $f \equiv 1 \;(\mathrm{mod.}\,3)$, $\delta$ ein complexer Primfactor von $f$ ist, $\left[\frac{pp_1}{\delta}\right] = 1$. In beiden Fällen hat man also nach dem cubischen Reciprocitätsgesetze (Vergl. Band 27. Seite 305 und 307 dieses Journals) $\left[\frac{f}{p_1}\right] = 1$, mithin ist $f$ cubischer Rest zu $p$ und folglich nach \Pg{29:33}§.~3. ein Theiler von $\varPhi$. Dieser schon an und für sich zierliche Satz vereinfacht die spätern Resultate bedeutend. Da also $pp_1 \equiv p_1^3$ und eben so $pp_2 \equiv p_2^3 \;(\mathrm{mod.}\,f)$ ist, so folgt
\[ \varPhi \equiv u^3 + (p_1(v + w\varrho))^3 + (p_2(v + w\varrho^2))^3 - 3u(p_1(v + w\varrho))(p_2(v + w\varrho^2)). \]
Letzterer Ausdruck läßt sich aber in das Product folgender drei rationalen Factoren zerlegen:
\begin{gather*}
u + p_1 \pdot (v + w\varrho) + p_2 \pdot (v + w\varrho^2),\\
u + p_1\varrho\,(v + w\varrho) + p_2\varrho^2(v + w\varrho^2),\\
u + p_1\varrho^2(v + w\varrho) + p_2\varrho\,(v + w\varrho^2).
\end{gather*}
Jeder dieser drei Factoren $\equiv 0 \;(\mathrm{mod.}\,f)$ gesetzt, giebt zu jedem $v$ und $w$ ein ganz bestimmtes $u$, also $f^2$ Systeme $u, v, w$; folglich giebt es $3f^2$ Systeme, welche irgend einen der drei Factoren durch $f$ theilbar machen. Unter diesen $3f^2$ Systemen kommen aber diejenigen doppelt vor, welche zugleich zwei der drei Factoren $\equiv 0 \;(\mathrm{mod.}\,f)$, aber nicht alle drei durch $f$ theilbar machen; und dasjenige $u = 0$, $v = 0$, $w = 0$, welches alle drei durch $f$ theilbar macht, kommt sogar dreimal vor. Nun ist leicht zu sehen, daß je zwei der obigen drei Factoren, zu gleicher Zeit $\equiv 0 \;(\mathrm{mod.}\,f)$ gesetzt, für jedes gegebene $u$ ein ganz bestimmtes $v$ und $w$, also $f$ Systeme geben, so daß es also $3f - 3$ Systeme giebt, welche irgend zwei, aber nicht alle drei Factoren durch $f$ theilbar machen: denn daß es nur ein System $u, v, w$ giebt, welches alle drei durch $f$ theilbar macht, folgt unmittelbar daraus, daß die Determinante desjenigen linearen Systems, welches die drei Factoren in $u, v, w$ ausdrückt, $= -9p$ also zu $f$ relative Primzahl ist. Man zieht hieraus $\mu = 3f^2 - (3f - 3) - 2 = 3f^2 - 3f + 1$, und dieser Werth von $\mu$ in $1 - \frac{\mu}{f^3}$ gesetzt, giebt
\[ \frac{f^3 - 3f^2 + 3f - 1}{f^3} = \left(1 - \frac{1}{f}\right)^3. \]
Nun ist immer $\left[\frac{f}{p_1}\right] = 1$, also kann man diese Formel auch so schreiben:
\[ \left(1 - \frac{1}{f}\right)\left(1 - \left[\frac{f}{p_1}\right]\frac{1}{f}\right)\left(1 - \left[\frac{f}{p_1}\right]^2\frac{1}{f}\right). \]
Die entsprechenden Werthe für $f = 2, 3, p$ sind dagegen resp.
\[ 1 - \frac{7}{8} = \frac{1}{8} \;\;\mathrm{oder}\;\; 1 - \frac{1}{8} = \frac{7}{8};\quad 1 - \frac{9}{27} = 1 - \frac{1}{3};\quad 1 - \frac{p^2}{p^3} = 1 - \frac{1}{p}. \]
Mit Hülfe dieser Werthe erhält man für die Anzahl der incongruenten Systeme, welche $\varPhi$, also auch derer, welche die ursprüngliche associirte Form zu einer zu $\boldsymbol{E}$ relativen Primzahl machen, durch die Formel
\Pg{29:34}%
\[ \boldsymbol{E}^3\,\frac{\EISprod\left(1-\frac{1}{f}\right)\EISprod\left(1-\left[\frac{f}{p_1}\right]\frac{1}{f}\right)\EISprod\left(1-\left[\frac{f}{p_1}\right]^2\frac{1}{f}\right)}{\left(1-\left[\frac{3}{p_1}\right]\frac{1}{3}\right)\left(1-\left[\frac{3}{p_1}\right]^2\frac{1}{3}\right)} \tag*{(17.)} \]
ausgedrückt; wo sich die Multiplication über alle Primfactoren $f$ von $\boldsymbol{E}$, $f = 2, 3$ und $p$ nicht ausgeschlossen, erstreckt, und wo das Symbol $\left[\frac{f}{p_1}\right]$, wie bisher, den Rest von $f^{\frac{1}{3}(p-1)}\;(\mathrm{mod.}\,p_1)$ bezeichnet; also die \emph{Null}, wenn $f$ mit $p$ zusammenfällt. Die Richtigkeit dieser Formel erhellet nach dem Vorigen sogleich, wenn man bedenkt, daß für $f = 2$ der Fall $\mu = 1$ gar nicht vorkommen kann, so oft 2 ein Theiler von $p_1 - p_2$, also auch 2 ein Theiler von $p_1 + p_2$ ist; denn dann ist $1 - \frac{\mu}{8} = \frac{1}{8} = \left(1 - \frac{1}{2}\right)^3 = \left(1 - \frac{1}{2}\right)\left(1 - \left[\frac{2}{p_1}\right]\frac{1}{2}\right)\left(1 - \left[\frac{2}{p_1}\right]^2\frac{1}{2}\right)$, weil für $p_1 - p_2 \equiv 0\;(\mathrm{mod.}\,2)$ immer $\left[\frac{2}{p_1}\right] = 1$ ist; ist hingegen 2 bloß in $\boldsymbol{E}$, aber nicht in $p_1 - p_2$ enthalten, so gilt $\mu = 1$, $1 - \frac{\mu}{8} = 1 - \frac{1}{8} = \left(1 - \frac{1}{2}\right)\left(1 - \varrho\frac{1}{2}\right)\left(1 - \varrho^2\frac{1}{2}\right)$; und in der That ist in diesem zweiten Falle $\left[\frac{2}{p_1}\right] = \varrho$ oder $= \varrho^2$, so daß eine und dieselbe Formel beide Fälle umfaßt: denn wäre in dem zweiten Falle $\left[\frac{2}{p_1}\right] = 1$, so hätte man, wegen $\left[\frac{2}{p_1}\right] = \left[\frac{p_1}{2}\right] \equiv p_1\;(\mathrm{mod.}\,2)$ und wegen $\left[\frac{2}{p_1}\right]^2 = \left[\frac{2}{p_2}\right] = \left[\frac{p_2}{2}\right] \equiv p_2\;(\mathrm{mod.}\,2)$, sowohl $p_1 \equiv 1\;(\mathrm{mod.}\,2)$, als auch $p_2 \equiv 1\;(\mathrm{mod.}\,2)$ also $p_1 - p_2 \equiv 0\;(\mathrm{mod.}\,2)$; gegen die Voraussetzung. Was endlich den Theiler 3 betrifft, so erhellet, daß für ihn im Zähler der obigen Formel die beiden Factoren des Nenners zu viel geschrieben worden sind, also mit denselben dividirt werden muß.

III. Nachdem diese vorbereitende Aufgabe gelöset worden, kommen wir zu der Bestimmung der Functionen
\[ \varepsilon\pdot\EISsum\frac{1}{\boldsymbol{F}^{1+\varepsilon}}, \qquad \varepsilon\EISsum\frac{1}{\boldsymbol{F}'^{1+\varepsilon}}, \ \mathrm{u.\ s.\ w.} \]
für $\varepsilon = 0$. Da die verschiedenen Formen $\boldsymbol{F}$, $\boldsymbol{F}'$, \EISdots{4} in diesen Functionen sich nur durch ihre Coëfficienten von einander unterscheiden, und da in jeder derselben die Variabeln ganz ähnlichen Bedingungen unterworfen sind, wie in der ersten, so werden wir von den eben geschriebenen Functionen nur die erste, als Repräsentant aller übrigen, betrachten. Man wird später sehen, daß das Resultat für diese specielle Form von dem Werthe ihrer Coëfficienten ganz unabhängig ist und nur von der Primzahl $p$ abhängt, welche auf alle $\boldsymbol{H}$ \Pg{29:35}Formen denselben Einfluß hat. Sobald diese Behauptung bewiesen sein wird, läßt sich schließen, daß das gefundene Resultat genau eben so für die andern $\boldsymbol{H} - 1$ Functionen richtig ist, und noch mehr, daß man die Summe aller $\boldsymbol{H}$ Functionen für $\varepsilon = 0$ findet, wenn man das Resultat für eine derselben mit $\boldsymbol{H}$ multiplicirt.

Da die Variabeln der Form $\boldsymbol{F}$ zunächst der Bedingung genügen sollen, daß $\boldsymbol{F}$ zu $\boldsymbol{E}$ relative Primzahl sei, so theilen sie sich in eine Anzahl Systeme von der Form
\[ u = \boldsymbol{E}u_1, \quad v = \boldsymbol{E}v_1, \quad w = \boldsymbol{E}w_1, \tag*{(18.)} \]
wo die neuen Variabeln $u_1$, $v_1$, $w_1$ gebrochene Werthe haben und nach beiden Seiten unbegrenzte arithmetische Reihen durchlaufen, deren Differenz $= 1$ ist; die Anzahl dieser Systeme wird durch (17.) bestimmt. Untersuchen wir jetzt die Partialsummen, in welche hiernach die Summe $\frac{1}{\boldsymbol{F}^{1+\varepsilon}}\Sic{177}$ zerfällt. Jede dieser Partialsummen hat dieselbe Form wie die ursprüngliche Summe, wenn man nur statt $u$, $v$, $w$ die Formeln aus (18.) setzt. Verrichtet man diese Substitution, so folgt aus der Homogeneität der Function $\boldsymbol{F}$, daß man nichts anders erhält als $\boldsymbol{E}^3$, multiplicirt mit demjenigen $\boldsymbol{F}$, welches aus dem ursprünglichen $\boldsymbol{F}$ hervorgeht, wenn man $u_1$, $v_1$, $w_1$ an die Stelle von $u$, $v$, $w$ schreibt. Setzt man andrerseits in die Ungleichheitsbedingungen (4.) $\frac{k}{\boldsymbol{E}}$ statt der noch unbestimmt gelassenen Constante $k$, so bleiben auch diese ganz unverändert; nur daß wegen der linearen Beschaffenheit von $\varphi$ und $\psi$ in diesen letzteren $u_1$, $v_1$, $w_1$ an die Stelle von $u$, $v$, $w$ treten; denn es ist $u_1 = \frac{u}{\boldsymbol{E}}$, $v_1 = \frac{v}{\boldsymbol{E}}$, $w_1 = \frac{w}{\boldsymbol{E}}$. Jede der Partialsummen erhält folglich die Form:
\[ \frac{1}{\boldsymbol{E}^{3(1+\varepsilon)}} \EISsum \frac{1}{\boldsymbol{F}^{1+\varepsilon}}, \]
unter der Bedingung
\[ \left\{\begin{array}{l} 0 \leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\,\mathrm{Log}\,k\varphi + \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,k\psi < \sigma \;\;\mathrm{und} \\ 0 \leqq \;\mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,k\varphi - \mathrm{Log}\,\mathfrak{A}\pdot\mathrm{Log}\,k\psi < \sigma; \end{array}\right. \tag*{19.} \]
wo sowohl in $\boldsymbol{F}$ als in $\varphi$ und $\psi$ die Variabeln nach beiden Seiten unbegrenzte arithmetische Reihen mit der Differenz 1 durchlaufen, und wo $\boldsymbol{F}$ positiv werden muß. Da $\boldsymbol{E}^{3(1+\varepsilon)}$ für $\varepsilon = 0$ in $\boldsymbol{E}^3$ übergeht, so ist jetzt bloß der Werth von
\[ \varepsilon \EISsum \frac{1}{\boldsymbol{F}^{1+\varepsilon}} \tag*{(20.)} \]
zu untersuchen und dieser dann durch $\boldsymbol{E}^3$ zu dividiren.

\leavevmode \Pg{29:36}Um den \emph{Dirichlet}schen Satz anwenden zu können, muß die Anzahl der Werthe der Variabeln bestimmt werden, für welche in der Summe (20.) $\boldsymbol{F}$ unter der Grenze $\boldsymbol{K}$ liegt, oder vielmehr der Werth des Verhältnisses dieser Anzahl zu $\boldsymbol{K}$, wenn $\boldsymbol{K}$ ins Unendliche wächst. Es sei der Kürze wegen $\boldsymbol{K} = \frac{1}{\zeta^3}$, $k = \zeta$ und $\zeta$ unendlich klein. Es ist also zu bestimmen, wie viele Werthe der vorhin definirten Variabeln es gebe, für welche $\boldsymbol{F} \leqq \frac{1}{\zeta^3}$, d. h. $\zeta^3 \boldsymbol{F} \leqq 1$ und $\boldsymbol{F}$ positiv ist; und für welche die Bedingungen (19.) erfüllt werden, wenn man dort $\zeta$ an die Stelle von $k$ setzt. Da aber $\zeta^3 \boldsymbol{F}$ nichts anders ist als $\boldsymbol{F}$, wenn man die Variabeln mit $\zeta$ multiplicirt, und da eben so $\zeta\varphi$ und $\zeta\psi$ aus $\varphi$ und $\psi$ entstehen, so ist die Anzahl der Werthe solcher Variabeln zu suchen, welche unbegrenzte arithmetische Reihen mit der Differenz $\zeta$ durchlaufen, und welche den Bedingungen
\[ \tag*{(21.)} 0 < \varphi\psi\chi \leqq a^2, \]
\[ \tag*{(22.)} \left\{\begin{array}{l} 0 \leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\,\mathrm{Log}\,\varphi + \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,\psi < \sigma, \\ 0 \leqq \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,\varphi - \mathrm{Log}\,\mathfrak{A}\pdot\mathrm{Log}\,\psi < \sigma \end{array}\right. \]
genügen; wo $a$ den ersten Coëfficienten von $\boldsymbol{F}$ bezeichnet und $a^2 \boldsymbol{F} = \varphi\psi\chi$ ist. Diese Anzahl, durch $k\Sic{178}$ dividirt oder mit $\zeta^3$ multiplicirt, ist offenbar nichts anders als der Werth des folgenden Tripel-Integrals:
\[ \tag*{(23.)} \int\!\!\int\!\!\int \partial u\, \partial v\, \partial w = \boldsymbol{A}, \]
welches sich über alle stetigen Werthe von $u, v, w$ erstreckt, die den Bedingungen (21.) und (22.) genügen. In der That: betrachtet man die Bedingungen, welchen die Variabeln des eben geschriebenen Integrals unterworfen sind, so sieht man, daß dasselbe, wenn $u, v, w$ auf rechtwinklige Coordinaten-Axen bezogen werden, einen nach allen Seiten völlig begrenzten Körper ausdrückt. Es werde für einen Augenblick $\zeta$ noch als \emph{endlich} angesehen, wenn auch als sehr klein; und es sei das Product aus $\zeta^3$ und der oft erwähnten Anzahl $= \boldsymbol{B}$; $n$ sei diejenige endliche ganze Zahl, welche ausdrückt, wie oft die Oberfläche des Körpers, dessen Inhalt $= \boldsymbol{A}$ ist, höchstens von einer geraden Linie geschnitten werden kann. Man stelle sich den unendlichen Raum durch Parallel-Ebenen mit den drei Coordinaten-Ebenen, jede von der andern in dem Abstande $= \zeta$ gezogen, in lauter kleine Würfelchen $= \zeta^3$ zerlegt vor; zu jedem Würfeleckpuncte betrachte man \emph{einen} der 8 um ihn herumliegenden Würfelchen nach einem bestimmten Princip als zu dem Eckpuncte \emph{gehörig}, z. B. denjenigen, welcher nach \emph{oben}, nach \emph{rechts} und nach \Pg{29:37}\emph{vorn} liegt. Der Complex aller Würfelchen, welche zu den sämmtlichen, innerhalb oder auf der Oberfläche des Körpers $\boldsymbol{A}$ liegenden Eckpuncten gehören, wird einen Körper bilden, dessen Inhalt $= \boldsymbol{B}$ ist. Die Oberfläche dieses neuen Körpers $\boldsymbol{B}$, welche sehr complicirt aber geradflächig sein wird, kann die des Körpers $\boldsymbol{A}$ mannigfaltig durchschneiden und bald außerhalb bald innerhalb derselben liegen. Fassen wir eine der drei Coordinaten-Ebenen ins Auge, welche in lauter kleine Quadrate $\zeta^2$ zerschnitten sein wird, und auf welcher sich nach beiden Seiten über jedem dieser kleinen Quadrate ein viereckiges Prisma erhebt. Jedes dieser kleinen Prismen wird die Oberfläche des Körpers $\boldsymbol{A}$ (höchstens $n$mal) durchbrechen und aus derselben kleine Stückchen herausschneiden, die wir durch $\omega$ bezeichnen; eben so wird jedes dieser Prismen aus der Oberfläche des Körpers $\boldsymbol{B}$ Würfelwände $\zeta^2$ herausschneiden. Dasjenige Stück eines solchen Prisma $k$, welches zu $\boldsymbol{A}$ gehört, sei $a$, das zu $\boldsymbol{B}$ gehörende $b$. Rückt man in einem der Prismen $k$ hinauf oder hinunter, bis man für ein bestimmtes $\omega$ zum \emph{ersten} Male zu einer Würfelwand gelangt, die ganz außerhalb $\omega$ fällt, so wird diese entweder mit der $b$ beschließenden Würfelwand identisch sein, oder unmittelbar auf dieselbe folgen; das von diesen neuen Würfelwänden begrenzte Stück $c$ des Prisma wird also höchstens um $2\zeta^3$ größer sein als $b$. Nimmt man statt der zum ersten Male außerhalb $\omega$ fallenden Würfelwände die zum ersten Male ganz innerhalb $\omega$ fallenden, so wird das dieser Begrenzung entsprechende Stück $d$ des Prisma höchstens um $2\zeta^3$ kleiner sein als $b$; jedenfalls liegen $a$ und $b$ beide zwischen $c$ und $d$, so daß also der absolute Werth der Differenz $a - b$ kleiner sein wird als $c - d$. Das kleine Stück $c - d = e$ enthält den Oberflächentheil $\omega$ ganz in sich und ist gleich dem Producte aus $\zeta$ in eine seiner Seitenwände; aber der höchste und der niedrigste Punct, in welchem diese Seitenwände $\omega$ begrenzen ist von resp. den höchsten und niedrigsten Puncten der Seitenwand selbst um weniger als $\zeta$ entfernt, und da $\omega$ krumm ist, so ist jede Seitenwand von $e$ nothwendig $< \omega + 2\zeta^2$: also ist $e$ selbst $< \zeta\pdot\omega + 2\zeta^3$ und folglich kleiner als ein cylindrischer Körper, dessen Höhe $\zeta$ und dessen Grundfläche $\omega +$ der doppelten Grundfläche des viereckigen Prisma ist. Die Summe aller $e$ innerhalb des Prisma $k$ wird also kleiner sein als ein cylindrischer Körper, dessen Höhe $\zeta$ und dessen Grundfläche gleich ist dem ganzen innerhalb $k$ liegenden Theil der Oberfläche $\boldsymbol{A} +$ dem $2n$fachen Grundschnitt von $k$: um so mehr wird also der absolute Werth der Differenz zwischen allen $a$ und allen $b$ innerhalb des $k$ kleiner sein, als der eben bezeichnete Körper. Dieses Resultat gilt für alle viereckigen Prismen $k$. \Pg{29:38}Summirt man also für alle $k$, so ergiebt sich, daß $\pm(\boldsymbol{A} - \boldsymbol{B})$ kleiner ist als ein cylindrischer Körper, dessen Höhe $\zeta$ und dessen Grundfläche der ganzen krummen Oberfläche $\boldsymbol{O}$ von $\boldsymbol{A}$ gleich ist, vermehrt um die $2n$fache Einfassungsfläche ihres Grundschnitts. Wir nennen nämlich \emph{Einfassung} einer ebenen Curve diejenige Curve, welche der ursprünglichen zunächst liegt, aber ganz außerhalb derselben, und dabei aus lauter ebenen Elementen $= \zeta$ zusammengesetzt ist; den von dieser Einfassung umschlossenen Theil der Ebene aber die \emph{Einfassungsfläche}. Nun läßt sich ganz durch dieselbe Betrachtung, wie oben bei Körpern, zeigen, daß die Differenz zwischen der Einfassungsfläche einer ebenen Curve und der Curve selbst, kleiner ist als ein Rechteck, dessen Höhe $= \zeta$ und dessen Grundlinie $=$ dem Umfange der Curve ist, vermehrt um das $2n$fache Stück eine\Sic{179} Coordinaten-Axe, welches innerhalb der Einfassung liegt. Dieses letztere Stück ist wieder kleiner als das um $2n\zeta$ vermehrte Stück der Coordinaten-Axe, welches innerhalb der Curve selbst liegt. Bezeichnet man also durch $\boldsymbol{O}$, $\boldsymbol{P}$, $q$ und $\lambda$ respective die krumme Oberfläche von $\boldsymbol{A}$, den Inhalt, den Umfang und die Axe des Grundschnitts von $\boldsymbol{A}$, so erhält man
\begin{gather*}
\pm(\boldsymbol{A} - \boldsymbol{B}) < \zeta \boldsymbol{O} + 2n\zeta[\boldsymbol{P} + q\zeta + 2n\zeta(\lambda + 2n\zeta)], \quad \mathrm{d.\ h.} \\
\pm(\boldsymbol{A} - \boldsymbol{B}) < (\boldsymbol{O} + 2n\boldsymbol{P})\pdot\zeta + (2nq + 4n^2\lambda)\pdot\zeta^2 + 8n^3\pdot\zeta^3;
\end{gather*}
und zwar streng richtig für alle \emph{endlichen} Werthe von $\zeta$. Da nun $\boldsymbol{O}$, $\boldsymbol{P}$, $q$, $\lambda$, $n$ ganz bestimmte und von $\zeta$ ganz unabhängige Werthe sind, so kann, für abnehmende Werthe von $\zeta$, $\pm(\boldsymbol{A} - \boldsymbol{B})$ jede Grenze der Kleinheit erreichen; folglich hat man ganz genau $\boldsymbol{B} = \boldsymbol{A}$ für $\zeta$ unendlich klein; was zu beweisen war. Man könnte dem Beweise mit Hülfe einer Figur mehr Entwicklung geben: indessen wird sich Jeder selbst durch Anschauung den Gegenstand klarer machen können, als es durch Worte möglich ist.

Sobald der Werth des Integrals $\boldsymbol{A}$ bestimmt ist, folgt aus dem \emph{Dirichlet}schen Satze (Bd. 19. Seite 327 dieses Journals), daß der Werth von (20.) endlich und ebenfalls $= \boldsymbol{A}$ ist.

IV. Der allgemeine Fundamentalsatz, welcher jeder Transformation von Integralen zum Grunde liegt, ist folgender.

„Wenn in einem Integrale mit dem Elemente
\[ \partial u\; \partial v\; \partial w \EISdots{4} \]
die Variabeln $u$, $v$, $w$, \EISdots{4} durch neue Variabeln $x$, $y$, $z$, \EISdots{4} ersetzt werden, von denen die alten Functionen sind, so muß das eben geschriebene Element durch
\[ \varDelta\pdot\partial x\; \partial y\; \partial z \EISdots{4} \]
\Pg{29:39}ersetzt werden, wo $\varDelta$ die sogenannte \emph{Functionaldeterminante,} nämlich der absolute Werth der Determinante des Systems partieller Differentialquotienten
\[
\left\{\begin{array}{llll}
\frac{\partial u}{\partial x}, & \frac{\partial u}{\partial y}, & \frac{\partial u}{\partial z}, & \EISdots{4} \\[1ex]
\frac{\partial v}{\partial x}, & \frac{\partial v}{\partial y}, & \frac{\partial v}{\partial z}, & \EISdots{4} \\[1ex]
\frac{\partial w}{\partial x}, & \frac{\partial w}{\partial y}, & \frac{\partial w}{\partial z}, & \EISdots{4} \\
\multicolumn{4}{l}{\EISdots{12}}
\end{array}\right\}
\]
ist.” Sind die alten Variabeln in die neuen bloß durch lineare Systeme
\begin{align*}
u &= \alpha x + \alpha' y + \alpha'' z + \EISdots{4}, \\
v &= \beta x + \beta' y + \beta\,'\Sic{180} z + \EISdots{4}, \\
w &= \gamma x + \gamma' y + \gamma'' z + \EISdots{4}, \\
\EISdotline
\end{align*}
ausgedrückt, so ist $\frac{\partial u}{\partial x} = \alpha$, $\frac{\partial u}{\partial y} = \alpha'$, $\frac{\partial u}{\partial z} = \alpha''$, $\frac{\partial v}{\partial x} = \beta$ u. s. w.; folglich ist für eine solche Substitution die Functionaldeterminante nichts anderes als die Determinante des linearen Systems, welches $u, v, w, \EISdots{4}$ in $x, y, z, \EISdots{4}$ ausdrückt, mithin eine Constante, mit der das ganze Integral zu multipliciren ist. Weit häufiger kommt indessen der Fall vor, daß die neuen Variabeln als lineare Verbindungen der alten eingeführt werden. In diesem Falle müßte man also erst die Gleichungen nach den alten Variabeln auflösen und die Determinante des so erhaltenen umgekehrten Systems suchen. Aber da wir \emph{a priori} wissen, daß die Determinante eines umgekehrten Systems gleich ist dem reciproken Werthe der Determinante des ursprünglichen Systems, so läßt sich folgender allgemeine Satz aufstellen, in welchem wir, wie in dem vorigen voraussetzen, daß die Integrale vollkommen bestimmt und von der Anordnung ihrer Elemente unabhängig sind.

„Will man in ein vielfaches Integral mit den Variabeln $u, v, w, \EISdots{4}$ statt dieser lineare Verbindungen derselben $x, y, z, \EISdots{4}$ substituiren, so ist, außer der Einführung der neuen Variabeln selbst, nichts anders zu thun, als $\partial u\;\partial v\;\partial w\;\EISdots{4}$ durch $\partial x\;\partial y\;\partial z\;\EISdots{4}$ zu ersetzen und das neue Integral durch den absoluten Werth der Determinante desjenigen linearen Systems zu dividiren, welches die neuen Variabeln in die alten ausdrückt.”

Es versteht sich von selbst, daß hierbei alle Coëfficienten \emph{reelle} Werthe haben müssen.

\leavevmode \Pg{29:40}Um diesen Satz auf das vorliegende Integral (23.) anzuwenden, führen wir zunächst $\varphi$, $\psi$, $\chi$ an die Stelle von $u$, $v$, $w$ ein. Da die Determinante desjenigen Systems, welches $\varphi$, $\psi$, $\chi$ in $u$, $v$, $w$ ausdrückt, wie schon oft bemerkt, $= -9pa^2$ ist, so erhält man
\[ \boldsymbol{A} = \frac{1}{9pa^2}\iiint \partial\varphi\;\partial\psi\;\partial\chi, \]
während die Ungleichheitsbedingungen dieselben bleiben wie in (21.) und (22.). Da das Product $\varphi\psi\chi$ positiv ist, so lassen sich für $\varphi$, $\psi$, $\chi$ nur die folgenden vier Zeichencombinationen
\[ +,\ +,\ +;\quad +,\ -,\ -;\quad -,\ +,\ -;\quad -,\ -,\ + \]
denken; und da für jede dieser vier Zeichencombinationen das Integral denselben Werth annimmt, so ist es erlaubt, dasselbe mit 4 zu multipliciren und $\varphi$, $\psi$, $\chi$ als positiv zu betrachten. Da ferner aus (21.)
\[ 0 < \chi \leqq \frac{a^2}{\varphi\psi} \]
folgt, und da für $\chi$ gar keine andere Bedingung Statt findet, so können wir die Integration nach $\chi$ ausführen, von $\chi = 0$ bis $\chi = \frac{a^2}{\varphi\psi}$, und erhalten so
\[ \boldsymbol{A} = \frac{4}{9p}\iint\frac{\partial\varphi\,\partial\psi}{\varphi\psi}, \]
unter der Bedingung
\begin{align*}
0 &\leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\log\varphi + \mathrm{Log}\,\mathfrak{B}\pdot\log\psi < \sigma \quad \mathrm{und}\\
0 &\leqq \mathrm{Log}\,\mathfrak{B}\pdot\log\varphi - \mathrm{Log}\,\mathfrak{A}\pdot\log\psi < \sigma,
\end{align*}
wo $\varphi$ und $\psi$ nur positive Werthe bekommen, und wo deshalb $\log\varphi$ und $\log\psi$ an die Stelle von $\mathrm{Log}\,\varphi$ und $\mathrm{Log}\,\psi$ geschrieben worden ist.

Nun werde $\log\varphi = y$, $\log\psi = z$ gesetzt, also $\varphi = e^y$, $\psi = e^z$. Für diese Substitution wird die Functionaldeterminante
\[ \frac{\partial\varphi}{\partial y}\cdot\frac{\partial\psi}{\partial z} - \frac{\partial\psi}{\partial y}\cdot\frac{\partial\varphi}{\partial z} = e^y\pdot e^z = \varphi\psi, \]
also ergiebt sich
\[ \boldsymbol{A} = \frac{4}{9p}\iint\partial y\,\partial z, \]
\begin{align*}
0 &\leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})y + \mathrm{Log}\,\mathfrak{B}\pdot z < \sigma,\\
0 &\leqq \mathrm{Log}\,\mathfrak{B}\pdot y - \mathrm{Log}\,\mathfrak{A}\pdot z < \sigma.
\end{align*}

Führt man endlich die zwischen 0 und $\sigma$ in den eben geschriebenen Ungleichheiten stehenden linearen Ausdrücke von $y$ und $z$ als neue Variabeln $u$ und $v$ ein, und bemerkt, daß die Determinante des dieser Substitution entsprechenden linearen Systems $= -\mathrm{Log}\,\mathfrak{A}\pdot(\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B}) - (\mathrm{Log}\,\mathfrak{B})^2 = -\sigma$ \Pg{29:41}ist, so ergiebt sich
\begin{gather*}
\boldsymbol{A} = \frac{4}{9p\sigma}\int\!\!\int \partial u\, \partial v,\\
0 \leqq u < \sigma, \qquad 0 \leqq v < \sigma;
\end{gather*}
folglich, wenn man die jetzt von einander ganz unabhängigen Integrationen nach $u$ und $v$ ausführt,
\[ \boldsymbol{A} = \frac{4\sigma}{9p}. \]
Dies ist der Werth von $\boldsymbol{A}$. Da derselbe von der Natur der speciellen Partialreihe, und auch von der der Totalreihe, welcher dieselbe ihre Entstehung verdankte, ganz unabhängig ist, so erhält man den Werth der Summe aller am Anfange von III. aufgestellten Functionen, wenn man $\boldsymbol{A}$ mit $\boldsymbol{E}^3$ dividirt und mit der Anzahl der Partialreihen (17.) und mit $\boldsymbol{H}$ multiplicirt, also:
\[ \tag*{(24.)} \frac{4\boldsymbol{H}\sigma}{9p}\cdot\frac{\EISprod\left(1-\frac{1}{f}\right)\EISprod\left(1-\left[\frac{f}{p_1}\right]\frac{1}{f}\right)\EISprod\left(1-\left[\frac{f}{p_1}\right]^2\frac{1}{f}\right)}{\left(1-\left[\frac{3}{p_1}\right]\frac{1}{3}\right)\left(1-\left[\frac{3}{p_1}\right]^2\frac{1}{3}\right)}. \]
Da dieser Ausdruck in der That diejenige Beschaffenheit hat, die am Ende des vorigen Paragraphen vorausgesagt wurde, so bestehen die dortigen Schlüsse in voller Kraft, und folglich muß in den Gleichungen (5.) und (12.) des vorigen Paragraphen statt der beiden Zeichen $\EISeqgt$ bloß das Zeichen $=$ gesetzt werden. Der Ausdruck in (24.) ist also gleich dem Producte der Ausdrücke in (13.) und (14.). Der Ausdruck (14.) hebt sich gegen den entsprechenden Factor in (24.) auf, und nach den Gleichungen (9.) und (10.), welche auch für $\varepsilon = 1$ gelten, ist
\[ \frac{\EISsum\left[\frac{m}{p_1}\right]\frac{1}{m}}{\EISprod\left(1-\left[\frac{f}{p_1}\right]\frac{1}{f}\right)} = \EISprod\frac{1}{1-\left[\frac{f}{p_1}\right]\frac{1}{f}}\EISprod\frac{1}{1-\left[\frac{g}{p_1}\right]\frac{1}{g}}. \]
und eben so, wenn überall $[-]^2$ statt $[-]$ geschrieben wird. Alle $f$ und $g$ zusammengenommen erschöpfen aber die ganze Reihe der positiven Primzahlen ohne Ausnahme: also können nach demselben Princip, welches im vorigen Paragraphen angewandt wurde, die Ausdrücke rechts die einfachere Form
\[ \EISsum\left[\frac{n}{p_1}\right]\frac{1}{n} \quad \mathrm{und} \quad \EISsum\left[\frac{n}{p_1}\right]^2\frac{1}{n} \]
annehmen, wo $n$ alle positiven ganzen Zahlen ohne Ausnahme vorstellt.

Faßt man Alles dieses zusammen, so giebt (13.), (14.) und (24.):
\[ \tag*{(25.)} \boldsymbol{H} = \frac{9p}{4\sigma}\left(1-\left[\frac{3}{p_1}\right]\frac{1}{3}\right)\left(1-\left[\frac{3}{p_1}\right]^2\frac{1}{3}\right)\EISsum\left[\frac{n}{p_1}\right]\frac{1}{n}\cdot\EISsum\left[\frac{n}{p_1}\right]^2\frac{1}{n}. \]
\Pg{29:42}Dies ist der Ausdruck der Anzahl der nicht aequivalenten associirten Formen durch das Product zweier Summen, die einander conjugirt sind und deren Product folglich als die \emph{Norm} jeder von beiden dargestellt werden kann. Man bemerke, daß $9\left(1-\left[\frac{3}{p_1}\right]\frac{1}{3}\right)\left(1-\left[\frac{3}{p_1}\right]^2\frac{1}{3}\right)=(3-1)(3-1)=4$, oder $=(3-\varrho)(3-\varrho^2)=13$ ist, je nachdem der Coëfficient von $\varrho$ in $p_1$ durch 3 theilbar ist, oder nicht. (Vergl. die Abhandlung: „Nachtrag zum cubischen Reciprocitätssatze” Seite 34 im 28ten Bande dieses Journals.)

\Sub{Lehrsatz 8.}

„\emph{Die Anzahl der Classen von associirten Formen ist durch die Gleichung}
\[
\tag*{(26.)} \boldsymbol{H} = \frac{\lambda p}{4\sigma}\EISsum\left[\frac{n}{p_1}\right]\frac{1}{n}\EISsum\left[\frac{n}{p_1}\right]^2\frac{1}{n}
\]
\emph{gegeben, wo $\sigma$ die Norm des Regulators einer Fundamental-Auflösung von $\varPhi = 1$ und $n$ alle positiven ganzen Zahlen vorstellt, und wo $\lambda = 4$ oder $\lambda = 13$ ist, je nachdem der Coëfficient von $\varrho$ in $p_1$ durch} 3 \emph{theilbar ist, oder nicht.}”

V. Ehe wir zu der Summation der beiden Reihen übergehen, durch welche die Anzahl der Classen ausgedrückt wird, müssen wir noch einmal den Blick auf die Gleichung (12.) des vorigen Paragraphen werfen, in welcher $=$ statt $\EISeqgt$ zu setzen ist, und auf eine merkwürdige Folgerung aufmerksam machen, die sich aus jener Gleichung ziehen läßt. Wenn man in der zweiten und dritten der beiden\Sic{181} Summen zur Linken dieser Gleichung an die Stelle von $m$ resp. $m'$ und $m''$ setzt und die Multiplication ausführt, so erhält man die Tripelreihe
\[
\EISsum\frac{\varrho^{\mathrm{Ind.}\,m'+2\,\mathrm{Ind.}\,m''}}{(mm'm'')^{\varepsilon}}\,.
\]
Setzt man
\[
mm'm'' = \boldsymbol{M},
\]
so kommt in dieser Tripelreihe für einen bestimmten Werth von $\boldsymbol{M}$ das Glied $\frac{1}{\boldsymbol{M}^{\varepsilon}}$ gerade so oft vor, als es die Summe
\[
\EISsum\varrho^{\mathrm{Ind.}\,m'+2\,\mathrm{Ind.}\,m''}
\]
anzeigt; wo sich die Summation über alle Werthe von $m'$ und $m''$ erstreckt, die man erhält, wenn man die ganze Zahl $\boldsymbol{M}$, welche zu $\boldsymbol{E}$ relative Primzahl ist, auf alle möglichen Arten in das Product dreier (positiven) Factoren $\boldsymbol{M}=mm'm''$ zerlegt. Gerade so oft muß also auch in der Totalität der Summen rechts in (12.), wenn man dieselben nach der Größe ihres Nenners ordnet, d. h. wenn \Pg{29:43}man in ihnen die Glieder nach der Größe des Nenners auf einander folgen läßt, das Glied $\frac{1}{\boldsymbol{M}^{\varepsilon}}$ erscheinen; und gerade so oft wird also auch die Zahl $\boldsymbol{M}$ durch die Totalität der Formen (1.) eigentlich oder uneigentlich darstellbar sein, wenn man die Variabeln dieser Formen den Ungleichheiten (4.) unterwirft. Dies giebt folgenden merkwürdigen Satz:

\Sub{Lehrsatz 9.}

\emph{„Jede positive ganze Zahl $\boldsymbol{M}$, welche zu $\boldsymbol{E} = \frac{2(pp_1 - pp_2)}{\varrho - \varrho^2}$ relative Primzahl ist, d. h. welche weder durch} 2, \emph{noch durch $p$, noch durch irgend einen der Primfactoren des Coëfficienten von $\varrho$ in $p_1$ theilbar ist, gestattet durch die den Ungleichheiten (4.) unterworfenen nicht aequivalenten associirten Formen immer genau so viele Darstellungen, als die Formel}
\[
\tag*{(27.)} \EISsum \varrho^{\mathrm{Ind.}\,m' + 2\,\mathrm{Ind.}\,m''}
\]
\emph{anzeigt, wenn Ind. sich auf die Primzahl $p$ bezieht und $m m' m''$ alle möglichen Zerfällungen von $\boldsymbol{M}$ in das Product dreier Factoren vorstellt.}

Während also die analoge Anzahl bei den quadratischen Formen durch eine einfache Summe (durch den Überschuß u. s. w.) gegeben ist, erscheint sie hier als Doppelsumme.

\emph{Beispiel}. Es sei $\boldsymbol{M}$ eine Primzahl; dann hat man bloß die drei Zerlegungen $1\pdot 1\pdot \boldsymbol{M}$, $1\pdot \boldsymbol{M}\pdot 1$, $\boldsymbol{M}\pdot 1\pdot 1$, und da $\mathrm{Ind.}\,1 = 0$ ist, so ergiebt sich nach (27.) bloß $\varrho^{2\,\mathrm{Ind.}\,\boldsymbol{M}} + \varrho^{\mathrm{Ind.}\,\boldsymbol{M}} + 1$; also entweder 3 oder 0, je nachdem $\mathrm{Ind.}\,\boldsymbol{M}$ durch 3 theilbar ist, oder nicht. Wenn also $\boldsymbol{M}$ zu $p$ nicht cubischer Rest ist, so giebt es gar keine Darstellungen; und ist $\boldsymbol{M}$ zu $p$ cubischer Rest, so giebt es 3 Darstellungen, welche immer zu einer und derselben, oder zu correspondirenden Formen gehören und aus einander durch Permutation der Linearfactoren abgeleitet werden können. Es zeigt sich also, daß alle Primzahlen nach den Formen, durch welche sie darstellbar sind, in Classen getheilt werden können.

Besonders merkwürdig ist der Fall, wenn nur eine Classe vorhanden ist, d. h. wenn $\boldsymbol{H} = 1$ ist. In diesem speciellen Falle wird diese eine Classe immer durch die Form $\varPhi$ repräsentirt, und der Satz 9. gilt von dieser Grundform $\varPhi$ allein. Eben so gelten dann auch die am Anfange von §.~10. entwickelten Betrachtungen von der Form $\varPhi$ allein, und es läßt sich auf diesen Umstand eine Theorie der complexen Zahlen von der Form
\[
u + (v + w\varrho)\sqrt[3]{(pp_1)} + (v + w\varrho^2)\sqrt[3]{(pp_2)}
\]
gründen, welche in diesem Falle in Beziehung auf Zerfällung in complexe Primfactoren \Pg{29:44}u. s. w. ganz die Eigenschaften der gewöhnlichen Zahlen theilen; auch könnte man für diese neuen complexen Zahlen eine Theorie der quadratischen Formen aufstellen, indem man die Coëfficienten und Variabeln der Formen selbst von dieser complexen Form annimmt u. s. w.

Das Resultat des Lehrsatzes 9. läßt sich in analytischer Form durch die Identität der beiden folgenden Reihen aussprechen, in welchen $\varLambda$ eine ganz willkürliche Function bezeichnet:
\[ \EISsum \varrho^{\mathrm{Ind.}\,m' + 2\,\mathrm{Ind.}\,m''} \varLambda(m m' m'') = \EISsum \varLambda(\boldsymbol{F}) + \EISsum \varLambda(\boldsymbol{F}') + \mathrm{etc.} \tag*{(28.)} \]
Alle vorkommenden Summen sind Tripelreihen; $m, m', m''$ bedeuten, unabhängig von einander, alle ganzen positiven Zahlen, welche zu $\boldsymbol{E}$ relative Primzahlen sind, und die Summen rechts erstrecken sich über alle ganzen Werthe der Variabeln in den Formen $\boldsymbol{F}, \boldsymbol{F}', \EISdots{4}\, \boldsymbol{F}^{(\boldsymbol{H}-1)}$, welche den Ungleichheiten (4.) genügen und den Formen positive Werthe geben, und auf solche, die zu $\boldsymbol{E}$ relative Primzahlen sind. Setzt man z. B. $\varLambda(z) = q^z$, wo $q < 1$ ist, so erhält man
\[ \EISsum \varrho^{\mathrm{Ind.}\,m' + 2\,\mathrm{Ind.}\,m''} q^{m\,m'\,m''} = \EISsum q^{\boldsymbol{F}} + \EISsum q^{\boldsymbol{F}'} + \mathrm{etc.} \tag*{(29.)} \]
\emph{Eine} der drei Summationen links läßt sich mit Hülfe der \emph{Kreisfunctionen} ausführen und eine \emph{zweite} mit Hülfe der \emph{elliptischen} Functionen, und man erhält dann links einfache Reihen, welche nach \emph{elliptischen Functionen der Vielfachen eines Arguments} fortlaufen, so daß man auf diesem Wege zu einer merkwürdigen Transformation einer transcendenten Function gelangt, die bisher von den Analysten noch nicht untersucht worden ist. Alles dies berühren wir jedoch hier nur im Vorbeigehen, weil diese Sätze nur ganz specielle Fälle viel allgemeinerer Wahrheiten sind, von welchen wir am passenden Orte mit aller Ausführlichkeit sprechen werden. Wir wollen bloß noch zeigen, daß die Tripelreihe in (29.) convergirt und daß sie von der Anordnung ihrer Glieder, also auch von der Ordnung, in welcher man die beiden Summationen ausführt, ganz unabhängig ist. In der That wird diese Reihe die eben erwähnte Eigenschaft in um so höherem Maaße besitzen, wenn die Reihe $\EISsum q^{m_1 m_2 m_3}$ sie besitzt, in welcher $m_1, m_2, m_3$ nicht mehr bloß die relativen Primzahlen zu $\boldsymbol{E}$, sondern alle möglichen positiven ganzen Zahlen als Werthe erhalten. Es läßt sich aber allgemein zeigen, daß jede Reihe von der Form
\[ \EISsum q^{m_1 m_2 m_3 \EISdots{4} m_\mu} = \boldsymbol{S}, \qquad q < 1, \]
in welcher $m_1, \EISdots{4}\, m_\mu$, unabhängig von einander, alle positiven ganzen Werthe erhalten, convergent und von der Anordnung ihrer Glieder unabhängig ist. Es sei $\boldsymbol{M}$ eine bestimmte positive ganze Zahl, so wird die Potenz $q^{\boldsymbol{M}}$ so oft \Pg{29:45}in der Reihe vorkommen, als diejenige Anzahl anzeigt, welche man erhält, wenn man auf alle mögliche Arten
\[ \boldsymbol{M} = m_1 m_2 \EISdots{4}\, m_\mu \]
setzt, statt jedes dieser Producte $m_1 m_2 \EISdots{4}\, m_\mu$ das folgende $1\pdot 1 \EISdots{4}\, 1$ schreibt, und die Summe aller dieser Einheiten nimmt. Diese Anzahl wird aber gewiß kleiner sein als diejenige, welche man erhält, wenn man, statt in dem Producte $m_1 m_2 \EISdots{4}\, m_\mu$ die Elemente bloß Factoren von $\boldsymbol{M}$ durchlaufen zu lassen, denselben vielmehr alle Werthe aus der Reihe 1, 2, 3, 4 bis $\boldsymbol{M}$ giebt; letztere Anzahl ist aber offenbar $= \boldsymbol{M}^\mu$. Da nun die Reihe
\[ \EISsum_{\boldsymbol{M}=1}^{\boldsymbol{M}=\infty} \boldsymbol{M}^\mu q^{\boldsymbol{M}} \]
immer convergirt, so wird die Reihe $\boldsymbol{S}$ dieselbe Eigenschaft in noch viel höherem Grade besitzen.

Wir bemerken noch, daß, analog der Gleichung (28.), auch die folgende Statt findet:
\[ \EISprod\bigl(\varLambda(m m' m'')^{\varrho^{\mathrm{Ind.}\,m' + 2\,\mathrm{Ind.}\,m''}}\bigr) = \EISprod\varLambda(\boldsymbol{F})\pdot\EISprod\varLambda(\boldsymbol{F}') \EISdots{4}; \tag*{(30.)} \]
wo aber ebenfalls, wie für die Summen in (28.), nöthig ist, daß vermöge der Form der allgemeinen Function $\varLambda$ die unendlichen Producte von der Anordnung ihrer Factoren unabhängig sind.

\par\Needspace{10\baselineskip}%
\Sub{Definitive Bestimmung der Anzahl der Classen.}

\Keep\Sec{§.~12.}{§ 12}

Wir kommen zu der Summation der beiden Reihen, durch deren Product die Anzahl der Classen ausgedrückt wird. Da die zweite dieser beiden Reihen aus der ersten durch die Vertauschung von $\varrho$ mit $\varrho^2$ hervorgeht, so braucht man nur die Summe der ersten zu suchen und wird daraus die der zweiten erhalten, wenn man in dem Resultate $\varrho$ mit $\varrho^2$ vertauscht.

Die Summe $\EISsum\left[\frac{n}{p_1}\right]\frac{1}{n}$ ist ganz gleichbedeutend mit $\EISsum\varrho^{\mathrm{Ind.}\,n}\frac{1}{n}$, wenn man nur festsetzt, daß $\varrho^{\mathrm{Ind.}\,n}$ für den Fall $n \equiv 0 \;(\mathrm{mod.}\,p)$, wo diese Potenz eigentlich ohne Sinn ist, die \emph{Null} vorstellen soll. Um die Summation auszuführen, muß man sich der Formeln in §.~1. bedienen.

Nach dem ersten Paragraphen ist, wenn $r$ eine imaginäre $p$te Wurzel der Einheit bezeichnet, $\EISsum_{k=1}^{k=p-1}\varrho^{2\,\mathrm{Ind.}\,k}r^{nk} = \varrho^{\mathrm{Ind.}\,n}\pdot\EISsum_{k=1}^{k=p-1}\varrho^{2\,\mathrm{Ind.}\,k}r^{k}$, also
\[ \varrho^{\mathrm{Ind.}\,n} = \frac{\EISsum\varrho^{2\,\mathrm{Ind.}\,k}r^{nk}}{\EISsum\varrho^{2\,\mathrm{Ind.}\,k}r^{k}}. \]
\Pg{29:46}Diese Formel gilt, wie dort bewiesen wurde, für alle nicht durch $p$ theilbaren Werthe von $n$: aber sie gilt auch, nach der getroffenen Übereinkunft, wie man sieht, für $n \equiv 0 \;(\mathrm{mod.}\,p)$. Dieser Werth von $\varrho^{\mathrm{Ind.}\,n}$, in die Summe nach $n$ gesetzt, giebt
\[ \EISsum_{n=1}^{n=\infty} \varrho^{\mathrm{Ind.}\,n} \frac{1}{n} = \frac{\EISsum_{k=1}^{k=p-1} \EISsum_{n=1}^{n=\infty} \varrho^{2\,\mathrm{Ind.}\,k} \frac{r^{nk}}{n}}{\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k}\, r^k}. \]

Die Summation nach $n$ läßt sich jetzt vermöge bekannter Formeln ausführen. Es ist nämlich, wenn Log den natürlichen Logarithmen des analytischen Moduls eines imaginären Ausdrucks bezeichnet, da $r^k$ und $r^{-k} = r^{(p-k)}$ conjugirte Werthe sind,
\[ \left.\begin{array}{l} r^k + \frac{r^{2k}}{2} + \frac{r^{3k}}{3} + \frac{r^{4k}}{4} + \EISdots{4} \\ + r^{p-k} + \frac{r^{2(p-k)}}{2} + \frac{r^{3(p-k)}}{3} + \frac{r^{4(p-k)}}{4} + \EISdots{4} \end{array}\right\} = -\mathrm{Log}(1-r^k) - \mathrm{Log}(1-r^{p-k}); \]
also erhält man, da $\mathrm{Ind.}(-1) = \frac{1}{2}(p-1) \equiv 0 \;(\mathrm{mod.}\,3)$, folglich $\varrho^{2\,\mathrm{Ind.}\,(p-k)} = \varrho^{2\,\mathrm{Ind.}\,k}$ ist,
\[ \EISsum_{k=1}^{k=p-1} \EISsum_{n=1}^{n=\infty} \varrho^{2\,\mathrm{Ind.}\,k} \frac{r^{nk}}{n} = \EISsum_{k=1}^{k=p-1} [-\varrho^{2\,\mathrm{Ind.}\,k}\, \mathrm{Log}(1-r^k)], \quad \text{mithin} \]
\[ \EISsum_{n=1}^{n=\infty} \varrho^{\mathrm{Ind.}\,n} \frac{1}{n} = -\frac{\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k}\, \mathrm{Log}(1-r^k)}{\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k}\, r^k}. \tag*{(31.)} \]
Eben so ergiebt sich also auch für die Summe der andern Reihe:
\[ \EISsum_{n=1}^{n=\infty} \varrho^{2\,\mathrm{Ind.}\,n} \frac{1}{n} = -\frac{\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k}\, \mathrm{Log}(1-r^k)}{\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k}\, r^k}. \tag*{(32.)} \]
Das Product der beiden Nenner rechts in (31.) und (32.) ist nach §.~1. Formel (5.) $= p$, und die Zähler können folgendermaßen transformirt werden. Setzt man, wie in §.~2.,
\[ \frac{x^p - 1}{x - 1} = \xi\eta\zeta, \]
wo $\xi$, $\eta$, $\zeta$ dieselbe Bedeutung haben sollen, wie in §.~2., und bezeichnet durch $r^{\alpha}$, $r^{\alpha'}$, $r^{\alpha''}$, \EISdots{4}; $r^{\beta}$, $r^{\beta'}$, $r^{\beta''}$, \EISdots{4}; $r^{\gamma}$, $r^{\gamma'}$, $r^{\gamma''}$, \EISdots{4} resp. die in der ersten, zweiten, dritten Periode enthaltenen Wurzeln der Einheit, so daß für alle $\alpha$, $\mathrm{Ind.}\,\alpha \equiv 0 \;(\mathrm{mod.}\,3)$, für alle $\beta$, $\mathrm{Ind.}\,\beta \equiv 1 \;(\mathrm{mod.}\,3)$, für alle $\gamma$, $\mathrm{Ind.}\,\gamma \equiv 2 \;(\mathrm{mod.}\,3)$ wird, so erhält man
\Pg{29:47}%
\[ \left.\begin{array}{l} \xi = (1-r^{\alpha})(1-r^{\alpha'})(1-r^{\alpha''})\EISdots{4} \\ \eta = (1-r^{\beta})(1-r^{\beta'})(1-r^{\beta''})\EISdots{4} \\ \zeta = (1-r^{\gamma})(1-r^{\gamma'})(1-r^{\gamma''})\EISdots{4} \end{array}\right\} \;\begin{array}{c} \text{wenn in $\xi$, $\eta$, $\zeta$ der Werth $x = 1$} \\ \text{substituirt wird,} \end{array} \]
folglich
\begin{gather*}
\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k}\,\mathrm{Log}(1-r^k) = \mathrm{Log}\,\xi + \varrho\,\mathrm{Log}\,\eta + \varrho^2\,\mathrm{Log}\,\zeta, \\
\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k}\,\mathrm{Log}(1-r^k) = \mathrm{Log}\,\xi + \varrho^2\,\mathrm{Log}\,\eta + \varrho\,\mathrm{Log}\,\zeta;
\end{gather*}
und zwar $\xi$, $\eta$, $\zeta$ für den speciellen Werth $x = 1$ genommen. Substituirt man nun die Werthe aus (31.) und (32.) für die Reihen in (26.) und benutzt das eben Gesagte, so ergiebt sich
\[ \boldsymbol{H} = \frac{\lambda}{4\sigma}(\mathrm{Log}\,\xi + \varrho\,\mathrm{Log}\,\eta + \varrho^2\,\mathrm{Log}\,\zeta)(\mathrm{Log}\,\xi + \varrho^2\,\mathrm{Log}\,\eta + \varrho\,\mathrm{Log}\,\zeta); \tag*{(33.)} \]
wo $\lambda = 4$ oder $= 13$, je nachdem der Coëfficient von $\varrho$ in $p_1$ durch 3 theilbar ist, oder nicht.

Es handelt sich jetzt darum, das eben gefundene Resultat in seiner definitiven Form aufzustellen.

Man bemerke zuerst, daß diejenigen Ausdrücke, welche wir hier durch $\xi$, $\eta$, $\zeta$ bezeichnen, nichts anders sind, als was in §.~4. durch resp.
\begin{gather*}
\tfrac{1}{3}(\boldsymbol{U}_1 + \boldsymbol{Y}_1\,\sqrt[3]{(pp_1)} + \boldsymbol{Z}_1\,\sqrt[3]{(pp_2)}) = \xi, \\
\tfrac{1}{3}(\boldsymbol{U}_1 + \boldsymbol{Y}_1\,\varrho\,\sqrt[3]{(pp_1)} + \boldsymbol{Z}_1\,\varrho^2\sqrt[3]{(pp_2)}) = \eta, \\
\tfrac{1}{3}(\boldsymbol{U}_1 + \boldsymbol{Y}_1\,\varrho^2\sqrt[3]{(pp_1)} + \boldsymbol{Z}_1\,\varrho\,\sqrt[3]{(pp_2)}) = \zeta
\end{gather*}
bezeichnet wurde; daß folglich die Formel (3.) im eben citirten Paragraphen, welche unendlich viele Auflösungen der Gleichung $\varPhi = 27$ lieferte, auch wie folgt geschrieben werden kann:
\[ 3\pdot\left(\frac{\xi}{\sqrt[3]{p}}\right)^{3^n}. \]
In §.~4. III. zeigte sich nun, daß aus zweien der in dieser Formel enthaltenen Lösungen von $\varPhi = 27$ eine Lösung der Gleichung $\varPhi = 1$ abgeleitet werden kann. Es sei der Kürze wegen
\[ \frac{\xi}{\sqrt[3]{p}} = \xi', \quad \frac{\eta}{\sqrt[3]{p}} = \eta', \quad \frac{\zeta}{\sqrt[3]{p}} = \zeta', \]
und es seien
\[ 3(\xi')^{3^m} \quad \mathrm{und} \quad 3(\xi')^{3^n} \]
zwei solche Lösungen der Gleichung $\varPhi = 27$, welche nach §.~4. III. durch ihren Quotienten den ersten Linearfactor einer Lösung der Gleichung $\varPhi = 1$ geben. Da also
\[ (\xi')^{3^m - 3^n} \]
\Pg{29:48}den ersten Linearfactor $\boldsymbol{A}$ für eine Lösung der Gleichung $\varPhi = 1$ giebt, so muß der Regulator dieses Ausdrucks in der Form $(k + l\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})$ enthalten sein; wo $k$ und $l$ ganze Zahlen sind. Die dem $\boldsymbol{A}$ correspondirenden Linearfactoren sind nun
\[ \boldsymbol{B} = (\eta')^{3^m - 3^n}, \qquad \boldsymbol{C} = (\zeta')^{3^m - 3^n}, \]
also ist der Regulator
\[ = (3^m - 3^n)(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta'), \]
so daß man
\[ (3^m - 3^n)(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta') = (k + l\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}) \quad \text{setzen kann.} \tag*{(34.)} \]

Von der andern Seite ist
\[ \mathrm{Log}\,\xi + \varrho\,\mathrm{Log}\,\eta + \varrho^2\,\mathrm{Log}\,\zeta = \mathrm{Log}\,\xi' + \varrho\,\mathrm{Log}\,\eta' + \varrho^2\,\mathrm{Log}\,\zeta' = \mathrm{Log}\left(\frac{\xi'}{\eta'}\right) - \varrho^2\,\mathrm{Log}\left(\frac{\eta'}{\zeta'}\right). \]
Aber da $\xi'\eta'\zeta' = 1$, so ist offenbar
\[ \mathrm{Log}\left(\frac{\xi'}{\eta'}\right) - \varrho^2\,\mathrm{Log}\left(\frac{\eta'}{\zeta'}\right) = (1 - \varrho^2)(\mathrm{Log}\,\xi' - \varrho^2\,\mathrm{Log}\,\eta'), \]
also ergiebt sich
\begin{align*}
\mathrm{Log}\,\xi + \varrho\,\mathrm{Log}\,\eta + \varrho^2\,\mathrm{Log}\,\zeta &= (1 - \varrho^2)(\mathrm{Log}\,\xi' - \varrho^2\,\mathrm{Log}\,\eta'), \quad \text{eben so} \\
\mathrm{Log}\,\xi + \varrho^2\,\mathrm{Log}\,\eta + \varrho\,\mathrm{Log}\,\zeta &= (1 - \varrho)(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta'),
\end{align*}
und folglich aus (33.):
\[ 4\boldsymbol{H}\sigma = 3\lambda(\mathrm{Log}\,\xi' - \varrho^2\,\mathrm{Log}\,\eta')(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta') = 3\lambda\boldsymbol{N}(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta'); \tag*{(35.)} \]
also mit Hülfe von (34.)
\begin{gather*}
\boldsymbol{H}\sigma = \frac{3\lambda\boldsymbol{N}(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})\boldsymbol{N}(k + l\varrho)}{4\boldsymbol{N}(3^m - 3^n)}, \qquad \boldsymbol{H} = \frac{3\lambda\boldsymbol{N}(k + l\varrho)}{4\boldsymbol{N}(3^m - 3^n)}, \quad \text{weil} \\
\boldsymbol{N}(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}) = \sigma \quad \text{ist.}
\end{gather*}
Da nun 3, $\lambda$ und 4 selbst Normen ganzer complexer Zahlen sind, so ist die ganze Zahl $\boldsymbol{H}$ ein Quotient aus zwei Normen, mithin, nach bekannten Elementarsätzen der complexen Zahlen, selbst eine Norm, so daß man
\[ \boldsymbol{H} = \mu^2 - \mu\nu + \nu^2 \tag*{(36.)} \]
setzen kann, wo $\mu$ und $\nu$ ganze Zahlen sind. Setzt man diesen Werth in (35.), so folgt
\[ \boldsymbol{N}(\mu + \nu\varrho)\sigma = \frac{3\lambda\boldsymbol{N}(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta')}{4}; \]
also zeigt sich, daß der Ausdruck zur Rechten in der eben geschriebenen Gleichung, welcher durch die Kreistheilung vollkommen bestimmt ist, \emph{die Norm eines Regulators für eine Lösung der Gleichung} $\varPhi = 1$ darstellt. Diese Lösung nennen wir die \emph{Kreistheilungslösung}. Die Anzahl der Classen wird also gefunden, wenn man die Norm des Regulators einer solchen Kreistheilungslösung durch $\sigma$ dividirt.

\par\Needspace{5\baselineskip}%
\Pg{29:49}%
\Keep\Sub{Lehrsatz 10.}

\emph{„Wenn man irgend eine Lösung der Gleichung}
\[ u^3 + pp_1(v + w\varrho)^3 + pp_2(v + w\varrho^2)^3 - 3pu(v + w\varrho)(v + w\varrho^2) = 1 \]
\emph{bestimmt, für welche die Norm des Regulators}
\[ = \frac{3\lambda \boldsymbol{N}\left\{\mathrm{Log}\left(\frac{\xi}{\sqrt[3]{p}}\right) - \varrho\,\mathrm{Log}\left(\frac{\eta}{\sqrt[3]{p}}\right)\right\}}{4} \]
\emph{wird} (wo $\lambda = 4$ oder $= 13$ ist, je nachdem der Coëfficient von $\varrho$ in $p_1$ durch 3 theilbar ist oder nicht, und wo $\xi$ und $\eta$ die Werthe bezeichnen, welche die beiden ersten der drei Linear-Factoren von
\[ \frac{x^p - 1}{x - 1} \;\;(\S.\;2.) \]
für $x = 1$ annehmen), \emph{und für diese den Regulator}
\[ = (\mu + \nu\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}) \]
\emph{setzt, so giebt $\mu^2 - \mu\nu + \nu^2 = \boldsymbol{H}$ die Anzahl der Classen associirter Formen.}”

Oder kürzer:

\emph{„Die Anzahl der Classen ist gleich dem Quotienten aus der Norm des Regulators einer \textit{Kreistheilungslösung} und der Norm des Regulators einer \textit{Fundamental-Auflösung} der Gleichung $\varPhi = 1$.}”

Dieses Resultat gehört, wenn wir nicht irren, zu den interessantesten und merkwürdigsten der höheren Arithmetik, und enthüllt wieder eine jener verborgenen Beziehungen, welche den zahlentheoretischen Untersuchungen ihren hohen Reiz verleihen. Das Merkwürdigste des Satzes besteht darin, daß sich die Anzahl der Classen durch eine \emph{quadratische Form} $\mu^2 - \mu\nu + \nu^2$ ausgedrückt ergiebt; und dieser Umstand gewährt einen tiefen Blick in Untersuchungen ähnlicher, aber höherer Art.

Die in dieser Abhandlung betrachteten Formen verhalten sich zu einer allgemeineren Gattung etwa wie die quadratischen Formen, deren Determinante eine Primzahl ist, zu den übrigen, obwohl dieser Vergleich nicht ganz genau ist, da die cubischen Formen eine weit größere Mannigfaltigkeit haben, als die quadratischen. In einer nächsten Abhandlung werden wir die zerlegbaren Formen des dritten Grades mit drei Variabeln in ihrer ganzen Allgemeinheit behandeln und auch besonders auf die merkwürdige Eintheilung derselben in Geschlechter (\emph{genera}) (deren Anzahl immer eine Potenz von 3 ist) Rücksicht nehmen.

\leavevmode \Pg{29:50}Schließlich bemerke ich, daß die Formel (26.) im vorigen Paragraphen nicht ohne Wichtigkeit für den von \emph{Dirichlet} gegebenen Beweis des Satzes über die arithmetische Progression ist: denn da $\boldsymbol{H} \geqq 1$, also von \emph{Null} verschieden ist, so ist auch das Product der beiden Reihen rechts, folglich jede derselben, von \emph{Null} verschieden. Allgemein haben wir durch eine analoge und bemerkenswerthe Betrachtung bewiesen, daß das \emph{Product der sämmtlichen} von \emph{Dirichlet} in der Abhandlung über die arithmetische Progression betrachteten Reihen, also auch \emph{jede} derselben, von \emph{Null} verschieden ist.

\Closing{Berlin, im September 1844.}

\EISrule

\Sec{Zusätze und Berichtigungen.}{Zusätze und Berichtigungen.}

In §.~4. IV. lese man statt „und $\boldsymbol{A}$ gegen die Voraussetzung \emph{irrational}” „und $\boldsymbol{A}$ gegen die Voraussetzung \emph{rational}”.

In §.~7. I. 13te Zeile, statt „die andern sind ungerade” lese man „die andere ist ungerade”

Zu §.~10. I. Dort wird in 1. behauptet, daß die kleinste positive Zahl, welche durch eine associirte Form darstellbar ist, immer $< \frac{8}{3}p$ sei: statt dessen ist zu lesen, daß diese kleinste Zahl immer $< 16p$ ist. In dem Beweise dieses Satzes lese man nach der Ungleichheit
\[ \boldsymbol{N}(a^3) < \boldsymbol{N}(b + e\eta + f\vartheta)\,\boldsymbol{N}(b + e\varrho\eta + f\varrho^2\vartheta)\,\boldsymbol{N}(b + e\varrho^2\eta + f\varrho\vartheta) \]
statt des dort Stehenden, wie folgt. „Hieraus ergiebt sich
\[ a^3 < \sqrt{\boldsymbol{N}(b + e\eta + f\vartheta)}\,\sqrt{\boldsymbol{N}(b + e\varrho\eta + f\varrho^2\vartheta)}\,\sqrt{\boldsymbol{N}(b + e\varrho^2\eta + f\varrho\vartheta)}, \]
also um so mehr noch, nach einem bekannten Satze und wegen $\boldsymbol{N}(\eta) = \boldsymbol{N}(\vartheta) = p$, $\boldsymbol{N}(\varrho) = \boldsymbol{N}(\varrho^2) = 1$, $\boldsymbol{N}(e) = \boldsymbol{N}(f)$:
\begin{align*}
a^3 &< \{\sqrt{\boldsymbol{N}(b)} + 2\sqrt{p}\,\sqrt{\boldsymbol{N}(e)}\}^3, \\
a &< \sqrt{\boldsymbol{N}(b)} + 2\sqrt{p}\,\sqrt{\boldsymbol{N}(e)}.
\end{align*}
Aber $\sqrt{\boldsymbol{N}(b)} < \frac{1}{2}a$ und $\sqrt{\boldsymbol{N}(e)} < \sqrt{a}$, folglich
\[ a < \tfrac{1}{2}a + 2\sqrt{p}\,\sqrt{a}, \quad \tfrac{1}{2}a < 2\sqrt{p}\,\sqrt{a}, \quad a < 4\sqrt{p}\,\sqrt{a}, \]
mithin, wenn man durch $\sqrt{a}$ dividirt: $\sqrt{a} < 4\sqrt{p}$ und $a < 16p$.” In I. 2. ist \Pg{29:51}nun auch überall $< 16p$ statt $< \frac{8}{3}p$ zu lesen. Wenn man jedoch dem Beweise eine andere Wendung giebt, so kann man die Grenze für $a$ noch bedeutend reduciren. Dies ist jedoch für unsern Zweck von keinem großen Belang, da es nur darauf ankommt, eine Grenze für $a$ zu haben, die von $a$ selbst unabhängig ist und nur von $p$ abhängt. --- Um zu irgend einer gegebenen associirten Form eine aequivalente zu finden, deren erster Coëfficient unter einer solchen Grenze, z. B. unter $16p$ liegt, verfahre man wie folgt. Der erste Coëfficient der gegebenen Form heiße $a$. Man verwandele dieselbe in eine aequivalente mit dem ersten Coëfficienten $a$, in welcher die in den Linearfactoren vorkommenden ganzen Zahlen $b$, $c$, $d$ den in §.~10. I. 1. aufgestellten Bedingungen genügen. Wenn in dieser neuen Form der Coëfficient von $v^3$, d. h. vom Cubus der zweiten Variabeln, absolut genommen, $\geqq a$ ist, so wird nothwendig $a < 16p$ sein. Im entgegengesetzten Falle, d. h. wenn der Coëfficient von $v^3$, den wir durch $a_1$ bezeichnen, absolut genommen, $< a$ ist, so transformire man die zweite Form in eine dritte, deren erster Coëfficient $a_1$ ist und in welcher $b$, $c$, $d$ den erwähnten Bedingungen in Bezug auf $a_1$ genügen. Diese Transformation ist offenbar möglich, da $a_1$ durch die zweite Form eigentlich darstellbar ist, wenn man den Variabeln die Werthe $u = 0$, $v = 1$, $w = 0$ giebt. Ist in der dritten Form der Coëfficient von $v^3$, $a_2 \geqq a_1$, so ist dieselbe die verlangte: ist hingegen wiederum $a_2 < a_1$, so transformire man die dritte Form in eine vierte, deren erster Coëfficient $= a_2$ ist und in welcher wiederum $b$, $c$, $d$ den Bedingungen $\boldsymbol{N}(b) \leqq \frac{1}{4} a_2^2$, $\boldsymbol{N}(c + d\varrho) \leqq a_2$ genügen. Dieses Verfahren setze man so lange fort, bis man endlich zu einer Form gelangt, in welcher $a_{\mu+1} \geqq a_\mu$ ist; was nothwendig geschehen muß, da die Reihe der ganzen Zahlen
\[ a, \quad a_1, \quad a_2, \quad a_3, \quad \EISdots{4} \]
ihrem absoluten Werthe nach fortwährend abnehmen soll, die Null aber in derselben nicht vorkommen kann. Die letzte Form, deren erster Coëfficient $= a_\mu$ ist, wird allen verlangten Bedingungen genügen. Statt der Zahlen $b$, $c$, $d$ kann man auf dieselbe Weise die Zahlen $b'$, $c'$, $d'$ nehmen; man muß dann den Coëfficienten von $w^3$ in den verschiedenen Formen demselben Verfahren unterwerfen, welches so eben auf den Coëfficienten von $v^3$ angewandt wurde. Am schnellsten gelangt man zum Ziele, wenn man abwechselnd bald den Coëfficienten von $v^3$, bald den von $w^3$, der angegebenen Reduction unterwirft. Ein in diesen Betrachtungen geübter Leser wird übrigens leicht wahrnehmen, daß dieser letztere Theil des Problems der bekannten Reductionsmethode bei den \Pg{29:52}quadratischen Formen ganz analog ist, und daß die Hauptschwierigkeit nur in der Angabe der Grenzen für die Zahlen $b$, $c$, $d$ in Bezug auf den ersten Coëfficienten besteht.

Die \emph{Construction eines vollständigen Systems nicht aequivalenter associirter Formen} geschieht auf folgende Weise. Man bilde alle Systeme von \emph{nicht negativen ganzen} Werthen der Zahlen $a$, $b$, $c$, $d$, $b'$, $c'$, $d'$, $t$, $t'$, welche den folgenden Bedingungen genügen:
\begin{align*}
0 < a < 16p, \quad tt' = a, \quad & b < a, \quad c = t, \quad d < t', \\
& b' < a, \quad c' = 0, \quad d' = t'.
\end{align*}
Jedes dieser Systeme, deren Anzahl offenbar endlich ist, setze man in das Product der drei Linearfactoren (13.) in §.~5., und versuche, ob für dasselbe $a^2$ größter gemeinschaftlicher Theiler der Coëfficienten des entwickelten Productes (13.) wird. Alle Systeme, welche dieser letztern Bedingung genügen, geben eben so viele associirte Formen; und jede andere associirte Form wird einer von diesen aequivalent sein. Nachdem man die so gefundenen Formen in einer beliebigen Ordnung hingestellt hat, vergleiche man die erste (nach §.~9.) mit allen folgenden, um diejenigen zu streichen, welche ihr aequivalent sind; hierauf vergleiche man wiederum unter denjenigen Formen, welche diese erste Operation übrig gelassen hat, die zweite mit allen folgenden und streiche die ihr aequivalenten, u. s. w. Man braucht übrigens nur diejenigen Werthe von $a$ zuzulassen, deren Primfactoren 3, oder $p$, oder cubische Reste zu $p$ sind; auch wird man sicher sein, keine Formen auszulassen, wenn man nur diejenigen Werthe von $a$ betrachtet, welche unter der Grenze $4p$ liegen.

Wenn $\boldsymbol{F}$ irgend eine associirte Form vorstellt, deren erster Coëfficient $= a$ ist, so läßt sich $a^2\boldsymbol{F}$ auf die Form $u^3 + pp_1y^3 + pp_2z^3 - 3puyz$ bringen: also hat man $a^2\boldsymbol{F} \equiv u^3 \;(\mathrm{mod.}\,p_1)$, folglich $\left[\frac{a^2\boldsymbol{F}}{p_1}\right] = 1$, $\left[\frac{\boldsymbol{F}}{p_1}\right] = \left[\frac{a}{p_1}\right]$: d. h. alle durch die Form $\boldsymbol{F}$ darstellbaren Zahlen haben zu $p_1$ \emph{denselben cubischen Character} (es wird vorausgesetzt, daß $a$ und der Werth von $\boldsymbol{F}$ zu $p$ relative Primzahlen sind). Da eine ganze Classe von Formen dieselben Zahlen darstellt, wie jede in ihr enthaltene Form, so entspricht jeder Classe \emph{ein ganz bestimmter cubischer Character} in Bezug auf die complexe Primzahl $p_1$. Man könnte hierauf eine Eintheilung sämmtlicher Classen associirter Formen in \emph{drei Genera} gründen. Es ist nun leicht, mit Hülfe des cubischen Reciprocitätsgesetzes \Pg{29:53}und des in §.~7. bewiesenen Satzes, daß für jeden complexen Primtheiler $\delta$ einer durch eine associirte Form darstellbaren Zahl $\left[\frac{pp_1}{\delta}\right] = 1$ ist, zu zeigen, daß \emph{nur eines dieser 3 Genera wirklich existirt.} Aber man kann dieses letztere Resultat auch ohne Hülfe des Reciprocitätsgesetzes ableiten; und zwar auf einem Wege, demjenigen ähnlich, welchen \emph{Gauß} in dem, an den tiefsten Gedanken so reichhaltigen, leider noch so wenig gekannten zweiten Theile der 5ten Section seiner \emph{Disq. arithm.} eingeschlagen hat\footnote{Nämlich durch Betrachtung der correspondirenden Formen der Classen (§.~5. III.).}. Hieraus ergiebt sich dann endlich auf umgekehrtem Wege ein neuer Beweis des cubischen Reciprocitätsgesetzes.

\Paper{E28}{5}{Theorema.}{(Auct. \emph{Gotth. Eisenstein,} Stud. phil. Berol.)}{}{Journal für die reine und angewandte Mathematik 29 (1845), p.~96 (\emph{Mathematische Werke}, no.~26)}{Crelle 29 (1845)}{Theorema.}%
\EIShyph{latin}%
\leavevmode \Pg{29:96}Invenit Vir Clarissimus \emph{Gauss} aequalitatem inter duas expressiones abstrusiores hancce
\[ 1 + x + x^3 + x^6 + x^{10} + \mathrm{etc.} = \frac{1 - x^2}{1 - x} \cdot \frac{1 - x^4}{1 - x^3} \cdot \frac{1 - x^6}{1 - x^5} \cdot \frac{1 - x^8}{1 - x^7}\;\mathrm{etc.} \]

Non minus memorabilis videatur ejusdem seriei evolutio sequens
\[ 1 + x + x^3 + x^6 + x^{10} + \mathrm{etc.} = \CFstep{1}{1 - }{\CFstep{x}{1 - }{\CFstep{x^2 - x}{1 - }{\CFstep{x^3}{1 - }{\CFstep{x^4 - x^2}{1 - }{\CFstep{x^5}{1 - }{\CFstep{x^6 - x^3}{1 - }{\CFstep{x^7}{1 - }{\CFend{x^8 - x^4}{1 - \mathrm{etc.}},}}}}}}}} \]
vel haec
\[ 1 + \frac{1}{z} + \frac{1}{z^3} + \frac{1}{z^6} + \frac{1}{z^{10}} + \mathrm{etc.} = \CFstep{1}{1 - }{\CFstep{1}{z - }{\CFstep{1 - z}{z - }{\CFstep{1}{z^2 - }{\CFstep{1 - z^2}{z^2 - }{\CFstep{1}{z^3 - }{\CFstep{1 - z^3}{z^3 - }{\CFstep{1}{z^4 - }{\CFend{1 - z^4}{z^4 - \mathrm{etc.}},}}}}}}}} \]
quarum altera ad valores ipsius $x$, qui sint minores quam 1, altera ad valores ipsius $z$, qui sint majores quam 1, restringi debet. Leges harum formularum sunt obviae. --- Adjicere liceat formulam generaliorem:
\[ \medmuskip=2.5mu\thickmuskip=3mu\relax \frac{(1 - x)(1 - px)(1 - p^2 x)\EISdots{4}\,\mathrm{in\ inf.}}{(1 - y)(1 - py)(1 - p^2 y)\EISdots{4}\,\mathrm{in\ inf.}} = \CFstep{1}{1 + }{\CFstep{x - y}{1 - p + }{\CFstep{py - x}{1 + p + }{\CFstep{p^2 x - py}{1 - p^3 + }{\CFstep{p^3 y - px}{1 + p^2 + }{\CFend{p^4 x - p^2 y}{1 - p^5 + \mathrm{etc.}}}}}}} \]

Quae formula valet conditionibus:
\begin{align*}
& \boldsymbol{N}(p) < 1, \quad \boldsymbol{N}(y) < 1, \quad \mathrm{sive\ etiam\ conditionibus\ his:} \\
& \boldsymbol{N}(p) > 1, \quad \boldsymbol{N}(x) < \boldsymbol{N}(p).
\end{align*}

\par\Needspace{18\baselineskip}%
\Paper{E29}{8}{Applications de l'Algèbre à l'Arithmétique transcendante.}{(Par Mr. G. \emph{Eisenstein} à Berlin.)}{}{Journal für die reine und angewandte Mathematik 29 (1845), pp.~177--184 (\emph{Mathematische Werke}, no.~27)}{Crelle 29 (1845)}{Applications de l'Algèbre à l'Arithmétique transcendante.}%
\EIShyph{french}%
\leavevmode \Pg{29:177}Etant proposé deux équations algébriques quelconques, on pourra en éliminer la quantité inconnue $x$ de deux manières différentes, soit en mettant dans la seconde à la place de $x$ sa valeur tirée de la première, soit en mettant dans la première à la place de $x$ sa valeur tirée de la seconde, sans changer essentiellement le résultat de l'élimination. Nous ferons voir dans ce qui suit que les lois de réciprocité pour les résidus quadratiques, cubiques et biquadratiques, (théorèmes si celèbres tant par la difficulté de leur démonstration, que par l'assiduité avec laquelle les plus grands géomètres s'en sont occupés) ne sont autre chose que l'interprétation arithmétique du simple fait algébrique dont nous venons de parler. Ainsi par exemple, en posant $\mathrm{sin}\, v = x$, si l'on désigne par $p$ et $q$ deux nombres premiers impairs (réel\Sic{182}) et par $x = \pm \alpha$, $x = \pm \beta$ resp. les ensembles des racines des deux équations $\frac{\mathrm{sin}\, p v}{\mathrm{sin}\, v} = 0$, $\frac{\mathrm{sin}\, q v}{\mathrm{sin}\, v} = 0$, nous verrons que les résidus de $p^{\frac{1}{2}(q-1)}$ et $q^{\frac{1}{2}(p-1)}$ suivant les modules $q$, $p$ dépendent resp. des deux expressions $\varPi(\beta^2 - \alpha^2)$ et $\varPi(\alpha^2 - \beta^2)$, où la multiplication se rapporte à toutes les valeurs de $\alpha$ et de $\beta$; il existe des résultats analogues pour les résidus cubiques et biquadratiques. La methode qui nous conduira à ces résultats est très simple, elle traite d'une manière parfaitement symmétrique les deux nombres à comparer, et conserve dans les démonstrations l'analogie qui existe entre les théorèmes qui se rapportent aux résidus des différentes puissances. Au reste on peut considérer ce que nous allons exposer comme les premiers éléments d'une nouvelle doctrine où l'on renvoie les questions arithmétiques à l'algèbre et à l'analyse, de manière qu'alors toutes les difficultés se réduisent à celles qu'offre le calcul. J'entre en matière en commençant par les résidus quadratiques.

\par\Needspace{5\baselineskip}%
\Pg{29:178}%
\Keep\Sec{§.~1. Résidus quadratiques.}{§ 1. Résidus quadratiques.}

Etant donné un nombre premier impair (réel et positif) $p$, on peut toujours concevoir un système de résidus pour le module $p$\,\footnote{à l'exclusion de celui des termes d'un tel système qui est un multiple du module; ce qu'on suppose toujours tacitement.} distribué en deux groupes tels, que les termes qui composent le deuxième groupe sont opposés à ceux du premier; nous représenterons les termes généraux de ces deux groupes par $r$ et par $-r$; on pourra p. e. prendre pour $r$ les nombres $1, 2, 3, \EISdots{4}\,\frac{1}{2}(p-1)$ et pour $-r$ les nombres $-1, -2, -3, \EISdots{4}\, -\frac{1}{2}(p-1)$. Cela posé, si l'on multiplie tous les $r$ par un entier quelconque $q$ non divisible par $p$, les résidus des produits $qr$ se trouveront en partie parmi les $r$ et en parti\Sic{183} parmi les $-r$. En posant, selon ces deux cas que nous venons de distinguer,
\[ \mathrm{ou}\quad qr \equiv r' \quad \mathrm{ou} \quad qr \equiv -r' \quad (\mathrm{mod.}\,p), \]
de sorte que $r'$ se trouve toujours parmi les $r$, on aura respectivement:
\[ \sin\frac{qr\omega}{p} = \sin\frac{r'\omega}{p}, \quad \mathrm{ou}\ \sin\frac{qr\omega}{p} = -\sin\frac{r'\omega}{p}, \]
où l'on a fait pour abréger $\omega = 2\pi$. On aura donc dans tous les cas
\[ qr \equiv r'\pdot\frac{\sin\dfrac{qr\omega}{p}}{\sin\dfrac{r'\omega}{p}} \quad (\mathrm{mod.}\,p). \]
Substituant dans cette expression de $r$ toutes ses $\frac{1}{2}(p-1)$ valeurs et multipliant entre elles toutes les expressions que cela donne, on obtiendra, en observant encore que tous les $r'$ coïncident avec tous les $r$:
\[ q^{\frac{1}{2}(p-1)}\EISprod r \equiv \EISprod r'\pdot\frac{\EISprod\sin\dfrac{qr\omega}{p}}{\EISprod\sin\dfrac{r'\omega}{p}} \equiv \EISprod r\pdot\EISprod\left\{\frac{\sin\dfrac{qr\omega}{p}}{\sin\dfrac{r\omega}{p}}\right\} \quad (\mathrm{mod.}\,p), \]
donc, si l'on divise les deux membres de cette congruence par $\EISprod r$, ce qui est permis, $\EISprod r$ n'étant pas divisible par le module $p$, on aura
\[ q^{\frac{1}{2}(p-1)} \equiv \EISprod\left\{\frac{\sin\dfrac{qr\omega}{p}}{\sin\dfrac{r\omega}{p}}\right\} \quad (\mathrm{mod.}\,p). \tag*{(1.)} \]

Cette formule exprime le caractere quadratique de $q$ par rapport à $p$. Supposant maintenant que $q$ soit aussi un nombre premier impair, le caractère quadratique de $p$ par rapport à $q$ sera exprimé d'une manière analogue par la formule
\Pg{29:179}%
\[ \tag*{(2.)} p^{\frac{1}{2}(q-1)} \equiv \EISprod \left\{ \frac{\sin\frac{p\varrho\omega}{q}}{\sin\frac{\varrho\omega}{q}} \right\} \;(\mathrm{mod.}\,q), \]

(la multiplication se rapportant à $\varrho$) qui est l'expression générale d'une suite de nombres qui joints aux $-\varrho$ composent un système de résidus pour le module $q$.

Il ne s'agit donc que de comparer entre eux les deux caractères quadratiques à droite dans les formules (1.) et (2.). Si l'on fait $\sin v = x$, les quantités
\[ \frac{\sin p v}{\sin v} = \boldsymbol{P}, \qquad \frac{\sin q v}{\sin v} = \boldsymbol{Q} \]
seront des fonctions entières de $x$ resp. des degrés $p - 1$ et $q - 1$; de plus, en posant $\sin\frac{r\omega}{p} = \alpha$, $\sin\frac{\varrho\omega}{q} = \beta$, les racines de l'équation $\boldsymbol{P} = 0$ seront désignées par $\pm\alpha$ et celles de l'équation $\boldsymbol{Q} = 0$ par $\pm\beta$. Cela étant, le deuxième membre de la formule (1.) sera équivalent au produit des valeurs que prend l'expression $\boldsymbol{Q}$ en y mettant pour $x$ toutes les valeurs de $\alpha$, et de même on obtiendra le deuxième membre de la formule (2.) en mettant dans $\boldsymbol{P}$ pour $x$ toutes les valeurs de $\beta$, et faisant le produit des expressions qui en résultent. Or on a
\[ \boldsymbol{P} = \frac{(-1)^{\frac{1}{2}(p-1)}}{2^{p-1}} \EISprod(x^2 - \alpha^2), \qquad \boldsymbol{Q} = \frac{(-1)^{\frac{1}{2}(q-1)}}{2^{q-1}} \EISprod(x^2 - \beta^2), \]
donc il viendra
\begin{align*}
\tag*{(3.)} q^{\frac{1}{2}(p-1)} &\equiv \boldsymbol{C}\EISprod(\alpha^2 - \beta^2) \;(\mathrm{mod.}\,p), \\
\tag*{(4.)} p^{\frac{1}{2}(q-1)} &\equiv \boldsymbol{C}\EISprod(\beta^2 - \alpha^2) \;(\mathrm{mod.}\,q),
\end{align*}
où chaque valeur de $\alpha$ doit être combinée avec chaque valeur de $\beta$. $\boldsymbol{C}$ est une constante qui se trouve être $\boldsymbol{C} = \frac{(-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)}}{2^{\frac{1}{2}(p-1)(q-1)}}$. Maintenant le nombre des $\alpha$ est $= \frac{1}{2}(p - 1)$, et le nombre des $\beta$ est $= \frac{1}{2}(q - 1)$, par conséquent le nombre des combinaisons $\alpha$ et $\beta$ sera $= \frac{1}{2}(p - 1)\frac{1}{2}(q - 1)$, d'où enfin on tire
\[ \EISprod(\alpha^2 - \beta^2) = (-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} \EISprod(\beta^2 - \alpha^2). \]
Cette dernière équation comparée avec (3.) et (4.) donne immédiatement la loi de reciprocité pour les résidus quadratiques. Si l'on veut éviter la constante $\boldsymbol{C}$, il faut se servir des tangentes au lieu des sinus.

\Sec{§.~2. Résidus biquadratiques.}{§ 2. Résidus biquadratiques.}

Les résidus biquadratiques peuvent être traités d'une manière absolument semblable. Les fonctions elliptiques, ou plûtot cette espèce particulière de \Pg{29:180}fonctions elliptiques qui se rapportent à la lemniscate, jouent ici le rôle des sinus; il faut donc dire d'abord quelques mots sur ces fonctions.

Nous désignerons par $x = \mathrm{sin\,am}\,v$ la fonction de $v$ qui satisfait à l'équation différentielle
\[ dx = dv\pdot\sqrt{(1 - x^4)}, \]
et qui en même temps s'évanouit avec $v$. Cette fonction est périodique de deux manières; en effet en posant $\omega = 4\int_0^1 \frac{dx}{\sqrt{(1 - x^4)}}$, on a $\mathrm{sin\,am}(v + k\omega) = \mathrm{sin\,am}\,v$, $k$ étant un entier complexe quelconque de la forme $a + bi$, où $a$ et $b$ sont des entiers réels. Une autre propriété de cette fonction est exprimée par
\[ \mathrm{sin\,am}\,iv = i\,\mathrm{sin\,am}\,v, \]
propriété très-importante pour notre recherche et qui se déduit immédiatement de l'équation différentielle, en observant que celle-ci ne varie pas par le changement simultané de $x$ en $ix$ et de $v$ en $iv$. On sait en outre par les recherches d'\emph{Abel} et de Mr.~\emph{Jacobi}\footnote{Voir p. e. le 2\textsuperscript{d}, 3\textsuperscript{ième} et 4\textsuperscript{ième} volume de ce journal. Il parait que Mr.~\emph{Gauss} était déjà à la fin du dernier siècle en possession des pricipaux\Sic{184} théorèmes sur ces fonctions; en effet dans ses disq. arithm. il a promis un ouvrage étendu sur ces fonctions, mais il parait que les circonstances et d'autres travaux l'ont empêché d'exécuter son projet.} que $\mathrm{sin\,am}(u + v)$ peut être exprimé algébriquement par $\mathrm{sin\,am}\,u$ et $\mathrm{sin\,am}\,v$, et surtout, qu'en prenant pour $m$ un entier complexe \emph{impair}, on peut réduire $\mathrm{sin\,am}\,mv$ à une fonction \emph{rationelle} de $\mathrm{sin\,am}\,v$.

Soit $m = a + bi$ un nombre premier complexe impair; soit la norme de $m$, c'est à dire l'entier réel et positif $a^2 + b^2$, $= p = \boldsymbol{N}(m)$; on pourra toujours partager un système de résidus pour le module $m$, qui contient $p - 1$ termes à l'exclusion de celui qui est divisible par le module, en quatre groupes, de manière que les termes du 2\textsuperscript{ième}, 3\textsuperscript{ième} et 4\textsuperscript{ième} groupe se déduisent de ceux du premier en multipliant ceux de celui-ci par $i$, par $-1$, et par $-i$ respectivement. Nous désignerons indéfiniment les termes de ces quatre groupes par $r$, $ir$, $-r$, $-ir$ resp. Multipliant alors tous les $r$ par un entier complexe quelconque $n$ non divisible par $m$, les résidus des produits $nr$ se trouveront en partie parmi les $r$, en partie parmi les $ir$, $-r$, ou $-ir$. Soit selon ces quatre cas qu'il y a à distinguer,
\[ nr \equiv r',\quad ir',\ -r',\ -ir',\quad (\mathrm{mod.}\,m), \]
où $r'$ se trouve parmi les $r$. Cela posé, on aura selon les quatre cas
\[ \frac{\mathrm{sin\,am}\,\frac{nr\omega}{m}}{\mathrm{sin\,am}\,\frac{r'\omega}{m}} = 1,\ i,\ -1,\ \mathrm{ou}\ -i; \]
\Pg{29:181}on aura donc \emph{dans tous les cas}
\[ nr \equiv r'\,\frac{\mathrm{sin\,am}\,\frac{nr\omega}{m}}{\mathrm{sin\,am}\,\frac{r'\omega}{m}} \;(\mathrm{mod.}\,m), \]
d'où, en observant que tous les $r'$ coïncident avec tous les $r$, et que $\EISprod r$ n'est point divisible par $m$, on tire
\[ n^{\frac{1}{4}(p-1)} \equiv \EISprod \left\{ \frac{\mathrm{sin\,am}\,\frac{nr\omega}{m}}{\mathrm{sin\,am}\,\frac{r\omega}{m}} \right\} \;(\mathrm{mod.}\,m), \tag*{(1.)} \]
le signe $\EISprod$ s'étendant à tous les $r$. Supposant que $n$, ainsi que $m$, soit un nombre premier complexe impair et que le système de résidus pour le module $n$ soit aussi distribué en quatre groupes tels que leurs termes généraux sont représentés par $\varrho$, $i\varrho$, $-\varrho$, $-i\varrho$, on aura d'une manière analogue
\[ m^{\frac{1}{4}(q-1)} \equiv \EISprod \left\{ \frac{\mathrm{sin\,am}\,\frac{m\varrho\omega}{n}}{\mathrm{sin\,am}\,\frac{\varrho\omega}{n}} \right\} \;(\mathrm{mod.}\,n), \tag*{(2.)} \]
$q$ étant la norme de $n$ et la multiplication se rapportant à toutes les valeurs de $\varrho$.

Nous avons déjà remarqué qu'on peut exprimer $\mathrm{sin\,am}\,mv$ et par conséquent aussi $\frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v}$ par une fonction rationelle de $\mathrm{sin\,am}\,v$. Il existe entre le numérateur et le dénomiteur\Sic{185} de cette fonction rationelle, qui sont du degré $p-1$, une relation remarquable qui dépend du résidu de $m$ par rapport au module $2+2i$. Cette relation se réduit à sa plus simple forme si l'on suppose \emph{$m$ primaire}, c'est à dire $\equiv 1 \;(\mathrm{mod.}\,2+2i)$; dans ce cas la valeur de $\frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v}$ prend la forme $\frac{\varphi(x)}{x^{p-1}\varphi\left(\frac{1}{x}\right)}$, $x$ étant $= \mathrm{sin\,am}\,v$ et $\varphi(x)$ une fonction entière de $x$ du degré $p-1$. En effet, supposant la fraction $\frac{\varphi(x)}{\psi(x)}$ réduite à sa plus simple expression et le coëfficient de la plus haute puissance dans le numérateur égal à l'unité, ce qui est permis, si l'on fait
\[ \frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v} = \frac{\varphi(x)}{\psi(x)}, \]
l'expression $y = x\,\frac{\varphi(x)}{\psi(x)}$ qui s'évanouit avec $x$, satisfera à l'équation différentielle $\frac{dy}{\sqrt{(1-y^4)}} = \frac{m\,dx}{\sqrt{(1-x^4)}}$, d'où l'on voit que tous les exposants des différentes puissances dans $\varphi(x)$ et dans $\psi(x)$ sont des multiples de \emph{quatre;} posant \Pg{29:182}$y = \frac{1}{\eta}$, $x = \frac{1}{i^{\mu}\xi}$, où $\mu$ désigne un entier indéterminé, l'équation différentielle que nous venons d'écrire se changera par cette substitution en $\frac{i^{\mu}\,d\eta}{\sqrt{(\eta^4 - 1)}} = \frac{m\,d\xi}{\sqrt{(\xi^4 - 1)}}$ et on pourra disposer de $\mu$ de manière que $\frac{d\eta}{\sqrt{(1 - \eta^4)}} = \frac{m\,d\xi}{\sqrt{(1 - \xi^4)}}$. Cette dernière équation sera donc satisfaite par l'intégrale $\eta = i^{\mu}\xi\frac{\psi\left(\frac{1}{\xi}\right)}{\varphi\left(\frac{1}{\xi}\right)}$, et comme il est facile de voir que celle-ci, réduite à la forme $i^{\mu}\xi\frac{\xi^{p-1}\psi\left(\frac{1}{\xi}\right)}{\xi^{p-1}\varphi\left(\frac{1}{\xi}\right)}$, doit coïncider avec l'intégrale $y$ qui satisfait à la même équation différentielle, on pourra, à une unité complexe près, égaler entre eux séparément les numérateurs et les dénominateurs des deux intégrales dont il s'agit. Cela donne $\psi(x) = i^{\nu}x^{p-1}\varphi\left(\frac{1}{x}\right)$, $\nu$ étant un entier réel. Pour en déterminer la valeur, il suffira de donner à $v$ une valeur particulière. Posant p. e. $v = \frac{1}{4}\omega$, on trouvera $x = \mathrm{sin\,am}\,\frac{1}{4}\omega = 1$ et $\mathrm{sin\,am}\,\frac{1}{4}(m\omega) = \frac{\varphi(1)}{i^{\nu}\varphi(1)} = i^{-\nu}$; or pour une valeur primaire de $m$ on a $\mathrm{sin\,am}\,\frac{1}{4}(m\omega) = +1$ (Tome II. Page 111 de ce journal) et par suite $i^{\nu} = 1$, donc on a définitivement $\frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v} = \frac{\varphi(x)}{x^{p-1}\varphi\left(\frac{1}{x}\right)}$, pour une valeur \emph{primaire} de $m$; ce qu'il s'agissait de prouver.

Si donc on suppose que $m$ et $n$ tous les deux soient $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$, et qu'on fasse
\begin{gather*}
\frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v} = \frac{\varphi(x)}{x^{p-1}\varphi\left(\frac{1}{x}\right)}, \qquad \frac{\mathrm{sin\,am}\,nv}{\mathrm{sin\,am}\,v} = \frac{f(x)}{x^{q-1}f\left(\frac{1}{x}\right)}, \\
\mathrm{sin\,am}\,\frac{r\omega}{m} = \alpha, \qquad \mathrm{sin\,am}\,\frac{\varrho\omega}{n} = \beta,
\end{gather*}
les racines de l'équation $\varphi(x) = 0$ seront données par $\pm\alpha$, $\pm i\alpha$, et celles de l'équation $f(x) = 0$ par $\pm\beta$, $\pm i\beta$, de sorte qu'on peut écrire
\[ \frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v} = \frac{\EISprod(x^4 - \alpha^4)}{\EISprod(1 - \alpha^4x^4)}, \qquad \frac{\mathrm{sin\,am}\,nv}{\mathrm{sin\,am}\,v} = \frac{\EISprod(x^4 - \beta^4)}{\EISprod(1 - \beta^4x^4)}. \]
De là et des deux formules (1.) et (2.) on tire
\[ n^{\frac{1}{4}(p-1)} \equiv \frac{\EISprod(\alpha^4 - \beta^4)}{\EISprod(1 - \beta^4\alpha^4)} \;(\mathrm{mod.}\,m), \tag*{(3.)} \]
\Pg{29:183}%
\[ m^{\frac{1}{4}(q-1)} \equiv \frac{\EISprod(\beta^4 - \alpha^4)}{\EISprod(1 - \alpha^4\beta^4)} \;(\mathrm{mod.}\,n), \tag*{(4.)} \]
où il faut combiner chaque valeur de $\alpha$ avec chaque valeur de $\beta$. Le nombre de ces combinaisons étant $\frac{1}{4}(p - 1)\frac{1}{4}(q - 1)$, la seule inspection des formules (3.) et (4.) suffit pour en conclure immédiatement le théorème fondamental sur les résidus biquadratiques.

\Sec{§.~3. Remarques.}{§ 3. Remarques.}

Pour démontrer la loi de réciprocité relative aux résidus cubiques, il n' y a qu'à mettre à la place de l'équation différentielle $dx = dv\sqrt{(1 - x^4)}$ celle-ci $dx = dv\sqrt{(1 - x^3)}$ ou celle-ci $dx = dv\sqrt{(x(1 - x^3))}$; et au lieu de prendre des nombres complexes de la forme $a + bi$, il n'y a qu'à considérer des nombres qui se composent des racines de l'équation $\zeta^2 + \zeta + 1 = 0$; au reste la marche de la démonstration est parfaitement analogue à celle que nous venons de suivre pour les résidus biquadratiques. Par cette raison et comme nous croyons avoir exposé clairement l'esprit de notre méthode, nous remettons à une autre occasion l'examen plus détaillé et les recherches ultérieures que nous avons entreprises sur ces applications de l'algèbre à l'arithmétique. Nous traiterons alors surtout des résidus de puissances supérieures, dont les théorèmes fondamentaux dépendent de l'élimination de plusieurs variables entre trois ou un plus grand nombre d'équations algèbriques.

Il se pourrait qu'on n'approuvât pas l'usage des fonctions circulaires et elliptiques dans les raisonnement\Sic{186} arithmétiques; mais il y a à observer que ces fonctions n'y entrent que d'une manière pour ainsi dire \emph{symbolique}, et qu'il serait possible de les en chasser complétement sans détruire la substance et le fond des démonstrations. Pour faire voir cela rélativement aux résidus quadratiques, reprenons la congruence $q^{\frac{1}{2}(p-1)} \equiv \boldsymbol{C}\EISprod(\alpha^2 - \beta^2) \;(\mathrm{mod.}\,p)$, où toutes les lettres doivent avoir la même signification que dans le §.~1. Cette formule donnant le charactère quadratique de $q$ par rapport à $p$, tout depend essentiellement du signe du second membre. Si donc on met à la place des $\alpha$ et des $\beta$ d'autres quantités $\alpha'$, $\beta'$ soumises à la seule condition que $\alpha'^2 - \beta'^2$ ait toujours le même signe que $\alpha^2 - \beta^2$, le produit $\boldsymbol{C}\EISprod(\alpha'^2 - \beta'^2)$ exprimera toujours par son signe le caractère de $q$. Nous sommes donc conduits à ce théorème remarquable:

„Si l'on construit une courbe fermée quelconque, mais symmétrique par rapport à deux axes perpendiculaires, de sorte qu'elle ait quatre parties \Pg{29:184}congrus\Sic{187}, dont les ordonnées vont en augmentant dans le premier quart: qu'on divise alors la circonférence de cette courbe en $p$ et en $q$ parties égales et qu'on désigne par $\alpha$ et par $\beta$ resp. les ordonnées positives qui correspondent à ces deux divisions, je dis que $q$ sera ou ne sera pas résidu quadratique de $p$ selon que le produit $(-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)}\EISprod(\alpha^2 - \beta^2) = \EISprod(\beta^2 - \alpha^2)$ pour lequel chaque valeur de $\alpha$ est à combiner avec chaque valeur de $\beta$, aura le signe \emph{plus} ou le signe \emph{moins}.”

Ce théorème, dont la loi de réciprocité est une conséquence immédiate, peut se démontrer d'une manière purement arithmétique. Il existe quelque chose d'analogue mais plus compliquée\Sic{188} pour les résidus cubiques et biquadratiques, et on peut dire que pour la démonstration des lois de réciprocité qui s'y rapportent, on n'a nullement besoin de la formule de multiplication des fonctions elliptiques. Cependant il ne parait pas toujours préférable d'éviter dans les recherches arithmétiques les fonctions analytiques, surtout quand on voit à postériori qu'elles n'entrent pas essentiellement dans les démonstrations et qu'elles servent seulement à fixer les idées et à abréger les conclusions.

\Closing{Berlin, 13. Février 1845.}

\par\Needspace{28\baselineskip}%
\Paper{E30}{14}{Beiträge zur Theorie der elliptischen Functionen. I. Ableitung des biquadratischen Fundamentaltheorems aus der Theorie der Lemniscatenfunctionen, nebst Bemerkungen zu den Multiplications- und Transformationsformeln.}{(Von Herrn Dr. phil. G. \emph{Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 30 (1846), pp.~185--210 (\emph{Mathematische Werke}, no.~28a)}{Crelle 30 (1846)}{Beiträge zur Theorie der elliptischen Functionen. I. Ableitung des biquadratischen Fundamentaltheorems aus der Theorie der Lemniscatenfunctionen, nebst Bemerkungen zu den Multiplications- und Transformationsformeln.}%
\EIShyph{german}%
\par\Needspace{5\baselineskip}%
\Pg{30:185}%
\Keep\Sec{1.}{1.}

Wenn $a + bi = m$ irgend eine ungerade complexe ganze Zahl vorstellt, und $a^2 + b^2 = p = \boldsymbol{N}(m)$ gesetzt wird, so ist das Integral der Differenzialgleichung
\[
\tag*{(1.)} \frac{\partial y}{\sqrt{(1 - y^4)}} = (a + bi)\cdot\frac{\partial x}{\sqrt{(1 - x^4)}},
\]
wenn $y$ mit $x$ zugleich verschwinden soll, von der Form:
\[
\tag*{(2.)} y = x\,\frac{\boldsymbol{A}_0 + \boldsymbol{A}_1 x^4 + \boldsymbol{A}_2 x^8 + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)} x^{p-1}}{1 + \boldsymbol{B}_1 x^4 + \boldsymbol{B}_2 x^8 + \EISdots{4} + \boldsymbol{B}_{\frac{1}{4}(p-1)} x^{p-1}} = \frac{\boldsymbol{U}}{\boldsymbol{V}},
\]
wo die Coëfficienten $\boldsymbol{A}_0$, $\boldsymbol{A}_1$ etc. $\boldsymbol{B}_1$ etc. \emph{ganze complexe} Zahlen sind. In dieser Form des Integrals werden Zähler und Nenner keinen algebraischen und selbst keinen numerischen gemeinschaftlichen Theiler haben. Es kommt darauf an, die noch unbekannten ganzen Coëfficienten zu finden, oder wenigstens diejenigen ihrer Eigenschaften zu entdecken, welche hier nöthig sein werden.

Man zeigt leicht, daß $\boldsymbol{A}_0 = m$ ist; denn $\boldsymbol{A}_0$ ist der Werth von $\frac{y}{x}$ für $x = 0$, also $\boldsymbol{A}_0 = \frac{\partial y}{\partial x}$ für $x = 0$; nun verschwindet $y$ mit $x$ zugleich, also giebt die Differenzialgleichung (1.) für $x = 0$, $\frac{\partial y}{\partial x} = m$.

Setzt man in (1.) und (2.) $x = \frac{1}{i^\mu \xi}$, $y = \frac{1}{\eta}$, und disponirt über die ganze Zahl $\mu$ auf passende Weise, so erhält man
\begin{gather*}
\frac{\partial \eta}{\sqrt{(1 - \eta^4)}} = m\,\frac{\partial \xi}{\sqrt{(1 - \xi^4)}}, \\
\eta = i^\mu \xi\,\frac{\boldsymbol{B}_{\frac{1}{4}(p-1)} + \boldsymbol{B}_{\frac{1}{4}(p-5)} \xi^4 + \EISdots{4} + \boldsymbol{B}_1 \xi^{p-5} + \xi^{p-1}}{\boldsymbol{A}_{\frac{1}{4}(p-1)} + \boldsymbol{A}_{\frac{1}{4}(p-5)} \xi^4 + \EISdots{4} + \boldsymbol{A}_1 \xi^{p-5} + \xi^{p-1}\Sic{189}};
\end{gather*}
\Pg{30:186}also ist auch
\[ y = i^{\mu}\, x\, \frac{\boldsymbol{B}_{\frac{1}{4}(p-1)} + \EISdots{4} + x^{p-1}}{\boldsymbol{A}_{\frac{1}{4}(p-1)} + \EISdots{4} + \boldsymbol{A}_0\, x^{p-1}} \tag*{(3.)} \]
ein Integral der Differenzialgleichung (1.), und da dieses ebenfalls mit $x$ zugleich verschwindet, mithin mit (2.) identisch sein muß, auch Zähler und Nenner keinen gemeinschaftlichen Theiler haben, so müssen Zähler und Nenner des neuen und des alten $y$ aus (3.) und aus (2.), abgesehen von einer complexen Einheit, einzeln verglichen mit einander übereinstimmen. Eine solche Vergleichung giebt:
\[ \boldsymbol{A}_0 = i^{\nu} \boldsymbol{B}_{\frac{1}{4}(p-1)}, \quad \boldsymbol{A}_1 = i^{\nu} \boldsymbol{B}_{\frac{1}{4}(p-5)}, \quad \EISdots{4}\, \boldsymbol{A}_{\frac{1}{4}(p-5)} = i^{\nu} \boldsymbol{B}_1, \quad \boldsymbol{A}_{\frac{1}{4}(p-1)} = i^{\nu}. \tag*{(4.)} \]
Der Exponent $\nu$ ist eine noch unbestimmte ganze Zahl. Um ihn zu bestimmen und die nachfolgenden Untersuchungen mit größerer Leichtigkeit zu führen, sei allgemein $\varphi(t)$ diejenige Function von $t$, welche mit $t$ zugleich verschwindet und der Differentialgleichung genügt:
\[ \frac{\partial \varphi(t)}{\partial t} = \sqrt{(1 - \varphi(t)^4)}. \]
Außerdem setze man
\[ \omega = 4\int_0^1 \frac{\partial z}{\sqrt{(1 - z^4)}} = \frac{\varGamma(\frac{1}{4})^2}{\sqrt{(2\pi)}}, \text{ so daß } \varphi\left(\frac{\omega}{4}\right) = 1 \text{ wird.} \]
Die Function $\varphi(t)$ ist complex periodisch, und man hat $\varphi(t + k\omega) = \varphi(t)$, wenn $k$ irgend eine ganze complexe Zahl vorstellt. Die Fundamental-Eigenschaften der Function $\varphi$ sind durch die beiden Gleichungen gegeben:
\begin{gather*}
\varphi(it) = i\varphi(t) \quad \mathrm{und} \\
\varphi(t + t') = \frac{\varphi(t)\sqrt{(1 - \varphi(t')^4)} + \varphi(t')\sqrt{(1 - \varphi(t)^4)}}{1 + \varphi(t)^2\, \varphi(t')^2}.
\end{gather*}
Hieraus und aus der erwähnten Periodicität, die sich aus den Fundamentalgleichungen unmittelbar ergiebt, leitet man leicht die Formel ab:
\[ \varphi\left[(2\alpha + 1 + 2\beta i)\frac{\omega}{4}\right] = (-1)^{\alpha+\beta}, \]
wenn $\alpha$ und $\beta$ zwei reelle ganze Zahlen sind. Das Integral (2.) der Differenzialgleichung (1.) läßt sich jetzt in folgender Form schreiben:
\[ \varphi(mt) = \varphi(t) \cdot \frac{\boldsymbol{A}_0 + \boldsymbol{A}_1\, \varphi(t)^4 + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)}\varphi(t)^{p-1}}{1 + \boldsymbol{B}_1\, \varphi(t)^4 + \EISdots{4} + \boldsymbol{B}_{\frac{1}{4}(p-1)}\varphi(t)^{p-1}}. \]
Um nun den Werth von $\nu$ in (4.) zu bestimmen, setze man statt $t$ den speciellen Werth $\frac{\omega}{4}$, so daß $\varphi(t) = 1$ wird: da für diesen Werth, wenn man noch $a$ ungerade $= 2\alpha + 1$, $b$ gerade $= 2\beta$ annimmt, nach dem vorhin Bemerkten \Pg{30:187}$\varphi(mt) = \varphi\left(m\cdot\frac{\omega}{4}\right)$ in $(-1)^{\alpha+\beta}$ übergeht, so erhält man aus der eben geschriebenen Formel
\[
(-1)^{\alpha+\beta} = \frac{\boldsymbol{A}_0 + \boldsymbol{A}_1 + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)}}{1 + \boldsymbol{B}_1 + \EISdots{4} + \boldsymbol{B}_{\frac{1}{4}(p-1)}}
\]
für einen Werth von $m$, dessen reeller Theil ungerade, Coëfficient von $i$ gerade ist, also kommt, wenn man für $\boldsymbol{A}_0$, $\boldsymbol{A}_1$ etc. die Werthe durch die $\boldsymbol{B}$ aus (4.) einsetzt:
\[
(-1)^{\alpha+\beta} = i^{\nu}\frac{\boldsymbol{B}_{\frac{1}{4}(p-1)} + \boldsymbol{B}_{\frac{1}{4}(p-5)} + \EISdots{4} + \boldsymbol{B}_1 + 1}{1 + \boldsymbol{B}_1 + \EISdots{4} + \boldsymbol{B}_{\frac{1}{4}(p-5)} + \boldsymbol{B}_{\frac{1}{4}(p-1)}}, \quad \text{welches } = i^{\nu},
\]
weil Zähler und Nenner hier einander gleich sind und nicht zugleich verschwinden können; mithin $i^{\nu} = (-1)^{\alpha+\beta}$.

Für alle Fälle reicht es hin, $m$ \emph{primär,} nach der von \emph{Gauß} diesem Worte beigelegten Bedeutung, d. h. $\equiv 1\;(\mathrm{mod.}\,2 + 2i)$ zu nehmen, denn alle möglichen complexen ungeraden Zahlen lassen sich aus den primären durch Multiplication mit complexen Einheiten $\pm 1$, $\pm i$ ableiten. Für einen primären Werth von $m$ ist $\alpha + \beta$ gerade, also $i^{\nu} = +1$, mithin werden die Multiplicationsformeln für einen \emph{primären} Werth von $m$, \emph{aber nur für einen solchen,} von der Form:
\begin{gather*}
\varphi(mt) = \varphi(t)\frac{m + \boldsymbol{A}_1\varphi(t)^4 + \EISdots{4} + \varphi(t)^{p-1}}{1 + \boldsymbol{A}_{\frac{1}{4}(p-5)}\varphi(t)^4 + \EISdots{4} + m\varphi(t)^{p-1}}, \tag*{(5.)}\\
y = \frac{mx + \boldsymbol{A}_1 x^5 + \EISdots{4} + x^p}{1 + \boldsymbol{A}_{\frac{1}{4}(p-5)}x^4 + \EISdots{4} + mx^{p-1}} = \frac{\boldsymbol{U}}{\boldsymbol{V}}.
\end{gather*}

Wir kommen jetzt zu einem Satze, welcher die Grundlage für alle Anwendungen der Lemniscatentheilung auf Zahlentheorie zu bilden scheint und welcher um so merkwürdiger ist, da er sich ganz einfach aus der Differenzialgleichung ableiten läßt. Es ist der folgende:

„Wenn $m$ eine \emph{zweigliedrige} complexe \emph{Primzahl,} also $p$ eine reelle Primzahl $\equiv 1\;(\mathrm{mod.}\,4)$ ist, so sind alle Coëfficienten des Zählers $\boldsymbol{U}$ bis auf den letzten, so wie alle Coëfficienten des Nenners $\boldsymbol{V}$ bis auf den ersten durch $m$ theilbar.”

In der That, setzt man $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ in die Differenzialgleichung (1.) ein, so kommt
\[
\boldsymbol{V}\frac{\partial \boldsymbol{U}}{\partial x} - \boldsymbol{U}\frac{\partial \boldsymbol{V}}{\partial x} = m\cdot\frac{\sqrt{(\boldsymbol{V}^4 - \boldsymbol{U}^4)}}{\sqrt{(1 - x^4)}}.
\]
Hieraus folgt einerseits, daß der Ausdruck $\frac{\sqrt{(\boldsymbol{V}^4 - \boldsymbol{U}^4)}}{\sqrt{(1 - x^4)}}$ einer ganzen Function von $x^4$ gleich ist, welche wir durch $\boldsymbol{T}$ bezeichnen wollen. Andrerseits ist $\boldsymbol{V}^4 - \boldsymbol{U}^4$ eine ganze Function von $x^4$ mit \emph{ganzen} complexen Coëfficienten, \Pg{30:188}deren constantes Glied $=1$ ist, und welche für $x^4 = 1$ verschwindet, also ist $\boldsymbol{V}^4 - \boldsymbol{U}^4$ durch $1 - x^4$ theilbar und $\frac{\boldsymbol{V}^4 - \boldsymbol{U}^4}{1 - x^4} = \boldsymbol{T}^2$ eine ganze Function von $x^4$ mit \emph{ganzen} Coëfficienten, deren constantes Glied (erster Coëfficient) $= 1$; mithin muß auch $\boldsymbol{T}$ selbst, welches schon als ganze Function erkannt wurde, lauter \emph{ganze} Coëfficienten haben. Da nun
\[ \boldsymbol{V}\frac{\partial \boldsymbol{U}}{\partial x} - \boldsymbol{U}\frac{\partial \boldsymbol{V}}{\partial x} = m\boldsymbol{T} \]
war, so folgt hieraus
\[ \boldsymbol{V}\frac{\partial \boldsymbol{U}}{\partial x} - \boldsymbol{U}\frac{\partial \boldsymbol{V}}{\partial x} \equiv 0 \;(\mathrm{mod.}\,m), \]
eine Congruenz, welche in dem Sinne zu verstehen, daß jeder Coëfficient in der nach Potenzen von $x$ geordneten linken Seite durch $m$ theilbar ist. Entwickelt man wirklich, nach den Formeln
\begin{align*}
\frac{\partial \boldsymbol{U}}{\partial x} &= \boldsymbol{A}_0 + 5\boldsymbol{A}_1x^4 + 9\boldsymbol{A}_2x^8 + 13\boldsymbol{A}_3x^{12} + \EISdots{4} \\
\frac{\partial \boldsymbol{V}}{\partial x} &= 4\boldsymbol{B}_1x^3 + 8\boldsymbol{B}_2x^7 + 12\boldsymbol{B}_3x^{11} + \EISdots{4},
\end{align*}
so kommt
\begin{align*}
\boldsymbol{V}\frac{\partial \boldsymbol{U}}{\partial x} - \boldsymbol{U}\frac{\partial \boldsymbol{V}}{\partial x} &= \boldsymbol{A}_0 + (-3\boldsymbol{A}_0\boldsymbol{B}_1 + 5\boldsymbol{A}_1)x^4 + (-7\boldsymbol{A}_0\boldsymbol{B}_2 + \boldsymbol{A}_1\boldsymbol{B}_1 + 9\boldsymbol{A}_2)x^8 \\
&\quad + (-11\boldsymbol{A}_0\boldsymbol{B}_3 - 3\boldsymbol{A}_1\boldsymbol{B}_2 + 5\boldsymbol{A}_2\boldsymbol{B}_1 + 13\boldsymbol{A}_3)x^{12} + \mathrm{etc.}
\end{align*}
Da nun hier jeder einzelne Coëfficient durch $m$ theilbar sein soll, und für eine \emph{zweigliedrige Primzahl} $m$ die numerischen Factoren $5, 9, 13, \EISdots{4}, p-4$ nicht durch $m$ aufgehen, so ersieht man, wenn die schon gewonnenen Congruenzen bei jeder folgenden mitbenutzt werden, daß $\boldsymbol{A}_0, \boldsymbol{A}_1, \boldsymbol{A}_2, \EISdots{4}\, \boldsymbol{A}_{\frac{1}{4}(p-5)}$ nothwendig durch $m$ theilbar sein müssen. Z. B. $\boldsymbol{A}_0$ so wie $-3\boldsymbol{A}_0\boldsymbol{B}_1 + 5\boldsymbol{A}_1$ sind durch $m$ theilbar, also auch $5\boldsymbol{A}_1$; aber 5 ist nicht durch $m$ theilbar, also muß es $\boldsymbol{A}_1$ sein; ferner geht $m$ in $-7\boldsymbol{A}_0\boldsymbol{B}_2 + \boldsymbol{A}_1\boldsymbol{B}_1 + 9\boldsymbol{A}_2$ auf, aber auch in $\boldsymbol{A}_0$ und $\boldsymbol{A}_1$, wie eben gefunden, mithin auch in $9\boldsymbol{A}_2$, also in $\boldsymbol{A}_2$, da 9 nicht durch $m$ theilbar, und in derselben Weise fort. Auf den letzten Coëfficienten $\boldsymbol{A}_{\frac{1}{4}(p-1)}$ läßt sich diese Art zu schließen nicht mehr anwenden, da sehr wohl $p\boldsymbol{A}_{\frac{1}{4}(p-1)}$ durch $m$ theilbar sein kann und sein muß, ohne daß $\boldsymbol{A}_{\frac{1}{4}(p-1)}$ es zu sein braucht. Ebenso wenig kann man diese Schlüsse anwenden, wenn $m$ eine \emph{eingliedrige} Primzahl ist: in diesem Falle werden mehrere der Zahlen
\[ 5, 9, 13, \EISdots{4}, p-4 \]
durch $m$ theilbar.

\leavevmode \Pg{30:189}Wir sehen also: „daß für jede primäre \emph{zweigliedrige} complexe \emph{Primzahl} $m$ $\varphi(mt)$ sich auf die Form bringen läßt:
\[ \varphi(mt) = \varphi(t)\cdot\frac{m\mathfrak{F}+\varphi(t)^{p-1}}{1+m\mathfrak{G}}, \tag*{(6.)} \]
wo $\mathfrak{F}$ und $\mathfrak{G}$ \emph{ganze} Functionen von $\varphi(t)^4$ mit \emph{ganzen} complexen Coëfficienten sind.”

\emph{Beispiele}. Für $m = -1+2i$, $p = 5$ wird $y = \frac{(-1+2i)x+x^5}{1+(-1+2i)x^4}$; für $m = 3+2i$, $p = 13$ wird
\[ y = \frac{(3+2i)x+(7-4i)x^5+(-11+10i)x^9+x^{13}}{1+(-11+10i)x^4+(7-4i)x^8+(3+2i)x^{12}}, \]
und man hat
\[ 7-4i = (3+2i)(1-2i), \qquad -11+10i = (3+2i)(-1+4i), \]
so daß
\begin{align*}
\mathfrak{F} &= 1+(1-2i)x^4+(-1+4i)x^8, \\
\mathfrak{G} &= (-1+4i)x^4+(1-2i)x^8+x^{12}.
\end{align*}
Für $m = 1+4i$, $p = 17$ sind die Coëfficienten des Zählers $\boldsymbol{U}$ nach der Reihe:
\begin{gather*}
1+4i, \quad -20-12i=(1+4i)(-4+4i), \quad -10+28i=(1+4i)(6+4i), \\
12-20i=(1+4i)(-4-4i), \quad 1.
\end{gather*}
Um auch davon ein Beispiel zu geben, daß der Satz für Nichtprimzahlen seine Gültigkeit verliert, betrachte man die Coëfficienten des Zählers für $m = 5$, $p = 25$, welche
\[ 5, \ -62, \ -105, \ 300, \ -125, \ 50, \ 1 \]
sind, wo $-62$ nicht durch 5 theilbar ist.

\Sec{2.}{2.}

Ein complexes Restensystem für den (ungeraden, primären) Modul $m$ läßt sich, nach Ausschließung des durch den Modul theilbaren Gliedes, auf viele Arten folgendermaßen gruppiren:
\[ \left\{\begin{array}{l|l|l|l}
r_1 & ir_1 & -r_1 & -ir_1 \\
r_2 & ir_2 & -r_2 & -ir_2 \\
r_3 & ir_3 & -r_3 & -ir_3 \\
\vdots & \quad\vdots & \quad\vdots & \quad\vdots \\
r_{\frac{1}{4}(p-1)} & ir_{\frac{1}{4}(p-1)} & -r_{\frac{1}{4}(p-1)} & -ir_{\frac{1}{4}(p-1)}
\end{array}\right. \tag*{(7.)} \]
Nimmt man nämlich für $r_1$ irgend ein Glied des Restensystems, so sind die vier Zahlen der ersten Horizontalreihe des Schemas unter einander incongruent; erschöpfen sie das Restensystem noch nicht, so nehme man für $r_2$ irgend eines \Pg{30:190}der noch übrig bleibenden Glieder, worauf dann die vier Glieder der zweiten Horizontalreihe unter einander und zu denen der ersten incongruent sein werden; und so weiter fort, bis alle Glieder des Restensystems erschöpft sind\footnote{Beiläufig ergiebt sich hieraus, daß die Norm einer complexen Zahl aus 4ten Wurzeln der Einheit $\equiv 1 \;(\mathrm{mod.}\,4)$ ist; in dem speciellen Falle für 4te Wurzeln der Einheit ist zwar diese Bemerkung von wenig Belang, aber interessant ist, daß sich ein analoger Schluß bei complexen Zahlen aus beliebig hohen Wurzeln der Einheit anwenden läßt.}. Wir nennen diese Gruppirung: \emph{die Eintheilung eines Restensystems in vier \textit{associirte} Theile,} und jeden dieser vier Theile kurz ein \emph{Viertel-Restensystem.} Nachdem man auf irgend eine Art diese Eintheilung vorgenommen hat, kann man alle übrigen Arten daraus ableiten, indem man die Glieder jeder einzelnen Horizontalreihe cyklisch permutirt, so daß die Anzahl der Arten $= 4^{\frac{1}{4}(p-1)}$ wird. Der zuerst von \emph{Gauß} angegebene Gedanke, ein Restensystem in dieser Weise zu theilen, ist ebenso wichtig, als der Begriff der Congruenz selbst, und beruht auf der Betrachtung solcher Zahlen, welche sich zu associirten ebenso verhalten, wie congruente Zahlen zu den gleichen. Mit zwei Worten gesagt, ist ein \emph{Viertelrestensystem} jede Reihe von $\frac{1}{4}(p-1)$ Zahlen, aus welcher man durch Addition von Vielfachen des Moduls und durch Multiplication mit complexen Einheiten \emph{alle} nicht durch den Modul theilbaren Zahlen, und jede nur einmal erzeugen kann.

Nach dieser Vorbemerkung wenden wir uns zu der Betrachtung der Wurzeln der Gleichung $\frac{\boldsymbol{U}}{x} = 0$. $\frac{\boldsymbol{U}}{x}$ ist eine ganze Function von $x^4$ vom $\frac{1}{4}(p-1)$ten Grade, also hat die Gleichung $\frac{\boldsymbol{U}}{x} = 0$, wenn man in ihr $x^4 = z$ als den Unbekannten betrachtet, d. h. die Gleichung
\[ z^{\frac{1}{4}(p-1)} + \boldsymbol{A}_{\frac{1}{4}(p-5)}\, z^{\frac{1}{4}(p-1)-1} + \EISdots{4} + \boldsymbol{A}_1 z + m = 0, \tag*{(8.)} \]
$\frac{1}{4}(p-1)$ Wurzeln $z$, welche, da die Gleichung (8.) folgende $\varphi(mt) = 0$ nach sich zieht, offenbar durch die Formel $z = \varphi\left(\frac{r\omega}{m}\right)^4$ gegeben sind, in der $r$ den Inbegriff der Zahlen $r_1$, $r_2$, \EISdots{4} $r_{\frac{1}{4}(p-1)}$ aus der ersten Verticalcolumne des Schemas (7.) bezeichnet. Da die Coëfficienten der Gleichung (8.) ganz sind, so ist auch jede symmetrische ganze Function ihrer Wurzeln also „\emph{jede} \emph{symmetrische Function} der $\frac{1}{4}(p-1)$ Größen
\[ \varphi\left(\frac{r_1\,\omega}{m}\right)^4, \quad \varphi\left(\frac{r_2\,\omega}{m}\right)^4, \quad \varphi\left(\frac{r_3\,\omega}{m}\right)^4, \quad \mathrm{etc.}, \]
\Pg{30:191}deren Inbegriff durch $\varphi\left(\frac{r\omega}{m}\right)^4$ bezeichnet wird, eine \emph{ganze} complexe Zahl,” und da das Product aller Wurzeln dem positiven oder negativen letzten Coëfficienten gleich ist, je nachdem der Grad der Gleichung eine gerade oder ungerade Zahl ist, so hat man namentlich
\begin{align*}
\EISprod\varphi\left(\frac{r\,\omega}{m}\right)^4 &= (-1)^{\frac{1}{4}(p-1)}\cdot m, \quad \mathrm{oder} \tag*{(9.)}\\
\sqrt[4]{((-1)^{\frac{1}{4}(p-1)}\cdot m)} &= \EISprod\varphi\left(\frac{r\,\omega}{m}\right), \tag*{(9'.)}
\end{align*}
wo sich das Multiplicationszeichen $\EISprod$ auf alle Werthe von $r$ bezieht. Die Wichtigkeit der Formel (9'.) besteht darin, daß sie die einzige ist, durch welche man bis jetzt die \emph{vierte Wurzel aus einer complexen Zahl} so zu sagen \emph{rational} ausdrücken kann; sie vertritt zum Theil die Stelle der \emph{Gaußischen} Formeln in der complexen Theorie. --- Das hier Gesagte gilt übrigens, $m$ mag eingliedrig oder zweigliedrig sein, wenn nur primär.

\Sec{3.}{3.}

Um zu den biquadratischen Resten überzugehen, sei, mit Beibehalten der bisherigen Bezeichnungen, $m$ eine beliebige primäre Primzahl, gleichviel ob eingliedrig oder zweigliedrig, $n$ dagegen eine primäre und zweigliedrige Primzahl, die von $m$ verschieden ist; $p$ und $q$ seien respective die Normen von $m$ und $n$. --- Multiplicirt man alle $r$ mit $n$, so befinden sich die Reste der verschiedenen Producte $nr$ theils unter den $r$, theils unter den $ir$, $-r$, oder $-ir$; man kann also allgemein setzen
\[ nr \equiv i^{\mu} r' \;(\mathrm{mod.}\,m), \]
wo sich die verschiedenen $r'$, die den verschiedenen $r$ entsprechen, alle unter den $r$ befinden, und sämmtlich von einander verschieden sind\footnote{Weil nicht $nr_\sigma \equiv \pm nr_\tau$ oder $\equiv \pm inr_\tau$ sein kann, ohne daß $r_\sigma \equiv \pm r_\tau$ oder $\equiv \pm ir_\tau$ wäre, welches letztere aber der Constructionsweise unseres Schemas (7.) offenbar widerspricht.}, also, wenn auch in anderer Ordnung, mit allen $r$ zusammenfallen. Aus der eben geschriebenen Congruenz folgt wegen der complexen Periodicität der Function $\varphi$ und wegen $\varphi(it) = i\varphi(t)$:
\[ \varphi\left(\frac{n\,r\,\omega}{m}\right) = \varphi\left(\frac{i^{\mu}\,r'\,\omega}{m}\right) = i^{\mu}\,\varphi\left(\frac{r'\,\omega}{m}\right), \qquad i^{\mu} = \frac{\varphi\left(\frac{n\,r\,\omega}{m}\right)}{\varphi\left(\frac{r'\,\omega}{m}\right)}, \]
\Pg{30:192}mithin erhält man, wenn dieser Werth von $i^{\mu}$ in die Congruenz eingesetzt wird, in allen Fällen:
\[ nr \equiv r'\pdot\frac{\varphi\left(\dfrac{nr\omega}{m}\right)}{\varphi\left(\dfrac{r'\omega}{m}\right)}\;(\mathrm{mod.}\,m), \]
und da alle $r'$, wenn auch in anderer Ordnung, mit allen $r$ zusammenfallen, so kommt durch Multiplication über alle $r$:
\[ n^{\frac{1}{4}(p-1)}\EISprod(r) \equiv \EISprod(r)\frac{\EISprod\varphi(nt)}{\EISprod\varphi(t)}\;(\mathrm{mod.}\,m), \]
wo zur Erleichterung des Druckes $t$ statt $\frac{r\omega}{m}$ geschrieben ist. Da nun keine der Zahlen $r$ durch $m$ theilbar ist, so kann man auf beiden Seiten mit $\EISprod(r)$ fortdividiren und erhält
\[ \tag*{(10.)} n^{\frac{1}{4}(p-1)} \equiv \frac{\EISprod\varphi(nt)}{\EISprod\varphi(t)}\;(\mathrm{mod.}\,m), \]
was auch so geschrieben werden kann:
\[ \tag*{(10'.)} \left[\frac{n}{m}\right] = \EISprod\frac{\varphi(nt)}{\varphi(t)}, \]
sobald man durch $\left[\frac{n}{m}\right]$ diejenige \emph{complexe Einheit} bezeichnet, welcher die Potenz $n^{\frac{1}{4}(p-1)}\;(\mathrm{mod.}\,m)$ congruent ist.

Zur weitern Behandlung der in (10'.) für $\left[\frac{n}{m}\right]$ aufgestellten analytischen Formel dient das in §.~1. gefundene Resultat, nach welchem
\[ \frac{\varphi(nt)}{\varphi(t)} = \frac{n\boldsymbol{F}[\varphi(t)^4]+\varphi(t)^{q-1}}{1+n\boldsymbol{G}[\varphi(t)^4]}, \]
weil $n$ als zweigliedrige primäre Primzahl angenommen worden ist; $\boldsymbol{F}$ und $\boldsymbol{G}$ sind ganze Functionen von $\varphi(t)^4$ mit ganzen complexen Coëfficienten. Hiernach kommt wegen (10'.)
\[ \tag*{(11.)} \left[\frac{n}{m}\right]\cdot\EISprod\left\{1+n\boldsymbol{G}\left[\varphi\left(\frac{r\omega}{m}\right)^4\right]\right\} = \EISprod\left\{n\boldsymbol{F}\left[\varphi\left(\frac{r\omega}{m}\right)^4\right]+\varphi\left(\frac{r\omega}{m}\right)^{q-1}\right\}. \]
Die beiden Producte zur Linken und zur Rechten in dieser Formel, in denen sich die Multiplication auf alle Werthe von $r$ bezieht, lassen sich, wenn man die Multiplication ausführt, rein algebraisch nach Potenzen von $n$ ordnen, und man sieht, daß dann jeder Coëfficient dieser Entwickelungen eine symmetrische Function der Größen $\varphi\left(\frac{r\omega}{m}\right)^4$, also nach §.~2. einer ganzen complexen Zahl \Pg{30:193}gleich wird: so daß man erhält
\begin{gather*}
\left[\frac{n}{m}\right]\cdot\{1 + a_1 n + a_2 n^2 + \EISdots{4} + a_{\frac{1}{4}(p-1)}\, n^{\frac{1}{4}(p-1}\} = \\
\EISprod\varphi\left(\frac{r\omega}{m}\right)^{q-1} + b_1 n + b_2 n^2 + \EISdots{4} + b_{\frac{1}{4}(p-1)}\, n^{\frac{1}{4}(p-1)},
\end{gather*}
wo $a_1$, $a_2$ etc., $b_1$, $b_2$ etc. sämmtlich ganze complexe Zahlen, nämlich sämmtlich symmetrische ganze Functionen der Wurzeln der Gleichung (8.) sind. Setzt man hier für $\EISprod\varphi\left(\frac{r\omega}{m}\right)^{q-1}$ den Werth $[(-1)^{\frac{1}{4}(p-1)}m]^{\frac{1}{4}(q-1)}$ aus (9.) und läßt auf beiden Seiten die durch $n$ theilbaren Glieder fort, so steht man am Ziele, denn man bekommt:
\begin{gather*}
\left[\frac{n}{m}\right] \equiv (-1)^{\frac{1}{4}(p-1)\pdot\frac{1}{4}(q-1)}\pdot m^{\frac{1}{4}(q-1)}\;(\mathrm{mod.}\,n),\quad \mathrm{d.\ h.} \\
\left[\frac{n}{m}\right] = (-1)^{\frac{1}{4}(p-1)\pdot\frac{1}{4}(q-1)}\pdot\left[\frac{m}{n}\right]. \tag*{(12.)}
\end{gather*}

Dies ist das \emph{Gaußische} Reciprocitätsgesetz für alle Fälle mit Ausnahme des einzigen, wenn beide Zahlen reell (eingliedrig) sind. In diesem letzteren Falle folgt der Satz unmittelbar ohne Weiteres aus dem \emph{Fermatschen} Satze; denn sind $m$ und $n$ beide reelle Primzahlen $\equiv 3\;(\mathrm{mod.}\,4)$, so sind $m^2$ und $n^2$ ihre Normen und man hat
\begin{gather*}
(\pm m)^{\frac{1}{4}(n^2-1)} = (\pm m^{\frac{1}{4}(n+1)})^{n-1} \equiv 1\;(\mathrm{mod.}\,n),\quad \mathrm{und} \\
(\pm n)^{\frac{1}{4}(m^2-1)} = (\pm n^{\frac{1}{4}(m+1)})^{m-1} \equiv 1\;(\mathrm{mod.}\,m),\quad \mathrm{also}\ \left[\frac{m}{n}\right] = \left[\frac{n}{m}\right].
\end{gather*}

Um dem Reciprocitätssatze (12.) die Form zu geben, in welcher \emph{Gauß} ihn dargestellt hat, darf man nur bemerken, daß für $m = a + bi$, $p = a^2 + b^2$, $\frac{1}{4}(p-1) = \frac{1}{4}(a^2-1) + \frac{1}{4}b^2 = \frac{1}{4}(a^2-1) + (\frac{1}{2}b)^2$ wird, und daß $a^2$ als Quadrat einer ungeraden Zahl $\equiv 1\;(\mathrm{mod.}\,8)$, mithin $\frac{1}{4}(a^2-1)$ gerade ist, also $\frac{1}{4}(p-1) \equiv (\frac{1}{2}b)^2 \equiv \frac{1}{2}b\;(\mathrm{mod.}\,2)$ wird. Da $a + bi$ primär ist, so hat man $\frac{1}{2}b \equiv \frac{1}{2}(a-1)\;(\mathrm{mod.}\,2)$, also auch $\frac{1}{4}(p-1) \equiv \frac{1}{2}(a-1)\;(\mathrm{mod.}\,2)$; setzt man ebenso $n = c + di$, so ist auf dieselbe Weise $\frac{1}{4}(q-1) \equiv \frac{1}{2}(c-1)\;(\mathrm{mod.}\,2)$, also kann man in (12.) statt $\frac{1}{4}(p-1)\pdot\frac{1}{4}(q-1)$ auch $\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)$ schreiben; man erhält so
\[
\left[\frac{n}{m}\right] = (-1)^{\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)}\pdot\left[\frac{m}{n}\right];
\]
und dies ist die \emph{Gaußische} Form des Satzes.

Zu bemerken ist noch, daß aus der Verbindung der Formeln (9'.) und (10'.)
\Pg{30:194}%
\begin{gather*}
\varPi\varphi\left(\frac{r\omega}{m}\right) = \sqrt[4]{((-1)^{\frac{1}{4}(p-1)}m)},\\
\varPi\varphi\left(\frac{nr\omega}{m}\right) = \left[\frac{n}{m}\right]\cdot\varPi\varphi\left(\frac{r\omega}{m}\right), \quad \text{die folgende hervorgeht}\\
\varPi\varphi\left(\frac{nr\omega}{m}\right) = \left[\frac{n}{m}\right]\sqrt[4]{((-1)^{\frac{1}{4}(p-1)}m)}.
\end{gather*}
Die erste dieser drei zuletzt geschriebenen Formeln gilt für ein beliebiges primäres $m$, die beiden übrigen dagegen nur für Primzahlen $m$; $n$ ist ganz beliebig, nur nicht durch $m$ theilbar; $r$ durchläuft bei der Multiplication ein Viertelrestensystem (mod. $m$).

\Sec{4.}{4.}

Es möchte hier nicht am unrechten Platze sein, eine einfache Methode anzugeben, nach welcher man die Coëfficienten in dem Zähler und Nenner der Multiplicationsformeln für die Lemniscate berechnen kann. --- Die complexe ganze Zahl $m$ wird hier nur der einzigen Beschränkung unterworfen, primär, d. h. $\equiv 1\;(\mathrm{mod.}\,2+2i)$ zu sein.

Sei
\[ \frac{\partial x}{\partial t} = \sqrt{(1-x^4)} \quad \mathrm{und} \quad \frac{\partial y}{\partial t} = m\sqrt{(1-y^4)}, \tag*{(1.)} \]
welche beiden Gleichungen die Stelle der einzigen $\frac{\partial y}{\partial x} = \frac{m\sqrt{(1-y^4)}}{\sqrt{(1-x^4)}}$ vertreten, so ist
\[ y = \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{x^p + \boldsymbol{B}_1 x^{p-4} + \EISdots{4} + \boldsymbol{A}_1 x^5 + mx}{mx^{p-1} + \boldsymbol{A}_1 x^{p-5} + \EISdots{4} + \boldsymbol{B}_1 x^4 + 1}. \]
Betrachtet man in der Gleichung
\begin{gather*}
\boldsymbol{U} - \boldsymbol{V}y = 0, \quad \text{d. h.}\\
x^p - my\cdot x^{p-1} + \boldsymbol{B}_1 x^{p-4} - \boldsymbol{A}_1 y\cdot x^{p-5} + \EISdots{4} + mx - y = 0 \tag*{(2.)}
\end{gather*}
$x$ als Function von $y$, so geben die $p$ Wurzeln dieser Gleichnng\Sic{190}, welche wir durch
\[ x_1,\; x_2,\; x_3,\; \EISdots{4}\, x_p \tag*{(3.)} \]
bezeichnen, $p$ Functionen von $y$, welche sämmtlich den Differenzialgleichungen (1.) genügen. Jede symmetrische Function der Größen $x_1$, $x_2$ etc. läßt sich durch die Coëfficienten der Gleichung (2.) ausdrücken, und könnte man umgekehrt jede symmetrische Function dieser Größen auf irgend einem Wege direct bestimmen, so hätte man auch die Coëfficienten der Gleichung (2.), also auch die Coëfficienten des Zählers und Nenners $\boldsymbol{A}_1$ etc. $\boldsymbol{B}_1$ etc.

\leavevmode \Pg{30:195}Da in der Gleichung (2.) der Coëfficient von $x^{p-1}$ gleich $-my$, der von $x^{p-2}$ \emph{Null} ist, so ist die Summe der Größen (3.) $= my$, die Summe ihrer Combinationen zu zweien $=0$, folglich auch die Summe ihrer Quadrate $= m^2 y^2$; dieses sehr bekannte Resultat mag so geschrieben werden
\[ \EISsum x = my, \qquad \EISsum x^2 = m^2 y^2, \tag*{(4.)} \]
indem allgemein durch $\EISsum \boldsymbol{F}(x)$ die Summe
\[ \boldsymbol{F}(x_1) + \boldsymbol{F}(x_2) + \EISdots{4} + \boldsymbol{F}(x_p) \]
bezeichnet wird.

Durch fortgesetztes Differenziiren der (4.) wird es gelingen, alle symmetrischen Verbindungen der Größen (3.) zu bestimmen; da sich indessen alle symmetrischen Verbindungen in die \emph{Potenzsummen} ausdrücken lassen, so genügt es, diese letzteren zu finden; es seien die Potenzsummen der Größen (3.) durch $\boldsymbol{S}_0$, $\boldsymbol{S}_1$, $\boldsymbol{S}_2$ etc. bezeichnet, so daß
\[ \boldsymbol{S}_\mu = \EISsum x^\mu = x_1^\mu + x_2^\mu + \EISdots{4} + x_p^\mu; \]
$\boldsymbol{S}_0$ ist $= 1 + 1 + \EISdots{4} + 1 = p$.

In der Trigonometrie besteht eines der wichtigsten Principien, durch welches man zu \emph{linearen Ausdrücken} gelangt, in der Entwicklung der Potenzen von Kreisfunctionen nach Sinus oder Cosinus vielfacher Bogen; da dieses Hülfsmittel bei den elliptischen Functionen fehlt, so hat \emph{Jacobi} in seinen \emph{Fundamenten} ein anderes angegeben, welches sich auf die Möglichkeit gründet, die höheren Differenzialquotienten elliptischer Functionen durch die Potenzen dieser Functionen, und umgekehrt die Potenzen durch die Differenzialquotienten \emph{linear} auszudrücken. Wie mancher schöne mathematische Gedanke wegen Mangel an analytischen Arbeitskräften unfruchtbar bleibt, so scheint auch dieses Princip, außer der von \emph{Jacobi} gemachten Anwendung, nicht weiter benutzt worden zu sein. Bei unserem Probleme hier kann das eben erwähnte Hülfsmittel mit Erfolg angewandt werden. Differenziiren wir nämlich die Gleichungen (4.) $\mu$mal nach $t$, so daß wir erhalten
\[ \EISsum \frac{\partial^\mu x}{\partial t^\mu} = m \frac{\partial^\mu y}{\partial t^\mu}, \qquad \EISsum \frac{\partial^\mu (x^2)}{\partial t^\mu} = m^2 \frac{\partial^\mu (y^2)}{\partial t^\mu}, \tag*{(5.)} \]
verwandeln für gerade Werthe von $\mu$ die Differenzialquotienten rechts vom Gleichheitszeichen in Potenzen von $y$ und setzen dann die Summen links in die Formeln ein, welche die Potenzen von $x$ in die Differenzialquotienten von $x$ oder $x^2$, also auch die Potenzsummen $\EISsum x^\mu$ in die Summen von Differenzialquotienten ausdrücken, so erhalten wir direct die sämmtlichen Potenzsummen $\boldsymbol{S}_\mu$ als Functionen \Pg{30:196}von $y$. Setzt man sodann $y = 0$, so bekommt man hieraus die Potenzsummen derjenigen Größen, welche den Zähler der Multiplicationsformel verschwinden machen.

In der That, differenziirt man die Gleichung $\frac{\partial x}{\partial t} = \sqrt{(1 - x^4)}$ einmal, 3mal, 5mal u. s. w. nach $t$, so kommt
\begin{gather*}
\frac{\partial^2 x}{\partial t^2} = -2x^3, \qquad \frac{\partial^4 x}{\partial t^4} = -12x + 24x^5,\\
\frac{\partial^6 x}{\partial t^6} = 72\cdot(7x^3 - 10x^7), \text{ u. s. w.}
\end{gather*}
Ferner erhält man durch Differenziation der Gleichung $\frac{\partial(x^2)}{\partial t} = 2x\sqrt{(1 - x^4)}$:
\begin{gather*}
\frac{\partial^2 (x^2)}{\partial t^2} = 2 - 6x^4, \qquad \frac{\partial^4 (x^2)}{\partial t^4} = 24(-3x^2 + 5x^6),\\
\frac{\partial^6 (x^2)}{\partial t^6} = 144(-1 + 28x^4 - 35x^8), \quad \text{u. s. w.}
\end{gather*}
Man kann jede folgende Gleichung aus der vorhergehenden ableiten mit Hülfe der Formel
\[
\frac{\partial^2 \psi}{\partial t^2} = (1 - x^4)\cdot\frac{\partial^2 \psi}{\partial x^2} - 2x^3\cdot\frac{\partial \psi}{\partial x}.
\]
Die geraden Differenzialquotienten von $x$, $x^2$ nach $t$ werden also resp. durch ungerade, gerade ganze Functionen von $x$ ausgedrückt; die Gleichungen, welche dies bewirken, seien der Kürze halber durch (\emph{E}.) bezeichnet.

Dieselbe Behandlung der Gleichung $\frac{\partial y}{\partial t} = m\sqrt{(1 - y^4)}$ liefert
\[
\left\{\begin{array}{l}
\dfrac{\partial^2 y}{\partial t^2} = -2m^2 y^3, \qquad \dfrac{\partial^4 y}{\partial t^4} = 12m^4(-y + 2y^5),\\[2ex]
\dfrac{\partial^6 y}{\partial t^6} = 72m^6(7y^3 - 10y^7), \quad \text{u. s. w.,}\\[2ex]
\dfrac{\partial^2 (y^2)}{\partial t^2} = 2m^2(1 - 3y^4), \qquad \dfrac{\partial^4 (y^2)}{\partial t^4} = 24m^4(-3y^2 + 5y^6),\\[2ex]
\dfrac{\partial^6 (y^2)}{\partial t^6} = 144m^6(-1 + 28y^4 - 35y^8), \quad \text{u. s. w.}
\end{array}\right. \tag*{(\textit{F}.)}
\]
Diese Gleichungen, welche wir durch (\emph{F}.) bezeichnen, geben die geraden Differenzialquotienten von $y$ und $y^2$ nach $t$ durch ungerade, resp. gerade ganze Functionen von $y$, und werden mit Hülfe der Formel
\[
\frac{\partial^2 \psi}{\partial t^2} = m^2(1 - y^4)\frac{\partial^2 \psi}{\partial y^2} - 2m^2 y^3 \frac{\partial \psi}{\partial y}
\]
aus einander abgeleitet.

\leavevmode \Pg{30:197}Die Gleichungen (\emph{E}.) lassen sich nach $x^3$, $x^5$, u. s. w., $x^4$, $x^6$, u. s. w. auflösen, und geben dann die ungeraden Potenzen von $x$ in die Differenzialquotienten von $x$, die geraden Potenzen von $x$ in die Differenzialquotienten von $x^2$ ausgedrückt, nämlich:
\[
\left\{\begin{array}{ll}
x^3 = -\frac{1}{2}\frac{\partial^2 x}{\partial t^2}, \qquad & x^5 = \frac{1}{2}x + \frac{1}{24}\frac{\partial^4 x}{\partial t^4}, \ \mathrm{u.\ s.\ w.} \\[2ex]
x^4 = \frac{1}{3} - \frac{1}{6}\frac{\partial^2 (x^2)}{\partial t^2}, \qquad & x^6 = \frac{3}{5}x^2 + \frac{1}{120}\frac{\partial^4 (x^2)}{\partial t^4}, \ \mathrm{u.\ s.\ w.}
\end{array}\right. \tag*{(\textit{G}.)}
\]
Am bequemsten lassen sich die Gleichungen (\emph{G}.) nach der Formel
\[
x^{\mu} = \frac{\mu-3}{\mu-1}x^{\mu-4} - \frac{1}{(\mu-1)(\mu-2)}\,\frac{\partial^2 (x^{\mu-2})}{\partial t^2}
\]
jede aus den beiden vorhergehenden bilden. Diese Formel liefert die Gleichungen (\emph{G}.) mit der größten Leichtigkeit in beliebiger Menge, denn nach ihr darf man nur, um $x^{\mu}$ zu bekommen, in dem Ausdrucke für $x^{\mu-2}$ alle Differenziations-Exponenten um 2 Einheiten erhöhen und das $\frac{1}{(\mu-1)(\mu-2)}$fache dieses so erhaltenen Ausdruckes von dem $\frac{\mu-3}{\mu-1}$fachen des Ausdruckes für $x^{\mu-4}$ subtrahiren.

Setzt man in (\emph{G}.) für $x$ seine Werthe $x_1$, $x_2$ \EISdots{4} $x_p$ und summirt, so erhält man die Gleichungen (\emph{H}.)
\[
\left\{\begin{array}{ll}
\EISsum x^3 = -\frac{1}{2}\EISsum\frac{\partial^2 x}{\partial t^2}, \qquad & \EISsum x^5 = \frac{1}{2}\EISsum x + \frac{1}{24}\EISsum\frac{\partial^4 x}{\partial t^4}, \ \mathrm{u.\ s.\ w.}, \\[2ex]
\EISsum x^4 = \frac{1}{3}p - \frac{1}{6}\EISsum\frac{\partial^2 (x^2)}{\partial t^2}, & \EISsum x^6 = \frac{3}{5}\EISsum x^2 + \frac{1}{120}\EISsum\frac{\partial^4 (x^2)}{\partial t^4}, \ \mathrm{u.\ s.\ w.},
\end{array}\right. \tag*{(\textit{H}.)}
\]
welche nach der Formel
\[
\EISsum x^{\mu} = \frac{\mu-3}{\mu-1}\EISsum x^{\mu-4} - \frac{\partial^2 \EISsum x^{\mu-2}}{(\mu-1)(\mu-2)\partial t^2}
\]
aus einander hervorgehen. --- Setzt man nun endlich in diesen letzteren (\emph{H}.) nach (5.) für
\begin{gather*}
\EISsum x, \qquad \EISsum\frac{\partial^2 x}{\partial t^2}, \qquad \EISsum\frac{\partial^4 x}{\partial t^4}, \quad \mathrm{u.\ s.\ w.\ \ resp.\ \ die\ \ Werthe} \\
m\cdot y, \quad m\cdot\frac{\partial^2 y}{\partial t^2}, \quad m\cdot\frac{\partial^4 y}{\partial t^4}, \quad \textnormal{u.\ s.\ w.,\ \ und\ \ für} \\
\EISsum x^2, \quad \EISsum\frac{\partial^2 (x^2)}{\partial t^2}, \quad \EISsum\frac{\partial^4 (x^2)}{\partial t^4}, \quad \mathrm{u.\ s.\ w.,\ \ resp.\ \ die\ \ Werthe} \\
m^2 y\Sic{191}, \quad m^2\frac{\partial^2 (y^2)}{\partial t^2}, \quad m^2\cdot\frac{\partial^4 (y^2)}{\partial t^4}, \quad \mathrm{u.\ s.\ w.,\ \ so\ \ kommt:}
\end{gather*}\NoteText{Die rechten Seiten dieser Gleichungen (\emph{I}.) sind genau ebenso formirt, wie die der Gleichungen (\emph{H}.) und gehen unmittelbar aus letzteren hervor, wenn man die Summenzeichen $\EISsum$ rechts fortläßt und statt $x$ überall rechts $my$ statt $x^2$, $m^2 y^2$ schreibt.}
\Pg{30:198}%
\[
\left\{\begin{array}{l}
\EISsum x^3 = \boldsymbol{S}_3 = -\frac{1}{2} m \frac{\partial^2 y}{\partial t^2}, \quad \boldsymbol{S}_5 = \frac{1}{2} m y + \frac{m}{24} \frac{\partial^4 y}{\partial t^4}, \text{ u. s. w.,} \\[2ex]
\quad \boldsymbol{S}_4 = \frac{1}{3} p - \frac{m^2}{6} \frac{\partial^2 (y^2)}{\partial t^2}, \qquad \boldsymbol{S}_6 = \frac{3 m^2}{5} y^2 + \frac{m^2}{120} \frac{\partial^4 (y^2)}{\partial t^4}, \text{ u. s. w.,\NoteMark}
\end{array}\right. \tag*{(\textit{I}.)}
\]
und wenn man hier die Differenzialquotienten von $y$ resp. $y^2$ nach (\emph{F}.) in die ungeraden, resp. geraden Potenzen von $y$ umsetzt, so erhält man $\boldsymbol{S}_3$, $\boldsymbol{S}_5$, $\boldsymbol{S}_7$, u. s. w. in ungerade, $\boldsymbol{S}_4$, $\boldsymbol{S}_6$, $\boldsymbol{S}_8$, u. s. w. in gerade ganze Functionen von $y$ ausgedrückt, z. B.
\[
\boldsymbol{S}_3 = m^3 y^3, \quad \boldsymbol{S}_4 = \frac{1}{3}(p - m^4) + m^4 y^4, \text{ u. s. w.}
\]

Nachdem wir so die Natur der Potenzsummen $\boldsymbol{S}_\mu$ erkannt haben, nämlich, daß sie ganze Functionen von $y$ sind, die auf den $\mu$ten Grad steigen, und nur ungerade oder nur gerade Potenzen von $y$ enthalten, je nachdem $\mu$ ungerade oder gerade ist, wollen wir eine Recursionsformel aufstellen, nach der man unmittelbar jede Potenzsumme aus den frühern berechnen kann. --- Da $\boldsymbol{S}_\mu$ eine ganze Function von $y$ vom $\mu$ten Grade ist, so erhält man durch zweimalige Differenziation nach $t$
\[
\frac{\partial^2 \boldsymbol{S}_\mu}{\partial t^2} = \frac{\partial^2 \boldsymbol{S}_\mu}{\partial y^2} \left(\frac{\partial y}{\partial t}\right)^2 + \frac{\partial \boldsymbol{S}_\mu}{\partial y} \cdot \frac{\partial^2 y}{\partial t^2} = m^2 (1 - y^4) \cdot \frac{\partial^2 \boldsymbol{S}_\mu}{\partial y^2} - 2 m^2 y^3 \cdot \frac{\partial \boldsymbol{S}_\mu}{\partial y},
\]
wo $\frac{\partial \boldsymbol{S}_\mu}{\partial y}$ und $\frac{\partial^2 \boldsymbol{S}_\mu}{\partial y^2}$ ebenfalls ganze Functionen von $y$ vom $\mu - 1$ten resp. $\mu - 2$ten Grade sind. Von der andern Seite ist auch $\frac{\partial^2 \boldsymbol{S}_\mu}{\partial t^2} = \EISsum \frac{\partial^2 (x^\mu)}{\partial t^2}$; aber
\begin{align*}
\frac{\partial^2 (x^\mu)}{\partial t^2} &= \mu(\mu - 1) x^{\mu-2} \left(\frac{\partial x}{\partial t}\right)^2 + \mu x^{\mu-1} \cdot \frac{\partial^2 x}{\partial t^2} \\
&= \mu(\mu - 1) x^{\mu-2} (1 - x^4) - 2 \mu x^{\mu+2} \\
&= \mu(\mu - 1) x^{\mu-2} - \mu(\mu + 1) x^{\mu+2}, \quad \mathrm{also} \\
\frac{\partial^2 \boldsymbol{S}_\mu}{\partial t^2} &= \mu(\mu - 1) \boldsymbol{S}_{\mu-2} - \mu(\mu + 1) \boldsymbol{S}_{\mu+2};
\end{align*}
dieser Werth von $\frac{\partial^2 \boldsymbol{S}_\mu}{\partial t^2}$ mit dem vorhin erhaltenen verglichen, liefert
\[
m^2 (1 - y^4) \cdot \frac{\partial^2 \boldsymbol{S}_\mu}{\partial y^2} - 2 m^2 y^3 \cdot \frac{\partial \boldsymbol{S}_\mu}{\partial y} = \mu(\mu - 1) \boldsymbol{S}_{\mu-2} - \mu(\mu + 1) \boldsymbol{S}_{\mu+2};
\]
hieraus folgt, wenn man noch $\mu - 2$ statt $\mu$ setzt:
\Pg{30:199}%
\[ \boldsymbol{S}_\mu = \frac{\mu-3}{\mu-1}\boldsymbol{S}_{\mu-4} + \frac{m^2}{(\mu-1)(\mu-2)}\left\{2y^3\frac{\partial \boldsymbol{S}_{\mu-2}}{\partial y} - (1-y^4)\frac{\partial^2 \boldsymbol{S}_{\mu-2}}{\partial y^2}\right\}. \tag*{(6.)} \]

Dies ist die verlangte Recursionsformel, nach welcher man aus $\boldsymbol{S}_{\mu-4}$ und $\boldsymbol{S}_{\mu-2}$ sogleich $\boldsymbol{S}_\mu$ ableiten kann. Da schon $\boldsymbol{S}_0 = p$, $\boldsymbol{S}_1 = my$, $\boldsymbol{S}_2 = m^2y^2$, $\boldsymbol{S}_3 = m^3y^3$ gefunden worden ist, so leitet man hiernach die folgenden Potenzsummen ab:
\begin{align*}
\boldsymbol{S}_4 &= \tfrac{1}{3}\boldsymbol{S}_0 + \frac{m^2}{2\cdot 3}\left(2y^3\frac{\partial \boldsymbol{S}_2}{\partial y} - (1-y^4)\frac{\partial^2 \boldsymbol{S}_2}{\partial y^2}\right) \\
&= \tfrac{1}{3}p + \frac{m^2}{2\cdot 3}(4m^2y^4 - 2m^2(1-y^4)) = \tfrac{1}{3}(p-m^4) + m^4y^4, \\
\boldsymbol{S}_5 &= \tfrac{1}{2}(m-m^5)y + m^5y^5, \\
\boldsymbol{S}_6 &= \frac{3m^2-3m^6}{5}y^2 + m^6y^6, \text{ u. s. w. z. B. noch} \\
\boldsymbol{S}_8 &= \frac{25p-28m^4+3m^8}{3\cdot 5\cdot 7} + \tfrac{4}{5}(m^4-m^8)y^4 + m^8y^8, \\
\boldsymbol{S}_{10} &= \frac{7m^2-9m^6+2m^{10}}{15}y^2 + \frac{5(m^6-m^{10})}{5}y^6 + m^{10}y^{10}, \\
&\qquad\qquad \text{u. s. w. f.}
\end{align*}

Betrachtet man das Bildungsgesetz dieser Ausdrücke, so wird man leicht die Richtigkeit der folgenden Bemerkungen einsehen. Die Coëfficienten der verschiedenen Potenzen von $y$ in $\boldsymbol{S}_\mu$ sind ganze Functionen von $m$, so daß sich $\boldsymbol{S}_\mu$ als eine ganze Function der beiden Größen $m$ und $y$ betrachten läßt, und zwar kommen nur diejenigen Potenzen sowohl von $m$ als von $y$ vor, deren Exponenten $\equiv \mu \;(\mathrm{mod.}\,4)$; die Norm $p$ erscheint nur, wenn $\mu$ durch 4 theilbar ist, und zwar kommt sie dann nur linear und weder in $m$ noch in $y$ multiplicirt vor; der Coëfficient von $p$ in $\boldsymbol{S}_{4\mu}$ ist
\[ = \frac{1\cdot 5\cdot 9\cdot 13\EISdots{4}(4\mu-3)}{3\cdot 7\cdot 11\cdot 15\EISdots{4}(4\mu-1)}, \]
und der von $m^2y^2$ in $\boldsymbol{S}_{4\mu-2}$ ist
\[ = \frac{3\cdot 7\cdot 11\EISdots{4}(4\mu-5)}{5\cdot 9\cdot 13\EISdots{4}(4\mu-3)}; \]
der Coëfficient von $y^\mu$ in $\boldsymbol{S}_\mu$ ist $= m^\mu$, der von $y^{\mu-4}$, $\dfrac{\mu m^{\mu-4}(1-m^4)}{10}$, der von $y^{\mu-8}$ ebenfalls in $\boldsymbol{S}_\mu$,
\[ = \frac{\mu m^{\mu-8}(1-m^4)[3\mu-2-(3\mu-22)m^4]}{24\cdot 25}, \quad \text{u. s. w.} \]

Man kann, wie schon oben bemerkt, die Potenzsummen $\boldsymbol{S}_\mu$ statt nach Potenzen von $y$ auch nach den Differenzialquotienten von $y$ resp. $y^2$ ordnen. \Pg{30:200}Bei dieser zweiten Darstellung, welche die einfachere ist, geschieht die successive Bildung nach der Formel
\[ \boldsymbol{S}_\mu = \frac{\mu - 3}{\mu - 1}\boldsymbol{S}_{\mu-4} - \frac{m^2}{(\mu - 1)(\mu - 2)}\,\frac{\partial^2 \boldsymbol{S}_{\mu-2}}{\partial u^2}, \tag*{(7.)} \]
wo $\partial u = m\partial t$ gesetzt worden ist, so daß also die Differenzialquotienten von $y$ nach $u$ aus der Gleichung $\frac{\partial y}{\partial u} = \sqrt{(1 - y^4)}$ abzuleiten sind: dieselben ergeben sich demnach, was zu bemerken ist, aus den Differenzialquotienten von $x$ nach $t$, wenn man in diesen letzteren nach geschehener Differenziation $y$ an die Stelle von $x$ setzt, also aus (\emph{E}.), wenn man dort rechts $y$ statt $x$ schreibt. Man erhält hiernach
\begin{gather*}
\boldsymbol{S}_4 = \tfrac{1}{3}p - \tfrac{1}{6}m^4\frac{\partial^2(x^2)}{\partial t^2}, \qquad \boldsymbol{S}_5 = \tfrac{1}{2}mx + \tfrac{1}{24}m^5\frac{\partial^4 x}{\partial t^4}, \\
\boldsymbol{S}_6 = \tfrac{3}{5}m^2 x^2 + \tfrac{1}{120}m^6\frac{\partial^4(x^2)}{\partial t^4}, \quad \mathrm{u.\ s.\ w.},
\end{gather*}
wo nach geschehener Differenziation überall $y$ statt $x$ zu schreiben ist. Da die numerischen Coëfficienten in diesen Ausdrücken genau dieselben sind, wie in (\emph{G}.), so erhalten wir hieraus folgenden allgemeinen Satz:

„Die Summe der $\mu$ten Potenzen $\boldsymbol{S}_\mu$, der Wurzeln der Gleichung $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ ergiebt sich, wenn man $x^\mu$ in die Differenzialquotienten von $x$ oder $x^2$ nach $t$ ausdrückt\footnote{wo $x$ durch die Gleichung $\frac{\partial x}{\partial t} = \sqrt{(1 - x^4)}$ gegeben ist.}, sodann die constanten Glieder mit $p$, die $k$ten Differenzialquotienten von $x$ mit $m^{k+1}$ und die $k$ten Differenzialquotienten von $x^2$ mit $m^{k+2}$ multiplicirt, endlich nach geschehener Differenziation $y$ an die Stelle von $x$ setzt.”

Das Gesetz der Coëfficienten in der Entwickelung von $x^\mu$ ist von \emph{Jacobi} (Fundamenta nova pag.~126 seq.) angegeben worden; er zeigt, daß dieselben aus der Entwickelung der Potenzen von $t$ nach Potenzen von $x$ hervorgehen, also in unserem Falle aus der Entwickelung der Potenzen von $\int_0^x \frac{\partial x}{\sqrt{(1 - x^4)}}$. Bei dieser Gelegenheit will ich einen Druckfehler in den betreffenden Formeln zur Verbesserung anzeigen: in „Fundamenta nova etc.” auf Seite 126 ist statt der Constante in der 15ten Zeile zu lesen:
\[ -\left(\boldsymbol{R}^{(4)}_{n-2}\frac{\boldsymbol{U}^{(2)}}{\varPi 4} + \boldsymbol{R}^{(6)}_{n-3}\frac{\boldsymbol{U}^{(4)}}{\varPi 6} + \EISdots{4} + \frac{\boldsymbol{U}^{(2n-2)}}{\varPi 2n}\right), \]
\Pg{30:201}oder was nach der dortigen Bezeichnung dasselbe ist:
\[ -\left(\boldsymbol{R}^{(4)}_{n-2}\cdot\frac{1}{3\cdot 4}+\boldsymbol{R}^{(6)}_{n-3}\,\frac{\boldsymbol{S}^{(2)}_{1}}{5\cdot 6}+\EISdots{4}+\frac{\boldsymbol{S}^{(2)}_{n-2}}{(2n-1)2n}\right); \]
dort sind die Factoren $\boldsymbol{R}^{(4)}_{n-2}$, $\boldsymbol{R}^{(6)}_{n-3}$, u. s. w. fortgelassen. Diese Constante reducirt sich übrigens für die Lemniscate auf ein einziges Glied und wird, wie schon bemerkt, $=0$ oder $=\frac{1\cdot 5\cdot\,9\EISdots{4}(4\mu-3)}{3\cdot 7\cdot 11\EISdots{4}(4\mu-1)}$. Um die erwähnten Formeln auf die schnellste Weise zu erhalten, setze man in die allgemeine Gleichung
\[ \frac{\partial^2\psi}{\partial t^2}=(1-x^4)\frac{\partial^2\psi}{\partial x^2}-2x^3\frac{\partial\psi}{\partial x} \tag*{($\alpha$.)} \]
zuerst $\psi=\frac{t^n}{n!}$; man erhält dann:
\[ \frac{t^{n-2}}{(n-2)!}=(1-x^4)\,\frac{\partial^2\left(\frac{t^n}{n!}\right)}{\partial x^2}-2x^3\frac{\partial\left(\frac{t^n}{n!}\right)}{\partial x}. \]
Diese Gleichung werde $\mu$mal auf beiden Seiten nach $x$ differenziirt, und nach geschehener Differenziation $x=0$ gesetzt, wobei zu bemerken, daß die Differenzialquotienten von $1-x^4$ mit Ausnahme des 0ten und 4ten und die von $x^3$ mit Ausnahme des dritten verschwinden. Man erhält:
\[ \frac{\partial^\mu\left(\frac{t^{n-2}}{(n-2)!}\right)}{\mu!\,\partial x^\mu}=\frac{\partial^{\mu+2}\left(\frac{t^n}{n!}\right)}{\mu!\,\partial x^{\mu+2}}-\frac{\partial^{\mu-2}\left(\frac{t^n}{n!}\right)}{(\mu-4)!\,\partial x^{\mu-2}}-\frac{2\,\partial^{\mu-2}\left(\frac{t^n}{n!}\right)}{(\mu-3)!\,\partial x^{\mu-2}}, \]
oder:
\[ \frac{\partial^\mu\left(\frac{t^{n-2}}{(n-2)!}\right)}{(\mu-1)!\,\partial x^\mu}=\mu(\mu+1)\,\frac{\partial^{\mu+2}\left(\frac{t^n}{n!}\right)}{(\mu+1)!\,\partial x^{\mu+2}}-\mu(\mu-1)\,\frac{\partial^{\mu-2}\left(\frac{t^n}{n!}\right)}{(\mu-3)!\,\partial x^{\mu-2}}, \tag*{($\beta$.)} \]
für $x=0$. Sodann nehme man in obiger Formel $\psi=x^\mu$, so daß
\[ \frac{\partial^2(x^\mu)}{\partial t^2}=-\mu(\mu+1)\,x^{\mu+2}+\mu(\mu-1)\,x^{\mu-2}. \tag*{($\gamma$.)} \]
Setzt man nun endlich
\begin{gather*}
x^\mu=(-1)^{\frac{1}{2}(\mu-1)}\EISsum_{n=0}\boldsymbol{P}^{(\mu)}_{n}\,\frac{\partial^n x}{\partial t^n},\quad\mathrm{oder}\\
x^\mu=(-1)^{\frac{1}{2}(\mu-2)}\EISsum_{n=0}\boldsymbol{P}^{(\mu)}_{n}\,\frac{\partial^n(x^2)}{\partial t^n}+\mathrm{Const.},
\end{gather*}
je nachdem $\mu$ ungerade oder gerade ist, so erhält man nach ($\gamma$.)
\[ (-1)^{\frac{1}{2}(\mu-1)}\boldsymbol{P}^{(\mu)}_{n-2}=-\mu(\mu+1)(-1)^{\frac{1}{2}(\mu+1)}\boldsymbol{P}^{(\mu+2)}_{n}+\mu(\mu-1)(-1)^{\frac{1}{2}(\mu-3)}\boldsymbol{P}^{(\mu-2)}_{n} \]
\Pg{30:202}resp.
\[ (-1)^{\frac{1}{2}(\mu-2)}\boldsymbol{P}^{(\mu)}_{n-2} = -\mu(\mu+1)(-1)^{\frac{1}{2}\mu}\boldsymbol{P}^{(\mu+2)}_{n} + \mu(\mu-1)(-1)^{\frac{1}{2}(\mu-4)}\boldsymbol{P}^{(\mu-2)}_{n}, \]
also in beiden Fällen:
\[ \boldsymbol{P}^{(\mu)}_{n-2} = \mu(\mu+1)\boldsymbol{P}^{(\mu+2)}_{n} - \mu(\mu-1)\boldsymbol{P}^{(\mu-2)}_{n}. \tag*{($\delta$.)} \]
Dieser Recursionsgleichung genügt nach ($\beta$.)
\[ \boldsymbol{P}^{(\mu)}_{n} = \frac{\partial^{\mu}\left(\frac{t^{n+1}}{(n+1)!}\right)}{(\mu-1)!\,\partial x^{\mu}}, \quad \mathrm{oder} \quad = \frac{\partial^{\mu}\left(\frac{t^{n+2}}{(n+2)!}\right)}{(\mu-1)!\,\partial x^{\mu}} \;(\text{für } x = 0), \tag*{($\varepsilon$.)} \]
und da dieser Werth stimmt, wenn man $\mu = 1$, $\mu = 2$, 3 und 4 setzt, während $n$ allgemein bleibt\footnote{denn für $\mu = 1$, $\mu = 2$ erhält man nach den Werthen von $n$ auf beiden Seiten der Formel 1, 0, 0, 0, etc.; für $\mu = 3$ kommt 0, 0, $\frac{1}{2}$, 0, 0, \EISdots{4}, und für $\mu = 4$: 0, 0, $\frac{1}{6}$, 0, 0, \EISdots{4}}, so gilt er auch für alle Werthe von $\mu$ und $n$, und man erhält:
\[ x^{\mu} = (-1)^{\frac{1}{2}(\mu-1)}\EISsum_{n=0}\frac{1}{(\mu-1)!(n+1)!}\,\frac{\partial^{n}x}{\partial t^{n}}\left(\frac{\partial^{\mu}(t^{n+1})}{\partial x^{\mu}}\right)_{x=0} \tag*{(8.)} \]
oder
\[ = (-1)^{\frac{1}{2}(\mu-2)}\EISsum_{n=0}\frac{1}{(\mu-1)!(n+2)!}\,\frac{\partial^{n}(x^{2})}{\partial t^{n}}\left(\frac{\partial^{\mu}(t^{n+2})}{\partial x^{\mu}}\right)_{x=0} + \boldsymbol{C}, \]
je nachdem $\mu$ ungerade oder gerade ist; übrigens ist $\boldsymbol{C} = 0$ oder $\boldsymbol{C} = \frac{1\cdot 5\cdot 9\EISdots{4}(\mu-3)}{3\cdot 7\cdot 11\EISdots{4}(\mu-1)}$, je nachdem $\mu \equiv 2$ oder $\equiv 0 \;(\mathrm{mod.}\,4)$ ist. Zu bemerken ist, daß in diesen Formeln (8.) diejenigen Coëfficienten von selbst verschwinden, für welche nicht $n + 1$ resp. $n + 2 \equiv \mu \;(\mathrm{mod.}\,4)$ ist.

Für die $\mu$ten Potenzsummen ergiebt sich nun hieraus durch Anwendung des oben aufgestellten allgemeinen Satzes:
\[ \boldsymbol{S}_{\mu} = \EISsum x^{\mu} = (-1)^{\frac{1}{2}(\mu-\sigma)}\EISsum_{n=0}\frac{m^{n+\sigma}}{(\mu-1)!\,(n+\sigma)!}\,\frac{\partial^{\mu}(t^{n+\sigma})}{\partial x^{\mu}}\,\frac{\partial^{n}(y^{\sigma})}{\partial u^{n}} + \boldsymbol{C}p, \tag*{(9.)} \]
wo $\sigma = 1$ oder $= 2$, je nachdem $\mu$ ungerade oder gerade ist, $\frac{\partial y}{\partial u} = \sqrt{(1-y^{4})}$, $\boldsymbol{C} = 0$ für $\mu \equiv 1, 2, 3 \;(\mathrm{mod.}\,4)$, dagegen $\boldsymbol{C} = \frac{1\cdot 5\cdot 9\EISdots{4}(\mu-3)}{3\cdot 7\cdot 11\EISdots{4}(\mu-1)}$ für $\mu \equiv 0$ $(\mathrm{mod.}\,4)$, und wo nach geschehener Differenziation rechts $x = 0$ gesetzt werden muß. --- Man kann auch noch die Summen der negativen Potenzen $\EISsum x^{-\mu}$ erhalten, wenn man $\frac{1}{y}$ statt $y$ schreibt, denn da $y$ in $\frac{1}{y}$ übergeht, wenn $\frac{1}{x}$ \Pg{30:203}statt $x$ gesetzt wird, so erhält man $\EISsum x^{-\mu}$ aus dem Werthe von $\EISsum x^{\mu}$, wenn man in letzterem $\frac{1}{y}$ statt $y$ setzt. --- Aus den allgemeinen Potenzsummen $\boldsymbol{S}_{\mu}$, welche noch das variable $y$ enthalten, ergeben sich speciell die Potenzsummen des Zählers der Multiplicationsformel $\boldsymbol{U} = 0$, welche wir durch $\boldsymbol{S}'_{\mu}$ bezeichnen, wenn man $y = 0$ setzt; wird aber $y = 0$ gesetzt, so kann man in (9.) statt $\frac{\partial^{n}(y^{\sigma})}{\partial u^{n}}$ auch $\frac{\partial^{n}(x^{\sigma})}{\partial t^{n}}$ schreiben, wenn nur dann nach geschehener Differenziation $x = 0$ gesetzt wird. $\boldsymbol{S}'_{\mu}$ verschwindet immer, wenn $\mu \equiv 1, 2,$ oder $3 \;(\mathrm{mod.}\,4)$ ist; dagegen für die durch 4 theilbaren Werthe von $\mu$ erhält man:
\begin{gather*}
\tag*{(10.)} \boldsymbol{S}'_{\mu} = -\EISsum \frac{m^{n+2}}{(\mu - 1)!\,(n+2)!}\,\frac{\partial^{\mu}(t^{n+2})}{\partial x^{\mu}}\,\frac{\partial^{n}(x^{2})}{\partial t^{n}} \qquad \{x = t = 0\} \\
+ \frac{1\cdot 5\cdot 9\EISdots{4}(\mu - 3)}{3\cdot 7\cdot 11\EISdots{4}(\mu - 1)}\,p.
\end{gather*}

Es verschwinden in der Summe alle diejenigen Glieder, für welche nicht $n \equiv 2 \;(\mathrm{mod.}\,4)$ ist, so daß nur diejenigen Potenzen von $m$ bleiben, deren Exponenten durch 4 theilbar sind; man kann also auch setzen:
\[ \tag*{(10'.)} \boldsymbol{S}'_{4\mu} = -\EISsum_{n=1}^{n=\mu} \frac{m^{4n}}{(4\mu - 1)!\,(4n)!}\,\frac{\partial^{4\mu}(t^{4n})}{\partial x^{4\mu}}\,\frac{\partial^{4n-2}(x^{2})}{\partial t^{4n-2}} + \frac{1\cdot 5\EISdots{4}(4\mu - 3)}{3\cdot 7\EISdots{4}(4\mu - 1)}\,p. \]

Es ist zugleich $4\mu$ statt $\mu$ geschrieben worden, weil es sich nur um die durch 4 theilbaren Werthe von $\mu$ handelt. Diese Formeln (10.) oder (10'.) geben die von Null verschiedenen Potenzsummen der Wurzeln der Gleichung
\[ x^{p-1} + \boldsymbol{B}_{1} x^{p-5} + \boldsymbol{B}_{2} x^{p-9} + \EISdots{4} + \boldsymbol{A}_{1} x^{4} + m = 0, \]
und wenn man $\boldsymbol{S}'_{4\mu} = 4\cdot \boldsymbol{T}_{\mu}$ setzt, so stellt offenbar $\boldsymbol{T}_{\mu}$ die Summe der $\mu$ten Potenzen der folgenden Gleichung dar:
\[ z^{\frac{1}{4}(p-1)} + \boldsymbol{B}_{1} z^{\frac{1}{4}(p-1)-1} + \EISdots{4} + \boldsymbol{A}_{1} z + m = 0, \]
welche aus der obigen durch die Substitution $x^{4} = z$ hervorgeht; diese Potenzsummen der Wurzeln der Gleichung in $z$ sind übrigens
\[ \boldsymbol{T}_{\mu} = \frac{1}{4}\boldsymbol{S}'_{4\mu} = \EISsum \varphi\left(\frac{r\,\omega}{m}\right)^{4\mu}, \]
wo $r$ in der Summe ein Viertelrestensystem $(\mathrm{mod.}\,m)$ repräsentirt; hiernach findet man:
\Pg{30:204}%
\begin{align*}
\EISsum\varphi\left(\frac{r\omega}{m}\right)^4 &= \boldsymbol{T}_1 = \frac{p - m^4}{12},\\
\EISsum\varphi\left(\frac{r\omega}{m}\right)^8 &= \boldsymbol{T}_2 = \frac{1}{4}\cdot\frac{1\cdot 5}{3\cdot 7}p - \frac{1}{15}m^4 + \frac{1}{4}\cdot\frac{1}{35}m^8,\\
\EISsum\varphi\left(\frac{r\omega}{m}\right)^{12} &= \boldsymbol{T}_3 = \frac{1}{4}\cdot\frac{1\cdot 5\cdot 9}{3\cdot 7\cdot 11}p - \frac{11m^4\Sic{192}}{3\cdot 4\cdot 25} + \frac{3m^8}{2\cdot 7\cdot 25} - \frac{m^{12}}{2\cdot 3\cdot 11\cdot 25}\\
&\qquad \mathrm{u.\ s.\ w.}
\end{align*}

Aus den Potenzsummen $\boldsymbol{T}_1$, $\boldsymbol{T}_2$, u. s. w. kann man nun die Coëfficienten $\boldsymbol{B}_1$, $\boldsymbol{B}_2$, u. s. w. berechnen, und zwar nach den von \emph{Newton} gegebenen Formeln
\begin{gather*}
\boldsymbol{B}_1 = -\boldsymbol{T}_1, \quad 2\boldsymbol{B}_2 = -\boldsymbol{T}_2 - \boldsymbol{B}_1\boldsymbol{T}_1, \quad 3\boldsymbol{B}_3 = -\boldsymbol{T}_3 - \boldsymbol{B}_1\boldsymbol{T}_2 - \boldsymbol{B}_2\boldsymbol{T}_1,\\
4\boldsymbol{B}_4 = -\boldsymbol{T}_4 - \boldsymbol{B}_1\boldsymbol{T}_3 - \boldsymbol{B}_2\boldsymbol{T}_2 - \boldsymbol{B}_3\boldsymbol{T}_1, \ \mathrm{u.\ s.\ w.}
\end{gather*}
Hiernach findet man z. B.
\begin{align*}
\boldsymbol{B}_1 &= \frac{-p + m^4}{12},\\
\boldsymbol{B}_2 &= \frac{p^2}{2\cdot 144} - \frac{5}{14\cdot 12}p + m^4\left(\frac{-p}{144} + \frac{1}{30}\right) - \frac{m^8}{8\cdot 35\cdot 36}\\
&= \frac{1}{56\cdot 180}(-m^8 - 70m^4p + 35p^2 + 336m^4 - 300p), \ \mathrm{u.\ s.\ w.}
\end{align*}
Auf eine ähnliche Weise findet man die Coëfficienten $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, u. s. w.:
\begin{align*}
\boldsymbol{A}_1 &= \frac{m}{60}(-m^4 - 5p + 6),\\
\boldsymbol{A}_2 &= \frac{m}{56\cdot 180}(-m^8 + 14m^4p + 35p^2 - 84m^4 - 384p + 420), \ \mathrm{u.\ s.\ w.}
\end{align*}
Setzt man, was erlaubt ist,
\[ \boldsymbol{B}_\mu = \alpha_\mu + \beta_\mu m^4 + \gamma_\mu m^8 + \EISdots{4} + \lambda_\mu m^{4\mu}, \]
so erhält man aus der Verbindung von (10$'$.) mit den \emph{Newtonschen} Formeln z. B.
\[ \mu\alpha_\mu = -\frac{1}{4}p\left[\frac{1\cdot 5\EISdots{4}(4\mu-3)}{3\cdot 7\EISdots{4}(4\mu-1)} + \frac{1\cdot 5\EISdots{4}(4\mu-7)}{3\cdot 7\EISdots{4}(4\mu-5)}\alpha_1 + \EISdots{4} + \frac{1\cdot 5}{3\cdot 7}\alpha_{\mu-2} + \frac{1}{3}\alpha_{\mu-1}\right], \]
u. s. w. für $\beta_\mu$, $\gamma_\mu$ etc. ähnliche Formeln.

Wir stellen noch die folgenden Bemerkungen über die Coëfficienten des Zählers und Nenners der Multiplicationsformeln für die Lemniscate zusammen:

\emph{a}) Der allgemeine Coëfficient $\boldsymbol{B}_\mu$ des Nenners ist als eine ganze Function der beiden Variabeln $m^4$ und $p$ von der $\mu$ten Ordnung anzusehen, in welcher das constante Glied fehlt; der allgemeine Coëfficient $\boldsymbol{A}_\mu$ des Zählers ist gleich dem $m$fachen einer ganzen Function $\mu$ter Ordnung der beiden Variabeln $m^4$ und $p$; die Coëfficienten der Potenzen und Producte von $m^4$ und $p$ in diesen ganzen Functionen sind rein \emph{numerisch}, \emph{reell}, und hängen weder von $m$ noch von $p$ ab, ihr Gesetz bleibt noch unbekannt und kann auch auf \Pg{30:205}einem Wege, wie der hier eingeschlagene, schwerlich gefunden werden; man könnte zwar die Werthe von $\boldsymbol{T}_\mu = \frac{1}{4}\boldsymbol{S}'_{4\mu}$ nach (10'.) in die independenten Ausdrücke der Coëfficienten durch die Potenzsummen
\begin{gather*}
\boldsymbol{B}_\mu = \EISsum \frac{(-1)^{\alpha+\beta+\gamma+\EISdots{4}}\, \boldsymbol{T}_1^\alpha\, \boldsymbol{T}_2^\beta\, \boldsymbol{T}_3^\gamma \EISdots{4}}{1^\alpha\cdot 2^\beta\cdot 3^\gamma \EISdots{4}\, \alpha!\, \beta!\, \gamma! \EISdots{4}} \\
\{\text{conditione } \alpha + 2\beta + 3\gamma + \EISdots{4} = n\Sic{193}\}
\end{gather*}
einsetzen, aber ein so erhaltenes Gesetz der Coëfficienten würde ihre Natur mehr verhüllen als entdecken.

\emph{b}) Obgleich in den Coëfficienten die Norm $p$ bis auf den $\mu$ten Grad steigt, so enthalten die aus ihnen gebildeten Potenzsummen der Wurzeln doch $p$ nur \emph{linear} und auch nicht in Potenzen von $m$ multiplicirt.

\emph{c}) Die Coëfficienten brechen, vermöge ihrer Form, von selbst ab, sobald $\mu$ größer als $\frac{1}{4}(p - 1)$ ist. Nach dieser Bemerkung in Verbindung mit \emph{b}) kann man unabhängig von den vorhergehenden Betrachtungen und von der Kenntniß der Potenzsummen eine beliebige Anzahl Coëfficienten berechnen, indem man die in ihnen vorkommenden numerischen Coëfficienten als Unbekannte einführen und so viele Gleichungen bilden kann, als Unbekannte vorhanden sind. $\boldsymbol{B}_1 = \frac{1}{12}(m^4 - p)$ und $\boldsymbol{A}_1 = \frac{1}{60} m(-m^4 - 5p + 6)$ z. B. verschwinden für $m = 1$, und werden $\boldsymbol{B}_1 = -1 \pm 2i$, $\boldsymbol{A}_1 = 1$ für $m = -1 \pm 2i$, $p = 5$; hieraus allein schon hätten diese beiden Coëfficienten gefunden werden können; denn setzte man $\boldsymbol{B}_1 = \alpha m^4 + \beta p$, $\boldsymbol{A}_1 = m(\gamma m^4 + \delta p + \varepsilon)$, so erhält man die fünf Gleichungen
\begin{align*}
\alpha + \beta = 0, \quad & (-1 + 2i)^4 \alpha + 5\beta = -1 + 2i, \\
\gamma + \delta + \varepsilon = 0, \quad & (-1 + 2i)^5 \gamma + 5(-1 + 2i)\delta + (-1 + 2i)\varepsilon = 1, \\
& (-1 - 2i)^5 \gamma + 5(-1 - 2i)\delta + (-1 - 2i)\varepsilon = 1,
\end{align*}
wodurch die 5 Unbekannten $\alpha$, $\beta$, $\gamma$, $\delta$, $\varepsilon$ vollkommen bestimmt sind. Bei späteren Coëfficienten muß man, um eine hinreichende Anzahl Gleichungen zu erhalten, wie schon bemerkt, noch die Eigenschaft \emph{b}) hinzunehmen. Auch bedient man sich hierbei mit Vortheil der Beziehung zwischen den Coëfficienten des Zählers und Nenners (§.~1.).

\emph{d}) Wie oben bewiesen, sind für eine zweigliedrige Primzahl $m$ die Werthe von $\boldsymbol{A}_\mu$ und $\boldsymbol{B}_\mu$ durch $m$ theilbar.

\emph{e}) In $\boldsymbol{B}_\mu$ ist der Coëfficient von $p$, $= \frac{-1}{4\mu}\, \frac{1\cdot 5\cdot 9 \EISdots{4} (4\mu - 3)}{3\cdot 7\cdot 11 \EISdots{4} (4\mu - 1)}$ der Coëfficient von $p^\mu$, $= \frac{(-1)^\mu}{\mu!\, 12^\mu}$, der von $p^{\mu-1}$, $= \frac{5}{14}\, \frac{(-1)^{\mu-1}}{(\mu - 2)!\, 12^{\mu-1}}$. \Pg{30:206}\emph{f}) Wenn man in den Coëfficienten statt $p$ eine \emph{beliebige} Größe setzt, so bleibt die Multiplicationsformel immer noch richtig; Zähler und Nenner brechen aber nur dann ab, wenn $p$ die Norm von $m$ ist.

Ich gebe diesen Versuch, so unvollkommen er auch sein mag, da bei der großen Schwierigkeit des Gegenstandes jeder Beitrag von Interesse sein kann.

Eine brauchbare Formel erhält man noch, wenn man die (9.) auf beiden Seiten nach $t$ differenziirt:
\[ \EISsum(x^{\mu-1}\cdot\sqrt{(1-x^4)}) = \frac{(-1)^{\frac{1}{2}(\mu-\sigma)}}{\mu!}\EISsum\left\{\frac{m^{n+\sigma+1}}{(n+\sigma)!}\left(\frac{\partial^{\mu}(t^{n+\sigma})}{\partial x^{\mu}}\right)_{x=0}\cdot\frac{\partial^{n+1}(y^{\sigma})}{\partial u^{n+1}}\right\}. \tag*{(11.)} \]

\Sec{5.}{5.}

Die Methode des vorigen Paragraphen zur Bestimmung der symmetrischen Functionen der Wurzeln solcher Gleichungen, welche einer gegebenen Differenzialgleichung genügen, erstreckt sich viel weiter, als wir es hier gezeigt haben; sie läßt sich auf mehrere Probleme über elliptische Functionen und noch auf mannigfaltige andere Formen von Integralen algebraischer Functionen anwenden. Hier wollen wir nur noch in aller Kürze mit ihrer Hülfe die symmetrischen Verbindungen der Wurzeln derjenigen Gleichungen bestimmen, welche bei der Transformation elliptischer Functionen mit beliebigen Moduln vorkommen\footnote{Man vergleiche auch besonders die „Notices sur les fonct. ellipt.” von \emph{Jacobi} im 3ten und 4ten Bande des \emph{Crelle}'schen Journals.}.

I. Wenn $\frac{\partial x}{\partial t} = \sqrt{((1-x^2)(1-k^2x^2))}$, also $\frac{\partial^2 x}{\partial t^2} = -(1+k^2)x + 2k^2x^3$, so hat man die allgemeine Gleichung
\[ \frac{\partial^2\psi}{\partial t^2} = \frac{\partial^2\psi}{\partial x^2}(1-(1+k^2)x^2+k^2x^4) + \frac{\partial\psi}{\partial x}(-(1+k^2)x+2k^2x^3), \tag*{(1.)} \]
wo $\psi$ irgend eine Function von $x$ oder von $t$ ist. Setzt man hier zuerst $\psi = x^{\mu}$, sodann $\psi = t^h$, so erhält man:
\begin{gather*}
\frac{\partial^2(x^{\mu})}{\partial t^2} = \mu(\mu+1)\alpha x^{\mu+2} - \mu^2\beta x^{\mu} + \mu(\mu-1)x^{\mu-2}, \tag*{(2.)} \\
h(h-1)t^{h-2} = \frac{\partial^2(t^h)}{\partial x^2}(1-\beta x^2+\alpha x^4) + \frac{\partial(t^h)}{\partial x}(-\beta x+2\alpha x^3), \tag*{(3.)}
\end{gather*}
wo der Kürze halber $k^2 = \alpha$, $1+k^2 = \beta$ gesetzt worden ist. Differenziirt man die letztere Gleichung (3.) $\mu$mal nach $x$ und setzt nach geschehener Differenziation $x = 0$, so kommt
\Pg{30:207}%
\begin{align*}
h(h-1)\frac{\partial^{\mu}(t^{h-2})}{\mu!\,\partial x^{\mu}} &= \frac{\partial^{\mu+2}(t^{h})}{\mu!\,\partial x^{\mu+2}} - \beta\frac{\partial^{\mu}(t^{h})}{(\mu-2)!\,\partial x^{\mu}} + \alpha\frac{\partial^{\mu-2}(t^{h})}{(\mu-4)!\,\partial x^{\mu-2}} \qquad (x = 0)\\
&\phantom{= \frac{\partial^{\mu+2}(t^{h})}{\mu!\,\partial x^{\mu+2}}} - \beta\frac{\partial^{\mu}(t^{h})}{(\mu-1)!\,\partial x^{\mu}} + 2\alpha\frac{\partial^{\mu-2}(t^{h})}{(\mu-3)!\,\partial x^{\mu-2}}
\end{align*}
oder, wenn man reducirt,
\begin{gather*}
\frac{\partial^{\mu}\left(\frac{t^{h-2}}{(h-2)!}\right)}{(\mu-1)!\,\partial x^{\mu}} = \tag*{(4.)}\\
\mu(\mu+1)\frac{\partial^{\mu+2}\left(\frac{t^{h}}{h!}\right)}{(\mu+1)!\,\partial x^{\mu+2}} - \mu^{2}\beta\frac{\partial^{\mu}\left(\frac{t^{h}}{h!}\right)}{(\mu-1)!\,\partial x^{\mu}} + \mu(\mu-1)\alpha\frac{\partial^{\mu-2}\left(\frac{t^{h}}{h!}\right)}{(\mu-3)!\,\partial x^{\mu-2}};
\end{gather*}
wird also $\frac{\partial^{\mu}\left(\frac{t^{h}}{h!}\right)}{(\mu-1)!\,\partial x^{\mu}} = \boldsymbol{R}_{h}^{(\mu)}$ gesetzt für $x = 0$, so hat man
\[ \boldsymbol{R}_{h-2}^{(\mu)} = \mu(\mu+1)\boldsymbol{R}_{h}^{(\mu+2)} - \mu^{2}\beta \boldsymbol{R}_{h}^{(\mu)} + \mu(\mu-1)\alpha \boldsymbol{R}_{h}^{(\mu-2)}. \tag*{(4'.)} \]

II. Vermöge (2.) kann die folgende Entwickelung angenommen werden:
\[ \alpha^{\frac{1}{2}(\mu-\sigma)}x^{\mu} = \EISsum_{h=0} \boldsymbol{P}_{h}^{(\mu)}\frac{\partial^{h}(x^{\sigma})}{\partial t^{h}} - \mathrm{Const.}, \]
wo $\sigma = 1$ oder $= 2$, je nachdem $\mu$ ungerade oder gerade ist; z. B. für $\mu = 1$ ist $x = x$, also $\boldsymbol{P}_{h}^{(1)} = 1$ für $h = 0$ und $= 0$ für $h > 0$; für $\mu = 2$ ist $x^{2} = x^{2}$, also $\boldsymbol{P}_{h}^{(2)} = 1$ für $h = 0$ und $= 0$ für $h > 0$; für $\mu = 3$ ist $\alpha x^{3} = \frac{1}{2}\beta x + \frac{1}{2}\frac{\partial^{2}x}{\partial t^{2}}$, also nimmt $\boldsymbol{P}_{h}^{(3)}$ für die aufeinanderfolgenden Werthe von $h$ die Werthe an: $\frac{1}{2}\beta$, $0$, $\frac{1}{2}$, $0$, $0$, $0$, u. s. w.; für $\mu = 4$ wird
\[ \alpha x^{4} = \frac{2}{3}\beta x^{2} + \frac{1}{6}\frac{\partial^{2}(x^{2})}{\partial t^{2}} - \frac{1}{3}, \]
also sind die Werthe von $\boldsymbol{P}_{h}^{(4)}$ die folgenden: $\frac{2}{3}\beta$, $0$, $\frac{1}{6}$, $0$, $0$, $0$, u. s. w. Setzt man die obige Entwickelung in die Gleichung (2.), so kommt
\[ \boldsymbol{P}_{h-2}^{(\mu)} = \mu(\mu+1)\boldsymbol{P}_{h}^{(\mu+2)} - \mu^{2}\beta \boldsymbol{P}_{h}^{(\mu)} + \mu(\mu-1)\alpha \boldsymbol{P}_{h}^{(\mu-2)}. \tag*{(5.)} \]
Nach (4'.) genügt dieser Relation:
\[ \boldsymbol{P}_{h}^{(\mu)} = \boldsymbol{R}_{h+\sigma}^{(\mu)}, \tag*{(6.)} \]
und wenn diese Übereinstimmung für 4 Anfangswerthe von $\mu$, während $h$ allgemein bleibt, nachgewiesen werden kann, so muß sie allgemein stattfinden, weil $\boldsymbol{P}^{(\mu+2)}$ genau ebenso aus den $\boldsymbol{P}$ mit den oberen Indices $\mu$ und $\mu - 2$ berechnet wird, wie $\boldsymbol{R}^{(\mu+2)}$ aus den $\boldsymbol{R}$ mit den oberen Indices $\mu$ und $\mu - 2$. Diese Übereinstimmung findet in der That für $\mu = 1, 2, 3, 4$ Statt, denn $\boldsymbol{R}_{h+1}^{(1)}$, $\boldsymbol{R}_{h+2}^{(2)}$, $\boldsymbol{R}_{h+1}^{(3)}$, $\boldsymbol{R}_{h+2}^{(4)}$ nehmen für $h = 0, 1, 2, 3, \EISdots{4}$ in inf. die Werthe an resp.:
\Pg{30:208}%
\begin{align*}
\boldsymbol{R}^{(1)}_{h+1} &= 1,\quad 0,\ 0,\ 0,\ 0,\ \EISdots{4},\\
\boldsymbol{R}^{(2)}_{h+2} &= 1,\quad 0,\ 0,\ 0,\ 0,\ \EISdots{4},\\
\boldsymbol{R}^{(3)}_{h+1} &= \tfrac{1}{2}\beta,\ 0,\ \tfrac{1}{2},\ 0,\ 0,\ \EISdots{4},\\
\boldsymbol{R}^{(4)}_{h+2} &= \tfrac{2}{3}\beta,\ 0,\ \tfrac{1}{6},\ 0,\ 0,\ \EISdots{4},
\end{align*}
und diese Werthe stimmen genau mit den obigen Anfangswerthen von $\boldsymbol{P}^{(\mu)}_{h}$ für $\mu = 1, 2, 3$ und $4$; also findet (6.) allgemein Statt. Wir erhalten demnach:
\[
k^{\mu-\sigma}x^{\mu} = \EISsum_{h=0}\boldsymbol{R}^{(\mu)}_{h+\sigma}\frac{\partial^{h}(x^{\sigma})}{\partial t^{h}} - \mathrm{Const.}, \tag*{(7.)}
\]
wo
\[
\boldsymbol{R}^{(\mu)}_{h+\sigma} = \frac{1}{(h+\sigma)!(\mu-1)!}\left(\frac{\partial^{\mu}(t^{h+\sigma})}{\partial x^{\mu}}\right)_{x=0}.
\]
Die Constante wird aus dem besondern Falle $x = 0$, $t = 0$ bestimmt; man findet
\[
\mathrm{Const.} = \EISsum_{h=0}\boldsymbol{R}^{(\mu)}_{h+\sigma}\cdot\left(\frac{\partial^{h}(x^{\sigma})}{\partial t^{h}}\right)_{t=0}.
\]

III. Für jede ungerade Zahl $n$ lassen sich, wie durch \emph{Jacobi} und \emph{Abel} bekannt, mehrere Werthe von $\lambda$ und zugehörige von $\boldsymbol{N}$ angeben, so daß
\[
\frac{\partial y}{\partial t} = \boldsymbol{N}\cdot\sqrt{((1-y^{2})(1-\lambda^{2}y^{2}))} = \boldsymbol{N}\cdot\frac{\partial y}{\partial u}, \qquad \partial u = \boldsymbol{N}\cdot\partial t
\]
wird, während $y$ eine gebrochene rationale Function von $x$ ist, die mit $x$ zugleich verschwindet, und deren Zähler und Nenner auf den $n$ten resp. $n-1$ten Grad steigen. Es sei
\[
y = \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{k}{\boldsymbol{N}\lambda}\,\frac{x^{n}+\boldsymbol{B}x^{n-2}+\boldsymbol{B}_{2}x^{n-4}+\EISdots{4}}{x^{n-1}+\boldsymbol{A}_{1}x^{n-3}+\boldsymbol{A}_{2}x^{n-5}+\EISdots{4}};
\]
daß $y$ diese Form annehmen muß, ergiebt sich unmittelbar durch Einsetzen in die Differenzialgleichung und ist von \emph{Jacobi} an mehreren Orten bemerkt worden. Die Wurzeln der Gleichung
\begin{gather*}
\boldsymbol{U}-\boldsymbol{V}y = 0, \quad \mathrm{d.\ h.}\\
x^{n} - \frac{\boldsymbol{N}\lambda}{k}y\cdot x^{n-1}+\boldsymbol{B}x^{n-2} - \mathrm{etc.} = 0
\end{gather*}
seien durch
\[
x_{1},\ x_{2},\ x_{3},\ \EISdots{4}\, x_{n},
\]
und die Summe
\[
\boldsymbol{F}(x_{1})+\boldsymbol{F}(x_{2})+\boldsymbol{F}(x_{3})+\EISdots{4}+\boldsymbol{F}(x_{n}) \quad \mathrm{durch} \quad \EISsum_{x}\boldsymbol{F}(x)
\]
bezeichnet. Die Summe der Größen $x_{1}, x_{2}, x_{3}, \EISdots{4}\, x_{n}$ ist $= \frac{\boldsymbol{N}\lambda}{k}y$, die Summe ihrer Combinationen zu je zweien $= \boldsymbol{B}$, also die Summe ihrer Quadrate \Pg{30:209}$= \frac{\boldsymbol{N}^2\lambda^2}{k^2}y^2 - 2\boldsymbol{B}$. Hieraus gehen zwei Gleichungen hervor, die sich in die einzige folgende zusammenziehen lassen:
\[
\EISsum_{x} x^\sigma = \frac{\boldsymbol{N}^\sigma\lambda^\sigma}{k^\sigma}y^\sigma - c, \tag*{(8.)}
\]
wo $\sigma = 1$ und $= 2$ zu nehmen, während nach diesen beiden Fällen $c$ resp. $= 0$ oder $= 2\boldsymbol{B}$ zu setzen ist. Die Gleichung (8.) differenziire man auf beiden Seiten $h$mal nach $t$, wobei zu bemerken, daß $\partial u^h = \boldsymbol{N}^h\partial t^h$, so kommt:
\[
\EISsum_{x} \frac{\partial^h(x^\sigma)}{\partial t^h} = \frac{\boldsymbol{N}^{h+\sigma}\lambda^\sigma}{k^\sigma}\,\frac{\partial^h(y^\sigma)}{\partial u^h}; \tag*{(9.)}
\]
für $h = 0$ tritt die Gleichung (8.) an die Stelle von (9.)

IV. Werden jetzt in (7.) für $x$ nach der Reihe die Werthe $x_1$, $x_2$, $x_3$, \EISdots{4} $x_n$ gesetzt, dieselben summirt, und endlich für
\[
\EISsum_{x} \frac{\partial^h(x^\sigma)}{\partial t^h}
\]
die Werthe aus (8.) und (9.) eingesetzt, so kommt:
\[
k^{\mu-\sigma}\EISsum_{x} x^\mu = \EISsum_{h=0}^{h=\mu-\sigma} \boldsymbol{R}^{(\mu)}_{h+\sigma}\frac{\boldsymbol{N}^{h+\sigma}\lambda^\sigma}{k^\sigma}\,\frac{\partial^h(y^\sigma)}{\partial u^h} - n\EISsum_{h=0}^{h=\mu-\sigma} \boldsymbol{R}^{(\mu)}_{h+\sigma}\left(\frac{\partial^h(x^\sigma)}{\partial t^h}\right)_{t=0} - c\boldsymbol{R}^{(\mu)}_{\sigma}; \tag*{(10.)}
\]
$\sigma$ ist, wie schon bemerkt, $= 1$ oder $= 2$, je nachdem $\mu$ ungerade oder gerade ist; die Bedeutung der Coëfficienten $\boldsymbol{R}^{(\mu)}_{h+\sigma}$ ist oben angegeben, und $x$, $y$ rechts werden in $t$ resp. $u$ bestimmt durch die Differenzialgleichungen:
\[
\frac{\partial x}{\partial t} = \sqrt{((1 - x^2)(1 - k^2x^2))} \quad \mathrm{und} \quad \frac{\partial y}{\partial u} = \sqrt{((1 - y^2)(1 - \lambda^2y^2))}.
\]
Da man nach der letzteren die vorkommenden Differenzialquotienten $\frac{\partial^h(y^\sigma)}{\partial u^\sigma\Sic{194}}$ in Potenzen von $y$ umsetzen kann, so giebt die Formel (10.) die $\mu$ten Potenzsummen der Wurzeln der Gleichung $\boldsymbol{U} - \boldsymbol{V}y = 0$ vollständig in ganzen Functionen von $y$ ausgedrückt. Aus den Potenzsummen kann man alle anderen symmetrischen Verbindungen dieser Wurzeln ableiten; man kann also namentlich die Coëfficienten des Zählers und Nenners $\boldsymbol{U}$ und $\boldsymbol{V}$ der Transformationsformel sämmtlich finden, und zwar mit Hülfe der vier Größen
\[
k, \quad \lambda, \quad \boldsymbol{N} \quad \mathrm{und} \quad \boldsymbol{B}.
\]
Dieses letztere schwierige Problem ist zuerst von \emph{Jacobi} auf einem ganz anderen Wege gelöset worden (Band 4.).

Für den Fall der Multiplication ist $n^2$ statt $n$ zu setzen; ferner ist $\boldsymbol{N} = n$, $\lambda = k$ und $\boldsymbol{B} = 0$, also werden dann die symmetrischen Functionen bloß in $n$ und $k$ ohne Hülfe anderer Größen ausgedrückt.

\leavevmode \Pg{30:210}Mit Hülfe des Satzes von \emph{Lagrange} über die Umkehrung der Reihen kann man der Gleichung (10.) mehrere andere Formen geben.

V. Wenn $n$ eine Primzahl ist, so kann man in (9.) statt $\lambda$ seine $n+1$ Werthe und statt $\boldsymbol{N}$ die zugehörigen Werthe setzen. Summirt man dann links und rechts alle diese Werthe von $\lambda$ und $\boldsymbol{N}$, so bekommt man links die analoge Reihe für die Multiplication, die sich wiederum unmittelbar nach (9.) finden läßt, wenn man $\lambda = k$, $\boldsymbol{N} = n$ setzt. Wird nun ferner $t = 0$ und $u = 0$ genommen, so hat man links bloße Functionen von $k$, während rechts symmetrische Verbindungen der Größen $\lambda$ und $\boldsymbol{N}$ stehen. Man kann also auf diese Art unendlich viele symmetrische Verbindungen der transformirten Moduln und der zugehörigen Multiplicatoren in $k$ ausdrücken. Die Coëfficienten der Modulargleichung erhält man aber daraus nicht, weil es sehr schwierig ist, die Werthe der $\boldsymbol{N}$ von denen der $\lambda$ zu trennen.

Dagegen kann man aus den \emph{Newton}schen Formeln alle Coëfficienten eliminiren und eine beliebige Anzahl Gleichungen bilden, welche bloß Potenzsummen und keine Coëfficienten mehr enthalten. Gesetzt man habe $\nu$ solcher Gleichungen gebildet, wo $\nu > 3$ genommen werden muß. Man setze nun in diese $\nu$ Gleichungen die Werthe der Potenzsummen der Wurzeln der Gleichung $\boldsymbol{U} = 0$ ein, welche aus (10.) hervorgehen, wenn man dort rechts nach geschehener Differenziation $y = 0$ setzt. Die $\nu$ Gleichungen enthalten dann außer $k$ noch die drei Größen $\lambda$, $\boldsymbol{N}$ und $\boldsymbol{B}$. Eliminirt man zwischen ihnen $\boldsymbol{N}$ und $\boldsymbol{B}$, so ist der größte gemeinschaftliche Theiler der hieraus hervorgehenden $\nu - 2$ Gleichungen die Modulargleichung; der größte gemeinschaftliche Theiler der aus der Elimination von $\lambda$ und $\boldsymbol{B}$ hervorgehenden $\nu - 2$ Gleichungen ist die Gleichung zwischen $\boldsymbol{N}$ und $k$, und der größte gemeinschaftliche Theiler derjenigen, welche durch die Elimination von $\lambda$ und $\boldsymbol{N}$ entstehen, ist eine Gleichung zwischen $\boldsymbol{B}$ und $k$.

Wir gestehen, daß diese Methode, die Modulargleichung zu finden, allerdings noch einer bedeutenden Ausbildung bedarf, wenn sie nicht für ein \emph{allgemeines} $n$ illusorisch werden soll.

\Closing{Im October 1845.}

\Paper{E31}{}{II. Neuer Beweis der Summationsformeln.}{}{}{Journal für die reine und angewandte Mathematik 30 (1846), pp.~211--214 (\emph{Mathematische Werke}, no.~28b)}{Crelle 30 (1846)}{II. Neuer Beweis der Summationsformeln.}%
\EIShyph{german}%
\leavevmode \Pg{30:211}Die Beweise der Summationsformeln für die elliptischen Functionen müssen immer heuristischer Art sein, indem bei Formeln, deren Richtigkeit man a posteriori durch unmittelbare Substitution zu prüfen vermag, von einer Verification nicht die Rede sein kann. Durch diese ihre heuristische Natur haben jene Beweise den Vorzug, daß sie die Wissenschaft mit Methoden bereichern, welche auch über den augenblicklichen Zweck hinaus von Nutzen sein können. Obgleich daher durch die längst von anderen Mathematikern gegebenen Beweise der hier in Rede stehende Gegenstand als vollständig erledigt betrachtet werden kann, so möchte doch die folgende neue Behandlung desselben, in Rücksicht auf die Methode, nicht als ganz überflüssig erscheinen.

Die Summationsformeln für die Sinus lassen sich auf folgende Weise ableiten. Wenn man $x = \sin t$ als diejenige Function von $t$ definirt, welche mit $t$ zugleich verschwindet und der Differenzialgleichung $\frac{\partial x}{\partial t} = \sqrt{(1 - x^2)}$ genügt, so hat man
\[ \frac{\partial^2 x}{\partial t^2} = -x, \qquad \frac{\partial^3 x}{\partial t^3} = -\sqrt{(1 - x^2)}, \quad \text{u. s. w.,} \]
so daß die geraden Differenzialquotienten von $x$ nach $t$, $= \pm x$, die ungeraden $= \pm\sqrt{(1 - x^2)}$ sind. Da nun nach dem \emph{Taylor}schen Satze, wenn $y = \sin u$ gesetzt wird, $\sin(t + u)$ einer Reihe von folgender Form gleich ist:
\[ \alpha y + \beta \frac{\partial y}{\partial u} + \gamma \frac{\partial^2 y}{\partial u^2} + \delta \frac{\partial^3 y}{\partial u^3} + \mathrm{etc.}, \]
wo die Coëfficienten bloß von $t$ abhängen, so kann man hier alle Glieder mit geraden Differenzialquotienten von $y$ nach $u$ in ein Glied von der Form $\boldsymbol{A}y$, und alle Glieder mit ungeraden Differenzialquotienten in ein Glied von der Form $\boldsymbol{B}\sqrt{(1 - y^2)}$ zusammenziehen, und man erhält:
\[ \sin(t + u) = \boldsymbol{A}y + \boldsymbol{B}\sqrt{(1 - y^2)}, \]
wo $\boldsymbol{A}$ und $\boldsymbol{B}$ nur von $t$ abhängen. Differenziirt man diese Gleichung auf beiden Seiten nach $u$, so kommt
\[ \frac{\partial \sin(t + u)}{\partial u} = \boldsymbol{A}\sqrt{(1 - y^2)} - \boldsymbol{B}y, \]
und setzt man endlich, um $\boldsymbol{A}$ und $\boldsymbol{B}$ zu bestimmen, in diesen beiden Gleichungen $u = 0$, wobei zu bemerken, daß für $u = 0$: $y = 0$, $\sqrt{(1 - y^2)} = 1$, \Pg{30:212}$\sin(t+u) = \sin t = x$, $\frac{\partial \sin(t+u)}{\partial u} = \frac{\partial x}{\partial t} = \sqrt{(1-x^2)}$ wird, so ergiebt sich $\boldsymbol{B} = x$ und $\boldsymbol{A} = \sqrt{(1-x^2)}$, also hat man schließlich
\[ \sin(t+u) = x\sqrt{(1-y^2)} + y\sqrt{(1-x^2)}, \]
wenn $x = \sin t$, $y = \sin u$ ist.

Eine ähnliche Methode soll in den folgenden Zeilen auf die elliptischen Functionen angewandt werden.

Wir definiren die elliptische Function $x = \varphi(t)$, welche mit $t$ zugleich verschwindet, durch die Differenzialgleichnng\Sic{195}
\[ \frac{\partial x}{\partial t} = \varDelta x = \sqrt{(1 - \alpha x^2 + x^4)}; \tag*{(1.)} \]
diese Form geht sogleich in die gewöhnliche über, wenn man $\alpha = k + \frac{1}{k}$ nimmt und $x\sqrt{k}$, resp. $t\sqrt{k}$, an die Stelle von $x$ resp. $t$ setzt. --- Die Gleichung (1.) nach $t$ differenziirt, giebt:
\[ \frac{\partial^2 x}{\partial t^2} = \frac{\partial \varDelta(x)}{\partial t} = -\alpha x + 2x^3. \]
Es sei $\boldsymbol{F}$ irgend eine Function von $x$, so ist
\begin{gather*}
\frac{\partial^2 \boldsymbol{F}}{\partial t^2} = \frac{\partial^2 \boldsymbol{F}}{\partial x^2}\left(\frac{\partial x}{\partial t}\right)^2 + \frac{\partial \boldsymbol{F}}{\partial x}\,\frac{\partial^2 x}{\partial t^2}, \quad \text{d. h.} \\
\frac{\partial^2 \boldsymbol{F}}{\partial t^2} = (1 - \alpha x^2 + x^4)\frac{\partial^2 \boldsymbol{F}}{\partial x^2} + (-\alpha x + 2x^3)\frac{\partial \boldsymbol{F}}{\partial x}. \tag*{(2.)}
\end{gather*}

Wenn $\boldsymbol{F}$ eine \emph{ganze} Function von $x$ ist, so zeigt diese Formel (2.), daß $\frac{\partial^2 \boldsymbol{F}}{\partial t^2}$ ebenfalls eine ganze Function von $x$ sein wird, deren Grad um 2 Einheiten höher ist, als der von $\boldsymbol{F}$; und zwar wird diese neue ganze Function mit $\boldsymbol{F}$ zugleich gerade oder ungerade sein. Nun ist $\frac{\partial^2 x}{\partial t^2}$ eine ganze Function von $x$, also auch jeder gerade Differenzialquotient von $x$ nach $t$ einer ganzen Function von $x$ gleich, und zwar wird dieselbe nur ungerade Potenzen von $x$ enthalten; jeder ungerade Differenzialquotient von $x$ nach $t$ ist dagegen gleich einem Producte aus einer ganzen und geraden Function von $x$ in $\varDelta(x)$. Natürlich gelten dieselben Beziehungen zwischen $y$ und $u$, wenn $\varphi(u) = y$ gesetzt wird, so daß $\frac{\partial^{2\mu} y}{\partial u^{2\mu}} = \boldsymbol{P}$, $\frac{\partial^{2\mu+1} y}{\partial u^{2\mu+1}} = \boldsymbol{Q}\varDelta(y)$, wo $\boldsymbol{P}$ eine ungerade, $\boldsymbol{Q}$ eine gerade ganze Function von $y$ ist.

Man kann nach dem \emph{Taylor}schen Satze folgende Entwickelung annehmen
\[ \varphi(t+u) = \alpha y + \beta\frac{\partial y}{\partial u} + \gamma\frac{\partial^2 y}{\partial u^2} + \delta\frac{\partial^3 y}{\partial u^3} + \mathrm{etc.}, \]
\Pg{30:213}deren Coëfficienten nur von $t$ d. h. von $x$ abhängen. Zufolge des so eben über die Differenzialquotienten von $y$ nach $u$ Bemerkten läßt sich dieser Entwickelung die Form geben:
\[ \varphi(t+u) = \boldsymbol{U}+\boldsymbol{V}\varDelta(y). \]
$\boldsymbol{U}$ und $\boldsymbol{V}$ sind Reihen, welche nach ganzen Potenzen von $y$ fortlaufen, $\boldsymbol{U}$ enthält nur ungerade, $\boldsymbol{V}$ nur gerade Potenzen von $y$. Offenbar ist dann auch
\begin{gather*}
\varphi(t-u) = -\boldsymbol{U}+\boldsymbol{V}\varDelta(y), \quad \mathrm{also} \\
\varphi(t+u)+\varphi(t-u) = 2\boldsymbol{V}\varDelta(y).
\end{gather*}

Es sei der Kürze halber $\varphi(t+u)+\varphi(t-u) = 2\boldsymbol{W}$, so kann man setzen:
\[ \boldsymbol{W} = \EISsum_{\mu=0}^{\mu=\infty}\boldsymbol{C}_\mu y^{2\mu}\varDelta(y). \tag*{(3.)} \]
Hieraus folgt, wenn man auf beiden Seiten nach $u$ differenziirt
\begin{align*}
\frac{\partial\boldsymbol{W}}{\partial u} &= \EISsum\boldsymbol{C}_\mu\{2\mu y^{2\mu-1}(1-\alpha y^2+y^4)+y^{2\mu}(-\alpha y+2y^3)\} \\
&= \EISsum 2\mu\boldsymbol{C}_\mu y^{2\mu-1}-\EISsum(2\mu+1)\alpha\boldsymbol{C}_\mu y^{2\mu+1}+\EISsum(2\mu+2)\boldsymbol{C}_\mu y^{2\mu+3} \\
&= \EISsum\{(2\mu+2)\boldsymbol{C}_{\mu+1}-(2\mu+1)\alpha\boldsymbol{C}_\mu+2\mu\boldsymbol{C}_{\mu-1}\}y^{2\mu+1}.
\end{align*}
Wird noch einmal nach $u$ differenziirt, so kommt
\[ \frac{\partial^2\boldsymbol{W}}{\partial u^2} = \EISsum\{(2\mu+1)(2\mu+2)\boldsymbol{C}_{\mu+1}-(2\mu+1)^2\alpha\boldsymbol{C}_\mu+2\mu(2\mu+1)\boldsymbol{C}_{\mu-1}\}y^{2\mu}\varDelta(y). \]
Von der andern Seite ist offenbar
\[ \frac{\partial^2\boldsymbol{W}}{\partial u^2} = \frac{\partial^2\boldsymbol{W}}{\partial t^2}, \qquad \mathrm{also} \qquad \frac{\partial^2\boldsymbol{W}}{\partial u^2} = \EISsum\frac{\partial^2\boldsymbol{C}_\mu}{\partial t^2}y^{2\mu}\varDelta(y). \]
Die Vergleichung dieser beiden für $\frac{\partial^2\boldsymbol{W}}{\partial u^2}$ erhaltenen Reihen liefert die Recursionsformel
\[ (2\mu+1)(2\mu+2)\boldsymbol{C}_{\mu+1} = (2\mu+1)^2\alpha\boldsymbol{C}_\mu-2\mu(2\mu+1)\boldsymbol{C}_{\mu-1}+\frac{\partial^2\boldsymbol{C}\Sic{196}}{\partial t^2}. \tag*{(4.)} \]
Nach dieser Formel kann der zweite Coëfficient der Reihe $\boldsymbol{W}$ aus dem ersten und jeder folgende aus den beiden vorhergehenden berechnet werden. Um den ersten Coëfficienten $\boldsymbol{C}_0$ zu finden, setze man $u = 0$; dann verschwinden alle Glieder der Reihe für $\boldsymbol{W}$ bis auf das erste, $\varDelta(y)$ wird $= 1$ und $\boldsymbol{W} = \frac{1}{2}(\varphi(t)+\varphi(t)) = x$, also erhält man
\[ \boldsymbol{C}_0 = x. \]

Wird nun endlich in (2.) $\boldsymbol{F} = x^{2\mu+1}$ gesetzt, so kommt
\begin{align*}
\frac{\partial^2(x^{2\mu+1})}{\partial t^2} &= 2\mu(2\mu+1)x^{2\mu-1}(1-\alpha x^2+x^4)+(2\mu+1)x^{2\mu}(-\alpha x+2x^3) \\
&= 2\mu(2\mu+1)x^{2\mu-1}-(2\mu+1)^2\alpha x^{2\mu+1}+(2\mu+1)(2\mu+2)x^{2\mu+3},
\end{align*}
also
\[ (2\mu+1)(2\mu+2)x^{2\mu+3} = (2\mu+1)^2\alpha x^{2\mu+1}-2\mu(2\mu+1)x^{2\mu-1}+\frac{\partial^2(x^{2\mu+1})}{\partial t^2}. \tag*{(5.)} \]

\leavevmode \Pg{30:214}Diese Formel, mit (4.) verglichen, liefert, wenn man bedenkt, daß $\boldsymbol{C}_0 = x$ ist,
\[ \boldsymbol{C}_1 = x^3, \quad \boldsymbol{C}_2 = x^5, \quad \text{u. s. w.}, \]
und allgemein
\[ \boldsymbol{C}_\mu = x^{2\mu+1}, \]
also hat man
\[ \boldsymbol{W} = x\varDelta(y) + x^3y^2\varDelta(y) + x^5y^4\varDelta(y) + \mathrm{etc.} = \frac{x\varDelta(y)}{1-x^2y^2}, \quad \text{d. h.} \]
\[ \tag*{(6.)} \varphi(t+u) + \varphi(t-u) = \frac{2x\varDelta(y)}{1-x^2y^2}. \]
Vertauscht man $t$ und $u$, so bleibt $\varphi(t+u)$ unverändert und $\varphi(t-u)$ geht in $\varphi(u-t) = -\varphi(t-u)$ über, also erhält man noch
\[ \tag*{(7.)} \varphi(t+u) - \varphi(t-u) = \frac{2y\varDelta(x)}{1-x^2y^2}. \]
Addirt und subtrahirt man (6.) und (7.), so kommt
\[ \tag*{(8.)} \left\{\begin{array}{l} \varphi(t+u) = \dfrac{x\varDelta(y)+y\varDelta(x)}{1-x^2y^2}, \\[2ex] \varphi(t-u) = \dfrac{x\varDelta(y)-y\varDelta(x)}{1-x^2y^2}. \end{array}\right. \]
Dies sind die verlangten Formeln, welche die gewöhnliche Form annehmen, wenn man, wie schon bemerkt, $\varphi(t) = \sqrt{k}\cdot\mathrm{sin\,am}\left(\frac{t}{\sqrt{k}}\right)$ setzt.

\par\Needspace{20\baselineskip}%
\Paper{E32}{4}{Beiträge zur Theorie der elliptischen Functionen. III. Fernere Bemerkungen zu den Transformationsformeln.}{(Von Herrn Dr. phil. \emph{G. Eisenstein} zu Berlin.)}{(Fortsetzung der Abhandlung Nr. 14. Band 30. Heft 3.)}{Journal für die reine und angewandte Mathematik 32 (1846), pp.~59--70 (\emph{Mathematische Werke}, no.~28c)}{Crelle 32 (1846)}{Beiträge zur Theorie der elliptischen Functionen. III. Fernere Bemerkungen zu den Transformationsformeln.}%
\EIShyph{german}%
\leavevmode \Pg{32:59}In Nr.~I. dieser Beiträge am Schlusse habe ich eine einfache Methode angegeben, nach welcher man die symmetrischen Functionen der Wurzeln der bei der Transformation und Multiplication vorkommenden Gleichungen und hiernach auch die Coëfficienten des Zählers und Nenners der Transformationsformeln berechnen kann. In demselben Hefte des \emph{Crelle}schen Journals, in welchem die betreffenden Formeln abgedruckt sind, zeigt \emph{Jacobi}, daß dieselben auch aus den Theoremen abgeleitet werden können, vermöge welcher dieser berühmte Mathematiker den Zähler und Nenner der Transformationsformeln durch eine neue Transcendente $\varOmega$ ausgedrückt hat. Man braucht aber zum Beweise dieser Theoreme bei \emph{Jacobi} die vollständige analytische Darstellung der Transformationsformeln, welche wiederum auf der Periodicität der elliptischen Functionen beruht, so wie ferner die Kenntniß des Additionstheorems, während bei den von mir angestellten Betrachtungen Alles aus der Differenzialgleichung allein direct abgeleitet wird. Hier will ich noch eine andere, höchst einfache Methode angeben, durch welche man zu demselben Zwecke, der Auffindung der erwähnten symmetrischen Functionen, gelangen kann, und welche den Vorzug hat, daß sie sich nicht bloß auf die kanonische Form, sondern auf die allgemeinsten elliptischen Formen mit derselben Leichtigkeit anwenden läßt.

Es seien
\begin{gather*}
\varphi(x) = \boldsymbol{A} + \boldsymbol{B}x + \boldsymbol{C}x^2 + \boldsymbol{D}x^3 + \boldsymbol{E}x^4,\\
\psi(y) = \mathfrak{A} + \mathfrak{B}y + \mathfrak{C}y^2 + \mathfrak{D}y^3 + \mathfrak{E}y^4
\end{gather*}
ganze Functionen vierten Grades von $x$ resp. $y$, und $y$ eine rationale Function von $x$:
\[ y = \frac{\boldsymbol{U}(x)}{\boldsymbol{V}(x)}, \]
welche der Differenzialgleichung
\[ \frac{\partial y}{\sqrt{\psi(y)}} = \frac{\partial x}{\sqrt{\varphi(x)}} \tag*{(1.)} \]
\Pg{32:60}genügt. Der Einfachheit halber werde angenommen, daß der Zähler $\boldsymbol{U}(x)$ vom $n$ten, der Nenner $\boldsymbol{V}(x)$ vom $n-1$ten Grade sei.

Setzt man
\[ \boldsymbol{U}(x) = (x-\alpha_1)(x-\alpha_2)\EISdots{4}(x-\alpha_n) = \EISprod(x-\alpha), \]
so wird, da $\boldsymbol{V}(x)$ von niederem Grade als $\boldsymbol{U}(x)$ angenommen worden ist, nach der bekannten Theorie der Zerfällung in Partialbrüche:
\begin{gather*}
\tag*{(2.)} \frac{1}{y} = \frac{\boldsymbol{V}(x)}{\boldsymbol{U}(x)} = \EISsum\frac{\boldsymbol{V}(\alpha)}{\boldsymbol{U}'(\alpha)(x-\alpha)} \quad \mathrm{und} \\
\tag*{(2'.)} \frac{1}{y^2} = \left(\frac{\boldsymbol{V}(x)}{\boldsymbol{U}(x)}\right)^2 = \EISsum\frac{\boldsymbol{V}(\alpha)^2}{\boldsymbol{U}'(\alpha)^2(x-\alpha)^2} + \EISsum\frac{\boldsymbol{V}(\alpha)[2\boldsymbol{V}'(\alpha)\boldsymbol{U}'(\alpha) - \boldsymbol{V}(\alpha)\boldsymbol{U}''(\alpha)]}{\boldsymbol{U}'(\alpha)^3(x-\alpha)},
\end{gather*}
wo die Summation rechts sich auf alle Werthe von $\alpha$ bezieht, und die oben angehängten Striche die Differenziation bezeichnen. Diese Formel erfordert, daß alle Wurzeln $\alpha$ der Gleichung $\boldsymbol{U} = 0$ verschieden sind; was hier nothwendig der Fall sein muß, weil sonst, wie leicht zu zeigen, $\boldsymbol{U}$ und $\boldsymbol{V}$ einen gemeinschaftlichen Theiler hätten. Von diesen Wurzeln $\alpha$ wird übrigens nichts als bekannt vorausgesetzt, und sie kommen nur durchgehend in der Rechnung vor.

Die Werthe von $\frac{\boldsymbol{V}}{\boldsymbol{U}'}$ und $\frac{\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'')}{\boldsymbol{U}'^3}$ für $x = \alpha$ können, wie folgt, aus der Differenzialgleichung (1.) bestimmt werden. Dieselbe nimmt durch die Substitution $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ die Form an:
\begin{gather*}
\frac{\boldsymbol{V}\boldsymbol{U}' - \boldsymbol{U}\boldsymbol{V}'}{\boldsymbol{V}^2\sqrt{(\psi(y))}} = \frac{1}{\sqrt{(\varphi(x))}}, \quad \mathrm{oder} \\
\tag*{(3.)} \varphi(x)(\boldsymbol{V}\boldsymbol{U}' - \boldsymbol{U}\boldsymbol{V}')^2 = \psi(y)\boldsymbol{V}^4;
\end{gather*}
diese Gleichung (3.) nach $x$ differenziirt giebt, wenn man der Kürze halber $\boldsymbol{V}\boldsymbol{U}' - \boldsymbol{U}\boldsymbol{V}' = \boldsymbol{T}$ setzt:
\[ \tag*{(4.)} \varphi'(x)\boldsymbol{T}^2 + 2\varphi(x)\boldsymbol{T}\boldsymbol{T}' = \psi'(y)\boldsymbol{T}\boldsymbol{V}^2 + 4\psi(y)\boldsymbol{V}^3\boldsymbol{V}'. \]
Wird nun in den Gleichungen (3.) und (4.) $x = \alpha$ gesetzt, so daß $y = 0$, $\boldsymbol{U} = 0$, so wird $\boldsymbol{T} = \boldsymbol{V}\boldsymbol{U}'$, $\boldsymbol{T}' = \boldsymbol{V}\boldsymbol{U}'' - \boldsymbol{U}\boldsymbol{V}'' = \boldsymbol{V}\boldsymbol{U}''$, und man erhält aus (3.)
\begin{gather*}
\varphi(\alpha)\boldsymbol{U}'^2 = \psi(0)\boldsymbol{V}^2 \quad \mathrm{und\ aus}\ (4.) \\
\varphi'(\alpha)\boldsymbol{U}'^2 + 2\varphi(\alpha)\boldsymbol{U}'\boldsymbol{U}'' = \psi'(0)\boldsymbol{V}\boldsymbol{U}' + 4\psi(0)\boldsymbol{V}\boldsymbol{V}';
\end{gather*}
wird diese letztere Gleichung mit $\boldsymbol{U}'$ multiplicirt und aus der vorhergehenden $\psi(0)\boldsymbol{V}^2$ statt $\varphi(\alpha)\boldsymbol{U}'^2$ gesetzt, so kommt
\begin{align*}
\varphi'(\alpha)\boldsymbol{U}'^3 + 2\psi(0)\boldsymbol{V}^2\boldsymbol{U}'' &= \psi'(0)\boldsymbol{V}\boldsymbol{U}'^2 + 4\psi(0)\boldsymbol{V}\boldsymbol{V}'\boldsymbol{U}' \\
&= \psi'(0)\frac{\sqrt{(\varphi(\alpha))}}{\sqrt{(\psi(0))}}\boldsymbol{U}'^3 + 4\psi(0)\boldsymbol{V}\boldsymbol{V}'\boldsymbol{U}', \quad \mathrm{oder}
\end{align*}
\[ 2\psi(0)\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'') = \boldsymbol{U}'^3\left(\varphi'(\alpha) - \psi'(0)\frac{\sqrt{(\varphi(\alpha))}}{\sqrt{(\psi(0))}}\right). \]
\Pg{32:61}Hiernach findet man also
\begin{gather*}
\frac{\boldsymbol{V}}{\boldsymbol{U}'} = \frac{\sqrt{(\varphi(\alpha))}}{\sqrt{(\psi(0))}} = \frac{\sqrt{(\varphi(\alpha))}}{\sqrt{\mathfrak{A}}}, \qquad \frac{\boldsymbol{V}^2}{\boldsymbol{U}'^2} = \frac{\varphi(\alpha)}{\psi(0)} = \frac{\varphi(\alpha)}{\mathfrak{A}}, \\
\frac{\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'')}{\boldsymbol{U}'^3} = \frac{\varphi'(\alpha)}{2\psi(0)} - \frac{\psi'(0)}{2\psi(0)} \cdot \frac{\sqrt{(\varphi(\alpha))}}{\sqrt{(\psi(0))}} = \frac{\varphi'(\alpha)}{2\mathfrak{A}} - \frac{\mathfrak{B}}{2\mathfrak{A}} \cdot \frac{\sqrt{(\varphi(\alpha))}}{\sqrt{\mathfrak{A}}}
\end{gather*}
für $x = \alpha$. Diese Werthe rechts in (2.) und (2$'$.) eingesetzt, geben
\begin{gather*}
\frac{1}{y} = \frac{1}{\sqrt{\mathfrak{A}}} \EISsum \frac{\sqrt{(\varphi(\alpha))}}{x - \alpha}. \tag*{(5.)} \\
\frac{1}{y^2} = \frac{1}{\mathfrak{A}} \EISsum \frac{\varphi(\alpha)}{(x - \alpha)^2} + \frac{1}{2\mathfrak{A}} \EISsum \frac{\varphi'(\alpha)}{x - \alpha} - \frac{\mathfrak{B}}{2\mathfrak{A}\sqrt{\mathfrak{A}}} \EISsum \frac{\sqrt{(\varphi(\alpha))}}{x - \alpha}, \tag*{(6.)}
\end{gather*}
und aus der Verbindung dieser beiden Gleichungen folgt noch
\begin{gather*}
\frac{1}{y^2} + \frac{\mathfrak{B}}{2\mathfrak{A}} \cdot \frac{1}{y} = \frac{1}{\mathfrak{A}} \EISsum \frac{\varphi(\alpha)}{(x - \alpha)^2} + \frac{1}{2\mathfrak{A}} \EISsum \frac{\varphi'(\alpha)}{x - \alpha}, \\
\frac{2\mathfrak{A}}{y^2} + \frac{\mathfrak{B}}{y} = 2 \EISsum \frac{\varphi(\alpha)}{(x - \alpha)^2} + \EISsum \frac{\varphi'(\alpha)}{x - \alpha}. \tag*{(7.)}
\end{gather*}

Entwickelt man jetzt $\frac{1}{(x - \alpha)^2}$ und $\frac{1}{x - \alpha}$ nach steigenden Potenzen von $\frac{1}{x}$,
\begin{gather*}
\frac{1}{(x - \alpha)^2} = \frac{1}{x^2} + \frac{2\alpha}{x^3} + \frac{3\alpha^2}{x^4} + \frac{4\alpha^3}{x^5} + \EISdots{4}, \\
\frac{1}{x - \alpha} = \frac{1}{x} + \frac{\alpha}{x^2} + \frac{\alpha^2}{x^3} + \frac{\alpha^3}{x^4} + \frac{\alpha^4}{x^5} + \EISdots{4},
\end{gather*}
so wird auf der rechten Seite der (7.) der Coëfficient von $\frac{1}{x^{\mu+1}}$ gleich $2\mu \EISsum \alpha^{\mu-1} \varphi(\alpha) + \EISsum \alpha^{\mu} \varphi'(\alpha)$, wo $\mu$ die Werthe 0, 1, 2, 3, in inf. erhalten kann. Es ist also nach (7.)
\[ 2\mu \EISsum \alpha^{\mu-1} \varphi(\alpha) + \EISsum \alpha^{\mu} \varphi'(\alpha) \]
$=$ dem Coëfficienten von $\frac{1}{x^{\mu+1}}$ in der Entwicklung von
\[ \frac{2\mathfrak{A}}{y^2} + \frac{\mathfrak{B}}{y}. \]

Die Entwicklung von $\frac{2\mathfrak{A}}{y^2} + \frac{\mathfrak{B}}{y}$ nach Potenzen von $\frac{1}{x}$ ist ein ganz elementares Problem und kann nach der Methode der unbestimmten Coëfficienten aus der Differenzialgleichung (1.) abgeleitet werden. Setzt man demnach
\[ \frac{2\mathfrak{A}}{y^2} + \frac{\mathfrak{B}}{y} = \frac{a_0}{x} + \frac{a_1}{x^2} + \frac{a_2}{x^3} + \mathrm{in\ inf.}, \tag*{(8.)} \]
so hat man folgende Reihe von Gleichungen:
\Pg{32:62}%
\begin{align*}
\boldsymbol{B}n + 2\boldsymbol{C}\boldsymbol{S}_1 + 3\boldsymbol{D}\boldsymbol{S}_2 + 4\boldsymbol{E}\boldsymbol{S}_3 &= a_0, \\
2\boldsymbol{A}n + 3\boldsymbol{B}\boldsymbol{S}_1 + 4\boldsymbol{C}\boldsymbol{S}_2 + 5\boldsymbol{D}\boldsymbol{S}_3 + 6\boldsymbol{E}\boldsymbol{S}_4 &= a_1, \\
4\boldsymbol{A}\boldsymbol{S}_1 + 5\boldsymbol{B}\boldsymbol{S}_2 + 6\boldsymbol{C}\boldsymbol{S}_3 + 7\boldsymbol{D}\boldsymbol{S}_4 + 8\boldsymbol{E}\boldsymbol{S}_5 &= a_2, \\
6\boldsymbol{A}\boldsymbol{S}_2 + 7\boldsymbol{B}\boldsymbol{S}_3 + 8\boldsymbol{C}\boldsymbol{S}_4 + 9\boldsymbol{D}\boldsymbol{S}_5 + 10\boldsymbol{E}\boldsymbol{S}_6 &= a_3, \\
\EISdotline
\end{align*}
und allgemein
\begin{gather*}
2\mu\boldsymbol{A}\boldsymbol{S}_{\mu-1} + (2\mu+1)\boldsymbol{B}\boldsymbol{S}_{\mu} + (2\mu+2)\boldsymbol{C}\boldsymbol{S}_{\mu+1} + (2\mu+3)\boldsymbol{D}\boldsymbol{S}_{\mu+2} + (2\mu+4)\boldsymbol{E}\boldsymbol{S}_{\mu+3} \tag*{(9.)} \\
= a_{\mu},
\end{gather*}
wo der Kürze halber $\EISsum\alpha^{\mu} = \boldsymbol{S}_{\mu}$ gesetzt ist; $\boldsymbol{S}_0$ ist $= n$. Mittelst dieser Gleichungen kann man der Reihe nach $\boldsymbol{S}_3$, $\boldsymbol{S}_4$, $\boldsymbol{S}_5$, etc. in inf. durch die, als bekannt anzusehenden Entwicklungscoëfficienten $a_0$, $a_1$, etc. und durch $\boldsymbol{S}_1$ und $\boldsymbol{S}_2$ ausdrücken; die eben erwähnten Entwicklungscoëfficienten sind algebraische Verbindungen von $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$, $\boldsymbol{E}$, $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$, $\mathfrak{D}$, $\mathfrak{E}$ allein; was $\boldsymbol{S}_1$ und $\boldsymbol{S}_2$ betrifft, so bleiben dieselben unbestimmt und \emph{können als die beiden willkürlichen Größen betrachtet werden, welche das Problem einschließt.}

Man kann auf diese Weise alle Potenzsummen der Wurzeln der Gleichung $\boldsymbol{U} = 0$ finden, und aus diesen lassen sich wiederum alle andern symmetrischen Verbindungen dieser Wurzeln, namentlich nach den \emph{Newton}schen Formeln die \emph{Coëfficienten} des Polynoms $\boldsymbol{U}(x)$ ableiten, in der Weise, daß die Kenntniß der Potenzsummen bis zu $\boldsymbol{S}_{\mu}$ hinreicht, um die ersten $\mu$ Coëfficienten von $\boldsymbol{U}(x)$ (ausgehend von der höchsten Potenz) zu bestimmen. Da aber eine endliche Anzahl von Gleichungen genügt, um alle Coëfficienten von $\boldsymbol{U}(x)$ zu finden, und da die Gleichungen (9.) in unendlicher Menge vorhanden sind, so kann man eine fernere Anzahl derselben benutzen, um die Coëfficienten von $\psi(y)$ in die von $\varphi(x)$ auszudrücken, nachdem dies geschehen, müssen alle übrigen Gleichungen (9.) bis ins Unendliche \emph{identisch} erfüllt sein. Der letztere Umstand könnte zu merkwürdigen Folgerungen führen, wenn es möglich wäre, näher in die Natur dieser Gleichungen einzudringen, hier mag es genügen, diesen Gegenstand der Aufmerksamkeit der Mathematiker zu empfehlen. --- Nachdem $\boldsymbol{U}(x)$ gefunden ist, kann man $\boldsymbol{V}(x)$ nach der Gleichung
\[
\boldsymbol{V}(x) = \frac{\boldsymbol{U}(x)}{y}
\]
daraus ableiten; man kann auch $\boldsymbol{V}(x)$ für sich nach der folgenden Methode bestimmen, wenn man $\frac{1}{y}$ statt $y$ setzt.

\leavevmode \Pg{32:63}Wenn nämlich der Nenner von $y$ nicht, wie bisher, von $n-1$ten, sondern vom $n$ten oder $n+1$ten Grade angenommen wird, so kann man
\[
y = \frac{\boldsymbol{U}(x)}{\boldsymbol{V}(x)+(p+qx)\,\boldsymbol{U}(x)}
\]
setzen, wo $p$ und $q$ Constanten, $\boldsymbol{U}(x)$ und $\boldsymbol{V}(x)$ wie vorhin vom $n$ten resp. $n-1$ten Grade sind; man hat dann
\[
\frac{1}{y} = p+qx+\frac{\boldsymbol{V}(x)}{\boldsymbol{U}(x)}.
\]
Die Zerfällung von $\frac{\boldsymbol{V}}{\boldsymbol{U}}$ und $\frac{\boldsymbol{V}^2}{\boldsymbol{U}^2}$ in Partialbrüche bleibt dieselbe, wie vorhin, und man hat also nur in der Gleichung (7.)
\[
\frac{1}{y}-p-qx \;\text{ an die Stelle von }\; \frac{1}{y} \;\text{ zu setzen,}
\]
d. h. mit andern Worten, man muß bei Benutzung der Gleichung (7.) in diesem allgemeineren Falle zu der Entwicklung von $\frac{1}{y}$ nur negative Potenzen von $x$ zulassen.

\EISrule

Man kann diesen Betrachtungen größere Einfachheit und Allgemeinheit geben; auf folgende Weise.

Es sei $\boldsymbol{P}=0$ irgend ein algebraisches Integral einer Differenzialgleichung von der Form (1.). Man kann annehmen, ohne Schaden der Allgemeinheit, daß die Function $\boldsymbol{P}$ der beiden Variabeln $x$ und $y$ in Bezug auf $x$ ganz und vom $n$ten Grade, und daß der Coëfficient von $x^n$ der Einheit gleich ist. Bezeichnen
\[
x_1,\; x_2,\; x_3,\; \EISdots{4}\; x_n
\]
die $n$ Wurzeln der Gleichung $\boldsymbol{P}=0$, welche als eben so viele Functionen von $y$ zu betrachten sind, so hat man für jeden Werth von $x$ und $y$:
\begin{gather*}
\boldsymbol{P} = (x-x_1)(x-x_2)\EISdots{4}(x-x_n) = \EISprod_{\mu=1}^{\mu=n}(x-x_\mu),\\
\log\boldsymbol{P} = \EISsum_{\mu=1}^{\mu=n}\log(x-x_\mu),
\end{gather*}
und wenn man diese Gleichung auf beiden Seiten nach $y$ differenziirt, indem man $x$ als constant betrachtet,
\begin{gather*}
\left(\frac{\partial\log\boldsymbol{P}}{\partial y}\right) = \EISsum\frac{\partial x_\mu}{\partial y}\cdot\frac{1}{x_\mu-x}, \tag*{(\textit{a}.)}\\
\left(\frac{\partial^2\log\boldsymbol{P}}{\partial y^2}\right) = \EISsum\frac{\partial^2 x_\mu}{\partial y^2}\cdot\frac{1}{x_\mu-x}-\EISsum\left(\frac{\partial x_\mu}{\partial y}\right)^2\frac{1}{(x_\mu-x)^2}. \tag*{(\textit{b}.)}
\end{gather*}
\Pg{32:64}Nach (1.) hat man für $x = x_\mu$:
\begin{align*}
\frac{\partial x}{\partial y} &= \frac{\sqrt{(\varphi(x))}}{\sqrt{(\psi(y))}},\\
\frac{\partial^2 x}{\partial y^2} &= -\frac{\sqrt{(\varphi(x))}}{\sqrt{(\psi(y))}}\cdot\frac{\psi'(y)}{2\psi(y)} + \frac{\varphi'(x)}{2\sqrt{(\varphi(x))}\sqrt{(\psi(y))}}\cdot\frac{\partial x}{\partial y}\\
&= -\frac{\sqrt{(\varphi(x))}}{\sqrt{(\psi(y))}}\cdot\frac{\psi'(y)}{2\psi(y)} + \frac{\varphi'(x)}{2\psi(y)}.
\end{align*}
Werden die hieraus sich ergebenden Werthe von $\frac{\partial x_\mu}{\partial y}$ und $\frac{\partial^2 x_\mu}{\partial y^2}$ in (\emph{a}.) und (\emph{b}.) eingesetzt, so kommt:
\begin{align*}
\left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) &= \frac{1}{\sqrt{(\psi(y))}}\EISsum\frac{\sqrt{(\varphi(x_\mu))}}{x_\mu - x}, \tag*{(\textit{c}.)}\\
\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) &= \frac{1}{2\psi(y)}\EISsum\frac{\varphi'(x_\mu)}{x_\mu - x} - \frac{1}{\sqrt{(\psi(y))}}\cdot\frac{\psi'(y)}{2\psi(y)}\EISsum\frac{\sqrt{(\varphi(x_\mu))}}{x_\mu - x} \tag*{(\textit{d}.)}\\
&\phantom{=}\; - \frac{1}{\psi(y)}\EISsum\frac{\varphi(x_\mu)}{(x_\mu - x)^2},
\end{align*}
und aus der Verbindung dieser beiden Gleichungen folgt
\[ 2\psi(y)\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) + \psi'(y)\left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) = \EISsum\frac{\varphi'(x_\mu)}{x_\mu - x} - 2\EISsum\frac{\varphi(x_\mu)}{(x_\mu - x)^2}. \tag*{(\textit{e}.)} \]
Wenn speciell $\boldsymbol{P} = \boldsymbol{U} - \boldsymbol{V}y$ ist, wo $\boldsymbol{U}$ und $\boldsymbol{V}$ ganze Functionen von $x$ vom $n$ten resp. $n - 1$ten Grade sind, so wird
\[ \left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) = \frac{-\boldsymbol{V}}{\boldsymbol{U} - \boldsymbol{V}y}, \qquad \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) = \frac{-\boldsymbol{V}^2}{(\boldsymbol{U} - \boldsymbol{V}y)^2}, \]
und aus (\emph{e}.) wird
\[ 2\psi(y)\left(\frac{\boldsymbol{V}}{\boldsymbol{U} - \boldsymbol{V}y}\right)^2 + \psi'(y)\frac{\boldsymbol{V}}{\boldsymbol{U} - \boldsymbol{V}y} = 2\EISsum\frac{\varphi(x_\mu)}{(x_\mu - x)^2} - \EISsum\frac{\varphi'(x_\mu)}{x_\mu - x}; \]
für $y = 0$ geht hieraus die Gleichung (7.) hervor.

Die rechte Seite der Gleichung (\emph{e}.) kann man jetzt, wie folgt, umformen. Nach dem \emph{Taylor}schen Satze ist
\begin{gather*}
\varphi(x_\mu) = \\
\varphi(x) + \varphi'(x)(x_\mu - x) + \frac{1}{2}\varphi''(x)(x_\mu - x)^2 + \frac{1}{6}\varphi'''(x)(x_\mu - x)^3 + \frac{1}{24}\varphi^{\mathrm{IV}}(x)(x_\mu - x)^4,\\
\varphi'(x_\mu) = \\
\varphi'(x) + \varphi''(x)(x_\mu - x) + \frac{1}{2}\varphi'''(x)(x_\mu - x)^2 + \frac{1}{6}\varphi^{\mathrm{IV}}(x)(x_\mu - x)^3,
\end{gather*}
indem die höheren Differenzialquotienten von $\varphi(x)$ nach dem vierten verschwinden; hieraus folgt nun
\begin{gather*}
\frac{\varphi'(x_\mu)}{x_\mu - x} - 2\frac{\varphi(x_\mu)}{(x_\mu - x)^2} = \\
\frac{-2\varphi(x)}{(x_\mu - x)^2} - \frac{\varphi'(x)}{x_\mu - x} + \frac{1}{6}\varphi'''(x)(x_\mu - x) + \frac{1}{12}\varphi^{\mathrm{IV}}(x)(x_\mu - x)^2;
\end{gather*}
\Pg{32:65}setzt man hier für $x_\mu$ seine $n$ Werthe und summirt, so kommt, in Verbindung mit (\emph{e}.):
\begin{align*}
2\psi(y)\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) + \psi'(y)\left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) = -2\varphi(x) \EISsum \frac{1}{(x_\mu - x)^2} &- \varphi'(x) \EISsum \frac{1}{x_\mu - x} \tag*{(\textit{f}.)} \\
&+ \frac{1}{6}\varphi'''(x)(\boldsymbol{X}_1 - nx) \\
&+ \frac{1}{12}\varphi^{\mathrm{IV}}(x)(\boldsymbol{X}_2 - 2\boldsymbol{X}_1 x + nx^2).
\end{align*}
Der Kürze halber ist
\[ x_1 + x_2 + x_3 + \EISdots{4} + x_n = \boldsymbol{X}_1, \qquad x_1^2 + x_2^2 + x_3^2 + \EISdots{4} + x_n^2 = \boldsymbol{X}_2 \]
gesetzt worden; übrigens ist $\frac{1}{6}\varphi'''(x) = \boldsymbol{D} + 4\boldsymbol{E}x$, $\frac{1}{12}\varphi^{\mathrm{IV}}(x) = 2\boldsymbol{E}$, und die ganze Function von $x$, welche rechts in (\emph{f}.) hinzutritt, und die ich mit $\varrho$ bezeichne, kann daher auch wie folgt ausgedrückt werden:
\begin{align*}
\varrho &= (\boldsymbol{D} + 4\boldsymbol{E}x)(\boldsymbol{X}_1 - nx) + 2\boldsymbol{E}(\boldsymbol{X}_2 - 2\boldsymbol{X}_1 x + nx^2) \\
&= \boldsymbol{D}\boldsymbol{X}_1 + 2\boldsymbol{E}\boldsymbol{X}_2 - n(\boldsymbol{D}x + 2\boldsymbol{E}x^2) = \boldsymbol{D}\EISsum(x_\mu - x) + 2\boldsymbol{E}\EISsum(x_\mu^2 - x^2).
\end{align*}

Von der andern Seite folgt auch aus $\log \boldsymbol{P} = \EISsum \log(x - x_\mu)$, wenn man nach $x$ differenziirt und $y$ als constant ansieht,
\[ \frac{\partial \log \boldsymbol{P}}{\partial x} = \EISsum \frac{1}{x - x_\mu}, \qquad \frac{\partial^2 \log \boldsymbol{P}}{\partial x^2} = -\EISsum \frac{1}{(x - x_\mu)^2}. \]
Werden nun die Werthe dieser Summen rechts in (\emph{f}.) eingesetzt, so kommt endlich
\[ 2\psi(y)\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) + \psi'(y)\left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) = 2\varphi(x)\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial x^2}\right) + \varphi'(x)\left(\frac{\partial \log \boldsymbol{P}}{\partial x}\right) + \varrho; \tag*{(\textit{g}.)} \]
welcher Gleichung also jedes algebraische Integral $\boldsymbol{P}$ der (1.) genügt.

Diese partielle Differenzialgleichung für $\boldsymbol{P}$, welche sich noch auf die elegante Form bringen läßt:
\begin{gather*}
\frac{\sqrt{(\psi(y))}\,\partial\cdot[\sqrt{(\psi(y))}\,\partial \log \boldsymbol{P}]}{\partial y^2} \tag*{(\textit{g}'.)} \\
= \frac{\sqrt{(\varphi(x))}\,\partial\cdot[\sqrt{(\varphi(x))}\,\partial \log \boldsymbol{P}]}{\partial x^2} + \frac{1}{2}\boldsymbol{D}(\boldsymbol{X}_1 - nx) + \boldsymbol{E}(\boldsymbol{X}_2 - nx^2),
\end{gather*}
zerlegt sich, sobald die Zusammensetzung von $\boldsymbol{P}$ in Bezug auf den Variabeln $y$ festgestellt wird, in eine Reihe von totalen Differenzialgleichungen für die Coëfficienten, welche Functionen von $x$ sind, indem man die Differenziation nach $y$ ausführen kann. Es werden hierdurch alle diese Functionen von $x$ vollkommen bestimmt, bis auf gewisse Constanten, welche durch die von $x$ unabhängigen und nur von $y$ abhängenden Größen $\boldsymbol{X}_1$ und $\boldsymbol{X}_2$ in die Rechnung kommen. --- Die Differenzialgleichungen, welche \emph{Jacobi} im 4ten Bande dieses Journals Seite 376 gegeben hat, sind als specielle Fälle hierunter begriffen. --- Die Gleichung (\emph{g}'.) läßt sich leichter handhaben und prägt sich besser dem Gedächtnisse \Pg{32:66}ein, wenn man $\frac{\partial y}{\sqrt{(\psi(y))}} = \partial u$, $\frac{\partial x}{\sqrt{(\varphi(x))}} = \partial t$ setzt und ihr die Form giebt:
\[ \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial u^2}\right) = \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial t^2}\right) + \tfrac{1}{2} \boldsymbol{D}(\boldsymbol{X}_1 - nx) + \boldsymbol{E}(\boldsymbol{X}_2 - nx^2), \tag*{(\textit{h}.)} \]
oder symbolisch:\NoteText{Wenn man symbolisch für eine Function $\boldsymbol{W}$ von mehreren Variabeln $t$, $u$, $v$, \EISdots{4} die partiellen Differentialquotienten durch $[t]\,\boldsymbol{W}$, $[u]\,\boldsymbol{W}$, $[v]\,\boldsymbol{W}$, etc. bezeichnet, das, was sonst durch $\frac{\partial^{\mu+\nu+\EISdots{4}}\boldsymbol{W}}{\partial t^{\mu}\partial u^{\nu}\EISdots{4}}$ ausgedrückt wird, durch $[t^{\mu}u^{\nu}\EISdots{4}]\,\boldsymbol{W}$, $[t]\,\boldsymbol{W} + [u]\,\boldsymbol{W}$ durch $[t + u]\,\boldsymbol{W}$ bezeichnet, so ist $[tu]\,\boldsymbol{W} = [ut]\,\boldsymbol{W}$, $[t][u + v]\,\boldsymbol{W} = [tu + tv]\,\boldsymbol{W}$, d. h die Ordnung der Differenziationen ist gleichgültig, und wenn man $\boldsymbol{W}$ sowohl nach $u$, als nach $v$ differenziirt und die Summe der Differenzialquotienten nach $t$, so kommt dasselbe als wenn man $[tu]\,\boldsymbol{W}$ und $[tv]\,\boldsymbol{W}$ addirt; es gelten deshalb von solchen symbolischen Ausdrücken alle algebraischen Umformungen, z. B. der binomische Satz u. dergl., und man kann mit denselben wie mit wirklichen Größen rechnen. \emph{Cayley} hat neuerdings sehr schöne Anwendungen von diesem Principe gemacht, doch ist leider seine Bezeichnungsweise schwer verständlich.}
\[ [u^2 - t^2] \log \boldsymbol{P} = \tfrac{1}{2} \boldsymbol{D}(\boldsymbol{X}_1 - nx) + \boldsymbol{E}(\boldsymbol{X}_2 - nx^2).\NoteMark \]

Es sei, um das einfachste Beispiel zu nehmen, wiederum $\boldsymbol{P} = \boldsymbol{U} - \boldsymbol{V}y$, wo $\boldsymbol{U}$, $\boldsymbol{V}$ ganze Functionen von $x$ vom $n$ten, resp. $n - 1$ten Grade sind und in $\boldsymbol{U}$ die höchste Potenz $x^n$ die Einheit zum Coëfficienten hat. Die linke Seite von (\emph{h}.) wird
\[ \frac{-\psi(\nu\Sic{197})\boldsymbol{V}^2}{\boldsymbol{P}^2} - \tfrac{1}{2}\psi'(y)\frac{\boldsymbol{V}}{\boldsymbol{P}}, \]
und wenn man durch $\boldsymbol{U}'$, $\boldsymbol{V}'$ die Ableitungen von $\boldsymbol{U}$, $\boldsymbol{V}$ nach $t$ bezeichnet, welche sich leicht in solche nach $x$ umsetzen lassen, so wird
\[ \frac{\partial^2 \log \boldsymbol{P}}{\partial t^2} = -\frac{(\boldsymbol{U}' - \boldsymbol{V}'y)^2}{(\boldsymbol{U} - \boldsymbol{V}y)^2} + \frac{\boldsymbol{U}'' - \boldsymbol{V}''y}{\boldsymbol{U} - \boldsymbol{V}y}. \]
Ferner ist offenbar
\[ \boldsymbol{D}\boldsymbol{X}_1 + 2\boldsymbol{E}\boldsymbol{X}_2 \quad \mathrm{von\ der\ Form} \quad a + by + cy^2, \]
wo $a$, $b$, $c$ Constanten sind, denn da
\[ \boldsymbol{P} = x^n + (a_1 - b_1 y)x^{n-1} + (a_2 - b_2 y)x^{n-2} + \EISdots{4} \]
gesetzt werden kann, so wird
\[ \boldsymbol{X}_1 = -a_1 + b_1 y, \qquad \boldsymbol{X}_2 = (a_1 - b_1 y)^2 - 2(a_2 - b_2 y). \]
Die Gleichung (\emph{h}.) liefert demnach, wenn man die Nenner fortschafft:
\begin{gather*}
2\psi(y)\boldsymbol{V}^2 + \psi'(y)\boldsymbol{V}(\boldsymbol{U} - \boldsymbol{V}y) + (a + by + cy^2 - \boldsymbol{D}nx - 2\boldsymbol{E}nx^2)(\boldsymbol{U} - \boldsymbol{V}y)^2 \\
= 2(\boldsymbol{U}' - \boldsymbol{V}'y)^2 - 2(\boldsymbol{U} - \boldsymbol{V}y)(\boldsymbol{U}'' - \boldsymbol{V}''y).
\end{gather*}
Da diese Gleichung unabhängig von dem Werthe von $y$ bestehen muß, so \Pg{32:67}zerfällt sie, wenn man für $\psi(y)$ und $\psi'(y)$ ihre Werthe
\begin{align*}
\psi(y) &= \mathfrak{A} + \mathfrak{B}y + \mathfrak{C}y^2 + \mathfrak{D}y^3 + \mathfrak{E}y^4,\\
\psi'(y) &= \mathfrak{B} + 2\mathfrak{C}y + 3\mathfrak{D}y^2 + 4\mathfrak{E}y^3
\end{align*}
setzt, nach Potenzen von $y$ ordnet und die Coëfficienten gleicher Potenzen von $y$ vergleicht, in 5 Gleichungen, von denen zwei, welche die Coëfficienten von $y^3$ und $y^4$ ergeben, nur zeigen, daß $b = \mathfrak{D}$, $c = 2\mathfrak{E}$ ist, während die übrigen drei totale Differenzialgleichungen zur Bestimmung von $\boldsymbol{U}$ und $\boldsymbol{V}$ sind, nämlich die folgenden:
\[ \left\{\begin{array}{r@{\;=\;}l}
2\mathfrak{A}\boldsymbol{V}^2 + \mathfrak{B}\boldsymbol{U}\boldsymbol{V} + \gamma\boldsymbol{U}^2 & 2(\boldsymbol{U}'^2 - \boldsymbol{U}\boldsymbol{U}''),\\
\mathfrak{B}\boldsymbol{V}^2 + 2(\mathfrak{C} - \gamma)\boldsymbol{U}\boldsymbol{V} + \mathfrak{D}\boldsymbol{U}^2 & 2(-2\boldsymbol{U}'\boldsymbol{V}' + \boldsymbol{U}\boldsymbol{V}'' + \boldsymbol{V}\boldsymbol{U}''),\\
\gamma\boldsymbol{V}^2 + \mathfrak{D}\boldsymbol{U}\boldsymbol{V} + 2\mathfrak{E}\boldsymbol{U}^2 & 2(\boldsymbol{V}'^2 - \boldsymbol{V}\boldsymbol{V}''),
\end{array}\right. \tag*{(\textit{k}.)} \]
wo $\gamma = a - \boldsymbol{D}nx - 2\boldsymbol{E}nx^2$ ist. Wenn man diese drei Gleichungen addirt, nachdem man die erste mit $\frac{1}{2}\boldsymbol{V}^2$, die zweite mit $\frac{1}{2}\boldsymbol{U}\boldsymbol{V}$, die dritte mit $\frac{1}{2}\boldsymbol{U}^2$ multiplicirt hat, so gelangt man zu der folgenden:
\[ \mathfrak{A}\boldsymbol{V}^4 + \mathfrak{B}\boldsymbol{V}^3\boldsymbol{U} + \mathfrak{C}\boldsymbol{V}^2\boldsymbol{U}^2 + \mathfrak{D}\boldsymbol{V}\boldsymbol{U}^3 + \mathfrak{E}\boldsymbol{U}^4 = (\boldsymbol{U}'\boldsymbol{V} - \boldsymbol{U}\boldsymbol{V}')^2, \]
welche nichts anders ist, als die Gleichung (1.); die Gleichung (1.) ist also eine unmittelbare Folge der drei obigen Differenzialgleichungen; es ist aber vortheilhafter, die \emph{drei} obigen Gleichungen zu benutzen, als zwei derselben in Verbindung mit (1.). Wenn $\mathfrak{B}$ und $\mathfrak{D}$, so wie $\boldsymbol{B}$ und $\boldsymbol{D}$ Null sind, so erhält man aus der ersten und dritten der obigen die von \emph{Jacobi} aufgestellten Differenzialgleichungen; die zweite wird in diesem Falle besonders einfach, da sich ihre linke Seite auf das eine Glied $2(\mathfrak{C} - \gamma)\boldsymbol{U}\boldsymbol{V}$ reducirt.

Betrachten wir noch den Fall, welcher der Einfachheit nach auf den eben behandelten folgt, und bei welchem $\boldsymbol{P}$ in Bezug auf $y$ auf den zweiten Grad steigt. Es sei also
\[ \boldsymbol{P} = \boldsymbol{U} + \boldsymbol{V}y + \boldsymbol{W}y^2. \]
Daß Integrale von dieser Form existiren, lehrt z. B. die Form, in welcher \emph{Euler} zuerst das Summations- oder Additions-Theorem aufgestellt hat. Die linke Seite von (\emph{h}.) wird
\begin{align*}
\frac{\partial^2 \log\boldsymbol{P}}{\partial u^2} &= \psi(y)\frac{\partial^2 \log\boldsymbol{P}}{\partial y^2} + \frac{1}{2}\psi'(y)\frac{\partial \log\boldsymbol{P}}{\partial y}\\
&= \psi(y)\left(\frac{\boldsymbol{P}_{,,}}{\boldsymbol{P}} - \frac{\boldsymbol{P}_{,}^2}{\boldsymbol{P}^2}\right) + \frac{1}{2}\psi'(y)\frac{\boldsymbol{P}_{,}}{\boldsymbol{P}}\\
&= \frac{1}{\boldsymbol{P}^2}\Big\{\psi(y)(2\boldsymbol{W}\boldsymbol{P} - (\boldsymbol{V} + 2\boldsymbol{W}y)^2) + \frac{1}{2}\psi'(y)(\boldsymbol{V} + 2\boldsymbol{W}y)\boldsymbol{P}\Big\};
\end{align*}
\Pg{32:68}ferner wird, wenn man wieder die Ableitungen nach $t$ durch oben angehängte Striche bezeichnet,
\[ \frac{\partial^2 \log \boldsymbol{P}}{\partial t^2} = \frac{1}{\boldsymbol{P}^2}\left\{(\boldsymbol{U}+\boldsymbol{V}y+\boldsymbol{W}y^2)(\boldsymbol{U}''+\boldsymbol{V}''y+\boldsymbol{W}''y^2)-(\boldsymbol{U}'+\boldsymbol{V}'y+\boldsymbol{W}'y^2)^2\right\}, \]
und endlich wird $\frac{1}{2}\boldsymbol{D}\boldsymbol{X}_1+\boldsymbol{E}\boldsymbol{X}_2$ eine ganze Function von $y$ mit constanten Coëfficienten, die mit $\eta$ bezeichnet sei und welche scheinbar bis auf den vierten Grad steigt; denn $\boldsymbol{P}$ nach fallenden Potenzen von $x$ geordnet nimmt die Form
\[ \boldsymbol{P} = x^n + p_1 x^{n-1} + p_2 x^{n-2} + \EISdots{4} \]
an, wo $p_1$, $p_2$, \EISdots{4} in Bezug auf $y$ vom zweiten Grade sind, während $\boldsymbol{X}_1 = -p_1$, $\boldsymbol{X}_2 = p_1^2 - 2p_2$, also $\boldsymbol{X}_2$ vom vierten Grade ist; es wird sich aber sogleich zeigen, daß $p_1$ nur vom ersten Grade und $\boldsymbol{X}_2$, also auch $\eta$, nur vom zweiten Grade sein kann, d. h. daß $\boldsymbol{W}$ in Bezug auf $x$ nur vom $n-2$ten Grade sein kann, während $\boldsymbol{V}$ vom $n-1$ten Grade ist. Entwickelt man auf diese Weise die (\emph{h}.) und schafft auf beiden Seiten den Nenner $\boldsymbol{P}^2$ weg, so erhält man eine Gleichung, die für jeden Werth von $y$ gilt, und in welcher nur das einzige Glied $\boldsymbol{P}^2\eta$ möglicherweise von höherem Grade als dem 6ten in Bezug auf $y$ sein könnte, während alle übrigen Glieder nur vom 6ten Grade sind; es müssen sich also in diesem einen Gliede alle höheren Potenzen von $y$ vernichten, und da $\boldsymbol{P}^2$ vom vierten Grade ist, weil $\boldsymbol{W}$ von Null verschieden angenommen wird, so kann $\eta$ nur höchstens vom zweiten, darf also nicht vom vierten Grade sein, und es muß demnach auch $p_1$ vom ersten Grade, und $\boldsymbol{W}$ in Bezug auf $x$ vom $n-2$ten Grade sein. Die gefundene Gleichung endlich, nach $y$ geordnet und zerfället, liefert sieben einzelne Gleichungen; nämlich zwei Gleichungen zur Bestimmung zweier der drei Constanten in $\eta$, während die dritte unbestimmt bleibt, und zur Bestimmung der drei Functionen $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ fünf totale Differenzialgleichungen, welche ich, um Weitläufigkeit zu vermeiden, nicht hinschreibe.

Man kann die hauptsächlichen Momente der Schlußfolgen, welche zu der Fundamentalgleichung (\emph{h}.) führen, noch übersichtlicher darstellen. Das Gelingen des Verfahrens beruht hauptsächlich darauf, daß, wenn
\[ \frac{\partial x}{\partial t} = \sqrt{(\varphi(x))}, \quad \frac{\partial \xi}{\partial \tau} = \sqrt{(\varphi(\xi))} \]
gesetzt wird, wo $\varphi(x)$ irgend eine ganze Function von $x$ ist, dann
\[ \left(\frac{\partial^2 \log(x-\xi)}{\partial t^2}\right) = \left(\frac{\partial^2 \log(x-\xi)}{\partial \tau^2}\right) + r \]
folgt, wo $r$ eine ganze Function von $x$ und $\xi$ ist, deren Grad in Bezug auf \Pg{32:69}jeden einzelnen der beiden Variabeln um zwei Einheiten niedriger ist, als der von $\varphi(x)$; denn aus den vorgelegten Gleichungen $\left(\frac{\partial x}{\partial t}\right)^2 = \varphi(x)$, $\left(\frac{\partial \xi}{\partial \tau}\right)^2 = \varphi(\xi)$ ergiebt sich $\frac{\partial^2 x}{\partial t^2} = \frac{1}{2}\varphi'(x)$, $\frac{\partial^2 \xi}{\partial \tau^2} = \frac{1}{2}\varphi'(\xi)$ und, wenn $h = x - \xi$ gesetzt wird,
\begin{align*}
h\frac{\partial^2 x}{\partial t^2} - \left(\frac{\partial x}{\partial t}\right)^2 &= -\varphi(x) + \tfrac{1}{2}h\varphi'(x) = -\varphi(\xi) - \tfrac{1}{2}h\varphi'(\xi) + h^2 r \\
&= -h\frac{\partial^2 \xi}{\partial \tau^2} - \left(\frac{\partial \xi}{\partial \tau}\right)^2 + h^2 r, \ \ \text{also}
\end{align*}
\[
\frac{1}{x - \xi}\cdot\frac{\partial^2 x}{\partial t^2} - \frac{1}{(x - \xi)^2}\left(\frac{\partial x}{\partial t}\right)^2 = \frac{1}{\xi - x}\cdot\frac{\partial^2 \xi}{\partial \tau^2} - \frac{1}{(\xi - x)^2}\left(\frac{\partial \xi}{\partial \tau}\right)^2 + r,
\]
oder, was dasselbe ist,
\[
\left(\frac{\partial^2 \log(x - \xi)}{\partial t^2}\right) = \left(\frac{\partial^2 \log(x - \xi)}{\partial \tau^2}\right) + r.
\]
Wird nun eine Differenzialgleichung von folgender Form:
\[
\frac{\partial \xi}{\sqrt{\varphi(\xi)}} = f(y)\,\partial y
\]
vorgelegt, und betrachtet man $y$ als Function von $u$, von der Art, daß $\frac{\partial y}{\partial u} = \frac{1}{f(y)}$ ist, so hat man
\[
\partial \tau = \partial u,
\]
folglich wird die vorhin abgeleitete Formel:
\[
\left(\frac{\partial^2 \log(x - \xi)}{\partial t^2}\right) = \left(\frac{\partial^2 \log(x - \xi)}{\partial u^2}\right) + r.
\]
Im Fall ein algebraisches Integral $\boldsymbol{P} = 0$ der vorgelegten Differenzialgleichung existirt, wo man $\boldsymbol{P}$ als eine ganze Function von $x$ und $y$ annehmen kann, die für $x = \xi$ verschwindet, wird $\log \boldsymbol{P} = \EISsum \log(x - \xi)$, wenn die Summation sich über alle Wurzeln $\xi$ der Gleichung $\boldsymbol{P} = 0$ ausdehnt, mithin erhält man
\[
\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial t^2}\right) = \left(\frac{\partial^2 \EISsum \log(x - \xi)}{\partial t^2}\right) = \left(\frac{\partial^2 \EISsum \log(x - \xi)}{\partial u^2}\right) + \EISsum r = \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial u^2}\right) + \EISsum r.
\]
$\EISsum r$ als symmetrische ganze Function aller $\xi$ und außerdem als ganze Function von $x$, deren Grad oben angegeben, wird einer ganzen Function von $x$ und $y$ gleich, deren Grad in Bezug auf $y$ dem von $\boldsymbol{P}$ gleichkommt, und in Bezug auf $x$ um zwei Einheiten niedriger ist, als der von $\varphi(x)$. Der eben gefundenen Formel
\[
\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial t^2}\right) = \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial u^2}\right) + \EISsum r
\]
\Pg{32:70}genügt also jedes algebraische Integral $\boldsymbol{P} = 0$ der Differenzialgleichung
\[
\frac{\partial x}{\sqrt{\varphi(x)}} = f(y)\,\partial y,
\]
und es ist in dieser Formel $\boldsymbol{P}$ eine (nach $x$ ganze) Function der in ihr als unabhängig zu betrachtenden Variabeln $x$ und $y$; der Coëfficient der höchsten Potenz von $x$ in $\boldsymbol{P}$ ist $= 1$ und $x$ resp. $y$ sind Functionen von $t$ resp. $u$, deren Abhängigkeit durch die Gleichungen
\[
\frac{\partial x}{\partial t} = \sqrt{\varphi(x)}, \qquad \frac{\partial y}{\partial u} = \frac{1}{f(y)}
\]
bestimmt wird.

\Closing{Im Februar 1846.}

\Paper{E33}{5}{Notiz über Partialbrüche.}{(Von Herrn \emph{G. Eisenstein}, Dr. phil. zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 32 (1846), pp.~71--74 (\emph{Mathematische Werke}, no.~29)}{Crelle 32 (1846)}{Notiz über Partialbrüche.}%
\EIShyph{german}%
\leavevmode \Pg{32:71}Es sei $\varOmega$ eine ganze Function von $x$ vom $n$ten Grade, deren höchstes Glied $x^n$ die Einheit zum Coëfficienten hat, während die übrigen Coëfficienten als Functionen von $y$ angenommen werden. Bezeichnen $x_1$, $x_2$, \EISdots{4}\, $x_n$ die $n$ Wurzeln der Gleichung
\[ \varOmega = 0, \]
welche als eben so viele Functionen von $y$ zu betrachten sind, so hat man für jeden Werth von $x$ und $y$ identisch:
\[ \varOmega = \EISprod(x - x_\mu), \qquad \log\varOmega = \EISsum\log(x - x_\mu), \]
folglich, wenn man auf beiden Seiten nach $y$ differenziirt, wobei $x$ als constant anzusehen ist,
\[ \frac{1}{\varOmega}\left(\frac{\partial\varOmega}{\partial y}\right) = -\EISsum\frac{\partial x_\mu}{\partial y}\cdot\frac{1}{x - x_\mu}. \tag*{(1.)} \]
Der Differenzialquotient $\frac{\partial x_\mu}{\partial y}$ kann vermöge der Gleichung $\varOmega = 0$ ausgedrückt werden, denn diese giebt für $x = x_\mu$,
\begin{gather*}
\left(\frac{\partial\varOmega}{\partial y}\right) + \frac{\partial\varOmega}{\partial x}\cdot\frac{\partial x}{\partial y} = 0, \text{ also} \\
\frac{\partial x}{\partial y} = -\frac{\left(\frac{\partial\varOmega}{\partial y}\right)}{\left(\frac{\partial\varOmega}{\partial x}\right)} = -\frac{\varOmega_1}{\varOmega'},
\end{gather*}
nach der Bezeichnung von \emph{Lagrange;} die Gleichung (1.) wird hiernach
\[ \frac{1}{\varOmega}\left(\frac{\partial\varOmega}{\partial y}\right) = \EISsum\frac{\varOmega_1}{\varOmega'}\cdot\frac{1}{x - x_\mu}, \tag*{(2.)} \]
wo rechts in $\frac{\varOmega_1}{\varOmega'}$ nach geschehener Differenziation $x = x_\mu$ zu setzen ist. In dem speciellen Falle, wenn $\varOmega$ die Form
\[ \varOmega = \boldsymbol{U} + \boldsymbol{V}y \]
hat, wo $\boldsymbol{U}$, $\boldsymbol{V}$ ganze Functionen von $x$ vom $n$ten resp. $n - 1$ten Grade mit \Pg{32:72}constanten Coëfficienten sind, wird
\[ \varOmega_1 = \left(\frac{\partial\varOmega}{\partial y}\right) = \boldsymbol{V} \quad \mathrm{und} \quad \varOmega' = \boldsymbol{U}' + \boldsymbol{V}'y; \]
demnach giebt die (2.) in diesem Falle
\[ \frac{\boldsymbol{V}}{\boldsymbol{U} + \boldsymbol{V}y} = \EISsum \frac{\boldsymbol{V}}{\boldsymbol{U}' + \boldsymbol{V}'y} \cdot \frac{1}{x - x_\mu}, \tag*{(3.)} \]
wo rechts in $\frac{\boldsymbol{V}}{\boldsymbol{U}' + \boldsymbol{V}'y}$ nach geschehener Differenziation $x = x_\mu$ zu setzen ist.

So lange $y$ allgemein bleibt, sind die Wurzeln der Gleichung $\varOmega = 0$ alle verschieden, und $\varOmega'$ kann nicht für $x = x_\mu$ verschwinden; sind nun auch die Wurzeln der Gleichung $\boldsymbol{U} = 0$ alle verschieden, so kann man in (3.) geradezu $y = 0$ setzen und erhält
\[ \frac{\boldsymbol{V}}{\boldsymbol{U}} = \EISsum \frac{\boldsymbol{V}}{\boldsymbol{U}'} \cdot \frac{1}{x - x_\mu}, \tag*{(4.)} \]
wo $x_1$, $x_2$, \EISdots{4} $x_n$ die Wurzeln der Gleichung $\boldsymbol{U} = 0$ sind, und in $\frac{\boldsymbol{V}}{\boldsymbol{U}'}$ nach geschehener Differenziation $x = x_\mu$ zu setzen ist. Dies ist die bekannte Zerfällung in Partialbrüche. Wenn man fortfährt, die Gleichung (1.) nach $y$ zu differenziiren, und die Werthe von
\[ \frac{\partial^2 x_\mu}{\partial y^2}, \quad \frac{\partial^3 x_\mu}{\partial y^3}, \quad \mathrm{etc.} \]
aus der Gleichung $\varOmega = 0$ bestimmt, so erhält man auf dieselbe Weise die Zerfällung von $\frac{\boldsymbol{V}^2}{\boldsymbol{U}^2}$, $\frac{\boldsymbol{V}^3}{\boldsymbol{U}^3}$, u. s. w. Z. B. eine einmalige Differenziation der Gleichung (1.) giebt
\[ \frac{1}{\varOmega^2}\left(\frac{\partial\varOmega}{\partial y}\right)^2 - \frac{1}{\varOmega} \cdot \frac{\partial^2\varOmega}{\partial y^2} = \EISsum\left(\frac{\partial x_\mu}{\partial y}\right)^2 \frac{1}{(x - x_\mu)^2} + \EISsum \frac{\partial^2 x_\mu}{\partial y^2} \cdot \frac{1}{x - x_\mu}: \]
nun ist für $x = x_\mu$
\begin{align*} \left(\frac{\partial x}{\partial y}\right)^2 = \frac{\varOmega_,^2}{\varOmega'^2}, \qquad \frac{\partial^2 x}{\partial y^2} &= \frac{-\varOmega'\left(\varOmega_{,,} + \varOmega'_,\frac{\partial x}{\partial y}\right) + \varOmega_,\left(\varOmega'_, + \varOmega''\frac{\partial x}{\partial y}\right)}{\varOmega'^2} \\ &= \frac{-\varOmega'^2\varOmega_{,,} + \varOmega_,(2\varOmega'_,\varOmega' - \varOmega_,\varOmega'')}{\varOmega'^3}, \end{align*}
welche Werthe rechts eingesetzt werden müssen; wenn $\varOmega = \boldsymbol{U} + \boldsymbol{V}y$ ist, so hat man $\varOmega_, = \boldsymbol{V}$, $\varOmega_{,,} = 0$, also kommt
\[ \frac{\boldsymbol{V}^2}{(\boldsymbol{U} + \boldsymbol{V}y)^2} = \EISsum \frac{\boldsymbol{V}^2}{\varOmega'^2} \cdot \frac{1}{(x - x_\mu)^2} + \EISsum \frac{\boldsymbol{V}(2\boldsymbol{V}'\varOmega' - \boldsymbol{V}\varOmega'')}{\varOmega'^3} \cdot \frac{1}{x - x_\mu} \]
\Pg{32:73}und für $y = 0$
\[\frac{\boldsymbol{V}^2}{\boldsymbol{U}^2} = \EISsum \frac{\boldsymbol{V}^2}{\boldsymbol{U}'^2}\cdot\frac{1}{(x - x_\mu)^2} + \EISsum \frac{\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'')}{\boldsymbol{U}'^3}\cdot\frac{1}{x - x_\mu},\]
wo rechts in $\frac{\boldsymbol{V}^2}{\boldsymbol{U}'^2}$ und $\frac{\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'')}{\boldsymbol{U}'^3}$, $x = x_\mu$ zu setzen ist; und so weiter fort. Bei der bekannten Ableitung des Falles, wenn gleiche Wurzeln vorkommen, durch Differenziiren nach diesen Wurzeln, verweile ich nicht; man vergleiche hierüber \emph{Jacobi's} „Analytische Untersuchungen über Partialbrüche, Berlin bei Herbig 1825.”

Die Summe der Wurzeln $x_1$, $x_2$, \EISdots{4}\, $x_n$ ist gleich dem negativen Coëfficienten von $x^{n-1}$ in $\varOmega$, also, wenn man diesen Coëfficienten durch $k$ bezeichnet,
\[\EISsum x_\mu = -k \quad \mathrm{und} \quad \EISsum \frac{\partial x_\mu}{\partial y} = -\frac{\partial k}{\partial y}.\]
In dem Falle $\varOmega = \boldsymbol{U} + \boldsymbol{V}y$ wird $\frac{\partial k}{\partial y} =$ dem Coëfficienten der höchsten Potenz von $\boldsymbol{V}$, während
\[\frac{\partial x_\mu}{\partial y} = \frac{-\boldsymbol{V}}{\varOmega'} \quad \textnormal{für} \quad x = x_\mu\]
ist; so daß also
\[\EISsum \frac{\boldsymbol{V}}{\varOmega'},\]
wenn man in der Summe statt $x$ alle Wurzeln der Gleichung $\varOmega = 0$ setzt, dem Coëfficienten von $x^{n-1}$ in $\boldsymbol{V}$ gleich wird. Läßt man demnach $\boldsymbol{V}$ mit $ax^{n-1}$ anfangen und setzt $y = 0$, so wird
\[\EISsum \frac{\boldsymbol{V}}{\boldsymbol{U}'} = a,\]
wenn in der Summe statt $x$ alle Wurzeln der Gleichung $\boldsymbol{U} = 0$ gesetzt werden: und hierin sind die speciellen Formeln enthalten:
\[\EISsum \frac{1}{\boldsymbol{U}'} = 0, \quad \EISsum \frac{x}{\boldsymbol{U}'} = 0, \quad \EISsum \frac{x^2}{\boldsymbol{U}'} = 0, \quad \EISdots{4} \quad \EISsum \frac{x^{n-2}}{\boldsymbol{U}'} = 0, \quad \EISsum \frac{x^{n-1}}{\boldsymbol{U}'} = 1,\]
welches bekanntlich ein sehr wichtiges und oft angewandtes System von Gleichungen ist. \emph{Jacobi} sagt darüber: „E theorematis, quae in elementis algebraicis traduntur, vix exstat aliud magis utile in quaestionibus maxime diversis.” (\emph{Crelle's} Journal 14. Band Seite 281.)

Es seien z. B. die Wurzeln der Gleichung $\boldsymbol{U} = 0$ die $n$ aufeinanderfolgenden ganzen Zahlen $1, 2, 3, \EISdots{4}\, n$, so daß
\[\boldsymbol{U} = (x - 1)(x - 2)(x - 3)\EISdots{4}(x - n);\]
\Pg{32:74}dann wird $\boldsymbol{U}'$ für $x = \mu$,
\begin{align*}
&= (\mu - 1)(\mu - 2)\EISdots{4}(\mu - (\mu - 1))(\mu - (\mu + 1))\EISdots{4}(\mu - n)\\
&= (-1)^{n-\mu}\, 1\cdot 2\cdot 3\EISdots{4}(\mu - 1) \times 1\cdot 2\cdot 3\EISdots{4}(n - \mu)\\
&= \frac{(-1)^{\mu}}{\mu\, n_{\mu}}(-1)^{n} n!,
\end{align*}
wenn $n_{\mu}$ den $\mu$ten Binomialcoëfficienten für den Exponenten $n$ bezeichnet; die obigen Formeln geben hiernach
\begin{gather*}
\EISsum(-1)^{\mu} n_{\mu}\mu = 0, \quad \EISsum(-1)^{\mu} n_{\mu}\mu^{2} = 0, \quad \EISdots{4}, \quad \EISsum(-1)^{\mu} n_{\mu}\mu^{n-1} = 0,\\
\EISsum(-1)^{\mu} n_{\mu}\mu^{n} = (-1)^{n} n!,
\end{gather*}
welche Formeln man gewöhnlich aus der Differenzenrechnung abzuleiten pflegt. Aus der letzten dieser Formeln
\[ \EISsum_{\mu=1}^{\mu=n}(-1)^{\mu} n_{\mu}\mu^{n} = (-1)^{n} n! \]
hat bekanntlich \emph{Lagrange} den \emph{Wilson}schen Satz bewiesen. Ist nämlich $n + 1 = p$ eine ungerade Primzahl, so hat man nach dem \emph{Fermat}schen Satz $\mu^{n} \equiv 1 \;(\mathrm{mod.}\,p)$, also
\begin{align*}
n! &\equiv \EISsum(-1)^{\mu} n_{\mu} \;(\mathrm{mod.}\,p), \text{ aber}\\
\EISsum(-1)^{\mu} n_{\mu} &= (1 - 1)^{\mu}\Sic{198} - 1 = -1, \text{ folglich}\\
n! &\equiv -1 \;(\mathrm{mod.}\,p), \text{ d. h. } (p - 1)! \equiv -1 \;(\mathrm{mod.}\,p).
\end{align*}
Man erhält ähnliche Formeln, wenn man zu Wurzeln der Gleichung $\boldsymbol{U} = 0$ die aufeinanderfolgenden Quadratzahlen und dergl. annimmt.

\Closing{Im Februar 1846.}

\Paper{E34}{9}{Neue Theoreme der höheren Arithmetik.}{(Von Herrn Dr. phil. \emph{G. Eisenstein,} Privatdocent zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~117--136 (\emph{Mathematische Werke}, no.~30)}{Crelle 35 (1847)}{Neue Theoreme der höheren Arithmetik.}%
\EIShyph{german}%
\leavevmode \Pg{35:117}Angeregt durch die gewichtigen Worte in No.~266. von \emph{Gauß} „Disquisitiones Arithmeticae,” unternahm ich vor längerer Zeit eine ausführliche Untersuchung der quadratischen Formen mit mehreren Variabeln; die Früchte meiner Forschungen in diesem großen Felde zu publiciren bin ich bis jetzt theils durch andere Arbeiten, theils durch den Wunsch nach größerer Vereinfachung der Theorieen abgehalten worden. Ehe ich daher an die Herausgabe einer umfangreichen Abhandlung über diesen Gegenstand gehe, glaube ich den Freunden der Zahlentheorie vielleicht keinen unangenehmen Dienst zu erweisen, wenn ich ihnen einstweilen einige neue Sätze mittheile, welche sich hauptsächlich auf positive ternäre quadratische Formen beziehen.

Die Grundzüge zu einer Theorie der ternären Formen, welche später von \emph{Seeber} in einem besondern Werke weiter verfolgt worden sind, finden sich in Disq. Arithm. in der zweiten Hälfte der fünften Section von No.~266. an. Es ist sehr wahrscheinlich, daß \emph{Gauß} seine Untersuchungen viel weiter ausgeführt hat, als er am angeführten Orte sehen läßt; indessen führt er uns dort die ternären Formen nicht um ihrer selbst willen vor, sondern nur in einer Digression und als Hülfsmittel für die Theorie der binären Formen, um diese letztern durch jene näher zu beleuchten. --- Die Nomenclatur, welcher sich \emph{Seeber} in seinem Werke bedient, weicht in einigen Puncten von der \emph{Gaußischen} ab; ich werde hier bei derjenigen bleiben, welche \emph{Gauß} eingeführt hat. Hiernach ist eine ternäre quadratische Form oder schlechthin eine ternäre Form ein Ausdruck von folgender Gestalt:
\[ ax^2 + a'x'^2 + a''x''^2 + 2bx'x'' + 2b'xx'' + 2b''xx' = f, \]
in welchem die Coëfficienten $a$, $a'$, $a''$, $b$, $b'$, $b''$ gegebene, die Größen $x$, $x'$, $x''$ unbestimmte oder variable ganze Zahlen vorstellen. Die Form
\[ \boldsymbol{A}x^2 + \boldsymbol{A}'x'^2 + \boldsymbol{A}''x''^2 + 2\boldsymbol{B}x'x'' + 2\boldsymbol{B}'xx'' + 2\boldsymbol{B}''xx' = \boldsymbol{F}, \]
in welcher
\begin{align*}
\boldsymbol{A} &= b^2 - a'a'', & \boldsymbol{A}' &= b'^2 - aa'', & \boldsymbol{A}'' &= b''^2 - aa', \\
\boldsymbol{B} &= ab - b'b'', & \boldsymbol{B}' &= a'b' - bb'', & \boldsymbol{B}'' &= a''b'' - bb'
\end{align*}
\Pg{35:118}ist, nennt \emph{Gauß} die zugeordnete Form der Form $f$. Die Determinante der Form $f$ ist die Coëfficientenverbindung
\[ ab^2 + a'b'^2 + a''b''^2 - aa'a'' - 2bb'b'' = \boldsymbol{D}; \]
sie ist zugleich die negative Determinante des linearen Systems
\[ \begin{pmatrix} a, & b'', & b' \\ b'', & a', & b \\ b', & b, & a'' \end{pmatrix}, \]
welches ich das Formensystem der Form $f$ nenne; das umgekehrte System des Formensystems mit der Determinante des letztern, d. h. mit $-\boldsymbol{D}$, multiplicirt, liefert das Formensystem der zugeordneten Form; die Determinante der zugeordneten Form ist $= \boldsymbol{D}^2$, und die zugeordnete von der zugeordneten $= \boldsymbol{D}f$, d. h. sie geht aus $f$ hervor, wenn man alle sechs Coëfficienten mit $\boldsymbol{D}$ multiplicirt. Wenn $f$ durch eine lineare Substitution
\[ \begin{pmatrix} \alpha, & \alpha', & \alpha'' \\ \beta, & \beta', & \beta'' \\ \gamma, & \gamma', & \gamma'' \end{pmatrix} = \boldsymbol{S}, \]
deren Coëfficienten ganze Zahlen und deren Determinante $= +1$ ist, in eine andere ternäre Form $f'$ übergeht, wodurch zugleich der Rückweg von $f'$ zu $f$ durch das umgekehrte System des Systems $\boldsymbol{S}$, welches ebenfalls ganze Coëfficienten hat, gegeben ist, so heißen die beiden Formen $f$ und $f'$ \emph{äquivalent}. Ihre zugeordneten Formen $\boldsymbol{F}$ und $\boldsymbol{F}'$ sind dann ebenfalls äquivalent und man erhält die Substitution von $\boldsymbol{F}$ in $\boldsymbol{F}'$, wenn man das System $\boldsymbol{S}$ umkehrt und dann transponirt, d. h. die Verticalreihen zu Horizontalreihen und die Horizontalreihen zu Verticalreihen macht. Äquivalente Formen haben dieselbe Determinante, denn das Formensystem von $f'$ wird erhalten, wenn man das transponirte System des Systems $\boldsymbol{S}$, das Formensystem von $f$ und das System $\boldsymbol{S}$ selbst in der genannten Reihenfolge mit einander zu einem neuen Systeme zusammensetzt. Zu diesen algebraischen Beziehungen ist noch hinzuzufügen, daß für äquivalente Formen derselbe größte gemeinschaftliche Theiler der Coëfficienten der Formensysteme Statt findet. Alle unter einander äquivalenten Formen werden jedesmal in eine Classe zusammengefaßt; alle Formen einer Classe haben dieselbe Determinante; aber dieser Satz gilt nicht umgekehrt, sondern zu jeder Determinante gehört eine gewisse Anzahl Classen ternärer Formen, welche, wie \emph{Gauß} bewiesen hat, immer endlich ist. Dieses letztere Resultat gilt übrigens, um es beiläufig zu sagen, allgemein, und wenn man den Begriff des Formensystems, der Determinante und der Äquivalenz auf \Pg{35:119}Formen mit $n$ Variabeln erweitert, so gehört für quadratische Formen mit $n$ Variabeln zu jeder Determinante eine \emph{endliche} Anzahl Classen.

Die Eintheilung der ternären Formen in bestimmte und unbestimmte und die der erstern in positive und negative ist nicht auf ganze Werthe der Coëfficienten und der Variabeln beschränkt. In der That läßt sich jede ternäre Form mit reellen Coëfficienten und reellen Variabeln durch eine lineare Substitution mit \emph{reellen} Coëfficienten in eine Form transformiren, wie
\[ \varepsilon\xi^2 + \varepsilon'\xi'^2 + \varepsilon''\xi''^2, \]
in welcher $\varepsilon$, $\varepsilon'$, $\varepsilon''$ den Werth $\pm 1$ haben. Sind nun $\varepsilon$, $\varepsilon'$, $\varepsilon''$ alle $= +1$, so ist die Form, von welcher man ausging, eine positive; sind $\varepsilon$, $\varepsilon'$, $\varepsilon''$ alle drei $= -1$, so ist sie eine negative; in den sechs übrigen Fällen ist sie eine unbestimmte Form. Diese Betrachtung gilt ebenfalls allgemein; nämlich jede quadratische Form mit $n$ reellen Variabeln und reellen Coëfficienten kann durch eine reelle Substitution in ein Aggregat von $n$ Quadraten transformirt werden, welche entweder durch $+$ oder durch $-$ verbunden sind; sind nun hier alle $n$ Quadrate mit $+$ oder alle $n$ mit $-$ behaftet, so ist die Form eine bestimmte, im ersten Fall eine positive, im zweiten eine negative; finden dagegen Zeichenwechsel Statt, so ist sie eine unbestimmte Form und man kann für letztere noch Unter-Abtheilungen nach der Anzahl der Zeichenwechsel machen; jede unbestimmte Form kann man übrigens auf diese Art in ein Aggregat von bestimmten Formen verwandeln, deren Anzahl bei ternären Formen immer $= 2$ ist. Durch Betrachtung der positiven Formen sind zugleich die negativen erledigt, welche aus jenen hervorgehen, wenn man alle Coëfficienten mit $-1$ multiplicirt. Characteristische Eigenschaften der positiven Formen sind (außerdem daß sie für alle reellen Werthe der Variabeln keine negativen Werthe annehmen können): daß alle reellen Werthe der Variabeln, für welche eine positive Form einen und denselben Werth annimmt, zwischen ganz bestimmten Grenzen eingeschlossen sind, und daß sie den Werth Null nur dann erhalten können, wenn sämmtliche Variabeln $= 0$ gesetzt werden.

Wenn man in das Substitutionssystem $\boldsymbol{S}$ für die Coëfficienten $\alpha$, $\alpha'$ etc. alle möglichen ganzen Werthe successive einführt, welche die Determinante des Systems $= +1$ machen, und der Reihe nach alle daraus hervorgehenden Transformationen auf eine gegebene Form $f$ anwendet, so wird man nicht stets lauter verschiedene Formen erhalten, sondern die Form $f$ wird wiederkommen, und es werden überhaupt Formen wieder erscheinen, welche schon einmal da waren; man erhält durch diese Operation alle Formen der Classe $\boldsymbol{K}$ \Pg{35:120}der Form $f$, aber jede nicht einmal, sondern mehrmals; ja selbst unendlich oft. Wenn irgend eine dieser Formen nur eine \emph{endliche} Anzahl mal erscheint, was bei positiven (negativen) Formen Statt findet, so erscheint jede andere Form derselben Classe eben so oft, nämlich so oft, als sich jede Form dieser Classe in sich selbst transformiren läßt; es sei $\delta$ mal. Nimmt man nun eine Form irgend einer andern Classe $\boldsymbol{K}'$ und wendet auf sie ebenfalls alle möglichen Substitutionen $\boldsymbol{S}$ an, so erhält man jede Form dieser Classe $\delta'$ mal, wenn $\delta'$ die Anzahl der Arten bezeichnet, auf welche sich jede Form der Classe $\boldsymbol{K}'$ in sich selbst oder in jede andere Form derselben Classe transformiren läßt. Die Substitutionen $\boldsymbol{S}$ sind für beide Classen dieselben, dagegen entspricht in der Classe $\boldsymbol{K}$ je $\delta$ Substitutionen \emph{nur eine einzige Form,} während in der Classe $\boldsymbol{K}'$ je $\delta'$ Substitutionen \emph{nur eine Form} entspricht. Obgleich daher jede Classe in der That unendlich viele Formen enthält, so kann man doch, wenn $\delta$ und $\delta'$ verschieden sind, nicht mit Recht sagen, daß die Classe $\boldsymbol{K}$ ebenso viele Formen enthielte, als die Classe $\boldsymbol{K}'$; im Gegentheil kann man behaupten, daß die Formen-Anzahlen dieser beiden Classen im reciproken Verhältniß der beiden Zahlen $\delta$ und $\delta'$ stehen und daß der reciproke Werth von $\delta$ das wahre \emph{Maaß} für die Totalität der Formen einer \emph{Classe,} gewissermaßen für die \emph{Dichtigkeit} der Classe sei. Man thut daher Unrecht, wenn man bei der Vergleichung oder Zusammenstellung mehrerer Classen, jede Classe als eine Einheit zählt, weil, um mich so auszudrücken, nicht jede Classe gleiche Berechtigung hat; man muß vielmehr jede Classe nach ihrem \emph{Maaße} $\frac{1}{\delta}$ zählen. Durch die Einführung dieses neuen Begriffs des \emph{Maaßes} der Classen, wird die ganze Theorie der ternären und die aller übrigen quadratischen Formen außerordeutlich\Sic{199} vereinfacht und, wie ich zu glauben wage, verschönert, während ohne denselben kaum irgendwie vorwärts zu kommen wäre. Bei den binären Formen haben alle Classen \emph{dasselbe} Maaß, gleiche Dichtigkeit; wenigstens gilt dies für alle Classen derselben Ordnung und mit wenigen Ausnahmen auch für die Vergleichung von Classen aus verschiedenen Ordnungen\footnote{Diese Ausnahmefälle finden Statt, wenn die Determinante ein Quadrat, oder das Dreifache eines Quadrats ist. Vergl. Disq. Arithm. No.~179.}; daher kommt es, daß man bei den binären Formen die Maaße der Classen ganz vernachlässigen und jede Classe als Einheit zählen kann, denn der Begriff des Maaßes ist nichts Absolutes, sondern hat nur relativen Sinn bei der Vergleichung der Classen unter einander, und man kann statt der Größe $\frac{1}{\delta}$ auch $\frac{c}{\delta}$ \Pg{35:121}für das Maaß der Classen nehmen, wenn $c$ eine Constante vorstellt, welche für alle Classen dieselbe bleibt.

Unter dem Maaße des Complexes mehrerer Classen verstehe ich die Summe der Maaße aller diesen Complex constituirenden Classen: z. B. unter dem Maaße aller Classen, welche zu derselben Determinante gehören, die Summe der Maaße aller dieser Classen; unter dem Maaße einer Ordnung, eines Genus, die Summe der Maaße aller Classen, welche diese Ordnung, resp. dieses Genus ausmachen. Das Hauptproblem, welches ich mir nun bei meinen Untersuchungen gestellt habe, ist, um es gleich von vorn herein zu sagen, die Erforschung des Maaßes der Gesammtheit der Classen, welche zu einer Determinante gehören, und es ist mir gelungen, dieses Maaß für alle Determinanten durch allgemeine Formeln auszudrücken. Will man, was vielleicht manchem Leser bequemer erscheint, die Größe, welche ich bestimmt habe, unabhängig von dem neuen Begriffe des Maaßes der Classen definiren, so muß man sagen, sie werde erhalten, wenn man ein System nichtäquivalenter ternärer Formen $f$, $f'$, $f''$, etc. für eine gegebene Determinante $\boldsymbol{D}$ aufstellt, zu jeder dieser Formen die Anzahl ihrer Transformationen $\delta$, $\delta'$, $\delta''$, \EISdots{4} in sich selbst berechnet und die Summe der reciproken Werthe dieser Anzahlen, also die Summe
\[ \frac{1}{\delta} + \frac{1}{\delta'} + \frac{1}{\delta''} + \mathrm{etc.} \]
nimmt. Da es mir in dieser Notiz nicht auf Erschöpfung des Gegenstandes ankommt, so will ich annehmen, die Determinante sei \emph{ungerade;} dadurch vermeide ich die Eintheilung der Formen in eigentliche und uneigentliche, welche nur für gerade Determinanten Statt findet. Ehe ich jedoch zu der Darstellung der Theoreme übergehe, welche den Hauptgegenstand dieser Note bilden, muß ich zuvor die Zusammenfassung der zu derselben Determinante gehörigen Classen in Ordnungen vortragen.

\Sec{Eintheilung in Ordnungen.}{Eintheilung in Ordnungen.}

Das Princip, auf welchem die Eintheilung in Ordnungen bei den ternären Formen beruht, ist wesentlich verschieden von demjenigen bei den binären Formen. Wenn man nur solche Formen betrachtet, deren Coëfficienten keinen gemeinschaftlichen Theiler haben, was wir von jetzt ab durchweg thun wollen, so fällt die Eintheilung in Ordnungen bei den binären Formen ganz weg, und es bleibt nur die Unterscheidung der eigentlichen Formen von den uneigentlichen (Disq. Arithm. No.~226, 227). Bei den ternären Formen bleibt \Pg{35:122}selbst dann noch, wenn man nur primitive Formen betrachtet, die Eintheilung in Ordnungen und beruht hier auf einem ganz neuen Eintheilungsgrunde. Wenn die Coëfficienten einer ternären Form $f$ ohne gemeinschaftlichen Theiler angenommen werden, so können immer noch die Coëfficienten ihrer zugeordneten Form $\boldsymbol{F}$ einen gemeinschaftlichen Theiler haben, welcher auf keine Art entfernt werden kann; es sei $\varOmega$ der größte (positive) gemeinschaftliche Theiler der Coëfficienten der Form $\boldsymbol{F}$, so bleibt $\varOmega$ für alle Formen $f$ einer Classe derselbe, da ja die zugeordneten Formen äquivalenter Formen ebenfalls äquivalent sind und deshalb denselben größten gemeinschaftlichen Theiler ihrer Coëfficienten haben; jeder Classe entspricht also ein ganz bestimmter Werth von $\varOmega$, den ich, um abzukürzen, den zugeordneten Factor dieser Classe nennen will; und man wird alle Classen, welchen derselbe Factor, d. h. derselbe größte gemeinschaftliche Theiler der Coëfficienten der zugeordneten Formen entspricht, in eine Ordnung zusammenfassen können, so daß sich dann alle zu derselben Determinante $\boldsymbol{D}$ gehörigen Classen nach den verschiedenen Werthen, welche der zugeordnete Factor $\varOmega$ erhalten kann, in eine Anzahl von Ordnungen zerlegen lassen. Sehen wir, welche Werthe dieser zugeordnete Factor für eine gegebene ungerade Determinante $\boldsymbol{D}$ annehmen kann. Da es sich hier nur um positive Formen handelt, so ist $\boldsymbol{F}$ negativ. Man setze $\boldsymbol{F} = -\varOmega\mathfrak{F}$, so wird $\mathfrak{F}$ eine positive und primitive Form. Die zugeordnete Form von $-\varOmega\mathfrak{F}$ ist gleich dem Producte aus $\varOmega^2$ und der zugeordneten von $\mathfrak{F}$; andrerseits ist die zugeordnete von $\boldsymbol{F}$ gleich $\boldsymbol{D}f$, und da $f$ primitiv angenommen worden ist, so muß $\varOmega^2$ in $\boldsymbol{D}$ aufgehen; $\varOmega^2$ muß also quadratischer Theiler von $\boldsymbol{D}$ sein: wenn also $\boldsymbol{D}$ keine quadratischen Theiler hat, so existirt nur eine Ordnung, nämlich die Ordnung $\varOmega = 1$. Es sei im Allgemeinen, da $\boldsymbol{D}$ negativ ist,
\[ \boldsymbol{D} = -\varOmega^2\varDelta: \]
dann ist offenbar die zugeordnete von $\mathfrak{F}$ gleich $-\varDelta f$, deren Coëfficienten den größten gemeinschaftlichen Theiler $\varDelta$ haben, und die Determinante von $\mathfrak{F}$ ist $-\varDelta^2\varOmega$, so daß einerseits die Zahlen $\varOmega$ und $\varDelta$, andrerseits die Formen $f$ und $\mathfrak{F}$ in Reciprocität zu einander stehen. Die Wurzeln aller quadratischen Theiler von $\boldsymbol{D}$ können also Werthe von $\varOmega$ sein; aber es folgt daraus noch nicht, daß für alle diese Werthe von $\varOmega$ wirklich Ordnungen existiren; die Wahrheit dieses Satzes, daß jedem jener Werthe von $\varOmega$ eine Ordnung entspricht, folgt erst daraus, daß ich das Maaß für alle Ordnungen erforscht und dasselbe niemals gleich Null gefunden habe.

\leavevmode \Pg{35:123}Wenn nun zunächst $\boldsymbol{D}$ ein Product aus lauter ungleichen Primzahlen und $= -\varDelta$ ist, so existirt für eine solche Determinante nur eine einzige Ordnung und deren Maaß ist
\[ = \frac{2\varDelta - 1}{24} = \frac{1}{12}\varDelta - \frac{1}{24}. \]
Man kann dies Resultat auch in folgender Art aussprechen:

„Wenn $\varDelta$ ein positives Product aus lauter ungleichen Primfactoren ist, und man sucht für alle nichtäquivalenten positiven ternären Formen mit der Determinante $-\varDelta$ die Anzahl ihrer Transformationen in sich selbst, so ist die zwölffache Summe der reciproken Werthe dieser Transformationszahlen, um $\frac{1}{2}$ vermehrt, gleich $\varDelta$, d. h. gleich der negativen Determinante.”

Die Induction an einigen Beispielen wird dies deutlicher machen. Für die Determinante $-1$ giebt es nur die eine Form $x^2 + y^2 + z^2$, deren Transformationszahl 24 beträgt, und es ist $\frac{12}{24} + \frac{1}{2} = 1$. Für die Determinante $-3$ existiren die beiden Formen $\begin{pmatrix} 1, & 1, & 3 \\ 0, & 0, & 0 \end{pmatrix}$ und $\begin{pmatrix} 1, & 2, & 2 \\ 1, & 0, & 0 \end{pmatrix}$ mit den Transformations-Anzahlen $\delta = 8$, $\delta' = 12$, und es ist in der That
\[ 12(\tfrac{1}{8} + \tfrac{1}{12}) + \tfrac{1}{2} = 3; \]
während für die Determinante $-5$ die Transformations-Anzahlen 8 resp. 4 der beiden Formen $\begin{pmatrix} 1, & 1, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ und $\begin{pmatrix} 1, & 2, & 3 \\ 1, & 0, & 0 \end{pmatrix}$, $12(\frac{1}{8} + \frac{1}{4}) + \frac{1}{2} = 5$ ergeben. Zur Determinante $-7$ gehören drei Classen, welche durch die einfachsten Formen $\begin{pmatrix} 1, & 1, & 7 \\ 0, & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 1, & 2, & 4 \\ 1, & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 2, & 2, & 3 \\ 1, & 1, & 1 \end{pmatrix}$ repräsentirt werden können; die erste läßt sich 8mal, die zweite 4mal, die dritte 6mal in sich selbst transformiren und es ist $12(\frac{1}{8} + \frac{1}{4} + \frac{1}{6}) + \frac{1}{2} = 12\left(\frac{3 + 6 + 4}{24}\right) + \frac{1}{2} = 7$.

Im Allgemeinen habe ich aber zur Bestimmung des Maaßes für alle Ordnungen folgendes Theorem gefunden, welches das obige als speciellen Fall einschließt.

\Sub{Theorem.}

„\emph{Es sei} $\boldsymbol{D} = -\varOmega^2\varDelta$ \emph{irgend eine negative ungerade Determinante, aus welcher irgend ein quadratischer Theiler} $\varOmega^2$ \emph{herausgezogen ist. Bezeichnet} $\boldsymbol{R}$ \emph{den größten gemeinschaftlichen Theiler von} $\varOmega$ \emph{und} $\varDelta$, \emph{und} $r, r', r''$, \emph{etc. die verschiedenen Primfactoren von} $\boldsymbol{R}$, \emph{so ist das Maaß} $\mathfrak{M}$ \emph{derjenigen Ordnung positiver ternärer Formen für die Determinante} $\boldsymbol{D}$, \Pg{35:124}\emph{welcher der Factor $\varOmega$ zugeordnet ist,}
\[ = \tfrac{1}{12}\varOmega\varDelta\left(1 - \frac{1}{r^2}\right)\left(1 - \frac{1}{r'^2}\right)\left(1 - \frac{1}{r''^2}\right)\EISdots{4}, \]
\emph{wenn $\boldsymbol{R}$ \textit{kein Quadrat} ist; ist dagegen $\boldsymbol{R}$ \textit{ein Quadrat}, so gilt folgende Formel:}
\[ \mathfrak{M} = \tfrac{1}{24}(2\varOmega\varDelta - \boldsymbol{Q})\left(1 - \frac{1}{r^2}\right)\left(1 - \frac{1}{r'^2}\right)\left(1 - \frac{1}{r''^2}\right)\EISdots{4}, \]
\emph{wo $\boldsymbol{Q}$ das größte in $\varOmega\varDelta$ aufgehende Quadrat bedeutet.}”

Wenn $\varOmega$ und $\varDelta$ relative Primzahlen zu einander sind, so ist $\boldsymbol{R} = 1$ zu nehmen, und dann hat man $\mathfrak{M} = \frac{1}{24}(2\varOmega\varDelta - \boldsymbol{Q})$; denn $\boldsymbol{R} = 1$ ist ein Quadrat und es gilt also der zweite Fall.

\emph{Beispiel}. Für die Determinante $-9$ existiren zwei Ordnungen, da 9 die beiden quadratischen Theiler 1 und $3^2$ enthält. Die erste Ordnung, welcher der Factor 1 zugeordnet ist, d. h. für welche $\varOmega = 1$, $\varDelta = 9$ ist, enthält zwei Classen, welche durch die Formen
\[ \begin{pmatrix} 1, & 1, & 9 \\ 0, & 0, & 0 \end{pmatrix} \;\mathrm{und}\; \begin{pmatrix} 1, & 2, & 5 \\ 1, & 0, & 0 \end{pmatrix} \]
repräsentirt werden können; ihre Transformations-Anzahlen sind 8 resp. 4 und ihre Maaße $\frac{1}{8}$ resp. $\frac{1}{4}$, also ist das Maaß dieser Ordnung $= \frac{3}{8}$. Um die Richtigkeit der Formel zu prüfen, hat man zu bedenken, daß hier $\boldsymbol{R} = 1$ ist, also der zweite Fall des Theorems gilt, und daß $\boldsymbol{Q} = 9$ ist, weil $\varOmega\varDelta = 9$ das größte Quadrat 9 enthält; die Formel giebt demnach $\mathfrak{M} = \frac{1}{24}(2\cdot 9 - 9) = \frac{9}{24} = \frac{3}{8}$; was mit der Beobachtung stimmt. --- Die zweite Ordnung, welcher $\varOmega = 3$, $\varDelta = 1$ entspricht, enthält die beiden Formen
\[ \EISform{8}{1,&3,&3\\0,&0,&0} \;\mathrm{und}\; \EISform{12}{2,&2,&3\\0,&0,&1}; \]
ihr Maaß beträgt $\frac{1}{8} + \frac{1}{12} = \frac{5}{24}$. In Rücksicht auf die Formel gilt wieder der zweite Fall, weil $\varOmega = 3$ und $\varDelta = 1$ keinen gemeinschaftlichen Theiler haben, also $\boldsymbol{R} = 1$ ist; ferner ist $\boldsymbol{Q} = 1$, da $\varOmega\varDelta = 3$ keinen quadratischen Theiler hat, die Formel $\mathfrak{M} = \frac{1}{24}(2\varOmega\varDelta - \boldsymbol{Q})$ giebt also $\mathfrak{M} = \frac{1}{24}(2\cdot 3 - 1) = \frac{5}{24}$; wie erforderlich. Es ist mir leider nicht möglich ein Beispiel beizubringen, welches sich auf den ersten Fall des Theorems bezöge, in welchem $\boldsymbol{R}$ kein Quadrat ist, denn die Tabelle von \emph{Seeber}, aus welcher die Formen entnommen sind\footnote{Jedoch mit Übertragung auf die \emph{Gaußische} Bezeichnung.}, obwohl sie bis 100 zu gehen scheint, geht doch in der That nur \Pg{35:125}bis zur Determinante $-25$; dies entspringt aus der abweichenden Definition, welche \emph{Seeber} von einer Determinante gegeben hat; es wäre sehr zu wünschen, daß ein geschickter Rechner es unternähme die \emph{Seeber}sche Tabelle fortzusetzen. Die Transformations-Anzahlen der Formen, deren reciproke Werthe die Maaße der einzelnen Classen sind, finden sich natürlich nicht in der \emph{Seeber}schen Tabelle; ich habe eine sehr einfache und expeditive Methode gefunden, nach welcher ich diese Anzahlen berechne, ohne die Transformationen selbst zu kennen. --- Obgleich es mir an einem beobachteten Beispiel für den ersten Fall des allgemeinen Theorems mangelt, so will ich doch, um das Theorem in ein helleres Licht zu setzen, ein Beispiel nach der Theorie berechnen, welches eine größere Mannigfaltigkeit darbietet. Ich wähle für die Determinante $-675 = -25\cdot 27$ diejenige Ordnung, welcher der Factor 3 zugeordnet ist; ich setze also $\varOmega = 3$ und $\varDelta = 75$; hier ist $\boldsymbol{R} = 3$, $r = 3$, und das Theorem giebt $\mathfrak{M} = \frac{1}{12}\cdot 3\cdot 75(1 - \frac{1}{9}) = \frac{1}{12}\cdot 3\cdot 75\cdot \frac{8}{9} = \frac{8\cdot 25}{12} = \frac{50}{3}$, so daß also $\frac{50}{3}$ das Maaß derjenigen Ordnung für die Determinante $-675$ ist, welcher der Factor 3 zugeordnet ist. --- Man zieht aus dem allgemeinen Theorem leicht die Folgerung, daß diejenige Ordnung, welche zur Determinante $-\varOmega^2\varDelta$ und zum Factor $\varOmega$ gehört, dasselbe Maaß hat, wie diejenige Ordnung, welcher zur Determinante $-\varDelta^2\varOmega$ und zum Factor $\varDelta$ gehört, was auch a priori evident ist, und wir sehen zugleich, daß nicht sowohl die Zahl $\boldsymbol{D}$, als vielmehr die Zahl $\varOmega\varDelta$ die eigentliche Bestimmungsgröße für ternäre Formen bildet, und daß letztere sehr passend statt ersterer als Determinante eingeführt werden könnte.

Es existiren übrigens für gerade Determinanten ganz ähnliche Sätze, wenn man die eigentlichen und uneigentlichen Formen unterscheidet; wie schon weiter oben angedeutet worden ist.

\Sec{Eintheilung in Genera.}{Eintheilung in Genera.}

Die Unter-Abtheilung der Ordnungen in Genera ist bei den ternären Formen weit mannigfaltiger, als bei den binären. Bei den letztern geschieht die Eintheilung nach den quadratischen Relationen, welche die durch die Formen darstellbaren Zahlen zu den verschiedenen Primtheilern der Determinante haben, und nach den quadratischen Relationen derselben zur Vier oder zur Acht, wenn diese Statt finden. Bei den ternären Formen hat man nicht allein die quadratischen Relationen der Formen selbst, sondern auch diejenigen ihrer zugeordneten Formen zu betrachten, wenn man eine vollständige und erschöpfende \Pg{35:126}Eintheilung in Genera erlangen will. Es sei $\boldsymbol{D} = -\varOmega^2\varDelta$ die (ungerade) Determinante einer gegebenen ternären Ordnung, welcher der Factor $\varOmega$ zugeordnet ist. Die Eintheilung dieser Ordnung in Genera beruht auf folgenden Principien.

1. Zu jedem Primtheiler $\omega$ von $\varOmega$ sind die durch eine Form $f$ der Ordnung darstellbaren und nicht durch $\omega$ theilbaren Zahlen entweder sämmtlich quadratische Reste, oder sämmtlich quadratische Nichtreste; ich schreibe der Form $f$ im ersten Falle den Character $f\mathfrak{R}\omega$, $\EISleg{f}{\omega} = 1$, im zweiten Falle den Character $f\mathfrak{N}\omega$, $\EISleg{f}{\omega} = -1$ zu. Alle Formen der Classe, welche $f$ enthält, haben mit $f$ denselben Character, und dieser kann also auch der ganzen Classe zugeschrieben werden.

2. Wenn durch $\boldsymbol{F} = -\varOmega\mathfrak{F}$ die zugeordnete Form der Form $f$ bezeichnet wird, so ist $\mathfrak{F}$ primitiv und positiv, und die durch $\mathfrak{F}$ darstellbaren und durch irgend einen Primtheiler $d$ von $\varDelta$ nicht theilbaren Zahlen sind zu diesem Primtheiler $d$ entweder sämmtlich quadratische Reste, oder sämmtlich Nichtreste. Ich schreibe je nach diesen beiden Fällen der Form $f$ die zugeordnete quadratische Relation oder den zugeordneten Character $\mathfrak{F}\mathfrak{R}d$, $\EISleg{\mathfrak{F}}{d} = 1$, oder den zugeordneten Character $\mathfrak{F}\mathfrak{N}d$, $\EISleg{\mathfrak{F}}{d} = -1$ zu.

3. Außer den Primfactoren von $\varOmega$ existirt keine ungerade Primzahl, zu welcher $f$ eine solche bestimmte quadratische Relation hätte, sondern in Bezug auf eine Primzahl, welche nicht in $\varOmega$ aufgeht, als Modul, kann $f$ sowohl quadratische Reste, als auch Nichtreste darstellen; und außer den in $\varDelta$ aufgehenden Primfactoren, existirt keine ungerade Primzahl, zu welcher $\mathfrak{F}$ eine bestimmte quadratische Relation hätte; in Bezug auf eine solche nicht in $\varDelta$ aufgehende Primzahl können die durch $\mathfrak{F}$ darstellbaren Zahlen ohne Unterschied sowohl quadratische Reste, als auch Nichtreste sein.

4. Keine ternäre Form mit ungerader Determinante stellt ausschließlich Zahlen $4n+1$ oder ausschließlich Zahlen $4n+3$ dar; um so weniger kann eine ternäre Form ausschließlich Zahlen von einer der vier Formen $8n+1$, $8n+3$, $8n+5$, $8n+7$ darstellen; auch kann sie nicht ausschließlich Zahlen darstellen, zu welchen $+2$ oder $-2$ quadratischer Rest oder Nichtrest wäre.

5. Jede ternäre Form in der Ordnung $\varOmega, \varDelta$ hat auf diese Weise zu allen Primtheilern von $\varOmega$ und nur zu diesen ihre bestimmten eigenthümlichen, und zu allen Primtheilern von $\varDelta$ und nur zu diesen ihre bestimmten zugeordneten Charactere. Die Gesammtheit aller dieser eigenthümlichen und aller dieser \Pg{35:127}zugeordneten Charactere in Bezug auf die verschiedenen Primtheiler von $\varOmega$ resp. $\varDelta$ bildet den \emph{vollständigen Character} der in Rede stehenden Form, so wie der sie enthaltenden Classe. Bezeichnet man demnach durch $\omega$, $\omega'$, $\omega''$, etc. die Primfactoren von $\varOmega$, welche nicht in $\varDelta$ aufgehen, durch $\partial$, $\partial'$, $\partial''$, \EISdots{4} die Primfactoren von $\varDelta$, welche nicht in $\varOmega$ aufgehen, und durch $r$, $r'$, $r''$, \EISdots{4} die gemeinschaftlichen Factoren\Sic{200} von $\varOmega$ und $\varDelta$, so wird der \emph{vollständige Character} durch die Gesammtheit der Werthe folgender Symbole (\emph{Legendre}schen Zeichen) gebildet:
\[
\tag*{($\sigma$.)}
\left\{\begin{array}{l}
\EISleg{f}{\omega}, \EISleg{f}{\omega'}, \EISleg{f}{\omega''}, \EISdots{4}, \quad \EISleg{f}{r}, \EISleg{f}{r'}, \EISleg{f}{r''}, \EISdots{4}, \\
\EISleg{\mathfrak{F}}{\partial}, \EISleg{\mathfrak{F}}{\partial'}, \EISleg{\mathfrak{F}}{\partial''}, \EISdots{4}, \quad \EISleg{\mathfrak{F}}{r}, \EISleg{\mathfrak{F}}{r'}, \EISleg{\mathfrak{F}}{r''}, \EISdots{4},
\end{array}\right.
\]
wo jedes $\omega$ und jedes $\partial$ \emph{einen}, jedes $r$ dagegen \emph{zwei} Charactere entstehen läßt.

6. Die Gesammtheit aller Formen oder aller Classen, welchen derselbe vollständige Character entspricht, bildet ein Genus. Man erhält alle vollständigen Charactere der verschiedenen Genera, wenn man jedem der Symbole in dem Schema ($\sigma$.) seine beiden Werthe $\pm 1$ ertheilt und alle Combinationen dieser Doppelwerthe bildet. Die Anzahl dieser Combinationen, also die Anzahl der Genera ist eine Potenz von 2, deren Exponent gleich ist der Anzahl aller $\omega$, plus der Anzahl aller $\partial$, plus der doppelten Anzahl aller $r$. Es ist übrigens keinesweges a priori evident, daß jedem dieser vollständigen Charactere in der That ein Genus entspricht, aber ich habe das Maaß keines dieser Genera der Null gleich gefunden. Es geht hieraus unter andern hervor, daß die Determinante $-1$ die einzige ist, zu welcher nur \emph{ein} Genus ternärer positiver Formen gehört und daß jede andere Determinante in jeder Ordnung mindestens zwei Genera enthält.

Für die Determinante $-9$ zerfällt z. B. jede der beiden Ordnungen in zwei Genera, deren jedes eine Classe enthält, so daß die vier Classen dieser Determinante auf folgende Art eingetheilt werden:
\[
\boldsymbol{D} = -9
\]
\[
\begin{array}{c|c|c|c}
\multicolumn{1}{c}{\varOmega = 1,} & \varDelta = 9 & \multicolumn{1}{c}{\varOmega = 3,} & \varDelta = 1 \\
\EISleg{\mathfrak{F}}{3} = 1 & \EISleg{\mathfrak{F}}{3} = -1 & \EISleg{f}{3} = 1 & \EISleg{f}{3} = -1 \\
\begin{pmatrix} 1, & 1, & 9 \\ 0, & 0, & 0 \end{pmatrix} & \begin{pmatrix} 1, & 2, & 5 \\ 1, & 0, & 0 \end{pmatrix} & \begin{pmatrix} 1, & 3, & 3 \\ 0, & 0, & 0 \end{pmatrix} & \begin{pmatrix} 2, & 2, & 3 \\ 0, & 0, & 1 \end{pmatrix} \\
\delta = 8 & \delta = 4 & \delta = 8 & \delta = 12
\end{array}
\]
Die resp. Maaße dieser vier Genera sind $\frac{1}{8}$, $\frac{1}{4}$, $\frac{1}{8}$, $\frac{1}{12}$.

\leavevmode \Pg{35:128}Wenn die Determinante eine negative Primzahl ist, so existiren immer nur zwei Genera; z. B. die Determinante $-7$ giebt ein Genus, für welches $\EISleg{\mathfrak{F}}{7} = 1$, welches zwei Classen enthält, und ein zweites, für welches $\EISleg{\mathfrak{F}}{7} = -1$, mit einer Classe:
\[
\begin{array}{c|c}
\multicolumn{2}{c}{\boldsymbol{D} = -7} \\
\EISleg{\mathfrak{F}}{7} = 1 & \EISleg{\mathfrak{F}}{7} = -1 \\
\EISform{8}{1,&1,&7\\0,&0,&0}, \quad \EISform{4}{1,&2,&4\\1,&0,&0} & \EISform{6}{2,&2,&3\\1,&1,&1}
\end{array}
\]
Die Maaße dieser beiden Genera sind $\frac{3}{8}$ resp. $\frac{1}{6}$. In ähnlicher Art ist für die Determinanten $-3$ und $-5$:
\[
\begin{array}{c|c|c|c}
\multicolumn{2}{c|}{\boldsymbol{D} = -3} & \multicolumn{2}{c}{\boldsymbol{D} = -5} \\
\EISleg{\mathfrak{F}}{3} = 1 & \EISleg{\mathfrak{F}}{3} = -1 & \EISleg{\mathfrak{F}}{5} = 1 & \EISleg{\mathfrak{F}}{5} = -1 \\
\EISform{8}{1,&1,&3\\0,&0,&0} & \EISform{12}{1,&2,&2\\1,&0,&0} & \EISform{8}{1,&1,&5\\0,&0,&0} & \EISform{4}{1,&2,&3\\1,&0,&0}
\end{array}
\]

Im Allgemeinen, wenn $\varOmega = 1$ ist, so existiren nur die Relationen von $\mathfrak{F}$ zu den Primfactoren von $\varDelta$ als Eintheilungsgrund für die Genera; wenn $\varDelta = 1$ ist, nur diejenigen von $f$ zu $\varOmega$; wenn aber $\varOmega$ und $\varDelta$ beide von 1 verschieden sind, so vereinigen sich beide Arten von Relationen zu einem doppelten Eintheilungsgrunde.

Die Bestimmung des Maaßes aller dieser Genera ist in folgendem allgemeinen Theorem enthalten:

\Sub{Theorem.}

\emph{„Es sei $\boldsymbol{D} = -\varOmega^2\varDelta$ eine ungerade Determinante, welche den quadratischen Theiler $\varOmega^2$ enthält; $\omega, \omega', \omega'', \EISdots{4}$ seien die nicht in $\varDelta$ enthaltenen verschiedenen Primfactoren von $\varOmega$; $\partial, \partial', \partial'', \EISdots{4}$ diejenigen von $\varDelta$, welche nicht in $\Omega$ aufgehen, endlich $r, r', r'', \EISdots{4}$ die gemeinschaftlichen Primfactoren von $\Omega$ und $\varDelta$. Giebt man den sämmtlichen Symbolen in dem Schema ($\sigma$.) bestimmte Werthe, so daß man ein bestimmtes Genus der Ordnung $\varOmega, \varDelta$ erhält, dessen vollständiger Character durch die Gesammtheit jener Werthe ausgedrückt ist: so ist das Maaß eines solchen Genus durch folgende Formel gegeben:}
\[
\mathfrak{M} = \frac{\varOmega\varDelta}{24}(2 - \varepsilon)\,\EISprod\left\{\frac{\omega + \EISleg{-\varDelta f}{\omega}}{2\omega}\right\}\EISprod\left\{\frac{\partial + \EISleg{-\varOmega\mathfrak{F}}{\partial}}{2\partial}\right\}\EISprod\left\{\frac{r^2 - 1}{4r^2}\right\},
\]
\Pg{35:129}\emph{wo $\varepsilon = \pm 1$ durch die Gleichung}
\[ \varepsilon = (-1)^{\frac{\varOmega-1}{2}\cdot\frac{\varDelta-1}{2}}\EISleg{-f}{\varOmega}\EISleg{-\mathfrak{F}}{\varDelta} \]
\emph{bestimmt wird.}”

Die drei Multiplicationen $\varPi$ in der Formel des Theorems beziehen sich resp. auf alle $\omega$, alle $\partial$, alle $r$, welche weiter oben definirt worden sind, und es ist hierbei zu betrachten, daß die Nenner 2 und 4, welche sich unter $\varPi$ befinden, nicht vor das Zeichen herausgesetzt werden dürfen, da sie in jedem Factor des Products vorkommen sollen. Ferner sind in der Formel $\EISleg{-\varDelta f}{\omega}$ und $\EISleg{-\varOmega\mathfrak{F}}{\partial}$ \emph{Legendre}sche Zeichen, deren Werthe durch den vollständigen Character des Genus gegeben sind, denn $f$ bedeutet hier irgend eine beliebige Form des Genus, dessen Maaß man bestimmen will, und $-\varOmega\mathfrak{F}$ die zugeordnete Form irgend einer solchen Form. Die Bedeutung der Symbole $\EISleg{-f}{\varOmega}$ und $\EISleg{-\mathfrak{F}}{\varDelta}$ in dem Werthe von $\varepsilon$ ist ebenfalls nicht zu verkennen; es sind dies verallgemeinerte \emph{Legendre}sche Zeichen. --- In die Formel für $\mathfrak{M}$ gehen also die einzelnen Charactere des Genus zu den Primzahlen $\omega$ und zu den $\partial$ ein, und auch die zu den $r$ finden sich wenigstens in dem Werthe von $\varepsilon$, den sie mitbestimmen helfen; es findet also \emph{nicht}, wie bei den binären Formen, eine gleichförmige Vertheilung des Maaßes der ganzen Ordnung auf ihre einzelnen Genera Statt, sondern eine ungleichmäßige, indem sich im Allgemeinen das Maaß des Genus mit seinen Characteren zugleich ändert. Man kann jedoch eine Bedingung angeben, unter welcher Genera gleiches Maaß haben. Da nämlich in der allgemeinen Formel die Relationen zu den $r$ nur im Werthe von $\varepsilon$ vorkommen und sonst nicht weiter erscheinen: so wird man aus dem vollständigen Character irgend eines Genus den eines andern ableiten, welches mit jenem gleiches Maaß hat, wenn man die Relationen zu allen $\omega$ und zu allen $\partial$ ungeändert läßt und bloß die Relationen zu den $r$ ändert, letzteres mit der Rücksicht, daß sich $\varepsilon$ nicht ändern darf, welches letztere höchstens eine einzige Bedingung zwischen den Relationen zu den $r$ geben kann. Die Anzahl der jedesmaligen Genera, welche gleiches Maaß haben, ist also entweder $2^{\mu-1}$ oder $2^{\mu}$, wenn $\mu$ die Anzahl aller $r$, und es ist zu leicht a priori anzugeben, welcher dieser beiden Fälle jedesmal Statt finden muß, als daß es nöthig wäre mich länger dabei aufzuhalten.

Um das Theorem an einem speciellen Falle deutlich zu machen, sei $\boldsymbol{D} = -q$, wo $q$ eine ungerade Primzahl. In diesem Falle ist $\varOmega = 1$, $\varDelta = q$, \Pg{35:130}also sind weder die $\omega$, noch die $r$ vorhanden und alle $\partial$ reduciren sich auf die einzige Primzahl $q$; ferner ist $\varepsilon = \left(\frac{-\mathfrak{F}}{q}\right)$; die Formel des Theorems giebt daher
\[ \mathfrak{M} = \frac{1}{48}\left\{2 - \left(\frac{-\mathfrak{F}}{q}\right)\right\}\left\{q + \left(\frac{-\mathfrak{F}}{q}\right)\right\}, \]
d. h. für dasjenige Genus, dessen Character $\mathfrak{F}\mathfrak{R}q$ oder $\left(\frac{\mathfrak{F}}{q}\right) = 1$ ist,
\[ \mathfrak{M} = \frac{1}{48}\left\{2 - (-1)^{\frac{q-1}{2}}\right\}\left\{q + (-1)^{\frac{q-1}{2}}\right\}, \]
und für das andere Genus, dessen Character $\mathfrak{F}\mathfrak{N}q$, oder $\left(\frac{\mathfrak{F}}{q}\right) = -1$, ist,
\[ \mathfrak{M} = \frac{1}{48}\left\{2 + (-1)^{\frac{q-1}{2}}\right\}\left\{q - (-1)^{\frac{q-1}{2}}\right\}. \]
Wir können die Vergleichung dieser Formel mit den obigen Beispielen für die Determinanten $-3$, $-5$ und $-7$ dem Leser überlassen.

Da nach einer Bemerkung von \emph{Seeber} die Theorie der positiven ternären Formen für die Crystallographie von Wichtigkeit sein soll, so wünsche ich, daß die neuen Sätze, welche mir dieser Theorie hinzuzufügen gelungen ist, für die Physik von einigem Nutzen sein mögen. Ich bitte zugleich die Crystallographen, mich in dieser Hinsicht zu belehren, damit ich mich bei meinen Untersuchungen über diesen Gegenstand ihrem Vortheil möglichst nahe anschließen könne.

Zum leichteren Verständniß des hier Gesagten und für den practischen Gebrauch habe ich eine Tabelle beigefügt, welche für die dreizehn ungeraden Determinanten von $-1$ bis $-25$ die zu ihnen gehörenden Classen, in Ordnungen und Genera eingetheilt, enthält. Da es bequem ist, wenn man bei einer Form sogleich aus der bloßen Ansicht eines ihrer drei ersten Coëfficienten und eines der drei ersten Coëfficienten ihrer zugeordneten Form ihren vollständigen Character und also das Genus, in welches sie rangirt werden muß, erkennen kann, so wird man die Classen durch solche Formen $f$ zu repräsentiren suchen, in welchen wenigstens einer der drei ersten Coëfficienten zur Determinante, oder wenigstens zu $\varOmega$ relative Primzahl ist, und für welche zugleich die zugeordneten Formen $-\varOmega\mathfrak{F}$ so beschaffen sind, daß wenigstens einer der drei ersten Coëfficienten in $\mathfrak{F}$ zur Determinante, oder wenigstens zu $\varDelta$ relative Primzahl ist. Entweder besitzt eine vorgelegte Form schon diese beiden Eigenschaften, oder man kann sie beide zugleich durch eine leicht zu findende Transformation in eine äquivalente Form erreichen, wenn \Pg{35:131}man bedenkt, daß irgend einer der drei ersten Coëfficienten in $f$, den man sofort zu jeder beliebigen Zahl zur relativen Primzahl machen kann, sich nicht ändert, wenn man den ihm entsprechenden Variabeln ungeändert läßt und bloß die beiden andern Variabeln transformirt: denn hierdurch erlangt man die Möglichkeit, noch außerdem über einen der drei ersten Coëfficienten der zugeordneten Form zu disponiren. So erkennt man z. B. bei der Form $\begin{pmatrix} 1, & 3, & 3 \\ 0, & 0, & 0 \end{pmatrix}$, welche zu der Ordnung $\varOmega = 3$, $\varDelta = 1$ gehört, sogleich aus ihrem ersten Coëfficienten 1, daß diese Form nur Zahlen darstellen kann, welche zu 3 quadratische Reste sind; und aus dem ersten oder zweiten Coëfficienten 2, der Form $\begin{pmatrix} 2, & 2, & 3 \\ 0, & 0, & 1 \end{pmatrix}$, welche zu derselben Ordnung gehört, erkennt man sogleich, daß diese Form nur Zahlen darstellen kann, welche zu 3 quadratische Nichtreste sind. Die Form $\begin{pmatrix} 2, & 3, & 5 \\ 0, & 0, & -1 \end{pmatrix}$ gehört zur Ordnung $\varOmega = 5$, $\varDelta = 1$; ihr erster und zweiter Coëfficient 2 und 3 sind nicht durch 5 theilbar und zu 5 Nichtreste, also kann die Form überhaupt nur Zahlen $\mathfrak{N}5$, d. h. von der Form $5n \pm 2$ darstellen. Der Form $f = \begin{pmatrix} 1, & 2, & 13 \\ -1, & 0, & 0 \end{pmatrix}$, welche zur Ordnung $\varOmega = 1$, $\varDelta = 25$ gehört, ist die Form $\begin{pmatrix} -25, & -13, & -2 \\ -\;1, & 0, & 0 \end{pmatrix}$ zugeordnet, also ist $\mathfrak{F} = \begin{pmatrix} 25, & 13, & 2 \\ 1, & 0, & 0 \end{pmatrix}$, und aus jedem der beiden Coëfficienten 13 oder 2 von $\mathfrak{F}$ erkennt man, daß der Form $\begin{pmatrix} 1, & 2, & 13 \\ -1, & 0, & 0 \end{pmatrix}$ der Character $\mathfrak{F}\mathfrak{N}5$, $\EISleg{\mathfrak{F}}{5} = -1$ zugeordnet ist. --- Da aus jeder vorgelegten Form ihre zugeordnete Form $\boldsymbol{F} = -\varOmega\mathfrak{F}$, also auch $\mathfrak{F}$ sehr leicht berechnet werden kann, so hielt ich es nicht für nöthig, die zugeordneten Formen oder die Formen $\mathfrak{F}$ in die Tabelle mit aufzunehmen. --- Durch die Eintheilung in Genera wird die Lösung der Aufgabe, zu entscheiden, ob zwei vorgelegte ternären Formen mit derselben Determinante äquivalent sind, oder nicht, außerordentlich vereinfacht: denn bevor man irgend eine andere Operation an den beiden Formen vornimmt, wird man zunächst untersuchen (was sehr leicht ist), ob sie in dasselbe Genus gehören, oder nicht; stimmen ihre vollständigen Charactere nicht vollkommen mit einander überein, so können die beiden Formen unmöglich äquivalent sein; stimmen aber ihre vollständigen Charactere überein, gehören also die Formen in dasselbe Genus, so kann es sich treffen, daß dieses Genus nur eine Classe enthält, und dann sind die vorgelegten Formen sicher äquivalent; enthält das Genus dagegen mehrere Classen, so muß man freilich eine andere Methode zu Hülfe nehmen. Wenn man also auf diese Weise auch nicht immer seinen Zweck erreicht, so hat \Pg{35:132}das Verfahren doch jedenfalls den negativen Nutzen, daß man sich durch dasselbe in vielen Fällen große Mühe ersparen kann. Unter den 33 Generibus, in welche sich die 52 Classen der Tabelle theilen, befinden sich 17, also etwa die Hälfte, in welchen nur eine Classe vorkommt, 14 Genera enthalten 2 Classen, 1 Genus enthält 3 und 1 Genus 4 Classen. Die Maaße der Genera, so wie die Anzahl der in ihnen enthaltenen Classen bilden mit steigenden Determinanten eine Progression, welche weit schneller wächst, als für die binären Formen. Die Anzahl der Determinanten, welchen eine bestimmte Classification entspricht, ist immer endlich, und im Allgemeinen kleiner als bei binären Formen.

Man bemerke noch folgende allgemeine Eigenschaft der Genera. Ich sagte oben, daß kein Genus ausschließlich weder Zahlen von einer der vier Formen $8n + 1, 3, 5, 7$, noch ausschließlich Zahlen von zweien dieser Formen repräsentiren könne; dagegen existiren in jeder Ordnung Genera, welche eine dieser vier Formen auf \emph{keine Weise} repräsentiren können, während sie die drei übrigen ohne Unterschied repräsentiren, und während auch die übrigen Genera derselben Ordnung, welche diese Eigenschaft nicht besitzen, alle vier Formen ohne Unterschied darstellen. In der That findet zwischen den einzelnen Characteren, welche den vollständigen Character eines Genus in irgend einer Ordnung constituiren, entweder die Relation
\[ \EISleg{f}{\varOmega}\EISleg{\mathfrak{F}}{\varDelta} = +(-1)^{\frac{\varOmega+1}{2}\cdot\frac{\varDelta+1}{2}}, \]
oder die entgegengesetzte Relation
\[ \EISleg{f}{\varOmega}\EISleg{\mathfrak{F}}{\varDelta} = -(-1)^{\frac{\varOmega+1}{2}\cdot\frac{\varDelta+1}{2}} \]
Statt. Hiernach theilen sich alle Genera derselben Ordnung in zwei Gruppen; die Genera der ersten Gruppe, für welche die erste der beiden eben geschriebenen Relationen Statt findet, stellen alle Zahlen der vier Formen $8n + 1, 3, 5, 7$ dar; aber kein Genus der zweiten Gruppe kann eine Zahl darstellen, welche $\equiv 7\varDelta \;(\mathrm{mod.}\,8)$ ist, wohl aber stellen die Genera der zweiten Gruppe ohne Unterschied Zahlen dar, welche $\equiv \varDelta$, $3\varDelta$ oder $5\varDelta \;(\mathrm{mod.}\,8)$ sind. Sehr bekannt ist der specielle Fall, daß keine Zahl $8n + 7$ durch die Summe von drei Quadraten darstellbar ist; die Determinante $-1$ ist die einzige, für welche die erste Gruppe gänzlich fehlt. Für die Determinante $-3$ constituirt die Form $\begin{pmatrix} 1, & 1, & 3 \\ 0, & 0, & 0 \end{pmatrix}$, für welche $\EISleg{\mathfrak{F}}{3} = 1$ ist, die erste Gruppe; diese Form stellt ohne Unterschied Zahlen $8n + 1, 3, 5, 7$ dar; die Form $\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix}$ dagegen, für \Pg{35:133}welche $\EISleg{\mathfrak{F}}{3} = -1$, bildet die zweite Gruppe und stellt nur Zahlen $8n + 1, 3, 7$ und nicht Zahlen $8n + 5$ dar. Ich verweile nicht bei den ganz ähnlichen Unterscheidungen und den ganz ähnlichen Criterien, welche sich auf die vier Formen $8n$, $8n + 2, 4, 6$ beziehen. Es sind dies Nachklänge des quadratischen Reciprocitätsgesetzes in die ternären Formen hinüber, oder desjenigen Fundamentalsatzes, welcher bewirkt, daß bei den binären Formen nur die Hälfte der a priori möglichen Genera wirklich existirt. Übrigens stellt jedes Genus sämmtliche (positive) Zahlen \emph{wirklich} dar, welche es mit Hinsicht auf diese Criterien und mit Hinsicht auf seinen vollständigen Character darzustellen fähig ist. So stellt z. B. die Form $\begin{pmatrix} 1, & 1, & 3 \\ 0, & 0, & 0 \end{pmatrix}$ wirklich \emph{jede} ungerade Zahl dar, und die Form $\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix}$ \emph{jede} ungerade Zahl, welche nicht $\equiv 5 \;(\mathrm{mod.}\,8)$ ist; die Form $\begin{pmatrix} 1, & 5, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ stellt in der That jede ungerade Zahl dar, welche zu 5 quadratischer Rest und nicht $\equiv 7 \;(\mathrm{mod.}\,8)$ ist; d. h. alle Zahlen $10n \pm 1$, welche nicht von der Form $8n + 7$, sind durch ein Quadrat und die fünffache Summe zweier Quadrate darstellbar; die Form $\begin{pmatrix} 2, & 3, & 5 \\ 0, & 0, & -1 \end{pmatrix}$ endlich stellt wirklich alle ungeraden Zahlen dar, welche zu 5 quadratische Nichtreste sind, also alle Zahlen $10n \pm 3$.

Ich beschließe dieses Résumé mit einigen speciellen Sätzen über die Darstellung von Zahlen durch quaternäre Formen. In diesen Sätzen erhalten die Variabeln der Formen alle ganzen Werthe von $-\infty$ bis $\infty$, ohne weitere Beschränkung, wenn es sich um Darstellungen überhaupt handelt; bei den \emph{eigentlichen} Darstellungen findet die Beschränkung Statt, daß die Variabeln keinen gemeinschaftlichen Theiler haben dürfen.

„Die Anzahl der eigentlichen Darstellungen irgend einer ungeraden Zahl $m$ durch die Form $x^2 + y^2 + z^2 + u^2$ beträgt
\[ 8a^{\alpha-1}(a+1)b^{\beta-1}(b+1)c^{\gamma-1}(c+1)\EISdots{4} = 8m\left(1+\frac{1}{a}\right)\left(1+\frac{1}{b}\right)\left(1+\frac{1}{c}\right)\EISdots{4}, \]
wenn $m = a^{\alpha} b^{\beta} c^{\gamma} \EISdots{4}$, und $a$, $b$, $c$, \EISdots{4} die verschiedenen Primfactoren von $m$ sind.”

„Die Anzahl aller Darstellungen der ungeraden Zahl $m$ durch die Summe von 4 Quadraten ist gleich der achtfachen Factorensumme dieser Zahl\footnote{Dieser Satz ist nicht neu, sondern schon vor langer Zeit von \emph{Jacobi} aus der Theorie der elliptischen Functionen abgeleitet worden.}.”

\leavevmode \Pg{35:134}„Es sei $m$ eine Zahl von einer der vier Formen $12n + 1$, $12n + 5$, $12n + 7$, $12n + 11$; dann ist die Anzahl der eigentlichen Darstellungen von $m = a^{\alpha} b^{\beta} c^{\gamma} \EISdots{4}$ durch
\[ x^2 + y^2 + z^2 + 3u^2, \]
je nach diesen vier linearen Formen von $m$, resp. gleich dem 6fachen, 12fachen, 2fachen oder 4fachen des folgenden Products:
\[ a^{\alpha-1}\left(a + (-1)^{\frac{a-1}{2}} \EISleg{a}{3}\right) b^{\beta-1}\left(b + (-1)^{\frac{b-1}{2}} \EISleg{b}{3}\right) c^{\gamma-1}\left(c + (-1)^{\frac{c-1}{2}} \EISleg{c}{3}\right) \EISdots{4}\text{”} \]

„Die Anzahl aller Darstellungen von $m$ ebenfalls durch die Summe von drei Quadraten und ein dreifaches Quadrat ist je nach denselben vier linearen Formen von $m$ gleich der 6fachen, $-12$fachen, $-2$fachen, oder 4fachen Differenz zwischen der Summe derjenigen Factoren von $m$, welche eine der beiden Formen $12n \pm 1$ haben, und der Summe derjenigen Factoren von $m$, welche eine der beiden Formen $12n \pm 5$ haben.”

„Mit Unterscheidung derselben vier linearen Formen $12n + 1$, 5, 7, 11 von $m$ ist die Anzahl der eigentlichen Darstellungen von $m$ durch die Form
\[ x^2 + y^2 + 2z^2 - 2uz + 2u^2 \]
resp. gleich dem 4fachen, 2fachen, 12fachen, oder 6fachen von
\[ a^{\alpha-1}\left(a + (-1)^{\frac{a-1}{2}} \EISleg{a}{3}\right) b^{\beta-1}\left(b + (-1)^{\frac{b-1}{2}} \EISleg{b}{3}\right) c^{\gamma-1}\left(c + (-1)^{\frac{c-1}{2}} \EISleg{c}{3}\right) \EISdots{4}, \]
und die Anzahl aller Darstellungen von $m$ durch dieselbe Form ist resp. gleich der 4fachen, $-2$fachen, $-12$fachen, oder 6fachen Differenz zwischen der Summe derjenigen Factoren von $m$, welche eine der beiden Formen $12n \pm 1$ haben, und der Summe der übrigen Factoren von $m$, welche von einer der beiden Formen $12n \pm 5$ sind.”

„Die Anzahl der eigentlichen Darstellungen einer ungeraden, nicht durch 5 theilbaren Zahl $m$ durch die Form
\[ x^2 + y^2 + z^2 + 5u^2 \]
beträgt, wenn $m = a^{\alpha} b^{\beta} c^{\gamma} \EISdots{4}$, entweder
\begin{gather*}
6a^{\alpha-1}\left(a + \EISleg{a}{5}\right) b^{\beta-1}\left(b + \EISleg{b}{5}\right) c^{\gamma-1}\left(c + \EISleg{c}{5}\right) \EISdots{4} \quad \mathrm{oder} \\
4a^{\alpha-1}\left(a + \EISleg{a}{5}\right) b^{\beta-1}\left(b + \EISleg{b}{5}\right) c^{\gamma-1}\left(c + \EISleg{c}{5}\right) \EISdots{4},
\end{gather*}
je nachdem $m$ zu 5 quadratischer Rest oder Nichtrest ist.

Die Anzahl aller Darstellungen einer ungeraden, nicht durch 5 theilbaren Zahl $m$ durch die Form $x^2 + y^2 + z^2 + 5u^2$ ist, wenn $m$ zu 5 quadratischer \Pg{35:135}Rest, gleich der 6fachen, und wenn $m$ zu 5 Nichtrest ist, gleich der $-4$fachen Differenz zwischen der Summe derjenigen Factoren von $m$, welche zu 5 quadratische Reste sind und der Summe derjenigen Factoren von $m$, welche zu 5 Nichtreste sind.”

Diese Sätze sind nur specielle Fälle eines allgemeinen Satzes, dessen Auseinandersetzung aber zu viele vorläufige Erörterungen und Definitionen erfordern würde.

Man kann nach \emph{Jacobi’s} Anleitung aus der Theorie der elliptischen Functionen, nämlich aus den in „Fundamenta nova etc.” gegebenen Entwicklungen der zweiten, vierten, sechsten und achten Potenz von $\sqrt{\frac{2\boldsymbol{K}}{\pi}}$ merkwürdige Theoreme über die Darstellung von Zahlen durch die Summe von zwei, vier, sechs und acht Quadraten ziehen. Bei meinen Untersuchungen werden diese Sätze durch rein arithmetische Betrachtungen bewiesen und erscheinen als specielle Fälle allgemeinerer Sätze; zugleich sieht man die Ursache ein, warum jene Entwicklungen mit der achten Potenz abgeschlossen sind, da in der That 8 die höchste Anzahl der Variabeln ist, für welche zur Determinante $-1$ nur eine Classe von Formen gehört, die durch die Summe von Quadraten repräsentirt werden kann. Außer den bekannten Sätzen für 2 und 4 Quadrate hat man folgende:

„Die Anzahl der Darstellungen einer ungeraden Zahl durch die Summe von sechs Quadraten ist, wenn diese Zahl von der Form $4n+1$ ist, gleich der 12fachen, und wenn sie von der Form $4n+3$ ist, gleich der $-20$fachen Differenz zwischen der Summe der Quadrate derjenigen ihrer Factoren, welche die Form $4n+1$ haben und der Summe der Quadrate derjenigen ihrer Factoren, welche die Form $4n+3$ haben.”

„Die Anzahl der Darstellungen einer ungeraden Zahl durch die Summe von acht Quadraten ist gleich der sechszehnfachen Summe der Cuben ihrer Factoren.”

Für 10 Quadrate habe ich noch gefunden, „daß die Zahlen von der Form $4n+3$ sich so oft durch 10 Quadrate darstellen lassen, als die 12fache Differenz zwischen der Summe der Biquadrate derjenigen ihrer Factoren, welche von der Form $4n+3$ sind, und der Summe der Biquadrate derer, welche von der Form $4n+1$ sind, beträgt.” Aber für die Zahlen der Form $4n+1$ existirt kein ähnlicher Satz.

Ich kann nicht unterlassen, bei dieser Gelegenheit noch des großen Nutzens und der vortrefflichen Anleitung zu erwähnen, welche mir bei meinen Untersuchungen, außer den Arbeiten von \emph{Gauß}, die von \emph{Dirichlet,} im 19ten und 21ten Bande dieses Journals, gewährt haben.

\Closing{Berlin, Februar 1847.}

\par\Needspace{10\baselineskip}%
\Pg{35:136}%
\Keep\Heading{\emph{Tabelle für die Eintheilung derjenigen positiven ternären Formen in Genera,\\ welche zu den 13 ungeraden Determinanten von $-1$ bis $-25$ gehören.}}

\Keep\Heading{$\boldsymbol{D} = -\varOmega^2\varDelta$, zugeordnete Form von $f$ gleich $-\varOmega\mathfrak{F}$.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|c|c|c|l}
\hline
$\boldsymbol{D}$ & $\varOmega$ & $\varDelta$ & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Character\\ von $f$\end{tabular}\end{adjustbox}\EIStabend & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Character\\ von $\mathfrak{F}$\end{tabular}\end{adjustbox}\EIStabend & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Genera ternärer positiver Formen, durch die in\\ ihren Classen enthaltenen einfachsten Formen\\ repräsentirt.\end{tabular}\end{adjustbox}\EIStabend \\
\hline
$-1$ & 1 & 1 & \EISdots{2} & \EISdots{3} & $\begin{pmatrix} 1, & 1, & 1 \\ 0, & 0, & 0 \end{pmatrix}$ \\
$-3$ & 1 & 3 & \EISdots{2} & $\mathfrak{R}3$ & $\begin{pmatrix} 1, & 1, & 3 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ & $\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix}$ \\
$-5$ & 1 & 5 & \EISdots{2} & $\mathfrak{R}5$ & $\begin{pmatrix} 1, & 1, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}5$ & $\begin{pmatrix} 1, & 2, & 3 \\ -1, & 0, & 0 \end{pmatrix}$ \\
$-7$ & 1 & 7 & \EISdots{2} & $\mathfrak{R}7$ & $\begin{pmatrix} 1, & 1, & 7 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 2, & 4 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}7$ & $\begin{pmatrix} 2, & 2, & 3 \\ 1, & 1, & 1 \end{pmatrix}$ \\
$-9$ & 1 & 9 & \EISdots{2} & $\mathfrak{R}3$ & $\begin{pmatrix} 1, & 1, & 9 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ & $\begin{pmatrix} 1, & 2, & 5 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & 3 & 1 & $\mathfrak{R}3$ & \EISdots{3} & $\begin{pmatrix} 1, & 3, & 3 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & $\mathfrak{N}3$ & \EISdots{3} & $\begin{pmatrix} 2, & 2, & 3 \\ 0, & 0, & -1 \end{pmatrix}$ \\
$-11$ & 1 & 11 & \EISdots{2} & $\mathfrak{R}11$ & $\begin{pmatrix} 1, & 1, & 11 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 3, & 4 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}11$ & $\begin{pmatrix} 1, & 2, & 6 \\ -1, & 0, & 0 \end{pmatrix}$ \\
$-13$ & 1 & 13 & \EISdots{2} & $\mathfrak{R}13$ & $\begin{pmatrix} 1, & 1, & 13 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 2, & 5 \\ 1, & 1, & 1 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}13$ & $\begin{pmatrix} 1, & 2, & 7 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 3 \\ -1, & 0, & -1 \end{pmatrix}$ \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}
\begin{EIStable}
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|c|c|c|l}
\hline
$\boldsymbol{D}$ & $\varOmega$ & $\varDelta$ & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Character\\ von $f$\end{tabular}\end{adjustbox}\EIStabend & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Character\\ von $\mathfrak{F}$\end{tabular}\end{adjustbox}\EIStabend & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Genera ternärer positiver Formen, durch die in\\ ihren Classen enthaltenen einfachsten Formen\\ repräsentirt.\end{tabular}\end{adjustbox}\EIStabend \\
\hline
$-15$ & 1 & 15 & \EISdots{2} & $\mathfrak{R}3$ $\mathfrak{R}5$ & $\begin{pmatrix} 1, & 1, & 15 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 4, & 4 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{R}3$ $\mathfrak{N}5$ & $\begin{pmatrix} 2, & 2, & 5 \\ 0, & 0, & -1 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ $\mathfrak{R}5$ & $\begin{pmatrix} 2, & 3, & 3 \\ 0, & 0, & -1 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ $\mathfrak{N}5$ & $\begin{pmatrix} 1, & 2, & 8 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 3, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ \\
$-17$ & 1 & 17 & \EISdots{2} & $\mathfrak{R}17$ & $\begin{pmatrix} 1, & 1, & 17 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 2, & 9 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}17$ & $\begin{pmatrix} 1, & 3, & 6 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 4 \\ 1, & 1, & 1 \end{pmatrix}$ \\
$-19$ & 1 & 19 & \EISdots{2} & $\mathfrak{R}19$ & $\begin{pmatrix} 1, & 1, & 19 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 4, & 5 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 4 \\ -1, & -1, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}19$ & $\begin{pmatrix} 1, & 2, & 10 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 2, & 7 \\ 1, & 1, & 1 \end{pmatrix}$ \\
$-21$ & 1 & 21 & \EISdots{2} & $\mathfrak{R}3$ $\mathfrak{R}7$ & $\begin{pmatrix} 1, & 1, & 21 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{R}3$ $\mathfrak{N}7$ & $\begin{pmatrix} 1, & 3, & 7 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 4 \\ 0, & -1, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ $\mathfrak{R}7$ & $\begin{pmatrix} 1, & 2, & 11 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 3, & 3, & 3 \\ 0, & -1, & -1 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ $\mathfrak{N}7$ & $\begin{pmatrix} 1, & 5, & 5 \\ -2, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 2, & 7 \\ 0, & 0, & -1 \end{pmatrix}$ \\
$-23$ & 1 & 23 & \EISdots{2} & $\mathfrak{R}23$ & $\begin{pmatrix} 1, & 1, & 23 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 2, & 12 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 3, & 8 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 4, & 6 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}23$ & $\begin{pmatrix} 2, & 3, & 5 \\ -1, & 0, & -1 \end{pmatrix}$ \\
$-25$ & 1 & 25 & \EISdots{2} & $\mathfrak{R}5$ & $\begin{pmatrix} 1, & 1, & 25 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 5 \\ -1, & -1, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}5$ & $\begin{pmatrix} 1, & 2, & 13 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 2, & 9 \\ 1, & 1, & 1 \end{pmatrix}$ \\
 & 5 & 1 & $\mathfrak{R}5$ & \EISdots{3} & $\begin{pmatrix} 1, & 5, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & $\mathfrak{N}5$ & \EISdots{3} & $\begin{pmatrix} 2, & 3, & 5 \\ 0, & 0, & -1 \end{pmatrix}$ \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\par\Needspace{22\baselineskip}%
\Paper{E35}{10}{Beiträge zur Theorie der elliptischen Functionen. IV. Über einen allgemeinen Satz, welcher das Additionstheorem für elliptische Functionen als speciellen Fall enthält.}{(Von Herrn Dr. phil. G. \emph{Eisenstein}, Privatdocent zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~137--146 (\emph{Mathematische Werke}, no.~28d)}{Crelle 35 (1847)}{Beiträge zur Theorie der elliptischen Functionen. IV. Über einen allgemeinen Satz, welcher das Additionstheorem für elliptische Functionen als speciellen Fall enthält.}%
\EIShyph{german}%
\leavevmode \Pg{35:137}Wenn \emph{Gauß} seinen schon gefundenen Beweisen des quadratischen Reciprocitätsgesetzes eine Reihe neuer hinzugefügte\Sic{201}, zum Theil um den Weg zu der weit schwierigern Theorie der biquadrtischen\Sic{202} Reste zu erleichtern, so möchte es nach diesem Vorbilde nicht unpassend erscheinen, in ähnlicher Weise den Fundamentaltheoremen über elliptische Functionen immer neue Seiten abzugewinnen, in der Hoffnung, es könnte die eine oder die andere Wendung zur Aufklärung und leichtern Erforschung der Eigenschaften der \emph{Abel}schen Functionen etwas beitragen. --- So sahen wir, wie neulich \emph{Hermite,} von den trigonometrischen Reihen ausgehend, welche den Zähler und Nenner der elliptischen Functionen constituiren, zu dem \emph{Abel}schen Theorem für diese Functionen gelangte, indem er sich auf dasselbe Princip stützte, auf welches ich schon im 27ten Bande dieses Journals Seite 187 aufmerksam gemacht habe, daß nämlich jede homogene Verbindung jener Reihen wieder eine ähnliche Reihe hervorbringt. --- Hierher gehört auch das elegante Verfahren, durch welches \emph{Richelot} die \emph{Lagrange}sche Integrationsmethode auf die \emph{Abel}schen Functionen ausgedehnt hat.

In Nr.~II. dieser Beiträge habe ich einen Beweis des Additionstheorems gegeben, welcher hauptsächlich auf dem Umstande beruht, daß die geraden Differentialquotienten der elliptischen Functionen durch ganze rationale Verbindungen dieser Functionen, die ungeraden Differentialquotienten derselben durch Producte aus ganzen rationalen Verbindungen in die Wurzelgröße ausgedrückt werden. Der hier folgende Beweis, welcher auf demselben Principe beruht, unterscheidet sich dennoch in wesentlichen Puncten von dem ersten und läßt zugleich deutlich sehen, warum das Verfahren nicht gelingt, wenn die Function unter der Quadratwurzel auf einen höheren als den vierten Grad \Pg{35:138}steigt, obwohl auch dann noch jene eben erwähnte Eigenschaft der Differentialquotienten Statt findet.

Es sei $x = \varphi(t)$ diejenige Function von $t$, für welche
\[ t = \int_0 \frac{\partial x}{\varDelta(x)} \]
ist, indem der Kürze wegen $\varDelta(x)$ die Quadratwurzel aus einer geraden ganzen Function $2n$ten Grades
\[ x^{2n} + bx^{2n-2} + \EISdots{4} + ex^2 + 1 = \lambda(x) \]
bezeichnet, nämlich $\varDelta(x) = \sqrt{(\lambda(x))}$. Da zufolge der eben gemachten Annahme $\frac{\partial x}{\partial t} = \varDelta(x)$, $\left(\frac{\partial x}{\partial t}\right)^2 = \lambda(x)$, $\frac{\partial^2 x}{\partial t^2} = \frac{1}{2}\cdot\frac{\lambda'(x)}{\varDelta(x)}\cdot\frac{\partial x}{\partial t} = \frac{1}{2}\lambda'(x) = nx^{2n-1} + (n-1)bx^{2n-3} + \mathrm{etc.}$ ist, so erhält man die beiden ersten Differentialquotienten jeder Function $\boldsymbol{F}(x)$ von $x$, nach $t$, wie folgt ausgedrückt:
\begin{align*}
\frac{\partial \boldsymbol{F}(x)}{\partial t} = \boldsymbol{F}'(x)\varDelta(x), \qquad \frac{\partial^2 \boldsymbol{F}(x)}{\partial t^2} &= \boldsymbol{F}'(x)\frac{\partial^2 x}{\partial t^2} + \boldsymbol{F}''(x)\left(\frac{\partial x}{\partial t}\right)^2 \\
&= \boldsymbol{F}'(x)(nx^{2n-1} + (n-1)bx^{2n-3} + \mathrm{etc.}) \\
&\quad + \boldsymbol{F}''(x)(x^{2n} + bx^{2n-2} + \mathrm{etc.}).
\end{align*}
Hieraus sieht man sogleich, daß, wenn $\boldsymbol{F}(x)$ eine ganze Function von $x$ ist, $\frac{\partial^2 \boldsymbol{F}(x)}{\partial t^2}$ ebenfalls eine ganze Function von $x$ sein wird, deren Grad um $2n - 2$ Einheiten (bei den elliptischen Functionen um 2 Einheiten, bei den Sinus um 0 Einheiten) höher ist, als der von $\boldsymbol{F}(x)$; und zwar wird, wenn $\boldsymbol{A}x^{\mu}$ das höchste Glied in $\boldsymbol{F}(x)$ ist, das höchste Glied in $\frac{\partial^2 \boldsymbol{F}(x)}{\partial t^2}$,
\[ \mu \boldsymbol{A}x^{\mu-1}\cdot nx^{2n-1} + \mu(\mu-1)\boldsymbol{A}x^{\mu-2}\cdot x^{2n} = \mu(\mu+n-1)\boldsymbol{A}x^{\mu+2n-2} \]
sein. Geht man demnach von $x$ selbst als der einfachsten ganzen Function aus und bildet successive dessen gerade Differentialquotienten nach $t$, so werden dieselben sämmtlich ganze Functionen von $x$ sein, deren Grade fortwährend um $2n - 2$ Einheiten steigen, und es werden die höchsten Glieder von
\[ x, \quad \frac{\partial^2 x}{\partial t^2}, \quad \frac{\partial^4 x}{\partial t^4}, \quad \mathrm{etc.}, \quad \frac{\partial^{2\mu} x}{\partial t^{2\mu}}, \ \text{resp. sein:} \]
\begin{gather*}
x, \quad nx^{2n-1}, \quad n(2n-1)(3n-2)x^{4n-3}, \quad \mathrm{etc.}, \\
n(2n-1)(3n-2)\EISdots{4}((2\mu-1)n-2\mu+2)x^{2\mu n-2\mu+1},
\end{gather*}
so daß man schreiben kann:
\[ \tag*{(1.)} \frac{\partial^{2\mu} x}{\partial t^{2\mu}} = n(2n-1)(3n-2)\EISdots{4}((2\mu-1)n-2\mu+2)x^{2\mu n-2\mu+1} + \boldsymbol{N}, \]
wo die Anzahl der numerischen Factoren, deren Product den Coëfficienten \Pg{35:139}des höchsten Gliedes bildet, $2\mu - 1$ beträgt, und wo durch $\boldsymbol{N}$ der Complex aller derjenigen Glieder ausgedrückt wird, welche niedrigere Potenzen von $x$ enthalten, als die $2\mu n - 2\mu + 1$te. Ich werde nämlich hier und im Folgenden, wenn es mir bei einer ganzen Function lediglich auf die Betrachtung ihres höchsten Gliedes ankommt, nur dieses schreiben und die Summe aller übrigen Glieder durch $+\boldsymbol{N}$ andeuten; in umgekehrter Weise werde ich, wenn es mir bei einer nach \emph{steigenden} Potenzen der Variabeln geordneten ganzen Function, oder unendlichen Reihe, nur auf das niedrigste oder Anfangsglied ankommt, diesem die Summe der höhern Glieder mit $+\boldsymbol{H}$ anfügen. --- Für elliptische Functionen ist $n = 2$ und die Formel (1.) wird für diese
\[
\tag*{(1$'$.)} \frac{\partial^{2\mu}x}{\partial t^{2\mu}} = (2\mu)!\,x^{2\mu+1} + \boldsymbol{N}.
\]
Übrigens ist leicht zu sehen, daß die ganze Function zur Rechten in (1.) oder (1$'$.) nur ungerade Potenzen von $x$ enthält.

Den allgemeinen Ausdruck für die ungeraden Differentialquotienten von $x$ nach $t$ erhält man, wenn man (1.) noch einmal nach $t$ differentiirt, nämlich:
\[
\tag*{(2.)} \frac{\partial^{2\mu+1}x}{\partial t^{2\mu+1}} = \varDelta(x)\{n(2n-1)(3n-2)\EISdots{4}(2\mu n-2\mu+1)\,x^{2\mu n-2\mu} + \boldsymbol{N}\},
\]
d. h. gleich dem Producte aus $\varDelta(x)$ in eine gerade ganze Function von $x$, wo aber das neue $\boldsymbol{N}$ um einen Grad niedriger ist, als das obige in (1.) und eben deshalb wiederum jenes in (2.) dieselbe Rolle spielt, wie dieses in (1.). Für elliptische Functionen ist
\[
\tag*{(2$'$.)} \frac{\partial^{2\mu+1}x}{\partial t^{2\mu+1}} = \varDelta(x)\{(2\mu+1)!\,x^{2\mu} + \boldsymbol{N}\}.
\]

Außer diesen Entwicklungen der Differentialquotienten von $x$ nach \emph{fallenden} Potenzen von $x$, bei welchen nur die höchsten Glieder berechnet, die übrigen bloß angedeutet sind, bedürfen wir noch der Entwicklungen von $t^h$ und $\frac{t^h}{\varDelta(x)}$ nach \emph{steigenden} Potenzen von $x$, oder vielmehr nur der niedrigsten, d. h. der Anfangsglieder dieser Entwicklungen. Da $\lambda(x)$, nach steigenden Potenzen von $x$ geordnet, mit 1 anfangen soll, so fangen $\varDelta(x)$ und $\frac{1}{\varDelta(x)}$ ebenfalls mit 1 an, und $\int_0 \frac{\partial x}{\varDelta(x)} = t$ fängt mit $x$, folglich $t^h$ mit $x^h$ und $\frac{t^h}{\varDelta(x)}$ ebenfalls mit $x^h$ an. Nach obiger Übereinkunft kann also geschrieben werden:
\begin{gather*}
\tag*{(3.)} t^h = x^h + \boldsymbol{H}, \\
\tag*{(4.)} \frac{t^h}{\varDelta(x)} = x^h + \boldsymbol{H}.
\end{gather*}
\Pg{35:140}Diese Reihen enthalten nur gerade, oder nur ungerade Potenzen von $x$, je nachdem $h$ gerade oder ungerade ist.

Nach dem \emph{Taylor}schen Satze können folgende vier Entwicklungen angenommen werden, in welchen $\varphi(u) = y$ gesetzt ist, so daß $y$ dieselbe Function von $u$, welche $x$ von $t$, und $u$ dieselbe Function von $y$, welche $t$ von $x$ ist:
\begin{align*}
\varphi(t + u) &= x + \frac{\partial x}{\partial t} \cdot \frac{u}{1!} + \frac{\partial^2 x}{\partial t^2} \cdot \frac{u^2}{2!} + \mathrm{etc.} = \EISsum_{\mu=0}^{\mu=\infty} \frac{\partial^\mu x}{\partial t^\mu} \cdot \frac{u^\mu}{\mu!}, \\
\varphi(t - u) &= x - \frac{\partial x}{\partial t} \cdot \frac{u}{1!} + \frac{\partial^2 x}{\partial t^2} \cdot \frac{u^2}{2!} - \mathrm{etc.} = \EISsum_{\mu=0}^{\mu=\infty} (-1)^\mu \frac{\partial^\mu x}{\partial t^\mu} \cdot \frac{u^\mu}{\mu!}, \\
\varphi(u + t) &= y + \frac{\partial y}{\partial u} \cdot \frac{t}{1!} + \frac{\partial^2 y}{\partial u^2} \cdot \frac{t^2}{2!} + \mathrm{etc.} = \EISsum_{\mu=0}^{\mu=\infty} \frac{\partial^\mu y}{\partial u^\mu} \cdot \frac{t^\mu}{\mu!}, \\
\varphi(u - t) &= y - \frac{\partial y}{\partial u} \cdot \frac{t}{1!} + \frac{\partial^2 y}{\partial u^2} \cdot \frac{t^2}{2!} - \mathrm{etc.} = \EISsum_{\mu=0}^{\mu=\infty} (-1)^\mu \frac{\partial^\mu y}{\partial u^\mu} \cdot \frac{t^\mu}{\mu!}.
\end{align*}
Addirt man einerseits die zweite dieser vier Gleichungen zur ersten, subtrahirt andrerseits die vierte von der dritten, bemerkt, daß $\varphi(u + t) = \varphi(t + u)$ und $\varphi(u - t) = -\varphi(t - u)$ ist, und dividirt jedesmal durch $2\varDelta(y)$, so erhält man das doppelte Resultat:
\begin{align*}
\frac{\varphi(t + u) + \varphi(t - u)}{2\varDelta(y)} &= \EISsum_{\mu=0}^{\mu=\infty} \frac{\partial^{2\mu} x}{\partial t^{2\mu}} \cdot \frac{u^{2\mu}}{\varDelta(y)(2\mu)!}, \tag*{(5.)} \\
\frac{\varphi(t + u) + \varphi(t - u)}{2\varDelta(y)} &= \EISsum_{\mu=0}^{\mu=\infty} \frac{\partial^{2\mu+1} y}{\varDelta(y)\,\partial u^{2\mu+1}} \cdot \frac{t^{2\mu+1}}{(2\mu + 1)!}. \tag*{(6.)}
\end{align*}
Da hier links in beiden Gleichungen Dasselbe steht, so kann man die beiden Reihen zur Rechten in (5.) und (6.) einander gleich setzen. Diese Vergleichung liefert, wie wir sogleich sehen werden, für $n = 2$, d. h. für elliptische Functionen, unmittelbar das Additionstheorem, und für größere Werthe von $n$ erhält man einen ziemlich merkwürdigen und allgemeinen Satz, welcher zugleich den Grund sehen läßt, weshalb in diesem Falle ein Additionstheorem in derselben Weise, wie für die elliptischen Functionen, nicht existirt. --- In der That zeigen wir, daß sich die Reihen zur Rechten in (5.) und (6.) in aufsteigende Doppelreihen nach Potenzen und Producten von $x$ und $y$ umformen lassen. Was zunächst die Reihe in (5.) betrifft, so setze man statt $\frac{u^{2\mu}}{\varDelta(y)(2\mu)!}$, nach Anleitung von (4.), die Entwicklung nach steigenden geraden Potenzen von $y$, welche mit $\frac{y^{2\mu}}{(2\mu)!}$ anfängt, und nach (1.) setze man statt der Differentialquotienten $\frac{\partial^{2\mu} x}{\partial t^{2\mu}}$ die ihnen gleichen ganzen und ungeraden Functionen von $x$, \Pg{35:141}welche man sich hier nach steigenden Potenzen von $x$, also in umgekehrter Art wie in (1.), geordnet vorstellen muß. Irgend eine bestimmte Potenz von $y$, z. B. die $2k$te, kommt nur in den ersten $k+1$ ersten\Sic{203} Gliedern von (5.), nämlich für die Werthe $\mu = 0$ bis $\mu = k$ vor, während alle folgenden nur \emph{höhere} Potenzen von $y$ als die $2k$te enthalten, nach (4.); von der andern Seite enthält keine der ungeraden ganzen Functionen, durch welche die Differentialquotienten in diesen $k+1$ ersten Gliedern ausgedrückt werden, eine Potenz von $x$, deren Exponent $>$ als $2kn - 2k + 1$ wäre, nach (1.), und dieses Maximum des Exponenten $2kn - 2k + 1$ zeigt sich nur in dem einzigen $k+1$ten Gliede der Reihe, und zwar erscheint die Potenz von $x$, welche diesem Exponenten entspricht, mit dem Coëfficienten $n(2n-1)(3n-2)\EISdots{4}((2k-1)n-2k+2)$, welchen ich, um abzukürzen, durch $\boldsymbol{K}$ bezeichne. Hieraus folgt: wenn man die ganze Reihe (5.) nach steigenden Potenzen von $y$ ordnet (so daß die Coëfficienten Reihen nach $x$ sind), so enthält der Coëfficient von $y^{2k}$ nur solche Potenzen von $x$, deren Exponenten $\leqq 2kn - 2k + 1$ sind, und zwar ist die höchste, nämlich die $2kn - 2k + 1$te Potenz von $x$ in diesem Coëfficienten von $y^{2k}$, mit $\frac{\boldsymbol{K}}{(2k)!}$ multiplicirt; mit andern Worten, bezeichnet man überhaupt das allgemeine Glied der Producte von Potenzen von $x$ und $y$ in einer Doppelreihe nach $x$ und $y$, welche in Bezug auf $x$ ungerade, in Bezug auf $y$ gerade ist, durch $x^{2h+1}y^{2k}$, so daß im Allgemeinen $h$ und $k$ unabhängig von einander alle ganzen Werthe von 0 bis $\infty$ erhalten können, so ist für die Reihe (5.)
\[ 2h + 1 \leqq 2kn - 2k + 1, \]
oder, was dasselbe besagt,
\[ h \leqq (n-1)k, \tag*{($\alpha$.)} \]
d. h. andere Glieder, andere Potenzproducte $x^{2h+1}y^{2k}$ können nicht vorkommen, als solche, die der Bedingung ($\alpha$.) genügen; außerdem ist für $h = (n-1)k$ der Coëfficient des Potenzproducts $= \frac{\boldsymbol{K}}{(2k)!}$, \emph{was sich für $n = 2$ auf} 1 \emph{reducirt.}

Die Betrachtung der Reihe (6.) ergiebt ein ähnliches Resultat. Hier muß man die Potenzen von $t$ in $\frac{t^{2\mu+1}}{(2\mu+1)!}$ nach (3.) in Reihen nach steigenden ungeraden Potenzen von $x$ umsetzen, welche jedesmal mit $\frac{x^{2\mu+1}}{(2\mu+1)!}$ anfangen; die durch $\varDelta(y)$ dividirten ungeraden Differentialquotienten $\frac{\partial^{2\mu+1}y}{\varDelta(y)\partial u^{2\mu+1}}$ \Pg{35:142}muß man nach Anleitung von (2.) durch
\[ n(2n-1)(3n-2)\EISdots{4}(2\mu n - 2\mu + 1)y^{2\mu n - 2\mu} + \boldsymbol{N}, \]
d. h. durch gerade ganze Functionen von $y$ vom jedesmaligen Grade $2\mu n - 2\mu$ ausdrücken. Faßt man nun irgend eine bestimmte Potenz von $x$, z. B. die $2h + 1$te ins Auge, so wird man dieselbe nur in den ersten $h + 1$ Gliedern der Reihe (6.), welche $\mu = 0, 1, 2,$ bis $h$ entsprechen, finden, denn in den folgenden Gliedern fängt $\frac{t^{2\mu+1}}{(2\mu+1)!}$ schon gleich mit höheren Potenzen von $x$ an. Die Potenzen von $y$, mit welchen diese bestimmte Potenz von $x$ multiplicirt ist, übersteigen in jenen $h + 1$ ersten Gliedern nirgends die $(2hn - 2h)$te, und diese letztere selbst kommt nur in dem einzigen $h + 1$ten Gliede, und zwar mit $n(2n - 1)(3n - 2)\EISdots{4}(2hn - 2h + 1)$ multiplicirt vor, so daß das Potenzproduct $y^{2hn-2h}x^{2h+1}$ den Quotienten aus der eben geschriebenen Zahl durch $(2h + 1)!$ zum Coëfficienten hat. In der nach $x$ und $y$ geordneten Reihe (6.) kommt folglich jede Potenz $x^{2h+1}$ von $x$ nur mit solchen Potenzen von $y$ multiplicirt vor, deren Exponenten $\leqq 2(n - 1)h$ sind; d. h. das allgemeine Potenzproduct $x^{2h+1}y^{2k}$ der entwickelten Reihe (6.) genügt der Bedingung
\[ \tag*{($\beta$.)} k \leqq (n - 1)h, \]
und wenn $k = (n - 1)h$, so läßt sich der Coëfficient des Potenzproductes a priori bestimmen; für elliptische Functionen wird er $= 1$.

Da die beiden Doppelreihen (5.) und (6.) für jeden Werth von $x$ und $y$ übereinstimmen müssen und nur verschiedene Anordnungen einer und derselben Doppelreihe nach steigenden Potenzen und Potenzproducten von $x$ und $y$ bilden, so können auch Glieder, welche der erstern fehlen, in der zweiten nicht vorkommen, und umgekehrt. Die einzige Doppelreihe, in welche die beiden, aus Entwicklung von (5.) und (6.) hervorgehenden, verschmelzen, vereinigt demnach die beiden Bedingungen ($\alpha$.) und ($\beta$.) in sich, und man hat folgendes Theorem, bei welchem noch zu bemerken, daß man aus der Entwicklung von $\frac{\varphi(t + u) + \varphi(t - u)}{2\varDelta y}$ sofort die von $\frac{\varphi(t + u) - \varphi(t - u)}{2\varDelta(x)}$ erhält, wenn man $t$ mit $u$ und $x$ mit $y$ vertauscht, und daß man aus diesen beiden Entwicklungen $\varphi(t + u)$ und $\varphi(t - u)$ selbst erhält, wenn man die erste mit $\varDelta(y)$, die zweite mit $\varDelta(x)$ multiplicirt und addirt, resp. subtrahirt.

\Sub{Theorem.}

\emph{Es sei $x = \varphi(t)$ diejenige Function von $t$, welche mit $t$ zugleich verschwindet und der Differentialgleichung $\frac{\partial x}{\partial t} = \varDelta(x)$ genügt, oder, was} \Pg{35:143}\emph{dasselbe ist, für welche}
\[ t = \int_{0} \frac{\partial x}{\varDelta(x)}, \]
\emph{wo $\varDelta(x)$ die Quadratwurzel aus einer ganzen und geraden Function $2n^{ten}$ Grades von $x$ bezeichnet, in welcher wir den ersten und letzten Coëfficienten $=1$ annehmen. Wenn man $\varphi(u) = y$ setzt und folgende Entwicklungen für $\varphi(t+u)$ und $\varphi(t-u)$ annimmt:}
\begin{align*}
\varphi(t+u) &= \EISsum \boldsymbol{C}_{h,k} x^{2h+1} y^{2k} \varDelta(y) + \EISsum \boldsymbol{C}_{h,k} y^{2h+1} x^{2k} \varDelta(x), \\
\varphi(t-u) &= \EISsum \boldsymbol{C}_{h,k} x^{2h+1} y^{2k} \varDelta(y) - \EISsum \boldsymbol{C}_{h,k} y^{2h+1} x^{2k} \varDelta(x),
\end{align*}
\emph{so kommen in den Reihen, welche sich auf die ganzen positiven und Nullwerthe von $h$ und $k$ beziehen, nur diejenigen Werthe von $h$ und $k$ vor, welche gleichzeitig den beiden Bedingungen}
\[ h \leqq (n-1)k, \qquad k \leqq (n-1)h \]
\emph{genügen; für alle andern Werthe von $h$ und $k$ wird $\boldsymbol{C}_{h,k} = 0$. Außerdem nimmt der Coëfficient $\boldsymbol{C}_{h,k}$ für $h = (n-1)k$ den Werth}
\[ \frac{n\cdot(2n-1)(3n-2)\EISdots{4}((2k-1)n-2k+2)}{1\cdot 2\cdot 3\EISdots{4}\;2k} \]
\emph{und für $k = (n-1)h$ den Werth}
\[ \frac{n\cdot(2n-1)(3n-2)\EISdots{4}(2hn-2h+1)}{1\cdot 2\cdot 3\EISdots{4}(2h+1)} \]
\emph{an.}

Für den speciellen Fall der elliptischen Functionen, in welchem $n = 2$ ist, werden die Bedingungen des Theorems
\[ h \leqq k \quad \mathrm{und} \quad k \leqq h; \]
sie reduciren sich also auf $k = h$ und der Coëfficient $\boldsymbol{C}_{h,h}$ wird $= 1$; die Reihen verwandeln sich daher in diesem Fall in einfache geometrische Reihen, welche sich summiren lassen und dann das Additionstheorem geben, nemlich:
\begin{align*}
\varphi(t+u) &= \EISsum x^{2h+1} y^{2h} \varDelta(y) + \EISsum y^{2h+1} x^{2h} \varDelta(x) = \frac{x\varDelta(y) + y\varDelta(x)}{1 - x^2 y^2}, \\
\varphi(t-u) &= \EISsum x^{2h+1} y^{2h} \varDelta(y) - \EISsum y^{2h+1} x^{2h} \varDelta(x) = \frac{x\varDelta y - y\varDelta x}{1 - x^2 y^2}.
\end{align*}

\EISrule

Um den Beweis unseres Theorems in ein noch helleres Licht zu setzen, will ich durch besondere Buchstaben die Entwicklungs-Coëfficienten der Differentialquotienten und der Potenzen der Integrale $t$ und $u$ bezeichnen. Es sei
\Pg{35:144}%
\begin{gather*}
\frac{\partial^{2\mu} x}{\partial t^{2\mu}} = \alpha_0^{(\mu)} x + \alpha_1^{(\mu)} x^3 + \alpha_2^{(\mu)} x^5 + \mathrm{etc.}, \\
\frac{\partial^{2\mu+1} y}{\varDelta(y)\,\partial u^{2\mu+1}} = \beta_0^{(\mu)} \quad + \beta_1^{(\mu)} y^2 + \beta_2^{(\mu)} y^4 + \mathrm{etc.}, \\
\frac{t^{2\mu+1}}{(2\mu+1)!} = \gamma_0^{(\mu)} x + \gamma_1^{(\mu)} x^3 + \gamma_2^{(\mu)} x^5 + \mathrm{etc.}, \\
\frac{u^{2\mu}}{\varDelta(y)(2\mu)!} = \delta_0^{(\mu)} \quad + \delta_1^{(\mu)} y^2 + \delta_2^{(\mu)} y^4 + \mathrm{etc.};
\end{gather*}
dann verschwinden, worin der Nerv des Beweises besteht, $\alpha_\sigma^{(\mu)}$ und $\beta_\sigma^{(\mu)}$, sobald $\sigma > (n-1)\mu$ wird, d. h., wenn $(n-1)\mu < \sigma$ ist; und $\gamma_\sigma^{(\mu)}$, $\delta_\sigma^{(\mu)}$ verschwinden, wenn $\sigma < \mu$ ist, d. h. sobald $\mu > \sigma$ wird. Die Seiten rechts von (5.) und (6.) werden nun durch Substitution dieser Reihen:
\begin{gather*}
\frac{\varphi(t+u) + \varphi(t-u)}{2\varDelta(y)} \tag*{(5.)} \\
= \EISsum_{\mu=0}^{\mu=\infty} \{[\alpha_0^{(\mu)} x + \alpha_1^{(\mu)} x^3 + \mathrm{etc.}]\,[\delta_0^{(\mu)} + \delta_1^{(\mu)} y^2 + \delta_2^{(\mu)} y^4 + \mathrm{etc.}]\},
\end{gather*}
\begin{gather*}
\frac{\varphi(t+u) + \varphi(t-u)}{2\varDelta(y)} \tag*{(6.)} \\
= \EISsum_{\mu=0}^{\mu=\infty} \{[\beta_0^{(\mu)} + \beta_1^{(\mu)} y^2 + \beta_2^{(\mu)} y^4 + \mathrm{etc.}]\,[\gamma_0^{(\mu)} x + \gamma_1^{(\mu)} x^3 + \gamma_2^{(\mu)} x^5 + \mathrm{etc.}]\}.
\end{gather*}

Der Coëfficient von $x^{2h+1} y^{2k}$ in (5.) wird folglich
\[ \EISsum_{\mu=0}^{\mu=\infty} \alpha_h^{(\mu)} \delta_k^{(\mu)} = \boldsymbol{C}_{h,k}, \]
und der Coëfficient desselben Potenzproductes in (6.) wird
\[ \EISsum_{\mu=0}^{\mu=\infty} \beta_k^{(\mu)} \gamma_h^{(\mu)} = \boldsymbol{C}_{h,k}. \]
Da nun für alle Werthe von $\mu$, welche $k$ übertreffen, $\delta_k^{(\mu)}$, und für alle Werthe von $\mu$, welche $h$ übersteigen, $\gamma_h^{(\mu)}$ verschwindet, so braucht man die beiden Summen für $\boldsymbol{C}_{h,k}$ statt von $\mu = 0$ bis $\mu = \infty$, nur von $\mu = 0$ bis $\mu = k$ für die erste, und nur von $\mu = 0$ bis $\mu = h$ für die zweite auszudehnen. Also
\[ \boldsymbol{C}_{h,k} = \EISsum_{\mu=0}^{\mu=k} \alpha_h^{(\mu)} \delta_k^{(\mu)} = \EISsum_{\mu=0}^{\mu=h} \beta_k^{(\mu)} \gamma_h^{(\mu)}. \]
Da nun andrerseits $\alpha_h^{(\mu)}$ für alle Werthe von $\mu$, welche $(n-1)\mu < h$ machen, und $\beta_k^{(\mu)}$ für alle Werthe von $\mu$, die $(n-1)\mu < k$ machen, verschwindet, so verschwindet die ganze erste Summe, wenn $(n-1)k < h$ ist, und die ganze zweite Summe, wenn $(n-1)h < k$; wenn $(n-1)k = h$ ist, so reducirt sich die erste Summe auf das einzige Glied
\[ \alpha_{(n-1)k}^{(k)} \delta_k^{(k)} = \frac{n(2n-1)(3n-2)\EISdots{4}((2k-1)n - 2k + 2)}{1 \cdot 2 \cdot 3 \EISdots{4}\, 2k}, \]
\Pg{35:145}welches $\mu = k$ entspricht; und wenn $(n - 1)h = k$ ist, so reducirt sich die zweite Summe auf ihr letztes Glied
\[ \beta^{(h)}_{(n-1)h}\gamma^{(h)}_{h} = \frac{n(2n - 1)(3n - 2)\EISdots{4}(2hn - 2h + 1)}{1 \cdot 2 \cdot 3\EISdots{4}(2h + 1)}. \]
Im Allgemeinen wird man in der ersten Summe für $\boldsymbol{C}_{h,k}$ alle diejenigen Anfangswerthe von $\mu$ vernachlässigen, welche $(n - 1)\mu < h$ machen, und die Summe, statt mit $\mu = 0$, erst mit demjenigen kleinsten Werthe von $\mu$ anfangen lassen, welcher zuerst $(n - 1)\mu \geqq h$ macht. Liegt dieses Minimum von $\mu$ schon über $k$ hinaus, so hat die Summe natürlich gar keine Glieder, und verschwindet: liegt dasselbe aber zwischen 0 und $k$, oder fällt mit $k$ zusammen, so enthält die Summe wirklich so viele Glieder, als es ganze Zahlen von diesem Minimum an incl. bis zu $k$ incl. giebt; nämlich für $\mu$ sind alle ganzen Werthe zu setzen, welche
\[ \frac{h}{n - 1} \leqq \mu \leqq k \]
machen, deren Anzahl übrigens $1 + \boldsymbol{E}\left(k - \frac{h}{n - 1}\right)$ beträgt; was für elliptische Functionen in 1 übergeht. In derselben Weise kann man die zweite Summe, statt von $\mu = 0$, erst von demjenigen kleinsten Werthe von $\mu$ anfangen lassen, welcher zum ersten Male $(n - 1)\mu \geqq k$ macht, und die Summe hat gar keine Glieder, wenn dieses Minimum von $\mu$ schon über $h$ hinausliegt, da die Summe sich nur bis $h$ erstreckt; liegt dagegen dieses Minimum unter $h$ oder fällt mit $h$ zusammen, welches geschieht, wenn $(n - 1)h \geqq k$ ist, so sind für $\mu$ alle diejenigen Werthe zu nehmen, welche
\[ \frac{k}{n - 1} \leqq \mu \leqq h \]
machen, deren Anzahl $1 + \boldsymbol{E}\left(h - \frac{k}{n - 1}\right)$ beträgt; für elliptische Functionen 1.

Nur bei einigen Folgerungen, die man aus diesen Betrachtungen ziehen kann, verweile ich einen Augenblick, die übrigen dem Leser überlassend. Ich multiplicire die Gleichung
\[ \boldsymbol{C}_{h,k} = \EISsum_{\mu=0}^{\mu=k} \alpha^{(\mu)}_{h}\delta^{(\mu)}_{k} = \EISsum_{\mu=0}^{\mu=h} \beta^{(\mu)}_{k}\gamma^{(\mu)}_{h} \]
mit $x^{2h+1}$, summire nach $h$ von $h = 0$ bis $h = \infty$, und erhalte
\[ \EISsum_{\mu=0}^{\mu=k} \delta^{(\mu)}_{k} \cdot \frac{\partial^{2\mu} x}{\partial t^{2\mu}} = \EISsum_{h=0}^{k=\infty}\Sic{204} \Bigl(\EISsum_{\mu=0}^{\mu=h} \beta^{(\mu)}_{k}\gamma^{(\mu)}_{h}\Bigr) x^{2k+1}\Sic{205} = \EISsum_{h=\boldsymbol{E}\left(\frac{k}{n-1}\right)}^{h=(n-1)k} \boldsymbol{C}_{h,k}\, x^{2h+1}, \]
was sich für elliptische Functionen auf $x^{2k+1}$ reducirt. Ich multiplicire dieselbe Gleichung mit $y^{2k}$, summire nach $k$ von $k = 0$ bis $k = \infty$ und erhalte
\Pg{35:146}%
\begin{gather*}
\EISsum_{k=\boldsymbol{E}\left(\frac{h}{n-1}\right)}^{k=(n-1)h} \boldsymbol{C}_{h,k}\, y^{2k} = \EISsum_{\mu=0}^{\mu=h} \gamma_h^{(\mu)} \cdot \frac{\partial^{2\mu+1} y}{\varDelta(y)\, \partial u^{2\mu+1}}, \quad \text{folglich auch} \\
\varDelta(x) \EISsum_{k=\boldsymbol{E}\left(\frac{h}{n-1}\right)}^{k=(n-1)h} \boldsymbol{C}_{h,k}\, x^{2k} = \EISsum_{\mu=0}^{\mu=h} \gamma_h^{(\mu)} \cdot \frac{\partial^{2\mu+1} x}{\partial t^{2\mu+1}},
\end{gather*}
was sich für elliptische Funtionen\Sic{206} links auf $x^{2h}$ reducirt. Man vergleiche auch \emph{Jacobi} „Fundamenta nova theoriae functionum ellipticarum” Seite 126.

Ich nehme noch folgende Entwicklungen an, um sie in die Formel des Theorems zn\Sic{207} substituiren:
\begin{align*}
x^{2\mu+1} &= \eta_0^{(\mu)} t + \eta_1^{(\mu)} t^3 + \eta_2^{(\mu)} t^5 + \mathrm{etc.}, \\
x^{2\mu} \varDelta(x) &= \vartheta_0^{(\mu)} + \vartheta_1^{(\mu)} t^2 + \vartheta_2^{(\mu)} t^4 + \mathrm{etc.};
\end{align*}
und die ähnlichen zwischen $y$ und $u$. Setzt man diese Reihen, in welchen $\eta_\sigma^{(\mu)}$ und $\vartheta_\sigma^{(\mu)}$ gleich Null sind, sobald $\mu > \sigma$ ist, in die Formel
\[ \varphi(t+u) = \EISsum \boldsymbol{C}_{h,k}\, x^{2h+1} y^{2k} \varDelta(y) + \EISsum \boldsymbol{C}_{h,k}\, y^{2h+1} x^{2k} \varDelta(x), \]
so erhält man
\begin{gather*}
\varphi(t+u) = \EISsum \boldsymbol{C}_{h,k}\, x^{2h+1} (\vartheta_0^{(k)} + \vartheta_1^{(k)} u^2 + \mathrm{etc.}) + \EISsum \boldsymbol{C}_{h,k}\, x^{2k} \varDelta(x) \eta_0^{(h)} u + \eta_1^{(h)} u^3 + \mathrm{etc.}), \\
\varphi(t+u) = \EISsum \boldsymbol{C}_{h,k}\, y^{2k} \varDelta(y) (\eta_0^{(h)} t + \eta_1^{(h)} t^3 + \mathrm{etc.}) + \EISsum \boldsymbol{C}_{h,k}\, y^{2h+1} (\vartheta_0^{(k)} + \vartheta_1^{(k)} t^2 + \mathrm{etc.});
\end{gather*}
ordnet man hier die erste Reihe nach Potenzen von $u$, die zweite nach Po-\Sic{208} von $t$ und vergleicht mit den Entwicklungen von $\varphi(t+u)$, welche der \emph{Taylor}sche Satz darbietet, so folgt
\begin{align*}
\frac{1}{(2\mu)!} \cdot \frac{\partial^{2\mu} x}{\partial t^{2\mu}} &= \EISsum_{h,k} \vartheta_\mu^{(k)} \boldsymbol{C}_{h,k}\, x^{2h+1}, & \frac{1}{(2\mu+1)!} \cdot \frac{\partial^{2\mu+1} x}{\partial t^{2\mu+1}} &= \EISsum_{h,k} \eta_\mu^{(h)} \boldsymbol{C}_{h,k}\, x^{2k} \varDelta(x), \\
\frac{1}{(2\mu+1)!} \cdot \frac{\partial^{2\mu+1} y}{\partial u^{2\mu+1}} &= \EISsum \eta_\mu^{(h)} \boldsymbol{C}_{h,k}\, y^{2k} \varDelta(y), & \frac{1}{(2\mu)!} \cdot \frac{\partial^{2\mu} y}{\partial u^{2\mu}} &= \EISsum \vartheta_\mu^{(k)} \boldsymbol{C}_{h,k}\, y^{2h+1}.
\end{align*}
In diesen Reihen verschwinden $\eta_\mu^{(h)}$ und $\vartheta_\mu^{(k)}$, sobald $h > \mu$ resp. $k > \mu$ ist, und da $\boldsymbol{C}_{h,k}$ verschwindet, sobald $k > (n-1)h$ und sobald $h > (n-1)k$ ist, so erhält man auf diese Weise wiederum rückwärts die Entwicklung des $2\mu$ten Differentialquotienten von $x$ nach $t$ oder von $y$ nach $u$ durch eine ganze Function vom Grade $2\mu(n-1)+1$, und die des $2\mu+1$ten Differentialquotienten durch das Product einer ganzen Function vom Grade $2\mu(n-1)$ in $\varDelta(x)$. Es läßt sich hieraus mit Leichtigkeit beweisen, daß die Eigenschaft, welche das obige allgemeine Theorem ausspricht, eine \emph{ausschließliche} Eigenschaft der \emph{Abel}schen Integrale bildet, so daß jede Function, welche dem Theorem Genüge leistet, nothwendig die Umkehrung eines \emph{Abel}schen Integrals ist.

\Closing{Berlin, im Februar 1847.}

\par\Needspace{20\baselineskip}%
\Paper{E36}{}{V. Über die Differentialgleichungen, welchen der Zähler und der Nenner bei den elliptischen Transformationsformeln genügen.}{}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~147--152 (\emph{Mathematische Werke}, no.~28e)}{Crelle 35 (1847)}{V. Über die Differentialgleichungen, welchen der Zähler und der Nenner bei den elliptischen Transformationsformeln genügen.}%
\EIShyph{german}%
\leavevmode \Pg{35:147}Die Differentialgleichungen zweiter Ordnung, welche \emph{Jacobi} zur Bestimmung des Zählers und Nenners der Transformationsformeln für die elliptischen Functionen aufgestellt hat, haben mich von jeher mit dem größten Interesse erfüllt. Schon in einer frühern Arbeit versuchte ich zu denselben auf einem Wege zu gelangen, welcher von demjenigen verschieden ist, welchen \emph{Jacobi} eingeschlagen hat\footnote{\emph{Jacobi's} Beweis stützt sich auf die Theorie der Transformation der elliptischen Integrale zweiter Gattung.}. Wenn ich nun wiederum auf denselben Gegenstand zurückkomme, so geschieht dies, weil ich jetzt die einfachsten und wahren Principien für die Ableitung jener Differentialgleichungen gefunden zu haben glaube: Principien, welche auch bei andern Untersuchungen von Nutzen sein können, und die ich deshalb hier mittheilen will.

Wenn irgend einer Differentialgleichung zwischen zwei Variabeln $x$ und $y$ ein algebraisches Integral genügt, so kann man dasselbe immer auf die Form $\boldsymbol{U} = 0$ bringen, wo $\boldsymbol{U}$ eine ganze Function von $x$ und $y$ ist. Es wird angenommen, die Differentialgleichung sei selbst algebraisch, d. h. die Coëfficienten der Differentiale oder der Differentialquotienten seien algebraische Verbindungen aus $x$ und $y$; man wird übrigens die Differentialgleichung immer auf eine solche Form bringen können, in welcher die Differentiale oder Differentialquotienten nur rational vorkommen und die Coëfficienten in Bezug auf den einen Variabeln, z. B. $x$, rational sind. Eliminirt man mit Hülfe der aus $\boldsymbol{U} = 0$ abgeleiteten Gleichungen $\partial \boldsymbol{U} = 0$, $\partial^2 \boldsymbol{U} = 0$ u. s. w. aus der vorgelegten Differentialgleichung alle Differentiale von $x$ und $y$, so wird man zu einem Resultate der Elimination $\boldsymbol{R} = 0$ gelangen, in welchem $\boldsymbol{R}$ eine ganze Function von $x$ ist, deren Coëfficienten von $y$ abhängen. Da nun die Gleichung $\boldsymbol{R} = 0$ jedesmal erfüllt ist, sobald man in $\boldsymbol{R}$ statt $x$ eine Wurzel der Gleichung $\boldsymbol{U} = 0$ setzt, so hat die $\boldsymbol{R} = 0$ alle Wurzeln der Gleichung $\boldsymbol{U} = 0$; diese Wurzeln sind sämmtlich Functionen von $y$ allein, und da die Gleichung $\boldsymbol{U} = 0$, in Bezug auf $x$ aufgelöset, keine \emph{gleichen} Wurzeln haben kann, so lange $y$ allgemein bleibt, so muß \emph{$\boldsymbol{R}$ durch $\boldsymbol{U}$ algebraisch theilbar sein;} \Pg{35:148}setzt man also den Quotienten der Division $= \boldsymbol{R}_1$, so hat man das Resultat
\[ \boldsymbol{R} = \boldsymbol{U}\boldsymbol{R}_1, \]
wo $\boldsymbol{R}_1$ eine neue ganze Function von $x$ ist, deren Grad um den Grad von $\boldsymbol{U}$ niedriger ist, als der von $\boldsymbol{R}$; übrigens ist $\boldsymbol{R}_1$ auch in Bezug auf $y$ ganz, sobald $\boldsymbol{R}$ diese Eigenschaft besitzt und die höchste Potenz von $x$ in $\boldsymbol{U}$ den Coëfficienten 1 hat. Da man aus der vorgelegten Differentialgleichung durch wiederholte Differentiationen neue bilden kann, denen ebenfalls das algebraische Integral $\boldsymbol{U} = 0$ genügt, so wird man unendlich viele solche Resultate der Elimination $\boldsymbol{R} = 0$ erhalten können, denen jedesmal genügt wird, sobald $\boldsymbol{U} = 0$ ist, und man wird unter ihnen dasjenige heraussuchen, oder durch Combination mehrerer ein solches Resultat $\boldsymbol{R} = 0$ zu erhalten suchen, in welchem der Grad von $\boldsymbol{R}$ und demnach auch der von $\boldsymbol{R}_1$ möglichst niedrig ist. Um nun $\boldsymbol{R}_1$ zu finden, differentiire man die Gleichung $\boldsymbol{R} = \boldsymbol{U}\boldsymbol{R}_1$, in welcher $x$ und $y$ als unabhängige Variabeln angesehen werden können, nach $x$ allein; dies giebt
\[ \boldsymbol{R}' = \boldsymbol{U}\boldsymbol{R}'_1 + \boldsymbol{U}'\boldsymbol{R}_1, \]
und für alle Werthe von $x$, welche $\boldsymbol{U} = 0$ machen, hat man also $\boldsymbol{R}' = \boldsymbol{U}'\boldsymbol{R}_1$ und $\boldsymbol{R}_1 = \frac{\boldsymbol{R}'}{\boldsymbol{U}'}$. Gelingt es nun mit Hülfe der vorgelegten Differentialgleichung diesen speciellen Werth von $\boldsymbol{R}_1$, welcher in Form eines Quotienten erscheint, unter der Voraussetzung $\boldsymbol{U} = 0$ durch eine ganze Function von $x$ auszudrücken, welche ich mit $\boldsymbol{S}_1$ bezeichnen will, so sind die beiden ganzen Functionen $\boldsymbol{R}_1$ und $\boldsymbol{S}_1$ einander gleich für alle Werthe von $x$, die $\boldsymbol{U} = 0$ machen, und es ist, für dieselben Werthe von $x$, $\boldsymbol{R}_1 - \boldsymbol{S}_1 = 0$, und demnach ist $\boldsymbol{R}_1 - \boldsymbol{S}_1$ für alle Werthe von $x$ algebraisch durch $\boldsymbol{U}$ theilbar; man hat daher eine Gleichung von der Form
\[ \boldsymbol{R}_1 = \boldsymbol{U}\boldsymbol{R}_2 + \boldsymbol{S}_1, \]
wo $\boldsymbol{R}_2$ wiederum ganz in Bezug auf $x$ und von niederem Grade als $\boldsymbol{R}_1$ ist. Fährt man auf diese Weise fort die Bestimmung von $\boldsymbol{R}_2$ auf die einer Function von niederem Grade, u. s. w., zurückzuführen, so gelangt man zuletzt entweder auf eine Constante in Bezug auf $x$, oder auf eine Function, welche sich durch andere Methoden bestimmen läßt. Wenn das Verfahren gelingt, so sieht man leicht, daß man zu einem Ausdrucke für $\boldsymbol{R}$ geführt wird, welcher gewissermaßen nach Potenzen von $\boldsymbol{U}$ geordnet ist, und da $\boldsymbol{R}$ nur aus den partiellen Differentialquotienten von $\boldsymbol{U}$ nach $x$ und $y$ zusammengesetzt ist, so erhält man eine partielle Differentialgleichung zur Bestimmung von $\boldsymbol{U}$. Führt man in dieser partiellen Differentialgleichung die Differentiationen nach $y$ \Pg{35:149}wirklich aus, so erhält man eine totale Differentialgleichung in Bezug auf $x$, welche, da sie ganz unabhängig von dem Werthe von $y$ gilt, in Bezug auf $y$ gehörig zerfällt werden kann und dann eine Reihe von totalen Differentialgleichungen liefert, welche zur Bestimmung der Coëfficienten in $\boldsymbol{U}$, als reiner Functionen von $x$ dienen.

Um von diesen allgemeinen Betrachtungen, welche sich auch auf mehr als zwei Variabeln ausdehnen lassen, zu unserem Gegenstande zurückzukommen, sei, wenn es möglich ist, $\boldsymbol{U} = 0$ ein algebraisches Integral einer Differentialgleichung von der Form
\[ \frac{\partial x}{\sqrt{\varphi(x)}} = \frac{\partial y}{\sqrt{\psi(y)}}, \]
wo $\varphi(x)$ eine ganze Function von $x$ vom Grade $\mu$ und $\psi(y)$ eine beliebige Function von $y$ sein mag. Der Grad von $\boldsymbol{U}$, in Bezug auf $x$, welchen ich nach \emph{Abel's} Vorgange durch $\delta \boldsymbol{U}$ bezeichnen will, sei $= n$. Um die Rechnung abzukürzen, sei statt $x$ eine neue Variable $t$ durch die Relation $\frac{\partial x}{\sqrt{\varphi(x)}} = \partial t$ eingeführt, so daß unsere Differentialgleichung
\[ \frac{\partial y}{\partial t} = \sqrt{\psi(y)}, \qquad \partial y^2 = \psi(y)\partial t^2 \]
wird. Die Differentiation der Gleichung $\boldsymbol{U} = 0$ giebt
\[ \left(\frac{\partial \boldsymbol{U}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial y}{\partial t} = 0, \]
und wenn man die in $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)$ enthaltene irrationale Function $\sqrt{\varphi(x)}$ eliminirt, so erhält man
\[ \left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2 = 0. \]
Der Ausdruck auf der linken Seite dieser Gleichung ist wirklich eine ganze Function von $x$ vom Grade $2n + \mu - 2$, denn es ist $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 = \left(\frac{\partial \boldsymbol{U}}{\partial x}\right)^2\left(\frac{\partial x}{\partial t}\right)^2 = \varphi(x)\left(\frac{\partial \boldsymbol{U}}{\partial x}\right)^2$, wo $\varphi(x)$ vom Grade $\mu$, $\left(\frac{\partial \boldsymbol{U}}{\partial x}\right)$ vom Grade $n - 1$, $\left(\frac{\partial \boldsymbol{U}}{\partial x}\right)^2$ vom Grade $2n - 2$, also $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2$ vom Grade $2n + \mu - 2$, während $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)$ von demselben Grade wie $\boldsymbol{U}$, also $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2$ vom Grade $2n$ ist; sobald demnach $\mu \geqq 2$ ist, so ist der ganze obige Ausdruck vom Grade $2n + \mu - 2$. Da nun jene ganze Function
\[ \left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2 \]
\Pg{35:150}für jeden der Gleichung $\boldsymbol{U} = 0$ genügenden Werth von $x$ verschwindet, so ist sie durch $\boldsymbol{U}$ algebraisch theilbar. Es sei
\[ \left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2 = \boldsymbol{U}\boldsymbol{V}; \]
dann ist $\boldsymbol{V}$ vom Grade $n + \mu - 2$, nämlich $\delta \boldsymbol{V} = 2n + \mu - 2 - \delta \boldsymbol{U} = n + \mu - 2$. Um $\boldsymbol{V}$ zu finden, oder wenigstens den speciellen Werth, den $\boldsymbol{V}$ annimmt, wenn für $x$ eine Wurzel der Gleichung $\boldsymbol{U} = 0$ gesetzt wird, differentiire man nach $t$ allein, indem man $y$ als constant ansieht und setze nachher $\boldsymbol{U} = 0$; man erhält
\[ 2\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) - 2\psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right) = \boldsymbol{V}\left(\frac{\partial \boldsymbol{U}}{\partial t}\right). \]
Um den Ausdruck zur Linken durch $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)$ dividiren zu können, muß man für $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)$ seinen Werth aus der Gleichung $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial y}{\partial t} = 0$, oder $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\sqrt{\psi(y)}\Sic{209}$ setzen; man erhält so, wenn man sogleich mit $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)$ dividirt:
\[ 2\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) + 2\sqrt{\psi(y)}\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right) = \boldsymbol{V}. \]
Dieser Ausdruck für den \emph{speciellen} Werth von $\boldsymbol{V}$, obgleich sehr einfach, kann doch nicht zum weitern Fortschritt und zur Auffindung des \emph{allgemeinen} Werthes von $\boldsymbol{V}$ benutzt werden, denn er ist keine ganze Function von $x$;\footnote{Allgemein ist hier ein Werth, wenn in ihm die Variabeln $x$ und $y$ gänzlich von einander unabhängig angenommen werden können; speciell, wenn er nur in sofern gültig ist, als die Variabeln $x$ und $y$ mit einander durch die Gleichung $\boldsymbol{U} = 0$ verknüpft werden.} zwar ist $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right)$ eine solche, aber nicht $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right)$, was noch die Irrationalität $\sqrt{\varphi(x)}$ enthält; man muß also $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right)$ durch einen andern Ausdruck ersetzen. Differentiirt man nun die Gleichung $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial y}{\partial t} = 0$ noch einmal nach allem $t$, so erhält man
\[ \left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) + 2\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right)\frac{\partial y}{\partial t} + \left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right)\left(\frac{\partial y}{\partial t}\right)^2 + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial^2 y}{\partial t^2} = 0; \]
dies von dem Ausdrucke für $\boldsymbol{V}$,
\begin{align*}
\boldsymbol{V} &= 2\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) + 2\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right)\frac{\partial y}{\partial t} \quad \text{subtrahirt, giebt} \\
\boldsymbol{V} &= \left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) - \left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right)\left(\frac{\partial y}{\partial t}\right)^2 - \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial^2 y}{\partial t^2}.
\end{align*}
\Pg{35:151}Dieser Ausdruck für $\boldsymbol{V}$ ist sicher eine ganze Function von $x$, denn
\[
\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) = \left(\frac{\partial^2 \boldsymbol{U}}{\partial x^2}\right)\left(\frac{\partial x}{\partial t}\right)^2 + \left(\frac{\partial \boldsymbol{U}}{\partial x}\right)\frac{\partial^2 x}{\partial t^2} = \left(\frac{\partial^2 \boldsymbol{U}}{\partial x^2}\right)\varphi(x) + \frac{1}{2}\left(\frac{\partial \boldsymbol{U}}{\partial x}\right)\varphi'(x)
\]
ist ganz und vom Grade $n + \mu - 2$; $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)$ und $\left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right)$ sind, ebenso wie $\boldsymbol{U}$, ganz und vom Grade $n$, weil die partielle Differentiation nach $y$ in dieser Hinsicht gar nichts ändern kann; endlich $\left(\frac{\partial y}{\partial t}\right)^2 = \psi(y)$ und $\frac{\partial^2 y}{\partial t^2} = \frac{1}{2}\psi'(y)$ enthalten $x$ gar nicht; es ist also wirklich der zuletzt aufgestellte Ausdruck für $\boldsymbol{V}$ ganz in $x$, und wir sehen, daß er vom Grade $n + \mu - 2$, also sein Grad $= \delta \boldsymbol{V}$ ist. Die Differenz zwischen dem allgemeinen $\boldsymbol{V}$ und jenem Ausdruck ist folglich, nach den im Anfange auseinandergesetzten allgemeinen Principien, durch $\boldsymbol{U}$ theilbar und man hat für jeden Werth von $x$ und $y$:
\[
\boldsymbol{V} = \left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) - \left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right)\left(\frac{\partial \boldsymbol{U}\Sic{210}}{\partial t}\right)^2 - \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial^2 y}{\partial t^2} + \boldsymbol{U}\boldsymbol{W},
\]
wo $\boldsymbol{W}$ eine ganze Function von $x$ ist. Der Grad von $\boldsymbol{W}$ ist leicht zu bestimmen, denn es ist $\delta(\boldsymbol{U}\boldsymbol{W}) = \delta \boldsymbol{V} = n + \mu - 2$, $\delta \boldsymbol{U} = n$, folglich $\delta \boldsymbol{W} = \mu - 2$; der Grad von $\boldsymbol{W}$ ist also, was sehr wesentlich zu bemerken, gänzlich unabhängig von dem Grade von $\boldsymbol{U}$ und hängt nur von dem der Function $\varphi(x)$ ab.

Setzt man nun den jetzt gefundenen allgemeinen Werth von $\boldsymbol{V}$ in die Gleichung
\[
\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2 = \boldsymbol{U}\boldsymbol{V},
\]
ersetzt $\left(\frac{\partial y}{\partial t}\right)^2$ und $\frac{\partial^2 y}{\partial t^2}$ durch ihre Werthe $\psi(y)$ und $\frac{1}{2}\psi'(y)$, und überträgt die Differentiationen nach $t$, wenn man will, auf solche nach $x$, so erhält man ein sehr allgemeines Theorem, nämlich eine partielle Differentialgleichung für $\boldsymbol{U}$, welche man zerfällen kann, sobald die Zusammensetzung von $\boldsymbol{U}$ in Bezug auf $y$ festgesetzt wird.

Es sei $\boldsymbol{U}$ von der Form $\boldsymbol{P} + \boldsymbol{Q}y$, wo $\boldsymbol{P}$ und $\boldsymbol{Q}$ von $y$ unabhängig sind, $\delta \boldsymbol{P} = n$, $\delta \boldsymbol{Q} = n - 1$ und in $\boldsymbol{P}$ der Coëfficient des höchsten Gliedes $= 1$ ist; dann ist also, wenn man $\boldsymbol{U}$ nach $x$ ordnet, der Coëfficient des höchsten Gliedes $= 1$, und die übrigen Coëfficienten sind von der Form $a + by$, wo $a$ und $b$ constant sind. Ferner seien $\varphi(x)$ und $\psi(y)$ ganze Functionen vom vierten Grade. Unter diesen Voraussetzungen, welche bei der Transformation der elliptischen Integrale Statt finden, hat man $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right) = \boldsymbol{Q}$, $\left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right) = 0$, $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right) = \left(\frac{\partial \boldsymbol{P}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{Q}}{\partial t}\right)y$, $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) = \left(\frac{\partial^2 \boldsymbol{P}}{\partial t^2}\right) + \left(\frac{\partial^2 \boldsymbol{Q}}{\partial t^2}\right)y$, $\delta \boldsymbol{W} = 2$. Nach Einsetzung \Pg{35:152}dieser Werthe geht die partielle Differentialgleichung in
\[
\left\{\left(\frac{\partial \boldsymbol{P}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{Q}}{\partial t}\right) y\right\}^2 - \psi(y)\,\boldsymbol{Q}^2 = \boldsymbol{U}\left\{\left(\frac{\partial^2 \boldsymbol{P}}{\partial t^2}\right) + \left(\frac{\partial^2 \boldsymbol{Q}}{\partial t^2}\right) y - \frac{1}{2}\boldsymbol{Q}\psi'(y) + \boldsymbol{U}\boldsymbol{W}\right\} \tag*{(1.)}
\]
über. Man überzeugt sich leicht nach der für $\boldsymbol{U}$ festgesetzten Form, daß $\boldsymbol{V}$ sowohl als $\boldsymbol{W}$ auch in Bezug auf $y$ ganz sein werden. Was die Grade dieser ganzen Functionen in Bezug auf $y$ betrifft, so wird der Grad des Ausdrucks
\[
\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2,
\]
welcher $= \boldsymbol{U}\boldsymbol{V}$ ist, offenbar gleich dem vom $\psi(y)$, also $= 4$, mithin der von $\boldsymbol{V}$ gleich 3; von demselben Grade 3 ist offenbar auch der für $\boldsymbol{V} - \boldsymbol{U}\boldsymbol{W}$ gewonnene Ausdruck
\[
\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) - \frac{1}{2}\boldsymbol{Q}\psi'(y);
\]
denn dessen Grad in Bezug auf $y$ ist gleich dem von $\psi'(y)$, weil $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right)$ nur vom ersten, dagegen $\psi'(y)$ vom dritten Grade ist; folglich ist auch $\boldsymbol{U}\boldsymbol{W}$ vom dritten (höchstens) und $\boldsymbol{W}$ also vom zweiten Grade in $y$. $\boldsymbol{W}$ ist also sowohl in $x$ als in $y$ vom zweiten Grade, und man kann setzen:
\[
\boldsymbol{W} = p + qy + ry^2,
\]
wo $p$, $q$, $r$ vom zweiten Grade in $x$ und von $y$ unabhängig sind. Es bleibt also nun weiter nichts zu thun, als diesen Werth von $\boldsymbol{W}$ in die Gleichung (1.) zu setzen, Alles auf beiden Seiten nach Potenzen von $y$ zu ordnen und die Coëfficienten derselben Potenzen einander gleich zu setzen. Man erhält durch diese Zerfällung, da beide Seiten der Gleichung (1.) in Bezug auf $y$ vom fünften Grade sind, sechs Gleichungen, von denen aber nur drei totale Differentialgleichungen für $\boldsymbol{P}$ und $\boldsymbol{Q}$ sind, während die übrigen drei zur Bestimmung der drei Functionen von $x$, zweiten Grades, $p$, $q$ und $r$ benutzt werden können. Die weitere Ausführung dieses Gegenstandes, welche keine Schwierigkeiten hat, überlasse ich dem Leser, da es mir nur darauf ankam, die Principien und die Methode so klar als möglich auseinanderzusetzen.

\par\Needspace{24\baselineskip}%
\Paper{E37}{}{IV.\Sic{211} Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind.}{}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~153--274, with a plate (\emph{Mathematische Werke}, no.~28f)}{Crelle 35 (1847)}{IV. Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind.}%
\EIShyph{german}%
\par\Needspace{5\baselineskip}%
\Pg{35:153}%
\Keep\Sec{1.}{1.}

So wie bei den Kreisfunctionen unendliche Producte vorkommen, deren Factoren dadurch definirt werden, daß sie der Reihe nach für alle Werthe der Variabeln verschwinden, welche Glieder einer nach beiden Seiten fortgesetzten arithmetischen Folge sind, d. h. für alle Werthe von der Form $\alpha m + \beta$, wenn $m$ alle ganzen (positiven, negativen und Null) Zahlen von $-\infty$ bis $\infty$ und $\alpha$, $\beta$ Constanten vorstellen: so setzen sich die elliptischen Functionen aus unendlichen Doppelproducten zusammen, bei welchen die Wurzelwerthe der einzelnen Factoren durch die Glieder einer arithmetischen Reihe mit doppeltem Eingang bestimmt werden, d. h. durch die Glieder einer Doppelreihe, deren allgemeines Glied die Form $\alpha m + \beta n + \gamma$ hat, wo $m$ und $n$ gleichzeitig und unabhängig von einander alle ganzen Werthe von $-\infty$ bis $\infty$ durchlaufen. Die bei den Kreisfunctionen vorkommenden unendlichen Producte sind also von der Form
\[
\EISprod\left\{1 - \frac{x}{\alpha m + \beta}\right\},
\]
und die bei den elliptischen Functionen vorkommenden unendlichen Doppelproducte sind von der Form
\[
\EISprod\left\{1 - \frac{x}{\alpha m + \beta n + \gamma}\right\}.
\]

Ehe ich zu der genauen Untersuchung dieser letztern unendlichen Doppelproducte übergehe, will ich zunächst einen Augenblick bei der Betrachtung des Ausdruckes $\alpha m + \beta n + \gamma$ selbst verweilen, in welchem die drei Constanten $\alpha$, $\beta$, $\gamma$ im Allgemeinen irgend welche complexe Werthe haben können. Es sei
\[
\alpha m + \beta n + \gamma = u.
\]
Diesen Ausdruck $u$ kann man als eine Form ansehen, durch welche gewisse Werthe dargestellt werden können. Die Natur des Ausdrucks hängt in dieser Hinsicht offenbar hauptsächlich von dem Verhältniß der beiden Coëfficienten $\alpha$ und $\beta$ ab, und $\gamma$ spielt nur eine Nebenrolle. Wenn $\alpha$ zu $\beta$ in reellem und rationalem Verhältniß steht, d. h., wenn der Quotient $\frac{\beta}{\alpha}$ einer \Pg{35:154}reellen und rationalen Zahl gleich ist, so stellt der Ausdruck $u$ jeden Werth, welchen er darstellt, unendlich oft dar, d. h. es giebt dann jedesmal unendlich viele zusammengehörige Paare von ganzen Werthen $m, n$, für welche $u$ einen und denselben Werth annimmt; denn es sei in der That, wenn dieser Fall Statt findet, $\frac{\beta}{\alpha}$ in den kleinsten Zahlen rational ausgedrückt $= \frac{\nu}{\mu}$, wo $\mu$ und $\nu$ ganze Zahlen ohne gemeinschaftlichen Theiler sind, und man setze $\alpha = \mu\delta$, $\beta = \nu\delta$, so wird
\[ u = \delta(\mu m + \nu n) + \gamma, \]
und da hier der Ausdruck $\mu m + \nu n$ jede ganze Zahl und jede unendlich oft darstellt, so sind die Werthe des Ausdrucks $u$ nichts anders, als die Werthe von $\delta m + \gamma$, wenn man jeden derselben unendlich oft geschrieben denkt; mit andern Worten: $u$ stellt nur die Glieder einer \emph{einfachen} arithmetischen Reihe dar, aber jedes derselben unendlich oft; in diesem Falle würde also das unendliche Doppelproduct nichts anders sein, als ein unendliches einfaches Product, in welchem man jeden Factor unendlich oft geschrieben hätte, der Werth des Products wäre also stets unendlich groß, und deshalb ist dieser Fall unbedingt auszuschließen; aus denselben Gründen ist natürlich der Fall auszuschließen, wenn einer der beiden Coëfficienten $\alpha$, $\beta$ (oder gar beide) Null wären. Wenn zweitens $\alpha$ zu $\beta$ in reellem, aber irrationalem Verhältnisse steht, so sei $\beta = \omega\alpha$ und $\omega$ reell, aber irrational; der Ausdruck $u$ wird dann zu
\[ u = \alpha(m + n\omega) + \gamma. \]
Hier kann, da $\omega$ irrational ist, nach einem bekannten Satze, $m + n\omega$ jeder beliebigen reellen Größe so nahe kommen, als man will, und zwar geschieht dies für unendlich viele Paare $m, n$; es kann also auch $u$ jedem Werthe von der Form $\alpha k + \gamma$, wo $k$ beliebig reell ist, für unendlich viele ganze Werthe $m, n$ beliebig nahe rücken. Diese Folgerung ist aber in Bezug auf das unendliche Doppelproduct ebenso wenig annehmbar, als die des ersten Falles, und deshalb der zweite Fall gleich dem ersten zu verwerfen; man müßte denn festsetzen, daß für $m$ und $n$ nicht \emph{alle} ganzen Werthe genommen werden sollen, sondern nur solche, welche noch einer gewissen Bedingung genügen, etwa der, daß ein dem $u$ ähnlicher Ausdruck $\alpha' m + \beta' m\Sic{212} + \gamma'$ oder vielmehr dessen analytischer Modul stets zwischen ganz bestimmten Grenzen eingeschlossen bleiben solle. Es bleibt noch der dritte Fall, wenn $\alpha$ zu $\beta$ in imaginärem Verhältniß steht, wenn also der reelle Theil\Sic{213} des Quotienten der beiden complexen Zahlen $\alpha$ und $\beta$ von Null verschieden ist. Dieser Fall hat nicht die Schwierigkeiten \Pg{35:155}der andern beiden Fälle; denn während dort die Anzahl der ganzen Werthe von $m$ und $n$, für welche der analytische Modul von $u$ zwischen bestimmten Grenzen liegt, stets unendlich groß ist, sobald sie von 0 verschieden ist, d. h. sobald nur überhaupt irgend ein Werth des Moduls von $u$ zwischen jene Grenzen fällt: so ist hier dagegen diese Anzahl stets endlich und begrenzt. Es möge der analytische Modul einer complexen Zahl durch den Buchstaben $\boldsymbol{M}$ bezeichnet werden, so daß $\boldsymbol{M}(p + qi) = +\sqrt{(p^2 + q^2)}$, wenn $p$ und $q$ reell sind; es sei ferner $\alpha = a + a'i$, $\beta = b + b'i$, $\gamma = c + c'i$. Setzt man $am + bn + c = v$, welches der reelle Theil von $u$ ist, und $a'm + b'n + c' = v'$, welches der Coëfficient von $i$ in $u$ ist, so erhält man $\boldsymbol{M}(u) = \sqrt{(v^2 + v'^2)}$; soll nun $\boldsymbol{M}(u)$ zwischen gewissen Grenzen liegen, so müssen um so mehr $v$ und $v'$, abgesehn vom Zeichen, zwischen denselben Grenzen liegen, also liegen auch $v - c$ und $v' - c'$ dann zwischen ganz bestimmten Grenzen, und da die Determinante $ab' - ba'$ des linearen Systems von Gleichungen
\begin{align*}
am + bn &= v - c,\\
a'm + b'n &= v' - c',
\end{align*}
durch welches man $m$ und $n$ in $v - c$ und $v' - c'$ ausdrücken kann, in unserem Falle von 0 verschieden ist, so sind auch $m$ und $n$ zwischen bestimmte Grenzen eingeschlossen, und da zwischen diesen nur eine endliche Anzahl von \emph{ganzen} Werthen liegen, so existirt um so mehr nur eine endliche Anzahl von ganzen Werthenpaaren $m$, $n$, für welche $\boldsymbol{M}(u)$ zwischen den gegebenen Grenzen liegt. Namentlich giebt es also nur eine endliche Anzahl von Combinationen $m$, $n$, welche den analytischen Modul von $u$ kleiner machen, als irgend ein gegebner positiver Werth. Wir setzen demnach hier stets das Verhältniß der beiden Coëfficienten $\alpha$ und $\beta$ als imaginär voraus. Diese Betrachtungen sind nicht neu, aber es schien mir nicht unpassend, sie hier besonders hervorzuheben.

Die Eigenschaften eines Products lassen sich am besten untersuchen, wenn man die Logarithmen der einzelnen Factoren betrachtet. Die Variable $x$ in unserem Producte $\EISprod\left(1 - \frac{x}{u}\right)$ wird als beliebig complex vorausgesetzt. Der Logarithmus von $1 - \frac{x}{u}$ läßt sich in eine convergente Reihe nach Potenzen von $x$ entwickeln, sobald $\boldsymbol{M}(u) > \boldsymbol{M}(x)$ ist; es ist daher zweckmäßig, von dem Producte vor der Hand diejenigen Factoren auszuschließen, in welchen $\boldsymbol{M}(u) \leqq \boldsymbol{M}(x)$ ist; die Anzahl dieser auszuschließenden Factoren ist nach \Pg{35:156}dem Vorhergehenden endlich, und es werde das Product der übrigen durch
\[ \EISprod'\left(1 - \frac{x}{u}\right) \]
bezeichnet, in welchen also $m$ und $n$ nur diejenigen ganzen Werthe durchlaufen, welche der Bedingung $\boldsymbol{M}(u) > \boldsymbol{M}(x)$ genügen. Unter dieser Voraussetzung ist
\[ \log\left(1 - \frac{x}{u}\right) = -\frac{x}{u} - \frac{x^2}{2u^2} - \frac{x^3}{3u^3} - \frac{x^4}{4u^4} - \mathrm{etc.}, \]
folglich der Logarithmus des ganzen Productes
\[ = -x\EISsum'\frac{1}{u} - \frac{x^2}{2}\EISsum'\frac{1}{u^2} - \frac{x^3}{3}\EISsum'\frac{1}{u^3} - \frac{x^4}{4}\EISsum'\frac{1}{u^4} - \mathrm{etc.}; \tag*{(1.)} \]
die Summen mit accentuirtem Zeichen $\EISsum'$ erstrecken sich ebenfalls nur über diejenigen ganzen Werthe von $m$ und $n$, welche der Bedingung $\boldsymbol{M}(u) > \boldsymbol{M}(x)$ genügen, und die Anordnung der Werthe von $u$ in diesen Doppelsummen, d. h. die Reihenfolge, in welcher die Glieder addirt werden, ist dieselbe, als diejenige, in welcher die Factoren des Products multiplicirt werden sollen. Diese Umformung des Logarithmen des Productes ist statthaft, sobald man zeigen kann, daß die Summen, welche die Coëfficienten der Reihe (1.) bilden, convergent sind, und daß die Reihe (1.) selbst convergirt, unabhängig von der Reihenfolge ihrer Glieder; also auch dann noch, wenn man statt aller Glieder ihre analytischen Moduln setzt. Was nun zunächst die Coëfficienten der Reihe betrifft, so werde ich beweisen, daß sie vom dritten ab inclusive, also die Coëfficienten von $x^3$, $x^4$, $x^5$, in inf. nicht bloß convergiren, sondern sogar gänzlich unabhängig von der Anordnung der Werthe $u$ sind und stets ganz bestimmte und immer dieselben Werthe annehmen, in welcher Reihenfolge man auch die Glieder der Summen beim Addiren auf einander folgen läßt; die Coëfficienten von $x$ und $x^2$ dagegen, nämlich die Summen $\EISsum'\frac{1}{u}$ und $\EISsum'\frac{1}{u^2}$ können zwar convergent sein, wenn man ihre Glieder in passender Reihenfolge addirt, aber sie sind weder stets convergent, bei jeder Reihenfolge, noch behalten sie immer denselben Werth, wenn man von einer Anordnung der Glieder, bei welcher sie convergiren, zu einer andern übergeht. Es convergiren nämlich die Summen
\[ \EISsum'\frac{1}{u^{\mu}} \]
unabhängig von der Anordnung der Glieder, und auch dann noch, wenn man statt aller Glieder ihre analytischen Moduln setzt, so oft der Exponent $\mu > 2$ \Pg{35:157}ist. Ersetzt man in der That alle Glieder in dieser Reihe durch ihre analytischen Moduln, indem man $\alpha, \beta, \gamma$ in ihre complexen Werthe $\alpha = a + a'i$, $\beta = b + b'i$, $\gamma = c + c'i$ auflöset und demnach $u = am + bn + c + i(a'm + b'n + c')$,
\[ \boldsymbol{M}(u) = ((am + bn + c)^2 + (a'm + b'n + c')^2)^{\frac{1}{2}} \]
setzt, so erhält man
\[ \EISsum' \frac{1}{\{(am + bn + c)^2 + (a'm + b'n + c')^2\}^{\frac{\mu}{2}}}; \]
es ist also bloß zu beweisen, daß
\[ \EISsum \frac{1}{\{(am + bn + c)^2 + (a'm + b'n + c')^2\}^{\mu}} \]
convergirt, wenn $\mu > 1$ ist. Dieser Satz ist nur ein specieller Fall eines viel allgemeineren, welchen ich, da er auch bei andern Untersuchungen von Nutzen sein kann, hier in Folgendem auseinandersetzen will.

Die $\tau$fache Reihe
\[ \EISsum \frac{1}{\{m_1^2 + m_2^2 + m_3^2 + \EISdots{4} + m_\tau^2\}^{\mu}}, \]
in welcher alle Indices $m_1$, $m_2$, $m_3$, \EISdots{4}\, $m_\tau$ alle ganzen Werthe von $-\infty$ bis $\infty$ durchlaufen mit Ausschluß der einen Combination
\[ m_1 = 0, \;\; m_2 = 0, \;\; \EISdots{4}\;\; m_\tau = 0, \]
convergirt, wenn $\mu > \frac{1}{2}\tau$ ist.

Man beweiset zunächst, daß die Reihe convergirt, wenn die Indices bloß alle positiven ganzen Werthe durchlaufen. Man theile die ganze Reihe unter dieser letztern Voraussetzung in Partialreihen, auf die Art, daß in derjenigen von diesen Partialreihen, welche ich durch $(k_1, k_2, \EISdots{4}\, k_\tau)$ bezeichne, die Indices den folgenden Beschränkungen unterworfen sind:
\[ \left\{\begin{array}{l} 2^{k_1} \leqq m_1 < 2^{k_1+1}, \\ 2^{k_2} \leqq m_2 < 2^{k_2+1}, \\ 2^{k_3} \leqq m_3 < 2^{k_3+1}, \\ \EISdots{11} \\ 2^{k_\tau} \leqq m_\tau < 2^{k_\tau+1}, \end{array}\right. \tag*{(\textit{K}.)} \]
wo $k_1$, $k_2$, \EISdots{4}\, $k_\tau$ combinando nach und nach jede der Zahlen 0, 1, 2, 3, 4, in inf. vorstellen können. Die Anzahl der diesen Beschränkungen genügenden Werthe beträgt für jeden einzelnen Index $2^{k+1} - 2^k = (2-1)2^k = 2^k$, also beträgt die Anzahl der Combinationen der Indices
\[ m_1, m_2, m_3, \EISdots{4}\, m_\tau, \]
\Pg{35:158}welche jenen Bedingungen genügen offenbar $2^{k_1}\cdot 2^{k_2}\EISdots{4}2^{k_\tau} = 2^{\EISsum k} = 2^{\tau\varkappa}$, wenn durch $\varkappa = \frac{k_1 + k_2 + \EISdots{4} + k_\tau}{\tau}$ das arithmetische Mittel aller $k$ bezeichnet wird; dies ist die Anzahl der Glieder der Partialreihe. Was die Glieder selbst betrifft, so zieht man aus den obigen Ungleichungen die folgende:
\[ \EISsum 2^{2k} \leqq m_1^2 + m_2^2 + m_3^2 + \EISdots{4} + m_\tau^2 < \EISsum 2^{2k+2}, \]
folglich um so mehr $2^{2\varkappa} \leqq \EISsum m^2$, da $\varkappa$ nicht größer als wenigstens eine der Zahlen $k_1$, $k_2$, \EISdots{4} $k_\tau$, also $2^{2\varkappa} < \EISsum 2^{2k}$ ist; und hieraus wiederum
\[ \frac{1}{(m_1^2 + m_2^2 + m_3^2 + \EISdots{4} + m_\tau^2)^\mu} \leqq \frac{1}{2^{2\varkappa\mu}}; \]
folglich sind sämmtliche einzelne Glieder der Partialreihe nicht größer als $\frac{1}{2^{2\varkappa\mu}}$, und da ihre Anzahl, wie schon bemerkt, $2^{\varkappa\tau}$ beträgt, so ist die Summe aller Glieder der Partialreihe nicht größer als
\[ \frac{2^{\varkappa\tau}}{2^{2\varkappa\mu}} = \frac{1}{2^{\varkappa(2\mu-\tau)}} = \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_1}} \cdot \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_2}} \EISdots{4} \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_\tau}}; \]
die Summe aller Partialreihen, für welche $k_1$, $k_2$, \EISdots{4} $k_\tau$ sämmtlich nicht größer als die bestimmte Zahl $k$ sind, ist mithin nicht größer als
\begin{gather*}
\EISsum_{k_1=0}^{k_1=k} \EISsum_{k_2=0}^{k_2=k} \EISdots{4} \EISsum_{k_\tau=0}^{k_\tau=k} \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_1}} \cdot \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_2}} \EISdots{4} \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_\tau}} \\
= \left\{1 + \frac{1}{2^{\frac{2\mu-\tau}{\tau}}} + \frac{1}{2^{2\frac{2\mu-\tau}{\tau}}} + \frac{1}{2^{3\frac{2\mu-\tau}{\tau}}} + \EISdots{4} + \frac{1}{2^{k\frac{2\mu-\tau}{\tau}}}\right\}^\tau.
\end{gather*}
Diese geometrische Reihe convergirt für $k = \infty$, sobald $2\mu - \tau$ positiv, also $\mu > \frac{1}{2}\tau$ ist, und hat dann zur Summe
\[ \frac{1}{1 - \frac{1}{2^{\frac{2\mu-\tau}{\tau}}}} = \frac{2^{\frac{2\mu-\tau}{\tau}}}{2^{\frac{2\mu-\tau}{\tau}} - 1}. \]
Es ist also die Summe aller dieser Partialsummen, d. h. die Summe aller Glieder der vorgelegten Reihe, für welche die Indices den Bedingungen genügen,
\[ 0 < m_1 < 2^{k+1}, \quad 0 < m_2 < 2^{k+1}, \quad 0 < m_3 < 2^{k+1}, \quad \EISdots{4} \quad 0 < m_\tau < 2^{k+1} \]
kleiner als $\left\{\frac{2^{\frac{2\mu-\tau}{\tau}}}{2^{\frac{2\mu-\tau}{\tau}} - 1}\right\}^\tau = \frac{2^{2\mu-\tau}}{\left(2^{\frac{2\mu-\tau}{\tau}} - 1\right)^\tau}$, so groß auch $k$ genommen wird, wenn nur der Exponent $\mu$ größer als die halbe Ordnung der Reihe $\frac{1}{2}\tau$ ist. Da man nun, wenn die Summationen in der vorgelegten Reihe sich von $m_1 = 1$ bis \Pg{35:159}$m_1 = \boldsymbol{M}_1$, $m_2 = 1$ bis $m_2 = \boldsymbol{M}_2$, \EISdots{4}\, $m_\tau = 1$ bis $m_\tau = \boldsymbol{M}_\tau$ erstrecken, immer $k$ so groß annehmen kann, daß $2^{k+1}$ größer als die größte der Zahlen $\boldsymbol{M}_1$, $\boldsymbol{M}_2$, \EISdots{4}\, $\boldsymbol{M}_\tau$ wird, so ist hiermit die Convergenz der Reihe erwiesen und zugleich, daß ihre Summe $\leqq \dfrac{2^{2\mu-\tau}}{\left(2^{\frac{2\mu-\tau}{\tau}} - 1\right)^{\tau}}$ ist. Für negative Werthe der Indices erhält die Reihe denselben Werth, als für positive, da in ihr nur die Quadrate der Indices vorkommen. Es bleibt noch der Fall, wenn einer oder einige der Indices, z. B. $\sigma$ derselben, wo $0 < \sigma < \tau$ ist, den Werth Null haben, d. h. es bleiben noch diejenigen Glieder der ursprünglich vorgelegten Reihe zu betrachten, in welchen $\sigma$ Indices den Werth Null erhalten. Dieser Theil der Reihe kann als eine $(\tau - \sigma)$fache Summe von derselben Form als die vorgelegte und mit den $\tau - \sigma$ nicht verschwindenden übrigen Indices angesehen werden, welche nach dem vorhergehenden sicher convergirt, da ja um so mehr $\mu > \frac{1}{2}(\tau - \sigma)$ ist, wenn schon $\mu > \frac{1}{2}\tau$ war. Da also auf diese Weise die ursprüngliche Reihe aus einer endlichen Anzahl von convergirenden Reihen zusammengesetzt wird, so convergirt sie ebenfalls. Man könnte übrigens ebenso leicht zeigen, daß sie nothwendig divergirt, sobald $\mu \leqq \frac{1}{2}\tau$ ist. Auf dieselbe Weise könnte man auch den noch allgemeineren Satz nachweisen, daß die $\tau$fache Reihe $\EISsum \dfrac{1}{(m_1^\nu + m_2^\nu + \EISdots{4} + m_\tau^\nu)^\mu}$ convergirt oder divergirt, je nachdem $\mu > \dfrac{\tau}{\nu}$ oder $\leqq \dfrac{\tau}{\nu}$ ist; nur muß man bemerken, daß die Summe nur positive Werthe der Indices umfassen darf, wenn $\nu$ ungerade ist.

Der eben bewiesene Satz über die Convergenz einer Gattung von rein numerischen Reihen dient nur als Hülfssatz, um die Convergenz einer allgemeineren Gattung darzuthun, welche eine große Anzahl von constanten Coëfficienten in sich schließt.

Denn man nehme irgend ein System von $\tau^2$ \emph{reellen} Constanten $a$ an, wie:
\[
\left\{\begin{array}{l}
a_1^{(1)},\ a_1^{(2)},\ a_1^{(3)},\ \EISdots{4}\ a_1^{(\tau)}, \\
a_2^{(1)},\ a_2^{(2)},\ a_2^{(3)},\ \EISdots{4}\ a_2^{(\tau)}, \\
a_3^{(1)},\ a_3^{(2)},\ a_3^{(3)},\ \EISdots{4}\ a_3^{(\tau)}, \\
\EISdotline \\
a_\tau^{(1)},\ a_\tau^{(2)},\ a_\tau^{(3)},\ \EISdots{4}\ a_\tau^{(\tau)},
\end{array}\right.
\tag*{(\textit{A}.)}
\]
welche der einzigen Bedingung unterworfen sind, daß die aus dem System gebildete Determinante von \emph{Null} verschieden sein soll, und formire mit Hülfe dieser Constanten als Coëfficienten $\tau$ lineare und homogene Verbindungen $w$ der $\tau$ Indices $m_1$, $m_2$, \EISdots{4}\, $m_\tau$, nämlich
\Pg{35:160}%
\begin{align*}
w_1 &= a_1^{(1)} m_1 + a_1^{(2)} m_2 + \EISdots{4} + a_1^{(\tau)} m_\tau,\\
w_2 &= a_2^{(1)} m_1 + a_2^{(2)} m_2 + \EISdots{4} + a_2^{(\tau)} m_\tau,\\
&\EISdotline\\
w_\tau &= a_\tau^{(1)} m_1 + a_\tau^{(2)} m_2 + \EISdots{4} + a_\tau^{(\tau)} m_\tau;
\end{align*}
man nehme ferner noch $\tau$ andere \emph{reelle} Constanten $c_1$, $c_2$, \EISdots{4} $c_\tau$ an und bilde die Verbindung
\[
(w_1 + c_1)^2 + (w_2 + c_2)^2 + \EISdots{4} + (w_\tau + c_\tau)^2 = \EISsum_{\sigma=1}^{\sigma=\tau} (w_\sigma + c_\sigma)^2 = \varOmega,
\]
welche als eine Function der $\tau$ Indices $m_1$, $m_2$, \EISdots{4} $m_\tau$ zu betrachten ist, und insofern die allgemeinste positive Form zweiten Grades mit $\tau$ Variabeln vorstellt; dann behaupte ich, daß die $\tau$fache Reihe
\[
\EISsum \frac{1}{\varOmega^\mu},
\]
in welcher alle Indices $m$ unabhängig von einander alle ganzen Werthe von $-\infty$ bis $\infty$ durchlaufen\footnote{Es kann höchstens eine einzige Combination der Indices geben, für welche $\varOmega = 0$ ist, nämlich für welche die sämmtlichen $\tau$ Größen von der Form $w + c$ verschwinden; diese Combination ist, wenn sie existirt, in der Reihe auszuschließen.}, ebenfalls convergirt, sobald der Exponent $\mu > \frac{1}{2}\tau$ ist.

Man wähle irgend ein System von $\tau$ nicht negativen ganzen Zahlen $k_1$, $k_2$, \EISdots{4} $k_\tau$ und betrachte alle ganzen Werthe der Indices $m_1$, $m_2$, \EISdots{4} $m_\tau$, welche den folgenden $\tau$ Bedingungen Genüge leisten:
\[
\left\{\begin{array}{l}
k_1 \leqq \boldsymbol{M}(w_1 + c_1) < k_1 + 1,\\
k_2 \leqq \boldsymbol{M}(w_2 + c_2) < k_2 + 1,\\
\EISdotline\\
k_\tau \leqq \boldsymbol{M}(w_\tau + c_\tau) < k_\tau + 1,
\end{array}\right. \tag*{(\textit{K}.)}
\]
deren allgemeine Form $k \leqq \boldsymbol{M}(w + c) < k + 1$ ist. Die Anzahl dieser Werthe ist stets endlich und läßt sich in ganz bestimmte Grenzen einschließen, welche von den ganzen Zahlen $k_1$, $k_2$, \EISdots{4} $k_\tau$ \emph{unabhängig} sind. Wenn man nämlich die linearen Gleichungen, welche die $w$ durch die $m$ ausdrücken, algebraisch nach den $m$ auflöset, so erhält man ein ganz bestimmtes System von $\tau^2$ neuen Coëfficienten:
\[
\left\{\begin{array}{lllll}
b_1^{(1)}, & b_1^{(2)}, & b_1^{(3)}, & \EISdots{4} & b_1^{(\tau)},\\
b_2^{(1)}, & b_2^{(2)}, & b_2^{(3)}, & \EISdots{4} & b_2^{(\tau)},\\
b_3^{(1)}, & b_3^{(2)}, & b_3^{(3)}, & \EISdots{4} & b_3^{(\tau)},\\
\multicolumn{5}{l}{\EISdotline}\\
b_\tau^{(1)}, & b_\tau^{(2)}, & b_\tau^{(3)}, & \EISdots{4} & b_\tau^{(\tau)},
\end{array}\right. \tag*{(\textit{B}.)}
\]
\Pg{35:161}mit deren Hülfe die $m$ durch die $w$ linear ausgedrückt werden, wie folgt:
\begin{align*}
m_1 &= b_1^{(1)} w_1 + b_1^{(2)} w_2 + b_1^{(3)} w_3 + \EISdots{4} + b_1^{(\tau)} w_\tau, \\
m_2 &= b_2^{(1)} w_1 + b_2^{(2)} w_2 + b_2^{(3)} w_3 + \EISdots{4} + b_2^{(\tau)} w_\tau, \\
& \EISdotline \\
m_\tau &= b_\tau^{(1)} w_1 + b_\tau^{(2)} w_2 + b_\tau^{(3)} w_3 + \EISdots{4} + b_\tau^{(\tau)} w_\tau.
\end{align*}
Dies erfordert aber wesentlich, daß die Determinante des Systems (\emph{A}.) und somit auch die des Systems (\emph{B}.) von Null verschieden sei, wie wir es vorausgesetzt haben. Da nun in den Ungleichheiten (\emph{K}.) die Moduln der Größen von der Form $w + c$ vorkommen, so ist es passend, $w + c$ durch $\boldsymbol{M}(w + c)$ auszudrücken und $w + c = \varepsilon \boldsymbol{M}(w + c)$ zu setzen, wo $\varepsilon$ sowohl $= +1$ als $= -1$ sein kann, da $w + c$ sowohl positiv als negativ genommen werden darf. Man setze nämlich
\[ w_1 + c_1 = \varepsilon_1 \boldsymbol{M}(w_1 + c_1), \quad w_2 + c_2 = \varepsilon_2 \boldsymbol{M}(w_2 + c_2), \quad \mathrm{u.\ s.\ w.}, \]
wo jeder der Buchstaben $\varepsilon_1$, $\varepsilon_2$, u. s. w. jeden der beiden Werthe $\pm 1$ haben kann; die Anzahl dieser Zeichen-Combinationen ist $2^\tau$. Jede der Gleichungen von der Form
\[ m = b^{(1)} w_1 + b^{(2)} w_2 + \EISdots{4} + b^{(\tau)} w_\tau, \]
wo der untere Index von $m$ und von $b$ irgend einer aus der Reihe 1, 2, 3 bis $\tau$ sein kann, läßt sich zunächst auf die Form
\[ m = b^{(1)}(w_1 + c_1) + b^{(2)}(w_2 + c_2) + \EISdots{4} + b^{(\tau)}(w_\tau + c_\tau) - (b^{(1)} c_1 + b^{(2)} c_2 + \EISdots{4} + b^{(\tau)} c_\tau), \]
und dann auf die Form
\begin{align*}
m &= \varepsilon_1 b^{(1)} \boldsymbol{M}(w_1 + c_1) + \varepsilon_2 b^{(2)} \boldsymbol{M}(w_2 + c_2) + \EISdots{4} + \varepsilon_\tau b^{(\tau)} \boldsymbol{M}(w_\tau + c_\tau) \\
&\quad - (b^{(1)} c_1 + b^{(2)} c_2 + \EISdots{4} + b^{(\tau)} c_\tau) \\
&= \EISsum \varepsilon_\sigma b^{(\sigma)} \boldsymbol{M}(w_\sigma + c_\sigma) - \EISsum b^{(\sigma)} c_\sigma
\end{align*}
bringen, wo in den Summen $\sigma$ die Werthe 1, 2, 3, \EISdots{4} $\tau$ (\emph{t}.) erhält. Nun liefert jede Ungleichheit von der Form
\[ k \leqq \boldsymbol{M}(w + c) < k + 1, \]
in welcher der untere Index von $k$, $w$, und $c$ irgend eine Zahl $\sigma$ aus der Reihe (\emph{t}.) sein kann, wenn man sie mit $\varepsilon b$ multiplicirt, wo der untere Index von $\varepsilon$ und der obere von $b$ ebenfalls $\sigma$ ist, eine andere, entweder von der Form
\[ \varepsilon b k \leqq \varepsilon b \boldsymbol{M}(w + c) < \varepsilon b k + \varepsilon b, \]
oder von der Form
\[ \varepsilon b k + \varepsilon b < \varepsilon b \boldsymbol{M}(w + c) \leqq \varepsilon b k, \]
je nachdem $\varepsilon b$ positiv oder negativ ist; addirt man alle diese Ungleichheiten, welche den verschiedenen Werthen von $\sigma$ entsprechen und berücksichtigt hierbei \Pg{35:162}die eben erwähnte Verschiedenartigkeit der Form, so erhält man
\[ \EISsum \varepsilon_\sigma b^{(\sigma)} k_\sigma + p \leqq \EISsum \varepsilon_\sigma b^{(\sigma)} \boldsymbol{M}(w_\sigma + c_\sigma) \leqq \EISsum \varepsilon_\sigma b^{(\sigma)} k_\sigma + q, \]
wo $p$ die Summe aller negativen und $q$ die Summe aller positiven Glieder der Reihe
\[ \varepsilon_1 b^{(1)},\ \ \varepsilon_2 b^{(2)},\ \ \varepsilon_3 b^{(3)},\ \ \EISdots{4}\ \varepsilon_\tau b^{(\tau)} \]
bezeichnet. Subtrahirt man in dieser letzteren Ungleichheit von allen Gliedern die Größe $\EISsum b^{(\sigma)} c_\sigma$, so wird das zwischen den Zeichen $\leqq$ stehende nach dem Obigen der Werth von $m$, und man erhält
\[ \EISsum b^{(\sigma)}(\varepsilon_\sigma k_\sigma - c_\sigma) + p \leqq m \leqq \EISsum b^{(\sigma)}(\varepsilon_\sigma k_\sigma - c_\sigma) + q. \]
Wenn eine \emph{ganze Zahl $m$,} wie hier, zwischen zwei reelle Grenzen eingeschlossen ist, oder mit diesen zusammenfällt, so kann die Anzahl ihrer Werthe nie größer sein als die um eine Einheit vermehrte Differenz der Grenzen; hier ist die Differenz der Grenzen offenbar $= q - p$, d. h. gleich der Summe der absoluten Werthe der Größen $\varepsilon_1 b^{(1)}$, $\varepsilon_2 b^{(2)}$, $\varepsilon_3 b^{(3)}$, \EISdots{4} $\varepsilon_\tau b^{(\tau)}$, folglich $= \EISsum \boldsymbol{M}(b^{(\sigma)})$, und die Zahl der Werthe von $m$, welche zwischen diesen Grenzen eingeschlossen sind, oder mit ihnen zusammenfallen, ist daher höchstens $= 1 + \EISsum \boldsymbol{M}(b^{(\sigma)})$. Die Ungleichung, durch welche $m$ zwischen bestimmte Grenzen eingeschlossen wird, steht für $\tau$ Ungleichheiten, welche aus ihr hervorgehen, wenn man $m$ und die $b$ nach und nach mit jeder der Zahlen aus der Reihe (\emph{t}.) als unterem Index versieht; es ist folglich die Anzahl der Werthe von $m_1$, von $m_2$, von $m_3$, u. s. w., welche diesen Bedingungen der Reihe nach genügen, höchstens und respective
\[ = 1 + \EISsum \boldsymbol{M}(b_1^{(\sigma)}), \quad = 1 + \EISsum \boldsymbol{M}(b_2^{(\sigma)}), \quad = 1 + \EISsum \boldsymbol{M}(b_3^{(\sigma)}), \quad \mathrm{u.\ s.\ w.\ f.}; \]
die Anzahl der Combinationen von ganzen Werthen $m_1$, $m_2$, $m_3$, \EISdots{4} $m_\tau$, welche allen diesen $\tau$ Bedingungen zugleich genügen, ist demnach höchstens gleich dem Producte
\[ [1 + \EISsum \boldsymbol{M}(b_1^{(\sigma)})][1 + \EISsum \boldsymbol{M}(b_2^{(\sigma)})][1 + \EISsum \boldsymbol{M}(b_3^{(\sigma)})]\EISdots{4}[1 + \EISsum \boldsymbol{M}(b_\tau^{(\sigma)})], \]
und da diese Schlüsse für jede der $2^\tau$ Zeichen-Combinationen gelten, durch welche die Werthe von $\varepsilon_1$, $\varepsilon_2$, \EISdots{4} $\varepsilon_\tau$ bestimmt werden, und deren jeder ein solches System von Ungleichheiten für $m_1$, $m_2$, \EISdots{4} $m_\tau$ entspricht, so ist im Ganzen die Anzahl aller Combinationen von ganzen Werthen $m_1$, $m_2$, $m_3$, \EISdots{4}, welche den Bedingungen (\emph{K}.) genügen, gewiß nie größer als
\[ 2^\tau \EISprod_{\sigma'=1}^{\sigma'=\tau} \{1 + \EISsum_{\sigma=1}^{\sigma=\tau} \boldsymbol{M}(b_{\sigma'}^{(\sigma)})\}. \]
Wird dieses letztere Product durch $\boldsymbol{C}$ bezeichnet, so kann also jene Anzahl \Pg{35:163}nie größer sein, als die Constante $\boldsymbol{C}$, welche, wie es behauptet wurde, gänzlich unabhängig von den ganzen Zahlen $k_1$, $k_2$, $k_3$, \EISdots{4} ist und stets dieselbe bleibt, welche Werthe man auch den letzteren beilegt. Im Allgemeinen: wenn $k_1$, $k_2$, \EISdots{4} $k_\tau$; $\delta_1$, $\delta_2$, \EISdots{4} $\delta_\tau$ irgend welche $2\tau$ positive Werthe haben, so ist die Anzahl der Combinationen ganzer $m$, welche den Bedingungen
\begin{gather*}
k_1 \leqq \boldsymbol{M}(w_1 + c_1) < k_1 + \delta_1,\\
k_2 \leqq \boldsymbol{M}(w_2 + c_2) < k_2 + \delta_2,\\
\EISdotline\\
k_\tau \leqq \boldsymbol{M}(w_\tau + c_\tau) < k_\tau + \delta_\tau
\end{gather*}
genügen, stets $\leqq 2^\tau(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_1^{(\sigma)}))(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_2^{(\sigma)}))\EISdots{4}(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_\tau^{(\sigma)}))$, und wenn $k_1$, $k_2$, \EISdots{4} irgend welche reelle, $\delta_1$, $\delta_2$, \EISdots{4} aber irgend welche positive Werthe haben, so ist die Anzahl der Combinationen ganzer $m$, welche den Bedingungen
\begin{gather*}
k_1 \leqq w_1 + c_1 < k_1 + \delta_1,\\
k_2 \leqq w_2 + c_2 < k_2 + \delta_2,\\
\EISdotline\\
k_\tau \leqq w_\tau + c_\tau < k_\tau + \delta_\tau
\end{gather*}
genügen, stets $\leqq (1 + \EISsum\delta_\sigma \boldsymbol{M}(b_1^{(\sigma)}))(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_2^{(\sigma)}))\EISdots{4}(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_\tau^{(\sigma)}))$; die obere Grenze für diese Anzahlen ist also stets unabhängig von den Zahlen $k_1$, $k_2$, \EISdots{4} und hangt nur von den Differenzen $\delta_1$, $\delta_2$, \EISdots{4} ab. Es ist dies ein höchst wichtiger und bei vielen Anwendungen, welche die Verallgemeinerung specieller Sätze betreffen, unentbehrlicher Satz, dessen Beweis sich jedoch, so viel ich bemerkt habe, noch nirgends findet. Sollte er dessenungeachtet schon irgendwo gegeben sein, so verzichte ich gern auf die Priorität, auf welche ich auch in Bezug auf viele andere Dinge gern verzichten will, dürfte ich nur dadurch des oft sehr lästigen und Zeit raubenden Durchstöberns aller möglichen Bücher überhoben sein, in welchen möglicherweise über diesen oder jenen Gegenstand schon etwas angedeutet sein könnte, um so mehr, da meine Verhältnisse mir nicht erlauben, stets eine reichhaltige Literatur bei der Hand zu haben.

Wenn man in der Reihe $\EISsum\frac{1}{\varOmega^\mu}$ den Complex derjenigen Glieder betrachtet, für welche die Indices $m_1$, $m_2$, \EISdots{4} $m_\tau$ den Ungleichheiten (\emph{K}.) genügen: wenn man diesen Complex, der als eine Partialreihe betrachtet werden kann, durch $(k_1, k_2, \EISdots{4} k_\tau)$ bezeichnet, und nun in diesem Ausdrucke $(k_1, k_2, \EISdots{4} k_\tau)$ die verschiedenen $k$, unabhängig von einander, alle nicht negativen \Pg{35:164}ganzen Werthe durchlaufen läßt, so erschöpft man offenbar durch die Totalität aller der unendlich vielen hieraus hervorgehenden Partialreihen alle Glieder der Reihe $\EISsum\frac{1}{\varOmega^{\mu}}$, und es ist folglich
\[
\EISsum\frac{1}{\varOmega^{\mu}} = \EISsum(k_1, k_2, \EISdots{4}\, k_\tau),
\]
wenn in der zweiten Summe $k_1$, $k_2$, \EISdots{4}\, $k_\tau$ alle ganzen Werthe von 0 bis $\infty$ durchlaufen. Von der andern Seite ergeben sich aus den Ungleichheiten (\emph{K}.) die folgenden:
\begin{align*}
&k_1^2 \leqq (w_1 + c_1)^2 < (k_1 + 1)^2, \quad k_2^2 \leqq (w_2 + c_2)^2 < (k_2 + 1)^2, \quad \text{u. s. w.,} \quad \text{mithin}\\
&k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2 \leqq (w_1 + c_1)^2 + (w_2 + c_2)^2 + \EISdots{4} + (w_\tau + c_\tau)^2\\
&\qquad\qquad\qquad\qquad < (k_1 + 1)^2 + (k_2 + 1)^2 + \EISdots{4} + (k_\tau + 1)^2,
\end{align*}
und wenn nicht alle $k$ der Null gleich sind, so folgt hieraus
\[
\frac{1}{(w_1 + c_1)^2 + (w_2 + c_2)^2 + \mathrm{etc.}} \leqq \frac{1}{k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2}, \quad \frac{1}{\varOmega^{\mu}} \leqq \frac{1}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}}.
\]
Es sind folglich, mit Ausschluß der Partialreihe $(0, 0, \EISdots{4}\, 0)$, alle Glieder der Partialreihe $(k_1, k_2, \EISdots{4}\, k_\tau)$ nicht größer als $\frac{1}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}}$, und da die Anzahl der Glieder dieser Partialreihe nicht größer ist, als die Constante $\boldsymbol{C}$, welche für alle Partialreihen dieselbe bleibt, so ist die Summe aller Glieder der Partialreihe nicht größer als $\frac{\boldsymbol{C}}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}}$; dieses Resultat gilt für alle Partialreihen mit Ausschluß der einzigen $(0, 0, \EISdots{4}\, 0)$; zerlegt man daher die Reihe $\EISsum\frac{1}{\varOmega^{\mu}}$ in die Partialreihe $(0, 0, \EISdots{4}\, 0)$ und in die Summe aller übrigen Partialreihen und wendet auf jede dieser übrigen das eben gefundene Resultat an, indem man besonders bemerkt, daß $\boldsymbol{C}$ für alle Partialreihen denselben Werth hat, so erhält man
\begin{align*}
\EISsum\frac{1}{\varOmega^{\mu}} = \EISsum(k_1, k_2, \EISdots{4}\, k_\tau) &= (0, 0, \EISdots{4}\, 0) + \EISsum(k_1, k_2, \EISdots{4}\, k_\tau) \dagger (0, 0, \EISdots{4}\, 0)\\
&\leqq (0, 0, \EISdots{3}\, 0) + \boldsymbol{C}\EISsum\frac{1}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}},
\end{align*}
wo $\dagger$ ein Ausschließungszeichen ist; da nun die Reihe $(0, 0, \EISdots{4}\, 0)$ nur eine endliche Anzahl, nämlich nicht mehr als $\boldsymbol{C}$ Glieder enthält und die Reihe $\EISsum\frac{1}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}}$, in welcher die Indices $k_1$, $k_2$, \EISdots{4}\, $k_\tau$ alle nicht negativen ganzen Werthe mit Ausschluß der einen Combination $0, 0, \EISdots{4}\, 0$ \Pg{35:165}durchlaufen, nach der weiter oben angestellten Untersuchung convergirt, wenn $\mu > \frac{1}{2}\tau$ ist, so ist hiermit auch die Convergenz der Reihe $\EISsum\frac{1}{\varOmega^{\mu}}$ für den Fall $\mu > \frac{1}{2}\tau$ nachgewiesen.

Die Doppelreihe $\EISsum\frac{1}{\{(am+bn+c)^2+(a'm+b'n+c')^2\}^{\mu}}$, welche sich von der andern, in welcher $\EISsum'$ vor demselben allgemeinen Gliede steht, nur durch das Hinzutreten einer endlichen Anzahl von Anfangsgliedern unterscheidet, ist offenbar unter den eben betrachteten Reihen enthalten, wenn man $\tau = 2$ setzt und die Bedingung hinzufügt, daß die Determinante $ab' - ba'$ von 0 verschieden sein soll; diese letztere Bedingung ist aber erfüllt, sobald vorausgesetzt wird, wie wir es schon aus anderen Gründen angenommen haben, daß der Quotient
\[ \frac{\alpha}{\beta} = \frac{a+a'i}{b+b'i} = \frac{(a+a'i)(b-b'i)}{b^2+b'^2} = \frac{ab+a'b'}{b^2+b'^2} - i\cdot\frac{ab'-a'b}{b^2+b'^2} \]
keiner \emph{reellen} Zahl gleich sein soll. Es convergirt mithin die Reihe
\[ \EISsum'\frac{1}{\{(am+bn+c)^2+(a'm+b'n+c')^2\}^{\mu}} = \EISsum'\frac{1}{\boldsymbol{M}(u)^{2\mu}},\quad \text{sobald } \mu > 1 \text{ ist,} \]
und es convergirt folglich auch die ursprüngliche Reihe $\EISsum'\frac{1}{u^{\mu}}$, so wie die Reihe $\EISsum\frac{1}{u^{\mu}}$, in welcher $m$ und $n$ alle ganzen Werthe ohne Beschränkung durchlaufen können, \emph{unabhängig von der Anordnung der Glieder}, sobald $\mu > 2$; wenn aber $\mu \leqq 2$ ist, so convergiren diese letzteren beiden Reihen, selbst wenn sie überhaupt convergiren, doch sicher nie unabhängig von der Anordnung der Glieder; denn es fällt nicht schwer, durch Hülfe der obigen Principien auch die Divergenz der Reihen von der Form $\EISsum\frac{1}{\varOmega^{\mu}}$ in allen den Fällen nachzuweisen, wenn $\mu \leqq \frac{1}{2}\tau$ ist. Es bleibt indessen hier noch eine Lücke: es entsteht nämlich die Frage, ob der umgekehrte Satz eines bekannten Satzes richtig ist, ob nämlich eine von der Anordnung der Glieder unabhängig convergirende Reihe stets convergent bleibt, wenn man statt aller Glieder der Reihe deren analytische Moduln nimmt, ob man daher daraus, daß eine Reihe in eine divergente übergeht, wenn man statt der Glieder deren analytische Moduln schreibt, nothwendig schließen darf, daß die Reihe in ihrer ursprünglichen Form nicht unabhängig von der Anordnung der Glieder convergiren könne. Wenn alle Glieder der Reihe reell sind, so muß für sich allein die Summe aller positiven, so wie die Summe aller negativen Glieder eine convergente Reihe bilden, \Pg{35:166}und deshalb convergirt dann auch die Summe der absoluten Werthe aller Glieder; wenn aber die Glieder complex (imaginär) sind, so bringe man das allgemeine Glied auf die Form $r(\cos\varphi + i\sin\varphi)$, wo $r$ der Modul des Gliedes ist: dann müssen auch die beiden Reihen, deren allgemeine Glieder $r\cos\varphi$ und $r\sin\varphi$ sind, unabhängig von der Anordnung der Glieder convergiren, und da in ihnen die Glieder reell sind, so müssen sie diese Eigenschaft auch behalten, wenn für $\cos\varphi$ und $\sin\varphi$ stets nur der absolute Werth gesetzt wird; da nun abgesehn vom Zeichen $\cos\varphi < 1$, $\sin\varphi < 1$ und deshalb $\cos\varphi^2 < \cos\varphi$, $\sin\varphi^2 < \sin\varphi$ ist, so müssen um so mehr die Reihen, deren allgemeine Glieder $r\cos\varphi^2$ und $r\sin\varphi^2$ sind, in demselben Sinne convergiren, denn sie entstehen durch Verkleinerung des numerischen Werthes aller Glieder aus den beiden vorhergehenden. Jene Reihen, welche nun aus lauter positiven Gliedern $r\cos\varphi^2$, $r\sin\varphi^2$ zusammengesetzt sind, geben durch Addition eine ebenfalls convergente Reihe, deren allgemeines Glied $= r(\cos\varphi^2 + \sin\varphi^2) = r$ ist, nämlich gleich dem analytischen Modul des allgemeinen Gliedes der ursprünglichen Reihe, und somit ist also der angezogene Satz außer Zweifel gestellt. Die strenge Sonderung der Reihen, welche ihre Convergenz einer besondern Anordnung verdanken und welche bei einer Änderung dieser Anordnung theils divergent werden, theils ihre Summe ändern können, von denen, welche ganz unabhängig von der Anordnung der Glieder convergiren und stets dieselbe Summe behalten, in welcher Reihenfolge man auch die Glieder aufeinander folgen lasse, ist wohl hauptsächlich \emph{Dirichlet} zu verdanken, welcher in seiner vortrefflichen Abhandlung über die Arithmetische Progression in sehr interessante Details über diesen Gegenstand eingeht.

\Sec{2.}{2.}

Nachdem das eine der drei Probleme, auf welche die Reihe (1.) führt, absolvirt ist, nämlich der Nachweis, daß die Reihen von der Form $\EISsum'\frac{1}{u^{\mu}}$ und $\EISsum\frac{1}{u^{\mu}}$, wenn der Exponent $\mu > 2$ ist, unabhängig von der Reihenfolge ihrer Glieder convergiren, gehe ich zu dem Beweise der Convergenz der Reihe (1.) selbst über, welche auch dann noch Statt findet, wenn man statt aller Glieder ihre analytischen Moduln setzt. Zunächst kann man beliebig viele Anfangsglieder der Reihe weglassen, da diese zur Convergenz oder Divergenz nichts beitragen können; es ist für die folgenden Schlüsse nur nöthig, die beiden ersten Glieder wegzulassen. Ferner kann man die numerischen Multiplicatoren $\frac{1}{3}$, $\frac{1}{4}$, $\frac{1}{5}$, \EISdots{4} der einzelnen Glieder ebenfalls weglassen, da diese \Pg{35:167}Multiplicatoren die Convergenz, wenn sie Statt findet, nicht vermindern. Es handelt sich also darum, die Convergenz der folgenden Reihe nachzuweisen:
\[ (\boldsymbol{M}x)^3\boldsymbol{M}\left(\EISsum'\frac{1}{u^3}\right)+(\boldsymbol{M}x)^4\boldsymbol{M}\left(\EISsum'\frac{1}{u^4}\right)+(\boldsymbol{M}x)^5\boldsymbol{M}\left(\EISsum'\frac{1}{u^5}\right)+\mathrm{in\ inf.}, \]
deren allgemeines Glied
\[ \boldsymbol{M}(x)^{\mu}\boldsymbol{M}\left(\EISsum'\frac{1}{u^{\mu}}\right) \]
ist, und wo $\mu$ alle ganzen positiven Werthe von 3 bis $\infty$ durchläuft. Nach einem bekannten Satze, welcher bei der geometrischen Repräsentation der complexen Zahlen (imaginären Größen) nichts anderes besagt, als daß eine Seite eines Polygons kleiner ist, als die Summe aller übrigen, oder daß die gerade Linie der kürzeste Weg zwischen zwei Puncten ist, weiß man, daß der analytische Modul einer Summe kleiner ist (oder wenigstens nicht größer) als die Summe der analytischen Moduln aller einzelnen Summanden; man hat folglich
\[ \boldsymbol{M}\left(\EISsum'\frac{1}{u^{\mu}}\right) < \EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}}, \]
und wenn daher die Reihe convergirt, deren allgemeines Glied
\[ \boldsymbol{M}(x)^{\mu}\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}} \]
ist, so wird die vorgelegte Reihe \emph{a fortiori} convergiren; denn da man alle Glieder der vorgelegten Reihe verkleinert\Sic{214}, sobald man $\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}}$ statt $\boldsymbol{M}\left(\EISsum'\frac{1}{u^{\mu}}\right)$ substituirt, so wird die vorgelegte Reihe gewiß convergiren, sobald die neue Reihe diese Eigenschaft besitzt. Die Convergenz dieser letztern Reihe kann man nach den bekannten Methoden auf zwei Arten beweisen, indem man entweder zeigt, daß der Quotient aus dem $\mu+1$ten Gliede durch das $\mu$te Glied mit wachsendem $\mu$ gegen eine Grenze convergirt, die unter der Einheit liegt, oder indem man zeigt, daß die $\mu$te Wurzel aus dem $\mu$ten Gliede für wachsende $\mu$ ebenfalls gegen eine Grenze $<1$ convergirt. Nach der oben festgesetzten Bedeutung des Zeichens $\EISsum'$ erhalten in der Summe $\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}}$ die Indices $m$ und $n$ nur solche Werthe, welche $\boldsymbol{M}(u)>\boldsymbol{M}(x)$ machen; es sei $\boldsymbol{M}_0$ der kleinste der Werthe, welche unter dieser Beschränkung der stets positive Ausdruck $\boldsymbol{M}(u)$ für alle ganzen Werthe der Indices annehmen kann und $\boldsymbol{C}$ sei die Anzahl der Combinationen $m$, $n$, für welche $\boldsymbol{M}(u)=\boldsymbol{M}_0$ wird; diese Anzahl ist nach dem Obigen endlich; ferner sei $\boldsymbol{M}_1$ der der Größe nach auf diesen $\boldsymbol{M}_0$ folgende Werth von $\boldsymbol{M}(u)$, d. h. es sei $\boldsymbol{M}_1$ der kleinste Werth, \Pg{35:168}welchen $\boldsymbol{M}(u)$ für alle ganzen Werthe der Indices unter der Beschränkung $\boldsymbol{M}(u) > \boldsymbol{M}_0$ annimmt; die drei Größen $\boldsymbol{M}(x)$, $\boldsymbol{M}_0$ und $\boldsymbol{M}_1$ genügen dann der Ungleichheit
\[ \boldsymbol{M}(x) < \boldsymbol{M}_0 < \boldsymbol{M}_1, \]
und der Reihe $\EISsum'\frac{1}{\boldsymbol{M}(u)^\mu}$ kann man, wenn man die $\boldsymbol{C}$ Anfangsglieder, für welche $\boldsymbol{M}(u) = \boldsymbol{M}_0$ ist, herauszieht, die Form
\[ \EISsum'\frac{1}{\boldsymbol{M}(u)^\mu} = \frac{\boldsymbol{C}}{\boldsymbol{M}_0^\mu} + \EISsum''\frac{1}{\boldsymbol{M}(u)^\mu} \]
geben, wo die zweite Summe sich über alle diejenigen ganzen Werthe von $m$ und $n$ erstreckt, für welche $\boldsymbol{M}(u) \geqq \boldsymbol{M}_1$ wird, für welche also auch
\[ \frac{1}{\boldsymbol{M}(u)} \leqq \frac{1}{\boldsymbol{M}_1} \]
ist. Wählt man eine bestimmte Zahl $\nu$, welche $> 2$ ist, z. B. $\nu = 3$, erhebt die eben geschriebene Ungleichheit, welche sich auf alle Glieder der Reihe $\EISsum''$ bezieht, auf beiden Seiten zur Potenz $\mu - \nu$, welches für ein hinlänglich großes $\mu$ (z. B. $\mu > 3$) stets positiv ist, und multiplicirt dann beide Seiten mit $\frac{1}{\boldsymbol{M}(u)^\nu}$, so leitet man aus jener Ungleichheit die folgende ab:
\[ \frac{1}{\boldsymbol{M}(u)^\mu} \leqq \frac{1}{\boldsymbol{M}_1^{\mu-\nu}}\cdot\frac{1}{\boldsymbol{M}(u)^\nu}, \]
und diese liefert, wenn man über alle der Bedingung genügenden Combinationen der Indices summirt:
\[ \EISsum''\frac{1}{\boldsymbol{M}(u)^\mu} < \frac{1}{\boldsymbol{M}_1^{\mu-\nu}}\EISsum''\frac{1}{\boldsymbol{M}(u)^\nu}. \]
Letztere Summe $\EISsum''\frac{1}{\boldsymbol{M}(u)^\nu}$ ist eine ganz bestimmte Constante, welche von $\mu$ nicht abhängt; man hat demnach folgende obere Grenze für $\EISsum\Sic{215}\frac{1}{\boldsymbol{M}(u)^\mu}$ gefunden, nämlich, wenn man die Constante
\begin{align*}
&\boldsymbol{M}_1^\nu\EISsum''\frac{1}{\boldsymbol{M}(u)^\nu},\ \text{für welche man z. B.}\\
&\boldsymbol{M}_1^3\EISsum''\frac{1}{\boldsymbol{M}(u)^3}\ \text{wählen kann, durch $\delta$ bezeichnet, so ist}
\end{align*}
\[ \EISsum'\frac{1}{\boldsymbol{M}(u)^\mu} < \frac{\boldsymbol{C}}{\boldsymbol{M}_0^\mu} + \frac{\delta}{\boldsymbol{M}_1^\mu}. \]
Als untere Grenze für dieselbe Summe bietet sich unmittelbar der Ausdruck $\frac{\boldsymbol{C}}{\boldsymbol{M}_0^\mu}$ dar, und man hat demnach:
\Pg{35:169}%
\[ \frac{\boldsymbol{C}}{\boldsymbol{M}_0^{\mu}} < \EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}} < \frac{\boldsymbol{C}}{\boldsymbol{M}_0^{\mu}} + \frac{\delta}{\boldsymbol{M}_1^{\mu}}; \]
wenn man hier $\mu + 1$ statt $\mu$ setzt, so ergiebt sich
\[ \frac{\boldsymbol{C}}{\boldsymbol{M}_0^{\mu+1}} < \EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu+1}} < \frac{\boldsymbol{C}}{\boldsymbol{M}_0^{\mu+1}} + \frac{\delta}{\boldsymbol{M}_1^{\mu+1}}. \]
Für den Quotienten der in diesen beiden Ungleichheiten zwischen den Zeichen $<$ stehenden Summen
\[ \frac{\EISsum'\dfrac{1}{\boldsymbol{M}(u)^{\mu+1}}}{\EISsum'\dfrac{1}{\boldsymbol{M}(u)^{\mu}}} \]
erhält man demnach eine untere Grenze, wenn man die untere Grenze in der zweiten Ungleichheit durch die obere Grenze in der ersten dividirt, und man erhält für denselben Quotienten eine obere Grenze, wenn man die obere in der zweiten durch die untere in der ersten dividirt; nach einer einfachen Reduction werden diese beiden Grenzen des Quotienten der beiden Summen resp.
\[ \frac{\boldsymbol{C}}{\boldsymbol{C}\boldsymbol{M}_0 + \delta \boldsymbol{M}_0\left(\frac{\boldsymbol{M}_0}{\boldsymbol{M}_1}\right)^{\mu}} \quad \mathrm{und} \quad \frac{\boldsymbol{C} + \delta\left(\frac{\boldsymbol{M}_0}{\boldsymbol{M}_1}\right)^{\mu+1}}{\boldsymbol{C}\boldsymbol{M}_0}; \]
da nun wegen $\boldsymbol{M}_0 < \boldsymbol{M}_1$ die Potenz $\left(\frac{\boldsymbol{M}_0}{\boldsymbol{M}_1}\right)^{\mu}$ für $\mu = \infty$ verschwindet, so convergiren beide Grenzen für $\mu = \infty$ gegen dieselbe Größe $\frac{\boldsymbol{C}}{\boldsymbol{C}\boldsymbol{M}_0} = \frac{1}{\boldsymbol{M}_0}$, und folglich convergirt auch der obige Quotient gegen dieselbe Grenze $\frac{1}{\boldsymbol{M}_0}$. Bei der Reihe, deren Convergenz wir untersuchen und deren allgemeines Glied
\[ \boldsymbol{M}(x)^{\mu}\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}} \]
ist, wird nun der Quotient aus dem $\mu + 1$ten durch das $\mu$te Glied gleich dem eben betrachteten Quotienten multiplicirt mit $\boldsymbol{M}(x)$, also wird die Grenze jenes Quotienten für $\mu = \infty$,
\[ = \frac{\boldsymbol{M}(x)}{\boldsymbol{M}_0}, \]
also offenbar $< 1$, weil $\boldsymbol{M}_0 > \boldsymbol{M}(x)$ war, folglich u. s. w. Man könnte auf dieselbe Art nachweisen, daß die $\mu$te Wurzel aus $\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}}$ stets zwischen zwei Grenzen liegt, welche beide für $\mu = \infty$ gegen $\frac{1}{\boldsymbol{M}_0}$ convergiren, und es \Pg{35:170}würde daraus ebenfalls die Convergenz der in Rede stehenden Reihe hervorgehen; ich will mich aber hierbei nicht aufhalten, sondern gehe zur Lösung des dritten Problems, nämlich zur Betrachtung der Summen $\EISsum'\frac{1}{u}$ und $\EISsum'\frac{1}{u^2}$ über, indem ich untersuche, bei welcher Reihenfolge der Glieder sie convergiren und welche Modificationen sie erleiden, wenn man von einer Anordnung zu einer andern übergeht.

\Sec{3.}{3.}

Aus dem Vorhergehenden ist klar, daß das unendliche Product $\EISprod'\left(1 - \frac{x}{u}\right)$ convergiren und sein Logarithmus durch die Reihe (1.) ausgedrückt sein wird, sobald man bei der successiven Heranziehung der Factoren zur Bildung des Products unter den Werthen von $u$ dieselbe Reihenfolge beobachtet, welche sie bei den beiden Summen $\EISsum'\frac{1}{u}$ und $\EISsum'\frac{1}{u^2}$ einnehmen müssen, damit letztere beiden convergiren. Da ferner die Coëfficienten von $x^3$, $x^4$, u. s. w. in der Reihe des Logarithmen von der Anordnung der Glieder \emph{unabhängige} Summen sind, so kann jede Modification, welche durch ein verändertes Arrangement der Factoren des Products eintreten sollte, nur die beiden ersten Glieder der Entwicklung des Logarithmen, nämlich die Coëfficienten von $x$ und $x^2$ treffen; bezeichnet man demnach die Zuwachse, welche $\EISsum'\frac{1}{u}$ und $\EISsum'\frac{1}{u^2}$ erlangen können, wenn man von einem Arrangement der Glieder zu einem andern übergeht, resp. durch $p$ und $q$, so erlangt der Logarithmus des Products bei dieser Veränderung einen Zuwachs von der Form $-px - \frac{1}{2}qx^2$, wo $p$ und $q$ von $x$ unabhängig sind und nur von $\alpha$, $\beta$, $\gamma$ abhangen; das Product selbst erlangt also einen Factor von der Form
\[ e^{-px - \frac{1}{2}qx^2}. \]
Man kann die Form von $p$ und $q$ als Functionen von $\gamma$ a priori angeben. Durch das Zeichen $\nabla$ sei die Modification angegeben oder der Zuwachs, welchen eine Reihe bei der Veränderung der Anordnung ihrer Glieder erleidet, wenn die Convergenz dieser Reihe wesentlich von der Reihenfolge der Glieder abhangt; ist die Reihe unabhängig von der Anordnung der Glieder, so ist $\nabla$ stets $= 0$. Was die einfachsten Operationen mit dem Zeichen $\nabla$ betrifft, so kann man zunächst offenbar bei einer Summe, vor welcher es steht, eine beliebige endliche Anzahl von Anfangsgliedern hinzufügen oder fortlassen; denn \Pg{35:171}die Summe dieser endlichen Anzahl von Gliedern kann durch Permutation der Glieder keine Modification erleiden; aus demselben Grunde kann man ferner auch eine Gruppe von unendlich vielen Gliedern fortlassen oder hinzufügen, wenn diese Gruppe eine Reihe constituirt, welche unabhängig von der Anordnung der Glieder convergirt. Bei der Berechnung von $\nabla\EISsum'\frac{1}{u}$ und $\nabla\EISsum'\frac{1}{u^2}$ kann man folglich die, eine Anzahl Anfangsglieder ausschließende Bedingung $\boldsymbol{M}(u) > \boldsymbol{M}(x)$ fortlassen, und statt ihrer die andere $\boldsymbol{M}(\alpha m + \beta n) > \boldsymbol{M}(\gamma)$ festsetzen, wodurch man zuerst eine gewisse Anzahl von Anfangsgliedern hinzufügt und dann wiederum eine andere ebenfalls endliche Anzahl von Anfangsgliedern ausschließt. Unter der Bedingung $\boldsymbol{M}(\alpha m + \beta n) > \boldsymbol{M}(\gamma)$ lassen sich die allgemeinen Glieder der beiden Reihen, deren beide Modificationen man sucht, in convergente Reihen nach Potenzen von $\gamma$ entwickeln; man erhält
\begin{gather*}
\frac{1}{\alpha m + \beta n + \gamma} = \frac{1}{\alpha m + \beta n} - \frac{\gamma}{(\alpha m + \beta n)^2} + \frac{\gamma^2}{(\alpha m + \beta n)^3} - \mathrm{in\;inf.}, \\
\frac{1}{(\alpha m + \beta n + \gamma)^2} = \frac{1}{(\alpha m + \beta n)^2} - \frac{2\gamma}{(\alpha m + \beta n)^3} + \frac{3\gamma^2}{(\alpha m + \beta n)^4} - \mathrm{in\;inf.}
\end{gather*}
Mit Hülfe dieser Umformungen lassen sich obige Reihen, deren allgemeine Glieder hier entwickelt sind, selbst in Reihen nach Potenzen von $\gamma$ entwickeln; die Convergenz dieser letztern Reihen folgt unmittelbar aus denselben Principien, durch welche ich oben in §.~2. die Convergenz der Reihe (1.) bewies; in der That sind sie in dieser Beziehung genau von derselben Form, wie die Reihe (1.) und gehen aus derselben hervor, wenn man dort $\gamma = 0$ setzt und die numerischen Multiplicatoren $\frac{1}{2}$, $\frac{1}{3}$, $\frac{1}{4}$, etc., welche auf die Convergenz keinen Einfluß üben, durch andere Multiplicatoren ersetzt, welche eben so wenig die Convergenz weder vermehren noch vermindern. Die Coëfficienten in diesen Reihen nach Potenzen von $\gamma$ werden Reihen von der Form $\EISsum\frac{1}{(\alpha m + \beta n)^{\mu}}$, welche unabhängig von der Anordnung der Glieder convergiren, sobald $\mu > 2$ wird, wie in §.~1. bewiesen worden ist; man kann daher bei der Bestimmung von $\nabla$ in den Reihen nach Potenzen von $\gamma$ diejenigen Potenzen von $\gamma$ weglassen, welche Coëfficienten von jener Form haben, in denen $\mu > 2$ ist; dies gestattet also bei der Reihe für $\EISsum'\frac{1}{u}$ die Fortlassung aller Glieder bis auf die beiden ersten, und bei der für $\EISsum'\frac{1}{u^2}$ die Fortlassung aller Glieder bis auf das einzige erste. \Pg{35:172}Man erhält demnach\NoteText{Es ist hier sehr unwesentlich, zu bemerken, daß $\EISsum\frac{1}{\alpha m+\beta n}$ bei einem gewissen Arrangement der Glieder den Werth \emph{Null} hat; man muß aber deshalb nicht glauben, daß diese Reihe stets den Werth Null hätte.}
\begin{gather*}
\nabla\EISsum'\frac{1}{u} = \nabla\EISsum\frac{1}{\alpha m+\beta n}\;\NoteMark - \gamma\nabla\EISsum\frac{1}{(\alpha m+\beta n)^2}, \quad \mathrm{und} \\
\nabla\EISsum'\frac{1}{u^2} = \nabla\EISsum\frac{1}{(\alpha m+\beta n)^2}.
\end{gather*}
Obgleich die Indices in denjenigen Summen, vor welchen hier zur Rechten das Zeichen $\nabla$ steht, noch der Beschränkung $\boldsymbol{M}(\alpha m+\beta n) > \boldsymbol{M}(\gamma)$ unterworfen sind, so kann man doch diese Beschränkung wiederum fortlassen und braucht nur die einzige Combination $m = 0$, $n = 0$ auszuschließen. Thut man dies und setzt der Kürze wegen für der\Sic{216} Augenblick die sowohl von $x$ als von $\gamma$ unabhängigen Constanten
\[
\nabla\EISsum\frac{1}{\alpha m+\beta n} = a \quad \mathrm{und} \quad \nabla\EISsum\frac{1}{(\alpha m+\beta n)^2} = b,
\]
so wird $p = a - b\gamma$, $q = b$, und der ganze Zuwachs des Logarithmen von $\EISprod\left(1-\frac{x}{u}\right)$ wird von der Form $-(a-b\gamma)x - \frac{1}{2}bx^2 = -ax - \frac{1}{2}bx^2 + b\gamma x$; der Factor, welcher zu dem Producte selbst hinzutreten kann, wenn man von einem convergenten Arrangement der Factoren zu einem anderen ebenfalls convergenten übergeht, ist folglich stets von der Form
\[
e^{-(a-b\gamma)x-\frac{1}{2}bx^2},
\]
wo die beiden Constanten $a$, $b$ einzig von $\alpha$ und $\beta$ abhangen.

Es wird der Gegenstand des folgenden Paragraphen sein, nachzuweisen, daß die Reihen $\EISsum\frac{1}{(\alpha m+\beta n)^{\varrho}}$, in welchen $\varrho = 1$ oder $= 2$ sein kann, convergiren, sobald man die Glieder in der Reihenfolge so auf einander folgen läßt, daß man erst nach dem einen Index $m$ summirt, indem man je zwei entgegengesetzte Werthe $\pm m$ zusammenfaßt, und dann das Resultat der Summation nach $m$ wiederum nach dem andern Index $n$ summirt, indem man ebenfalls je zwei entgegengesetzte Werthe desselben $\pm n$ unmittelbar nach einander nimmt. Hier dagegen will ich für einige der einfachsten und wichtigsten Änderungen dieses Arrangements der Glieder die Werthe der Modificationen $\nabla\EISsum\frac{1}{(\alpha m+\beta n)^{\varrho}}$ zu bestimmen suchen.

\leavevmode \Pg{35:173}Wenn man in irgend einer Doppelsumme oder einem unendlichen Doppelproducte eine \emph{durchgreifende} Vertauschung der Glieder anbringen will, d. h. eine solche, welche sich nicht bloß auf einen \emph{endlichen} Theil der Summe oder des Products bezieht: so kann man dies am einfachsten dadurch erreichen, daß man statt der Indices $m$ und $n$ neue Indices $m'$ und $n'$ einführt, welche mit den ersteren durch Relationen von solcher Form verknüpft sind, daß jeder Combination von ganzen $m, n$ eine und nur eine Combination von ganzen $m', n'$ und umgekehrt entspricht; d. h. man wird zwei solche Gleichungen zwischen $m, n$ und $m', n'$ annehmen, daß die Werthe von $m'$ und $n'$, welche sich aus diesen Gleichungen in $m$ und $n$ ausgedrückt finden, stets eindeutig und ganz sind, wenn für $m$ und $n$ ganze Zahlen angenommen werden; und daß ebenso, wenn man umgekehrt vermittels derselben Gleichungen oder durch deren Auflösung $m$ und $n$ in $m'$ und $n'$ ausdrückt, sich zu ganzen Werthen von $m'$ und $n'$ ebenfalls vollkommen bestimmte und ganze Werthe von $m$ und $n$ ergeben. Die Werthe der neuen Indices können sodann im Allgemeinen bei der Addition oder Multiplication in derselben Folge herangezogen werden, welche zuvor für die früheren Indices festgesetzt oder willkürlich angenommen worden war.

Es giebt zwei Arten solcher Transformationen der Indices, welche eine besondere Beachtung verdienen. Die erste Art besteht darin, daß man irgend zwei constante ganze Zahlen $\lambda$ und $\nu$ wählt und die Gleichungen
\[ m = m' + \lambda, \qquad n = n' + \nu \]
setzt, aus welchen
\[ m' = m - \lambda, \qquad n' = n - \nu \]
folgt. Wenn hier $m$ und $n$ alle ganzen Werthe von $-\infty$ bis $\infty$ durchlaufen, so durchlaufen $m'$ und $n'$ dieselben Werthe; jeder Combination $m, n$ entspricht eine und nur eine Combination $m', n'$, und umgekehrt; nur daß der jedesmalige Werth von $m'$ hinter dem von $m$ um $\lambda$ Einheiten und der von $n'$ hinter dem von $n$ um $\nu$ Einheiten zurückbleibt. Bei der zweiten Art von Transformationen der Indices nimmt man zwischen den alten und den neuen Indices ein System von linearen und homogenen Gleichungen
\begin{align*}
m &= \lambda m' + \mu n', \\
n &= \nu m' + \varrho n'
\end{align*}
an, wo die Coëfficienten $\lambda, \mu, \nu, \varrho$ ganze Zahlen sind und ein Transformationssystem
\[ \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix} \]
\Pg{35:174}bilden, dessen Determinante $\lambda\varrho - \mu\nu = \varepsilon = \pm 1$ ist. Diese Gleichungen genügen offenbar den obigen Bedingungen; denn zunächst sind $m$ und $n$ wirklich in $m'$, $n'$ ganzzahlig ausgedrückt, und da die Determinante des Systems der positiven oder negativen Einheit gleich ist, so erhält man durch Auflösung der obigen Gleichungen:
\begin{align*}
m' &= \frac{\varrho m - \mu n}{\lambda\varrho - \mu\nu} = \phantom{-}\varepsilon\varrho\cdot m - \varepsilon\mu\cdot n,\\
n' &= \frac{-\nu m + \lambda n}{\lambda\varrho - \mu\nu} = -\varepsilon\nu\cdot m + \varepsilon\lambda\cdot n:
\end{align*}
ein System, durch welches wiederum $m'$ und $n'$ ganzzahlig in $m$ und $n$ ausgedrückt sind. Als ein specieller Fall dieser zweiten Art von Transformation ist Dasjenige anzusehen, was man gewöhnlich die \emph{Vertauschung} der beiden Indices in einem Progressus von zwei Dimensionen zu nennen pflegt; denn diese Vertauschung kommt darauf hinaus, $m = n'$ und $n = m'$ zu setzen, d. h. in obigem Systeme $\lambda = 0$, $\mu = 1$, $\nu = 1$, $\varrho = 0$ zu nehmen; was eine uneigentliche Transformation giebt, wenn man die Transformationen dieser Art in eigentliche und uneigentliche eintheilen will, je nachdem $\lambda\varrho - \mu\nu = +1$ oder $\lambda\varrho - \mu\nu = -1$ ist.

Die Summen, auf welche die Entwicklung des Logarithmen des in dieser Abhandlung betrachteten Products führt, sind sämmtlich von der Form
\[ \EISsum f(\alpha m + \beta n + \gamma) = \EISsum f(u), \]
während das Product selbst von der Form $\EISprod f(\alpha m + \beta n + \gamma) = \EISprod f(u)$ ist. Durch Einführung der ersten Art von Transformation geht $\alpha m + \beta n + \gamma$ in $\alpha m' + \beta n' + \gamma + \lambda\alpha + \nu\beta$ über, welcher Ausdruck in Bezug auf die neuen Indices genau dieselbe Form hat, wie der vorhergehende, wenn man nur
\[ \gamma' = \gamma + \lambda\alpha + \nu\beta \]
an die Stelle von $\gamma$ gesetzt sich vorstellt. In dem Falle also, wo obige Summen unabhängig von der Anordnung der Glieder convergiren (was wirklich für alle nach dem zweiten folgenden Coëfficienten der Reihe (1.) Statt findet), hat man stets die Gleichung
\[ \EISsum f(\alpha m + \beta n + \gamma) = \EISsum f(\alpha m' + \beta n' + \gamma'). \]
Diese beiden Summen repräsentiren eine und dieselbe Function, die eine von $\gamma$, die andere von $\gamma'$; es hat also diese Function die Eigenschaft, ungeändert zu bleiben, wenn man $\gamma'$ an die Stelle von $\gamma$ setzt, d. h. wenn man $\gamma$ um $\lambda\alpha + \nu\beta$, nämlich um ein beliebiges (positives oder negatives) Vielfache von $\alpha$ und um ein beliebiges Vielfache von $\beta$ vermehrt; alle Reihen also, von der \Pg{35:175}obigen Form, welche unabhängig von der Anordnung der Glieder convergiren, sind, als Functionen von $\gamma$ betrachtet, \emph{doppelt periodische Functionen,} welche die beiden \emph{Moduln} der Periodicität $\alpha$ und $\beta$ haben; ich nenne nämlich einen \emph{Modul der Periodicität} jede Größe, wie hier $\alpha$ und $\beta$, um welche das Argument einer Function geändert werden kann, ohne daß die Function sich ändert; Dasselbe, was \emph{Jacobi} den \emph{Index der Periodicität} nennt; das Wort \emph{Modul,} welches schon eine ganz ähnliche Bedeutung in der Arithmetik bei der Theorie der Congruenzen gewonnen hat, scheint mir diesen Begriff weit besser auszudrücken, als das Wort \emph{Index,} welches den Summationsbuchstaben oder den Stellenzeiger einer Reihe bezeichnet: in der That, eine Congruenz bleibt ungeändert, wenn man die Variabeln oder unbestimmten Zahlen um Vielfache des Moduls ändert; Dasselbe geschieht bei einer periodischen Function; die Einführung des Wortes Modul in dem eben angegebenen Sinne ist \emph{Gauß} zuzuschreiben, der es, wenn auch nicht ausdrücklich in seinen gedruckten Werken, so doch in einem an mich gerichteten Briefe über die lemniscatischen Functionen in dieser Bedeutung gebraucht.

Auf die beiden Reihen
\[ \EISsum\frac{1}{\alpha m + \beta n + \gamma} \qquad \mathrm{und} \qquad \EISsum\frac{1}{(\alpha m + \beta n + \gamma)^2}, \]
deren Summe von der Anordnung der Glieder abhangt, kann man die obigen, aus der Transformation der Indices hervorgehenden Schlüsse nicht anwenden; man kann dagegen die Modificationen oder den Zuwachs erforschen, welchen diese Reihen durch die Transformation der Indices erleiden, und wenn dieser Zuwachs $\nabla$ eine einfache Form annimmt, wie es sich in der That zeigen wird, so hat man Functionen von $\gamma$, welche bei der Vermehrung des Arguments um $\lambda\alpha + \nu\beta$ zwar nicht ungeändert bleiben, jedoch nur eine leichte und a priori angebbare Modification erleiden; man kann solche Functionen \emph{uneigentlich-periodische} nennen. Bei jeder Transformation der Indices ist, wie wir weiter oben gesehen haben, der Zuwachs der ersten jener beiden Reihen von der Form $a - b\gamma$, wo $a$ und $b$ von $\gamma$ unabhängig sind, und der Zuwachs der zweiten Reihe ist dann $= b$; man braucht deshalb nur den Zuwachs der ersten zu suchen, weil der der zweiten unmittelbar daraus hervorgeht, wenn man in jenem Zuwachse den Coëfficienten von $\gamma$ mit entgegengesetztem Zeichen nimmt. Die Summe der Reihe $\EISsum\frac{1}{\alpha m + \beta n + \gamma}$, deren allgemeines Glied $\frac{1}{\alpha m + \beta n + \gamma}$ der Kürze wegen durch $\varphi(m, n)$ bezeichnet sein \Pg{35:176}mag, wird als die Grenze der endlichen Doppelreihe
\[ \EISsum_{m=-k}^{m=k} \EISsum_{n=-l}^{n=l} \varphi(m, n) \]
betrachtet, wenn man zuerst $k$ und dann $l$ in infinitum wachsen läßt, und stellt insofern eine ganz bestimmte Function von $\gamma$ dar. Damit nun die aus der Transformation der Indices hervorgehende neue Reihe dieselbe Function von $\gamma'$ gebe, muß dieselbe als die Grenze der folgenden angesehen werden:
\[ \EISsum_{m'=-k}^{m'=k} \EISsum_{n'=-l}^{n'=l} \varphi(m' + \lambda, n' + \nu) = \EISsum_{m=-k}^{m=k} \EISsum_{n=-l}^{n=l} \varphi(m + \lambda, n + \nu), \]
welche auch so geschrieben werden kann:
\[ \EISsum_{m=-k+\lambda}^{m=k+\lambda} \EISsum_{n=-l+\nu}^{n=l+\nu} \varphi(m, n), \]
und in welcher ebenfalls erst $k$, dann $l$ gegen die Grenze $\infty$ convergiren muß. Die Differenz zwischen dieser Summe und der vorhergehenden ist $= \nabla$; diese Differenz vereinfacht sich dadurch bedeutend, daß beide Summen einen großen Theil von Gliedern gemeinschaftlich haben, nämlich alle die, für welche gleichzeitig
\[ -k + \lambda \leqq m \leqq k, \qquad -l + \nu \leqq n \leqq l \]
ist, wenn z. B. $\lambda$ und $\nu$ beide positiv sind, und ähnliche Systeme von gleicher Anzahl der Glieder, wenn $\lambda$ und $\nu$ irgend eine der vier Zeichencombinationen darbieten; man darf demnach nur die Differenz derjenigen Theile bilden, welche resp. bei der ersten und zweiten Summe nach Ausschließung des gemeinschaftlichen Theils verbleiben. Bei der geometrischen Darstellung der zusammengehörigen Werthe der beiden Indices durch die Durchschnittspuncte zweier auf einander senkrechten Systeme von Parallelen, welche in gleichen, als Einheit geltenden Entfernungen von einander abstehen, mit Annahme von zweien dieser Parallelen als auf einander senkrechten Null-Axen, wird der Übergang von der einen Summe zur andern, welcher bei der hier angewandten Transformation der Indices Statt findet, durch die Verschiebung eines Rechtecks ausgedrückt, von welchen\Sic{217} zwei gegenüberstehende Ecken den beiden Combinationen resp. $(-k, -l)$ und $(k, l)$ entsprechen, und welches nach der Axe der $m$ um $\lambda$ und nach der Axe der $n$ hin gleichzeitig um $\nu$ Einheiten fortrückt. Diese beiden Lagen $\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\boldsymbol{D}$ und $\boldsymbol{A}'\boldsymbol{B}'\boldsymbol{C}'\boldsymbol{D}'$ des Rechtecks\footnote{S. Fig. 1., wo $\boldsymbol{A}\boldsymbol{D}$ der Axe der $m$, $\boldsymbol{A}\boldsymbol{B}$ derjenigen der $n$ parallel läuft und die Puncte $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$ resp. den Combinationen $(-k, -l)$, $(-k, l)$, $(k, l)$, $(k, -l)$, die Puncte $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$, $\boldsymbol{D}'$ den Combinationen $(-k + \lambda, -l + \nu)$, $(-k + \lambda, l + \nu)$, $(k + \lambda, l + \nu)$, $(k + \lambda, -l + \nu)$ entsprechen.} haben den Theil $\boldsymbol{E}\boldsymbol{B}\boldsymbol{F}\boldsymbol{D}'$ (Fig. 2.) gemeinschaftlich; man hat also von der Summe \Pg{35:177}der den Theilen $\boldsymbol{A'B'GE}$ und $\boldsymbol{BGCF}\Sic{218}$ entsprechenden Reihen die Summe der den Theilen $\boldsymbol{HFCD}$ und $\boldsymbol{AED'H}$ entsprechenden Reihen zu subtrahiren, um $\nabla$ zu finden. Wenn man also durch die Flächenräume zugleich die Reihen ausdrückt, deren Indices die in diesen Flächenräumen enthaltenen Combinationen durchlaufen, so kann man sehr bequem schreiben:
\[ \nabla = \boldsymbol{A'B'GE} + \boldsymbol{BGC'F} - \boldsymbol{HFCD} - \boldsymbol{AED'H}. \]
Wenn nun $k$ in infinitum wächst, so dehnen sich die beiden Rechtecke nach beiden Seiten immer mehr in die Breite $\boldsymbol{AD}$, $\boldsymbol{A'D'}$ aus, während ihre Höhe $\boldsymbol{AB}$, $\boldsymbol{A'B'}$ dieselbe bleibt; die durch die Stücke $\boldsymbol{A'B'GE}$ und $\boldsymbol{HFCD}$ zur Linken und zur Rechten dargestellten Theile von $\nabla$ nähern sich dabei über alle Grenzen der Null, wegen der Convergenz der vorgelegten Reihe nach $m$; die durch die Stücke $\boldsymbol{BGC'F}$ und $\boldsymbol{AED'H}$ oben und unten repräsentirten Theile verwandeln sich dagegen, indem sich die Stücke immer mehr nach rechts und links ausziehen, in unendliche Reihen, welche sich auf den Index $m$ von $m = -\infty$ bis $m = \infty$ beziehen\footnote{S. die Bemerkung am Schlusse dieser Abhandlung.}; der erste Theil geht nämlich offenbar in die Summe von $\nu$ Reihen ($\nu$ ist in der Figur positiv) über, deren jede die Form
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{\alpha m + \beta l + \xi} \]
hat, wo $\xi$ eine Anzahl $\nu$ constanter, um die Differenz $\beta$ unterschiedener Werthe bekommt; der zweite Theil verwandelt sich in $\nu$ ähnliche Reihen von der Form
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{\alpha m - \beta l + \xi}. \]
Um die Grenzen dieser Reihen für $l = \infty$ zu finden, kann man dieselben durch Exponentialfunctionen für ein endliches $l$ summiren und dann in diesen Functionen $l = \infty$ setzen; man kann auch diese Grenzen unmittelbar durch bestimmte Integrale ausdrücken, deren Werth sich leicht finden läßt. Es ist nach einer bekannten Formel, welche übrigens im folgenden Paragraphen abgeleitet wird:
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{\alpha m \pm \beta l + \xi} = \frac{\pi}{\alpha}\,\mathrm{cotang}\,\frac{\pm\beta l + \xi}{\alpha}\cdot\pi = \frac{\pi i}{\alpha}\cdot\frac{e^{\frac{\pm\beta l+\xi}{\alpha}\pdot\pi i} + e^{-\frac{\pm\beta l+\xi}{\alpha}\pdot\pi i}}{e^{\frac{\pm\beta l+\xi}{\alpha}\pdot\pi i} - e^{-\frac{\pm\beta l+\xi}{\alpha}\pdot\pi i}}. \]
Nun convergirt eine Exponentialfunction, wie $e^{u+vi}$, entweder gegen 0 oder gegen $\infty$, je nachdem $u$ gegen $-\infty$ oder gegen $\infty$ convergirt, während $v$ gar keinen Einfluß darauf hat. Von den vier Exponentialfunctionen
\[ e^{\frac{\beta l+\xi}{\alpha}\pdot\pi i}, \quad e^{\frac{-\beta l+\xi}{\alpha}\pdot\pi i}, \quad e^{\frac{-\beta l-\xi}{\alpha}\pdot\pi i}, \quad e^{\frac{\beta l-\xi}{u}\pdot\pi i}\Sic{219}, \]
\Pg{35:178}in welchen das Zeichen des reellen Theils des Exponenten für wachsende $l$ offenbar durch das Zeichen des Coëfficienten von $i$ in dem Quotienten $\frac{\beta}{\alpha}$ bestimmt wird, convergiren demnach entweder die erste und vierte, oder die zweite und dritte gegen Null, je nachdem der Coëfficient von $i$ in $\frac{\beta}{\alpha}$ positiv oder negativ ist. Da sich hiernach die beiden Exponentialfunctionen, deren Summe im Zähler und deren Differenz im Nenner des obigen Ausdrucks für die Cotangente steht, bald auf die erste, bald auf die zweite von beiden allein reduciren, indem die andere für $l = \infty$ verschwindet, so erhält man als Grenze bald $\frac{\pi i}{\alpha}$, bald $-\frac{\pi i}{\alpha}$, und zwar
\begin{align*}
\underset{l=\infty}{\mathrm{Lim}} \EISsum \frac{1}{\alpha m + \beta l + \xi} &= \frac{-\pi i}{\alpha} \quad \mathrm{oder} \quad = \frac{\pi i}{\alpha} \quad \mathrm{und} \\
\underset{l=\infty}{\mathrm{Lim}} \EISsum \frac{1}{\alpha m - \beta l + \xi} &= \frac{\pi i}{\alpha} \quad \mathrm{oder} \quad = \frac{-\pi i}{\alpha},
\end{align*}
je nachdem der Coëfficient von $i$ in $\frac{\beta}{\alpha}$ positiv oder negativ ist; setzt man je nach diesen beiden Fällen $\delta = -1$ oder $= +1$, so hat man in allen Fällen
\[ \underset{l=\infty}{\mathrm{Lim}} \EISsum \frac{1}{\alpha m \pm \beta l + \xi} = \pm \frac{\delta \pi i}{\alpha}, \]
und dann ist $\delta = +1$ oder $= -1$, je nachdem der Coëfficient von $i$ in $\frac{\alpha}{\beta}$ positiv oder negativ ist, denn der Coëfficient von $i$ in $\frac{\alpha}{\beta}$ hat stets das entgegengesetzte Zeichen von dem in $\frac{\beta}{\alpha}$. Durch bestimmte Integrale erhält man dasselbe Resultat, wenn man das allgemeine Glied der Reihen unter der Form
\[ \frac{1}{l} \cdot \frac{1}{\alpha \frac{m}{l} \pm \beta + \frac{\xi}{l}} \]
schreibt; man sieht dann leicht, daß die Reihe
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{l} \cdot \frac{1}{\alpha \frac{m}{l} \pm \beta + \frac{\xi}{l}} \]
mit wachsenden $l$ gegen das bestimmte Integral
\[ \int_{-\infty}^{\infty} \frac{\partial x}{\alpha x \pm \beta} \]
convergirt, welches, durch die bekannten Methoden behandelt, den Werth $\pm \frac{\pi i}{\alpha}$ oder \Pg{35:179}$\mp\frac{\pi i}{\alpha}$ liefert, je nachdem der Coëfficient von $i$ in $\frac{\alpha}{\beta}$ positiv oder negativ ist. Da nun alle die $\nu$ Reihen, welche addirt werden sollten, dieselbe Grenze $\frac{\delta\pi i}{\alpha}$ haben, und da auch die andern $\nu$ Reihen, welche subtrahirt werden sollten, ebenfalls alle dieselbe und der vorigen entgegengesetzte Größe $-\frac{\delta\pi i}{\alpha}$ zur Grenze haben, so wird die Summe der $\nu$ Reihen weniger der Summe der $\nu$ andern Reihen, für $l = \infty$, $= \delta\frac{2\nu\pi i}{\alpha}$. Dies ist also der Werth von $\nabla$, nämlich
\[ \nabla\EISsum\frac{1}{\alpha m+\beta n+\gamma} = \delta\frac{2\nu\pi i}{\alpha} = \pm\frac{2\nu\pi i}{\alpha} = a - b\gamma, \]
und obwohl dieses Resultat nur für ein positives $\nu$ bewiesen zu sein scheint, so überzeugt man sich doch leicht, daß jede Lage der beiden Rechtecke $\boldsymbol{ABCD}$ und $\boldsymbol{A'B'C'D'}$ zu einander zu demselben Resultate führen muß und daß obige Gleichung für jeden ganzen Werth von $\nu$, so wie auch für jeden ganzen Werth von $\lambda$ gilt. Da der gefundene Ausdruck $\pm\frac{2\nu\pi i}{\alpha}$ von $\gamma$ unabhängig ist, so folgt daraus $a = \pm\frac{2\nu\pi i}{\alpha}$ und $b = 0$, und aus $b = 0$ folgt
\[ \nabla\EISsum\frac{1}{(\alpha m+\beta n+\gamma)^2} = 0. \]
Letztere Reihe, als Function von $\gamma$ betrachtet, ist daher ebenfalls eine \emph{doppelt periodische Function,} ebenso wie diejenigen oben betrachteten Reihen, welche von der Anordnung der Glieder unabhängig waren. Dieses Resultat lehrt aber nur, daß diese specielle Art von Transformation, welche dem Übergange von $\gamma$ zu $\gamma' = \gamma+\lambda\alpha+\nu\beta$ entspricht, die Summe der Reihe nicht modificirt, während immer noch eine andere Art von Transformation die Summe nichts desto weniger ändern kann und ändern muß. Die Function $\EISsum\frac{1}{\alpha m+\beta n+\gamma}$ ändert sich nicht, wenn $\gamma$ bloß um $\lambda\alpha$ wächst, also $\nu = 0$ ist; sie ist daher immer noch einfach periodisch und hat den Modul $\alpha$; diese Function wächst dagegen um $\delta\frac{2\nu\pi i}{\alpha}$, wenn $\gamma$ um $\nu\beta$ wächst; man kann daher $\beta$, und allgemein $\lambda\alpha+\nu\beta$, wenn $\nu$ von Null verschieden ist, für diese Function als Modul einer \emph{uneigentlichen Periodicität} ansehen, oder kürzer als \emph{uneigentlichen Modul der Periodicität}. Da endlich die ganze Reihe (1.) in §.~1. bei dieser Transformation den Zuwachs
\[ -(a-b\gamma)x-\tfrac{1}{2}bx^2 = -\delta\frac{2\nu\pi i}{\alpha}x \]
\Pg{35:180}erlangt, so tritt zu dem Producte $\EISprod\left(1-\frac{x}{u}\right)$, wenn es als Grenze des folgenden
\[ \EISprod_{n=-l}^{n=l}\;\EISprod_{m=-k}^{m=k}\left(1-\frac{x}{\alpha m+\beta n+\gamma}\right), \quad k=\infty, \quad l=\infty \]
betrachtet wird, die Exponentialgröße $e^{-\delta\frac{2\nu\pi i}{\alpha}x}$ bei der Transformation als Factor hinzu\footnote{Die in §.~1. durch die Bedingung $\boldsymbol{M}(u) > \boldsymbol{M}(x)$ abgetrennten Factoren haben natürlich auf die durch Transformation der Indices entstehende Modification keinen Einfluß; und da sie ohnedies bei beiden Arrangements dieselben sind, so können sie nachher bei beiden wiederum willkürlich hinzugefügt werden; es erleiden daher die in §.~1. durch $\varPi$ und durch $\varPi'$ bezeichneten unendlichen Producte beide genau dieselbe Modification.}, und wenn man das unendliche Doppelproduct als Function $\psi(\gamma)$ von $\gamma$ betrachtet, so ist
\[ \psi(\gamma+\lambda\alpha+\nu\beta) = e^{-\delta\frac{2\nu\pi i}{\alpha}x}\,\psi(\gamma) = e^{\pm\frac{2\nu\pi i}{\alpha}x}\,\psi(\gamma), \]
wo im Exponenten das obere oder untere Zeichen gilt, je nachdem der Coëfficient von $i$ in $\frac{\beta}{\alpha}$ $\left(\text{resp. }\frac{\alpha}{\beta}\right)$ positiv (negativ) oder negativ (positiv) ist. Das unendliche Doppelproduct, in obigem Sinne verstanden, ist demnach in Bezug auf den Modul $\alpha$ eine eigentlich periodische, in Bezug auf den Modul $\beta$ eine uneigentlich periodische Function von $\gamma$.

Ich gehe jetzt zu der Anwendung der zweiten der beiden oben hervorgehobenen Transformationsarten der Indices über.

Auch bei dieser zweiten Art von Transformation, bei welcher vier ganze Zahlen $\lambda$, $\mu$, $\nu$, $\varrho$ der Bedingung $\lambda\varrho-\mu\nu=\varepsilon=\pm1$ genügend angenommen und
\[ m=\lambda m'+\mu n', \qquad n=\nu m'+\varrho n' \]
gesetzt werden, verwandelt sich $u=\alpha m+\beta n+\gamma$ in einen analogen Ausdruck in Bezug auf die neuen Indices; nur bleibt $\gamma$ unverändert, wogegen an die Stelle von $\alpha$ und $\beta$ andere Werthe treten, während bei der vorhergehenden Art von Transformation umgekehrt $\alpha$ und $\beta$ ungeändert blieben und $\gamma$ in $\gamma'$ überging. Man erhält
\begin{align*}
\alpha m+\beta n+\gamma &= \alpha(\lambda m'+\mu n')+\beta(\nu m'+\varrho n')+\gamma \\
&= (\lambda\alpha+\nu\beta)m'+(\mu\alpha+\varrho\beta)n'+\gamma.
\end{align*}
Wenn man daher
\[ \alpha'=\lambda\alpha+\nu\beta, \qquad \beta'=\mu\alpha+\varrho\beta \]
setzt, so geht
\[ \alpha m+\beta n+\gamma \quad \text{in} \quad \alpha'm'+\beta'n'+\gamma \quad \text{über.} \]
\Pg{35:181}Man schließt hieraus zunächst, daß diejenigen Summen von der Form
\[ \EISsum f(\alpha m + \beta n + \gamma), \]
welche von der Anordnung der Glieder unabhängig sind, unverändert bleiben, wenn man $\alpha'$ und $\beta'$, welche durch obige Formeln gegeben sind, an die Stelle von $\alpha$ resp. $\beta$ setzt: eine sehr wichtige und interessante Eigenschaft, welche diese Functionen mit der schon erwiesenen der doppelten Periodicität in Bezug auf $\gamma$ verbinden. Um die Modificationen zu finden, welche die beiden von der Anordnung der Glieder abhängigen Summen bei dieser Transformation erleiden, könnte man ein demjenigen bei der ersten Art von Transformation analoges Verfahren anwenden; aber man würde zu sehr mühsamen und complicirten Betrachtungen geführt werden; es lassen sich auf kürzerem Wege diese Modificationen aus den schon gefundenen Resultaten wie folgt ableiten. Man setze
\[ \EISsum \frac{1}{\alpha m + \beta n + \gamma} = \varphi(\gamma) \quad \mathrm{und} \quad \EISsum \frac{1}{\alpha' m + \beta' n + \gamma} = \varphi'(\gamma), \]
wo in den Summen erst $m$ und dann $n$ die Werthe $0, \pm 1, \pm 2, \EISdots{4}$ durchläuft. Nach dem oben Gefundenen genügt die Function $\varphi(\gamma)$ der Relation
\[ \varphi(\gamma + g\alpha + h\beta) = \varphi(\gamma) + \delta \frac{2h\pi i}{\alpha} \]
wenn $g$ und $h$ irgend zwei ganze Zahlen sind; es muß daher auch $\varphi'(\gamma)$ der analogen Relation
\[ \varphi'(\gamma + g\alpha' + h\beta') = \varphi'(\gamma) + \delta' \frac{2h\pi i}{\alpha'} \]
genügen, wo $\delta'$ durch das Zeichen des Coëfficienten von $i$ in $\frac{\alpha'}{\beta'}$ bestimmt wird; denn die beiden Functionen $\varphi'(\gamma)$ und $\varphi(\gamma)$ haben dieselbe Art und unterscheiden sich nur durch die Werthe ihrer Moduln der Periodicität. Aus den Gleichungen $\alpha' = \lambda\alpha + \nu\beta$, $\beta' = \mu\alpha + \varrho\beta$, welche, wegen $\lambda\varrho - \mu\nu = \pm 1$, durch Auflösung zu den folgenden für den Rückweg von $\alpha'$, $\beta'$ zu $\alpha$, $\beta$ führen, sind\Sic{220}: $\alpha = \varepsilon\varrho\alpha' - \varepsilon\nu\beta'$, $\beta = -\varepsilon\mu\alpha' + \varepsilon\lambda\beta'$, ersieht man, daß jeder Ausdruck von der Form $g\alpha' + h\beta'$, wo $g$ und $h$ ganze Zahlen sind, zugleich von der Form $g\alpha + h\beta$ ist, und umgekehrt; man zieht in der That aus jenen Gleichungen:
\begin{align*}
g\alpha' + h\beta' &= (\lambda g + \mu h)\alpha + (\nu g + \varrho h)\beta, \\
g\alpha + h\beta &= (\varepsilon\varrho g - \varepsilon\mu h)\alpha' + (-\varepsilon\nu g + \varepsilon\lambda h)\beta'.
\end{align*}
Mit Hülfe dieser Übertragung läßt sich irgend eine der beiden obigen Relationen für die Functionen $\varphi$ und $\varphi'$ so umformen, daß der Zuwachs von $\gamma$ auf der linken Seite in ihr derselbe wird, wie der Zuwachs von $\gamma$ in der andern \Pg{35:182}Relation. Man erreicht diesen Zweck, indem man entweder in der ersten Relation (für $\varphi$) die neuen ganzen Zahlen $\lambda g + \mu h$, und $\nu g + \varrho h$ an die Stelle von $g$ resp. $h$ schreibt, oder, indem man in der zweiten (für $\varphi'$) die neuen ganzen Zahlen $\varepsilon\varrho g - \varepsilon\mu h$ und $-\varepsilon\nu g + \varepsilon\lambda h$ statt $g$ und $h$ nimmt. Im ersten Falle erhält man die beiden Relationen
\begin{gather*}
\varphi(\gamma + g\alpha' + h\beta') = \varphi(\gamma) + \delta\frac{2(\nu g + \varrho h)\pi i}{\alpha}, \\
\varphi'(\gamma + g\alpha' + h\beta') = \varphi'(\gamma) + \delta'\frac{2h\pi i}{\alpha'},
\end{gather*}
im zweiten Falle die beiden folgenden:
\begin{gather*}
\varphi(\gamma + g\alpha + h\beta) = \varphi(\gamma) + \delta\frac{2h\pi i}{\alpha}, \\
\varphi'(\gamma + g\alpha + h\beta) = \varphi'(\gamma) + \delta'\frac{2(-\varepsilon\nu g + \varepsilon\lambda h)\pi i}{\alpha'}.
\end{gather*}
Bemerkt man nun, daß die Differenz $\varphi'(\gamma) - \varphi(\gamma)$, welche der Werth von $\nabla\EISsum\frac{1}{\alpha m + \beta n + \gamma}$ ist, nach dem früher Bewiesenen von der Form $a - b\gamma$ sein muß, so erhält man durch Subtraction der beiden Relationen in jedem der eben geschriebenen beiden Systeme:
\begin{align*}
a - b(\gamma + g\alpha' + h\beta') &= a - b\gamma + \delta'\frac{2h\pi i}{\alpha'} - \delta\frac{2(\nu g + \varrho h)\pi i}{\alpha} \quad \mathrm{und} \\
a - b(\gamma + g\alpha + h\beta) &= a - b\gamma + \delta'\frac{2(-\varepsilon\nu g + \varepsilon\lambda h)\pi i}{\alpha'} - \delta\frac{2h\pi i}{\alpha};
\end{align*}
folglich zwei Gleichungen zur Bestimmung von $b$, nämlich:
\begin{align*}
b(g\alpha' + h\beta') &= \delta\frac{2(\nu g + \varrho h)\pi i}{\alpha} - \delta'\frac{2h\pi i}{\alpha'}, \\
b(g\alpha + h\beta) &= \delta\frac{2h\pi i}{\alpha} - \delta'\frac{2(-\varepsilon\nu g + \varepsilon\lambda h)\pi i}{\alpha'};
\end{align*}
welche wegen der Unbestimmtheit der ganzen Zahlen $g$ und $h$, deren jede man der Null gleich setzen kann, in die vier folgenden zerfallen:
\begin{align*}
b\alpha' &= \delta\frac{2\nu\pi i}{\alpha}, & b\beta' &= \delta\frac{2\varrho\pi i}{\alpha} - \delta'\frac{2\pi i}{\alpha'}, \\
b\alpha &= \varepsilon\delta'\frac{2\nu\pi i}{\alpha'}, & b\beta &= \delta\frac{2\pi i}{\alpha} - \varepsilon\delta'\frac{2\lambda\pi i}{\alpha'}.
\end{align*}
Diese vier Gleichungen geben die Constante $b$ in vier verschiedenen Formen ausgedrückt, welche sich übrigens leicht auf einander reduciren lassen. Die erste und vierte\Sic{221} Gleichung lehren noch, daß immer
\[
\delta' = \varepsilon\delta
\]
\Pg{35:183}ist, d. h., daß der Coëfficient von $i$ in $\frac{\alpha'}{\beta'}$ dasselbe, oder das entgegengesetzte Zeichen mit dem Coëfficienten von $i$ in $\frac{\alpha}{\beta}$ hat, je nachdem $\varepsilon = +1$, oder $\varepsilon = -1$ ist; und in der That, wenn man die den complexen Werthen $\alpha, \beta, \alpha', \beta'$ conjugirten complexen Werthe durch $\alpha_1$, $\beta_1$, $\alpha'_1$, $\beta'_1$ bezeichnet, so hat der Coëfficient von $i$ in $\frac{\alpha}{\beta}$, nämlich $\frac{1}{2i}\left(\frac{\alpha}{\beta} - \frac{\alpha_1}{\beta_1}\right)$, dasselbe Zeichen mit der Determinante $\frac{\alpha\beta_1 - \beta\alpha_1}{2i}$ und der in $\frac{\alpha'}{\beta'}$, nämlich $\frac{1}{2i}\left(\frac{\alpha'}{\beta'} - \frac{\alpha'_1}{\beta'_1}\right)$, hat dasselbe Zeichen mit der Determinante $\frac{\alpha'\beta'_1 - \beta'\alpha'_1}{2i}$. Nun finden, da $\lambda, \mu, \nu, \varrho$ reell sind, zwischen den conjugirten Werthen dieselben Gleichungen Statt, wie zwischen $\alpha', \beta'$ und $\alpha, \beta$: mithin ist das System $\begin{pmatrix} \alpha', & \beta' \\ \alpha'_1, & \beta'_1 \end{pmatrix}$ aus den beiden folgenden zusammengesetzt:
\[ \begin{pmatrix} \alpha', & \beta' \\ \alpha'_1, & \beta'_1 \end{pmatrix} = \begin{pmatrix} \alpha, & \beta \\ \alpha_1, & \beta_1 \end{pmatrix} \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}, \]
und deshalb findet zwischen den Determinanten dieser Systeme die Relation $\alpha'\beta'_1 - \beta'\alpha'_1 = (\alpha\beta_1 - \beta\alpha_1)(\lambda\varrho - \mu\nu)$ Statt; folglich u. s. w. Der einfachste Ausdruck für $b$ ist offenbar der aus der ersten der vier Gleichungen hervorgehende
\[ b = \delta\frac{2\nu\pi i}{\alpha\alpha'}. \]
Die Constante $a$ entschlüpft den obigen Rechnungen, aber man überzeugt sich leicht, daß sie den Werth Null hat; denn es ist
\[ a = \nabla\EISsum\frac{1}{\alpha m + \beta n} = \EISsum\frac{1}{\alpha' m + \beta' n} - \EISsum\frac{1}{\alpha m + \beta n}, \]
und diese Summen, deren Differenz den Werth von $a$ giebt, verschwinden offenbar beide bei der Reihenfolge, in welcher wir in ihnen die Glieder geordnet annehmen. Wir finden hiernach
\[ \nabla\EISsum\frac{1}{\alpha m + \beta n + \gamma} = -\delta\frac{2\nu\pi i}{\alpha\alpha'}\gamma, \qquad \nabla\EISsum\frac{1}{(\alpha m + \beta n + \gamma)^2} = \delta\frac{2\nu\pi i}{\alpha\alpha'}. \]
Der Zuwachs der Reihe (1.) ist
\[ -(a - b\gamma)x - \frac{1}{2}bx^2 = \delta\frac{2\nu\pi i}{\alpha\alpha'}(\gamma x - \frac{1}{2}x^2), \]
\Pg{35:184}und das unendliche Doppelproduct erlangt den Exponentialfactor
\[ e^{\delta\frac{2\nu\pi i}{\alpha\alpha'}(\gamma x - \frac{1}{2}x^2)}. \]
Bei der bloßen Vertauschung der Indices, für welche $\lambda = \varrho = 0$, $\mu = \nu = 1$ ist, wird dieser hinzutretende Exponentialfactor:
\[ = e^{\delta\frac{2\pi i}{\alpha\beta}(\gamma x - \frac{1}{2}x^2)}. \]
Hiernach kann man das Verhältniß angeben, in welchem die einfachen unendlichen Producte stehen, welche in der Notiz S. 285 des 27. Bandes dieses Journals aus dem unendlichen Doppelproduct dadurch abgeleitet sind, daß man abwechselnd die Multiplication zuerst nach dem einen und dann nach dem andern Index ausgeführt hat. In jener Notiz vom Februar 1844, welche nur als eine flüchtige Andeutung zu betrachten ist\footnote{In der That wurde jene Notiz während des Drucks anderer Abhandlungen zum Manuscripte hinzugefügt.}, habe ich nur die speciellen Fälle des unendlichen Doppelproducts
\[ \EISprod\left(1 - \frac{x}{\alpha m + \beta n + \gamma}\right) \]
betrachtet, welche den Werthen $\gamma = 0$, $\gamma = \frac{\alpha}{2}$, $\frac{\beta}{2}$ und $\frac{\alpha + \beta}{2}$ entsprechen (mit Übertragung der dort angenommenen Buchstaben auf die hier gewählten); auch habe ich dort auf die Modificationen keine Rücksicht genommen, welche durch die Vertauschung der Multiplicationen entstehen, und welche Modificationen hier ausführlich und von einem viel allgemeineren Gesichtspuncte aus erörtert worden sind; die gegenwärtige Abhandlung kann daher zum Theil als eine Ergänzung und weitere Ausführung der frühern, eben erwähnten angesehen werden; und in der That sollen im folgenden Paragraphen allgemein die Relationen zwischen einfachen unendlichen Producten betrachtet werden, welche sich aus dem unendlichen Doppelproduct ergeben: nicht allein dadurch, daß man die Ordnung der beiden Multiplicationen vertauscht, sondern überhaupt dadurch, daß man auf die Indices irgend eine Transformation von der Form
\[ \begin{array}{l} m = \lambda m' + \mu n' \\ n = \nu n'\Sic{222} + \varrho n', \end{array} \qquad \lambda\varrho - \mu\nu = \pm 1 \]
anwendet, wovon die Umkehrung der Ordnung der Multiplicationen, wie schon bemerkt, nur ein specieller Fall ist.

\begin{center}
(Die Fortsetzung folgt im nächsten Heft.)
\end{center}

\EISrule

\par\Needspace{5\baselineskip}%
\Pg{35:185}%
\Keep\Sec{11. Beiträge zur Theorie der elliptischen Functionen. (Von Herrn Dr. phil. G. \emph{Eisenstein}, Privatdocent zu Berlin.)}{11. Beiträge zur Theorie der elliptischen Functionen. (Von Herrn Dr. phil. G. Eisenstein, Privatdocent zu Berlin.)}

\EISrule

\Sec{VI. Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind, und der mit ihnen zusammenhangenden Doppelreihen. (Fortsetzung der letzten Abhandlung im vorigen Heft.)}{VI. Genaue Untersuchung der unendlichen Doppelproducte, aus welchen die elliptischen Functionen als Quotienten zusammengesetzt sind, und der mit ihnen zusammenhangenden Doppelreihen. (Fortsetzung der letzten Abhandlung im vorigen Heft.)}

\EISrule

Es bietet sich bei Gelegenheit dieser Art von Transformationen der Indices ein Fall dar, welcher ein ganz besonderes Interesse für sich in Anspruch nimmt; es ist derjenige, wenn die ursprünglichen Moduln der Periodicität $\alpha$ und $\beta$ mit den transformirten $\alpha'$ und $\beta'$ in der Proportion
\[ \alpha:\beta = \alpha':\beta' \]
stehen; in welchem Falle man sagen kann, daß der Quotient der beiden Moduln $\frac{\alpha}{\beta}$, welcher bei den hier vorkommenden Functionen eine Hauptrolle spielt, durch die Transformation ungeändert bleibt. In diesem Falle wird
\begin{align*}
\alpha' m' + \beta' n' &= \frac{\alpha'}{\alpha}\left(\alpha m' + \frac{\beta'\alpha}{\alpha'}n'\right) = \frac{\alpha'}{\alpha}(\alpha m' + \beta n'),\\
\alpha' m' + \beta' n' + \gamma &= \frac{\alpha'}{\alpha}\left(\alpha m' + \beta n' + \frac{\alpha}{\alpha'}\gamma\right),\\
\EISsum\frac{1}{(\alpha' m' + \beta' n' + \gamma)^g} &= \left(\frac{\alpha}{\alpha'}\right)^g \EISsum\frac{1}{\Big((\alpha m' + \beta n' + \frac{\alpha}{\alpha'}\gamma\Big)^g};
\end{align*}
die transformirten Summen gehen also wieder in die ursprünglichen über, nur tritt $\frac{\alpha}{\alpha'}\gamma$ an die Stelle von $\gamma$. Wenn man daher für den Augenblick
\[ \EISsum\frac{1}{(\alpha m + \beta n + \gamma)^g} = \varphi(\gamma) \]
schreibt, so findet entweder geradezu die Gleichung
\[ \varphi(\gamma) = \left(\frac{\alpha}{\alpha'}\right)^g \varphi\left(\frac{\alpha}{\alpha'}\gamma\right), \qquad \varphi\left(\frac{\alpha}{\alpha'}\gamma\right) = \left(\frac{\alpha'}{\alpha}\right)^g \varphi(\gamma) \]
Statt, wenn der Exponent $g > 2$ ist, oder diese Gleichung wird richtig, wenn man auf der einen Seite eine gewisse ganze Function ersten Grades von $\gamma$ hinzufügt. Es läßt sich also $\varphi\left(\frac{\alpha}{\alpha'}\gamma\right)$ stets auf sehr einfache Weise in $\varphi(\gamma)$ \Pg{35:186}ausdrücken; dies heißt aber in der Sprache dieser Theorie: „\emph{Die hier vorkommenden Functionen von $\gamma$ besitzen ein Multiplicationstheorem für den Multiplicator $\frac{\alpha}{\alpha'}$ oder lassen sich mit $\frac{\alpha}{\alpha'}$ multipliciren.}” Die Bedingungen dieses Falles sind durch die Gleichungen
\begin{align*}
\beta &= \omega\alpha, & \beta' &= \omega\alpha',\\
\alpha' &= \varpi\alpha, & \beta' &= \varpi\beta
\end{align*}
ausgesprochen. Führt man vermittels dieser Gleichungen die Buchstaben $\omega$ und $\varpi$, welche die gleichen Verhältnisse der Moduln anzeigen, in die Formeln
\begin{align*}
\alpha' &= \lambda\alpha + \nu\beta,\\
\beta' &= \mu\alpha + \varrho\beta
\end{align*}
ein, indem man die erste dieser Formeln durch $\alpha$, die zweite durch $\beta$ dividirt, so erhält man die Gleichungen
\begin{align*}
\varpi &= \lambda + \nu\omega,\\
\varpi &= \mu\cdot\frac{1}{\omega} + \varrho
\end{align*}
zur Bestimmung von $\omega$ und $\varpi$; hieraus läßt sich $\varpi$ unmittelbar eliminiren und man erhält $\lambda + \nu\omega = \frac{\mu}{\omega} + \varrho$, also die quadratische Gleichung
\[\nu\omega^2 + (\lambda - \varrho)\omega - \mu = 0\]
für $\omega$. Um $\omega$ aus obigen Gleichungen zu eliminiren, schreibe man sie wie folgt: $\varpi - \lambda = \nu\omega$, $\varpi - \varrho = \frac{\mu}{\omega}$ und multiplicire diese beiden mit einander; dies giebt $(\varpi - \lambda)(\varpi - \varrho) = \mu\nu$, folglich für $\varpi$ die quadratische Gleichung:
\[\varpi^2 - (\lambda + \varrho)\varpi + \lambda\varrho - \mu\nu = 0;\]
die ursprünglichen Gleichungen für $\omega$ und $\varpi$ haben übrigens eine sehr ähnliche Form mit denen, welche in der Theorie der Planetenstörungen vorkommen. Da nach den ersten Principien $\omega = \frac{\beta}{\alpha}$ imaginär, d. h. wesentlich \emph{nicht reell} sein muß, so kann die Determinante der quadratischen Gleichung für $\omega$, nämlich der Ausdruck
\[(\lambda - \varrho)^2 + 4\mu\nu = \varDelta\]
nur negativ sein. Diesem Ausdrucke gebe man die Form
\[\varDelta = (\lambda + \varrho)^2 - 4\lambda\varrho + 4\mu\nu = (\lambda + \varrho)^2 - 4\varepsilon;\]
man sieht dann sogleich, daß derselbe gleichzeitig die Determinate\Sic{223} der andern quadratischen Gleichung
\[\varpi^2 - (\lambda + \varrho)\varpi + \varepsilon = 0\]
ist; $\omega$ und $\varpi$ enthalten daher eine und dieselbe Irrationalität $\sqrt{\varDelta}$ und man hat
\[\omega = \frac{\varrho - \lambda \pm \sqrt{\varDelta}}{2\nu}, \qquad \varpi = \frac{\varrho + \lambda \pm \sqrt{\varDelta}}{2},\]
\Pg{35:187}wo die Zeichen $\pm$ wegen der Gleichung $\varpi = \lambda + \nu\omega$ correspondiren. Da nun $\varDelta$ negativ sein muß, so bleibt zunächst der Fall $\varepsilon = -1$ ausgeschlossen, für welchen sich $\varDelta$ als Summe von zwei Quadraten $(\lambda + \varrho)^2 + 4$ darstellt, und für $\varepsilon = +1$ muß
\[ (\lambda + \varrho)^2 < 4 \]
sein, daher kann nur $\lambda + \varrho = 0$ oder $= \pm 1$ sein, und dann ist $\varDelta = -4$ oder $= -3$; es können also einzig und allein nur folgende drei Combinationen den Bedingungen dieses Falles Genüge leisten:
\begin{align*}
\lambda + \varrho &= 0, & \varDelta &= -4, & \varpi &= \frac{\pm\sqrt{-4}}{2} = \pm i,\\
\lambda + \varrho &= 1, & \varDelta &= -3, & \varpi &= \frac{1 \pm \sqrt{-3}}{2},\\
\lambda + \varrho &= -1, & \varDelta &= -3, & \varpi &= \frac{-1 \pm \sqrt{-3}}{2};
\end{align*}
also $\varpi$ kann nur sechs Werthe haben, welche zugleich sämmtlich Wurzeln der Einheit sind; nämlich wenn $r$ eine imaginäre dritte Wurzel der Einheit bezeichnet, so sind die sechs Werthe von $\varpi$:
\[ \pm i, \quad \pm r \quad \mathrm{und} \quad \pm r^2; \]
d. h. alle \emph{imaginären vierten und sechsten Wurzeln der Einheit}, d. h. alle imaginären $n$ten Wurzeln der Einheit, wenn $n$ eine ganze Zahl ist, für welche die Anzahl der Zahlen, welche kleiner als $n$ und zu $n$ relative Primzahlen sind, \emph{zwei} beträgt. Ferner ist $\omega$ in $\varpi$ in allen Fällen durch die Gleichung
\[ \omega = \frac{-\lambda + \varpi}{\nu} \]
bestimmt, wo für $\lambda$ und $\nu$ irgend zwei ganze Zahlen ohne gemeinschaftlichen Theiler genommen werden können, zu welchen sich zwei andere ganze Zahlen $\mu$ und $\varrho$ den Bedingungen $\lambda\varrho - \mu\nu = 1$ und $\lambda + \varrho = 0, \pm 1$ gemäß aufstellen lassen. Für $\varpi = \pm i$ ist $\varrho = -\lambda$, also $-\lambda^2 - \mu\nu = 1$, $-\mu = \frac{\lambda^2 + 1}{\nu}$, folglich $\lambda^2 \equiv -1 \;(\mathrm{mod.}\,\nu)$; es muß also $-1$ zu $\nu$ quadratischer Rest sein, folglich darf $\nu$ oder $\frac{1}{2}\nu$ nur Primfactoren von der Form $4n + 1$ enthalten, aber $\nu$ darf weder durch 4, noch durch Primzahlen der Form $4n + 3$ theilbar sein. Um alle Werthe von $\lambda, \mu, \nu, \varrho$ zu erhalten, verfährt man am besten, wenn man $\lambda$ ganz beliebig annimmt, die Form $\lambda^2 + 1$ auf irgend eine Art in das Product zweier ganzen reellen Zahlen zerlegt, deren eine man $-\mu$, die andere $\nu$ nennt, und dann $\varrho = -\lambda$ setzt; es giebt also jedesmal unendlich viele verschiedene Werthe von $\omega$ von der Form $\frac{-\lambda \pm i}{\nu}$, welche den beiden Werthen \Pg{35:188}$\varpi = \pm i$, wo die Zeichen einander entsprechen, zugehören. Wenn übrigens $\frac{-\lambda \pm i}{\nu}$ in der Reihe der Werthe von $\omega$ vorkommt, so kommt auch $\frac{\lambda \pm i}{-\nu} = \frac{-\lambda \mp i}{\nu}$ vor; denn wenn das System $\lambda$, $\mu$, $\nu$, $\varrho$ den Bedingungen $\lambda^2 + 1 = -\mu\nu$, $\lambda + \varrho = 0$ genügt, so genügt auch das System $-\lambda$, $-\mu$, $-\nu$, $-\varrho$ offenbar denselben Bedingungen: es stimmen daher die beiden Reihen von Werthen von $\omega$, deren eine $\varpi = +i$, die andere $\varpi = -i$ entspricht, vollkommen mit einander überein; nur gehören die in beiden Reihen übereinstimmenden Werthe von $\omega$ zu verchiedenen\Sic{224} und zwar zu entgegengesetzten Systemen der vier ganzen Zahlen $\lambda$, $\mu$, $\nu$, $\varrho$. Eine bemerkenswerthe Eigenschaft der den beiden Werthen $\varpi = \pm i$ gemeinschaftlichen Reihe von Werthen von $\omega$ besteht darin, daß immer je zwei Glieder der Reihe gefunden werden können, deren Product $= +1$ ist; wenn nämlich $\frac{-\lambda + i}{\nu}$ vorkommt, so kommt auch $\frac{-\lambda - i}{-\mu}$ vor, deren Product $= \frac{\lambda^2 + 1}{-\mu\nu} = 1$ ist; denn die obigen Bedingungen bleiben erfüllt, wenn man $-\mu$ an die Stelle von $\nu$ und zugleich $-\nu$ an die Stelle von $\mu$ setzt. Die einfachsten Werthe von $\omega$ sind übrigens $\omega = \pm i$.

Für $\varpi = \pm r$, $\pm r^2$ wird man durch die Gleichung $\lambda\varrho - \mu\nu = 1$ stets zu der Auflösung einer Gleichung von der Form
\[ t^2 + t + 1 = uv \]
in ganzen Zahlen geführt, d. h. zu der Zerfällung eines quadratischen Ausdrucks mit der Determinante $-3$ oder eines Products zweier conjugirten ganzen complexen Zahlen aus dritten Wurzeln der Einheit, wie $(t - r)(t - r^2)$, in das Product zweier reellen ganzen Factoren; denn für $\varpi = r$ und $\varpi = r^2$ wird $\varrho = -\lambda - 1$, also $\lambda(-\lambda - 1) - \mu\nu = 1 = -\lambda^2 - \lambda - \mu\nu$, d. h.
\[ \lambda^2 + \lambda + 1 = -\mu\nu, \]
und für $\varpi = -r$ und $\varpi = -r^2$ wird $\varrho = -\lambda + 1$, also $\lambda(-\lambda + 1) - \mu\nu = 1 = -\lambda^2 + \lambda - \mu\nu$, d. h.
\[ \lambda^2 - \lambda + 1 = -\mu\nu. \]
Berücksichtigt man die Gleichung $1 + r + r^2 = 0$, so sieht man, daß für diese vier Fälle die Werthe von $\omega$ immer auf die Form
\[ \omega = \frac{t - r}{u} \]
gebracht werden können; denn für $\varpi = r$ hat man $\omega = \frac{-\lambda + r}{\nu} = \frac{\lambda - r}{-\nu}$, für $\varpi = r^2$ wird $\omega = \frac{-\lambda + r^2}{\nu} = \frac{-\lambda - 1 - r}{\nu}$, für $\varpi = -r$ wird $\omega = \frac{-\lambda - r}{\nu}$, \Pg{35:189}endlich für $\varpi = -r^2$ hat man $\omega = \frac{-\lambda - r^2}{\nu} = \frac{\lambda - 1 - r}{-\nu}$. Umgekehrt, wenn man auf irgend eine Art die ganzen Zahlen $t$ und $u$ der Gleichung $t^2 + t + 1 = uv$ genügend bestimmt und den Ausdruck $\omega = \frac{t - r}{u}$ an die Spitze stellt, so kann man, während dieser Werth von $\omega$ unverändert bleibt, zu jedem der vier Werthe von $\varpi$ ein zugehöriges System $\lambda$, $\mu$, $\nu$, $\varrho$ in $t$, $u$ und $v$ bestimmen; in der That braucht man für die vier Werthe von $\varpi$ nur folgende Tafel aufzustellen:
\begin{align*}
\varpi &= r, & t &= \lambda, & u &= -\nu, & v &= \mu, & \varrho &= -\lambda - 1,\\
\varpi &= r^2, & t &= -\lambda - 1, & u &= \nu, & v &= -\mu, & \varrho &= -\lambda - 1,\\
\varpi &= -r, & t &= -\lambda, & u &= \nu, & v &= -\mu, & \varrho &= -\lambda + 1,\\
\varpi &= -r^2, & t &= \lambda - 1, & u &= -\nu, & v &= \mu, & \varrho &= -\lambda + 1,
\end{align*}
aus welcher sich das Folgende\Sic{225} ergiebt:
\begin{align*}
\varpi &= r, & \lambda &= t, & \mu &= v, & \nu &= -u, & \varrho &= -t - 1,\\
\varpi &= r^2, & \lambda &= -t - 1, & \mu &= -v, & \nu &= u, & \varrho &= t,\\
\varpi &= -r, & \lambda &= -t, & \mu &= -v, & \nu &= u, & \varrho &= t + 1,\\
\varpi &= -r^2, & \lambda &= t + 1, & \mu &= v, & \nu &= -u, & \varrho &= -t,
\end{align*}
und zu bemerken, daß für alle vier Systeme $\lambda\varrho - \mu\nu = -t(t + 1) + uv = 1$ wird, um einzusehen, daß durch diese vier Systeme, welche den vier verschiedenen Werthen von $\varpi$, aber einem und demselben Werthe von $\omega$ entsprechen, allen Bedingungen genügt ist. Es folgt hieraus, daß den vier Werthen $\varpi = \pm r$, $\pm r^2$ eine gemeinschaftliche Reihe von Werthen von $\omega$ entspricht, und daß man diese gemeinschaftliche Reihe erhält, wenn man alle Combinationen von ganzen Zahlen $t$, $u$, welche der Gleichung $t^2 + t + 1 = uv$ genügen, in
\[ \omega = \frac{t - r}{u} \]
setzt. In dieser Reihe kommen ebenfalls immer zwei zusammengehörige Glieder vor, deren Product $= +1$ ist, nämlich
\[ \frac{t - r}{u} \quad \mathrm{und} \quad \frac{t - r^2}{v} = \frac{-t - 1 - r}{-v}; \]
übrigens sind $u$ und $v$ als Theiler der Form $t^2 + t + 1$ stets ungerade und nur durch 3 oder durch Primzahlen $3n + 1$ theilbar. Die einfachsten Werthe von $\omega$ sind $\omega = \pm r$ und $\omega = \pm r^2$. Die Functionen, deren Argumente mit $\varpi$ (welches hier stets eine vierte oder sechste Wurzel der Einheit ist) multiplicirt werden können und welche zu der eben angestellten Untersuchung die Veranlassung gegeben haben, spielen eine wichtige Rolle in der Zahlentheorie. \Pg{35:190}Es wird in der That einen Theil dieser Arbeit ausmachen, unmittelbar auf die Eigenschaften der diesem Falle entsprechenden unendlichen Doppelproducte ohne Hülfe jeder andern Theorie die Fundamentaltheoreme für die Reste der vierten und sechsten Potenzen zu begründen. Es konnte daher die vorhergehende Auseinandersetzung, welche vielleicht zu lange bei der Behandlung eines speciellen Falles zu verweilen schien, nicht unterlassen werden. Übrigens sind die dem Falle $\varpi = \pm i$ entsprechenden Functionen unter dem Namen der lemniscatischen Functionen, namentlich von \emph{Abel}, behandelt worden, nachdem schon \emph{Gauß} in den „Disquisitiones Arithmeticae” im Vorbeigehen auf sie aufmerksam gemacht hatte; dagegen scheinen die andern hier vorkommenden Functionen, für welche $\varpi$ eine sechste Wurzel der Einheit ist, und auf welche ich schon in frühern Abhandlungen wiederholt aufmerksam gemacht habe, bisher auffallend vernachlässigt worden zu sein, und ist dies um so weniger zu rechtfertigen, als diese Functionen in der Theorie der aus dritten Wurzeln der Einheit zusammengesetzten complexen ganzen Zahlen in der That durchgängig die Rolle der lemniscatischen Functionen übernehmen und in der That von den bisher bekannten die einzigen Functionen sind, die in jenen seltenen und fruchtbaren Eigenschaften den lemniscatischen an die Seite gestellt werden können, welche die letztern an die Spitze aller anderen elliptischen Functionen zu erheben scheinen.

\EISrule

Bei Gelegenheit der hier untersuchten Transformationen der Indices bietet sich die Frage nach denjenigen Transformationen dar, für welche auch
\[ m = \lambda m' + \mu n', \qquad n = \nu m' + \varrho n' \]
gesetzt wird, während aber nicht wie bisher $\lambda\varrho - \mu\nu = \pm 1$, sondern irgend einer anderen positiven oder negativen ganzen Zahl $\varepsilon$ gleich ist. Diese Transformationen, bei welchen nicht durch ein einziges, sondern erst durch mehrere Systeme von Substitutionen alle Werthe der Indices erschöpft werden, gehören in eine andere Categorie, indem sie vier neue Indices statt der beiden ursprünglichen einführen, und sollen daher in einem späteren Paragraphen besonders betrachtet werden. Es wird sich dann zeigen, daß Alles, was man bisher mit dem Namen Transformation der elliptischen Functionen bezeichnet hat, unter dieser allgemeineren Gattung von Transformationen der Indices begriffen ist.

\par\Needspace{5\baselineskip}%
\Pg{35:191}%
\Keep\Sec{4.}{4.}

Die Convergenz des unendlichen Doppelproducts, welches den Gegenstand dieser Abhandlung ausmacht, so wie die Convergenz der mit ihm zusammenhängenden Doppelsummen, wenn man im Producte die Multiplication, in den Summen die Addition zuerst nach dem einen Index ($m$) und dann nach dem andern Index ($n$) verrichtet sich vorstellt, wird dadurch nachgewiesen, daß man die eine Multiplication oder Addition (nach $m$) mit Hülfe der Kreis- und Exponentialfunctionen wirklich ausführt und die Convergenz der durch dieses Verfahren erhaltenen einfachen Producte oder einfachen Summen mit dem einen Index $n$ der Untersuchung unterwirft. Man bediene sich zu dem Ende des folgenden Systems von Formeln, welche sich auf Kreis- und Exponentialfunctionen beziehen.

Man betrachte zunächst die folgenden einfachen Reihen:
\[
\EISsum_{m=-\infty}^{m=\infty}\frac{1}{x+m}, \qquad \EISsum_{m=-\infty}^{m=\infty}\frac{1}{(x+m)^2}, \qquad \EISsum_{m=-\infty}^{m=\infty}\frac{1}{(x+m)^3}, \quad \mathrm{u.\ s.\ w.\ f.},
\]
welche ich der Ordnung nach durch
\[
(1, x), \quad (2, x), \quad (3, x), \quad (4, x), \quad \mathrm{u.\ s.\ w.}
\]
bezeichnen will, indem ich sie als Functionen von $x$ einführe. Aus den Principien des ersten Paragraphen geht für diese Reihen hervor, daß $(2, x)$, $(3, x)$ in infinit. von der Anordnung der Glieder unabhängig convergirende Summen bilden und deshalb vollkommen bestimmte Functionen von $x$ darstellen, welche in der That als Totalitäten aller unendlich vielen, sie zusammensetzenden Glieder anzusehen sind. Dagegen $(1, x)$ wird erst dann zu einer bestimmten Function von $x$, wenn man sich über die Reihenfolge der Glieder in der Summe entscheidet. Man nimmt an, $(1, x)$ werde als Grenze der Summe
\[
\EISsum_{m=-k}^{m=k}\frac{1}{x+m}
\]
für $k = \infty$ betrachtet, d. h. man setzt
\begin{align*}
(1, x) &= \frac{1}{x} + \frac{1}{x+1} + \frac{1}{x-1} + \frac{1}{x+2} + \frac{1}{x-2} + \mathrm{in\ inf.} \\
&= \frac{1}{x} + \frac{2x}{x^2-1} + \frac{2x}{x^2-4} + \frac{2x}{x^2-9} + \mathrm{in\ inf.}
\end{align*}
gleich einer Reihe, deren genugsam bekannte Convergenz aus den Principien in §.~1. folgt. Die hier vorkommenden Functionen sind sämmtlich einfach periodisch und ihr Modul der Periodicität ist $= 1$; denn transformirt man in den Summen den Index $m$, indem man $m + 1$ statt $m$ setzt, so geht $x$ in $x + 1$ über, \Pg{35:192}während die von der Anordnung der Glieder unabhängigen Reihen $(2, x)$, $(3, x)$ u. s. w. gänzlich unverändert bleiben und $(1, x)$ den Zuwachs
\begin{align*}
\nabla \EISsum \frac{1}{x+m} &= \mathrm{Lim}\left\{ \EISsum_{m=-k}^{m=k} \frac{1}{x+m+1} - \EISsum_{m=-k}^{m=k} \frac{1}{x+m} \right\} = \mathrm{Lim}\left\{ \EISsum_{m=-k+1}^{m=k+1} \frac{1}{x+m} - \EISsum_{m=-k}^{m=k} \frac{1}{x+m} \right\} \\
&= \mathrm{Lim}\left\{ \frac{1}{x+k+1} - \frac{1}{x-k} \right\} = 0
\end{align*}
erhält, also ebenfalls unverändert bleibt.

Die Fundamental-Eigenschaften dieser einfach-periodischen Functionen ergeben sich aus der Betrachtung einer einzigen identischen Gleichung, nämlich der folgenden:
\[
\frac{1}{p^2 q^2} = \frac{1}{(p+q)^2}\left(\frac{1}{p^2} + \frac{1}{q^2}\right) + \frac{2}{(p+q)^3}\left(\frac{1}{p} + \frac{1}{q}\right), \tag*{(\textit{a}.)}
\]
in welcher $p$ und $q$ irgend welche Größen sein können, die von Null verschieden sind, und deren Summe ebenfalls von Null verschieden ist. Man setze
\[
p = x + m, \qquad q = -x - n, \qquad p + q = m - n,
\]
und nehme an, daß $m$ und $n$ irgend zwei \emph{verschiedene} reelle ganze Zahlen seien und daß $x$ keine ganze Zahl, übrigens beliebig complex sei. Man erhält
\[
\frac{1}{(x+m)^2} \cdot \frac{1}{(x+n)^2} = \frac{1}{(m-n)^2}\left(\frac{1}{(x+m)^2} + \frac{1}{(x+n)^2}\right) + \frac{2}{(m-n)^3}\left(\frac{1}{x+m} - \frac{1}{x+n}\right). \tag*{(\textit{b}.)}
\]
Setzt man hier für $m$ und $n$, unabhängig von einander, alle ganzen Werthe von $-\infty$ bis $\infty$, mit Ausnahme derer, welche $m = n$ machen, und summirt über diese Werthe nach $m$ und $n$ als Indices, so erhält man links eine Doppelsumme, welche von der Anordnung der Glieder unabhängig ist, und welche sich durch die obigen Functionen in der Form
\[
(2, x)^2 - (4, x)
\]
darstellen läßt; denn nimmt man bei der Summation alle Combinationen $m, n$, ohne diejenigen, für welche $m = n$ ist, auszuschließen, so steht links das Product aus den beiden einfachen Summen
\[
\EISsum \frac{1}{(x+m)^2} \quad \mathrm{und} \quad \EISsum \frac{1}{(x+n)^2},
\]
deren jede $= (2, x)$ ist, während diejenigen Glieder der Doppelsumme, für welche $m = n$ ist, und welche ausgeschlossen, deren Summe also von $(2, x)^2$ subtrahirt werden muß, für sich die einfache Reihe
\[
\EISsum \frac{1}{(x+m)^4} = (4, x)
\]
bilden. Auf der rechten Seite kann man, da die Doppelsumme von der Anordnung \Pg{35:193}der Glieder unabhängig ist, $m - n$ als neuen Index $m'$ einführen, indem man $n$ beibehält und $m' + n$ an die Stelle von $m$ setzt; denn $m - n$ durchläuft für jeden stehenden Werth von $n$ alle ganzen Werthe von $-\infty$ bis $\infty$, mit Ausschluß der Null; nach der Transformation der Indices durchläuft also $n$ alle Werthe von $-\infty$ bis $\infty$ ohne Ausnahme und $m'$ alle diese Werthe mit Ausschluß von $m' = 0$. Man erhält hiernach rechts
\[
\EISsum\EISsum\left\{\frac{1}{m'^2}\left(\frac{1}{(x + m' + n)^2} + \frac{1}{(x + n)^2}\right) + \frac{2}{m'^3}\left(\frac{1}{x + m' + n} - \frac{1}{x + n}\right)\right\}.
\]
Das allgemeine Glied dieser Doppelsummen ist ein viergliedriger Ausdruck, und wenn man zuerst die Summation nach $n$ ausführt, so kann man diese vier Glieder trennen und jedes derselben für sich als allgemeines Glied einer Summe nach $n$ gelten lassen; denn diese vier Summen convergiren, jede für sich, wenn man nur, was wenigstens für die dritte und vierte nothwendig ist, die Summation nach $n$ so ansieht, daß erst von $-k$ bis $k$ summirt und dann $k = \infty$ gesetzt wird. Nach vollzogener Summation in Bezug auf $n$ erhält man
\[
\frac{1}{m'^2}(2, x + m') + \frac{1}{m'^2}(2, x) + \frac{2}{m'^3}(1, x + m') - \frac{2}{m'^3}(1, x),
\]
welches sich wegen der Periodicität der Functionen auf
\[
\frac{1}{m'^2}(2, x) + \frac{1}{m'^2}(2, x) + \frac{2}{m'^3}(1, x) - \frac{2}{m'^3}(1, x) = \frac{2}{m'^2}(2, x)
\]
reducirt. Hier ist nun nach $m'$ zu summiren. Da $m'$ nur in dem Factor $\frac{1}{m'^2}$ vorkommt, so hat man bei dieser Summation $2(2, x)$ als gemeinschaftlichen Factor aller Glieder herauszusetzen und man erhält
\[
2(2^*, 0)(2, x),
\]
als Resultat der doppelten Summation, wenn man durch $(2^*, 0)$ die Summe $\overset{*}{\EISsum}\frac{1}{m'^2}$ bezeichnet, welche sich auf alle ganzen Werthe von $m'$ mit Ausschluß von $m' = 0$ erstreckt. Vergleicht man dieses Resultat mit demjenigen, welches die doppelte Summation auf der linken Seite der Gleichung (\emph{b}.) gegeben hat, so findet man die Formel
\[
\tag*{(1.)} (4, x) = (2, x)^2 - 2(2^*, 0)(2, x).
\]
Geht man wiederum auf die identische Gleichung (\emph{a}.) zurück und setzt diesmal $p = x + m$, $q = n$, $p + q = x + m + n$, $m + n = m'$, $m = m' - n$, so erhält man
\[
\tag*{(\textit{c}.)} \frac{1}{(x + m)^2}\cdot\frac{1}{n^2} = \frac{1}{(x + m')^2}\left(\frac{1}{(x + m' - n)^2} + \frac{1}{n^2}\right) + \frac{2}{(x + m')^3}\left(\frac{1}{x + m' - n} + \frac{1}{n}\right)
\]
\Pg{35:194}als allgemeines Glied einer Doppelsumme nach $m$ und $n$, in welcher der Werth $n = 0$, also die Combinationen $m = m'$ auszuschließen sind. Links erhält man, indem man nach $m$ und $n$ summirt, das Product der beiden einfachen Summen $(2, x)$ und $(2^*, 0)$. Da diese letztern beiden Summen, also auch ihr Product, als Doppelsumme betrachtet, unabhängig von der Anordnung der Glieder convergiren, so ist es erlaubt, rechts nach $m'$ und $n$ statt nach $m$ und $n$ zu summiren; ferner ist es erlaubt, wenn man erst nach $n$ summirt, die vier Terme des allgemeinen Gliedes rechts in (\emph{c}.) zu trennen, und dann kann man im ersten und dritten wiederum $m = m' - n$ an die Stelle von $n$ als Index einführen, so daß im zweiten und vierten Term $m'$ und $n$, im ersten und dritten Term $m'$ und $m$ die Indices sind; für jene ist beim Summiren der Werth $n = 0$, für diese die Combination $m' = m$ auszuschließen; die Summen nach $n$, welche aus dem zweiten und vierten Term entspringen, sind
\[ \EISsum^{*}\frac{1}{n^2} = (2^*, 0) \quad \mathrm{und} \quad \EISsum^{*}\frac{1}{n} = 0; \]
die Summen nach $m$, welche aus dem ersten und dritten Term entspringen, sind
\[ \EISsum_{m \gtrless m'} \frac{1}{(x+m)^2} = (2, x) - \frac{1}{(x+m')^2} \quad \mathrm{und} \quad \EISsum_{m \gtrless m'} \frac{1}{x+m} = (1, x) - \frac{1}{x+m'}. \]
Wenn man diese Werthe einsetzt und dann nach $m'$ summirt, so erhält man endlich rechts:
\begin{gather*}
\EISsum_{m'}\left\{\frac{1}{(x+m')^2}\left((2, x) - \frac{1}{(x+m')^2} + (2^*, 0)\right) + \frac{2}{(x+m')^3}\left((1, x) - \frac{1}{x+m'}\right)\right\} \\
= (2, x)(2, x) - (4, x) + (2, x)(2^*, 0) + 2(3, x)(1, x) - 2(4, x),
\end{gather*}
und da wir schon auf der linken Seite $(2^*, 0)(2, x)$ gefunden hatten, so gelangt man nach einer leichten Reduction zu der zweiten Formel:
\[ 3(4, x) = (2, x)^2 + 2(1, x)(3, x). \tag*{(2.)} \]

Diese beiden Formeln (1.) und (2.) sind nichts anders, als Differentialgleichungen für die Function $(1, x)$; denn aus der Definition der Functionen $(1, x)$, $(2, x)$, $(3, x)$ etc. selbst geht unmittelbar hervor, daß dieselben durch fortgesetztes Differentiiren nach $x$ der Reihe nach jede folgende aus der vorhergehenden abgeleitet werden können, indem
\[ \partial(1, x) = -(2, x), \quad \partial(2, x) = -2(3, x), \quad \partial(3, x) = -3(4, x), \quad \text{u. s. w.} \]
ist, wenn man durch $\partial$ die Differentation\Sic{226} nach $x$ bezeichnet. Da man nun \emph{zwei} Differentialgleichungen, und zwar zwei von einander unabhängige Differentialgleichungen, welche beiläufig von der dritten Ordnung sind, zur Bestimmung \Pg{35:195}einer und derselben Function $(1, x)$ hat, so kann man durch fortgesetztes Differentiiren und durch Elimination möglichst viele höhere Differentialquotienten der Function wegschaffen und zu einer Differentialgleichung von möglichst niedriger Ordnung gelangen, ohne daß man hierbei irgend eine Integration auszuführen und irgend eine neue (willkürliche) Constante einzuführen brauchte; nur muß man diese Elimination nicht zu weit fortsetzen, weil man sonst zu identischen Gleichungen geführt wird; denn hierdurch hilft sich die Analysis, wenn man die Function zwingen will, einer einfacheren Relation Genüge zu leisten, als sie ihrer Natur nach fähig ist. Wollte man z. B. aus (1.) und (2.) die sämmtlichen Differentialquotienten von $(1, x)$ eliminiren und nur $(1, x)$ selbst beibehalten, so müßte man jedenfalls auf eine identische Gleichung kommen, weil $(1, x)$ als transcendente Function einer rein algebraischen Gleichung, als einer Differentialgleichung gewissermaßen von der 0ten Ordnung, nicht genügen kann; dagegen kann man wohl aus (1.) und (2.) die nach dem ersten folgenden höheren Differentialquotienten von $(1, x)$ wegschaffen und eine Differentialgleichung \emph{erster} Ordnung für $(1, x)$ aufstellen; andrerseits kann man auch z. B. $(2, x)$ und $(3, x)$ beibehalten, und alle übrigen $(1, x)$, $(4, x)$ u. s. w. eliminiren; dann hat man eine Differentialgleichung erster Ordnung für $(2, x)$; und so in ähnlicher Weise auf unendlich viele Arten. Diese Elimination kann wohl am einfachsten auf folgende Weise ausgeführt werden. Setzt man $(1, x) = y$, so wird $-(2, x) = y'$, $2(3, x) = y''$, $-6\,(4, x) = y'''$, und setzt man noch der Kürze wegen $(2^*, 0) = c$, so geben (1.) und (2.)
\begin{align*}
-y''' &= 6y'^2 + 12cy', \tag*{($\alpha$.)}\\
-y''' &= 2y'^2 + 2yy''. \tag*{($\beta$.)}
\end{align*}
Eliminirt man hieraus $y'''$, so ergiebt sich
\[ yy'' = 2y'^2 + 6cy'; \tag*{($\gamma$.)} \]
wird dies differentiirt und für $y'''$ sein Werth aus ($\alpha$.) gesetzt, so erhält man
\[ y'y'' + yy''' = 4y'y'' + 6cy'' = y'y'' - 6yy'^2 - 12cyy' \]
oder $3y'y'' + 6cy'' = -6yy'^2 - 12cyy'$, oder, wenn man mit dem gemeinschaftlichen Factor $3y' + 6c$, welcher nicht verschwinden kann, auf beiden Seiten dividirt:
\[ y'' = -2yy'. \tag*{($\delta$.)} \]
Eliminirt man nun noch $y''$ aus ($\gamma$.) und ($\delta$.), so erhält man, wenn man den Werth $y'' = -2yy'$ aus ($\delta$.) in ($\gamma$.) einsetzt: $-2y^2y' = 2y'^2 + 6cy'$, oder, wenn man durch $2y'$ dividirt:
\[ -y^2 = y' + 3c, \tag*{($\varepsilon$.)} \]
\Pg{35:196}d. h. $(1, x)$ genügt der Differenzialgleichung erster Ordnung
\begin{gather*}
\frac{\partial(1, x)}{\partial x} = -(1, x)^2 - 3c, \quad \mathrm{oder} \tag*{(3.)} \\
(2, x) = (1, x)^2 + 3(2^*, 0), \tag*{(3.)}
\end{gather*}
wo die Constante
\[
3(2^*, 0) = 3c = 6\left(1 + \frac{1}{4} + \frac{1}{9} + \frac{1}{16} + \EISdots{4}\right) = \pi^2
\]
ist. Wenn man endlich aus ($\gamma$.) und ($\delta$.) statt $y''$ vielmehr $y$ eliminirt, so erhält man für $y'$ die Differenzialgleichung erster Ordnung:
\[
y'' = 2y'\sqrt{(-y' - 3c)}. \tag*{($\zeta$.)}
\]
Ferner läßt sich noch ($\delta$.) so schreiben:
\[
(3, x) = (1, x)(2, x). \tag*{(4.)}
\]

Übrigens sieht man aus diesen Formeln, daß sich sämmtliche Reihen in die erste $(1, x)$ rational und ganz ausdrücken lassen, d. h. $(2, x)$, $(3, x)$ etc. in. inf. sind rationalen ganzen Functionen von $(1, x)$ gleich. Setzt man in der Differentialgleichung erster Ordnung für $y$:
\[
\frac{\partial y}{\partial x} = -y^2 - \pi^2; \quad y = \pi\eta \quad \mathrm{und} \quad x = \frac{1}{\pi}\xi,
\]
so giebt sie $\frac{\partial\eta}{\partial\xi} = -(1 + \eta^2)$. $y$ verschwindet für $x = \frac{1}{2}$, denn wegen seiner Eigenschaft als ungerader Function von $x$ genügt $(1, x)$ der Gleichung $(1, -x) = -(1, x)$, also ist $(1, -\frac{1}{2}) = -(1, \frac{1}{2})$, und wegen der Periodicität ist $(1, -\frac{1}{2}) = (1, -\frac{1}{2} + 1) = (1, \frac{1}{2})$, also $(1, \frac{1}{2}) = -(1, \frac{1}{2}) = 0$; folglich verschwindet $\eta$ für $\xi = \frac{\pi}{2}$. Diejenige Function $\eta$ von $\xi$, welche der obigen Differentialgleichung $\frac{\partial\eta}{\partial\xi} = -(1 + \eta^2)$ genügt und für $\xi = \frac{\pi}{2}$ verschwindet, nennt man eben die Cotangente von $\xi$, also hat man $y = \pi\eta = \pi\,\mathrm{cotang}\,\xi = \pi\,\mathrm{cotang}\,\pi x$, d. h.
\[
(1, x) = \EISsum\frac{1}{x + m} = \pi\,\mathrm{cotang}\,\pi x = y.
\]
Integrirt man nach einem bekannten Verfahren die Reihe $\EISsum\frac{1}{x + m} = y$ nach $x$, so ergiebt sich
\begin{align*}
\EISsum\int\frac{\partial x}{x + m} = \EISsum\log(x + m) &= \int y\,\partial x = \int\eta\,\partial\xi \\
&= -\int\frac{\eta\,\partial\eta}{1 + \eta^2} = -\frac{1}{2}\log(1 + \eta^2) + \mathrm{Const.} \\
&= \log\frac{1}{\sqrt{(1 + \eta^2)}} + \mathrm{Const.} = \log\sin\pi x + \mathrm{Const.};
\end{align*}
\Pg{35:197}und wenn man in der Summe das Glied ausläßt, dessen Index 0 ist,
\[ \EISsum^{*}\log(x+m) = \log\frac{\sin\pi x}{x} + \mathrm{Const.} \]
Hier kann man die Integration mit Null anfangen lassen und erhält, da $\frac{\sin\pi x}{x} = \pi$ für $x = 0$, also $\log\frac{\sin\pi x}{x} = \log\pi$ ist,
\[ \EISsum^{*}\{\log(x+m) - \log m\} = \EISsum^{*}\log\left(1+\frac{x}{m}\right) = \log\frac{\sin\pi x}{x} - \log\pi, \]
folglich, wenn man von den Logarithmen zu den Größen selbst übergeht:
\[ x(1+x)(1-x)\left(1+\frac{x}{2}\right)\left(1-\frac{x}{2}\right)\left(1+\frac{x}{3}\right)\left(1-\frac{x}{3}\right)\mathrm{in\,inf.} = \frac{1}{\pi}\sin\pi x. \]
Das unendliche Product, dessen Werth $= \frac{1}{\pi}\sin\pi x$ ist, kann man sehr bequem so schreiben:
\[ \EISprod\left(1-\frac{x}{m}\right), \]
wenn man sich nur vornimmt, statt des sinnlosen Factors $1-\frac{x}{0}$ den andern $x$ zu setzen. In dem Schulprogramme des Friedrich-Wilhelms-Gymnasii vom 29. Sept. 1845 hat mein verehrter Lehrer Herr Prof. \emph{Schellbach} über diese Producte eine Abhandlung publicirt, welche, da sie die Ableitung der Fundamental-Eigenschaften der trigonometrischen Functionen, ausgehend von den unendlichen Producten, zum Gegenstande hat, hier ganz passend erwähnt wird. In jener Abhandlung wird die Ausschließung eines Werthes des Index durch das Zeichen ! angedeutet, also z. B. $m!0$ bedeutet die Ausschließung des Werthes 0 für $m$, und das obige Product, bei welchem der Factor $1-\frac{x}{0}$ auszuschließen und dafür der andere $x$ zu setzen ist, wird durch
\[ x\EISprod\left(1+\frac{x}{m!0}\right) = \frac{1}{\pi}\sin\pi x \]
bezeichnet. --- Nachdem dieses specielle unendliche Product bestimmt ist, kann man leicht den Werth des allgemeineren Products $\EISprod\left(1-\frac{x}{\alpha m+\beta}\right)$ finden, welches stets als die Grenze des folgenden
\[ \EISprod_{m=-k}^{m=k}\left(1-\frac{x}{\alpha m+\beta}\right), \quad k = \infty \]
betrachtet wird. Das allgemeine Glied dieses Productes läßt sich so schreiben:
\[ \frac{\alpha m+\beta-x}{\alpha m+\beta}. \]
Hier darf man Zähler und Nenner nicht von einander trennen und jeden für sich als allgemeines Glied eines Products hinstellen, weil diese letzteren beiden \Pg{35:198}Producte gegen keine endliche Grenze convergiren würden; wohl aber kann man diese Trennung vornehmen, wenn man zuvor Zähler und Nenner durch $\alpha m$ dividirt und das allgemeine Glied des Products in der Form
\[ \frac{1+\frac{\beta-x}{\alpha m}}{1+\frac{\beta}{\alpha m}} \]
schreibt; was geschehen kann, so oft $m$ von Null verschieden ist; für $m = 0$ muß man aber die ursprüngliche Form des allgemeinen Gliedes
\[ \frac{\beta-x}{\beta} = \frac{\beta-x}{\alpha} : \frac{\beta}{\alpha} \]
beibehalten. Man erhält auf diese Weise
\[ \EISprod\left(1-\frac{x}{\alpha m+\beta}\right) = \frac{\frac{\beta-x}{\alpha}\EISprod\left(1+\frac{\beta-x}{\alpha m!0}\right)}{\frac{\beta}{\alpha}\EISprod\left(1+\frac{\beta}{\alpha m!0}\right)}, \]
und da nach der obigen Formel der Zähler den Werth $\frac{1}{\pi}\sin\frac{\pi(\beta-x)}{\alpha}$, der Nenner den Werth $\frac{1}{\pi}\sin\frac{\pi\beta}{\alpha}$ hat, so erhält man, wenn der Kürze wegen $\frac{\beta}{\alpha} = \omega$, $\frac{x}{\alpha} = \xi$ gesetzt wird, die Formel
\[ \EISprod\left(1-\frac{x}{\alpha m+\beta}\right) = \frac{\sin\pi(\omega-\xi)}{\sin\pi\omega} = \frac{e^{\pi(\omega-\xi)i}-e^{-\pi(\omega-\xi)i}}{e^{\pi\omega i}-e^{-\pi\omega i}}, \tag*{(I.)} \]
welche als Fundamentalformel bei der Ausführung der einen Multiplication nach $m$ in dem unendlichen Doppelproducte benutzt wird.

Um die Fundamentalformeln für die Ausführung der einen Summation in den Doppelreihen aufzustellen, welche aus der Entwicklung des Logarithmen des Doppelproducts entspringen, geht man von der gefundenen Summe
\[ (1, x) = \EISsum\frac{1}{x+m} = \pi\,\mathrm{cotang}\,\pi x = \pi\frac{\cos\pi x}{\sin\pi x} \]
aus, und differentiirt dieselbe fortgesetzt nach $x$. Dies giebt
\begin{align*}
(2, x) &= \EISsum\frac{1}{(x+m)^2} = \frac{-\partial(\pi\,\mathrm{cotang}\,\pi x)}{\partial x} = \pi^2(1+\mathrm{cotang}^2\,\pi x) = \frac{\pi^2}{\sin^2\pi x},\\
(3, x) &= \EISsum\frac{2\Sic{227}}{(x+m)^3} = \frac{1}{2}\cdot\frac{\partial^2(\pi\,\mathrm{cotang}\,\pi x)}{\partial x^2} = \frac{-1}{2}\pi^2\partial_x\left(\frac{1}{\sin^2\pi x}\right) = \pi^3\frac{\cos\pi x}{\sin^3\pi x}\\
(4, x) &= \EISsum\frac{1}{(x+m)^4} = -\frac{1}{3}\partial_x\left(\pi^3\frac{\cos\pi x}{\sin^3\pi x}\right) = \frac{\pi^4}{3}\left(\frac{1}{\sin^2\pi x}+\frac{3\cos^2\pi x}{\sin^4\pi x}\right)\\
&= \pi^4\left(-\frac{2}{3}\cdot\frac{1}{\sin^2\pi x}+\frac{1}{\sin^4\pi x}\right)
\end{align*}
\Pg{35:199}und so weiter fort. Im Allgemeinen muß man die Reihen mit geraden Exponenten von denen mit ungeraden Exponenten unterscheiden; für die ersteren erhält man eine Formel von folgender Gestalt:
\[
(2g, x) = \EISsum \frac{1}{(x+m)^{2g}} = \pi^{2g}\left(\frac{a}{\sin^2 \pi x} + \frac{a'}{\sin^4 \pi x} + \frac{a''}{\sin^6 \pi x} + \mathrm{etc.}\right); \tag*{(II.)}
\]
eine Reihe, die mit dem Gliede $\frac{1}{\sin^{2g} \pi x}$ abbricht. Für ungerade Exponenten erhält man
\[
(2g+1, x) = \EISsum \frac{1}{(x+m)^{2g+1}} = \pi^{2g+1}\left\{\frac{b \cos \pi x}{\sin^3 \pi x} + \frac{b' \cos \pi x}{\sin^5 \pi x} + \frac{b'' \cos \pi x}{\sin^7 \pi x} + \mathrm{etc.}\right\}; \tag*{(III.)}
\]
diese Reihe bricht mit dem Gliede $\frac{\cos \pi x}{\sin^{2g+1} \pi x}$ ab. Die Coëfficienten $a, a', a''$, etc. und $b, b', b''$, etc. hangen auf einfache Art mit den \emph{Bernoulli}schen Zahlen zusammen, und das recurrente Gesetz, nach welchem ihre successive Bildung geschieht, ist leicht aus den fortgesetzten Differentiationen zu erkennen. Man kann den Ausdrücken zur Rechten in (II.) und (III.) noch mannigfache andere Formen geben; z. B. die schon weiter oben angedeutete, nach ganzen Potenzen von $\mathrm{cotang}\,\pi x$; und zwar enthalten die Entwicklungen nur gerade, oder nur ungerade Potenzen von $\mathrm{cotang}\,\pi x$, je nachdem der Exponent der Reihen, deren Ausdruck gegeben wird, gerade oder ungerade ist; der Grad dieser ganzen Functionen von $\mathrm{cotang}\,\pi x$ ist gleich dem Exponenten der Reihen $(2g, x)$ resp. $(2g+1, x)$.

Das hier abgeleitete System von Formeln findet sich wohl zuerst unter einem gemeinschaftlichen Gesichtspuncte vereinigt in \emph{Euler's} „Introductio in Analysin Infinitorum”: in diesem berühmten Werke, welches die in Folge der Erfindung der Differential- und Integralrechnung auftretenden vereinzelt stehenden Resultate in ihrer Gesammtheit auffaßte und zu einer wissenschaftlichen Theorie erhob. Indem ich auf diese längst bekannten, jetzt ganz elementaren Formeln mit Ausführlichkeit zurückgegangen bin, statt dieselben bloß historisch anzuführen, geschah es weniger, um den Kreisfunctionen selbst eine neue Seite abzugewinnen, als vielmehr in der Absicht, Principien aufzustellen und in einem einfachen Falle klar zu machen, welche nicht allein mit gleicher Leichtigkeit die Fundamental-Eigenschaften der Kreisfunctionen und die der elliptischen Functionen ergeben, sondern welche auch Schritt um Schritt die Analogie verfolgen lassen, welche diese beiden Arten von Functionen sowohl unter einander als auch mit den algebraischen Functionen verbindet. Die identische Gleichung (\emph{a}.), welche die Grundlage der ganzen Untersuchung bildet, \Pg{35:200}drückt selbst eine sehr einfache Relation zwischen algebraischen Functionen aus; ihr entsprechend findet sich eine Fundamentalformel für die Kreisfunctionen. Die Gleichung (\emph{a}.) war hinreichend zur Aufstellung aller hier nöthigen Formeln; diese Gleichung ist aber selbst nur ein specieller Fall einer allgemeinern, welche aus der Theorie der Zerfällung in Partialbrüche gezogen ist, nämlich der folgenden identischen Gleichung:
\begin{align*}
\tag*{(\textit{d}.)} \frac{1}{p^{\mu}}\cdot\frac{1}{q^{\nu}} &= \EISsum_{\sigma=0}^{\sigma=\mu-1}\frac{\nu(\nu+1)\EISdots{4}(\nu+\sigma-1)}{1\pdot 2\EISdots{4}\sigma}\cdot\frac{1}{(p+q)^{\nu+\sigma}}\cdot\frac{1}{p^{\mu-\sigma}}\\
&\quad + \EISsum_{\tau=0}^{\tau=\nu-1}\frac{\mu(\mu+1)\EISdots{4}(\mu+\tau-1)}{1\pdot 2\EISdots{4}\tau}\cdot\frac{1}{(p+q)^{\mu+\tau}}\cdot\frac{1}{q^{\nu-\tau}}.
\end{align*}

Man setze in derselben $p = x + m$, $q = -x - n$, so daß $p + q = m - n$ wird, und summire dann über alle Werthe von $m$ und $n$ von $m = -\infty$ bis $m = \infty$ und von $n = -\infty$ bis $n = \infty$, mit Ausschluß der Combinationen $m = n$. Auf der linken Seite der Formel erhält man dann
\[
(-1)^{\nu}\{(\mu, x)(\nu, x) - (\mu + \nu, x)\}.
\]
Auf der rechten Seite werden ebenfalls die vorkommenden unendlichen Summen durch die hier betrachteten reciproken Reihen ausgedrückt werden können, wenn man $m - n$ als neuen Index einführt. Die Berechtigung zu der Einführung dieses neuen Index beruht wesentlich auf der Annahme, daß $\mu$ und $\nu > 1$ sein sollen, welche man machen muß, damit die Totalsummen, deren allgemeine Glieder die linke und die rechte Seite der Formel (\emph{d}.) sind, unabhängig von der Anordung\Sic{228} der Glieder convergiren. Man könnte zwar auch andere Fälle betrachten, welche dieser Beschränkung $\mu > 1$, $\nu > 1$ nicht unterliegen, aber man müßte dann dem Verfahren eine genaue Untersuchung der Modificationen voranschicken, welche die vorkommenden Reihen durch Einführung neuer Indices erleiden können. Nach Einführung des neuen Index $m - n$ kann man die $\mu + \nu$ Terme des allgemeinen Gliedes auf der rechten Seite trennen und jeden Term einzeln summiren. Die Berechtigung zu dieser Trennung beruht darauf, daß die einzelnen Doppelsummen, welche zu allgemeinen Gliedern diese einzelnen Terme haben, jede für sich convergiren; denn diese Doppelsummen lösen sich in Producte von convergenten einfachen Summen auf. In der That: für diejenigen Reihen, in welchen die Exponenten die Einheit übertreffen, folgt diese Zerfällung aus der Unabhängigkeit dieser Reihen von der Anordnung ihrer Glieder, während sie für diejenigen Reihen, deren Exponent $= 1$ ist, aus ihrer Periodicität hervorgeht. Man findet auf diese Weise rechts
\Pg{35:201}%
\begin{gather*}
\EISsum_{\sigma=0}^{\sigma=\mu-1}\frac{\nu(\nu+1)\EISdots{4}(\nu+\sigma-1)}{1\pdot 2\EISdots{4}\sigma}(\nu+{}^{*}\sigma, 0)(\mu-\sigma, x)\\
+\EISsum_{\tau=0}^{\tau=\nu-1}\frac{\mu(\mu+1)\EISdots{4}(\mu+\tau-1)}{1\pdot 2\EISdots{4}\tau}(-1)^{\nu-\tau}(\mu+{}^{*}\tau, 0)(\nu-\tau, x),
\end{gather*}
wo der Stern $^{*}$ stets das Ausfallen des Werthes Null für den Index bedeutet. Dieser Ausdruck vereinfacht sich bedeutend, wenn man bedenkt daß $(g^{*}, 0)$ stets $= 0$, wenn $g$ ungerade ist, und wenn man jedesmal in den beiden Summen zwei entsprechende Glieder, welche durch die Relation $\mu - \sigma = \nu - \tau$ zusammenhangen, zusammenzieht, indem man die constanten Coëfficienten in beiden addirt. Diese Vereinfachung, welche die Anzahl der Glieder fast auf den vierten Theil reducirt, läßt sich jedoch im Allgemeinen durch Buchstaben nur sehr complicirt wiedergeben, da sie sowohl davon abhangt, ob $\mu$ und $\nu$ gerade oder ungerade sind, als auch von dem gegenseitigen Verhältniß der Größe der beiden Zahlen $\mu$ und $\nu$. Wenn man nun den in Rede stehenden Ausdruck, nachdem man ihn möglichst vereinfacht hat,
\[
=(-1)^{\nu}\bigl((\mu, x)(\nu, x)-(\mu+\nu, x)\bigr)
\]
setzt, so hat man ein sehr allgemeines Resultat für Kreisfunctionen, welches der Formel (\emph{d.}) für algebraische Functionen entspricht. Wollte man in der gefundenen Formel, welche nur unter der Bedingung $\mu > 1$, $\nu > 1$ bewiesen ist, $\mu = \nu = 1$ setzen, so erhielte man das offenbar falsche Resultat
\[
(1, x)^{2}-(2, x) = 0;
\]
verfährt man aber mit der oben gedachten Vorsicht, welche dieser Fall erfordert, so erhält man
\[
(1, x)^{2}-(2, x) = c,
\]
wo $c$ eine von Null verschiedene Constante ist; denn aus der Doppelsumme
\[
\EISsum_{m=-\infty}^{m=\infty}\ \EISsum_{n=-\infty}^{n=\infty}\frac{1}{x+m}\cdot\frac{1}{x+n},
\]
welche $= (1, x)^{2}$ ist, läßt sich freilich zunächst derjenige Theil herausziehen, welcher die Combinationen $m = n$ enthält und welcher die von der Anordnung der Glieder unabhängige einfache Summe
\[
\EISsum_{m=-\infty}^{m=\infty}\frac{1}{(x+m)^{2}} = (2, x)
\]
bildet; allein der Rest der Doppelsumme, welcher sich mit Hülfe der identischen Gleichung (\emph{d.}) für den Fall $\mu = \nu = 1$, d. h. mit Hülfe der identischen Gleichung
\[
\frac{1}{pq} = \frac{1}{p+q}\left(\frac{1}{p}+\frac{1}{q}\right)
\]
\Pg{35:202}auf die Form
\[ \EISsum\EISsum\frac{1}{m-n}\left\{-\frac{1}{x+m}+\frac{1}{x+n}\right\} \]
bringen läßt, wo die Combinationen $m = n$ auszuschließen, hat keinesweges den Werth Null, obgleich man Null erhalten würde, wenn man die beiden Terme des allgemeinen Gliedes trennte und $m - n$ ohne Weiteres als neuen Index einführte; was jedoch ohne alle Berechtigung geschehen würde. Betrachtet man dagegen, wie es erlaubt ist, den eben geschriebenen Ausdruck als die Grenze des folgenden:
\[ \EISsum_{m=-k}^{m=k}\EISsum_{n=-k}^{n=k}\frac{1}{m-n}\left\{-\frac{1}{x+m}+\frac{1}{x+n}\right\}, \]
für $k = \infty$, so läßt sich leicht zeigen, daß derselbe für ein wachsendes $k$ sich einer von $x$ unabhängigen Constante über alle Grenzen nähert. Man fängt zu dem Ende zunächst damit an, jedesmal der Summe derjenigen Glieder, für welche $m - n$ einen bestimmten Werth zwischen $-2k$ und $2k$ hat, eine einfachere Form zu geben. Aber die weitere Ausführung und das nähere Detail würde mich hier zu weit entfernen. Inzwischen sieht man aus diesem Beispiel, daß bei der Zusammenstellung der algebraischen Formeln mit den transcendenten, in den letzteren gewissermaßen Lücken entstehen; d. h. es giebt eine Anzahl algebraischer Formeln, welchen keine der strengen Analogie sich anschließenden transcendenten Formeln entsprechen; diese Lücken werden erst durch \emph{modificirte} Formeln gewissermaßen ausgefüllt, welche sich mehr oder weniger von der Analogie entfernen. Das Vorhandensein und die besondere Natur dieser Lücken, welche aus der Abhängigkeit einiger der vorkommenden Reihen von der Anordnung ihrer Glieder entspringen, begründet einen der characteristischen Unterschiede der transcendenten Functionen, sowohl unter sich, als auch von den algebraischen Functionen.

Eine von der vorigen verschiedene transcendente Formel, welche ebenfalls der algebraischen Formel (\emph{d}.) entspricht, erhält man, wenn man $p = x + m$, $q = n$, also $p + q = x + m + n$ setzt, nach $m$ und $n$, mit Ausschluß des Werthes $n = 0$, summirt und rechts $m + n$ als neuen Index einführt. Aber weit schärfer springt die Analogie der Formeln in die Augen, wenn man in (\emph{d}.) $p + m$ an die Stelle von $p$; $q + n$ an die Stelle von $q$, also $p + q + m + n$ an die Stelle von $p + q$ schreibt und nach $m$ und $n$ von $-\infty$ bis $\infty$ ohne Ausschließung irgend eines Werthes oder irgend einer Combination summirt, indem man rechts $m + n$ als neuen Index einführt. Man erhält dann eine, ein ganzes \Pg{35:203}Gebiet von speciellen Formeln umfassende, allgemeine Formel, welcher geradezu und ohne alle Veränderung sowohl algebraische, als Kreisfunctionen genügen, d. h. welche gilt, man möge die darin vorkommenden Functionen in der einen oder in der andern dieser beiden Bedeutungen nehmen.

In der That erhält man aus der algebraischen Formel (\emph{d}.) auf die angegebene Weise und indem man das allgemeine Glied rechts in seine einzelnen Terme zerlegt und die Doppelsummen in Producte von einfachen Summen auflöset, die folgende transcendente Formel:
\begin{align*}
(\mu, p)(\nu, q) &= \EISsum_{\sigma=0}^{\sigma=\mu-1} \frac{\nu(\nu+1)\EISdots{4}(\nu+\sigma-1)}{1\pdot 2\EISdots{4}\sigma}(\nu+\sigma, p+q)(\mu-\sigma, p) \tag*{(\textit{e}.)}\\
&\quad + \EISsum_{\tau=0}^{\tau=\nu-1} \frac{\mu(\mu+1)\EISdots{4}(\mu+\tau-1)}{1\pdot 2\EISdots{4}\tau}(\mu+\tau, p+q)(\nu-\tau, q).
\end{align*}
Berücksichtigt man nun, daß allgemein $(g, x) = \frac{(-1)^{g-1}}{1\pdot 2\pdot 3\EISdots{4}(g-1)} \cdot \frac{\partial^{g-1}(1, x)}{\partial x^{g-1}}$, und daß ebenfalls algemein\Sic{229} $\frac{1}{x^g} = \frac{(-1)^{g-1}}{1\pdot 2\pdot 3\EISdots{4}(g-1)} \cdot \frac{\partial^{g-1}\left(\frac{1}{x}\right)}{\partial x^{g-1}}$ ist, und setzt in diesen Formeln erst $g = \mu$ und $x = p$, dann $g = \nu$ und $x = q$, ferner $g = \nu + \sigma$, $x = p + q$; $g = \mu - \sigma$, $x = p$; $g = \mu + \tau$, $x = p + q$, endlich $g = \nu - \tau$, $x = q$, so erhellet, daß die algebraische Gleichung (\emph{d}.) und die transcendente (\emph{e}.) sich beide in die folgende vereinigen lassen:
\begin{gather*}
f^{(\mu-1)}(p) f^{(\nu-1)}(q) \tag*{(\textit{f}.)}\\
= \EISsum_{\sigma=0}^{\sigma=\mu-1} \frac{(\mu-\sigma)(\mu-\sigma+1)\EISdots{4}(\mu-1)}{1\pdot 2\EISdots{4}\sigma} f^{(\nu+\sigma-1)}(p+q) f^{(\mu-\sigma-1)}(p)\\
+ \EISsum_{\tau=0}^{\tau=\nu-1} \frac{(\nu-\tau)(\nu-\tau+1)\EISdots{4}(\nu-1)}{1\pdot 2\EISdots{4}\tau} f^{(\mu+\tau-1)}(p+q) f^{(\nu-\tau-1)}(q),
\end{gather*}
welche gilt, man mag $f(x) = \frac{1}{x}$, oder $f(x) = (1, x) = \pi\,\mathrm{cotang}\,\pi x$ setzen. Aus der Formel (\emph{e}.), welche von der größten Fruchtbarkeit ist, fließen unter andern mit leichter Mühe die Additionstheoreme für alle Arten von Kreisfunctionen. Ich verweile jedoch nicht bei diesen Anwendungen, so wie auch nicht bei denjenigen transcendenten Gleichungen, welche den algebraischen Formeln entsprechen, die sich auf die Zerfällung des allgemeineren Bruchs
\[ \frac{1}{p^{\mu}} \cdot \frac{1}{q^{\nu}} \cdot \frac{1}{r^{\varrho}} \EISdots{4} \]
beziehen; denn diese Untersuchungen sind nur als eine Vorbereitung zu denjenigen anzusehen, welche ich im folgenden Paragraphen in demselben Sinne \Pg{35:204}für elliptische Functionen anstellen werde. Wenn man übrigens das Additionstheorem für die Cotangente mit leichter Mühe und ohne weitere Elimination erhalten will, so kann man wie folgt verfahren. Obwohl die Summe $\EISsum\frac{1}{x+m}$ nicht unabhängig von der Anordnung ihrer Glieder convergirt, so gilt dies doch von der Summe
\[\EISsum\left\{\frac{1}{x+m} - \frac{1}{y+m}\right\} = (1, x) - (1, y).\]
Es läßt sich diese Eigenschaft schon daraus schließen, daß die erstere Summe $\EISsum\frac{1}{x+m}$ bei allen ihren Modificationen doch nur einen constanten, von $x$ unabhängigen Zuwachs\footnote{Denn $\nabla\EISsum\frac{1}{x+m} = \nabla\EISsum'\frac{1}{x+m}$, wo $\EISsum'$ nur diejenigen Werthe von $m$ umfaßt, deren analytischen Modul $> \boldsymbol{M}(x)$ ist, und $\EISsum'\frac{1}{x+m} = \EISsum'\frac{1}{m} - x\EISsum'\frac{1}{m^2} + x^2\EISsum'\frac{1}{m^3} - \mathrm{etc.}$, während $\nabla\EISsum'\frac{1}{m^2} = 0$, $\nabla\EISsum'\frac{1}{m^3} = 0$, u. s. w., folglich $\nabla\EISsum\frac{1}{x+m} = \nabla\EISsum'\frac{1}{m} = \nabla\EISsum^{*}\frac{1}{m}$.} erhalten kann; welcher sich also wieder aufheben muß, wenn man zwei dergleichen Reihen Glied um Glied von einander subtrahirt. Man kann diese Eigenschaft auch aus der Form des allgemeinen Gliedes
\[\frac{1}{x+m} - \frac{1}{y+m} = \frac{y-x}{(x+m)(y+m)}\]
beweisen. Bildet man daher das Product
\[\left\{\frac{1}{x+m} - \frac{1}{y+m}\right\}\left\{\frac{1}{x+n} - \frac{1}{y+n}\right\}\]
und summirt nach $m$ und $n$, so wird die hieraus hervorgehende Doppelsumme, welche
\[= ((1, x) - (1, y))^2\]
ist, auch unabhängig von der Anordnung der Glieder convergiren und man wird statt $m$ und $n$ neue Indices einführen dürfen. Entwickelt man jenes Product und zerfället es in Partialbrüche, so kommt, wenn $m$ und $n$ verschieden sind:
\begin{gather*}
\frac{1}{m-n}\left\{-\frac{1}{x+m} + \frac{1}{x+n} - \frac{1}{y+m} + \frac{1}{y+n}\right\} + \frac{1}{x-y+m-n}\left\{\frac{1}{x+m} - \frac{1}{y+n}\right\} \\
+ \frac{1}{y-x+m-n}\left\{\frac{1}{y+m} - \frac{1}{x+n}\right\}.
\end{gather*}
Wenn $m = n$ ist, so bleiben die beiden letzten Theile dieser Formel richtig; an die Stelle des ersten Theils tritt aber
\[\frac{1}{(x+m)^2} + \frac{1}{(y+m)^2};\]
\Pg{35:205}was eine einfache Summe nach $m$ hervorbringt. Führt man nun $m - n$ als neuen Index ein, summirt zuerst nach $m$, indem man $n$ unter der Form $m - (m - n)$ schreibt, berücksichtigt die Periodicität der Functionen, vermöge welcher alle vorkommenden Doppelsummen in Producte von einfachen Summen zerfallen, und summirt schließlich nach $m - n$, als zweitem Index, so erhält man
\begin{gather*}
(1, x - y)\{(1, x) - (1, y)\} + (1, y - x)\{(1, y) - (1, x)\} + (2, x) + (2, y), \;\; \mathrm{d.\ h.} \\
(2, x) + (2, y) + 2(1, x - y)\{1, x) - (1, y)\}.
\end{gather*}
Setzt man noch $-y$ an die Stelle von $y$, so hat man die Formel
\[
2(1, x + y)\{(1, x) + (1, y)\} = \{(1, x) + (1, y)\}^2 - (2, x) - (2, y).
\]
Da nun oben $(2, x) = (1, x)^2 + 3(2^*, 0) = (1, x)^2 + \pi^2$, $(2, y) = (1, y)^2 + \pi^2$ gefunden wurde, so erhält man endlich nach allen Reductionen:
\[
(1, x + y) = \frac{(1, x)(1, y) - 3(2^*, 0)}{(1, x) + (1, y)} = \frac{(1, x)(1, y) - \pi^2}{(1, x) + (1, y)},
\]
und, da $(1, x) = \pi\,\mathrm{cotang}\,\pi x$ war,
\[
\mathrm{cotang}(u + v) = \frac{\mathrm{cotang}\,u\;\mathrm{cotang}\,v - 1}{\mathrm{cotang}\,u + \mathrm{cotang}\,v}.
\]
Aus dieser Additionsformel lassen sich leicht der Ausdruck der Reihe $(1, x)$ und sodann auch der Ausdruck der übrigen Reihen $(2, x)$, $(3, x)$ u. s. w. durch Exponentialgrößen herleiten, so wie auch die Formeln
\[
\mathrm{tang}\,u = \frac{1}{\mathrm{cotang}\,u} = -\mathrm{cotang}\left(u + \frac{\pi}{2}\right) \quad \mathrm{und} \quad \frac{1}{\mathrm{sin}\,u} = \frac{1}{2}\left(\mathrm{cotang}\,\frac{u}{2} - \mathrm{cotang}\,\frac{u + \pi}{2}\right);
\]
welche letztern bei dem hier genommenen Ausgangspuncte dadurch eine besondere Wichtigkeit erhalten, daß sie zunächst einen rationalen Ausdruck des Sinus durch \emph{einförmige} Functionen darstellen.

Ich kehre zu dem Hauptgegenstande dieses Paragraphen zurück, der Ausführung der Multiplication und der Summation nach dem einen Index $m$ in den unendlichen Doppelproducten, resp. Doppelsummen, welche in dem Frühern betrachtet worden sind. Ich beginne mit den Doppelsummen von der Form
\[
\EISsum_{m,n} \frac{1}{(\alpha m + \beta n + \gamma)^{2g}}, \qquad \EISsum_{m,n} \frac{1}{(\alpha m + \beta n + \gamma)^{2g+1}}.
\]

Schreibt man in den Formeln (II.) und (III.) $\frac{\beta n + \gamma}{\alpha}$ an die Stelle von $x$ und multiplicirt die allgemeinen Glieder der Summe nach $m$ auf der linken Seite mit $\frac{1}{\alpha^{2g}}$ in (II.) und mit $\frac{1}{\alpha^{2g+1}}$ in (III.), so erhält man, abgesehn von den constanten Multiplicatoren, in welchen der Index $n$ nicht vorkommt, \Pg{35:206}$\EISsum_{m=-\infty}^{m=\infty} \dfrac{1}{(\alpha m + \beta n + \gamma)^{2g}}$ durch ein Aggregat von Functionen von der Form
\[ \frac{1}{\sin^2 \pi \dfrac{\beta n + \gamma}{\alpha}}, \qquad \frac{1}{\sin^4 \pi \dfrac{\beta n + \gamma}{\alpha}}, \qquad \frac{1}{\sin^6 \pi \dfrac{\beta n + \gamma}{\alpha}}, \quad \text{u. s. w.,} \]
und $\EISsum_{m=-\infty}^{m=\infty} \dfrac{1}{(\alpha m + \beta n + \gamma)^{2g+1}}$, wenn $g > 0$ ist, durch ein Aggregat von Functionen von der Form
\[ \frac{\cos \pi \dfrac{\beta n + \gamma}{\alpha}}{\sin^3 \pi \dfrac{\beta n + \gamma}{\alpha}}, \qquad \frac{\cos \pi \dfrac{\beta n + \gamma}{\alpha}}{\sin^5 \pi \dfrac{\beta n + \gamma}{\alpha}}, \qquad \frac{\cos \pi \dfrac{\beta n + \gamma}{\alpha}}{\sin^7 \pi \dfrac{\beta n + \gamma}{\alpha}}, \quad \text{u. s. w.} \]
ausgedrückt, während für $g = 0$
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{\alpha m + \beta n + \gamma} = \frac{\pi}{\alpha} \,\mathrm{cotang}\, \pi \frac{\beta n + \gamma}{\alpha} \]
ist. Setzt man, um abzukürzen $\dfrac{\pi \beta}{\alpha} = \eta$ und $\dfrac{\pi \gamma}{\alpha} = \xi$, so zeigt sich, daß alle nach $n$ auszuführenden Summationen in solche zerfallen, welche sich auf allgemeine Glieder von den Formen
\[ \frac{1}{\sin^{2g} (n \eta + \xi)}, \quad \mathrm{oder} \quad \frac{\cos (n \eta + \xi)}{\sin^{2g+1} (n \eta + \xi)} \quad \mathrm{oder} \quad \mathrm{cotang}\, (n \eta + \xi) \]
beziehen. Ich werde nun allgemein beweisen, daß jede Summe von der Form
\[ \EISsum_{n=-\infty}^{n=\infty} \frac{\cos^h (n \eta + \xi)}{\sin^g (n \eta + \xi)} \quad \mathrm{oder} \quad \EISsum_{n=-\infty}^{n=\infty} \frac{\sin^h (n \eta + \xi)}{\cos^g (n \eta + \xi)}, \]
wo $g$ und $h$ nicht negative ganze Zahlen sind, stets unäbhängig\Sic{230} von der Anordnung der Glieder convergirt, sobald nur $g > h$ ist. Die Summe $\EISsum \mathrm{cotang} (n \eta + \xi)$, und allgemein der Fall $g = h$, erfordert eine besondere Untersuchung. Wenn auch die Doppelreihen unmittelbar nur auf solche einfache Reihen von der obigen Form führen, in welchen der Sinus im Nenner steht und entweder $h = 0$ und $g$ gerade, oder $h = 1$ und $g$ ungerade ist, so hangen doch mittelbar alle jene einfachen Reihen für beliebige, nicht negative ganze Werthe von $g$ und $h$, welche der Bedingung $g \geqq h$ genügen, mit Doppelreihen von der hier betrachteten Form zusammen. Denn zunächst gehen diejenigen einfachen Reihen, welche den Sinus im Zähler und den Cosinus im Nenner haben, sogleich aus den andern, welche umgekehrt den Cosinus im Zähler und den Sinus im Nenner haben, hervor, wenn man $\xi + \dfrac{\pi}{2}$ an die Stelle von $\xi$ setzt; \Pg{35:207}also, wenn man in den Doppelsummen $\gamma + \frac{\alpha}{2}$ an die Stelle von $\gamma$ setzt, weil $\gamma = \frac{\alpha\xi}{\pi}$, also eine Vermehrung von $\xi$ um $\frac{\pi}{2}$ eine Vermehrung von $\gamma$ um $\frac{\alpha}{\pi} \cdot \frac{\pi}{2} = \frac{\alpha}{2}$ nach sich zieht. Steht nun die $h$te Potenz des Cosinus von $n\eta + \xi$ im Zähler des allgemeinen Gliedes der einfachen Summe, so kann man, wenn $h$ gerade ist, dieselbe in ein Aggregat von geraden Potenzen des Sinus, und wenn $h$ ungerade ist, in das Product von $\cos(n\eta + \xi)$ und einem solchen Aggregate zerlegen. Dividirt man nun jedesmal Zähler und Nenner mit derjenigen Potenz des Sinus, welche im Zähler steht, so zerfällt das allgemeine Glied in eine Summe von Gliedern, welche entweder sämmtlich die Einheit, oder sämmtlich die erste Potenz des Cosinus im Zähler und verschiedene Potenzen des Sinus im Nenner haben. Diejenigen Glieder, welche die Einheit im Zähler und eine gerade Potenz des Sinus im Nenner, oder den Cosinus im Zähler und eine ungerade Potenz des Sinus im Nenner haben, geben, nach $n$ summirt, Reihen, welche, wie wir gesehen haben, unmittelbar aus den hier betrachteten Doppelreihen vermöge der nach $m$ ausgeführten Summation entspringen. Es bleiben noch diejenigen Reihen übrig, deren allgemeine Glieder die Einheit im Zähler und eine ungerade Potenz des Sinus im Nenner, oder den Cosinus im Zähler und eine gerade Potenz des Sinus im Nenner enthalten. Die allgemeinen Glieder von einer dieser letzteren beiden Formen werden nach der Formel
\[ \frac{1}{\sin x} = \frac{1}{2}\left(\mathrm{cotang}\,\frac{x}{2} - \mathrm{cotang}\,\frac{x + \pi}{2}\right) \]
und denjenigen Formeln, welche aus dieser durch wiederholte Differentiationen nach $x$ hervorgehen, in solche allgemeine Glieder zerlegt, welche $\cos\frac{n\eta + \xi}{2}$ oder $\cos\frac{n\eta + \xi + \pi}{2}$ und respective die Einheit im Zähler und eine ungerade und resp. eine gerade Potenz von $\sin\frac{n\eta + \xi}{2}$ oder $\sin\frac{n\eta + \xi + \pi}{2}$ im Nenner enthalten, und die betreffenden einfachen Summen nach $n$ gehen demnach aus solchen Doppelsummen hervor, in welchen $2\alpha$ an die Stelle von $\alpha$ (oder, was dasselbe besagt, $\frac{\beta}{2}$ an die Stelle von $\beta$) getreten ist, und welche ihr drittes Element $\gamma$ theils unverändert, theils $\gamma + \alpha$ an dessen Stelle enthalten; wie man sogleich ersieht, wenn man den Zusammenhang zwischen $\eta$ und $\xi$ einerseits und $\alpha$, $\beta$, $\gamma$ andrerseits berücksichtigt und hiernach die Modificationen sucht, welche die \Pg{35:208}letzteren erleiden, wenn $\eta$ und $\xi$ entweder in $\frac{\eta}{2}$ resp. $\frac{\xi}{2}$, oder in $\frac{\eta}{2}$ resp. $\frac{\xi+\pi}{2}$ übergehen.

Die Convergenz der Reihen nach $n$, in welchen $g > h$ ist, wird dadurch nachgewiesen, daß man eine geometrische Reihe angiebt, deren sogenannter Exponent, d. h. der Quotient aus irgend einem Gliede in das vorhergehende, unter der Einheit liegt, und welche nicht stärker convergirt, als die Summe der Moduln der Glieder der vorgelegten Reihe. Schreibt man für das allgemeine Glied seinen Ausdruck durch Exponentialfunctionen und läßt hierbei die ganz unwesentliche Potenz von $i$ weg, so kommt
\[ \frac{(e^{(n\eta+\xi)i} + e^{-(n\eta+\xi)i})^h}{(e^{(n\eta+\xi)i} - e^{-(n\eta+\xi)i})^g}. \]
Zunächst beachte man, daß dieser Ausdruck in einen ganz ähnlichen übergeht, wenn man $-n$ an die Stelle von $n$ setzt; nur tritt dann $-\xi$ an die Stelle von $\xi$, während die beiden Summanden im Zähler und der Minuendus und Subtrahendus im Nenner ihre Rollen vertauschen. Man erleichtert daher die Untersuchung, wenn man $n$ nur positive Werthe durchlaufen läßt; nachher hat man dann nur noch eine ganz ähnliche zweite Reihe zu betrachten, welche sich von der ersten lediglich durch den Werth von $\xi$ unterscheidet. Wenn $n$ positiv ist, so convergirt die Exponentialfunction
\[ e^{(n\eta+\xi)i} \pm e^{-(n\eta+\xi)i} \]
für $n = \infty$, entweder gegen $e^{(n\eta+\xi)i}$ oder gegen $\pm e^{-(n\eta+\xi)i}$, je nachdem der reelle Theil von $\eta i$ positiv oder negativ ist; in beiden Fällen convergirt also diese Exponentialfunction gegen
\[ \pm e^{\pm(n\eta+\xi)i}, \]
wenn man das doppelte Zeichen im Exponenten stets so bestimmt, daß der reelle Theil von $\pm\eta i$ positiv, oder was dasselbe ist, der Coëfficient von $i$ in $\pm\eta$, welcher wegen $\eta = \frac{\pi\beta}{\alpha}$ wesentlich von Null verschieden ist, negativ wird. Das allgemeine Glied der vorgelegten Summe convergirt daher für $n = \infty$ gegen
\[ \pm\frac{e^{\pm h(n\eta+\xi)i}}{e^{\pm g(n\eta+\xi)i}} = \pm e^{\pm(h-g)(n\eta+\xi)i}, \]
und der Modul des allgemeinen Gliedes convergirt gegen
\[ \boldsymbol{M}(e^{\pm(h-g)(n\eta+\xi)i}); \]
d. h. der Quotient aus dem Modul des allgemeinen Gliedes und dem eben geschriebenen \Pg{35:209}Ausdrucke kann der Einheit so nahe gebracht werden, als man will, wenn man $n$ hinlänglich groß annimmt. Der Quotient aus den beiden Werthen, welche der Modul des allgemeinen Gliedes der vorgelegten Reihe annimmt, wenn man $n+1$ und $n$ für den Index setzt, convergirt daher gegen den Quotienten der beiden Moduln
\[ \boldsymbol{M}\left(e^{\pm(h-g)[(n+1)\eta+\xi]i}\right) : \boldsymbol{M}\left(e^{\pm(h-g)(n\eta+\xi)i}\right), \]
also gegen $\boldsymbol{M}(e^{\pm(h-g)\eta i})$, und die Convergenz derjenigen Reihe, welche aus der vorgelegten hervorgeht, wenn man statt aller Glieder ihre analytischen Moduln setzt, wird mithin von einer gewissen Stelle ab mit der Convergenz der geometrischen Reihe vergleichbar, in welcher der Quotient aus irgend einem Gliede durch das vorhergehende um so wenig als man will über $\boldsymbol{M}(e^{\pm(h-g)\eta i})$ fällt. Der reelle Theil von $\pm\eta i$ ist positiv, $h-g$ ist nach der Voraussetzung negativ, also der reelle Theil des Exponenten $\pm(h-g)\eta i$ negativ, und da allgemein $\boldsymbol{M}(e^{u+vi}) = \boldsymbol{M}(e^{u}) = e^{u} < 1$, so oft $u$ negativ ist, so hat man $\boldsymbol{M}(e^{\pm(h-g)\eta i}) < 1$, und somit ist die Convergenz der vorgelegten Reihe und zugleich ihre Unabhängigkeit von der Anordnung der Glieder außer Zweifel gestellt. Man sieht zugleich aus dieser Betrachtung, daß die vorgelegte Reihe wesentlich divergent sein müßte, wenn $g < h$ ist; für $g = h$ stimmt die Reihe der Moduln in Bezug auf Convergenz zuletzt, d. h. im Unendlichen, mit einer geometrischen Reihe mit dem Exponenten $= 1$ überein, und die Convergenz der vorgelegten Reihe, wenn sie Statt findet, hangt von der Anordnung ihrer Glieder ab.

Zerlegt man, wenn $g = h$ ist, die $h$te Potenz des Cosinus im Zähler nach der oben vorgeschriebenen Regel entweder in Potenzen des Sinus oder in das Product aus $\cos(n\eta+\xi)$ und Potenzen des Sinus, je nachdem $h$ gerade oder ungerade ist, und zerfället das allgemeine Glied in seine einzelnen Termen, indem man jeden Term des Zählers einzeln durch den Nenner $\sin^{h}(n\eta+\xi)$ dividirt, so sieht man, daß zu den Gliedern, deren Summation durch das Vorhergehende schon erledigt ist, nur noch, entsprechend den beiden eben unterschiedenen Fällen eines geraden oder eines ungeraden Werthes von $h$, entweder eine \emph{Constante}, oder ein Glied wie $\frac{\cos(n\eta+\xi)}{\sin(n\eta+\xi)} = \mathrm{cotang}(n\eta+\xi)$ hinzutritt. Da nun eine Constante nicht als allgemeines Glied einer convergenten (unendlichen) Summe auftreten kann, so muß der Fall eines geraden Werthes von $h$, welcher stets eine divergente Reihe involvirt, ausgeschlossen werden und es bleibt nur noch die Betrachtung der einen Summe übrig, deren allgemeines \Pg{35:210}Glied $\mathrm{cotang}(n\eta+\xi)$ ist. Die Reihe $\EISsum\mathrm{cotang}(n\eta+\xi)$ gehört zu denjenigen convergenten Reihen, welche mit der größten Vorsicht behandelt werden müssen; denn da ihre Glieder im Unendlichen nicht gegen Null, sondern für $n=\infty$ resp. $n=-\infty$ gegen zwei einander entgegengesetzte von Null verschiedene Grenzen convergiren, so ändert die Reihe bei der geringsten Verschiebung der Glieder ihren Werth. Die Convergenz dieser Reihe, wenn man in ihr je zwei Glieder, welche entgegengesetzten Werthen von $n$ entsprechen, zusammenfaßt, läßt sich indessen mit leichter Mühe darthun, indem sich bei dieser Anordnung der Glieder die Reihe auf das Frühere zurückführen und wiederum mit einer geometrischen vergleichen läßt. Man hat
\[
\mathrm{cotang}(\xi+n\eta)+\mathrm{cotang}(\xi-n\eta) = \frac{\sin 2\xi}{\sin(\xi+n\eta)\sin(\xi-n\eta)},
\]
also ist nur die Convergenz der folgenden Reihe zu untersuchen:
\[
\EISsum_{n=1}^{n=\infty}\frac{1}{\sin(\xi+n\eta)\sin(\xi-n\eta)}.
\]
Diese Reihe convergirt in der That unabhängig von der Anordnung der Glieder, und auch dann noch, wenn man statt aller Glieder deren analytische Moduln setzt; denn da schon durch das Frühere die Convergenz der beiden Reihen
\[
\EISsum_{n=1}^{n=\infty}\frac{1}{\boldsymbol{M}\sin(\xi+n\eta)} \quad \mathrm{und} \quad \EISsum_{n=1}^{n=\infty}\frac{1}{\boldsymbol{M}\sin(\xi-n\eta)}
\]
festgestellt ist, so ist die a fortiori Statt findende Convergenz der in Rede stehenden Reihe
\[
\EISsum_{n=1}^{n=\infty}\frac{1}{\boldsymbol{M}\sin(\xi+n\eta)\,\boldsymbol{M}\sin(\xi-n\eta)}
\]
einleuchtend; und zwar wird letztere mit einer geometrischen Reihe vergleichbar sein, deren Exponent gleich dem Producte der Exponenten derjenigen geometrischen Reihen ist, mit welchen die beiden obigen Reihen im Unendlichen übereinstimmen.

Um noch ein Wort über diejenigen Werthe von $\xi$ hinzuzufügen, für welche die Functionen, die durch die hier betrachteten Reihen dargestellt sind, discontinuirlich werden: so kann man nicht eigentlich sagen, daß die Reihen für solche Werthe divergent wären, sondern es kommt nur ein einziges Glied in ihnen vor, welches unendlich wird und welches allein die Discontinuität der Function verursacht; nach dessen Wegnahme bildet der Rest immer noch eine convergente Summe.

\leavevmode \Pg{35:211}Nach diesen Convergenzbetrachtungen gehe ich zu den Folgerungen über, welche für die durch Summation der Doppelreihen nach dem einen Index gewonnenen einfachen Reihen hervorgehen, wenn man die Resultate dieses Paragraphen mit den Untersuchungen des vorhergehenden in Verbindung setzt. Da wir im vorhergehenden Paragraphen die Modificationen, welche $\alpha$, $\beta$, $\gamma$ und die Doppelsummen selbst, durch Transformation der Indices erleiden, ausführlich auseinandergesetzt haben, und da die hier gefundenen einfachen Summen nur von den beiden Elementen $\eta$ und $\xi$ abhängen, deren Verknüpfung mit $\alpha$, $\beta$, $\gamma$ durch die sehr einfachen Relationen
\[ \eta = \frac{\pi\beta}{\alpha} = \pi\omega, \qquad \xi = \frac{\pi\gamma}{\alpha} \tag*{($\eta$.)} \]
festgesetzt ist, so lassen sich die Theoreme, zu welchen die erwähnte Vergleichung führt, sehr leicht und unmittelbar aussprechen, sobald man nur die den Modificationen von $\alpha$, $\beta$, $\gamma$ entsprechenden Veränderungen von $\eta$ und $\xi$ aus den Relationen ($\eta$.) berechnet.

Um mich hierbei kürzer fassen zu können, will ich den Begriff der \emph{Substitution} durch ein besonderes Zeichen, z. B. durch das Zeichen $\backsim$ darstellen, dessen Einführung bei vielen Untersuchungen dringend nöthig ist, sobald es sich um die Betrachtung der Werthe handelt, in welche Ausdrücke übergehen, wenn andere Ausdrücke, von welchen die ersteren Functionen sind, ihre Form oder ihren Werth ändern. Dieses Zeichen $\backsim$, welches eine Menge von Worten erspart, heißt im Vorsatze (Hypothesis): „Wenn anstatt des zur Linken des Zeichens stehenden der zur Rechten befindliche Ausdruck gesetzt wird,” und im Nachsatze, in der Folgerung (Thesis): „So geht die linke Seite in die rechte über.” Z. B. der Satz, wenn $\boldsymbol{A} \backsim \boldsymbol{B}$, so ist $\boldsymbol{C} \backsim \boldsymbol{D}$ heißt: wenn man $\boldsymbol{B}$ an die Stelle von $\boldsymbol{A}$ setzt, also, wenn man $\boldsymbol{A}$ in $\boldsymbol{B}$ übergehen läßt, so geht $\boldsymbol{C}$ in $\boldsymbol{D}$ über, oder so tritt $\boldsymbol{D}$ an die Stelle von $\boldsymbol{C}$. Des Gleichheitszeichens kann man sich zu diesem Zwecke nicht füglich bedienen, da das Setzen zweier Ausdrücke statt einander in eine Formel, in der Absicht die Modification der Formel zu untersuchen, durchaus keine Gleichheit der für einander gesetzten Größen bedingt, und da namentlich häufig Größen statt einander gesetzt werden, welche ihrer Form nach nie einander gleich sein können; wie es z. B., wenn man $m + 1$ an die Stelle von $m$ zu setzen hätte, jedenfalls unpassend wäre, deshalb $m = m + 1$ zu schreiben; während die Formel $m \backsim m + 1$ diesen Begriff oder hier diese Forderung sehr gut ausdrückt. Übrigens lassen sich diese Substitutionsformeln, wie unmittelbar aus ihrer Bedeutung hervorgeht \Pg{35:212}, ganz wie Gleichungen behandeln, indem man auf beiden Seiten des Zeichens gleiche Operationen vornehmen, mehrere Formeln durch beliebige Operationen verknüpfen darf, u. s. w.; nur darf man nie, was bei Gleichungen erlaubt ist, die beiden Seiten einer Formel mit einander vertauschen, sondern man muß stets die linke und die rechte Seite genau von einander unterscheiden\footnote{Man könnte dieses Verhalten gar nicht unpassend durch das Zeichen selbst anschaulich machen, wenn man z. B. einen liegenden Pfeil wählte, der, je nachdem sich seine Spitze nach der rechten oder nach der linken Seite wendet, anzeigte, ob die rechte Seite für die linke oder die linke für die rechte substituirt werden soll; da jedoch dergleichen Charactere im Druck schwer darzustellen sind, wenn sie häufig wiederkehren, so mag es bei dem obigen Zeichen sein Bewenden haben. Übrigens findet man selten Gehör, wenn man die Wichtigkeit der Bezeichnung eines solchen Begriffs a priori demonstriren will und man muß dem practischen Gebrauche den Nachweis der Nützlichkeit des Zeichens überlassen.}.

Bei der im vorigen Paragraphen zuerst angewandten Transformation der Indices $m \backsim m + \lambda$, $n \backsim n + \nu$ blieben $\alpha$ und $\beta$ unverändert, während $\gamma \backsim \gamma + \lambda\alpha + \nu\beta$ war, die Doppelsummen blieben selbst unverändert, bis auf diejenige, deren Exponent $= 1$, und welche den Zuwachs $\nabla = \delta\frac{2\nu\pi i}{\alpha}$ erhält. Da $\alpha$ und $\beta$ sich nicht ändern, so bleiben auch $\omega = \frac{\beta}{\alpha}$ und $\eta = \frac{\pi\beta}{\alpha}$ unverändert, während $\xi = \frac{\pi\gamma}{\alpha} \backsim \frac{\pi(\gamma + \lambda\alpha + \nu\beta)}{\alpha} = \xi + \lambda\pi + \nu\eta$. Alle in diesem Paragraphen durch Summation gewonnenen Formeln lassen sich in die folgende zusammenziehen:
\[
\EISsum\EISsum\frac{1}{(\alpha m + \beta n + \gamma)^g} = \frac{(-1)^{g-1}\pi^g}{1\pdot 2\EISdots{4}(g-1)\alpha^g}\EISsum\frac{\partial^{g-1}\mathrm{cotang}\,(n\eta + \xi)}{\partial\xi^{g-1}}. \tag*{(IV.)}
\]
Man erhält folglich, wenn $g > 1$ ist,
\[
\EISsum_{n}\frac{\partial^{g-1}\mathrm{cotang}\,(n\eta + \xi')}{\partial\xi^{g-1}} = \EISsum_{n}\frac{\partial^{g-1}\mathrm{cotang}\,(n\eta + \xi)}{\partial\xi^{g-1}},
\]
und für $g = 1$,
\[
\frac{\pi}{\alpha}\EISsum\mathrm{cotang}\,(n\eta + \xi') = \frac{\pi}{\alpha}\EISsum\mathrm{cotang}\,(n\eta + \xi) + \delta\frac{2\nu\pi i}{\alpha},
\]
folglich
\[
\EISsum\mathrm{cotang}\,(n\eta + \xi') = \EISsum\mathrm{cotang}\,(n\eta + \xi) + 2\delta\nu i,
\]
wenn $\xi' = \xi + \lambda\pi + \nu\eta$ und $\delta = -1$ oder $= +1$, je nachdem der Coëfficient von $i$ in $\omega = \frac{\beta}{\alpha}$ positiv oder negativ ist. Diese Resultate können in folgendem Theorem vereinigt werden:

\leavevmode \Pg{35:213}\emph{A}. „Die Summen von der Form $\EISsum \frac{\partial^{g-1}\mathrm{cotang}(n\eta + \xi)}{\partial \xi^{g-1}}$ sind, als Functionen von $\xi$ betrachtet, doppelt periodisch, wenn $g > 1$ ist, und haben die beiden Moduln der Periodicität $\pi$ und $\eta$; d. h. sie bleiben ungeändert, wenn $\xi$ um $\lambda\pi + \nu\eta$ wächst; für $g = 1$ sind sie noch einfach periodisch in Bezug auf den Modul $\pi$, erhalten aber im Allgemeinen den Zuwachs $2\delta\nu i = \pm 2\nu i$, wenn $\xi$ um $\lambda\pi + \nu\eta$ wächst.”

Diese Eigenschaften liegen ziemlich an der Oberfläche; denn die Periodicität nach $\pi$ ergiebt sich unmittelbar daraus, daß jedes Glied der Reihen schon eine periodische Function mit dem Modul $\pi$ ist, und die Periodicität nach $\eta$ geht daraus hervor, daß für $g > 1$ die Reihen von der Anordnung der Glieder unabhängig sind, so daß man $n \backsim n + 1$ setzen kann, wodurch $\xi \backsim \xi + \eta$ wird; wegen des Zuwachses $\pm 2i$ für den Fall $g = 1$ verweise ich auf die Bemerkung am Schlusse. Die Eigenschaften, zu welchen ich sogleich übergehen werde, und welche der zweiten der beiden im vorigen Paragraphen angewandten Transformations-Arten der Indices entsprechen, sind verborgener, und wenn man nicht den hier eingeschlagenen Weg verfolgen will, so erfordert ihre Ermittelung sehr tiefliegende Untersuchungen, welche dennoch nicht die wahre Metaphysik derselben einsehen lassen. Man bemerke übrigens die bei dieser Gelegenheit hervortretende zweifache Darstellungs-Art der doppelt periodischen Functionen. Bei der ersten Darstellung, durch die Doppelsummen, werden in einer algebraischen Function, welche nichts von Periodicität besitzt, statt des Variabeln $\gamma$ alle doppelt unendlich vielen Ausdrücke von der Form $\gamma + m\alpha + n\beta$ gesetzt, und wenn die Doppelreihe, welche alle hieraus hervorgehenden Werthe umfaßt, unabhängig von der Anordnung der Glieder convergirt, oder wenigstens ihre Summe nicht ändert, wenn man die beiden Indices um constante ganze Zahlen vermehrt, so geht die Doppelsumme für jede Vermehrung von $\gamma$ um irgend ein Vielfaches von $\alpha$ und irgend ein Vielfaches von $\beta$ in sich selbst zurück. Bei der zweiten Darstellung\Sic{231}-Art, durch einfache Reihen, ist die erzeugende Function, wie hier die Cotangente, nebst ihrem Differentialquotienten, selbst schon eine einfach periodische Function, und in dieser werden für den Variabeln alle Glieder $\xi + n\eta$ einer einfachen arithmetischen Reihe gesetzt; convergirt die hieraus entspringende Summe unabhängig von der Anordnung der Glieder, oder ändert sie sich wenigstens nicht, wenn alle Glieder um eine Stelle fortrücken, so kommt die zweite Periode dadurch hinein, daß dem Übergange von $m \backsim m\Sic{232} + 1$ \Pg{35:214}der von $\xi \backsim \xi + \eta$ entspricht. Zu diesen beiden Darstellungs-Arten der doppelt periodischen Functionen, welche characterisch\Sic{233} sind, gesellt sich diejenige ebenfalls characteristische, welche \emph{Jacobi} besonders hervorgehoben hat; nämlich durch den Quotienten zweier Functionen, welche zugleich einen eigentlichen und einen uneigentlichen Modul der Periodicität haben: Zähler und Nenner sind Reihen, deren allgemeines Glied einfach periodisch ist und bei welchen, wenn man das Argument um einen zweiten Variabeln ändert, ein und derselbe Factor im Zähler und Nenner heraustritt, welcher sich dann durch die Division forthebt. Durch dieses Fortheben des im Zähler und Nenner gleichzeitig heraustretenden Factors kommt die zweite Periode hinein, während die erste Periode schon durch die Periodicität der allgemeinen Glieder der Reihen im Zähler und Nenner bedingt ist. Es scheint schwer zu entscheiden, welcher der erwähnten drei Darstellungs-Arten der doppelten Periodicität der Vorzug zu geben sei; sie nehmen jede ein eigenthümliches Interesse für sich in Anspruch; jedenfalls scheint der ersten, durch die Doppelsummen, wegen ihres \emph{symmetrischen Verhaltens in Bezug auf die beiden Perioden,} welches man bei den andern beiden vermißt, eine besondere Wichtigkeit zuzuschreiben.

Bei der zweiten Transformations-Art der Indices $m \backsim \lambda m + \mu n$, $n \backsim \nu m + \varrho n$ wird $\alpha \backsim \lambda\alpha + \nu\beta = \alpha'$, $\beta \backsim \mu\alpha + \varrho\beta = \beta'$; $\gamma$ bleibt unverändert: hieraus folgt $\omega \backsim \frac{\mu\alpha + \varrho\beta}{\lambda\alpha + \nu\beta} = \frac{\mu + \varrho\omega}{\lambda + \nu\omega} = \omega'$ und $\xi \backsim \frac{\pi\gamma}{\lambda\alpha + \nu\beta} = \frac{\xi}{\lambda + \nu\omega} = \xi'$; man erhält daher aus (IV.)
\[ \frac{1}{\alpha'^{g}}\EISsum\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega' + \xi')}{\partial\xi'^{g-1}} = \frac{1}{\alpha^{g}}\EISsum\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega + \xi)}{\partial\xi^{g-1}} + \frac{(-1)^{g-1}1\pdot 2\EISdots{4}g - 1}{\pi^{g}}\pdot\nabla, \]
wo $\nabla = -\delta\frac{2\nu\pi i}{\alpha\alpha'}\gamma$, wenn $g = 1$, $\nabla = \delta\frac{2\nu\pi i}{\alpha\alpha'}$, wenn $g = 2$, und $\nabla = 0$, wenn $g > 2$ ist. Schreibt man demnach
\[ \EISsum\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega' + \xi')}{\partial\xi'^{g-1}} = \left(\frac{\alpha'}{\alpha}\right)^{g}\EISsum\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega + \xi)}{\partial\xi^{g-1}} + \varDelta, \]
so wird
\begin{align*}
\varDelta &= -\delta\frac{2\nu\gamma i}{\alpha} = \frac{-\delta}{\pi}2\nu\xi i, \quad \mathrm{wenn}\; g = 1,\\
\varDelta &= \frac{-\delta}{\pi}\cdot\frac{2\nu\alpha' i}{\alpha} = \frac{-2\delta\nu i}{\pi}(\lambda + \nu\omega), \quad \mathrm{wenn}\; g = 2,
\end{align*}
und $\varDelta = 0$, wenn $g > 2$. Setzt man noch $\left(\frac{\alpha'}{\alpha}\right)^{g} = (\lambda + \nu\omega)^{g}$ in die Formel, so kommen nirgends mehr $\alpha$, $\beta$, $\gamma$ vor, sondern nur noch $\omega$ und $\xi$, und man hat folgendes Theorem:

\leavevmode \Pg{35:215}\emph{B}. „Die in der Form $\Sigma\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega+\xi)}{\partial\xi^{g-1}}$ enthaltenen Reihen, in welchen $\omega$ einen beliebigen, nicht reellen, $\xi$ einen ganz beliebigen complexen Werth hat, ändern sich nicht wesentlich, wenn man irgend vier ganze, der Bedingung $\lambda\varrho-\mu\nu=\pm1$ genügende ganze Zahlen $\lambda, \mu, \nu, \varrho$ wählt und $\omega'=\frac{\mu+\varrho\omega}{\lambda+\nu\omega}$ an die Stelle von $\omega$ und gleichzeitig $\xi'=\frac{\xi}{\lambda+\nu\omega}$ an die Stelle von $\xi$ setzt: sie erlangen dadurch nur den Factor $(\lambda+\nu\omega)^g$ und den Zuwachs $\varDelta$, welcher letztere $=\frac{-2\delta\nu i}{\pi}\xi$, $=\frac{-2\delta\nu i}{\pi}(\lambda+\nu\omega)$, oder $=0$ ist, je nachdem $g=1$, $g=2$ oder $g>2$ ist, während $-\delta$ das Vorzeichen des Coëfficienten von $i$ in $\omega$ bedeutet.”

Um zu der Ausführung der Multiplication nach $m$ in den unendlichen Doppelproducten überzugehen, setze man in (I.) $\gamma\Sic{234} \backsim \beta n+\gamma$. Fügt man zu den bei den Summen eingeführten Bezeichnungen
\[ \eta=\frac{\pi\beta}{\alpha}=\pi\omega \quad \mathrm{und} \quad \xi=\frac{\pi\gamma}{\alpha} \quad \mathrm{noch} \quad y=\frac{\pi x}{\alpha} \quad \mathrm{hinzu}, \]
so kommt
\[ \EISprod_{m=-\infty}^{m=\infty}\left\{1-\frac{x}{\alpha m+\beta n+\gamma}\right\}=\frac{\sin(n\eta+\xi-y)}{\sin(n\eta+\xi)}=\frac{e^{(n\eta+\xi-y)i}-e^{-(n\eta+\xi-y)i}}{e^{(n\eta+\xi)i}-e^{-(n\eta+\xi)i}}, \]
folglich
\begin{align*}
\EISprod_{n=-\infty}^{n=\infty}\EISprod_{m=-\infty}^{m=\infty}\left\{1-\frac{x}{\alpha m+\beta n+\gamma}\right\} &= \EISprod_{n=-\infty}^{n=\infty}\frac{\sin(n\eta+\xi-y)}{\sin(n\eta+\xi)} \\
&= \EISprod_{n=-\infty}^{n=\infty}\frac{e^{(n\eta+\xi-y)i}-e^{-(n\eta+\xi-y)i}}{e^{(n\eta+\xi)i}-e^{-(n\eta+\xi)i}}.
\end{align*}
Setzt man $e^{\eta i}=p$, $e^{\xi i}=\zeta$, $e^{yi}=z$, so wird das allgemeine Glied des einfachen Products nach $n$:
\[ \frac{p^n\zeta z^{-1}-p^{-n}\zeta^{-1}z}{p^n\zeta-p^{-n}\zeta^{-1}}, \]
welchem man entweder die Form $z^{-1}\frac{1-p^{-2n}\zeta^{-2}z^2}{1-p^{-2n}\zeta^{-2}}$, oder die Form
\[ z\cdot\frac{1-p^{2n}\zeta^2z^{-2}}{1-p^{2n}\zeta^2} \]
geben muß, je nachdem der analytische Modul von $p$ größer oder kleiner als Eins ist. $\boldsymbol{M}(p)=\boldsymbol{M}(e^{\eta i})$ kann nie gleich Eins sein, weil $\eta$ imaginär, also der reelle Theil von $\eta i$ von Null verschieden ist; übrigens ist $\boldsymbol{M}(p)>1$ oder $\boldsymbol{M}(p)<1$, je nachdem der reelle Theil von $\eta i$ positiv oder negativ, \Pg{35:216}also je nachdem der Coëfficient von $i$ in $\omega$ negativ oder positiv, und je nachdem $\delta = +1$ oder $\delta = -1$ ist; es ist daher $\boldsymbol{M}(p)^{-\delta}$ stets $< 1$, und setzt man $p^{-\delta} = e^{-\delta\eta i} = q = e^{-\delta\frac{\pi\beta i}{\alpha}}$, was mit der von \emph{Jacobi} eingeführten Bezeichnung übereinstimmt, so ist $\boldsymbol{M}(q)$ stets $< 1$, und man kann das allgemeine Glied in den beiden Formen
\[ z^{\mp\delta}\,\frac{1 - q^{\pm 2n}\zeta^{\mp 2\delta}z^{\pm 2\delta}}{1 - q^{\pm 2n}\zeta^{\mp 2\delta}} \]
schreiben, wo entweder alle oberen oder alle unteren Zeichen zugleich gelten; man nimmt die oberen oder die unteren Zeichen, je nachdem der Index $n$ positiv oder negativ ist. Thut man Dies und nimmt dann jedesmal zwei Factoren zusammen, deren Indices entgegengesetzte Werthe haben, so erhält man
\begin{gather*}
\frac{(1 - q^{2n}\zeta^{-2\delta}z^{2\delta})(1 - q^{2n}\zeta^{2\delta}z^{-2\delta})}{(1 - q^{2n}\zeta^{-2\delta})(1 - q^{2n}\zeta^{2\delta})} \\
= (1 - q^{2n}\zeta^{2}z^{-2})(1 - q^{2n}\zeta^{-2}z^{2}) : (1 - q^{2n}\zeta^{2})(1 - q^{2n}\zeta^{-2}),
\end{gather*}
wo $n$ nur positive Werthe erhält; für $n = 0$ kommt
\[ \frac{\zeta z^{-1} - \zeta^{-1}z}{\zeta - \zeta^{-1}}. \]
Man sieht daher, daß das Resultat der Multiplication nach $m$ der Quotient zweier einfachen Producte wird, deren jedes die Form
\begin{gather*}
(\zeta - \zeta^{-1})\EISprod_{n=1}^{n=\infty}(1 - q^{2n}\zeta^{2})\EISprod_{n=1}^{n=\infty}(1 - q^{2n}\zeta^{-2}) \\
= (\zeta - \zeta^{-1})(1 - q^{2}\zeta^{2})\left(1 - \frac{q^{2}}{\zeta^{2}}\right)(1 - q^{4}\zeta^{2})\left(1 - \frac{q^{4}}{\zeta^{2}}\right)\EISdots{4} = \chi(\zeta)
\end{gather*}
hat, und deren Convergenz für jeden Werth von $\zeta$ leicht daraus folgt, daß $\boldsymbol{M}(q) < 1$ ist. Man erhält nämlich, wenn man die Function $\chi(\zeta)$ einführt:
\begin{align*}
\EISprod_{m,n}\left(1 - \frac{x}{\alpha m + \beta n + \gamma}\right) &= \frac{\chi\left(\frac{\zeta}{z}\right)}{\chi(\zeta)} = \frac{\chi\left(\frac{z}{\zeta}\right)}{\chi\left(\frac{1}{\zeta}\right)} = -\frac{\chi\left(\frac{z}{\zeta}\right)}{\chi(\zeta)} \tag*{(V.)} \\
&= \frac{\chi(e^{(y-\xi)i})}{\chi(e^{-\xi i})} = \frac{\chi\left(e^{\frac{x-\gamma}{\alpha}\pi i}\right)}{\chi\left(e^{-\frac{\gamma}{\alpha}\pi i}\right)}.
\end{align*}

Die Entwicklung der einfachen Producte von der Form $\chi(\zeta)$ in Reihen, welche sowohl nach positiven, als negativen Potenzen von $\zeta$ fortschreiten und die von \emph{Jacobi} sogenannten $\varTheta$ Functionen bilden, findet sich ausführlich in \emph{Jacobi's} „Fundamenta nova etc.”, und ich kann mich hier wegen Mangel an \Pg{35:217}Raum nicht bei derselben aufhalten, und beschränke ich mich auf die Bemerkung, daß man die im Folgenden für die Functionen $\chi(\zeta)$ abgeleiteten Eigenschaften sogleich auf die $\varTheta$ Functionen übertragen kann, welche die Entwicklungen jener sind.

Bezeichnet man das unendliche Doppelproduct, als Function von $x$ und $\gamma$ betrachtet, durch $f(x, \gamma)$, so hat man, da aus $m \backsim m + g$, $n \backsim n + h$, wo $g$ und $h$ irgend zwei ganze Zahlen sind, $\gamma \backsim \gamma + g\alpha + h\beta$ folgt, nach den im vorigen Paragraphen angestellten Untersuchungen die Fundamentalformel
\[ f(x, \gamma + g\alpha + h\beta) = e^{-\delta\frac{2h\pi i}{\alpha}x} f(x, \gamma). \tag*{(VI.)} \]
Bei der betreffenden Substitution bleiben $\eta = \frac{\pi\beta}{\alpha}$ und $y = \frac{\pi x}{\alpha}$, also auch $q$ und $z$ unverändert, während
\[ \xi = \frac{\pi\gamma}{\alpha} \backsim \frac{\pi\gamma}{\alpha} + g\pi + h\frac{\beta\pi}{\alpha}, \qquad \zeta \backsim (-1)^g e^{h\eta i}\zeta = (-1)^g q^{-\delta h}\zeta, \]
also kommt durch Verbindung von (V.) und (VI.), wenn man noch $h \backsim \delta h$ setzt:
\[ \frac{\chi\left(q^h \cdot \frac{z}{\zeta}\right)}{\chi\left(\frac{q^h}{\zeta}\right)} = z^{-2h} \cdot \frac{\chi\left(\frac{z}{\zeta}\right)}{\chi\left(\frac{1}{\zeta}\right)}. \]
Setzt man demnach $z \backsim \zeta z$ und
\[ \chi(q^h z) = \boldsymbol{C} \cdot z^{-2h}\chi(z), \]
so hangt $\boldsymbol{C}$ nicht von $z$ ab und kann aus einem speciellen Werthe von $z$ bestimmt werden. Es sei zunächst $h = 1$ und man setze $z = q^{-\frac{1}{2}}$, so erhält man $\chi(q^{\frac{1}{2}}) = \boldsymbol{C}q\chi(q^{-\frac{1}{2}})$. Nun ist allgemein $\chi(\zeta^{-1}) = -\chi(\zeta)$, weil alle Factoren von $\chi(\zeta)$ bis auf den ersten paarweise aus einander dadurch hervorgehen, daß man $\zeta^{-1}$ statt $\zeta$ schreibt, und nur der erste $\zeta - \zeta^{-1}$ durch diese Substitution sein Zeichen wechselt; also erhält man $\boldsymbol{C}q = \chi(q^{\frac{1}{2}}) : \chi(q^{-\frac{1}{2}}) = -1$, $\boldsymbol{C} = -q^{-1}$, $\chi(qz) = -q^{-1}z^{-2}\chi(z)$. Allgemein kann man, wenn $h$ ungerade ist, $\boldsymbol{C}$ in der Formel $\chi(q^h z) = \boldsymbol{C}z^{-2h}\chi(z)$ dadurch bestimmen, daß man $z = q^{-\frac{1}{2}h}$ setzt, wodurch sich $\chi(q^{\frac{1}{2}h}) = \boldsymbol{C}q^{h^2}\chi(q^{-\frac{1}{2}h})$, $\boldsymbol{C} = -q^{-h^2}$ ergiebt. Dies Verfahren führt aber nicht zum Ziele, wenn $h$ gerade ist, weil dann $\chi(q^{-\frac{1}{2}h}) = \chi(q^{\frac{1}{2}h}) = 0$ ist, indem immer $\chi(q^g) = 0$, wenn $g$ eine ganze Zahl ist. Für einen ungeraden Werth von $h$ hat man also $\chi(q^h z) = -q^{-h^2}z^{-2h}\chi(z)$, und setzt man hier $z \backsim qz$, so kommt $\chi(q^{h+1}z) = -q^{-h^2}q^{-2h}z^{-2h}\chi(qz) = q^{-h^2-2h-1}z^{-2h-2}\chi(z)$, also allgemein für jeden ganzen Werth von $h$:
\[ \chi(q^h z) = (-1)^h q^{-h^2} z^{-2h}\chi(z), \tag*{(VII.)} \]
\Pg{35:218}eine Formel, welche auch, wie schon in „Fundamenta nova etc.” geschehen ist, unmittelbar aus der Definition des Products $\chi(z)$ abgeleitet werden kann. Die Constante $\boldsymbol{C}$ kann man auch durch folgende Methode zu bestimmen suchen. Man setze $z \backsim q^{-h}z^{-1}$ und multiplicire die hieraus hervorgehende Formel $\chi(z^{-1}) = \boldsymbol{C}q^{2h^2}z^{2h}\chi(q^{-h}z^{-1})$ mit der ursprünglichen, so ergiebt sich
\[\chi(q^{h}z)\chi(z^{-1}) = \boldsymbol{C}^2 q^{2h^2}\chi(z)\chi(q^{-h}z^{-1});\]
und erwägt man, daß $\chi(z^{-1}) = -\chi(z)$, $\chi(q^{-h}z^{-1}) = -\chi(q^{h}z)$ ist, so kommt $\boldsymbol{C}^2 q^{2h^2} = 1$, $\boldsymbol{C} = \pm q^{-h^2}$; aber das Vorzeichen $\pm$ bleibt bei dieser Methode unbestimmt und daher ist die erste vorzuziehen.

Für die Substitution $m \backsim \lambda m + \mu n$, $n \backsim \nu m + \varrho n$, war $\alpha \backsim \lambda\alpha + \nu\beta = \alpha'$, $\beta \backsim \mu\alpha + \varrho\beta = \beta'$. Bezeichnet man daher dasjenige unendliche Doppelproduct, welches aus $f(x, \gamma)$ hervorgeht, wenn man $\alpha \backsim \alpha'$, $\beta \backsim \beta'$ setzt, durch $f'(x, \gamma)$, so hat man nach §.~3. die zweite Fundamentalformel
\[\tag*{(VIII.)} f'(x, \gamma) = e^{\delta\frac{2\nu\pi i}{\alpha\alpha'}(\gamma x - \frac{1}{2}x^2)}f(x, \gamma).\]
Schreibt man den Exponenten der Exponentialfunction unter der Form
\[-\delta\frac{\nu\pi i}{\alpha\alpha'}\{x - \gamma)^2 - \gamma^2\} = -\delta\frac{\nu\alpha i}{\pi\alpha'}\{(y - \xi)^2 - \xi^2\} = -\frac{\delta\nu i}{\lambda\pi + \nu\eta}\{(y - \xi)^2 - \xi^2\}\]
und bemerkt, daß bei dieser Substitution $\xi \backsim \frac{\pi\gamma}{\alpha'} = \frac{\alpha}{\alpha'}\xi = \frac{\xi}{\lambda + \nu\omega} = \xi'$, $y \backsim \frac{y}{\lambda + \nu\omega} = y'$, $y - \xi \backsim y' - \xi'$, $\omega \backsim \frac{\beta'}{\alpha'} = \frac{\mu + \varrho\omega}{\lambda + \nu\omega} = \omega'$, $\delta \backsim \varepsilon\delta = (\lambda\varrho - \mu\nu)\delta = \delta'$ wird, so erhält man für die Function $\chi$ aus (VIII.), in Verbindung mit (V.), die Formel
\[\frac{\chi(e^{(y' - \xi')i}, q')}{\chi(e^{-\xi' i}, q')} = \frac{e^{-\frac{\delta\nu i}{\lambda\pi + \nu\eta}(y - \xi)^2}}{e^{-\frac{\delta\nu i}{\lambda\pi + \nu\eta}\xi^2}}\cdot\frac{\chi(e^{(y - \xi)i}, q)}{\chi(e^{-\xi i}, q)};\]
wo $q = e^{-\delta\pi i\pdot\omega}$, $q' = e^{-\varepsilon\delta\pi i\frac{\mu + \varrho\omega}{\lambda + \nu\omega}}$, während $(y' - \xi') = \frac{y - \xi}{\lambda + \nu\omega}$, $\xi' = \frac{\xi}{\lambda + \nu\omega}$. Setzt man $y - \xi \backsim y$, wodurch $y' - \xi' \backsim y'$, und bedenkt, daß $y$ und $\xi$ und ebenso $y'$ und $\xi'$ gänzlich von einander unabhängig sind, so kann man der obigen Formel die Form
\[\tag*{(IX.)} \chi(e^{y'i}, q') = \boldsymbol{C}\pdot e^{-\frac{\delta\nu i}{\lambda\pi + \nu\eta}y^2}\chi(e^{yi}, q)\]
geben, wo die Constante $\boldsymbol{C}$ von $y$ ganz unabhängig ist und also nur von $\omega$ abhangt. Dies ist die allgemeine Formel, auf welche ich schon im vorigen Paragraphen hingewiesen habe und aus welcher diejenige, welche der bloßen \Pg{35:219}Vertauschung der Indices in dem unendlichen Doppelproduct entspricht, als ganz specieller Fall hervorgeht, wenn man $\lambda = \varrho = 0$, $\mu = \nu = 1$, $\varepsilon = -1$, also $q' = e^{\frac{\delta\pi i}{\omega}}$, $y' = \frac{y}{\omega}$ setzt. Die Constante $\boldsymbol{C}$ kann aus einem speciellen Werthe von $y$ bestimmt werden; aber um die einfachste Darstellung ihres Werthes zu haben, muß man sich anderer Methoden bedienen, bei denen ich mich hier nicht aufhalten kann, da ich durch den großen Umfang, welchen diese Abhandlung schon erreicht hat, sehr zur Kürze gezwungen werde.

Die Function $f(x, \gamma)$, welche von zwei oder, wenn man $\alpha$ und $\beta$ dazu rechnet, von vier Elementen abhangt, kann sogleich auf eine solche zurückgeführt werden, welche ein Element weniger enthält. Man hat
\[ 1 - \frac{x}{\alpha m + \beta n + \gamma} = \frac{\alpha m + \beta n + \gamma - x}{\alpha m + \beta n + \gamma} = \frac{1 - \frac{x - \gamma}{\alpha m + \beta n}}{1 - \frac{-\gamma}{\alpha m + \beta n}}, \]
wenn nicht gleichzeitig $m = 0$, $n = 0$; und für $m = n = 0$ wird das allgemeine Glied $1 - \frac{x}{\gamma} = \frac{x - \gamma}{-\gamma}$. Setzt man daher allgemein
\[ x \EISprod\left(1 - \frac{x}{\alpha m + \beta n}\right) = \varphi(x), \]
wo in dem Producte die Combination $m = n = 0$ auszuschließen ist, so erhält man
\[ f(x, \gamma) = \frac{\varphi(x - \gamma)}{\varphi(-\gamma)} = \frac{\varphi(\gamma - x)}{\varphi(\gamma)}. \tag*{(X.)} \]
Die Function $\varphi(x)$ ist der Werth von $\frac{x}{1 - \frac{x}{\gamma}} f(x, \gamma)$ oder von $-\gamma f(x, \gamma)$ für $\gamma = 0$, und man kann geradezu $\varphi(x) = f(x, 0)$ setzen, wenn man sich vornimmt $x$ statt des in $f(x, 0)$ vorkommenden sinnlosen Factors $1 - \frac{x}{0}$ zu setzen. Aus den Fundamental-Eigenschaften der Function $\varphi(x)$, welche jetzt entwickelt werden sollen, gehen zugleich die Modificationen hervor, welche $f(x, \gamma)$ erleidet, wenn $x$ sich ändert, während durch die Formel (VI.) die Modificationen von $f(x, \gamma)$ bei einer Änderung von $\gamma$ gegeben sind. Setzt man in (VI.) den Werth von $f(x, \gamma)$ aus (X.) und schreibt zugleich $\gamma - x \backsim x$, also $x \backsim \gamma - x$, so erhält man
\[ \frac{\varphi(x + g\alpha + h\beta)}{\varphi(\gamma + g\alpha + h\beta)} = e^{\delta\frac{2h\pi i}{\alpha}(x - \gamma)} \frac{\varphi(x)}{\varphi(\gamma)}, \]
\Pg{35:220}und folglich, da $x$ und $\gamma$ ganz von einander unabhängig sind,
\[
\varphi(x + g\alpha + h\beta) = \boldsymbol{C}\pdot e^{\delta\frac{2h\pi i}{\alpha}x}\varphi(x);
\]
wo $\boldsymbol{C}$ nicht von $x$, sondern nur von $\alpha$ und $\beta$ abhangt. Um $\boldsymbol{C}$ zu bestimmen, kann man, wenn $g$ und $h$ nicht gleichzeitig beide gerade sind, $x = -\frac{g\alpha + h\beta}{2}$ setzen, wodurch $x + g\alpha + h\beta = -x$. Berücksichtigt man hierbei, daß allgemein $\varphi(-x) = -\varphi(x)$ ist\footnote{Dies zeigt sich sogleich, wenn man in dem unendlichen Doppelproduct $m \backsim -m$, $n \backsim -n$ setzt, und bedenkt, daß für diese Transformation der Indices $\nu = 0$ ist, also in der Formel (VIII.) der hinzutretende Exponentialfactor sich auf die Einheit reducirt.}, so erhält man
\[
\boldsymbol{C} = -e^{\frac{\delta h\pi i}{\alpha}(g\alpha + h\beta)} = -e^{\delta gh\pi i}\pdot e^{\delta h^2\frac{\beta\pi i}{\alpha}} = (-1)^{gh+1}e^{\delta h^2\frac{\beta\pi i}{\alpha}}.
\]
Z. B. für $g = 1$, $h = 0$ ist $\varphi(x + \alpha) = -\varphi(x)$, und hiernach, wenn $g$ ungerade ist,
\begin{align*}
\varphi(x + (g+1)\alpha + h\beta) &= (-1)^{gh+1}e^{\delta h^2\frac{\beta\pi i}{\alpha}}e^{\delta\frac{2h\pi i}{\alpha}(x+\alpha)}\varphi(x + \alpha) \\
&= (-1)^{h+g+1}e^{\delta h^2\frac{\beta\pi i}{\alpha}}e^{\delta\frac{2h\pi i}{\alpha}x}\varphi(x),
\end{align*}
weil $g \equiv 1$, $gh \equiv h \;(\mathrm{mod.}\,2)$; also hat man in allen Fällen
\[
\tag*{(XI.)}
\varphi(x + g\alpha + h\beta) = (-1)^{h+g}e^{\delta\frac{h^2\beta + 2hx}{\alpha}\pi i}\varphi(x),
\]
indem $(-1)^{gh+1} = (-1)^{h+g}$, wenn $g$ ungerade ist.

Es sei $\varphi(x) \backsim \varphi'(x)$, wenn $\alpha \backsim \alpha'$, $\beta \backsim \beta'$; da nun
\[
\varphi(x) = \{-\gamma f(x, \gamma)\}_{\gamma=0} \quad \mathrm{und} \quad \varphi'(x) = \{-\gamma f'(x, \gamma)\}_{\gamma=0},
\]
so erhält man unmittelbar aus (VIII.), wenn man $\gamma = 0$ setzt, nachdem man beide Seiten der Formel mit $-\gamma$ multiplicirt hat,
\[
\tag*{(XII.)}
\varphi'(x) = e^{-\delta\frac{\nu\pi i}{\alpha\alpha'}x^2}\varphi(x).
\]

Betrachtet man den Quotienten $\frac{\varphi(\gamma - x)}{\varphi(\gamma)} = f(x, \gamma)$ als Function von $\gamma$, so kann man nach denjenigen speciellen Werthen von $x$ fragen, für welche jener Quotient eine doppelt periodische Function wird. Es genügt zu dem Ende, $x$ so zu bestimmen, daß der Exponentialfactor auf der rechten Seite von (VI.) $= +1$ wird; setzt man z. B. $x = \frac{1}{2}\alpha$, so ist $\frac{\varphi(\gamma - \frac{1}{2}\alpha)}{\varphi(\gamma)}$ eine doppelt periodische Function von $\gamma$ mit den beiden Moduln $\alpha$ und $2\beta$, und allgemein ist \Pg{35:221}$\frac{\varphi\left(\gamma - \frac{\alpha}{h}\right)}{\varphi(\gamma)}$ eine doppelt periodische Function von $\gamma$ mit den beiden Moduln $\alpha$ und $h\beta$; nur darf man nicht $h = 1$ annehmen, weil die Function sich dann auf eine Constante reducirt. Durch Transformation von $\alpha$, $\beta$ in $\alpha'$ resp. $\beta'$ und Anwendung der Formel (XII.) kann man eine Reihe von unendlich vielen doppelt periodischen Quotienten finden; doch ist die Ausführung dieses Gegenstandes nach den hier angewandten Principien zu leicht, als daß es nöthig wäre, mich länger bei demselben aufzuhalten.

\Sec{5.}{5.}

Die Kreisfunctionen entstehen aus Functionen von der Form $\frac{1}{x^g}$ als erzeugenden Functionen, indem man statt $x$ alle Werthe von der Form $x + m$ setzt, in welchen $m$ alle ganzen Zahlen von $-\infty$ bis $\infty$ durchläuft, und alle daraus hervorgehenden Werthe der erzeugenden Function addirt. Allgemeiner entstehen die Kreisfunctionen durch einfache Summation, wenn man in der erzeugenden Function $\frac{1}{x^g}$, $x \backsim x + \alpha m$ setzt; was ich die Entstehung durch \emph{einfache Erzeugung} nach dem Modul $\alpha$ nennen will. Aus denselben erzeugenden Functionen $\frac{1}{x^g}$ entstehen die elliptischen Functionen durch \emph{doppelte Erzeugung} nach den beiden Moduln $\alpha$ und $\beta$, d. h. durch doppelte Summation von $-\infty$ bis $\infty$ nach den beiden Indices $m$ und $n$, wenn man $x \backsim x + \alpha m + \beta n$ setzt. Aus jeder rationalen Function von $x$, in welcher der Grad des Zählers kleiner ist als der des Nenners, entstehen im Allgemeinen durch einfache Erzeugung Kreisfunctionen, durch doppelte Erzeugung elliptische Functionen; denn jede solche rationale Function läßt sich in Partialbrüche von der Form $\frac{\boldsymbol{C}}{(x - c)^g}$ zerlegen, wo $\boldsymbol{C}$ und $c$ von $x$ unabhängig sind und $g$ positive ganze Werthe hat, und die erzeugte Function zerfällt dadurch in ein Aggregat von Functionen, welche erzeugende Functionen von der einfachen Form $\frac{1}{(x - \alpha\Sic{235})^g}$ haben. Bei der einfachen Erzeugung sind die Functionen stets einfach periodisch, und die Summen sind unabhängig von der Anordnung der Glieder, wenn alle Werthe von $g$, welche in den Partialbrüchen erscheinen, $> 1$ sind; letzteres geschieht, wenn die erzeugende rationale Function der vollständige Differentialquotient einer andern rationalen Function ist; in jedem anderen Falle können jedoch, bei \Pg{35:222}jeder Änderung des Arrangements der Glieder in den einfachen Summen, die Functionen, welche durch diese Summen repräsentirt werden, nur einen constanten von $x$ unabhängigen Zuwachs erhalten, und dieser Zuwachs rührt einzig und allein von denjenigen Termen der erzeugenden rationalen Function her, in welchen $g = 1$ ist. Die durch doppelte Erzeugung entstehenden Functionen sind doppelt periodisch nach den beiden Moduln $\alpha$ und $\beta$, wenn alle $g > 1$, unabhängig von der Anordnung der Glieder in den Doppelsummen, wenn alle $g > 2$ sind, in welchem Falle die erzeugende Function der zweite Differentialquotient einer rationalen Function ist, und im Allgemeinen kann der Zuwachs, welcher bei verändertem Arrangement aus den $g = 1$ und $g = 2$ entsprechenden Gliedern entspringt, nur eine ganze Function ersten Grades von $x$ sein, welche sich auf eine Constante reducirt, wenn alle $g > 1$ sind. Die Richtigkeit dieser letztern Behauptungen ergiebt sich unmittelbar aus den im Vorhergehenden auseinandergesetzten Principien.

Der Hauptgegenstand dieses Paragraphen besteht darin, nachzuweisen, daß die durch doppelte Erzeugung aus den rationalen Functionen entstehenden Functionen, welche gleichzeitig auch aus den Kreisfunctionen durch einfache Erzeugung entstehen, wirklich elliptische Functionen sind, d. h. den Differentialgleichungen genügen, durch welche die elliptischen Functionen definirt werden; und ferner zu zeigen, wie aus denselben Betrachtungen, welche zu diesem Resultate führen, zugleich die Fundamental-Eigenschaften der elliptischen Functionen hervorgehen. Der Weg ist ganz derselbe, wie derjenige, welchen ich im vorigen Paragraphen für die Kreisfunctionen, als der durch einfache Erzeugung aus den rationalen entstehenden Functionen eingeschlagen habe; von den Eigenschaften der erzeugenden Functionen ausgehend, gelangt man zu denjenigen der erzeugten Functionen. Es lag ursprünglich in dem Plane dieser Arbeit, den betreffenden Gegenstand mit aller Ausführlichkeit zu behandeln, indessen werde ich durch Mangel an Raum gezwungen, mich auf die Hauptpuncte und die allgemeinsten Principien zu beschränken. Übrigens glaube ich, daß es nicht leicht einen andern Gang in dieser Theorie geben möchte, bei welchem mit derselben Klarheit und Anschaulichkeit die Analogie der rationalen, Kreis- und elliptischen Functionen in die Augen fällt, und bei welchem die Eigenschaften dieser drei Arten von Functionen gewissermaßen aus derselben Quelle fließen und auf demselben Wege angetroffen werden.

Man setze der Kürze wegen $\alpha m + \beta n = w$, in welchem Ausdrucke $m$ und $n$ unabhängig von einander alle ganzen Werthe von $-\infty$ bis $\infty$ durchlaufen \Pg{35:223}; kommen mehrere Ausdrücke von dieser Form vor, so werden sie durch $w_1$, $w_2$, u. s. w. bezeichnet. Die Haupt-Eigenschaft dieser Ausdrücke, welche sie mit den ganzen Zahlen theilen, und auf welcher alles Folgende wesentlich beruht, besteht darin, daß die Summe irgend zweier wieder einen Ausdruck von derselben Form hervorbringt, und daß, wenn $w_1$ alle seine Werthe, $w_2$ dagegen einen stehenden Werth erhält, die Summe $w_1 + w_2$ wieder genau dieselben Werthe wie $w_1$ durchläuft; diejenige Eigenschaft der ganzen Zahlen aber, vermöge welcher sie sich durch Multiplication reproduciren, besitzen die Ausdrücke $w$ nur für specielle Werthe von $\alpha$ und $\beta$, z. B., wenn $\alpha = 1$, $\beta = i$ ist, oder wenn $\alpha = 1$, und $\beta$ einer dritten Wurzel der Einheit gleich ist.

Um die Analogie mit den Kreisfunctionen auch durch die Bezeichnung hervortreten zu lassen, setze man die Doppelsumme
\[ \EISsum \frac{1}{(x + w)^g} = (g, x). \]
Zunächst können die Functionen $(1, x)$, $(2, x)$, $(3, x)$, etc. aus einander durch Differentiation nach $x$ abgeleitet werden, und zwar nach den Formeln
\[ \partial(1, x) = -(2, x), \quad \partial(2, x) = -2(3, x), \quad \EISdots{4} \quad \partial(g, x) = -g(g + 1, x), \]
in welchen zur Erleichterung des Druckes die Nenner $\partial x$ weggelassen sind. --- Setzt man in der Formel
\[ \frac{1}{p^3}\cdot\frac{1}{q^3} = \frac{1}{(p + q)^3}\left\{\frac{1}{p^3} + \frac{1}{q^3}\right\} + \frac{3}{(p + q)^4}\left\{\frac{1}{p^2} + \frac{1}{q^2}\right\} + \frac{6}{(p + q)^5}\left\{\frac{1}{p} + \frac{1}{q}\right\}, \]
$p = x + w_1$, $q = -x - w_2$, $p + q = w_1 - w_2$, und summirt über alle Werthe von $w_1$ und $w_2$, mit Ausnahme der Combinationen $w_1 = w_2$, so erhält man links eine von der Anordnung der Glieder unabhängige vierfache Summe, welche
\[ = -\{(3, x)^2 - (6, x)\} \text{ ist;} \]
rechts betrachte man $w_1 - w_2$ als einen Ausdruck, welcher für jeden stehenden Werth von $w_2$ wiederum alle Werthe von $w$, mit Ausschluß von $w = 0$, d. h. mit Ausschluß der Combination $m = 0$, $n = 0$ durchläuft. Setzt man $w_1 - w_2 = w$, $w_1 = w_2 + w$ und summirt zuerst über alle Werthe von $w_2$, so ergiebt sich
\[ -\frac{1}{w^3}\{(3, x + w) - (3, x)\} + \frac{3}{w^4}\{(2, x + w) + (2, x)\} - \frac{6}{w^5}\{(1, x + w) - (1, x)\}. \]
Wegen der eigentlichen Periodicität von $(3, x)$ und $(2, x)$ ist nun $(3, x + w) = (3, x)$, $(2, x + w) = (2, x)$ und wegen der uneigentlichen Periodicität von $(1, x)$ ist $(1, x + w) = (1, x) + \delta\frac{2n\pi i}{\alpha}$, wenn $w = \alpha m + \beta n$ gesetzt wird. \Pg{35:224}Hierdurch reducirt sich das so eben gefundene Resultat auf
\[ \frac{6(2,\, x)}{w^4} - \frac{12\delta\pi i}{\alpha}\cdot\frac{n}{w^5}. \]
Die Summation über die Werthe von $w$, welche noch auszuführen ist, bezieht sich nur auf die allgemeinen Glieder $\frac{1}{w^4}$ und $\frac{n}{w^5}$. Setzt man $\EISsum^{*}\frac{1}{(\alpha m + \beta n)^4} = (4^*,\, 0)$ und $\delta\frac{2\pi i}{\alpha}\EISsum^{*}\frac{n}{(\alpha m + \beta n)^5} = c$, wo der Stern über dem Summenzeichen die Ausschließung der Combination $m = 0$, $n = 0$ andeutet, so erhält man schließlich rechts
\[ 6(4^*,\, 0)(2,\, x) - 6c; \]
also hat man die Gleichung
\[ (6,\, x) = (3,\, x)^2 + 6(4^*,\, 0)(2,\, x) - 6c \tag*{(1.)} \]
gefunden. Das Erscheinen der eigenthümlichen Constante $c$ weiset auf diejenigen Functionen hin, welche die Differentialquotienten von $(g,\, x)$ nach $\beta$ sind. Setzt man $p = w_1$, $q = x + w_2$, $p + q = x + w_1 + w_2$ und summirt über $w_1$ und $w_2$, indem man $w_1 = 0$ ausschließt, so kommt links $(3^*,\, 0)(3,\, x)$; rechts setzt man $w_1 + w_2 = w$, $w_1 = w - w_2$ und erhält durch Summation über $w_2$, wobei $w_2 = w$ auszuschließen:
\begin{gather*}
\frac{1}{(x+w)^3}\left\{-(3^*,\, -w) + (3,\, x) - \frac{1}{(x+w)^3}\right\} + \frac{3}{(x+w)^4}\left\{(2^*,\, -w) + (2,\, x) - \frac{1}{(x+w)^2}\right\} \\
+ \frac{6}{(x+w)^5}\left\{-(1^*,\, -w) + (1,\, x) - \frac{1}{x+w}\right\}.
\end{gather*}
Berücksichtigt man hierbei die Periodicität der Functionen, und daß $(3^*,\, 0) = 0$, $(1^*,\, 0) = 0$ ist, so kommt
\[ \frac{(3,\, x)}{(x+w)^3} + \frac{3(2^*,\, 0) + 3(2,\, x)}{(x+w)^4} + \frac{12\delta\pi i}{\alpha}\cdot\frac{n}{(x+w)^5} + \frac{6(1,\, x)}{(x+w)^5} - \frac{10}{(x+w)^6}: \]
summirt man nun nach $w$, bedenkt, daß
\[ \frac{\partial(4,\, x)}{\partial\beta} = -4\EISsum\frac{\partial w}{\partial\beta}\cdot\frac{1}{(x+w)^5} = -4\EISsum\frac{n}{(x+w)^5}, \]
und vergleicht mit dem Resultate auf der linken Seite $(3^*,\, 0)(3,\, x)$, welches sich auf 0 reducirt, so erhält man die zweite Gleichung
\begin{gather*}
10(6,\, x) + \frac{3\delta\pi i}{\alpha}\cdot\frac{\partial(4,\, x)}{\partial\beta} \tag*{(2.)} \\
= (3,\, x)^2 + 3(2^*,\, 0)(4,\, x) + 3(2,\, x)(4,\, x) + 6(1,\, x)(5,\, x).
\end{gather*}

Eine ähnliche Behandlung der Formel
\[ \frac{1}{p^4 q^3} - \frac{1}{p^3 q^4} = \frac{1}{r^3}\left(\frac{1}{p^4} - \frac{1}{q^4}\right) + \frac{2}{r^4}\left(\frac{1}{p^3} - \frac{1}{q^3}\right) + \frac{2}{r^5}\left(\frac{1}{p^2} - \frac{1}{q^2}\right), \]
\Pg{35:225}in welcher $r = p + q$ ist, liefert die beiden Gleichungen:
\begin{align*}
\tag*{(3.)} (7, x) &= (3, x)\{(4, x) + 2(4^*, 0)\},\\
\tag*{(4.)} 5(7, x) &= 2(5, x)\{(2, x) - (2^*, 0)\} + 3(3, x)(4, x);
\end{align*}
auch geht (3.) aus (1.) durch Differentiation nach $x$ hervor. Die Gleichungen (1., 3. und 4.) kann man als totale Differentialgleichungen zur Bestimmung von $(2, x)$ betrachten; (2.) dagegen ist eine partielle Differentialgleichung. Im Allgemeinen führen die identischen Gleichungen von der Form der beiden hier benutzten stets zu totalen Differentialgleichungen, wenn in ihnen die Terme $\frac{1}{p}$ und $\frac{1}{q}$ fehlen; kommen aber diese Terme vor, so können die identischen Formeln zum Theil auf partielle Differenzialgleichungen führen. Man kann sich auf diese Weise bald so viele oder mehr Gleichungen verschaffen, als unbekannte Functionen vorhanden sind; einige der Gleichungen gehen aus andern durch Differentiiren hervor. Übrigens gelten hier genau dieselben Bemerkungen, welche über den analogen Gegenstand im vorigen Paragraphen gemacht worden sind.

Differentiirt man jede der beiden Gleichungen (3. und 4.) noch zweimal nach $x$, so hat man, (1.) mitgerechnet, 7 Gleichungen, aus welchen man die 6 Functionen $(4, x)$ bis $(9, x)$ eliminiren kann. Diese Elimination ist gar nicht mühsam, wenn man sie geschickt anstellt. Man verschafft sich zunächst aus (3.) und (4.) die Gleichung\NoteText{S. a. Schluß.}
\[
\{(2, x) - (2^*, 0)\}^2 = (4, x) + 5(4^*, 0),\NoteMark
\]
und verbindet dann dieselbe mit (1.). Das Resultat der Elimination ist
\begin{align*}
\tag*{(5.)} (3, x)^2 = \{(2, x) - (2^*, 0)\}^3 &- 15(4^*, 0)\{(2, x) - (2^*, 0)\}\\
&+ 10\{c - (2^*, 0)(4^*, 0)\}.
\end{align*}
Man sieht also, daß das Quadrat von $(3, x)$ einer ganzen Function von $(2, x)$ dritten Grades gleich ist, deren höchster Term den Coëfficienten 1 hat. Um dieser Function dritten Grades eine elegantere Form zu geben, suche man ihre Wurzelwerthe auf; zu dem Ende darf man nur drei von einander unabhängige Werthe von $x$ aufsuchen, welche $(3, x) = 0$ machen; solche sind $x = \frac{\alpha}{2}$, $x = \frac{\beta}{2}$ und $x = \frac{\alpha + \beta}{2}$, wie man sogleich sieht, wenn man die Eigenschaft der Periodicität mit der Relation $(3, -x) = -(3, x)$ verbindet. Diese Werthe von $x$ in $(2, x)$ gesetzt, geben die Wurzelwerthe der Function dritten Grades von $(2, x)$ und man erhält folglich
\[
\tag*{(6.)} (3, x)^2 = \left\{(2, x) - \left(2, \frac{\alpha}{2}\right)\right\} \left\{(2, x) - \left(2, \frac{\beta}{2}\right)\right\} \left\{(2, x) - \left(2, \frac{\alpha + \beta}{2}\right)\right\}.
\]
\Pg{35:226}Setzt man daher $(2, x) = y$, $\left(2, \frac{\alpha}{2}\right) = a$, $\left(2, \frac{\beta}{2}\right) = a'$, $\left(2, \frac{\alpha + \beta}{2}\right) = a''$, so wird $(3, x)^2 = \frac{1}{4}\left(\frac{\partial y}{\partial x}\right)^2$ und
\begin{align*}
\frac{\partial y}{\partial x} &= 2\sqrt{((y - a)(y - a')(y - a''))},\\
2x &= \int\frac{\partial y}{\sqrt{((y - a)(y - a')(y - a''))}} + \mathrm{Const.}
\end{align*}
Die Function $(2, x)$ ist demnach in der That eine \emph{elliptische Function erster Gattung} von $x$, und da
\[
(1, x) = -\int(2, x)\partial x = -\int y\partial x = -\int\frac{y\partial y}{2\sqrt{((y - a)(y - a')(y - a''))}},
\]
so ist $(1, x)$ eine \emph{elliptische Function zweiter Gattung}. Durch nochmalige Integration und den Übergang von den Logarithmen zu den Zahlen, was man die exponentielle Integration nennen kann, gelangt man einerseits zu den unendlichen Doppelproducten, andrerseits zu den von \emph{Jacobi} statt der dritten Gattung eingeführten und von ihm durch $\varOmega$ bezeichneten Funtionen\Sic{236}. Der Zusammenhang zwischen den doppelt periodischen Quotienten aus unendlichen Doppelproducten und den hier betrachteten Doppelsummen ergiebt sich durch Zerfällung jener Quotienten in Partialbrüche.

Man kann zu der Fundamentalgleichung (5.), welche den Zusammenhang unserer Doppelsummen mit den elliptischen Functionen nachweiset, auf kürzerem Wege gelangen, wenn man mit der \emph{Elimination} die \emph{Integration} der Differentialgleichungen verbindet; aber da die Bestimmung der willkürlichen Constanten wegen der Discontinuität der Functionen einige Schwierigkeiten macht, so suche ich, so oft es angeht, jede Integration zu vermeiden.

Die Zusammenstellung von (5.) und (6.) führt zu Relationen zwischen den Constanten, wie z. B.
\[
a + a' + a'' = 3(2^*, 0), \ \ \mathrm{u.\ s.\ w.};
\]
man kann unendlich viele Relationen zwischen solchen Constanten finden, wenn man sowohl in den bereits entwickelten Gleichungen, als auch in allen andern, welche dieselbe Methode ergiebt, für $x$ specielle Werthe setzt.

Die Gleichung (2.), und eine Reihe anderer von ähnlicher Art, dienen zur Bestimmung der Ableitungen der elliptischen Functionen nach $\beta$, und wenn man $\alpha$ mit $\beta$ vertauscht (§.~3.), auch derer nach $\alpha$.

Unter der großen Masse von Formeln, welche aus algebraischen Relationen durch den Proceß der doppelten Erzeugung für elliptische Functionen \Pg{35:227}hervorgehen, kann ich hier nur einige von sehr allgemeiner Form herausheben und muß es einer spätern Gelegenheit überlassen, einige Ordnung in diese Masse zu bringen; denn die Fruchtbarkeit dieses Gegenstandes ist so groß, daß die eigentliche Schwierigkeit hier in einer zweckmäßigen Beschränkung besteht.

Da die aus $\frac{1}{x}$ durch doppelte Erzeugung hervorgehende Doppelreihe bei jeder Veränderung des Arrangements der Glieder nur um eine ganze Function ersten Grades von $x$ wachsen kann, so wird die aus dem Aggregate
\[ \frac{a}{x} + \frac{a'}{x'} + \frac{a''}{x''} + \mathrm{etc.} \]
entspringende Doppelreihe\footnote{Wenn man nämlich $x \backsim x + w$, $x' \backsim x' + w$, $x'' \backsim x'' + w$, etc. setzt und die doppelte Summation über alle Werthe von $w$ ausführt.} gänzlich unabhängig von der Anordnung der Glieder sein, wenn man die Constanten und die Variabeln den Bedingungen
\[ a + a' + a'' + \EISdots{4} = 0 \quad \mathrm{und} \quad ax + a'x' + a''x'' + \EISdots{4} = 0 \]
unterwirft\footnote{Wie auch aus der Form des allgemeinen Gliedes nach den Principien von §.~1. und §.~3. mit Strenge hervorgeht; denn entwickelt man das allgemeine Glied nach fallenden Potenzen von $w$, so fehlen die Terme $\frac{1}{w}$ und $\frac{1}{w^2}$.}. Multiplicirt man daher die beiden Ausdrücke
\[ \left\{\frac{a}{x} + \frac{a'}{x'} + \frac{a''}{x''}\EISdots{4}\right\}\left\{\frac{b}{y} + \frac{b'}{y'} + \frac{b''}{y''} + \EISdots{4}\right\} \]
und zerfällt jeden Term des Products nach der Formel
\[ \frac{1}{xy} = \frac{1}{x+y}\left(\frac{1}{x} + \frac{1}{y}\right), \]
so ist es erlaubt, auf die hieraus hervorgehende algebraische Relation das Princip der doppelten Erzeugung anzuwenden, sobald außer den obigen beiden Bedingungen auch die beiden folgenden analogen
\[ b + b' + b'' + \EISdots{4} = 0, \quad by + b'y' + b''y'' + \EISdots{4} = 0 \]
erfüllt sind. Der Algorithmus, zu welchem dieses Princip führt, ist, wie ich glaube, durch das Obige hinlänglich klar geworden, und ich brauche daher wohl nur das Resultat hinzuschreiben; dasselbe ist
\begin{align*}
&\{a(1, x) + a'(1, x') + a''(1, x'') + \EISdots{4}\}\{b(1, y) + b'(1, y') + b''(1, y'') + \EISdots{4}\} \\
&\qquad = \underset{\mu,\nu}{\boldsymbol{S}}\{a^{(\mu)} b^{(\nu)} (1, x^{(\mu)} + y^{(\nu)})[(1, x^{(\mu)}) + (1, y^{(\nu)})]\} \\
&\qquad\qquad + \EISsum \underset{\mu,\nu}{\boldsymbol{S}}\left\{\frac{2\delta\pi i}{\alpha} a^{(\mu)} b^{(\nu)} \cdot \frac{n}{x^{(\mu)} + y^{(\nu)} + \alpha m + \beta n}\right\},
\end{align*}
\Pg{35:228}wo das Summenzeichen $\boldsymbol{S}$ sich auf alle Combinationen von $\mu$ und $\nu$ bezieht. Übrigens läßt sich der zweite Theil rechts, wenn durch $\varphi$ dieselbe Function wie im vorhergehenden Paragraphen bezeichnet wird, auch wie folgt schreiben:
\[ \underset{\mu,\,\nu}{\boldsymbol{S}}\left\{\frac{2\delta\pi i}{\alpha}\,a^{(\mu)}b^{(\nu)}\cdot\frac{\partial\log\varphi(x^{(\mu)}+y^{(\nu)})}{\partial\beta}\right\}. \]
Ebenso kann man auch von Aggregaten von der Form
\[ \frac{a}{x^2}+\frac{a'}{x'^2}+\frac{a''}{x''^2}+\mathrm{etc.} \]
ausgehen, für welche die einzige Bedingung $a+a'+a''+\EISdots{4}=0$ erfüllt sein muß, damit die aus ihnen entspringenden Doppelsummen von der Anordnung der Glieder unabhängig seien, und man gelangt durch die identische Relation
\[ \frac{1}{x^2y^2}=\frac{1}{(x+y)^2}\left(\frac{1}{x^2}+\frac{1}{y^2}\right)+\frac{2}{(x+y)^3}\left(\frac{1}{x}+\frac{1}{y}\right) \]
und durch den Proceß der doppelten Erzeugung zu der neuen Formel:
\begin{align*}
\boldsymbol{S}\{a^{(\mu)}b^{(\nu)}(2, x^{(\mu)})(2, y^{(\nu)})\} = {} & \boldsymbol{S}\{a^{(\mu)}b^{(\nu)}(2, x^{(\mu)}+y^{(\nu)})[(2, x^{(\mu)})+(2, y^{(\nu)})]\}\\
& +2\boldsymbol{S}\{a^{(\mu)}b^{(\nu)}(3, x^{(\mu)}+y^{(\nu)})[(1, x^{(\mu)})+(1, y^{(\nu)})]\}\\
& -\frac{2\delta\pi i}{\alpha}\boldsymbol{S}\left\{a^{(\mu)}b^{(\nu)}\frac{\partial(2, x^{(\mu)}+y^{(\nu)})}{\partial\beta}\right\}.
\end{align*}

Viel allgemeinere transcendente Formeln, und welche die eben abgeleiteten als specielle Fälle umfassen, erhält man, wenn man von irgend einer rationalen Function $\boldsymbol{F}(w)$ von $w$ ausgeht (welche außer $w$ beliebig viele andere Größen enthalten kann), in der der Grad des Nenners den des Zählers um mindestens 3 Einheiten übertrifft, und welche daher, nach fallenden Potenzen von $w$ entwickelt, erst mit dem Term $\frac{1}{w^3}$ anfängt. Unter der letzteren Voraussetzung wird $\EISsum\boldsymbol{F}(w)$, welches sich über alle Werthe von $w$ erstreckt, von der Anordnung der Glieder unabhängig sein, und diese Summe wird sich, wenn man $\boldsymbol{F}(w)$ in Partialbrüche zerfället, durch lauter Functionen von der Form $(g, x)$ ausdrücken lassen, in denen $g$ sowohl als $x$ verschiedene Werthe erhalten. Sind nun $\boldsymbol{F}_1$ und $\boldsymbol{F}_2$ zwei solche rationale Functionen, welche der eben festgestellten Bedingung Genüge leisten, setzt man in der einen $w\backsim w_1$, in der andern $w\backsim w_2$ und bildet das Product $\boldsymbol{F}_1(w_1)\boldsymbol{F}_2(w_2)$, so ist die vierfache Summe $\EISsum\boldsymbol{F}_1(w_1)\boldsymbol{F}_2(w_2)$, welche in das Product der beiden Doppelsummen $\EISsum\boldsymbol{F}_1(w_1)$ und $\EISsum\boldsymbol{F}_2(w_2)$ zerfällt und daher vollständig durch elliptische Functionen ausgedrückt werden kann, unabhängig von der Anordnung der Glieder, und man darf daher in derselben neue Indices statt der ursprünglichen \Pg{35:229}einführen. Wenn man $\boldsymbol{F}_1$ und $\boldsymbol{F}_2$ in Partialbrüche zerfället und die beiden Zerfällungen in einander multiplicirt, so werden alle Terme des Products von der Form
\[ \frac{1}{(x_1 + w_1)^{g_1}} \cdot \frac{1}{(x_2 + w_2)^{g_2}} \]
sein, und dieses letztere Product in Partialbrüche zerfället, liefert wiederum lauter Terme von den Formen
\[ \frac{1}{(y + w_1 + w_2)^h} \cdot \frac{1}{(z + w_1)^k} \quad \mathrm{oder} \quad \text{(\textit{b}.)} \quad \frac{1}{(y + w_1 + w_2)^h} \cdot \frac{1}{(z - w_2)^k}. \tag*{(\textit{a}.)} \]
Setzt man nun $w_1 + w_2 = w$, indem man $w_2$ in der Form $w - w_1$ schreibt, so giebt die Form (\emph{a}.), nach $w_1$ summirt, unmittelbar $\frac{(k, z)}{(y + w)^h}$, und die Form (\emph{b}.) nach $w_1$ summirt $\frac{(k, z - w)}{(y + w)^h}$. Nun ist, wegen der Periodicität $(k, z - w) = (k, z)$, wenn $k > 1$, und wenn $k = 1$, so tritt das Glied $-\delta\frac{2n\pi i}{\alpha} = -\frac{2\delta\pi i}{\alpha} \cdot \frac{\partial w}{\partial \beta}$ hinzu; die noch auszuführende Summation nach $w$ giebt daher für die Form (\emph{a}.) $(k, z)(h, y)$ und für die Form (\emph{b}.) entweder $(k, z)(h, y)$ oder $(k, z)(h, y) + \frac{2\delta\pi i}{(h - 1)\alpha} \cdot \frac{\partial(h - 1, y)}{\partial \beta}$, je nachdem $k > 1$ oder $k = 1$ ist; wenn außer $k = 1$ auch $h = 1$ ist, so erhält man als allgemeines Glied der für die Form (\emph{b}.) zu $(k, z)(h, y)$ noch hinzutretenden Reihe $-\frac{2\delta\pi i}{\alpha} \cdot \frac{\partial \log(y + w)}{\partial \beta}$ und man muß alle Glieder dieser Form vereinigen, um eine convergente Reihe zu erhalten. Auf diese Weise findet man also für dieselbe vierfache Summe von sehr allgemeiner Form einen doppelten Ausdruck durch elliptische Functionen. Will man übrigens die Differentialquotienten der elliptischen Functionen nach $\beta$ vermeiden, so muß man von solchen algebraischen Relationen ausgehen, in welchen alle $k > 1$ sind. Noch allgemeinere Formeln erhält man, wenn man mehr als zwei rationale Functionen von der Form $\boldsymbol{F}$, welche sich der Reihe nach und resp. auf $w_1$, $w_2$, $w_3$, u. s. w. beziehen, mit einander multiplicirt und auf ähnliche Art, wie bei dem Producte zweier verfährt. Es ist nicht schwer, nach Dem was hier und schon im vorigen Paragraphen gesagt wurde, auch solche Formeln aufzustellen, welche ihre Geltung behalten, man mag die darin vorkommenden Functionen elliptische, Kreis- oder algebraische Functionen bedeuten lassen.

Man kann versichern, daß durch Anwendung der hier auseinandergesetzten Principien und durch rein algebraische Verbindung der Formeln, so wie durch Einsetzung specieller Werthe für die vorkommenden Größen, die \Pg{35:230}Additionstheoreme der drei Gattungen, so wie eine Menge der wichtigsten Fundamentalgleichungen für elliptische Functionen abgeleitet werden können; aber da ich zu andern Untersuchungen übergehen muß, so sehe ich mich genöthigt, die Ausführung dieses reichhaltigen Gegenstandes auf eine spätere Gelegenheit zu verschieben. Ich bemerke nur noch, daß ein wichtiges Hülfsmittel zur Ableitung neuer Formeln aus den schon gefundenen darin besteht, daß man einen der vorkommenden Variabeln unendlich klein setzt und auf beiden Seiten nach dessen steigenden Potenzen entwickelt, um die Coëfficienten derselben Potenzen einander gleich zu setzen. Auch mache ich noch auf den wichtigen Umstand aufmerksam, daß die Reihe für $(1, x)$ nur einen constanten Zuwachs erhält und die für $(2, x)$ sich gar nicht ändert, wenn man in $w = \alpha m + \beta n$ bloß die Werthe von $m$ unter einander und bloß die Werthe von $n$ unter einander permutirt, ohne jedoch die Werthe von $m$ mit denen von $n$ irgend wie zu verwechseln; hierdurch wird es möglich, bei den obigen Betrachtungen auch solche rationale Functionen einzuführen, bei welchen der Grad des Nenners den des Zählers nur um 2 Einheiten übertrifft.

\Sec{6.}{6.}

Es scheint hier der passende Ort zur Behandlung desjenigen Problems zu sein, welches am Schlusse von §.~3. in Anregung gebracht worden ist. Wenn man auch nicht durch die beiden Formen $\lambda m' + \mu n'$ und $\nu m' + \varrho n'$ alle Combinationen von zwei ganzen Zahlen $m$, $n$ darstellen kann, sobald die Determinante $\lambda\varrho - \mu\nu = \varepsilon$ von $\pm 1$ verschieden ist, so kann man dies doch durch den Complex von $\varepsilon$ ($\pm\varepsilon$ je nachdem $\varepsilon$ positiv oder negativ) Systemen von der Form $\lambda m' + \mu n' + \sigma$, $\nu m' + \varrho n' + \tau$ erreichen, welche sich unter einander durch verschiedene Combinationen $\sigma$, $\tau$ unterscheiden und in deren jedem $m'$ und $n'$ alle ganzen Werthe von $-\infty$ bis $\infty$ durchlaufen. Für $\sigma$ müssen nach und nach alle Glieder eines vollständigen Restensystems $\mathrm{mod.}\,\vartheta$ gesetzt werden, wenn $\vartheta$ der größte positive gemeinschaftliche Theiler der beiden ganzen Coëfficienten $\lambda$ und $\mu$ ist, und für $\tau$ alle Glieder eines vollständigen Restensystems $\mathrm{mod.}\,\frac{\pm\varepsilon}{\vartheta} = \vartheta'$, wo $\vartheta'$ so wie $\vartheta$ positiv ist. In der That stellt $\lambda m' + \mu n'$ alle ganzen Zahlen dar, welche durch $\vartheta$ theilbar sind, aber nur diese, und da jede ganze Zahl einem und nur einem Gliede eines vollständigen Restensystems $\mathrm{mod.}\,\vartheta$ congruent ist, so wird die Gesammtheit der Ausdrücke $\lambda m' + \mu n' + \sigma$, wenn $\sigma$ nach und nach alle Glieder eines solchen Restensystems \Pg{35:231}durchläuft, wirklich alle ganzen Zahlen ohne Ausnahme darstellen; auch ist jede nur durch einen dieser $\vartheta$ Ausdrücke darstellbar. Es sei $m$ eine \emph{gegebene} Zahl und man setze $m = \lambda m' + \mu m'\Sic{237} + \sigma$; es sei ferner $m'_0$ und $n'_0$ irgend ein System von ganzen Werthen von $m'$ und $n'$, welches dieser Gleichung genügt; dann sind alle derselben genügenden Systeme durch die Formeln
\[ m' = m'_0 - k\frac{\mu}{\vartheta}, \qquad n' = n'_0 + k\frac{\lambda}{\vartheta} \]
gegeben, wo $k$ alle ganzen Werthe haben kann. Der \emph{Ausdruck} $\nu m' + \varrho n' + \tau$ wird durch Substitution dieser Werthe
\[ \nu m'_0 + \varrho n'_0 + k\frac{\lambda\varrho - \mu\nu}{\vartheta} + \tau = \nu m'_0 + \varrho n'_0 + k\vartheta' + \tau, \]
und es ist klar, daß immer ein und nur ein Werth von $\tau$ aus einem vollständigen Restensysteme mod. $\vartheta'$ und dann immer ein und nur ein zugehöriger ganzer Werth von $k$ existirt, für welchen dieser Ausdruck irgend einer ganzen Zahl $n$ gleich wird, während $m$ unverändert bleibt. Zugleich sieht man, daß, um zu jedem $m$ alle ganzen Werthe von $n$ zu erschöpfen, $\tau$ wirklich \emph{alle} Glieder des vollständigen Restensystems mod. $\vartheta' = \frac{\pm\varepsilon}{\vartheta}$ durchlaufen muß. Es ist somit bewiesen, daß die beiden Ausdrücke
\[ m = \lambda m' + \mu n' + \sigma \quad \mathrm{und} \quad n = \nu m' + \varrho n' + \tau \]
wirklich alle Combinationen von zwei ganzen Zahlen $m$, $n$ und jede Combination nur einmal darstellen, wenn man in ihnen $\sigma$ und $\tau$ unabhängig von einander, ersteres ein vollständiges Restensystem mod. $\vartheta$, letzteres ein vollständiges Restensystem mod. $\vartheta'$, und $m'$ und $n'$, ebenfalls unabhängig von einander und unabhängig von $\sigma$ und $\tau$, alle ganzen Werthe von $-\infty$ bis $\infty$ durchlaufen läßt; und man kann diese Substitution für $m$ und $n$ als eine Eintheilung aller Combinationen $m, n$ in eine Anzahl $\vartheta\vartheta' = \pm\varepsilon$ Partialgruppen betrachten, welche sich unter einander durch die Werthe von $\sigma$ und $\tau$ unterscheiden, in deren jeder aber $\sigma$ und $\tau$ einen stehenden Werth haben, während $m'$ und $n'$ alle ganzen Werthe durchlaufen.

Führt man wirklich die hiernach satthafte\Sic{238} Transformation der Indices
\[ m \backsim \lambda m + \mu n + \sigma, \qquad n \backsim \nu m + \varrho n + \tau \]
in die Reihen $(g, \gamma)$ und in das unendliche Doppelproduct $f(x, \gamma)$ ein, so erhält man
\begin{gather*}
\alpha m + \beta n + \gamma \backsim \alpha' m + \beta' n + \gamma', \quad \mathrm{wo} \\
\alpha' = \lambda\alpha + \nu\beta, \quad \beta' = \mu\alpha + \varrho\beta \quad \mathrm{und} \quad \gamma' = \gamma + \sigma\alpha + \tau\beta,
\end{gather*}
\Pg{35:232}und wenn man daher jedesmal alle Glieder, für welche $\sigma$ und $\tau$ denselben Werth behalten, zu einer Partialreihe oder einem Partialproducte zusammenfaßt, so erhält man nach den Principien in §.~3. die folgenden Transformationsformeln:
\begin{align*}
\boldsymbol{S}(g, \gamma + \sigma\alpha + \tau\beta)' &= (g, \gamma) + \nabla(g, \gamma), \tag*{(\textit{A}.)} \\
\boldsymbol{P}f'(x, \gamma + \sigma\alpha + \tau\beta) &= e^{-\nabla(1, \gamma)x - \frac{1}{2}\nabla(2, \gamma)x^2} f(x, \gamma), \tag*{(\textit{B}.)}
\end{align*}
wo die durch lateinische Lettern ausgedrückten Summen- und Productenzeichen $\boldsymbol{S}$ und $\boldsymbol{P}$ eine endliche Summe, resp. ein endliches Product von $\varepsilon$\,\footnote{Es sei hier ein für allemal bemerkt, daß, wenn der Kürze wegen eine negative Zahl als Anzahl eingeführt wird, stets ihr absoluter Werth zu verstehen ist.} Termen bezeichnen, und sich über alle $\varepsilon$ Combinationen $\sigma, \tau$ erstrecken; durch $(g, \gamma)'$ und $f'$ wird ferner angezeigt, was aus $(g, \gamma)$ resp. $f$ wird, wenn man $\alpha \backsim \alpha'$, $\beta \backsim \beta'$ setzt, und alles Übrige ungeändert läßt. Ich werde sagen, daß diese Transformationsformeln dem linearen Systeme $\begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}$ und der Determinante $\varepsilon$ zugordnet\Sic{239} seien.

Da $\sigma$ irgend ein beliebiges Restensystem $\mathrm{mod.}\,\vartheta$, und $\tau$ irgend ein beliebiges Restensystem $\mathrm{mod.}\,\vartheta'$ durchlaufen kann, so will ich, ehe ich zu der Bestimmung von $\nabla$ übergehe, zuvor die Modificationen untersuchen, welche die endliche Summe auf der linken Seite von (\emph{A}.) erleidet, wenn man von einem Restensysteme sowohl $\mathrm{mod.}\,\vartheta$ als $\mathrm{mod.}\,\vartheta'$ zu andern übergeht. Wenn $g = 1$ ist, so erlangt jene Summe durch diesen Übergang einen constanten, von $\gamma$ unabhängigen Zuwachs und bleibt folglich für größere Werthe von $g$ ungeändert. In der That seien $\sigma_1$ und $\sigma_2$ die allgemeinen Glieder zweier verschiedenen Restensysteme $(\mathrm{mod.}\,\vartheta)$ und $\tau_1$, $\tau_2$ die allgemeinen Glieder zweier verschiedenen Restensysteme $(\mathrm{mod.}\,\vartheta')$; es werden sich demnach die Zahlen $\sigma_1$ mit denen $\sigma_2$ und die Zahlen $\tau_1$ mit denen $\tau_2$ zu zweien zusammenstellen lassen, deren Differenz durch $\vartheta$ resp. $\vartheta'$ theilbar ist. Betrachtet man einerseits die Reihe der $\varepsilon$ Größen $\sigma_1\alpha + \tau_1\beta$, andrerseits die Reihe der $\varepsilon$ Größen $\sigma_2\alpha + \tau_2\beta$, so behaupte ich, daß jedes Glied in der einen Reihe eines und nur eines in der andern findet, welches sich von ihm um einen Ausdruck von der Form $k\alpha' + l\beta'$ unterscheidet, wo $k$ und $l$ ganze Zahlen sind; denn sobald wirklich
\[
\sigma_2\alpha + \tau_2\beta - (\sigma_1\alpha + \tau_1\beta) = k\alpha' + l\beta' = (\lambda k + \mu l)\alpha + (\nu k + \varrho l)\beta \tag*{(\textit{c}.)}
\]
werden soll, so hat man nur $\sigma_2 - \sigma_1 = \lambda k + \mu l$, $\tau_2 - \tau_1 = \nu k + \varrho l$ zu setzen; die Möglichkeit dieser beiden Gleichungen ist schon oben untersucht; es muß \Pg{35:233}zunächst $\sigma_2 \equiv \sigma_1 \;(\mathrm{mod.}\,\vartheta)$ sein, und unter den unendlich vielen Paaren $k$, $l$, welche unter dieser Voraussetzung der ersten Gleichung genügen, findet sich eins, welches auch die zweite erfüllt, wenn man nur $\tau_2 - \tau_1$ durch eine passende Congruenz $\mathrm{mod.}\,\vartheta'$ bestimmt. Nach §.~3. ist nun jedesmal, so oft die Gleichung (\emph{c}.) erfüllt ist, auch
\[
(1, \gamma + \sigma_2\alpha + \tau_2\beta)' - (1, \gamma + \sigma_1\alpha + \tau_1\beta)' = \delta'\frac{2l\pi i}{\alpha'}; \tag*{(\textit{d}.)}
\]
d. h. diese Differenz wird gefunden, wenn man die Differenz zwischen $\sigma_2\alpha + \tau_2\beta$ und $\sigma_1\alpha + \tau_1\beta$ auf die Form $k\alpha' + l\beta'$ bringt und $\frac{2\delta'\pi i}{\alpha'}$ mit dem Coëfficienten von $\beta'$ in jener Form multiplicirt. Die Differenz zwischen den beiden Summen
\[
\boldsymbol{S}(1, \gamma + \sigma_2\alpha + \tau_2\beta)' - \boldsymbol{S}(1, \gamma + \sigma_1\alpha + \tau_1\beta)' = \boldsymbol{D}, \tag*{(\textit{e}.)}
\]
wird folglich gefunden, wenn man von der Summe aller $\varepsilon$ Ausdrücke von der Form $\sigma_2\alpha + \tau_2\beta$ die Summe aller $\varepsilon$ Ausdrücke von der Form $\sigma_1\alpha + \tau_1\beta$ abzieht, die Differenz auf die Form $\boldsymbol{K}\alpha' + \boldsymbol{L}\beta'$ bringt, wo $\boldsymbol{K}$ die Summe aller $k$ und $\boldsymbol{L}$ die Summe aller $l$ in (\emph{c}.) ist, und dann $\boldsymbol{D} = \delta'\frac{2\boldsymbol{L}\pi i}{\alpha'}$ setzt. Nun ist $\boldsymbol{S}\{(\sigma_2 - \sigma_1)\alpha + (\tau_2 - \tau_1)\beta\} = \vartheta'\EISsum(\sigma_2 - \sigma_1)\cdot\alpha + \vartheta\EISsum(\tau_2 - \tau_1)\cdot\beta$; denn wenn man in einem Ausdrucke wie $\sigma\alpha + \tau\beta$ jeden Werth von $\sigma$ mit jedem Werthe von $\tau$ combinirt, so erhält man zunächst für jeden stehenden Werth von $\tau$, durch Addition über alle Werthe von $\sigma$, deren Anzahl $= \vartheta$ ist, $\EISsum\sigma\cdot\alpha + \vartheta\tau\cdot\beta$ und hieraus, wiederum durch Addition über alle $\tau$, deren Anzahl $\vartheta'$ ist, $\vartheta'\EISsum\sigma\cdot\alpha + \vartheta\EISsum\tau\cdot\beta$. Da nun ferner $\varepsilon\alpha = \varrho\alpha' - \nu\beta'$, $\varepsilon\beta = -\mu\alpha' + \lambda\beta'$ ist, und der eben gefundene Ausdruck deshalb und wegen $\vartheta\vartheta' = \pm\varepsilon$ auf die Form
\[
\pm\left\{\frac{\EISsum\sigma}{\vartheta}\cdot\varepsilon\alpha + \frac{\EISsum\tau}{\vartheta'}\cdot\varepsilon\beta\right\} = \pm\left\{\left(\varrho\frac{\EISsum\sigma}{\vartheta} - \mu\frac{\EISsum\tau}{\vartheta'}\right)\alpha' + \left(-\nu\frac{\EISsum\sigma}{\vartheta} + \lambda\frac{\EISsum\tau}{\vartheta'}\right)\beta'\right\}
\]
gebracht werden kann, so erhält man endlich
\begin{align*}
\boldsymbol{K} &= \pm\left(\phantom{-}\varrho\frac{\EISsum(\sigma_2 - \sigma_1)}{\vartheta} - \mu\frac{\EISsum(\tau_2 - \tau_1)}{\vartheta'}\right),\\
\boldsymbol{L} &= \pm\left(-\nu\frac{\EISsum(\sigma_2 - \sigma_1)}{\vartheta} + \lambda\frac{\EISsum(\tau_2 - \tau_1)}{\vartheta'}\right);
\end{align*}
wo $\pm$ das Vorzeichen von $\varepsilon$ ist; und da $\delta' = +\delta$ oder $= -\delta$, je nachdem $\varepsilon$ positiv oder negativ ist, so ergiebt sich
\[
\boldsymbol{D} = \delta\left(-\nu\frac{\EISsum(\sigma_2 - \sigma_1)}{\vartheta} + \lambda\frac{\EISsum(\tau_2 - \tau_1)}{\vartheta'}\right)\cdot\frac{2\pi i}{\alpha'}. \tag*{(\textit{f}.)}
\]

Hiernach ist die Bestimmung von $\nabla$ in (\emph{A}.) sehr leicht, da man schon weiß, daß $\nabla(1, \gamma)$ von der linearen Form $a - b\gamma$ ist und daß dann $\nabla(2, \gamma) = b$ \Pg{35:234}und alle folgenden $\nabla(3, \gamma)$ u. s. w. $= 0$ sind. Setzt man in (\emph{A}.) $g = 1$ und überall $\gamma \backsim \gamma + \alpha'$, so bleibt links Alles ungeändert, weil $\alpha'$ \emph{eigentlicher} Modul der Periodicität für die Function $(1, \gamma)'$ ist; rechts erhält $(1, \gamma)$ den Zuwachs $\delta\frac{2\nu\pi i}{\alpha}$, wie zu sehen, wenn man $\alpha'$ in der Form $\lambda\alpha + \nu\beta$ schreibt. Man erhält folglich durch Subtraction der ursprünglichen Formel von der neuen:
\[
0 = \delta\frac{2\nu\pi i}{\alpha} + \{a - b(\gamma + \alpha')\} - \{a - b\gamma\},
\]
mithin
\[
b = \delta\frac{2\nu\pi i}{\alpha\alpha'}. \tag*{(\textit{g}.)}
\]
Setzt man ferner $\gamma \backsim -\gamma$ in (\emph{A}.) für $g = 1$, und addirt die hieraus entstehende Formel zu (\emph{A}.), indem man erwägt, daß
\[
(1, -\gamma + \sigma\alpha + \tau\beta)' = -(1, \gamma - \sigma\alpha - \tau\beta)\Sic{240} \quad \mathrm{und} \quad (1, -\gamma) = -(1, \gamma)
\]
ist, so erhält man
\[
\boldsymbol{S}(1, \gamma + \sigma\alpha + \tau\beta)' - \boldsymbol{S}(1, \gamma - \sigma\alpha - \tau\beta)' = a - b\gamma + a + b\gamma = 2a.
\]
Da nun $-\sigma$ eben so wohl ein vollständiges Restensystem $(\mathrm{mod.}\,\vartheta)$ wie $\sigma$, und $-\tau$ eben so ein vollständiges Restensystem $(\mathrm{mod.}\,\vartheta')$ wie $\tau$ repräsentirt, so ist die so eben hingeschriebene Differenz $\boldsymbol{S} - \boldsymbol{S}$ von der Form $\boldsymbol{D}$, und man erhält folglich nach (\emph{f}.)
\[
a = \delta\left(-\nu\frac{\EISsum\sigma}{\vartheta} + \lambda\frac{\EISsum\tau}{\vartheta'}\right)\cdot\frac{2\pi i}{\alpha'}. \tag*{(\textit{h}.)}
\]
Wenn $\varepsilon$ ungerade ist, kann man immer die $\sigma$ und die $\tau$ auf unendlich viele Arten so annehmen, daß $\EISsum\sigma = 0$, $\EISsum\tau = 0$, also auch $a = 0$ ist. Übrigens ist klar, daß $2\frac{\EISsum\sigma}{\vartheta}$ und $2\frac{\EISsum\tau}{\vartheta'}$ stets ganze Zahlen sein werden.

Ich kann nur noch in aller Kürze folgende Bemerkungen zu dieser Theorie der Transformation hinzufügen. Der Zusammensetzung der linearen Systeme entspricht die Zusammensetzung der Transformationen, welche ihnen zugeordnet sind; alle zur Determinante $\varepsilon$ gehörigen unendlich vielen linearen Systeme lassen sich aus einer endlichen Anzahl reducirter Systeme von der Form
\[
\begin{pmatrix} \vartheta, & 0 \\ \xi, & \pm\vartheta' \end{pmatrix},
\]
wo $\xi$ jede ganze Zahl $\geqq 0$ und $< \vartheta'$ sein kann, durch Zusammensetzung der letztern mit Systemen, deren Determinante $= 1$ ist, ableiten; die Anzahl der reducirten Systeme ist gleich der Factorensumme der Zahl $\varepsilon$; eben so groß ist die Anzahl der wesentlich verschiedenen Transformationen für die Determinante \Pg{35:235}$\varepsilon$, d. h. derjenigen, welche nicht aus einander durch Transformationen abgeleitet werden können, welche zur Determinante 1 gehören. Ist die Determinante $\varepsilon$ ein Quadrat, so tritt das System
\[ \begin{pmatrix} \sqrt{\varepsilon}, & 0 \\ 0, & \sqrt{\varepsilon} \end{pmatrix} \]
als das einfachste vor den andern heraus und liefert die Multiplication. Kehrt man irgend ein lineares System $\begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}$ um, und multiplicirt alle Coëfficienten des umgekehrten Systems mit $\varepsilon$, so erhält man $\begin{pmatrix} \varrho, & -\nu \\ -\mu\Sic{241}, & \lambda \end{pmatrix}$, und setzt man dieses und das ursprüngliche zusammen, so erhält man das System $\begin{pmatrix} \varepsilon, & 0 \\ 0, & \varepsilon \end{pmatrix}$. Auf diese Weise erklärt sich die Zusamensetzung\Sic{242} der Multiplication aus zwei reciproken Transformationen, welche \emph{Jacobi} besonders hervorgehoben hat. Man kann solche Systeme, welche durch Zusammensetzung mit Systemen mit der Determinante 1 (Einheiten unter den Systemen) aus einander hervorgehen, äquivalente Systeme nennen. Setzt man \emph{dieselben} Systeme in \emph{verschiedener} Ordnung zusammen und gestattet sich dabei, für jedes System beliebig ein ihm äquivalentes zu setzen, so entspringen Systeme, welche zwar verschieden sind, aber stets einander äquivalent gemacht werden können; und die ihnen zugeordneten Transformationen sind nicht wesentlich von einander verschieden.

Auch hier, bei der allgemeinen Transformation, ist der Fall von besonderem Interesse, welchen ich schon in §.~3. für $\varepsilon = \pm 1$ betrachtet habe, wenn nämlich die Proportion $\alpha : \beta = \alpha' : \beta'$ Statt findet. Dieser Fall liefert diejenigen Transformationen, welche man die Scale der \emph{complexen} Multiplicationen nennen kann; man findet hier für $\omega$ und $\varpi$ dieselben quadratischen Gleichungen, wie in §.~3., nur kann hier $\varpi$ desto mehr Werthe haben, je größer $\varepsilon$ ist. Da, wenn man die dortige Bezeichnung beibehält,
\[ \varDelta = (\lambda + \varrho)^2 - 4\varepsilon \]
negativ sein muß, so muß $\varepsilon$ nothwendig positiv sein und $\lambda + \varrho$ kann dann alle positiven und negativen Werthe erhalten, welche, abgesehen vom Zeichen, $< 2\sqrt{\varepsilon}$ sind; zu jedem postiven\Sic{243} Werthe von $\varepsilon$ gehören also eine endliche Anzahl von Werthen von $\varDelta$ und eine endliche Anzahl zugehöriger Werthe von $\varpi = \frac{\lambda + \varrho \pm \sqrt{\varDelta}}{2}$, wo übrigens $\lambda + \varrho \equiv \varDelta \;(\mathrm{mod.}\,2)$ ist. Man kann aber auch die Transformationen nach den Werthen von $\varDelta$ ordnen, und zu jedem $\varDelta$ von der Form $4n$ oder $4n + 1$ gehören dann unendlich viele in der so eben hingeschriebenen \Pg{35:236}Form enthaltene Werthe von $\varpi$ und unendlich viele Werthe von
\[ \varepsilon = \frac{\lambda+\varrho+\sqrt{\varDelta}}{2}\cdot\frac{\lambda+\varrho-\sqrt{\varDelta}}{2} = \varpi\varpi'. \]
Als Beispiel, jedoch aus einem etwas andern Gesichtspuncte betrachtet, werde ich die Werthe $\varDelta = -3$ und $\varDelta = -4$ nehmen.

Wenn man $\alpha = 1$ und $\beta$ einer imaginären dritten oder vierten Wurzel der Einheit gleich setzt, also $\beta = i$ oder $\beta = \frac{-1+\sqrt{-3}}{2} = r = \frac{-1+i\sqrt{3}}{2}$, so durchläuft $w = \alpha m + \beta n$ alle \emph{complexen ganzen} Zahlen, welche aus dritten und resp. vierten Wurzeln der Einheit zusammengesetzt sind, und man hat diejenigen Functionen, welche am Schlusse von §.~3. besonders hervorgehoben wurden. Es bedeute in der That $w$ die Totalität aller ganzen complexen Zahlen (aus dritten oder vierten Wurzeln der Einheit) und $k$ eine bestimmte ganze complexe Zahl, ferner $\varkappa$ ein vollständiges \emph{complexes} Restensystem (mod. $k$), d. h. eine Reihe von $\boldsymbol{N}(k) = \boldsymbol{M}(k)^2$ ganzen complexen Zahlen, welche unter einander incongruent sind und deren einer und nur einer jede complexe Zahl (mod. $k$) congruent ist: dann repräsentirt der Ausdruck
\[ kw + \varkappa, \]
eben so wohl als $w$ selbst, die Totalität aller ganzen complexen Zahlen, und man kann folglich in den Doppelsummen, so wie in dem unendlichen Doppelproduct, für diesen Fall $w \backsim kw + \varkappa$ setzen; wodurch nach den verschiedenen Werthen von $\varkappa$, die Summen in $\boldsymbol{N}(k)$ Partialsummen und das Product in $\boldsymbol{N}(k)$ Partialproducte zerfallen. Durch die Substitution $w \backsim kw + \varkappa$ wird
\begin{gather*}
w + k\gamma \backsim kw + k\gamma + \varkappa = k\left(w+\gamma+\frac{\varkappa}{k}\right), \qquad (w+k\gamma)^g \backsim k^g\left(w+\gamma+\frac{\varkappa}{k}\right)^g, \\
1 - \frac{kx}{w+k\gamma} \backsim 1 - \frac{x}{w+\gamma+\frac{\varkappa}{k}}, \quad \mathrm{folglich} \\
(g, k\gamma) \backsim \frac{1}{k^g}\underset{\varkappa}{\mathrm{S}}\left(g, \gamma+\frac{\varkappa}{k}\right), \qquad f(kx, k\gamma) \backsim \boldsymbol{P}_{\varkappa} f\left(x, \gamma+\frac{\varkappa}{k}\right).
\end{gather*}
Es sei hiernach
\[ \frac{1}{k}\underset{\varkappa}{\mathrm{S}}\left(1, \gamma+\frac{\varkappa}{k}\right) = (1, k\gamma) + a - bk\gamma, \]
und man setze in dieser Gleichung $\gamma \backsim \gamma + 1$; die linke Seite bleibt hierbei unverändert, die rechte erhält, da $\delta = -1$ ist\footnote{$\delta$ hat das entgegengesetzte Zeichen des Coëfficienten von $i$ in $\frac{\beta}{\alpha}$, und dieser Coëfficient ist hier $= 1$, wenn es sich um die lemniscatischen, und $= \frac{1}{2}\sqrt{3}$, wenn es sich um die mit den dritten Wurzeln der Einheit zusammenhangenden Functionen handelt, ist also in beiden Fällen positiv; hätte man $w = m - ni$ oder $w = m - nr$, $w = m + nr^2$ gesetzt, so würde $\delta = +1$ sein.}, den Zuwachs $-2h\pi i - bk$, \Pg{35:237}wenn $h$ der Coëfficient von $i$ und resp. von $r$ in $k$ ist; man erhält demnach $kb = -2h\pi i$. Setzt man ferner in der obigen Gleichung $\gamma \backsim -\gamma$, bedenkt daß allgemein $\left(1, -\gamma + \frac{\varkappa}{k}\right) = -\left(1, \gamma - \frac{\varkappa}{k}\right)$, $(1, -k\gamma) = -(1, k\gamma)$ ist und daß jede Zahl aus der Reihe $-\varkappa$ eine und nur eine ihr congruente $(\mathrm{mod.}\,k)$ in der Reihe $\varkappa$ findet, so erhält man durch Addition der aus der Substitution $\gamma \backsim -\gamma$ entspringenden zu der ursprünglichen Gleichung: $ka = -2\boldsymbol{H}\pi i$, wo $\boldsymbol{H}$ der Coëfficient von $i$ und resp. $r$ in $\frac{\mathrm{S}\varkappa}{k}$ ist. Wenn $k$ nicht durch $1 + i$ und resp. durch $1 - r$ oder 2 theilbar ist, so kann man das Restensystem so annehmen, daß immer gleichzeitig die vier Glieder $\pm\varkappa$, $\pm i\varkappa$, resp. die sechs Glieder $\pm\varkappa$, $\pm r\varkappa$, $\pm r^2\varkappa$ vorkommen; dann ist nicht bloß $\boldsymbol{H} = 0$ und $a = 0$, sondern man hat auch diejenige Darstellung des Restensystems, welche in der Theorie der Reste der vierten und sechsten Potenzen von besonderer Wichtigkeit ist. Wenn $k = 1 + i$ resp. $= 1 - r$ ist, so kann man das Restensystem durch die beiden Werthe $\varkappa = 0, 1$ und resp. durch die drei Werthe $\varkappa = 0, \pm 1$ darstellen.

Nachdem auf diese Weise $\nabla$ für die hier angewandte Substitution bestimmt ist, erhält man nach den Principien von §.~3.:
\begin{align*}
(1, k\gamma) &= \frac{1}{k}\mathrm{S}\left(1, \gamma + \frac{\varkappa}{k}\right) + \frac{2\pi i}{k}\mathfrak{C}\left(\frac{\mathrm{S}\varkappa}{k}\right) - 2\pi i\mathfrak{C}(k)\cdot\gamma, \tag*{(\textit{C}.)}\\
(2, k\gamma) &= \frac{1}{k^2}\mathrm{S}\left(2, \gamma + \frac{\varkappa}{k}\right) + \frac{2\pi i}{k}\mathfrak{C}(k),\\
(g, k\gamma) &= \frac{1}{k^g}\mathrm{S}\left(g, \gamma + \frac{\varkappa}{k}\right),\ \text{wenn } g > 2 \text{ ist,}
\end{align*}
\begin{gather*}
\log f(kx, k\gamma) \tag*{(\textit{D}.)}\\
= \mathrm{S}\log f\left(x, \gamma + \frac{\varkappa}{k}\right) - \left\{2\pi i\mathfrak{C}\left(\frac{\mathrm{S}\varkappa}{k}\right) - 2\pi i\mathfrak{C}(k)k\gamma\right\}x - \pi i\mathfrak{C}(k)kx^2;
\end{gather*}
wo das Zeichen $\mathrm{S}$ sich auf alle Werthe von $\varkappa$, die ein vollständiges Restensystem $\mathrm{mod.}\,k$ erschöpfen, erstreckt, und wo der Kürze wegen durch $\mathfrak{C}$ der Coëfficient von $i$ und resp. von $r$ in einer ganzen complexen Zahl aus vierten und resp. aus dritten Wurzeln der Einheit angedeutet wird, so daß z. B.
\begin{gather*}
\mathfrak{C}(2 + 3i) = 3,\quad \mathfrak{C}(4 + 5r) = 5,\quad \mathfrak{C}(i) = 1,\quad \mathfrak{C}(-i) = -1,\quad \mathfrak{C}(r) = 1,\\
\mathfrak{C}(r^2) = \mathfrak{C}(-1 - r) = -1 \text{ ist.}
\end{gather*}

\leavevmode \Pg{35:238}Noch will ich die Multiplicationsformeln, welche sich auf den complexen Multiplicator $k$ beziehen, für die am Schlusse von §.~4. eingeführte Function $\varphi(x) = \{-\gamma f(x, \gamma)\}_{\gamma=0}$ aufstellen. In dieser Function ist ebenfalls entweder $\alpha = 1$, $\beta = i$, oder $\alpha = 1$, $\beta = r = \frac{-1 + i\sqrt{3}}{2}$ zu setzen. Ich werde diese Untersuchung mit einiger Ausführlichkeit anstellen, da auf ihr die im folgenden Paragraphen zu machenden arithmetischen Anwendungen beruhen. Nach (\emph{D}.) hat man
\begin{gather*}
f(kx, k\gamma) = e^{\boldsymbol{T}}\boldsymbol{P}f\left(x, \gamma + \frac{\varkappa}{k}\right), \tag*{($\alpha$.)}\\
\mathrm{wo}\quad \boldsymbol{T} = -2\pi i\left\{\mathfrak{C}\left(\frac{\mathrm{S}\varkappa}{k}\right) - \mathfrak{C}(k)\cdot k\gamma\right\}x - \pi i\,\mathfrak{C}(k)\cdot kx^2.
\end{gather*}
Giebt man in dieser Formel ($\alpha$.) $\varkappa$ außer seinen übrigen $\boldsymbol{N}(k) - 1$ Werthen, deren Inbegriff durch $\varkappa'$ bezeichnet wird, auch den Werth Null, zieht aus dem Producte rechts den Factor $f(x, \gamma)$ heraus, multiplicirt die Formel auf beiden Seiten mit $-k\gamma$ und setzt dann $\gamma = 0$ (wobei zu bemerken, daß $-k\gamma f(kx, k\gamma)$ in $\varphi(kx)$ und $-\gamma f(x, \gamma)$ in $\varphi(x)$ übergeht), so erhält man
\[
\varphi(kx) = e^{\boldsymbol{T}_0}\cdot k\varphi(x)\boldsymbol{P}f\left(x, \frac{\varkappa'}{k}\right). \tag*{($\beta$.)}
\]
Nun ist $f\left(x, \frac{\varkappa'}{k}\right) = \frac{\varphi\left(x - \frac{\varkappa'}{k}\right)}{\varphi\left(\frac{-\varkappa'}{k}\right)}$, und wenn man noch, was erlaubt ist, $\varkappa' \backsim -\varkappa'$ setzt, so ergiebt sich
\[
\varphi(kx) = e^{\boldsymbol{U}}\cdot k\boldsymbol{P}\varphi\left(x + \frac{\varkappa}{k}\right) : \boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right); \tag*{($\gamma$.)}
\]
wo $\boldsymbol{U} = 2\pi i\,\mathfrak{C}\left(\frac{\mathrm{S}\varkappa'}{k}\right)x - \pi i\,\mathfrak{C}(k)\cdot kx^2$ ist.

Man nehme irgend eine reelle ganze Zahl $t$, von der wir zunächst nur voraussetzen, daß sie nicht durch $k$ oder vielmehr durch $\boldsymbol{N}(k)$ theilbar sein soll; später wird diese reelle ganze Zahl $t$ noch anderen Beschränkungen unterworfen werden. Setzt man in ($\gamma$.) $x \backsim tx$ und $\varkappa \backsim t\varkappa$, $\varkappa' \backsim t\varkappa'$, so wird $\boldsymbol{U} \backsim t^2\boldsymbol{U}$; denn da $t$ reell ist, so ist $\mathfrak{C}\left(\frac{t\mathrm{S}\varkappa'}{k}\right) = t\,\mathfrak{C}\left(\frac{\mathrm{S}\varkappa'}{k}\right)$, und führt man die neue Function $\boldsymbol{F}(x) = \varphi(tx)$ ein, so wird $\varphi(kx) \backsim \varphi(ktx) = \boldsymbol{F}(kx)$, $\varphi\left(x + \frac{\varkappa}{k}\right) \backsim \varphi\left(tx + \frac{t\varkappa}{k}\right) = \boldsymbol{F}\left(x + \frac{\varkappa}{k}\right)$, $\varphi\left(\frac{\varkappa'}{k}\right) \backsim \varphi\left(\frac{t\varkappa'}{k}\right) = \boldsymbol{F}\left(\frac{\varkappa'}{k}\right)$, folglich erhält man
\[
\boldsymbol{F}(kx) = e^{t^2\pdot\boldsymbol{U}}k\cdot\boldsymbol{P}\boldsymbol{F}\left(x + \frac{\varkappa}{k}\right) : \boldsymbol{P}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right). \tag*{($\delta$.)}
\]
\Pg{35:239}Es wird sich bald der Nutzen der Einführung der beliebigen reellen ganzen Zahl $t$ zeigen.

Es sei $l$ eine andere complexe ganze Zahl, welche zu $k$ relative Primzahl ist; es sei $\lambda$ das allgemeine Glied eines vollständigen Restensystems (mod. $l$), welches die Null enthält, und $\lambda'$ das allgemeine Glied eines reducirten Restensystems (mod. $l$), d. h. es repräsentire $\lambda'$ diejenige Reihe von $\boldsymbol{N}(l) - 1$ Zahlen, welche verbleiben, wenn man von den $\boldsymbol{N}(l)$ Zahlen $\lambda$ die Null ausschließt. Setzt man in ($\gamma$.) $x \backsim x + \frac{\lambda}{l}$ und multiplicirt über die $\boldsymbol{N}(l)$ Werthe von $\lambda$, so erhält man
\[ \boldsymbol{P}_\lambda \varphi\left(kx + \frac{k\lambda}{l}\right) = e^{\mathrm{S}\boldsymbol{U}} k^{\boldsymbol{N}(l)} \boldsymbol{P}_\lambda \boldsymbol{P}_\varkappa \varphi\left(x + \frac{\lambda}{l} + \frac{\varkappa}{k}\right) : \left\{\boldsymbol{P}_{\varkappa'} \varphi\left(\frac{\varkappa'}{k}\right)\right\}^{\boldsymbol{N}(l)}, \]
wo $\mathrm{S}\boldsymbol{U} = 2\pi i \mathfrak{C}\left(\frac{\mathrm{S}\varkappa'}{k}\right) \mathrm{S}\left(x + \frac{\lambda}{l}\right) - \pi i \mathfrak{C}(k) \cdot k \mathrm{S}\left(x + \frac{\lambda}{l}\right)^2$ ist. Nun ist, wenn man die Formel ($\gamma$.) auf die complexe Zahl $l$ anwendet, indem man zugleich $x \backsim kx$ setzt und das Restensystem (mod. $l$) durch $k\lambda$ repräsentirt:
\begin{gather*}
\varphi(klx) = e^{\boldsymbol{V}'} l \boldsymbol{P}_\lambda \varphi\left(kx + \frac{k\lambda}{l}\right) : \boldsymbol{P}_{\lambda'} \varphi\left(\frac{k\lambda'}{l}\right), \\
\mathrm{wo}\quad \boldsymbol{V}' = 2\pi i \mathfrak{C}\left(\frac{k\mathrm{S}\lambda'}{l}\right) kx - \pi i \mathfrak{C}(l) \cdot lk^2 x^2;
\end{gather*}
folglich erhält man durch Substitution
\[ \varphi(klx) = e^{\boldsymbol{V}' + \mathrm{S}\boldsymbol{U}} \cdot lk^{\boldsymbol{N}(l)} \frac{\boldsymbol{P}_\lambda \boldsymbol{P}_\varkappa \varphi\left(x + \frac{\lambda}{l} + \frac{\varkappa}{k}\right)}{\boldsymbol{P}_{\varkappa'} \varphi\left(\frac{\varkappa'}{k}\right)^{\boldsymbol{N}(l)} \cdot \boldsymbol{P}_{\lambda'} \varphi\left(\frac{k\lambda'}{l}\right)}. \]
Vertauscht man hier $k$ und $l$ mit einander, also auch $\varkappa$ und $\lambda$ mit einander, dividirt die hieraus hervorgehende Formel durch die ursprüngliche und setzt nach geschehener Division $x$, welches sodann nur noch in der Exponentialgröße vorkommt, $= 0$, so erhält man
\[ e^{\mathrm{S}\boldsymbol{U}_0} k^{\boldsymbol{N}(l)-1} \boldsymbol{P}_{\lambda'} \varphi\left(\frac{\lambda'}{l}\right)^{\boldsymbol{N}(k)} \boldsymbol{P}_{\varkappa'} \varphi\left(\frac{l\varkappa'}{k}\right) = e^{\mathrm{S}\boldsymbol{V}_0} l^{\boldsymbol{N}(k)-1} \boldsymbol{P}_{\varkappa'} \varphi\left(\frac{\varkappa'}{k}\right)^{\boldsymbol{N}(l)} \boldsymbol{P}_{\lambda'} \varphi\left(\frac{k\lambda'}{l}\right), \tag*{($\varepsilon$.)} \]
wo
\begin{gather*}
\mathrm{S}\boldsymbol{U}_0 = 2\pi i \mathfrak{C}\left(\frac{\mathrm{S}\varkappa}{k}\right) \mathrm{S}\left(\frac{\lambda}{l}\right) - \pi i \mathfrak{C}(k) k \mathrm{S}\left(\frac{\lambda^2}{l^2}\right), \\
\mathrm{S}\boldsymbol{V}_0 = 2\pi i \mathfrak{C}\left(\frac{\mathrm{S}\lambda}{l}\right) \mathrm{S}\left(\frac{\varkappa}{k}\right) - \pi i \mathfrak{C}(l) l \mathrm{S}\left(\frac{\varkappa^2}{k^2}\right) \text{ ist.}
\end{gather*}
Für die Anwendungen, welche ich im Auge habe, reicht es hin, in der Theorie der complexen Zahlen aus vierten Wurzeln der Einheit für $k$ eine nicht durch $1 + i$, und in der Theorie der complexen Zahlen aus dritten Wurzeln der Einheit \Pg{35:240}, für $k$ eine weder durch $1 - r$, noch durch 2 theilbare Zahl anzunehmen; in diesem Falle kann man das Restensystem $\varkappa'$, wie schon bemerkt, so annehmen, daß es in vier, resp. sechs Theile zerfällt, welche aus einander durch Multiplication mit complexen Einheiten entstehen, d. h. daß die Reihen, deren allgemeine Glieder $\pm\varkappa$, $\pm i\varkappa$, resp. $\pm\varkappa$, $\pm r\varkappa$, $\pm r^2\varkappa$ sind, mit der Reihe zusammenfallen, deren allgemeines Glied $\varkappa$ ist. Unter dieser Voraussetzung wird $\mathrm{S}\varkappa = 0$ und $\mathrm{S}\varkappa^2 = 0$, und dadurch vereinfachen sich die Ausdrücke $\mathrm{S}\boldsymbol{U}_0$ und $\mathrm{S}\boldsymbol{V}_0$, indem $\mathrm{S}\boldsymbol{U}_0 = -\pi i\mathfrak{C}(k)k\mathrm{S}\left(\frac{\lambda^2}{l^2}\right)$ und $\mathrm{S}\boldsymbol{V}_0 = 0$ wird. Setzt man jetzt, um die Function $\boldsymbol{F}$ in ($\varepsilon$.) einzuführen, $\varkappa \backsim t\varkappa$, so wird $\varphi\left(\frac{\varkappa'}{k}\right) \backsim \boldsymbol{F}\left(\frac{\varkappa'}{k}\right)$, $\varphi\left(\frac{l\varkappa'}{k}\right) \backsim \boldsymbol{F}\left(\frac{l\varkappa'}{k}\right)$, also erhält man
\[
\tag*{($\varepsilon'$.)}
e^{\mathrm{S}\boldsymbol{U}_0} k^{\boldsymbol{N}(l)-1}\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right)^{\boldsymbol{N}(k)}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{l\varkappa'}{k}\right) = l^{\boldsymbol{N}(k)-1}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)^{\boldsymbol{N}(l)}\boldsymbol{P}_{\lambda'}\varphi\left(\frac{k\lambda'}{l}\right).
\]

Dem Producte $\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{l\varkappa'}{k}\right)$ muß man eine einfachere Form geben. Es sei $t$ \emph{gerade}. Diese Annahme hindert nicht, nach dem was wir über die complexe Zahl $k$ festgesetzt haben, daß $t$ zu $k$ relative Primzahl sei. $l\varkappa'$ durchläuft ebenso wie $\varkappa'$ ein reducirtes Restensystem (mod. $k$) und jede Zahl in der Reihe, deren allgemeines Glied $l\varkappa'$ ist, findet ihre congruente in der Reihe, deren allgemeines Glied $\varkappa'$ ist; jenes Product läßt sich daher sehr einfach auf das Product $\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)$ zurückführen. Nach (XI.) in §.~4. hat man allgemein
\[
\varphi(x + g\alpha + h\beta) = (-1)^{g+h}e^{\delta\frac{h^2\beta + 2hx}{\alpha}\pi i}\Sic{244}.
\]
Wenn daher $\alpha = 1$, $\beta = i$ oder $= r$ und $t$ \emph{gerade} ist, so hat man
\[
\varphi(tx + tg + th\beta) = e^{-t^2(h^2\beta + 2hx)\pi i}\varphi(tx),
\]
also
\[
\tag*{($\zeta$.)}
\boldsymbol{F}(x + g + h\beta) = e^{\mathfrak{w}t^2}\boldsymbol{F}(x).
\]
wo $\mathfrak{w}$ \emph{von $t$ unabhängig} ist. Hiernach findet sich
\[
\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{l\varkappa'}{k}\right) = e^{\mathfrak{w}t^2}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right);
\]
wo ebenfalls $\mathfrak{w}$ von $t$ unabhängig ist; was wir für die folgenden Anwendungen nur zu wissen brauchen. Der Werth selbst von $\mathfrak{w}$ ist leicht anzugeben; zieht man nämlich von jedem Gliede der Reihe $\frac{l\varkappa'}{k}$ das ihm entsprechende der Reihe $\frac{\varkappa'}{k}$ ab, welches eine Differenz von der Form $g + h\beta$ giebt, wo $g$ und $h$ reelle ganze Zahlen sind, und bezeichnet durch $h$ das allgemeine Glied der Coëfficienten \Pg{35:241}von $\beta$ ($=i$ resp. $=r$) in diesen Differenzen, so hat man
\[
\mathfrak{w} = -(\mathrm{S}h^2\cdot\beta + 2\mathrm{S}h\cdot x)\pi i.
\]
Durch $\mathfrak{w}$ werde ich hier immer einen Ausdruck bezeichnen, um dessen Werth wir uns nicht weiter bekümmern, als daß wir uns überzeugen, er sei von $t$ unabhängig. Hiernach wird aus ($\varepsilon'$.):
\[
\tag*{($\varepsilon''$.)}
e^{\mathrm{S}\boldsymbol{U}_0} e^{\mathfrak{w}t^2} k^{\boldsymbol{N}(l)-1} \boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right)^{\boldsymbol{N}(k)} = l^{\boldsymbol{N}(k)-1}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)^{\boldsymbol{N}(l)-1}\boldsymbol{P}_{\lambda'}\varphi\left(\frac{k\lambda'}{l}\right).
\]
Endlich kann man diese Formel noch dadurch vereinfachen, daß man $\boldsymbol{P}_{\lambda'}\varphi\left(\frac{k\lambda'}{l}\right)$ auf $\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right)$ zurückführt. Man bezeichne das allgemeine Glied der Differenzen, welche man erhält, wenn man von jedem Gliede der Reihe $k\lambda'$ das ihm congruente aus der Reihe $\lambda'$ abzieht, durch $l(g+h\beta)$, so giebt (XI.) §.~4.:
\[
\boldsymbol{P}_{\lambda'}\varphi\left(\frac{k\lambda'}{l}\right) = (-1)^{\mathrm{S}g+\mathrm{S}h}\, e^{-\left\{\mathrm{S}h^2\beta+2\mathrm{S}\left(\frac{h\lambda'}{l}\right)\right\}\pi i}\,\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right) = \boldsymbol{G}\cdot\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right),
\]
folglich
\[
\tag*{($\eta$.)}
e^{\mathrm{S}\boldsymbol{U}_0} e^{\mathfrak{w}t^2} k^{\boldsymbol{N}(l)-1}\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right)^{\boldsymbol{N}(k)-1} = \boldsymbol{G}\cdot l^{\boldsymbol{N}(k)-1}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)^{\mathrm{N}(l)-1}.
\]
Um hieraus den Werth des Products $\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)$ zu finden, auf welchen Alles ankommt, setze man statt $l$ die speciellen Werthe $1+i$, $1-r$ und $2$, letztere Zahl 2 als complexe Primzahl aus dritten Wurzeln der Einheit betrachtet. Wenn $l=1+i$, so hat $\lambda'$ nur den einen Werth $\lambda'=1$, und da $k\equiv 1\;(\mathrm{mod.}\,1+i)$ ist, so erhält man, wenn $k=a+bi$ gesetzt wird, $g+hi=\frac{a+bi-1}{1+i}$, $g=\frac{a+b-1}{2}$, $h=\frac{b-a+1}{2}$, also $(-1)^{g+h}=(-1)^{b}$. Der Exponent der Exponentialgröße in $\boldsymbol{G}$ wird $-\left\{h^2 i+2\,\frac{h}{1+i}\right\}\pi i = -\{h^2 i+(1-i)h\}\pi i$; der imaginäre Bestandtheil dieses Exponenten ist $-h\pi i$, und wenn man seinen reellen Theil wegläßt, so läßt man von $\boldsymbol{G}$ einen \emph{reellen und positiven} Factor weg, den ich mit $\mathfrak{p}$ bezeichne. Man erhält folglich
\[
\boldsymbol{G} = \mathfrak{p}(-1)^{g+h}e^{-h\pi i} = \mathfrak{p}(-1)^{g+2h} = \mathfrak{p}(-1)^{\frac{a+b-1}{2}}.
\]
Ferner ist
\[
\mathrm{S}\boldsymbol{U}_0 = -\pi i\,\mathfrak{C}(k)k\cdot\frac{1}{2i} = -\frac{\pi}{2}\cdot b(a+bi),
\]
und der imaginäre Bestandtheil hiervon ist $-\frac{b^2\pi i}{2}$, also
\[
e^{\mathrm{S}\boldsymbol{U}_0} = \mathfrak{p}e^{-\frac{b^2\pi i}{2}} = \mathfrak{p}\cdot(-i)^{b^2}.
\]
\Pg{35:242}Nimmt man $b$ gerade an, so wird $b^2 \equiv 0 \;(\mathrm{mod.}\,4)$, $e^{\mathrm{S}\boldsymbol{U}_0} = \mathfrak{p}$, und setzt man noch $a + b \equiv 1 \;(\mathrm{mod.}\,4)$, so daß $k$ primär ist, in dem Sinne von \emph{Gauß}, so wird auch $\boldsymbol{G} = \mathfrak{p}$, und nach $(\eta.)$ hat man also für einen primären Werth von $k$, da $\boldsymbol{N}(l) = 2$ ist:
\[ \boldsymbol{P}_{\varkappa'} \boldsymbol{F}\left(\frac{\varkappa'}{k}\right) = \mathfrak{p}\cdot e^{\mathfrak{w} t^2} k\, \varphi\left(\frac{1}{1+i}\right)^{\boldsymbol{N}(k)-1} : (1+i)^{\boldsymbol{N}(k)-1}. \tag*{$(\vartheta_1.)$} \]

Für $l = 1 - r$, $\boldsymbol{N}(l) = 3$ hat $\lambda'$ die beiden Werthe $\pm 1$. Man kann immer annehmen, daß $k \equiv +1 \;(\mathrm{mod.}\,1 - r)$; denn eine der beiden Zahlen $\pm k$ genügt sicher dieser Bedingung; dann ist $k\lambda' \equiv \lambda' \;(\mathrm{mod.}\,1 - r)$, nämlich $\pm k \equiv \pm 1 \;(\mathrm{mod.}\,1 - r)$; $g$ und $h$ haben zwei einander entgegengesetzte Werthe, so daß $\mathrm{S}g = 0$, $\mathrm{S}h = 0$. Der Exponent der in $\boldsymbol{G}$ vorkommenden Exponentialgröße, welchen ich durch $\boldsymbol{W}$ bezeichnen will, ist
\[ \boldsymbol{W} = -\pi i \left\{ \mathrm{S}h^2 r + 2\,\mathrm{S}\left(\frac{h\lambda'}{1 - r}\right) \right\}. \]

Setzt man $k - 1 = (1 - r)(g + hr)$, so durchläuft $h^2$ in der Summe die beiden Werthe $h^2$, $h^2$, und $h\lambda'$ die beiden Werthe $h$, $h$, weil $\lambda' = +1$, $+h$ und $\lambda' = -1$, $-h$ entspricht. Erlaubt man sich nun, im Exponenten beliebig alle reellen Bestandtheile wegzulassen, so kommt $\boldsymbol{W} = -\pi i \{-h^2 + 2h\}$, weil der reelle Bestandtheil von $r$, $= -\frac{1}{2}$, der von $\frac{2}{1 - r}$, $= 1$ ist und in der Parenthese die imaginären Theile weggelassen werden können. Läßt man auch die ganzen Vielfachen von $2\pi i$ weg, so kommt $\boldsymbol{W} = h^2 \pi i = h\pi i$, also $\boldsymbol{G} = \mathfrak{p}(-1)^h$; und setzt man $k = a + br$, so ist $g + hr = \frac{1}{3}(a - 1 + br)(1 - r^2)$, also $3g = 2a - b - 2$, $3h = a + b - 1$ und $\boldsymbol{G} = \mathfrak{p}(-1)^{a+b-1}$. Dasselbe findet man, wenn $k \equiv -1 \;(\mathrm{mod.}\,1 - r)$. Ferner ist $\mathrm{S}\boldsymbol{U}_0 = \frac{2\pi i}{3} b(ar^2 + b)$, und der imaginäre Theil hiervon ist $\frac{\pi i}{3} b(2b - a)$, folglich $e^{\mathrm{S}\boldsymbol{U}_0} = \mathfrak{p}(-1)^{ab} r^{b(a+b)}$; vereinigt man $ab$ mit $a + b - 1$ in $\boldsymbol{G}$ zu $(a - 1)(b - 1)$, welches \emph{gerade} ist, da nicht $a$ und $b$ beide gerade sein sollen, so erhält man
\[ \boldsymbol{P}_{\varkappa'} \boldsymbol{F}\left(\frac{\varkappa'}{k}\right)^2 = \mathfrak{p}\, e^{\mathfrak{w} t^2} r^{b(a+b)} k^2 \boldsymbol{P}_{\lambda'} \varphi\left(\frac{\lambda'}{1 - r}\right)^{\boldsymbol{N}(k)-1} : (1 - r)^{\boldsymbol{N}(k)-1}. \tag*{$(\vartheta_2.)$} \]

Wenn endlich $l = 2$ gesetzt wird und die ähnlichen Berechnungen gemacht werden, so erhält man eine Formel zur Bestimmung der dritten Potenz des in $(\vartheta_2.)$ zur Linken befindlichen Products, und wenn man diese durch $(\vartheta_2.)$ dividirt, so erhält man die erste Potenz jenes Products für den Fall der aus dritten Wurzeln der Einheit zusammengesetzten complexen Zahlen.

\EISrule

\leavevmode \Pg{35:243}Diese Untersuchungen gewinnen auf nachstehende Art eine noch größere Übersichtlichkeit, und man sieht zugleich, daß zur vollständigen Darstellung der in den folgenden Paragraphen gegebenen Beweise der Reciprocitätsgesetze für die Reste der vierten und sechsten Potenzen nur eine geringe Zahl von Betrachtungen erforderlich ist.

Wenn $\alpha = 1$, $\beta = i$ oder $= r$, also $\delta = -1$, und $w$ die Totalität aller complexen ganzen Zahlen von der Form $m + n\beta$ darstellt, und wenn ferner $k$ eine ganze complexe Zahl $a + b\beta$, $\varkappa$ ein vollständiges, $\varkappa'$ ein reducirtes complexes Restensystem mod.\ $k$ ist, so stellt $kw + \varkappa$ ebenfalls die Totalität aller complexen ganzen Zahlen dar und es kann statt $w$ in das unendliche Doppelproduct $f(x, \gamma)$ gesetzt werden, wodurch dasselbe in ein Product von $\boldsymbol{N}(k)$ Doppelproducten $f\left(\frac{x}{k}, \frac{\gamma + \varkappa}{k}\right)$ zerfällt. Die Modification von $\log f(x, \gamma)$ ist $= -\nabla(1, \gamma)x - \frac{1}{2}\nabla(2, \gamma)x^2$; $\nabla(2, \gamma)$ ist gleich dem Coëfficienten von $\gamma$ in $\nabla(1, \gamma)$ mit entgegengesetztem Zeichen genommen, und $\nabla(1, \gamma)$, dessen lineare Form in Bezug auf $\gamma$ man schon kennt, findet sich, wenn man in die Formel $\frac{1}{k}\mathrm{S}\left(1, \frac{\gamma + \varkappa}{k}\right) = (1, \gamma) + \nabla(1, \gamma)$ zuerst $\gamma \backsim \gamma + k$, dann $\gamma \backsim -\gamma$ setzt und die uneigentliche Periodicität von $(1, \gamma)$ berücksichtigt, nach welcher $(1, \gamma + g + h\beta) = (1, \gamma) - 2h\pi i$ ist. Man findet auf diese Weise
\begin{gather*}
\nabla(1, \gamma) = \frac{-2\pi i}{k}\left(\mathfrak{C}\,\mathrm{S}\left(\frac{\varkappa}{k}\right) - \mathfrak{C}(k)\gamma\right), \qquad \nabla(2, \gamma) = \frac{-2\pi i}{k}\mathfrak{C}(k), \\
\nabla \log f(x, \gamma) = \frac{2\pi i}{k}\left(\left(\mathfrak{C}\,\mathrm{S}\,\frac{\varkappa}{k} - \mathfrak{C}k \cdot \gamma\right)x + \frac{1}{2}\mathfrak{C}k \cdot x^2\right), \\
\boldsymbol{P}_{\varkappa} f\left(\frac{x}{k}, \frac{\gamma + \varkappa}{k}\right) = e^{\nabla \log f(x, \gamma)} f(x, \gamma), \qquad \boldsymbol{P}_{\varkappa} f\left(x, \gamma + \frac{\varkappa}{k}\right) = e^{\nabla \log f(kx, k\gamma)} f(kx, k\gamma).
\end{gather*}
Multiplicirt man letztere Gleichung auf beiden Seiten mit $-k\gamma$, stellt die $\boldsymbol{N}(k)$ Zahlen $\varkappa$ aus der Null und den $\boldsymbol{N}(k) - 1$ Zahlen $\varkappa'$ zusammen und setzt zuletzt $\gamma = 0$ und $x \backsim -x$, indem man die aus der Definition der unendlichen Doppelproducte von selbst hervorgehenden Relationen $-\gamma f(x, \gamma) = \varphi(x)$, $f\left(x, \frac{\varkappa'}{k}\right) = \dfrac{\varphi\left(\frac{\varkappa'}{k} - x\right)}{\varphi\left(\frac{\varkappa'}{k}\right)}$, $-k\gamma f(kx, k\gamma) = \varphi(kx)$, $\varphi(-x) = -\varphi(x)$ berücksichtigt, so ergiebt sich:
\[
e^{\nabla \log f(-kx, 0)} \varphi(kx) = \frac{k\boldsymbol{P}\varphi\left(x + \frac{\varkappa}{k}\right)}{\boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right)}; \tag*{(1.)}
\]
wo $\nabla \log f(-kx, 0) = 2\pi i\left(-\mathfrak{C}\,\mathrm{S}\left(\frac{\varkappa}{k}\right)x + \frac{1}{2}\mathfrak{C}(k) \cdot kx^2\right)$.

\leavevmode \Pg{35:244}Es sei $l$ eine zweite complexe ganze Zahl, welche mit $k$ keinen gemeinschaftlichen Theiler hat; $\lambda$ sei ein vollständiges, $\lambda'$ ein reducirtes Restensystem (mod. $l$); ferner sei $\boldsymbol{N}(k) = p$, $\boldsymbol{N}(l) = q$, und man setze der Kürze wegen die Producte
\begin{gather*}
\boldsymbol{P}_{\varkappa'}\varphi\left(\frac{\varkappa'}{k}\right) = \psi(k), \qquad \boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right) = \psi(l), \\
\boldsymbol{P}_{\lambda}\varphi\left(kx + \frac{k\lambda}{l}\right) = \boldsymbol{A}, \quad \boldsymbol{P}_{\lambda}\varphi\left(kx + \frac{\lambda}{l}\right) = \boldsymbol{B}, \quad \boldsymbol{P}_{\varkappa}\boldsymbol{P}_{\lambda}\varphi\left(x + \frac{\varkappa}{k} + \frac{\lambda}{l}\right) = \boldsymbol{C}.
\end{gather*}

Da die Vielfachen $k\lambda'$, wenn man sie durch den mod. $l$ dividirt, ihre Reste, welche sämmtlich verschieden sind, in der Reihe $\lambda'$ finden, so sei
\[ k\lambda' \equiv \lambda_1 \;(\mathrm{mod.}\,l) \quad \mathrm{und} \quad k\lambda' = \lambda_1 + (\nu_0 + \nu\beta)l, \]
wo $\lambda_1$ unter den $\lambda'$ befindlich ist, und alle $\lambda_1$ mit allen $\lambda'$, wenn auch in anderer Ordnung, zusammenfallen. Auf ähnliche Weise sei, da die Vielfachen $l\varkappa'$ (mod. $k$) ihre Reste unter den $\varkappa'$ haben, und diese Reste die sämmtlichen $\varkappa'$ erschöpfen,
\[ l\varkappa' \equiv \varkappa_1 \;(\mathrm{mod.}\,k) \quad \mathrm{und} \quad l\varkappa' = \varkappa_1 + (\mu_0 + \mu\beta)k; \]
wo alle $\varkappa_1$ mit allen $\varkappa'$, wenn auch in anderer Ordnung, zusammenfallen. Da hiernach $\frac{k\lambda'}{l} = \frac{\lambda_1}{l} + \nu_0 + \nu\beta$ ist, so folgt aus der uneigentlichen Periodicität der Function $\varphi$:
\[ \varphi\left(kx + \frac{k\lambda'}{l}\right) = (-1)^{\nu_0 + \nu} e^{-2\pi i\left(\frac{1}{2}\nu^2\beta + \frac{\nu\lambda_1}{l} + \nu kx\right)}\varphi\left(kx + \frac{\lambda_1}{l}\right). \]
Setzt man für $\lambda$ alle seine $q$ Werthe und jedesmal die entsprechenden Werthe von $\lambda_1$, $\nu_0$ und $\nu$, so kommt, da alle $\lambda_1$ mit allen $\lambda'$ zusammenfallen:
\[ \boldsymbol{A} = e^{2\pi i\pdot \boldsymbol{V}}\boldsymbol{B}, \quad \mathrm{wo} \quad \boldsymbol{V} = \frac{1}{2}\mathrm{S}\nu_0 + \frac{1}{2}\mathrm{S}\nu - \frac{1}{2}\mathrm{S}\nu^2\beta - \frac{\mathrm{S}(\nu\lambda_1)}{l} - \mathrm{S}\nu\cdot kx. \]
Aus (1.) erhält man, wenn $x \backsim x + \frac{\lambda}{l}$ gesetzt und über alle Werthe von $\lambda$ multiplicirt wird:
\[ e^{2\pi i\pdot \boldsymbol{W}}\cdot \boldsymbol{A} = \frac{k^q}{\psi(k)^q}\boldsymbol{C}; \]
wo $\boldsymbol{W} = -\mathfrak{C}\mathrm{S}\left(\frac{\varkappa}{k}\right)\cdot\mathrm{S}\left(x + \frac{\lambda}{l}\right) + \frac{1}{2}\mathfrak{C}(k)k\mathrm{S}\left(x + \frac{\lambda}{l}\right)^2$. Endlich erhält man aus (1.), wenn man $k \backsim l$, also auch $\varkappa \backsim \lambda$, $\varkappa' \backsim \lambda'$, und außerdem $x \backsim kx$ setzt:
\[ e^{2\pi i\pdot \boldsymbol{Z}}\varphi(klx) = \frac{l}{\psi(l)}\boldsymbol{B}, \quad \mathrm{wo} \quad \boldsymbol{Z} = -\mathfrak{C}\mathrm{S}\left(\frac{\lambda}{l}\right)kx + \frac{1}{2}\mathfrak{C}(l)lk^2x^2, \]
\Pg{35:245}und aus der Verbindung dieser drei Formeln $\boldsymbol{A} = e^{2\pi i\pdot \boldsymbol{V}}\boldsymbol{B}$, $e^{2\pi i\pdot \boldsymbol{W}}\boldsymbol{A} = \frac{k^q}{\psi(k)^q}\boldsymbol{C}$ und $e^{2\pi i\pdot \boldsymbol{Z}}\varphi(klx) = \frac{l}{\psi(l)}\boldsymbol{B}$ folgt
\[ \frac{\varphi(klx)}{\boldsymbol{C}} = \frac{l}{\psi(l)}\cdot\frac{k^q}{\psi(k)^q}e^{2\pi i(-\boldsymbol{V}-\boldsymbol{W}-\boldsymbol{Z})}. \]
Die linke Seite dieser Gleichung bleibt unverändert, wenn man $k$ mit $l$ vertauscht; dasselbe muß also auch rechts der Fall sein. Zunächst müssen daher die Coëfficienten von $x$ und $x^2$ in $-\boldsymbol{V}-\boldsymbol{W}-\boldsymbol{Z}$ bei der Vertauschung von $k$ mit $l$ unverändert bleiben, was sich auch leicht a posteriori verificiren läßt. Setzt man ferner das constante Glied in $-\boldsymbol{V}-\boldsymbol{W}-\boldsymbol{Z}$, welches von rein arithmetischer Form ist, $= [l; k]$, nämlich
\[ [l; k] = \mathfrak{C}\mathrm{S}\left(\frac{\varkappa}{k}\right)\cdot\mathrm{S}\left(\frac{\lambda}{l}\right) - \frac{1}{2}\mathfrak{C}(k)k\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) - \frac{1}{2}\mathrm{S}\nu_0 - \frac{1}{2}\mathrm{S}\nu + \frac{1}{2}\mathrm{S}\nu^2\beta + \frac{\mathrm{S}(\nu\lambda_1)}{l}, \]
und in ähnlicher Weise
\[ [k; l] = \mathfrak{C}\mathrm{S}\left(\frac{\lambda}{l}\right)\cdot\mathrm{S}\left(\frac{\varkappa}{k}\right) - \frac{1}{2}\mathfrak{C}(l)l\mathrm{S}\left(\frac{\varkappa^2}{k^2}\right) - \frac{1}{2}\mathrm{S}\mu_0 - \frac{1}{2}\mathrm{S}\mu + \frac{1}{2}\mathrm{S}\mu^2\beta + \frac{\mathrm{S}(\mu\varkappa_1)}{k}, \]
so erhält man durch Vertauschung von $k$ mit $l$, aus obiger Gleichung:
\begin{gather*}
\frac{l}{\psi(l)}\cdot\frac{k^q}{\psi(k)^q}e^{2\pi i\pdot [l;\, k]} = \frac{k}{\psi(k)}\cdot\frac{l^p}{\psi(l)^p}e^{2\pi i\pdot [k;\, l]}, \quad \text{also} \\
\frac{k^{q-1}}{\psi(k)^{q-1}} = e^{2\pi i[k;\, l]}e^{-2\pi i[l;\, k]}\frac{l^{p-1}}{\psi(l)^{p-1}}. \tag*{(2.)}
\end{gather*}
Aus dieser Gleichung läßt sich für unendlich viele Werthe von $q - 1$ die $(q - 1)$te Potenz von $\frac{k}{\psi(k)}$ finden, wenn man $l$ specielle Werthe giebt; aber da die Darstellung von $\frac{k}{\psi(k)}$ durch Wurzelgrößen und namentlich durch solche, deren Wurzel-Exponenten durch 2 oder 3 theilbar sind, für die nachfolgende Anwendung gänzlich unbrauchbar ist, so muß man einen Werth von $l$ suchen, oder solche Werthe von $l$ combiniren, durch welche die Darstellung von $\frac{k}{\psi(k)}$ in rationaler und unzweideutiger Form möglich wird. Wenn $\beta = i$ ist, so ist $l = 1 + i$ ein Werth, für welchen unmittelbar $q - 1 = 1$ wird. Wenn $\beta = r$ ist, so hat man die beiden Werthe $l = 1 - r$ und $l = 2$, für welche $q - 1 = 2$ resp. $q - 1 = 3$ ist, und man erhält die 2te und die 3te Potenz des oft erwähnten Quotienten, und durch deren Combination (Division) die erte\Sic{245} Potenz jenes Quotienten.

\leavevmode \Pg{35:246}Die Ausdrücke $[l; k]$ und $[k; l]$ vereinfachen sich für specielle Formen, die sich den Restensystemen geben lassen. Wenn zunächst mit jedem $\varkappa$ auch sein entgegengesetzter Werth $-\varkappa$ in dem Restensysteme $(\mathrm{mod.}\,k)$ vorkommt, so ist $\mathrm{S}\varkappa = 0$, und da aus $\varkappa \backsim -\varkappa$; $\mu_0 \backsim -\mu_0$, $\mu \backsim -\mu$ folgt, so ist auch $\mathrm{S}\mu_0 = 0$, $\mathrm{S}\mu = 0$. Wenn ferner für $\beta = r$ immer gleichzeitig $\varkappa$, $r\varkappa$, $r^2\varkappa$ vorkommen, so ist ebenfalls $\mathrm{S}\varkappa = 0$ und auch $\mathrm{S}\varkappa^2 = 0$; und da unter dieser Voraussetzung immer drei Werthe von $\mu_0 + \mu r$, wie $\mu_0 + \mu r$, $-\mu + (\mu_0 - \mu) r$, $(\mu - \mu_0) - \mu_0 r$, zusammengehören, deren Summe verschwindet, so ist $\mathrm{S}\mu_0 = 0$, $\mathrm{S}\mu = 0$. Wenn endlich für $\beta = i$ immer gleichzeitig die vier Werthe $\pm\varkappa$, $\pm i\varkappa$ von $\varkappa$ vorkommen, so ist $\mathrm{S}\varkappa = 0$, $\mathrm{S}\varkappa^2 = 0$, $\mathrm{S}\mu_0 = 0$, $\mathrm{S}\mu = 0$. Nimmt man demnach an, das Restensystem $\mathrm{mod.}\,k$ sei so construirt, daß für $\beta = i$ immer gleichzeitig die vier associirten Reste $\pm\varkappa$, $\pm i\varkappa$ und für $\beta = r$ immer gleichzeitig die sechs associirten Reste $\pm\varkappa$, $\pm r\varkappa$, $\pm r^2\varkappa$ vorkommen, wenn $\varkappa$ vorkommt, welche Constructionsweise sich beiläufig die Eintheilung des Restensystems in seine vier, resp. sechs \emph{associirten} Theile nennen läßt, so nehmen $[l; k]$ und $[k; l]$ folgende einfachere Form an:
\begin{align*}
[l; k] &= -\tfrac{1}{2}\mathfrak{C}(k)k\,\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) - \tfrac{1}{2}\mathrm{S}\nu_0 - \tfrac{1}{2}\mathrm{S}\nu + \tfrac{1}{2}\mathrm{S}\nu^2\cdot\beta + \frac{\mathrm{S}(\nu\lambda_1)}{l},\\
[k; l] &= \tfrac{1}{2}\mathrm{S}\mu^2\cdot\beta + \frac{\mathrm{S}(\mu\varkappa_1)}{k}.
\end{align*}
Diese Annahme schließt die Fälle aus, wenn $k$ durch $1 + i$, für $\beta = i$, und wenn $k$ durch $1 - r$, oder durch 2, für $\beta = r$, theilbar ist. Man bemerke (was für das Folgende von besonderer Wichtigkeit ist), daß in dieser Form $[k; l] \backsim t^2[k; l]$, wenn $\varkappa \backsim t\varkappa$ gesetzt wird, wo $t$ reell und ganz, und nicht durch $p$ theilbar ist: denn aus $\varkappa \backsim t\varkappa$ folgt $\varkappa_1 \backsim t\varkappa_1$ und, da $t$ reell angenommen wird, $\mu \backsim t\mu$, $\mu^2 \backsim t^2\mu^2$, $\mu\varkappa_1 \backsim t^2\mu\varkappa_1$, also $\mathrm{S}\mu^2 \backsim t^2\mathrm{S}\mu^2$ und $\mathrm{S}(\mu\varkappa_1) \backsim t^2\mathrm{S}(\mu\varkappa_1)$.

Ich komme zu der übersichtlichen Darstellung der Berechnung von $[1 + i; k]$, $[1 - r; k]$ und $[2; k]$.

\emph{Erstens}, für $\beta = i$, $l = 1 + i$ ist $\lambda' = 1$, $\nu_0 + \nu i = \frac{k - 1}{1 + i}$, also wenn $k = a + bi$ gesetzt wird, $\nu_0 = \frac{a + b - 1}{2}$, $\nu = \frac{b - a + 1}{2}$; $-\frac{1}{2}\mathfrak{C}(k)k\,\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) = -\frac{1}{2}b(a + bi)\cdot\frac{1}{2i} = \frac{1}{4}(-b^2 + abi)$, $-\frac{1}{2}\mathrm{S}\nu_0 - \frac{1}{2}\mathrm{S}\nu = -\frac{1}{2}b$, $\frac{1}{2}\mathrm{S}\nu^2\beta = \frac{1}{8}(b - a + 1)^2\cdot i$, $\frac{\mathrm{S}(\nu\lambda_1)}{l} = \frac{b - a + 1}{2(1 + i)} = \frac{1}{4}(b - a + 1) - \frac{1}{4}(b - a + 1)i$, mithin
\[ [1 + i; k] = -\tfrac{1}{4}(b^2 + b + a - 1) + \tfrac{1}{8}i(2ab + (b - a + 1)^2 - 2(b - a + 1)). \]
\Pg{35:247}Nun ist $(b - a + 1)^2 - 2(b - a + 1) = (b - a)^2 - 1$, also der Coëfficient von $\frac{1}{8}i$, $= 2ab + (b - a)^2 - 1 = a^2 + b^2 - 1 = p - 1$, folglich
\[ [1 + i; k] = -\tfrac{1}{4}(b^2 + b + a - 1) + \tfrac{1}{8}(p - 1)i. \]

\emph{Zweitens}, für $\beta = r$, $l = 1 - r$ ist $\lambda' = \pm 1$, also zunächst $\mathrm{S}\nu_0 = 0$, $\mathrm{S}\nu = 0$, $[1 - r; k] = -\frac{1}{2}\mathfrak{C}(k)k\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) + \frac{1}{2}\mathrm{S}\nu^2 \cdot r + \frac{\mathrm{S}\nu\lambda_1}{l}$. Nimmt man $k \equiv 1 \;(\mathrm{mod.}\,1 - r)$ an und setzt
\[ k = a + br,\ \frac{k - 1}{1 - r} = g + hr = \tfrac{1}{3}(a - 1 + br)(1 - r^2) = \tfrac{1}{3}(2a - b - 2) + \tfrac{1}{3}(a + b - 1)r, \]
so sind $\nu = \pm h$ die beiden Werthe von $\nu$, und $\lambda_1 = \lambda' = \pm 1$ die entsprechenden Werthe von $\lambda_1$. Hiernach ist $\mathrm{S}\lambda^2 = 2$, $\mathrm{S}\nu^2 = 2h^2$, $\mathrm{S}(\nu\lambda_1) = 2h$, $-\frac{1}{2}\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) = \frac{-1}{(1 - r)^2} = \frac{1}{3}r^2$, $\frac{1}{2}\mathrm{S}\nu^2 \cdot r = h^2 r$, $\frac{\mathrm{S}\nu\lambda_1}{l} = \frac{2h}{1 - r} = \frac{2}{3}h(1 - r^2)$, also $[1 - r; k]$ $= \frac{1}{3}b(a + br)r^2 + h^2 r + \frac{2}{3}h(1 - r^2) = \frac{1}{3}b^2 + \frac{2}{3}h + h^2 r + \frac{1}{3}(ab - 2h)r^2 =$ $\frac{1}{3}(b^2 - ab + 4h) + (h^2 + \frac{2}{3}h - \frac{1}{3}ab)r = \frac{1}{3}(b^2 - ab + 4h) - \frac{1}{2}(h^2 + \frac{2}{3}h - \frac{1}{3}ab)$ $+ \frac{1}{2}(h^2 + \frac{2}{3}h - \frac{1}{3}ab)\sqrt{-3}$. Nun ist $h^2 + \frac{2}{3}h = \frac{1}{9}\{(3h + 1)^2 - 1\} = \frac{1}{9}\{(a + b)^2 - 1\}$, also ist der Coëfficient von $\sqrt{-3}$, $\frac{1}{18}\{(a + b)^2 - 3ab - 1\} = \frac{1}{18}\{a^2 - ab + b^2 - 1\}$ $= \frac{1}{18}(p - 1)$. Der reelle Theil wird
\[ \tfrac{1}{3}(b^2 + ab) - \tfrac{1}{2}\{(a + b - 1)^2 - 3ab\} - 2ab + h + 4h^2, \]
weil $(a + b - 1)^2 = 9h^2$ ist. Es ist aber $(a + b - 1)^2 - 3ab = p - 2a - 2b + 1$ $= p - 1 - 6h$, und $b^2 + ab = b(a + b) = b(3h + 1)$, also wird der reelle Theil $= \frac{1}{3}b - \frac{1}{2}(p - 1) + bh - 2ab + 4h + 4h^2$. Läßt man die ganze Zahl $bh - 2ab + 4h + 4h^2$ weg, so ändert sich $e^{2\pi i[1 - r; k]}$ nicht; man darf daher auch bloß $[1 - r; k] = \frac{1}{3}b - \frac{1}{2}(p - 1) + \frac{1}{18}(p - 1)\sqrt{-3}$ setzen. Wenn $k$ nicht durch 2 theilbar ist, so ist auch das Glied $-\frac{1}{2}(p - 1)$ eine ganze Zahl und kann ebenfalls weggelassen werden, so daß bloß $[1 - r; k] = \frac{1}{3}b + \frac{1}{18}(p - 1)\sqrt{-3}$ ist. Die vollständigere Formel gilt aber auch für einen geraden Werth von $k$.

Wenn endlich \emph{drittens} $\beta = r$, $l = 2$ gesetzt wird und dem $\lambda'$ die drei Werthe $1, r, r^2$ gegeben werden, so erhält man $\mathrm{S}\lambda^2 = 0$, $\mathrm{S}\nu_0 = 0$, $\mathrm{S}\nu = 0$; also ist bloß $[2; k] = \frac{1}{2}\mathrm{S}\nu^2 \cdot r + \frac{1}{2}\mathrm{S}(\nu\lambda_1)$. Es sei $k \equiv 1 \;(\mathrm{mod.}\,2)$ und $\frac{k - 1}{2} = g + hr$, $g = \frac{a - 1}{2}$, $h = \frac{1}{2}b$, so erhält man ferner $\lambda_1 = \lambda' = 1, r, r^2$ und, diesen Werthen entsprechend, $\nu = h, g - h, -g$, also $\frac{1}{2}\mathrm{S}\nu^2 = g^2 - gh + h^2$, $\mathrm{S}(\nu\lambda_1) =$ $h + (g - h)r - gr^2 = g + h + (2g - h)r$, folglich
\[ [2; k] = \tfrac{1}{2}(g + h) + \tfrac{1}{2}(2g^2 - 2gh + 2h^2 + 2g - h)r. \]
\Pg{35:248}Nun ist $g + h = \frac{a + b - 1}{2}$, $2g^2 + 2g = 2(g + \frac{1}{2})^2 - \frac{1}{2} = \frac{1}{2}a^2 - \frac{1}{2}$, $-2gh - h = -(2g + 1)h = -\frac{1}{2}ab$, $2h^2 = \frac{1}{2}b^2$, also
\[ [2;\, k] = \tfrac{1}{2} \cdot \frac{a + b - 1}{2} + \tfrac{1}{4}(a^2 - ab + b^2 - 1)r = \tfrac{1}{2} \cdot \frac{a + b - 1}{2} + \tfrac{1}{4}(p - 1)r. \]

Die drei eben gefundenen Werthe
\begin{align*}
[1 + i;\, k] &= -\tfrac{1}{4}(b^2 + b + a - 1) + \tfrac{1}{8}(p - 1)i,\\
[1 - r;\, k] &= \qquad \tfrac{1}{3}b + \tfrac{1}{18}(p - 1)\sqrt{-3},\\
[2;\, k] &= \tfrac{1}{2} \cdot \frac{a + b - 1}{2} + \tfrac{1}{4}(p - 1)r, \;\; \text{geben}
\end{align*}
\begin{gather*}
e^{2\pi i[1 + i;\, k]} = i^{-(b^2 + b + a - 1)} e^{-\frac{1}{4}\pi(p - 1)},\\
e^{2\pi i[1 - r;\, k]} = r^b e^{-\frac{1}{9}\pi(p - 1)\sqrt{3}}, \qquad e^{2\pi i[2;\, k]} = (-1)^{\frac{1}{2}(a + b - 1)} e^{\frac{1}{2}\pi(p - 1)ri}.
\end{gather*}
Setzt man wirklich nach und nach die drei so eben betrachteten Werthe von $l$ in die Gleichung (2.), so erhält man
\begin{gather*}
\frac{k}{\psi(k)} = i^{b^2 + b + a - 1} e^{\frac{1}{4}\pi(p - 1)} \left\{\frac{1 + i}{\psi(1 + i)}\right\}^{p - 1} \cdot e^{2\pi i[k;\, 1 + i]}, \;\; \text{wenn } \beta = i, \;\text{und} \tag*{(3.)}\\
\frac{k}{\psi(k)} = (-1)^{\frac{a + b - 1}{2}} r^{-b} e^{(-\frac{1}{2}\pi ri - \frac{1}{9}\pi\sqrt{3})(p - 1)} \left\{\frac{2\psi(1 - r)}{(1 - r)\psi(2)}\right\}^{p - 1} e^{2\pi i\{[k;\, 2] - [k;\, 1 - r]\}}, \tag*{(4.)}
\end{gather*}
wenn $\beta = r$. Wird dieser Werth von $\frac{k}{\psi(k)} = \frac{k}{\boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right)}$ in (1.) substituirt, und setzt man, um die Formeln vereinigen zu können, $\varrho = i^{b^2 + b + a - 1}$, wenn $\beta = i$, $k = a + bi$ ist, und $\varrho = (-1)^{\frac{a + b - 1}{2}} r^{-b}$, wenn $\beta = r$, $k = a + br$ ist, und schreibt endlich in (1.) $tx$ statt $x$ und $t\varkappa$ statt $\varkappa$, so erhält man eine Formel von folgender Gestalt:
\[ \boldsymbol{F}(kx) = \varrho c^{p - 1} e^{\mathfrak{w}t^2} \cdot \boldsymbol{P}_{\varkappa} \boldsymbol{F}\left(x + \frac{\varkappa}{k}\right) = \varrho c^{p - 1} e^{\mathfrak{w}t^2} \boldsymbol{F}(x) \boldsymbol{P}_{\varkappa'} \boldsymbol{F}\left(x + \frac{\varkappa'}{k}\right); \tag*{(\textit{E}.)} \]
wo $\boldsymbol{F}(x) = \varphi(tx)$, $c$ eine rein numerische Constante, welche durch (3.) und (4.) und $\mathfrak{w}$ ein von $t$ unabhängiger Werth ist, der durch (3.), (4.) und (1.) vollständig bestimmt ist, während die den beiden Werthen $\beta = i$ und $\beta = r$ entsprechenden Werthe der complexen Einheit $\varrho$ so eben hingeschrieben worden sind.

Die beiden nachstehenden Formeln, welche als specielle Fälle in dem Vorhergehenden enthalten sind, müssen noch, wegen ihrer besondern Wichtigkeit für die Anwendung des folgenden Paragraphen, ausdrücklich hervorgehoben werden. Setzt man in die Formel (1.) für $k$ eine complexe Einheit, \Pg{35:249}welche ich durch $\mathfrak{e}$ bezeichne, so daß $\mathfrak{e} = \pm 1, \pm i$, wenn $\beta = i$, $\mathfrak{e} = \pm 1, \pm r, \pm r^2$, wenn $\beta = r$, so hat $\varkappa$ nur den einen Werth Null, die $\varkappa'$ sind gar nicht vorhanden, und setzt man noch $x \backsim tx$, so erhält man
\[
\boldsymbol{F}(\mathfrak{e}x) = \mathfrak{e}\cdot e^{\mathfrak{w}t^2} \boldsymbol{F}(x), \tag*{(\textit{F}.)}
\]
wo ebenfalls $\mathfrak{w}$ von $t$ unabhängig ist, nämlich $\mathfrak{w} = -\pi i \mathfrak{C}(\mathfrak{e})\cdot \mathfrak{e} x^2$, welches sich nach den verschiedenen Werthen von $\mathfrak{e}$ entweder auf 0 oder auf $\pm \pi i\cdot \mathfrak{e} x^2$ reducirt. Die letzte Formel, welche wir aufzustellen haben, ist die oben benutzte, welche mit der Formel (XI.) in §.~4. zusammenfällt und die uneigentliche Periodicität der Function $\varphi$ ausdrückt. Sie wird, wenn man $t$ \emph{gerade} annimmt, für die Function $\boldsymbol{F}$:
\[
\boldsymbol{F}(x + k) = e^{\mathfrak{w}t^2} \boldsymbol{F}(x); \tag*{(\textit{G}.)}
\]
wo $k$ irgend eine ganze complexe Zahl vorstellt; $\mathfrak{w}$ hangt von $x$ und von $k$ ab, aber nicht von $t$. Wenn also $x$ und $y$ irgend zwei Werthe sind, welche sich um eine ganze complexe Zahl von einander unterscheiden, so ist
\[
\boldsymbol{F}(x) = e^{\mathfrak{w}t^2} \boldsymbol{F}(y). \tag*{(\textit{G}$'$.)}
\]
Die Formeln (\emph{G}.) und (\emph{G}$'$.) gelten aber nur in dieser Einfachheit, wenn $t$ eine \emph{gerade} Zahl ist.

\Sec{7. Arithmetische Anwendungen.}{7. Arithmetische Anwendungen.}

Diese Anwendungen beruhen, außer auf den Betrachtungen des vorhergehenden Paragraphen, auf dem folgenden sehr einfachen Lemma.

„Wenn eine Gleichung von der Form $\boldsymbol{A} = \boldsymbol{B}e^{\mathfrak{w}t^2}$, in welcher $\boldsymbol{A}$, $\boldsymbol{B}$ und $\mathfrak{w}$ von $t$ unabhängig sind, für alle \emph{ganzen reellen} Werthe von $t$ Statt findet, welche durch eine gewisse Reihe von ganzen Zahlen theilbar und durch eine gewisse andere Reihe von Zahlen, die zu 2 und zu 3 relative Primzahlen sind, nicht theilbar sind, so ist nothwendig $\boldsymbol{A} = \boldsymbol{B}$ und $\mathfrak{w}t^2 = 0$ oder wenigstens ein Vielfaches von $2\pi i$; und wenn in der zweiten Reihe von Zahlen auch die 3 befindlich ist, so kann doch der Quotient von $\boldsymbol{A}$ durch $\boldsymbol{B}$ nur eine dritte Wurzel der Einheit sein.”

Denn da, wegen $e^{\mathfrak{w}t^2} = \dfrac{\boldsymbol{A}}{\boldsymbol{B}} = \boldsymbol{C}$, $e^{\mathfrak{w}t^2}$ von $t$ unabhängig ist, und da die Beschränkungen, welchen die Werthe von $t$ unterworfen sind, nicht hindern, $t$ größer als jede gegebene Größe anzunehmen, so muß zunächst der reelle Theil von $\mathfrak{w}$ verschwinden, weil sonst $e^{\mathfrak{w}t^2}$ größer oder kleiner als jede Größe, z. B. $\dfrac{\boldsymbol{A}}{\boldsymbol{B}}$, gemacht werden könnte. Die Bedingungen, welchen $t$ unterworfen \Pg{35:250}ist, reduciren sich darauf, daß $t$ durch eine gegebene ganze Zahl $g$ theilbar und durch eine Reihe von ungeraden Primzahlen $p, p', \EISdots{4}$ nicht theilbar sein soll; die erste Bedingung reducirt die vorgelegte Gleichung auf eine andere von ähnlicher Form, in welcher $\mathfrak{w} \backsim g^2\mathfrak{w}$ und $t$ alle ganzen Werthe haben kann, die weder durch $p$ noch durch $p'$ etc. theilbar sind. Da diese Primzahlen nach der Voraussetzung sämmtlich ungerade sind, so darf man $t = 1$ und $t = 2$ setzen und erhält $e^{\mathfrak{w}} = \boldsymbol{C}$, $e^{4\mathfrak{w}} = \boldsymbol{C}$, also $e^{3\mathfrak{w}} = 1$; folglich ist $\mathfrak{w}$ von der Form $\frac{2n\pi i}{3}$, wo $n$ eine ganze Zahl ist. Wenn nun die 3 in der Reihe der Primzahlen $p, p', \EISdots{4}$ vorkommt, so ist doch immer $\boldsymbol{C}$ einer dritten Wurzel der Einheit gleich, nämlich $\boldsymbol{C} = e^{\mathfrak{w}} = e^{\frac{2n\pi i}{3}}$, $\boldsymbol{A} = e^{\frac{2n\pi i}{3}} \boldsymbol{B}$: kommt die 3 in jener Reihe \emph{nicht} vor, so kann man der ganzen Zahl $t$ einen durch 3 theilbaren Werth geben und erhält, wenn man z. B. $t = 3$ setzt, $\boldsymbol{C} = e^{9\mathfrak{w}} = e^{6n\pi i} = 1$, folglich $\boldsymbol{A} = \boldsymbol{B}$.

Um die Theorie der Reste der vierten und der sechsten Potenzen in eine gemeinschaftliche Betrachtung zu vereinigen, sei $\vartheta = 4$ oder $\vartheta = 6$, je nachdem $\beta = i$ oder $\beta = r = \frac{-1 + \sqrt{-3}}{2}$ ist; und nach diesen beiden Fällen sei $\mathfrak{e}$ entweder eine vierte oder sechste Wurzel der Einheit, so daß $\mathfrak{e}^{\vartheta} = 1$ ist; ferner sei $t$ eine \emph{gerade} ganze Zahl und
\[ \boldsymbol{F}(x) = \EISprod_{n=-\infty}^{n=\infty} \left\{ \EISprod_{m=-\infty}^{m=\infty} \left(1 - \frac{tx}{m + n\beta}\right) \right\}, \]
wo in dem unendlichen Doppelproducte $tx$ statt des sinnlosen Factors $1 - \frac{tx}{0}$ zu setzen ist. Übrigens werden die in der letzten Hälfte des vorigen Paragraphen eingeführten Bezeichnungen beibehalten.

Es seien $k$ und $l$ zwei verschiedene complexe Primzahlen, $p$ und $q$ ihre Normen, $\varkappa$ ein vollständiges, $\varkappa'$ ein reducirtes Restensystem $(\mathrm{mod.}\,k)$, $\lambda$ ein vollständiges, $\lambda'$ ein reducirtes Restensystem $(\mathrm{mod.}\,l)$; $k$ und $l$ werden so angenommen, daß $p - 1$ und $q - 1$ durch $\vartheta$ theilbar sind, d. h. für $\beta = i$ wird die complexe Primzahl $1 + i$ und für $\beta = r$ werden die beiden complexen Primzahlen $1 - r$ und 2 ausgeschlossen; man setze $p - 1 = \vartheta p'$, $q - 1 = \vartheta q'$. Die beiden reducirten Restensysteme $\varkappa'$, $\lambda'$ seien in ihre $\vartheta$ associirten Theile eingetheilt und es sei $\varkappa' = \mathfrak{e}\sigma$, $\lambda' = \mathfrak{e}\tau$, wo $\mathfrak{e}$ seine sechs\Sic{246} Werthe durchläuft, während davon unabhängig $\sigma$ seine $p'$ und $\tau$ seine $q'$ Werthe erhält; $\sigma$ ist daher das allgemeine Glied einer Reihe von $p' = \frac{p - 1}{\vartheta}$ Zahlen, welche nicht \Pg{35:251}bloß untereinander sämmtlich incongruent sind $\mathrm{mod.}\,k$, sondern welche auch diese Eigenschaft der Incongruenz beibehalten, wenn man statt jeder irgend eine ihrer associirten Zahlen setzt; dasselbe gilt von den $q'$ Zahlen $\tau$ in Bezug auf $\mathrm{mod.}\,l$. Die Vielfachen $l\sigma$ finden ihre Reste $(\mathrm{mod.}\,k)$ unter den $\varkappa'$; wenn diese Reste also auch nicht immer unter den $\sigma$ vorkommen, so kommen sie sicher stets in einer der $\vartheta$ Reihen vor, deren Inbegriff durch $\mathfrak{e}\sigma$ bezeichnet wird, und man kann daher immer
\[ l\sigma \equiv \mathfrak{e}\sigma_1 \;(\mathrm{mod.}\,k) \tag*{(1.)} \]
setzen, wo jedem $\sigma$ ein ganz bestimmtes $\sigma_1$ aus der Reihe $\sigma$ und eine ebenfalls ganz bestimmte complexe Einheit $\mathfrak{e}$ entspricht. Da vermöge der Congruenz (1.) die beiden Quotienten $\frac{l\sigma}{k}$ und $\frac{\mathfrak{e}\sigma_1}{k}$ sich nur um eine complexe ganze Zahl unterscheiden, so hat man nach $(\boldsymbol{G}'.)$ des vorigen Paragraphen $\boldsymbol{F}(l\sigma:k)$\,\footnote{Das Divisionszeichen : setze ich zuweilen statt des Bruchstriches, um den Druck zu erleichtern.} $= e^{\mathfrak{w}t^2}\boldsymbol{F}(\mathfrak{e}\sigma_1:k)$, und ferner nach $(\boldsymbol{F}.)$ $\boldsymbol{F}(\mathfrak{e}\sigma_1:k) = \mathfrak{e}e^{\mathfrak{w}t^2}\boldsymbol{F}(\sigma_1:k)$, folglich
\[ \boldsymbol{F}(l\sigma:k) = \mathfrak{e}\cdot e^{\mathfrak{w}t^2}\cdot\boldsymbol{F}(\sigma_1:k). \tag*{(2.)} \]
Bildet man alle $p'$ Congruenzen von der Form (1.), indem man dem $\sigma$ alle seine Werthe und $\sigma_1$ und $\mathfrak{e}$ jedesmal die zugehörigen Werthe giebt, und multiplicirt alle diese Congruenzen, indem man Acht hat\Sic{247}, daß alle $\sigma_1$ mit allen $\sigma$, wenn auch in anderer Ordnung, zusammenfallen, so ergiebt sich:
\[ l^{p'}\boldsymbol{P}(\sigma) \equiv \boldsymbol{P}(\mathfrak{e})\boldsymbol{P}(\sigma) \;(\mathrm{mod.}\,k), \]
und da $\boldsymbol{P}(\sigma)$ nicht durch die Primzahl $k$ theilbar ist,
\[ l^{p'} \equiv \boldsymbol{P}(\mathfrak{e}) \;(\mathrm{mod.}\,k). \tag*{(3.)} \]
Ebenso erhält man durch Multiplication aller Gleichungen von der Form (2.), wobei ebenfalls zu bemerken, daß alle $\sigma_1$ mit allen $\sigma$ zusammenfallen,
\begin{gather*}
\boldsymbol{P}_{\sigma}\boldsymbol{F}(l\sigma:k) = \boldsymbol{P}(\mathfrak{e})e^{\mathfrak{w}t^2}\boldsymbol{P}_{\sigma}\boldsymbol{F}(\sigma:k), \quad \text{also} \\
\boldsymbol{P}(\mathfrak{e}) = e^{\mathfrak{w}t^2}\boldsymbol{P}_{\sigma}\left\{\frac{\boldsymbol{F}(l\sigma:k)}{\boldsymbol{F}(\sigma:k)}\right\}. \tag*{(4.)}
\end{gather*}
In jeder dieser Gleichungen hat $\mathfrak{w}$ einen andern, aber stets einen von $t$ unabhängigen Werth. Nach $(\boldsymbol{E}.)$, im vorigen Paragraphen, ist nun allgemein $\frac{\boldsymbol{F}(lx)}{\boldsymbol{F}(x)} = \varrho'c^{q-1}e^{\mathfrak{w}t^2}\boldsymbol{P}_{\lambda'}\boldsymbol{F}\left(x + \frac{\lambda'}{l}\right)$, wenn $\varrho'$ ebenso von $l$ abhangt, wie dort $\varrho$ von $k$. Hiernach erhält man aus (4.), wenn man dem $x$ nach und nach alle Werthe von der Form $\frac{\sigma}{k}$ giebt:
\[ \boldsymbol{P}(\mathfrak{e}) = e^{\mathfrak{w}t^2}\cdot\varrho'^{p'}c^{\vartheta p'q'}\boldsymbol{P}_{\sigma}\boldsymbol{P}_{\lambda'}\boldsymbol{F}\left(\frac{\sigma}{k} + \frac{\lambda'}{l}\right). \]
\Pg{35:252}Das Doppelproduct zur Rechten zerfällt in das Product von $\vartheta$ Partialproducten, welche sich auf $\sigma$ und $\tau$ beziehen, wenn man die Werthe von $\lambda'$ in die $\vartheta$ associirten Gruppen zerfället, deren allgemeine Glieder entweder durch $\tau$, $i\tau$, $-\tau$, $-i\tau$, oder durch $\tau$, $-r\tau$, $r^2\tau$, $-\tau$, $r\tau$, $-r^2\tau$, also durch $\mathfrak{e}\tau$ ausgedrückt werden. Hiernach wird diejenige complexe Einheit, welcher die Potenz $l^{p'}\;(\mathrm{mod.}\,k)$ congruent ist, durch die Formel
\[
\tag*{(5.)} e^{\mathfrak{w}t^2}\varrho'^{p'}c^{\vartheta p'q'}\boldsymbol{P}\left\{\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\boldsymbol{F}\left(\frac{\sigma}{k}+\frac{\mathfrak{e}\tau}{l}\right)\right\}
\]
bestimmt, in welcher sich die eine Multiplication auf alle $\sigma$, die zweite auf alle $\tau$, und die dritte auf alle $\vartheta$ Werthe der complexen Einheit $\mathfrak{e}$ bezieht. Man hat bis jetzt keine besondere Benennung zur Bezeichnung derjenigen complexen Einheit eingeführt, welcher die Potenz $l^{p'}\;(\mathrm{mod.}\,k)$ congruent ist; \emph{Gauß} nennt den Exponenten dieser Einheit den \emph{Character} von $l$ in Bezug auf den Modul $k$; ich will hier, der Kürze wegen, jene Einheit selbst, welche durch (5.) ausgedrückt ist, den \emph{Character von $l$ zu $k$} nennen.

Wendet man genau dieselben Betrachtungen auf den Modul $l$ an, so erhält man den Character von $k$ zu $l$ durch die analoge Formel
\[
e^{\mathfrak{w}t^2}\varrho^{q'}c^{\vartheta p'q'}\boldsymbol{P}\left\{\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\boldsymbol{F}\left(\frac{\mathfrak{e}\sigma}{k}+\frac{\tau}{l}\right)\right\}
\]
ausgedrückt, welche aus (5.) hervorgeht, wenn man $k$ mit $l$, also $\varrho'$ mit $\varrho$, $p$ mit $q$, $p'$ mit $q'$, $\sigma$ mit $\tau$ vertauscht; die rein numerische Constante $c$ bleibt natürlich dieselbe. Man kann diesem Ausdrucke eine etwas verschiedene Form geben, in welcher er besser mit (5.) vergleichbar wird. Da nämlich $\frac{1}{\mathfrak{e}}$ genau dieselben Werthe wie $\mathfrak{e}$, nur in anderer Reihenfolge durchläuft, so kann man auch
\[
\tag*{(6.)} e^{\mathfrak{w}t^2}\varrho^{q'}c^{\vartheta p'q'}\boldsymbol{P}\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\boldsymbol{F}\left(\frac{\sigma}{\mathfrak{e}k}+\frac{\tau}{l}\right)
\]
schreiben, als den Ausdruck des Characters von $k$ zu $l$. Es ist nun sehr leicht, die beiden Ausdrücke (5.) und (6.) mit einander zu vergleichen. Zunächst haben beide den Factor $c^{\vartheta p'q'}$ gemeinschaftlich; ferner lassen sich die allgemeinen Glieder der dreifachen Producte durch die Formel
\[
\boldsymbol{F}\left(\frac{\sigma}{k}+\frac{\mathfrak{e}\tau}{l}\right) = \mathfrak{e}\,e^{\mathfrak{w}t^2}\boldsymbol{F}\left(\frac{\sigma}{\mathfrak{e}k}+\frac{\tau}{l}\right),
\]
welche eine neue Anwendung von (\emph{F}.) §.~6. ist, auf einander zurückführen; für jeden stehenden Werth von $\mathfrak{e}$ enthalten die dreifachen Producte $p'q'$ Factoren, nämlich eben so viele, als es Combinationen $\sigma$, $\tau$ giebt, und da das \Pg{35:253}Product aller $\vartheta$ Werthe von $\mathfrak{e}$ gleich $-1$ ist, indem das Product der vier Einheiten $\pm 1$, $\pm i$, so wie auch das Product der sechs Einheiten $\pm 1$, $\pm r$, $\pm r^2$ wirklich $-1$ beträgt, so stehen die beiden dreifachen Producte in (5.) und in (6.) in dem Verhältniß wie $1:(-1)^{p'q'}e^{\mathfrak{w}t^2}$, und die Ausdrücke (5.) und (6.) stehen selbst in dem Verhältniß
\[ (5.):(6.) = \varrho'^{p'}:\varrho^{q'}(-1)^{p'q'}e^{\mathfrak{w}t^2}. \]

Diese Schlüsse beruhen wesentlich auf der Voraussetzung, daß $t$ zu $p$ und zu $q$ relative Primzahl sei, denn darauf beruht die Anwendbarkeit der Formel (\emph{E}.) §.~6., welche sowohl für den Multiplicator $l$ als für den Multiplicator $k$ benutzt wurde; auch muß, wie schon erinnert wurde, $t$ gerade sein, weil nur unter dieser Voraussetzung die Formel (\emph{G}.) gültig ist. Andere Beschränkungen finden aber nicht für die ganze Zahl $t$ Statt.

Wendet man daher das am Anfange dieses Paragraphen bewiesene Lemma an, indem man den Character von $l$ zu $k$ (5.) durch $\EISleg{l}{k}$ und den Character von $k$ zu $l$ (6.) durch $\EISleg{k}{l}$ bezeichnet, so erhält man aus der eben gefundenen Gleichung
\[ \EISleg{l}{k}:\EISleg{k}{l} = \varrho'^{p'}:\varrho^{q'}(-1)^{p'q'}e^{\mathfrak{w}t^2}, \quad \mathrm{oder} \quad \varrho'^{p'}\EISleg{k}{l} = \varrho^{q'}(-1)^{p'q'}\EISleg{l}{k}e^{\mathfrak{w}t^2}, \]
nach dem Lemma die folgende:
\[ \varrho'^{p'}\EISleg{k}{l} = \varrho^{q'}(-1)^{p'q'}\EISleg{l}{k}, \tag*{($\odot$.)} \]
wenn nur weder $p$ noch $q$ durch 3 theilbar sind. Der Fall, wenn eine der beiden Normen $p$, $q$ durch 3 theilbar ist, kann nur Statt finden, wenn es sich um complexe Zahlen aus vierten Wurzeln der Einheit handelt; wenn nämlich eine der beiden Primzahlen $k$ und $l$ der 3 und also ihre Norm der 9 gleich ist; dann brauchen nach dem Lemma nicht nothwendig die beiden Seiten von ($\odot$.) in dem Verhältniß $1:1$ zu stehen, jedoch müssen sie immer in dem Verhältniß wie 1 zu einer dritten Wurzel der Einheit stehen. Da jedoch in diesem speciellem\Sic{248} Falle rechts und links in ($\odot$.) nur vierte und keine dritten Wurzeln der Einheit befindlich sind, weil $\vartheta = 4$ ist, und da eine vierte Wurzel der Einheit nie einer dritten Wurzel der Einheit gleich sein kann, außer wenn beide $= 1$ sind, so gilt auch in diesem Falle die Gleichung ($\odot$.). Diese Gleichung enthält die Reciprocitätsgesetze für die Reste der vierten und sechsten Potenzen. Durch die Einführung der unbestimmten ganzen Zahl $t$ war es möglich, diejenigen Functionen, welche eine eigentliche und eine \Pg{35:254}uneigentliche Periode besitzen, bei dem Beweise ganz so zu benutzen, als wären sie doppelt periodische Functionen; immer bildet jedoch die Grundlage des Beweises die Eintheilung der Restensysteme in ihre associirten Theile, welche wir \emph{Gauß} zu verdanken haben. --- Es ließen sich hier noch mehrere Betrachtungen anknüpfen, namentlich über das besondere Verhalten der Ausdrücke $\mathfrak{w}$; auf welche ich vielleicht bei einer andern Gelegenheit zurückkomme.

Der Werth von $\varrho$, welcher allein von $k$ abhangt, so wie der entsprechende von $\varrho'$, welcher genau eben so von $l$ abhangt, in der Formel des Reciprocitätsgesetzes, ist im vorigen Paragraphen für alle nicht durch $1 + i$ theilbaren $k$ bestimmt worden, wenn es sich um complexe Zahlen aus 4ten Wurzeln der Einheit handelt\footnote{Nämlich $\varrho = i^{b^2+a+b-1}$, wenn $k = a + bi$ ist.}; für die aus dritten Wurzeln der Einheit zusammengesetzten und weder durch $1 - r$ noch durch 2 theilbaren $k$ aber nur in dem Falle, wenn $k \equiv 1 \;(\mathrm{mod.}\,2 - 2r)$ ist\footnote{Nämlich $\varrho = (-1)^{\frac{1}{2}(a+b-1)} r^{-b}$, wenn $k = a + br$.}. Da man jedoch für jedes $k$ und jedes $l$, welche zu $2 - 2r$ relative Primzahlen sind, immer complexe Einheiten $\mathfrak{e}$, $\mathfrak{e}'$ finden kann, so daß $\mathfrak{e}k \equiv 1$, $\mathfrak{e}'l \equiv 1 \;(\mathrm{mod.}\,2 - 2r)$ ist, so gilt die Formel ($\odot$.) zunächst für $\EISleg{\mathfrak{e}k}{\mathfrak{e}'l}$ und $\EISleg{\mathfrak{e}'l}{\mathfrak{e}k}$, und da $\EISleg{\mathfrak{e}k}{\mathfrak{e}'l} = \EISleg{\mathfrak{e}}{l}\EISleg{k}{l} = \mathfrak{e}^{q'}\EISleg{k}{l}$, $\EISleg{\mathfrak{e}'l}{\mathfrak{e}k} = \EISleg{\mathfrak{e}'}{k}\EISleg{l}{k} = \mathfrak{e}'^{p'}\EISleg{l}{k}$ ist, so erhält man hieraus auch unmittelbar das Reciprocitätsgesetz zwischen $\EISleg{k}{l}$ und $\EISleg{l}{k}$, wo $k$ und $l$ irgend zwei, weder durch $1 - r$ noch durch 2 theilbare complexe Primzahlen aus dritten Wurzeln der Einheit sind. Für die aus vierten Wurzeln der Einheit zusammengesetzten Zahlen hat schon \emph{Gauß} in seiner „Theorie der biquadratischen Reste” unter je vier associirten Primzahlen immer eine solche als \emph{primäre} characterisirt, daß zwischen \emph{primären} Primzahlen das Reciprocitätsgesetz in seiner einfachsten Gestalt
\[ \EISleg{l}{k} = (-1)^{p'q'}\EISleg{k}{l} \]
auftritt. Es muß nämlich dann $\varrho = 1$, also $b^2 + a + b - 1 \equiv 0 \;(\mathrm{mod.}\,4)$ sein; und dies geschieht, wenn erstlich $b$ gerade ist, wodurch $b^2 \equiv 0 \;(\mathrm{mod.}\,4)$ wird, und wenn zweitens $a + b \equiv 1 \;(\mathrm{mod.}\,4)$ ist; eine andere Annahme ist nicht möglich, da $a$ und $b$ weder beide gerade, noch beide ungerade sein dürfen. Um denselben Zweck, nämlich die größte Vereinfachung des Reciprocitätsgesetzes in der so eben hingeschriebenen Form, auch für die aus dritten Wurzeln der Einheit zusammengesetzten Primzahlen und für die sechsten Potenzreste \Pg{35:255}zu erreichen, muß man in jeder Gruppe von sechs associirten complexen Primzahlen immer diejenige, stets existirende und nur einmal vorkommende, als \emph{primäre} bezeichnen, welche den folgenden Bedingungen genügt: damit $a+br$ \emph{primär} sei, muß erstlich $b\equiv 0\;(\mathrm{mod.}\,3)$ sein und zweitens
\begin{align*}
&\text{entweder} & a+b &\equiv 1\;(\mathrm{mod.}\,4),\ \text{wenn } a \text{ ungerade, } b \text{ gerade,}\\
&\text{oder} & b &\equiv 1\;(\mathrm{mod.}\,4),\ \text{wenn } a \text{ gerade, } b \text{ ungerade ist,}\\
&\text{oder} & a &\equiv 3\;(\mathrm{mod.}\,4),\ \text{wenn } a \text{ und } b \text{ beide ungerade sind.}
\end{align*}
Wenn $k$ und $l$ in diesem Sinne primäre Primzahlen sind, so findet das Reciprocitätsgesetz für die sechsten Potenzreste zwischen $\EISleg{k}{l}$ und $\EISleg{l}{k}$ in der That in der vorhin aufgestellten Einfachheit Statt. Ich verweile nicht bei dem Raisonnement, welches zu diesem Resultate führt, da dasselbe nicht die mindesten Schwierigkeiten hat, sobald man sich vermöge der weiter oben gemachten Bemerkung die verschiedenen Formen vor Augen stellt, welche das Reciprocitätsgesetz nach den verschiedenen Resten von $k$ und $l$ $(\mathrm{mod.}\,2-2r)$ darbieten kann. Da nichts hindert, die so eben für primäre Primzahlen aufgestellten Criterien auch für zusammengesetzte Zahlen gelten zu lassen, so entsteht nur noch die Frage, ob das Product zweier primären Zahlen wiederum eine primäre Zahl hervorbringe; und diese Frage beantwortet sich bejahend, wenn man die kleine damit verbundene Rechnung ausführt und jeden der neun Fälle, welche das Product zweier primären Zahlen darbieten kann, einer besonderen Prüfung unterwirft. Hiernach kann man sofort das Reciprocitätsgesetz auf primäre zusammengesetzte Zahlen ausdehnen, wenn man unter $\EISleg{k}{l}$ (wenn $l$ das Product der Primzahlen $l_1\pdot l_2\pdot l_3\EISdots{3}$ ist) das Product
\[
\EISleg{k}{l_1}\EISleg{k}{l_2}\EISleg{k}{l_3}\EISdots{3} = \EISleg{k}{l}
\]
versteht, sei es, daß es sich um die biquadratischen, sei es, daß es sich um die Reste der sechsten Potenzen handelt. Für die ersteren müssen $k$ und $l$ zu $1+i$, für die letzteren zu $2-2r$ relative Primzahlen sein; diese letztere Bedingung ist aber schon vorausgesetzt, wenn man $k$ und $l$ primär annimmt. Da nun offenbar $\frac{\boldsymbol{N}(l_1)-1}{\vartheta}+\frac{\boldsymbol{N}(l_2)-1}{\vartheta}\equiv\frac{\boldsymbol{N}(l_1 l_2)-1}{\vartheta}$\,\footnote{Es sei $p = \boldsymbol{N}(k) = \vartheta p'+1$, $q = \boldsymbol{N}(l) = \vartheta q'+1$, so ist $pq = \boldsymbol{N}(kl) = \vartheta^2 p'q'+\vartheta(p'+q')+1$, also $\frac{\boldsymbol{N}(kl)-1}{\vartheta} = \vartheta p'q'+p'+q'\equiv p'+q'\;(\mathrm{mod.}\,\vartheta)$.} $(\mathrm{mod.}\,\vartheta)$, also auch $(\mathrm{mod.}\,2)$ ist, so gilt die Formel
\[
\EISleg{l}{k} = (-1)^{p'q'}\EISleg{k}{l},
\]
\Pg{35:256}wenn $k$ und $l$ irgend zwei primäre Zahlen, $p$ und $q$ deren Normen sind und $p = \vartheta p' + 1$, $q = \vartheta q' + 1$ ist; und da die nicht primären Zahlen, welche zu $1 + i$ resp. $2 - 2r$ relative Primzahlen sind, aus den primären durch Multiplication mit complexen Einheiten hervorgehen, so erhält man auch das Reciprocitätsgesetz für die nicht primären Zahlen aus dem für die primären, obwohl jenes nicht dieselbe Einfachheit hat, wie dieses.

Zu einer vollständigen Theorie der Reste der vierten und sechsten Potenzen fehlen nur noch die Sätze, welche die Criterien des biquadratischen Characters der Zahl $1 + i$ und die Criterien des Characters der beiden Zahlen $1 - r$ und 2 in Bezug auf sechste Potenzreste enthalten. Diese Sätze gehen als eine sehr einfache Folgerung aus dem verallgemeinerten Reciprocitätssatze hervor, welcher lehrt, wie man $\EISleg{l}{k}$ in $\EISleg{k}{l}$ ausdrücken kann, wenn $k$ und $l$ irgend zwei nicht durch $1 + i$ resp. nicht durch $1 - r$ oder 2 theilbare Zahlen sind. Um die drei in Rede stehenden Sätze unter eine gemeinschaftliche Betrachtung zu vereinigen, will ich durch $\eta$ irgend eine der drei Zahlen $1 + i$, $1 - r$, $2$, und durch $\zeta$ eine der beiden Zahlen $1 + i$, $2 - 2r$ bezeichnen, und zwar in dem Sinne, daß $\eta = 1 + i$, $\zeta = 1 + i$ ist, wenn alle vorkommenden Zahlen aus vierten Wurzeln der Einheit zusammengesetzt sind und $\vartheta = 4$ ist, und daß $\eta = 1 - r$ oder $\eta = 2$ und $\zeta = 2 - 2r$ ist, wenn alle vorkommenden Zahlen aus dritten Wurzeln der Einheit zusammengesetzt sind und $\vartheta = 6$ ist. Es sei $k$ irgend eine complexe Zahl, welche zu $\zeta$ relative Primzahl ist, welche also einer complexen Einheit congruent ist $(\mathrm{mod.}\,\zeta)$: dann kann man in allen Fällen eine complexe Einheit $\mathfrak{e}$ finden, von der Art, daß $k + \mathfrak{e}$ durch $\eta$ theilbar, aber der Quotient $\frac{k + \mathfrak{e}}{\eta}$ zu $\zeta$ relative Primzahl ist. Es sei $k + \mathfrak{e} = l\eta$, $\boldsymbol{N}(k) = p$, $\boldsymbol{N}(l) = q$, so ist $k \equiv -\mathfrak{e}\;(\mathrm{mod.}\,l)$, also $\EISleg{k}{l} = \EISleg{-\mathfrak{e}}{l} = (-\mathfrak{e})^{q'}$ und $l\eta \equiv \mathfrak{e}\;(\mathrm{mod.}\,k)$, also $\EISleg{l}{k}\EISleg{\eta}{k} = \EISleg{\mathfrak{e}}{k} = \mathfrak{e}^{p'}$. Da nun $l$ zu $\zeta$ relative Primzahl ist, so kann man nach dem verallgemeinerten Reciprocitätssatze $\EISleg{l}{k}$ in $\EISleg{k}{l}$ ausdrücken. Es sei $\EISleg{l}{k} = \varepsilon\EISleg{k}{l}$, wo $\varepsilon$ eine complexe Einheit ist, deren Exponent auf sehr einfache Weise von den Elementen in $k$ und $l$ abhangt; und da die Elemente von $l$ wegen $l = \frac{k + \mathfrak{e}}{\eta}$ unmittelbar in die von $k$ ausgedrückt werden können, so ist jener Exponent eine sehr einfache Function der Elemente von $k$. Da nun schon $\EISleg{k}{l} = (-\mathfrak{e})^{q'}$ gefunden ist, so hat man $\EISleg{l}{k} = \varepsilon(-\mathfrak{e})^{q'}$ und $\varepsilon\cdot(-\mathfrak{e})^{q'}\EISleg{\eta}{k} = \mathfrak{e}^{p'}$, durch welche \Pg{35:257}Formel $\EISleg{\eta}{k}$ vollständig durch die Elemente von $k$ bestimmt ist. Es hat keine Schwierigkeit, wenn man die verschiedenen Fälle von einander trennt und die kleinen Rechnungen ausführt, welche sie darbieten, um die aus dieser Betrachtung hervorgehenden Theoreme, als Ergänzungen des Reciprocitätssatzes, vollständig aufzustellen; was ich dem Leser überlassen darf. Übrigens kann man noch den quadratischen Character der Zahl $1 - r$ und den cubischen Character der Zahl 2 aus den im Anfange dieses Paragraphen angewandten Principien ableiten.

\EISrule

Auf diese Weise hätten wir demnach, als ein Corollar zu der Theorie der in dieser Abhandlung betrachteten unendlichen Doppelproducte, eine ausführliche Theorie der Reste der vierten und sechsten Potenzen aufgestellt: eine Theorie, die bis auf einige leichte, rein mechanische Operationen, welche noch auszuführen wären, aber keine principielle Schwierigkeit darbieten, der Vollständigkeit nach nichts zu wünschen übrig läßt. Es kann keinem aufmerksamen Leser entgehen, daß die Theorie der quadratischen Reste für reelle Zahlen genau in derselben Weise, nur mit einem weit geringeren Aufwande von Betrachtungen aus der Theorie der einfachen Producte von der Form
\[ \EISprod_{m=-\infty}^{m=\infty}\left(1 - \frac{x}{m + \gamma}\right) \]
abgeleitet werden kann; und da diese Darstellungsweise, welche sehr instructiv ist und auf das Vorhergehende ein neues Licht wirft, nur wenig Raum einnimmt, so will ich sie der Vollständigkeit wegen hierher setzen.

Das eben hingeschriebene Doppelproduct\Sic{249} werde als Grenze (für $n = \infty$) desjenigen betrachtet, in welchem sich $m$ von $-n$ bis $+n$ erstreckt und durch $f(x, \gamma)$ bezeichnet. Da bei der Substitution $m \backsim m + 1$ ein Factor im Unendlichen hinzugesetzt, ein anderer weggelassen wird, und diese beiden Factoren $= 1$ sind, so ist $f(x, \gamma + 1) = f(x, \gamma)$, und allgemein für jede ganze Zahl $h$ ist hiernach
\[ f(x, \gamma + h) = f(x, \gamma). \tag*{(1.)} \]
Da ferner, wenn $k$ irgend eine ganze Zahl ist und $\varkappa$ ein vollständiges Restensystem $\mathrm{mod.}\,k$ repräsentirt, bei der Substitution $m \backsim km + \varkappa$ die hinzutretenden, so wie die weggelassenen Factoren im Unendlichen sämmtlich $= 1$ werden, und \Pg{35:258}da aus dieser Substitution $x \backsim \frac{x}{k}$, $\gamma \backsim \frac{\gamma+\varkappa}{k}$ folgt, so ist
\[
\tag*{(2.)} f(x, \gamma) = \mathrm{S\Sic{250}}_{\varkappa} f\left(\frac{x}{k}, \frac{\gamma+\varkappa}{k}\right);
\]
endlich ist offenbar
\[
\tag*{(3.)} f(x, \gamma) = f(-x, -\gamma),
\]
wie sich zeigt, wenn man $m \backsim -m$ setzt. Das allgemeine Glied des unendlichen Products läßt sich, wenn $m$ von 0 verschieden ist, so schreiben:
\[
\frac{m+\gamma-x}{m+\gamma} = \left(1-\frac{x-\gamma}{m}\right):\left(1-\frac{-\gamma}{m}\right),
\]
und für $m=0$ so: $(x-\gamma):(-\gamma)$. Setzt man daher $\EISprod_{m=-\infty}^{m=\infty}\left(1-\frac{x}{m}\right)$, wo $x$ statt des sinnlosen Factors $1-\frac{x}{0}$ geschrieben wird, $=\varphi(x)$, so erhält man
\[
\tag*{(4.)} f(x, \gamma) = \frac{\varphi(x-\gamma)}{\varphi(-\gamma)} = \frac{\varphi(\gamma-x)}{\varphi(\gamma)}.
\]
Nach der Definition von $\varphi(x)$ ist
\[
\tag*{(5.)} \varphi(x) = [-\gamma f(x, \gamma)]_{\gamma=0}.
\]
Stellt man die $\boldsymbol{M}(k)$ Zahlen $\varkappa$ aus der Null und $\boldsymbol{M}(k)-1$ andern Zahlen $\varkappa'$ zusammen, so erhält man hiernach aus (2.), wenn man diese Gleichung auf beiden Seiten mit $-\gamma = k\cdot\frac{-\gamma}{k}$ multiplicirt und $\gamma=0$ setzt,
\[
\tag*{(6.)} \varphi(x) = k\boldsymbol{P}\varphi\left(\frac{x+\varkappa}{k}\right):\boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right).
\]
Aus (1. und 4.) folgt $\frac{\varphi(\gamma-x+h)}{\varphi(\gamma+h)} = \frac{\varphi(\gamma-x)}{\varphi(\gamma)}$, und setzt man $\gamma-x \backsim x$, so wird hiernach $\varphi(x+h) = \boldsymbol{C}\varphi(x)$, wo $\boldsymbol{C}$ von $x$ unabhängig ist. Aus (3.) folgt, wenn man auf beiden Seiten mit $-\gamma$ multiplicirt und dann $\gamma=0$ setzt, wobei (5.) in Anwendung kommt,
\[
\tag*{(7.)} \varphi(-x) = -\varphi(x);
\]
und setzt man demnach in $\varphi(x+1) = \boldsymbol{C}\varphi(x)$, $x = -\frac{1}{2}$, so ergiebt sich $\varphi(\frac{1}{2}) = \boldsymbol{C}\varphi(-\frac{1}{2}) = -\boldsymbol{C}\varphi(\frac{1}{2})$, $\boldsymbol{C} = -1$, folglich $\varphi(x+1) = -\varphi(x)$, und deshalb allgemein
\[
\tag*{(8.)} \varphi(x+h) = (-1)^h\varphi(x).
\]
Aus (6.) erhält man für den speciellen Fall $k=2$,
\[
\tag*{(9.)} \varphi(x) = 2\varphi\left(\frac{x}{2}\right)\varphi\left(\frac{x+1}{2}\right):\varphi(\tfrac{1}{2}).
\]
\Pg{35:259}Der Gleichung (6.) kann man eine bequemere Form geben, wenn man $x \backsim kx$ setzt, und die Constante $k:\boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right)$ durch $c$ bezeichnet, nämlich
\[ \tag*{(6.)} \varphi(kx) = c\boldsymbol{P}\varphi\left(x+\frac{\varkappa}{k}\right); \]
für $k=2$ wird demnach (9.)
\[ \varphi(2x) = 2\varphi(x)\varphi(x+\tfrac{1}{2}):\varphi(\tfrac{1}{2}). \]
Um die Constante $c$ zu bestimmen, verfahre man wie folgt. Man mache in (6.) nach und nach die drei Substitutionen $x \backsim x$, $x \backsim x+\frac{1}{2}$ und $x \backsim 2x$; dies giebt
\begin{gather*}
\varphi(kx) = c\boldsymbol{P}\varphi\left(x+\frac{\varkappa}{k}\right), \qquad \varphi(kx+\tfrac{1}{2}k) = c\boldsymbol{P}\varphi\left(x+\frac{\varkappa}{k}+\tfrac{1}{2}\right), \\
\varphi(2kx) = c\boldsymbol{P}\varphi\left(2x+\frac{\varkappa}{k}\right).
\end{gather*}
Multiplicirt man die erste dieser drei Gleichungen mit der zweiten und bemerkt dabei, daß nach (9.)
\[ \varphi\left(x+\frac{\varkappa}{k}\right)\varphi\left(x+\frac{\varkappa}{k}+\tfrac{1}{2}\right) = \tfrac{1}{2}\varphi(\tfrac{1}{2})\varphi\left(2x+\frac{2\varkappa}{k}\right) \]
ist, so erhält man
\[ \varphi(kx)\varphi(kx+\tfrac{1}{2}k) = c^2\varphi(\tfrac{1}{2})^{\boldsymbol{M}(k)}\boldsymbol{P}\varphi\left(2x+\frac{2\varkappa}{k}\right):2^{\boldsymbol{M}(k)}. \]
Es sei $k$ ungerade und positiv; dann ist
\[ \boldsymbol{M}(k) = k, \qquad \varphi(kx+\tfrac{1}{2}k) = (-1)^{\frac{k-1}{2}}\varphi(kx+\tfrac{1}{2}) \]
nach (8.), während
\[ \varphi(kx)\varphi(kx+\tfrac{1}{2}) = \tfrac{1}{2}\varphi(\tfrac{1}{2})\varphi(2kx) \]
ist, nach (9.); hiernach erhält man
\[ 2^{k-1}(-1)^{\frac{k-1}{2}}\varphi(2kx) = c^2\varphi(\tfrac{1}{2})^{k-1}\boldsymbol{P}\varphi\left(2x+\frac{2\varkappa}{k}\right). \]

Da $k$ ungerade ist, so hindert nichts, alle $\varkappa'$ gerade anzunehmen; dadurch erlangt man den Vortheil, daß die Zahlen $2\varkappa$ nicht bloß dieselben Reste wie die $\varkappa \;(\mathrm{mod.}\,k)$ lassen, sondern daß auch die Vielfachen von $k$, um welche sich die Zahlen $2\varkappa$ von den Zahlen $\varkappa$ unterscheiden, sämmtlich \emph{gerade} sind und daß daher nach (8.) das Product $\boldsymbol{P}\varphi\left(2x+\frac{2\varkappa}{k}\right)$ dem Producte $\boldsymbol{P}\varphi\left(2x+\frac{\varkappa}{k}\right)$ geradezu gleich wird, während es sonst und im Allgemeinen nur $=\pm\boldsymbol{P}\varphi\left(2x+\frac{\varkappa}{k}\right)$ sein würde. Hiernach ist also, wenn alle $\varkappa'$ gerade sind,
\[ 2^{k-1}(-1)^{\frac{k-1}{2}}\varphi(2kx) = c^2\varphi(\tfrac{1}{2})^{k-1}\boldsymbol{P}\varphi\left(2x+\frac{\varkappa}{k}\right); \]
\Pg{35:260}und vergleicht man diese Formel mit der obigen $\varphi(2kx) = c\boldsymbol{P}\varphi\left(2x + \frac{\varkappa}{k}\right)$, welche aus (6.) durch die Substitution $x \backsim 2x$ entsprang, so erhält man
\[ c = 2^{-1}\Sic{251}(-1)^{\frac{k-1}{2}} : \varphi(\tfrac{1}{2})^{k-1} = \left\{\frac{2i}{\varphi(\frac{1}{2})}\right\}^{k-1}, \]
und demnach, wenn man diesen Werth von $c$ in (6.) substituirt:
\[ \varphi(kx) = \left\{\frac{2i}{\varphi(\frac{1}{2})}\right\}^{k-1} \boldsymbol{P}\varphi\left(x + \frac{\varkappa}{k}\right), \tag*{(10.)} \]
wo $k$ positiv und ungerade ist und die Reste $\varkappa$ sämmtlich als gerade Zahlen angenommen werden. Diejenigen Formeln, welche für den nachfolgenden Gebrauch dienen, sind (7., 8. und 10.); nämlich, wenn man sie zusammenstellt:
\begin{align*}
\varphi(x + 2h) &= \varphi(x), \tag*{(I.)} \\
\varphi((-1)^h x) &= (-1)^h \varphi(x), \tag*{(II.)}
\end{align*}
wenn $h$ irgend eine reelle ganze Zahl ist, und
\[ \varphi(kx) = a^{k-1} \boldsymbol{P}_{\varkappa} \varphi\left(x + \frac{\varkappa}{k}\right), \qquad \frac{\varphi(kx)}{\varphi(x)} = a^{k-1} \boldsymbol{P}_{\varkappa'} \varphi\left(x + \frac{\varkappa'}{k}\right), \tag*{(III.)} \]
wenn $k$ positiv und ungerade ist, während alle $\varkappa$, welche ein vollständiges Restensystem $\mathrm{mod.}\,k$ bilden, gerade sind, und wo $a$ eine rein numerische Constante vorstellt, nämlich $a = \frac{2i}{\varphi(\frac{1}{2})}$.

Nun seien $k$ und $l$ irgend zwei positive ungerade Primzahlen, $\sigma$ sei das allgemeine Glied eines \emph{halben} Restensystems $\mathrm{mod.}\,k$, so daß die Zahlen $\sigma$ mit den Zahlen $-\sigma$ und der Null zusammengenommen ein vollständiges Restensystem $(\mathrm{mod.}\,k)$ bilden; $\tau$ sei das allgemeine Glied eines halben Restensystems $\mathrm{mod.}\,l$; alle $\sigma$ und alle $\tau$ werden gerade angenommen. Für jedes $\sigma$ befindet sich der Rest von $l\sigma$ $(\mathrm{mod.}\,k)$ entweder unter den $\sigma$, oder unter den $-\sigma$; es sei daher $l\sigma \equiv (-1)^h \sigma_1 \;(\mathrm{mod.}\,k)$ wo alle $\sigma_1$ alle $\sigma$ erschöpfen. Da vermöge dieser Congruenz die Differenz $\frac{l\sigma}{k} - \frac{(-1)^h \sigma_1}{k}$ einer ganzen Zahl, und zwar einer geraden ganzen Zahl gleich ist, weil alle $\sigma$ gerade angenommen worden sind, so hat man nach (I.) $\varphi\left(\frac{l\sigma}{k}\right) = \varphi\left(\frac{(-1)^h \sigma_1}{k}\right)$, welches nach (II.) $= (-1)^h \varphi\left(\frac{\sigma_1}{k}\right)$ ist. Hieraus folgt, durch Multiplication über alle $\sigma$,
\[ \boldsymbol{P}_{\sigma} \varphi\left(\frac{l\sigma}{k}\right) = (-1)^{\boldsymbol{S}h} \boldsymbol{P}\varphi\left(\frac{\sigma_1}{k}\right), \quad (-1)^{\boldsymbol{S}h} = \boldsymbol{P}\varphi\left(\frac{l\sigma}{k}\right) : \boldsymbol{P}\varphi\left(\frac{\sigma}{k}\right) = \boldsymbol{P}\left\{\varphi\left(\frac{l\sigma}{k}\right) : \varphi\left(\frac{\sigma}{k}\right)\right\}. \]
Wenn man nun die Formel (III.) auf den Multiplicator $l$ anwendet und $x = \frac{\sigma}{k}$ \Pg{35:261}setzt, so ist
\[ \varphi\left(\frac{l\sigma}{k}\right):\varphi\left(\frac{\sigma}{k}\right) = a^{l-1}\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}+\frac{\tau}{l}\right)\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}-\frac{\tau}{l}\right), \]
also
\[ (-1)^{\boldsymbol{S}h} = a^{\frac{1}{2}(k-1)(l-1)}\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}+\frac{\tau}{l}\right)\cdot\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}-\frac{\tau}{l}\right). \]
Aus der Congruenz $l\sigma\equiv(-1)^h\sigma_1$ folgt andrerseits
\[ l^{\frac{k-1}{2}}\boldsymbol{P}(\sigma)\equiv(-1)^{\boldsymbol{S}h}\boldsymbol{P}(\sigma)\;(\mathrm{mod.}\,k), \qquad l^{\frac{k-1}{2}}\equiv(-1)^{\boldsymbol{S}h}, \quad \mathrm{also}\quad (-1)^{\boldsymbol{S}h}=\EISleg{l}{k}; \]
folglich ist, wenn man $\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}+\frac{\tau}{l}\right)=\boldsymbol{K}_1$, $\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}-\frac{\tau}{l}\right)=\boldsymbol{K}_2$ setzt,
\[ \EISleg{l}{k} = a^{\frac{1}{2}(k-1)(l-1)}\boldsymbol{K}_1\boldsymbol{K}_2; \]
und wenn man hierin $k$ mit $l$ vertauscht, so ist in derselben Weise
\[ \EISleg{k}{l}=a^{\frac{1}{2}(k-1)(l-1)}\boldsymbol{L}_1\boldsymbol{L}_2, \quad \mathrm{wo}\quad \boldsymbol{L}_1=\boldsymbol{P}\boldsymbol{P}\varphi\left(\frac{\tau}{l}+\frac{\sigma}{k}\right), \quad \boldsymbol{L}_2=\boldsymbol{P}\boldsymbol{P}\varphi\left(\frac{\tau}{l}-\frac{\sigma}{k}\right). \]
Da nun offenbar $\boldsymbol{K}_1=\boldsymbol{L}_1$, und wenn man auf jeden der $\frac{1}{2}(k-1)\frac{1}{2}(l-1)$ Factoren von $\boldsymbol{L}_2$ die Formel $\varphi(-x)=-\varphi(x)$ anwendet, $\boldsymbol{K}_2=(-1)^{\frac{1}{2}(k-1)\cdot\frac{1}{2}(l-1)}\boldsymbol{L}_2$ ist, so erhält man endlich $\EISleg{k}{l}=(-1)^{\frac{1}{2}(k-1)\cdot\frac{1}{2}(l-1)}\EISleg{l}{k}$. Dies ist das \emph{Legendre}sche Reciprocitätsgesetz, welches zuerst von \emph{Gauß} bewiesen worden ist. Verallgemeinert man dasselbe, so daß es für je zwei positive ungerade Zahlen $k$ und $l$ ohne gemeinschaftlichen Theiler gilt, so kann man hieraus auch unmittelbar den Werth von $\EISleg{2}{k}$ bestimmen. Wenn $k\equiv 1\;(\mathrm{mod.}\,4)$ ist, so setze man $k+1=2l$, und wenn $k\equiv -1\;(\mathrm{mod.}\,4)$ ist, setze man $k-1=2l$ und in beiden Fällen $k+\varepsilon=2l$, wo $\varepsilon=(-1)^{\frac{1}{2}(k-1)}$; bei dieser Annahme ist $l$ stets positiv ungerade und zu $k$ relative Primzahl. Aus der vorgelegten Gleichung folgt $2l\equiv\varepsilon\;(\mathrm{mod.}\,k)$, $k\equiv-\varepsilon\;(\mathrm{mod.}\,l)$, also
\[ \EISleg{2l}{k}=\EISleg{2}{k}\EISleg{l}{k}=\EISleg{\varepsilon}{k}=\varepsilon^{\frac{1}{2}(k-1)}, \qquad \EISleg{k}{l}=\EISleg{-\varepsilon}{l}=(-\varepsilon)^{\frac{1}{2}(l-1)}. \]
Verbindet man mit diesen beiden Formeln die dritte $\EISleg{l}{k}=(-1)^{\frac{k-1}{2}\cdot\frac{l-1}{2}}\EISleg{k}{l}$, so erhält man $\EISleg{2}{k}=(-1)^{\frac{k-1}{2}\cdot\frac{l-1}{2}}\varepsilon^{\frac{1}{2}(k-1)}\cdot(-\varepsilon)^{\frac{1}{2}(l-1)}$. Wenn demnach $k\equiv1\;(\mathrm{mod.}\,4)$, $\varepsilon=1$, so ist $\EISleg{2}{k}=(-1)^{\frac{1}{2}(l-1)}=(-1)^{\frac{1}{4}(k-1)}$, und wenn $k\equiv-1\;(\mathrm{mod.}\,4)$, $\varepsilon=-1$, so ist $\EISleg{2}{k}=(-1)^{\frac{1}{2}(l-1)}(-1)^{\frac{1}{2}(k-1)}=(-1)^{\frac{3k-5}{4}}=(-1)^{\frac{1}{4}(k+1)}$.

\par\Needspace{5\baselineskip}%
\Pg{35:262}%
\Keep\Sec{8. Bemerkungen und Zusätze zu dieser Abhandlung.}{8. Bemerkungen und Zusätze zu dieser Abhandlung.}

Es schien mir nicht unpassend, zur Erläuterung und theilweisen Ergänzung dieser Arbeit die nachstehenden Bemerkungen hinzuzufügen.

I. \emph{Zu §.~1. und §.~2.} Es hätte dort ausdrücklich bemerkt werden müssen, daß es nicht hinreicht, die Convergenz der Reihe (1.) in §.~1., von ihrem dritten Gliede an, in dem Sinne nachzuweisen, daß dieselbe als eine einfache Reihe mit den Coëfficienten $\frac{1}{3}\EISsum'\frac{1}{u^3}$, $\frac{1}{4}\EISsum'\frac{1}{u^4}$, \EISdots{3} aufgefaßt wird, sondern es muß dargethan werden, daß dieselbe, als Tripelreihe betrachtet, unabhängig von der Anordnung der Glieder convergirt. Dies Letztere ist aber in der That in §.~2. geschehen, indem dort nicht allein statt der Coëfficienten selbst, welche Doppelreihen sind, sondern vielmehr statt aller einzelnen Glieder in diesen Doppelreihen deren analytische Moduln gesetzt worden sind. Diese Bemerkung ändert also nichts an den dortigen Schlußfolgen, sondern soll nur zum besseren Verständniß derselben beitragen.

II. \emph{Zu §.~3.} Es sei
\[ \EISdots{4}\; a_{-3},\; a_{-2},\; a_{-1},\; a_0,\; a_1,\; a_2,\; a_3,\; \EISdots{4} \]
eine Reihe, welche zwar convergirt, aber nicht unabhängig von der Anordnung der Glieder, und deren Summe als Grenze der folgenden $\EISsum_{n=-k}^{n=k} a_n$ für $k = \infty$ betrachtet wird. Setzt man $n \backsim n + 1$, so erlangt die Summe $\EISsum_{n=-k}^{n=k} a_n$, welche in $\EISsum_{n=-k}^{n=k} a_{n+1} = \EISsum_{n=-k+1}^{n=k+1} a_n$ übergeht, den Zuwachs $(a_{k+1} - a_{-k})$. Wenn nun $a_k$ und $a_{-k}$ für $k = \infty$ beide gegen Null convergiren, so ist dieser Zuwachs $= 0$ und die Reihe bleibt durch die Substitution $n \backsim n + 1$, also auch durch die Substitution $n \backsim n + \nu$, wo $\nu$ irgend eine constante \emph{ganze} Zahl ist, unverändert. Diese Annahme ist jedoch zur Convergenz der Reihe keinesweges nothwendig, sondern es ist nur nothwendig, daß $a_k + a_{-k}$ gegen Null convergirt; es kann sich also treffen, daß $a_k$ gegen eine von Null verschiedene Constante $c$, und $a_{-k}$ dann gegen die entgegengesetzte Constante $-c$ convergirt; in diesem Falle erlangt die Reihe den Zuwachs $(a_{k+1} - a_{-k})_{k=\infty} = c - (-c) = 2c$, wenn $n \backsim n + 1$ gesetzt wird, und hieraus folgt leicht, daß sie für die Substitution $n \backsim n + \nu$ den Zuwachs $2\nu c$ erlangt; nämlich es ist
\[ \nabla \EISsum a_n = 2\nu c = 2\nu a_{+\infty} = -2\nu a_{-\infty}, \quad \mathrm{wenn} \quad n \backsim n + \nu. \]

\leavevmode \Pg{35:263}Es sei $a_n$ von der Form
\[ f(x+\beta n) \quad \mathrm{und} \quad \EISsum_{n=-\infty}^{n=\infty} f(x+\beta n) = \mathrm{Lim}_{k=\infty} \EISsum_{n=-k}^{n=k} f(x+\beta n) = \varLambda(x); \]
dann ist $x \backsim x+\nu\beta$, wenn $n \backsim n+\nu$, also $\varLambda(x+\nu\beta) = \varLambda(x)$, und $\varLambda$ nach $\beta$ eigentlich periodisch, wenn $f(x\pm k\beta)$ für $k = \infty$ gegen Null convergirt, dagegen ist $\varLambda(x+\nu\beta) = \varLambda(x)+2\nu c$, also $\varLambda$ bloß uneigentlich periodisch, wenn $f(x+k\beta)$ gegen $+c$, $f(x-k\beta)$ gegen $-c$ convergirt. In §.~3. kommt der Fall vor, wenn $a_n$ selbst eine einfache Summe nach $m$, $a_n = \EISsum_{m=-\infty}^{m=\infty} \varphi(m, n)$ und $\varphi(\pm\infty, n) = 0$ ist, für jeden Werth von $n$; es bleibt also $a_n$ durch die Substitution $m \backsim m+\mu$ unverändert, folglich bleibt auch die Doppelsumme $\EISsum_{n=-\infty}^{n=\infty} \left\{\EISsum_{m=-\infty}^{m=\infty} \varphi(m, n)\right\}$ durch diese Substitution unverändert; und wenn $a_{\pm k}$, d. h. $\EISsum_{m=-\infty}^{m=\infty} \varphi(m, \pm k)$, für $k = \infty$ gegen $\pm c$ convergirt, so erlangt die Doppelsumme durch die Substitution $m \backsim m+\mu$, $n \backsim n+\nu$ den Zuwachs $2\nu c$.

III. \emph{Zu §.~5. und §.~6.} Setzt man in der identischen Gleichung
\[ \tag*{(\textit{a}.)} \frac{1}{p^2q^2} = \frac{1}{(p+q)^2}\left(\frac{1}{p^2}+\frac{1}{q^2}\right)+\frac{2}{(p+q)^3}\left(\frac{1}{p}+\frac{1}{q}\right), \]
$p = x+w_1$, $q = -x-w_2$, $p+q = w_1-w_2 = w$, so erhält man durch Summation über alle Werthe von $w_1$ und $w_2$, mit Ausschluß von $w_1 = w_2$, links $(2, x)^2-(4, x)$, ganz eben wie in §.~4. für die Kreisfunctionen; rechts giebt die Summation nach $w_1$, wenn man $w_2 = w_1-w$ setzt, was nach der Schlußbemerkung in §.~5. erlaubt ist,
\[ \frac{1}{w^2}((2, x)+(2, x-w))+\frac{2}{w^3}((1, x)-(1, x-w)); \]
was sich wegen der Periodicität auf $\frac{2}{w^2}(2, x)+\frac{4\delta\pi i}{\alpha}\cdot\frac{n}{w^3}$ reducirt und, nach $w$ summirt, $2(2^*, 0)(2, x)-\frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(2^*, 0)}{\partial\beta}$ giebt, so daß man
\[ \tag*{(1.)} (4, x) = (2, x)^2-2(2^*, 0)(2, x)+\frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(2^*, 0)}{\partial\beta} \]
erhält: eine Formel, welche mit (1.) in §.~4. für Kreisfunctionen bis auf die hinzutretende Constante übereinstimmt. Setzt man in (\emph{a}.)
\[ p = x+w_1, \quad q = -w_2, \quad p+q = x+w_1-w_2 = x+w \]
und schließt die Combinationen $w_1 = w$, d. h. $w_2 = 0$ aus, so erhält man \Pg{35:264}durch ein ähnliches Verfahren und analog der Gleichung (2.) in §.~4.
\[
3(4, x) + \frac{2\delta\pi i}{\alpha}\cdot\frac{\delta\Sic{252}(2, x)}{\partial\beta} = (2, x)^2 + 2(1, x)(3, x). \tag*{(2.)}
\]

Die identische Gleichung
\[
\frac{1}{p^3 q^2} - \frac{1}{p^2 q^3} = \frac{1}{(p+q)^2}\left(\frac{1}{p^3} - \frac{1}{q^3}\right) + \frac{1}{(p+q)^3}\left(\frac{1}{p^2} - \frac{1}{q^2}\right) \tag*{(\textit{b}.)}
\]
liefert durch dieselben Substitutionen und durch den Proceß der doppelten Erzeugung nur die eine Gleichung
\[
(5, x) = (3, x)\{(2, x) - (2^*, 0)\}, \tag*{(3.)}
\]
welche auch durch Differentiation nach $x$ aus (1.) hervorgeht. Diese Gleichungen kann man mit denen in §.~5. verbinden, um die Elimination, welche zu der Differentialgleichung erster Ordnung für $(2, x)$ führt, mit größerer Leichtigkeit auszuführen. Die Gleichung (2.) dient namentlich, um den Differentialquotienten nach $\beta$ der elliptischen Function 1ter Gattung und die elliptische Function 2ter Gattung in einander auszudrücken.

Setzt man in (\emph{a}.) und (\emph{b}.) $p \backsim p + w_1$, $q \backsim q + w_2$ und führt, indem man über alle Werthe von $w_1$ und $w_2$ summirt, $w_1 + w_2$ rechts als neuen Index ein (das Wort Index in einer allgemeineren Bedeutung genommen), so erhält man
\begin{gather*}
(2, p)(2, q) \tag*{(4.)} \\
= (2, p+q)\{(2, p) + (2, q)\} + 2(3, p+q)\{(1, p) + (1, q)\} - \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(2, p+q)}{\partial\beta},
\end{gather*}
\begin{gather*}
(3, p)(2, q) - (2, p)(3, q) \tag*{(5.)} \\
= (2, p+q)\{(3, p) + (3, q)\} + (3, p+q)\{(2, p) + (2, q)\Sic{253}\}.
\end{gather*}
Man erhält (5.) auch aus (4.) durch Differentiation nach $p$ und $q$, indem man $p + q$ als constant betrachtet. Durch eine nochmalige Differentiation erhält man aus (5.), indem man wieder $p + q$ als constant betrachtet,
\begin{gather*}
3(4, p)(2, q) - 4(3, p)(3, q) + 3(2, p)(4, q) \tag*{(6.)} \\
= 3(2, p+q)\{(4, p) + (4, q)\} + 2(3, p+q)\{(3, p) + (3, q)\}.
\end{gather*}
Die Formeln (5. und 6.), welche unverändert auch für Kreisfunctionen gelten, sind zwei lineare Gleichungen zur Bestimmung von $(2, p+q)$ und $(3, p+q)$ und geben die letzteren rational in $(2, p)$, $(3, p)$, $(4, p)$ und $(2, q)$, $(3, q)$, $(4, q)$ ausgedrückt, also auch nach (1.) rational in $(2, p)$, $(3, p)$ und $(2, q)$, $(3, q)$. Die (4.) in Verbindung mit (2.) giebt das Additionstheorem für die zweite Gattung. Nämlich nach (2.) ist, wenn man der Kürze wegen $p + q = r$ setzt,
\[
-\frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(2, r)}{\partial\beta} = 3(4, r) - (2, r)^2 - 2(1, r)(3, r),
\]
\Pg{35:265}aus (4.) wird daher
\begin{gather*}
(2, p)(2, q) \\
= (2, r)((2, p) + (2, q)) + 2(3, r)\{(1, p) + (1, q) - (1, r)\} + 3(4, r) - (2, r)^2, \\
(1, p) + (1, q) - (1, r) \\
= \frac{1}{2(3, r)}\{(2, p)(2, q) - 3(4, r) - (2, r)((2, p) + (2, q) - (2, r))\},
\end{gather*}
d. h. $(1, p) + (1, q) - (1, p + q)$ ist gleich einem Ausdruck, welcher nur aus elliptischen Functionen erster Gattung zusammengesetzt ist.

Die Befugniß zu dem Verfahren, durch welches die hier gewonnenen Gleichungen gefunden worden sind, beruht auf ganz andern Gründen, als bei den in §.~5. abgeleiteten Relationen; nämlich nicht wie dort auf der Unabhängigkeit der Summen von der Anordnung ihrer Glieder, welche hier nicht Statt findet, sondern nur auf der Bemerkung am Schlusse von §.~5. Streng genommen muß man daher eigentlich erst sämmtliche Summationen nach den verschiedenen $m$ in den verschiedenen $w = \alpha m + \beta n$, und dann erst alle Summationen nach den verschiedenen $n$ ausführen; aber der Algorithmus des Verfahrens bleibt derselbe wie in §.~5.

Da in der Differenz $\frac{1}{x + w} - \frac{1}{y + w}$, wenn man sie nach fallenden Potenzen von $w$ entwickelt, der Term $\frac{1}{w}$ nicht vorkommt, so darf man in der Formel
\begin{gather*}
\left(\frac{1}{x + w_1} - \frac{1}{y + w_1}\right)\left(\frac{1}{x + w_2} - \frac{1}{y + w_2}\right) \\
= \frac{1}{w_1 - w_2}\left\{- \frac{1}{x + w_1} + \frac{1}{x + w_2} - \frac{1}{y + w_1} + \frac{1}{y + w_2}\right\} \\
+ \frac{1}{x - y + w_1 - w_2}\left\{\frac{1}{x + w_1} - \frac{1}{y + w_2}\right\} + \frac{1}{y - x + w_1 - w_2}\left\{\frac{1}{y + w_1} - \frac{1}{x + w_2}\right\}
\end{gather*}
bei der Summation nach $w_1$ und $w_2$ die Differenz $w_1 - w_2 = w$ als neuen Index einführen, und man erhält durch den Proceß der doppelten Erzeugung, wenn man noch bemerkt, daß für den Fall $w_1 = w_2$ statt des ersten Theils rechts in der Formel
\[
\frac{1}{(x + w_1)^2} + \frac{1}{(y + w_1)^2}
\]
gesetzt werden muß, das folgende Resultat. Die linke Seite giebt unmittelbar $\{(1, x) - (1, y)\}^2$; setzt man auf der rechten $w_2 = w_1 - w$, so ergiebt sich durch Summation nach $w_1$, $\frac{1}{w}\{-(1, x) + (1, x - w) - (1, y) + (1, y - w)\} + \frac{1}{x - y + w}\{(1, x) - (1, y - w)\} + \frac{1}{y - x + w}\{(1, y) - (1, x - w)\}$. Da nun \Pg{35:266}$(1, x - w) = (1, x) - \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}$, $(1, y - w) = (1, y) - \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}$ ist, so reducirt sich dieser Ausdruck auf $-\frac{4\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}\cdot\frac{1}{w} + \frac{1}{x - y + w}\left\{1, x) - (1, y) + \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}\right\} + \frac{1}{y - x + w}\left\{(1, y) - (1, x) + \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}\right\}$. Im ersten Term ist der Werth $w = 0$ auszuschließen, und die Summation nach $w$ giebt
\begin{align*}
&\{(1, x) - (1, y)\}\{(1, x - y) - (1, y - x)\} + \frac{2\delta\pi i}{\alpha}\EISsum^{*}\left\{\frac{1}{x - y + w} + \frac{1}{y - x + w} - \frac{2}{w}\right\}\frac{\partial w}{\partial\beta}\\
&\qquad = 2(1, x - y)\{(1, x) - (1, y)\} + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(x - y)}{\partial\beta};
\end{align*}
hierzu tritt noch $(2, x) + (2, y)$, und man erhält demnach schließlich:
\[
\{(1, x) - (1, y)\}^2 = 2(1, x - y)\{(1, x) - (1, y)\} + (2, x) + (2, y) + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(x - y)}{\partial\beta},
\]
und wenn man noch $x = p$, $y = -q$, $-y = q$, $p + q = x - y = r$ setzt:
\begin{gather*}
\{(1, p) + (1, q)\}^2 \tag*{(7.)}\\
= 2(1, r)\{(1, p) + (1, q)\} + (2, p) + (2, q) + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(r)}{\partial\beta}.
\end{gather*}
Die Analogie dieser Formel mit dem Additionstheorem für die Cotangente (§.~4.) ist nicht zu verkennen. Setzt man in ihr $q$ unendlich klein und entwickelt nach steigenden Potenzen von $q$, so erhält man eine Reihe von Gleichungen. Die erste derselben, welche \emph{nicht identisch} wird, ist die folgende (es wird noch $p \backsim x$ gesetzt):\NoteText{Da $(1, x) = \frac{\partial\log\varphi(x)}{\partial x}$, $(2, x) = -\frac{\partial^2\log\varphi(x)}{\partial x^2}$, so läßt sich, wenn man $\varphi(x) = y$ setzt, die Gleichung (8.) auch so schreiben: $\frac{\partial^2 y}{\partial x^2} + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial y}{\partial\beta} + 3(2^*, 0)y = 0$; dieser partiellen Differentialgleichung genügt also das unendliche Doppelproduct $\varphi(x)$, während das entsprechende einfache unendliche Product in der Theorie der Kreisfunctionen, welches den Sinus darstellt, der Gleichung $\frac{\partial^2 y}{\partial x^2} + 3(2^*, 0)y = 0$ genügt. Setzt man $cy = z$, wo $c$, als Function von $\beta$, durch $\frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log c}{\partial\beta} = 3(2^*, 0)$ bestimmt wird, so kommt $\frac{\partial^2 z}{\partial x^2} + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial z}{\partial\beta} = 0$.}
\[
(2, x) - \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(x)}{\partial\beta} = (1, x)^2 + 3(2^*, 0);\NoteMark
\tag*{(8.)}
\]
die zweite ist
\[
(3, x) + \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(1, x)}{\partial\beta} = (1, x)(2, x);
\tag*{(8'.)}
\]
\Pg{35:267}die dritte ist wiederum die Gleichung (2.), welche oben auf anderem Wege gefunden wurde, u. s. w. Man sieht, daß diese Gleichungen sich von den in §.~4. für die Cotangente abgeleiteten einfachsten Differentialgleichungen nur durch den links hinzutretenden Term $-\frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(x)}{\partial\beta}$ resp. $\frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(1, x)}{\partial\beta}$ unterscheiden. Wenn man in der Gleichung (7.) entweder $(2, p)$ und $(2, q)$, oder $\frac{\partial\log\varphi(r)}{\partial\beta}$ durch (8.) ausdrückt, so erhält man zwei neue Formen der Gleichung (7.), nämlich:
\begin{gather*}
(1, p)(1, q) - 3(2^*, 0) \tag*{(9.)} \\
= (1, r)\{(1, p) + (1, q)\} + \frac{2\delta\pi i}{\alpha}\partial_\beta\{\log\varphi(p) + \log\varphi(q) + \log\varphi(r)\}, \\
\{(1, p) + (1, q) - (1, r)\}^2 = (2, p) + (2, q) + (2, r) - 3(2^*, 0). \tag*{(10.)}
\end{gather*}

Die Gleichung (10.) ist vielleicht eine der elegantesten Darstellungen des Additionstheorems für die zweite Gattung. Differentiirt man die Gleichung (10.), indem man $p$ und $q$ als variabel, $r$ als constant ansieht, so erhält man, wenn man die Seite rechts durch $\boldsymbol{T}$ bezeichnet, $-(2, p) + (2, q) = \frac{1}{\sqrt{\boldsymbol{T}}}\{-(3, p) + (3, q)\}$, also
\[
(2, p) + (2, q) + (2, r) - 3(2^*, 0) = \left\{\frac{(3, p) - (3, q)}{(2, p) - (2, q)}\right\}^2, \tag*{(11.)}
\]
als eine der einfachsten Formen des Additionstheorems für die erste Gattung. Die Vergleichung von (11.) mit (10.) giebt\NoteText{Vor die Seite rechts müßte eigentlich $\pm$ gesetzt werden, aber man findet durch Entwicklung nach steigenden Potenzen von $q$, daß das obere Zeichen das richtige ist.}
\[
(1, p) + (1, q) - (1, r) = \frac{(3, p) - (3, q)}{(2, p) - (2, q)},\NoteMark \tag*{(12.)}
\]
als eine neue Form des Additionstheorems für die zweite Gattung, deren characteristische Eigenschaft darin besteht, daß rechts keine Function von $r = p + q$, sondern nur Functionen von $p$ und $q$ vorkommen. Die Gleichung (12.) schreibe man in den beiden Formen
\begin{gather*}
(1, p + q) + (1, p - q) = (1, 2p) + \frac{(3, p + q) - (3, p - q)}{(2, p + q) - (2, p - q)}, \tag*{(13.)} \\
(1, p \pm q) = (1, p) \pm (1, q) - \frac{(3, p) \mp (3, q)}{(2, p) - (2, q)}. \tag*{(14.)}
\end{gather*}
Durch Addition der beiden Gleichungen (14.) erhält man noch
\[
(1, p + q) + (1, p - q) = 2(1, p) + \partial_p \log((2, p) - (2, q)), \tag*{(15.)}
\]
\Pg{35:268}weil $-2(3, p) = \partial_p(2, p)$ ist. Giebt man $q$ einen solchen Werth, daß $(3, q) = 0$, so erhält man aus (12.) rechts $-\frac{1}{2}\partial_p\log\{(2, p) - (2, q)\}$, also
\begin{gather*}
\partial_p\log\varphi(p + q) - \partial_p\log\varphi(p) - (1, q) = \frac{1}{2}\partial_p\log\{(2, p) - (2, q)\},\\
\log\varphi(p + q) - \log\varphi(p) = \frac{1}{2}\log\{(2, p) - (2, q)\} + (1, q)p + \mathrm{Const.},\\
\frac{\varphi(p + q)^2}{\varphi(p)^2} = \boldsymbol{C}\cdot e^{2(1, q)\cdot p}\{(2, p) - (2, q)\}.
\end{gather*}
Setzt man hier $p$ unendlich klein, und entwickelt nach steigenden Potenzen von $p$, so giebt der erste Term der Entwicklung $\boldsymbol{C} = \varphi(q)^2$. Die Function $\varphi$ hat immer dieselbe Bedeutung, wie in der letzten Hälfte von §.~4., und $q$ ist z. B. $= \frac{\alpha}{2}$ oder $= \frac{\beta}{2}$ oder $= \frac{\alpha + \beta}{2}$.

Nach der Transformationsformel (\emph{A}.) des §.~6. ist, mit Beibehaltung der dortigen Bezeichnungen,
\begin{align*}
\tag*{(16.)} \mathrm{S}(1, \gamma + \sigma\alpha + \tau\beta)' &= (1, \gamma) + a - b\gamma,\\
\tag*{(17.)} \mathrm{S}(1, \gamma - \sigma\alpha - \tau\beta)' &= (1, \gamma) - a - b\gamma.
\end{align*}
Die Anzahl der Summanden links ist $\pm\varepsilon = \boldsymbol{M}(\varepsilon)$. Addirt man (16.) und (17.) Glied um Glied und benutzt (13.), indem man links $p = \gamma$, $q = \sigma\alpha + \tau\beta$, rechts $p = \gamma$, $q = 0$ (oder besser $q$ unendlich klein) setzt, so ergiebt sich
\begin{gather*}
\tag*{(18.)} \boldsymbol{M}(\varepsilon)\cdot(1, 2\gamma)' + \mathrm{S}\frac{(3, \gamma + \sigma\alpha + \tau\beta)' - (3, \gamma - \sigma\alpha - \tau\beta)'}{(2, \gamma + \sigma\alpha + \tau\beta)' - (2, \gamma - \sigma\alpha - \tau\beta)'}\\
= (1, 2\gamma) + \frac{(3, \gamma + 0) - (3, \gamma - 0)}{(2, \gamma + 0) - (2, \gamma - 0)} - 2b\gamma.
\end{gather*}
Benutzt man hingegen (15.) bei der Addition von (16.) und (17.), aber bloß links, so erhält man
\[
\tag*{(19.)} 2\boldsymbol{M}(\varepsilon)(1, \gamma)' + \partial_\gamma\log \boldsymbol{P}\{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = 2(1, \gamma) - 2b\gamma,
\]
wo $b = \delta\frac{2\nu\pi i}{\alpha\alpha'}$ ist und das Multiplicationszeichen $\boldsymbol{P}$ sich auf die $\boldsymbol{M}(\varepsilon) - 1$ Combinationen $\sigma$, $\tau$ mit Ausschluß von 0, 0 bezieht. Dies sind die Transformationsformeln für die zweite Gattung, in einer Form, welche der zuerst von \emph{Jacobi} aufgestellten sehr ähnlich ist. Durch Differentiation nach $\gamma$ erhält man die Transformationsformeln für die erste Gattung.

Die Darstellung der Transformationsformeln in Form von Producten kann man mit Zuziehung von (\emph{A}.) §.~6. sehr leicht aus der folgenden allgemeinen Relation ableiten, welche sich ebenfalls durch den Proceß der doppelten Erzeugung ergiebt. Wenn $\varkappa_1$, $\varkappa_2$, $\varkappa_3$, \EISdots{4} irgend verschiedene Größen \Pg{35:269}sind, so giebt das Product $\frac{1}{(x+\varkappa_1)^2}\cdot\frac{1}{(x+\varkappa_2)^2}\cdot\frac{1}{(x+\varkappa_3)^2}$ \EISdots{4} durch Zerfällung in Partialbrüche eine Summe von der Form $\mathrm{S}_{\varkappa}\frac{\mathfrak{A}}{(x+\varkappa)^2}+\mathrm{S}\frac{\mathfrak{B}}{x+\varkappa}$, wo die verschiedenen $\mathfrak{A}$ und $\mathfrak{B}$ nur von den Differenzen zwischen den verschiedenen $\varkappa$ abhangen. Wenn man daher $\varkappa_1 \backsim \varkappa_1+w_1$, $\varkappa_2 \backsim \varkappa_2+w_2$, etc. allgemein $\varkappa \backsim \varkappa+w$ setzt und die Differenzen zwischen den verschiedenen $w$ als neue Indices einführt, so erhält man durch Anwendung der oft benutzten Methode:
\[ \tag*{(20.)} \boldsymbol{P}_{\varkappa}(2, x+\varkappa) = \mathrm{S}\{\boldsymbol{A}(2, x+\varkappa)\}+\mathrm{S}\{\boldsymbol{B}(1, x+\varkappa)\}+\boldsymbol{C}; \]
wo die verschiedenen $\boldsymbol{A}$, die verschiedenen $\boldsymbol{B}$, so wie $\boldsymbol{C}$ von $x$ unabhängig sind, nur von den Differenzen zwischen den verschiedenen $\varkappa$ abhangen und übrigens leicht vollständig durch elliptische Functionen ausgedrückt werden können, wenn man die besondere Form der Coëfficienten $\mathfrak{A}$ und $\mathfrak{B}$ berücksichtigt. Diese Relation (20.), durch welche ein Product von beliebig vielen elliptischen Functionen linear durch die elliptischen Functionen (erster und zweiter Gattung) der einzelnen Elemente ausgedrückt wird, erfordert, daß nicht allein alle $\varkappa$ verschieden sind, sondern auch, daß keine ihrer Differenzen auf die Form $m\alpha+n\beta$ gebracht werden kann, wo $m$ und $n$ ganze Zahlen sind. Die Transformationsformeln in Form von Producten gehen hieraus hervor, wenn man in (20.) statt der ursprünglichen elliptischen Functionen die transformirten mit den Moduln $\alpha'$, $\beta'$ setzt, statt der verschiedenen $\varkappa$ die $\boldsymbol{M}(\varepsilon)$ Ausdrücke $\sigma\alpha+\tau\beta$ wählt, und berücksichtigt, daß in diesem Falle alle $\boldsymbol{A}$ einander gleich werden und alle $\boldsymbol{B}$ verschwinden, endlich aber die Gleichung (\emph{A}.) §.~6. für $g=2$ anwendet.

Die nachstehenden Folgerungen aus dem Vorhergehenden sind noch von besonderer Wichtigkeit. Die obige Additionsformel für die zweite Gattung
\[ (1, x+y) = (1, x)+(1, y)-\frac{(3, x)-(3, y)}{(2, x)-(2, y)} \]
läßt sich so schreiben:
\begin{gather*} \partial_x \log\varphi(x+y) \\ = \partial_x \log\varphi(x)+(1, y)+\frac{1}{2}\partial_x \log\{(2, x)-(2, y)\}+\frac{(3, y)}{(2, x)-(2, y)}, \end{gather*}
woraus durch Integration nach $x$
\begin{gather*} \log\varphi(x+y) \\ = \log\varphi(x)+(1, y)x+\frac{1}{2}\log\{(2, x)-(2, y)\}+(3, y)\cdot\int_0^x \frac{\partial x}{(2, x)-(2, y)}+\mathrm{Const.} \end{gather*}
\Pg{35:270}hervorgeht. Die Constante bestimmt man durch Entwicklung aller Termen nach Potenzen von $x$. Man erhält
\begin{gather*}
\log\varphi(x+y) = \log\varphi(y) + \mathrm{etc.}, \qquad \log\varphi(x) = \log x + \mathrm{etc.},\\
(2, x) - (2, y) = \frac{1}{x^2} + \{(2^*, 0) - (2, y)\} + \mathrm{etc.} = \frac{1}{x^2}\{1 + \mathrm{etc.}\},\\
\tfrac{1}{2}\log\{(2, x) - (2, y)\} = -\log x + \mathrm{etc.},
\end{gather*}
und das Integral fängt gleich mit $\frac{x^3}{3}$ an. Das einzige constante Glied, welches in diesen Entwicklungen vorkommt, ist links $\log\varphi(y)$; also ist $\mathrm{Const.} = \log\varphi(y)$, folglich hat man
\[
\log\frac{\varphi(x+y)}{\varphi(x)\varphi(y)} = (1, y)x + \tfrac{1}{2}\log\{(2, x) - (2, y)\} + (3, y)\int_0^x \frac{\partial x}{(2, x) - (2, y)}, \tag*{(21.)}
\]
wodurch, wie bei \emph{Jacobi}, die dritte Gattung durch die Function $\varphi$ ausgedrückt ist; $(2, y)$ ist hier der Parameter. Ein specieller Fall hiervon ist der schon oben betrachtete, wenn man $y$ einen solchen Werth giebt, daß $(3, y) = 0$ wird. Es sei $(3, q) = 0$ und $y = q$, dann erhält man
\[
\frac{\varphi(x+q)^2}{\varphi(x)^2\varphi(q)^2} = e^{2(1, q)x}\{(2, x) - (2, q)\}. \tag*{(22.)}
\]
Durch diese Formel wird der Zusammenhang zwischen den Doppelreihen und den Quotienten aus den Doppelproducten nachgewiesen. Die Formel (15.) für das Additionstheorem läßt sich so schreiben:
\[
\partial_x\log\varphi(x+y) + \partial_x\log\varphi(x-y) = 2\,\partial_x\log\varphi(x) + \partial_x\log\{(2, x) - (2, y)\},
\]
und sie giebt, exponentiell integrirt,
\[
\varphi(x+y)\varphi(x-y) = \boldsymbol{C}\cdot\varphi(x)^2\{(2, x) - (2, y)\}.
\]
Da $\varphi(x \pm y)$, entwickelt, mit $\varphi(\pm y)$, $\varphi(x)^2$ mit $x^2$, $(2, x) - (2, y)$ mit $\frac{1}{x^2}$ anfangen, so wird $\varphi(y)\varphi(-y) = \boldsymbol{C}$, oder $\boldsymbol{C} = -\varphi(y)^2$, und folglich hat man die Formel
\[
\frac{\varphi(y+x)\varphi(y-x)}{\varphi(y)^2\varphi(x)^2} = (2, x) - (2, y). \tag*{(23.)}
\]
Schreibt man in dieser letztern die Seite rechts so:
\[
\{(2, x) - (2, q)\} - \{(2, y) - (2, q)\}
\]
und vergleicht sie mit der vorhin abgeleiteten Formel, so findet sich
\begin{gather*}
\varphi(q)^2\varphi(x+y)\varphi(x-y) \tag*{(24.)}\\
= \varphi(x)^2\{e^{-(1, q)y}\varphi(y+q)\}^2 - \varphi(y)^2\{e^{-(1, q)x}\varphi(x+q)\}^2,
\end{gather*}
wo $q$ der Gleichung $(3, q) = 0$ genügt; u. s. w.

\leavevmode \Pg{35:271}In Bezug auf die Transformationsformel für die zweite Gattung bemerke man, daß sie für einen ungeraden Werth von $\varepsilon$, wegen $(2, -\sigma\alpha - \tau\beta) = (2, \sigma\alpha + \tau\beta)$, auch so geschrieben werden kann:
\[ \boldsymbol{M}(\varepsilon)(1, \gamma)' = (1, \gamma) - b\gamma - \partial_\gamma \log \boldsymbol{P}_1 \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\}, \]
wo in $\boldsymbol{P}_1$ nur $\frac{1}{2}\{\boldsymbol{M}(\varepsilon) - 1\}$ Combinationen $\sigma, \tau$ vorkommen, indem von je zweien, wie $\sigma, \tau$; $-\sigma, -\tau$, eine ausgeschlossen wird. Durch exponentielle Integration dieser Gleichung erhält man
\[ \varphi'(\gamma)^{\boldsymbol{M}(\varepsilon)} e^{\frac{1}{2}b\gamma^2} \boldsymbol{P}_1 \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = \boldsymbol{C} \cdot \varphi(\gamma). \]
Da $\varphi'(\gamma)$, entwickelt, mit $\gamma$ anfängt, so fängt die $\boldsymbol{M}(\varepsilon)$te Potenz davon mit $\gamma^{\boldsymbol{M}(\varepsilon)}$ an, $e^{\frac{1}{2}b\gamma^2}$ fängt mit 1, $(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'$ mit $\frac{1}{\gamma^2}$, folglich das Product in der Formel mit $\frac{1}{\gamma^{\boldsymbol{M}(\varepsilon) - 1}}$, und daher die ganze linke Seite der Formel mit $\gamma$ an, und da die Entwicklung der Seite $\boldsymbol{C}\varphi(\gamma)$ rechts mit $\boldsymbol{C}\gamma$ anfängt, so ist nothwendig $\boldsymbol{C} = 1$ und demnach
\[ \boldsymbol{P}_1 \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = e^{-\frac{1}{2}b\gamma^2} \frac{\varphi(\gamma)}{\varphi'(\gamma)^{\boldsymbol{M}(\varepsilon)}}, \tag*{(25.)} \]
wo immer $b = \frac{2\delta\nu\pi i}{\alpha\alpha'}$ ist. Die Multiplication $\boldsymbol{P}_1$ umfaßt nur $\frac{1}{2}\{\boldsymbol{M}(\varepsilon) - 1\}$ Combinationen $\sigma, \tau$, und diese Formel gilt nur für einen ungeraden Werth von $\varepsilon$. Im Allgemeinen hat man aber für jeden Werth (auch wenn $\varepsilon$ gerade) von $\varepsilon$:
\[ \boldsymbol{P} \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = e^{-b\gamma^2} \frac{\varphi(\gamma)^2}{\varphi'(\gamma)^{2\boldsymbol{M}(\varepsilon)}}, \tag*{(26.)} \]
wo das Product $\boldsymbol{M}(\varepsilon) - 1$ Combinationen $\sigma, \tau$ umfaßt. Diese wichtigen Fundamentalformeln sind, wenn auch in etwas anderer, aber nicht wesentlich verschiedener Form, schon von \emph{Jacobi} aufgestellt worden (\emph{Crelle's} Journal Band 4.).

Setzt man
\[ \boldsymbol{P} \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = \boldsymbol{V} \quad \mathrm{und} \quad \boldsymbol{P}_1 \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = \boldsymbol{W}, \]
so ist
\[ \boldsymbol{M}(\varepsilon)(1, \gamma)' = (1, \gamma) - b\gamma - \frac{1}{2} \frac{\partial \log \boldsymbol{V}}{\partial \gamma} \]
für einen beliebigen Werth von $\varepsilon$, und
\[ \boldsymbol{M}(\varepsilon)(1, \gamma)' = (1, \gamma) - b\gamma - \frac{\partial \log \boldsymbol{W}}{\partial \gamma} \]
für einen ungeraden Werth von $\varepsilon$. Differentiirt man diese Gleichungen nach $\gamma$, \Pg{35:272}so ergiebt sich
\begin{gather*}
(2, \gamma) = \boldsymbol{M}(\varepsilon)(2, \gamma)' - b - \tfrac{1}{2}\,\frac{\partial^2 \log \boldsymbol{V}}{\partial \gamma^2}, \tag*{(27.)}\\
(2, \gamma) = \boldsymbol{M}(\varepsilon)(2, \gamma)' - b - \frac{\partial^2 \log \boldsymbol{W}}{\partial \gamma^2}; \tag*{(28.)}
\end{gather*}
und bezeichnet man die Differentialquotienten der ganzen Functionen $\boldsymbol{V}$ und $\boldsymbol{W}$ von $(2, \gamma)'$, nach $(2, \gamma)'$ genommen, durch $\boldsymbol{V}'$, $\boldsymbol{V}''$, etc., $\boldsymbol{W}'$, $\boldsymbol{W}''$, etc., so erhält man
\begin{gather*}
\frac{\partial \boldsymbol{V}}{\partial \gamma} = \boldsymbol{V}'\,\frac{\partial (2, \gamma)'}{\partial \gamma} = -2\,(3, \gamma)'\,\boldsymbol{V}',\\
\frac{\partial^2 \boldsymbol{V}}{\partial \gamma^2} = \boldsymbol{V}''\left(\frac{\partial (2, \gamma)'}{\partial \gamma}\right)^2 + \boldsymbol{V}'\,\frac{\partial^2 (2, \gamma)'}{\partial \gamma^2} = 4\,(3, \gamma)'^2\,\boldsymbol{V}'' + 6\,(4, \gamma)'\,\boldsymbol{V}',\\
\frac{\partial \log \boldsymbol{V}}{\partial \gamma} = -\frac{2\,\boldsymbol{V}'}{\boldsymbol{V}}(3, \gamma)', \qquad \frac{\partial^2 \log \boldsymbol{V}}{\partial \gamma^2} = \frac{\boldsymbol{V}\{4\,(3, \gamma)'^2\,\boldsymbol{V}'' + 6\,(4, \gamma)'\,\boldsymbol{V}'\} - 4\,(3, \gamma)'^2\,\boldsymbol{V}'^2}{\boldsymbol{V}^2}.
\end{gather*}
Dieselben Formeln gelten in Bezug auf $\boldsymbol{W}$, und da $(3, \gamma)'^2$ und $(4, \gamma)'$ ganzen Functionen von $(2, \gamma)'$ gleich sind, so erhält man auf diese Weise die Darstellung von $(2, \gamma)$ durch rationale Functionen von $(2, \gamma)'$; übrigens ist $\boldsymbol{V} = \boldsymbol{W}^2$, wenn $\varepsilon$ ungerade.

Ich bemerke hier ausdrücklich, um jedem Angriffe zuvorzukommen, daß ich keine der hier aufgestellten \emph{Formeln} als neu beanspruche, wohl aber die \emph{Methode}, durch welche die Relationen zwischen elliptischen, so wie zwischen Kreisfunctionen auf \emph{algebraische} Relationen zurückgeführt werden. Das hier Gegebene ist als eine Anwendung dieser Methode auf die einfachsten und leichtesten Probleme anzusehen. Vielleicht finde ich bald Gelegenheit, in einer besondern Abhandlung theils die hier angestellten Untersuchungen weiter auszuführen, theils dieselbe Methode auf schwierigere und verborgenere Probleme anzuwenden.

Es wurde im Vorhergehenden häufig die Entwicklung von Functionen, wie $(g, x)$, $(g, x + y)$ für einen unendlich kleinen Werth von $x$ nach steigenden Potenzen von $x$ verlangt. Diese Entwicklungen geschehen nach den Formeln
\begin{gather*}
(g, x) = \frac{1}{x^g} + (g^*, 0) - g\,(g + 1^*, 0)\,x + \frac{g\,(g + 1)}{2}(g + 2^*, 0)\,x^2 - \mathrm{etc.},\\
(g, x + y) = (g, y) - g\,(g + 1, y)\,x + \frac{g\,(g + 1)}{2}(g + 2, y)\,x^2 - \mathrm{etc.},
\end{gather*}
welche gelten, so lange $\boldsymbol{M}(x)$ kleiner bleibt, als der kleinste (von Null verschiedene) Werth von $\boldsymbol{M}(w)$, resp. $\boldsymbol{M}(w + y)$; für einen beliebigen Werth von $x$ müssen im Allgemeinen diejenigen Termen von $(g, x + y)$, für welche \Pg{35:273}$\boldsymbol{M}(w + y) < \boldsymbol{M}(x)$, und deren Anzahl endlich ist, nach \emph{absteigenden}, alle übrigen Termen, für welche $\boldsymbol{M}(w + y) > \boldsymbol{M}(x)$ ist, nach \emph{aufsteigenden} Potenzen von $x$ entwickelt werden. Man erhält auf diese Weise, nach den verschiedenen Intervallen, in welchen sich $\boldsymbol{M}(x)$ befinden kann und welche durch die Werthe von $\boldsymbol{M}(w + y) = \boldsymbol{M}(\alpha m + \beta n + y)$ als Grenzwerthe von einander geschieden sind, unendlich viele verschiedene Entwicklungen von $(g, x + y)$. Der Kürze wegen setze ich den speciellen Fall bei Seite, wenn $\boldsymbol{M}(x)$ mit einem der Werthe von $\boldsymbol{M}(w + y)$ zusammenfällt; $w$ ist immer $= \alpha m + \beta n$ und $(g, x + y) = \EISsum_{m, n} \frac{1}{(w + x + y)^g}$.

IV. \emph{Zu §.~7.} Bei Gelegenheit der neuen Beweise der Reciprocitätssätze für die Reste der vierten und sechsten Potenzen, welche ich in §.~7. gegeben habe, komme ich für einen Augenblick auf meine ersten, aus der Theorie der Kreistheilung gezogenen und im 27ten und 28ten Bande dieses Journals publicirten Beweise des cubischen und biquadratischen Fundamentaltheorems zurück. Nach der Notiz des Hrn.~Prof. \emph{Jacobi}, Seite 172 des 30ten Bandes dieses Journals, welche sich auf jene ersten Beweise bezieht und wie folgt lautet:
\begin{quote}
„Diese aus vielfach verbreiteten Nachschriften der oben erwähnten Vorlesungen (an der Königsberger Universität) auch den Herren Professoren
\emph{Dirichlet} und \emph{Kummer} seit mehreren Jahren bekannten Beweise sind
neuerdings von Hrn.~Dr.~\emph{Eisenstein} im 27ten Bande dieses Journals
S. 289 und im 28ten Bande desselben Journals S. 53 publicirt worden.
Der S. 41 des 28ten Bandes von Hrn.~Dr.~\emph{Eisenstein} gegebene Beweis
des quadratischen Reciprocitätssatzes ist der nämliche, welchen ich im
Jahre 1827 \emph{Legendre} mitgetheilt und dieser in die 3te Ausgabe seiner
Zahlentheorie aufgenommen hat”
\end{quote}
könnte auf mich der Verdacht fallen, als seien meine Beweise nichts anderes, als vielleicht Abschriften oder Ausarbeitungen der erwähnten Collegienhefte. Dem muß ich mit der Bemerkung widersprechen, daß mir, zu der Zeit als ich, nur mit geringen Hülfsmitteln versehen (wie die Werke von \emph{Gauß} und einige Bände dieses Journals), so wie abgeschnitten von aller mündlichen, so wie schriftlichen mathematischen Unterweisung, resp. Correspondenz, jene Beweise fand und herausgab, die betreffenden Untersuchungen des Hrn.~Prof. \emph{Jacobi} gänzlich unbekannt waren, und daß ich auch bis auf den heutigen Tag keine Gelegenheit gefunden habe, irgend eines der erwähnten Collegienhefte mit Muße einer Durchsicht zu unterwerfen. Ich halte es um so mehr für überflüssig, mich \Pg{35:274}auf nähere Einzelnheiten in dieser Beziehung einzulassen, als meine spätern Arbeiten über denselben Gegenstand die Selbstständigkeit meiner Forschungen zur Genüge darthun mögen, und als ich schon bei der Publication meiner ersten Beweise auseinandergesetzt habe, wie dieselben aus dem Studium der Werke Dessen entstanden sind, welcher als der Schöpfer und Begründer der ganzen Theorie, von welcher diese Beweise einen Theil ausmachen, zu betrachten ist. Wer den ganzen mathematischen Zustand hier in Berlin zu jener Zeit gekannt hat, wird mir Gerechtigkeit widerfahren lassen; ich bin überzeugt, daß von den oft angezogenen Collegienheften damals kein einziges hier zu finden gewesen wäre. Jene Bemerkung des Hrn.~Prof. \emph{Jacobi} war mir aber um so schmerzlicher, als sie mich ganz unerwartet traf, und als ich mich durch das Wohlwollen, mit welchem mich der große Gelehrte selbst noch lange Zeit nach der Publication jener meiner ersten Arbeiten beehrte und erfreute, so wie durch die Bewunderung der unschätzbaren wissenschaftlichen Verdienste des großen Mannes, zur Dankbarkeit ihm verpflichtet fühle. Endlich ist der in obiger Notiz erwähnte Beweis des quadratischen Reciprocitätssatzes vom Jahre 1827, abgesehen von einer rein äußerlichen Unterschiedenheit, kein anderer als der sechste \emph{Gauß}ische Beweis, welchen \emph{Gauß} im Jahre 1818 in den \emph{Goettinger Commentationes (recentiores)} dargestellt hat; der Unterschied besteht nämlich darin, daß \emph{Gauß} zeigt, die Differenz zweier ganzen Functionen $\varphi(x)$ und $\psi(x)$ von $x$ sei durch $\frac{1-x^p}{1-x} = \boldsymbol{X}$ theilbar, während in der andern Darstellung desselben Beweises, auf welche sich Hr. Prof. \emph{Jacobi} bezieht, gezeigt wird, daß die ganze Function $\varphi(x) - \psi(x)$ verschwindet für alle Werthe von $x$, die $\boldsymbol{X} = 0$ machen; was offenbar Dasselbe ist.

\Closing{Berlin im September 1847.}
\par

\clearpage
\Pg{35:plate}\hfill\makebox[140.25mm][s]{\emph{Crelle, Journal d. Math. Bd. 35. Heft 2.}\hfill\emph{TAF. I.}}\hfill\null\par\nobreak\vspace{-9pt}

\begin{center}
\begin{tikzpicture}[x=0.165mm,y=-0.165mm,every node/.style={inner sep=1.5pt}]
\draw[line width=1.05pt] (32,52) rectangle (882,1047);
\draw[line width=0.25pt] (36,56) rectangle (878,1043);

\begin{scope}
\node at (398,145) {\large\itshape 1.};
\draw (231,379) -- (556,379) -- (556,199) -- (231,199) -- cycle;
\draw (309,430) -- (634,430) -- (634,249) -- (309,249) -- cycle;
\node[left] at (231,379) {\textbf{A$'$}};
\node[left] at (231,199) {\textbf{B$'$}};
\node[right] at (556,199) {\textbf{C$'$}};
\node[right] at (556,379) {\textbf{D$'$}};
\node[left] at (309,430) {\textbf{A}};
\node[left] at (309,249) {\textbf{B}};
\node[right] at (634,249) {\textbf{C}};
\node[right] at (634,430) {\textbf{D}};
\end{scope}

\begin{scope}
\node at (423,584) {\large\itshape 2.};
\draw (227,841) -- (550,841) -- (550,630) -- (227,630) -- cycle;
\draw (307,890) -- (629,890) -- (629,679) -- (307,679) -- cycle;
\draw[dash pattern=on 1.4pt off 0.9pt] (307,630) -- (307,679);
\draw[dash pattern=on 1.4pt off 0.9pt] (550,841) -- (550,890);
\node[left] at (227,841) {\textbf{A$'$}};
\node[left] at (227,630) {\textbf{B$'$}};
\node[right] at (550,630) {\textbf{C$'$}};
\node[right] at (550,841) {\textbf{D$'$}};
\node[left] at (307,890) {\textbf{A}};
\node[left] at (307,679) {\textbf{B}};
\node[right] at (629,679) {\textbf{C}};
\node[right] at (629,890) {\textbf{D}};
\node[above right] at (307,841) {\textbf{E}};
\node[below left] at (550,679) {\textbf{F}};
\node[above] at (307,630) {\textbf{G}};
\node[below] at (550,890) {\textbf{H}};
\end{scope}
\end{tikzpicture}
\end{center}

\Paper{E38}{12}{Aufgaben und Lehrsätze.}{(Von Herrn Dr. phil. G. \emph{Eisenstein,} Privatdocent zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~275--276 (\emph{Mathematische Werke}, no.~31)}{Crelle 35 (1847)}{Aufgaben und Lehrsätze.}%
\EIShyph{german}%
\leavevmode \Pg{35:275}1. Es sei $\boldsymbol{F}$ eine homogene ganze Function $n$ten Grades mit 2 Variabeln; ihre Coëfficienten seien $a, b, c, \EISdots{4}$ und ihre beiden Variabeln $x, y$. Setzt man $x = \alpha\xi + \beta\eta$ und $y = \gamma\xi + \delta\eta$, wo $\alpha\delta - \beta\gamma = 1$, so geht $\boldsymbol{F}$ in eine transformirte Function $\boldsymbol{F}'$ mit den Variabeln $\xi$, $\eta$ über, deren Coëfficienten ich durch $a', b', c', \EISdots{4}$ bezeichne; $a', b', c', \EISdots{4}$ sind homogene Verbindungen aus $a, b, c, \EISdots{4}$ vom ersten, und sie sind zugleich homogen in $\alpha, \beta, \gamma, \delta$ vom $n$ten Grade. Jede homogene ganze Function $\varphi(a, b, c, \EISdots{4})$ der Coëfficienten, welche der Relation
\[ \varphi(a', b', c', \EISdots{4}) = \varphi(a, b, c, \EISdots{4}) \]
genügt, heiße \emph{eine Determinante} der Form $\boldsymbol{F}$. Es läßt sich nun immer eine Anzahl von \emph{Fundamental-Determinanten} aufstellen, aus welchen alle andern Determinanten algebraisch zusammengesetzt werden können, welche zugleich die einfachsten ihrer Art sind und selbst aus einander nicht zusammengesetzt werden können. Wie groß ist die Anzahl dieser Fundamental-Determinanten für ein gegebenes $n$, und wie werden sie gebildet? Herr \emph{Cayley} aus Cambridge, der Erste, welcher so viel ich weiß, dieses Problem in Anregung gebracht hat, vermuthet, daß diese Anzahl entweder $\frac{1}{2}n$ oder $\frac{1}{2}(n - 1)$ sei, je nachdem $n$ gerade oder ungerade ist, ohne jedoch einen strengen Beweis dieses Satzes gefunden zu haben. --- Wenn man ferner alle Coëfficienten der Formen, so wie die Transformations-Coëfficienten $\alpha, \beta, \gamma, \delta$ als ganze Zahlen annimmt, so behalten die Fundamental-Determinanten für alle untereinander äquivalente Formen, also für eine ganze Classe von Formen, sämmtlich dieselben Werthe: es soll nun bewiesen werden, daß die Anzahl der Classen homogener Formen $n$ten Grades mit 2 Variabeln, welche zu demselben System gegebener Werthe der sämmtlichen Fundamental-Determinanten gehören, endlich ist, und es soll die Art der Abhängigkeit der Anzahl der Classen von den Werthen der Fundamental-Determinanten erforscht werden. --- Endlich sollen alle homogenen Verbindungen $f(a, b, c, \EISdots{4}, x, y)$ von $x, y$, deren Coëfficienten von $a, b, c, \EISdots{4}$ abhangen, aufgestellt werden, welche in ihre correspondirenden $f(a', b', c', \EISdots{4}\xi, \eta)$ durch die Transformation übergehen \Pg{35:276}, und welche ich determinirende Verbindungen der Form $\boldsymbol{F}$ nenne. Ich habe gezeigt, daß für $n = 3$ eine determinirende Verbindung zweiten Grades existirt; \emph{Cayley's} fruchtbare Principien liefern eine Menge von determinirenden Verbindungen.

2. Dieselben Untersuchungen in Bezug auf homogene Functionen von mehr als 2 Variabeln.

3. Wenn $m = a + bi$ eine ungerade complexe ganze Zahl ist, und $x_1$, $x_2$ irgend zwei der $a^2 + b^2 - 1$ von Null verschiedenen Wurzeln der Gleichung
\[ m\int_0^x \frac{\partial x}{\sqrt{(1 - x^4)}} = 4\int_0^1 \frac{\partial y}{\sqrt{(1 - y^4)}} \]
bezeichnen, so läßt sich bekanntlich $x_1$ als rationale gebrochene Function von $x_2$ mit ganzen complexen Coëfficienten darstellen; es läßt sich aber auch, wie noch nicht bekannt zu sein scheint, $x_1$ als \emph{ganze} Function von $x_2$ darstellen, deren Coëfficienten, wenn sie auch nicht ganze Zahlen sind, doch nur Potenzen von 2 zu Nennern haben, d. h. es läßt sich immer ein ganzer Exponent $\mu$ finden, \emph{so daß $2^{\mu}\pdot x_1$ einer \textit{ganzen} Function von $x_2$ mit \textit{ganzen} complexen Coëfficienten gleich ist;} der Grad dieser ganzen Function kann immer $\leqq a^2 + b^2 - 2$ gemacht werden. Jede ganze Function mit ganzen complexen Coëfficienten der sämmtlichen $a^2 + b^2 - 1$ Wurzeln der obigen Gleichung läßt sich daher, wenn man sie zuvor mit einer geeigneten Potenz von 2 multiplicirt, als ganze Function einer einzigen dieser Wurzeln mit \emph{ganzen} complexen Coëfficienten darstellen; und zwar kann dies nur auf eine Art geschehen, wenn der Grad der letzteren ganzen Function $\leqq a^2 + b^2 - 2$ angenommen wird.

4. Wenn ein und dieselbe Function zweien verschiedenen Differentialgleichungen genügt: die einfachste Differentialgleichung für diese Function zu finden.

\par\Needspace{18\baselineskip}%
\Paper{E39}{17}{Note sur la représentation d'un nombre par la somme de cinq carrés.}{(Par Mr. G. \emph{Eisenstein}.)}{}{Journal für die reine und angewandte Mathematik 35 (1847), p.~368 (\emph{Mathematische Werke}, no.~32)}{Crelle 35 (1847)}{Note sur la représentation d'un nombre par la somme de cinq carrés.}%
\EIShyph{french}%
\leavevmode \Pg{35:368}Mr.~\emph{Dirichlet,} à la fin de son beau mémoire sur les formes quadratiques\footnote{Recherches sur diverses applications de l'Analyse inf. à la Théorie des Nombres.}, à remarqué que par la combinaison de deux théories, dont on doit l'une à lui-même, l'autre à Mr.~\emph{Gauß,} on peut trouver des expressions très-simples et très-remarquables du nombre des représentations d'un entier donné par la somme de \emph{trois} carrés. J'ai trouvé qu'il existe des formules absolument semblables pour le nombre des représentations d'un entier donné par la somme de \emph{cinq} carrés.

Nous rapporterons ici ces formules pour les cas les plus simples. Désignons par $\varphi(m)$ le nombre des solutions de l'équation $x^2 + y^2 + z^2 = m$, et par $\psi(m)$ le nombre des solutions de celle-ci: $x^2 + y^2 + z^2 + t^2 + u^2 = m$, $m$ étant un nombre entier quelconque donné, et les variables pouvant avoir toutes les valeurs entières depuis $-\infty$ jusqu'à $\infty$. Pour abréger, je suppose impair, et sans diviseur carré, l'entier $m$ à décomposer, c'est-à-dire: je suppose $m$ égal au produit d'un nombre quelconque de facteurs premiers impairs différents.

Celà posé, on trouve au moyen des recherches de Mr.~\emph{Dirichlet:}
\[
m \equiv 1 \;(\mathrm{mod.}\,4),\quad \varphi(m) = 24\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{4}(m-1)} \EISleg{\mu}{m};\quad m \equiv 3 \;(\mathrm{mod.}\,8),\quad \varphi(m) = 8\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} \EISleg{\mu}{m};
\]
où $\EISleg{\mu}{m}$ est le symbole généralisé de \emph{Legendre;} et il faut poser $\EISleg{\mu}{m} = 0$ pour toutes les valeurs de $\mu$ qui ne sont pas premières à $m$.

Mes propres recherches m'ont donné
\begin{align*}
m \equiv 1 \;(\mathrm{mod.}\,8),\quad \psi(m) &= -\ 80\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} \EISleg{\mu}{m}\mu,\quad (\text{excepté } m = 1);\\
m \equiv 3 \;(\mathrm{mod.}\,8),\quad \psi(m) &= -\ 80\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} (-1)^{\mu}\EISleg{\mu}{m}\mu\\
&= +320\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{4}(m-3)} \EISleg{\mu}{m}\mu + \tfrac{10}{3}m\varphi(m);\\
m \equiv 5 \;(\mathrm{mod.}\,8),\quad \psi(m) &= -112\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} \EISleg{\mu}{m}\mu;\\
m \equiv 7 \;(\mathrm{mod.}\,8),\quad \psi(m) &= +\ 80\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} (-1)^{\mu}\EISleg{\mu}{m}\mu = 320\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{4}(m-3)} \EISleg{\mu}{m}\mu.
\end{align*}

Soient encore $\alpha;\ \beta$ les entiers impairs au dessous de $m$ qui sont resp. $\equiv 1 \;(\mathrm{mod.}\,4)$, $\equiv 3 \;(\mathrm{mod.}\,4)$, on a
\[
\tfrac{1}{80}\psi(2m) = m\left\{\EISsum \EISleg{2}{\alpha}\EISleg{\alpha}{m} + (-1)^{\frac{1}{2}(m-1)}\EISsum \EISleg{2}{\beta}\EISleg{\beta}{m}\right\} - (-1)^{\frac{1}{2}(m-1)}\EISsum \EISleg{2}{\beta}\EISleg{\beta}{m}\beta.
\]

Oct. 1847.

\par\Needspace{18\baselineskip}%
\Paper{E40}{7}{Zur Theorie der quadratischen Zerfällung der Primzahlen $8n+3$, $7n+2$ und $7n+4$.}{(Von Herrn Dr. \emph{G. \textit{Eisenstein}}, Docent a. d. Universität zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 37 (1848), pp.~97--126 (\emph{Mathematische Werke}, no.~33)}{Crelle 37 (1848)}{Zur Theorie der quadratischen Zerfällung der Primzahlen 8n+3, 7n+2 und 7n+4.}%
\EIShyph{german}%
\leavevmode \Pg{37:97}Die erste Veranlassung zur Ausarbeitung und Publication der folgenden Abhandlung wurde mir durch eine Bemerkung meines verehrten Freundes Dr.~\emph{Stern} in Göttingen, welche Band 32 Seite 90 dieses Journals zu lesen ist. \emph{Stern} findet dort durch Induction, daß für die Zerfällung jeder Primzahl $8n+3$ in die quadratische Form $c^2+2d\Sic{254}$ der Werth von $c$ durch eine sehr einfache Congruenz nach der zu zerfällenden Primzahl als Modul bestimmt werden kann. Obwohl dieses noch unbewiesene Theorem zu einer schon bekannten Gattung gehört, so macht es doch den Anfang zu einer \emph{neuen Reihe} in dieser Gattung von Sätzen der höhern Arithmetik.

Das erste Beispiel einer directen Bestimmung der Elemente einer quadratischen Zerfällung gegebener Primzahlen vermittelst Congruenzen haben wir \emph{Gauß}\footnote{In der ersten Abtheilung seiner „Theoria residuorum biquadraticorum” am Schluß.} zu verdanken, der wohl überhaupt den Keim zu den meisten der neuen und fruchtbaren zahlentheoretischen Betrachtungen dieses Jahrhunderts gelegt hat; und die geringe Anzahl Derer, welche überhaupt den Werth von dergleichen Speculationen zu schätzen wissen, wurde mit Überraschung durch diese merkwürdige Entdeckung erfüllt. Das Studium der \emph{Gauß}ischen Abhandlungen regte mich selbst zu eigenen Untersuchungen über diesen und verwandte Gegenstände an, und die ersten Proben dieser meiner Untersuchungen erlaubte ich mir in meinen Beiträgen zur Kreistheilung und in meinen früheren Beweisen des quadratischen, cubischen und biquadratischen Reciprocitätsgesetzes dem mathematischen Publicum vorzulegen. Später erfuhr ich, daß die meisten Resultate meiner Forschungen schon vor langer Zeit von \emph{Jacobi} und einigen französischen Mathematikern, namentlich \emph{Cauchy}, gefunden worden waren. Um nun auf die Zerfällung der Primzahlen $p$ oder ihrer Potenzen in quadratische und höhere Formen näher einzugehen, so haben diese, insofern sie aus den Principien der Kreistheilung geschöpft werden, das Eigenthümliche \Pg{37:98}, daß die zu der Zerfällung gehörige Determinante (dies Wort in einer allgemeineren Bedeutung aufgefaßt) immer ein Theiler von $p-1$ sein muß. So ist z. B. bei der \emph{Gauß}ischen Zerfällung $c^2+d^2$ die Primzahl $p$ von der Form $4n+1$, bei den Zerfällungen in die Formen $c^2+2d^2$, $c^2+7d^2$, insofern sie durch die Kreistheilung gefunden werden, muß $p-1$ durch 8 resp. 7 theilbar, also $p$ von der Form $8n+1$ resp. $7n+1$ sein; so fand ich unter andern durch meine eigenen Untersuchungen, daß, allgemein für jede Primzahl $\lambda$ von der Form $4n+3$, die Zerfällung des Vierfachen einer gewissen Potenz jeder Primzahl $p=\lambda n+1$ in die Form $c^2+\lambda d^2$ durch die Congruenz $c\equiv(\beta n)!(\beta' n)!(\beta'' n)!\EISdots{3}\;(\mathrm{mod.}\,p)$ bestimmt werden kann, wo $\beta$, $\beta'$, $\beta''$, \EISdots{3} die quadratischen Nichtreste $(\mathrm{mod.}\,\lambda)$ $<\lambda$ sind, u. s. w.: Sätze, auf deren Neuheit ich, beiläufig gesagt, keinen Anspruch mache, da sie vermuthlich längst von Anderen entdeckt worden sind. Eine hierher gehörige Bemerkung sehr allgemeiner Art findet sich bei \emph{Jacobi,} „Über die Kreistheilung” im 30sten Bande dieses Journals Seite 171. --- Nun sind aber nicht bloß die Primzahlen, welche die Form $\lambda n+1$ haben, durch quadratische Formen mit der Determinante $-\lambda$ darstellbar, sondern überhaupt alle Primzahlen, welche zu $\lambda$ quadratische Reste, d. h. welche in den Linearformen der quadratischen Reste $(\mathrm{mod.}\,\lambda)$ enthalten sind, also die Hälfte aller Primzahlen; so sind z. B. nicht bloß die Primzahlen $7n+1$, sondern auch die Primzahlen $7n+2$ und $7n+4$ durch die quadratische Grundform $c^2+7d^2$, die einzige für die Determinante $-7$, darstellbar. Die quadratischen Zerfällungen derjenigen Primzahlen, welche nicht von der Form $\lambda n+1$ sind, können aber, wie es scheint, auf keine Weise aus den (bisher bekannten) Principien der Kreistheilung \emph{allein} geschöpft werden; eben so wenig kann man aus der Kreistheilung die Zerfällung einer Primzahl $8n+3$ in die Form $c^2+2d^2$ erhalten; ähnliches gilt in Bezug auf höhere Formen, welche die Kreistheilung liefert. Durch diese Bemerkungen motivirt sich meine obige Behauptung, daß durch den von \emph{Stern} auf dem Wege der Induction gefundenen Satz der Anfang zu einer ganz neuen Reihe von Sätzen dieser Art gegeben ist. Es war mir nun gelungen, allgemeinere Principien zu entdecken, welche zwar einige Ähnlichkeit mit denen der Kreistheilung haben, durch welche aber, wie es mir schien, auch der Zugang zu Theoremen der neuen Reihe, zu welcher z. B. das jetzt von \emph{Stern} aufgestellte gehört, gebahnt werden könnte. Durch die Bemerkung \emph{Jacobi's,} über welchen ich mich am Schlusse meiner letzten Abhandlung über Elliptische Functionen bei Gelegenheit neuer Beweise der Reciprocitätsgesetze ausgesprochen habe, wurde ich indessen dergestalt von den Untersuchungen \Pg{37:99}dieser Art abgeschreckt, daß ich dieselben bis auf die neueste Zeit habe liegen lassen; hierzu kam, daß ich nicht wußte, bis zu welchem Puncte Andere ihre Forschungen fortgesetzt hatten, denn in den mir zu Gebote stehenden Büchern und Zeitschriften konnte ich kein näheres Detail darüber finden und, ohnedies von sehr leidender Gesundheit, wollte ich nicht unnützerweise meine Zeit und meine geistigen Kräfte auf Untersuchungen verschwenden, von denen es sich nachher ausweisen konnte, daß dieselben das Eigenthum Anderer waren. Auf's Neue indessen angeregt durch die Bemerkung meines Freundes \emph{Stern}, und von mehreren Seiten versichert, daß diejenige neue Gattung von Sätzen und Betrachtungen, auf welche jene Bemerkung hindeutet, noch von Niemanden untersucht sei, wurde ich endlich veranlaßt, meine früheren Meditationen wieder aufzunehmen, und auf diese Weise entstand eine neue Reihe von Untersuchungen, welche ich mir jetzt die Ehre nehme, den Freunden der Zahlentheorie vorzulegen. Da jedoch durch Vorlesungen und anderweitige Beschäftigungen meine Zeit gegenwärtig sehr in Anspruch genommen ist, so sehe ich mich vor der Hand darauf beschränkt, in der nachfolgenden Abhandlung nur den Beweis des \emph{Stern}schen Satzes, so wie die Untersuchungen über die Darstellung der Primzahlen $7n+2$ und $7n+4$ durch die Form $c^2+7d^2$ nebst einigen hiermit genau zusammenhangenden Resultaten mitzutheilen, indem ich die ferneren Ergebnisse meiner Forschungen einer späteren Gelegenheit vorbehalte. Diejenigen, welche in Betrachtungen dieser Art bewandert sind, werden sogleich die ausgedehnte Anwendbarkeit der zu Grunde liegenden Principien erkennen.

Auf diejenigen Principien, welche die Theorie der Elliptischen Functionen zur Behandlung dieser Fragen an die Hand giebt, werde ich bei einer künftigen Gelegenheit aufmerksam machen.

\Closing{Berlin im Januar 1848.}

\EISrule

\par\Needspace{10\baselineskip}%
\Sec{Über Primzahlen $8n+3$.}{Über Primzahlen 8n+3.}

\Keep\Sec{§.~1.}{§ 1}

Es sei $q$ eine reelle positive Primzahl von der Form $8n+3$; dieselbe werde als Modul in der Theorie der aus vierten Wurzeln der Einheit zusammengesetzten complexen Zahlen betrachtet. Da $q$ nicht $\equiv 1 \;(\mathrm{mod.}\,4)$ ist, so kann $x^2+y^2$, wo $x$ und $y$ reelle ganze Zahlen sind, nur dann durch $q$ theilbar sein, wenn $x$ und $y$ beide Vielfache von $q$ sind. Läßt man in $x+yi$ \Pg{37:100}$x$ und $y$ beide alle Zahlen der Reihe 0, 1, 2, 3, \EISdots{4}\, $q-1$ durchlaufen, so werden die hieraus hervorgehenden $q^2$ complexen Zahlen sämmtlich unter einander incongruent sein; jede andere ganze complexe Zahl wird einer und nur einer von ihnen congruent sein, und dieselben werden ein vollständiges Restensystem $(\mathrm{mod.}\,q)$ constituiren. Offenbar ist $(x+yi)^q \equiv x^q + y^q i^q \equiv x - yi \;(\mathrm{mod.}\,q)$, und $(x+yi)^{q^2} \equiv (x-yi)^q \equiv x+yi$, mithin, wenn $x+yi$ nicht durch $q$ theilbar ist, $(x+yi)^{q^2-1} \equiv 1$. Da $q^2-1$ durch 8 theilbar ist, so setze man $q^2-1 = 8e$, nämlich $e = \frac{1}{8}(q^2-1) = \frac{1}{2}(q-1)\cdot\frac{1}{4}(q+1) = (4n+1)(2n+1)$, wenn $q = 8n+3$; $e$ ist ungerade, und zwar $e \equiv 1$, oder $\equiv 3 \;(\mathrm{mod.}\,4)$, je nachdem $n$ gerade oder ungerade ist. Man hat also $(x+yi)^{8e} \equiv 1$, wenn $x+yi$ nicht durch $q$ theilbar ist. Hiernach ist $(x+yi)^{2e}$ entweder $\equiv 1$, oder $\equiv i$, oder $\equiv -1$, oder $\equiv -i \;(\mathrm{mod.}\,q)$, und die $q^2-1$ Zahlen eines Restensystems $(\mathrm{mod.}\,q)$, mit Ausschluß der Null oder des durch $q$ theilbaren Gliedes, können demgemäß zunächst in vier Classen gebracht werden; jede dieser vier Classen theilt sich wiederum in zwei Hälften. Es sei $f$ eine der beiden Wurzeln der Congruenz $f^2 \equiv i \;(\mathrm{mod.}\,q)$, welche hier stets lösbar ist, weil $(1-i)^2 = -2i$; und da $-2$ zu $q$ quadratischer Rest ist, so findet man, wenn $-2 \equiv v^2 \;(\mathrm{mod.}\,q)$ gesetzt wird, $f$ aus der Congruenz ersten Grades $-vf \equiv 1-i \;(\mathrm{mod.}\,q)$ oder $2f \equiv v(1-i) \;(\mathrm{mod.}\,q)$, z. B. $f = -(1-i)v\pdot\frac{1}{2}(q-1)$. Da nun $(x+yi)^{2e}$ einer der vier Potenzen $f^2$, $f^4$, $f^6$ oder $f^8$ congruent ist, so muß die $e$te Potenz jeder nicht durch $q$ theilbaren Zahl einer der acht Potenzen $f$, $f^2$, $f^3$, $f^4$, $f^5$, $f^6$, $f^7$, $f^8$ congruent sein. Aus dem Princip dieser Classification ergiebt sich unmittelbar, daß jede der acht Classen gleichviele, nämlich $e$ incongruente Zahlen enthält, daß alle Zahlen einer Classe aus denen irgend einer andern durch Multiplication mit einer gewissen Potenz von $f$ hervorgehen, daß, wenn die $e$te Potenz irgend einer complexen Zahl $\equiv f^{\mu}$ ist, die $e$te Potenz ihrer conjugirten Zahl $\equiv f^{q\mu}$ sein wird, u. s. w. (vergl. \emph{Gauss} Theor. res. biq. II.).

Es sei $\omega$ eine primitive 8te Wurzel der Einheit, so daß $\omega^2 = i$, $\omega = \dfrac{1+i}{\sqrt{2}}$, und es werde für irgend eine nicht durch $q$ theilbare complexe ganze Zahl $k$ durch das Symbol $[k]$ die $\mu$te Potenz von $\omega$ bezeichnet, wenn $k^e \equiv f^{\mu} \;(\mathrm{mod.}\,q)$ ist, so daß also $[k] = 1$, wenn $k^{\frac{1}{8}(q^2-1)} \equiv 1$, $[k] = \omega$, wenn $k^{\frac{1}{8}(q^2-1)} \equiv f$, $[k] = i$, wenn $k^{\frac{1}{8}(q^2-1)} \equiv i \equiv f^2$, u. s. w. Für diese Symbole gelten die folgenden Relationen, welche unmittelbar aus der Definition folgen: $[k][l] = [kl]$, $[k]^{\nu} = [k^{\nu}]$, $[k] = [k']$, wenn $k \equiv k' \;(\mathrm{mod.}\,q)$, wie für \emph{Legendre}sche Symbole; $[k]^8 = 1$, $[k]^{\nu} = [k]^{\nu'}$, wenn $\nu \equiv \nu' \;(\mathrm{mod.}\,8)$; \Pg{37:101}ferner $[x - yi] = [x + yi]^q = [x + yi]^3$, $[x - yi]^q = [x + yi] = [x - yi]^3$ u. dergl. m.

Wenn $[k] = \omega^\mu$ und $\mu$ eine gerade Zahl ist, so hat man $\omega^\mu = i^{\frac{1}{2}\mu}$, folglich $[k] \equiv f^\mu \;(\mathrm{mod.}\,q) \equiv k^{\frac{1}{8}(q^2-1)}$; diese Congruenz hat aber keinen Sinn, wenigstens nicht in der Theorie der aus \emph{vierten} Wurzeln der Einheit zusammengesetzten complexen Zahlen, so oft $\mu$ ungerade ist, weil dann $[k]$ keiner Potenz von $i$ gleich ist, wie in dem Falle eines geraden Werthes von $\mu$; für einen ungeraden Werth von $\mu$ hat man aber $[k]^5 = \omega^{5\mu} = (-\omega)^\mu = (-1)^\mu \omega^\mu = -[k]$, also $[k]^5 + [k] = 0$, ferner $f^{5\mu} = (f^5)^\mu \equiv (-f)^\mu$, weil $f^2 \equiv i$, $f^4 \equiv -1$, folglich $f^{5\mu} \equiv (-1)^\mu f^\mu \equiv -f^\mu$, $f^{5\mu} + f^\mu \equiv 0$, mithin $[k]^5 + [k] \equiv f^{5\mu} + f^\mu \equiv k^{5e} + k^e \;(\mathrm{mod.}\,q)$; diese letztere Congruenz gilt für einen geraden und ungeraden Werth von $\mu$; denn für ein gerades $\mu$ ist schon einzeln $[k]^5 \equiv k^{5e}$, $[k] \equiv k^e$.

Eine \emph{reelle} Zahl fällt mit ihrer conjugirten zusammen; es ist daher, wenn $x$ reell ist, $[x]^3 = [x]$, also $[x]^2 = 1$, $[x] = \pm 1$ und zwar $[x] = \left(\frac{x}{q}\right)$; denn hier ist $[x] \equiv x^e \equiv x^{\frac{1}{2}(q-1)\pdot\frac{1}{4}(q+1)} \equiv \left(\frac{x}{q}\right)^{\frac{1}{4}(q+1)} = \left(\frac{x}{q}\right)^{2n+1} = \left(\frac{x}{q}\right)$. Endlich ist noch $[i] = [\omega\Sic{255}]^2 \equiv i^e = i^{(4n+1)(2n+1)} = i^{2n+1} = (-1)^n i$, $[-1] = -1$, $[ix] = (-1)^n i \cdot \left(\frac{x}{q}\right)$, $[-x] = -\left(\frac{x}{q}\right)$.

Bemerkenswerth für das Folgende ist noch, daß man, wenn in dem Symbole $[k]$ die Zahl $k$ einen laufenden Werth vorstellt, für welchen alle $q^2 - 1$ Glieder eines vollständigen Restensystems $(\mathrm{mod.}\,q)$ mit Ausschluß der Null gesetzt werden sollen, statt der Glieder irgend eines Restensystems die irgend eines andern substituiren kann, weil diese jenen, einzeln verglichen, congruent sind und $[k] = [k']$ ist, wenn $k \equiv k' \;(\mathrm{mod.}\,q)$. Der Kürze wegen soll der Inbegriff derjenigen $q^2 - 1$ Zahlen, welche verbleiben, wenn man aus einem vollständigen Restensysteme $(\mathrm{mod.}\,q)$ das durch den Modul theilbare Glied ausschließt, ein \emph{reducirtes} Restensystem genannt werden.

\Sec{§.~2.}{§ 2}

Den Ausgangspunct unserer Untersuchung macht die Betrachtung der Summen von der Form $\EISsum [k]^\nu [k']^{-\nu}$, mit der Bedingungscongruenz $k + k' \equiv 1 + \alpha i \;(\mathrm{mod.}\,q)$. Die Summation bezieht sich auf $k$ und $k'$. Es durchlaufen $k$ und $k'$, unabhängig von einander, alle Glieder eines reducirten Restensystems, mit der Beschränkung, daß der Bedingung $k + k' \equiv 1 + \alpha i \;(\mathrm{mod.}\,q)$ genügt \Pg{37:102}werden muß, in welcher $\alpha$ eine gegebene \emph{reelle} ganze Zahl bedeutet, die man offenbar um ein beliebiges reelles Vierfache\Sic{256} von $q$ vermehren kann, ohne den Werth der Summe zu ändern; $\nu$ bedeutet eine der vier ungeraden Zahlen 1, 3, 5 oder 7. Der Werth der in Rede stehenden Summe für ein gegebenes $\alpha$ werde durch $\boldsymbol{S}_\alpha$ bezeichnet.

Setzt man, für jeden stehenden Werth von $k'$, $k \equiv k'l$, so durchläuft $l$, so wie $k$, ein reducirtes Restensystem; das allgemeine Glied der Summe wird durch diese Substitution $[k'l]^\nu [k']^{-\nu} = [k']^\nu [l]^\nu [k']^{-\nu} = [l]^\nu$; die Bedingungscongruenz wird $k'(1+l) \equiv 1+\alpha i$; $k'(1+l)$, also auch $1+l$, kann hiernach nie $\equiv 0$ werden, mithin ist der Werth $l \equiv -1$ auszuschließen; für jeden andern Werth von $l$ kann $k'$ immer auf eine, und nur auf eine Art, der Bedingungscongruenz $k'(1+l) \equiv 1+\alpha i$ genügend bestimmt werden. Jedem Werthe von $l$ in der Summe $\EISsum[l]$ entspricht daher ein, und nur ein Werth von $k'$, mit alleiniger Ausnahme von $l \equiv -1$; der Werth von $\boldsymbol{S}_\alpha$ wird folglich einfach dadurch erhalten, daß man in $\EISsum[l]$ dem $l$ alle seine Werthe mit Ausschluß von $-1$ ertheilt und die Bedingungscongruenz gänzlich wegläßt; man hat folglich $\boldsymbol{S}_\alpha = \EISsum[l] - [-1]$. Nun ist offenbar $\EISsum[l] = 0$, wenn $l$ alle Glieder eines reducirten Restensystems durchläuft; ferner $[-1] = -1$: also finden wir $\boldsymbol{S}_\alpha = +1$ für jeden gegebenen Werth von $\alpha$.

Man setze jetzt statt $\alpha$ selbst alle Zahlen $0, 1, 2, 3, \EISdots{4}\, q-1$ und betrachte die Summe
\[ \boldsymbol{S}_0 + \boldsymbol{S}_1 + \boldsymbol{S}_2 + \boldsymbol{S}_3 + \EISdots{4} + \boldsymbol{S}_{q-1}, \]
deren Werth nach dem bis jetzt Bewiesenen $= 1+1+1+1+\EISdots{4}+1 = q$ ist. Diese Summe kann, wenn man $k = x+yi$, $k' = x'+y'i$ setzt, folgendermaßen dargestellt werden:
\[ \EISsum[x+yi]^\nu [x'+y'i]^{-\nu}, \]
mit der Bedingung $x+x' \equiv 1$. In der That: da die ursprüngliche Bedingungscongruenz für $\boldsymbol{S}_\alpha$, nämlich $x+yi+x'+y'i \equiv 1+\alpha i$, in die beiden folgenden zerfällt: $x+x' \equiv 1$ und $y+y' \equiv \alpha$, und da jetzt statt $\alpha$ alle untereinander incongruenten Zahlen gesetzt werden, so besagt die zweite Congruenz nur, daß $y+y'$ \emph{irgend} einer reellen Zahl congruent sein soll; diese Congruenz fällt also gänzlich weg, und es bleibt nur die erste $x+x' \equiv 1$ stehen. Es sei $\EISsum_{\{x+x' \equiv 1\}}[x+yi]^\nu [x'+y'i]^{-\nu} = \boldsymbol{T}$, so ist also $\boldsymbol{T} = q$.

\leavevmode \Pg{37:103}In $\boldsymbol{T}$ können $x$ und $x'$ nicht gleichzeitig beide $\equiv 0$ sein, weil diese Annahme der Bedingungscongruenz widerspricht; für $x \equiv 0$ ist $x' \equiv 1$, für $x \equiv 1$, $x' \equiv 0$; der diesen beiden Combinationen 0, 1 und 1, 0 entsprechende Theil von $\boldsymbol{T}$ ist $= \EISsum[yi]^{\nu} \times \EISsum[1 + y'i]^{-\nu} + \EISsum[1 + yi]^{\nu} \times \EISsum[y'i]^{-\nu}$, und verschwindet, weil $\nu$ ungerade, also $\EISsum[y]^{\nu} = \EISsum[y']^{\nu} = \EISleg{1}{q} + \EISleg{2}{q} + \EISdots{3} + \EISleg{q-1}{q} = 0$ ist; übrigens sieht man, daß für $x \equiv 0$ nicht $y \equiv 0$ und für $x' \equiv 0$ nicht $y' \equiv 0$ sein darf, weil von Anfang an weder $k$ noch $k' \equiv 0$ sein sollte. Da der eben betrachtete Theil von $\boldsymbol{T}$ verschwindet, so kann man, ohne den Werth von $\boldsymbol{T}$ zu ändern, annehmen, daß weder $x$ noch $x'$ durch $q$ theilbar sein darf. Unter dieser Voraussetzung ist es erlaubt, für jede stehende Combination $x$, $x'$ die Substitution $y \equiv xz$, $y' \equiv x'z'$ zu machen, weil dann jedesmal $z$ und $z'$, ebenso wie $y$ und $y'$, die sämmtlichen Zahlen $0, 1, 2, \EISdots{3}\, q - 1$ oder ihnen congruente reelle Zahlen $(\mathrm{mod.}\,q)$ durchlaufen; das allgemeine Glied wird hierdurch
\begin{align*}
[x + xzi]^{\nu}[x' + x'z'i]^{-\nu} &= [x]^{\nu}[x']^{-\nu}[1 + zi]^{\nu}[1 + z'i]^{-\nu} \\
&= \EISleg{x}{q}\EISleg{x'}{q}[1 + zi]\;[1 + z'i]^{-\nu}\Sic{257}.
\end{align*}
Betrachtet man die vier Factoren auf der rechten Seite, so sieht man, daß $x$ und $x'$ nur in den beiden ersten vorkommen; der dritte enthält nur $z$, der vierte nur $z'$; und da in der Bedingungscongruenz überhaupt nur $x$ und $x'$, aber nicht $z$ und $z'$ vorkommen, so zerfällt jetzt $\boldsymbol{T}$ in das Product dreier Summen. Die erste dieser Summen ist $\EISsum\EISleg{x}{q}\EISleg{x'}{q}$, mit der Bedingung $x + x' \equiv 1\;(\mathrm{mod.}\,q)$, wo $x$ und $x'$ sich von 1 bis $q - 1$ erstrecken; die beiden andern sind $\EISsum[1 + zi]^{\pm\nu}$, wo $z$ die Werthe $0, 1, 2, \EISdots{3}\, q - 1$ durchläuft, sonst aber weiter keine Bedingung Statt findet.

Um die erste dieser drei Summen zu bestimmen, kann man für jeden stehenden Werth von $x'$ (was erlaubt ist) $xx'$ an die Stelle von $x$ setzen; man erhält so $\EISsum\EISleg{xx'}{q}\EISleg{x'}{q} = \EISsum\EISleg{x}{q}\EISleg{x'}{q}^{2} = \EISsum\EISleg{x}{q}$, mit der Bedingung $xx' + x' \equiv 1$, also $x'(x + 1) \equiv 1$; dieser Bedingung nach muß der Werth $x \equiv -1$, der $x + 1 \equiv 0$ macht, ausgeschlossen werden; für jeden andern Werth von $x$ kann aber die Congruenz erfüllt werden, und zwar nur auf eine Weise kann $x'$ zu einem gegebenen $x$ bestimmt werden; man erhält daher $\EISsum\EISleg{x}{q}$, wo der Werth $x = -1$ auszuschließen ist, d. h.
\Pg{37:104}%
\[ \EISleg{1}{q}+\EISleg{2}{q}+\EISdots{3}+\EISleg{q-1}{q}-\EISleg{-1}{q} = -\EISleg{-1}{q} = +1, \]
weil $\EISleg{-1}{q} = -1$. Der Werth der ersten Summe ist also $= +1$, und somit das Product der beiden anderen $= \boldsymbol{T} = q$. Als Resultat dieser Betrachtungen ergiebt sich daher:
\[ \EISsum[1+zi]^{\nu}\cdot\EISsum[1+zi]^{-\nu} = q, \tag*{(1.)} \]
wo $\nu$ irgend eine ungerade Zahl bedeutet und in den beiden Summen, deren Product $= q$ ist, $z$ die $q$ Werthe $0$, $1$, $2$, \EISdots{3} $q-1$ durchläuft.

\Sec{§.~3.}{§ 3}

Die Reihe
\[ \EISsum[1+zi]^{\nu} = [1]^{\nu}+[1+i]^{\nu}+[1+2i]^{\nu}+[1+3i]^{\nu}+\EISdots{3}+[1+(q-1)i]^{\nu} \]
ist eine Summe von $q$ Potenzen von $\omega$, also einer aus achten Wurzeln der Einheit zusammengesetzten complexen ganzen Zahl gleich. Um die Bedeutung derselben verständlicher zu machen, bezeichne $\sigma_0$ die Anzahl der Werthe von $z$, für welche $[1+zi] = 1$, $\sigma_1$ die Anzahl derer, für welche $[1+zi] = \omega$, $\sigma_2$ die Anzahl derer, für welche $[1+zi] = \omega^2 = i$ ist, u. s. w. bis $\sigma_7$, welches die Anzahl der Werthe von $z$ bezeichnet, die $[1+zi] = \omega^7 = -i\omega$ machen. Setzt man ferner für einen beliebigen Werth von $u$ die ganze Function
\[ \sigma_0+\sigma_1 u+\sigma_2 u^2+\EISdots{3}+\sigma_7 u^7 = \varphi(u), \]
so ist dann $\EISsum[1+zi] = \varphi(\omega)$, $\EISsum[1+zi]^3 = \varphi(\omega^3)$, $\EISsum[1+zi]^5 = \varphi(\omega^5)$, $\EISsum[1+zi]^7 = \varphi(\omega^7)$ und die Gleichung (1.) enthält die beiden Formeln
\[ \varphi(\omega)\varphi(\omega^7) = q, \qquad \varphi(\omega^3)\varphi(\omega^5) = q. \]

Zwischen den acht reellen ganzen Zahlen $\sigma_0$, $\sigma_1$, \EISdots{3} $\sigma_7$ finden merkwürdige Relationen Statt. Zuerst ist $\varphi(\omega) = \varphi(\omega^3)$, $\varphi(\omega^5) = \varphi(\omega^7)$, und allgemein $\varphi(\omega^{\nu}) = \varphi(\omega^{3\nu})$. Denn für jeden Werth von $z$ ist $[1+zi]^3 = [1+zi]^q = [1-zi]$, also $\EISsum[1+zi]^{3\nu} = \EISsum[1-zi]^{\nu}$, und da $-z$ eben sowohl wie $z$ ein reelles vollständiges Restensystem $(\mathrm{mod.}\,q)$ durchläuft, so ist letztere Summe wieder $= \EISsum[1+zi]^{\nu}$, demnach ist $\EISsum[1+zi]^{3\nu} = \EISsum[1+zi]^{\nu}$, $\varphi(\omega^{3\nu}) = \varphi(\omega^{\nu})$ für jeden geraden oder ungeraden Werth von $\nu$. Setzt man $\sigma_0-\sigma_4 = \boldsymbol{A}$, $\sigma_1-\sigma_5 = \boldsymbol{B}$, $\sigma_2-\sigma_6 = \boldsymbol{C}$, $\sigma_3-\sigma_7 = \boldsymbol{D}$, so ist, wie man unmittelbar aus der Form von $\varphi(u)$ sieht:
\begin{align*}
\varphi(\omega) &= \boldsymbol{A}+\boldsymbol{C}i+\omega(\boldsymbol{B}+\boldsymbol{D}i),\\
\varphi(\omega^3) &= \boldsymbol{A}-\boldsymbol{C}i+\omega(\boldsymbol{D}+\boldsymbol{B}i),\\
\varphi(\omega^5) &= \boldsymbol{A}+\boldsymbol{C}i-\omega(\boldsymbol{B}+\boldsymbol{D}i),\\
\varphi(\omega^7) &= \boldsymbol{A}-\boldsymbol{C}i-\omega(\boldsymbol{D}+\boldsymbol{B}i),
\end{align*}
\Pg{37:105}und da $\varphi(\omega) = \varphi(\omega^3)$, $\varphi(\omega^5) = \varphi(\omega^7)$, so muß $\boldsymbol{A} + \boldsymbol{C}i = \boldsymbol{A} - \boldsymbol{C}i$, $\boldsymbol{B} + \boldsymbol{D}i = \boldsymbol{D} + \boldsymbol{B}i$, also $\boldsymbol{C} = 0$ und $\boldsymbol{B} = \boldsymbol{D}$ sein; demnach nehmen jene vier complexen Zahlen die einfachere Form
\begin{align*}
\varphi(\omega) &= \varphi(\omega^3) &&= \boldsymbol{A} + \omega(1+i)\boldsymbol{B},\\
\varphi(\omega^5) &= \varphi(\omega^7) &&= \boldsymbol{A} - \omega(1+i)\boldsymbol{B}
\end{align*}
an. Nun ist $\omega = \frac{1+i}{\sqrt{2}}$, $\omega(1+i) = \frac{2i}{\sqrt{2}} = i\sqrt{2} = \sqrt{-2}$, also
\[ \varphi(\omega) = \varphi(\omega^3) = \boldsymbol{A} + \boldsymbol{B}\sqrt{-2}, \qquad \varphi(\omega^5) = \varphi(\omega^7) = \boldsymbol{A} - \boldsymbol{B}\sqrt{-2}, \]
und die Gleichung (1.) geht in
\[ q = (\boldsymbol{A} + \boldsymbol{B}\sqrt{-2})(\boldsymbol{A} - \boldsymbol{B}\sqrt{-2}) = \boldsymbol{A}^2 + 2\boldsymbol{B}^2 \tag*{(2.)} \]
über, wodurch \emph{a priori} die Zerfällbarkeit von $q$ in die quadratische Grundform mit der Determinante $-2$ erwiesen ist.

Die Relationen $\boldsymbol{C} = 0$ und $\boldsymbol{B} = \boldsymbol{D}$ geben $\sigma_2 = \sigma_6$ ($\alpha$.) und $\sigma_1 + \sigma_7 = \sigma_3 + \sigma_5$ ($\beta$.). Zu ferneren Relationen führt die Betrachtung von $\varphi(\pm i)$, $\varphi(-1)$ und $\varphi(1)$. Die Summe $\EISsum[k]^\nu = \EISsum[x + yi]^\nu$, welche sich über alle Glieder $k$ eines complexen reducirten Restensystems (mod. $q$) erstreckt, in welcher also $x$ und $y$ unabhängig von einander alle Zahlen der Reihe $0, 1, 2, \EISdots{3}\, q - 1$ mit Ausschluß der Combination 0, 0 durchlaufen, verschwindet offenbar für jeden nicht durch 8 theilbaren Werth von $\nu$; wenn $\nu$ durch 8 theilbar ist, so ist die Summe $= q^2 - 1$. Derjenige Theil jener Summe, welcher dem speciellen Werthe $x = 0$ entspricht, ist $\EISsum[yi]^\nu = [i]^\nu \EISsum\EISleg{y}{q}^\nu$, wo $y$ sich von 1 bis $q - 1$ erstreckt; derselbe verschwindet, wenn $\nu$ ungerade ist, wird aber $= [i]^\nu(q-1) = (-1)^{\frac{1}{2}\nu}(q-1)$ für ein gerades $\nu$. Für jeden andern von 0 verschiedenen stehenden Werth von $x$ setze man $y \equiv xz \;(\mathrm{mod.}\,q)$; dann durchläuft $z$ mit $y$ die Werthe $0, 1, 2, \EISdots{4}\, q - 1$ und der übrige Theil der Summe wird $\EISsum[x + xzi]^\nu = \EISsum[x]^\nu \cdot \EISsum[1 + zi]^\nu$, aber $\EISsum[x]^\nu = \EISsum\EISleg{x}{q}^\nu = q - 1$, wenn $\nu$ gerade ist; für einen geraden, aber nicht durch 8 theilbaren Werth von $\nu$ erhält man daher $0 = (-1)^{\frac{1}{2}\nu}(q-1) + (q-1)\EISsum[1 + zi]^\nu$, also $\EISsum[1 + zi]^\nu = -(-1)^{\frac{1}{2}\nu}$, d. h. $\EISsum[1 + zi]^{\pm 2} = +1$, $\EISsum[1 + zi]^4 = -1$, $\varphi(\pm i) = 1$, $\varphi(-1) = -1$. $\varphi(\pm i)$ ist $= (\sigma_0 - \sigma_2 + \sigma_4 - \sigma_6) \pm i(\sigma_1 - \sigma_3 + \sigma_5 - \sigma_7)$ und daher $\sigma_0 - \sigma_2 + \sigma_4 - \sigma_6 = 1$ ($\gamma$.), $\sigma_1 - \sigma_3 + \sigma_5 - \sigma_7 = 0$ ($\delta$.); $\varphi(-1)$ ist gleich der Summe aller $\sigma$ mit geradem Index, weniger der Summe aller $\sigma$ mit ungeradem Index; diese Differenz ist also $= -1$ ($\varepsilon$.). Endlich ist die Summe aller acht $\sigma$ oder $\varphi(1)$ der Anzahl aller $z$ gleich, also $= q$ ($\zeta$.). Aus den \Pg{37:106}sechs Gleichungen, welche hiernach zwischen den acht Anzahlen $\sigma$ Statt finden, können sechs derselben theils vollständig bestimmt, theils durch die beiden andern ausgedrückt werden; wir wählen $\sigma_0$ und $\sigma_1$, um durch diese die übrigen sechs auszudrücken. Da $\sigma_1 + \sigma_7 = \sigma_3 + \sigma_5$ $(\beta.)$ und $\sigma_1 - \sigma_7 = \sigma_3 - \sigma_5$ $(\delta.)$ ist, so folgt durch Addition und Subtraction $\sigma_1 = \sigma_3$, $\sigma_7 = \sigma_5$. Setzt man nun in den übrigen Gleichungen $\sigma_1$ für $\sigma_3$, $\sigma_5$ für $\sigma_7$ und $\sigma_2$ für $\sigma_6$ $(\alpha.)$, so erhält man
\begin{gather*}
\sigma_0 - 2\sigma_2 + \sigma_4 = 1\;\;(\gamma.), \qquad \sigma_0 + 2\sigma_2 + \sigma_4 - 2(\sigma_1 + \sigma_5) = -1\;\;(\varepsilon.), \\
\sigma_0 + 2\sigma_2 + \sigma_4 + 2(\sigma_1 + \sigma_5) = q\;\;(\zeta.).
\end{gather*}
Die beiden letzten Gleichungen geben, addirt und subtrahirt, $\sigma_0 + 2\sigma_2 + \sigma_4 = \frac{1}{2}(q - 1) = 4n + 1$, $\sigma_1 + \sigma_5 = \frac{1}{4}(q + 1) = 2n + 1$, von denen die erste mit $(\gamma.)$ verbunden $\sigma_0 + \sigma_4 = 2n + 1$, $\sigma_2 = n$ liefert. Man hat demnach im Ganzen das folgende System von Relationen: $\sigma_0 + \sigma_4 = \sigma_1 + \sigma_5 = \sigma_3 + \sigma_7 = 2n + 1 = \frac{1}{4}(q + 1)$, $\sigma_2 = \sigma_6 = n = \frac{1}{8}(q - 3)$, $\sigma_1 = \sigma_3$, $\sigma_5 = \sigma_7$, $\boldsymbol{A} = \sigma_0 - \sigma_4 = 2\sigma_0 - \frac{1}{4}(q + 1)$, $\boldsymbol{B} = \sigma_1 - \sigma_5 = 2\sigma_1 - \frac{1}{4}(q + 1)$ (3.).

\Sec{§.~4.}{§ 4}

Von besonderer Wichtigkeit ist die Darstellung des Werths von $\boldsymbol{A}$ durch $\sigma_0$ allein, in der Form $\boldsymbol{A} = 2\sigma_0 - \frac{1}{4}(q + 1) = 2\sigma_0 - (2n + 1)$; denn man kann aus derselben den Rest beurtheilen, welchen $\boldsymbol{A}$ durch 4 dividirt läßt, wodurch $\boldsymbol{A}$ in der Zerfällung $q = \boldsymbol{A}^2 + 2\boldsymbol{B}^2$ seinem Zeichen nach bestimmt wird. Es läßt sich nämlich leicht zeigen, daß $\sigma_0$ immer eine ungerade Zahl ist. In der That bezeichnet $\sigma_0$ die Anzahl der incongruenten reellen Werthe von $z$, welche $(1 + zi)^e \equiv 1 \;(\mathrm{mod.}\,q)$ machen. Da nun $1 - zi \equiv (1 + zi)^q$, also auch $(1 + zi)^{qe} \equiv (1 - zi)^e \equiv 1$ ist, so wird stets $1 - zi$ mit $1 + zi$ dieselbe Eigenschaft haben; unter den Werthen von $z$, deren Anzahl $\sigma_0$ ist, befindet sich demnach immer gleichzeitig $+z$ und $-z$, und da auch 0 unter ihnen vorkommt, $z \equiv 0$ aber der einzige Werth von $z$ ist, der $+z \equiv -z$ macht, so steht 0 einzeln und alle übrigen Werthe von $z$ sind paarweise vorhanden; daher ist die Anzahl aller, nämlich $\sigma_0$, ungerade. Hieraus folgt $2\sigma_0 \equiv 2 \;(\mathrm{mod.}\,4)$, $2\sigma_0 - (2n + 1) \equiv 1 - 2n \equiv 2n + 1 \;(\mathrm{mod.}\,4)$, also
\[
\boldsymbol{A} \equiv 2n + 1 \equiv \frac{1}{4}(q + 1) \;(\mathrm{mod.}\,4); \tag*{(4.)}
\]
d. h. für die Primzahlen $q \equiv 3 \;(\mathrm{mod.}\,16)$ ist $\boldsymbol{A}$ positiv oder negativ, je nachdem es, abgesehen vom Zeichen, $\equiv 1$ oder $\equiv 3$ $(\mathrm{mod.}\,4.)$ ist, während für die Primzahlen $q \equiv 11 \;(\mathrm{mod.}\,16)$ das Umgekehrte gilt. Was das Vorzeichen von $\boldsymbol{B}$ betrifft, so hangt es von der Wahl der Wurzel $f$ der Congruenz $f^2 \equiv i \;(\mathrm{mod}\,q)$ (§.~1.) ab; wie man es leicht aus der Gleichung $\boldsymbol{B} = \sigma_1 - \sigma_5$ \Pg{37:107}sieht. Die eben angewendete Methode zeigt, daß $\boldsymbol{B}$ mit $f$ zugleich sein Zeichen wechselt; der nähere Zusammenhang zwischen diesen beiden, einander wechselweise bestimmenden Elementen wird, wie wir später sehen werden, durch die Congruenz $\boldsymbol{A}+(1+i)f\pdot\boldsymbol{B}\equiv 0\;(\mathrm{mod.}\,q)$ oder besser noch durch die nur reelle Glieder enthaltende Congruenz $\boldsymbol{A}+\boldsymbol{B}v\equiv 0\;(\mathrm{mod.}\,q)$ angegeben, wo, wie in §.~1., $v^2\equiv -2\;(\mathrm{mod.}\,q)$ und $(1+i)f\equiv v$ ist.

Es mögen hier gewisse Folgerungen aus dem Vorhergehenden, welche die bis jetzt entwickelten Resultate aus einigen neuen Gesichtspuncten darstellen, ihren Platz finden. Die Zahlen, deren Anzahl $\sigma_0$ ist, genügen der doppelten Bedingung, daß sie, erstlich, die Congruenz $k^e\equiv 1\;(\mathrm{mod.}\,q)$ erfüllen, und zweitens, daß ihr reeller Theil $\equiv 1\;(\mathrm{mod.}\,q)$ ist. Die zweite Bedingung läßt sich ebenfalls durch eine Congruenz ausdrücken; denn setzt man $1+zi=k$, so wird $k^q\equiv 1-zi$, $k^q+k\equiv 2$, also $k^q+k-2\equiv 0$; dieser letzteren Congruenz genügen die sämmtlichen $q$ Zahlen von der Form $1+zi$, wo $z$ alle Werthe $0, 1, 2, \EISdots{3}\, q-1$ haben kann; diese Congruenz hat also so viele Wurzeln, als ihr Grad beträgt; Dasselbe gilt von der ersten Congruenz $k^e-1\equiv 0$. Die $\sigma_0$ Zahlen, um welche es sich hier handelt, genügen beiden Congruenzen zugleich: sie sind also die Wurzeln des größten gemeinschaftlichen Theilers dieser beiden Congruenzen. Der Grad dieses größten gemeinschaftlichen Theilers ist mithin $=\sigma_0$. Wenn man daher, wie in der Algebra, den größten gemeinschaftlichen Theiler der beiden Functionen $k^e-1$ und $k^q+k-2$ sucht, nur mit dem Unterschiede, daß alle Vielfachen von $q$ weggelassen werden müssen, so kommt man auf eine Function, deren Grad den Werth von $\sigma_0$ ergiebt; und dadurch ist dann zugleich der Werth von $\boldsymbol{A}$ in der Zerfällung $q=\boldsymbol{A}^2+2\boldsymbol{B}^2$ nach der Formel $\boldsymbol{A}=2\sigma_0-\frac{1}{4}(q+1)$ bekannt. Ich habe gefunden, daß der Grad des größten gemeinschaftlichen Theilers derselben beiden obigen Congruenzen für die Primzahlen $q$ von der Form $8n+5$ auf ganz ähnliche Weise die Zerfällung in die Summe zweier Quadrate bestimmt.

Man sieht leicht, daß alle Zahlen $x+yi$, deren $e$te Potenz $\equiv 1\;(\mathrm{mod.}\,q)$ ist, die achten Potenzreste $(\mathrm{mod.}\,q)$ sind, und daß unter dieser Voraussetzung $x+yi\equiv(\xi+\eta i)^8$ gesetzt werden kann; ferner ist evident, daß $\sqrt[8]{(x+yi)}$ $(\mathrm{mod.}\,q)$ acht verschiedene Werthe hat, welche aus einem derselben durch Multiplication mit Potenzen von $f$ hervorgehen. Betrachten wir nur diejenigen achten Potenzreste, welche von der Form $1+zi$ sind, so haben wir die Bedingung hinzuzufügen, daß der reelle Theil von $(\xi+\eta i)^8$ der Einheit congruent \Pg{37:108}sein muß: es muß also der Congruenz
\[ \xi^8 - 28\xi^6\eta^2 + 70\xi^4\eta^4 - 28\xi^2\eta^6 + \eta^8 \equiv 1 \;(\mathrm{mod.}\,q) \]
genügt werden, und $\sigma_0$ drückt daher den achten Theil der zusammengehörigen reellen Lösungen $\xi$, $\eta$ dieser Congruenz mit zwei Variabeln aus. Die Lösung diezer\Sic{258} Congruenz läßt sich sehr leicht auf die Frage zurückführen, für wie viele reelle und incongruente Werthe von $x$ der Ausdruck $x^8 - 28x^6 + 70x^4 - 28x^2 + 1$ einem quadratischen Reste (mod. $q$) und für wie viele er einem nichtquadratischen Reste congruent wird, aber ich kann nicht länger bei diesen beiläufigen Bemerkungen verweilen, sondern kehre zu dem Hauptgegenstande der Untersuchung zurück.

\Sec{§.~5.}{§ 5}

In die Function $\varphi(u) = \sigma_0 + \sigma_1 u + \sigma_2 u^2 + \EISdots{4} + \sigma_7 u^7$ sollen statt $u$ die Potenzen von $f$ gesetzt und es soll der Rest untersucht werden, welchen $\varphi(f^\nu)$ nach (mod. $q$) giebt. Für gerade Werthe von $\nu$ ist $\varphi(f^\nu) \equiv \varphi(\omega^\nu)$ und $\varphi(\omega^\nu)$ ist für diesen Fall oben vollständig bestimmt worden, nämlich $\varphi(i) = \varphi(-i) = 1$, $\varphi(-1) = -1$, $\varphi(1) = q \equiv 0$. Es bleiben also nur die ungeraden Werthe von $\nu$; für diese ist zunächst $\varphi(f) \equiv \varphi(f^3)$ und $\varphi(f^5) \equiv \varphi(f^7)$, und zwar aus denselben Gründen, welche oben $\varphi(\omega) = \varphi(\omega^3)$, $\varphi(\omega^5) = \varphi(\omega^7)$ gaben.

Im Allgemeinen ist $\varphi(f^\nu) \equiv \EISsum(1+zi)^{\nu e} \;(\mathrm{mod.}\,q)$ für jeden Werth von $\nu$; denn für die $\sigma_0$ Werthe von $z$, welche $[1+zi] = 1$ machen, ist $(1+zi)^{\nu e} \equiv 1$, für die $\sigma_1$ Werthe von $z$, welche $[1+zi] = \omega$ machen, ist $(1+zi)^{\nu e} \equiv f^\nu$, u. s. w., endlich für diejenigen $\sigma_7$ Werthe von $z$, welche $[1+zi] = \omega^7$ machen, ist $[1+zi]^{\nu e}\Sic{259} \equiv f^{7\nu}$; wie unmittelbar aus der in §.~1. gegebenen Definition der Symbole [ ] hervorgeht. Es handelt sich demnach um die Bestimmung der Summen $\EISsum(1+zi)^{\nu e} \;(\mathrm{mod.}\,q)$.

Entwickelt man die Potenz $(1+zi)^{\nu e}$ nach dem binomischen Satze, so kommen, da $e > q$ ist, \emph{sehr viele} Potenzen von $z$ vor, deren Exponent durch $q-1$ theilbar ist, und dieser Umstand macht die Behandlung der hier in Rede stehenden Summen weit schwieriger, als die derjenigen analogen Summen, welche schon von \emph{Gauß} in der ersten Abtheilung seiner Theorie der biquadratischen Reste betrachtet wurden. Es kommt ja bekanntlich bei der Untersuchung des Restes einer Summe von der Form $\EISsum \boldsymbol{F}(z)$, wo $z$ die Werthe $0, 1, 2, \EISdots{4}\, q-1$ durchläuft und $\boldsymbol{F}(z)$ irgend eine ganze Function von $z$ bedeutet, immer nur auf die Betrachtung derjenigen Glieder in $\boldsymbol{F}(z)$ an, deren Exponenten durch $q-1$ theilbar sind, indem $\EISsum z^\mu \equiv 0$, wenn $\mu$ nicht durch $q-1$ theilbar ist, \Pg{37:109}auch wenn $\mu = 0$ ist, dagegen $\EISsum z^{\mu} \equiv q - 1 \equiv -1\;(\mathrm{mod.}\,q)$, wenn $\mu$ ein von Null verschiedenes Vielfache von $q - 1$ ist.

Nimmt man (was erlaubt ist) $\nu < 8$ an, und setzt $\nu e = \alpha + \beta q$, wo $\alpha$ und $\beta$ beide nicht negativ und $< q$ sein sollen, so ist
\[ (1+zi)^{\nu e} = (1+zi)^{\alpha}(1+zi)^{q\beta} \equiv (1+zi)^{\alpha}(1-zi)^{\beta}; \]
demnach ist $\EISsum(1+zi)^{\nu e} \equiv \EISsum(1+zi)^{\alpha}(1-zi)^{\beta}$. Das allgemeine Glied ist jetzt in Bezug auf $z$ vom Grade $\alpha + \beta$, und da $\alpha + \beta < 2(q-1)$ ist, so kann in demselben höchstens \emph{eine} Potenz von $z$ vorkommen, deren Exponent durch $q - 1$ theilbar ist, nämlich $z^{q-1}$ selbst. Ist demnach $\alpha + \beta$ noch $< q - 1$, so enthält die Entwickelung des allgemeinen Gliedes nur Potenzen von $z$, deren Exponenten $< q - 1$ sind, und die ganze Summe ist in diesem Falle $\equiv 0\;(\mathrm{mod.}\,q)$, also auch $\varphi(f^{\nu}) \equiv 0\;(\mathrm{mod.}\,q)$; im entgegengesetzten Falle, wenn $\alpha + \beta > q - 1$, ist sie $\equiv$ dem entgegengesetzten Werthe des Coëfficienten von $z^{q-1}$ in $(1+zi)^{\alpha}(1-zi)^{\beta}$. Die Werthe von $\alpha$ und $\beta$ für $\nu = 1, 3, 5, 7$ sind in der folgenden Tabelle berechnet:
\begin{align*}
\nu = 1, \quad \tfrac{1}{8}(q^2-1) = {} & \phantom{3}e = 3n+1+nq, && \alpha = 3n+1, && \beta = n;\\
\nu = 3, \quad \tfrac{3}{8}(q^2-1) = {} & 3e = n+(3n+1)q, && \alpha = n, && \beta = 3n+1;\\
\nu = 5, \quad \tfrac{5}{8}(q^2-1) = {} & 5e = 7n+2+(5n+1)q, && \alpha = 7n+2, && \beta = 5n+1;\\
\nu = 7, \quad \tfrac{7}{8}(q^2-1) = {} & 7e = 5n+1+(7n+2)q, && \alpha = 5n+1, && \beta = 7n+2;
\end{align*}
wo, wie immer, $q = 8n+3$ gesetzt wird. Hieraus sieht man, daß für $\nu = 1$ und $\nu = 3$, $\alpha + \beta = 4n+1 < q - 1$, also $\varphi(f)$ und $\varphi(f^3) \equiv 0\;(\mathrm{mod.}\,q)$ sind; dagegen für $\nu = 5$ und $\nu = 7$ ist $\alpha + \beta = 12n+3$, also $> q - 1$, mithin $\varphi(f^5) \equiv \varphi(f^7) \equiv \EISsum(1+zi)^{7n+2}(1-zi)^{5n+1} \equiv \EISsum(1+zi)^{5n+1}(1-zi)^{7n+2} \equiv$ dem entgegengesetzten Werthe des Coëfficienten von $z^{q-1}$ in dem allgemeinen Gliede dieser beiden Summen. Es sei der letztere $= \varDelta$ und man setze
\begin{align*}
(1+zi)^{7n+2} &= 1 + \boldsymbol{K}_1 z + \boldsymbol{K}_2 z^2 + \EISdots{4} + \boldsymbol{K}_{7n+2} z^{7n+2},\\
(1-zi)^{5n+1} &= 1 + \boldsymbol{L}_1 z + \boldsymbol{L}_2 z^2 + \EISdots{4} + \boldsymbol{L}_{5n+1} z^{5n+1};
\end{align*}
dann wird, wegen $q - 1 = 8n+2 = (5n+1)+(3n+1) = (7n+2)+n$, der gesuchte Coëfficient $\varDelta = \boldsymbol{K}_{3n+1}\boldsymbol{L}_{5n+1} + \boldsymbol{K}_{3n+2}\boldsymbol{L}_{5n} + \boldsymbol{K}_{3n+3}\boldsymbol{L}_{5n-1} + \EISdots{4} + \boldsymbol{K}_{7n+2}\boldsymbol{L}_{n}$. Nun ist allgemein $\boldsymbol{K}_{\mu} = i^{\mu}\frac{(7n+2)!}{\mu!(7n+2-\mu)!}$ und $\boldsymbol{L}_{\mu} = (-i)^{\mu}\frac{(5n+1)!}{\mu!(5n+1-\mu)!}$, wo immer $x!$ das Product der natürlichen Zahlen $1\pdot 2\pdot 3\EISdots{4}x$ bedeutet; folglich besteht $\varDelta$ aus einer Summe von Termen von der Form
\[ i^{\mu}(-i)^{\mu'}\frac{(7n+2)!(5n+1)!}{\mu!(7n+2-\mu)!\mu'!(5n+1-\mu')!}; \]
$\mu$ erstreckt sich von $3n+1$ bis $7n+2$, $\mu'$ erstreckt sich von $5n+1$ bis abwärts \Pg{37:110}zu $n$, und es ist immer $\mu+\mu' = 8n+2 = q-1$. Setzt man $5n+1-\mu' = \nu$, so wird $\mu' = 5n+1-\nu$, $\nu$ erstreckt sich von 0 aufwärts bis $4n+1$ und es ist $\mu+\mu' = 5n+1+\mu-\nu = 8n+2$, also $\mu = \nu+3n+1$; hiernach geht der allgemeine Term von $\varDelta$ in
\[ i^{\nu+3n+1}(-i)^{5n+1-\nu}\frac{(7n+2)!(5n+1)!}{(\nu+3n+1)!(4n+1-\nu)!(5n+1-\nu)!\nu!} \]
über. Um diesen Ausdruck ferner zu vereinfachen, bemerke man, daß im Nenner desselben $(\nu+3n+1)+(5n+1-\nu) = 8n+2 = q-1$ ist, für jeden Werth von $\nu$. Nun ist allgemein, wenn $a$ und $b$ zwei positive ganze Zahlen sind, deren Summe $a+b = q-1$ ist, $a!b! \equiv -(-1)^a \equiv -(-1)^b \;(\mathrm{mod.}\,q)$; denn nach dem \emph{Wilson}schen Satze ist $1\pdot 2\EISdots{4}a\times(a+1)(a+2)\EISdots{4}(q-1) \equiv -1$, und da nach der Voraussetzung $a+1 \equiv -b$, $a+2 \equiv -b+1 \equiv -(b-1)$, $a+3 \equiv -(b-2)$, u. s. w. ist, so folgt $1\pdot 2\EISdots{4}a \times (-1)^b\pdot b(b-1)(b-2)\EISdots{4}1 \equiv -1$, folglich u. s. w. Man kann demnach statt des Products der beiden Facultäten im Nenner $(\nu+3n+1)!(5n+1-\nu)!$, $-(-1)^{5n+1-\nu}$ setzen, indem man die Vielfachen von $q$ wegläßt; was bei unserer Untersuchung erlaubt ist, da hier weder Zähler noch Nenner des obigen Ausdrucks durch $q$ theilbar sind; dividirt man noch $(-i)^{5n+1-\nu}$ durch $(-1)^{5n+1-\nu}$ und vereinigt $i^{\nu+3n+1}$ mit $i^{5n+1-\nu}$ zu $i^{8n+2} = -1$, so bleibt bloß
\[ \frac{(7n+2)!(5n+1)!}{\nu!(4n+1-\nu)!}. \]
Die Summation nach $\nu$, welche $\varDelta$ ergiebt, kann jetzt an diesem einfacheren Ausdrucke nach dem binomischen Satze ausgeführt werden. Es ist
\[ \EISsum_{\nu=0}^{\nu=4n+1}\frac{(4n+1)!}{\nu!(4n+1-\nu)!} = (1+1)^{4n+1} = 2^{4n+1}, \]
folglich, da die Zähler, welche $\nu$ nicht enthalten, bei der Summation als constante Factoren herausgesetzt werden können:
\[ \varDelta \equiv 2^{4n+1}\frac{(7n+2)!(5n+1)!}{(4n+1)!}. \]
Nachdem nun vor allen Dingen $\varDelta$ \emph{eingliedrig} dargestellt ist, kann man diesem Ausdrucke verschiedene einfachere Formen geben. Um die Potenz von 2 wegzuschaffen, bemerke man, daß $2^{4n+1} = 2^{\frac{1}{2}(q-1)} \equiv -1$, weil 2 zu $q = 8n+3$ nichtquadratischer Rest ist; ferner kann man nach der obigen Bemerkung, daß immer $a!b! \equiv -(-1)^a \equiv -(-1)^b$, wenn $a+b = q-1$ ist, statt $(7n+2)!$ und $(5n+1)!$ im Zähler, $n!$ und $(3n+1)!$ im Nenner schreiben, und statt $(4n+1)!$ im Nenner, $(4n+1)!$ im Zähler; nur muß man hierbei \Pg{37:111}mit $-(-1)^n$, $-(-1)^{3n+1}$ multipliciren und mit $-(-1)^{4n+1}$ dividiren, also im Ganzen mit $-1$ multipliciren, und da dieses $-$ sich gegen Dasjenige, welches aus $2^{4n+1}$ entspringt, aufhebt, so ergiebt sich
\[ \varDelta \equiv \frac{(4n+1)!}{n!(3n+1)!}\;(\mathrm{mod.}\,q); \]
und folglich $\varphi(f^5) \equiv \varphi(f^7) \equiv -\varDelta \equiv -\frac{(4n+1)!}{n!(3n+1)!}$.

\Sec{§.~6.}{§ 6}

Da wegen $f^2 \equiv i$ die geraden Potenzen von $f$ den gleichen Potenzen von $\omega$ congruent sind, so hat man, wenn, wie in §.~3., $\sigma_0 - \sigma_4 = \boldsymbol{A}$, $\sigma_1 - \sigma_5 = \boldsymbol{B}$, $\sigma_2 - \sigma_6 = \boldsymbol{C}$, $\sigma_3 - \sigma_7 = \boldsymbol{D}$ gesetzt wird:
\begin{align*}
\varphi(f) &\equiv \boldsymbol{A} + \boldsymbol{C}i + f(\boldsymbol{B} + \boldsymbol{D}i), \\
\varphi(f^3) &\equiv \boldsymbol{A} - \boldsymbol{C}i + f(\boldsymbol{D} + \boldsymbol{B}i), \\
\varphi(f^5) &\equiv \boldsymbol{A} + \boldsymbol{C}i - f(\boldsymbol{B} + \boldsymbol{D}i), \\
\varphi(f^7) &\equiv \boldsymbol{A} - \boldsymbol{C}i - f(\boldsymbol{D} + \boldsymbol{B}i);
\end{align*}
und da in §.~3. schon $\boldsymbol{C} = 0$, $\boldsymbol{B} = \boldsymbol{D}$ gefunden wurde:
\begin{align*}
\varphi(f) &\equiv \varphi(f^3) \equiv \boldsymbol{A} + f(1+i)\boldsymbol{B}, \\
\varphi(f^5) &\equiv \varphi(f^7) \equiv \boldsymbol{A} - f(1+i)\boldsymbol{B}.
\end{align*}
Verbindet man diese Darstellungsweise mit den Resultaten des vorigen Paragraphen, so erhält man $\boldsymbol{A} + f(1+i)\boldsymbol{B} \equiv \boldsymbol{A} + \boldsymbol{B}v \equiv 0$ und $\boldsymbol{A} - f(1+i)\boldsymbol{B} \equiv \boldsymbol{A} - \boldsymbol{B}v \equiv -\varDelta$. Die erste Congruenz zeigt den Zusammenhang zwischen $\boldsymbol{B}$ und $f$ oder $\boldsymbol{B}$ und $v$, wie er schon in §.~4. angemerkt wurde; mit der zweiten Congruenz durch Addition und Subtraction verbunden, liefert sie
\[ 2\boldsymbol{A} \equiv -\varDelta \quad \mathrm{und} \quad 2\boldsymbol{B}v \equiv \varDelta\;(\mathrm{mod.}\,q). \]
Der Congruenz $2\boldsymbol{A} \equiv -\varDelta\;(\mathrm{mod.}\,q)$ genügt also $\boldsymbol{A}$ in der Zerfällung $q = \boldsymbol{A}^2 + 2\boldsymbol{B}^2$. Da $\pm\boldsymbol{A} < \sqrt{q} < \frac{1}{2}q$, so ist $\boldsymbol{A}$ der absolut kleinste Rest von $-\frac{1}{2}\varDelta\;(\mathrm{mod.}\,q)$, und da wir ferner oben in §.~4. $\boldsymbol{A} \equiv \frac{1}{4}(q+1)\;(\mathrm{mod.}\,4)$ gefunden haben, so muß dieser absolut kleinste Rest mit einem solchen Vorzeichen behaftet sein, daß er $\equiv \frac{1}{4}(q+1)\;(\mathrm{mod.}\,4) \equiv 2n+1$ oder, was Dasselbe ist, daß er $\equiv (-1)^n\;(\mathrm{mod.}\,4)$ wird. In allem Vorhergehenden ist hiernach der Beweis des folgenden Theorems enthalten:

„Es sei irgend eine Primzahl $q = 8n+3$ in die Form $\boldsymbol{A}^2 + 2\boldsymbol{B}^2$ zerfället, so ist $\boldsymbol{A}$ der absolut kleinste Rest von $-\frac{1}{2}\frac{(4n+1)!}{n!(3n+1)!}\;(\mathrm{mod.}\,q)$, und dieser absolut kleinste Rest wird mit seinem Zeichen $\equiv (-1)^n\;(\mathrm{mod.}\,4)$; auch ist $\boldsymbol{A} = 4\tau + 1 - 2n$, wo $\tau$ die Anzahl der Werthe von $z$ aus der \Pg{37:112}Reihe $1, 2, \EISdots{4}\, \frac{1}{2}(q-1)$ bezeichnet, für welche $1+zi$ achter Potenzrest zu $q$ oder $(1+zi)^{\frac{1}{8}(q^2-1)} \equiv 1 \;(\mathrm{mod.}\,q)$ wird.”

Der zweite Theil des Theorems ist mir eigenthümlich; der erste Theil ist von \emph{Stern} in einer etwas verschiedenen Weise aufgestellt worden; die hier gegebene Darstellung, bei welcher aus der linearen Form von $q$ selbst $(\mathrm{mod.}\,16)$ das Vorzeichen von $\boldsymbol{A}$ erhellet, scheint mir die primitive des Satzes zu sein. Übrigens ist der Übergang zu der Darstellungsweise von \emph{Stern} leicht zu machen. Bemerken wir zuerst, daß $\boldsymbol{B}$ \emph{nicht gerade} sein kann: denn wäre $\boldsymbol{B}$ gerade, so hätte man $\boldsymbol{B}^2 \equiv 0 \;(\mathrm{mod.}\,4)$, $2\boldsymbol{B}^2 \equiv 0 \;(\mathrm{mod.}\,8)$, $q = \boldsymbol{A}^2 + 2\boldsymbol{B}^2 \equiv \boldsymbol{A}^2 \equiv 1 \;(\mathrm{mod.}\,8)$, gegen die Voraussetzung. $\boldsymbol{B}$ ist also \emph{ungerade,} wie auch schon aus $\boldsymbol{B} = 2\sigma_1 - \frac{1}{4}(q+1)$ (§.~3.) erhellet; folglich ist $\boldsymbol{B}^2 \equiv 1 \;(\mathrm{mod.}\,8)$, $2\boldsymbol{B}^2 \equiv 2 \;(\mathrm{mod.}\,16)$, $q \equiv \boldsymbol{A}^2 + 2$, $8n + 1 \equiv \boldsymbol{A}^2 \;(\mathrm{mod.}\,16)$, $\frac{1}{8}(\boldsymbol{A}^2 - 1) \equiv n \;(\mathrm{mod.}\,2)$, d. h. $n$ ist \emph{gerade,} wenn $\boldsymbol{A} \equiv \pm 1 \;(\mathrm{mod.}\,8)$, \emph{ungerade,} wenn $\boldsymbol{A} \equiv \pm 3 \;(\mathrm{mod.}\,8)$ ist. In der Potenz $(-1)^n$ kann man demnach statt des Exponenten $n$ auch $\frac{1}{8}(\boldsymbol{A}^2 - 1)$ setzen, und der absolut kleinste Rest von $-\frac{1}{2}\cdot\frac{(4n+1)!}{n!(3n+1)!} \;(\mathrm{mod.}\,q)$ ist $\equiv 1 \;(\mathrm{mod.}\,4)$, wenn $\boldsymbol{A} \equiv \pm 1 \;(\mathrm{mod.}\,8)$; dagegen ist er $\equiv -1 \;(\mathrm{mod.}\,4)$, wenn $\boldsymbol{A} \equiv \pm 3 \;(\mathrm{mod.}\,8.)$; er ist daher $\equiv 1 \;(\mathrm{mod.}\,4)$, wenn er, abgesehn vom Zeichen, $\equiv 1$ oder $\equiv 7 \;(\mathrm{mod.}\,8)$ ist; dagegen ist er $\equiv 3 \;(\mathrm{mod.}\,4)$, wenn er, abgesehen vom Zeichen, $\equiv 3$ oder $\equiv 5 \;(\mathrm{mod.}\,8)$ ist; d. h. jener absolut kleinste Rest wird mit positivem Zeichen aus der Formel hervorgehen, wenn er $\equiv 1$ oder $\equiv 3 \;(\mathrm{mod.}\,8)$ ist, mit negativem Zeichen, wenn er, abgesehn vom Zeichen, $\equiv 5$ oder $\equiv 7 \;(\mathrm{mod.}\,8)$ ist. Wenn man die Wurzel des ersten Quadrats in der Zerfällung von $q$ durch den absolut kleinsten Rest von $+\frac{1}{2}\cdot\frac{(4n+1)!}{n!(3n+1)!}$ bestimmt, so gilt natürlich das Umgekehrte. Mit Ausnahme der Primzahl 3 kann man immer $\frac{(3n+2)(3n+3)\EISdots{4}(4n+1)}{1\pdot 2\EISdots{4}n}$ statt $\frac{(4n+1)!}{n!(3n+1)!}$ setzen. Man kann auch noch $f$ oder $v$, und somit $\boldsymbol{B}$, für sich durch eine Congruenz $(\mathrm{mod.}\,q)$ bestimmen, indem man von der leicht zu beweisenden Congruenz $f \equiv \EISprod(x - yi) \;(\mathrm{mod.}\,q)$ ausgeht, in welcher die Multiplication sich auf die Werthe $x = 1, 2, \EISdots{4}\, \frac{1}{2}(q-1)$ und auf dieselben Werthe von $y$ bezieht; ich bin aber in dieser Hinsicht zu keinem Resultate von großer Eleganz gelangt.

\emph{Stern} giebt seinem Satze noch mehrere andere Formen. Da er aber selbst diese verschiedenen Formen schon eine aus der andern abgeleitet hat, worüber man am angeführten Orte nachsehen kann, so ist es unnöthig, länger \Pg{37:113}dabei zu verweilen, ich verlasse daher die Primzahlen $8n+3$, um mich zu denen von der Form $7n+2$ und $7n+4$ zu wenden.

\par\Needspace{10\baselineskip}%
\Sec{Über Primzahlen $7n+2$ und $7n+4$.}{Über Primzahlen 7n+2 und 7n+4.}

\Keep\Sec{§.~7.}{§ 7}

So wie bei den Primzahlen $8n+3$ die gewöhnlichen complexen Zahlen, so müssen bei denen $7n+2, 4$, zu welchen wir jetzt übergehen, complexe Zahlen von einer anderen Art zum Grunde gelegt werden. Für jene ist die Form $a^2+b^2$ nur dann durch $q$ theilbar, wenn $a$ und $b$ beide mit $q$ aufgehen; den neuen complexen Zahlen muß in derselben Weise eine Normalform entsprechen, unter deren \emph{Nichttheiler} die Primzahlen $q=7n+2$ und $q=7n+4$ gehören. Es giebt mannigfache Arten solcher complexen Zahlen; wesentlich ist, daß dieselben \emph{dreigliedrig}, also von der Form $x+y\eta_1+z\eta_2$ sein müssen, weil die Anzahl der Glieder eines vollständigen Restensystems solcher complexen Zahlen $(\mathrm{mod.}\,q)$ dann $\equiv 1\;(\mathrm{mod.}\,7)$ wird; ferner ist erforderlich, daß $\eta_1^2$, $\eta_2^2$ und $\eta_1\eta_2$ sich linear in $\eta_1$ und $\eta_2$ ausdrücken lassen, und daß man aus der \emph{Theilbarkeit} des Productes zweier solchen complexen Zahlen durch den Modul $q$ auf die Theilbarkeit der Factoren muß schließen können. Am bequemsten sind jedoch und ereignen\Sic{260} sich am besten für die folgenden Untersuchungen diejenigen complexen Zahlen, auf welche ich in meiner Abhandlung über die cubischen Formen mit drei Variabeln geführt wurde.

Es sei $\zeta$ eine siebente und $\varrho$ eine dritte primitive Wurzel der Einheit, also $\frac{\zeta^7-1}{\zeta-1}=0$, $\varrho^2+\varrho+1=0$. Man bilde die 3 zweigliedrigen Perioden aus 7ten Wurzeln der Einheit $\zeta+\zeta^6=\boldsymbol{P}_1$, $\zeta^2+\zeta^5=\boldsymbol{P}_2$, $\zeta^3+\zeta^4=\boldsymbol{P}_3$; auch kann man noch $\boldsymbol{P}_4=\boldsymbol{P}_3^2\Sic{261}$, $\boldsymbol{P}_5=\boldsymbol{P}_2$, $\boldsymbol{P}_6=\boldsymbol{P}_1$, $\boldsymbol{P}_8=\boldsymbol{P}_1$, u. s. w. einführen. Die zu betrachtenden complexen Zahlen werden nun von folgender Form angenommen: $x+(y+z\varrho^2)(\boldsymbol{P}_1+\varrho\boldsymbol{P}_2+\varrho^2\boldsymbol{P}_3)+(y+z\varrho)(\boldsymbol{P}_1+\varrho^2\boldsymbol{P}_2+\varrho\boldsymbol{P}_3)=x+y\eta_1+z\eta_2$, wo $x$, $y$, $z$ irgend drei gewöhnliche reelle ganze Zahlen vorstellen; hierbei ist, wegen $\varrho+\varrho^2=\varrho^2+\varrho^4=-1$: $\eta_1=2\boldsymbol{P}_1-\boldsymbol{P}_2-\boldsymbol{P}_3=3\boldsymbol{P}_1+1$, $\eta_2=-\boldsymbol{P}_1+2\boldsymbol{P}_2-\boldsymbol{P}_3=3\boldsymbol{P}_2+1$, also enthalten die complexen Zahlen die Cubikwurzeln der Einheit eigentlich nur scheinbar und bestehen in der That einzig aus den zweigliedrigen Perioden $\boldsymbol{P}_1$, $\boldsymbol{P}_2$, $\boldsymbol{P}_3$, sind jedoch nicht mit den direct aus diesen Perioden zusammengesetzten complexen Zahlen von der Form $x+y\boldsymbol{P}_1+z\boldsymbol{P}_2$ zu verwechseln; ferner ist $\boldsymbol{P}_1+\varrho\boldsymbol{P}_2+\varrho^2\boldsymbol{P}_3=\sqrt[3]{(7(2+3\varrho))}$, \Pg{37:114}$\boldsymbol{P}_1 + \varrho^2 \boldsymbol{P}_2 + \varrho \boldsymbol{P}_3 = \sqrt[3]{(7(2+3\varrho^2))}$, das Product beider Cubikwurzeln ist $= 7$; durch $\eta_2$, $\eta_3$, $\eta_4$, \EISdots{4} werden die Werthe bezeichnet, in welche $\eta_1$ übergeht, wenn in $\eta_1$ statt $\zeta$ nach und nach $\zeta^2$, $\zeta^3$, $\zeta^4$, u. s. w. gesetzt werden; man hat dann $\eta_4 = \eta_3$, $\eta_5 = \eta_2$, $\eta_6 = \eta_1$, $\eta_8 = \eta_1$, u. s. w., $\eta_1 + \eta_2 + \eta_3 = 3(\boldsymbol{P}_1 + \boldsymbol{P}_2 + \boldsymbol{P}_3) + 3 = 0$, $\eta_\mu^q = \eta_{q\mu} + q\boldsymbol{E}$, $\eta_\mu^{q^2} = \eta_{q^2\mu} + q\boldsymbol{E}'$, wo $\boldsymbol{E}$ und $\boldsymbol{E}'$ ganze complexe Zahlen aus $\eta_1$ und $\eta_2$ sind. Die complexe Zahl $x + y\eta_1 + z\eta_2$ werde in ihrer Abhängigkeit von $\zeta$ durch $\boldsymbol{F}(\zeta)$ bezeichnet, so daß allgemein
\[ \boldsymbol{F}(u) = x + y(1 + 3u + 3u^6) + z(1 + 3u^2 + 3u^5) \quad \mathrm{ist.} \]
Setzt man $2 + 3\varrho = p_1$, $2 + 3\varrho^2 = p_2$, $p = 7$, so ist
\begin{align*}
\boldsymbol{F}(\zeta) = \boldsymbol{F}(\zeta^6) &= x + (y + z\varrho^2)\sqrt[3]{(pp_1)} + (y + z\varrho)\sqrt[3]{(pp_2)},\\
\boldsymbol{F}(\zeta^2) = \boldsymbol{F}(\zeta^5) &= x + (y + z\varrho^2)\varrho^2\sqrt[3]{(pp_1)} + (y + z\varrho)\varrho\sqrt[3]{(pp_2)},\\
\boldsymbol{F}(\zeta^3) = \boldsymbol{F}(\zeta^4) &= x + (y + z\varrho^2)\varrho\sqrt[3]{(pp_1)} + (y + z\varrho)\varrho^2\sqrt[3]{(pp_2)}.
\end{align*}
Das Product $\boldsymbol{F}(\zeta)\boldsymbol{F}(\zeta^2)\boldsymbol{F}(\zeta^3)$ ist einer aus $x$, $y$, $z$ zusammengesetzten homogenen Form dritten Grades mit reellen ganzen Coëfficienten gleich, nämlich $= x^3 + pp_1(y + z\varrho^2)^3 + pp_2(y + z\varrho)^3 - 3px(y + z\varrho^2)(y + z\varrho)$, und diese Form kann durch eine Primzahl $q = 7n + 2$ oder $q = 7n + 4$ nur dann theilbar sein, wenn $x$, $y$, $z$ es alle drei sind, also wenn $\boldsymbol{F}(\zeta)$ durch $q$ theilbar ist; denn die Divisoren jener Form sind, wie z. B. aus meiner Abhandlung über die cubischen Formen mit drei Variabeln erhellet, die cubischen Reste zu 7, also die Primzahlen $7n \pm 1$. Wenn zwei solche complexe Zahlen, wie wir sie hier betrachten, $\boldsymbol{F}(\zeta)$ und $\boldsymbol{F}'(\zeta)$, beide nicht durch $q$ theilbar sind, so kann auch ihr Product nicht durch $q$ theilbar sein; denn wäre dies der Fall und hätte man $\boldsymbol{F}(\zeta)\boldsymbol{F}'(\zeta) \equiv 0 \;(\mathrm{mod.}\,q)$, so wäre auch, indem man mit $\boldsymbol{F}(\zeta^2)\boldsymbol{F}(\zeta^3)$ multiplicirt und $\boldsymbol{F}(\zeta)\boldsymbol{F}(\zeta^2)\boldsymbol{F}(\zeta^3) = \varphi$ setzt, $\varphi \pdot \boldsymbol{F}'(\zeta) \equiv 0$; also wären die mit $\varphi$ multiplicirten Coëfficienten von $\boldsymbol{F}'(\zeta)$ durch $q$ theilbar: da aber $\varphi$ ganz reell und nicht durch $q$ theilbar und $q$ eine Primzahl ist, so müßten die drei Coëfficienten von $\boldsymbol{F}'(\zeta)$, also $\boldsymbol{F}'(\zeta)$ selbst, $\equiv 0 \;(\mathrm{mod.}\,q)$ sein; gegen die Annahme. Da der analoge Satz bei den reellen Zahlen die Grundlage aller Untersuchungen über Congruenzen bildet, so lassen sich für die hier vorkommenden complexen Zahlen $\boldsymbol{F}(\zeta)$ in Beziehung auf den Modul $q$ dieselben Behauptungen aufstellen, wie für reelle Zahlen. Ein vollständiges Restensystem $(\mathrm{mod.}\,q)$ umfaßt $q^3$ complexe Zahlen, welche man erhält, wenn man die drei Coëfficienten $x$, $y$, $z$ alle unter einander incongruenten Zahlen $(\mathrm{mod.}\,q)$ durchlaufen läßt; bei einem reducirten Restensystem, welches $q^3 - 1$ Glieder enthält, wird die Combination $x \equiv 0$, $y \equiv 0$, $z \equiv 0$ ausgeschlossen. Multiplicirt man alle Glieder eines \Pg{37:115}solchen reducirten Restensystems mit einer \emph{bestimmten,} nicht durch $q$ theilbaren complexen Zahl $\boldsymbol{F}(\zeta)$, so werden die Vielfachen wieder ein reducirtes Restensystem bilden; das Product aller Vielfachen ist $\equiv$ dem Producte aller Reste, und wenn man auf beiden Seiten mit dem Producte aller Reste dividirt, so erhält man $\boldsymbol{F}(\zeta)^{q^3-1} \equiv 1 \;(\mathrm{mod.}\,q)$. Man hat ferner, nach einem jetzt allgemein bekannten Princip, $\boldsymbol{F}(\zeta)^q \equiv \boldsymbol{F}(\zeta^q)$, $\boldsymbol{F}(\zeta)^{q^2} \equiv \boldsymbol{F}(\zeta^q)^q \equiv \boldsymbol{F}(\zeta^{q^2})$, $\boldsymbol{F}(\zeta)^{q^3} \equiv \boldsymbol{F}(\zeta^{q^2})^q \equiv \boldsymbol{F}(\zeta^{q^3}) \equiv \boldsymbol{F}(\zeta) \;(\mathrm{mod.}\,q)$, und hieraus wiederum $\boldsymbol{F}(\zeta)^{q^3-1} \equiv 1$, wenn $\boldsymbol{F}(\zeta)$ nicht durch $q$ theilbar ist. $\boldsymbol{F}(\zeta)$, $\boldsymbol{F}(\zeta^q)$, $\boldsymbol{F}(\zeta^{q^2})$ fallen resp. mit $\boldsymbol{F}(\zeta)$, $\boldsymbol{F}(\zeta^2)$, $\boldsymbol{F}(\zeta^3)$ oder resp. mit $\boldsymbol{F}(\zeta)$, $\boldsymbol{F}(\zeta^3)$, $\boldsymbol{F}(\zeta^2)$ zusammen, je nachdem $q \equiv 2$ oder $q \equiv 4 \;(\mathrm{mod.}\,7)$ ist. Wenn in der Folge von complexen Zahlen ohne weitere Bemerkung die Rede ist, so sind immer solche von der Form $x + y\eta_1 + z\eta_2$ zu verstehen; $q$ ist stets eine reelle ungerade Primzahl von der Form $7n + 2$ oder $7n + 4$.

Da $q^3 \equiv 1 \;(\mathrm{mod.}\,7)$, also 7 ein Theiler von $q^3 - 1$ ist, so läßt sich leicht beweisen (wie bei den reellen Zahlen), daß die Congruenz $f^7 \equiv 1 \;(\mathrm{mod.}\,q)$, außer der Wurzel $f \equiv 1$ noch sechs andere complexe Zahlen zu Wurzeln hat; es sei $f$ eine dieser letzteren\footnote{Es bedarf kaum einer besonderen Erwähnung, daß für $f$ nicht $\zeta$ genommen werden darf, eben so wenig wie in §.~1. $\omega$ für $f$, da hier nur von complexen Zahlen aus zweigliedrigen Perioden und nicht von solchen die Rede ist, die überhaupt aus 7ten Wurzeln der Einheit bestehen.}. Setzt man $q^3 - 1 = 7e$, so ist $k^{7e} \equiv 1 \;(\mathrm{mod.}\,q)$ für jede nicht durch $q$ theilbare complexe Zahl $k$: demnach ist $k^e$ einer Potenz von $f$ congruent, und da es nur 7 incongruente Potenzen von $f$ giebt, so theilen sich hiernach alle $q^3 - 1$ Glieder $k$ eines reducirten Restensystems in 7 Classen. Die erste Classe enthält diejenigen $k$, für welche $k^e \equiv 1$; die zweite Classe diejenigen, für welche $k^e \equiv f$, u. s. w.; endlich die siebente Classe enthält diejenigen $k$, für welche $k^e \equiv f^6 \;(\mathrm{mod.}\,q)$ ist. Durch das Symbol $[k]$ sei eine Potenz von $\zeta$ bezeichnet, und zwar mit dem Exponenten derjenigen Potenz von $f$, welcher $k^e$ congruent ist, so daß $[k] = 1$, wenn $k^e \equiv 1$, $[k] = \zeta$, wenn $k^e \equiv f$, u. s. w., $[k] = \zeta^6$, wenn $k^e \equiv f^6 \;(\mathrm{mod.}\,q)$; beiläufig bemerke man, daß diejenigen $k$, für welche $[k] = 1$ ist, die 7ten Potenzreste $(\mathrm{mod.}\,q)$ unter den complexen Zahlen sind. Für diese Symbole gelten nun wieder dieselben oder die analogen Relationen, wie für die in den vorhergehenden Paragraphen vorkommenden Symbole, nämlich $[k][l] = [kl]$, $[k]^\nu = [k^\nu]$, $[k] = [k']$, wenn $k \equiv k' \;(\mathrm{mod.}\,q)$, $[k^7] = [k]^7 = 1$, $[k]^\nu = [k]^{\nu'}$, $[k^\nu] = [k^{\nu'}]$, wenn $\nu \equiv \nu' \;(\mathrm{mod.}\,7)$; ferner $[\boldsymbol{F}(\zeta)]^q = [\boldsymbol{F}(\zeta^q)]$, \Pg{37:116}$[\boldsymbol{F}(\zeta)]^{q^2} = [\boldsymbol{F}(\zeta^{q^2})]$, $[\boldsymbol{F}(\zeta)]^{q^3} = [\boldsymbol{F}(\zeta)]$. Wenn $\boldsymbol{F}(\zeta)$ einer reellen ganzen Zahl $a$ gleich ist, so hat man $\boldsymbol{F}(\zeta^q) = \boldsymbol{F}(\zeta)$, also $[a]^q = [a]$, $[a]^{q-1} = 1$, also $[a] = 1$, wenn $q = 7n + 2$, $[a]^3 = 1$, wenn $q = 7n + 4$; aus $[a]^3 = 1$ folgt aber, wenn man auf beiden Seiten zur 5ten Potenz erhebt $[a]^{15} = [a] = 1$, also ist in beiden Fällen $[a] = 1$, wenn $a$ eine reelle ganze Zahl ist; diese letztere Bemerkung wird im folgenden Paragraphen namentlich angewandt werden.

Drei complexe Zahlen, wie $\boldsymbol{F}(\zeta)$, $\boldsymbol{F}(\zeta^2)$ und $\boldsymbol{F}(\zeta^3)$, mit denen resp. $\boldsymbol{F}(\zeta^6)$, $\boldsymbol{F}(\zeta^5)$, $\boldsymbol{F}(\zeta^4)$ übereinstimmen, heißen conjugirt. Da aus der Congruenz zweier complexen Zahlen die Congruenz ihrer conjugirten Zahlen folgt, so ist es erlaubt, statt aller Glieder eines reducirten Restensystems deren conjugirte Werthe zu setzen; d. h., wenn $\boldsymbol{F}(\zeta)$ ein reducirtes Restensystem durchläuft, so werden $\boldsymbol{F}(\zeta^2)$, so wie $\boldsymbol{F}(\zeta^3)$, also auch $\boldsymbol{F}(\zeta^q)$, $\boldsymbol{F}(\zeta^{q^2})$ ein solches durchlaufen. Noch einige andere Sätze, welche nachstehend benutzt werden, sind so evident, daß es unnöthig wäre, uns bei denselben aufzuhalten.

\Sec{§.~8.}{§ 8}

Den Summen in §.~2. analog betrachten wir hier die Summen $\boldsymbol{S}_{\alpha,\beta} = \EISsum[k]^{\nu}[k']^{-\nu}$, in denen $\nu$ irgend eine, nicht durch 7 theilbare reelle ganze Zahl, also z. B. eine der sechs Zahlen 1, 2, 3, 4, 5, 6 vorstellt; die Summation bezieht sich auf $k$ und $k'$, welche beide ein reducirtes complexes Restensystem $(\mathrm{mod.}\,q)$ durchlaufen und dabei der Bedingung $k + k' \equiv 1 + \alpha\eta_1 + \beta\eta_2 \;(\mathrm{mod.}\,q)$ unterworfen werden, wo $\alpha$ und $\beta$ irgend zwei gegebene reelle ganze Zahlen sind. Setzt man, wie in §.~2, $k \equiv k'l$, so ergiebt sich $\boldsymbol{S} = \EISsum[k'l]^{\nu}[k']^{-\nu} = \EISsum[l]^{\nu}$, mit der Bedingung $k'(l + 1) \equiv 1 + \alpha\eta_1 + \beta\eta_2$, wo $k'$ und $l$ reducirte Restensysteme durchlaufen; der letzteren Bedingung $k'(l + 1) \equiv 1 + \alpha\eta_1 + \beta\eta_2$ genügend entspricht jedem Werthe von $l$ ein und nur ein Werth von $k'$, mit Ausnahme von $l \equiv -1$, für welchen Werth von $l$ die Bedingung überhaupt nicht erfüllbar ist. Da nun $k'$ in dem allgemeinen Gliede der Summe nicht mehr vorkommt, so erhält man $\boldsymbol{S} = \EISsum[l]^{\nu} - [-1]^{\nu}$, wo sich die Summation auf alle Glieder $l$ eines reducirten Restensystems bezieht, ohne daß weiter irgend eine Beschränkung Statt fände. Da $\nu$ der Voraussetzung nach nicht durch 7 theilbar ist, so hat man $\EISsum[l]^{\nu} = e(1 + \zeta + \EISdots{4} + \zeta^6) = 0$, und da $-1$ eine reelle ganze Zahl ist, $[-1] = 1$, folglich $\boldsymbol{S}_{\alpha,\beta} = -1$, für jeden Werth von $\alpha$ und $\beta$.

Die Anzahl der Combinationen aller incongruenten Werthe von $\alpha$ und $\beta$ ist $q^2$; demnach die Summe aller $\boldsymbol{S}_{\alpha,\beta}$, wenn für $\alpha$, $\beta$ alle diese Combinationen \Pg{37:117}gesetzt werden $= -q^2$; man kann z. B. $\alpha$ alle Zahlen 0, 1, 2, \EISdots{4} $q-1$ und, davon unabhängig, $\beta$ ebenfalls alle diese Zahlen durchlaufen lassen.

Andrerseits verwandelt sich, wenn $\alpha$ und $\beta$ aus gegebenen oder stehenden Werthen in laufende Werthe übergehen, die Bedingungscongruenz $k + k' \equiv 1 + \alpha\eta_1 + \beta\eta_2$ in die einfachere Bedingung, daß die Summe der beiden ersten Theile von $k$ und von $k'$ der Einheit congruent sein soll, oder wenn man $k = x + y\eta_1 + z\eta_2$, $k' = x' + y'\eta_1 + z'\eta_2$ setzt, in $x + x' \equiv 1 \;(\mathrm{mod.}\,q)$; es ist daher $-q^2 = \EISsum[k]^{\nu}[k']^{-\nu}$, mit der Bedingung $x + x' \equiv 1$. Es sei diese neue Summe, welche als der Complex aller $q^2$ verschiedenen $\boldsymbol{S}_{\alpha,\beta}$ erscheint, $= \boldsymbol{T}$.

Da in der Bedingungscongruenz, welche für $\boldsymbol{T}$ Statt findet, $y$, $z$, $y'$ und $z'$ nicht vorkommen, so zerfällt jeder Theil von $\boldsymbol{T}$, welcher einem stehenden Werthe von $x$ und einem dazugehörigen von $x'$ entspricht, in das Product zweier Summen $\EISsum[k]^{\nu} \times \EISsum[k']^{-\nu}$, deren eine sich auf $y$ und $z$, die andere auf $y'$ und $z'$ bezieht. Wenn die stehenden Werthe von $x$ und $x'$ beide von 0 verschieden sind, so ist es erlaubt, $xy$, $xz$ an die Stelle von $y$ resp. $z$ und $x'y'$, $x'z'$ an die Stelle von $y'$ resp. $z'$ zu setzen; hierdurch geht $[k]$ in $[x][1 + y\eta_1 + z\eta_2]$, so wie $[k']$ in $[x'][1 + y'\eta_1 + z'\eta_2]$ über. Da nun $[x] = [x'] = 1$ ist, so wird dieser Theil von $\boldsymbol{T}$, welcher dem stehenden Werthenpaare $x$, $x'$ entspricht, $= \EISsum[1 + y\eta_1 + z\eta_2]^{\nu} \times \EISsum[1 + y'\eta_1 + z'\eta_2]^{-\nu}$, also von $x$ und $x'$ unabhängig. In der zweiten Summe kann man auch die Accente von $y$ und $z$ weglassen, da die accentuirten mit den nichtaccentuirten Buchstaben nicht mehr in derselben Summe gemischt vorkommen, und diese dieselben Werthe wie jene durchlaufen. Die zusammengehörigen Werthe von $x$ und $x'$, deren Summe $\equiv 1 \;(\mathrm{mod.}\,q)$ ist, sind, wenn keiner von beiden $\equiv 0 \;(\mathrm{mod.}\,q)$ sein soll, folgende: 2, $q-1$; 3, $q-2$; 4, $q-3$; u. s. w. bis $q-1$, 2; der Anzahl nach $q-2$; und da die ihnen entsprechenden Theile von $\boldsymbol{T}$ alle einander gleich gefunden worden sind, so ist derjenige Theil von $\boldsymbol{T}$, für welchen überhaupt weder $x$ noch $x' \equiv 0$ ist, und welcher mit $\boldsymbol{U}$ bezeichnet sein mag,
\[ \boldsymbol{U} = (q-2)\EISsum[1 + y\eta_1 + z\eta_2]^{\nu} \cdot \EISsum[1 + y\eta_1 + z\eta_2]^{-\nu}. \]

Es bleibt noch der der Combination $x \equiv 0$, $x' \equiv 1$ und der der Combination $x \equiv 1$, $x' \equiv 0$ entsprechende Theil von $\boldsymbol{T}$; diese beiden Theile von $\boldsymbol{T}$ seien durch $\boldsymbol{V}$ und $\boldsymbol{W}$ bezeichnet, so daß $\boldsymbol{T} = \boldsymbol{U} + \boldsymbol{V} + \boldsymbol{W}$. Man findet dann
\begin{align*}
\boldsymbol{V} &= \EISsum[y\eta_1 + z\eta_2]^{\nu} \cdot \EISsum[1 + y'\eta_1 + z'\eta_2]^{-\nu},\\
\boldsymbol{W} &= \EISsum[1 + y\eta_1 + z\eta_2]^{\nu} \cdot \EISsum[y'\eta_1 + z'\eta_2]^{-\nu}.
\end{align*}
\Pg{37:118}In $\boldsymbol{V}$ ist unter den Werthen von $y$ und $z$, in $\boldsymbol{W}$ unter denen von $y'$ und $z'$ die Combination 0, 0 auszuschließen. Um $\boldsymbol{V}$ und $\boldsymbol{W}$ auf die bequemste Weise mit $\boldsymbol{U}$ vereinigen zu können, betrachte man die Summe $\EISsum[k]^{\nu} = \EISsum[x+y\eta_1+z\eta_2]^{\nu}$, in welcher $k$ ohne alle Beschränkung die sämmtlichen $q^3-1$ Glieder eines complexen reducirten Restensystems $(\mathrm{mod.}\,q)$ durchläuft, also $x$, $y$, $z$ die Zahlen 0, 1, 2, \EISdots{4}\, $q-1$, oder die ihnen congruenten, mit Ausschluß der Combination $x\equiv 0$, $y\equiv 0$, $z\equiv 0$, durchlaufen. Diese Summe, welche verschwindet, da sie $= e(1+\zeta+\EISdots{4}+\zeta^6)$ ist, zerfällt in die beiden Theile
\[ \EISsum[y\eta_1+z\eta_2]^{\nu}+\EISsum[x+y\eta_1+z\eta_2]^{\nu} = 0, \]
wo im ersten Theile die Combination $y\equiv 0$, $z\equiv 0$, im zweiten der Werth $x\equiv 0$ auszuschließen ist. Setzt man, was im zweiten Theil erlaubt ist, $xy$, $xz$ an die Stelle von $y$ resp. $z$, so geht $[x+y\eta_1+z\eta_2]$ in $[x][1+y\eta_1+z\eta_2]$ über; da nun $[x]=1$ und $q-1$ die Anzahl der Werthe von $x$ ist, so wird der zweite Theil $=(q-1)\EISsum[1+y\eta_1+z\eta_2]^{\nu}$; der erste Theil, welcher hiernach $=-(q-1)\EISsum[1+y\eta_1+z\eta_2]^{\nu}$ ist, stimmt mit dem ersten Factor von $\boldsymbol{V}$ überein und geht in den zweiten Factor von $\boldsymbol{W}$ über, wenn $-\nu$ statt $\nu$ gesetzt wird; $\boldsymbol{V}$ und $\boldsymbol{W}$ reduciren sich demnach auf den gemeinschaftlichen Werth $\boldsymbol{V}=\boldsymbol{W}=-(q-1)\EISsum[1+y\eta_1+z\eta_2]^{\nu}\cdot\EISsum[1+y\eta_1+z\eta_2]^{-\nu}$, nämlich auf das $-(q-1)$fache desselben Products, dessen $q-2$faches den Werth von $\boldsymbol{U}$ giebt. Zieht man jetzt die Werthe von $\boldsymbol{U}$, $\boldsymbol{V}$ und $\boldsymbol{W}$ zusammen, indem man erwägt, daß $q-2-(q-1)-(q-1)=-q$, so wird $\boldsymbol{T}=$ dem $-q$fachen jenes Products, und da andrerseits $\boldsymbol{T}=-q^2$ gefunden wurde, so erhält man
\[ q = \EISsum[1+y\eta_1+z\eta_2]^{\nu}\cdot\EISsum[1+y\eta_1+z\eta_2]^{-\nu} \tag*{(1.)} \]
als Endresultat der Betrachtungen dieses Paragraphen.

\Sec{§.~9.}{§ 9}

Setzt man $1+y\eta_1+z\eta_2\equiv\boldsymbol{F}(\zeta)$, so bezeichnet $\boldsymbol{F}(\zeta)$ die Gesammtheit aller Glieder eines Restensystems $(\mathrm{mod.}\,q)$ von complexen Zahlen, deren erster Bestandtheil $\equiv 1\;(\mathrm{mod.}\,q)$ ist; dieselben Glieder oder ihnen congruente sind auch durch $\boldsymbol{F}(\zeta^{\mu})$ bezeichnet, wenn $\mu$ irgend eine nicht durch 7 theilbare reelle ganze Zahl ist; denn incongruenten Werthen von $\boldsymbol{F}(\zeta)$ entsprechen ebenfalls incongruente Werthe von $\boldsymbol{F}(\zeta^{\mu})$, und der erste Bestandtheil in $\boldsymbol{F}(\zeta^{\mu})$ fällt mit dem ersten Bestandtheil von $\boldsymbol{F}(\zeta)$ zusammen; denn es ist $1+y\eta_2+z\eta_4 = 1-z\eta_1+(y-z)\eta_2$, $1+y\eta_3+z\eta_6=1+(z-y)\eta_1-y\eta_2$ u. s. w., wenn man vermittels $\eta_1+\eta_2+\eta_3=0$ und der übrigen Relationen zwischen den verschiedenen $\eta$ alle hier vorkommenden Functionen von $\zeta$, so oft es angeht, \Pg{37:119}auf die Form $a+b\eta_1+c\eta_2$ bringt; der Werth von $a$ wird ihr erster Bestandtheil genannt. Hieraus folgt $\EISsum[\boldsymbol{F}(\zeta^{\mu})]^{\nu} = \EISsum[\boldsymbol{F}(\zeta)]^{\nu}$ für jeden nicht durch 7 theilbaren Werth von $\mu$. Wir wenden diese Bemerkung namentlich auf den Fall an, wo $\mu = q$ oder $q^2$ ist. Da $\boldsymbol{F}(\zeta)^q \equiv \boldsymbol{F}(\zeta^q)$, so hat man $[\boldsymbol{F}(\zeta)]^q = [\boldsymbol{F}(\zeta^q)]$, also $\EISsum[\boldsymbol{F}(\zeta)]^{\nu q} = \EISsum[\boldsymbol{F}(\zeta^q)]^{\nu}$, was sich nach der vorhergehenden Bemerkung auf $\EISsum[\boldsymbol{F}(\zeta)]^{\nu}$ reducirt; in ähnlicher Weise findet man $\EISsum[\boldsymbol{F}(\zeta)]^{\nu q^2} = \EISsum[\boldsymbol{F}(\zeta^{q^2})]^{\nu} = \EISsum[\boldsymbol{F}(\zeta)]^{\nu}$. Der Werth der Summen von der Form $\EISsum[\boldsymbol{F}(\zeta)]^{\nu} = \EISsum[1+y\eta_1+z\eta_2]^{\nu}$ bleibt demnach ungeändert, wenn man $q\nu$ oder $q^2\nu$ an die Stelle des Exponenten $\nu$ setzt. Es mag nun $q \equiv 2$ oder $\equiv 4 \;(\mathrm{mod.}\,7)$ sein, so sind immer die drei Zahlen $\nu$, $q\nu$ und $q^2\nu$ den drei Zahlen 1, 2, 4 oder den drei Zahlen 3, 5, 6 in irgend einer Reihenfolge $(\mathrm{mod.}\,7)$ congruent: erstere sind die quadratischen Reste, letztere die Nichtreste $(\mathrm{mod.}\,7)$; die obigen Summen $\EISsum[\boldsymbol{F}(\zeta)]^{\nu} = \EISsum[1+y\eta_1+z\eta_2]^{\nu}$ haben daher für alle sechs Werthe von $\nu$ nur zwei verschiedene Werthe, nämlich einen gemeinschaftlichen Werth für $\nu = 1$, 2, 4 und einen zweiten gemeinschaftlichen Werth für $\nu = 3$, 5, 6. Wenn endlich $\nu$ durch 7 theilbar ist, so erhält man eine Summe von $q^2$ Einheiten; für solche Werthe von $\nu$ ist also der Werth der obigen Summen $= q^2$.

Es sei $\sigma_0$ die Anzahl der Werthe von $y$ und $z$, für welche $[\boldsymbol{F}(\zeta)] = 1$, d. h. $\boldsymbol{F}(\zeta)^e \equiv 1$ ist, $\sigma_1$ die Anzahl der Werthe von $y$ und $z$, für welche $[\boldsymbol{F}(\zeta)] = \zeta$, d. h. $\boldsymbol{F}(\zeta)^e \equiv f$ ist, u. s. w., endlich $\sigma_6$ die Anzahl der Werthe von $y$ und $z$, für welche $[\boldsymbol{F}(\zeta)] = \zeta^6$, d. h. $\boldsymbol{F}(\zeta)^e \equiv f^6 \;(\mathrm{mod.}\,q)$ ist. Setzt man allgemein für jedes beliebige $u$,
\[ \sigma_0 + \sigma_1u + \sigma_2u^2 + \EISdots{4} + \sigma_6u^6 = \varphi(u), \]
so ist $\EISsum[\boldsymbol{F}(\zeta)]^{\nu} = \varphi(\zeta^{\nu})$ für jeden Werth von $\nu$. Das Resultat des vorigen Paragraphen läßt sich dann wie folgt schreiben:
\[ q = \varphi(\zeta^{\nu})\varphi(\zeta^{-\nu}), \tag*{(2.)} \]
für jeden nicht durch 7 theilbaren Werth von $\nu$. Nach dem, was wir vorhin gefunden haben, ist $\varphi(\zeta) = \varphi(\zeta^2) = \varphi(\zeta^4)$, $\varphi(\zeta^3) = \varphi(\zeta^5) = \varphi(\zeta^6)$ und $\varphi(1) = q^2$; hieraus folgt unmittelbar $\sigma_1 = \sigma_2 = \sigma_4$, $\sigma_3 = \sigma_5 = \sigma_6$, und daß die Summe aller sieben $\sigma$ gleich $q^2$ ist. Setzt man demnach der Kürze wegen die dreigliedrigen Perioden $\zeta+\zeta^2+\zeta^4 = \vartheta$, $\zeta^3+\zeta^5+\zeta^6 = \vartheta'$, so nehmen die complexen Zahlen $\varphi$, welche aus siebenten Wurzeln der Einheit zusammengesetzt sind, die einfachere Form
\begin{align*}
\varphi(\zeta) &= \varphi(\zeta^2) = \varphi(\zeta^4) = \sigma_0+\sigma_1\vartheta+\sigma_3\vartheta', \\
\varphi(\zeta^3) &= \varphi(\zeta^5) = \varphi(\zeta^6) = \sigma_0+\sigma_1\vartheta'+\sigma_3\vartheta
\end{align*}
\Pg{37:120}an, während allgemein $\varphi(u) = \sigma_0 + \sigma_1(u + u^2 + u^4) + \sigma_3(u^3 + u^5 + u^6)$ ist; ferner ist $\sigma_0 + 3\sigma_1 + 3\sigma_2\Sic{262} = q^2$.

Bekanntlich ist $\vartheta + \vartheta' = -1$, $\vartheta - \vartheta' = \sqrt{-7}$, und zwar $\vartheta - \vartheta' = +i\sqrt{7}$, wenn $\zeta = \cos\frac{2}{7}\pi + i\sin\frac{2}{7}\pi$ genommen wird. Mittels dieser beiden Gleichungen kann man $\vartheta$ und $\vartheta'$ aus den Werthen von $\varphi(\zeta)$ und $\varphi(\zeta^3)$ eliminiren. Setzt man $\sigma_0 - \frac{1}{2}(\sigma_1 + \sigma_3) = \boldsymbol{A}$ und $\frac{1}{2}(\sigma_1 - \sigma_3) = \boldsymbol{B}$, so ergiebt sich
\begin{align*}
\varphi(\zeta) &= \varphi(\zeta^2) = \varphi(\zeta^4) = \boldsymbol{A} + \boldsymbol{B}\sqrt{-7}, \\
\varphi(\zeta^3) &= \varphi(\zeta^5) = \varphi(\zeta^6) = \boldsymbol{A} - \boldsymbol{B}\sqrt{-7};
\end{align*}
demnach wird aus (2.):
\[ q = (\boldsymbol{A} + \boldsymbol{B}\sqrt{-7})(\boldsymbol{A} - \boldsymbol{B}\sqrt{-7}) = \boldsymbol{A}^2 + 7\boldsymbol{B}^2, \tag*{(2'.)} \]
wodurch die Zerfällbarkeit von $q$ in die Form $\boldsymbol{A}^2 + 7\boldsymbol{B}^2$ \emph{a priori} dargethan ist und die Elemente der Zerfällung selbst bestimmt sind.

Es bleibt noch nachzuweisen, daß $\boldsymbol{A}$ und $\boldsymbol{B}$ ganze Zahlen sind. Sicher sind $2\boldsymbol{A} = 2\sigma_0 - \sigma_1 - \sigma_3$ und $2\boldsymbol{B} = \sigma_1 - \sigma_3$ ganze Zahlen; setzt man $2\boldsymbol{A} = \boldsymbol{A}'$, $2\boldsymbol{B} = \boldsymbol{B}'$, so wird $4q = \boldsymbol{A}'^2 + 7\boldsymbol{B}'^2$, und da $q$ ungerade ist, so hat man nach dem $(\mathrm{mod.}\,8)$ $4q \equiv 4$, $4 \equiv \boldsymbol{A}'^2 + 7\boldsymbol{B}'^2 \equiv \boldsymbol{A}'^2 - \boldsymbol{B}'^2$. Zunächst müssen also $\boldsymbol{A}'$ und $\boldsymbol{B}'$ entweder beide gerade oder beide ungerade sein, weil sonst die Differenz ihrer Quadrate ungerade wäre: es können aber auch nicht $\boldsymbol{A}'$ und $\boldsymbol{B}'$ beide ungerade sein, denn in diesem Falle wäre $\boldsymbol{A}'^2 \equiv 1$, $\boldsymbol{B}'^2 \equiv 1$, also $\boldsymbol{A}'^2 - \boldsymbol{B}'^2 \equiv 0\;(\mathrm{mod.}\,8)$, während $\boldsymbol{A}'^2 - \boldsymbol{B}'^2 \equiv 4\;(\mathrm{mod.}\,8)$ sein soll: es sind also nothwendig $\boldsymbol{A}'$ und $\boldsymbol{B}'$ beide gerade und demnach $\boldsymbol{A}$ und $\boldsymbol{B}$ ganze Zahlen.

Die Gleichung $\sigma_0 + 3\sigma_1 + 3\sigma_3 = q^2$, welche ausdrückt, daß die Summe aller $\sigma$ gleich $q^2$ ist, erhält eine besondere Wichtigkeit, wenn es sich darum handelt, das Vorzeichen zu bestimmen, mit welchem der Werth von $\boldsymbol{A}$ in der Zerfällung $\boldsymbol{A}^2 + 7\boldsymbol{B}^2$ aus den hier angestellten Betrachtungen hervorgeht. Behandelt man jene Gleichung als Congruenz nach $(\mathrm{mod.}\,7)$, so hat man durch Multiplication mit 2, und wenn man $-1$ statt 6 schreibt, $2\sigma_0 - \sigma_1 - \sigma_3 \equiv 2q^2\;(\mathrm{mod.}\,7)$, d. h. mit Berücksichtigung des obigen Werthes von $\boldsymbol{A}$, $2\boldsymbol{A} \equiv 2q^2$, $\boldsymbol{A} \equiv q^2\;(\mathrm{mod.}\,7)$. Wenn also $q = 7n + 2$, so ist $\boldsymbol{A} \equiv 4$, und wenn $q = 7n + 4$, so ist $\boldsymbol{A} \equiv 16 \equiv 2\;(\mathrm{mod.}\,7)$. Es könnte auf den ersten Anblick befremden, daß von den sechs Resten, welche überhaupt eine nicht durch 7 theilbare Zahl $(\mathrm{mod.}\,7)$ lassen kann, jedesmal nur einer derselben zur Bestimmung von $\boldsymbol{A}$ auftritt; aber es ist zu bedenken, daß das Quadrat von $\boldsymbol{A}$ schon \emph{a priori} nach dem Modul 7 bestimmt ist, indem aus der Gleichung $q = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$ die Congruenz $\boldsymbol{A}^2 \equiv q\;(\mathrm{mod.}\,7)$ folgt; für $q = 7n + 2$ kann also überhaupt \Pg{37:121}nur $\boldsymbol{A} \equiv \pm 4$ und für $q = 7n + 4$ kann überhaupt nur $\boldsymbol{A} \equiv \pm 2 \;(\mathrm{mod.}\,7)$ sein. Das vorhin gefundene Resultat lehrt nun, daß, wenn man $\boldsymbol{A}$ nach der Methode dieses Paragraphen bestimmt, in den eben geschriebenen Congruenzen nicht das untere, sondern stets das obere Zeichen genommen werden muß; für $q = 7n + 2$ wird sich demnach $\boldsymbol{A}$ als positiv oder negativ ergeben, je nachdem es, abgesehn vom Zeichen, $\equiv 4$ oder $\equiv 3 \;(\mathrm{mod.}\,7)$ ist, und für $q = 7n + 4$ wird sich $\boldsymbol{A}$ mit positivem oder negativem Zeichen ergeben, je nachdem es, abgesehn vom Zeichen, $\equiv 2$ oder $\equiv 5 \;(\mathrm{mod.}\,7)$ ist.

Ich verweile nicht bei Bemerkungen, welche denen in der zweiten Hälfte des §.~4. analog sind, sondern gehe zu der Bestimmung von $\boldsymbol{A}$ durch eine einfache Congruenz $(\mathrm{mod.}\,q)$ über.

\Sec{§.~10.}{§ 10}

Da sich nach den zwischen den sieben Anzahlen $\sigma$ gefundenen Relationen $\varphi(u)$ für jeden Werth von $u$ auf $\sigma_0 + \sigma_1(u + u^2 + u^4) + \sigma_3(u^3 + u^5 + u^6)$ reducirt, so hat man, mit Rücksicht auf die Congruenz $f^7 \equiv 1 \;(\mathrm{mod.}\,q)$:
\begin{align*}
\varphi(f) &\equiv \varphi(f^2) \equiv \varphi(f^4) \equiv \sigma_0 + \sigma_1 \varTheta + \sigma_3 \varTheta', \\
\varphi(f^3) &\equiv \varphi(f^5) \equiv \varphi(f^6) \equiv \sigma_0 + \sigma_1 \varTheta' + \sigma_3 \varTheta \;(\mathrm{mod.}\,q),
\end{align*}
wenn der Kürze wegen
\[ f + f^2 + f^4 \equiv \varTheta, \qquad f^3 + f^5 + f^6 \equiv \varTheta' \]
gesetzt wird. Es zeigt sich leicht, daß $\varTheta + \varTheta' \equiv -1$ und $(\varTheta - \varTheta')^2 \equiv -7 \;(\mathrm{mod.}\,q)$ ist; es ist also $\varTheta - \varTheta'$ eine Wurzel der Congruenz $v^2 \equiv -7 \;(\mathrm{mod.}\,q)$. Mittels der im vorigen Paragraphen gefundenen Werthe von $\boldsymbol{A}$ und $\boldsymbol{B}$ erhält man demnach
\begin{gather*}
\varphi(f) \equiv \boldsymbol{A} + \boldsymbol{B}v, \qquad \varphi(f^3) \equiv \boldsymbol{A} - \boldsymbol{B}v, \quad \mathrm{also} \\
2\boldsymbol{A} \equiv \varphi(f) + \varphi(f^3), \qquad 2\boldsymbol{B}v \equiv \varphi(f) - \varphi(f^3).
\end{gather*}
Übrigens wird zur Ableitung des hier besonders wichtigen Resultats $2\boldsymbol{A} \equiv \varphi(f) + \varphi(f^3)$ die Kenntniß der Congruenz $(\varTheta - \varTheta')^2 \equiv -7$ nicht erfordert, sondern man reicht schon mit $\varTheta + \varTheta' \equiv -1$ aus, denn durch Addition der obigen Congruenzen erhält man $\varphi(f) + \varphi(f^3) \equiv 2\sigma_0 + \sigma_1(\varTheta + \varTheta') + \sigma_3(\varTheta' + \varTheta) \equiv 2\sigma_0 - \sigma_1 - \sigma_3 = 2\boldsymbol{A}$. Es kommt jetzt auf die Bestimmung von $\varphi(f)$ und $\varphi(f^3)$ $(\mathrm{mod.}\,q)$ an.

Setzt man wiederum $1 + y\eta_1 + z\eta_2 \equiv \boldsymbol{F}(\zeta)$, so ist
\[ \EISsum \boldsymbol{F}(\zeta)^{\nu e} \equiv \sigma_0 + \sigma_1 f^{\nu} + \sigma_2 f^{2\nu} + \EISdots{4} + \sigma_6 f^{6\nu} \equiv \varphi(f^{\nu}), \]
wie aus der Bedeutung von $\sigma_0$, $\sigma_1$ u. s. w. hervorgeht; man kann also $\varphi(f^{\nu})$ durch die Summe $\EISsum \boldsymbol{F}(\zeta)^{\nu e}$ ersetzen.

\leavevmode \Pg{37:122}Der Grad des allgemeinen Gliedes dieser Summe in Bezug auf $y$ und $z$ ist $\nu e = \frac{1}{7}(q^3 - 1)\nu$; um diesen Grad möglichst zu erniedrigen, ordne man $\nu e$ nach Potenzen von $q$, deren Coëfficienten nicht negative ganze Zahlen $< q$ sind, $\nu e = \alpha + \beta q + \gamma q^2$, so daß gewissermaßen $\gamma\beta\alpha$ die Ziffern von $\nu e$ in einem Zahlensystem mit der Basis $q$ sind. Wenn man nun $\boldsymbol{F}(\zeta^q)$ für $\boldsymbol{F}(\zeta)^q$ und $\boldsymbol{F}(\zeta^{q^2})$ für $\boldsymbol{F}(\zeta)^{q^2}$ substituirt und noch der Kürze wegen $\boldsymbol{F}(\zeta) = 1 + y\eta_1 + z\eta_2 = k$, $\boldsymbol{F}(\zeta^q) \equiv 1 + y\eta_q + z\eta_{2q} = k'$, $\boldsymbol{F}(\zeta^{q^2}) \equiv 1 + y\eta_{q^2} + z\eta_{2q^2} = k''$ setzt, so erhält man
\begin{align*}
\boldsymbol{F}(\zeta)^{\nu e} &= \boldsymbol{F}(\zeta)^{\alpha+\beta q+\gamma q^2} \equiv k^{\alpha}k'^{\beta}k''^{\gamma}, \ \text{also} \\
\EISsum \boldsymbol{F}(\zeta)^{\nu e} &\equiv \varphi(f^{\nu}) \equiv \EISsum k^{\alpha}k'^{\beta}k''^{\gamma} \;(\mathrm{mod.}\,q).
\end{align*}

Wenn in Bezug auf eine ganze Function $\psi(y, z)$ von zwei Variabeln $y$ und $z$, als allgemeines Glied die doppelte Summation über alle Werthe von $y$ und $z$ aus der Reihe 0, 1, 2, 3, \EISdots{4}\, $q - 1$ ausgeführt werden soll und der Rest der Doppelsumme $(\mathrm{mod.}\,q)$ gesucht wird, so braucht man nur diejenigen Terme der ganzen Function $\psi(y, z)$ beizubehalten, in welchen sowohl der Exponent von $y$ als der Exponent von $z$ durch $q - 1$ theilbar ist, ohne Null zu sein: denn es ist $\EISsum\EISsum y^{\mu} z^{\mu'} = \EISsum y^{\mu} \pdot \EISsum z^{\mu'}$ durch $q$ theilbar, so oft einer der beiden Exponenten $\mu$ oder $\mu'$ (oder gar beide) \emph{nicht} durch $q - 1$ theilbar ist; auch dann, wenn einer der beiden Exponenten $= 0$ ist; dagegen wenn $\mu$ und $\mu'$ positiv und beide durch $q - 1$ theilbar sind, so ist $\EISsum\EISsum y^{\mu} z^{\mu'} \equiv (q - 1)(q - 1) \equiv + 1 \;(\mathrm{mod.}\,q)$; und daher ist überhaupt $\EISsum \psi(y, z) \equiv$ der Summe aller derjenigen Coëfficienten in $\psi(y, z)$, für welche der Exponent der zugehörigen Potenz von $y$ sowohl, als auch der von $z$, $> 0$ und $\equiv 0$ $(\mathrm{mod.}\,q - 1)$ ist, d. h. $\EISsum \psi(y, z) \equiv$ der Summe der Coëfficienten von
\[ y^{q-1} z^{q-1}, \quad y^{2(q-1)} z^{q-1}, \quad y^{(q-1)} z^{2(q-1)}, \quad y^{2(q-1)} z^{2(q-1)}, \quad \text{u. s. w.} \]
in $\psi(y, z)$.\footnote{Ähnliches für ganze Functionen von $n$ Variabeln bei $n$facher Summation.} Diese Terme sind von der Ordnung $2(q - 1)$, oder von höherer Ordnung; wenn nun der Grad von $\psi(y, z)$ noch unter $2(q - 1)$ liegt, so ist $\EISsum \psi(y, z) \equiv 0 \;(\mathrm{mod.}\,q)$. Dieser letztere Fall findet für unsere obigen Summen Statt, wenn $\alpha + \beta + \gamma < 2(q - 1)$ ist.

Die Werthe von $\alpha$, $\beta$, $\gamma$ werden auf folgende Weise gefunden. Setzt man $\nu \equiv \nu' q$, $\nu' \equiv \nu'' q \;(\mathrm{mod.}\,7)$, woraus wiederum $\nu'' \equiv \nu q \;(\mathrm{mod.}\,7)$ folgt, und nimmt hierbei $\nu$, $\nu'$, $\nu''$ alle drei $< 7$ an, so hat man
\begin{align*}
\tfrac{1}{7}(\nu q^3 - 1\Sic{263}) &= \tfrac{1}{7}(\nu q^3 - \nu' q) + \tfrac{1}{7}(\nu' q - \nu) &&= q \cdot \tfrac{1}{7}(\nu q^2 - \nu') + \tfrac{1}{7}(\nu' q - \nu), \\
\tfrac{1}{7}(\nu q^2 - \nu') &= \tfrac{1}{7}(\nu q^2 - \nu'' q) + \tfrac{1}{7}(\nu'' q - \nu') &&= q \cdot \tfrac{1}{7}(\nu q - \nu'') + \tfrac{1}{7}(\nu'' q - \nu'),
\end{align*}
\Pg{37:123}demnach $\alpha = \frac{1}{7}(\nu' q - \nu)$, $\beta = \frac{1}{7}(\nu'' q - \nu')$, $\gamma = \frac{1}{7}(\nu q - \nu'')$; bildet man nun die Summe $\alpha + \beta + \gamma$, auf welche es hier besonders ankommt, so erhält man $\alpha + \beta + \gamma = \frac{1}{7}\{(\nu' + \nu'' + \nu)q - (\nu + \nu' + \nu'')\} = \frac{1}{7}(\nu + \nu' + \nu'')(q - 1)$. Wie man sieht, sind $\nu$, $\nu'$, $\nu''$ entweder die drei quadratischen Reste (mod. 7), oder die drei quadratischen Nichtreste $< 7$, in irgend einer Reihenfolge; die Summe der Reste $1 + 2 + 4$ ist 7, die Summe der Nichtreste $3 + 5 + 6 = 14$, daher $\alpha + \beta + \gamma = q - 1$ oder $= 2(q - 1)$, je nachdem $\nu$ quadratischer Rest oder Nichtrest (mod. 7) ist. In Verbindung mit den obigen Betrachtungen folgt hieraus, daß $\varphi(f)$, $\varphi(f^2)$ und $\varphi(f^4)$ alle drei durch $q$ theilbar sind; für die drei übrigen Werthe von $\nu$ wird $\varphi(f^\nu) \equiv$ dem Coëfficienten von $y^{q-1} z^{q-1}$ in $k^\alpha k'^\beta k''^\gamma$. Man könnte nun diesen Coëfficienten suchen; aber man stößt hierbei auf Schwierigkeiten, indem die Masse von Gliedern, aus welchen er besteht, so viel ich sehe, keiner einfachen Summation fähig ist; auch will ich den Leser nicht durch Aufzählung der vergeblichen Versuche ermüden, welche ich zur Auffindung eines einfachen Ausdrucks für den in Rede stehenden Coëfficienten angestellt habe, sondern gehe zu einer andern Methode über, durch welche diese Schwierigkeit, wenn nicht überwunden, so doch umgangen wird. Es hat auch übrigens nichts Überraschendes, daß ein Ausdruck, welcher an sich nicht einfach dargestellt werden kann, einen Rest $(\mathrm{mod.}\,q)$ giebt, der allerdings auf anderem Wege eine einfache Darstellung zuläßt.

\Sec{§.~11.}{§ 11}

Eliminirt man aus den drei Congruenzen
\[ k \equiv 1 + y\eta_1 + z\eta_2, \qquad k' \equiv 1 + y\eta_q + z\eta_{2q}, \qquad k'' \equiv 1 + y\eta_{q^2} + z\eta_{2q^2} \]
die beiden Variabeln $y$ und $z$, so erhält man eine lineäre Relation zwischen $k$, $k'$ und $k''$; nämlich $k + k' + k'' \equiv 3$, vermöge welcher $k'' \equiv 3 - k - k' \;(\mathrm{mod.}\,q)$ gesetzt werden kann, indem $\eta_1 + \eta_q + \eta_{q^2} = \eta_2 + \eta_{2q} + \eta_{2q^2} = \eta_1 + \eta_2 + \eta_4 = 0$ ist. Hiernach wird $\EISsum k^\alpha k'^\beta k''^\gamma \equiv \EISsum k^\alpha k'^\beta (3 - k - k')^\gamma = \boldsymbol{S}$. Entwickelt man $(3 - k - k')^\gamma$ nach Potenzen von $k$ und $k'$ und setzt irgend einen Term dieser Entwickelung $= \varDelta \cdot k^\delta k'^\varepsilon$, wo also $\delta$ und $\varepsilon$ beide nicht negativ sind und ihre Summe $\delta + \varepsilon \leqq \gamma$ ist, so besteht die Summe $\boldsymbol{S}$ aus lauter Termen von der Form $\varDelta \cdot \EISsum k^{\alpha+\delta} k'^{\beta+\varepsilon}$. Ich behaupte nun, daß von allen diesen Termen, deren Inbegriff durch $\varDelta \cdot \boldsymbol{T}$ bezeichnet sein mag, so daß $\boldsymbol{T} = \EISsum k^{\alpha+\delta} k'^{\beta+\varepsilon}$, nur derjenige beizubehalten ist, für welchen $\alpha + \delta = q - 1$ und zugleich $\beta + \varepsilon = q - 1$, indem für alle übrigen $\boldsymbol{T} \equiv 0 \;(\mathrm{mod.}\,q)$ ist. Wenn zuerst $(\alpha + \delta) + (\beta + \varepsilon) < 2(q - 1)$ ist, so hat man nach dem Obigen sofort $\boldsymbol{T} \equiv 0 \;(\mathrm{mod.}\,q)$; die Summe beider \Pg{37:124}Exponenten $\alpha+\delta$ und $\beta+\varepsilon$ kann nie größer als $2(q-1)$ werden, denn $\delta+\varepsilon \leqq \gamma$ giebt $\alpha+\delta+\beta+\varepsilon \leqq \alpha+\beta+\gamma$, welches letztere, wie wir gesehen haben, nur $=q-1$ oder $=2(q-1)$; es bleibt also nur noch der Fall zu betrachten, wenn die Summe beider Exponenten $=2(q-1)$ ist; was dann Statt finden kann, wenn $\alpha+\beta+\gamma=2(q-1)$ ist, also für $\nu=3, 5, 6$. In diesem Falle sind die folgenden drei Annahmen möglich: 1) $\alpha+\delta>q-1$, $\beta+\varepsilon<q-1$, 2) $\alpha+\delta<q-1$, $\beta+\varepsilon>q-1$, 3) $\alpha+\delta=q-1$, $\beta+\varepsilon=q-1$. Für die erste Annahme setze man $\alpha+\delta=q+\varkappa$, für die zweite $\beta+\varepsilon=q+\varkappa$, wo $0\leqq\varkappa<q$; im ersten Falle hat man $k^{\alpha+\delta}=k^{\varkappa+q}\equiv k^{\varkappa}k'$, also $\boldsymbol{T}\equiv\EISsum k^{\varkappa}k'^{\beta+\varepsilon+1}$; hier ist die Summe der Exponenten $\varkappa$ und $\beta+\varepsilon+1$ wiederum $<2(q-1)$, also $\boldsymbol{T}\equiv 0$, denn offenbar ist $\alpha+\delta<2(q-1)$, also $\varkappa<q-2$, ferner $\beta+\varepsilon+1<q$, folglich $\varkappa+\beta+\varepsilon+1<2q-2$. Im zweiten Falle, wenn $\beta+\varepsilon=q+\varkappa>q-1$, hat man $k'^{\beta+\varepsilon}\equiv k'^{\varkappa}k''$, $\boldsymbol{T}\equiv\EISsum k^{\alpha+\delta}k'^{\varkappa}k''$, und hier ist ebenfalls die Summe der drei Exponenten $\alpha+\delta$, $\varkappa$ und $1$ kleiner als $2(q-1)$, mithin $\boldsymbol{T}\equiv 0$. Es bleibt also schließlich, wie oben behauptet, der Werth von $\boldsymbol{T}$ nur für die Combination $\alpha+\delta=q-1$, $\beta+\varepsilon=q-1$ zu betrachten und man hat
\[ \boldsymbol{S} \equiv \varDelta\cdot\EISsum k^{q-1}k'^{q-1}, \]
wo $\varDelta$ den Coëfficienten von $k^{\delta}k'^{\varepsilon}=k^{q-1-\alpha}k'^{q-1-\beta}$ in der Entwicklung von $(3-k-k')^{\gamma}$ bedeutet, während $\alpha+\beta+\gamma=2(q-1)$, also
\[ \gamma = (q-1-\alpha)+(q-1-\beta) \]
ist. Da das Glied, als dessen Coëfficient $\varDelta$ erscheint, von der Ordnung $\gamma$, also von der Ordnung des zu entwickelnden Ausdruckes selbst ist, so braucht man bloß $(-k-k')^{\gamma}$ zu entwickeln und kann die Constante 3, welche bloß in Gliedern niederer Ordnung vorkommt, weglassen; der binomische Satz giebt dann $\varDelta=(-1)^{\gamma}\dfrac{\gamma!}{(q-1-\alpha)!(q-1-\beta)!}$, wofür man auch $\alpha!\beta!\gamma!$ setzen kann.

Es bleibt noch die Summe $\EISsum k^{q-1}k'^{q-1}\;(\mathrm{mod.}\,q)$ zu untersuchen. Der Coëfficient von $y^{q-1}z^{q-1}$ in $k^{q-1}k'^{q-1}$ stimmt mit dem Coëfficienten desselben Potenzproducts in $(y\eta_1+z\eta_2)^{q-1}\cdot(y\eta_q+z\eta_{2q})^{q-1}$ überein; nun ist in Hinsicht auf die Coëfficienten
\begin{gather*}
(y\eta_1+z\eta_2)^{q-1} \equiv \frac{y^{q}\eta_1^{q}+z^{q}\eta_2^{q}}{y\eta_1+z\eta_2} \equiv y^{q-1}\eta_1^{q-1}-y^{q-2}z\eta_1^{q-2}\eta_2+y^{q-3}z^{2}\eta_1^{q-3}\eta_2^{2}-\mathrm{etc.}\\
\qquad\qquad\qquad\qquad\qquad\qquad\qquad\qquad \EISdots{4}+z^{q-1}\eta_2^{q-1}\;(\mathrm{mod.}\,q),\ \ \mathrm{ebenso}\\
(y\eta_q+z\eta_{2q})^{q-1} \equiv y^{q-1}\eta_q^{q-1}-y^{q-2}z\eta_q^{q-2}\eta_{2q}+y^{q-3}z^{2}\eta_q^{q-3}\eta_{2q}^{2}-\EISdots{4}+z^{q-1}\eta_{2q}^{q-1},
\end{gather*}
folglich ist $\EISsum k^{q-1}k'^{q-1}\equiv$ dem Coëfficienten von $y^{q-1}z^{q-1}$ in dem Producte der beiden eben geschriebenen Reihen, also
\Pg{37:125}%
\begin{gather*}
\EISsum k^{q-1}k'^{q-1} \\
\equiv \eta_1^{q-1}\cdot\eta_{2q}^{q-1} + \eta_1^{q-2}\eta_2\cdot\eta_q\eta_{2q}^{q-2} + \eta_1^{q-3}\eta_2^2\cdot\eta_q^2\eta_{2q}^{q-3} + \EISdots{4} + \eta_2^{q-1}\cdot\eta_q^{q-1} \equiv \frac{\eta_1^q\eta_{2q}^q - \eta_2^q\eta_q^q}{\eta_1\eta_{2q} - \eta_2\eta_q}, \\
(\eta_1\eta_{2q} - \eta_2\eta_q)\EISsum k^{q-1}k'^{q-1} \equiv \eta_1^q\eta_{2q}^q - \eta_2^q\eta_q^q \equiv \eta_q\eta_{2q^2} - \eta_{2q}\eta_{q^2},
\end{gather*}
nämlich $\EISsum k^{q-1}k'^{q-1} \equiv \frac{\eta_1\eta_2 - \eta_4^2}{\eta_1\eta_4 - \eta_2^2}$ für $q = 7n+2$, und $\equiv \frac{\eta_4^2 - \eta_1\eta_2}{\eta_1^2 - \eta_2\eta_4}$ für $q = 7n+4$, wenn man den Begriff der Congruenz auch auf Quotienten ausdehnen will, in der Weise, daß $\boldsymbol{P} \equiv \frac{\boldsymbol{Q}}{\boldsymbol{R}}$ nichts anderes bedeutet, als $\boldsymbol{R}\boldsymbol{P} \equiv \boldsymbol{Q}$; nur darf hierbei nicht $\boldsymbol{R} \equiv 0$ sein. Die eben gefundenen Ausdrücke vereinfachen sich, wenn man bemerkt, daß immer $(a+b)^2 - (\varrho a + \varrho^2 b)(\varrho^2 a + \varrho b) = 2ab - (\varrho^2 + \varrho^4)ab = 3ab$ für irgend zwei Größen $a$ und $b$ ist. Wenn nun von den drei Verbindungen $\eta_1$, $\eta_2$, $\eta_4$ irgend eine derselben $= a+b$ gesetzt wird, so sind die beiden andern von der Form $\varrho a + \varrho^2 b$ und $\varrho^2 a + \varrho b$, wobei $ab = 7$ ist; hiernach findet man $\eta_1^2 - \eta_2\eta_4 = \eta_2^2 - \eta_1\eta_4 = \eta_4^2 - \eta_1\eta_2 = 3ab = 21$, demnach ist $\EISsum k^{q-1}k'^{q-1} \equiv 1 \;(\mathrm{mod.}\,q)$.

Endlich ergiebt sich also aus allen diesen Betrachtungen $\varphi(f^\nu) \equiv \boldsymbol{S} \equiv \varDelta \equiv \frac{(-1)^\gamma\gamma!}{(q-1-\alpha)!(q-1-\beta)!} \equiv \alpha!\beta!\gamma! \;(\mathrm{mod.}\,q)$ für $\nu = 3$, 5 oder 6, und da oben für $\boldsymbol{A}$ in der Darstellung $q = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$ die Congruenz $2\boldsymbol{A} \equiv \varphi(f) + \varphi(f^3)$ gefunden worden war, $\varphi(f)$ aber $\equiv 0$ ist, so hat man jetzt $2\boldsymbol{A} \equiv \frac{(-1)^\gamma\gamma!}{(q-1-\alpha)!(q-1-\beta)!} \;(\mathrm{mod.}\,q)$. Um das in dieser Congruenz enthaltene Theorem in seiner definitiven Gestalt aufstellen zu können, muß man die Werthe von $\alpha$, $\beta$, $\gamma$ in der Entwickelung $\nu e = \alpha + \beta q + \gamma q^2$ für irgend einen der drei Werthe $\nu = 3$, 5 oder 6 berechnen. Dies geschieht nach der oben angegebenen Methode. Z. B. für $\nu = 3$ wird: 1) Wenn $q = 7n+2$ ist, $2\nu' \equiv 3$, $2\nu'' \equiv \nu' \;(\mathrm{mod.}\,7)$, $\nu' = 5$, $\nu'' = 6$, $\nu'q - \nu = 5q - 3 = 7(5n+1)$, $\nu''q - \nu' = 6q - 5 = 7(6n+1)$, $\nu q - \nu'' = 3q - 6 = 7\pdot 3n$, also $\alpha = 5n+1$, $\beta = 6n+1$, $\gamma = 3n$, $q-1-\alpha = 2n$, $q-1-\beta = n$; da $q$ ungerade, so ist $7n = q-2$, also $3n$ ebenfalls ungerade, daher $(-1)^\gamma = (-1)^{3n} = -1$, und folglich $2\boldsymbol{A} \equiv \frac{-(3n)!}{(2n)!n!} \equiv -\frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n} \;(\mathrm{mod.}\,q)$. Wenn 2) $q = 7n+4$, so hat man $4\nu' \equiv 3$, $4\nu'' \equiv \nu' \;(\mathrm{mod.}\,7)$ zu setzen, woraus $\nu' = 6$, $\nu'' = 5$, $7\alpha = \nu'q - \nu = 6q - 3 = 7(6n+3)$, $7\beta = \nu''q - \nu' = 5q - 6 = 7(5n+2)$, $7\gamma = \nu q - \nu'' = 3q - 5 = 7(3n+1)$; $n$ ist hier ebenfalls ungerade, also $\gamma = 3n+1$ gerade; ferner ist $q-1-\alpha = 7n+3-(6n+3) = n$, $q-1-\beta = 7n+3-(5n+2) = 2n+1$, folglich kommt $2\boldsymbol{A} \equiv \frac{(3n+1)!}{n!(2n+1)!} \equiv \frac{(3n+1)3n(3n-1)\EISdots{4}(2n+2)}{1\pdot 2\pdot 3\EISdots{4}n} \;(\mathrm{mod.}\,q)$. Diese Resultate können nun mit \Pg{37:126}den in §.~9 über das Vorzeichen von $\boldsymbol{A}$ gemachten Bemerkungen zu den beiden folgenden, wie ich glaube, ganz neuen Theoremen vereinigt werden.

„Setzt man für eine ungerade Primzahl $q = 7n + 2$, $q = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$, so wird $\boldsymbol{A}$ durch die Congruenz $2\boldsymbol{A} \equiv -\frac{3n(3n-1)(3n-2)\EISdots{4}(2n+1)}{1\pdot 2\pdot 3\EISdots{4}n}\;(\mathrm{mod.}\,q)$ bestimmt, und es ergiebt sich aus dieser Congruenz der Werth von $\boldsymbol{A}$ mit positivem oder negativem Vorzeichen, je nachdem $\boldsymbol{A}$, selbst abgesehn vom Zeichen, von der Form $7m + 4$ oder $7m + 3$ ist; die umgekehrte Regel gilt für $2\boldsymbol{A} \equiv +\frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n}$.”

„Ist $q$ eine Primzahl $7n + 4$, und wird ebenfalls $q = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$ gesetzt, so hat man $2\boldsymbol{A} \equiv \frac{(3n+1)3n(3n-1)\EISdots{4}(2n+2)}{1\pdot 2\pdot 3\EISdots{4}n}\;(\mathrm{mod.}\,q)$, und hieraus wird $\boldsymbol{A}$ positiv oder negativ, je nachdem es, abgesehn vom Zeichen, die Form $7m + 2$ oder $7m + 5$ hat.”

Diese beiden Sätze vervollständigend, gesellt sich zu ihnen dasjenige Theorem, welches \emph{Jacobi} vor einer langen Reihe von Jahren schon im zweiten Bande dieses Journals ohne Beweis publicirt hat; es betrifft die Primzahlen $7n + 1$ und lautet wie folgt:

„Wenn die Primzahl $q = 7n + 1 = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$ ist, so ist
\[ 2\boldsymbol{A} \equiv \frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n}\;(\mathrm{mod.}\,q), \]
und hieraus ergiebt sich $\boldsymbol{A} \equiv 1\;(\mathrm{mod.}\,7)$, so daß $\boldsymbol{A}$ positiv oder negativ sein wird, je nachdem sein absoluter Werth $\equiv 1$ oder $\equiv 6\;(\mathrm{mod.}\,7)$ ist.”

Von diesem lezteren\Sic{264} Theoreme sehe ich mich veranlaßt, meinen eigenen Beweis zurückzuhalten, weil der Entdecker des Satzes denselben ebenfalls bewiesen, seinen Beweis aber noch nicht publicirt hat.

Sonach kann man also für sämmtliche Primzahlen $q$, ohne Ausnahme, welche sich überhaupt durch die Form $\boldsymbol{A}^2 + 7\boldsymbol{B}^2$ darstellen lassen; den Werth von $\boldsymbol{A}$ durch directe Operationen bestimmen; und zwar ist, wenn die gefundenen Sätze kurz zusammengestellt werden:
\begin{align*}
q &= 7n+1, & 2\boldsymbol{A} &\equiv \frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n}\;(\mathrm{mod.}\,q), & \boldsymbol{A} &\equiv 1\;(\mathrm{mod.}\,7);\\
q &= 7n+2, & 2\boldsymbol{A} &\equiv \frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n}\;(\mathrm{mod.}\,q), & \boldsymbol{A} &\equiv 3\;(\mathrm{mod.}\,7);\\
q &= 7n+4, & 2\boldsymbol{A} &\equiv \frac{(3n+1)3n\EISdots{4}(2n+2)}{1\pdot 2\EISdots{4}n}\;(\mathrm{mod.}\,q), & \boldsymbol{A} &\equiv 2\;(\mathrm{mod.}\,7).
\end{align*}

\par\Needspace{24\baselineskip}%
\Paper{E41}{19}{Über die Irreductibilität und einige andere Eigenschaften der Gleichung, von welcher die Theilung der ganzen Lemniscate abhängt.}{(Von Herrn Dr. \emph{G. Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~160--179 (\emph{Mathematische Werke}, no.~34)}{Crelle 39 (1850)}{Über die Irreductibilität und einige andere Eigenschaften der Gleichung, von welcher die Theilung der ganzen Lemniscate abhängt.}%
\EIShyph{german}%
\par\Needspace{5\baselineskip}%
\Pg{39:160}%
\Keep\Sec{§.~1.}{§ 1}

Unter den elliptischen Functionen, welche wegen der Willkürlichkeit des elliptischen Moduls ein unendliches Gebiet von transcendenten Functionen umfassen, giebt es eine gewisse Classe, welche, neben den allgemeinen von \emph{Jacobi} und \emph{Abel} aufgestellten Eigenschaften aller elliptischen Functionen, noch besondere characteristische Eigenthümlichkeiten besitzt, durch die sie in sehr nahe Beziehung mit der Zahlentheorie versetzt wird, namentlich mit der Theorie der zweigliedrigen complexen ganzen Zahlen, welche aus den binären quadratischen Formen mit negativer Determinante entspringen. Es sind hiermit diejenigen elliptischen Functionen gemeint, von denen \emph{Jacobi,} seiner Bezeichnungsweise gemäß, sagt:

„Daß bei ihnen der Modul durch die Transformation in sein Complement, oder auch in sich selbst zurückkehrt,”

und die sich auch als solche bezeichnen lassen,

„Welche eine complexe Periodicität und eine complexe Multiplication besitzen.”

Unter einer complex periodischen Function ist hier eine solche zu verstehen, welche unverändert bleibt, wenn ihr Argument um ein beliebiges \emph{complexes} ganzes Vielfache einer gewissen Größe, des Moduls der Periodicität, vermehrt wird. Der Character der complexen Multiplication, auf welchen auch schon \emph{Abel} und \emph{Jacobi} aufmerksam gemacht haben (Gegenw. Journal 3. Bd. S. 181, 195) besteht darin, daß die Function für ein \emph{complexes} ganzes Vielfache des Arguments sich algebraisch in die Function des einfachen Arguments ausdrücken läßt, während dies im \emph{Allgemeinen} bei den elliptischen Functionen nur für einen \emph{reellen} ganzen Werth des Multiplicators des Arguments gültig ist. Jede der in dieser Classe enthaltenen elliptischen Functionen entspricht einer anderen Gattung von complexen Zahlen; die lemniscatischen \Pg{39:161}Functionen, welche allen andern unter ihnen vorangehen, entsprechen den von \emph{Gauß} eingeführten complexen ganzen Zahlen von der Form $a + b\sqrt{-1}$.

Auf alle hier besonders hervorgehobenen Functionen lassen sich ferner, in Rücksicht auf ihre Theilung, die \emph{Gauß}ischen Principien der Kreistheilung mit größerer oder geringerer Leichtigkeit anwenden\footnote{Die Theilung, welche hier gemeint wird, ist nicht mit der allgemeinen Theilung für ein unbestimmtes Argument zu verwechseln, für welche \emph{Jacobi} die Fundamentalformeln aufgestellt hat.}. Daß dies bei den lemniscatischen Functionen (und mit diesen haben wir es zunächst nur zu thun) möglich ist, hat schon \emph{Gauß} in seinen „Disquisitiones Arithm.” angedeutet. \emph{Abel,} indem er die Elemente\footnote{3. Band dieses Journals S. 162. Vergl. auch \emph{Dirichlet} im 24. Band dieses Journals S. 366.} der Lemniscatentheilung aufstellte, begnügte sich damit, die algebraische Auflösbarkeit der Gleichungen zu zeigen, von denen die Theilung abhängt, ohne näher in den speciellen Character der Resultate und deren Verknüpfung mit andern Gebieten der Mathematik einzugehen. Im Grunde erscheint bei \emph{Abel} der vorliegende Fall nur als Beispiel für seine allgemeine Theorie der algebraisch lösbaren Gleichungen (4. Band dieses Journals Seite 131), und es wird daher die Untersuchung nicht weiter verfolgt, als sie sich für alle algebraischen Gleichungen durchführen läßt, in denen jede Wurzel als rationale Function einer Wurzel dargestellt werden kann.

Indem ich zuerst von den biquadratischen Resten aus auf diesen Gegenstand geführt wurde, habe ich in die von \emph{Abel} ihren Grundzügen nach gegebene Theorie weiter einzudringen und namentlich dieselbe für zahlentheoretische Anwendungen fruchtbar zu machen gesucht. Als erstes Resultat dieser Untersuchungen ergaben sich meine neueren Beweise des biquadratischen Fundamentaltheorems. Die ferneren Ergebnisse meiner Forschungen erlaube ich mir hier und in einigen folgenden Abhandlungen den Freunden der Wissenschaft vorzulegen.

Ehe ich zu dem eigentlichen Gegenstand übergehe, wird es gut sein, auf eine allgemeine Schwierigkeit aufmerksam zu machen, mit welcher man in diesen Gebieten stets zu kämpfen hat. Es giebt sehr viele Sätze bei den elliptischen Functionen, welche eine bloße \emph{Möglichkeit} behaupten, so zu sagen bloße Existenzsätze, und welche nicht den individuellen Character des Resultats erkennen lassen. So weiß man z. B., daß sich die elliptischen Functionen eines vielfachen Arguments in die des einfachen ausdrücken lassen, und zwar \Pg{39:162}algebraisch; man weiß, daß die von \emph{Jacobi} zwischen den beiden Moduln bei der Transformation aufgestellte Gleichung eine algebraische ist; man weiß, daß jede Wurzel der Gleichung für die Theilung der Lemniscate einer rationalen Function irgend einer andern Wurzel gleich ist, u. s. w.: fragt man aber nach der speciellen Art der Zusammensetzung dieser und ähnlicher algebraischer oder rationaler Ausdrücke, und verlangt man dieselben namentlich in einer solchen fertigen Form, welche sich zum weitern Fortschließen benutzen läßt, so bleibt die Theorie meistens die Antwort schuldig; in noch höherem Grade zeigt sich dieser Umstand, wenn man über die elliptischen Functionen hinaus zu andern Transcendenten fortschreitet. Ja noch mehr, in besonderer Rücksicht auf unseren Gegenstand: man kennt nicht einmal die Gleichung selbst, von der die Lemniscatentheilung abhängt und welche man doch auflösen soll; man weiß nur, daß sie überhaupt existirt; man kennt ihren Grad und einen gewissen Algorithmus, um sie zu bilden, wenn der Divisor \emph{numerisch} gegeben ist: ganz anders ist dies bei der Kreistheilung, wo die aufzulösende Gleichung $\frac{x^p - 1}{x - 1} = 0$ gleich von vorn herein vollständig gegeben ist, und wo die Relationen zwischen ihren Wurzeln ebenfalls vollkommen bekannt sind, indem jede Wurzel sich als Potenz einer von ihnen ausdrücken läßt. Bei vielen Untersuchungen ist es freilich hinreichend, überhaupt nur zu wissen, daß sich eine Größe in eine gewisse andere Größe algebraisch u. s. w. ausdrücken läßt, ohne näher das \emph{Wie?} zu kennen. Wo Dies jedoch nicht ausreicht, da könnte man zwei Wege einschlagen. Einmal könnte man sich bemühen, den angeregten Mangel, wenn es überhaupt ein solcher ist, zu ergänzen; ich habe aber diesen Weg bald verlassen, weil ich auf demselben nicht fortkommen konnte. Dann kann man aber auch nach solchen Principien forschen, welche möglichst fruchtbar sind und doch zugleich nur eine möglichst geringe, gleichsam an der Oberfläche bleibende Einsicht in diejenigen Beziehungen erheischen, welche man beim jetzigen Standpuncte der Wissenschaft nur ihrer bloßen Existenz nach anzuwenden vermag. Dies Letztere habe ich zu thun versucht, so weit es meine Kräfte erlaubten.

\Sec{§.~2.}{§ 2}

\emph{Gauß} eröffnet seine Untersuchungen über Kreistheilung mit dem Beweise der Irreductibilität der Gleichung $\frac{x^p - 1}{x - 1} = 0$ für den einfachsten Fall, wenn $p$, der Divisor, die Anzahl der Theile, eine (reelle pos.) Primzahl ist: \Pg{39:163}es möchte daher passend sein, die analoge Frage auch bei der Theilung der ganzen Lemniscate an die Spitze zu stellen. Dies wird den Hauptgegenstand vorliegender Abhandlung ausmachen.

Zuvor will ich ins Gedächtniß zurückrufen, was unter der Theilung der ganzen Lemniscate zu verstehen sei.

Man weiß, daß bei einer solchen Theilung für den Divisor, oder was ihm analog ist, eine ganze \emph{complexe} Zahl und im einfachsten Falle eine \emph{complexe} Primzahl\footnote{Also entweder eine solche von der Form $a + b\sqrt{-1}$, welche aus der Zerfällung einer reellen positiven Primzahl $p \equiv 1 \;(\mathrm{mod.}\,4)$ in die Form $p = (a + b\sqrt{-1})(a - b\sqrt{-1})$ entspringt; oder eine reelle Primzahl $\pm q$, welche, abgesehn vom Zeichen, $\equiv 3 \;(\mathrm{mod.}\,4)$ ist; beide Fälle werden vereinigt hier betrachtet; im ersten ist $p$, im zweiten $q^2$ die Norm.} genommen werden kann, welche an die Stelle der reellen positiven Primzahl als der Anzahl der Theile in der Kreistheilung tritt. Die geometrischen Schwierigkeiten, welche der Begriff einer solchen complexen Division darbietet, will ich hier bei Seite stellen (Vergl. \emph{Jacobi} im 19ten Bande dieses Journals Seite 314). In algebraischem Sinne hat man unter der ganzen Lemniscate oder ihrem Umfange denjenigen einfachsten Modul der Periodicität zu verstehen, welcher selbst und dessen ganze \emph{complexe} Vielfache dem Argumente der lemniscatischen Function hinzugefügt werden können, ohne den Werth dieser Function zu ändern; jener Modul der complexen Periodicität ist, wenn man $\int_{0}^{1} \frac{dx}{\sqrt{(1 - x^4)}} = \varpi$ setzt, nicht $4\varpi$, der Umfang der reellen geometrischen Lemniscate, sondern schon $(2 + 2i)\varpi$. Bezeichnet man denselben durch $\boldsymbol{C} = (2 + 2i)\varpi$, so bedeutet die Theilung der ganzen Lemniscate, für den complexen Divisor $m$ oder die Theilung derselben in $m$ gleiche Theile, nichts anderes, als die Auffindung derjenigen Werthe der lemniscatischen Function, welche zunächst dem Argumente $\frac{\boldsymbol{C}}{m}$ und dann auch den complexen Vielfachen $\frac{r\boldsymbol{C}}{m}$ dieses Arguments entsprechen. Wegen der complexen Periodicität gehören zu congruenten Werthen von $r \;(\mathrm{mod.}\,m)$ gleiche Werthe der lemniscatischen Function; man hat daher nur die incongruenten zu betrachten, welche ein vollständiges Restensystem $(\mathrm{mod.}\,m)$ formiren; ihre Anzahl ist der Norm von $m$ gleich, $= \boldsymbol{N}(m) = p$. Schließt man noch das durch den Modul $m$ theilbare Glied aus, welches ein Vielfaches von $\boldsymbol{C}$ und für die lemniscatische Function den Werth Null giebt, so ziehen sich alle Werthe von $r$ auf die $p - 1$ Glieder eines reducirten Restensystems $(\mathrm{mod.}\,m)$ zurück. Die diesen wesentlich \Pg{39:164}verschiedenen Werthen von $r$ entsprechenden lemniscatischen Functionen von $\frac{r\boldsymbol{C}}{m}$ sind die Wurzeln einer algebraischen Gleichung $\boldsymbol{W} = 0$ vom $p - 1$ten Grade mit ganzen complexen Coëfficienten. Nennt man $x = \varphi(t)$ die lemniscatische Function von $t$ für eine unbestimmte Variabele $t$, $y = \varphi(mt)$ die von $mt$, so daß
\[ t = \int_{0}^{x} \frac{dx}{\sqrt{(1 - x^4)}}, \qquad mt = \int_{0}^{y} \frac{dy}{\sqrt{(1 - y^4)}}, \]
und bezeichnet man durch $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ diejenige rationale Function, durch welche $y$ in $x$ ausgedrückt wird, so ist $\boldsymbol{U}$ vom $p$ten Grade in $x$, durch $x$ theilbar, und man findet die linke Seite $\boldsymbol{W}$ der eben erwähnten Gleichung $\boldsymbol{W} = 0$, wenn man $\boldsymbol{U}$ durch $x$ dividirt, also $\boldsymbol{W} = \frac{1}{x} \boldsymbol{U}$; wie dies Alles durch \emph{Abel} und \emph{Jacobi} hinlänglich bekannt ist. Die auf diese Weise aus dem Zähler von $y$ erhaltene Gleichung $\boldsymbol{W} = 0$ ist das Analogon zu der Gleichung $\frac{x^p - 1}{x - 1} = 0$ oder zu den ähnlichen für die verschiedenen Arten der trigonometrischen Functionen, welche \emph{Gauß} am Anfange der siebenten Section seines Werkes im Vorbeigehen aufführt, und das sogenannte Problem der Theilung der ganzen Lemniscate fällt mit der algebraischen Auflösung dieser Gleichung zusammen.

Da ich mich mit der Untersuchung über die Irreductibilität der Fundamentalgleichung $\boldsymbol{W} = 0$ beschäftigen will, so ist zunächst zu erörtern, in welchem Sinne diese Frage hier aufgefaßt werden muß. Mit der Betrachtung der lemniscatischen Functionen ist man ganz und gar in das Gebiet der \emph{complexen} ganzen Zahlen von der Form $a + b\sqrt{-1}$ versetzt, welche hier in jeder Hinsicht die Rolle der gewöhnlichen reellen ganzen Zahlen übernehmen. Wenn man also im Allgemeinen unter einer irreductibeln Gleichung mit ganzen Coëfficienten eine solche versteht, von welcher keine Wurzel zugleich Wurzel einer Gleichung niederen Grades mit ebenfalls ganzen Coëfficienten sein kann, so wird hier bei unserer Gleichung das Wort „ganz” beide Male in complexem Sinne zu nehmen sein; nämlich, wenn irgend eine Wurzel der Gleichung $\boldsymbol{W} = 0$ zugleich Wurzel einer Gleichung niederen Grades $\boldsymbol{Z} = 0$ ist, so muß gezeigt werden, daß $\boldsymbol{Z}$ \emph{weder mit reellen, noch} (was mehr behauptet und das erste als speciellen Fall einschließt) mit \emph{complexen ganzen} Coëfficienten angenommen werden kann.

Die Einleitung zum Beweise dieses Satzes besteht in Folgendem. Hätte \Pg{39:165}$\boldsymbol{Z}$ ganze complexe Coëfficienten, so könnte man durch die Operation der Aufsuchung des größten gemeinschaftlichen Theilers zwischen $\boldsymbol{W}$ und $\boldsymbol{Z}$ eine ganze Function mit ebenfalls ganzen oder sicher rationalen complexen Coëfficienten finden, welche in $\boldsymbol{W}$ algebraisch aufgeht. $\boldsymbol{W}$, welches die Form
\[ \boldsymbol{W} = x^{p-1} + \boldsymbol{A}_1 x^{p-5} + \boldsymbol{A}_2 x^{p-9} + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)} \]
hat, wo $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, \EISdots{3} sämmtlich ganze complexe Zahlen sind, zerfiele demnach in das Product zweier ganzen Functionen mit rationalen complexen Coëfficienten. Nach einem von \emph{Gauß} in den „Disq. Arithm. Art. 42.” zunächst für reelle Zahlen aufgestellten Satze, dessen Beweis sich aber wörtlich auf complexe Zahlen anwenden läßt, müßten sich die Factoren auf eine solche Form bringen lassen, daß ihr höchstes Glied die Einheit zum Coëfficienten hat, und daß alle übrigen Coëfficienten ganze complexe Zahlen sind. Es bliebe also nur noch die Unmöglichkeit einer Zerfällung von folgender Form nachzuweisen:
\[ \boldsymbol{W} = (x^{\mu} + a_1 x^{\mu-1} + a_2 x^{\mu-2} + \EISdots{4})(x^{\nu} + b_1 x^{\nu-1} + b_2 x^{\nu-2} + \EISdots{4}), \]
wo $\mu + \nu = p - 1$, $0 < \mu < p - 1$, $0 < \nu < p - 1$, und alle $a$ und alle $b$ ganze complexe Zahlen sind.

Bis hierher sind die Betrachtungen denen der Kreistheilung ganz analog und lassen sich auf jede Gleichung anwenden. Versucht man aber in derselben Weise wie bei \emph{Gauß} weiter zu gehen, so stößt man auf Schwierigkeiten von der Art, wie sie schon in §.~1. angedeutet sind. Diese Schwierigkeiten, welche sich durch die ganze Theorie der Lemniscatentheilung hindurchziehen, liegen daran, daß die \emph{Relationen} zwischen den Wurzeln der Gleichung $\boldsymbol{W} = 0$, wie folgenreich auch die Kenntniß ihrer bloßen Existenz und ihres allgemeinen algebraischen Characters sein mag, doch viel zu complicirt und ihrer speciellen Beschaffenheit nach viel zu unbekannt sind, um jene Wurzeln einfachen Operationen (z. B. der Multiplication) mit derselben Leichtigkeit unterwerfen zu können, wie dies bei den Wurzeln der Einheit geschieht. Mit einem Worte: man kann nicht aus jenen Relationen \emph{selbst} Vortheil ziehn, weil man sie nicht kennt, sondern nur aus allgemeinen Eigenschaften derselben, und man mnß\Sic{265} daher die Zahl der letztern zu vermehren suchen.

Der Beweis unseres Satzes gelingt, wenn man eine Eigenschaft der Coëfficienten $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, \EISdots{4} zu Hülfe nimmt, welche ich bei einer früheren Gelegenheit schon, wenigstens für eine zweigliedrige (nicht reelle) complexe Primzahl $m$ aufgestellt und bewiesen habe. Nämlich den Satz, daß sämmtliche \Pg{39:166}Coëfficienten $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, \EISdots{4} $\boldsymbol{A}_{\frac{1}{4}(p-1)}$ durch $m$ theilbar sind, und daß der letzte, abgesehn von einer complexen Einheit, welche als Factor hinzutreten kann, $m$ selbst gleich ist. Dieser Satz läßt sich auch so aussprechen: Nennt man zwei ganze Functionen von $x$, wie $a + a'x + a''x^2 + \EISdots{4}$ und $b + b'x + b''x^2 + \EISdots{4}$ congruent $(\mathrm{mod.}\,m)$, wenn einzeln und für alle Coëfficienten $a \equiv b$, $a' \equiv b'$, $a'' \equiv b''$, \EISdots{4} $(\mathrm{mod.}\,m)$ ist, so hat man $\boldsymbol{W} \equiv x^{p-1}\;(\mathrm{mod.}\,m)$ und $\boldsymbol{A}_{\frac{1}{4}(p-1)} = \varepsilon m$, wo $\varepsilon$ eine complexe Einheit ist. Die höchst einfache Methode, durch welche ich aus dieser Eigenschaft der Coëfficienten von $\boldsymbol{W}$ die Irreductibilität der Gleichung $\boldsymbol{W} = 0$ ziehe, liefert zugleich den Beweis des folgenden allgemeineren Satzes, welcher die Irreductibilität einer sehr ausgedehnten Gattung von algebraischen Gleichungen ausspricht:

„Wenn in einer ganzen Function $\boldsymbol{F}(x)$ von $x$ von beliebigem Grade der Coëfficient des höchsten Gliedes $= 1$ ist, und alle folgenden Coëfficienten ganze (reelle, complexe) Zahlen sind, in welchen eine gewisse (reelle resp. complexe) Primzahl $m$ aufgeht, wenn ferner der letzte Coëfficient $= \varepsilon m$ ist, wo $\varepsilon$ eine nicht durch $m$ theilbare Zahl vorstellt: so ist es unmöglich $\boldsymbol{F}(x)$ auf die Form
\[ (x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + a_{\mu})(x^{\nu} + b_1 x^{\nu-1} + \EISdots{4} + b_{\nu}) \]
zu bringen, wo $\mu$ und $\nu \geqq 1$, $\mu + \nu =$ dem Grad von $\boldsymbol{F}(x)$, und alle $a$ und $b$ (reelle resp. complexe) \emph{ganze} Zahlen sind; und die Gleichung $\boldsymbol{F}(x) = 0$ ist demnach irreductibel.”

Wäre obige Zerfällung von $\boldsymbol{F}(x)$ möglich, so hätte man zunächst $a_{\mu} b_{\nu} =$ dem letzten Ccëfficienten\Sic{266} von $\boldsymbol{F}(x)$, also $= \varepsilon m$: folglich müßte, da $m$ als Primzahl vorausgesetzt worden ist, eine der beiden Zahlen $a_{\mu}$, $b_{\nu}$, $= \varepsilon'$, die andere $= \varepsilon'' m$ sein, wo $\varepsilon'$, $\varepsilon''$ zwei Factoren, deren Product $= \varepsilon$ ist, welche also beide nicht durch $m$ theilbar sind. Es sei, da die Wahl willkürlich ist, $a_{\mu} = \varepsilon'$, $b_{\nu} = \varepsilon'' m$. Nach den gemachten Voraussetzungen ist ferner $\boldsymbol{F}(x) \equiv x^{\mu+\nu}\;(\mathrm{mod.}\,m)$; es wäre also
\[ (x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + \varepsilon')(x^{\nu} + b_1 x^{\nu-1} + \EISdots{4} + \varepsilon'' m) \equiv x^{\mu+\nu}\;(\mathrm{mod.}\,m), \]
folglich auch, nach Weglassung des durch $m$ theilbaren Gliedes $\varepsilon'' m$ im zweiten Factor links:
\[ (x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + \varepsilon')(x^{\nu} + b_1 x^{\nu-1} + \EISdots{4} + b_{\nu-1} x) \equiv x^{\mu+\nu}. \]
Der Coëfficient von $x$ ist hier $\varepsilon' b_{\nu-1}$, und da ein Glied mit der ersten Potenz von $x$ rechts nicht vorkommt, so ist $\varepsilon' b_{\nu-1}$, also auch $b_{\nu-1}$ durch $m$ theilbar. Läßt man wiederum das Glied $b_{\nu-1} x$ aus dem zweiten Factor links weg, so \Pg{39:167}erhält man eine dritte Congruenz, aus der zu sehen, daß $b_{\nu-2}$ durch $m$ theilbar sein muß; der zweite Factor links kann daher abermals um ein Glied $b_{\nu-2}x^2$ vermindert werden. So fortfahrend, zeigt sich nach und nach, daß sämmtliche $b \equiv 0\;(\mathrm{mod.}\,m)$ sein müssen, und man wird zuletzt zu der Congruenz
\[ (x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + \varepsilon')\pdot x^{\nu} \equiv x^{\mu+\nu}\;(\mathrm{mod.}\,m) \]
geführt. Diese ist aber offenbar unmöglich, da sich links multiplicando das \emph{nicht} durch $m$ theilbare Glied $\varepsilon' x^{\nu}$ ergiebt, zu welchem sich rechts kein entsprechendes findet. Demnach kann auch die ursprüngliche Zerfällung von $\boldsymbol{F}(x)$ ohne Widerspruch nicht angenommen werden, und es ergiebt sich die Richtigkeit des obigen Satzes.

Die Gleichung $\boldsymbol{W} = 0$ befindet sich unmittelbar in dem Falle des allgemeinen Satzes\footnote{Siehe §.~3.}, und ihre Irreductibilität ist somit erwiesen. Die Gleichung $\frac{x^p - 1}{x - 1} = 0$, wo $p$ eine positive ungerade Primzahl, läßt sich durch eine leichte Substitution ebenfalls auf die Form bringen, welche der Satz verlangt. Man setze $x - 1 = z$, so wird $x = z + 1$ und man bekommt die Gleichung
\[ z^{p-1} + pz^{p-2} + \frac{1}{2}p(p-1)z^{p-3} + \EISdots{4} + p = 0, \]
in der alle Coëfficienten durch $p$ theilbar sind und der letzte $= p$ selbst ist. Dies giebt also, wenn man will, einen neuen und höchst einfachen Beweis der Irreductibilität der Gleichung $x^{p-1} + x^{p-2} + \EISdots{4} + x + 1 = 0$; und zwar setzt dieser Beweis im Unterschiede mit früheren\footnote{Außer dem Beweise von \emph{Gauß} ist mir nur der von \emph{Kronecker} im 29ten Bande dieses Journals Seite 280 bekannt.} nicht die Kenntniß der Wurzeln und ihrer gegenseitigen Abhängigkeit voraus. --- Die analogen Gleichungen für die trigonometrischen Functionen sind ebenfalls sämmtlich in dem allgemeinen Satze enthalten.

Der obige Satz läßt sich noch leicht dahin verallgemeinern: daß die Gleichung $\boldsymbol{F}(x) = 0$ auch dann noch irreductibel ist, wenn nur ein einziger der durch $m$ theilbaren Coëfficienten in $\boldsymbol{F}(x)$ nicht mit $m^2$ aufgeht, und es braucht dies nicht gerade der letzte zu sein, so daß jede Gleichung mit ganzen Coëfficienten irreductibel ist, in welcher, außer dem ersten, sämmtliche Coëfficienten durch $m$, aber nicht sämmtlich durch $m^2$ theilbar sind.

Ich will gelegentlich den häufig vorkommenden Satz beweisen, daß bei einem Producte zweier ganzen ganzzahligen Functionen $\boldsymbol{S}(x)\boldsymbol{T}(x)$, welches $\equiv 0\;(\mathrm{mod.}\,m\ \mathrm{Primzahl})$ ist, nothwendig einer der beiden Factoren durch $m$ \Pg{39:168}theilbar sein muß. Wäre dies nicht der Fall, d. h. wären in \emph{keinem} der beiden Factoren \emph{sämmtliche} Coëfficienten durch $m$ theilbar, so müßte es in \emph{jedem} derselben eine \emph{niedrigste} Potenz von $x$ geben (diese kann auch $x^0$ sein), deren Coëfficient nicht durch $m$ theilbar ist. Es sei dies $x^{\sigma}$ in $\boldsymbol{S}(x)$ und $x^{\tau}$ in $\boldsymbol{T}(x)$, den Fall $\sigma$ oder $\tau = 0$ nicht ausgeschlossen, so daß die Coëfficienten von $x^{\sigma-1}$, $x^{\sigma-2}$ etc. in $\boldsymbol{S}(x)$ und die von $x^{\tau-1}$, $x^{\tau-2}$ etc. in $\boldsymbol{T}(x)$ wirklich durch $m$ theilbar sind; in dem Producte $\boldsymbol{S}(x)\,\boldsymbol{T}(x)$ wäre dann der Coëfficient von $x^{\sigma+\tau} \equiv$ dem Producte der beiden Coëfficienten von $x^{\sigma}$ und $x^{\tau}$ in $\boldsymbol{S}(x)$ resp. $\boldsymbol{T}(x)$; dieser Coëfficient wäre also nicht durch $m$ theilbar, was der Voraussetzung widerstreitet, nach welcher alle Coëfficienten des entwickelten Productes $\equiv 0 \;(\mathrm{mod.}\,m)$ sein sollen. --- Aus diesem Satze folgt durch wiederholte Anwendung der weiter oben benutzte, welcher sich, wenigstens für reelle Zahlen, wie bemerkt, in „Disq. Arith. 42.” findet. Es ist offenbar nur zu beweisen, daß in einer Gleichung von der Form
\begin{gather*}
k\pdot(x^{\mu+\nu} + c_1 x^{\mu+\nu-1} + \EISdots{4} + c_{\mu+\nu})\\
= (a_0 x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + a_{\mu})\pdot(b_0 x^{\nu} + b_1 x^{\nu-1} + \EISdots{4} + b_{\nu}) = \boldsymbol{S}(x)\,\boldsymbol{T}(x),
\end{gather*}
wo $k$ und alle $a$, $b$, $c$ ganze (reelle oder complexe) Zahlen sind, der Multiplicator $k$ immer so auf die beiden ganzen Functionen $\boldsymbol{S}$ und $\boldsymbol{T}$ vertheilt werden kann, daß $k$ dem Producte zweier ganzen Factoren $k_1 k_2$ gleich wird, von denen der eine $k_1$ in $\boldsymbol{S}(x)$, der andere $k_2$ in $\boldsymbol{T}(x)$ aufgeht. Dies ergiebt sich daraus, daß für jeden Primfactor $m$ von $k$, $\boldsymbol{S}(x)\,\boldsymbol{T}(x) \equiv 0 \;(\mathrm{mod.}\,m)$ ist, also nach dem Obigen entweder $\boldsymbol{S}(x)$ oder $\boldsymbol{T}(x)$ mit $m$ aufgeht. Dividirt man wirklich $m$ weg, so erhält man eine neue Gleichung von derselben Form, in welcher $\frac{k}{m}$ an die Stelle von $k$ getreten ist, nämlich entweder
\[
\frac{k}{m}\cdot(x^{\mu+\nu} + \mathrm{etc.}) = \frac{1}{m}\boldsymbol{S}(x)\pdot\boldsymbol{T}(x) \quad \mathrm{oder} \quad \frac{k}{m}(x^{\mu+\nu} + \mathrm{etc.}) = \boldsymbol{S}(x)\pdot\frac{1}{m}\boldsymbol{T}(x),
\]
je nachdem $\boldsymbol{S}$ oder $\boldsymbol{T}$ durch $m$ theilbar ist. In dieser Gleichung kann man abermals einen neuen oder denselben Primfactor von $\frac{k}{m}$ fortheben, je nachdem $m$ nur in der ersten Potenz, oder im Quadrat u. s. w. in $k$ aufgeht. Durch wiederholte Anwendung dieses Verfahrens wird man endlich alle gleichen und ungleichen Primfactoren von $k$, also das ganze $k$ selbst erschöpft und weggeschafft haben, und es hat sich zugleich $k$ in der angegebenen Weise auf die beiden Factoren $\boldsymbol{S}$ und $\boldsymbol{T}$ vertheilt. Zuletzt erhält man dann eine Gleichung von der Form
\[
x^{\mu+\nu} + \mathrm{etc.} = (a_0' x^{\mu} + a_1' x^{\mu-1} + \mathrm{etc.})(b_0' x^{\nu} + b_1' x^{\nu-1} + \mathrm{etc.});
\]
\Pg{39:169}wo alle Coëfficienten ganz sind und wo, wegen $a_0'b_0' = 1$, $a_0' = b_0' = 1$ angenommen werden kann. Dem Wesen nach ist dieses Verfahren von demjenigen bei \emph{Gauß} nicht verschieden. Die Grundbetrachtungen über solche Congruenzen, deren Elemente ganze \emph{Functionen} sind, findet man auch in \emph{Schoenemann's} Abhandlung in diesem Journal Band 31. Seite 269 ff.

Aus der bewiesenen Irreductibilität der Gleichung $\boldsymbol{W} = 0$ kann man die gewöhnlichen Folgerungen für die Wurzeln derselben ziehen. Wenn eine ganze Fuuction\Sic{267} mit rationalen complexen Coëfficienten und von niederem Grade als dem $p - 1$ten, für eine Wurzel der Gleichung $\boldsymbol{W} = 0$ verschwindet, so verschwinden ihre sämmtlichen Coëfficienten; und wenn zwei solche Functionen für eine Wurzel jener Gleichung gleich werden, so müssen ihre entsprechenden Coëfficienten übereinstimmen. Wenn irgend eine ganze Function mit rationalen complexen Coëfficienten für eine solche Wurzel verschwindet, so ist sie durch $\boldsymbol{W}$ algebraisch theilbar und verschwindet also für alle Wurzeln der Gleichung $\boldsymbol{W} = 0$; sind zwei dergleichen ganze Functionen für eine Wurzel einander gleich, so gilt dies ebenfalls für alle Wurzeln, da ihre Differenz durch $\boldsymbol{W}$ theilbar ist, u. s. w. Für die Gleichung $\boldsymbol{W} = 0$ insbesondere ergiebt sich wegen der speciellen Eigenschaften ihrer Wurzeln noch Folgendes. Diese Wurzeln sind in der Form $\varphi\left(\frac{r\boldsymbol{C}}{m}\right)$ enthalten, wo $r$ die $p - 1$ Glieder eines reducirten Restensystems $(\mathrm{mod.}\,m)$ durchläuft; welche man alle als \emph{ungerade} Zahlen voraussetzen kann. Diese Wurzeln sind auch $\varphi\left(\frac{rk\boldsymbol{C}}{m}\right)$, wo $k$ eine beliebige nicht durch $m$ theilbare complexe ganze Zahl ist. Hat man nun eine Relation, wie $\boldsymbol{F}(k) = 0$, zwischen diesen Wurzeln, in der letzteren Form, wo $\boldsymbol{F}(k)$ eine ganze Function der Wurzeln mit rationalen complexen Coëfficienten bedeutet, und findet diese Relation für irgend einen Werth von $k$ Statt, so muß sie für jeden Werth von $k$ richtig bleiben: denn da $\varphi\left(\frac{rk\boldsymbol{C}}{m}\right)$ für jeden ungeraden Werth von $r$ als rationale Function von $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$ also, nach Wegschaffung des Nenners mit Hülfe der Gleichung $\boldsymbol{W} = 0$, auch als ganze Function mit rationalen (nicht ganzen) Coëfficienten von $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$ dargestellt werden kann, so verwandelt sich der ganze Ausdruck $\boldsymbol{F}(k)$ in eine ganze Function von der \emph{einen} Größe $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$; wobei die Coëfficienten rational und von $k$ \emph{unabhängig} sind. Verschwindet aber eine solche Function für \emph{einen} \Pg{39:170}Werth von $k$, so muß sie wegen der Irreductibilität für jeden Werth von $k$ verschwinden. Die Einführung des Factors $k$ unter dem Zeichen $\varphi$ kommt, wie man leicht sieht, auf eine sogenannte cyclische Permutation der Wurzeln hinaus; in jeder Relation von der angegebenen Art kann man also die Wurzeln \emph{cyclisch} permutiren; woraus natürlich \emph{nicht} folgt, daß \emph{jede} Permutation der Wurzeln erlaubt wäre.

\Sec{§.~3.}{§ 3}

Die Grundlage des Beweises der Irreductibilität der Gleichung $\boldsymbol{W} = 0$ bildet die oben erwähnte Eigenschaft der Coëfficienten der Function $\boldsymbol{W}$. Ich habe, wie bemerkt, den Beweis dieser Eigenschaft für den einen Fall gegeben, wenn $m$ eine zweigliedrige complexe Primzahl $a + bi$, also $a^2 + b^2 = p$ eine reelle Primzahl $\equiv 1 \;(\mathrm{mod.}\,4)$ ist; es bleibt noch der Fall $m = \pm q$, wo $q$ eine reelle positive Primzahl $\equiv 3 \;(\mathrm{mod.}\,4)$ ist. Ich habe auch die Schwierigkeit angedeutet\footnote{Gegenw. Journal Band 30. Seite 188.}, welche sich der früheren Methode in diesem zweiten Falle entgegenstellt, obwohl der Satz selbst richtig bleibt\footnote{Er ist aber nicht mehr richtig, wenn man für $m$ eine reelle positive Primzahl $\equiv 1 \;(\mathrm{mod.}\,4)$ setzen wollte.}. Es ist daher nöthig, im Folgenden einen neuen Beweis aufzustellen, der beide Fälle zugleich umfaßt; um so mehr, da dieser Satz als Ausgangspunct auch für fast alle ferneren Untersuchungen in diesem Felde dient, und da es wichtig ist, in der Folge von einer besonderen Rücksichtsnahme auf die Unterscheidung der beiden eben erwähnten Fälle der Primzahl $m$ befreit zu sein.

1) Entwickelt man für einen beliebigen ungeraden Werth von $m$ die rationale Function von $x$, welche $y = \varphi(mt)$ in $x = \varphi(t)$ ausdrückt, nämlich $y = \frac{\boldsymbol{A}_{\frac{1}{4}(p-1)}\, x + \mathrm{etc.}}{1 + \boldsymbol{B}_1\, x^4 + \mathrm{etc.}} = \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{x\,\boldsymbol{W}}{\boldsymbol{V}}$, in eine unendliche Reihe nach steigenden Potenzen von $x$, so werden die Coëfficienten dieser Reihe sämmtlich zu ganzen complexen Zahlen, da das niedrigste Glied des Divisors $= 1$ ist, also bei der wirklichen Division von $\boldsymbol{U}$ durch $\boldsymbol{V}$ kein numerischer Nenner in den Coëfficienten eintreten kann. Setzt man demnach
\[ y = \boldsymbol{R} = c_1 x + c_5 x^5 + c_9 x^9 + \EISdots{4} + c_{4\mu+1} x^{4\mu+1} + \mathrm{in\ inf.}, \]
so sind $c_1 = \boldsymbol{A}_{\frac{1}{4}(p-1)}$, $c_5 = \boldsymbol{A}_{\frac{1}{4}(p-5)} - \boldsymbol{B}_1 \boldsymbol{A}_{\frac{1}{4}(p-1)}$, u. s. w., wie bemerkt, sämmtlich ganze Zahlen. Es kommt hier wenig darauf an, ob diese Reihe convergirt, oder nicht, da ich nicht ihre Summe, sondern nur ihre Coëfficienten \Pg{39:171}betrachte; übrigens convergirt die Reihe bekanntlich sicher, wenn der analytische Modul von $x <$ als der kleinste unter den Moduln der Wurzeln der Gleichung $\boldsymbol{V} = 0$ ist, was aber für die hier Statt findenden Untersuchungen gleichgültig ist.

2) Man kann dieselbe Reihe $\boldsymbol{R}$ auf einem ganz anderen Wege als dem der Division erhalten, wenn man direct nach der Methode der unbestimmten Coëfficienten und mit Hülfe der Gleichung
\[ \int_0^y \frac{\partial y}{\sqrt{(1 - y^4)}} = m \int_0^x \frac{\partial x}{\sqrt{(1 - x^4)}} \]
$y$ nach Potenzen von $x$ entwickelt. Man findet auf diesem Wege, daß $c_1 = m$, $c_5 = \frac{1}{10}(m - m^5)$, etc. und daß der allgemeine Coëfficient die Form
\[ c_{4\mu+1} = \frac{1}{\varrho}(\alpha_1 m + \alpha_5 m^5 + \alpha_9 m^9 + \EISdots{5} + \alpha_{4\mu+1} m^{4\mu+1}) = \frac{1}{\varrho} f(m) \]
hat, wo alle $\alpha$ und der Nenner $\varrho$ nur von $\mu$ abhängige von $m$ unabhängige ganze Zahlen sind, und wo man natürlich immer annehmen kann, daß $\varrho$ keinen Factor enthält, der in allen $\alpha$ zugleich aufgeht. Um dieses Resultat ohne viele Rechnung übersehen zu können, entwickele man $\varphi(mt)$ nach Potenzen von $mt$ und setze statt der Potenzen von $t$ in dieser Entwicklung die ihnen gleichen Reihen nach $x = \varphi(t)$. Es sei
\begin{align*}
\int_0^x \frac{\partial x}{\sqrt{(1 - x^4)}} = t &= x + \beta_5 x^5 + \beta_9 x^9 + \mathrm{etc.}, \\
t^\nu &= x^\nu + \beta^{(\nu)}_{\nu+4} x^{\nu+4} + \beta^{(\nu)}_{\nu+8} x^{\nu+8} + \mathrm{etc.},
\end{align*}
endlich
\[ x = \varphi(t) = t + \gamma_5 t^5 + \gamma_9 t^9 + \mathrm{etc.}, \]
wobei sämmtliche $\beta$ und $\gamma$ rein numerische und rationale Werthe haben und die $\beta^{(\nu)}$ nur von $\nu$ abhangen und ebenfalls rational sind. Da $y = \varphi(mt)$ ist, so erhält man hiernach
\begin{align*}
y &= mt + \gamma_5 m^5 t^5 + \gamma_9 m^9 t^9 + \EISdots{4} + \gamma_{4\mu+1} m^{4\mu+1} t^{4\mu+1} + \mathrm{etc.} \\
&= m(x + \beta_5 x^5 + \beta_9 x^9 + \EISdots{4} + \beta_{4\mu+1} x^{4\mu+1} + \mathrm{etc.}) \\
&\quad + \gamma_5 m^5 (x^5 + \beta^{(5)}_9 x^9 + \EISdots{4} + \beta^{(5)}_{4\mu+1} x^{4\mu+1} + \mathrm{etc.}) \\
&\quad + \gamma_9 m^9 (x^9 + \EISdots{4} + \beta^{(9)}_{4\mu+1} x^{4\mu+1} + \mathrm{etc.}) \\
&\quad + \mathrm{etc.}
\end{align*}
und hier ist der Coëfficient von $x^{4\mu+1}$:
\[ c_{4\mu+1} = \beta_{4\mu+1} \pdot m + \gamma_5 \beta^{(5)}_{4\mu+1} \pdot m^5 + \gamma_9 \beta^{(9)}_{4\mu+1} \pdot m^9 + \EISdots{4} + \gamma_{4\mu+1} \pdot m^{4\mu+1}; \]
welcher in der That von der oben angegebenen Form ist. Die so gefundene \Pg{39:172}Reihe für $y$ gilt natürlich für jeden beliebigen unbestimmten Werth von $m$, sie läßt sich aber nur dann durch eine rationale Function $\frac{\boldsymbol{U}}{\boldsymbol{V}}$ summiren, oder besser als aus der Entwicklung einer solchen hervorgehend betrachten, wenn $m$ eine \emph{ganze} und \emph{ungerade} complexe Zahl ist.

3) $f(m)$ ist eine ganze ganzzahlige Function von $m$, welche den Factor $m$ enthält. Da man nun für ganze ungerade Werthe von $m$ bereits weiß, daß $c_{4\mu+1}$ einer ganzen Zahl gleich ist, nämlich aus der Entwicklung von $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ durch Division, so folgt, daß $c_{4\mu+1}$ in allen den Fällen durch $m$ theilbar ist, wenn $m$ Primzahl, und der Nenner $\varrho$ den Factor $m$ \emph{nicht} enthält. Ich behaupte, daß $\varrho$ überhaupt nur solche ungerade complexe Primfactoren enthalten kann, deren Norm $\leqq 4\mu + 1$ ist. In der That sei $n$ irgend ein ungerader complexer Primtheiler von $\varrho$, also irgend ein Primtheiler, mit Ausnahme von $1 + i$; da $\frac{1}{\varrho} f(m)$ eine ganze Zahl für alle ungeraden (auch zusammengesetzten) Werthe von $m$ ist, so hat man $f(m) \equiv 0 \;(\mathrm{mod.}\,\varrho)$, also auch $(\mathrm{mod.}\,n)$ für dieselben Werthe von $m$; da aber $n$ ungerade ist, so kann man zu jeder beliebigen ganzen Zahl eine ihr congruente $(\mathrm{mod.}\,n)$ ungerade Zahl finden und es wird daher die Congruenz $f(m) \equiv 0 \;(\mathrm{mod.}\,n)$ für alle ganzen complexen Werthe von $m$ ohne Ausnahme erfüllt. Betrachtet man auf die gewöhnliche Weise nur die incongruenten Wurzelwerthe, so hat die Congruenz $f(z) \equiv 0 \;(\mathrm{mod.}\,n)$ genau $\boldsymbol{N}(n)$ Wurzeln, nämlich alle Glieder eines vollständigen Restensystems $(\mathrm{mod.}\,n)$. Da nun keine Congruenz mehr Wurzeln haben kann, als ihr Grad beträgt, der hier $4\mu + 1$ ist, so hat man, wie behauptet worden war, $\boldsymbol{N}(n) \leqq 4\mu + 1$. Es folgt hieraus \emph{a fortiori}, daß sämmtliche Nenner $\varrho$ der ersten Coëfficienten $c_1$, $c_5$ bis $c_{4\mu+1}$ nur solche complexe Primfactoren haben, deren Norm $\leqq 4\mu + 1$ ist, und die der Coëfficienten $c_1$, $c_5$ bis $c_{4\mu-3}$ nur solche, deren Norm $< 4\mu + 1$ ist. Dieser an sich wichtige Satz dient hier nur als Lemma, er wird in der Folge noch mannigfaltige Anwendungen finden.

4) Nehmen wir jetzt die Voraussetzung wieder auf, welche wir einen Augenblick fallen ließen, daß $m$ Primzahl sein soll, und setzen wie immer $\boldsymbol{N}(m) = p$, so zeigt sich, daß $m$ in keinem der Nenner $\varrho$ der ersten Coëfficienten $c_1$, $c_5$ bis $c_{p-4}$ aufgehen kann und daß $c_p$ der erste ist, welcher $m$ in seinem Nenner enthalten könnte. Es sind daher nach der obigen Bemerkung am Anfange von 3) die Coëfficienten aller Potenzen von $x$ unter $x^p$ \Pg{39:173}durch $m$ theilbare ganze Zahlen, und die Reihe selbst hat die Form $y = \boldsymbol{R} = m\pdot \boldsymbol{S} + x^p\pdot \boldsymbol{T}$, wo $\boldsymbol{S}$ und $\boldsymbol{T}$ Reihen nach $x$ mit ganzen Coëfficienten sind, und noch zu bemerken ist, daß der Coëfficient der ersten Potenz von $x$ in $\boldsymbol{S}$, $= 1$ ist.

Multiplicirt man jetzt in der gefundenen Gleichung
\[ \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{x\boldsymbol{W}}{\boldsymbol{V}} = m\pdot \boldsymbol{S} + x^p\pdot \boldsymbol{T}, \]
mit $\boldsymbol{V}$ auf die rechte Seite hinüber, so ergiebt sich
\[ \boldsymbol{U} = x\boldsymbol{W} = m\pdot \boldsymbol{V}\boldsymbol{S} + x^p\pdot \boldsymbol{V}\boldsymbol{T}, \]
und man sieht, daß alle Coëfficienten in $\boldsymbol{U}$, den von $x^p$ allein ausgeschlossen, durch $m$ theilbar sein müssen, weil auf der rechten Seite, wenn man entwickelt, wirklich alle Glieder mit niedrigeren Potenzen als $x^p$ den Factor $m$ enthalten. Es ist also
\[ \boldsymbol{A}_{\frac{1}{4}(p-1)} \equiv \boldsymbol{A}_{\frac{1}{4}(p-5)} \equiv \EISdots{4} \equiv \boldsymbol{A}_2 \equiv \boldsymbol{A}_1 \equiv 0 \;(\mathrm{mod.}\,m). \]
Diese Congruenzen in Verbindung mit der Bemerkung, daß $\boldsymbol{A}_{\frac{1}{4}(p-1)} = c_1 = m$ ist, enthalten die zu beweisende Eigenschaft.

5) Es läßt sich hiermit die Relation verbinden, die zwischen den Coëfficienten des Zählers $\boldsymbol{U}$ und denen des Nenners $\boldsymbol{V}$ Statt findet. Nimmt man nämlich im Allgemeinen $\boldsymbol{U}$ von der Form $\varepsilon(\boldsymbol{A}_{\frac{1}{4}(p-1)} \Sic{268}+ \EISdots{4} + x^p)$ an, so wird $\boldsymbol{V} = 1 + \boldsymbol{A}_1 x^4 + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)}\Sic{269}$. Diese Relation findet sich schon bei \emph{Jacobi}, nur nicht die Bestimmung der complexen Einheit $\varepsilon$, welche für meine Untersuchungen von großer Wichtigkeit ist. Für einen primären Werth von $m$, d. h. für $m \equiv 1 \;(\mathrm{mod.}\,2 + 2i)$ ist $\varepsilon = 1$ und man hat daher den Satz:

„Daß für jede primäre complexe Primzahl $m$, gleichviel ob eingliedrig oder zweigliedrig, die lemniscatische Function $\varphi(mt)$ von $mt$ in $\varphi(t)$ durch den Bruch
\[ \varphi(mt) = \frac{\varphi(t)^{\boldsymbol{N}(m)} + m\pdot \boldsymbol{P}}{1 + m\pdot \boldsymbol{Q}} \]
ausgedrückt wird, wo $\boldsymbol{P}$ und $\boldsymbol{Q}$ ganze complex-ganzzahlige Functionen von $\varphi(t)$ sind.”

Zur Erläuterung dieses Beweises möge noch Folgendes hinzugefügt werden.

6) Da für eine primäre Primzahl $m$, deren Norm $p$ ist, $\boldsymbol{U} \equiv x^p$ und $\boldsymbol{V} \equiv 1 \;(\mathrm{mod.}\,m)$ gefunden wurde, so erhält man, wenn man in die Gleichung $\boldsymbol{U} = \boldsymbol{V}\boldsymbol{R}$ substituirt, $x^p \equiv \boldsymbol{R} \;(\mathrm{mod.}\,m)$; d. h. alle Coëfficienten der Reihe \Pg{39:174}$\boldsymbol{R} = c_1 x + c_5 x^5 + \mathrm{etc.}$ bis ins Unendliche mit alleiniger Ausnahme von $c_p$ sind durch $m$ theilbar, und $c_p$ ist $\equiv 1 \;(\mathrm{mod.}\,m)$. Das erstere, nämlich die Theilbarkeit der Coëfficienten durch $m$ gilt auch für eine \emph{nicht} primäre Primzahl $m$; dann ist aber nicht mehr $c_p \equiv 1$, sondern im Allgemeinen einer gewissen complexen Einheit congruent.

7) Nimmt man als bewiesen an, daß in der Reihe $\boldsymbol{R}$ alle Coëfficienten, außer $c_p$, durch $m$ theilbar sind, so läßt sich hieraus die Congruenz $c_p \equiv 1 \;(\mathrm{mod.}\,m)$ für einen \emph{primären} Werth von $m$, ohne besondere auf diesen Fall bezügliche Voraussetzung über $\boldsymbol{U}$ und $\boldsymbol{V}$, auf folgende Art ableiten, welche wegen des Princips für allgemeinere Untersuchungen nützlich ist. Man hat $\boldsymbol{R} \equiv c_p x^p \;(\mathrm{mod.}\,m)$, und da $\boldsymbol{U} = \boldsymbol{V}\boldsymbol{R}$, so folgt $\boldsymbol{U} \equiv c_p x^p \pdot \boldsymbol{V}$. Diese letztere Congruenz enthält nur endliche geschlossene Ausdrücke (ganze Functionen), und man darf daher statt $x$ einen speciellen Werth, z. B. $x = 1$ setzen; was bei einer Congruenz mit unendlichen Reihen keinesweges erlaubt sein würde: denn ganz abgesehen von der Frage, betreffend die Convergenz, so hat auch eine unendliche Reihe im Allgemeinen keinen bestimmten arithmetischen Character, da sie, aus lauter rationalen Termen bestehend, doch recht wohl eine irrationale so gut als eine rationale Zahl ausdrücken kann\footnote{Die Betrachtung solcher Congruenzen, in denen unendliche Reihen vorkommen, scheint, wenn man sie auf sichere Principien zurückführt, sehr fruchtbar für die Zahlentheorie werden zu können. Vielleicht sollte die VIII. Section der \emph{Disq.} auch dergleichen enthalten.}. Setzt man also $x = 1$ in der zuletzt erhaltenen Congruenz $\boldsymbol{U} \equiv c_p x^p \pdot \boldsymbol{V}$, so ergiebt sich $u \equiv c_p v$, wenn durch $\frac{u}{v}$ der Werth von $y$ bezeichnet wird, der $x = 1$ entspricht; es ist also $c_p$ der Werth des Ausdrucks $\frac{u}{v} \;(\mathrm{mod.}\,m)$. Da $x = 1$ dem Werthe $t = \int_0^1 \frac{\partial x}{\sqrt{(1 - x^4)}} = \varpi$ entspricht, und da die lemniscatische Function sich nicht ändert, wenn $t$ um ganze complexe Vielfache von $(2 + 2i)\varpi = \boldsymbol{C}$ wächst, so ist $\frac{u}{v} = \varphi(m\varpi) = \varphi(\varpi)$, also ebenfalls $= 1$, wenn $m \equiv 1 \;(\mathrm{mod.}\,2 + 2i)$; in diesem Falle also $c_p \equiv 1 \;(\mathrm{mod.}\,m)$. Im Allgemeinen ist $\frac{u}{v} = \varphi(m\varpi) = \varphi(i^\mu \varpi) = i^\mu \varphi(\varpi) = i^\mu$ also $c_p \equiv i^\mu \;(\mathrm{mod.}\,m)$, wenn $m \equiv i^\mu \;(\mathrm{mod.}\,2 + 2i)$, und bekanntlich ist jede ungerade Zahl irgend einer Potenz von $i$ congruent $(\mathrm{mod.}\,2 + 2i)$, so daß diese Annahme alle Fälle umfaßt.

\leavevmode \Pg{39:175}8) In der Entwicklung von $\frac{\partial y}{\partial x} = \frac{\partial \boldsymbol{R}}{\partial x}$ sind alle Coëfficienten ohne Ausnahme durch $m$ theilbar; denn durch das Differentiiren nach $x$ tritt $(4\mu + 1)\pdot c_{4\mu+1}$ an die Stelle von $c_{4\mu+1}$, und in diesem Producte ist für alle von $p$ verschiedenen Werthe des Index $4\mu + 1$ der zweite Factor, für $4\mu + 1 = p$ der erste Factor durch $m$ theilbar. Die Entwicklung von $\frac{1}{m}\frac{\partial y}{\partial x}$ enthält demnach lauter ganze Coëfficienten, also auch die Entwicklung des gleichgeltenden Ausdrucks $\frac{\sqrt{(1 - y^4)}}{\sqrt{(1 - x^4)}}$. Letztere wird erhalten, wenn man die beiden Quadratwurzeln entwickelt, welche beide mit $+1$ anfangen, und statt der Potenzen von $y$ die entsprechenden Potenzen der Reihe $\boldsymbol{R}$ setzt. Da $\boldsymbol{R} \equiv x^p \;(\mathrm{mod.}\,m)$ ist, so vernachlässigt man nur Vielfache von $m$, wenn man hierbei $x^p$ an die Stelle von $y$ schreibt; man erhält so
\[ \frac{1}{m}\frac{\partial y}{\partial x} \equiv \sqrt{\left(\frac{(1 - x^4)^p\Sic{270}}{1 - x^4}\right)} \equiv \sqrt{\left(\frac{(1 - x^4)^p}{1 - x^4}\right)} \equiv (1 - x^4)^{\frac{1}{2}(p-1)} \;(\mathrm{mod.}\,m). \]
Daß die bei der Entwicklung der Quadratwurzeln vorkommenden Nenner, welche nur Potenzen von 2 sein können, unberücksichtigt bleiben dürfen und der Strenge des Raisonnements keinen Abbruch thun, davon will ich der Kürze wegen die weitere Ausführung einer Gelegenheit überlassen, bei welcher ich überhaupt die algebraischen Functionen in dieser Hinsicht untersuchen werde. Man kann bei Congruenzen immer solche Nenner vernachlässigen, in denen der Modul nicht als Factor enthalten ist und braucht zu dem Ende den Begriff der Congruenz nur dahin zu erweitern, daß man unter $\frac{a}{b} \equiv \frac{c}{d} \;(\mathrm{mod.}\,m)$, wo $b$ und $d$ beide nicht durch $m$ aufgehen, nichts anders verstehen will, als $ad - bc \equiv 0 \;(\mathrm{mod.}\,m)$.\footnote{Zwei algebraische Ausdrücke sind überhaupt congruent $(\mathrm{mod.}\,m)$, wenn das Resultat der Elimination aus den beiden irreductibeln Gleichungen mit ganzen Coëfficienten, welchen sie genügen, in homogener Form $\equiv 0 \;(\mathrm{mod.}\,m)$ ist.} --- Setzt man $p = mm' = (a + bi)(a - bi)$, so ist in der gefundenen Congruenz $\frac{1}{m}\frac{\partial y}{\partial x} \equiv (1 - x^4)^{\frac{1}{2}(p-1)} \;(\mathrm{mod.}\,m)$ der Coëfficient von $x^{p-1}$ links $= m'c_p$, welches $\equiv m' \;(\mathrm{mod.}\,m)$ ist für einen primären Werth von $m$. Bezeichnet man durch
\[ \varGamma = \frac{(-1)^{\frac{1}{4}(p-1)}\left(\frac{1}{2}(p - 1)\right)!}{\left(\frac{1}{4}(p - 1)\right)!\left(\frac{1}{4}(p - 1)\right)!} = (-1)^{\frac{1}{4}(p-1)} \cdot \frac{\frac{1}{2}(p - 1)\pdot \frac{1}{2}(p - 3)\EISdots{4}\frac{1}{4}(p + 3)}{1\pdot 2\EISdots{4}\frac{1}{4}(p - 1)} \]
den entsprechenden Coëfficienten rechts in $(1 - x^4)^{\frac{1}{2}(p-1)}$, so hat man $m' \equiv \varGamma \;(\mathrm{mod.}\,m)$. Es ist dies der von \emph{Gauß} gefundene und am Schlusse der \Pg{39:176}ersten Abtheilung seiner biquadratischen Reste bewiesene merkwürdige Satz. Bemerkenswerth ist die Form, in welcher er hier auftritt, da eine primäre Primzahl in Bezug auf ihre conjugirte Primzahl als Modul bestimmt wird; man kann ihm leicht die gewöhnliche Form geben, wenn man auf beiden Seiten mit $m'$ multiplicirt; dies giebt $m'^2$, d. h. $(a - bi)^2 \equiv \varGamma\pdot(a - bi) \;(\mathrm{mod.}\,p)$, also $a^2 - b^2 \equiv a\varGamma$ und $2ab \equiv b\varGamma \;(\mathrm{mod.}\,p)$, folglich, wenn $b$ von Null verschieden ist, $2a \equiv \varGamma \;(\mathrm{mod.}\,p)$, wie bei \emph{Gauß}. Da $m$ primär ist so hat man $a \equiv 1$ oder $\equiv -1 \;(\mathrm{mod.}\,4)$, je nachdem $p \equiv 1$ oder $\equiv 5 \;(\mathrm{mod.}\,8)$. Ich will hiermit nur ein ganz neues Princip zum Beweise solcher Sätze andeuten und überlasse einer späteren Gelegenheit die weitere Ausführung, welche sich an eine allgemeinere Betrachtung der am Anfang erwähnten Classe elliptischer Functionen anschließt. Ich bemerke noch, daß, wenn man auch die anderen Coëfficienten von $\frac{1}{m}\frac{\partial y}{\partial x}$ betrachten will, allgemein $\frac{4\mu+1}{m}c_{4\mu+1} \equiv$ dem Coëfficienten von $x^{4\mu}$ in $(1 - x^4)^{\frac{1}{2}(p-1)} \;(\mathrm{mod.}\,m)$ gefunden wird; hierdurch wird $c_{4\mu+1}$ in Bezug auf den Modul $m^2$ bestimmt. Man könnte noch weiter gehen und den allgemeinen Coëfficienten der Reihe $\boldsymbol{R}$ auch in Bezug auf $m^3$ und höhere Potenzen von $m$ als Moduln bestimmen.

9) Daß der Nenner $\varrho$ des allgemeinen Coëfficienten $c_{4\mu+1}$ in der Form $\frac{1}{\varrho}f(m)$ keine andern complexen Primfactoren enthält, als solche, deren Norm $\leqq 4\mu + 1$ ist, sieht man auch auf folgende, mehr elementare Weise ein, ohne den Satz über die größte Anzahl der Wurzeln einer Congruenz und ohne die Voraussetzung, daß die Coëfficienten von $\boldsymbol{U}$ und $\boldsymbol{V}$ ganze Zahlen sind, und daß $\boldsymbol{V}$ mit 1 anfängt, zu Hülfe zu nehmen. Aus der Art und Weise, wie die Potenzen einer gegebenen Reihe und die durch Umkehrung entstehende Reihe gebildet werden, geht hervor, daß mit Beibehaltung der Bezeichnung in (2.), die Coëfficienten $\beta^{(\nu)}_{\nu+4}$, $\beta^{(\nu)}_{\nu+8}$, \EISdots{4} bis $\beta^{(\nu)}_{\nu+4\mu}$ für jeden ganzen positiven Werth von $\nu$, und die Coëfficienten $\gamma_5$, $\gamma_9$, \EISdots{4} bis $\gamma_{4\mu+1}$ in Rücksicht der Primfactoren keine anderen Nenner enthalten können, als solche, die schon in $\beta_5$, $\beta_9$, \EISdots{4} $\beta_{4\mu+1}$ vorkommen. Es folgt dies aus einer wiederholten Anwendung des Satzes, daß die Summe und das Product zweier Brüche in ihrem Nenner nur solche Primfactoren enthalten können, welche schon in den Nennern der beiden gegebenen Brüche aufgehen; denn für jede Reihe von der Form\NoteText{Wenn die erste Potenz von $x$ einen von 1 verschiedenen Coëfficienten hat, so tritt dieser oder doch sein Zähler bei der Umkehrung der Reihe noch als Nenner hinzu.}
\[ t = x + \alpha x^2 + \beta x^3 + \EISdots{4} + \lambda x^{h+1} + \text{ in. inf. }\;\NoteMark \]
\Pg{39:177}sind alle in der Entwicklung von $t^{\nu}$ bis zu dem Gliede mit $x^{h+\nu}$ und alle in der umgekehrten Reihe für $x$ nach $t$ bis zu dem Gliede mit $t^{h+1}$ enthaltenen Coëfficienten \emph{ganze ganzzahlige} Functionen der $h$ Größen $\alpha$, $\beta$, \EISdots{4}\, $\lambda$, welche in der ursprünglichen Reihe bis zum Gliede mit $x^{h+1}$ als Coëfficienten vorkommen, und wenn die letzteren als rational vorausgesetzt werden, so kann jeder Primfactor im Nenner des Werthes einer solchen Function nur aus den Nennern der ursprünglichen Elemente $\alpha$, $\beta$, \EISdots{4}\, $\lambda$ entspringen, welche man als auf ihre kleinste Benennung gebracht annehmen darf. Für den hier vorliegenden Fall ist also, in Rücksicht auf die Bildungsweise von $c_{4\mu+1}$ in 2), nur zu zeigen, daß die Coëfficienten der Reihe für $t = \int_{0} \frac{\partial x}{\sqrt{(1-x^4)}}$ bis zu dem Gliede mit $x^{4\mu+1}$ incl. als \emph{nothwendigen} Nenner, d. h. als einen solchen, der sich nicht fortheben läßt, keinen complexen Primfactor enthalten können, dessen Norm $> 4\mu + 1$ ist, d. h. keine reelle positive Primzahl $\equiv 1 \;(\mathrm{mod.}\,4)$, welche $> 4\mu + 1$ und keine reelle positive Primzahl $\equiv 3 \;(\mathrm{mod.}\,4)$, deren Quadrat $> 4\mu + 1$ ist. Aus der Form des allgemeinen Coëfficienten
\begin{align*}
\beta_{4\mu+1} &= \frac{1\pdot 3\pdot 5\EISdots{4}(2\mu - 1)}{2\pdot 4\pdot 6\EISdots{4}2\mu}\,\frac{1}{4\mu + 1} = \frac{1\pdot 2\pdot 3\pdot 4\EISdots{4}(2\mu)}{(2\pdot 3\Sic{271}\EISdots{4}2\mu)^2}\,\frac{1}{4\mu + 1} \\
&= \frac{(2\mu)!}{2^{2\mu}(\mu!)^2}\,\frac{1}{4\mu + 1} = \varDelta,
\end{align*}
ist schon beim bloßen Anblick ersichtlich, daß derselbe überhaupt keinen Divisor $> 4\mu + 1$ im Nenner enthält. Es bleibt also nur noch zu zeigen, daß der Ausdruck $\varDelta$ auch keine Primzahl $\equiv 3 \;(\mathrm{mod.}\,4)$, deren Quadrat $> 4\mu + 1$ ist, als nothwendigen Nenner enthält. Es läßt sich nun leicht untersuchen, wie oft \emph{irgend} eine Primzahl $q$, d. h. in einer wie hohen Potenz sie im Zähler und im Nenner von $\varDelta$ enthalten ist. Nach einem schon von \emph{Legendre} angewandten Principe enthält das Product $1\pdot 2\pdot 3\EISdots{4}z$ resp. eine Anzahl von $\boldsymbol{E}\left(\frac{z}{q}\right)$, $\boldsymbol{E}\left(\frac{z}{q^2}\right)$, $\boldsymbol{E}\left(\frac{z}{q^3}\right)$, etc. Zahlen, welche respective durch $q$, $q^2$, $q^3$, etc. theilbar sind, wo allgemein $\boldsymbol{E}(u)$ die größte in $u$ enthaltene ganze Zahl bedeutet, und es ist daher der Exponent der höchsten in jenem Producte aufgehenden Potenz von $q$, $= \boldsymbol{E}\left(\frac{z}{q}\right) + \boldsymbol{E}\left(\frac{z}{q^2}\right) + \boldsymbol{E}\left(\frac{z}{q^3}\right) + \mathrm{etc.}$ Setzt man zuerst $z = 2\mu$, dann $z = \mu$, um den Factor $\frac{(2\mu)!}{(\mu!)^2}$ von $\varDelta$ zu untersuchen, so zeigt sich, daß die Differenz
\Pg{39:178}%
\begin{gather*}
\boldsymbol{E}\left(\frac{2\mu}{q}\right) + \boldsymbol{E}\left(\frac{2\mu}{q^2}\right) + \boldsymbol{E}\left(\frac{2\mu}{q^3}\right) + \EISdots{4} \\
- 2\boldsymbol{E}\left(\frac{\mu}{q}\right) - 2\boldsymbol{E}\left(\frac{\mu}{q^2}\right) - 2\boldsymbol{E}\left(\frac{\mu}{q^3}\right) - \EISdots{4},
\end{gather*}
je nachdem sie positiv oder negativ ist, anzeigt, wie oft $q$ respective im Zähler oder im Nenner von $\frac{(2\mu)!}{(\mu!)^2}$ nach allen Reductionen verbleibt. Jene Differenz, welche $\delta$ bezeichnen mag, ist aber nie negativ, weil allgemein $\boldsymbol{E}(2u) \geqq 2\boldsymbol{E}(u)$, und zwar kann die Differenz $\boldsymbol{E}(2u) - 2\boldsymbol{E}(u)$ überhaupt nur die beiden Werthe 0 oder 1 haben: denn setzt man $u = \boldsymbol{E}(u) + r$, wo $0 \leqq r < 1$, so folgt $2u = 2\boldsymbol{E}(u) + 2r$; entweder ist nun $2r$ auch noch $< 1$, wenn $r < \frac{1}{2}$, und dann hat man $\boldsymbol{E}(2u) = 2\boldsymbol{E}(u)$, oder es ist $2r \geqq 1$ aber noch $< 2$, wenn $\frac{1}{2} \leqq r < 1$, und dann hat man $\boldsymbol{E}(2u) = 2\boldsymbol{E}(u) + 1$.\footnote{\emph{Gauß} hat dies bei seinem dritten Beweise des quadratischen Fundamentaltheorems angewendet.} Da der Werth von $\delta$ nur positiv oder Null sein kann, und zwar für jede \emph{beliebige} Primzahl $q$, so geht hervor, daß, wie auch sonst bekannt, $\frac{(2\mu)!}{(\mu!)^2}$ einer ganzen Zahl $\boldsymbol{M}$ gleich ist; diese geht durch $q^\delta$ und keine höhere Potenz von $q$ auf, und es kann $\varDelta = \frac{\boldsymbol{M}}{2^{2\mu}} \cdot \frac{1}{4\mu + 1}$ außer der Primzahl 2 nur Theiler von $4\mu + 1$ als nothwendige Primfactoren des Nenners enthalten. Da also die Nichttheiler von $4\mu + 1$ hierdurch beseitigt sind, so sei $q$ Theiler von $4\mu + 1$ und $4\mu + 1 = q\pdot k$. Wenn außerdem $q^2 > 4\mu + 1$ vorausgesetzt wird, so ist $k < q$, also geht $q$ nur in der ersten und keiner höheren Potenz in $4\mu + 1$ auf, und $q$ kann daher sicher fortgehoben werden, wenn nur mindestens $\delta = 1$ und nicht $= 0$ ist. Unter der Voraussetzung $q^2 > 4\mu + 1$ besteht ferner $\delta$ nur aus den beiden Gliedern $\boldsymbol{E}\left(\frac{2\mu}{q}\right) - 2\boldsymbol{E}\left(\frac{\mu}{q}\right)$, weil dann \emph{a fortiori} $2\mu < q^2$ ist und somit alle folgenden Glieder verschwinden; hier kann also $\delta$ nur die beiden Werthe 0 oder 1 haben, und zwar ist $\delta = 0$ oder $= 1$, je nachdem der Rest von $\mu \;(\mathrm{mod.}\,q)$ unter oder über $\frac{1}{2}q$ liegt; nach diesen beiden Fällen wird also $q$ im Nenner von $\varDelta$ verbleiben oder \emph{nicht} verbleiben; nun findet gerade der erste oder zweite dieser beiden Fälle Statt, je nachdem $q \equiv 1$ oder $\equiv 3 \;(\mathrm{mod.}\,4)$ ist. Denn erstlich für $q \equiv 1 \;(\mathrm{mod.}\,4)$ folgt aus $4\mu + 1 = qk$, daß auch $k \equiv 1 \;(\mathrm{mod.}\,4)$; setzt man also $q = 4h + 1$, $k = 4l + 1$, so erhält man $\mu = \frac{1}{4}(qk - 1) = ql + h$, wo der Rest $h$ sogar $< \frac{1}{4}q$ ist. Zweitens für $q \equiv 3 \;(\mathrm{mod.}\,4)$ ist auch \Pg{39:179}$k \equiv 3 \;(\mathrm{mod.}\,4)$, also wenn man $q = 4h + 3$, $k = 4l + 3$ setzt, so folgt $\mu = \frac{1}{4}(qk - 1) = ql + 3h + 2$, wo der Rest $3h + 2 > \frac{1}{2}q$ ist. Aus diesem Allen geht hervor, daß unter sämmtlichen Primzahlen, deren Quadrat $> 4\mu + 1$ ist, nur diejenigen im Nenner von $\varDelta$ nothwendiger Weise zurückbleiben, welche in $4\mu + 1$ aufgehen und zugleich von der Form $4h + 1$ sind. Diese bleiben aber auch wirklich nach allen Reductionen zurück und außer ihnen nur Primzahlen, welche die Quadratwurzel aus $4\mu + 1$ nicht übersteigen. Da in jeder Zahl höchstens \emph{eine} Primzahl aufgehen kann, welche ihre Quadratwurzel übersteigt, so ist es besser, dieses Resultat so auszusprechen: Wenn $4\mu + 1$ einen ihre Quadratwurzel übersteigenden Primfactor enthält, so bleibt dieser im Nenner von $\varDelta$, oder er hebt sich fort, je nachdem er von der Form $4h + 1$ oder $4h + 3$ ist.

\begin{center}
\small (Die Fortsetzung folgt im nächsten Heft.)
\end{center}

\par\Needspace{20\baselineskip}%
\Paper{E42}{20}{Lehrsätze.}{(Von Herrn Dr. G. \emph{Eisenstein} zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~180--182 (\emph{Mathematische Werke}, no.~35)}{Crelle 39 (1850)}{Lehrsätze.}%
\EIShyph{german}%
\par\Needspace{5\baselineskip}%
\Pg{39:180}%
\Keep\Sec{1. Über die Darstellung einer Zahl durch eine ungerade Menge von Quadraten.}{1. Über die Darstellung einer Zahl durch eine ungerade Menge von Quadraten.}

Die Anzahl der Darstellungen einer Zahl durch eine \emph{gerade} Menge von Quadraten steht bekanntlich in einem merkwürdigen Zusammenhange, wenigstens für 2, 4, 6, 8 und zum Theil noch für 10 Quadrate, mit den Potenzsummen der Factoren der zu zerlegenden Zahl. Eine ganz andere Reihe von Sätzen entspricht den Zerlegungen in eine \emph{ungerade} Menge von Quadraten; die letzteren Sätze beobachten ebenfalls eine eigenthümliche Analogie untereinander; für 3 und 5 Quadrate habe ich dieselben schon zusammengestellt; für 7 Quadrate finde ich, wenn $\chi(m)$ die Anzahl der Lösungen der Gleichung $x_1^2 + x_2^2 + \EISdots{4} + x_7^2 = m$ bezeichnet:
\begin{gather*}
m \equiv 7\;(\mathrm{mod.}\,8),\quad \chi(m) = -16\pdot 37\pdot\EISsum\EISleg{\mu}{m}\mu^2,\quad \mu < \frac{1}{2}m,\\
m \equiv 3\;(\mathrm{mod.}\,8),\quad \chi(m) = \qquad 8\pdot 35\pdot\left\{\frac{1}{3}m^2\EISsum\EISleg{\mu}{m} - 2\EISsum\EISleg{\mu}{m}\mu^2\right\},\quad \mu < \frac{1}{2}m,\\
\EISsum\EISleg{\mu}{m}\ \text{ist hier das, was \textit{Dirichlet} mit}\ \boldsymbol{A} - \boldsymbol{B}\ \text{bezeichnet,}\\
m \equiv 5\;(\mathrm{mod.}\,8),\quad \chi(m) = 28\pdot\EISsum(-1)^{\frac{1}{2}(\mu-1)}\EISleg{\mu}{m}\mu(2m - \mu),\\
\mu\ \text{ungerade und}\ < m,\\
\chi(m) = -28\pdot\EISsum(-1)^{\mu}\EISleg{\mu}{m}(m^2 - 4\mu^2),\\
\mu\ \text{gerade und ungerade aber}\ < \frac{1}{2}m.
\end{gather*}
$m \equiv 1\;(\mathrm{mod.}\,8)$ giebt dasselbe, wie $m \equiv 5\;(\mathrm{mod.}\,8)$, nur ist bei der zweiten Darstellung von $\chi(m)$ nicht $-28$, sondern $+28$ der Factor von $\EISsum$. Die Zahl $m$ wird ohne quadratischen Theiler angenommen.

Die Analogie der Sätze für 3, 5 und 7 Quadrate tritt z. B. an folgenden speciellen Fällen recht deutlich hervor: Für eine Primzahl $p$ von der Form $8n + 3$ ist die Anzahl der Darstellungen durch 3 Quadrate gleich der 8fachen Differenz zwischen der Anzahl der quadratischen Reste $(\mathrm{mod.}\,p)$ und \Pg{39:181}der Anzahl der Nichtreste, welche unter $\frac{1}{2}p$ liegen; für eine Primzahl $p$ von der Form $8n + 1$, respective $8n + 5$, ist die Anzahl der Darstellungen durch 5 Quadrate gleich der $-80$ respective $-112$fachen Differenz zwischen der Summe der Reste und der Summe der Nichtreste unter $\frac{1}{2}p$; für eine Primzahl $p = 8n + 7$ ist die Anzahl der Darstellungen durch 7 Quadrate gleich der $-592$fachen Differenz zwischen der Summe der Quadrate der Reste und der Quadrate der Nichtreste unter $\frac{1}{2}p$; so daß, wenn $\boldsymbol{R}$ die quadratischen Reste, $\boldsymbol{N}$ die Nichtreste unter $\frac{1}{2}p$ repräsentirt, die eine Formel $\EISsum \boldsymbol{R}^s - \EISsum \boldsymbol{N}^s$ den Darstellungen durch 3, 5 oder 7 Quadrate entspricht, je nachdem $s = 0$, 1 oder 2 gesetzt wird.

Für die Darstellungen durch 9 Quadrate scheinen keine ähnlichen Sätze von gleicher Einfachheit Statt zu finden.

\Sec{2. Über die Entwicklungs-Coëfficienten der Potenzen unendlicher Reihen.}{2. Über die Entwicklungs-Coëfficienten der Potenzen unendlicher Reihen.}

Die Coëfficienten der negativen Potenzen einer nach Potenzen einer Variabeln fortschreitenden Reihe lassen sich stets \emph{linear} in die Coëfficienten der positiven Potenzen ausdrücken. Es sei z. B.
\[ \boldsymbol{R} = 1 + c_1 x + c_2 x^2 + c_3 x^3 + \mathrm{in.\,inf.} \]
die vorgelegte Reihe, und man setze für irgend eine Potenz von $\boldsymbol{R}$ allgemein
\[ \boldsymbol{R}^{\mu} = 1 + c_1^{(\mu)} x + c_2^{(\mu)} x^2 + c_3^{(\mu)} x^3 + \EISdots{4}, \]
so sind die Coëfficienten von $\frac{1}{\boldsymbol{R}}$ die folgende\Sic{272}:
\[ 1,\ \ -c_1,\ \ c_2^{(2)} - 3c_2,\ \ -c_3^{(3)} + 4c_3^{(2)} - 6c_3,\ \ c_4^{(4)} - 5c_4^{(3)} + 10c_4^{(2)} - 10c_4,\ \ \mathrm{u.\ s.\ w.} \]
Auf ähnliche Weise werden die Coëfficienten von $\frac{1}{\boldsymbol{R}^2}$, $\frac{1}{\boldsymbol{R}^3}$, u. s. w. bestimmt. Setzt man $x\boldsymbol{R} = y$, so können hiernach auch die Coëfficienten der Reihen, durch welche $x$ und Potenzen von $x$ nach Potenzen von $y$ entwickelt werden, linear in die Coëfficienten der positiven Potenzen von $\boldsymbol{R}$ ausgedrückt werden. Wenn $\alpha$, $\beta$, $\gamma$, \EISdots{4} $\lambda$ beliebige Größen sind, deren Anzahl $> n$, so hat man
\begin{align*}
& \frac{c_n^{(\alpha)}}{(\alpha - \beta)(\alpha - \gamma)\EISdots{4}(\alpha - \lambda)} + \frac{c_n^{(\beta)}}{(\beta - \alpha)(\beta - \gamma)\EISdots{4}(\beta - \lambda)} + \EISdots{4} \\
& \qquad\qquad \EISdots{4} + \frac{c_n^{(\lambda)}}{(\lambda - \alpha)(\lambda - \beta)\EISdots{4}(\lambda - \varkappa)} = 0.
\end{align*}

\leavevmode \Pg{39:182}Durch diese Sätze ist unter anderen ein Mittel gegeben, Größen darzustellen, welche als Entwicklungs-Coëfficienten von negativen Potenzen gewisser Reihen gegeben werden, wenn die positiven Potenzen dieser Reihen ein einfaches Gesetz befolgen. Hierdurch kann man z. B. in sehr allgemeiner Form ein independentes Gesetz der \emph{Bernoulli}'schen Zahlen und der sogenannten Secanten-Coëfficienten aufstellen.

\Sec{3.\quad Über irreductible Congruenzen.}{3. Über irreductible Congruenzen.}

Wenn nach der Bezeichnung von \emph{Schoenemann} $f(x) \equiv 0 \;(\mathrm{mod.}\,p)$ eine irreductible Congruenz $n$ten Grades, und $\alpha$ eine Wurzel der Gleichung $f(x) = 0$ bedeutet, so läßt sich immer ein \emph{geeigneter} Ausdruck $\beta$ von $\alpha$ finden, von der Art, daß jeder Ausdruck von der Form
\[ a_0 + a_1\alpha + a_2\alpha^2 + \EISdots{4} + a_{n-1}\alpha^{n-1} \;(\mathrm{mod.}\,p, \alpha), \tag*{(1.)} \]
dessen Coëfficienten $a_0$, $a_1$, \EISdots{4} ganze Zahlen sind, auf eine und nur eine Weise auf die Form
\[ b_0\beta + b_1\beta^{p} + b_2\beta^{p^2} + \EISdots{4} + b_{n-1}\beta^{p^{n-1}} \;(\mathrm{mod.}\,p, \alpha) \tag*{(2.)} \]
gebracht werden kann, wo die Coëfficienten $b_0$, $b_1$, \EISdots{4} ebenfalls ganze Zahlen sind. Läßt man dann in (2.) alle Coëfficienten die Werthe 0, 1, 2, \EISdots{4} $p - 1$ durchlaufen, so constituiren die daraus hervorgehenden $p^n$ Zahlen von der Form (2.) ein vollständiges Restensystem $(\mathrm{mod.}\,p, \alpha)$. --- Ist $\omega$ eine primitive $n$te Wurzel der Einheit, und setzt man $\alpha + \omega^{\lambda}\alpha^{p} + \omega^{2\lambda}\alpha^{p^2} + \EISdots{4} + \omega^{(n-1)\lambda}\alpha^{p^{n-1}} = \varphi(\lambda)$, so ist das Product $\varphi(\lambda)\varphi(\lambda')\varphi(\lambda'')\EISdots{4} \equiv$ einem von $\alpha$ \emph{unabhängigen} Ausdrucke, jedesmal, wenn die Summe der Exponenten $\lambda + \lambda' + \lambda'' + \EISdots{4}$ durch $n$ theilbar ist.

\par\Needspace{26\baselineskip}%
\Paper{E43}{22}{Über einige allgemeine Eigenschaften der Gleichung, von welcher die Theilung der ganzen Lemniscate abhangt, nebst Anwendungen derselben auf die Zahlentheorie.}{(Von Herrn Dr. G. \emph{Eisenstein} zu Berlin.)}{(Als Fortsetzung der Abhandlung No. 19. im vorhergehenden Hefte.)}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~224--274 (\emph{Mathematische Werke}, no.~34)}{Crelle 39 (1850)}{Über einige allgemeine Eigenschaften der Gleichung, von welcher die Theilung der ganzen Lemniscate abhangt, nebst Anwendungen derselben auf die Zahlentheorie.}%
\EIShyph{german}%
\par\Needspace{5\baselineskip}%
\Pg{39:224}%
\Keep\Sec{§.~4.}{§ 4}

Aus dem im vorigen Paragraphen über die Form $y = \frac{x^{\boldsymbol{N}(m)} + m\boldsymbol{P}}{1 + m\boldsymbol{Q}}$ der rationalen Function $y$ von $x$ bewiesenen Satze fließen durch Verallgemeinerung und wiederholte Anwendung desselben fruchtbare Principien, mittelst welcher sich die Lösung mannigfaltiger wichtiger Probleme über Lemniscatentheilung und deren Anwendung auf die Zahlentheorie bewerkstelligen läßt, während sich diesen Problemen auf anderen Wegen, so viel ich sehe, unüberwindliche Schwierigkeiten entgegenstellen.

Zunächst kann man den Satz selbst auf den Fall ausdehnen, wenn an die Stelle der complexen und primären Primzahl $m$ eine beliebige Potenz von $m$ gesetzt wird; denn da sich $\varphi(m^2 t)$ in $\varphi(mt)$, $\varphi(m^3 t)$ in $\varphi(m^2 t)$ u. s. w. allgemein $\varphi(m^\mu t)$ in $\varphi(m^{\mu-1} t)$ eben so ausdrücken lassen, wie $\varphi(mt)$ in $\varphi(t)$, d. h. $y$ in $x$, so ersieht man durch successive Substitution, daß $\varphi(m^\mu t)$ von der Form $\frac{\varphi(t)^{p^\mu} + m\boldsymbol{P}}{1 + m\boldsymbol{Q}}$ sein wird, wo $\boldsymbol{P}$ und $\boldsymbol{Q}$ ganze ganzzahlige Functionen von $\varphi(t) = x$ sind; denn man sieht leicht, daß wenn allgemein $f_1(x)$ und $f_2(x)$ irgend zwei ganze ganzzahlige Functionen von $x$ sind, der Quotient $\frac{f_1(y)}{f_2(y)}$ die Form $\frac{f_1(x^p) + m\boldsymbol{P}}{f_2(x^p) + m\boldsymbol{Q}}$ annehmen wird.

Durch Multiplication mit dem Nenner ergiebt sich $y$ in der Form $x^p + m(\boldsymbol{P} - \boldsymbol{Q}y)$, d. h. $\varphi(mt) = \varphi(t)^p + m\boldsymbol{T}$, und allgemeiner $\varphi(m^\mu t) = \varphi(t)^{p^\mu} + m\boldsymbol{T}$, wo $\boldsymbol{T}$ eine ganze ganzzahlige Function von den Größen $\varphi(t)$, $\varphi(mt)$, $\varphi(m^2 t)$ u. s. w. bis $\varphi(m^\mu t)$ ist.

\leavevmode \Pg{39:225}Man wird leicht darauf geführt, bei Gelegenheit der Theilung der Lemniscate für den Divisor $m$ den in Rede stehenden Satz auf einen von $m$ \emph{verschiedenen} Multiplicator $n$ zu übertragen; denn wenn $t$ von der Form $\frac{r\boldsymbol{C}}{m}$ ist, so ist $\varphi(nt)$ zugleich mit $\varphi(t)$ Wurzel der Gleichung $\boldsymbol{W} = 0$ für jeden nicht durch $m$ theilbaren Werth von $n$, und wenn $n$ primäre Primzahl ist, so läßt sich dann $\varphi(nt)$ durch $\varphi(t)$ in der Form $\varphi(t)^q + n\boldsymbol{T}$ ausdrücken, wo $\boldsymbol{T}$ eine ganze ganzzahlige Function der Wurzeln der Gleichung $\boldsymbol{W} = 0$ (hier von \emph{zwei} Wurzeln) ist; es läßt sich diese Form auch benutzen, um umgekehrt $\varphi(t)^q$ durch $\varphi(nt)$ in der Form $\varphi(nt) + n\boldsymbol{T}$ auszudrücken; $q$ ist hier die Norm von $n$. Es ist dabei nicht zu vergessen, daß man zwar $\boldsymbol{T}$ auch durch eine einzige Wurzel der Gleichung $\boldsymbol{W} = 0$ ausdrücken kann, daß aber dann die Coëfficienten im Allgemeinen aufhören ganze Zahlen zu sein; für viele Untersuchungen ist es jedoch vortheilhafter, eine Function mehrerer Wurzeln mit ganzen Coëfficienten als eine solche von einer einzigen mit gebrochenen Coëfficienten zu betrachten.

Man bezeichne durch $\varOmega_k$ den Inbegriff der $p - 1$ Wurzeln der Gleichung $\boldsymbol{W} = 0$ in der schon oben angezogenen Form $\varphi\left(\frac{rk\boldsymbol{C}}{m}\right)$, und es sei jetzt $\boldsymbol{F}(k)$ eine beliebige ganze ganzzahlige Function aller oder einiger der $p - 1$ Wurzeln $\varOmega_k$, welche recht gut als Function von $k$ allein aufgefaßt werden kann, also eine Summe von Termen von der Form
\[ h \pdot \varphi\left(\frac{r_1k\boldsymbol{C}}{m}\right)^{\alpha_1} \varphi\left(\frac{r_2k\boldsymbol{C}}{m}\right)^{\alpha_2} \EISdots{4} \varphi\left(\frac{r_{p-1}k\boldsymbol{C}}{m}\right)^{\alpha_{p-1}} = \boldsymbol{Z}, \]
wo $h$ eine ganze complexe Zahl ist und $\alpha_1$, $\alpha_2$, \EISdots{4} $\alpha_{p-1}$ nicht negative ganze Exponenten vorstellen. Erhebt man ein solches Polynom $\boldsymbol{F}(k)$ zur $q$ten Potenz, so kommen in der polynomischen Entwicklung desselben erstlich alle Glieder wie
\[ h^q \pdot \varphi\left(\frac{r_1k\boldsymbol{C}}{m}\right)^{q\alpha_1} \pdot \varphi\left(\frac{r_2k\boldsymbol{C}}{m}\right)^{q\alpha_2} \EISdots{4} \varphi\left(\frac{r_{p-1}k\boldsymbol{C}}{m}\right)^{q\alpha_{p-1}} = \boldsymbol{Z}^q \]
vor. Was die übrigen Glieder betrifft, so sind ihre Coëfficienten sämmtlich durch $q$, respective $\sqrt{q}$ theilbar, je nachdem $q$ selbst Primzahl oder das Quadrat einer Primzahl, d. h. je nachdem $n$, deren Norm $q$ ist, eine zweigliedrige oder eine eingliedrige complexe Primzahl vorstellt; in beiden Fällen sind die Coëfficienten der übrigen Glieder also durch $n$ theilbar. Vernachlässigt man die durch $n$ theilbaren Glieder, so bleiben nur diejenigen von der Form $\boldsymbol{Z}^q$ stehen. Man giebt der letzteren Potenz eine einfachere Form, wenn man bemerkt \Pg{39:226}, daß mit Hinweglassung von Gliedern, welche den Factor $n$ enthalten, $h$ statt $h^q$ und nach obigem Princip $\varphi\left(\frac{r_1nk\boldsymbol{C}}{m}\right)$ statt $\varphi\left(\frac{r_1k\boldsymbol{C}}{m}\right)^q$, $\varphi\left(\frac{r_2nk\boldsymbol{C}}{m}\right)$ statt $\varphi\left(\frac{r_2k\boldsymbol{C}}{m}\right)^q$ u. s. w. gesetzt werden darf; so erhält man
\[ h\cdot\varphi\left(\frac{r_1nk\boldsymbol{C}}{m}\right)^{\alpha_1}\cdot\varphi\left(\frac{r_2nk\boldsymbol{C}}{m}\right)^{\alpha_2}\EISdots{4}\,\varphi\left(\frac{r_{p-1}nk\boldsymbol{C}}{m}\right)^{\alpha_{p-1}} = \boldsymbol{Z}_n. \]
Die Summe aller Glieder von dieser Form giebt aber genau Dasjenige, was aus $\boldsymbol{F}(k)$ folgt, wenn überall $nk$ an die Stelle von $k$ gesetzt wird, also $\boldsymbol{F}(nk)$.

„Wenn also $\boldsymbol{F}(k)$ irgend eine ganze ganzzahlige Function der Wurzeln $\varOmega_k$ vorstellt, so ist immer $\boldsymbol{F}(k)^q = \boldsymbol{F}(nk) + n\boldsymbol{T}$; wo $\boldsymbol{T}$ eine ähnliche ganze Function, $n$ eine beliebige von $m$ verschiedene primäre complexe Primzahl und $q$ deren Norm bedeutet.”

Dieser Satz ist von besonderer Wichtigkeit für Anwendungen auf die Zahlentheorie. Man bemerke noch, daß die Coëfficienten in $\boldsymbol{T}$ von $k$ unabhängig sind. Übrigens kann auch $n = m$, also $q = p$ sein; dann reducirt sich $\boldsymbol{F}(nk) = \boldsymbol{F}(mk) = \boldsymbol{F}(0)$ auf eine ganze complexe Zahl und wird gleich dem Coëfficienten $h$ desjenigen Gliedes, in welchem sämmtliche Exponenten $\alpha_1, \alpha_2, \EISdots{4}\,\alpha_{p-1}$ der Null gleich sind: also selbst $= 0$, wenn ein solches Glied nicht vorkommt. Dies folgt daraus, daß $\varphi(0) = 0$ ist.

Wenn man die gefundene Gleichung $\boldsymbol{F}(k)^q = \boldsymbol{F}(nk) + n\boldsymbol{T}$ wiederholt auf beiden Seiten zur $q$ten Potenz erhebt und $\boldsymbol{F}(n^2k)$ statt $\boldsymbol{F}(nk)^q$, $\boldsymbol{F}(n^3k)$ statt $\boldsymbol{F}(n^2k)^q$ u. s. w. setzt, was nach derselben Gleichung erlaubt ist, so erhält man das allgemeinere Resultat
\[ \boldsymbol{F}(k)^{q^\mu} = \boldsymbol{F}(n^\mu k) + n\boldsymbol{T}; \]
wo $\boldsymbol{T}$ nicht dieselbe, aber eine ähnliche Function ist wie oben. Statt $n^\mu$ in $\boldsymbol{F}(n^\mu k)$ kann man natürlich seinen Rest $(\mathrm{mod.}\,m)$ setzen; ist z. B. $n^\mu \equiv 1\;(\mathrm{mod.}\,m)$, so hat man $\boldsymbol{F}(k)^{q^\mu} = \boldsymbol{F}(k) + n\boldsymbol{T}$.

Der allgemeine Coëfficient $h$ des Polynoms $\boldsymbol{F}$, welcher bisher als ganze Zahl angenommen wurde, könnte selbst eine oder mehrere andere Größen $z_1, z_2, \EISdots{4}$ in ganzen Verbindungen enthalten. Schreibt man, um diese letzteren sichtbar zu machen, $\boldsymbol{F}(k; z_1, z_2, \EISdots{4})$ statt $\boldsymbol{F}(k)$, so hat man in diesem Falle:
\begin{align*}
\boldsymbol{F}(k; z_1, z_2, \EISdots{4})^q &= \boldsymbol{F}(nk; z_1^q, z_2^q, \EISdots{4}) + n\boldsymbol{T}(z_1, z_2, \EISdots{4}),\\
\boldsymbol{F}(k; z_1, z_2, \EISdots{4})^{q^2} &= \boldsymbol{F}(n^2k; z_1^{q^2}, z_2^{q^2}\;\EISdots{4}) + n\boldsymbol{T}(z_1, z_2, \EISdots{4}),
\end{align*}
u. s. w. Fernere Reductionen bieten sich hier dar, wenn für die Größen \Pg{39:227}$z$ Wurzeln der Einheit genommen werden, oder auch lemniscatische Functionen aliquoter Theile des Umfanges $\boldsymbol{C}$, welche sich auf andere Divisoren $m'$, $m''$, u. s. w. beziehen. Namentlich findet sich, wenn $z$ irgend eine $p-1$te Wurzel der Einheit, $g$ eine primitive Congruenzwurzel $\mathrm{mod.}\,m$, $n \equiv g^{\nu} \;(\mathrm{mod.}\,m)$, und $\boldsymbol{F}(k; z)$ von der Form
\[ \boldsymbol{F}(k; z) = \boldsymbol{F}(k) + z\boldsymbol{F}(gk) + z^{2}\boldsymbol{F}(g^{2}k) + \mathrm{etc.} + z^{p-2}\boldsymbol{F}(g^{p-2}k) \]
angenommen wird:
\[ \boldsymbol{F}(k; z)^{q} = \boldsymbol{F}(nk; z^{q}) + n\boldsymbol{T}(z) = \omega^{-q\nu}\Sic{273}\boldsymbol{F}(k; z^{q}) + n\boldsymbol{T}(z). \]

Dies mag genügen, um die Verallgemeinerung desjenigen Princips zu zeigen, welches in seiner einfachsten Form durch die Gleichung $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)^{\boldsymbol{N}(n)} = \varphi\left(\frac{nk\boldsymbol{C}}{m}\right) + n\boldsymbol{T}$ dargestellt wird. Unter den zahlreichen Anwendungen desselben will ich nur hervorheben, daß sich mit Hülfe desselben die Divisoren (nämlich die complexen im gewöhnlichen \emph{Gaußischen} Sinne) derjenigen Gleichungen vollständig bestimmen lassen, welchen die Perioden aus den Wurzeln der Gleichung $\boldsymbol{W} = 0$ oder aus ganzen Functionen dieser Wurzeln Genüge leisten. Man erhält auf diese Weise zahlentheoretische Sätze von großer Allgemeinheit, welche denen von \emph{Kummer} für die Kreistheilung aufgestellten vollkommen analog sind. Was z. B. die Function $\boldsymbol{W}$ selbst betrifft, so hat dieselbe außer den Divisoren $1 + i$ und $m$ nur solche Primtheiler, welche $\equiv 1 \;(\mathrm{mod.}\,m)$ sind, und wenn umgekehrt $n$ eine complexe Primzahl $\equiv 1 \;(\mathrm{mod.}\,m)$ ist, so hat die Congruenz $\boldsymbol{W} \equiv 0 \;(\mathrm{mod.}\,n)$ $p - 1$ Wurzeln, nämlich so viele als ihr Grad beträgt. Ist ferner $\mu$ für \emph{irgend eine} primäre complexe Primzahl $n$ der kleinste Exponent, der $n^{\mu} \equiv 1 \;(\mathrm{mod.}\,m)$ macht, so ist $\boldsymbol{W} \equiv$ dem Producte aus $\frac{p-1}{\mu}$ ganzen ganzzahligen und \emph{irreductibeln} Ausdrücken $(\mathrm{mod.}\,n)$ (im Sinne von \emph{Schoenemann}) vom Grade $\mu$. Der letztere Satz ist das Analogon zu einem von \emph{Schoenemann} über den Ausdruck $\frac{x^{p}-1}{x-1}$ in seiner Abhandlung im 31ten Bande gegenwärtigen Journals bewiesenen Satzes\Sic{274}\footnote{\emph{Schoenemann} hat das Verdienst, zu einer allgemeineren und mehr erschöpfenden Auffassungsweise der Probleme über Congruenzen angeregt zu haben, indem er darauf aufmerksam machte, daß neben der gewöhnlichen Frage nach den Wurzeln einer Congruenz, resp. Lösbarkeit oder Nichtlösbarkeit derselben, welche sich nur auf die Linearfactoren bezieht, auch die Factoren höherer Grade eines in Hinsicht auf einen vorgelegten Modul zu untersuchenden Ausdrucks berücksichtigt werden müssen. Nachdem der genannte Verfasser gezeigt, daß sich jeder gegebene Ausdruck auf eine und nur eine Weise dem Producte irreductibler Factoren congruent setzen läßt, hat er ferner die Existenz, die Anzahl und die wichtigsten allgemeinen Eigenschaften der irreductibeln Congruenzen aller Grade nachgewiesen. --- Die von \emph{Kummer} Seite 107 ff. im 30ten Bande des gegenwärtigen Journals gegebenen Sätze müssen der Betrachtungsweise von \emph{Schoenemann} gemäß ergänzt werden; was keine großen Schwierigkeiten darbietet. Setzt man $p - 1 = ef$, und bedeutet $\mu$ den kleinsten Exponenten, welcher $q^\mu \equiv 1 \;(\mathrm{mod.}\,p)$ macht; ferner $\vartheta$ den größten gemeinschaftlichen Theiler zwischen $\frac{p-1}{\mu}$ und $\frac{p-1}{f} = e$, so ist die Gleichung vom $e$ten Grade für die Perioden aus $f$ Gliedern, wenn sie als Congruenz $(\mathrm{mod.}\,q)$ aufgefaßt wird, genau in $\vartheta$ irreductible Ausdrücke vom Grade $\frac{e}{\vartheta}$ zerfällbar; einige specielle Werthe der Primzahl $q$ geben Ausnahmefälle. Ganz Analoges gilt in Bezug auf die Wurzeln der Gleichung $\boldsymbol{W} = 0$, wenn statt der reellen Primzahl $q$ eine complexe $n$ gesetzt wird und wenn $\mu$ den kleinsten Exponenten bedeutet, der $n^\mu \equiv 1 \;(\mathrm{mod.}\,m)$ macht; wie ich in einer besondern Abhandlung beweisen werde. $n$ wird immer \emph{primär} angenommen.}.

\par\Needspace{5\baselineskip}%
\Pg{39:228}%
\Keep\Sec{§.~5.}{§ 5}

Die eben gemachten Auseinandersetzungen bezogen sich auf $\mathrm{mod.}\,n$, eine von $m$ verschiedene complexe Primzahl, und waren Folgerungen aus dem Satze, daß, mit Vernachlässigung des $n$fachen einer ganzen Function von $\varphi(t)$ und $\varphi(nt)$, $\varphi(nt)$ sich auf $\varphi(t)^q$ und umgekehrt $\varphi(t)^q$ sich auf $\varphi(nt)$ zurückführen läßt. Ich kehre jetzt zum Modul $m$ und zu denjenigen Schlüssen zurück, welche sich unmittelbar daran anknüpfen, daß in der Gleichung $\boldsymbol{W} = x^{p-1} + \boldsymbol{A}_1 x^{p-5} + \boldsymbol{A}_2 x^{p-9} + \mathrm{etc.} = 0$ die Coëfficienten $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, etc. durch $m$ theilbare ganze Zahlen sind. Da jede symmetrische ganze ganzzahlige Function der Wurzeln sich als ganze ganzzahlige Function dieser Coëfficienten ausdrücken läßt, so ist jede solche symmetrische Function einer ganzen Zahl gleich, welche $\equiv 0 \;(\mathrm{mod.}\,m)$. Eine Ausnahme macht der Fall, wenn in der symmetrischen Function ein Glied vorkommt, welches die Wurzeln gar nicht enthält: dann ist die Function dem unabhängigen Gliede congruent $(\mathrm{mod.}\,m)$. Z. B., wenn $w$, $w'$, $w''$, etc. die sämmtlichen $p-1$ Wurzeln der Gleichung $\boldsymbol{W} = 0$ bezeichnen, so ist ein Product aus $p-1$ Factoren, wie
\[
(a_0 + a_1 w + a_2 w^2 + \EISdots{4})(a_0 + a_1 w' + a_1\Sic{275} w'^2 + \mathrm{etc.})\EISdots{4},
\]
wo $a_0$, $a_1$, etc. ganze Zahlen sind, $\equiv$ dem unabhängigen Gliede $a_0^{p-1} \;(\mathrm{mod.}\,m)$; ein solches Product ist also immer $\equiv 1 \;(\mathrm{mod.}\,m)$ und nie durch $m$ theilbar, außer wenn $a_0$ durch $m$ theilbar ist. Unter den symmetrischen Functionen verdienen die Potenzsummen der Wurzeln eine besondere Beachtung. Bezeichnet man durch $\EISsum f(x)$ die Summe der $p-1$ Größen $f(w) + f(w') + f(w'') + \mathrm{etc.}$, so ist $\EISsum x^\mu \equiv 0 \;(\mathrm{mod.}\,m)$, außer für $\mu = 0$; dann ist $\EISsum x^0 = p-1 \equiv -1$ $(\mathrm{mod.}\,m)$. Wenn demnach $f(x)$ irgend eine ganze ganzzahlige Function von $x$ vorstellt, deren constantes Glied $= a$, so ist $\EISsum f(x) \equiv (p-1)a \equiv -a \;(\mathrm{mod.}\,m)$. \Pg{39:229}Die höheren Potenzsummen, von der $p - 1$ten incl. aufwärts, kann man auch nach mod. $m^2$ bestimmen, von der $2(p - 1)$ten an nach mod. $m^3$, u. s. w.; denn es ist $\EISsum \boldsymbol{W} = 0$, also $\EISsum x^{p-1} = -\boldsymbol{A}_1 \EISsum x^{p-5} - \EISdots{4} - m \EISsum x^0$, und da hier rechts jedes Glied außer dem letzten durch $m^2$ theilbar ist, so erhält man $\EISsum x^{p-1} \equiv -m(p - 1) \equiv m \;(\mathrm{mod.}\,m^2)$. Ferner ist auch $\EISsum x^{\mu} \boldsymbol{W} = 0$, also $\EISsum x^{p-1+\mu} = -\boldsymbol{A}_1 \EISsum x^{p-5+\mu} - \mathrm{etc.} \equiv 0 \;(\mathrm{mod.}\,m^2)$, wenn $\mu > 0$. Nachdem erst einmal bewiesen, daß alle Potenzsummen, deren Exponent zwischen $p - 1$ und $2(p - 1)$ liegt, durch $m^2$ theilbar sind, folgt wieder aus der Gleichung $\EISsum x^{p-1+\mu} = -\boldsymbol{A}_1 \EISsum x^{p-5+\mu} - \mathrm{etc.}$, daß $\EISsum x^{2(p-1)} \equiv -m^2 \;(\mathrm{mod.}\,m^3)$ und $\EISsum x^{2(p-1)+\mu} \equiv 0 \;(\mathrm{mod.}\,m^3)$. So fortfahrend erhält man durch Induction zum Resultat, daß allgemein
\[ \EISsum x^{\nu(p-1)} \equiv (-1)^{\nu+1} m^{\nu} \;(\mathrm{mod.}\,m^{\nu+1}), \qquad \EISsum x^{\nu(p-1)+\mu} \equiv 0 \;(\mathrm{mod.}\,m^{\nu+1}) \]
für $\mu > 0$ ist. Aus der eben angewendeten Form
\[ x^{p-1+\mu} = -\boldsymbol{A}_1 x^{p-5+\mu} - \boldsymbol{A}_5\Sic{276} x^{p-9+\mu} - \mathrm{etc.} \]
der Gleichung $\boldsymbol{W} = 0$, folgt auch, daß jede Potenz einer Wurzel derselben, deren Exponent $\geqq p - 1$ ist, sich als das $m$fache einer ganzen ganzzahligen Function dieser Wurzel darstellen läßt. Hieraus geht folgendes Princip hervor: „Wenn $x$ Wurzel der Gleichung $\boldsymbol{W} = 0$ ist und man darf in einer ganzen Function von $x$ Vielfache von $m$ weglassen, so ist es auch erlaubt, Potenzen von $x$ wegzulassen, oder hinzuzufügen, deren Exponent $\geqq p - 1$ ist, also z. B. nur diejenigen beizubehalten, deren Exponent $< p - 1$ ist.”

Es ist schon bemerkt worden, daß, wenn $w$ eine Wurzel der Gleichung $\boldsymbol{W} = 0$ bezeichnet, jede andere Wurzel derselben, welche zunächst als gebrochene Function von $w$ auftritt, auch als ganze Function von $w$ dargestellt werden kann; wobei jedoch ein numerischer Nenner nicht zu vermeiden ist. \emph{Ein solcher numerischer Nenner kann nie durch $m$ theilbar sein}\footnote{Für eine spätere Gelegenheit behalte ich mir vor, zu beweisen, daß bei der Reduction der ganzen Functionen mehrere\Sic{277} Wurzeln der Gleichung $\boldsymbol{W} = 0$ auf ganze Functionen einer Wurzel kein anderer Nenner auftreten kann, als eine Potenz von $1 + i$.}. Es sei $\varphi(nt) = \frac{x f_1(x)}{f(x)}$, wenn $\varphi(t) = x$, so ist $\frac{w f_1(w)}{f(w)}$ irgend eine zweite Wurzel der Gleichung $\boldsymbol{W} = 0$, wenn $n$ eine ganze complexe Zahl, die weder $\equiv 0$ noch $\equiv 1 \;(\mathrm{mod.}\,m)$ ist. Man verwandelt die gebrochene Function auf die bekannte Weise in eine ganze, wenn man sie in der Form $\frac{w f_1(w) f(w') f(w'') \EISdots{4}}{f(w) f(w') f(w'') \EISdots{4}}$ schreibt; der Nenner ist dann eine symmetrische Function aller Wurzeln, also eine \Pg{39:230}ganze Zahl, die mit $\vartheta$ bezeichnet werden mag; das Product $f(w')f(w'')\EISdots{4}$ wird einer ganzen ganzzahligen Function von $w$ gleich und der Zähler erhält die Form $a_1 w + a_5 w^5 + \EISdots{4}$, also der ganze Ausdruck die Form $\frac{1}{\vartheta}(a_1 w + a_5 w^5 + \EISdots{4})$; wo $a_1$, $a_5$ etc. ganze Zahlen sind; man kann immer annehmen, daß die ganze Function von $w$ in der Parenthese mit Hülfe der Gleichung $\boldsymbol{W} = 0$ auf einen Grad $< p - 1$ gebracht ist. Das constante Glied in $f(x)$ ist $= 1$, also ist $\vartheta = f(w)f(w')f(w'')\EISdots{4}$ nach einer obigen Bemerkung $\equiv 1 \;(\mathrm{mod.}\,m)$ und daher gewiß nicht durch $m$ theilbar. Man kann also $\frac{w f_1(w)}{f(w)} = w' = w\boldsymbol{F}(w)$ setzen, wo $\boldsymbol{F}(w)$ eine ganze Function von $w$ vom Grade $p - 5$ ist, deren Coëfficienten zwar gebrochene Zahlen sein können, welche aber sicher \emph{nicht} $m$ als Divisor in ihren Nennern enthalten. --- Obgleich die Coëfficienten von $\boldsymbol{F}(w)$ sich nicht \emph{a priori} angeben lassen dürften, so können doch ihre Reste in Hinsicht auf $\mathrm{mod.}\,m$ auf eine elementare Weise bestimmt werden. Aus der Gleichung $\frac{f_1(w)}{f(w)} = \boldsymbol{F}(w)$ oder $f_1(w) = f(w)\boldsymbol{F}(w)$ folgt, daß für einen unbestimmten Werth von $x$, $f_1(x) = f(x)\boldsymbol{F}(x) + \boldsymbol{W}\pdot\boldsymbol{H}$ ist; wo $\boldsymbol{H}$ eine ganze Function von $x$ mit rationalen Coëfficienten bedeutet, deren Nenner ebenfalls nicht den Divisor $m$ enthalten. Man entwickle den Quotienten $\frac{f_1(x)}{f(x)}$ in eine unendliche Reihe nach Potenzen von $x$ und bringe diese Reihe auf die Form $\boldsymbol{R}(x) + x^{p-1}\boldsymbol{S}(x)$; $\boldsymbol{R}(x)$ bedeutet den Anfang der Reihe bis zu der Potenz $x^{p-5}$ incl., also eine ganze (geschlossene) Function von $x$ vom Grade $p - 5$, und $\boldsymbol{S}(x)$ eine unendliche Reihe; man erhält dann
\[ f_1(x) = f(x)\boldsymbol{R}(x) + x^{p-1}\boldsymbol{S}(x)f(x). \]
Das Product $\boldsymbol{S}(x)f(x)$ muß sich auf einen geschlossenen Ausdruck reduciren, da $f_1(x) - f(x)\boldsymbol{R}(x)$ ein solcher ist. Es läßt sich auch das ganze Problem über die Entwicklung des Anfangs $\boldsymbol{R}(x)$ der unendlichen Reihe so auffassen, als handelte es sich darum, eine ganze Function $\boldsymbol{R}(x)$ zu bestimmen, von der Art, daß die Differenz $f_1(x) - f(x)\boldsymbol{R}(x)$ durch $x^{p-1}$ algebraisch theilbar wird. Es sei also $f_1(x) = f(x)\boldsymbol{R}(x) + x^{p-1}\boldsymbol{T}(x)$. Setzt man diesen Werth von $f_1(x)$ in die obige Gleichung, so kommt
\[ f(x)\boldsymbol{R}(x) + x^{p-1}\boldsymbol{T}(x) = f(x)\boldsymbol{F}(x) + \boldsymbol{W}\pdot\boldsymbol{H}. \]
Setzt man hier für $x$ eine Wurzel $w$ der Gleichung $\boldsymbol{W} = 0$, so ergiebt sich $f(w)(\boldsymbol{F}(w) - \boldsymbol{R}(w)) = w^{p-1}\boldsymbol{T}(w)$. $\boldsymbol{R}(x)$ ist nichts anderes als der Anfang \Pg{39:231}der Entwicklung von $\frac{\varphi(nt)}{\varphi(t)}$ nach Potenzen von $\varphi(t) = x$, und da diese Entwicklung nur bis zu $x^{p-5}$ fortgesetzt werden soll, so kann nach (§.~3.) in den Nennern der Coëfficienten von $\boldsymbol{R}(x)$ kein Primtheiler vorkommen, dessen Norm $> p - 4$, also namentlich nicht der Divisor $m$, dessen Norm $p$ ist; dieser Divisor kann, der Bildung von $\boldsymbol{T}(x)$ gemäß, eben so wenig in den Nennern der Coëfficienten von $\boldsymbol{T}(x)$ enthalten sein. Multiplicirt man nun die zuletzt gefundene Gleichung auf beiden Seiten mit $f(w')f(w'')\EISdots{4}$, setzt wieder das Product $f(w)f(w')f(w'')\EISdots{4}$ der ganzen, nicht durch $m$ theilbaren Zahl $\vartheta$ gleich, verwandelt $f(w')f(w'')\EISdots{4}$ in eine ganze Function von $w$ und dividirt endlich durch $\vartheta$, so erhält man $\boldsymbol{F}(w) - \boldsymbol{R}(w)$, als das Product aus $w^{p-1}$ in eine ganze Function von $w$ dargestellt, deren Coëfficienten rational sind und den Divisor $m$ \emph{nicht} in ihren Nennern enthalten. Da nun $w^{p-1}$ dem $m$fachen einer ganzen Function von $w$ gleich ist, nemlich $= -\boldsymbol{A}_1 w^{p-5} - \mathrm{etc.} - m$, so wird $\boldsymbol{F}(w) - \boldsymbol{R}(w)$ ebenfalls dem $m$fachen einer solchen Function gleich. In Rücksicht auf die Irreductibilität der Gleichung $\boldsymbol{W} = 0$, und daraus, daß $\boldsymbol{F}(w) - \boldsymbol{R}(w)$ von niedrigerem Grade als $\boldsymbol{W}$ ist, ergiebt sich, daß in Hinsicht auf die Coëfficienten $\boldsymbol{F}(x) \equiv \boldsymbol{R}(x) \;(\mathrm{mod.}\,m)$ sein muß. Bisher ist angenommen worden, daß $\boldsymbol{F}(x)$ zuvor mit Hülfe der Gleichung $\boldsymbol{W} = 0$ auf den niedrigsten Grad reducirt worden sei: aber selbst ohne diese Reduction würde noch immer derjenige Theil von $\boldsymbol{F}(x)$, welcher niedrigere Potenzen als $x^{p-1}$ enthält, $\equiv \boldsymbol{R}(x) \;(\mathrm{mod.}\,m)$ sein, da ja bei jener Reduction $w^{p-1}$ und höhere Potenzen von $w$, wie schon oben bemerkt, nur auf Glieder führen, die den Factor $m$ enthalten. „Wenn man also auf irgend eine Art $\frac{\varphi(nt)}{\varphi(t)}$, für den Fall, daß $\varphi(t) = x$ eine Wurzel der Gleichung $\boldsymbol{W} = 0$ ist, als ganze Function von $\varphi(t)$ ausdrückt, so sind die Coëfficienten derjenigen Potenzen von $x$ in dieser ganzen Function, welche vor $x^{p-1}$ vorhergehen, $\equiv$ den Coëfficienten der entsprechenden Potenzen in der unendlichen Reihen-Entwicklung von $\frac{\varphi(nt)}{\varphi(t)}$ nach Potenzen von $x$; oder auch, es ist $\varphi(nt) =$ dem Anfange der Entwicklung von $\varphi(nt)$, wenn man die Reihe vor $x^p$ abschneidet, $+$ dem $m$fachen einer ganzen Function von $x$, welche den Factor $x$ enthält.” Die gebrochenen Zahlen hindern nicht die Anwendung der gewöhnlichen Sätze von Congruenzen, sobald man sich nur überzeugt, daß keiner der vorkommenden Nenner den Modul als Divisor enthält. Statt des Anfangs der Entwicklung von $\varphi(nt)$ kann man auch irgend eine andere ganze Function \Pg{39:232}von $x$ setzen, welche mit demselben in den vor $x^p$ vorhergehenden Potenzen übereinstimmt: denn $x^p$ und höhere Potenzen von $x$ lassen sich sofort in das $m$fache einer ganzen durch $x$ theilbaren Function verwandeln; nur müssen dabei stets Glieder vermieden werden, welche $m$ im Nenner haben. Man kann also z. B. $\varphi(nt)$ nach Potenzen von $t$ entwickeln, vor $t^p$ abschneiden und für $t$ überall den Anfang seiner Entwicklung bis $x^p$ excl. setzen, statt daß man eigentlich in jeder einzelnen Potenz von $t$ bei der Entwicklung nach $x$ vor $x^p$ abschneiden müßte. Setzt man also, wie in (§.~3.),
\[ t = x + \beta_5 x^5 + \beta_9 x^9 + \mathrm{in\ inf.}, \quad x = t + \gamma_5 t^5 + \gamma_9 t^9 + \mathrm{in\ inf.} \]
und ferner die ganze Function $x + \beta_5 x^5 + \EISdots{4} + \beta_{p-4} x^{p-4} = \xi$, so ist $\varphi(nt) = n\xi + \gamma_5 n^5 \xi^5 + \gamma_9 n^9 \xi^9 + \EISdots{4} + \gamma_{p-4} n^{p-4} \xi^{p-4} +$ dem $m$fachen einer durch $x$ theilbaren ganzen Function von $x$, wenn für $x$ eine Wurzel der Gleichung $\boldsymbol{W} = 0$ gesetzt wird. Bezeichnet man durch $\boldsymbol{E}$ irgend eine ganze Function von $x$, deren Coëfficienten rational sind und $m$ nicht im Nenner enthalten, und setzt
\[ t + \gamma_5 t^5 + \EISdots{4} + \gamma_{p-4} t^{p-4} = \chi(t), \]
so wird
\[ \varphi(nt) = \chi(n\xi) + m\pdot x\pdot \boldsymbol{E}. \]

Es seien jetzt $r_1$, $r_2$, $r_3$, $\EISdots{4}$ beliebige, nicht durch $m$ theilbare ganze complexe Zahlen, $\alpha_1$, $\alpha_2$, $\alpha_3$, $\EISdots{4}$ beliebige nicht negative ganze Exponenten, deren Summe $\alpha_1 + \alpha_2 + \alpha_3 + \EISdots{4} = \sigma$, und es sei der Ausdruck
\[ \varphi(r_1t)^{\alpha_1} \varphi(r_2t)^{\alpha_2} \varphi(r_3t)^{\alpha_3} \EISdots{4} = \boldsymbol{Z}; \]
so folgt leicht aus dem eben bewiesenen Resultate, daß
\[ \boldsymbol{Z} = \chi(r_1\xi)^{\alpha_1} \chi(r_2\xi)^{\alpha_2} \chi(r_3\xi)^{\alpha_3} \EISdots{4} + m\pdot x^\sigma\pdot \boldsymbol{E} \ \mathrm{ist}, \]
wenn für $x$ irgend eine Wurzel der Gleichung $\boldsymbol{W} = 0$ gesetzt wird, oder auch daß $\boldsymbol{Z} =$ dem Anfange der Entwicklung von $\boldsymbol{Z}$ nach Potenzen von $x$ ist, wenn man vor der Potenz $x^{p-1+\sigma}$ abschneidet, $+ mx^\sigma\pdot \boldsymbol{E}$. Man hat auch $\boldsymbol{Z} = \boldsymbol{Z}' + mx^\sigma\pdot \boldsymbol{E}$, wenn man $\boldsymbol{Z}'$ so bestimmt, daß $\boldsymbol{Z}$ nach Potenzen von $t$ bis $t^{p-1+\sigma}$ excl. entwickelt wird, welcher Theil der Entwicklung die Potenzen $t^\sigma$, $t^{\sigma+4}$, etc. bis $t^{p-5+\sigma}$ enthält, und dann statt der Potenzen von $t$ die ihnen gleichen Reihen nach $x$ setzt, die man entweder sämmtlich, oder in denen man auch bloß die eine Reihe für $t$ selbst vor $x^{p-1+\sigma}$ abbrechen kann.

Setzt man resp. $kr_1$, $kr_2$, etc. statt $r_1$, $r_2$, etc. und bezeichnet $\varphi(kr_1t)^{\alpha_1} \varphi(kr_2t)^{\alpha_2} \EISdots{4}$ durch $\boldsymbol{Z}_k$, so erhält man allgemein $\boldsymbol{Z}_k = \boldsymbol{Z}'_k + mx^\sigma\pdot \boldsymbol{E}_k$; wo die Coëfficienten von $\boldsymbol{E}_k$, gleichviel auf welche Weise, von $k$ abhangen, \Pg{39:233}und wo $\boldsymbol{Z}'_k$ gefunden wird, wenn man in der Entwicklung von $\boldsymbol{Z}$ nach $t$ überall $kt$ statt $t$ schreibt und dann wie oben verfährt. Wir wollen jetzt $k$ seine $p-1$ incongruenten Werthe $(\mathrm{mod.}\,m)$ durchlaufen lassen, und indem wir durch $\EISsum\boldsymbol{Z}_k$ die sich auf diese $p-1$ Werthe von $k$ erstreckende Summe bezeichnen, die aus einer solchen Summation hervorgehende Zahl in Bezug auf eine möglichst hohe Potenz von $m$ als Modul zu bestimmen suchen. Zunächst hat man $\EISsum\boldsymbol{Z}_k = \EISsum\boldsymbol{Z}'_k + m x^{\sigma} \EISsum\boldsymbol{E}_k$; $\EISsum\boldsymbol{E}_k$ ist wieder von der Form $\boldsymbol{E}$, da $k$ nur in den Coëfficienten vorkommt, also kann man auch bloß schreiben:
\[ \EISsum\boldsymbol{Z}_k = \EISsum\boldsymbol{Z}'_k + m x^{\sigma} \pdot \boldsymbol{E}. \]
Der Anfang der Entwicklung von $\boldsymbol{Z}_k$ ist von der Form
\[ \delta_{\sigma} t^{\sigma} \pdot k^{\sigma} + \delta_{\sigma+4} t^{\sigma+4} \pdot k^{\sigma+4} + \EISdots{4} + \delta_{\sigma+p-5} t^{\sigma+p-5} \pdot k^{\sigma+p-5}, \]
wo die Coëfficienten nicht von $k$ abhangen. Es ist daher
\[ \EISsum\boldsymbol{Z}'_k = \delta_{\sigma} t^{\sigma} \pdot \EISsum k^{\sigma} + \delta_{\sigma+4} t^{\sigma+4} \EISsum k^{\sigma+4} + \EISdots{4} + \delta_{\sigma+p-5} \pdot t^{\sigma+p-5} \pdot \EISsum k^{\sigma+p-5}, \]
wenn man die Potenzen von $t$ durch den Anfang ihrer Entwicklungen nach $x$ ersetzt, also durch ganze Functionen von $x$, die übrigens sämmtlich durch $x^{\sigma}$ theilbar sind. Nun ist bekanntlich immer $\EISsum k^{\mu} \equiv 0 \;(\mathrm{mod.}\,m)$, außer wenn der Exponent $\mu$ durch $p-1$ theilbar ist; in diesem letzteren Falle ist $\EISsum k^{\mu} \equiv 1 + 1 + \EISdots{4} + 1 \equiv p - 1 \;(\mathrm{mod.}\,m)$. Wendet man Dies auf die in obiger Reihe vorkommenden Summen dieser Art an, so erhält man ein Resultat von der Form
\[ \EISsum\boldsymbol{Z}'_k = -\delta_{\nu(p-1)} t^{\nu(p-1)} + m x^{\sigma} \pdot \boldsymbol{E}, \]
wenn $\nu(p-1)$ das einzige Vielfache von $p-1$ bezeichnet, welches sich unter den Exponenten $\sigma$, $\sigma + 4$, $\sigma + 8$, \EISdots{4} bis $\sigma + p - 5$ befinden kann; ist $\sigma \equiv 0 \;(\mathrm{mod.}\,4)$, so befindet sich immer ein Vielfaches von $p-1$ unter diesen Zahlen; im entgegengesetzten Falle verschwindet $\EISsum\boldsymbol{Z}_k$, denn diese Summe muß ungeändert bleiben, wenn man $ik$ statt $k$ setzt, indem $ik$, ebensowohl wie $k$, ein reducirtes Restensystem $(\mathrm{mod.}\,m)$ durchläuft. Nun ist, wie aus $\varphi(it) = i\varphi(t)$ folgt, $\boldsymbol{Z}_{ik} = i^{\sigma}\boldsymbol{Z}_k$, also $i^{\sigma}\EISsum\boldsymbol{Z}_k = \EISsum\boldsymbol{Z}_k$ und daher $\EISsum\boldsymbol{Z}_k = 0$, außer wenn $i^{\sigma} = 1$, nämlich $\sigma \equiv 0 \;(\mathrm{mod.}\,4)$. Nehmen wir also $\sigma$ als ein Vielfaches von 4 an und substituiren $\EISsum\boldsymbol{Z}'_k = -\delta_{\nu(p-1)} t^{\nu(p-1)} + m x^{\sigma} \boldsymbol{E}$ in $\EISsum\boldsymbol{Z}_k = \EISsum\boldsymbol{Z}'_k + m x^{\sigma} \boldsymbol{E}$, so kommt $\EISsum\boldsymbol{Z}_k = -\delta_{\nu(p-1)} t^{\nu(p-1)} + m x^{\sigma} \boldsymbol{E}$, indem die beiden ganzen Functionen $\boldsymbol{E}$ in eine einzige zusammengezogen werden. Hier ist noch die Potenz $t^{\nu(p-1)}$ in Potenzen von $x$ umzusetzen, deren niedrigste $x^{\nu(p-1)}$ und deren höchste $x^{\sigma+p-5}$ ist. Um nun $\EISsum\boldsymbol{Z}_k$ in Bezug auf eine möglichst hohe Potenz von $m$ als Modul zu bestimmen, müssen die Größen \Pg{39:234}zur rechten Seite $-\delta_{\nu(p-1)}t^{\nu(p-1)}$ und $mx^{\sigma}\boldsymbol{E}$ untersucht werden, von denen die erste nur eine symbolische Bedeutung hat. Aus der Gleichung $x^{p-1+\mu} = -\boldsymbol{A}_1x^{p-5+\mu} - \mathrm{etc.} - mx^{\mu}$ folgt, wie schon oben bemerkt, daß $x^{p-1+\mu}$ dem $m$fachen einer ganzen Function von $x$ gleich ist. Man kann hinzufügen, daß diese ganze Function mit $x^{\mu}$ aufgeht; es ist also $x^{p-1+\mu} = mx^{\mu}\boldsymbol{E}$; für $\mu = 0$ ist $x^{p-1} = mx\boldsymbol{E} - m$. Hieraus und aus der obigen Gleichung, wenn man in derselben $\mu \geqq p - 1$ setzt, folgt wieder, daß $x^{2(p-1)} = m^2x\boldsymbol{E} + m^2$ und $x^{2(p-1)+\mu} = m^2x^{\mu}\boldsymbol{E}$. Benutzt man dies und setzt in obiger Gleichung $x^{p-1+\mu} = -\boldsymbol{A}_1x^{p-5+\mu}$ etc., $\mu \geqq 2(p-1)$, so kommt $x^{3(p-1)} = m^3x\boldsymbol{E} - m^3$, $x^{3(p-1)+\mu} = m^3x^{\mu}\boldsymbol{E}$. So fortfahrend erhält man allgemein $x^{\lambda(p-1)} = m^{\lambda}x\boldsymbol{E} + (-1)^{\lambda}m^{\lambda}$ und $x^{\lambda(p-1)+\mu} = m^{\lambda}x^{\mu}\boldsymbol{E}$. Jede Potenz von $x$ also, deren Exponent $> \lambda(p-1)$ ist, ist $=$ dem Product aus $m^{\lambda}$ in eine ganze Function von $x$, welche durch eine gewisse Potenz von $x$, mindestens durch $x$ selbst theilbar ist; wenn der Exponent $= \lambda(p-1)$ ist, so muß zu einem solchen Producte noch $(-m)^{\lambda}$ hinzugefügt werden. Da nun die ganze Zahl $\nu$ oben so bestimmt worden ist, daß gewiß $\sigma > (\nu-1)(p-1)$ ist, so sind $x^{\sigma}$ und alle höheren Potenzen von $x$ als $x^{\sigma}$ von der Form $m^{(\nu-1)}x\boldsymbol{E}$; von derselben Form ist also auch $x^{\sigma}\boldsymbol{E}$, und daher $mx^{\sigma}\boldsymbol{E}$ von der Form $m^{\nu}x\boldsymbol{E}$. Was die Bestandtheile von $t^{\nu(p-1)}$ betrifft, so ist das erste Glied $x^{\nu(p-1)} = m^{\nu}x\boldsymbol{E} + (-m)^{\nu}$; die folgenden, welche höhere Potenzen von $x$ enthalten, sind von den Formen resp. $m^{\nu}x\boldsymbol{E}$, $m^{\nu}x^2\boldsymbol{E}$, $m^{\nu}x^3\boldsymbol{E}$, u. s. w., also, um zusammenzufassen, sämmtlich von der Form $m^{\nu}x\boldsymbol{E}$. Im Ganzen hat man also für $t^{\nu(p-1)}$ einen Ausdruck von der Form $m^{\nu}x\boldsymbol{E} + (-m)^{\nu}$ zu setzen, und da auch $mx^{\sigma}\boldsymbol{E} = m^{\nu}x\boldsymbol{E}$ gefunden worden ist, so erhält man
\[ \EISsum \boldsymbol{Z}_k = -\delta_{\nu(p-1)}t^{\nu(p-1)} + mx^{\sigma}\boldsymbol{E} = m^{\nu}x\boldsymbol{E} + (-1)^{\nu+1}\delta_{\nu(p-1)}\pdot m^{\nu}. \]
Es läßt sich annehmen, daß die ganze Function $\boldsymbol{E}$ in dem letzten Ausdrucke mit Hülfe der Gleichung $\boldsymbol{W} = 0$ auf den $p - 2$ten Grad erniedrigt ist; dann ist $x\boldsymbol{E}$ vom $p - 1$ten Grade; das höchste Glied in $x\boldsymbol{E}$, welches die Potenz $x^{p-1}$ enthält, läßt sich wieder auf die Form $m\boldsymbol{E}'$ bringen, und die Gleichung wird so endlich zu
\[ \EISsum \boldsymbol{Z}_k = m^{\nu}x\boldsymbol{E} + m^{\nu+1}\boldsymbol{E}' + (-1)^{\nu+1}\delta_{\nu(p-1)}m^{\nu}; \]
wo $\boldsymbol{E}$ vom $p - 3$ten, also $x\boldsymbol{E}$ vom $p - 2$ten und $\boldsymbol{E}'$ ebenfalls vom $p - 2$ten Grade ist. $\EISsum \boldsymbol{Z}_k$ ist, wie leicht zu beweisen, eine ganze, mindestens eine rationale Zahl. Zur rechten Seite der Gleichung befindet sich eine ganze Function von niedrigerem Grade als $\boldsymbol{W}$, und da die Gleichung für alle Wurzeln $x$ der Gleichung $\boldsymbol{W} = 0$ Statt findet, so muß sie identisch erfüllt werden; es \Pg{39:235}muß daher $\EISsum\boldsymbol{Z}_k$ dem constanten, von $x$ freien Gliede rechts gleich sein. In dem Theile $m^\nu x\boldsymbol{E}$ findet sich kein solches constantes Glied, also muß $\EISsum\boldsymbol{Z}_k =$ dem constanten Gliede in $m^{\nu+1}\boldsymbol{E}' + (-1)^{\nu+1}\delta_{\nu(p-1)}m^\nu$ sein, mithin ist
\[ \EISsum\boldsymbol{Z}_k \equiv (-1)^{\nu+1}\delta_{\nu(p-1)}m^\nu \;(\mathrm{mod.}\,m^{\nu+1}). \]
Die eben gefundenen merkwürdigen Resultate lassen sich auf eine etwas allgemeinere Weise folgendermaßen aussprechen:

„Wenn $\boldsymbol{F}(k)$ eine \emph{homogene} ganze ganzzahlige Function der Wurzeln $\varphi\left(\frac{r_1k\boldsymbol{C}}{m}\right)$, $\varphi\left(\frac{r_2k\boldsymbol{C}}{m}\right)$, \EISdots{4} vom Grade $\sigma$ bedeutet und man bezeichnet durch $\nu(p-1)$ das kleinste Vielfache von $p-1$, welches der Bedingung $\sigma \leqq \nu(p-1)$ genügt, so ist die Summe $\EISsum \boldsymbol{F}(k)$, in der das Zeichen $\EISsum$ sich auf die $p-1$ incongruenten, nicht durch $m$ theilbaren Werthe von $k$ bezieht, einer durch $m^\nu$ theilbaren ganzen Zahl gleich. Setzt man ferner $t$ an die Stelle von $\frac{k\boldsymbol{C}}{m}$ in $\boldsymbol{F}(k)$ und betrachtet $t$ als eine unbestimmte Variable, nach deren Potenzen man $\boldsymbol{F}(k)$ in eine unendliche Reihe entwickelt, so ist der Quotient $\frac{(-1)^{\nu+1}}{m^\nu}\EISsum \boldsymbol{F}(k)$ $\equiv$ dem Coëfficienten von $t^{\nu(p-1)}$ in dieser Reihe, welche durch elementare Methoden bestimmt werden kann. Endlich ist $\boldsymbol{F}(k)$ selbst einer ganzen Function von $x = \varphi(t) = \varphi\left(\frac{k\boldsymbol{C}}{m}\right)$ gleich, welche, bis auf Vielfache von $m$, mit demjenigen Theile jener Reihe übereinstimmt, welcher die Potenzen von $x$, von $x^\sigma$ an bis $x^{\sigma+p-5}$ incl. enthält.”

Aus diesem Satze ergiebt sich leicht folgender.

„Wenn unter denselben Voraussetzungen $\boldsymbol{F}(k)$ selbst einen rationalen (ganzen) Werth hat, so ist dieser Werth durch $m^\nu$ theilbar und der Quotient $\frac{1}{m^\nu}\boldsymbol{F}(k) \equiv (-1)^\nu\delta \;(\mathrm{mod.}\,m)$; wo $\delta$ den Coëfficienten von $t^{\nu(p-1)}$ in der obigen Reihe bezeichnet.”

Denn wenn $\boldsymbol{F}(k)$ einen rationalen Werth hat, so muß dieser (nach §.~2. am Schlusse) für alle $p-1$ Werthe von $k$ derselbe bleiben; es ist also dann $\EISsum \boldsymbol{F}(k) = (p-1)\boldsymbol{F}(k)$ und $\frac{1}{m^\nu}\EISsum \boldsymbol{F}(k) = (p-1)\pdot\frac{\boldsymbol{F}(k)}{m^\nu}$, also da $p \equiv 0 \;(\mathrm{mod.}\,m)$, $\frac{1}{m^\nu}\boldsymbol{F}(k) \equiv -\frac{1}{m^\nu}\EISsum \boldsymbol{F}(k) \equiv (-1)^\nu\delta$.

\par\Needspace{5\baselineskip}%
\Pg{39:236}%
\Keep\Sec{§.~6.}{§ 6}

Der große Nutzen dieser Sätze kann erst durch mannigfaltige Anwendungen auf specielle Probleme klar werden, welche ich in der Folge zu geben beabsichtige. Bei diesen Anwendungen wird man die bisherigen Principien gewöhnlich mit dem folgenden Hülfssatze in Verbindung zu bringen haben, dessen Nothwendigkeit sich schon im Vorhergehenden fühlbar gemacht hat: daß nämlich: „wenn eine ganze ganzzahlige Function der Wurzeln der Gleichung $\boldsymbol{W} = 0$ einer \emph{rationalen} Zahl gleich ist, diese letztere nothwendig \emph{ganz} sein muß.” Dieser leicht zu beweisende Hülfssatz, welcher für jede Gleichung richtig ist, deren höchster Term die Einheit zum Coëfficienten und sonst ganze Coëfficienten hat, scheint von \emph{Abel} merkwürdiger Weise übersehen worden zu sein, da er mehrere solche Verbindungen der Wurzeln aufstellt, welche rationale Werthe haben, ohne zu bemerken, daß sie deshalb allein schon nothwendig auch \emph{ganze} Werthe haben müssen; Niemand wird aber bezweifeln, daß man der vollständigen Erkenntniß einer Größe bei weitem näher gerückt ist, wenn man weiß, sie sei eine \emph{ganze} Zahl, als wenn man bloß weiß, sie sei eine \emph{rationale} Zahl; wäre es auch, anderer Vortheile nicht zu gedenken, die sich später zeigen werden, bloß aus dem einfachen Grunde, weil eine ganze Zahl durch Einschließung zwischen Grenzen ermittelt werden kann, was bei einer bloß rationalen, deren es unendlich viele zwischen gegebenen Grenzen giebt, nicht der Fall ist. --- Um den Hülfssatz zu beweisen, sei $x^{\mu} + a_1 x^{\mu-1} + a_2 x^{\mu-2} + \EISdots{4} + a_{\mu} = \boldsymbol{X} = 0$ irgend eine Gleichung, in welcher $a_1, a_2, \EISdots{4}$ ganze (reelle oder complexe) Zahlen sind; $\alpha, \beta, \gamma, \EISdots{4}\omega$ seien ihre $\mu$ Wurzeln und $f(\alpha, \beta, \gamma, \EISdots{4}\, \omega) = z$ sei eine beliebig gegebene ganze Function dieser Wurzeln mit ganzen Coëfficienten, also eine Summe von Termen von der Form $h\alpha^{n}\beta^{n'}\gamma^{n''}\EISdots{4}$, wo $h$ eine ganze Zahl ist und die Exponenten positive ganze Zahlen sind. Man permutire in der Function $f(\alpha, \beta, \gamma, \EISdots{4}\omega)$ die Wurzeln $\alpha, \beta, \gamma, \EISdots{4}\omega$ auf alle mögliche Arten und bezeichne die durch solche Permutation hervorgehenden Ausdrücke durch $z', z'', z'''$, etc.; es wird hierbei keine Rücksicht darauf genommen, ob einige dieser Ausdrücke, incl. $z$ selbst, einander gleich sind, sei es wegen ihrer Form, oder wegen ihres numerischen Werthes; man bilde rein typisch alle Permutationen, und es wird dann die Anzahl der Größen $z, z', z'', z'''$, etc. $1\pdot 2\pdot 3\EISdots{4}\mu$ betragen; welche letztere Zahl für einen Augenblick durch $\varPi$ bezeichnet sei. Bildet man nun das Product $(x - z)(x - z')(x - z'')\EISdots{4} = x^{\varPi} + b_1 x^{\varPi-1} + b_2 x^{\varPi-2} + \mathrm{etc.} = \boldsymbol{Y}$, so ist $z$ eine Wurzel der Gleichung $\boldsymbol{Y} = 0$ vom Grade $\varPi$. Ich behaupte, \Pg{39:237}daß die Coëfficienten $b_1$, $b_2$, etc. ganze Zahlen sein werden; denn sie sind offenbar zunächst ganze ganzzahlige und symmetrische Functionen von $z$, $z'$, $z''$, etc., also auch eben solche Functionen der Wurzeln $\alpha$, $\beta$, $\gamma$, \EISdots{4} $\omega$: folglich sind sie endlich ganze ganzzahlige Functionen der Coëfficienten $a_1$, $a_2$, \EISdots{4}, also ganze Zahlen. Man kann $b_1$, $b_2$, \EISdots{4} übrigens\footnote{Zur numerischen Berechnung und nicht zum Beweise des Satzes.} in die Potenzsummen der Größen $z$, $z'$, $z''$, \EISdots{4} ausdrücken, und diese Potenzsummen setzen sich aus Summen von der Form $h\boldsymbol{S}\alpha^{\nu}\beta^{\nu'}\gamma^{\nu''}\EISdots{4}$ zusammen, wo das Zeichen $\boldsymbol{S}$ sich auf alle Permutationen der Wurzeln $\alpha$, $\beta$, $\gamma$, \EISdots{4} bezieht. Nun ist bekanntlich jede rationale Wurzel einer Gleichung von der Form $\boldsymbol{Y} = 0$ einer ganzen Zahl gleich: denn wäre $z = \frac{c}{d}$, wo $c$ und $d$ ganze Zahlen sind, die keinen gemeinschaftlichen Theiler haben, so erhielte man aus $z^{\varPi} + b_1 z^{\varPi-1} + b_2 z^{\varPi-2} + \EISdots{4} = 0$ die unmögliche Gleichung
\[ \frac{c^{\varPi}}{d} = -b_1 c^{\varPi-1} - b_2 c^{\varPi-2}\pdot d - b_3 c^{\varPi-3}\pdot d^2 - \mathrm{etc.}, \]
in welcher links ein Bruch und rechts lauter ganze Zahlen stehen. Es kann also wirklich $z$ keinen rationalen Werth haben, ohne einer ganzen Zahl gleich zu sein. Es ist möglich, daß der eben bewiesene Satz schon von Anderen aufgestellt worden ist, ich lege auch keinen weiteren Werth auf denselben, als insofern er mir von mannigfaltigem Nutzen bei meinen Untersuchungen gewesen ist. Um die Art der Anwendung desselben zu zeigen, will ich mit Beibehaltung der obigen Bezeichnung noch einmal auf die Betrachtung der Summen von der Form $\EISsum \boldsymbol{F}(k)$ zurückgehen. Aus der ursprünglichen Form von $\EISsum \boldsymbol{F}(k)$ ersieht man \emph{nicht}, daß es eine symmetrische Function aller Wurzeln der Gleichung $\boldsymbol{W} = 0$ ist, man ersieht nur, daß es eine solche Function ist, welche man eine \emph{cyclische} nennen könnte, nemlich welche bei einer cyclischen Permutation der Wurzeln ungeändert bleibt. Hieraus folgt noch nicht, daß sie die Eigenschaften symmetrischer Functionen der Wurzeln theilt, und es würde dieser Schluß bei einer Gleichung im Allgemeinen gänzlich ungerechtfertigt sein; daß dessenungeachtet $\EISsum \boldsymbol{F}(k)$ in eine symmetrische Function der Wurzeln und somit in eine rationale Zahl verwandelt werden kann, liegt daran, daß jede Wurzel als rationale Function \emph{einer} Wurzel dargestellt werden kann, also an einer speciellen Eigenthümlichkeit der Gleichung $\boldsymbol{W} = 0$, und es ist dies gerade ein Punct bei diesen Untersuchungen, welcher von \emph{Abel} mit großer Klarheit hervorgehoben worden ist. Da man nämlich $\varphi\left(\frac{r_1 k\boldsymbol{C}}{m}\right)$, \Pg{39:238}$\varphi\left(\frac{r_2 k\boldsymbol{C}}{m}\right)$, u. s. w. durch rationale und sogar ganze Functionen von $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$ mit rationalen Coëfficienten ausdrücken kann, so wird auch $\boldsymbol{F}(k) =$ einer solchen Function von $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$ allein, nämlich
\[ \boldsymbol{F}(k) = \varPsi\left(\varphi\left(\frac{k\boldsymbol{C}}{m}\right)\right) = a_0 + a_1\varphi\left(\frac{k\boldsymbol{C}}{m}\right) + a_2\varphi\left(\frac{k\boldsymbol{C}}{m}\right)^2 + \mathrm{etc.}, \]
wo $a_0$, $a_1$, etc., rationale, \emph{nicht} nothwendig ganze Zahlen sind, und es ist dann $\EISsum \boldsymbol{F}(k) = a_0(p-1) + a_1\EISsum\varphi\left(\frac{k\boldsymbol{C}}{m}\right) + a_2\EISsum\varphi\left(\frac{k\boldsymbol{C}}{m}\right)^2 + \mathrm{etc.} =$ einer symmetrischen Function aller Wurzeln mit rationalen Coëfficienten $=$ einer \emph{rationalen} Zahl. Wenn diese Transformation von $\EISsum \boldsymbol{F}(k)$ nothwendig war, um zu zeigen, daß es einen rationalen Werth hat, so muß man doch bei der Anwendung des obigen Hülfssatzes gerade auf die \emph{ursprüngliche} Form von $\EISsum \boldsymbol{F}(k)$ zurückgehen. Da es in dieser Form eine ganze Function mit \emph{ganzen} Coëfficienten der Wurzeln (nicht \emph{einer} Wurzel) ist, so muß es einer ganzen Zahl gleich sein, wenn es überhaupt einen rationalen Werth hat, und dies ist eben gezeigt worden. Die auf dem vorhin eingeschlagenen Wege der Transformation von $\EISsum \boldsymbol{F}(k)$ in eine symmetrische Function gefundene rationale Zahl muß sich also, gleichviel auf welche Weise, auf eine ganze reduciren. Im Allgemeinen: „Wenn eine ganze ganzzahlige Function der Wurzeln der Gleichung $\boldsymbol{W} = 0$ sich auf irgend eine Weise in eine symmetrische Function der Wurzeln, wenn auch nur mit rationalen Coëfficienten, transformiren läßt, so ist sie einer \emph{ganzen} Zahl gleich”, denn sie ist dann als symmetrische Function einer rationalen, also deshalb nach dem Hülfsatze einer ganzen Zahl gleich. Diese Bemerkung gilt für jede Gleichung von der Form $x^{\mu} + a_1 x^{\mu-1} + a_2 x^{\mu-2} + \EISdots{4}$, in der $a_1$, $a_2$, \EISdots{4} ganze Zahlen sind. Nicht so ist es mit der folgenden Bemerkung, welche erfordert, daß jede Wurzel sich als rationale ganzzahlige Function einer Wurzel ausdrücken läßt, nämlich: „Wenn $\boldsymbol{F}(k)$, eine ganze ganzzahlige Function der Wurzeln $\varphi\left(\frac{r_1 k\boldsymbol{C}}{m}\right)$, $\varphi\left(\frac{r_2 k\boldsymbol{C}}{m}\right)$, etc., für alle $p - 1$ Werthe von $k$ denselben Werth behält, so ist $\boldsymbol{F}(k)$, nämlich dieser gemeinschaftliche Werth, selbst eine ganze Zahl”; denn es ist in diesem Falle $(p-1)\boldsymbol{F}(k) = \EISsum \boldsymbol{F}(k)$, welche letztere Summe sich wiederum, wie oben, in eine symmetrische Function der $p - 1$ Wurzeln $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$, also in eine rationale Zahl transformirt; es ist also $(p-1)\boldsymbol{F}(k)$ und mithin auch $\boldsymbol{F}(k)$ in diesem Falle einer rationalen Zahl gleich, und letztere muß nach dem Hülfssatze ganz sein, da $\boldsymbol{F}(k)$ mit ganzen \Pg{39:239}Coëfficienten vorausgesetzt wurde. Kürzer kann das eben Bewiesene so ausgesprochen werden:

„Jede \emph{cyclische} ganze ganzzahlige Function der Wurzeln der Gleichung $\boldsymbol{W} = 0$ ist einer \emph{ganzen} Zahl gleich.” Der letztere Satz ist in dieser Form um so wichtiger, da die algebraische Auflösung der Gleichung $\boldsymbol{W} = 0$, wie schon \emph{Abel} gezeigt hat, wesentlich von den Eigenschaften und der Auffindung der \emph{cyclischen} Functionen der Wurzeln abhangt; d. h. derjenigen, welche bei einer \emph{cyclischen} Permutation der Wurzeln ungeändert bleiben. Wenn die Coëfficienten der cyclischen Function, statt ganze Zahlen zu sein, ganze ganzzahlige Functionen einer neuen Größe $z$ sind, so kann man behaupten, daß die cyclische Function, welche in diesem Falle, um $z$ sichtbar zu machen, durch $\boldsymbol{F}(k; z)$ bezeichnet werden mag, sich auf eine ganze ganzzahlige Function von $z$ reducirt; nur muß vorausgesetzt werden können, daß $\boldsymbol{F}(k; z)$ für \emph{mehr} Werthe von $z$ die Eigenschaft einer cyclischen Verbindung hat, als ihr Grad in Bezug auf $z$ beträgt. Denn setzt man, was erlaubt ist,
\[ \boldsymbol{F}(k; z) = \boldsymbol{F}_0(k) + \boldsymbol{F}_1(k)z + \boldsymbol{F}_2(k)z^2 + \EISdots{4} + \boldsymbol{F}_\mu(k)z^\mu, \]
wo die Coëfficienten ganze ganzzahlige Functionen der Wurzeln der Gleichung $\boldsymbol{W} = 0$ sind, so hat man für jeden zweiten Werth $k'$ von $k$:
\[ \boldsymbol{F}_0(k') + \boldsymbol{F}_1(k')z + \EISdots{4} + \boldsymbol{F}_\mu(k')z^\mu = \boldsymbol{F}_0(k) + \boldsymbol{F}_1(k)z + \EISdots{4} + \boldsymbol{F}_\mu(k)z^\mu, \]
und wenn diese Gleichung für \emph{mehr} als $\mu$ Werthe von $z$ besteht, so muß einzeln $\boldsymbol{F}_0(k') = \boldsymbol{F}_0(k)$, $\boldsymbol{F}_1(k') = \boldsymbol{F}_1(k)$ u. s. w. sein; es sind also dann die Coëfficienten der einzelnen Potenzen von $z$ selbst cyclische Functionen, folglich nach dem Obigen ganze Zahlen, und $\boldsymbol{F}(k; z)$ nimmt die Form
\[ a_0 + a_1z + a_2z^2 + \EISdots{4} + a_\mu z^\mu \]
an, wo $a_0$, $a_1$, etc. ganze (complexe) Zahlen sind. Die Voraussetzung, daß $\boldsymbol{F}(k; z)$ für \emph{mehr} Werthe von $z$ \emph{cyclisch} sein soll, als der Grad in Bezug auf $z$ beträgt, wird z. B. erfüllt, wenn $z$ Wurzel einer Gleichung mit ganzen Coëfficienten ist und die Eigenschaft der cyclischen Unveränderlichkeit von $\boldsymbol{F}(k; z)$ für alle Wurzeln dieser Gleichung Statt findet, mag übrigens $\boldsymbol{F}(k; z)$ dann von so hohem Grade gegeben sein, als man will; denn man kann diesen Grad mit Hülfe der Gleichung, welcher $z$ genügt, unter den Grad der Gleichung selbst reduciren, und zwar ohne einen Nenner einzuführen\footnote{Der Coëfficient des höchsten Gliedes der Gleichung, welcher $z$ genügt, wird $= 1$ angenommen, und es soll das Nämliche auch in der Folge bei allen Gleichungen mit ganzen Coëfficienten stillschweigend vorausgesetzt werden.}, so daß $\boldsymbol{F}(k; z)$ nach dieser Reduction immer noch ganzzahlig bleibt, aber zu einem Grade \Pg{39:240}herabsinkt, der durch die Anzahl der Wurzeln der Gleichung, welcher $z$ genügt, mindestens um eine Einheit übertroffen wird. So ist z. B. wenn man durch $\lambda$ irgend einen Theiler von $p-1$, durch $z$ irgend eine Wurzel der Gleichung $z^{\lambda} = 1$ und durch $g$ eine primitive Congruenzwurzel $(\mathrm{mod.}\,m)$ bezeichnet, die $\lambda$te Potenz jedes Ausdrucks wie
\[ \boldsymbol{F}(k) + z\boldsymbol{F}(gk) + z^{2}\boldsymbol{F}(g^{2}k) + \EISdots{4} + z^{p-2}\boldsymbol{F}(g^{p-2}k) = \boldsymbol{L} \]
eine cyclische Function und deshalb von der Form
\[ \boldsymbol{L}^{\lambda} = a_{0} + a_{1}z + a_{2}z^{2} + \EISdots{4} + a_{\lambda-1}z^{\lambda-1}; \]
wo $a_{0}$, $a_{1}$, etc. \emph{ganze,} nicht bloß rationale Zahlen (von der Form $a + bi$) sind, so oft für $\boldsymbol{F}(k)$ irgend eine ganze ganzzahlige Function der Wurzeln $\varphi\left(\frac{rk\boldsymbol{C}}{m}\right)$ gesetzt wird. Eben so verhält es sich mit einer Menge ähnlicher Verbindungen, in denen Wurzeln der Einheit neben Wurzeln der Gleichung $\boldsymbol{W} = 0$ vorkommen und die zum Theil von \emph{Abel} betrachtet worden sind, bei denen man auch aus dem einmal erwiesenen cyclischen Verhalten schließen kann, daß sie sich \emph{ganzzahlig} in diejenigen Elemente \emph{allein} ausdrücken lassen, welche sie in ihrer ursprünglichen Form neben den Wurzeln der Gleichung $\boldsymbol{W} = 0$ enthalten.

Wenn die cyclische Function homogen in Bezug auf die Wurzeln und vom Grade $\sigma$ ist, so ist ihr Werth, nach dem weiter oben (§.~5.) Bewiesenen, durch $m^{\nu}$ theilbar, wo $\nu$ die kleinste der Bedingung $\sigma \leqq \nu(p-1)$ entsprechende ganze Zahl ist; und der Quotient, den sie durch $m^{\nu}$ dividirt giebt, ist $\equiv (-1)^{\nu}\delta \;(\mathrm{mod.}\,m)$, wenn wieder $\delta$ wie oben den Coëfficienten von $t^{\nu(p-1)}$ in der Reihe bezeichnet, welche aus der cyclischen Function entspringt, nachdem man in derselben die unbestimmte Variable $t$ an die Stelle von $\frac{k\boldsymbol{C}}{m}$ gesetzt hat. Dies gilt auch, wenn die cyclische Function noch $z$ enthält, also von der Form $\boldsymbol{F}(k; z) = \boldsymbol{F}_{0}(k) + \boldsymbol{F}_{1}(k)\pdot z +$ etc. ist, und hierbei einzeln $\boldsymbol{F}_{0}(k)$, $\boldsymbol{F}_{1}(k)$, etc. cyclisch sind; diese letzteren Coëfficienten sind dann selbst durch $m^{\nu}$ theilbar, und $\delta$ wird eine Function von $z$. Man kann bei der Bestimmung von $\delta$ beliebig Vielfache von $m$ vernachlässigen und dadurch den Werth von $\delta$ auf eine möglichst einfache Form reduciren, da $\delta$ doch nur in einer \emph{Congruenz} $(\mathrm{mod.}\,m)$ vorkommt. Betrachten wir, um diese Art der Reduction deutlich zu machen, noch einmal die Potenz $\boldsymbol{L}^{\lambda}$. Dieselbe ist homogen und vom Grade $\lambda\tau$, wenn $\boldsymbol{F}(k)$, in $\boldsymbol{L} = \boldsymbol{F}(k) + z\boldsymbol{F}(gk) + z^{2}\boldsymbol{F}(g^{2}k) +$ etc., homogen und vom Grade $\tau$ ist. Bezeichnet $\nu(p-1)$ das kleinste die Zahl $\lambda\tau$ \Pg{39:241}übertreffende oder auch das ihr gleiche Vielfache von $p - 1$, so sind in $\boldsymbol{L}^{\lambda} = a_0 + a_1 z + a_2 z^2 + \EISdots{4} + a_{\lambda-1} z^{\lambda-1}$ die ganzen Zahlen $a_0$, $a_1$, etc. durch $m^{\nu}$ theilbar und also $\boldsymbol{L}^{\lambda} = m^{\nu} (b_0 + b_1 z + \mathrm{etc.})$, wo $b_0$, $b_1$, etc. ebenfalls ganze Zahlen sind. Den Rest der letzteren (mod. $m$) kann man nun bestimmen, wenn man den Coëfficienten von $t^{\nu(p-1)}$ in der Entwicklung von $\boldsymbol{L}^{\lambda}$ aufsucht. Um diese Entwicklung zu erhalten, hat man zunächst statt $\boldsymbol{F}(k)$ dieselbe ganze ganzzahlige Function von $\varphi(r_1 t)$, $\varphi(r_2 t)$, etc. zu setzen, welche $\boldsymbol{F}(k)$ von $\varphi\left(\frac{r_1 k\boldsymbol{C}}{m}\right)$, $\varphi\left(\frac{r_2 k\boldsymbol{C}}{m}\right)$, etc. bedeutet, und die so erhaltene Function der unbestimmten Variabeln $t$ nach Potenzen von $t$ zu entwickeln. Es sei die hieraus hervorgehende Reihe $c_0 + c_1 t + c_2 t^2 + \mathrm{etc.}$, oder besser:
\[ c_{\tau} t^{\tau} + c_{\tau+1} t^{\tau+1} + \mathrm{in\ inf.} = \boldsymbol{R}(t). \]
Es ist nämlich $\boldsymbol{F}(k)$ von der Dimension $\tau$ in Bezug auf die Wurzeln angenommen worden, und da jede der Größen $\varphi(r_1 t)$, $\varphi(r_2 t)$, etc. in ihrer Entwicklung schon mit der ersten Potenz von $t$ und nicht mit einem constanten Gliede beginnt, so fängt eine ganze Function derselben von der Ordnung $\tau$ mit der Potenz $t^{\tau}$ an. Für $\boldsymbol{F}(gk)$, $\boldsymbol{F}(g^2k)$, etc. hat man dann die Entwicklungen $\boldsymbol{R}(gt)$, $\boldsymbol{R}(g^2 t)$, etc. zu setzen; diese sämmtlichen Entwicklungen brauchen nur bis $t^{\tau+p-1}$ excl. fortgeführt zu werden. An die Stelle von $\boldsymbol{L}$ tritt auf diese Weise
\begin{gather*}
c^{\tau}\Sic{278} (1 + zg^{\tau} + z^2 g^{2\tau} + \EISdots{4} + z^{p-2} g^{(p-2)\tau}) t^{\tau} \\
+ c_{\tau+1} (1 + zg^{\tau+1} + z^2 g^{2(\tau+1)} + \EISdots{4} + z^{p-2} g^{(p-2)(\tau+1)}) t^{\tau+1} + \mathrm{etc.} \\
= c_{\tau} t^{\tau} \EISsum z^{\mu} g^{\mu\tau} + c_{\tau+1} t^{\tau+1} \EISsum z^{\mu} g^{\mu(\tau+1)} + \mathrm{etc.} = \boldsymbol{L}(t),
\end{gather*}
und in der $\lambda$ten Potenz dieser Reihe $\boldsymbol{L}(t)$ hat man den Coëfficienten von $t^{\nu(p-1)}$ aufzusuchen. Bezeichnet man denselben durch $\delta = \delta_0 + \delta_1 z + \mathrm{etc.} + \delta_{\lambda-1} z^{\lambda-1}$, so ist $b_0 \equiv \delta_0$, $b_1 \equiv \delta_1$ etc. (mod. $m$). Bei der Aufsuchung von $\delta$ findet nun, da man Vielfache von $m$ vernachlässigen darf, folgende Vereinfachung Statt. Man kann, wenn $p - 1 = \lambda e$ gesetzt wird, aus der Reihe $\boldsymbol{L}(t)$ alle diejenigen Potenzen von $t$ weglassen, deren Exponent nicht mit $e$ aufgeht, denn ihre Coëfficienten sind durch $m$ theilbar. Man hat nämlich allgemein, wegen $z^{\lambda} = 1$, für jede ganze Zahl $\varrho$:
\begin{gather*}
1 + zg^{\varrho} + z^2 g^{2\varrho} + \EISdots{4} + z^{p-2} g^{(p-2)\varrho} = \mathrm{dem\ Producte} \\
(1 + zg^{\varrho} + z^2 g^{2\varrho} + \EISdots{4} + z^{\lambda-1} g^{(\lambda-1)\varrho})(1 + g^{\lambda\varrho} + g^{2\lambda\varrho} + \EISdots{4} + g^{(e-1)\lambda\varrho}),
\end{gather*}
und hier ist der zweite Factor $= \frac{1 - g^{e\lambda\varrho}}{1 - g^{\lambda\varrho}} = \frac{1 - g^{\varrho(p-1)}}{1 - g^{\varrho\lambda}}$ durch $m$ theilbar, \Pg{39:242}außer wenn $\varrho \equiv 0 \;(\mathrm{mod.}\,e)$, dann ist derselbe $\equiv e \;(\mathrm{mod.}\,m)$; unter den Werthen $\varrho = \tau$, $\tau + 1$, $\tau + 2$, etc. brauchen also, da übrigens keiner der Coëfficienten $c_{\tau}$, $c_{\tau+1}$, bis $c_{\tau+p-2}$ den Divisor $m$ im Nenner enthalten kann, nur die durch $e$ theilbaren beibehalten zu werden, und an die Stelle von $\boldsymbol{L}(t)$ kann man schreiben:
\[ e\pdot\{c_{\nu e}(1 + zg^{\nu e} + z^2 g^{2\nu e} + \EISdots{4} + z^{\lambda-1} g^{(\lambda-1)\nu e})\, t^{\nu e} + \mathrm{etc.}\}. \]
In der $\lambda$ten Potenz dieser Reihe ist der Coëfficient der niedrigsten Potenz von $t$, deren Exponent mit $p - 1$ aufgeht, nämlich der Coëfficient von $t^{\lambda\nu e} = t^{\nu(p-1)}$, offenbar
\[ e^{\lambda} c^{\lambda}_{\nu e}(1 + zg^{\nu e} + z^2 g^{2\nu e} + \EISdots{4} + z^{\lambda-1} g^{(\lambda-1)\nu e})^{\lambda}. \]
Diesem sehr einfachen Ausdrucke, mit $(-1)^{\nu}$ multiplicirt, ist also die ganze complexe Zahl aus $\lambda$ten Wurzeln der Einheit
\[ \frac{\boldsymbol{L}^{\lambda}}{m^{\nu}} = b_0 + b_1 z + b_2 z^2 + \EISdots{4} + b_{\lambda-1} z^{\lambda-1} \text{ congruent } (\mathrm{mod.}\,m). \]
Setzt man hier an die Stelle von $z$ eine Wurzel der Congruenz $z^{\lambda} \equiv 1 \;(\mathrm{mod.}\,m)$, also eine Potenz von $g^{e}$, so verwandelt sich der Factor
\[ 1 + zg^{\nu e} + \EISdots{4} + z^{\lambda-1} g^{(\lambda-1)\nu e}, \]
welcher $= \frac{1 - g^{\nu(p-1)}}{1 - zg^{\nu e}}$ ist, in eine durch $m$ theilbare ganze Zahl; mit Ausnahme des einzigen Falles, wenn gerade die specielle Wurzel $g^{-\nu e}$ statt $z$ gesetzt wird. In diesem Falle wird der eben betrachtete Factor $\equiv \lambda \;(\mathrm{mod.}\,m)$. Die mehrgliedrig complexe Zahl $b_0 + b_1 z + \EISdots{4}$ geht also für jede Wurzel der Congruenz $z^{\lambda} \equiv 1 \;(\mathrm{mod.}\,m)$ in eine durch $m$ theilbare ganze Zahl über; nur für die eine Wurzel $g^{-\nu e}$ geht sie in eine ganze Zahl über, welche $\equiv (-1)^{\nu} e^{\lambda} c^{\lambda}_{\nu e}\pdot\lambda^{\lambda} \equiv (-1)^{\nu}(p - 1)^{\lambda} c^{\lambda}_{\nu e} \equiv (-1)^{\nu+\lambda} c^{\lambda}_{\nu e} \;(\mathrm{mod.}\,m)$ ist, d. h. $\equiv (-1)^{\nu+\lambda}$mal der $\lambda$ten Potenz des Coëfficienten von $t^{\nu e}$ in der für $\boldsymbol{F}(k)$ zu setzenden unendlichen Reihe. Im Vorbeigehen bemerkt, heißt dies, im Sinne der von \emph{Kummer} eingeführten idealen Primfactoren: die complexe Zahl $b_0 + b_1 z + \EISdots{4}$ enthält alle idealen Primfactoren von $m$ aus $\lambda$ten Wurzeln der Einheit, mit Ausnahme desjenigen, welcher zur Congruenzwurzel $g^{-\nu e}$ gehört; der letztere kann nur dann in $b_0 + b_1 z +$ etc. enthalten sein, wenn der Coëfficient $c_{\nu e}$ durch $m$ theilbar ist. Analoge Betrachtungen lassen sich, statt auf die Potenz $\boldsymbol{L}^{\lambda}$, auf ein Product mehrerer Factoren von der Form $\boldsymbol{F}(k) + z^{\alpha} \boldsymbol{F}(gk) + z^{2\alpha} \boldsymbol{F}(g^2 k) +$ etc. anwenden, welches eine \emph{cyclische} Function darstellt, sobald die Summe aller Exponenten $\alpha$ in den verschiedenen Factoren ein Vielfaches von $\lambda$ ergiebt, mag übrigens die Function $\boldsymbol{F}$ als dieselbe, oder verschieden in den verschiedenen \Pg{39:243}Factoren angenommen werden. Ohne für den Augenblick in weiteres Detail einzugehen, will ich unter den Resultaten, welche sich in Folge einer ausführlichen Entwicklung der obigen Principien ergeben und auf welche ich später zurückkommen werde, nur eine characteristische Eigenschaft der in den Auflösungsformeln für die Wurzeln der Gleichung $\boldsymbol{W} = 0$ vorkommenden \emph{Irrationalitäten} als besonders bemerkenswerth hervorheben. Ehe die neuesten zahlentheoretischen Arbeiten von \emph{Kummer} erschienen und mir bekannt geworden waren, hatte ich diese Eigenschaft in einer ziemlich complicirten Form gefunden; sie läßt sich mit größter Einfachheit und Kürze aufstellen, wenn man den schon oben berührten Begriff der \emph{idealen} Zahlen zu Hülfe nimmt, und zwar müssen die Elemente der idealen Zahlen nicht als reell, wie bei \emph{Kummer}, sondern selbst als complex und von der Form: $a + bi$ angenommen werden. Man findet dann, daß mit Hülfe dieser Gattung idealer Zahlen den Formeln für die Theilung der ganzen Lemniscate durch den Divisor $m$ immer eine solche Form gegeben werden kann, \emph{daß die vorkommenden Wurzelzeichen sich nur auf ideale Primfactoren des Divisors $m$ beziehen und daß die Potenzen und Producte jener Primfactoren von $m$ unter den Wurzelzeichen ein demjenigen ganz analoges Gesetz befolgen,} welches \emph{Kummer} für die Kreistheilung und in Rücksicht auf die gewöhnlichen idealen Primfactoren der reellen Primzahl $p$ nachgewiesen hat. Die so beschriebenen Irrationalitäten sind in der Lemniscatentheilung noch mit gewissen rationalen Factoren außerhalb des Wurzelzeichens multiplicirt, welche durch die complicirte Natur der lemniscatischen Functionen bedingt werden. Diese zu den wesentlichen Wurzelgrößen hinzutretenden rationalen Factoren entziehen sich den von mir angewandten Principien; sie kommen übrigens auch schon in der Kreistheilung vor, wenn man statt der Wurzeln der Einheit andere trigonometrische Functionen, z. B. die Tangenten aliquoter Theile des Kreis-Umfanges betrachtet. Glücklicher Weise ist aber die Bestimmung der genannten Factoren für eine ganze Reihe von zahlentheoretischen Anwendungen nicht erforderlich, sondern nur die genaue Untersuchung der wesentlichen Wurzelgrößen selbst; welche letztere, wie bemerkt, mittels der obigen Principien vollständig durchgeführt werden kann.

\Sec{§.~7.}{§ 7}

Nachdem in den vorhergehenden drei Paragraphen allgemeine Principien auseinandergesetzt worden sind, auf die ich mich in der Folge stützen \Pg{39:244}werde, soll hier die vollständige Durchführung eines speciellen Problems aus der Lemniscatentheilung versucht werden, welches wegen seiner Anwendung in der Theorie der 8ten Potenzreste ein besonderes Interesse hat. Neben den cyclischen Verbindungen der Wurzeln der Gleichung $\boldsymbol{W} = 0$ hat schon \emph{Abel} diejenigen als besonders wichtig erkannt, welche, wie dies z. B. bei dem oben betrachteten Ausdrucke $\boldsymbol{F}(k) + z\boldsymbol{F}(gk) + z^2\boldsymbol{F}(g^2k) + \mathrm{etc.}$ der Fall ist, zu einer gewissen Potenz erhoben werden müssen, um eine cyclische Function zu ergeben. Ich beabsichtige hier ins Einzelne solche Functionen zu untersuchen, deren \emph{achte} Potenz die eben genannte Eigenschaft hat und welche man als cyclische Verbindungen achter Ordnung bezeichnen kann, während dann die früher definirten gewöhnliche cyclische Functionen, oder cyclische Functionen erster Ordnung benannt werden müssen. Zuvor will ich noch einige Bemerkungen über die cyclischen Functionen 2ter und 4ter Ordnung vorausschicken, deren Untersuchung als Einleitung zu der viel schwierigeren Theorie der cyclischen Functionen 8ter Ordnung angesehen werden kann.

In einer früheren Abhandlung ist bereits ein sehr einfacher Ausdruck betrachtet worden, dessen \emph{4te} Potenz einen rationalen Werth annimmt; ich will denselben hier in einer von der dortigen etwas verschiedenen Weise darstellen. Bezeichnet man der Kürze wegen die Wurzeln $\varphi\left(\frac{r\boldsymbol{C}}{m}\right)$ durch $\psi(r)$ und, wie oben, durch $g$ eine primitive Congruenzwurzel $(\mathrm{mod.}\,m)$, so sind
\[ \psi(k), \quad \psi(gk), \quad \psi(g^2k), \EISdots{4}\, \psi(g^{p-1}\Sic{279}k) \tag*{(1.)} \]
die sämmtlichen Wurzeln der Gleichung $\boldsymbol{W} = 0$. Ich wähle die Zahl $g$ unter derjenigen Hälfte, welche der Bedingung $g^{\frac{1}{4}(p-1)} \equiv i \;(\mathrm{mod.}\,m)$ und \emph{nicht} der entgegengesetzten $g^{\frac{1}{4}(p-1)} \equiv i\Sic{280} \;(\mathrm{mod.}\,m)$ genügen. Bildet man den Ausdruck
\[ \psi(k)\psi(gk)\psi(g^2k) \EISdots{4}\, \psi(g^{p-2}k), \]
so ist derselbe, als Product aller Wurzeln, $=$ dem letzten Coëfficienten der Gleichung $\boldsymbol{W} = 0$, und zwar mit positivem Zeichen, weil der Grad $p - 1$ dieser Gleichung eine gerade Zahl ist. Man hat folglich
\[ \psi(k)\psi(gk)\psi(g^2k) \EISdots{4} \psi(g^{p-2}k) = m. \tag*{(2.)} \]
Dieses Product, dessen Werth $m$ ist, will ich in vier Partialproducte zerlegen, indem ich die ersten $\frac{1}{4}(p - 1)$ Factoren und dann von den folgenden ebenfalls immer $\frac{1}{4}(p - 1)$ vereinige. Diese vier Partialproducte lassen sich leicht auf einander reduciren. Bezeichnet man das erste derselben mit $\boldsymbol{P}(k)$, setzt also
\[ \boldsymbol{P}(k) = \psi(k)\psi(gk) \EISdots{4} \psi(g^{\frac{1}{4}(p-5)}k) \tag*{(3.)} \]
\Pg{39:245}und bedenkt, daß allgemein
\[ \psi(g^{\frac{1}{4}(p-1)}r) = \psi(ir) = i\psi(r), \quad \psi(g^{\frac{1}{2}(p-1)}r) = \psi(-r) = -\psi(r); \]
und endlich $\psi(g^{\frac{3}{4}(p-1)}r) = \psi(-ir) = -i\psi(r)$ ist, so sieht man leicht, daß die drei folgenden Producte durch resp. $i^{\frac{1}{4}(p-1)}\pdot\boldsymbol{P}(k)$, $(-1)^{\frac{1}{4}(p-1)}\boldsymbol{P}(k)$, $(-i)^{\frac{1}{4}(p-1)}\boldsymbol{P}(k)$ ausgedrückt werden können und daß demnach das ganze Product in (2.) durch $i^{\frac{1}{4}(p-1)}\pdot(-1)^{\frac{1}{4}(p-1)}\pdot(-i)^{\frac{1}{4}(p-1)}\pdot\boldsymbol{P}(k)^4 = (-1)^{\frac{1}{4}(p-1)}\pdot\boldsymbol{P}(k)^4$ ersetzt werden kann. Hieraus ergiebt sich
\[ \boldsymbol{P}(k)^4 = (-1)^{\frac{1}{4}(p-1)}\pdot m = \varepsilon m, \tag*{(4.)} \]
wo $\boldsymbol{P}(k)$ durch (3.) bestimmt ist. --- Der Ausdruck $\boldsymbol{P}(k)$ ist eine cyclische Function 4ter Ordnung und $\boldsymbol{P}(k)^4$ eine gewöhnliche cyclische Function. Um im Allgemeinen von dem cyclischen Verhalten eines Ausdrucks sich zu überzeugen, genügt es offenbar, zu untersuchen, ob derselbe durch die Substitution von $gk$ statt $k$ unverändert bleibe. Man hat
\[ \boldsymbol{P}(gk) = \psi(gk)\psi(g^2k) \EISdots{4} \psi(g^{\frac{1}{4}(p-5)}k)\psi(g^{\frac{1}{4}(p-1)}k), \]
und da $\psi(g^{\frac{1}{4}(p-1)}k) = \psi(ik) = i\psi(k)$ ist, so genügt $\boldsymbol{P}(k)$ der Relation $\boldsymbol{P}(gk) = i\boldsymbol{P}(k)$, und es ist folglich $\boldsymbol{P}(gk)^4 = \boldsymbol{P}(k)^4$. Ich will auf eine bestimmtere Weise, als oben geschehen, durch die Benennung cyclische Functionen vierter Ordnung alle diejenigen ganzen ganzzahligen Functionen der Größen (1.) definiren, welche der Relation $\boldsymbol{F}(gk) = i\boldsymbol{F}(k)$ oder auch der entgegengesetzten Relation $\boldsymbol{F}(gk) = i^3\boldsymbol{F}(k)$ Genüge leisten; für die cyclischen Functionen der zweiten Ordnung soll auf analoge Weise die Bedingung $\boldsymbol{F}(gk) = -\boldsymbol{F}(k)$ als Definition festgesetzt werden. Unter dieser Voraussetzung ist nicht allein die vierte Potenz jeder cyclischen Function vierter Ordnung, sondern auch das Product aus irgend vier, welche derselben Relation genügen, und aus zweien, die den beiden entgegengesetzten Relationen genügen, eine gewöhnliche cyclische Function; Dasselbe gilt von dem Producte aus irgend zwei Functionen zweiter Ordnung. Da demnach, mit Rücksicht auf (§.~6.), die eben bezeichneten Verbindungen \emph{ganzen Zahlen} gleich sein müssen, so kann man diese Bemerkung dazu anwenden, um die Werthe aller cyclischen Functionen zweiter und vierter Ordnung auf den bereits durch (4.) ermittelten Werth von $\boldsymbol{P}(k)$ zurückzuführen. Gesetzt die drei Functionen $\boldsymbol{F}(k)$, $\boldsymbol{F}'(k)$, $\boldsymbol{F}''(k)$ genügen den Bedingungen resp. $\boldsymbol{F}(gk) = i\boldsymbol{F}(k)$, $\boldsymbol{F}'(gk) = -i\boldsymbol{F}'(k)$, $\boldsymbol{F}''(gk) = -\boldsymbol{F}''(k)$, so sind, da auch $\boldsymbol{P}(gk) = i\boldsymbol{P}(k)$ ist, die folgenden Combinationen $\boldsymbol{F}(k)\boldsymbol{P}(k)^3$, $\boldsymbol{F}'(k)\boldsymbol{P}(k)$ und $\boldsymbol{F}''(k)\boldsymbol{P}(k)^2$ ganzen Zahlen gleich. Bezeichnet man diese ganzen Zahlen durch $h$, $h'$, $h''$ und erhebt zur vierten Potenz, so erhält man, mit \Pg{39:246}Rücksicht auf den Werth von $\boldsymbol{P}(k)^4$, aus (4.):
\[ \boldsymbol{F}(k)^4\pdot(\varepsilon m)^3 = h^4, \quad \boldsymbol{F}'(k)^4\pdot\varepsilon m = h'^4, \quad \boldsymbol{F}''(k)^4\pdot m^2 = h''^4. \]
Da nun auch $\boldsymbol{F}(k)^4$, $\boldsymbol{F}'(k)^4$ und $\boldsymbol{F}''(k)^4$ ganzen Zahlen gleich sind, so müssen $h^4$, $h'^4$, $h''^4$ durch $m$ theilbar sein, und da $m$ eine Primzahl ist, so muß Dasselbe von $h$, $h'$, $h''$ gelten. Setzt man demnach
\[ h = mh_1, \quad h' = mh_1', \quad h'' = mh_1'', \]
so erhält man, nach Weglassung gemeinschaftlicher Factoren, die Resultate
\[ \boldsymbol{F}(k) = h_1\sqrt[4]{(\varepsilon m)}, \quad \boldsymbol{F}'(k) = h_1'\sqrt[4]{(\varepsilon m)^3}, \quad \boldsymbol{F}''(k) = h_1''\sqrt{(\varepsilon m)}, \]
welche in folgenden Lehrsatz vereinigt werden können:

„Bezeichnet man durch $\varDelta$ die Wurzelgröße $\sqrt[4]{((-1)^{\frac{1}{4}(p-1)}\pdot m)}$, so ist der Werth jeder cyclischen Function vierter Ordnung, welche der Bedingung $\boldsymbol{F}(gk) = i\boldsymbol{F}(k)$ genügt, von der Form $h\varDelta$. Genügt dieselbe der Bedingung $\boldsymbol{F}(gk) = -i\boldsymbol{F}(k)$, so ist ihr Werth von der Form $h\varDelta^3$. Endlich: ist der Werth jeder cyclischen Function zweiter Ordnung, welche der Bedingung $\boldsymbol{F}(gk) = -\boldsymbol{F}(k)$ genügt, von der Form $h\varDelta^2$; und es bedeutet dabei $h$ jedesmal eine von der Natur der Function abhängige \emph{ganze Zahl.}”

Als Beispiel betrachte man den Ausdruck
\[ \psi(k)^\mu + i^\alpha\psi(gk)^\mu + i^{2\alpha}\psi(g^2k)^\mu + \EISdots{4} + i^{(p-2)\alpha}\psi(g^{p-2}k)^\mu, \]
welcher in die Categorie der bei \emph{Abel} vorkommenden gehört. Die vierte Potenz dieses Ausdrucks ist von der Form $h^4(-1)^{\frac{1}{4}(p-1)}m$, oder von der Form $h^4(-1)^{\frac{1}{4}(p-1)}m^3$, je nachdem $\alpha \equiv 3$ oder $\equiv 1 \;(\mathrm{mod.}\,4)$ ist. Wenn $\alpha \equiv 2 \;(\mathrm{mod.}\,4)$, so ist schon das Quadrat desselben eine ganze Zahl von der Form $h^2(-1)^{\frac{1}{4}(p-1)}m$.

In gewissen Fällen kann die ganze Zahl $h$ sich auf Null reduciren; in solchen Fällen ist die cyclische Function selbst $= 0$ und die Form des Resultats wird illusorisch, da es sich von selbst versteht, daß Null die Eigenschaften der cyclischen Functionen theilt und unter den mannigfaltigsten Formen aufgefaßt werden kann; daß aber immer solche Verbindungen existiren, für welche \emph{$h$ von Null verschieden} ist, ergiebt sich aus dem Obigen, und wäre es auch nur die einzige Function $\boldsymbol{P}(k)$ selbst, welche gewiß dieser Bedingung genügt, indem für sie $h = 1$ ist. Die besondere Wichtigkeit dieser letztern Bemerkung wird weiter unten noch klarer hervortreten.

Das biquadratische, von \emph{Gauß} aufgestellte Reciprocitätsgesetz ergiebt sich, wie ich hier kurz anführen will, mit der größten Leichtigkeit aus der in obigem Lehrsatze ausgesprochenen Eigenthümlichkeit der cyclischen Functionen \Pg{39:247}vierter Ordnung, und zwar leistet jede Function dieser Art zu dem Ende gleiche Dienste, nur ist es nöthig, wenn man $m$ mit einer anderen primären Primzahl $n$ vergleichen will, $\boldsymbol{F}(k)$ so auszuwählen, daß $h$ zu $n$ relative Primzahl wird. Dieser Bedingung genügt $\boldsymbol{P}(k)$ selbst unter allen Umständen. Hat man also $\boldsymbol{F}(gk) = i\boldsymbol{F}(k)$ und mithin dem Lehrsatze zufolge $\boldsymbol{F}(k)^4 = \varepsilon m h^4$ gefunden, so ergiebt sich nach den Principien in (§.~4.) $(\varepsilon m)^{\frac{1}{4}(q+3)}h^{q+3} = \boldsymbol{F}(k)^{q+3} = \boldsymbol{F}(k)^3(\boldsymbol{F}(nk) + n\boldsymbol{T}(k))$; wo $\boldsymbol{N}(n) = q$ gesetzt ist. Nimmt man $n \equiv g^{\nu} \;(\mathrm{mod.}\,m)$ an, so wird $\boldsymbol{F}(nk) = \boldsymbol{F}(g^{\nu}k) = i^{\nu}\boldsymbol{F}(k)$, und wenn man noch statt $\boldsymbol{F}(k)^3 \boldsymbol{T}(k)$ bloß $\boldsymbol{T}(k)$ schreibt und $i^{\nu}\boldsymbol{F}(k)^4$ durch $i^{\nu}\pdot\varepsilon m h^4$ ersetzt, so gelangt man zu einer Gleichung, der sich die Form
\[ (\varepsilon m)^{\frac{1}{4}(q+3)}h^{q+3} - i^{\nu}\pdot\varepsilon m h^4 = n\pdot \boldsymbol{T}(k) \]
geben läßt. Hier steht links eine ganze Zahl. Dividirt man dieselbe durch $n$, so erhält man, wenn nicht eine ganze, so doch mindestens eine rationale Zahl. Es hat also $\boldsymbol{T}(k)$, welches eine ganze ganzzahlige Function der Größen (1.) bedeutet, einen rationalen Werth und ist demnach nach den Principien in (§.~6.) einer ganzen Zahl gleich. Die obige Gleichung verwandelt sich demnach in eine gewöhnliche Congruenz $(\mathrm{mod.}\,n)$; aus derselben kann man noch den Factor $\varepsilon m h^4$ weglassen, da $m$ von $n$ verschieden und $h$ wie vorausgesetzt zu $n$ relative Primzahl ist; dies giebt dann
\[ (\varepsilon m)^{\frac{1}{4}(q-1)}h^{q-1} \equiv i^{\nu} \;(\mathrm{mod.}\,n). \]
Aus dieser Congruenz, in welcher $\varepsilon = (-1)^{\frac{1}{4}(p-1)}$ ist, ergiebt sich unmittelbar das gesuchte Reciprocitätsgesetz, wenn man bedenkt, daß $h^{q-1}$, welches $\equiv 1 \;(\mathrm{mod.}\,n)$ ist, ebenfalls weggelassen werden kann, und daß $\nu$ den biquadratischen Character von $n$ in Bezug auf $m$ (nach der Definition von \emph{Gauß}) bedeutet. Es ist leicht zu sehen, daß das ganze Verfahren illusorisch werden würde, sobald $h = 0$ wäre.

Hieran schließen sich auch, wenn man den Analogieen der Kreistheilung folgt, diejenigen Zerfällungen der ganzen Function $\boldsymbol{W}$, welche der Eintheilung ihrer Wurzelwerthe (1.) in zwei oder vier Perioden entsprechen. Setzt man
\begin{align*}
\boldsymbol{W}_1 &= (x - \psi(k))(x - \psi(g^2k))(x - \psi(g^4k)) \EISdots{4} (x - \psi(g^{p-3}k)),\\
\boldsymbol{W}_2 &= (x - \psi(gk))(x - \psi(g^3k))(x - \psi(g^5k)) \EISdots{4} (x - \psi(g^{p-2}k)),
\end{align*}
so geht, wenn $gk$ statt $k$ substituirt wird, $\boldsymbol{W}_1$ in $\boldsymbol{W}_2$ und zugleich $\boldsymbol{W}_2$ in $\boldsymbol{W}_1$ über; es bleibt daher $\boldsymbol{W}_1 + \boldsymbol{W}_2$ durch diese Substitution ungeändert und $\boldsymbol{W}_1 - \boldsymbol{W}_2$ wechselt sein Zeichen; und zwar gilt dies für jeden Werth von $x$, also auch in Rücksicht der Coëfficienten dieser ganzen Functionen. Diese Coëfficienten \Pg{39:248}sind demnach für die Summe $\boldsymbol{W}_1 + \boldsymbol{W}_2$ gewöhnliche cyclische Functionen, also ganze Zahlen, und für die Differenz $\boldsymbol{W}_1 - \boldsymbol{W}_2$ cyclische Functionen zweiter Ordnung, also von der Form $h\sqrt{m}$. Hiernach ist es erlaubt
\[ \boldsymbol{W}_1 + \boldsymbol{W}_2 = \boldsymbol{Y}, \quad \boldsymbol{W}_1 - \boldsymbol{W}_2 = \boldsymbol{Z}\sqrt{m} \]
zu setzen, wo $\boldsymbol{Y}$ und $\boldsymbol{Z}$ ganze ganzzahlige Functionen von $x$ bedeuten, die erste vom Grade $\frac{1}{2}(p - 1)$, die zweite vom Grade $\frac{1}{2}(p - 3)$. Aus diesen Gleichungen folgt, durch Addition und Subtraction:
\[ 2\boldsymbol{W}_1 = \boldsymbol{Y} + \boldsymbol{Z}\sqrt{m}, \quad 2\boldsymbol{W}_2 = \boldsymbol{Y} - \boldsymbol{Z}\sqrt{m}, \]
und da $\boldsymbol{W} =$ dem Producte $\boldsymbol{W}_1\boldsymbol{W}_2$ ist, „so läßt sich immer $4\boldsymbol{W}$ auf die Form
\[ 4\boldsymbol{W} = (\boldsymbol{Y} + \boldsymbol{Z}\sqrt{m})(\boldsymbol{Y} - \boldsymbol{Z}\sqrt{m}) = \boldsymbol{Y}^2 - m\boldsymbol{Z}^2 = \boldsymbol{Y}^2 + m(\boldsymbol{Z}i)^2 \]
bringen.” Durch eine mehr detaillirte Untersuchung läßt sich sogar zeigen, „daß $\boldsymbol{W}$ selbst auf diese Form $\boldsymbol{Y}^2 - m\boldsymbol{Z}^2$ gebracht werden kann.” $\boldsymbol{Y}$ und $\boldsymbol{Z}$ sind stets beide von Null verschieden, weil sonst $\boldsymbol{W}$ als ein vollständiges Quadrat dargestellt werden könnte, was offenbar der in (§.~2.) bewiesenen Irreductibilität der Gleichung $\boldsymbol{W} = 0$ widerstreitet. Um wenigstens \emph{ein} Beispiel zu geben, sei $m = -3$, $p = 9$; dann ist $\varphi(-3t) = \frac{-3x + 6x^5 + x^9}{1 + 6x^4 - 3x^8}$, also $\boldsymbol{W} = x^8 + 6x^4 - 3 = (x^4 + 3)^2 - 3\pdot 4$, $\boldsymbol{Y} = x^4 + 3$, $\boldsymbol{Z} = 2i$. Hier kann man nämlich $g = 1 + i$ setzen, und die geraden Potenzen von $g$ werden $\equiv 1$, $-i$, $-1$, $i$ $(\mathrm{mod.}\,-3)$, die ungeraden Potenzen von $g \equiv$ denselben Zahlen noch mit $1 + i$ multiplicirt; es nehmen daher $\boldsymbol{W}_1$ und $\boldsymbol{W}_2$ die Formen resp. $x^4 - w^4$ und $x^4 - w'^4$ an, wo $w^4$ und $w'^4$ die beiden Wurzeln der quadratischen Gleichung $\xi^2 + 6\xi - 3 = 0$ sind. --- Diese Art der Zerfällung steht im genauesten Zusammenhange mit der von \emph{Dirichlet} im 24ten Bande gegenwärtigen Journals untersuchten Anzahl der binären quadratischen Formen in der complexen Zahlentheorie; doch will ich dem hochgeehrten Verfasser in der näheren Auseinandersetzung jenes Zusammenhanges nicht störend vorgreifen, da der zweite Theil seiner betreffenden Abhandlung (a. a. O. Seite 291) noch zu erwarten ist und \emph{Dirichlet’s eigene} weitere Durchführung dieses Gegenstandes gewiß ein Wunsch aller Freunde der Zahlentheorie sein wird.

Eine der obigen analoge Betrachtung der vier Factoren von $\boldsymbol{W}$, welche der Zerlegung der Totalität der $p - 1$ Wurzeln in 4 Perioden entsprechen, zeigt, mit Rücksicht auf die Eigenthümlichkeit der cyclischen Functionen vierter Ordnung, daß diese vier Factoren in der Form
\[ \frac{1}{4}(\boldsymbol{Y} + \boldsymbol{Y}'\varDelta + \boldsymbol{Y}''\varDelta^2 + \boldsymbol{Y}'''\varDelta^3) \]
\Pg{39:249}enthalten sind, aus welcher sie hervorgehen, wenn man der Wurzelgröße $\varDelta = \sqrt[4]{((-1)^{\frac{1}{4}(p-1)} m)}$ ihre vier verschiedenen Werthe giebt. $\boldsymbol{Y}$, $\boldsymbol{Y}'$, $\boldsymbol{Y}''$, $\boldsymbol{Y}'''$ sind vier ganze Functionen von $x$ mit ganzen Coëfficienten; die erste $\boldsymbol{Y}$ ist vom Grade $\frac{1}{4}(p-1)$, die übrigen drei sind wenigstens um einen Grad niedriger. Bezeichnet man nämlich die vier Factoren durch $\boldsymbol{W}_0$, $\boldsymbol{W}_1$, $\boldsymbol{W}_2$, $\boldsymbol{W}_3$, so ist nur zu bemerken, daß die ganzen Functionen von $x$:
\begin{gather*}
\boldsymbol{W}_0 + \boldsymbol{W}_1 + \boldsymbol{W}_2 + \boldsymbol{W}_3, \quad \boldsymbol{W}_0 + i\boldsymbol{W}_1 - \boldsymbol{W}_2 - i\boldsymbol{W}_3, \quad \boldsymbol{W}_0 - \boldsymbol{W}_1 + \boldsymbol{W}_2 - \boldsymbol{W}_3 \\
\mathrm{und}\quad \boldsymbol{W}_0 - i\boldsymbol{W}_1 - \boldsymbol{W}_2 + i\boldsymbol{W}_3,
\end{gather*}
so wie ihre Coëfficienten, cyclische Verbindungen resp. von der ersten, vierten, zweiten und vierten Ordnung sind, und daß außer der ersten in den drei anderen das höchste Glied $x^{\frac{1}{4}(p-1)}$ sich aufhebt. Das Übrige ergiebt sich leicht.

Cyclische Verbindungen \emph{achter} Ordnung, zu denen ich jetzt übergehe, finden nur dann Statt, wenn $p \equiv 1 \;(\mathrm{mod.}\,8)$, also $\frac{1}{4}(p-1)$ eine gerade Zahl ist. Unter dieser Voraussetzung, welche im Folgenden stets gelten soll, ist $(-1)^{\frac{1}{4}(p-1)} = +1$, $\boldsymbol{P}(k)^4 = m$, und die Wurzelgröße $\varDelta$ geht in $\sqrt[4]{m}$ über.

Um die einfachste cyclische Function achter Ordnung, oder wenigstens eine solche, welche die leichteste Behandlung zuläßt, zu finden, zerlege ich das Product $\boldsymbol{P}(k)$ abermals in zwei Factoren
\[
\left\{\begin{array}{l}
\psi(k)\psi(g^2k)\psi(g^4k)\EISdots{3}\psi(g^{2\lambda-2}k) = \boldsymbol{Q}(k), \\
\psi(gk)\psi(g^3k)\psi(g^5k)\EISdots{3}\psi(g^{2\lambda-1}k) = \boldsymbol{R}(k),
\end{array}\right. \tag*{(5.)}
\]
wo der Kürze wegen $p - 1 = 8\lambda$ gesetzt ist. Aus $\boldsymbol{Q}$ und $\boldsymbol{R}$ bilde ich die Verbindung
\[
\boldsymbol{Q}(k) - \omega i\boldsymbol{R}(k) = \boldsymbol{S}(k) = \boldsymbol{S}(k; \omega), \tag*{(6.)}
\]
in welcher $\omega$ \emph{irgend eine} der beiden Wurzeln der Gleichung $\omega^2 = i$ bezeichnet. Zwischen den Functionen $\boldsymbol{Q}$ und $\boldsymbol{R}$ finden folgende Relationen, bei denen nicht zu vergessen, daß $\psi(g^{2\lambda}k) = \psi(ik) = i\psi(k)$ ist, Statt: $\boldsymbol{Q}(gk) = \boldsymbol{R}(k)$, $\boldsymbol{R}(gk) = \boldsymbol{Q}(g^2k) = i\boldsymbol{Q}(k)$, $\boldsymbol{R}(g^2k) = i\boldsymbol{Q}(gk) = i\boldsymbol{R}(k)$, u. s. w.; ferner $\boldsymbol{Q}\boldsymbol{R} = \boldsymbol{P}$, $\boldsymbol{Q}^4\boldsymbol{R}^4 = \boldsymbol{P}^4 = m$. Für die Function $\boldsymbol{S}$ ergiebt sich hieraus $\boldsymbol{S}(gk) = \boldsymbol{Q}(gk) - \omega i\boldsymbol{R}(gk) = \boldsymbol{R}(k) + \omega\boldsymbol{Q}(k) = \omega(\boldsymbol{Q}(k) - \omega i\boldsymbol{R}(k)) = \omega\boldsymbol{S}(k)$; also ist $\boldsymbol{S}$ in der That eine cyclische Verbindung 8ter Ordnung: denn aus $\boldsymbol{S}(gk) = \omega\boldsymbol{S}(k)$ folgt $\boldsymbol{S}(gk)^8 = \boldsymbol{S}(k)^8$, da $\omega^8 = 1$ ist; und zwar gilt dies für beide Werthe von $\omega$, die der Gleichung $\omega^2 = i$ genügen und deren einer dem andern entgegengesetzt und zugleich die 5te Potenz desselben ist. Statt indessen gleich von vorn herein bis zur 8ten Potenz von $\boldsymbol{S}$ aufzusteigen, betrachte \Pg{39:250}ich zunächst $\boldsymbol{S}^2$ und andere eben so einfache Verbindungen, welche sich bequem mit den bereits untersuchten cyclischen Functionen 4ter Ordnung vergleichen lassen. Beachtet man die für alles Folgende sehr wesentlichen Relationen
\begin{gather*}
\tag*{(7.)} \boldsymbol{P}(gk) = i\boldsymbol{P}(k) = \omega^2\boldsymbol{P}(k), \quad \boldsymbol{S}(gk;\omega) = \omega\boldsymbol{S}(k;\omega),\\
\boldsymbol{S}(gk;\omega^5) = \omega^5\boldsymbol{S}(k;\omega^5),
\end{gather*}
so zeigt sich leicht, daß die Verbindungen
\[ \boldsymbol{S}(k;\omega)^2\boldsymbol{P}(k)^3, \quad \boldsymbol{S}(k;\omega^5)^2\boldsymbol{P}(k)^3, \quad \boldsymbol{S}(k;\omega)\boldsymbol{S}(k;\omega^5)\boldsymbol{P}(k) \]
durch die Substitution von $gk$ statt $k$ unverändert bleiben; denn die in Folge der Relationen (7.) als Factoren hinzutretenden Potenzen von $\omega$ vereinigen sich jedesmal zu $\omega^8 = 1$. Da diese Unveränderlichkeit für beide Werthe von $\omega$ Statt findet, so sind alle jene Verbindungen nach (§.~6.) ganzen complexen Zahlen von der Form $\boldsymbol{A} + \boldsymbol{B}\omega$ gleich, so daß $\boldsymbol{A}$ und $\boldsymbol{B}$ gewöhnliche ganze complexe Zahlen aus vierten Wurzeln der Einheit bedeuten. Um jene Verbindungen übersichtlicher darzustellen, kann man $\boldsymbol{S}(k;\omega^5) = \boldsymbol{S}'(k)$ setzen und die Zahl $k$ überall weglassen, so daß $\boldsymbol{S} = \boldsymbol{Q} - \omega i\boldsymbol{R}$, $\boldsymbol{S}' = \boldsymbol{Q} + \omega i\boldsymbol{R}$ geschrieben wird. Dann sind also
\[ \tag*{(8.)} \boldsymbol{S}^2\boldsymbol{P}^3, \quad \boldsymbol{S}'^2\boldsymbol{P}^3, \quad \boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}, \quad = \text{ganzen Zahlen von der Form } \boldsymbol{A} + \boldsymbol{B}\omega. \]
Ich entwickle jetzt die Ausdrücke in (8.), indem ich statt $\boldsymbol{S}$ und $\boldsymbol{S}'$ wieder die Verbindungen $\boldsymbol{Q} - i\omega\boldsymbol{R}$ und $\boldsymbol{Q} + i\omega\boldsymbol{R}$ setze und die Gleichungen $\boldsymbol{Q}\boldsymbol{R} = \boldsymbol{P}$, $\boldsymbol{P}^4 = m$ zu Hülfe nehme. Dies giebt
\[ \boldsymbol{S}^2\boldsymbol{P}^3 = (\boldsymbol{Q}^2 - i\boldsymbol{R}^2 - 2\omega i\boldsymbol{Q}\boldsymbol{R})\boldsymbol{P}^3 = (\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3 - 2\omega i\boldsymbol{P}^4. \]
Der Coëfficient von $\omega$ wird also $= -2im$ und ist \emph{a priori} angebbar; der übrige Theil $(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3$, welcher $\omega$ nicht enthält, muß für sich ebenfalls einer ganzen Zahl gleich sein. Dies kann \emph{a posteriori} nachgewiesen werden; denn setzt man $gk$ statt $k$, so geht $\boldsymbol{Q}^2$ in $\boldsymbol{R}^2$, $\boldsymbol{R}^2$ in $-\boldsymbol{Q}^2$, also $\boldsymbol{Q}^2 - i\boldsymbol{R}^2$ in $\boldsymbol{R}^2 + i\boldsymbol{Q}^2 = i(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)$, ferner $\boldsymbol{P}^3$ in $i^3\boldsymbol{P}^3$ über, also bleibt $(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3$ durch diese Substitution unverändert und ist deshalb nach (§.~6.) einer ganzen Zahl gleich. Diese ganze Zahl ist überdies nach (§.~5.) durch $m$ theilbar, da der Ausdruck in Bezug auf die Wurzeln (1.) homogen und vom Grade $2\lambda + 6\lambda = 8\lambda = p - 1 > 0$ ist. Die für $\boldsymbol{S}^2\boldsymbol{P}^3$ zu setzende complexe Zahl $\boldsymbol{A} + \boldsymbol{B}\omega$ hat also die beiden Eigenschaften $\boldsymbol{B} = -2im$ und $\boldsymbol{A} \equiv 0 \;(\mathrm{mod.}\,m)$. Der Werth von $\boldsymbol{S}'^2\boldsymbol{P}^3$ geht entweder aus dem von $\boldsymbol{S}^2\boldsymbol{P}^3$ durch Vertauschung von $\omega$ mit $\omega^5 = -\omega$ hervor, oder kann auf dieselbe Weise ermittelt werden, \Pg{39:251}und man erhält
\[ \boldsymbol{S}^2\boldsymbol{P}^3 = m(u-2i\omega), \quad \boldsymbol{S}'^2\boldsymbol{P}^3 = m(u+2i\omega). \tag*{(9.)} \]
Die Multiplication dieser beiden Gleichungen giebt
\[ \boldsymbol{S}^2\boldsymbol{S}'^2\boldsymbol{P}^6 = m^2(u+2i\omega)(u-2i\omega). \]
Läßt man links $\boldsymbol{P}^4$, rechts statt dessen den Factor $m$ weg, so kommt $(\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P})^2 = m(u+2i\omega)(u-2i\omega)$, und da $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$ ebenfalls eine ganze Zahl und zwar eine gewöhnliche complexe Zahl ist, indem $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = (\boldsymbol{Q}^2+i\boldsymbol{R}^2)\boldsymbol{P}$ die Wurzel $\omega$ nicht enthält, so muß $m(u+2i\omega)(u-2i\omega)$ ein vollständiges Quadrat sein; woraus hervorgeht, daß $(u+2i\omega)(u-2i\omega)$ (welches sich übrigens auf die gewöhnliche complexe Zahl $u^2+4i$ reducirt) mit $m$ aufgeht und daß der Quotient der Division ebenfalls ein vollständiges Quadrat sein muß. Setzt man $(u+2i\omega)(u-2i\omega) = mv^2$, so ist $v$ eine gewöhnliche ganze complexe Zahl und man findet
\[ \boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = mv, \quad (u+2i\omega)(u-2i\omega) = mv^2. \tag*{(10.)} \]
Aus dem Werthe $\pm 2im$ des Coëfficienten von $\omega$ in $\boldsymbol{S}^2\boldsymbol{P}^3$ und $\boldsymbol{S}'^2\boldsymbol{P}^3$ (9.) ergiebt sich sogleich, daß diese Größen, und folglich auch $\boldsymbol{S}$ und $\boldsymbol{S}'$ selbst, \emph{von Null verschieden sind und daß es demnach immer cyclische Verbindungen achter Ordnung giebt, die einen von Null verschiedenen Werth haben.} --- Die ganze Zahl $u$ bleibt unbekannt; es läßt sich indessen ihr Rest $(\mathrm{mod.}\,m)$ angeben. Zu dem Ende ist es nach den Principien von (§.~5.) nur nöthig, den Ausdruck $(\boldsymbol{Q}^2-i\boldsymbol{R}^2)\boldsymbol{P}^3 = mu$ in eine unendliche Reihe nach Potenzen von $t$ zu entwickeln, nachdem man zuvor $t$ statt $\frac{k\boldsymbol{C}}{m}$ in den Wurzelgrößen $\psi(k) = \varphi\left(\frac{k\boldsymbol{C}}{m}\right)$, $\varphi(gk) = \psi\left(\frac{gk\boldsymbol{C}}{m}\right)$\Sic{281} u. s. w. gesetzt hat, und in diese Reihe den Coëfficienten der niedrigsten Potenz von $t$ aufzusuchen, deren Exponent durch $p-1$ theilbar ist. Für das vorliegende Beispiel wird die Auffindung jenes Coëfficienten dadurch ungemein erleichtert, daß der zu entwickelnde Ausdruck vom Grade $p-1$ ist und also nur das erste Glied der Entwicklung, welches die Potenz $t^{p-1}$ enthält, beibehalten zu werden braucht; auch bei der Entwicklung der einzelnen Theile ist jedesmal nur das erste Glied beizubehalten nöthig. Da wir es hierbei nur mit Producten von der Form $\varphi(rt)\varphi(r't)\varphi(r''t)$ zu thun haben, so bemerke man, daß allgemein die Entwicklung der lemniscatischen Function $\varphi(rt)$ mit $rt$ als erstem Gliede beginnt, und daß demnach für ein Product wie $\varphi(rt)\varphi(r't)\varphi(r''t)\EISdots{4}$ der erste Coëfficient der Entwicklung zu dem Product der Zahlen $rr'r''\EISdots{4}$ wird, \Pg{39:252}wobei übrigens die Zahlen $r$, $r'$, $r''$, \EISdots{4} ungleich, oder auch zum Theil gleich sein können. Hiernach fängt, wenn man die Entwicklung ausführt, $\boldsymbol{Q}^2$ mit $(g^2 g^4 g^6 \EISdots{4} g^{2\lambda-2})^2 t^{2\lambda} = g^{2\lambda(\lambda-1)} t^{2\lambda}$, $\boldsymbol{R}^2$ mit $(g g^3 g^5 \EISdots{4} g^{2\lambda-1})^2 t^{2\lambda} = g^{2\lambda^2} t^{2\lambda}$ an, also $\boldsymbol{Q}^2 - i\boldsymbol{R}^2$ mit $g^{2\lambda(\lambda-1)}(1 - ig^{2\lambda}) t^{2\lambda}$; ferner fängt $\boldsymbol{P}^3$ mit $(g g^2 g^3 g^4 \EISdots{4} g^{2\lambda-1})^3 t^{6\lambda} = g^{3\lambda(2\lambda-1)} t^{6\lambda}$, also endlich der zu untersuchende Ausdruck $(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3$ mit $g^{2\lambda(\lambda-1)+3\lambda(2\lambda-1)}(1 - ig^{2\lambda}) t^{2\lambda}\Sic{282} = g^{8\lambda^2-5\lambda}(1 - ig^{2\lambda}) t^{p-1}$ an. Da es sich nur um den Rest $(\mathrm{mod.}\,m)$ des gefundenen Coëfficienten $g^{8\lambda^2-5\lambda}(1 - ig^{2\lambda})$ handelt, so kann man denselben vereinfachen, indem man die Congruenz $g^{2\lambda} \equiv i \;(\mathrm{mod.}\,m)$ hinzuzieht; $1 - ig^{2\lambda}$ geht dann in $1 - i\pdot i = 2$ über, $g^{8\lambda^2}$ wird $\equiv 1$, $g^{-5\lambda} \equiv g^{3\lambda} \equiv ig^{\lambda}$, also kann bloß $2ig^{\lambda}$ statt des Coëfficienten von $t^{p-1}$ geschrieben werden. Vergleicht man dies mit dem allgemeinen Satze $\frac{1}{m^{\nu}}\boldsymbol{F}(k) \equiv (-1)^{\nu}\delta \;(\mathrm{mod.}\,m)$ in (§.~5.), so ist hier $\nu = 1$, $\delta \equiv 2ig^{\lambda} \;(\mathrm{mod.}\,m)$, mithin $u = \frac{1}{m}(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3 \equiv -2ig^{\lambda}$ $(\mathrm{mod.}\,m)$. Man bemerke die hieraus sich ergebenden Congruenzen
\[ \tag*{(11.)} u - 2i\omega \equiv -2i(g^{\lambda} + \omega), \quad u + 2i\omega \equiv -2i(g^{\lambda} - \omega) \;(\mathrm{mod.}\,m), \]
durch deren Multiplication sich das schon oben gefundene Resultat bestätigen läßt, daß nämlich das Product $(u - 2i\omega)(u + 2i\omega)$ durch $m$ theilbar ist; denn dieses Product wird $\equiv -4(g^{\lambda} + \omega)(g^{\lambda} - \omega) \equiv -4(g^{2\lambda} - i) \;(\mathrm{mod.}\,m)$ und $g^{2\lambda} - i$ ist wirklich durch $m$ theilbar. Um indessen einzusehen, wie sich der Divisor $m$ auf die beiden Factoren vertheilt, sind einige Sätze aus der elementaren Theorie der aus achten Wurzeln der Einheit zusammengesetzten Zahlen nothwendig, mit welchen ich mich im folgenden Paragraphen beschäftigen werde. Inzwischen folgt über die Form von $\boldsymbol{S}$ und $\boldsymbol{S}'$, soweit das Bisherige reicht, daß
\[ \tag*{(12)} \left\{\begin{array}{ll} \boldsymbol{S} = \sqrt{(u - 2i\omega)}\sqrt[8]{m}, & \boldsymbol{S}' = \sqrt{(u + 2i\omega)}\sqrt[8]{m}, \\ \boldsymbol{S}^8 = m(u - 2i\omega)^4, & \boldsymbol{S}'^8 = m(u + 2i\omega)^4 \end{array}\right. \]
ist, wie sich aus (9.) ergiebt, wenn man statt $\boldsymbol{P}$ seinen Werth $\sqrt[4]{m}$ setzt; das Product beider Wurzelverbindungen in (12.) enthält nur noch die eine Irrationalität $\sqrt[4]{m}$, wie aus (10.) hervorgeht, und die ganze Zahl $u$ ist $\equiv -2ig^{\lambda}$ $(\mathrm{mod.}\,m)$. Zu einer gründlichen Erforschung der in (12.) vorkommenden Irrationalitäten ist es jedoch ebenfalls erforderlich, die wichtigsten elementaren Sätze über die aus achten Wurzeln der Einheit zusammengesetzten Zahlen vorauszuschicken.

\par\Needspace{5\baselineskip}%
\Pg{39:253}%
\Keep\Sec{§.~8.}{§ 8}

Die aus 8ten Wurzeln der Einheit zusammengesetzten complexen Zahlen betrachte ich immer unter der Form $\boldsymbol{A}+\boldsymbol{B}\omega$, in welcher $\boldsymbol{A}=a+bi$, $\boldsymbol{B}=c+di$ gewöhnliche complexe Zahlen sind und $\omega^2=i$ ist. Vollständig ausgeschrieben wird eine solche Zahl
\[
a+bi+(c+di)\omega = a+c\omega+b\omega^2+d\omega^3,
\]
und wenn man $a+cx+bx^2+dx^3=a+bx^2+(c+dx^2)x=f(x)$ setzt, so wird sie $=f(\omega)$. $\boldsymbol{A}$ und $\boldsymbol{B}$ bleiben unverändert, wenn $\omega^5=-\omega$ an die Stelle von $\omega$ tritt; dann geht $\boldsymbol{A}+\boldsymbol{B}\omega=f(\omega)$ in $\boldsymbol{A}-\boldsymbol{B}\omega=f(\omega^5)$ über. Anders verhält es sich, wenn $\omega^3$ oder $\omega^7$ statt $\omega$ gesetzt wird, wodurch $i$ in $-i$ und $\boldsymbol{A}$ und $\boldsymbol{B}$ gleichzeitig in ihre conjugirten Werthe $a-bi$ resp. $c-di$ übergehen. Da das Product der beiden Werthe $\boldsymbol{A}+\boldsymbol{B}\omega$ und $\boldsymbol{A}-\boldsymbol{B}\omega$, welche ich \emph{zugeordnete} nennen will, eine wichtige Rolle spielt, und da das Wort \emph{Norm} schon eine anderweitige, ganz bestimmte Bedeutung als Quadrat des analytischen Moduls für die imaginären Ausdrücke erhalten hat, so entsteht in der That eine Verlegenheit, wie ein solches Product zu bezeichnen sei. Ich will, in Ermangelung eines besseren Ausdrucks, das Product $(\boldsymbol{A}+\boldsymbol{B}\omega)(\boldsymbol{A}-\boldsymbol{B}\omega)$ $=f(\omega)f(\omega^5)$, welches die gewöhnliche complexe Zahl $\boldsymbol{A}^2-i\boldsymbol{B}^2$ vorstellt, einstweilen das \emph{Normalproduct} von $\boldsymbol{A}+\boldsymbol{B}\omega$ oder $\boldsymbol{A}-\boldsymbol{B}\omega$ nennen und durch $\mathfrak{N}(\boldsymbol{A}+\boldsymbol{B}\omega)=\mathfrak{N}(\boldsymbol{A}-\boldsymbol{B}\omega)$ bezeichnen. Die Norm von $f(\omega)$ ist dagegen das immer positive Product $f(\omega)f(\omega^7)=\boldsymbol{N}f(\omega)=\boldsymbol{N}f(\omega^7)$, die Norm von $f(\omega^3)$ das ebenfalls positive Product $f(\omega^3)f(\omega^5)=\boldsymbol{N}f(\omega^3)=\boldsymbol{N}f(\omega^5)$. Das Product aller vier Werthe $f(\omega)f(\omega^3)f(\omega^5)f(\omega^7)$ ist die Norm des Normalproducts $=\boldsymbol{N}\mathfrak{N}(\boldsymbol{A}+\boldsymbol{B}\omega)=\boldsymbol{N}(\boldsymbol{A}^2-i\boldsymbol{B}^2)$ und hat immer einen reellen positiven und zwar \emph{ganzen} Werth, wenn $\boldsymbol{A}$ und $\boldsymbol{B}$ ganze Zahlen sind. Da die vorliegenden complexen Zahlen vom Standpuncte der gewöhnlichen complexen Zahlentheorie und nicht von dem der reellen angesehen werden und $\omega$ nicht sowohl als achte Wurzel der Einheit, sondern als Wurzel der Gleichung $\omega^2=i$ zu betrachten ist, so soll im Allgemeinen eine Trennung von $\boldsymbol{A}$ und $\boldsymbol{B}$ in ihre weiteren Bestandtheile nicht unnöthigerweise vorgenommen werden, und ich unterscheide nur die beiden Fälle der complexen Zahl $\boldsymbol{A}+\boldsymbol{B}\omega$, wenn $\boldsymbol{B}=0$, und wenn $\boldsymbol{B}$ von Null verschieden ist. Im ersten Falle ist dieselbe monom und man hat $f(\omega)=f(\omega^5)$, $\mathfrak{N}f(\omega)=f(\omega)^2=\boldsymbol{A}^2$, im zweiten ist sie binom und $f(\omega^5)$ ist von $f(\omega)$ verschieden. Für gewisse Betrachtungen könnte es von Interesse sein, die Fälle, in welchen die complexe Zahl auf die Form $a+b\sqrt{2}$ oder $a+b\sqrt{-2}$ gebracht werden kann und in welchen \Pg{39:254}entweder $f(\omega)$ mit $f(\omega^7)$ und $f(\omega^3)$ mit $f(\omega^5)$, oder $f(\omega)$ mit $f(\omega^3)$ und $f(\omega^5)$ mit $f(\omega^7)$ übereinstimmt, speciell hervorzuheben und von den übrigen abzusondern: für den gegenwärtigen Zweck scheint indessen eine solche Unterscheidung überflüssig und würde nur unnöthige Complicationen verursachen.

Obwohl die elementaren Sätze über diese complexen Zahlen aus der von \emph{Dirichlet} gegebenen Theorie der binären quadratischen Formen für die gewöhnlichen complexen Zahlen abgeleitet werden können, wenn man der Determinante den speciellen Werth $i$ giebt\footnote{Vergl. \emph{Jacobi's} Bemerkung hierüber im 19ten Bande dieses Journals S. 316.}, so scheint es mir doch einfacher und angemessener, einem demjenigen ähnlichen Wege zu folgen, welchen auch \emph{Dirichlet} am Anfange seiner oben erwähnten Abhandlung (a. a. O. §.~2.) eingeschlagen hat und welcher schon von \emph{Gauß} in seinen „Disq. Arithm.” für reelle Zahlen, ja selbst schon von \emph{Euclid} vorgezeichnet worden ist. Man geht hierbei von folgender Grundbetrachtung aus. Ist $\alpha + \beta\omega$ eine beliebige gegebene complexe Zahl, in welcher $\alpha$ und $\beta$ nicht nothwendig ganze Zahlen sind, sondern beliebig rationale oder irrationale Werthe haben können, $k + l\omega$ eine unbestimmte \emph{ganze} complexe Zahl, und setzt man die Differenz
\[ \alpha + \beta\omega - (k + l\omega) = (\alpha - k) + (\beta - l)\omega = f(\omega), \]
so läßt sich über die unbestimmten ganzen Zahlen $k$ und $l$ immer so verfügen, daß das Product $f(\omega)f(\omega^3)f(\omega^5)f(\omega^7) < 1$ wird, wobei das Zeichen $<$ in allen Fällen die Gleichheit ausschließt. Setzt man $f(\omega)f(\omega^3)f(\omega^5)f(\omega^7) = \varPi$ und bezeichnet durch ein vorgesetztes $\boldsymbol{M}$ den analytischen Modul irgend einer Größe, so erhält man
\[ \varPi = \boldsymbol{N}[(\alpha - k)^2 - i(\beta - l)^2], \qquad \sqrt{\varPi} = \boldsymbol{M}[(\alpha - k)^2 - i(\beta - l)^2]. \]
Betrachtet man den Ausdruck $(\alpha - k)^2 - i(\beta - l)^2$ als die Summe aus $(\alpha - k)^2$ und $-i(\beta - l)^2$, und bemerkt, daß $\boldsymbol{M}(\alpha - k)^2 = \boldsymbol{N}(\alpha - k)$ und $\boldsymbol{M}(-i(\beta - l)^2) = \boldsymbol{M}(\beta - l)^2 = \boldsymbol{N}(\beta - l)$ ist, so folgt aus einem bekannten Satze:
\[ \sqrt{\varPi} \leqq \boldsymbol{N}(\alpha - k) + \boldsymbol{N}(\beta - l). \]
In den beiden Normen $\boldsymbol{N}(\alpha - k)$ und $\boldsymbol{N}(\beta - l)$ kann man die ganzen Zahlen $k$ und $l$ immer so bestimmen, daß jene entweder beide $< \frac{1}{2}$ werden, oder wenigstens die eine $< \frac{1}{2}$, die andere $= \frac{1}{2}$ wird. Eine Ausnahme macht nur der Fall, wenn $\alpha$ und $\beta$ gleichzeitig von der Form $\pm \frac{1}{2} \pm \frac{1}{2}i$ sind; d. h. man kann immer $\boldsymbol{N}(\alpha - k) \leqq \frac{1}{2}$ und $\boldsymbol{N}(\beta - l) \leqq \frac{1}{2}$ machen und beide untere Zeichen zugleich braucht man nur in dem einzigen eben erwähnten Falle gelten zu lassen. Mit Ausnahme dieses einen Falles hat man also stets, wenn $k$ und $l$ \Pg{39:255}demgemäß bestimmt werden, $\sqrt{\varPi} \leqq \boldsymbol{N}(\alpha - k) + \boldsymbol{N}(\beta - l) < \frac{1}{2} + \frac{1}{2} < 1\Sic{283}$, also auch $\varPi < 1$ (nicht $\leqq 1$); wie behauptet. Was den ausgenommenen Fall betrifft, in welchem $\alpha = \pm\frac{1}{2} \pm \frac{1}{2}i$ und zugleich $\beta = \frac{1}{2}\Sic{284} \pm \frac{1}{2}i$, so kann man für diesen der Zahl $f(\omega)$ die Form $(\frac{1}{2} + \frac{1}{2}i) + \omega(\frac{1}{2} + \frac{1}{2}i) = \frac{1}{2}(1 + i)\pdot(1 + \omega)$ geben und es wird $\varPi = \frac{1}{2}$, also auch in diesem Falle $\varPi < 1$.

Aus diesem Princip geht hervor, daß zu dem Quotienten je zweier gegebenen ganzen complexen Zahlen von der hier betrachteten Art $\frac{\boldsymbol{A} + \boldsymbol{B}\omega}{\boldsymbol{A}' + \boldsymbol{B}'\omega}$ immer eine \emph{ganze} complexe Zahl $k + l\omega$ dergestalt bestimmt werden kann, daß für die Differenz $\frac{\boldsymbol{A} + \boldsymbol{B}\omega}{\boldsymbol{A}' + \boldsymbol{B}'\omega} - (k + l\omega)$ die Norm des Normalproducts unter der Einheit liegt und daß also
\[ \boldsymbol{N}\mathfrak{N}(\boldsymbol{A} + \boldsymbol{B}\omega - (k + l\omega)(\boldsymbol{A}' + \boldsymbol{B}'\omega)) < \boldsymbol{N}\mathfrak{N}(\boldsymbol{A}' + \boldsymbol{B}'\omega) \]
wird. Hierdurch wird die Möglichkeit gegeben, die bekannte Operation der Aufsuchung des größten gemeinschaftlichen Theilers zweier Zahlen auch für die hier vorliegenden complexen Zahlen so durchzuführen, daß die Reihe der zu bildenden Quotienten und Reste endlich abbricht; und im Gefolge dieser Operation ergeben sich alle diejenigen elementaren Sätze über die Theilbarkeit der Zahlen durch einander und ihre Darstellbarkeit durch Producte von Primzahlen, welche das Fundament der reellen und der gewöhnlichen, von \emph{Gauß} eingeführten complexen Zahlentheorie ausmachen. Da sich demnach in der neuen Theorie mit wenigen Ausnahmen Alles vollkommen analog gestaltet, so wird es der Kürze wegen genügen, wiederholt auf die ersten Paragraphen der schon oft citirten Abhandlung von \emph{Dirichlet} im 24ten Bande gegenwärtigen Journals zu verweisen und nur die eigenthümlichen Puncte der Theorie hervorzuheben, unter welchen die Betrachtung der complexen Einheiten obenan steht.

Unter den complexen Einheiten will ich alle diejenigen ganzen Zahlen zusammenfassen, deren Normalproduct eine gewöhnliche Einheit $\pm 1$, oder $\pm i$ ist. Außer den Potenzen von $\omega$ sind also noch die übrigen Lösungen der Gleichungen $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = \pm 1$ und $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = \pm i$ aufzusuchen. Ich bemerke, daß aus den Lösungen der Gleichung $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = +1$ sofort die der drei übrigen in der Form $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = i^{\mu}$ enthaltenen Gleichungen durch Multiplication mit einer Potenz von $\omega$ hervorgehen. Denn genügt $f(\omega)$ der ersteren, so daß $f(\omega)f(\omega^5) = 1$ ist, so hat man, $f'(\omega) = \omega^{-\mu}f(\omega)$ setzend:
\[ f'(\omega)f'(\omega^5) = \omega^{-\mu}\omega^{-5\mu}f(\omega)f(\omega^5) = \omega^{-6\mu} = \omega^{2\mu} = i^{\mu}; \]
\Pg{39:256}also genügt dann $\omega^{\mu}\Sic{285} f(\omega)$ der Gleichung $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = i^{\mu}$; und umgekehrt: jedesmal, wenn $f'(\omega)$ der letzteren Gleichung genügt, ist $\omega^{\mu} f'(\omega) = f(\omega)$ eine Lösung von $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = 1$; so daß demnach, wenn $f(\omega)$ \emph{alle} Lösungen dieser Gleichung enthält, $\omega^{-\mu} f(\omega)$ \emph{alle} Lösungen von $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = i^{\mu}$ ergeben wird. \emph{Dirichlet} hat die allgemeine Theorie der Gleichung $\boldsymbol{A}^2 - \boldsymbol{D}\boldsymbol{B}^2 = 1$ für eine beliebige gewöhnliche complexe Zahl $\boldsymbol{D}$ aufgestellt und dabei den Fall besonders hervor gehoben, wenn $\boldsymbol{D}$ einen reellen Werth hat, oder, wie dies hier der Fall ist, das $i$fache einer reellen Zahl bedeutet. Seinen Andeutungen folgend, setze man $\boldsymbol{A} = \alpha + \beta i$, $\boldsymbol{B} = \gamma + \delta i$, wodurch die Gleichung
\[ (\alpha + \beta i)^2 - i(\gamma + \delta i)^2 = 1 \]
in die beiden
\[ (\mathfrak{a}.)\quad \alpha^2 - \beta^2 + 2\gamma\delta = 1 \quad\mathrm{und}\quad (\mathfrak{b}.)\quad 2\alpha\beta - \gamma^2 + \delta^2 = 0 \]
zerfällt. Die zweite läßt sich so schreiben:
\[ 2\alpha\beta = (\gamma + \delta)(\gamma - \delta); \tag*{($\mathfrak{c}$.)} \]
woraus hervorgeht, daß einer der beiden Factoren $\gamma + \delta$ und $\gamma - \delta$ gerade ist, also, da Summe und Differenz zweier Zahlen immer zugleich entweder gerade oder ungerade sind, daß auch der andere Factor gerade sein muß. Setzt man demnach $\gamma + \delta = 2k$, $\gamma - \delta = 2h$, so wird $\gamma = k + h$, $\delta = k - h$, $2\gamma\delta = 2(k^2 - h^2)$ und aus ($\mathfrak{c}$.) wird
\[ \alpha\beta = 2kh. \tag*{($\mathfrak{d}$.)} \]
\emph{Erster Fall:} $\beta$ gerade $= 2\beta'$; $\alpha\beta' = kh = abcd$, $\alpha = ab$, $\beta' = cd$, $k = ac$, $h = bd$; aus ($\mathfrak{a}$.) wird $a^2b^2 - 4c^2d^2 + 2a^2c^2 - 2b^2d^2 = (a^2 - 2d^2)(b^2 + 2c^2) = 1$; da also $b^2 + 2c^2$ in 1 aufgeht und gewiß positiv ist, so kann nur $b^2 + 2c^2 = +1$ sein, also $c = 0$ und $b = \pm 1 = \varepsilon$; ferner ist dann zugleich $a^2 - 2d^2 = 1$. Hiernach ist $\beta' = cd = 0$, also auch $\beta = 0$, $k = ac = 0$, $h = \varepsilon d$, $\alpha = \varepsilon a$, $\gamma = \varepsilon d$, $\delta = -\varepsilon d$, folglich in diesem Falle $f(\omega) = \varepsilon(a + \omega(1 - i)d) = \varepsilon(a + d\sqrt{2})$, während $a^2 - 2d^2 = 1$. \emph{Zweiter Fall:} $\alpha$ gerade $= 2\alpha'$; $\alpha'\beta = kh = abcd$, $\alpha' = ab$, $\beta = cd$, $k = ac$, $h = bd$; aus ($\mathfrak{a}$.) wird $(2a^2 - d^2)(2b^2 + c^2) = 1$, woraus, wie vorhin, $b = 0$, $c = \pm 1 = \varepsilon$, $d^2 - 2\alpha^2\Sic{286} = -1$, $\alpha = h = 0$, $\beta = \varepsilon d$, $\gamma = \delta = k = \varepsilon a$, $f(\omega) = \varepsilon(di + \omega(1 + i)a) = \varepsilon i(d + a\sqrt{2})$, während $d^2 - 2a^2 = -1$. Die einfachste Lösung der Gleichung $x^2 - 2y^2 = -1$ ist $x = 1$, $y = 1$, also sind alle Lösungen von $x^2 - 2y^2 = -1$ in $\pm(1 + \sqrt{2})^{2\nu+1}$, $\nu$ von $-\infty$ bis $\infty$, und alle Lösungen von $x^2 - 2y^2 = +1$ in $\pm(1 + \sqrt{2})^{2\nu}$ enthalten. Daher sind alle Werthe von $f(\omega)$ in den beiden Formen
\[ \pm(1 + \sqrt{2})^{2\nu} \quad\mathrm{und}\quad \pm i(1 + \sqrt{2})^{2\nu+1} \]
\Pg{39:257}enthalten, die sich in $\pm[i(1+\sqrt{2})]^{\nu}$ vereinigen lassen, weil $i^{\nu} = \pm 1$ oder $= \pm i$, je nachdem $\nu$ gerade oder ungerade ist. Da $i\sqrt{2} = \omega\pdot\omega\sqrt{2} = \omega(1+i)$ ist, so hat man, in der gewöhnlichen Form ausgedrückt, $f(\omega) = \pm(i+\omega(1+i))^{\nu} = \pm e^{\nu}$, wenn die einfachste complexe Einheit $i+\omega(1+i)$ hier und im Folgenden durch $e$ bezeichnet wird. Alle complexen Einheiten sind demnach in der Formel
\[
\mathfrak{E}(\omega) = \omega^{\mu} e^{\nu} \left\{\begin{array}{lrl} \mu\ \mathrm{von} & 0 & \ \mathrm{bis}\ 7 \\ \nu\ \mathrm{von} & -\infty & \ \mathrm{bis}\ \infty \end{array}\right\}, \quad e = i+\omega(1+i) = (1+\omega)^{2}:(1-i) \tag*{(13.)}
\]
enthalten. Die Zahl $e$ fällt, abgesehen von dem Factor $i$, mit dem positiven und von 1 verschiedenen Werthe $1+\sqrt{2}$ zusammen, und es sind daher alle ihre Potenzen sowohl unter sich als auch von den Potenzen von $\omega$ verschieden. Die Potenzen der zugeordneten Zahl $e' = i-\omega(1+i)$ liefern keine neuen complexen Einheiten; denn aus $ee' = 1$ folgt $e' = e^{-1}$, also fallen die positiven Potenzen von $e'$ mit den negativen von $e$ und umgekehrt zusammen.

Nach den complexen Einheiten sind die einfachsten complexen Zahlen $1+\omega$ und die Potenzen dieser Zahl. Von ihnen ist zu bemerken: 1) das Normalproduct von $1+\omega$ ist $(1+\omega)(1-\omega) = 1-i$, hiervon 2 ist die Norm; 2) $1+\omega$ geht für jeden ganzen Werth von $\mu$ in $1+\omega^{\mu}$ auf; wenn $\mu$ ungerade, so ist der Quotient eine complexe Einheit; jede Potenz von $\omega$ ist $\equiv 1 \;(\mathrm{mod.}\,1+\omega)$. 3) Die Potenzen von $1+\omega$ können, so oft sie als Moduln vorkommen, durch einfachere Zahlen ersetzt werden: die geraden Potenzen $(1+\omega)^{2}$, $(1+\omega)^{4}$, $(1+\omega)^{6}$, $(1+\omega)^{8}$ u. s. w. durch resp. $1\pm i$, $2$, $2\pm 2i$, $4$ u. s. w., die ungeraden Potenzen durch die Producte dieser Zahlen in $1+\omega$, so daß z. B. $(1+\omega)^{17}\Sic{287}$ mit $8+8\omega$ gleichgeltend ist. 4) Alle complexen ganzen Zahlen zerfallen in \emph{ungerade} und in solche, die durch $1+\omega$ oder eine höhere Potenz von $1+\omega$ theilbar sind; jede ungerade Zahl $\boldsymbol{A}+\boldsymbol{B}\omega$ ist $\equiv 1 \;(\mathrm{mod.}\,1+\omega)$ und für sie ist eine der beiden Zahlen $\boldsymbol{A}$, $\boldsymbol{B}$ ungerade, die andere gerade, d. h. durch $1+i$ theilbar. Wenn $\boldsymbol{A}+\boldsymbol{B}\omega$ durch $1+\omega$, aber nicht durch $1+i$ theilbar ist, so sind $\boldsymbol{A}$ und $\boldsymbol{B}$ beide ungerade; in jedem anderen Falle sind $\boldsymbol{A}$ und $\boldsymbol{B}$ beide durch $1+i$ theilbar. 5) Die ungeraden Zahlen kann man durch Multiplication mit Potenzen von $\omega$ und mit der einfachsten Einheit $e$ immer so einrichten, daß sie in Bezug auf die hier in Rede stehenden Moduln gewissen Bedingungen genügen, die in der Folge von Wichtigkeit sein werden. In $f(\omega) = \boldsymbol{A}+\boldsymbol{B}\omega$ ist entweder $\boldsymbol{A}$ ungerade und $\boldsymbol{B}$ gerade, oder es verhält sich umgekehrt, und in letzterm Falle wird $\omega(\boldsymbol{A}+\boldsymbol{B}\omega) = i\boldsymbol{B}+\omega\boldsymbol{A}$ eine solche Zahl, für welche der erste Bestandtheil ungerade, der \Pg{39:258}Coëfficient von $\omega$ gerade ist; unter den beiden Zahlen $f(\omega)$ und $\omega f(\omega)$ befindet sich also eine und nur eine, die dieser Bedingung genügt. Durch Multiplication mit $i$ kann man ferner erreichen, daß $\boldsymbol{A} \equiv 1 \;(\mathrm{mod.}\,2)$ wird, d. h. daß in $\boldsymbol{A} = a + bi$, $a$ ungerade, $b$ gerade wird und daß nicht das Umgekehrte Statt findet; genügt $\boldsymbol{A}$ schon von selbst dieser Bedingung, so unterläßt man die Multiplication. Auf diese Weise ermittelt man unter den vier Zahlen $f(\omega)$, $\omega f(\omega)$, $if(\omega)$, $i\omega f(\omega)$ eine und nur eine, $\boldsymbol{A} + \boldsymbol{B}\omega$, für welche gleichzeitig $\boldsymbol{A} \equiv 1 \;(\mathrm{mod.}\,2)$ und $\boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,1 + i)$ ist. Nachdem dies geschehen, kann man mittels der Factoren $\pm 1$ und $e$ über neue Bedingungen verfügen. Je nachdem $\boldsymbol{B}$ durch 2 oder bloß durch $1 + i$ theilbar ist, wird die dem Vorhergehenden gemäß eingerichtete Zahl $\equiv 1$ oder $\equiv 1 + \omega(1 - i) \;(\mathrm{mod.}\,2)$; im letzteren Falle wird $if(\omega) \equiv e \;(\mathrm{mod.}\,2)$. Man findet demnach unter je vier Zahlen, wie $f(\omega)$, $\omega f(\omega)$, $if(\omega)$, $i\omega f(\omega)$, stets eine und nur eine, die entweder $\equiv 1 \;(\mathrm{mod.}\,2.)$, oder $\equiv e \;(\mathrm{mod.}\,2)$ ist; und zwar hangt das Letztere vom Reste des Quotienten $\frac{\boldsymbol{B}}{1+i} \;(\mathrm{mod.}\,1 + i)$ ab. Das Product zweier Zahlen, welche beide $\equiv e \;(\mathrm{mod.}\,2)$ sind, ist $\equiv 1 \;(\mathrm{mod.}\,2)$; denn dasselbe ist $\equiv e^2 \;(\mathrm{mod.}\,2)$ und man hat $e^2 = -1 + 2\omega(1 + i)i + 2i\pdot\omega^2 \equiv -1 \equiv 1 \;(\mathrm{mod.}\,2)$; wenn also $f(\omega)$ nicht schon $\equiv 1 \;(\mathrm{mod.}\,2)$ ist, sondern $\equiv e \;(\mathrm{mod.}\,2)$, so ist sicher $ef(\omega) \equiv 1 \;(\mathrm{mod.}\,2)$. Vereinigt man dies mit dem Früheren, so folgt, daß es, wenn $f(\omega)$ irgend eine ungerade Zahl bezeichnet, unter den acht Zahlen
\[ f(\omega),\quad \omega f(\omega),\quad \omega^2 f(\omega),\quad \omega^3 f(\omega),\quad ef(\omega),\quad e\omega f(\omega),\quad e\omega^2 f(\omega),\quad e\omega^3 f(\omega) \]
eine und nur eine giebt, welche $\equiv 1 \;(\mathrm{mod.}\,2)$, d. h. für welche $\boldsymbol{A} \equiv 1 \;(\mathrm{mod.}\,2)$ und $\boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,2)$, für welche also, wenn $\boldsymbol{A} = a + bi$, $\boldsymbol{B} = c + di$ gesetzt wird, $a$ ungerade, $b$, $c$ und $d$ gerade sind. Benutzt man endlich den Factor $\pm 1$ dazu, um, wie es für die Anwendung auf die Theorie der achten Potenzreste am zweckmäßigsten scheint,
\[ \left\{\begin{array}{l} \boldsymbol{A} \equiv \phantom{-}1 \;\;(\mathrm{mod.}\,2 + 2i) \text{ zu machen, wenn } \boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,2 + 2i) \;\;(\mathrm{I.}) \text{ und} \\ \boldsymbol{A} \equiv -1 \;(\mathrm{mod.}\,2 + 2i) \text{ zu machen, wenn } \boldsymbol{B} \equiv 2 \;(\mathrm{mod.}\,2 + 2i) \;(\mathrm{II.}), \end{array}\right. \tag*{(14.)} \]
und nennt eine so bestimmte complexe Zahl eine \emph{primäre} Zahl (der ersten oder zweiten Art, je nachdem I. oder II. Statt findet), so findet sich unter den 16, in den beiden Formeln $\omega^\mu f(\omega)$ und $\omega^\mu ef(\omega)$ enthaltenen Zahlen ebenfalls eine und nur eine primäre Zahl. Ob dieselbe zur ersten oder zweiten Art, d. h. in die Categorie (I.) oder (II.) gehört, hangt davon ab, ob $\boldsymbol{B}$ durch $2 + 2i$, oder bloß durch 2 und nicht mehr durch $(1 + i)^3$ theilbar ist, und es kann \Pg{39:259}hierüber nicht mehr nach Willkür verfügt werden. Die in (I.) enthaltenen primären Zahlen sind $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$, die in (II.) enthaltenen $\equiv -1 + 2\omega \equiv 3 + 2\omega \;(\mathrm{mod.}\,2 + 2i)$, beide Arten sind $\equiv 1 \;(\mathrm{mod.}\,2 + 2\omega)$. Zwei Zahlen, welche entweder beide zur ersten oder beide zur zweiten Art gehören, geben mit einander multiplicirt ein Product, welches zur ersten Art gehört, denn es ist $(3 + 2\omega)^2 \equiv 9 \equiv 1 \;(\mathrm{mod.}\,4)$, also gewiß $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$. Zwei zu verschiedenen Arten gehörige primäre Zahlen geben ein in (II.) gehöriges Product; eine \emph{monome} Zahl $\boldsymbol{A}$, für welche also $\boldsymbol{B} = 0$, ist offenbar nach der hier gegebenen Definition primär und zur ersten Art gehörig, wenn sie im Sinne von \emph{Gauß} primär, nämlich $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$ ist. Es ist von Wichtigkeit, unter den einer ungeraden Zahl $f(\omega)$ associirten und in der Form $\omega^{\mu} e^{\nu} f(\omega)$ enthaltenen Zahlen diejenigen hervorzuheben, welche gleichzeitig primär sind, wenn $f(\omega)$ als primär vorausgesetzt wird. Diese Zahlen sind in der Form $e^{2\nu} f(\omega)$ begriffen, und alle übrigen sind nicht primär; der zweite Theil dieser Behauptung wird durch das Vorhergehende evident. Um sich von der Richtigkeit des ersten Theils zu überzeugen, genügt es offenbar, zu untersuchen, ob $e^2$ und demnach jede Potenz von $e^2$ eine primäre Zahl sei. Dies ist in der That der Fall; denn $e^2 = -3 + (2 + 2i)i\omega$ ist nicht bloß primär, sondern überdies zur Categorie (I.) gehörig, so daß die Zahlen $e^{2\nu} f(\omega)$ primär sind und mit $f(\omega)$ zu derselben Art gehören. Eine primäre Zahl bleibt demnach primär, wenn man sie mit solchen complexen Einheiten multiplicirt, welche geraden Potenzen von $e = i + (1 + i)\omega$ gleich sind. Dies ist nicht der Fall in Bezug auf andere complexe Einheiten; ferner ist es unmöglich, durch eine solche Multiplication die primäre Zahl aus einer Art in die andere zu versetzen. 6) Läßt man für einen Augenblick $f(\omega)$ die Totalität aller primären Zahlen bedeuten, so ist nach dem Vorhergehenden jede ungerade Zahl in einer der beiden Formen $\omega^{\mu} f(\omega)$, $\omega^{\mu} e f(\omega)$ enthalten, welche in der That 16 verschiedene Formen ausmachen. Es lassen sich hieraus verschiedene Folgerungen ziehn. Bildet man das Normalproduct dieser Formen, so erhält man, da $ee' = 1$ und $\omega^{\mu} \omega^{5\mu} = (-i)^{\mu}$ ist: $(-i)^{\mu} f(\omega) f(\omega^5) = (-i)^{\mu} (\boldsymbol{A}^2 - i\boldsymbol{B}^2)$. Da nun $f(\omega)$ primär, also jedenfalls $\boldsymbol{A} \equiv 1 \;(\mathrm{mod.}\,2)$, $\boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,2)$ vorausgesetzt wird, so hat man $\boldsymbol{A}^2 - i\boldsymbol{B}^2 \equiv 1 \;(\mathrm{mod.}\,4)$, und der obige Ausdruck wird $\equiv (-i)^{\mu} \;(\mathrm{mod.}\,4)$. Es wird hierdurch ersichtlich, daß verschiedenen Formen der Zahl verschiedene Formen des Normalproducts und umgekehrt entsprechen, daß die Zahl nur dann primär sein kann, wenn auch das Normalproduct im gewöhnlichen Sinne primär ist, daß es keine Zahl giebt, deren Normalproduct \Pg{39:260}$\equiv 3 + 2i\;(\mathrm{mod.}\,4)$ wäre, daß eine Zahl, deren Normalproduct primär und folglich (da der andere Fall eben ausgeschlossen worden ist) $\equiv 1\;(\mathrm{mod.}\,4)$ ist, nur in den Formen $\pm f(\omega)$ oder $\pm ef(\omega)$ enthalten sein kann u. s. w. Das Quadrat jeder ungeraden Zahl ist in den Formen $i^{\mu} + 4\boldsymbol{L}$ oder $i^{\mu} e^{2} + 4\boldsymbol{L}$ enthalten, die sich wegen $e^{2} \equiv 1\;(\mathrm{mod.}\,2 + 2i)$ in $i^{\mu} + (2 + 2i)\boldsymbol{L}$ vereinigen lassen; das Biquadrat ist in $(-1)^{\mu} + 8\boldsymbol{L}$ oder $(-1)^{\mu} e^{4} + 8\boldsymbol{L}$ zusammen in $(-1)^{\mu} + (4 + 4i)\boldsymbol{L}$ enthalten, die achte Potenz immer in der Form $1 + (8 + 8i)\boldsymbol{L}$ u. s. w.

Bei der Untersuchung der ungeraden complexen \emph{Primzahlen}, welche nun ihren Platz findet, gehe ich dem oben festgesetzten Standpuncte gemäß nicht von der Zerfällung der reellen, sondern, was die Betrachtung ungemein vereinfacht, von der Zerfällung der gewöhnlichen complexen Primzahlen aus. Es sei $m$ eine solche Primzahl und wenn es möglich ist $m = (\boldsymbol{A} + \boldsymbol{B}\omega)(\boldsymbol{C} + \boldsymbol{D}\omega)$, wo beide Factoren von complexen Einheiten verschieden sind. Man kann $m$ als primär voraussetzen, da ja die Zerfällung von Einheiten wiederum nur auf die bereits vollständig erledigten Einheiten zurückführt. $\boldsymbol{A} + \boldsymbol{B}\omega$ und $\boldsymbol{C} + \boldsymbol{D}\omega$ dürfen dann ebenfalls beide primär angenommen werden. $\boldsymbol{A}$ und $\boldsymbol{B}$ können keinen gemeinschaftlichen Factor haben, denn ein solcher könnte, da $m$ Primzahl ist, nur $m$ selbst sein, und $\boldsymbol{C} + \boldsymbol{D}\omega$ würde sich dann auf eine complexe Einheit reduciren; eben so wenig können $\boldsymbol{C}$ und $\boldsymbol{D}$ einen gemeinschaftlichen Factor haben. Die vorgelegte Gleichung zerfällt in $\boldsymbol{A}\boldsymbol{C} + \boldsymbol{B}\boldsymbol{D}i = m$ und $\boldsymbol{A}\boldsymbol{D} + \boldsymbol{B}\boldsymbol{C} = 0$; schreibt man die letztere so: $\boldsymbol{A}\boldsymbol{D} = -\boldsymbol{B}\boldsymbol{C}$, so folgt, da $\boldsymbol{A}$ zu $\boldsymbol{B}$ und $\boldsymbol{D}$ zu $\boldsymbol{C}$ relative Primzahl ist, daß nur entweder $\boldsymbol{C} = \pm\boldsymbol{A}$ und dann $\boldsymbol{D} = \mp\boldsymbol{B}$, oder $\boldsymbol{C} = \pm i\boldsymbol{A}$ und dann $\boldsymbol{D} = \mp i\boldsymbol{B}$ angenommen werden kann. Die zweite Annahme ist deshalb unstatthaft, weil bei derselben nicht gleichzeitig $\boldsymbol{A}$ und $\boldsymbol{C} \equiv 1\;(\mathrm{mod.}\,2)$ sein könnten, und in Bezug auf die erste können nur die obern Zeichen gelten, weil sonst ebenfalls $\boldsymbol{A} + \boldsymbol{B}\omega$ und $\boldsymbol{C} + \boldsymbol{D}\omega$ nicht beide primär sein könnten. Es wird also der zweite Factor $\boldsymbol{C} + \boldsymbol{D}\omega = \boldsymbol{A} - \boldsymbol{B}\omega$ die dem ersten $\boldsymbol{A} + \boldsymbol{B}\omega$ zugeordnete Zahl und $m = \boldsymbol{A}^{2} - i\boldsymbol{B}^{2}$, so daß nur noch zu untersuchen bleibt, welche Primzahlen $m$ in diese Form gebracht und demnach als Normalproducte anderer Zahlen $\boldsymbol{A} + \boldsymbol{B}\omega$ angesehen werden können. Alle primären Primzahlen $m$ zerfallen in dieser Hinsicht in zwei Classen, je nachdem sie $\equiv 1$ oder $\equiv 3 + 2i\;(\mathrm{mod.}\,4)$ sind, und es ist dies dieselbe Eintheilung, welche auch bei den biquadratischen Resten eine Rolle spielt und zuerst von \emph{Gauß} aufgestellt worden ist. Daß die zur zweiten Classe gehörigen Zahlen nicht als Normalproducte dienen können, ist schon \Pg{39:261}oben gezeigt worden; es bleibt nur zu beweisen, daß die der ersten Classe wirklich diese Eigenschaft besitzen. Wenn $m \equiv 1 \;(\mathrm{mod.}\,4)$, so ist $\boldsymbol{N}(m) = p \equiv 1 \;(\mathrm{mod.}\,8)$. Setzt man, wie im vorigen Paragraphen, $p - 1 = 8\lambda$ und bedeutet wieder $g$ eine primitive Congruenzwurzel $(\mathrm{mod.}\,m)$, die der Bedingung $g^{2\lambda} \equiv i \;(\mathrm{mod.}\,m)$ genügt, so ist $g^{2\lambda} - i = (g^{\lambda} + \omega)(g^{\lambda} - \omega)$ durch $m$ theilbar, und da die beiden Factoren $g^{\lambda} + \omega$ und $g^{\lambda} - \omega$ keinen anderen gemeinschaftlichen Theiler haben können, außer einen solchen, der in ihrer Differenz $2\omega$ aufgeht, also eine Potenz von $1 + \omega$ ist, übrigens $m$ in keinem der beiden Factoren enthalten sein kann, da diese Zahl sonst in $\pm 1$, dem Coëfficienten von $\omega$ aufgehen müßte: so bleibt nichts anderes übrig, als daß $m$ in das Product zweier complexen Factoren zerfällt, deren einer in $g^{\lambda} + \omega$, der andere in $g^{\lambda} - \omega$ enthalten ist und welche beide von complexen Einheiten verschieden sind. Nach dem Obigen ist es immer möglich, diese Zerfällung in der Form $m = (\boldsymbol{A} + \boldsymbol{B}\omega)(\boldsymbol{A} - \boldsymbol{B}\omega) = m_1 m_5$ und zwar nur in dieser Form zu bewerkstelligen, wenn $\boldsymbol{A} + \boldsymbol{B}\omega$ primär angenommen wird. Man kann hierbei ferner annehmen, daß $m_1$ in $g^{\lambda} - \omega$ und $m_5$ in $g^{\lambda} + \omega$ aufgeht, daß also $g^{\lambda} \equiv \omega \;(\mathrm{mod.}\,m_1)$ und $g^{\lambda} \equiv \omega^5 \;(\mathrm{mod.}\,m_5)$ ist. Wenn die Zerfällung $m = m_1 m_5$ in irgend einer Weise ausgeführt ist, so gehen alle Primzahlen, welche das Normalproduct $m$ haben, und überhaupt alle in $m$ aufgehenden Primzahlen aus $m_1$ oder aus $m_5$ durch Multiplication mit Einheiten hervor. Setzt man $f(\omega) = \varepsilon m_1$, wo $\varepsilon$ eine Einheit ist, und soll $\mathfrak{N} f(\omega) = f(\omega) f(\omega^5) = m$ werden, so muß, da auch schon $\mathfrak{N}(m_1) = m_1 m_5 = m$ ist, $\mathfrak{N}(\varepsilon) = 1$ werden; und dieser Bedingung genügen, wie oben gefunden, nur Einheiten von der Form $\varepsilon = \pm e^{\nu}$, wo $e = i + (1 + i)\omega$; es ist also z. B. $i m_1$ kein Werth von $f(\omega)$, noch weniger $\omega m_1$. Es sind demnach alle Zahlen, deren Normalproduct $= m$ ist und die zu $m_1$ associirt sind, in der Form $\pm e^{\nu} m_1$ enthalten; eben so sind alle zu $m_5$ associirten Werthe, die der Bedingung $\mathfrak{N} f(\omega) = m$ genügen, in der Form $f(\omega) = \pm e^{\nu} m_5$ enthalten; unter allen diesen sind die \emph{primären:} einerseits $f(\omega) = e^{2\nu} m_1$, andrerseits $f(\omega) = e^{2\nu} m_5$, wenn $m_1$ und $m_5$ selbst als primär vorausgesetzt werden.

Hierin ist bereits die elementare Theorie der Primzahlen vollständig enthalten; denn fügt man hinzu, daß eine zusammengesetzte Zahl auch ein zusammengesetztes Normalproduct ergiebt und daß jede im gewöhnlichen Sinne zusammengesetzte Zahl auch in dieser Theorie als zusammengesetzt angesehen werden muß, ferner keine zusammengesetzte Zahl als Normalproduct einer binomen Primzahl dienen kann, so leuchtet ein, daß, abgesehen von complexen Einheiten, welche als Factoren hinzutreten können und den Character \Pg{39:262}der Primzahl nicht verändern, von Primzahlen keine anderen existiren außer den beiden folgenden Arten:

1) Die gewöhnlichen Primzahlen $m \equiv 3 + 2i \;(\mathrm{mod.}\,4)$, deren Norm $p \equiv 5 \;(\mathrm{mod.}\,8)$ ist, wie z. B. $-1 \pm 2i$ mit der Norm 5, $3 \pm 2i$ mit der Norm 13, u. s. w., welche in dieser Theorie ebenfalls als Primzahlen angesehen werden müssen. Es sind zugleich die einzigen gewöhnlichen Zahlen, welche hier als (monome) Primzahlen gelten, namentlich sind die gewöhnlichen \emph{reellen} Primzahlen ohne Ausnahme als zusammengesetzt zu betrachten.

2) Die aus der Zerfällung der gewöhnlichen Primzahlen $m \equiv 1 \;(\mathrm{mod.}\,4)$, deren Norm $p \equiv 1 \;(\mathrm{mod.}\,8)$ ist, entspringenden. Diese sind die binomen Primzahlen, und jedes $m = m_1 m_5$ giebt zwei derselben $m_1$ und $m_5$, welche einander zugeordnet sind. Hierunter sind auch diejenigen begriffen, welche aus den Zerfällungen $a^2 + 2b^2 = (a + b(1 + i)\omega)(a - b(1 + i)\omega)$ und $a^2 - 2b^2 = (a + b(1 - i)\omega)(a - b(1 - i)\omega)$ reeller Primzahlen hervorgehen, welche abgesehen vom Zeichen $\pm$, resp. $\equiv 3$ und $\equiv 7 \;(\mathrm{mod.}\,8)$ sind und deren Norm mit ihrem Quadrate zusammenfällt, also gewiß $\equiv 1 \;(\mathrm{mod.}\,8)$ ist. Es würde indessen überflüssig sein, die Primzahlen dieser Art zu einer besonderen Gattung zu rechnen, im Gegentheil liegt es, wie schon weiter oben bemerkt, im Interesse der Einfachheit und Übersichtlichkeit für alle spätern Untersuchungen, sie gemeinschaftlich mit den übrigen hier unter 2) enthaltenen Primzahlen zu betrachten, und nur die monomen von den binomen Primzahlen zu unterscheiden.

Die Theorie der Potenzreste für die aus achten Wurzeln der Einheit zusammengesetzten Zahlen ist vollkommen analog derselben Theorie für die früheren complexen Zahlen. Man hat auch hier, wenn $f(\omega)$ eine ungerade Primzahl und $p$ die Norm ihres Normalproductes bedeutet, analog dem \emph{Fermat}schen Satze $\boldsymbol{F}(\omega)^{p-1} \equiv 1 \;(\mathrm{mod.}\,f(\omega))$, für jede nicht durch $f(\omega)$ theilbare ganze Zahl $\boldsymbol{F}(\omega)$. Der Exponent $p - 1$ ist in allen Fällen durch 8 theilbar, und deshalb zerfällt die Differenz $\boldsymbol{F}(\omega)^{p-1} - 1 = \boldsymbol{F}(\omega)^{8\lambda} - 1$ in 8 Factoren, deren jeder die Form $\boldsymbol{F}(\omega)^{\lambda} - \omega^{\mu}$ hat, wo $\mu$ die Werthe 0, 1, 2 \EISdots{4} 7 erhält. Einer und nur einer dieser Factoren ist jedesmal durch $f(\omega)$ theilbar, und nach dem Werthe von $\mu$, welcher die Congruenz $\boldsymbol{F}(\omega)^{\lambda} \equiv \omega^{\mu} \;(\mathrm{mod.}\,f(\omega))$ erfüllt, zerfallen für eine gegebene ungerade Primzahl $f(\omega)$ alle Werthe von $\boldsymbol{F}(\omega)$ und für ein gegebenes $\boldsymbol{F}(\omega)$ alle nicht in $\boldsymbol{F}(\omega)$ aufgehenden ungeraden Primzahlen $f(\omega)$ in acht Classen, deren erste, für welche $\boldsymbol{F}(\omega)^{\lambda} \equiv 1 \;(\mathrm{mod.}\,f(\omega))$ ist, einerseits die achten Potenzreste $(\mathrm{mod.}\,f(\omega))$, andrerseits alle ungeraden \Pg{39:263}Primzahlen $f(\omega)$ enthält, zu denen als Moduln eine gegebene Zahl $\boldsymbol{F}(\omega)$ achter Potenzrest ist. Die vollkommen bestimmte Potenz von $\omega$, welche in der Congruenz $\boldsymbol{F}(\omega)^{\lambda} \equiv \omega^{\mu}\;(\mathrm{mod.}\,f(\omega))$ für ein gegebenes $\boldsymbol{F}(\omega)$ und $f(\omega)$ vorkommt, kann durch $\EISleg{\boldsymbol{F}(\omega)}{f(\omega)}_{8}$, oder wenn keine Zweideutigkeit zu befürchten ist, bloß durch $\EISleg{\boldsymbol{F}(\omega)}{f(\omega)}$ bezeichnet werden, und es kann die Bedeutung dieses Symbols nach Analogie der zuerst von \emph{Jacobi}\footnote{Monatsberichte der Berl. Akademie vom Oct. 1837.} für die \emph{Legendre}schen Zeichen eingeführten fruchtbaren Verallgemeinerung auf den Fall eines zusammengesetzten Nenners ausgedehnt werden, indem man unter $\EISleg{\boldsymbol{F}(\omega)}{f(\omega)f'(\omega)\EISdots{4}}_{8}$ das Product $\EISleg{\boldsymbol{F}(\omega)}{f(\omega)}_{8}\EISleg{\boldsymbol{F}(\omega)}{f'(\omega)}_{8}\EISdots{4}$ versteht.

Dies ist ungefähr Alles, was aus der elementaren Theorie der hier betrachteten complexen Zahlen im Folgenden vorausgesetzt werden wird, und es scheint daher ein ausführlicheres Eingehen in dieselbe überflüssig. Es versteht sich von selbst, daß beim jetzigen Standpuncte der Wissenschaft, und namentlich in Rücksicht auf \emph{Dirichlet's} und \emph{Kummer's} neueste zahlentheoretische Arbeiten, die bisherigen Entwicklungen dieses Paragraphen nicht als etwas Neues beansprucht werden können, sondern nur des Zusammenhanges wegen vorgetragen worden sind. Übrigens habe ich Grund zu vermuthen, daß auch \emph{Kummer,} von demselben Principe des Algorithmus der Aufsuchung des größten gemeinschaftlichen Theilers ausgehend, nicht bloß die elementare Theorie der aus 8ten, sondern auch der aus 5ten Wurzeln der Einheit zusammengesetzten complexen Zahlen abgeleitet hat. Viel weiter möchte sich indessen das hier zum Grunde liegende Princip nicht erstrecken, da es wesentlich darauf beruht, daß man das Product aller Werthe der complexen Zahl $< 1$ machen kann, während die Elemente derselben arithmetische Reihen mit der Differenz 1 durchlaufen, und es ist demgemäß eine in den Pariser „Comptes rendus” vorkommende Notiz eines andern Verfassers zu berichtigen, in welcher diesem Princip die unbeschränkte und ausgedehnteste Anwendbarkeit auf complexe Zahlen aller möglichen Gattungen zugeschrieben wird.

\Sec{§.~9.}{§ 9}

Zurückkehrend zu der am Schlusse von (§.~7.) abgebrochenen Untersuchung, beschäftige ich mich jetzt mit einer näheren Erforschung der dort \Pg{39:264}vorkommenden complexen ganzen Zahlen $u - 2i\omega$ und $u + 2i\omega$. Man zerlege, was für eine gewöhnliche complexe Primzahl $m \equiv 1 \;(\mathrm{mod.}\,2 + 2i)$, deren Norm $p \equiv 1 \;(\mathrm{mod.}\,8)$, nach dem Obigen (§.~8.) immer möglich ist, $m$ in seine beiden zugeordneten Primfactoren $m = m_1 m_5$ und setze fest, daß diese beiden einander zugeordneten Factoren in solcher Reihenfolge genommen seien, daß die Congruenzen
\[ g^\lambda \equiv \omega \;(\mathrm{mod.}\,m_1) \quad \mathrm{und} \quad g^\lambda \equiv \omega^5 \equiv -\omega \;(\mathrm{mod.}\,m_5) \tag*{(15.)} \]
erfüllt werden. Durch diese Congruenzen sind, nach Annahme einer gewissen primitiven Congruenzwurzel $g$, die beiden Factoren $m_1$ und $m_5$, bis auf hinzutretende Einheiten von der Form $\pm e^\nu$, vollkommen bestimmt, und eine Vertauschung von $m_1$ mit $m_5$ würde die Annahme eines neuen Werthes von $g$ bedingen. Ferner werden $m_1$ und $m_5$ als primär vorausgesetzt und dürfen dann, wenn man nicht aus dieser Bedingung heraustreten will, nur noch mit $e^{2\nu}$ resp. $e^{-2\nu}$ multiplicirt werden. Verbindet man jetzt die Congruenzen (11.) in (§.~7.) mit denen in (15.), so erhellet, daß $u - 2i\omega$ durch $m_5$, aber nicht durch $m_1$, und $u + 2i\omega$ durch $m_1$, aber nicht durch $m_5$ theilbar ist. Man kann demnach $u - 2i\omega = hm_5^\alpha$ und $u + 2i\omega = h'm_1^\alpha$ setzen, wo $h$ und $h'$ zugeordnete Zahlen sind, die mit $m$ keinen Theiler weiter gemein haben. Das Product $(u - 2i\omega)(u + 2i\omega)$ nimmt demnach die Form $hh'm_5^\alpha m_1^\alpha = hh'm^\alpha$ an, und da dasselbe Product nach (§.~7.) Gleichung (10.) auf die Form $mv^2$ gebracht werden kann\footnote{So daß beiläufig $u$ und $v$ eine Lösung der unbestimmten Gleichung $u^2 - mv^2 = -4i$ ausmachen.}, so muß $hh'm^{\alpha-1} = v^2$ ein vollständiges Quadrat und $\alpha - 1$ muß daher eine gerade Zahl sein, weil nach der Voraussetzung $hh'$ zu $m$ relative Primzahl ist. Hieraus ergiebt sich, daß $u - 2i\omega$ und $u + 2i\omega$ den Primtheiler $m_5$, resp. $m_1$, in einer ungeraden Potenz enthalten, so daß die zu untersuchenden complexen ganzen Zahlen in folgender Form erscheinen: $u - 2i\omega = hm_5^{2\beta+1}$, $u + 2i\omega = h'm_1^{2\beta+1}$; wo $h$ und $h'$, wie bemerkt, keinen Factor, weder $m_1$ noch $m_5$, mit $m$ gemein haben.

Um jetzt zu untersuchen, in welcher Weise dieselben Zahlen die in ihnen vorkommenden, von $m_1$ und $m_5$ \emph{verschiedenen} ungeraden Primtheiler enthalten (wenigstens so weit es hier erforderlich ist), bediene ich mich der folgenden Reductionsmethode, welche sich auf die Sätze in (§.~4.) stützt und für die ganze Theorie der Lemniscatentheilung bemerkenswerth scheint. Es sei $\boldsymbol{F}(k;\, \omega)$ irgend eine ganze ganzzahlige Function der Größen (1.) und \Pg{39:265}von $\omega$, welche der Bedingung $\boldsymbol{F}(gk) = \omega\boldsymbol{F}(k)$, und zwar für beide Werthe von $\omega$ aus $\omega^2 = i$ genügt. Jede solche Function ist eine cyclische Verbindung 8ter Ordnung und ihre 8te Potenz $\boldsymbol{F}(k)^8 =$ einer ganzen Zahl aus 8ten Wurzeln der Einheit. Nach (§.~4.) ist, wenn $n$ irgend eine von $m$ verschiedene gewöhnliche primäre Primzahl und $\boldsymbol{N}(n) = q$ ihre Norm bedeutet:
\[
\left\{\begin{array}{lcl}
\boldsymbol{F}(k; \omega)^q & = & \boldsymbol{F}(nk; \omega^q) + n\boldsymbol{T}(k; \omega), \\
\boldsymbol{F}(k; \omega)^{q^2} & = & \boldsymbol{F}(n^2k; \omega^{q^2}) + n\boldsymbol{T}(k; \omega).
\end{array}\right. \tag*{(16.)}
\]

Wenn $q \equiv 1 \;(\mathrm{mod.}\,8)$, so geht $\omega^q$ in $\omega$, also $\boldsymbol{F}(nk; \omega^q)$ in $\boldsymbol{F}(nk; \omega) = \boldsymbol{F}(nk)$ über: wenn dagegen $q \equiv 5 \;(\mathrm{mod.}\,8)$, also erst $q^2 \equiv 1 \;(\mathrm{mod.}\,8)$ ist, so kann man wenigstens in der zweiten Gleichung $\boldsymbol{F}(n^2k)$ statt $\boldsymbol{F}(n^2k; \omega^{q^2})$ schreiben; und da überdies $\boldsymbol{F}(n^2k)$ und $\boldsymbol{F}(nk)$ nach der Voraussetzung sich von $\boldsymbol{F}(k)$ nur durch eine Potenz von $\omega$ unterscheiden, so läßt sich in beiden Fällen eine Gleichung finden, deren erster Term rechts genau dieselbe Größe $\boldsymbol{F}(k)$ enthält, welche links zur Potenz $q$ resp. $q^2$ erhoben ist. Um die für beide Fälle $n \equiv 1$ und $n \equiv 3 + 2i \;(\mathrm{mod.}\,4)$ sich ergebenden Formeln bequem vereinigen zu können, lasse man die bisherige Bedeutung von $n$ fallen und bezeichne vielmehr durch $n$ das Normalproduct einer primären Primzahl $h$ aus 8ten Wurzeln der Einheit; $n$ ist dann, nach der Untersuchung über die complexen Primzahlen im vorigen Paragraphen, entweder selbst eine gewöhnliche Primzahl, welche $\equiv 1 \;(\mathrm{mod.}\,4)$, oder das Quadrat einer solchen, welche $\equiv 3 + 2i \;(\mathrm{mod.}\,4)$ ist, je nachdem $h$ binom oder monom angenommen wird. Im ersten Falle ist $h$ als Theiler in $n$ enthalten und $n = hh'$; im zweiten fällt $h$ selbst mit der früheren Bedeutung von $n$ zusammen. Hiernach sieht man, daß, $h$ mag binom oder monom angenommen werden, stets eine Gleichung von der Form
\[
\boldsymbol{F}(k; \omega)^{\boldsymbol{N}(n)} = \omega^\nu\boldsymbol{F}(k; \omega) + h\boldsymbol{T}(k; \omega) \quad \textnormal{oder\ kürzer} \quad \boldsymbol{F}^q = \omega^\nu\boldsymbol{F} + h\boldsymbol{T} \tag*{(17.)}
\]
Statt findet, in welcher $n = \mathfrak{N}(h)$, $q = \boldsymbol{N}(n)$ ist; $\omega^\nu$ entspringt aus $\boldsymbol{F}(nk) = \omega^\nu\boldsymbol{F}(k)$, und es bedeutet also $\nu$ den der Congruenz $n \equiv g^\nu \;(\mathrm{mod.}\,m)$ oder auch $n \equiv g^\nu \;(\mathrm{mod.}\,m_1)$ genügenden Exponenten, und da hieraus mit Zuziehung von (15.) $n^\lambda \equiv g^{\lambda\nu} \equiv \omega^\nu \;(\mathrm{mod.}\,m_1)$ folgt, so kann $\omega^\nu$ durch $\EISleg{n}{m_1}_8$ ersetzt werden. Die Gleichung (17.) geht für einen binomen Werth von $h$ aus der ersten in (16.) hervor, wenn dort $hh'$ statt $n$ und darauf $\boldsymbol{T}(k)$ statt $h'\boldsymbol{T}(k)$ geschrieben wird, und fällt für einen monomen Werth von $h$ mit der zweiten in (16.) zusammen; im letzteren Falle wird aus der ersten in (16.), weil dann $\boldsymbol{N}(h) \equiv 5 \;(\mathrm{mod.}\,8)$ ist:
\Pg{39:266}%
\[ \boldsymbol{F}(k;\, \omega)^{\boldsymbol{N}(h)} = \omega^{5\varrho} \boldsymbol{F}(k;\, \omega^5) + h\boldsymbol{T}(k;\, \omega) = \omega^{5\varrho} \boldsymbol{F}' + h\boldsymbol{T}, \tag*{(18.)} \]
welches nur für eine monome primäre Primzahl $h$ gilt; $\varrho$ genügt der Congruenz $h \equiv g^{\varrho} \;(\mathrm{mod.}\,m)$, also auch der Congruenz $h \equiv g^{\varrho} \;(\mathrm{mod.}\,m_1)$, und da hieraus $h^{\lambda} \equiv g^{\lambda\varrho} \equiv \omega^{\varrho} \;(\mathrm{mod.}\,m_1)$ folgt, so kann $\omega^{5\varrho}$ durch $\EISleg{h}{m_1}_8^5$ ersetzt werden. Die Gleichung (17.), welche später bei den arithmetischen Anwendungen in der Form
\[ \boldsymbol{F}^q = \EISleg{n}{m_1}\pdot \boldsymbol{F} + h\boldsymbol{T} \tag*{(17'.)} \]
zugleich mit (18.) in der Form
\[ \boldsymbol{F}^{\boldsymbol{N}(h)} = \EISleg{h}{m_1}^5\pdot \boldsymbol{F}' + h\boldsymbol{T} \tag*{(18'.)} \]
eine Rolle spielen wird, benutze ich für den vorliegenden Zweck, um umgekehrt nicht die $q$te Potenz $\boldsymbol{F}^q$ durch die erste $\boldsymbol{F}$, sondern die erste Potenz $\boldsymbol{F}$ durch die übrigen Theile der Gleichung auszudrücken. Ich gebe ihr deshalb die nachstehende Form:
\[ \boldsymbol{F}(k) = \omega^{-\nu} \boldsymbol{F}(k)^q - h\pdot\omega^{-\nu} \boldsymbol{T}(k); \tag*{(19.)} \]
auch wende ich sie im Augenblick nur auf den Fall an, wenn $h$ Primtheiler der ganzen Zahl $\boldsymbol{F}(k)^8$ ist. Schreibt man die Potenz $\boldsymbol{F}(k)^q$ so: $\boldsymbol{F}(k)^8\pdot \boldsymbol{F}(k)^{q-8}$, so wird in diesem Falle, da $q > 8$, also $q - 8$ ein positiver Exponent ist, die ganze Seite rechts das \emph{$h$fache} einer ganzzahligen Function der Wurzeln der Gleichungen $\boldsymbol{W} = 0$ und $\omega^2 = i$; nämlich wenn $\boldsymbol{F}(k)^8 = hl$ ist: $\boldsymbol{F} = h\pdot\{\omega^{-\nu} l \boldsymbol{F}^{q-8} - \omega^{-\nu} \boldsymbol{T}\}$. Dies gilt für alle $p - 1$ Werthe von $k$ und für beide Werthe von $\omega$. Wird demnach $\boldsymbol{F}(k) = h\boldsymbol{F}_1(k)$ gesetzt, wo $\boldsymbol{F}_1(k)$ die in der Parenthese $\{\ \}$ stehende Function bedeutet, so hat man ebenfalls $\boldsymbol{F}(gk) = h\boldsymbol{F}_1(gk)$, indem $h$ zugleich mit $\boldsymbol{F}(k)^8$ von $k$ unabhängig ist; und aus der Voraussetzung $\boldsymbol{F}(gk) = \omega \boldsymbol{F}(k)$ ergiebt sich dann, daß auch $\boldsymbol{F}_1(k)$ der analogen Relation $\boldsymbol{F}_1(gk) = \omega \boldsymbol{F}_1(k)$ genügt, also, wie $\boldsymbol{F}(k)$, eine cyclische Function 8ter Ordnung vorstellt. Wird $\omega$ mit $\omega^5$ vertauscht, so geht $h$ in die ihr zugeordnete Zahl $h'$ über, die übrigens, wenn $h$ monom ist, mit ihr zusammenfällt, und man erhält
\[ \boldsymbol{F}(k;\, \omega^5) = h' \boldsymbol{F}_1(k;\, \omega^5), \quad \boldsymbol{F}_1(gk;\, \omega^5) = \omega^5 \boldsymbol{F}_1(k;\, \omega^5). \]

„Wenn also $\boldsymbol{F}(k)$ irgend eine \emph{ganze ganzzahlige} Function der Wurzeln der Gleichungen $\boldsymbol{W} = 0$ und $\omega^2 = i$ bezeichnet, die der Relation $\boldsymbol{F}(gk)$ $= \omega \boldsymbol{F}(k)$ genügt, und $h$ bedeutet einen der von $m_1$, $m_5$ und $1 + \omega$ verschiedenen Primtheiler der ganzen Zahl $\boldsymbol{F}(k)^8$, so läßt sich die erste Potenz $\boldsymbol{F}(k)$ auf die Form $h\boldsymbol{F}_1(k)$ bringen, wo $\boldsymbol{F}_1(k)$ alle von $\boldsymbol{F}(k)$ vorausgesetzten \Pg{39:267}Eigenschaften ebenfalls besitzt. Es ist demnach $\boldsymbol{F}_1(k)^8$ wieder einer ganzen Zahl gleich und $\boldsymbol{F}(k)^8$ nicht bloß durch $h$, sondern durch $h^8$ theilbar.”

Statt (19.) hätte man bei dieser Reduction von $\boldsymbol{F}(k)$ auch eine allgemeinere Gleichung zum Grunde legen können, in der $q$ durch eine beliebige Potenz von $q$ ersetzt ist und die sich eben so leicht aus den Principien von (§.~4.) ergiebt. Eine wiederholte Anwendung desselben Verfahrens, durch welches der Primfactor $h$ herausgezogen und $\boldsymbol{F}(k)$ auf die neue cyclische Function $\boldsymbol{F}_1(k)$ reducirt worden ist, dient zur successiven Absonderung sämmtlicher in $\boldsymbol{F}(k)^8$ aufgehenden ungeraden Primfactoren, außer $m_1$ und $m_5$, und man kann auf diese Weise zuletzt $\boldsymbol{F}(k)$ auf eine neue cyclische Function reduciren, in deren achter Potenz nur noch $1 + \omega$, $m_1$ und $m_5$, und keine anderen Primfactoren mehr aufgehen. Denn ist $h_1$ irgend ein Primfactor der ganzen Zahl $\boldsymbol{F}_1(k)^8$ (außer $m_1$, $m_5$ und $1 + \omega$, wie immer stillschweigend vorausgesetzt wird), von dem es übrigens gleichgültig ist, ob er mit $h$ übereinstimmt oder nicht, so läßt sich nach dem Obigen wiederum $\boldsymbol{F}_1(k)$ auf die Form $h_1\boldsymbol{F}_2(k)$ bringen, wo auf's Neue $\boldsymbol{F}_2(k)$ allen Bedingungen einer (ganzen ganzzahligen) cyclischen Function 8ter Ordnung genügt, und man hat nun schon $\boldsymbol{F}(k) = hh_1\boldsymbol{F}_2(k)$. Ist ferner $h_2$ ein Primfactor der ganzen Zahl $\boldsymbol{F}_2(k)^8$, so erhält man durch das wiederholte Verfahren $\boldsymbol{F}_2(k) = h_2\boldsymbol{F}_3(k)$; woraus $\boldsymbol{F}(k) = hh_1h_2\boldsymbol{F}_3(k)$ folgt, u. s. w. Da jede ganze Zahl, also auch der Werth von $\boldsymbol{F}(k)^8$, wenn man von den complexen Einheiten absieht, nur eine \emph{endliche} Anzahl von gleichen oder ungleichen Primfactoren enthalten kann, so kommt man in der Reihe der cyclischen Functionen
\[ \boldsymbol{F}(k),\quad \boldsymbol{F}_1(k),\quad \boldsymbol{F}_2(k),\quad \boldsymbol{F}_3(k),\ \EISdots{4} \]
nothwendig zuletzt auf eine solche, deren 8te Potenz keine von $m_1$ und $m_5$ verschiedenen ungeraden Primtheiler mehr enthält. Mit dieser letzten cyclischen Function, welche ich durch $\boldsymbol{G}(k)$ bezeichnen will, findet das Verfahren sein Ende. Man hat dann $\boldsymbol{F}(k) = hh_1h_2\EISdots{4}\boldsymbol{G}(k) = f(\omega)\pdot\boldsymbol{G}(k)$, $\boldsymbol{F}(k)^8 = f(\omega)^8\boldsymbol{G}(k)^8$. $\boldsymbol{G}(k)$ ist eine der Bedingung $\boldsymbol{G}(gk) = \omega\boldsymbol{G}(k)$ genügende ganze ganzzahlige Function der oft erwähnten Größen, und zwar, was das Wichtigste ist, von der Art, daß $\boldsymbol{G}(k)^8$ eine durch \emph{keinen} ungeraden Primfactor außer $m_1$ und $m_5$ theilbare ganze Zahl wird, die also nur Potenzen von $1 + \omega$, $m_1$ und $m_5$ und außerdem nur noch complexe Einheiten enthalten kann. Eine Ausnahme macht nur der einzige Fall, wenn $\boldsymbol{F}(k)^8 = 0$, also auch $\boldsymbol{F}(k) = 0$ sein sollte; denn da Null durch jede beliebige ganze Zahl, also, wenn man sich so ausdrücken will, durch \emph{unendlich viele} Primzahlen theilbar ist, so würde man \Pg{39:268}in diesem Falle bei dem Reductions-Verfahren, welches dann ohnedies ganz illusorisch wäre, nie zum Schlusse kommen, und jede folgende cyclische Function hätte, wie die erste, den Werth Null. Man sieht hieraus, wie wichtig es ist, sich nicht allein jedesmal, ehe man das Verfahren beginnt, vom Nichtstattfinden dieses Ausnahmefalles zu überzeugen, sondern auch, wie schon früher bemerkt, sich überhaupt der Existenz zunächst nur einer von Null verschiedenen cyclischen Verbindung achter Ordnung zu versichern, um sich derselben als Ausgangspunct für und zur Vergleichung mit allen andern Functionen derselben Art zu bedienen. Wenn \emph{eine} solche von Null verschiedene Verbindung existirt (und wir haben uns davon durch die Function $\boldsymbol{S}(k)$ (6.) überzeugt), so existirt auch stets eine, deren achte Potenz einen solchen ganzen Werth erhält, welcher zu einer, nicht durch $m_1$ oder $m_5$ theilbaren, sonst beliebig gegebenen ungeraden Zahl relative Primzahl wird.

Als Corollar zu dieser fortgesetzten Reductions-Methode ergiebt sich, daß die 8te Potenz jeder cyclischen Function 8ter Ordnung (und ich verstehe darunter immer eine der Bedingung $\boldsymbol{F}(gk) = \omega\boldsymbol{F}(k)$ genügende ganze ganzzahlige Function) jede von $m_1$ und $m_5$ wesentlich, d. h. nicht bloß durch complexe Einheiten verschiedene ungerade Primzahl nur in einer solchen Potenz enthalten kann, deren Exponent durch 8 theilbar ist, und daß demnach, wenn $\boldsymbol{F}(k)$ in der Form $\boldsymbol{F}(k) = \sqrt[8]{(\boldsymbol{F}(k)^8)}$ geschrieben wird, alle diese Primzahlen aus dem Wurzelzeichen herausgezogen werden können. Wir werden bald sehen, daß das Gleiche auch von der Primzahl $1 + \omega$ und von den complexen Einheiten gilt und daß demnach unter dem im Werthe der cyclischen Function vorkommenden nothwendigen Wurzelzeichen nur Potenzen von $m_1$ und $m_5$ enthalten sind.

Wendet man diese Reduction im einzelnen auf unsere Functionen $\boldsymbol{S}(k)$, mit ihrer zugeordneten $\boldsymbol{S}'(k)$ an, aus denen die Zahlen $u \mp 2i\omega$ entsprungen sind, so ergiebt sich, in Verbindung mit dem Früheren, Folgendes:

1) $\boldsymbol{S}(k)$ läßt sich auf die Form $\boldsymbol{S}(k) = f(\omega)\boldsymbol{G}(k)$ und zugleich $\boldsymbol{S}'(k)$ auf die Form $\boldsymbol{S}'(k) = f(\omega^5)\boldsymbol{G}'(k)$ bringen, wo $f(\omega)$, $f(\omega^5)$ zwei zugeordnete \emph{ganze} complexe Zahlen sind und $\boldsymbol{G}(k)$ eine neue cyclische Function 8ter Ordnung von größerer Einfachheit als $\boldsymbol{S}(k)$ ist, insofern ihre 8te Potenz nur die drei Primfactoren $1 + \omega$, $m_1$ und $m_5$ enthält; $\boldsymbol{G}'(k)$ geht aus $\boldsymbol{G}(k)$, so wie $\boldsymbol{S}'(k)$ aus $\boldsymbol{S}(k)$ durch Vertauschung von $\omega^5$ mit $\omega$ hervor.

2) Die Verbindungen $\boldsymbol{S}^2\boldsymbol{P}^3 = m(u - 2i\omega)$, $\boldsymbol{S}'^2\boldsymbol{P}^3 = m(u + 2i\omega)$ und $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = mv$ werden resp. zu $f(\omega)^2\boldsymbol{G}^2\boldsymbol{P}^3$, $f(\omega^5)^2\boldsymbol{G}'^2\boldsymbol{P}^3$, $f(\omega)f(\omega^5)\boldsymbol{G}\boldsymbol{G}'\boldsymbol{P}$; und \Pg{39:269}zwar sind die neuen Verbindungen $\boldsymbol{G}^2\boldsymbol{P}^3$, $\boldsymbol{G}'^2\boldsymbol{P}^3$, $\boldsymbol{G}\boldsymbol{G}'\boldsymbol{P}$ ebenfalls ganze Zahlen, welche keine andern als die drei obigen Primfactoren enthalten. Letzteres ergiebt sich zunächst für die achten Potenzen dieser Zahlen aus der über $\boldsymbol{G}^8$ und $\boldsymbol{G}'^8$ in dieser Hinsicht gemachten Voraussetzung und aus der Gleichung $\boldsymbol{P}^4 = m$; sodann für die Zahlen selbst, welche keine anderen Primfactoren haben können, als solche, die auch in ihren achten Potenzen aufgehen.

3) Die ganzen Zahlen $u \mp 2i\omega$ lassen sich in solcher Weise durch ein vollständiges Quadrat dividiren, daß der Quotient nur durch $1 + \omega$, $m_1$ oder $m_5$ theilbar bleibt; und da sich am Anfange dieses Paragraphen bereits zeigte, daß $u - 2i\omega$ nur $m_5$ und nicht $m_1$, $u + 2i\omega$ nur $m_1$ und nicht $m_5$, und zwar beide den in ihnen vorkommenden Primfactor in einer \emph{ungeraden} Potenz enthalten, so kann vor der Hand
\[ u - 2i\omega = h^2\pdot\varepsilon\pdot(1 + \omega)^\alpha\pdot m_5, \qquad u + 2i\omega = h'^2\pdot\varepsilon'\pdot(1 - \omega)^\alpha\pdot m_1 \tag*{(20.)} \]
gesetzt werden. Die etwa noch hinzutretende Potenz von $m_5$, resp. $m_1$, mit geradem Exponenten, ist als bereits in den Quadraten $h^2$ resp. $h'^2$ enthalten anzunehmen. Da diese zugeordneten quadratischen Factoren $h\Sic{288}$ und $h'^2$ keiner Beschränkung unterworfen sind, so kann ferner $\alpha$ der Exponent von $1 + \omega$ (resp. $1 - \omega$) auf einen der beiden Werthe 0 oder 1 reducirt werden; denn setzt man $\alpha = 2\beta + \alpha'$, wo $0 \leqq \alpha' < 2$, so kann man die gerade Potenz $(1 + \omega)^{2\beta}$ mit $h^2$ zu einem einzigen quadratischen Factor vereinigen. Weiter unten wird sich zeigen, daß $\alpha = 2$ ist, also auf 0 reducirt werden kann. Aus ähnlichem Grunde ist es erlaubt, die complexe Einheit $\varepsilon$ nur unter den folgenden vier Einheiten
\[ 1, \quad \omega, \quad e, \quad \omega e, \]
und $\varepsilon'$ dann unter den entsprechenden zugeordneten
\[ 1, \quad \omega^5, \quad e^{-1}, \quad \omega^5e^{-1} \]
anzunehmen, da jede andere Einheit sich von diesen nur durch einen quadratischen Factor unterscheidet, welcher ebenfalls mit $h^2$ resp. $h'^2$ zusammengezogen werden kann. Der Werth von $v$ wird jetzt durch die Gleichung $v^2 = (hh')^2\varepsilon\varepsilon'(1 - i)^\alpha$ bestimmt.

4) Nach Annahme der obigen Formen in (20.), und wenn man $m_1m_5$ statt $m$ schreibt, wird also
\[ \boldsymbol{S}^2\boldsymbol{P}^3 = h^2\pdot\varepsilon\pdot(1 + \omega)^\alpha\pdot m_1m_5^2, \qquad \boldsymbol{S}'^2\boldsymbol{P}^3 = h'^2\pdot\varepsilon'\pdot(1 - \omega)^\alpha\pdot m_1^2m_5. \tag*{(21.)} \]
Wenn man zur vierten Potenz erhebt und mit $\boldsymbol{P}^{12} = m^3 = m_1^3m_5^3$ dividirt, so erhält man
\[ \boldsymbol{S}^8 = h^8\pdot\varepsilon^4\pdot(1 + \omega)^{4\alpha}\pdot m_1m_5^5, \qquad \boldsymbol{S}'^8 = h'^8\pdot\varepsilon'^4\pdot(1 - \omega)^{4\alpha}\pdot m_1^5m_5. \tag*{(22.)} \]

\par\Needspace{5\baselineskip}%
\Pg{39:270}%
\Keep\Sec{§.~10.}{§ 10}

Die wichtigste Untersuchung besteht jetzt noch darin, den Exponenten $\alpha$ von $1 + \omega$ und die complexen Einheiten $\varepsilon$, $\varepsilon'$ zu ermitteln, welche wir wenigstens schon solchen Beschränkungen unterworfen haben, daß nur noch zwischen einer geringen Anzahl Fälle die Wahl sein kann. Ferner sind noch einige andere hier vorkommende Unbestimmtheiten zu heben; z. B. es ist der zweifelhafte Werth von $v$ in der Größe $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = mv$ zu bestimmen, von der nur das Quadrat und nicht die erste Potenz aus den etwa bekannten Werthen von $\boldsymbol{S}^2\boldsymbol{P}^3$ und $\boldsymbol{S}'^2\boldsymbol{P}^3$ ohne Zweideutigkeit abgeleitet werden kann.

Zur Bestimmung einer complexen Einheit und eines zweifelhaften Vorzeichens ergiebt sich hier kein anderer Weg, als der durch eine Congruenz in Bezug auf eine Potenz von $1 + \omega$, als Modul. Es wird also, um die noch obschwebenden Fragen zu erledigen, zu untersuchen sein: 1) Welches die höchste Potenz von $1 + \omega$ sei, die in den für $\boldsymbol{S}^2\boldsymbol{P}^3$, $\boldsymbol{S}'^2\boldsymbol{P}^3$, $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$ sich ergebenden ganzen Zahlen aufgeht. 2) Nachdem man die letzteren durch jene höchste Potenz von $1 + \omega$ dividirt hat, welches der Rest sei, den die Quotienten der Division in Bezug auf eine neue Potenz von $1 + \omega$ ergeben.

Um die so eben kurz bezeichnete Untersuchung durchzuführen, leite man aus dem Additionstheorem für die lemniscatischen Functionen, indem man das zweite Argument dem ersten oder dem $i$fachen des ersten gleich setzt, folgende Multiplicationsformeln ab:
\[ \varphi(2t) = \frac{2x\sqrt{(1 - x^4)}}{1 + x^4}, \qquad \varphi((1 + i)t) = \frac{(1 + i)x}{\sqrt{(1 - x^4)}}, \]
welche sich auf die Multiplicatoren 2 und $1 + i$ beziehen und in denen wie immer $x = \varphi(t)$ gesetzt ist. Multiplicirt man beide Formeln mit einander, schafft die Nenner weg und setzt der Kürze wegen $1 + i = \eta$, $\varphi(2t) = x_2$, $\varphi(\eta t) = x_\eta$, so erhält man
\[ x_2 x_\eta (1 + x^4) = (2 + 2i)\pdot x^2; \qquad \eta = 1 + i. \tag*{(23.)} \]
Bedeutet jetzt $x$ eine Wurzel der Gleichung $\boldsymbol{W} = 0$, so sind $x_2$ und $x_\eta$ ebenfalls Wurzeln dieser Gleichung; multiplicirt man links und rechts mit dem Producte der außer $x_2$ und $x_\eta$ noch fehlenden $p - 3$ Wurzeln, so erhält man links $1 + x^4$ multiplicirt mit dem Producte aller Wurzeln, also $m(1 + x^4)$, und rechts das $(2 + 2i)$fache eines Products aus theils gleichen, theils ungleichen Wurzeln, jedenfalls also das $(2 + 2i)$fache einer ganzen ganzzahligen Function der Wurzeln. Schreibt man die Zahl $m$, welche $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$ ist, in der \Pg{39:271}Form $1 + (2 + 2i)m'$, und bringt den Theil $(2 + 2i)m'(1 + x^4)$ auf die rechte Seite hinüber, „so erhält man $1 + x^4$ selbst in der Form $(2 + 2i)\boldsymbol{T}$ dargestellt.” Es wird also, wenn man statt $x$ seinen Werth $\varphi\left(\frac{r\boldsymbol{C}}{m}\right)$ oder $\psi(r)$ setzt, „$\psi(r)^4 + 1 =$ dem $(2 + 2i)$fachen einer ganzen ganzzahligen Function der Größen $\psi(k)$, $\psi(gk)$, \EISdots{4}, während $r$ irgend einen der Werthe $k$, $gk$, \EISdots{4} vorstellen kann.” --- Für die nachfolgenden Untersuchungen scheint es zweckmäßig (und es hätte vielleicht schon früher geschehen können), das Zeichen $\equiv$ in einer solchen Bedeutung zu nehmen, daß der Modul statt mit einer ganzen Zahl, auch mit einer ganzen ganzzahligen Function der Wurzeln der Gleichung $\boldsymbol{W} = 0$ multiplicirt sein kann, und $\boldsymbol{L} \equiv \boldsymbol{L}' \;(\mathrm{mod.}\,\vartheta)$ zu schreiben, wenn die Differenz $\boldsymbol{L} - \boldsymbol{L}'$ zweier \emph{ganzen ganzzahligen} Functionen $\boldsymbol{L}$ und $\boldsymbol{L}'$ dieser Wurzeln dem $\vartheta$fachen einer andern ebenfalls \emph{ganzen ganzzahligen} Function derselben gleich wird. Hiernach wird das oben gefundene Resultat so ausgedrückt:
\[ \psi(r)^4 \equiv -1 \;(\mathrm{mod.}\,2 + 2i). \tag*{(24.)} \]
Eine Congruenz dieser Art ist nicht mit einer gewöhnlichen zu verwechseln, indem das Zeichen $\equiv$ dabei nur der Kürze wegen und in Ermangelung einer eigenthümlichen Bezeichnung des Begriffs angewandt wird. Nur in dem einzigen Falle, wenn sich nachweisen läßt, daß $\boldsymbol{L}$ und $\boldsymbol{L}'$ \emph{ganzen} Zahlen gleich sind, ist man nach (§.~6.) berechtigt, eine solche Congruenz wie eine gewöhnliche anzusehen und zu behandeln; was wir denn auch in der Folge thun werden. Übrigens versteht es sich, daß man in Hinsicht auf Addition, Subtraction, Multiplication (aber \emph{nicht} Division) mit dieser Art von Congruenzen eben wie mit gewöhnlichen operiren kann.

Auf diese Betrachtungen, namentlich auf die Congruenz (24.) gestützt, läßt sich die Untersuchung in folgende Puncte zusammenfassen.

1) Aus $\boldsymbol{S} = \boldsymbol{Q} - i\boldsymbol{R}\omega$ folgt, wenn man beim Quadriren das doppelte Product vernachlässigt, $\boldsymbol{S}^2 \equiv \boldsymbol{Q}^2 - i\boldsymbol{R}^2 \;(\mathrm{mod.}\,2)$ und hieraus $\boldsymbol{S}^4 \equiv (\boldsymbol{Q}^2 - i\boldsymbol{R}^2)^2 \;(\mathrm{mod.}\,4)$, d. h. $\boldsymbol{S}^4 \equiv \boldsymbol{Q}^4 - \boldsymbol{R}^4 - 2i\boldsymbol{Q}^2\boldsymbol{R}^2 \;(\mathrm{mod.}\,4)$, also auch $(\mathrm{mod.}\,2 + 2i)$. Nun ist $\boldsymbol{Q}^4 - \boldsymbol{R}^4 \equiv 0 \;(\mathrm{mod.}\,2 + 2i)$; denn $\boldsymbol{Q}^4$ und $\boldsymbol{R}^4$ sind Producte aus lauter Größen von der Form $\psi(r)^4$, deren Anzahl jedesmal $\lambda$ beträgt. Wendet man also (24.) auf jede der in $\boldsymbol{Q}$ und $\boldsymbol{R}$ enthaltenen Wurzeln an, so ergiebt sich, \emph{multiplicando}, $\boldsymbol{Q}^4 \equiv \boldsymbol{R}^4 \equiv (-1)^{\lambda} \;(\mathrm{mod.}\,2 + 2i)$. Die Congruenz für $\boldsymbol{S}^4 \;(\mathrm{mod.}\,2 + 2i)$ wird, da man hiernach aus derselben $\boldsymbol{Q}^4 - \boldsymbol{R}^4$ weglassen kann und ferner auch, \Pg{39:272}da für diesen Modul $+2$ statt $-2i$ geschrieben werden darf, $\boldsymbol{S}^4 \equiv 2\boldsymbol{Q}^2\boldsymbol{R}^2 = 2\boldsymbol{P}^2 \;(\mathrm{mod.}\,2 + 2i)$. Hieraus folgt endlich durch abermaliges Quadriren $\boldsymbol{S}^8 \equiv 4\boldsymbol{P}^4 = 4m \;(\mathrm{mod.}\,4 + 4i)$. Die letztere Congruenz $\boldsymbol{S}^8 \equiv 4m \;(\mathrm{mod.}\,4 + 4i)$ enthält nur ganze Zahlen und gilt daher auch im gewöhnlichen Sinne. Als erstes Resultat ergiebt sich aus derselben, wenn man sie vorläufig nur in Bezug auf den Modul 4 betrachtet, der durch $(1 + \omega)^8$ ersetzt werden kann, „daß $\boldsymbol{S}^8$ durch $(1 + \omega)^8$, oder 4 theilbar ist.” Daß $\boldsymbol{S}^8$ auch durch keine höhere Potenz von $1 + \omega$, als $(1 + \omega)^8$, theilbar sein kann, sieht man aus derselben Congruenz, wenn man sie (was hiernach erlaubt ist) folgendermaßen schreibt: $\frac{1}{4}\boldsymbol{S}^8 \equiv m \;(\mathrm{mod.}\,1 + i)$; denn da $m$ eine ungerade Zahl ist, so ist $\frac{1}{4}\boldsymbol{S}^8$ ebenfalls ungerade und durch keine weitere Potenz von $1 + \omega$ theilbar. Dieselben Betrachtungen lassen sich auf $\boldsymbol{S}'^8$ anwenden.

2) Die vierte Potenz von $\boldsymbol{S}^2\boldsymbol{P}^3$ ist $\boldsymbol{S}^8\boldsymbol{P}^{12} = m^3\boldsymbol{S}^8$, und da $m^3$ ungerade ist, so ist diese Größe, so wie $\boldsymbol{S}^8$, ebenfalls durch $(1 + \omega)^8$ und durch keine höhere Potenz von $1 + \omega$ theilbar; $\boldsymbol{S}^2\boldsymbol{P}^3$ selbst, oder $m(u - 2i\omega)$, ist demnach genau durch $(1 + \omega)^2$ oder $1 + i$ theilbar, und aus ähnlichem Grunde ist $\boldsymbol{S}'^2\boldsymbol{P}^3 = m(u + 2i\omega)$ genau durch $(1 + \omega)^2$ oder $1 + i$ theilbar.

3) Die beiden ganzen Zahlen $u \mp 2i\omega$ sind demnach durch $1 + i$ oder $(1 + \omega)^2$ theilbar und der Quotient der Division ist eine ungerade Zahl. Da der Coëfficient von $\omega$ in diesen beiden Zahlen durch 2, also durch $(1 + i)^2$ theilbar ist, so gilt Obiges auch von $u$, und es ist $u \equiv 1 + i \;(\mathrm{mod.}\,2)$, $u \mp 2i\omega \equiv 1 + i \;(\mathrm{mod.}\,2)$. Aus $u^2 + 4i = mv^2$ ergiebt sich dann, daß $v^2$ durch 2, also $v$ durch $1 + i$ und durch keine höhere Potenz von $1 + i$ theilbar ist. Setzt man $u = (1 + i)u'$, $v = (1 + i)v'$, so wird $u^2 = 2iu'^2$, $v^2 = 2iv'^2$, $u'^2 - mv'^2 = -2$; wo $u'$ und $v'$ ungerade Zahlen sind. Das letztere ergiebt sich auch aus der Gleichung $u'^2 - mv'^2 = -2$ selbst und ohne die früheren Betrachtungen: denn wäre $u'$ gerade, so wäre es auch $v'$, und umgekehrt. Gesetzt also, es wäre $u' = (1 + i)u''$ und $v' = (1 + i)v''$, so erhielte man, nach Division mit $(1 + i)^2 = 2i$, $u''^2 - mv''^2 = i$; da aber das Quadrat jeder ungeraden (gewöhnlichen) Zahl $\equiv 1 \;(\mathrm{mod.}\,2)$ und das jeder durch $1 + i$ theilbaren $\equiv 0 \;(\mathrm{mod.}\,2)$ ist, so könnte die linke Seite der Gleichung nur entweder $\equiv 0$, oder $\equiv 1 - m$, oder $\equiv 1$, oder endlich $\equiv -m \;(\mathrm{mod.}\,2)$ werden, und keiner dieser Fälle giebt ein Resultat, welches $\equiv i \;(\mathrm{mod.}\,2)$ wäre.

4) Setzt man $u \mp 2i\omega = (1 - i)(\alpha \mp \beta\omega)$, so ist $(1 - i)\beta = 2i$, $\beta = i(1 + i)$, also auch $\beta \equiv 1 + i \;(\mathrm{mod.}\,2)$, oder allgemeiner $\beta \equiv i^\mu(1 + i) \;(\mathrm{mod.}\,2)$; $\alpha$ ist ungerade und daher entweder $\equiv \pm 1$, oder $\equiv \pm i \;(\mathrm{mod.}\,2)$; \Pg{39:273}demnach ist $\alpha \mp \beta\omega$ entweder $\equiv i + (1 + i)\omega \;(\mathrm{mod.}\,2)$, wenn $\alpha \equiv i \;(\mathrm{mod.}\,2)$, oder $\alpha \mp \beta\omega \equiv i(i + (1 + i)\omega)$, wenn $\alpha \equiv 1 \;(\mathrm{mod.}\,2)$, d. h. $\alpha \mp \beta\omega \equiv e$, oder $\equiv ie \;(\mathrm{mod.}\,2)$. Hätte man, statt $u \mp 2\omega\Sic{289}$ durch $1 - i$ zu dividiren und den Quotienten $= \alpha \mp \beta\omega$ zu setzen, dieselben Zahlen vielmehr durch $(1 + \omega)^2$ dividirt und $u \mp 2\omega\Sic{290} = (1 + \omega)^2(\gamma \mp \delta\omega)$ gesetzt, so müßte sich $\gamma \mp \delta\omega \equiv 1$ oder $\equiv i \;(\mathrm{mod.}\,2)$ ergeben; denn unter dieser Voraussetzung ist $\alpha \mp \beta\omega = e(\gamma \mp \delta\omega)$, weil $e$ selbst sich, wie schon in der Gleichung (13.) angemerkt ist, $= \frac{(1 + \omega)^2}{1 - i}$ findet. Schreibt man die Gleichung $\alpha \mp \beta\omega = e(\gamma \mp \delta\omega)$ als Congruenz (mod. 2), so liefert sie das Behauptete, da die linke Seite nach dem Obigen nur $\equiv e$ oder $\equiv ie \;(\mathrm{mod.}\,2)$ sein kann. Da $i = \omega^2$ ein vollständiges Quadrat ist, so läßt sich sagen, daß $u \mp 2i\omega$ sich mit Hülfe einer\Sic{291} quadratischen Factors, nämlich entweder $(1 + \omega)^2$, oder $[\omega(1 + \omega)]^2 = (i + \omega)^2$, auf eine Zahl reduciren läßt, die $\equiv 1 \;(\mathrm{mod.}\,2)$ ist; und da $\pm 1$ ebenfalls ein vollständiges Quadrat ist, so können sich $u \mp 2i\omega$ von \emph{primären} Zahlen (vergl. §.~8.) nur durch einen quadratischen Factoren\Sic{292} unterscheiden. \emph{Hierin ist die Bestimmung der am Schlusse von (§.~9.) mit $\varepsilon$ bezeichneten complexen Einheit enthalten:} denn da $m_5$ selbst als primär vorausgesetzt ist und für den Werth von $\varepsilon$ nur unter den vier Einheiten $1$, $\omega$, $e$, $\omega e$ die Wahl bleibt, so muß nothwendig $\varepsilon = 1$ sein; dasselbe gilt von $\varepsilon'$. Es bleibt nun kein Zweifel mehr, daß $u \mp 2i\omega$ die Form
\[
u - 2i\omega = h^2(1 + \omega)^2m_5, \quad u + 2i\omega = h'^2(1 - \omega)^2m_1 \tag*{(20$'$.)}
\]
annehmen müssen; wo $h$, $h'$ zwei einander zugeordnete \emph{ungerade} Zahlen bedeuten.

5) Setzt man diese Werthe und verfährt wie am Schlusse des vorigen Paragraphen, so ergiebt sich, als Ergänzung der dortigen Formeln:
\begin{align*}
\boldsymbol{S}^2\boldsymbol{P}^3 &= h^2(1 + \omega)^2m_1m_5^2, & \boldsymbol{S}'^2\boldsymbol{P}^3 &= h'^2(1 - \omega)^2m_1^2m^5\Sic{293}, \tag*{(21$'$.)}\\
\boldsymbol{S}^8 &= h^8(1 + \omega)^8m_1m_5^5, & \boldsymbol{S}'^8 &= h'^8(1 - \omega)^8m_1^5m_5, \tag*{(22$'$.)}\\
\boldsymbol{S} &= h(1 + \omega)\sqrt[8]{(m_1m_5^5)}, & \boldsymbol{S}' &= h'(1 - \omega)\sqrt[8]{(m_1^5m_5)},
\end{align*}
wobei ins Gedächtniß zurückzurufen ist, daß $m_1$, $m_5$ zwei primäre (14.), einander zugeordnete und den Bedingungen (15.) genügende Primzahlen bedeuten, deren Normalproduct $m_1m_5 = m$ ist, und daß, wenn unter den, allen diesen Bedingungen zugleich genügenden, immer noch unendlich vielen Systemen $m_1$, $m_5$ zwei verschiedene genommen werden, dies nichts anderes, als eine Veränderung des Werths von $h$ und $h'$ in den obigen Formeln zur Folge hahen\Sic{294} \Pg{39:274}kann; wodurch die wesentlichen Irrationalitäten $\sqrt[8]{(m_1 m_5^5)}$, $\sqrt[8]{(m_1^5 m_5)}$ nicht betroffen werden. Sollte man aber $m_1$ und $m_5$ nicht primär angenommen haben, so müßte zu den Formeln in (21'.) rechts im Allgemeinen noch eine der complexen Einheiten $\omega$, $e$ oder $\omega e$ hinzutreten, und nur unter der gemachten Voraussetzung haben die Formeln die obige (größte) Einfachheit; wenigstens besteht die einzige Freiheit, die man sich, ohne diese Einfachheit zu stören, noch erlauben könnte, darin, $m_1$, $m_5$ mit $\pm 1$ oder $\pm i$ zu multipliciren, da sich diese Factoren als Quadrate schreiben und mit $h^2$, $h'^2$ vereinigen ließen. Daß auch diese Unbestimmtheit in der Definition der primären Zahlen bereits aufgehoben ist (was für (21'.) allein nicht unbedingt nothwendig wäre): davon wird sich der Vortheil in der folgenden Nr. zeigen.

\begin{center}
(Der Schluß folgt im nächsten Hefte.)
\end{center}

\par\Needspace{22\baselineskip}%
\Paper{E44}{23}{Über einige allgemeine Eigenschaften der Gleichung, von welcher die Theilung der ganzen Lemniscate abhangt, nebst Anwendungen derselben auf die Zahlentheorie.}{(Von Herrn Dr. G. \emph{Eisenstein} zu Berlin.)}{(Schluß der letzten Abhandlung im vorhergehenden Hefte.)}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~275--287 (\emph{Mathematische Werke}, no.~34)}{Crelle 39 (1850)}{Über einige allgemeine Eigenschaften der Gleichung, von welcher die Theilung der ganzen Lemniscate abhangt, nebst Anwendungen derselben auf die Zahlentheorie.}%
\EIShyph{german}%
\leavevmode \Pg{39:275}6) Es ist jetzt noch der Ausdruck $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$, aus welchem die gegenseitige Abhängigkeit der beiden für $\boldsymbol{S}$ und $\boldsymbol{S}'$ gefundenen Wurzelgrößen erkannt wird, ohne Zweideutigkeit darzustellen. Multiplicirt man $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$ mit den schon untersuchten Größen $\boldsymbol{S}^2\boldsymbol{P}^3$ und $\boldsymbol{S}'^2\boldsymbol{P}^3$, so erhält man $\boldsymbol{S}^3\boldsymbol{S}'\boldsymbol{P}^4$ und $\boldsymbol{S}\boldsymbol{S}'^3\boldsymbol{P}^4$; dividirt man durch $\boldsymbol{P}^4 = m$, so erhält man die beiden neuen Verbindungen $\boldsymbol{S}^3\boldsymbol{S}'$ und $\boldsymbol{S}\boldsymbol{S}'^3$, welche ebenfalls ganze Zahlen darstellen müssen; und zwar sind die letzteren, wie sich aus dem Vorhergehenden und daraus, daß $\boldsymbol{P}^4 = m$ ungerade ist, ergiebt, durch $(1 + \omega)^4$ oder 2 und keine höhere Potenz von $1 + \omega$ theilbar. Diese neuen cyclischen Functionen $\boldsymbol{S}^3\boldsymbol{S}'$ und $\boldsymbol{S}\boldsymbol{S}'^3$, welche sich also aus den bisher allein betrachteten drei einfachsten Verbindungen dieser Art $\boldsymbol{S}^2\boldsymbol{P}^3$, $\boldsymbol{S}'^2\boldsymbol{P}^3$ und $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$ auf \emph{rationale} Weise erzeugen lassen, bieten für die vorliegende Behandlung eine bequemere Form dar, als der ursprünglich in Frage stehende Ausdruck $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$, und sollen statt des letzteren untersucht werden, welcher umgekehrt in jene und die bereits untersuchten, entweder in der Form $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = m \times (\boldsymbol{S}^3\boldsymbol{S}') : (\boldsymbol{S}^2\boldsymbol{P}^3)$, oder in der Form $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = m \times (\boldsymbol{S}\boldsymbol{S}'^3) : (\boldsymbol{S}'^2\boldsymbol{P}^3)$ \emph{rational} ausgedrückt werden kann. Entwickelt man dieselben, indem man von den drei Gleichungen
\[
\boldsymbol{S}\boldsymbol{S}' = \boldsymbol{Q}^2 + i\boldsymbol{R}^2, \quad \boldsymbol{S}^2 = \boldsymbol{Q}^2 - i\boldsymbol{R}^2 - 2i\omega\boldsymbol{Q}\boldsymbol{R}, \quad \boldsymbol{S}'^2 = \boldsymbol{Q}^2 - i\boldsymbol{R}^2 + 2i\omega\boldsymbol{Q}\boldsymbol{R}
\]
die erste sowohl mit der zweiten als mit der dritten multiplicirt und dabei $\boldsymbol{P}$ statt $\boldsymbol{Q}\boldsymbol{R}$ und $\boldsymbol{Q}^4 + \boldsymbol{R}\Sic{295}$ statt $(\boldsymbol{Q}^2 + i\boldsymbol{R}^2)(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)$ schreibt, so ergiebt sich
\[
\tag*{(25.)} \left\{\begin{array}{l} \boldsymbol{S}^3\boldsymbol{S}' \\ \boldsymbol{S}\boldsymbol{S}'^3 \end{array}\right\} = \boldsymbol{Q}^4 + \boldsymbol{R}^4 \mp 2i\omega\boldsymbol{P}(\boldsymbol{Q}^2 + i\boldsymbol{R}^2).
\]
Von diesen Ausdrücken ist nachzuweisen, wie sie durch 2 dividirt werden können, und der Quotient der Division ist einer ferneren Untersuchung zu unterwerfen \Pg{39:276}. Der Coëfficient von $\mp\omega$ in (25.) enthält ersichtlich den Factor $2i$, und zwar mit $\boldsymbol{P}(\boldsymbol{Q}^2 + i\boldsymbol{R}^2)$ multiplicirt, welches eine gewöhnliche ganze Zahl und in der That nichts anderes als die Zahl $mv = \boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$ ist, von der man aus 3) weiß, daß sie, mit $1 + i$ getheilt, einen ungeraden Quotienten ohne Rest giebt, also $\equiv 1 + i \;(\mathrm{mod.}\,2)$ gesetzt werden kann. Was ferner den ersten Bestandtheil $\boldsymbol{Q}^4 + \boldsymbol{R}^4$ betrifft, so ist derselbe ebenfalls eine gewöhnliche ganze Zahl, von welcher sich nicht bloß zeigen läßt, daß sie mit 2 aufgeht, sondern die, was hier sehr wesentlich ist, noch in Bezug auf eine weit höhere Potenz von $1 + i$ als Modul bestimmt werden kann. Setzt man zu dem Ende nach (24.) allgemein $-\psi(r)^4 = 1 + (2 + 2i)\chi(r)$ und wendet diese Formel auf mehrere Werthe $r_1$, $r_2$, \EISdots{4}\, $r_\mu$ von $r$ an, so erhält man, durch Multiplication und mit Vernachlässigung der Glieder, die den Factor $(2 + 2i)^2$ oder 8 enthalten, $(-1)^\mu \EISprod\psi(r)^4 \equiv 1 + (2 + 2i)\EISsum\chi(r) \;(\mathrm{mod.}\,8)$. Sind $r'_1$, $r'_2$, \EISdots{4}\, $r'_{\mu'}$ neue Werthe von $r$, so ist eben so $(-1)^{\mu'}\EISprod\psi(r')^4 \equiv 1 + (2 + 2i)\EISsum\chi(r')$. Die Addition beider Congruenzen giebt $(-1)^\mu \EISprod\psi(r)^4 + (-1)^{\mu'}\EISprod\psi(r')^4 \equiv 2 + (2 + 2i)(\EISsum\chi(r) + \EISsum\chi(r'))$. Andrerseits ist nach demselben Principe, wenn alle $2\mu\Sic{296}$ Werthe von $r$ auf einmal angewendet werden, $(-1)^{\mu + \mu'}\EISprod\psi(r)^4 \pdot \EISprod\psi(r')^4 \equiv 1 + (2 + 2i)(\EISsum\chi(r) + \EISsum\chi(r'))$. Eliminirt man aus dieser und der vorigen Congruenz die Größe $\EISsum\chi(r) + \EISsum\chi(r')$, so erhält man die allgemeine Formel
\[ (-1)^\mu \EISprod\psi(r)^4 + (-1)^{\mu'}\EISprod\psi(r')^4 \equiv 1 + (-1)^{\mu + \mu'}\EISprod\psi(r)^4 \EISprod\psi(r')^4 \;(\mathrm{mod.}\,8) \]
für Producte aus Wurzeln der Gleichung $\boldsymbol{W} = 0$. Auf die Producte $\boldsymbol{Q}$ und $\boldsymbol{R}$ angewandt, ergiebt dieselbe, da die Anzahl sowohl der in $\boldsymbol{Q}$ als in $\boldsymbol{R}$ enthaltenen Wurzeln $\lambda$ beträgt, also für diesen Fall $\mu = \mu' = \lambda$ zu setzen ist und ferner $\EISprod\psi(r)^4 \EISprod\psi(r')^4 = \boldsymbol{Q}^4\boldsymbol{R}^4 = \boldsymbol{P}^4 = m$ wird, das sehr einfache Resultat $\boldsymbol{Q}^4 + \boldsymbol{R}^4 \equiv (-1)^\lambda(m + 1) \;(\mathrm{mod.}\,8)$. Es zeigt sich aus demselben erstens, daß $\boldsymbol{Q}^4 + \boldsymbol{R}^4$ wirklich durch 2 ohne Rest getheilt werden kann, und zweitens, daß der Quotient der Division $\frac{1}{2}(\boldsymbol{Q}^4 + \boldsymbol{R}^4)$ ungerade und $\equiv (-1)^\lambda \pdot \frac{1}{2}(m + 1) \;(\mathrm{mod.}\,4)$ werden muß. Setzt man demnach
\[ \tag*{(26.)} \boldsymbol{S}^3\boldsymbol{S}' = 2(\boldsymbol{A} + \boldsymbol{B}\omega), \quad \boldsymbol{S}\boldsymbol{S}'^3 = 2(\boldsymbol{A} - \boldsymbol{B}\omega), \]
so genügen die ganzen Zahlen $\boldsymbol{A}$ und $\boldsymbol{B}$ den Congruenzen
\[ \tag*{(27.)} \boldsymbol{A} \equiv (-1)^\lambda \pdot \tfrac{1}{2}(m + 1) \;(\mathrm{mod.}\,4.), \quad \boldsymbol{B} \equiv 1 + i \;(\mathrm{mod.}\,2). \]
Der für $\boldsymbol{A}$ gefundenen Congruenz läßt sich eine bequemere Form geben, wenn man beachtet, daß nur die vier nachstehenden Fälle mit den ihnen entsprechenden Folgerungen Statt finden:
\Pg{39:277}%
\[ \left\{\begin{array}{rcccccl} m & \equiv & 1, & 1 + 4i, & 5, & 5 + 4i & (\mathrm{mod.}\,8), \\ \frac{1}{2}(m + 1) & \equiv & 1, & 1 + 2i, & -1, & -1 + 2i & (\mathrm{mod.}\,4), \\ p & \equiv & 1, & 1, & 9, & 9 & (\mathrm{mod.}\,16), \\ \lambda & \equiv & 0, & 0, & 1, & 1 & (\mathrm{mod.}\,2), \\ (-1)^{\lambda} & = & 1, & 1, & -1, & -1. & \end{array}\right. \tag*{(28.)} \]

Aus diesem Schema ergiebt sich, daß im ersten und dritten Falle $(-1)^{\lambda} \pdot \frac{1}{2}(m + 1) \equiv 1 \;(\mathrm{mod.}\,4)$, im zweiten und vierten dasselbe Product $\equiv 1 + 2i \;(\mathrm{mod.}\,4)$ sein wird. Setzt man also $m = a + bi$, so ist
\[ \boldsymbol{A} \equiv 1 \quad \mathrm{oder} \quad \equiv 1 + 2i \;(\mathrm{mod.}\,4), \quad \mathrm{je\ nachdem} \quad b \equiv 0 \quad \mathrm{oder} \quad \equiv 4 \;(\mathrm{mod.}\,8). \tag*{(27'.)} \]
Beschränkt man sich auf $\mathrm{mod.}\,2 + 2i$ statt $\mathrm{mod.}\,4$, so kommt, da $1 + 2i \equiv 1 - 2 \equiv -1 \;(\mathrm{mod.}\,2 + 2i)$ ist,
\[ \boldsymbol{A} \equiv 1 \quad \mathrm{oder} \quad \equiv -1 \;(\mathrm{mod.}\,2 + 2i), \quad \mathrm{vereinigt} \quad \boldsymbol{A} \equiv (-1)^{\frac{1}{4}b} \;(\mathrm{mod.}\,2 + 2i). \tag*{(27''.)} \]
Zu bemerken ist zugleich, daß im 1ten und 4ten Falle des Schemas $m \equiv 1 \;(\mathrm{mod.}\,4 + 4i)$ ist, und $m_1$, $m_5$ zur Kategorie (I.) der primären Zahlen in (14.) gehören und daß im 2ten und 3ten Falle $m \equiv 1 + 4i \;(\mathrm{mod.}\,4 + 4i)$ und $m_1$, $m_5$ zur Kategorie (II.) gehören; denn setzt man für den Augenblick $m_1 = \alpha + \beta\omega$, $m_5 = \alpha - \beta\omega$, so ist jedenfalls $\alpha \equiv \pm 1 \;(\mathrm{mod.}\,2 + 2i)$, folglich $\alpha^2 \equiv 1 \;(\mathrm{mod.}\,4 + 4i)$, $m = \alpha^2 - i\beta^2 \equiv 1 - i\beta^2 \;(\mathrm{mod.}\,4 + 4i)$; je nachdem nun $\beta \equiv 0$ oder $\equiv 2 \;(\mathrm{mod.}\,2 + 2i)$, wird $\beta^2 \equiv 0$ oder $\equiv \pm 4 \;(\mathrm{mod.}\,4 + 4i)$ und $m \equiv 1$ oder $\equiv 1 + 4i \;(\mathrm{mod.}\,4 + 4i)$. Aus der letzteren Bemerkung ergiebt sich eine vierte, hier die wichtigste Darstellung der für $\boldsymbol{A}$ Statt findenden Congruenz:
\[ \boldsymbol{A} \equiv +(-1)^{\lambda} \quad \mathrm{oder} \quad -(-1)^{\lambda} \;(\mathrm{mod.}\,2 + 2i), \tag*{(27'''.)} \]
je nachdem $m_1$ zu (I.) oder (II.) gehört, während $\lambda$ wie immer $\frac{1}{8}(p - 1)$ bedeutet.

Zu Gunsten einer bequemeren Vergleichung mit den früheren Formeln scheint es zweckmäßig, den Factor 2 in (26.) durch $(1 + \omega)^3(1 - \omega)$ resp. $(1 + \omega)(1 - \omega)^3$ zu ersetzen. Wird also
\[ \boldsymbol{S}^3\boldsymbol{S}' = (1 + \omega)^3(1 - \omega)(\boldsymbol{C} + \boldsymbol{D}\omega), \quad \boldsymbol{S}\boldsymbol{S}'^3 = (1 + \omega)(1 - \omega)^3(\boldsymbol{C} - \boldsymbol{D}\omega) \tag*{(29.)} \]
geschrieben, so erhält man leicht $\boldsymbol{C}$ und $\boldsymbol{D}$ auf folgende Weise in $\boldsymbol{A}$ und $\boldsymbol{B}$ ausgedrückt:
\[ \boldsymbol{C} = -\boldsymbol{A} + (1 + i)\boldsymbol{B}, \quad \boldsymbol{D} = (1 - i)\boldsymbol{A} - \boldsymbol{B}. \]
$\boldsymbol{D}$ wird hiernach das $1 + i$fache von der Summe zweier ungeraden Zahlen, also $\boldsymbol{D} \equiv 0 \;(\mathrm{mod.}\,2)$; $\boldsymbol{C}$ wird $\equiv -\boldsymbol{A} + (1 + i)^2 \;(\mathrm{mod.}\,2 + 2i) \equiv -\boldsymbol{A} + 2 \;(\mathrm{mod.}\,2 + 2i)$, weil $\boldsymbol{B} \equiv 1 + i \;(\mathrm{mod.}\,2)$ ist, so daß $\boldsymbol{C} \equiv -1 + 2 \equiv 1$, wenn \Pg{39:278}$\boldsymbol{A} \equiv 1$, und $\boldsymbol{C} \equiv 1 + 2 \equiv -1$, wenn $\boldsymbol{A} \equiv -1$, also immer $\boldsymbol{C} \equiv \boldsymbol{A} \;(\mathrm{mod.}\,2 + 2i)$, demnach:
\begin{gather*}
\boldsymbol{C} \equiv (-1)^{\frac{1}{4}b} \;(\mathrm{mod.}\,2 + 2i), \quad \boldsymbol{D} \equiv 0 \;(\mathrm{mod.}\,2), \quad \mathrm{auch} \tag*{(30.)}\\
\boldsymbol{C} \equiv +(-1)^{\lambda} \;\;\mathrm{oder}\;\; \equiv -(-1)^{\lambda} \;(\mathrm{mod.}\,2 + 2i), \tag*{(30$'$.)}
\end{gather*}
je nachdem $m_1$ und $m_5 \equiv 1$ oder $\equiv -1 + 2\omega \;(\mathrm{mod.}\,2 + 2i)$ sind, d. h., je nachdem der erste Bestandtheil in diesen Zahlen $\equiv 1$ oder $\equiv -1 \;(\mathrm{mod.}\,2 + 2i)$ ist, während dem entsprechend der Coëfficient von $\omega$ durch $2 + 2i$ oder bloß durch 2 und keine höhere Potenz von $1 + i$ theilbar ist.

Aus den Gleichungen (21$'$.) in 5) findet man die \emph{Quadrate} der Größen $\boldsymbol{S}^3\boldsymbol{S}'$ und $\boldsymbol{S}\boldsymbol{S}'^3$, wenn man den Cubus jeder dieser Gleichungen mit der anderen multiplicirt und sodann durch $\boldsymbol{P}^{12} = m^3$ dividirt; nemlich
\[
(\boldsymbol{S}^3\boldsymbol{S}')^2 = \boldsymbol{H}^2 m_1^2 m_5^4, \quad (\boldsymbol{S}\boldsymbol{S}'^3)^2 = \boldsymbol{H}'^2 m_1^4 m_5^2, \tag*{(31.)}
\]
wo der Kürze wegen $h^3h'(1 + \omega)^3(1 - \omega) = \boldsymbol{H}$, $hh'^3(1 + \omega)(1 - \omega)^3 = \boldsymbol{H}'$ gesetzt ist. Da man aber nicht jene Größen selbst findet, so bleibt es zweifelhaft, ob und in welchen Fällen aus diesen Werthen der \emph{Quadrate} für die Größen \emph{selbst}, z. B. $\boldsymbol{S}^3\boldsymbol{S}' = +\boldsymbol{H}m_1m_5^2$ oder $\boldsymbol{S}^3\boldsymbol{S}' = -\boldsymbol{H}m_1m_5^2$ geschlossen werden darf. Dieser Zweifel wird durch die obigen Congruenzen gehoben. Denn setzt man zunächst, was gewiß erlaubt ist, $\boldsymbol{S}^3\boldsymbol{S}' = (-1)^{\mu}\boldsymbol{H}m_1m_5^2$, so stimmt $(-1)^{\mu}h^3h'm_1m_5^2$ mit $\boldsymbol{C} + \boldsymbol{D}\omega$ in (29.) überein. Für jede ungerade Zahl $h$ ist ein Ausdruck wie $h^3h'$ immer $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$; denn setzt man $h = \alpha + \beta\omega$, $h' = \alpha - \beta\omega$, so ist eine der Zahlen $\alpha$, $\beta$ durch $1 + i$ theilbar, die andere ungerade; $h^3h'$ wird $= h^2\pdot hh' = (\alpha^2 + i\beta^2 + 2\alpha\beta\omega)(\alpha^2 - i\beta^2) = \alpha^4 + \beta^4 + 2\alpha\beta(\alpha^2 - i\beta^2)\omega$, und hier ist der Coëfficient von $\omega$ durch $2 + 2i$ theilbar, da entweder $2\alpha$ oder $2\beta$ diesen Factor enthält; ferner ist der erste Bestandtheil $\alpha^4 + \beta^4 \equiv 1 \;(\mathrm{mod.}\,2 + 2i)$, sogar $\equiv 1 \;(\mathrm{mod.}\,4)$, da entweder $\alpha^4 \equiv 1 \;(\mathrm{mod.}\,8)$, $\beta^4 \equiv 0 \;(\mathrm{mod.}\,4)$, oder $\alpha^4 \equiv 0 \;(\mathrm{mod.}\,4)$, $\beta^4 \equiv 1 \;(\mathrm{mod.}\,8)$ ist. Setzt man demnach 1 statt $h^3h'$ und zugleich ebenfalls 1 statt $m_1m_5 = m$ in die Gleichung $\boldsymbol{C} + \boldsymbol{D}\omega = (-1)^{\mu}h^3h'm_1m_5^2$, so erhält man
\[
\boldsymbol{C} + \boldsymbol{D}\omega \equiv (-1)^{\mu}m_5 \;(\mathrm{mod.}\,2 + 2i);
\]
und da nach (30$'$.) $\boldsymbol{C} \equiv +(-1)^{\lambda}$, oder $\boldsymbol{C} \equiv -(-1)^{\lambda} \;(\mathrm{mod.}\,2 + 2i)$ wird, je nachdem in $m_5$ der erste Bestandtheil $\equiv +1$, oder $\equiv -1 \;(\mathrm{mod.}\,2 + 2i)$ ist, so kann dies nicht anders der Fall sein, als wenn $(-1)^{\mu} = (-1)^{\lambda}$, also $\mu = \lambda = \frac{1}{8}(p - 1)$ ist. Zugleich sieht man, daß $\boldsymbol{D}$, welches oben nur in Bezug auf $\mathrm{mod.}\,2$ bestimmt war, sich in Bezug auf $\mathrm{mod.}\,2 + 2i$ nicht anders \Pg{39:279}als der Coëfficient von $\omega$ in $m_5$ verhalten kann. Hiernach ergiebt sich ohne Unbestimmtheit:
\[
\boldsymbol{S}^3\boldsymbol{S}' = (-1)^{\frac{1}{8}(p-1)}\boldsymbol{H}m_1 m_5^2, \quad \boldsymbol{S}\boldsymbol{S}'^3 = (-1)^{\frac{1}{8}(p-1)}\boldsymbol{H}'m_1^2 m_5, \tag*{(32.)}
\]
und endlich hieraus, in Verbindung mit (21$'$.),
\[
\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = (-1)^{\frac{1}{8}(p-1)}hh'(1-i)m, \quad v = (-1)^{\frac{1}{8}(p-1)}hh'(1-i). \tag*{(33.)}
\]

Um die letzteren Gleichungen, welche ein wesentliches Element dieser Untersuchungen ausmachen, richtig zu verstehen, muß man es sich klar machen, daß die von einer gewissen Willkür der Zahlen $h$ und $h'$ herrührende, noch in ihnen vorkommende Unbestimmtheit nur \emph{scheinbar} ist. In der That enthalten die Formeln (21$'$.) nur die Quadrate von $h$ und $h'$ und nicht diese Größen selbst; man könnte daher auch eben so gut $-h$ statt $h$ setzen; es ist aber nicht zu vergessen, daß dann auch gleichzeitig $-h'$ statt $h'$ geschrieben werden müßte, indem die beiden Zahlen conjugirt bleiben sollen, wodurch das Product $hh'$ nicht verändert wird. Das Nämliche zeigt sich, wenn man in denselben Formeln $e^{2\nu}m_1$ statt $m_1$, $e^{-2\nu}m_5$ statt $m_5$ substituirt, da gleichzeitig $h$ in $e^{\nu}h$, $h'$ in $e^{-\nu}h'$ verwandelt werden muß, so daß alle Veränderungen, welche ohne die Beschaffenheit der Formeln (21$'$.) zu stören, mit $h$ und $h'$ vorgenommen werden können, das Product $hh'$ nicht betreffen, und daher $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$, so wie $v$, durch (33.) in der That vollkommen bestimmt sind. Wollte man aber $m_1$ in $-m_1$, also $h$ in $ih$, oder $m_1$ in $im_1$, also $h$ in $\omega h$ übergehen lassen, so bliebe, da $i\pdot i^5$ und $\omega\pdot\omega^5$ nicht den Werth Eins haben, das Product $hh'$ keinesweges ungeändert, und die Gleichung (33.) würde ihre Gültigkeit verlieren, sobald man aufhörte, $m_1$ und $m_5$ als primär vorauszusetzen. Vergl. in (5) die Schlußbemerkung. Die ähnlichen Bemerkungen hinsichtlich (32.) hinzuzufügen kann dem Leser überlassen bleiben.

7) Endlich füge ich noch einige Worte in Betreff aller andern, von $\boldsymbol{S}$ und $\boldsymbol{S}'$ verschiedenen cyclischen Functionen 8ter Ordnung hinzu. Es sei $\boldsymbol{F}(k)$ eine beliebige derartige (von Null verschiedene) Function und $\boldsymbol{F}'(k)$ ihre zugeordnete, welche aus ihr durch Vertauschung von $\omega$ mit $\omega^5$ hervorgeht, so daß $\boldsymbol{F}(gk) = \omega\boldsymbol{F}(k)$, $\boldsymbol{F}'(gk) = \omega^5\boldsymbol{F}\Sic{297}(k)$. Aus der Bemerkung, daß $\boldsymbol{F}\boldsymbol{S}^7$ und $\boldsymbol{S}^8$, so wie $\boldsymbol{F}'\boldsymbol{S}'^7$ und $\boldsymbol{S}'^8$ ganzen Zahlen gleich sein müssen, folgt, daß $\boldsymbol{F}:\boldsymbol{S}$ und $\boldsymbol{F}':\boldsymbol{S}'$ im Verhältniß ganzer Zahlen stehen und daß also $\boldsymbol{F}$ und $\boldsymbol{F}'$ keine andern Irrationalitäten enthalten können, als $\boldsymbol{S}$ resp. $\boldsymbol{S}'$. Es können daher für $\boldsymbol{F}$ und $\boldsymbol{F}'$ die den obigen (22$'$.), (21$'$.) für $\boldsymbol{S}$ und $\boldsymbol{S}'$ analogen Gleichungen
\Pg{39:280}%
\[ \tag*{(34.)} \left\{\begin{array}{llll} \boldsymbol{F}(k) & = f(\omega)\sqrt[8]{(m_1m_5^5)}, & \boldsymbol{F}'(k) & = f(\omega^5)\sqrt[8]{(m_1^5m_5)}, \\ \boldsymbol{F}(k)^8 & = f(\omega)^8\pdot m_1m_5^5, & \boldsymbol{F}'(k)^8 & = f(\omega^5)^8\pdot m_1^5m_5, \\ \boldsymbol{F}(k)^2\boldsymbol{P}^3 & = f(\omega)^2\pdot m_1m_5^2, & \boldsymbol{F}'(k)^2\boldsymbol{P}^3 & = f(\omega^5)^2\pdot m_1^2m_5 \end{array}\right. \]
aufgestellt werden. Wegen der Gründe, aus welchen hier $f(\omega)$ und $f(\omega^5)$ nothwendig \emph{ganze} Zahlen sein müssen, verweise ich auf die ähnlichen Untersuchungen über die cyclischen Functionen 4ter Ordnung in (§.~7.). --- Um auch die Gültigkeit derjenigen Formeln, welche (32.) und (33.) analog sind, für die allgemeinen Functionen $\boldsymbol{F}$ und $\boldsymbol{F}'$ nachzuweisen, verfahre ich, wie folgt. Das zwischen $\boldsymbol{F}$ und $\boldsymbol{S}$ Statt findende rationale Verhältniß kann jedenfalls so dargestellt werden:
\[ f_1(\omega)(1+\omega)^{\mu}\boldsymbol{F} = f_2(\omega)(1+\omega)^{\nu}\boldsymbol{S}; \]
wo $f_1(\omega)$ und $f_2(\omega)$ \emph{ungerade} ganze Zahlen bedeuten. Einer der beiden Exponenten $\mu$ oder $\nu$ könnte noch auf 0 reducirt werden: da aber unentschieden bleibt, welcher von beiden es sein wird, so habe ich, um alle Fälle in einer einzigen Gleichung zusammenzufassen, auf beiden Seiten eine Potenz von $1+\omega$ hinzugefügt. Multiplicirt man die dritte Potenz dieser Gleichung mit der aus ihr durch Vertauschung von $\omega$ mit $\omega^5$ entspringenden und setzt zugleich für $\boldsymbol{S}^3\boldsymbol{S}'$ seinen Werth aus (32.), so ergiebt sich
\begin{gather*} f_1(\omega)^3f_1(\omega^5)(1+\omega)^{3\mu}(1-\omega)^{\mu}\boldsymbol{F}^3\boldsymbol{F}' \\ = f_2(\omega)^3f_2(\omega^5)(1+\omega)^{3\nu}(1-\omega)^{\nu}\pdot(-1)^{\frac{1}{8}(p-1)}h^3h'(1+\omega)^3(1-\omega)m_1m_5^2. \end{gather*}
Die höchste in der Seite rechts aufgehende Potenz von $1+\omega$ ist $(1+\omega)^{4(\nu+1)}$, und da $\boldsymbol{F}^3\boldsymbol{F}'$ einer ganzen Zahl gleich ist, so kann die Gleichung nicht anders bestehen, als wenn $\mu \leqq \nu+1$ ist. Dividirt man zu beiden Seiten durch $(1+\omega)^{3\mu}(1-\omega)^{\mu}$ und setzt der Kürze wegen bloß $\nu$ statt des nicht negativen Exponenten $\nu-\mu+1$, so erhält man
\[ f_1(\omega)^3f_1(\omega^5)\boldsymbol{F}^3\boldsymbol{F}' = f_2(\omega)^3f_2(\omega^5)(1+\omega)^{3\nu}(1-\omega)^{\nu}\pdot(-1)^{\frac{1}{8}(p-1)}h^3h'm_1m_5^2. \]
Da ferner nach einer in der vorigen Nr. gemachten Bemerkung die Verbindungen $f_1(\omega)^3f_1(\omega^5)$, $f_2(\omega)^3f_2(\omega^5)$, $h^3h'$ alle drei $\equiv 1\;(\mathrm{mod.}\,2+2i)$ werden, so muß $\boldsymbol{F}^3\boldsymbol{F}'$ einer solchen ganzen Zahl gleich sein, welche durch $(1+\omega)^{3\nu}(1-\omega)^{\nu}$ und durch $m_1m_5^2$ dividirt einen Quotienten giebt, der $\equiv(-1)^{\frac{1}{8}(p-1)}\;(\mathrm{mod.}\,2+2i)$ ist. Nachdem hierdurch das Vorzeichen der Zahl $\boldsymbol{F}^3\boldsymbol{F}'$, deren Quadrat aus (34.) leicht ermittelt werden kann, vollkommen bestimmt ist, und da sich die ähnlichen Schlüsse auch auf $\boldsymbol{F}\boldsymbol{F}'^3$ anwenden lassen, so erhält man ohne Zweideutigkeit:
\[ \tag*{(35.)} \left\{\begin{array}{ll} \boldsymbol{F}(k)^3\boldsymbol{F}'(k) & = (-1)^{\frac{1}{8}(p-1)}f(\omega)^3f(\omega^5)m_1m_5^2, \\ \boldsymbol{F}(k)\boldsymbol{F}'(k)^3 & = (-1)^{\frac{1}{8}(p-1)}f(\omega)f(\omega^5)^3m_1^2m_5; \end{array}\right. \]
\Pg{39:281}und hieraus endlich, in Verbindung mit (34.):
\[ \boldsymbol{F}(k)\boldsymbol{F}'(k)\pdot\boldsymbol{P} = (-1)^{\frac{1}{8}(p-1)}m\pdot f(\omega)f(\omega^5). \tag*{(36.)} \]

Es scheint unnöthig, noch ins Besondere bei denjenigen Functionen zu verweilen, welche der Bedingung $\boldsymbol{F}(gk) = \omega^\mu\boldsymbol{F}(k)$ für einen von 1 verschiedenen ungeraden Werth von $\mu$ genügen; ich bemerke nur, daß dieselben mit $\boldsymbol{S}^\mu$ in rationalem Verhältnisse stehen; wonach die betreffenden Formeln zu bilden sind. Auch übergehe ich die hierhergehörige Zerfällung von $\boldsymbol{W}$ in 8 Factoren.

\par\Needspace{10\baselineskip}%
\Sub{Anwendungen auf die Theorie der achten Potenzreste.}

\Keep\Sec{§.~11.}{§ 11}

Die Anwendung auf die achten Potenzreste hat jetzt keine Schwierigkeit mehr, nachdem alle dazu nöthigen Elemente in dem Vorhergehenden bereits enthalten sind, und die Analogie durch die vierten Potenzreste gegeben ist. $m$ bedeutet wie immer eine gewöhnliche complexe Primzahl $\equiv 1(\mathrm{mod.}\,4)$; wird dieselbe in das Product der beiden zugeordneten Primfactoren $m_1$, $m_5$ zerlegt, welche $\equiv 1\;(\mathrm{mod.}\,2 + 2\omega)$ angenommen werden, so kann $m_1$ mit jeder gegebenen binomen Primzahl, bis auf einen Factor wie $\omega^\mu$ oder $\omega^\mu e$, übereinstimmen; $p$ ist $= \boldsymbol{N}(m) = \boldsymbol{N}\mathfrak{N}(m_1)$ und $\lambda = \frac{1}{8}(p - 1)$. Zu erinnnern\Sic{298} ist, daß für eine der Bedingung $g^\lambda \equiv \omega\;(\mathrm{mod.}\,m_1)$ genügende primitive Congruenzwurzel $g^{\nu\lambda} \equiv \omega^\nu\;(\mathrm{mod.}\,m_1)$ ist, also $\omega^\nu$ durch $\EISleg{g^\nu}{m_1}$ ersetzt werden kann; wo statt $g^\nu$ auch jede andere dieser Potenz congruente Zahl geschrieben werden darf.

1) Es sei $n$ eine zweite, von $m$ verschiedene gewöhnliche primäre Primzahl; $q$ ihre Norm. $\boldsymbol{F}(k)$ sei eine der Bedingung $\boldsymbol{F}(gk) = \omega\boldsymbol{F}(k)$ genügende ganze ganzzahlige cyclische Verbindung 8ter Ordnung, die nur der einzigen Beschränkung unterworfen wird, daß der ganzzahlige Werth ihrer achten Potenz mit $n$ keinen gemeinschaftlichen Factor haben soll; und durch die Reductionsmethode in (§.~9.) läßt sich immer eine solche Function auffinden. $\boldsymbol{F}'(k)$ sei die aus ihr durch Vertauschung von $\omega$ mit $\omega^5$ hervorgehende Function, welche der Bedingung $\boldsymbol{F}'(gk) = \omega^5\boldsymbol{F}'(k)$ genügt. Nach der letzten Nummer des vorigen Paragraphen hat man die für alle cyclischen Functionen achter Ordnung geltenden Formeln
\begin{align*}
\boldsymbol{F}(k)^8 &= f(\omega)^8 m_1 m_5^5, \tag*{(1.)} \\
\boldsymbol{F}(k)^3\boldsymbol{F}'(k) &= (-1)^\lambda f(\omega)^3 f(\omega^5) m_1 m_5^2. \tag*{(2.)}
\end{align*}

Hier wird ins Specielle $f(\omega)$ eine solche ganze Zahl sein, die mit $n$ keinen \Pg{39:282}gemeinschaftlichen Theiler hat. Ferner ist aus der Grundbedingung für diese Functionen $\boldsymbol{F}(g^\nu k) = \omega^\nu \boldsymbol{F}(k)$ und $\boldsymbol{F}'(g^\nu k) = \omega^{5\nu} \boldsymbol{F}'(k)$ für jeden ganzen Exponenten $\nu$. Wird $n \equiv g^\nu \;(\mathrm{mod.}\,m)$ gesetzt und das Symbol $\EISleg{n}{m_1}$ statt $\omega^\nu$ eingeführt, so ergiebt sich
\[ \tag*{(3.)} \boldsymbol{F}(nk) = \EISleg{n}{m_1}\boldsymbol{F}(k), \qquad \boldsymbol{F}'(nk) = \EISleg{n}{m_1}^5 \boldsymbol{F}'(k). \]
Diese drei Formeln bilden die Basis aller folgenden Entwicklungen.

2) Die Zahl $n$ bietet zwei Fälle dar, je nachdem sie $\equiv 1 \;(\mathrm{mod.}\,4)$, oder $\equiv 3 + 2i \;(\mathrm{mod.}\,4)$ ist. Im ersten Falle, der am leichtesten zu behandeln ist, wird $q \equiv 1 \;(\mathrm{mod.}\,8)$, also $\frac{1}{8}(q - 1) = \varrho$ eine ganze Zahl. Erhebt man (1.) auf beiden Seiten zur Potenz $\varrho + 1$, so erhält man
\[ \tag*{(4.)} \boldsymbol{F}(k)^{q+7} = f(\omega)^{q+7} m_1^{\varrho+1} m_5^{5(\varrho+1)}. \]
Statt der Potenz $\boldsymbol{F}(k)^q$ kann man nach (§.~4.) einen Ausdruck von der Form $\boldsymbol{F}(k\Sic{299}) + n\boldsymbol{T}(k)$ setzen; multiplicirt man denselben mit $\boldsymbol{F}(k)^7$, schreibt bloß $\boldsymbol{T}(k)$ statt $\boldsymbol{F}(k)^7\boldsymbol{T}(k)$ und ersetzt zugleich $\boldsymbol{F}(nk)$ nach (3.) durch $\EISleg{n}{m_1}\boldsymbol{F}(k)$, so erhält man
\[ \tag*{(5.)} \EISleg{n}{m_1}\boldsymbol{F}(k)^8 + n\boldsymbol{T}(k) = f(\omega)^{q+7}(m_1 m_5^5)^{\varrho} \pdot m_1 m_5^5. \]
Diese Gleichung enthält, wenn man statt $\boldsymbol{F}(k)^8$ seinen Werth aus (1.) setzt, außer dem Gliede $n\boldsymbol{T}(k)$ nur ganze Zahlen; es muß daher in ihr $\boldsymbol{T}(k)$ einer rationalen, also nach (§.~6.) einer ganzen Zahl gleich sein. Die Gleichung geht demnach in eine Congruenz $(\mathrm{mod.}\,n)$ über und giebt, wenn noch der beiden Seiten gemeinschaftliche Factor $f(\omega)^8 m_1 m_5^5$, welcher zu $n$ relative Primzahl ist, weggelassen wird:
\[ \tag*{(6.)} \EISleg{n}{m_1} \equiv f(\omega)^{q-1}(m_1 m_5^5)^{\varrho} \;(\mathrm{mod.}\,n). \]
Setzt man $n = n_1 n_5$, so gilt diese Congruenz auch in Bezug auf $\mathrm{mod.}\,n_1$; man hat dann ferner $f(\omega)^{q-1} \equiv 1 \;(\mathrm{mod.}\,n_1)$, und gemäß der Definition der symbolischen Zeichen:
\[ m_1^{\varrho} \equiv \EISleg{m_1}{n_1} \;(\mathrm{mod.}\,n_1), \quad m_5^{5\varrho} \equiv \EISleg{m_5}{n_1}^5 \equiv \EISleg{m_1}{n_5} \;(\mathrm{mod.}\,n_1). \]
Nach Einsetzung dieser Werthe bleiben in (6.) links und rechts nur Potenzen von $\omega$ stehen und die Congruenz verwandelt sich in folgende Gleichung:
\[ \tag*{(7.)} \EISleg{n}{m_1} = \EISleg{m_1 m_5^5}{n_1} = \EISleg{m_1}{n_1}\EISleg{m_1}{n_5} = \EISleg{m_1}{n}. \]

\leavevmode \Pg{39:283}3) Wenn $n \equiv 3 + 2i\;(\mathrm{mod.}\,4)$, so werden $\frac{1}{8}(q - 5)$ und $\frac{1}{8}(q + 3)$ ganze Zahlen. Erhebt man (1.) zur Potenz $\frac{1}{8}(q + 3)$, indem man $\frac{1}{8}(q - 5) = \varrho$ setzt, so erhält man
\[ \boldsymbol{F}(k)^{q+3} = f(\omega)^{q+3}(m_1m_5^5)^{\varrho+1}. \tag*{(8.)} \]
In der allgemeineren Bedeutung des Zeichens $\equiv$ (§.~10.) wird
\[ \boldsymbol{F}(k)^q \equiv \boldsymbol{F}'(nk)\;(\mathrm{mod.}\,n) \equiv \EISleg{n}{m_1}^5 \boldsymbol{F}'(k), \]
folglich
\[ \boldsymbol{F}(k)^3 \boldsymbol{F}'(k)\pdot\EISleg{n}{m_1}^5 \equiv f(\omega)^{q+3}(m_1m_5^5)^{\varrho+1}\;(\mathrm{mod.}\,n). \tag*{(9.)} \]

Zur weitern Behandlung dieser Congruenz muß die Formel (2.) hinzugezogen werden, wobei dann eine längere Reihe von vorbereitenden Untersuchungen als im vorigen Falle nöthig ist. Setzt man statt $\boldsymbol{F}(k)^3\boldsymbol{F}'(k)$ seinen Werth aus (2.) und läßt die gemeinschaftlichen Factoren, welche zu $n$ relative Primzahl sind, weg, so ergiebt sich
\[ f(\omega^5)(-1)^{\lambda}\EISleg{n}{m_1}^5 \equiv f(\omega)^q m_1^{\varrho}m_5^{5\varrho+3}. \tag*{(10.)} \]
Da ferner $f(\omega)^q \equiv f(\omega^q)\;(\mathrm{mod.}\,n) = f(\omega^5)$, $m_5 \equiv m_1^q\;(\mathrm{mod.}\,n)$ und $(-1)^{\lambda} = (-1)^{5\lambda} = \EISleg{-1}{m_1}^5$ ist, so erhält man
\[ \EISleg{-n}{m_1}^5 \equiv m_1^{\varrho}m_1^{q(5\varrho+3)}\;(\mathrm{mod.}\,n). \tag*{(11.)} \]
Setzt man statt $\varrho$ seinen Werth $\frac{1}{8}(q - 5)$ zurück, so geht der Exponent von $m_1$ rechts im Ganzen in $\frac{5}{8}(q^2 - 1)$ über, so daß
\[ \EISleg{-n}{m_1}^5 \equiv m_1^{\frac{5}{8}(q^2-1)}\;(\mathrm{mod.}\,n) \text{ ist.} \tag*{(12.)} \]
Da nun $n$ als monome Primzahl in der Theorie der aus achten Wurzeln der Einheit zusammengesetzten Zahlen angesehen werden kann und dann $q^2$ die Norm ihres Normalproducts $n^2$ wird, so hat man $m_1^{\frac{1}{8}(q^2-1)} \equiv \EISleg{m_1}{n}\;(\mathrm{mod.}\,n)$, und (12.) kann nicht anders bestehen, als wenn
\[ \EISleg{-n}{m_1} = \EISleg{m_1}{n} = (-1)^{\lambda}\EISleg{n}{m_1} \text{ ist.} \tag*{(13.)} \]

4) Die beiden Formeln (7.) und (13.) lassen sich in die einzige folgende zusammenziehen:
\[ \EISleg{n}{m_1} = (-1)^{\frac{1}{8}(q^2-1)\cdot\frac{1}{8}(p-1)}\EISleg{m_1}{n}, \tag*{(14.)} \]
\Pg{39:284}wobei nur zu bedenken, daß $\frac{1}{8}(q^2-1)$ gerade oder ungerade, je nachdem $q \equiv 1$ oder $\equiv 5 \;(\mathrm{mod.}\,8)$ ist. Diese Formel, durch welche $\EISleg{n}{h}$ auf $\EISleg{h}{n}$ zurückgeführt wird, wenn $n$ eine beliebige \emph{gewöhnliche} complexe Primzahl, $h$ eine \emph{binome} Primzahl ist, kann ergänzt werden, wenn man beweiset, daß auch für eine monome primäre Primzahl $h$ beide Symbole durch eine analoge Formel auf einander bezogen werden können. Für $n = n_1 n_5$ folgt Dies aus dem schon Bewiesenen, nämlich durch Multiplication der beiden Formeln
\[ \EISleg{h}{n_1} = (-1)^{\frac{1}{8}(\boldsymbol{N}(h)^2-1)\pdot\frac{1}{8}(q-1)}\EISleg{n_1}{h} \quad \mathrm{und} \quad \EISleg{h}{n_5} = (-1)^{\frac{1}{8}(\boldsymbol{N}(h)^2-1)\pdot\frac{1}{8}(q-1)}\EISleg{n_5}{h}, \]
welche aus (14.) hervorgehen, wenn $h$ statt $n$ und $n_1$ oder $n_5$ statt $m_1$ gesetzt werden. Sind aber $h$ und $n$ beide $\equiv 3 + 2i \;(\mathrm{mod.}\,4)$, so ergiebt sich leicht aus der Definition selbst, daß in diesem Falle $\EISleg{h}{n}$ nichts anderes als die dritte Potenz des analogen Symbols bei den biquadratischen Resten bedeutet, und die Behauptung geht unmittelbar aus dem biquadratischen Reciprocitätsgesetz hervor. Nachdem man durch diese Ergänzung ein Reciprocitätsgesetz zwischen zwei Zahlen erhalten hat, deren eine eine beliebige gewöhnliche Primzahl, die andere eine beliebige Primzahl aus achten Wurzeln der Einheit sein kann, so läßt sicht\Sic{300} leicht durch Multiplication mehrerer solcher Formeln, und durch die bekannte Reduction der in den Umkehrungs-Factoren vorkommenden Exponenten, das folgende allgemeinere Resultat für zusammengesetzte Zahlen ableiten:

„Sind $\boldsymbol{A} + \boldsymbol{B}\omega$ und $\boldsymbol{C} + \boldsymbol{D}\omega$ irgend zwei ganze Zahlen aus achten Wurzeln der Einheit, ohne gemeinschaftlichen Factor, welche $\equiv 1 \;(\mathrm{mod.}\,2+2\omega)$, und setzt man $\boldsymbol{N}(\boldsymbol{A}^2 - i\boldsymbol{B}^2) = \boldsymbol{K}$, $\boldsymbol{N}(\boldsymbol{C}^2 - i\boldsymbol{D}^2) = \boldsymbol{L}$, so wird, wenn wenigstens in einer der beiden Zahlen (oder auch in beiden) der Coëfficient von $\omega$ verschwindet, also entweder $\boldsymbol{B}$ oder $\boldsymbol{D} = 0$ ist:
\[ \EISleg{\boldsymbol{A}+\boldsymbol{B}\omega}{\boldsymbol{C}+\boldsymbol{D}\omega} = (-1)^{\frac{1}{8}(\boldsymbol{K}-1)\pdot\frac{1}{8}(\boldsymbol{L}-1)}\pdot\EISleg{\boldsymbol{C}+\boldsymbol{D}\omega}{\boldsymbol{A}+\boldsymbol{B}\omega}.\text{”} \]

5) Aus diesem Reciprocitätssatze, in welchem die beiden mit einander verglichenen primären Zahlen nur der einzigen Beschränkung unterliegen, daß eine derselben monom (von der Form $a + bi$) sein muß, läßt sich das allgemeinste Reciprocitätsgesetz für irgend zwei primäre Zahlen $\boldsymbol{A} + \boldsymbol{B}\omega$ und $\boldsymbol{C} + \boldsymbol{D}\omega$ ableiten, indem man aus der identischen Gleichung
\[ \boldsymbol{C}(\boldsymbol{A} + \boldsymbol{B}\omega) - \boldsymbol{B}\omega(\boldsymbol{C} + \boldsymbol{D}\omega) = \boldsymbol{A}\boldsymbol{C} - \boldsymbol{B}\boldsymbol{D}i = \boldsymbol{E} \tag*{(15.)} \]
\Pg{39:285}so viele Congruenzen hervorgehen läßt, als sie Zahlen enthält, deren jede nach und nach als Modul benutzt wird, und dann aus jeder dieser Congruenzen eine Gleichung zwischen den symbolischen Zeichen, welche den betreffenden Modul zum Nenner haben, folgert. Daß dieses so eingeleitete Verfahren sicher zum Ziele, nämlich durch Elimination der überflüssigen Symbole zu einer einfachen Relation zwischen $\EISleg{\boldsymbol{A}+\boldsymbol{B}\omega}{\boldsymbol{C}+\boldsymbol{D}\omega}$ und $\EISleg{\boldsymbol{C}+\boldsymbol{D}\omega}{\boldsymbol{A}+\boldsymbol{B}\omega}$ allein führen muß, geht daraus hervor, daß in (15.) außer den beiden vorgelegten binomen Zahlen nur \emph{monome} Zahlen vorkommen und daß daher alle übrigen Symbole, außer den beiden eben geschriebenen, nach Entfernung gewisser complexer Einheiten, Potenzen von $1+\omega$ oder etwa vorkommender gemeinschaftlicher Factoren, nach dem obigen Reciprocitätssatze behandelt werden können. In der That: versteht man, um abzukürzen, allgemeiner unter $\EISleg{\alpha}{\beta}$ den Werth dieses Zeichens, nachdem etwa vorkommende Potenzen von $1+\omega$ oder gemeinschaftliche Factoren aus Zähler und Nenner entfernt worden sind, und durch $(\alpha, \beta)$ denjenigen Umkehrungs-Factor, welcher hinzugefügt werden muß, um $\EISleg{\alpha}{\beta}$ in $\EISleg{\beta}{\alpha}$ verwandeln zu können, so daß also $(\alpha, \beta) = \EISleg{\alpha}{\beta} : \EISleg{\beta}{\alpha}$ ist, so läßt sich, im Allgemeinen gesprochen, für jede Gleichung von der Form $\alpha = \beta + \gamma$ das Product $(\alpha, \beta)(\beta, \gamma)(\gamma, \alpha)$ als eine bekannte Größe ansehen; denn die Gleichung giebt die drei Congruenzen $\alpha \equiv \beta \;(\mathrm{mod.}\,\gamma)$, $\alpha \equiv \gamma \;(\mathrm{mod.}\,\beta)$ und $\beta \equiv -\gamma \;(\mathrm{mod.}\,\alpha)$, durch welche resp. $\EISleg{\alpha}{\gamma}$ auf $\EISleg{\beta}{\gamma}$, $\EISleg{\alpha}{\beta}$ auf $\EISleg{\gamma}{\beta}$ und $\EISleg{\beta}{\alpha}$ auf $\EISleg{\gamma}{\alpha}$, also, \emph{multiplicando}, $\EISleg{\alpha}{\beta}\EISleg{\beta}{\gamma}\EISleg{\gamma}{\alpha}$ auf $\EISleg{\beta}{\alpha}\EISleg{\gamma}{\beta}\EISleg{\alpha}{\gamma}$ zurückgeführt, folglich das obige Product bestimmt wird. In jeder Gleichung von der Form $\alpha = \beta\delta + \gamma\varepsilon$ ist demnach das Product
\[ (\alpha, \beta\delta)(\beta\delta, \gamma\varepsilon)(\gamma\varepsilon, \alpha) \quad \mathrm{oder} \quad (\alpha, \beta)(\alpha, \delta)(\beta, \gamma)(\beta, \varepsilon)(\delta, \gamma)(\delta, \varepsilon)(\gamma, \alpha)(\varepsilon, \alpha) \]
ebenfalls als eine bekannte Größe anzusehen. Die Gleichung (15.) hat die letztere Form $\alpha = \beta\delta + \gamma\varepsilon$, und nur $\delta = \boldsymbol{A} + \boldsymbol{B}\omega$, $\varepsilon = \boldsymbol{C} + \boldsymbol{D}\omega$ sind binom; die übrigen drei Zahlen sind monom. In dem Producte der vorhin geschriebenen sechs\Sic{301} Umkehrungs-Factoren enthält daher nur $(\delta, \varepsilon)$ zwei binome Elemente, in den übrigen fünf\Sic{302} ist stets wenigstens das eine Element monom; die letzteren Umkehrungs-Factoren können also nach dem obigen Reciprocitätssatze ermittelt, und der sechste\Sic{303} $(\boldsymbol{A} + \boldsymbol{B}\omega,\ \boldsymbol{C} + \boldsymbol{D}\omega)$, um dessen Werth es sich \Pg{39:286}hier handelt, in jenen ausgedrückt werden. Man sieht, daß die eben kurz ihrem Wesen nach geschilderte Untersuchung keine principiellen Schwierigkeiten hat, und daß es nur noch auf die Herzählung der dabei sich ergebenden verschiedenen Fälle und deren Betrachtung im Einzelnen ankommt, um das allgemeinste Reciprocitätsgesetz in aller Vollständigkeit und in seiner definitiven Form aufstellen zu können. Dies letztere und die Angabe einiger andern zu demselben Ziele führenden Methoden wird den Gegenstand einer, wie ich hoffe, bald erscheinenden, den achten Potenzresten insbesondere gewidmeten Abhandlung ausmachen.

6) Wenn man sich erlaubt, von der gewöhnlichen Form, in welcher die Reciprocitätsgesetze ausgesprochen zu werden pflegen, abzuweichen, so lassen sich alle Fälle kurz in folgendem Satze zusammenfassen, dessen Beweis aus den eben angedeuteten Principien ohne Schwierigkeit hervorgeht: „Sind $\mathfrak{A}$, $\mathfrak{B}$ irgend zwei binome oder monome ungerade Zahlen ohne gemeinschaftlichen Theiler, so wird, wenn man $\mathfrak{A} \equiv \mathfrak{a}$, $\mathfrak{B} \equiv \mathfrak{b}$ $(\mathrm{mod.}\,(1+\omega)^{\mu})$ setzt, wo $\mu$ einen oberhalb einer gewissen Grenze beliebig anzunehmenden und von den Zahlen unabhängigen Exponenten bedeutet\footnote{Um ganz sicher zu gehen, kann man 64 oder eine noch höhere Potenz von 2 für $\mathrm{mod.}\,(1+\omega)^{\mu}$ nehmen. Es ist hierbei sehr vortheilhaft, daß man ein vollständiges Restensystem für einen solchen mod. durch die Producte der Potenzen einer sehr geringen Menge von Zahlen darstellen kann.}, und $\mathfrak{a}$, $\mathfrak{b}$ ebenfalls relative Primzahlen sind,
\[
\EISleg{\mathfrak{A}}{\mathfrak{B}} : \EISleg{\mathfrak{B}}{\mathfrak{A}} = \EISleg{\mathfrak{a}}{\mathfrak{b}} : \EISleg{\mathfrak{b}}{\mathfrak{a}}, \tag*{(\textit{A}.)}
\]
und in entsprechender Form erhält man durch dieselben Principien, die Ergänzungssätze, betreffend den Character der Zahlen $\omega$, $e$, $1+\omega$:
\[
\EISleg{\omega}{\mathfrak{B}} = \EISleg{\omega}{\mathfrak{b}}, \quad \EISleg{e}{\mathfrak{B}} = \EISleg{e}{\mathfrak{b}}, \quad \EISleg{1+\omega}{\mathfrak{B}} = \EISleg{1+\omega}{\mathfrak{b}}, \tag*{(\textit{B}.)}
\]
deren beide ersten schon in (\emph{A}.) als specielle Fälle enthalten sind.

Es dürfte nicht unpassend sein, diese neue Form, die Fundamentaltheoreme darzustellen, auch für die noch nicht untersuchten höheren Potenzreste allgemein anzunehmen, da man durch dieselbe bei einer Untersuchung rein theoretischer Art die Unterscheidung einer großen Reihe von Fällen vermeidet, welche mit den Worten des großen Mathematikers zu reden \emph{plus laboris quam artis} erfordert. So wird man z. B., wenn $\lambda$ eine reelle ungerade Primzahl oder Potenz einer solchen, $\zeta$ eine primitive $\lambda$te Wurzel der Einheit, und die vorkommenden Zahlen ganze Functionen von $\zeta$ bedeuten, während die Symbole sich auf die Theorie der $\lambda$ten Potenzreste beziehen, für die \Pg{39:287}letztere Theorie das allgemeinste Reciprocitätsgesetz ebenfalls in der Form (\emph{A}.) aussprechen können, wo die zu vergleichenden Zahlen $\mathfrak{A}$, $\mathfrak{B}$, welche weder gemeinschaftlichen Theiler, noch den Theiler $1 - \zeta$ enthalten, auf möglichst einfache $\mathfrak{a}$, $\mathfrak{b}$ mittels der Congruenzen $\mathfrak{A} \equiv \mathfrak{a}$, $\mathfrak{B} \equiv \mathfrak{b}\;(\mathrm{mod.}\,(1 - \zeta)^{\mu})$ zurückgeführt werden, in welchen der Exponent $\mu$ nur von $\lambda$ abhangt; die Ergänzungssätze für die Zahl $1 - \zeta$ und für complexe Einheiten werden eine den Relationen (\emph{B}.) ähnliche Form annehmen. Indem man während der ganzen Untersuchung mit einer solchen gemeinschaftlichen, alle Fälle umfassenden Form operirt, erleichtert man dieselbe, und kann am Schlusse und \emph{a posteriori} immer noch mit dem Endresultate, wenn man will, eine zergliedernde Discussion vornehmen, welche, da die einfachsten Werthe von $\mathfrak{a}$ und $\mathfrak{b}$ nur eine endliche Anzahl von Combinationen darbieten, die man noch dazu durch die Producte der Potenzen einer noch geringeren Menge von Zahlen ausdrücken kann, keiner andern Schwierigkeit als der wachsenden Länge der Rechnung unterliegt. Aber selbst für fernere Anwendungen der Reciprocitätsgesetze auf andere Theorieen, zu deren Gunsten eine solche definitive Discussion unternommen werden könnte, bietet die obige zusammenfassende Form Vortheile im Weiterschließen dar, die man bei der gewöhnlichen Darstellungsweise nur mühsam und gewissermaaßen nur auf dem Rückwege zu jener erhalten kann; denn ließen sich auch auf die gewöhnliche Weise die verschiedenen hervortretenden Fälle in eine einzige Formel zusammenziehen, so möchte die letztere doch nicht diejenige Einfachheit haben, daß man nicht bei jeder einzelnen Anwendung zu einer abermaligen Zerlegung genöthigt wäre. So führt man schon bei der Anwendung des quadratischen\footnote{dieses bildet übrigens hier einen Ausnahmefall, da der Unterschied zwischen pos. und neg. Zahlen nicht durch Congruenzen dargestellt werden kann.} Reciprocitätsgesetzes die beiden zu vergleichenden Zahlen stillschweigend auf ihre kleinsten Reste $(\mathrm{mod.}\,4)$ zurück, und wenn man $\EISleg{2}{p}$ bestimmen soll, so setzt man für $p$ seinen Rest $(\mathrm{mod.}\,8)$. Diese neue Form, welche zugleich die Betrachtungen vereinfacht, ohne die Anwendungen zu erschweren, dürfte selbst für den \emph{Beweis} der höheren Fundamentaltheoreme gute Winke an die Hand geben; besonders wenn man ihn auf eine Verallgemeinerung des von \emph{Gauß} im letzten Theile seiner „Theoria res. biq. No.~71” gegebenen Lemma's zu stützen sucht. Eine weitere Ausführung dieser Gedanken bildet den Gegenstand einer bald hier folgenden Abhandlung.

\par\Needspace{24\baselineskip}%
\Paper{E45}{27}{Über ein einfaches Mittel zur Auffindung der höheren Reciprocitätsgesetze und der mit ihnen zu verbindenden Ergänzungssätze.}{(Von Herrn Dr. \emph{G. Eisenstein}, Docent an der Universität zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~351--364 (\emph{Mathematische Werke}, no.~36)}{Crelle 39 (1850)}{Über ein einfaches Mittel zur Auffindung der höheren Reciprocitätsgesetze und der mit ihnen zu verbindenden Ergänzungssätze.}%
\EIShyph{german}%
\par\Needspace{5\baselineskip}%
\Pg{39:351}%
\Keep\Sec{§.~1.}{§ 1}

Obwohl bei den höheren Reciprocitätssätzen das wahre wissenschaftliche Interesse ohne Zweifel in den \emph{Beweisen} liegt, so möchte es doch nicht überflüssig sein, hier zu zeigen, wie die \emph{Sätze selbst} durch eine eigenthümliche Art von Induction ohne alle ermüdende Rechnung leicht herausgebracht werden können; auf dem eingeschlagenen Wege wird man außerdem unwillkürlich zur Anknüpfung mehrerer anderer interessanter Betrachtungen veranlaßt.

Um nicht den allgemeinsten, jedoch einen Fall von großer Allgemeinheit zu behandeln, aus dem die unbeschränkte Anwendbarkeit des Verfahrens erhellen wird, sei $\lambda$ eine positive ungerade Primzahl, $\zeta$ eine primitive $\lambda$te Wurzel der Einheit. Die lateinischen Buchstaben sollen im Allgemeinen ganze complexe Zahlen aus solchen Wurzeln der Einheit bezeichnen, also ganze ganzzahlige Functionen von $\zeta$; und zwar wird noch vorausgesetzt, daß dieselben den Factor $1 - \zeta = \eta$ \emph{nicht} enthalten; endlich sollen die Symbole $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}$ u. s. w.\footnote{Über die Definition dieser Symbole sehe man weiter unten.} sich auf die Theorie der $\lambda$ten Potenzreste beziehen. Alles kommt darauf an, das Verhältniß $\EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}}$ zu ermitteln, welches ich durch $(\boldsymbol{A}, \boldsymbol{B})$ bezeichne. Da beide Symbole gewisse Potenzen von $\zeta$ vorstellen, so ist auch ihr Verhältniß eine Potenz von $\zeta$, und man kann daher $(\boldsymbol{A}, \boldsymbol{B}) = \EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}} = \zeta^{\varphi(\boldsymbol{A}, \boldsymbol{B})}$ setzen, wo man den Exponenten $\varphi(\boldsymbol{A}, \boldsymbol{B})$ zwar \emph{nicht} gradezu als Function von $\boldsymbol{A}$ und $\boldsymbol{B}$, aber doch als Function der in beiden complexen Zahlen vorkommenden ganzzahligen Elemente ansehen kann; es versteht sich, daß $\boldsymbol{A}$ und $\boldsymbol{B}$ ohne gemeinschaftlichen Theiler angenommen werden.

Der eigentliche Nerv der hier anzustellenden Betrachtungen besteht in der Zurückführung des Verhältnisses $\EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}} = (\boldsymbol{A}, \boldsymbol{B})$ auf das analoge \Pg{39:352}Verhältniß $\EISleg{\boldsymbol{A}'}{\boldsymbol{B}'}:\EISleg{\boldsymbol{B}'}{\boldsymbol{A}'} = (\boldsymbol{A}', \boldsymbol{B}')$ für zwei möglichst einfache complexe Zahlen $\boldsymbol{A}'$, $\boldsymbol{B}'$, von der Art, daß $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{A}', \boldsymbol{B}')$ wird. Diese Relation wird Statt finden, wenn man $\boldsymbol{A}'$, $\boldsymbol{B}'$ so bestimmen kann, daß $\varphi(\boldsymbol{A}, \boldsymbol{B}) \equiv \varphi(\boldsymbol{A}', \boldsymbol{B}') \;(\mathrm{mod.}\,\lambda)$ wird. Wie complicirt die Function $\varphi(\boldsymbol{A}, \boldsymbol{B})$, der Exponent des Umkehrungsfactors, auch sein mag, so ist es doch naturgemäß, sie als eine ganze Function der in $\boldsymbol{A}$ und $\boldsymbol{B}$ vorkommenden Elemente (Factoren der Potenzen von $\zeta$) mit rationalen Zahlen-Coëfficienten anzunehmen\footnote{Für das gewöhnliche quadratische Reciprocitätsgesetz, durch welches das Verhältniß $\EISleg{p}{q}:\EISleg{q}{p}$ bestimmt wird, ist diese Function $\frac{1}{4}(p - 1)(q - 1)$.}. Wenn nun die numerischen Coëfficienten in $\varphi(\boldsymbol{A}, \boldsymbol{B})$ entweder ganze Zahlen sind, oder doch nicht den Nenner $\lambda$ enthalten, so reicht es hin, $\boldsymbol{A} \equiv \boldsymbol{A}'$, $\boldsymbol{B} \equiv \boldsymbol{B}' \;(\mathrm{mod.}\,\lambda)$ zu setzen, um daraus $\varphi(\boldsymbol{A}, \boldsymbol{B}) \equiv \varphi(\boldsymbol{A}', \boldsymbol{B}') \;(\mathrm{mod.}\,\lambda)$ schließen zu können; wenn aber jene numerischen Coëfficienten, wie es doch sein könnte, den Nenner $\lambda$ enthalten, und es bedeutet $\lambda^{\mu}$ die höchste in ihrem Generalnenner aufgehende Potenz von $\lambda$, so wird es nothwendig sein, die Congruenzen $\boldsymbol{A} \equiv \boldsymbol{A}'$, $\boldsymbol{B} \equiv \boldsymbol{B}'$ in Bezug auf $\mathrm{mod.}\,\lambda^{\mu+1}$, oder auf eine noch höhere Potenz von $\lambda$ gelten zu lassen, um aus denselben $\varphi(\boldsymbol{A}, \boldsymbol{B}) \equiv \varphi(\boldsymbol{A}', \boldsymbol{B}') \;(\mathrm{mod.}\,\lambda)$ zu folgern. Da jede Potenz von $\lambda$, wenn sie als Modul auftritt, auch durch eine $\lambda - 1$mal so hohe Potenz von $\eta = 1 - \zeta$ ersetzt werden kann, so wird $\varphi(\boldsymbol{A}, \boldsymbol{B}) \equiv \varphi(\boldsymbol{A}', \boldsymbol{B}') \;(\mathrm{mod.}\,\lambda)$, also $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{A}', \boldsymbol{B}')$ sein, wenn in den Congruenzen $\boldsymbol{A} \equiv \boldsymbol{A}' \;(\mathrm{mod.}\,\eta^{\sigma})$, $\boldsymbol{B} \equiv \boldsymbol{B}' \;(\mathrm{mod.}\,\eta^{\sigma})$ der Exponent $\sigma$ eine gewisse Grenze überschreitet. Eine obere Grenze für diesen Exponenten von $\eta$ existirt nicht, weil die Folgerung \emph{a fortiori} richtig sein wird, wenn man den Exponenten vergrößert.

Um die untere Grenze für den Exponenten $\sigma$ möglichst zu reduciren, was jetzt geschehen soll, dient die leicht zu beweisende Bemerkung, daß für jede complexe Zahl $\boldsymbol{A}$ in Bezug auf $\mathrm{mod.}\,\eta^{\lambda+1}$ immer eine Congruenz von folgender Form angenommen werden kann:
\[ \boldsymbol{A} \equiv \boldsymbol{P} = g^{\alpha}(1 - k_1\eta)^{\alpha_1}(1 - k_2\eta^2)^{\alpha_2} \EISdots{3}\, (1 - k_{\lambda}\eta^{\lambda})^{\alpha_{\lambda}} \;(\mathrm{mod.}\,\eta^{\lambda+1}), \]
wo $g$ eine reelle primitive Congruenzwurzel $\mathrm{mod.}\,\lambda$, $\alpha$ eine Zahl aus der Reihe 0, 1, 2, 3, \EISdots{3}\, $\lambda - 2$, und $\alpha_1$, $\alpha_2$, \EISdots{3}\, $\alpha_{\lambda}$ Zahlen aus der Reihe 0, 1, 2, \EISdots{3}\, $\lambda - 1$ sind, während $k_1$, $k_2$, \EISdots{3}\, $k_{\lambda}$ beliebige, nicht durch $\eta$ \Pg{39:353}theilbare ganze complexe Zahlen bedeuten; daß ferner, wenn man
\[ \boldsymbol{A} \equiv g^{\alpha}(1 - k_1\eta)^{\alpha_1'}(1 - k_2\eta^2)^{\alpha_2'} \EISdots{3} (1 - k_\lambda\eta^\lambda)^{\alpha_\lambda'}\;(\mathrm{mod.}\,\eta^\sigma) \]
setzt, wo $\sigma$ eine beliebige Zahl $> \lambda + 1$ ist, die Exponenten $\alpha_1'$, $\alpha_2'$, \EISdots{3} $\alpha_\lambda'$ sich resp. von $\alpha_1$, $\alpha_2$, \EISdots{3} $\alpha_\lambda$ nur um Vielfache von $\lambda$ unterscheiden, so daß dieselbe Zahl $\boldsymbol{A}$, welche $\equiv \boldsymbol{P}\;(\mathrm{mod.}\,\eta^{\lambda+1})$ ist, in Bezug auf eine beliebige hohe Potenz von $\eta$ als Modul $\equiv \boldsymbol{L}^\lambda\boldsymbol{P}$ gesetzt werden kann. Ist $\boldsymbol{Q}$ ein ähnliches Product, wie $\boldsymbol{P}$, von der Art, daß $\boldsymbol{B} \equiv \boldsymbol{Q}\;(\mathrm{mod.}\,\eta^{\lambda+1})$, so wird in derselben Weise $\boldsymbol{B} \equiv \boldsymbol{M}^\lambda\boldsymbol{Q}\;(\mathrm{mod.}\,\eta^\sigma)$. Sind ferner $a$ und $b$ irgend zwei complexe Zahlen, welche den Congruenzen $\boldsymbol{A} \equiv a\;(\mathrm{mod.}\,\eta^{\lambda+1})$, $\boldsymbol{B} \equiv b\;(\mathrm{mod.}\,\eta^{\lambda+1})$ Genüge leisten, so wird auch $a \equiv \boldsymbol{P}\;(\mathrm{mod.}\,\eta^{\lambda+1})$, $b \equiv \boldsymbol{Q}\;(\mathrm{mod.}\,\eta^{\lambda+1})$ und hieraus wieder $a \equiv l^\lambda\boldsymbol{P}$, $b \equiv m^\lambda\boldsymbol{Q}\;(\mathrm{mod.}\,\eta^\sigma)$ sein. Nimmt man hier $\sigma$ hinreichend groß an, damit die obige Folgerung, nach welcher $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{A}', \boldsymbol{B}')$ aus $\boldsymbol{A} \equiv \boldsymbol{A}'$, $\boldsymbol{B} \equiv \boldsymbol{B}'\;(\mathrm{mod.}\,\eta^\sigma)$ gezogen werden kann, zuläßlich sei, so hat man aus $\boldsymbol{A} \equiv \boldsymbol{L}^\lambda\boldsymbol{P}$ und $\boldsymbol{B} \equiv \boldsymbol{M}^\lambda\boldsymbol{Q}\;(\mathrm{mod.}\,\eta^\sigma)$ die Gleichung $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{L}^\lambda\boldsymbol{P}, \boldsymbol{M}^\lambda\boldsymbol{Q})$, und eben so aus $a \equiv l^\lambda\boldsymbol{P}$, $b \equiv m^\lambda\boldsymbol{Q}\;(\mathrm{mod.}\,\eta^\sigma)$ die Gleichung $(a, b) = (l^\lambda\boldsymbol{P}, m^\lambda\boldsymbol{Q})$; da nun nach der Natur der Symbole für die $\lambda$ten Potenzreste die $\lambda$ten Potenzen, so oft sie als Factoren vorkommen, also hier $\boldsymbol{L}^\lambda$, $\boldsymbol{M}^\lambda$, $l^\lambda$ und $m^\lambda$, weggelassen werden können, so wird endlich $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{P}, \boldsymbol{Q}) = (a, b)$, wenn $\boldsymbol{A} \equiv a \equiv \boldsymbol{P}\;(\mathrm{mod.}\,\eta^{\lambda+1})$ und $\boldsymbol{B} \equiv b \equiv \boldsymbol{Q}\;(\mathrm{mod.}\,\eta^{\lambda+1})$. Hieraus folgt, daß es vollkommen hinreicht, oben $\lambda$ selbst als untere Grenze für $\sigma$ anzunehmen, und daß man allgemein folgenden Satz hat:

I. „\emph{Das Verhältniß} $\EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}}$ \emph{ändert sich nicht, wenn man} $\boldsymbol{A}$ \emph{und} $\boldsymbol{B}$ \emph{durch ihre Reste (mod.\ }$\eta^{\lambda+1}$\emph{) oder (mod.\ }$\lambda\eta^2$\emph{) ersetzt;}” wobei man nur darauf zu achten hat, daß diese Reste ebenfalls relative Primzahlen zu einander werden.

Da, wie dies bereits bemerkt und bei der Ableitung des eben aufgestellten Satzes benutzt worden ist, jede ganze complexe Zahl einem Producte von der Form $\boldsymbol{P}\;(\mathrm{mod.}\,\eta^{\lambda+1})$ congruent gesetzt werden kann, so wird nach eben jenem Satze die Vergleichung irgend zweier complexen Zahlen auf die Vergleichung der Factoren des Productes $\boldsymbol{P}$ unter einander und mit ähnlichen, etwa für andere Werthe der Größen $k$, zurückgeführt. Um das Product $\boldsymbol{P}$ noch etwas zu vereinfachen, schreibe man $g^\lambda$, welches ebenfalls eine primitive Wurzel ist, statt $g$, dann kann man den ersten Factor von $\boldsymbol{P}$ als eine $\lambda$te Potenz in den Symbolen ganz weglassen. Die allgemeine Bestimmung von $(\boldsymbol{A}, \boldsymbol{B})$ ist dann allein auf die Untersuchung aller Größen von der Form $(1 - k_\mu\eta^\mu,\ 1 - k_\nu'\eta^\nu)$ für die Werthe 1, 2, 3, \EISdots{3} $\lambda$ von $\mu$ und $\nu$ zurückgeführt \Pg{39:354}. Von diesen Größen ist zu bemerken, daß sie sich nicht ändern, wenn $k_\mu$ um ein Vielfaches von $\eta^{\lambda+1-\mu}$, oder $k'_\nu$ um ein Vielfaches von $\eta^{\lambda+1-\nu}$ geändert werden, wie dies ebenfalls aus obigem Satze hervorgeht, indem hierdurch die Zahlen $1 - k_\mu\eta^\mu$ und $1 - k'_\nu\eta^\nu$ nur eine Änderung um Vielfache von $\eta^{\lambda+1}$ erleiden. Die Willkürlichkeit von $k_\mu$ und $k'_\nu$ wird man dazu benutzen, um, wie dies bei der Bedeutung des Zeichens $(1 - k_\mu\eta^\mu, 1 - k'_\nu\eta^\nu)$ nöthig ist, gemeinschaftliche Theiler der beiden in demselben vorkommenden Zahlen zu vermeiden. Zur Vereinfachung der Resultate nehme ich $k_\mu \equiv 1 \;(\mathrm{mod.}\,\eta^{\lambda+1-\mu})$, $k'_\nu \equiv 1 \;(\mathrm{mod.}\,\eta^{\lambda+1-\nu})$ an; dann wird $1 - k_\mu\eta^\mu \equiv 1 - \eta^\mu \;(\mathrm{mod.}\,\eta^{\lambda+1})$, $1 - k'_\nu\eta^\nu \equiv 1 - \eta^\nu \;(\mathrm{mod.}\,\eta^{\lambda+1})$ und $(1 - k_\mu\eta^\mu, 1 - k'_\nu\eta^\nu)$ wird eine bloß von $\mu$ und $\nu$ abhängige Größe $= \varepsilon_{\mu,\nu}$, welche geradezu $= (1 - \eta^\mu, 1 - \eta^\nu) = \varepsilon_{\mu,\nu}$ gesetzt werden kann, wenn $1 - \eta^\mu$ zu $1 - \eta^\nu$ relative Primzahl ist. Dies letztere findet übrigens Statt, wie leicht zu zeigen, wenn $\mu$ zu $\nu$ relative Primzahl ist. Setzt man nun, den eben gemachten Annahmen entsprechend,
\begin{gather*}
\boldsymbol{A} \equiv \mathfrak{a}^\lambda(1 - \eta)^{\alpha_1}(1 - \eta^2)^{\alpha_2}(1 - \eta^3)^{\alpha_3} \EISdots{3}\, (1 - \eta^\lambda)^{\alpha_\lambda} \;(\mathrm{mod.}\,\eta^{\lambda+1}), \tag*{(1.)}\\
\boldsymbol{B} \equiv \mathfrak{b}^\lambda(1 - \eta)^{\beta_1}(1 - \eta^2)^{\beta_2}(1 - \eta^3)^{\beta_3} \EISdots{3}\, (1 - \eta^\lambda)^{\beta_\lambda} \;(\mathrm{mod.}\,\eta^{\lambda+1}), \tag*{(2.)}
\end{gather*}
wo beiläufig die reellen ganzen Zahlen $\mathfrak{a}$, $\mathfrak{b}$ der Summe der Elemente in $\boldsymbol{A}$ respective $\boldsymbol{B}$ congruent werden $(\mathrm{mod.}\,\lambda)$ und die Exponenten von $1 - \eta$, $1 - \eta^2$, u. s. w. der Reihe $0, 1, 2, \EISdots{3}\, \lambda - 1$ entnommen sind, so wird allgemein
\[
\EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}} = (\boldsymbol{A}, \boldsymbol{B}) = \EISprod\varepsilon_{\mu,\nu}^{\alpha_\mu\beta_\nu} = \varepsilon_{1,1}^{\alpha_1\beta_1} \pdot \varepsilon_{1,2}^{\alpha_1\beta_2} \pdot \varepsilon_{2,1}^{\alpha_2\beta_1} \EISdots{3}\, \varepsilon_{\lambda,\lambda}^{\alpha_\lambda\beta_\lambda}. \tag*{(3.)}
\]

Durch ganz analoge Betrachtungen findet man den Ergänzungssatz:

II. „\emph{Daß} $\EISleg{\eta}{\boldsymbol{A}}$ \emph{unverändert bleibt, wenn} $\boldsymbol{A}$ \emph{um Vielfache von} $\eta^{\lambda+1}$ \emph{geändert wird,}” und daß unter Voraussetzung der Congruenz (1.) die Formel
\[
\EISleg{\eta}{\boldsymbol{A}} = \left(\frac{\eta}{1 - \eta}\right)^{\alpha_1}\left(\frac{\eta}{1 - \eta^2}\right)^{\alpha_2} \EISdots{3}\, \left(\frac{\eta}{1 - \eta^\lambda}\right)^{\alpha_\lambda} \tag*{(4.)}
\]
gilt. Diese letzteren Behauptungen können auch leicht als Folgerungen aus dem ersten Satze vollkommen streng abgeleitet werden, indem man, wie ich wegen Mangel an Raum nur kurz andeuten kann, aus einer Gleichung von der Form $\boldsymbol{A} - a = \eta^{\lambda+1}\pdot c$, oder von der Form $(\boldsymbol{A} + a\eta^{\lambda+1}) - a = \eta^{\lambda+1}\pdot(c + a)$, wenn $c$ durch $\eta$ theilbar sein sollte, drei Congruenzen und aus diesen wiederum Gleichungen zwischen Symbolen hervorgehen läßt, durch welche $\EISleg{\eta}{\boldsymbol{A}}$ in $\EISleg{\eta}{a}$ ausgedrückt werden kann.

\par\Needspace{5\baselineskip}%
\Pg{39:355}%
\Keep\Sec{§.~2.}{§ 2}

Die Größen $\varepsilon$ haben merkwürdige und leicht abzuleitende Eigenschaften, durch welche ihre Berechnung ungemein vereinfacht wird. Es ist zunächst allgemein
\[
\varepsilon_{\mu,\nu} = \varepsilon_{\mu,\mu+\nu}\pdot\varepsilon_{\mu+\nu,\nu}\pdot\EISleg{\eta}{1-\eta^{\mu+\nu}}^{\nu}. \tag*{(5.)}
\]
Denn setzt man $1-\eta^{\mu} = h_{\mu}$, $1-\eta^{\nu} = h_{\nu}$, $1-\eta^{\mu+\nu} = h_{\mu+\nu}$, so ergiebt sich die identische Gleichung $h_{\mu+\nu} - h_{\nu} = \eta^{\nu}h_{\mu}$. Die aus ihr hervorgehenden Congruenzen $h_{\mu+\nu} \equiv h_{\nu} \;(\mathrm{mod.}\,h_{\mu})$, $h_{\mu+\nu} \equiv \eta^{\nu}h_{\mu} \;(\mathrm{mod.}\,h_{\nu})$ und $(-1)^{\lambda}h_{\nu} \equiv \eta^{\nu}h_{\mu}$ $(\mathrm{mod.}\,h_{\mu+\nu})$ liefern die Gleichungen zwischen Symbolen resp. $\EISleg{h_{\mu+\nu}}{h_{\mu}} = \EISleg{h_{\nu}}{h_{\mu}}$, $\EISleg{h_{\mu+\nu}}{h_{\nu}} = \EISleg{\eta^{\nu}}{h_{\nu}}\EISleg{h_{\mu}}{h_{\nu}} = \EISleg{h_{\mu}}{h_{\nu}}$, $\EISleg{h_{\nu}}{h_{\mu+\nu}} = \EISleg{\eta}{h_{\mu+\nu}}^{\nu}\EISleg{h_{\mu}}{h_{\mu+\nu}}$, durch deren geeignete Verbindung sich unmittelbar die Formel (5.) ergiebt, wenn man erwägt, daß $\varepsilon_{\mu,\nu} = (h_{\mu}, h_{\nu}) = \EISleg{h_{\mu}}{h_{\nu}} : \EISleg{h_{\nu}}{h_{\mu}}$, u. s. w. ist. Gegen diesen Beweis ist nichts einzuwenden, so lange $\mu$ zu $\nu$, also auch zu\Sic{304} $1-\eta^{\mu}$ zu $1-\eta^{\nu}$ relative Primzahl ist\footnote{Der gemeinschaftliche Factor $1-\eta$ zählt nicht mit, weil er der Einheit $\zeta$ gleich ist, da aus $\eta = 1-\zeta$, $\zeta = 1-\eta$ folgt.}; im entgegengesetzten Falle sind, um der vollkommenen Strenge zu genügen, $h_{\mu}$, $h_{\nu}$ und $h_{\mu+\nu}$ durch andere Zahlen zu ersetzen, welche ihnen $\equiv \;(\mathrm{mod.}\,\eta^{\lambda+1})$ sind. Setzt man $h_{\mu} = 1-\eta^{\mu}-l\eta^{\lambda+1}$, $h_{\nu} = 1-\eta^{\nu}$, so wird wieder $h_{\mu+\nu} - h_{\nu} = \eta^{\nu}h_{\mu}$, wenn $h_{\mu+\nu} = 1-\eta^{\mu+\nu}-l\eta^{\nu}\pdot\eta^{\lambda+1}$ angenommen wird, und man erreicht es hier sicher, daß $h_{\mu}$ mit $h_{\nu}$ keinen gemeinschaftlichen Theiler hat, wenn man $l\eta^{\lambda+1}$ als Potenz von $\eta$ annimmt, deren Exponent $> \lambda$ und durch $\nu$ \emph{theilbar} ist; denn es wird dann $1-l\eta^{\lambda+1}$ durch $1-\eta^{\nu}$ theilbar und also $1-l\eta^{\lambda+1}-\eta^{\mu} = h_{\mu}$ zu $1-\eta^{\nu}$ relative Primzahl. Die ferneren Schlüsse erleiden nur leichte Modificationen, bei denen auch Satz II. zu Hülfe zu nehmen ist. Uebrigens ist stets $\varepsilon_{\mu,\nu} = 1$, wenn $\mu$ mit $\nu$ einen gemeinschaftlichen Theiler hat; auch wenn $\mu = \nu$ ist.

Eine zweite Eigenschaft besteht darin, daß immer
\[
\varepsilon_{\mu,\nu} = 1 \;\;\mathrm{ist}, \tag*{(6.)}
\]
wenn einer der beiden Indices $\mu$ oder $\nu$ die Primzahl $\lambda$ an Größe übertrifft. Denn setzt man $h_{\mu} = 1-\eta^{\mu}-l\eta^{\lambda+1}$, $h_{\nu} = 1-\eta^{\nu}-l'\eta^{\lambda+1}$, so wird $\varepsilon_{\mu,\nu} = (h_{\mu}, h_{\nu})$. Ist nun $\mu > \lambda$, so wird $h_{\mu} \equiv 1 \;(\mathrm{mod.}\,\eta^{\lambda+1})$, also nach Satz I., $\varepsilon_{\mu,\nu} = (1, h_{\nu}) = 1$, und ist $\nu > \lambda$, so wird $h_{\nu} \equiv 1 \;(\mathrm{mod.}\,\eta^{\lambda+1})$, also nach Satz I., $\varepsilon_{\mu,\nu} = (h_{\mu}, 1) = 1$.

Die Formel (5.) vereinfacht sich, wenn man die Symbole von der Form $\EISleg{\eta}{1-\eta^{\mu}}$ einer genauern Betrachtung unterwirft. Ein solches Symbol \Pg{39:356}wird stets $=1$; mit Ausnahme des einzigen speciellen Falles $\mu=\lambda$. Denn für $\mu>\lambda$ hat man, wenn wieder $1-\eta^{\mu}=h_{\mu}$ gesetzt wird, $h_{\mu}\equiv 1\;(\mathrm{mod.}\,\eta^{\lambda+1})$, also nach Satz II. $\EISleg{\eta}{h_{\mu}}=\EISleg{\eta}{1}=1$. Ferner ist im Allgemeinen $\eta^{\mu}\equiv 1\;(\mathrm{mod.}\,h_{\mu})$, also $\EISleg{\eta^{\mu}}{h_{\mu}}=\EISleg{\eta}{h_{\mu}}^{\mu}=1$; woraus leicht folgt, daß auch $\EISleg{\eta}{h_{\mu}}=1$, außer wenn $\mu\equiv 0\;(\mathrm{mod.}\,\lambda)$. Setzt man das noch unbekannte Symbol $\EISleg{\eta}{1-\eta^{\lambda}}=\delta$, so wird aus (5.) $\varepsilon_{\mu,\nu}=\varepsilon_{\mu,\mu+\nu}\pdot\varepsilon_{\mu+\nu,\nu}$, wenn $\mu+\nu\lessgtr\lambda$, und $\varepsilon_{\mu,\nu}=\varepsilon_{\mu,\mu+\nu}\pdot\varepsilon_{\mu+\nu,\nu}\pdot\delta^{\nu}$, wenn $\mu+\nu=\lambda$ ist. Setzt man ferner allgemein $\varepsilon_{\mu,\nu}=\delta^{\varkappa_{\mu,\nu}}$, so ergeben sich folgende Formeln zur Bildung der Exponenten $\varkappa$:
\[ \tag*{(7.)} \left\{\begin{array}{l} 1^{\circ}.\;\; \varkappa_{\mu,\nu}\equiv\varkappa_{\mu,\mu+\nu}+\varkappa_{\mu+\nu,\nu}\;(\mathrm{mod.}\,\lambda),\quad \mathrm{wenn}\;\; \mu+\nu<\lambda, \\ 2^{\circ}.\;\; \varkappa_{\mu,\nu}\equiv 0,\quad \mathrm{wenn}\;\; \mu+\nu>\lambda, \\ 3^{\circ}.\;\; \varkappa_{\mu,\nu}\equiv \nu,\quad \mathrm{wenn}\;\; \mu+\nu=\lambda. \end{array}\right. \]
Nach diesen Formeln können die Werthe der Zahlen $\varkappa_{\mu,\nu}$ sehr leicht und zwar auf doppelte Weise berechnet werden, indem man entweder jedes zu berechnende \emph{individuelle} $\varkappa$ nach 1$^{\circ}$. durch neue $\varkappa$ mit wachsenden Indices so lange ersetzt, bis man zu lauter solchen gelangt, welche durch 2$^{\circ}$. resp. 3$^{\circ}$. bestimmt sind; oder auch indem man, was für \emph{tabellarische} Zusammenstellung vorzuziehen ist, auf dem umgekehrten Wege, von denjenigen Combinationen $\mu$, $\nu$ anfangend, für welche $\mu+\nu$ am größten ist, zu solchen zurückgeht, denen nach und nach immer kleinere Werthe der Summe $\mu+\nu$ entsprechen. In Betreff ausführlicher Untersuchung dieser merkwürdigen Zahlen muß ich wegen Mangel an Raum auf eine der Akademie neuerdings vorgelegte Mittheilung verweisen; auch muß ich mich jedes Beispiels enthalten.

Die noch nöthige Bestimmung des Symbols $\delta=\EISleg{\eta}{1-\eta^{\lambda}}$ ergiebt sich durch Betrachtung einer speciellen Combination $\mu$, $\nu$, für welche $\varepsilon_{\mu,\nu}$ \emph{a priori} und unabhängig von den hier angestellten Untersuchungen ermittelt und auch das zugehörige $\varkappa_{\mu,\nu}$ leicht angegeben werden kann, in ähnlicher Weise, wie man in der Theorie der Functionen die willkürlichen Constanten zu bestimmen pflegt. Am Besten eignet sich hierzu die Combination $\mu=1$, $\nu=\lambda-1$; denn da für diese $\mu+\nu=\lambda$ ist, so wird nach 3$^{\circ}$. in (7.) $\varkappa_{1,\lambda-1}\equiv\lambda-1\equiv-1$ $(\mathrm{mod.}\,\lambda)$, also $\varepsilon_{1,\lambda-1}=\delta^{-1}$, $\delta=\varepsilon_{1,\lambda-1}^{-1}$; ferner wird $\varepsilon_{1,\lambda-1}=(1-\eta,\ 1-\eta^{\lambda-1})$ $=(\zeta,\ 1-\eta^{\lambda-1})=\EISleg{\zeta}{1-\eta^{\lambda-1}}:\EISleg{1-\eta^{\lambda-1}}{\zeta}=\EISleg{\zeta}{1-\eta^{\lambda-1}}$. Bezeichnet man allgemein das Product der $\lambda-1$ Werthe der complexen Zahl $\boldsymbol{A}$ durch $\mathfrak{N}(\boldsymbol{A})$ \Pg{39:357}$= 1 + \lambda\varLambda(\boldsymbol{A})$, so wird $\EISleg{\zeta}{\boldsymbol{A}} = \zeta^{\varLambda(\boldsymbol{A})}$, also speciell $\varepsilon_{1,\lambda-1} = \zeta^{\varLambda(1-\eta^{\lambda-1})}$. Um den Exponenten dieser Potenz von $\zeta$ zu finden, hat man nur $\mathfrak{N}(1-\eta^{\lambda-1}) = (1-(1-\zeta)^{\lambda-1})(1-(1-\zeta^2)^{\lambda-1}) \EISdots{3} (1-(1-\zeta^{\lambda-1})^{\lambda-1})$ in Bezug auf $\mathrm{mod.}\,\lambda^2$ zu bestimmen. Da in diesem Producte $\EISprod_{\mu=1}^{\mu=\lambda-1}\{1-(1-\zeta^{\mu})^{\lambda-1}\}$ das zweite Glied $(1-\zeta^{\mu})^{\lambda-1}$ jedes Factors durch $\lambda$ theilbar ist, so wird das Product $\equiv 1 - \EISsum_{\mu=1}^{\mu=\lambda-1}(1-\zeta^{\mu})^{\lambda-1}$ $(\mathrm{mod.}\,\lambda^2)$. Entwickelt man $(1-\zeta^{\mu})^{\lambda-1}$ nach dem binomischen Satze und überträgt die Summation nach $\mu$ auf die einzelnen Glieder dieser Entwicklung, so erhält man $\mathfrak{N}(1-\eta^{\lambda-1}) \equiv 1-(\lambda-1)+(\lambda-1)\EISsum\zeta^{\mu} - \frac{1}{2}(\lambda-1)(\lambda-2)\EISsum\zeta^{2\mu} + \EISdots{3} - \EISsum\zeta^{(\lambda-1)\mu}$ $(\mathrm{mod.}\,\lambda^2)$. Die sämmtlichen hier vorkommenden Summen nehmen den Werth $-1$ an, daher wird $\mathfrak{N}(1-\eta^{\lambda-1}) \equiv 1-\lambda+\{1-(\lambda-1)+\frac{1}{2}(\lambda-1)(\lambda-2) - \EISdots{3} + 1\}$ $(\mathrm{mod.}\,\lambda^2) = 1-\lambda+(1-1)^{\lambda-1} = 1-\lambda$, mithin endlich $\varLambda(1-\eta^{\lambda-1}) \equiv -1$ $(\mathrm{mod.}\,\lambda)$, $\varepsilon_{1,\lambda-1} = \zeta^{-1}$, und $\delta = \varepsilon^{-1}_{1,\lambda-1} = \zeta$. Vereinigen wir dieses Resultat mit der frühern Bemerkung über die Symbole $\EISleg{\eta}{1-\eta^{\mu}}$ in der Formel
\[ \EISleg{\eta}{1-\eta^{\mu}} = 1 \;\mathrm{oder}\; = \zeta, \tag*{(8.)} \]
je nachdem $\mu \lessgtr \lambda$ oder $\mu = \lambda$.

\Sec{§.~3.}{§ 3}

Nach Einsetzung des sehr einfachen Werthes $\delta = \zeta$ und mit Benutzung der Zahlen $\varkappa$ wird $\varepsilon_{\mu,\nu} = \zeta^{\varkappa_{\mu,\nu}}$; daher läßt sich die Formel (3.) folgendermaßen darstellen:
\[ \varphi(\boldsymbol{A}, \boldsymbol{B}) = \EISsum\varkappa_{\mu,\nu}\alpha_{\mu}\beta_{\nu} = \varkappa_{1,1}\alpha_1\beta_1 + \varkappa_{1,2}\alpha_1\beta_2 + \varkappa_{2,1}\alpha_2\beta_1 + \EISdots{3}, \tag*{(9.)} \]
und die Formel (4.) wird wegen (8.) ganz einfach
\[ \EISleg{\eta}{\boldsymbol{A}} = \zeta^{\alpha_{\lambda}}. \tag*{(10.)} \]

Wegen der verschwindenden $\varkappa$ nach (7.) 2°. fallen aus der Summe rechts in (9.) alle diejenigen Glieder weg, für welche $\mu+\nu > \lambda$ ist; namentlich fehlen alle Glieder, welche $\alpha_{\lambda}$ oder $\beta_{\lambda}$ enthalten. Man kann deshalb die Congruenzen (1.) und (2.), welche zu Bestimmung der $\alpha$ und $\beta$ dienen, durch folgende aus ihnen hervorgehenden einfacheren
\[ \left\{\begin{array}{l} \boldsymbol{A} \equiv \mathfrak{a}^{\lambda}(1-\eta)^{\alpha_1}(1-\eta^2)^{\alpha_2}(1-\eta^3)^{\alpha_3} \EISdots{3} (1-\eta^{\lambda-1})^{\alpha_{\lambda-1}} \\ \boldsymbol{B} \equiv \mathfrak{b}^{\lambda}(1-\eta)^{\beta_1}(1-\eta^2)^{\beta_2}(1-\eta^3)^{\beta_3} \EISdots{3} (1-\eta^{\lambda-1})^{\beta_{\lambda-1}} \end{array}\right. (\mathrm{mod.}\,\eta^{\lambda}) \tag*{(11.)} \]
ersetzen, und die Kenntniß von $\alpha_{\lambda}$ ist nur zur Aufstellung des Werthes von \Pg{39:358}$\EISleg{\eta}{\boldsymbol{A}}$ nach (10.) erforderlich. Eine noch größere Vereinfachung dieser Congruenzen ist gestattet, wenn man $\boldsymbol{A}$ und $\boldsymbol{B}$ einer Beschränkung unterwirft, die sich immer durch Multiplication mit einer Potenz von $\zeta$ erreichen läßt, derjenigen nämlich, daß die Exponenten von $1 - \eta = \zeta$, d. h. $\alpha_1$ und $\beta_1$ verschwinden (durch $\lambda$ theilbar sind). Unter dieser Voraussetzung fallen auch noch die Glieder mit $\alpha_{\lambda-1}$ und $\beta_{\lambda-1}$ aus (9.) weg; und da diese beiden Exponenten sich als überflüssig erweisen, so genügt es, die Congruenzen bloß in Bezug auf $\mathrm{mod.}\,\eta^{\lambda-1}$, oder, was auf Dasselbe hinauskommt, auf $\mathrm{mod.}\,\lambda$ aufzufassen, und da noch außerdem $\mathfrak{a}^{\lambda} \equiv \mathfrak{a}$, $\mathfrak{b}^{\lambda} \equiv \mathfrak{b}$ $\;(\mathrm{mod.}\,\lambda)$ ist, bloß
\[ \tag*{(12.)} \left\{\begin{array}{l} \boldsymbol{A} = \mathfrak{a}\Sic{305}(1 - \eta^2)^{\alpha_2}(1 - \eta^3)^{\alpha_3} \EISdots{3} (1 - \eta^{\lambda-2})^{\alpha_{\lambda-2}} \\ \boldsymbol{B} \equiv \mathfrak{b}(1 - \eta^2)^{\beta_2}(1 - \eta^3)^{\beta_3} \EISdots{3} (1 - \eta^{\lambda-2})^{\beta_{\lambda-2}} \end{array}\right. \;(\mathrm{mod.}\,\lambda) \]
zu schreiben. In diesem Falle sind $\boldsymbol{A}$ und $\boldsymbol{B}$ reellen Zahlen congruent $\;(\mathrm{mod.}\,\eta^2)$ und sollen als \emph{primär} bezeichnet werden.

Ich will jetzt zeigen, wie die Exponenten $\alpha$, $\beta$, welche in (9.) vorkommen, auch durch eine eigenthümliche Art logarithmischer Entwicklungen gefunden, und dadurch jene Congruenzen ganz vermieden werden können; doch beschränke ich mich, um unnöthige Complicationen zu vermeiden, auf primäre Werthe der Zahlen $\boldsymbol{A}$, $\boldsymbol{B}$. Da in der irreductibeln Gleichung, welcher $\eta$ genügt, nämlich $\frac{1 - \zeta^{\lambda}}{1 - \zeta} = \frac{1 - (1 - \eta)^{\lambda}}{\eta} = \lambda - \frac{1}{2}\lambda(\lambda - 1)\eta + \EISdots{3} - \lambda\eta^{\lambda-2} + \eta^{\lambda-1} = 0$, mit Ausnahme des höchsten Gliedes $\eta^{\lambda-1}$ alle Coëfficienten mit $\lambda$ aufgehen, so werden, wenn man beide Seiten der Congruenzen (12.) nach steigenden Potenzen von $\eta$ entwickelt und diese Entwicklungen vor den Gliedern mit $\eta^{\lambda-1}$ abbricht, die entsprechenden Coëfficienten sich nur um Vielfache von $\lambda$ unterscheiden. Dasselbe wird gelten, wenn man vor der Entwicklung auf beiden Seiten die Logarithmen nimmt. Schreibt man daher $\boldsymbol{A}$ und $\boldsymbol{B}$ zunächst als Functionen von $\eta$ in der Form
\begin{align*}
\boldsymbol{A} &= \boldsymbol{A}(\zeta) = \boldsymbol{A}(1 - \eta) = \boldsymbol{A}(1) - \boldsymbol{A}'(1)\eta + \frac{1}{2}\boldsymbol{A}''(1)\eta^2 - \mathrm{etc.} \\
\boldsymbol{B} &= \boldsymbol{B}(\zeta) = \boldsymbol{B}(1 - \eta) = \boldsymbol{B}(1) - \boldsymbol{B}'(1)\eta + \frac{1}{2}\boldsymbol{B}''(1)\eta^2 - \mathrm{etc.},
\end{align*}
wo das primäre Verhalten durch die Bedingungen $\boldsymbol{A}'(1) = \boldsymbol{B}'(1) = 0$ oder wenigstens $\boldsymbol{A}'(1) \equiv \boldsymbol{B}'(1) \equiv 0 \;(\mathrm{mod.}\,\lambda)$ ausgesprochen wird, und entwickelt dann, indem man $\eta$ für einen Augenblick als unbestimmte Variable ansieht, $\log\boldsymbol{A}(1 - \eta)$ und $\log\boldsymbol{B}(1 - \eta)$ in folgender Weise:
\[ \tag*{(13.)} \left\{\begin{array}{l} \log\boldsymbol{A} = \log\boldsymbol{A}(1) + \alpha_1\log(1 - \eta) + \alpha_2\log(1 - \eta^2) + \alpha_3\log(1 - \eta^3) + \EISdots{3}, \\ \log\boldsymbol{B} = \log\boldsymbol{B}(1) + \beta_1\log(1 - \eta) + \beta_2\log(1 - \eta^2) + \beta_3\log(1 - \eta^3) + \EISdots{3}, \end{array}\right. \]
\Pg{39:359}was immer nur auf eine Art möglich ist und wo $\alpha_1$, $\beta_1$ mit $\boldsymbol{A}'(1)$ resp. $\boldsymbol{B}'(1)$ zugleich verschwinden: so werden die Coëfficienten, wenn man nur bis $\alpha_{\lambda-2}$ resp. $\beta_{\lambda-2}$ fortgeht, genau die oben durch dieselben Buchstaben bezeichneten Zahlen, oder sie werden ihnen wenigstens congruent, wenn man etwa vorkommende Nenner mit Hülfe des mod. $\lambda$ beseitigt, und es wird daher
\[ \varphi(\boldsymbol{A}, \boldsymbol{B}) = \varkappa_{2,2}\alpha_2\beta_2 + \varkappa_{2,3}\alpha_2\beta_3 + \varkappa_{3,2}\alpha_3\beta_2 + \mathrm{etc.}, \tag*{(14.)} \]
wo die Reihe wegen der verschwindenden $\varkappa$ von selbst abbricht und die Größen $\alpha$, $\beta$ aus (13.) zu ziehen sind.

Die Coëfficienten der logarithmischen Entwicklungen in (13.), welche nur bis zu dem Gliede mit $\log(1-\eta^{\lambda-1})$ excl. fortgesetzt werden dürfen, sind lineare Verbindungen der in den gewöhnlichen Entwicklungen von $\log\boldsymbol{A}(1-\eta)$ resp. $\log\boldsymbol{B}(1-\eta)$ nach steigenden Potenzen von $\eta$ vorkommenden Coëfficienten. Denn setzt man, immer noch $\eta$ als unbestimmte Variable betrachtend,
\begin{align*}
\log\boldsymbol{A}(1-\eta) &= \log\boldsymbol{A}(1) + a_1\eta + a_2\eta^2 + a_3\eta^3 + \EISdots{3} \\
\log\boldsymbol{B}(1-\eta) &= \log\boldsymbol{B}(1) + b_1\eta + b_2\eta^2 + b_3\eta^3 + \EISdots{3},
\end{align*}
so darf man nur noch aus den Formeln
\[ \log(1-\eta) = -\eta - \frac{1}{2}\eta^2 - \frac{1}{3}\eta^3 - \mathrm{etc.}, \quad \log(1-\eta^2) = -\eta^2 - \frac{1}{2}\eta^4 - \frac{1}{3}\eta^6 - \mathrm{etc.}, \]
allgemein
\[ \log(1-\eta^{\mu}) = -\eta^{\mu} - \frac{1}{2}\eta^{2\mu} - \frac{1}{3}\eta^{3\mu} - \mathrm{etc.}, \]
umgekehrt die Potenzen von $\eta$ durch die Größen $\log(1-\eta)$, $\log(1-\eta^2)$ u. s. w. linear ausdrücken, um die Entwicklungen von der Form (13.) zu erhalten. Eine derartige Reihen-Umkehrung ist ein bekanntes, wenn ich nicht irre zuerst von \emph{Moebius} im 9ten Bande dieses Journals S. 105 ff. behandeltes Problem. Es findet sich allgemein
\begin{align*}
z = -\log(1-z) + \frac{1}{2}\log(1-z^2) + \frac{1}{3}\log(1-z^3) + \frac{1}{5}\log(1-z^5)& \\
- \frac{1}{6}\log(1-z^6) + \mathrm{etc.}&,
\end{align*}
wo rechts nur diejenigen Potenzen von $z$ vorkommen, deren Exponent keinen quadratischen Theiler enthält, und das Vorzeichen $+$ oder $-$ gilt, je nachdem die Anzahl der in diesem Exponenten aufgehenden verschiedenen Primfactoren ungerade oder gerade ist. Hiernach wird $\alpha_1 = -a_1$, $\alpha_2 = -a_2 + \frac{1}{2}a_1$, $\alpha_3 = -a_3 + \frac{1}{3}a_1$, u. s. w., $\alpha_6 = -a_6 + \frac{1}{2}a_3 + \frac{1}{3}a_2\Sic{306}$, u. s. w. Für den allgemeinen Ausdruck von $\alpha_{\mu}$ durch die Coëfficienten $a$ ergeben sich die Vorzeichen und Zahlenfactoren aus dem Anblick des entwickelten Products $-\left(1-\frac{1}{p}\right)\left(1-\frac{1}{q}\right)\EISdots{3}$, wenn $p$, $q$, \EISdots{3} die verschiedenen Primfactoren von $\mu$ sind; auf dieselbe Weise werden die $\beta$ durch die $b$ ausgedrückt.

\leavevmode \Pg{39:360}Der Exponent $\varphi(\boldsymbol{A}, \boldsymbol{B})$ des Umkehrungsfactors $(\boldsymbol{A}, \boldsymbol{B}) = \EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}}$ wird also ein Ausdruck, der sowohl aus den Coëfficienten der Entwicklung von $\log \boldsymbol{A} = \log \boldsymbol{A}(1 - \eta)$ nach steigenden Potenzen von $\eta$, als auch aus denen der ähnlichen Entwicklung von $\log \boldsymbol{B}$ \emph{linear} und aus beiden Arten von Coëfficienten quadratisch zusammengesetzt ist; wobei man übrigens die Entwicklungen nur bis $\eta^{\lambda-1}$ excl. fortzusetzen hat. Die Zahlenfactoren jenes Ausdrucks können entweder aus dem Vorhergehenden zusammengesetzt, oder auch nach irgend einer Interpolations-Methode direct ermittelt werden. Setzt man $\varphi(\boldsymbol{A}, \boldsymbol{B}) = \EISsum k_{\mu,\nu} a_{\mu} b_{\nu}$, so darf man, um $k_{\sigma,\tau}$ zu finden, nur zwei solche complexe Zahlen als specielle Werthe von $\boldsymbol{A}$ und $\boldsymbol{B}$ aufsuchen, für welche $a_{\mu}$ und $b_{\nu}$, mit Ausnahme der stehenden Combination $\mu = \sigma$, $\nu = \tau$, stets verschwinden. Solche Zahlen sind
\begin{gather*}
1 + \eta^{\sigma} + \frac{1}{2}\eta^{2\sigma} + \frac{\eta^{3\sigma}}{2\pdot 3} + \EISdots{3} + l\eta^{\lambda-1} = u_{\sigma},\\
1 + \eta^{\tau} + \frac{1}{2}\eta^{2\tau} + \frac{\eta^{3\tau}}{2\pdot 3} + \EISdots{3} + l'\eta^{\lambda-1} = u_{\tau},
\end{gather*}
wo die Reihen abzubrechen sind, sobald die Exponenten die Zahl $\lambda - 2$ übersteigen, und wo die beliebigen complexen Zahlen $l$ und $l'$ nur dazu dienen, um gemeinschaftliche Factoren zwischen $u_{\sigma}$ und $u_{\tau}$ zu vermeiden. Mittels dieser Zahlen $u$ wird $k_{\mu,\nu}$ aus der Gleichung
\[
\EISleg{u_{\mu}}{u_{\nu}} = \zeta^{k_{\mu,\nu}} \EISleg{u_{\nu}}{u_{\mu}} \quad \mathrm{oder} \quad k_{\mu,\nu} = \varphi(u_{\mu}, u_{\nu})
\]
bestimmt.

Es wird nicht überflüssig sein, nochmals zu erinnern, daß die letzten Resultate in dieser Einfachheit nur unter der Voraussetzung primärer Werthe von $\boldsymbol{A}, \boldsymbol{B}$ gelten. Eine genauere Betrachtung zeigt, daß ohne diese Voraussetzung die logarithmischen Entwicklungen um ein Glied weiter fortgesetzt werden müssen und daß dann zu dem Ausdrucke für $\varphi(\boldsymbol{A}, \boldsymbol{B})$ in (14.) außer den Gliedern
\[
\varkappa_{1,1}\alpha_1\beta_1 + \varkappa_{1,2}\alpha_1\beta_2 + \varkappa_{2,1}\alpha_2\beta_1 + \varkappa_{1,3}\alpha_1\beta_3 + \varkappa_{3,1}\alpha_3\beta_1 + \mathrm{etc.},
\]
noch die folgenden beiden
\[
\alpha_1 \varLambda \boldsymbol{B}(1) - \beta_1 \varLambda \boldsymbol{A}(1) = \frac{1}{\lambda}\{\alpha_1(\boldsymbol{B}(1)^{\lambda-1} - 1) - \beta_1(\boldsymbol{A}(1)^{\lambda-1} - 1)\}
\]
hinzutreten.

Für den speciellen Fall, wenn $\boldsymbol{B}$ einer reellen ganzen Zahl $= q = \boldsymbol{B}(1)$ gleich ist, reducirt sich die ganze Entwicklung von $\log \boldsymbol{B}$ auf das erste Glied \Pg{39:361}und es wird geradezu
\[ \EISleg{\boldsymbol{A}}{q} = \EISleg{q}{\boldsymbol{A}}, \]
wenn $\boldsymbol{A}$ primär, nämlich $\boldsymbol{A}'(1) = 0$ angenommen wird; ohne diese Voraussetzung wird
\[ \EISleg{\boldsymbol{A}}{q} = \zeta^{\alpha_1 \varLambda(q)} \EISleg{q}{\boldsymbol{A}}, \]
wo $\alpha_1 = \boldsymbol{A}'(1)$ und $\varLambda(q)$ die durch die Congruenz $q^{\lambda-1} \equiv 1 + \lambda \varLambda(q) \;(\mathrm{mod.}\,\lambda^2)$ definirte Function ist. Diesen speciellen Fall habe ich schon vor langer Zeit mittels einer gewissen Erweiterung der Principien der Kreistheilung streng erwiesen.

{\emergencystretch=8em\relax Die unmittelbare Reciprocität $\EISleg{\boldsymbol{A}}{\boldsymbol{B}} = \EISleg{\boldsymbol{B}}{\boldsymbol{A}}$ findet allgemein dann Statt, wenn $\alpha_1, \alpha_2, \alpha_3, \EISdots{3}\, \alpha_{\frac{1}{2}(\lambda-1)}$ und ebenso $\beta_1, \beta_2, \beta_3, \EISdots{3}\, \beta_{\frac{1}{2}(\lambda-1)}$ verschwinden; denn da die Factoren $\varkappa$ ihrerseits verschwinden, wenn $\mu$ und $\nu$ beide $> \frac{1}{2}(\lambda-1)$ sind, so reducirt sich in diesem Falle der ganze Werth von $\varphi(\boldsymbol{A}, \boldsymbol{B})$ auf Null. Es geschieht dies, wenn in den Entwicklungen von $\log \boldsymbol{A}$ und $\log \boldsymbol{B}$ alle Potenzen von $\eta$ bis incl. $\eta^{\frac{1}{2}(\lambda-1)}$ fehlen; wozu es wiederum hinreicht, daß $\boldsymbol{A}'(1)$, $\boldsymbol{A}''(1)$, $\EISdots{3}\, \boldsymbol{A}^{\frac{1}{2}(\lambda-1)}(1)$, so wie $\boldsymbol{B}'(1)$, $\boldsymbol{B}''(1)$, $\EISdots{3}\, \boldsymbol{B}^{\frac{1}{2}(\lambda-1)}(1)$ verschwinden. Ob es aber immer möglich sein wird, diesen Bedingungen durch Multiplication der Zahlen mit complexen Einheiten zu entsprechen, muß ferneren Untersuchungen vorbehalten bleiben. Bezeichnet man durch $e_1, e_2, e_3, \EISdots{3}$ ein System von Fundamental-Einheiten, deren Anzahl nach \emph{Dirichlet} $\frac{1}{2}(\lambda - 3)$ beträgt, so wäre zu zeigen, daß die aus den Coëfficienten von $\eta, \eta^2, \EISdots{3}\, \eta^{\frac{1}{2}(\lambda-1)}$ in den Entwicklungen von $\log \zeta = \log(1 - \eta)$, $\log e_1$, $\log e_2$, $\EISdots{3}\, \log e_{\frac{1}{2}(\lambda-3)}$ gebildete Determinante niemals $\equiv 0 \;(\mathrm{mod.}\,\lambda)$ werden kann. Wie dem auch sein mag, so wird zur Bestimmung der als Factor hinzutretenden Einheit immer auf die hier gegebene Theorie zurückzugehen sein; auch ist zu erwägen, daß bei einer solchen Specialisirung der zu vergleichenden Zahlen neue Ergänzungssätze, betreffend den Character der complexen Einheiten selbst, hinzutreten müssen.\par}

Man bemerke noch den ebenfalls aus diesen Principien hervorgehenden merkwürdigen Satz, daß man $\varLambda(\boldsymbol{A})$ in $\mathfrak{N}(\boldsymbol{A}) \equiv 1 + \lambda \varLambda(\boldsymbol{A}) \;(\mathrm{mod.}\,\lambda^2)$ erhält, wenn man $\log \boldsymbol{A}$ nach steigenden Potenzen von $\eta$ entwickelt, in dieser Entwicklung die Glieder, deren Exponent $\geqq \lambda$ ist, wegläßt, sodann $\eta = 1$ setzt und das erste Glied $\log \boldsymbol{A}(1)$ durch $\varLambda \boldsymbol{A}(1)$ ersetzt.

\par\Needspace{5\baselineskip}%
\Pg{39:362}%
\Keep\Sec{§.~4.}{§ 4}

Zum Schlusse füge ich noch einige Worte über die Definition der Symbole $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}$ hinzu. Die Schwierigkeiten, welchen eine solche Definition auf den ersten Blick zu unterliegen scheint, können sowohl auf anderen Wegen, als auch durch Benutzung der von \emph{Kummer} eingeführten idealen Primfactoren beseitigt werden. Ist $p$ eine von $\lambda$ verschiedene gewöhnliche ungerade Primzahl, $\mu$ der kleinste Exponent, der $p^{\mu} \equiv 1 \;(\mathrm{mod.}\,\lambda)$ macht, und setzt man $p^{\mu} - 1 = \lambda q$, bezeichnet ferner durch $\psi(\zeta)$ irgend eine ganze ganzzahlige Function einer primitiven $\lambda$ten Wurzel der Einheit $\zeta$, so ist $\psi(\zeta)^{p^{\mu}} = \psi(\zeta)^{\lambda q + 1} \equiv \psi(\zeta) \;(\mathrm{mod.}\,p)$; wovon man sich leicht durch die polynomische Entwicklung der Potenz $\psi(\zeta)^{p^{\mu}}$ überzeugt. Die durch $p$ theilbare Differenz $\psi(\zeta)^{\lambda q + 1} - \psi(\zeta)$ läßt sich in das Product aus $\psi(\zeta)$ und $\lambda$ andern Factoren von der Form $\psi(\zeta)^{q} - \zeta^{\nu}$ zerlegen, in denen $\nu$ die Zahlen $0, 1, 2, \EISdots{3}\, \lambda - 1$ bedeutet. Im Allgemeinen wird sich $p$ nicht auf diese $\lambda + 1$ Factoren vertheilen lassen: führt man aber ideale Primfactoren von $p$ ein, deren Anzahl nach \emph{Kummer} $\frac{\lambda - 1}{\mu}$ beträgt, so wird jeder dieser Primtheiler in einem und nur in einem der obigen $\lambda + 1$ Factoren aufgehen. Ist $\varpi$ ein idealer Primfactor von $p$, welcher nicht in $\psi(\zeta)$ enthalten ist, so bezeichne ich diejenige ganze bestimmte Potenz von $\zeta$, für welche die Congruenz $\psi(\zeta)^{q} \equiv \zeta^{\nu} \;(\mathrm{mod.}\,\varpi)$ erfüllt wird, durch $\EISleg{\psi(\zeta)}{\varpi} = \zeta^{\nu}$. Sind $\varpi$, $\varpi'$, $\varpi''$, $\EISdots{3}$ die sämmtlichen idealen Primfactoren der beliebigen complexen Zahl $\chi(\zeta)$, welche mit $\psi(\zeta)$ keinen (auch keinen idealen) Factor gemein hat, so bezeichne ich ferner durch $\EISleg{\psi(\zeta)}{\chi(\zeta)}$ das Product $\EISleg{\psi(\zeta)}{\varpi}\EISleg{\psi(\zeta)}{\varpi'}\EISleg{\psi(\zeta)}{\varpi''}\EISdots{3} = \EISleg{\psi(\zeta)}{\chi(\zeta)}$. Das Symbol $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}$ hat dann eine ganz bestimmte Bedeutung, $\boldsymbol{B}$ mag eine wirkliche oder eine ideale complexe Zahl sein; der Zähler $\boldsymbol{A}$ muß aber eine wirkliche complexe Zahl sein. Übrigens muß noch $\boldsymbol{B}$ zu $\lambda$ relative Primzahl sein, darf also nicht durch $1 - \zeta = \eta$ theilbar sein. Bei der Aufstellung des Reciprocitätsgesetzes zur Vergleichung von $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}$ mit $\EISleg{\boldsymbol{B}}{\boldsymbol{A}}$ werden $\boldsymbol{A}$ und $\boldsymbol{B}$ beide als \emph{wirkliche} complexe Zahlen angenommen und die Betrachtung der idealen Primfactoren von $\boldsymbol{B}$ resp. $\boldsymbol{A}$ ist nur bei der \emph{Definition} dieser Zeichen erforderlich; wenigstens vortheilhaft. Bei einer andern Gelegenheit werde ich zeigen, wie diese Symbole auch ohne Einführung idealer Primfactoren sehr einfach definirt werden können.

\EISrule

\leavevmode \Pg{39:363}Die Betrachtungen dieser Abhandlung, die sich leicht auf beliebige zusammmengesetzte\Sic{307} Werthe von $\lambda$ ausdehnen lassen, gründen sich auf eine unbewiesene Voraussetzung, deren Wahrscheinlichkeit aber der Gewißheit deshalb sehr nahe steht, weil man immer zu demselben Resultate kommt, man mag den Werth des Exponenten $\sigma$ oben in $\eta^{\sigma}$ (§.~1.) bei dieser Voraussetzung \emph{so groß} annehmen, als man will. Da jedoch mein Streben stets auf Erforschung strenger Beweise gerichtet war, so legte ich weniger Werth auf diese Untersuchungen, bis ich neuerdings erfuhr, daß auch andere Mathematiker sich mit der Auffindung der höhern Reciprocitätsgesetze auf dem Wege der Induction beschäftigen. Dies besonders veranlaßte mich zur Publication vorliegender Arbeit, um auch meinerseits Gelegenheit zu einigen Bemerkungen über einen Gegenstand zu finden, dem ich seit langer Zeit fast ausschließlich alle meine Kräfte widme. Übrigens ist nicht zu verkennen, wie sehr der hier eingeschlagene, fast ganz theoretische Weg sich von einer gewöhnlichen Induction unterscheidet, bei welcher man für specielle Werthe von $\lambda$ etwa die einfachsten complexen Zahlen bis zu einer gewissen Grenze mit einander vergleicht, um durch numerische Prüfung einer Anzahl von Fällen die Reciprocitätssätze herauszubringen.

Schließlich in einigen Worten zusammengefaßt, was durch die Betrachtungen dieser Abhandlungen\Sic{308} geleistet ist, enthält dieselbe eine sichere Methode, nach welcher, unter der Voraussetzung, daß überhaupt irgend eine, wenn auch noch so hohe Potenz von $\eta$ existirt, um deren Vielfache $\boldsymbol{A}$ und $\boldsymbol{B}$ in dem Verhältnisse $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}:\EISleg{\boldsymbol{B}}{\boldsymbol{A}}$ geändert werden dürfen, der niedrigste dieser Bedingung genügende Exponent von $\eta$ aufgefunden und mit Hülfe einer solchen Reduction sodann das Reciprocitätsgesetz für alle Fälle vollständig aufgestellt werden kann.

\EISrule

Da nach bereits vollendeter Abfassung dieser Arbeit wider Erwarten noch einiger Raum bleibt, so benutze ich denselben, um ein Paar Bemerkungen zu dem Vorhergehenden hinzuzufügen.

1) Es wurde oben im Vorbeigehen angedeutet, daß $1 - \eta^{\mu}$ mit $1 - \eta^{\nu}$ keinen gemeinschaftlichen Theiler haben kann, wenn $\mu$ zu $\nu$ relative Primzahl ist. Ich will hier beweisen, daß jene beiden complexen Zahlen den \emph{größten} gemeinschaftlichen Theiler $1 - \eta^{\theta}$ haben, wenn $\theta$ den größten gemeinschaftlichen \Pg{39:364}Theiler von $\mu$ und $\nu$ bezeichnet. Setzt man allgemein $1 - \eta^n = f(n)$, so folgt aus der oben bereits zum Grunde gelegten identischen Gleichung $f(\mu + \nu) = \eta^\nu f(\mu) + f(\nu)$, daß jeder gemeinschaftliche Theiler von $f(\mu + \nu)$ und $f(\mu)$ auch in $f(\nu)$ aufgeht. Setzt man $\mu + \nu = \sigma$, so wird $\nu = \sigma - \mu$: es geht also jeder gemeinschaftliche Theiler von $f(\sigma)$ und $f(\mu)$ auch in $f(\sigma - \mu)$ auf, wenn $\sigma > \mu$ ist. Aus demselben Grunde geht ein solcher gemeinschaftlicher Theiler, da er in $f(\sigma - \mu)$ und $f(\mu)$ enthalten ist, auch in $f(\sigma - 2\mu)$ auf, und allgemein in jedem Gliede der Reihe
\[ f(\sigma - \mu),\quad f(\sigma - 2\mu),\quad f(\sigma - 3\mu),\ \EISdots{3}, \]
welche man so weit fortsetzen kann, als die Zahlen unter dem Functionszeichen $f$ positiv bleiben. Es geht also namentlich, wenn man erst beim letzten Gliede einer solchen Zahlenreihe stehen bleibt, der größte gemeinschaftliche Theiler von $f(a)$ und $f(b)$, wo $a > b$ ist, in $f(c)$ auf, wo $c$ den kleinsten positiven Rest von $a$ $(\mathrm{mod.}\,b)$ bedeutet. Bildet man die bei der Operation der Aufsuchung des größten gemeinschaftlichen Theilers zwischen $a$ und $b$ sich ergebenden Reste $c$, $d$, $e$ u. s. w. und nennt den vorletzten Rest, welcher zugleich der letzte Divisor ist, $h$, so folgt aus dem eben Bewiesenen, daß jeder gemeinschaftliche Theiler von $f(a)$ und $f(b)$ in $f(c)$, also auch in $f(d)$, also auch in $f(e)$ u. s. w., endlich in $f(h)$ aufgeht, während $h$ der größte gemeinschaftliche Theiler von $a$ und $b$ ist. Andrerseits geht $f(h)$ wirklich in $f(a)$ und $f(b)$ auf, da $h$ in den Exponenten $a$ und $b$ aufgeht: also ist $f(h)$ der \emph{größte} gemeinschaftliche Theiler von $f(a)$ und $f(b)$. Dieser Beweis bleibt gültig, welche Art von complexer Zahl auch $\eta$ sein mag.

2) Das in einer Notiz im Monatsberichte der Berliner Akademie (Märzheft 1850) bewiesene independente Gesetz der Zahlen $\varkappa_{\mu,\nu}$ (§.~2.), die mit den dortigen $f(\mu, \nu)$ $(\mathrm{mod.}\,\lambda)$ übereinstimmen, ist folgendes. Bezeichnet man durch $\mu^0$, $\nu^0$ die kleinsten positiven Lösungen der unbestimmten Gleichung
\[ \nu\mu^0 - \mu\nu^0 = 1 \]
und durch $r$ den Inbegriff aller zwischen den Grenzen $\frac{\nu^0}{\nu}\lambda$ und $\frac{\mu^0}{\mu}\lambda$ liegenden ganzen Zahlen, so wird $\varkappa_{\mu,\nu} \equiv \EISsum \frac{1}{r} \;(\mathrm{mod.}\,\lambda)$, wo die Nenner mittelst $\mathrm{mod.}\,\lambda$ wegzuschaffen sind, und die Summation sich auf die eben definirten Werthe von $r$ bezieht; z. B. $\varkappa_{1,2} \equiv \EISsum_{r=\frac{1}{2}(\lambda+1)}^{r=\lambda-1} \frac{1}{r} \;(\mathrm{mod.}\,\lambda)$.

\par\Needspace{26\baselineskip}%
\Paper{E46}{12}{Tabelle der reducirten positiven ternären quadratischen Formen, nebst den Resultaten neuer Forschungen über diese Formen, in besonderer Rücksicht auf ihre tabellarische Berechnung.}{(Von Herrn Dr. \emph{G. Eisenstein}, Docent an der Universität zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 41 (1851), pp.~141--190 (\emph{Mathematische Werke}, no.~37)}{Crelle 41 (1851)}{Tabelle der reducirten positiven ternären quadratischen Formen, nebst den Resultaten neuer Forschungen über diese Formen, in besonderer Rücksicht auf ihre tabellarische Berechnung.}%
\EIShyph{german}%
\par\Needspace{20\baselineskip}%
\Pg{41:141}%
\Keep\Sec{Erste Abtheilung.}{Erste Abtheilung.}

\Keep\Sec{Resultate neuer Forschungen über die reducirten positiven ternären Formen, in besonderer Rücksicht auf die Berechnung und Controlirung der Tabelle dieser Formen.}{Resultate neuer Forschungen über die reducirten positiven ternären Formen, in besonderer Rücksicht auf die Berechnung und Controlirung der Tabelle dieser Formen.}

\Keep\Sec{§.~1.}{§ 1}

\Keep\Heading{Entstehung und Einrichtung der Tabelle.}

Nachdem mir durch wiederholte Anstrengungen die Lösung zweier Haupt-Aufgaben über ternäre positive quadratische Formen gelungen war, und ich hierdurch eine doppelte Reihe von neuen Sätzen über diese Formen gewonnen hatte, erschien es mir wünschenswerth, sowohl zur numerischen Prüfung dieser Sätze, als auch zu Gunsten neuer Forschungen, eine Tabelle der reducirten ternären Formen von größerem Umfange und größerer Mannigfaltigkeit zu besitzen, als die, welche \emph{Seeber} am Schlusse seines diesen Gegenstand betreffenden Werkes construirt hat; denn die letztere erstreckt sich, trotz ihres scheinbar bedeutenden Umfanges, wenn man sich der von \emph{Gauß} eingeführten Nomenclatur bedient, wie hier stets geschehen wird, und wenn man allein auf die hauptsächlich wichtigen \emph{eigentlich primitiven} Formen Rücksicht nimmt, nur bis zur Determinante $-25$. Dies genügte schon nicht für meinen nächsten Zweck, da die erwähnten Sätze eine sehr mannigfaltige Gestalt annehmen, je nachdem die Determinante durch eine oder mehrere Primzahlen theilbar ist, quadratische Theiler enthält oder nicht, ungerade oder gerade ist, und im letzteren Falle durch niedere oder hohe Potenzen von 2 aufgeht u. s. w. Der Erfüllung meines Wunsches stand indessen die große Länge und Complication der zu unternehmenden Rechnung entgegen, und ich hätte, hierdurch abgeschreckt und ohnedies mit andern rein theoretischen Forschungen beschäftigt, \Pg{41:142}meine Absicht, die \emph{Seeber}'sche Tabelle wenigstens bis zur Determinante $-100$ fortzusetzen, aufgeben müssen, wäre es mir nicht durch die theilnehmende und wohlwollende Unterstützung der Akademie der Wiss. zu Berlin möglich gemacht worden, mir die nöthigen Rechenkräfte zu verschaffen, mit deren Hülfe ich im Stande war, diese Arbeit, ohne gänzliche Vernachlässigung meiner übrigen mathematischen Untersuchungen, zu Ende zu führen.

Die in der zweiten Abtheilung folgende Tabelle, welche ich, zum Unterschiede einiger hier im Texte selbst vorkommenden Tafeln, die größere Tabelle nennen will, enthält die von \emph{Seeber} definirten reducirten Formen nach ihren Determinanten $-\boldsymbol{D}$, von $-1$ bis $-100$, und nach der Größe ihrer Coëfficienten\Sic{309} geordnet; und zwar constituiren dieselben für jede Determinante, nach dem von \emph{Seeber} aufgestellten Satze, dessen Beweis neuerdings von \emph{Dirichlet}\footnote{Gegenw. Journal Band 40 Seite 209 ff.} ungemein vereinfacht worden ist, ein vollständiges System nichtäquivalenter, und die zur Determinante gehörenden Classen repräsentirender Formen. Die äußere Einrichtung der Tabelle ist so einfach, daß sie kaum einer besonderen Auseinandersetzung bedarf; in der ersten Vertical-Columne befinden sich die Werthe von $\boldsymbol{D}$, dahinter die Anzahl der zugehörigen Formen; sodann folgen die Formen selbst, und es bedeutet $\begin{pmatrix} a, & a', & a'' \\ b, & b', & b'' \end{pmatrix}$ jedesmal die Form $ax^2 + a'y^2 + a''z^2 + 2byz + 2b'xz + 2b''xy$. In die Tabelle sind nur die \emph{primitiven} Formen aufgenommen, für welche $a$, $a'$, $a''$, $b$, $b'$, $b''$ keinen gemeinschaftlichen Theiler haben, da die nicht primitiven, nach Wegnahme des größten gemeinschaftlichen Theilers, sich schon bei früheren Determinanten vorfinden und unnöthiger Weise den Umfang der Tabelle vergrößern würden, ohne wirklichen Nutzen zu gewähren. Ferner habe ich die Tabelle in zwei Theile getheilt; der erste enthält die \emph{eigentlich primitiven} Formen, für welche auch $a$, $a'$, $a''$, $2b$, $2b'$, $2b''$ keinen gemeinschaftlichen Theiler darbieten, der zweite die \emph{uneigentlich primitiven}, für welche $a$, $a'$, $a''$ alle drei \emph{gerade} Zahlen sind. Unter jeder einzelnen Form befindet sich der Werth von $\delta$, welcher die der Form zugehörige Transformations-Anzahl angiebt, von welcher bald die Rede sein wird.

Diese größere Tabelle ist auf doppelte Weise, nach zwei ganz verschiedenen Methoden, theils unter meiner Leitung, theils von mir selbst berechnet und sodann einer dreifachen Controle unterworfen worden, so daß ich glaube mich für ihre Richtigkeit verbürgen zu können. Übrigens wird man aus \Pg{41:143}Nachstehendem ersehen, wie jeder etwa vorkommende Fehler aus dem bloßen Anblick der Formen beim Gebrauche sogleich erkannt werden kann. Die Methoden haben sich im Laufe der Rechnung selbst dergestalt vereinfacht, daß ich glaube, es werde nicht meine Kräfte übersteigen, die Tabelle später in Mußestunden mit einiger Unterstützung weiter fortzuführen.

\par\Needspace{10\baselineskip}%
\Sec{§.~2.}{§ 2}

\Keep\Heading{Erste Methode der Berechnung.}

Die erste Methode ist die sich zunächst darbietende, von \emph{Seeber} vorgeschriebene, in vielen Stücken bedeutend vereinfacht, nach welcher für jede einzelne Determinante von $-1$ bis $-100$ diejenigen Formen ermittelt wurden, welche den characteristischen Ungleichheitsbedingungen der reducirten Formen Genüge leisten. Es würde überflüssig sein, in näheres Detail einzugehen, zumal da diese Methode, als zu complicirt, sich für die tabellarische Fortführung unbrauchbar erweist und nur für die Untersuchung einzelner Determinanten Werth behalten wird. Ich hebe daher, mit Übergehung des schon von \emph{Seeber} Bemerkten, nur einige wesentliche Verbesserungen hervor. Es ergab sich namentlich eine unerwartete Vereinfachung des Begriffs der reducirten Formen selbst, indem diejenigen Ungleichheitsbedingungen, welche bei \emph{Seeber} auf den zweiten Grad steigen, auf lineare zurückgeführt werden können; man hat hierdurch den großen Vortheil, der mühsamen Bildung der bei \emph{Seeber} in vielen Fällen nothwendigen \emph{zugeordneten} Formen überhoben zu sein, und kann aus dem bloßen Anblick der Coëfficienten einer Form unmittelbar beurtheilen, ob sie reducirt ist, oder nicht. Mit dieser Vereinfachung stellt sich die Definition der reducirten Formen in folgender Weise, wobei sich von selbst versteht, daß $a, a', a''$ immer positive Werthe haben müssen:

Es giebt zwei Arten von reducirten Formen:

I. Formen wie $\begin{pmatrix} a, & a', & a'' \\ +b, & +b', & +b'' \end{pmatrix}$, in denen $b, b', b''$ alle drei \emph{positiv} sind.

\emph{Hauptbedingungen:}
\begin{gather*}
a \leqq a' \leqq a''; \\
2b \leqq a', \quad 2b' \leqq a, \quad 2b'' \leqq a.
\end{gather*}

\emph{Nebenbedingungen:}

Wenn $a = a'$, so muß $b \leqq b'$, wenn $a' = a''$, so muß $b' \leqq b''$ sein,

\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{llllll}
wenn & $2b = a'$, & so & muß & $b'' \leqq 2b'$ & sein, \\
- & $2b' = a$, & - & - & $b'' \leqq 2b$ & - \\
- & $2b'' = a$, & - & - & $b' \leqq 2b$ & -
\end{tabular}\end{adjustbox}\EIStabend

\leavevmode \Pg{41:144}II. Formen wie $\begin{pmatrix} a, & a', & a'' \\ -b, & -b', & -b'' \end{pmatrix}$, in denen $b$, $b'$, $b''$ Null oder positiv sind.

\emph{Hauptbedingungen:}
\begin{gather*}
a \leqq a' \leqq a'';\\
2b \leqq a',\quad 2b' \leqq a,\quad 2b'' \leqq a;\quad 2(b + b' + b'') \leqq a + a'.
\end{gather*}

\emph{Nebenbedingungen:}

Wenn $a = a'$, so muß $b \leqq b'$, wenn $a' = a''$, muß $b' \leqq b''$ sein;
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{llllll}
wenn & $2b = a'$, & so muß & $b'' = 0$ & sein, & Typus $\begin{pmatrix} a, & a', & a'' \\ -\frac{1}{2}a', & -b', & 0 \end{pmatrix}$,\\
- & $2b' = a$, & - \quad - & $b'' = 0$ & - , & Typus $\begin{pmatrix} a, & a', & a'' \\ -b, & -\frac{1}{2}a, & 0 \end{pmatrix}$,\\
- & $2b'' = a$, & - \quad - & $b' = 0$ & - , & Typus $\begin{pmatrix} a, & a', & a'' \\ -b, & 0, & -\frac{1}{2}a \end{pmatrix}$;
\end{tabular}\end{adjustbox}\EIStabend
wenn endlich $2(b + b' + b'') = a + a'$ ist, so muß $a \leqq 2b' + b''$, d. h. $b'' \geqq (a - 2b')$ sein. Diese Bedingungen, deren Umfang mit dem der \emph{Seeber}schen, wie streng nachgewiesen werden kann, vollkommen übereinstimmt\footnote{so daß die \emph{Seeber}schen eine Folge der hier gegebenen sind; und umgekehrt.}, sind offenbar von solcher Art, daß die Frage nach ihrem Stattfinden bei jeder vorliegenden Form nach bloßer aufmerksamer Ansicht derselben ohne weitere Rechnung unmittelbar mit Ja oder Nein beantwortet werden kann.

Eine fernere Vereinfachung besteht darin, daß man für die kleinsten Werthe des ersten Coëfficienten $a$ die sämmtlichen zu einer gegebenen Determinante $-\boldsymbol{D}$ gehörigen reducirten Formen mit einem solchen ersten Coëfficienten \emph{a priori} angeben kann. In der That sind alle reducirten Formen, für welche $a = 1$ ist, in dem Schema $\begin{pmatrix} 1, & \mathfrak{A}, & \mathfrak{C} \\ -\mathfrak{B}, & 0, & 0 \end{pmatrix}$ enthalten, wo für $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ nach und nach alle reducirten \emph{binären} positiven Formen\footnote{d. h. diejenigen, in denen $2\mathfrak{B} \leqq \mathfrak{A}$, $\mathfrak{C} \leqq \mathfrak{A}\Sic{310}$, $\mathfrak{A}$ und $\mathfrak{C}$ positiv sind.} mit der Determinante $-\boldsymbol{D}$ und nicht negativem mittleren Coëfficienten $\mathfrak{B}$ gesetzt werden müssen; z. B. für $\boldsymbol{D} = 7$ sind diese Formen $(1, 0, 7)$ und $(2, 1, 4)$, aus denen sich die ternären Formen $\begin{pmatrix} 1, & 1, & 7 \\ 0, & 0, & 0 \end{pmatrix}$ und $\begin{pmatrix} 1, & 2, & 4 \\ -1, & 0, & 0 \end{pmatrix}$ ableiten lassen. --- Für $a = 2$ hat man die vier Arten von ternären Formen
\begin{gather*}
\begin{pmatrix} 2, & \frac{1}{2}(\mathfrak{A}+1), & \frac{1}{2}\mathfrak{C} \\ -\frac{1}{2}\mathfrak{B}, & 0, & -1 \end{pmatrix}, \qquad \begin{pmatrix} 2, & \frac{1}{2}\mathfrak{A}, & \frac{1}{2}(\mathfrak{C}+1) \\ -\frac{1}{2}\mathfrak{B}, & -1, & 0 \end{pmatrix},\\
\begin{pmatrix} 2, & \frac{1}{2}(\mathfrak{A}+1), & \frac{1}{2}(\mathfrak{C}+1) \\ \frac{1}{2}(\mathfrak{B}+1), & 1, & 1 \end{pmatrix}, \quad \begin{pmatrix} 2, & \frac{1}{2}\mathfrak{A}, & \frac{1}{2}\mathfrak{C} \\ -\frac{1}{2}\mathfrak{B}, & 0, & 0 \end{pmatrix},
\end{gather*}
in welchen $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ alle binären reducirten positiven Formen mit der Determinante $-2\boldsymbol{D}$ bedeuten, deren erster Coëfficient $\mathfrak{A} > 2$ ist (so daß $\mathfrak{A} = 1, 2$ \Pg{41:145}auszuschließen und erst mit $\mathfrak{A} = 3$ anzufangen ist), und deren mittlerer Coëfficient $\mathfrak{B}$ nicht negativ ist; und zwar ist derjenige Typus ternärer Formen zu wählen, dessen Coëfficienten ganze Werthe erhalten, indem jeder binären Form $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ eine ternäre entspricht, und diese ist die erste der vier obigen, wenn $\mathfrak{A}$ ungerade, $\mathfrak{B}$ gerade, $\mathfrak{C}$ gerade, die zweite, wenn $\mathfrak{A}$ gerade, $\mathfrak{B}$ gerade, $\mathfrak{C}$ ungerade, die dritte, wenn $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ alle drei ungerade, die vierte, wenn $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ alle drei gerade sind; im letzteren Falle, welcher nur Statt findet, wenn $\boldsymbol{D}$ gerade ist, stellt $(\frac{1}{2}\mathfrak{A}, \frac{1}{2}\mathfrak{B}, \frac{1}{2}\mathfrak{C})$ alle reducirten Formen mit der Determinante $-\frac{1}{2}\boldsymbol{D}$ vor, und es muß in diesem Falle noch für $\mathfrak{A} = 4$ der Werth $\mathfrak{B} = 2$ ausgeschlossen und nur der Werth $\mathfrak{B} = 0$ beibehalten werden, denn die binäre Form $(4, 2, \mathfrak{C})$, in welcher $\mathfrak{C}$ gerade ist, würde die ternäre $\begin{pmatrix} 2, & 2, & \frac{1}{2}\mathfrak{C} \\ -1, & 0, & 0 \end{pmatrix}$ ergeben, welche \emph{nicht} reducirt ist, weil $a = a' = 2$, aber nicht $b \leqq b'$; übrigens ist dies neben der Beschränkung $\mathfrak{A} > 2$ der einzige für $a = 2$ Statt findende Ausnahmefall. Um also alle ternären Formen mit $a = 2$ für die Determinante $-\boldsymbol{D}$ zu erhalten, schreibe man in erster Zeile sämmtliche reducirten binären Formen $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ mit der Determinante $-2\boldsymbol{D}$ und nicht negativem $\mathfrak{B}$; mit Übergehung derjenigen, in welchen $\mathfrak{A} = 1$, oder $\mathfrak{A} = 2$, und, wenn es Statt finden sollte, auch derjenigen, in welcher gleichzeitig $\mathfrak{A} = 4$, $\mathfrak{B} = 2$ und $\mathfrak{C}$ gerade ist, schreibe man unter die übrigen in zweiter Zeile neue binäre Formen $(a', b, a'')$, welche aus jenen hervorgehen, wenn man von jedem Coëfficienten die Hälfte, oder, sollte er ungerade sein, die Hälfte der folgenden um 1 größeren Zahl nimmt; die noch fehlenden Coëfficienten $b'$ und $b''$ so wie das Vorzeichen von $b$ werden aus dem Rest von $\mathfrak{A}$ und $\mathfrak{C}\;(\mathrm{mod.}\,2)$ entsprechend den vier obigen Typen erkannt.

Beispiel $\boldsymbol{D} = 42$:
\[
\begin{array}{rccccc}
\mathrm{Red.\ bin.\ F.\ det.}\ {-84}: & (1, 0, 84), & (2, 0, 42), & (3, 0, 28), & (4, 0, 21), & (4, 2, 22) \\
(a', b, a'') =: & * & * & (2, 0, 14), & (2, 0, 11), & * \\
b'\ b'' =: & & & 0, -1 & -1, 0 & \\[1ex]
\mathrm{Red.\ bin.\ F.\ det.}\ {-84}: & (5, 1, 17), & (6, 0, 14), & (7, 0, 12), & (8, 2, 11), & (10, 4, 10) \\
(a', b, a'') =: & (3, 1, 9), & (3, 0, 7), & (4, 0, 6), & (4, -1, 6), & (5, -2, 5) \\
b', b'' =: & 1, 1 & 0, 0 & 0, -1 & -1, 0 & 0, 0
\end{array}
\]
Hieraus entspringen die folgenden ternären Formen determinantis $-42$:
\begin{align*}
& \begin{pmatrix} 2, & 2, & 14 \\ 0, & 0, & -1 \end{pmatrix}, \quad \begin{pmatrix} 2, & 2, & 11 \\ 0, & -1, & 0 \end{pmatrix}, \quad \begin{pmatrix} 2, & 3, & 9 \\ 1, & 1, & 1 \end{pmatrix}, \quad \begin{pmatrix} 2, & 3, & 7 \\ 0, & 0, & 0 \end{pmatrix} \\
& \begin{pmatrix} 2, & 4, & 6 \\ 0, & 0, & -1 \end{pmatrix}, \quad \begin{pmatrix} 2, & 4, & 6 \\ -1, & -1, & 0 \end{pmatrix}, \quad \begin{pmatrix} 2, & 5, & 5 \\ -2, & 0, & 0 \end{pmatrix},
\end{align*}
und diese sind die einzigen, deren erster Coëfficient $a = 2$ ist. --- Für $a = 3$ \Pg{41:146}sind die fünf folgenden Arten von Formen erschöpfend:
\begin{gather*}
\begin{pmatrix} 3, & \frac{1}{3}(\mathfrak{A}+1), & \frac{1}{3}\mathfrak{C} \\ -\frac{1}{3}\mathfrak{B}, & 0, & -1 \end{pmatrix}, \quad
\begin{pmatrix} 3, & \frac{1}{3}\mathfrak{A}, & \frac{1}{3}(\mathfrak{C}+1) \\ -\frac{1}{3}\mathfrak{B}, & -1, & 0 \end{pmatrix}, \quad
\begin{pmatrix} 3, & \frac{1}{3}(\mathfrak{A}+1), & \frac{1}{3}(\mathfrak{C}+1) \\ \frac{1}{3}(\mathfrak{B}+1), & 1, & 1 \end{pmatrix}, \\
\begin{pmatrix} 3, & \frac{1}{3}(\mathfrak{A}+1), & \frac{1}{3}(\mathfrak{C}+1) \\ -\frac{1}{3}(\mathfrak{B}-1), & -1, & -1 \end{pmatrix},
\end{gather*}
und die nur für $\boldsymbol{D} \equiv 0 \;(\mathrm{mod.}\,3)$ Statt findenden $\begin{pmatrix} 3, & \frac{1}{3}\mathfrak{A}, & \frac{1}{3}\mathfrak{C} \\ -\frac{1}{3}\mathfrak{B}, & 0, & 0 \end{pmatrix}$. Hier bedeutet $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ alle reducirten positiven binären Formen mit der Determinante $-3\boldsymbol{D}$, in denen $\mathfrak{B}$ nicht negativ und $\mathfrak{A} > 7$, d. h. mindestens $= 8$ ist; jeder derselben entspricht eine ternäre, deren Art sich aus dem Verhalten von $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ $(\mathrm{mod.}\,3)$ bestimmt. Ausnahmefälle: für die erste Art ist die Combination $\mathfrak{A} = 8$, $\mathfrak{B} = 3$, für die fünfte Art die Combination $\mathfrak{A} = 9$, $\mathfrak{B} = 3$ zu verwerfen; diejenigen Formen $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$, in denen $\mathfrak{A}$, oder $\mathfrak{C}$, oder beide $\equiv 1$ $(\mathrm{mod.}\,3)$, sind, wie man sieht, ganz zu verwerfen. Diese Regeln sind vollkommen streng und mit Berücksichtigung aller Haupt- und Nebenfälle aus den Grundbedingungen der reducirten Formen abgeleitet worden. Da die Tabelle, soweit sie von \emph{Seeber} berechnet worden ist, nämlich bis zur Determinante $-25$, keine einzige Form enthält, deren erster Coëfficient $a > 3$ ist, so kann dieser Theil derselben schon nach den eben gegebenen Vorschriften allein mit großer Leichtigkeit construirt werden. Für größere Werthe von $a$ möchte das gewöhnliche Verfahren vorzuziehen sein; der Werth $a = 4$ kommt unter den eigentlich primitiven Formen zum ersten Male bei der Determinante $-44$, unter den uneigentlich primitiven bei der Determinante $-36$ vor.

Endlich ist zur Bestimmung oberer Grenzen für die Coëfficienten $a, a'$ $a''$ der von \emph{Seeber} durch Induction aus seiner Tabelle gefundene, durch \emph{Gauß} zuerst bewiesene Satz benutzt worden, daß immer $aa'a'' \leqq 2\boldsymbol{D}$ ist. Hieraus folgt $a \leqq \sqrt[3]{(2\boldsymbol{D})}$, $a' \leqq \sqrt{\left(\frac{2\boldsymbol{D}}{a}\right)}$ und $a'' \leqq \frac{2\boldsymbol{D}}{aa'}$. Bis zur Determinante $-13$ reicht man demnach mit $a = 1$ und $a = 2$ aus; von $\boldsymbol{D} = 14$ bis $\boldsymbol{D} = 31$ muß außerdem $a = 3$ versucht werden; von $\boldsymbol{D} = 32$ bis 62 kommt noch $a = 4$, von 63 bis 107 noch $a = 5$ hinzu. Größere Werthe, als $a = 5$ können also nicht in der Tabelle angetroffen werden.

\par\Needspace{10\baselineskip}%
\Sec{§.~3.}{§ 3}

\Keep\Heading{Zweite Methode der Berechnung.}

Bei der zweiten Methode zur Berechnung der größeren Tabelle wurden, \emph{ohne Rücksicht auf specielle Werthe der Determinante}, überhaupt \Pg{41:147}alle Combinationen der sechs Coëfficienten aufgestellt, welche den obigen characteristischen Ungleichheiten Genüge leisten; für jede dieser Combinationen wurde der Werth von
\[ \boldsymbol{D} = aa'a'' + 2bb'b'' - ab^2 - a'b'^2 - a''b''^2 \]
berechnet; diejenigen Combinationen, für welche sich $\boldsymbol{D} > 100$ ergab, wurden verworfen, die übrigen am passenden Orte in der Tabelle eingetragen. Bei der wirklichen Aufstellung gewährte der Umstand wesentliche Erleichterung, daß die Werthe der Determinante eine \emph{arithmetische Progression} bilden, wenn einer der drei obern Coëfficienten $a$, $a'$ oder $a''$ bei unveränderten Werthen der übrigen fünf Coëfficienten die natürliche Zahlenreihe durchläuft; in der That kann man der Größe $\boldsymbol{D}$ die folgenden drei linearen Formen geben:
\begin{align*}
\boldsymbol{D} &= 2bb'b'' - a'b'^2 - a''b''^2 + a(a'a'' - b^2) &&= \boldsymbol{K} + a\boldsymbol{L},\\
\boldsymbol{D} &= 2bb'b'' - ab^2 - a''b''^2 + a'(aa'' - b'^2) &&= \boldsymbol{K}' + a'\boldsymbol{L}',\\
\boldsymbol{D} &= 2bb'b'' - ab^2 - a'b'^2 + a''(aa' - b''^2) &&= \boldsymbol{K}'' + a''\boldsymbol{L}'',
\end{align*}
in denen $\boldsymbol{K}$ und $\boldsymbol{L}$ nicht von $a$; $\boldsymbol{K}'$, $\boldsymbol{L}'$ nicht von $a'$, endlich $\boldsymbol{K}''$, $\boldsymbol{L}''$ nicht von $a''$ abhangen; namentlich ist $aa' - b''^2$ die Differenz der arithmetischen Reihe, welche die Determinanten für ein wachsendes $a''$ bilden. Als am meisten practisch erwies sich folgende Einrichtung. Den Werthen $a = 1$, 2, 3, 4, 5 wurden nach und nach alle den Bedingungen $a \leqq a' \leqq \sqrt{\left(\frac{200}{a}\right)}$ genügenden Werthe von $a'$ zugesellt, so daß die folgenden 35 Combinationen für $a$, $a'$ innerhalb der Grenzen der Tabelle zu betrachten waren:
\begin{gather*}
1, 1;\quad 1, 2;\quad 1, 3;\quad 1, 4;\quad 1, 5;\quad 1, 6;\quad 1, 7;\quad 1, 8;\quad 1, 9;\quad 1, 10;\quad 1, 11;\quad 1, 12;\\
1, 13;\quad 1, 14;\quad 2, 2;\quad 2, 3;\quad 2, 4;\quad 2, 5;\quad 2, 6;\quad 2, 7;\quad 2, 8;\quad 2, 9;\quad 2, 10;\\
3, 3;\quad 3, 4;\quad 3, 5;\quad 3, 6;\quad 3, 7;\quad 3, 8;\quad 4, 4;\quad 4, 5;\quad 4, 6;\quad 4, 7;\quad 5, 5;\quad 5, 6.
\end{gather*}
Jeder dieser 35 Combinationen entspricht ein besonderer Theil der Arbeit, der seinerseits aus der Bildung mehrerer Zeilen besteht, die den für die geltende Combination $a$, $a'$ möglichen Werthen von $b$, $b'$, $b''$ entsprechen; letztere sind 1) alle positiven Combinationen, die den Ungleichheiten $b \leqq \frac{1}{2}a'$, $b' \leqq \frac{1}{2}a$, $b'' \leqq \frac{1}{2}a$ genügen, 2) alle nicht positiven Combinationen $-b$, $-b'$, $-b''$, die diesen und außerdem der Ungleichheit $b + b' + b'' \leqq \frac{1}{2}(a + a')$ genügen, wenn man in beiden Fällen diejenigen Combinationen verwirft, welche mit den oben angegebenen Nebenbedingungen unverträglich sind. Links am Rande der zur Aufnahme der arithmetischen Reihen bestimmten Zeilen wurden die zusammengehörigen Werthe von $b$, $b'$, $b''$ geschrieben; oben über den Zeilen \Pg{41:148}und gemeinschaftlich für alle die laufenden Werthe von $a'' = a'$, $a' + 1$, $a' + 2$, $a' + 3$, \EISdots{4}; sodann war es nöthig, die Determinante für den kleinsten Werth von $a''$, nämlich $a'' = a'$, also $2bb'b'' - ab^2 - a'b'^2 + a'(aa' - b''^2)$, welches die erste Zahl in jeder Zeile ergiebt, und die Differenz der Reihen $aa' - b''^2$ zu bestimmen. Nachdem diese beiden Stücke für jede Zeile berechnet waren, wurden die verschiedenen arithmetischen Reihen in den respectiven Zeilen durch fortgesetzte Addition der gefundenen Differenz so weit gebildet, als es für die Grenzen der Tabelle nöthig war, und dies letztere wurde einfach dadurch erreicht, daß man vor der ersten, über 100 liegenden Zahl abbrach. Von den in jeder Zeile die erste Stelle einnehmenden Determinanten war noch zu bemerken (da für dieselben $a'' = a'$ ist), daß diejenigen unter ihnen verworfen werden mußten, für welche der absolute Werth von $b'$ den von $b''$ übertrifft; alle übrigen Determinanten entsprachen wirklich reducirten Formen, die aus dem Ort, den die Determinante einnimmt, sogleich zu erkennen sind; mit Übergehung der nicht primitiven Formen wurden die eigentlichen in der ersten Tabelle, die uneigentlichen in der zweiten Tabelle unter ihren Determinanten verzeichnet. Diese Methode ist in gewissem Sinne die umgekehrte der ersten, indem nicht zu den Determinanten die Formen, sondern zu den Formen die Determinanten bestimmt wurden. Zu größerer Deutlichkeit lasse ich denjenigen Theil der Rechnung, welcher aus der Combination $a = 4$, $a' = 4$ entspringt, mit abdrucken; hier erhalten die untern Coëfficienten den Werth 1 oder 2, wenn alle drei positiv sind, und die Werthe 0, $-1$ oder $-2$, wenn alle drei nicht positiv sind, im letzteren Falle noch mit der Beschränkung, daß die Summe ihrer absoluten Werthe $\leqq 4$ sein muß, daß also der absolute Werth von $\EISsum b = b + b' + b''$ nur die Werthe 0, 1, 2, 3 oder 4 haben darf; da $a = a' = 4$, so müssen noch diejenigen Combinationen verworfen werden, in welchen der absolute Werth von $b$ den von $b'$ übertrifft; wenn endlich einer der drei untern Coëfficienten den Werth $\pm 2$, also genau die Hälfte von $a$ oder $a'$ hat, oder wenn genau $-\EISsum b = \frac{1}{2}(a + a') = 4$ war, so mußten noch die oben angegebenen, leicht zu erkennenden Nebenbedingungen erfüllt sein; aus letzterem Grunde fielen noch die Combinationen $0, -1, -2$; $0, -2, -1$; $0, -2, -2$; $-1, -1, -2$; $-1, -2, -1$ fort, und es blieben die folgenden, zu denen die Differenz der arithmetischen Reihen $16 - b''^2$, also 16, 15 oder 12, je nachdem $b'' = 0$, $\pm 1$ oder $\pm 2$, und ihre Anfangsglieder $64 + 2bb'b'' - 4(b^2 + b'^2 + b''^2)$, berechnet wurden:
\Pg{41:149}%
\[ a = 4, \qquad a' = 4 \]

\[
\begin{array}{rrr|c|llllll}
4 & 4 & (4) & & \multicolumn{6}{l}{a'' =} \\
b & b' & b'' & \mathrm{Diff.} & 4 & 5 & 6 & 7 & 8 & 9 \\
\hline
1 & 1 & 1 & 15 & 54 & 69 & 84 & 99 & & \\
1 & 1 & 2 & 12 & 44 & 56 & 68 & 80 & 92 & \\
1 & 2 & 1 & 15 & 44^{*} & 59 & 74 & 89 & & \\
1 & 2 & 2 & 12 & 36 & 48 & 60 & 72 & 84 & 96 \\
2 & 2 & 1 & 15 & 36^{*} & 51 & 66 & 81 & 96 & \\
2 & 2 & 2 & 12 & 32' & 44 & 56' & 68 & 80' & 92 \\
0 & 0 & 0 & 16 & 64' & 80 & 96' & & & \\
0 & 0 & -1 & 15 & 60 & 75 & 90 & & & \\
0 & 0 & -2 & 12 & 48' & 60 & 72' & 84 & 96' & \\
0 & -1 & 0 & 16 & 60^{*} & 76 & 92 & & & \\
0 & -1 & -1 & 15 & 56 & 71 & 86 & & & \\
0 & -2 & 0 & 16 & 48^{*} & 64 & 80' & 96 & & \\
-1 & -1 & 0 & 16 & 56^{*} & 72 & 88 & & & \\
-1 & -1 & -1 & 15 & 50 & 65 & 80 & 95 & & \\
-1 & -2 & 0 & 16 & 44^{*} & 60 & 76 & 92 & & \\
-2 & -2 & 0 & 16 & 32^{*} & 48 & 64' & 80 & 96' &
\end{array}
\]

Für die mit einem Stern versehenen Determinanten übertrifft der absolute Werth von $b'$ den von $b''$, während $a' = a''$, für die mit einem Accent versehenen ist die Form nicht primitiv; für alle übrigen sind die entsprechenden Formen einzutragen; so giebt die erste Zeile die Formen $\begin{pmatrix} 4, & 4, & 4 \\ 1, & 1, & 1 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 5 \\ 1, & 1, & 1 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 6 \\ 1, & 1, & 1 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 7 \\ 1, & 1, & 1 \end{pmatrix}$ mit den Determinanten resp. $-54$, $-69$, $-84$, $-99$; die zweite Zeile giebt die Formen $\begin{pmatrix} 4, & 4, & 4 \\ 1, & 1, & 2 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 5 \\ 1, & 1, & 2 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 6 \\ 1, & 1, & 2 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 7 \\ 1, & 1, & 2 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 8 \\ 1, & 1, & 2 \end{pmatrix}$, mit den Determinanten resp. $-44$, $-56$, $-68$, $-80$, $-92$, u. s. w. f. Dieser und eben so jeder der 35 andern Theile der bisherigen Arbeit behält seine Brauchbarkeit, wenn die Grenzen der Tabelle später einmal erweitert werden sollen, man hat dann nur die bereits angefangenen arithmetischen Reihen weiter fortzusetzen; allerdings treten immer neue Combinationen $a$, $a'$, also immer neue Theile der Arbeit hinzu, aber für die bereits vorhandenen Combinationen ist deshalb keine andere Rechnung als die Fortsetzung der arithmetischen Reihen erforderlich, weil die Werthe von $b$, $b'$, $b''$ nicht von der Größe der Determinante, und namentlich nicht von der Größe des Coëfficienten $a''$, sondern nur von $a$ und $a'$ abhangen.

\leavevmode \Pg{41:150}Durch verschiedene mechanische Hülfsmittel könnte man die ganze Arbeit noch bedeutend erleichtern: der ermüdenden Operation des wiederholten Schreibens derselben Zahlen könnte man durch den Druck zu Hülfe kommen, indem man sich für jede Combination $a, a', b, b', b''$ bedruckte Blättchen Papier, wie z. B.
\[
\boxed{\begin{pmatrix} 4, & 4, & \\ 1, & 1, & 1 \end{pmatrix}}
\]
mit einem offenen Felde zum späteren Hineinschreiben des Werthes von $a''$ in hinreichender Anzahl verschaffte; ferner könnte man einen Kasten in eine Reihe von etwa quadratisch angeordneten Fächern eintheilen, welche die Nummern 1, 2, 3, \EISdots{3} bis zu der Grenze der anzufertigenden Tabelle tragen, und dann jedes Blättchen nach Ausfüllung der leeren Stelle mit dem Werthe von $a''$ in dasjenige Fach legen, dessen Nummer mit der in der arithmetischen Progression auftretenden Determinante übereinstimmt; um jede spätere Verwechslung zu vermeiden, könnte man noch beim Hineinlegen jedes Blättchen auf der Rückseite mit seiner Determinante bezeichnen. Nach vollendeter Arbeit findet man in jedem Fache die zu dieser Determinante gehörigen reducirten Formen auf einzelnen Blättchen, welche man dann in passender Ordnung hintereinander aufkleben kann. Die Kosten eines solchen Apparates in größerem Maaßstabe, so wie eines ähnlichen für die binären Formen, würden wie ich glaube nicht bedeutend sein. Jedenfalls ist selbst ohne Hülfe von dergleichen mechanischen Vorrichtungen, die zweite Methode der ersten bei weitem vorzuziehen.

\Sec{§.~4. Controle durch Vergleichung beider Methoden und durch Prüfung des Maaßes.}{§ 4. Controle durch Vergleichung beider Methoden und durch Prüfung des Maaßes.}

Als \emph{erste Controle} ergab sich naturgemäß die Vergleichung der aus der zweiten mit den aus der ersten Methode hervorgegangenen Formen; sie wurde beim Rangiren der aus der zweiten erhaltenen Formen nach ihren Determinanten angestellt; nur ein paar Mal ergab sich eine Differenz, dann wurde sorgfältig nachgerechnet, um den Fehler zu entdecken und zu verbessern. Durch dieses Mittel war es jedoch nicht möglich zu entscheiden, ob nicht vielleicht trotz aller Sorgfalt dieselbe Form beiden Methoden zugleich entgangen wäre. Diesem Mangel wurde durch die \emph{zweite} und \emph{dritte Controle} abgeholfen \Pg{41:151}, welche sich auf die von mir gefundenen, theoretisch bewiesenen Sätze gründen.

Diese Sätze beziehen sich theils auf die Anzahl, theils auf das Maaß der zu einer Determinante gehörigen reducirten Formen (Classen). Zur Benutzung der Sätze erster Art war nur die Abzählung der Formen erforderlich; für die Anwendung der auf das Maaß bezüglichen Sätze müssen einige Definitionen und außerdem die Berechnung der Werthe von $\delta$ (s. §.~6.) vorausgesetzt werden. Für jede positive ternäre Form existirt eine gewisse endliche Anzahl linearer Substitutionen mit der Systemsdeterminante $+1$, durch welche dieselbe in sich selbst transformirt werden kann; diese Anzahl, welche irgend ein Divisor der Zahl 24, außer 3, sein kann, zeigt zugleich an, wie oft, d. h. durch wie viele Substitutionen jede andere Form derselben Classe in sich selbst oder in jede äquivalente Form transformirt werden kann, sie ist also eine der ganzen Classe zugehörige Zahl, welche eben so wie die Determinante für alle äquivalenten Formen denselben Werth behält. Den reciproken Werth $\frac{1}{\delta}$ dieser Anzahl nenne ich das Maaß oder die Dichtigkeit der Form oder Classe, ein Begriff, dessen Entstehung ich in diesem Journal (Band 35 Seite 120) näher motivirt habe. Die Summe aller dieser Brüche $\EISsum\frac{1}{\delta}$, über die zu einer Determinante gehörigen verschiedenen Formen (Classen) ausgedehnt, bildet das Maaß für die Gesammtheit dieser Formen, oder kurz das Maaß für diese Determinante, und unterliegt einfachen von mir gefundenen Gesetzen. Die einfachsten der hierher gehörigen Sätze sind in folgender Tafel enthalten; $\mathfrak{M}$ bedeutet das Maaß für die eigentlich primitiven, $\mathfrak{M}'$ das für die uneigentlich primitiven Formen; die Determinante wird immer durch $-\boldsymbol{D}$ bezeichnet, und $\boldsymbol{P}$ bedeutet irgend eine positive ungerade Zahl ohne quadratischen Theiler, also ein Product verschiedener ungerader Primzahlen, welches auch $=1$ sein kann, $q$ eine nicht in $\boldsymbol{P}$ aufgehende, von 1 verschiedene ungerade Primzahl. Obwohl diese Tafel von Lehrsätzen nicht auf Vollständigkeit Anspruch machen kann, so ist sie doch für die Controlirung der Tabelle der ternären Formen innerhalb der ihr hier gesteckten Grenzen vollkommen ausreichend\footnote{Allgemeinere Sätze findet man a. a. O. im 35. Bande dieses Journals.}.
\Pg{41:152}%
\[
\begin{array}{r|l|l}
\boldsymbol{D} = & \multicolumn{1}{c|}{\mathfrak{M} =} & \multicolumn{1}{c}{\mathfrak{M}' =} \\
\hline
\boldsymbol{P} & \frac{1}{24}(2\boldsymbol{P}-1) & 0 \\
2\boldsymbol{P} & \frac{1}{8}\boldsymbol{P} & \frac{1}{24}(\boldsymbol{P}-1) \\
4\boldsymbol{P} & \frac{1}{12}(5\boldsymbol{P}-2) & \frac{1}{24}(2\boldsymbol{P}-1) \\
8\boldsymbol{P} & \frac{3}{4}\boldsymbol{P} & \frac{1}{6}(\boldsymbol{P}-1) \\
16\boldsymbol{P} & \frac{1}{6}(11\boldsymbol{P}-4) & \frac{1}{6}(2\boldsymbol{P}-1) \\
32\boldsymbol{P} & \frac{7}{2}\boldsymbol{P} & \frac{2}{3}(\boldsymbol{P}-1) \\
64\boldsymbol{P} & \frac{1}{3}(23\boldsymbol{P}-8) & \frac{2}{3}(2\boldsymbol{P}-1) \\
2^{2\mu} & \frac{1}{24}(2^{2\mu+1}-2^{\mu}) & \frac{1}{24}2^{2\mu-2} \\
2^{2\mu+1} & \frac{1}{8}(2^{2\mu+1}-2^{\mu}) & 0 \\
q^2 & \frac{1}{24}((q+1)^2-2) & 0 \\
q^2\boldsymbol{P} & \frac{1}{24}\left\{\begin{array}{l} 2(q^2+q)\boldsymbol{P} \\ -q^2-1 \end{array}\right\} & 0 \\
2q^2 & \frac{1}{8}q(q+1) & \frac{1}{24}(q-1) \\
2q^2\boldsymbol{P} & \begin{array}{l} \frac{1}{8}q(q+1)\boldsymbol{P} \\ = \frac{1}{8}(q^2+q)\boldsymbol{P} \end{array} & \frac{1}{24}\left\{\begin{array}{l} (q^2+q)\boldsymbol{P} \\ -(q^2+1) \end{array}\right\} \\
4q^2\boldsymbol{P} & \frac{1}{12}\left\{\begin{array}{l} 5(q^2+q)\boldsymbol{P} \\ -2(q^2+1) \end{array}\right\} & \frac{1}{24}\left\{\begin{array}{l} 2(q^2+q)\boldsymbol{P} \\ -(q^2+1) \end{array}\right\} \\
8q^2\boldsymbol{P} & \frac{3}{4}(q^2+q)\boldsymbol{P} & \frac{1}{6}\left\{\begin{array}{l} (q^2+q)\boldsymbol{P} \\ -(q^2+1) \end{array}\right\} \\
q^3 & \frac{1}{24}(2q^3+q^2-2) & 0 \\
2q^3 & \frac{1}{8}(q^3+q^2-1) & \frac{1}{24}(q^3-1) \\
q^4 & \frac{1}{24}(q^4+2q^3+q^2-2q) & 0
\end{array}
\]

Hier folgen die Werthe von $\mathfrak{M}$ und $\mathfrak{M}'$, wie sie sich aus der größeren Tabelle ergeben, zur Vermeidung von Nennern sämmtlich mit 24 multiplicirt; die Zehner der Determinante stehen links am Rande, die Einer oben in der ersten Zeile:

\Heading{Tafel der Werthe von $24\mathfrak{M}$ für die eigentlich primitiven Formen.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|r|r|r|r|r|r|r|r|r}
$\boldsymbol{D}$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 \\
\hline
0 & --- & 1 & 3 & 5 & 6 & 9 & 9 & 13 & 18 & 14 \\
1 & 15 & 21 & 26 & 25 & 21 & 29 & 28 & 33 & 36 & 37 \\
2 & 46 & 41 & 33 & 45 & 54 & 34 & 39 & 61 & 66 & 57 \\
3 & 45 & 61 & 84 & 65 & 51 & 69 & 80 & 73 & 57 & 77 \\
4 & 90 & 81 & 63 & 85 & 106 & 110 & 69 & 93 & 116 & 62 \\
5 & 90 & 101 & 126 & 105 & 105 & 109 & 126 & 113 & 87 & 117 \\
6 & 146 & 121 & 93 & 158 & 120 & 129 & 99 & 133 & 166 & 137 \\
7 & 105 & 141 & 216 & 145 & 111 & 154 & 186 & 153 & 117 & 157 \\
8 & 204 & 138 & 123 & 165 & 206 & 169 & 129 & 173 & 198 & 177 \\
9 & 180 & 181 & 226 & 185 & 141 & 189 & 252 & 193 & 168 & 254 \\
10 & 196 & & & & & & & & &
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:153}Diese Zahlen sind gefunden worden, indem mit jedem Werthe von $\delta$ in 24 dividirt und die Summe der Quotienten für die einzelnen Determinanten berechnet wurde; z. B. unter der Determinante $-13$ findet man in dem ersten Theil der größeren Tabelle folgende Formen mit ihren zugehörigen Transformations-Anzahlen:
\[
\EISform{8}{1,&1,&13\\0,&0,&0},\quad
\EISform{4}{1,&2,&7\\-1,&0,&0},\quad
\EISform{6}{2,&2,&5\\1,&1,&1},\quad
\EISform{2}{2,&3,&3\\-1,&0,&-1};
\]
dividirt man hier mit den Werthen von $\delta$, nämlich mit 8, 4, 6, 2, der Reihe nach in 24, so findet man die Quotienten resp. 3, 6, 4, 12, deren Summe 25 beträgt, und diese Zahl 25 steht oben unter der Determinante 13, nämlich an derjenigen Stelle, wo die Verticalreihe 3 die Horizontalreihe 1 durchschneidet. Auf dieselbe Weise sind die folgenden Zahlen aus dem zweiten Theile der großen Tabelle gewonnen worden.

\begin{EIStable}
Tafel der Werthe von $24\mathfrak{M}'$ für die uneigentlich primitiven Formen.

\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|r|r|r|r}
$\boldsymbol{D}$ & 0 & 2 & 4 & 6 & 8 \\
\hline
0 & --- & --- & 1 & 2 & --- \\
1 & 4 & 5 & 6 & 4 & 2 \\
2 & 9 & 10 & 8 & 12 & 13 \\
3 & 14 & --- & 16 & 14 & 18 \\
4 & 16 & 20 & 21 & 22 & 20 \\
5 & 4 & 25 & 26 & 24 & 28 \\
6 & 29 & 30 & 16 & 32 & 33 \\
7 & 34 & 8 & 36 & 37 & 38 \\
8 & 36 & 40 & 41 & 42 & 40 \\
9 & 50 & 45 & 46 & 32 & 6 \\
10 & 34 & & & &
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

Über die Bestimmung der einzelnen Transformations-Anzahlen $\delta$ selbst, welche als Elemente dieser Berechnung zu Grunde gelegt werden, siehe §.~6.

Ziehen wir zunächst aus der ersten Tafel diejenigen Werthe von $\boldsymbol{D}$ mit den zugehörigen von $24\mathfrak{M}$, welche ungerade sind und keinen quadratischen Theiler enthalten,
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{array}{r@{\;=\;}*{20}{c}}
\boldsymbol{D} & 1 & 3 & 5 & 7 & 11 & 13 & 15 & 17 & 19 & 21 & 23 & 29 & 31 & 33 & 35 & 37 & 39 & 41 & 43 & 47 \\
24\mathfrak{M} & 1 & 5 & 9 & 13 & 21 & 25 & 29 & 33 & 37 & 41 & 45 & 57 & 61 & 65 & 69 & 73 & 77 & 81 & 85 & 93 \\[1ex]
\boldsymbol{D} & 51 & 53 & 55 & 57 & 59 & 61 & 65 & 67 & 69 & 71 & 73 & 77 & 79 & 83 \\
24\mathfrak{M} & 101 & 105 & 109 & 113 & 117 & 121 & 129 & 133 & 137 & 141 & 145 & 153 & 157 & 165 \\[1ex]
\boldsymbol{D} & 85 & 87 & 89 & 91 & 93 & 95 & 97 \\
24\mathfrak{M} & 169 & 173 & 177 & 181 & 185 & 189 & 193
\end{array}
$}\]
\Pg{41:154}so bemerkt man, daß jede Zahl der zweiten Reihe aus der darüber stehenden der ersten Reihe entspringt, wenn man das Doppelte der letzteren um $1$ vermindert; dies bestätigt die Formel $\mathfrak{M} = \frac{1}{24}(2\boldsymbol{P} - 1)$ für $\boldsymbol{D} = \boldsymbol{P}$. Wenn man ferner für alle Determinanten von der Form $2\boldsymbol{P}$ aus der ersten Tafel die Werthe von $\mathfrak{M}$, aus der zweiten die von $\mathfrak{M}'$ zusammenstellt, indem man den ersteren den Nenner $8$, den letzteren den Nenner $24$ giebt, so erhält man folgende Zähler:
\[
\begin{array}{rc*{10}{r}}
\boldsymbol{D} & = & 2 & 6 & 10 & 14 & 22 & 26 & 30 & 34 & 38 & 42 \\
8\mathfrak{M} & = & 1 & 3 & 5 & 7 & 11 & 13 & 15 & 17 & 19 & 21 \\
24\mathfrak{M}' & = & 0 & 2 & 4 & 6 & 10 & 12 & 14 & 16 & 18 & 20 \\[1ex]
\boldsymbol{D} & = & 46 & 58 & 62 & 66 & 70 & 74 & 78 & 82 & 86 & 94 \\
8\mathfrak{M} & = & 23 & 29 & 31 & 33 & 35 & 37 & 39 & 41 & 43 & 47 \\
24\mathfrak{M}' & = & 22 & 28 & 30 & 32 & 34 & 36 & 38 & 40 & 42 & 46;
\end{array}
\]
und hier ist in der That, wie es nach den Formeln $\mathfrak{M} = \frac{1}{8}\boldsymbol{P}$, $\mathfrak{M}' = \frac{1}{24}(\boldsymbol{P} - 1)$ für $\boldsymbol{D} = 2\boldsymbol{P}$ der Fall sein muß, jede Zahl der zweiten Zeile die Hälfte der entsprechenden der ersten, und jede der dritten Zeile um Eins kleiner als die darüber stehende. Für die Determinanten von der Form $\boldsymbol{D} = 4\boldsymbol{P}$ wird die entsprechende Zusammenstellung
\[
\begin{array}{rc*{11}{r}}
\boldsymbol{D} & = & 4 & 12 & 20 & 28 & 44 & 52 & 60 & 68 & 76 & 84 & 92 \\
12\mathfrak{M} & = & 3 & 13 & 23 & 33 & 53 & 63 & 73 & 83 & 93 & 103 & 113 \\
24\mathfrak{M}' & = & 1 & 5 & 9 & 13 & 21 & 25 & 29 & 33 & 37 & 41 & 45;
\end{array}
\]
diese Werthe genügen wirklich den Formeln $\mathfrak{M} = \frac{1}{12}(5\boldsymbol{P} - 2)$, $\mathfrak{M}' = \frac{1}{24}(2\boldsymbol{P} - 1)$. Für die ungeraden Quadratzahlen $\boldsymbol{D} = 9, 25, 49$ erhält man die Werthe resp. $24\mathfrak{M} = 14, 34, 62$, und für die doppelten Zahlen $\boldsymbol{D} = 18, 50, 98$ die Werthe resp. $8\mathfrak{M} = 12, 30, 56$, $24\mathfrak{M}' = 2, 4, 6$, welche ebenfalls mit den entsprechenden Formeln in Übereinstimmung stehen. --- Die Prüfung der wenigen noch übrigen Determinanten nach den obigen Formeln bleibe dem Leser überlassen; man wird innerhalb der Grenzen der Tabelle keine Determinante finden, welche nicht unter einem der Fälle enthalten wäre, für welche oben der allgemeine Ausdruck des Maaßes aufgestellt worden ist.

Diese Art der Controle, so wie die des folgenden Paragraphen, war sowohl für mich sehr interessant, da sie die Richtigkeit meiner Sätze fortwährend bestätigte, als auch deshalb von besonderer practischer Wichtigkeit, weil sie zunächst das einzige Mittel an die Hand gab, die Aufmerksamkeit auf etwa in der Tabelle fehlende Formen zu lenken. Denn für die einmal aufgestellten \Pg{41:155}Formen konnte man sich leicht überzeugen: 1) durch bloßen Anblick ihrer Coëfficienten, daß sie wirklich \emph{reducirt} sind; 2) durch wirkliche abermalige Berechnung ihrer Determinante, daß sie an richtiger Stelle in der Tabelle eingetragen sind; an ihrer \emph{Vollzähligkeit} blieb jedoch erst dann kein Zweifel mehr, wenn das Maaß für die Gesammtheit derselben mit dem durch die Theorie gegebenen Werthe übereinstimmte; zu groß konnte dasselbe nach dem eben Bemerkten nicht sein, es handelte sich darum, ob es auch nicht zu klein war, in welchem Falle auf die Abwesenheit einer oder mehrerer reducirten Formen hingedeutet worden wäre. Zum Überfluß wurde die Vollzähligkeit der aufgestellten Formen erwiesen, wenn außerdem ihre Anzahl mit den theoretischen Sätzen über dieselbe in Übereinstimmung befunden wurde.

\Sec{§.~5. Controle durch die Anzahl der Formen.}{§ 5. Controle durch die Anzahl der Formen.}

Die Sätze über die Anzahl der zu derselben Determinante gehörigen Classen nichtäquivalenter Formen, welche mit der Anzahl der reducirten Formen übereinstimmt, waren sehr verborgen und äußerst schwierig aufzufinden. Indem ich die Entwicklung der Principien, welche mich auf diese und analoge Sätze für mehr als 3 Variabeln geführt haben, so wie die weitere Durchführung des Gegenstandes einer späteren Gelegenheit vorbehalte, beschränke ich mich hier auf die Angabe der allgemeinen Form des Resultates und dessen specieller Gestaltung in den einfachsten Fällen. In allen Fällen, die Determinante mag zusammengesetzt sein, wie sie wolle, wird die Anzahl der Classen \emph{ternärer} positiver Formen für die Determinante $-\boldsymbol{D}$ auf die Anzahl der Classen \emph{binärer} Formen für solche negative Determinanten zurückgeführt, deren absolute Werthe mit $\boldsymbol{D}$, $2\boldsymbol{D}$ oder \emph{Theilern} dieser beiden Zahlen zusammenfallen. Bezeichnet man Kürze halber durch $\boldsymbol{H}(\boldsymbol{D})$ die Anzahl der nichtäquivalenten (reducirten) \emph{eigentlich} primitiven positiven \emph{ternären} Formen für die Determinante $-\boldsymbol{D}$, durch $\boldsymbol{H}'(\boldsymbol{D})$ die entsprechende Anzahl für die \emph{uneigentlich} primitiven Formen, ferner durch $h(\boldsymbol{D})$, $h'(\boldsymbol{D})$ die Anzahl der resp. \emph{eigentlich}, \emph{uneigentlich} primitiven nichtäquivalenten positiven \emph{binären} Formen für die Determinante $-\boldsymbol{D}$, so erhält man für die einfachsten Fälle, wenn die Determinante ohne quadratischen Theiler angenommen wird:
\begin{align*}
\boldsymbol{H}(\boldsymbol{P}) &= \tfrac{1}{4}(\EISsum h(d) + \EISsum h'(d) + \EISsum h(2d)) + \tfrac{1}{12}(\boldsymbol{P} + \lambda),\\
\boldsymbol{H}(2\boldsymbol{P}) &= \tfrac{1}{2}\EISsum h(d) + \tfrac{1}{4}\EISsum h(2d) + \tfrac{1}{8}(\boldsymbol{P} + \nu),\\
\boldsymbol{H}'(2\boldsymbol{P}) &= \tfrac{1}{4}(\EISsum h(d) + \EISsum h'(d)) + \tfrac{1}{24}(\boldsymbol{P} + \varrho),
\end{align*}
\Pg{41:156}wo $\boldsymbol{P}$ ein Product verschiedener ungerader Primzahlen, $d$ den Inbegriff der sämmtlichen von 1 verschiedenen Divisoren von $\boldsymbol{P}$ mit Einschluß von $\boldsymbol{P}$ selbst bedeutet, und die Summationen rechts sich auf die so definirten Werthe von $d$ beziehen; die Buchstaben $\lambda$, $\nu$, $\varrho$ bedeuten ganze Zahlen, welche nur vom Reste von $\boldsymbol{P}$ $(\mathrm{mod.}\,12)$ abhangen, nämlich es ist $\lambda = 9$, $\lambda = 11$ oder $\lambda = 7$, je nachdem $\boldsymbol{P} \equiv 0 \;(\mathrm{mod.}\,3)$, $\boldsymbol{P} \equiv 1 \;(\mathrm{mod.}\,3)$ oder $\boldsymbol{P} \equiv 2 \;(\mathrm{mod.}\,3)$; $\nu = 7$ oder $= 5$, je nachdem $\boldsymbol{P} \equiv 1$ oder $\equiv 3 \;(\mathrm{mod.}\,4)$;
\begin{align*}
\varrho &= -1,\ 9,\ 7,\ 5,\ 3,\ 13 \ \text{für resp.,}\\
\boldsymbol{P} &\equiv \phantom{-}1,\ 3,\ 5,\ 7,\ 9,\ 11 \;(\mathrm{mod.}\,12);
\end{align*}
welche Fälle sich mit Hülfe des \emph{Legendre}schen Zeichens in
\[ \lambda = 9 + 2\EISleg{\boldsymbol{P}}{3}, \quad \nu = 6 + \EISleg{-1}{\boldsymbol{P}} = 6 + (-1)^{\frac{1}{2}(\boldsymbol{P}-1)}, \quad \varrho = 6 - 3(-1)^{\frac{1}{2}(\boldsymbol{P}-1)} - 4\EISleg{\boldsymbol{P}}{3} \]
zusammenziehen lassen, wo $\EISleg{\boldsymbol{P}}{3} = 0$ zu setzen, wenn $\boldsymbol{P}$ durch 3 theilbar ist.

Obwohl diese Formeln für eine Determinante mit quadratischen Theilern mannigfach modificirt werden müssen, hat doch das Resultat, wie schon bemerkt, immer eine ähnliche Form, indem zur Bestimmung von $\boldsymbol{H}(\boldsymbol{D})$ nur die Kenntniß der Werthe binärer Classenzahlen $h$, $h'$ für sämmtliche Theiler von $2\boldsymbol{D}$ verlangt wird, und es können diese complicirteren Fälle mittelst der von mir angewandten Principien ebenfalls vollständig ergründet werden; doch muß ich gestehen, daß ich diese Fälle noch nicht so weit entwickelt habe, um alle Resultate in fertiger Form hier vorzulegen.

Wenn beiläufig die Determinante eine ungerade Primzahl $-\boldsymbol{D} = -p$ ist, so läßt sich der Satz $\boldsymbol{H}(p) = \frac{1}{4}(h(p) + h'(p) + h(2p)) + \frac{1}{12}(p + \lambda)$, wo $\lambda = 9$, wenn $p = 3$, $\lambda = 11$ oder 7, je nachdem $p \equiv 1$ oder $\equiv 2 \;(\mathrm{mod.}\,3)$, in einer andern für die Controlirung der Tabelle sehr geeigneten Form aussprechen: „Bezeichnet man durch $\alpha$ die Anzahl der reducirten Formen mit der Determinante $-p$, für welche $a = 1$ oder $a = 2$ ist, durch $\beta$ die Anzahl der übrigen reducirten Formen derselben Determinante, für welche $a > 2$, so ist $\alpha + 2\beta = \frac{1}{6}(p + \lambda)$.” So findet man z. B. unter $\boldsymbol{D} = 67$ in der Tabelle 9 Formen, deren erster Coëfficient 1 oder 2 ist, und 2 Formen mit größern ersten Coëfficienten ($a = 3, 4$); hier ist $\lambda = 11$ und wirklich $\frac{1}{6}(67 + 11) = 13 = 9 + 2\pdot 2$. Dieser Satz ist um so merkwürdiger, da er sich ganz von der Theorie der ternären und binären Formen trennen und bloß als eine Eigenschaft der Combinationen von 6 ganzen Zahlen $a, a', a'', b, b', b''$ darstellen läßt, für welche \Pg{41:157}die Ungleichheiten des (§.~2.) erfüllt sind, und der Werth des Ausdruckes
\[ aa'a'' + 2bb'b'' - ab^2 - a'b'^2 - a''b''^2 \]
eine gegebene ungerade Primzahl wird. Im Vorbeigehen will ich darauf aufmerksam machen, wie man bei dieser Gelegenheit durch Induction getäuscht werden kann; für eine Menge von Primzahlen findet sich $h(p) + h'(p) + h(2p) = \frac{1}{3}(p + \lambda)$, es wäre dies ein sehr merkwürdiger Satz, aber er ist nur dann richtig, wenn $\beta = 0$, was freilich am Anfange sehr häufig der Fall ist.

Mit Zuziehung der von \emph{Dirichlet} im 19ten und 21ten Bande dieses Journals entwickelten Sätze über die binären Formen kann man aus den obigen Formeln die Classenzahlen $h$, $h'$ gänzlich eliminiren und auf diese Weise durch Verbindung zweier Theorieen neue Sätze über $\boldsymbol{H}$ und $\boldsymbol{H}'$ erhalten, von welchen ich Kürze halber nur die beiden Fälle beispielsweise anführe, daß für eine Primzahl $p$ von der Form $8n + 7$
\[ \boldsymbol{H}(p) = \frac{1}{2}(\boldsymbol{A} - \boldsymbol{B} + \boldsymbol{A}' - \boldsymbol{B}') + \frac{1}{12}(p + \lambda), \]
und für eine Primzahl $p = 8n + 3 > 3$
\[ \boldsymbol{H}(p) = \frac{1}{3}(\boldsymbol{A} - \boldsymbol{B}) + \frac{1}{2}(\boldsymbol{A}' - \boldsymbol{B}') + \frac{1}{12}(p + \lambda) \]
erhalten wird, wo $\boldsymbol{A}$, $\boldsymbol{B}$ die Anzahl der quadratischen Reste resp. Nichtreste unter $\frac{1}{2}p$, $\boldsymbol{A}'$, $\boldsymbol{B}'$ die Anzahl derselben Größen bedeutet, welche zwischen $\frac{1}{8}p$ und $\frac{3}{8}p$ liegen.

Der Einfachheit halber stelle ich hier nicht für alle Determinanten, sondern nur für $\boldsymbol{D} = \boldsymbol{P}$ und $\boldsymbol{D} = 2\boldsymbol{P}$ die aus der größeren Tabelle hervorgehenden Werthe von $\boldsymbol{H}(\boldsymbol{P})$, $\boldsymbol{H}(2\boldsymbol{P})$ und $\boldsymbol{H}'(2\boldsymbol{P})$ für alle Werthe von $\boldsymbol{P} < 50$ zusammen, welche man an den obigen Sätzen vollständig prüfen kann; um diese Vergleichung, die ich dem Leser überlassen will, zu erleichtern, sind zugleich die Werthe von $h(\boldsymbol{P})$, $h'(\boldsymbol{P})$ und $h(2\boldsymbol{P})$ beigefügt, so wie diejenigen der Zahlen $\lambda$, $\nu$, $\varrho$; z. B. irgend eine Zahl der zweiten Verticalcolumne $\boldsymbol{H}(\boldsymbol{P})$ muß sich ergeben, wenn man für den entsprechenden Werth von $\boldsymbol{P}$ und für dessen sämmtliche Factoren außer 1 die in der 5ten, 6ten und 7ten Verticalcolumne befindlichen Zahlen addirt und zum vierten Theile der Summe $\frac{1}{12}(\boldsymbol{P} + \lambda)$ hinzufügt:

\begin{EIStable}
\Pg{41:158}\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|c|c|c|c|c|r|c|r}
 & \multicolumn{3}{c|}{Ternäre Classenzahlen} & \multicolumn{3}{c|}{Binäre Classenzahlen} & \multicolumn{3}{c}{} \\
 & \multicolumn{3}{c|}{\downbracefill} & \multicolumn{3}{c|}{\downbracefill} & \multicolumn{3}{c}{} \\
$\boldsymbol{P}$ & $\boldsymbol{H}(\boldsymbol{P})$ & $\boldsymbol{H}(2\boldsymbol{P})$ & $\boldsymbol{H}'(2\boldsymbol{P})$ & $h(\boldsymbol{P})$ & $h'(\boldsymbol{P})$ & $h(2\boldsymbol{P})$ & \multicolumn{1}{c|}{$\lambda$} & $\nu$ & \multicolumn{1}{c}{$\varrho$} \\
\hline
1 & 1 & 1 & 0 & 1 & 0 & 1 & 11 & 7 & $-1$ \\
3 & 2 & 2 & 1 & 1 & 1 & 2 & 9 & 5 & 9 \\
5 & 2 & 3 & 1 & 2 & 0 & 2 & 7 & 7 & 7 \\
7 & 3 & 3 & 1 & 1 & 1 & 4 & 11 & 5 & 5 \\
11 & 3 & 4 & 2 & 3 & 1 & 2 & 7 & 5 & 13 \\
13 & 4 & 5 & 1 & 2 & 0 & 6 & 11 & 7 & $-1$ \\
15 & 6 & 7 & 3 & 2 & 2 & 4 & 9 & 5 & 9 \\
17 & 4 & 6 & 2 & 4 & 0 & 4 & 7 & 7 & 7 \\
19 & 5 & 6 & 2 & 3 & 1 & 6 & 11 & 5 & 5 \\
21 & 7 & 9 & 3 & 4 & 0 & 4 & 9 & 7 & 3 \\
23 & 5 & 6 & 3 & 3 & 3 & 4 & 7 & 5 & 13 \\
29 & 5 & 8 & 3 & 6 & 0 & 2 & 7 & 7 & 7 \\
31 & 7 & 8 & 3 & 3 & 3 & 8 & 11 & 5 & 5 \\
33 & 9 & 12 & 4 & 4 & 0 & 8 & 9 & 7 & 3 \\
35 & 9 & 12 & 5 & 6 & 2 & 4 & 7 & 5 & 13 \\
37 & 7 & 9 & 2 & 2 & 0 & 10 & 11 & 7 & $-1$ \\
39 & 10 & 12 & 5 & 4 & 4 & 4 & 9 & 5 & 9 \\
41 & 7 & 11 & 4 & 8 & 0 & 4 & 7 & 7 & 7 \\
43 & 8 & 10 & 3 & 3 & 1 & 10 & 11 & 5 & 5 \\
47 & 9 & 11 & 5 & 5 & 5 & 8 & 7 & 5 & 13
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

Da es wünschenswerth erschien, ein größeres, die Grenzen der Tabelle überschreitendes Beispiel vor Augen zu haben, so stellte ich die reducirten Formen für die Determinante $-385 = -5\pdot 7\pdot 11 = -\boldsymbol{P}$ auf, welche ich am Schlusse der größeren Tabelle beigefügt habe. Es fanden sich 15 Formen mit der Determinante $-385$, deren Transformations-Anzahl $\delta = 1$ beträgt, 25 bei derselben Determinante, für welche $\delta = 2$, ferner 17 Formen mit $\delta = 4$, und je eine mit $\delta = 6$, $\delta = 8$. Was zunächst das Maaß betrifft, so ist also $\mathfrak{M}(385) = 15 + \frac{25}{2} + \frac{17}{4} + \frac{1}{6} + \frac{1}{8} = \frac{769}{24}$, und die Zahl 769 ist wirklich, wie es sein muß, $= 2\pdot 385 - 1 = 2\boldsymbol{P} - 1$. Zur Prüfung der Total-Anzahl $59 = \boldsymbol{H}(385)$ aller reducirten Formen sind die Werthe der binären Classenzahlen $h(d)$, $h'(d)$, $h(2d)$ für die Divisoren $d = 5, 7, 11, 35, 55, 77, 385$ von 385 erforderlich, man findet:
\[
\begin{array}{rcrrrrrrr}
d & = & 5, & 7, & 11, & 35, & 55, & 77, & 385 \\
h(d) & = & 2, & 1, & 3, & 6, & 4, & 8, & 8 \\
h'(d) & = & 0, & 1, & 1, & 2, & 4, & 0, & 0 \\
h(2d) & = & 2, & 4, & 2, & 4, & 12, & 8, & 32 \\
\hline
\mathrm{Summe} & = & \multicolumn{7}{l}{4 + 6 + 6 + 12 + 20 + 16 + 40;}
\end{array}
\]
\Pg{41:159}die Summe aller dieser Zahlen beträgt $\EISsum\{h(d) + h'(d) + h(2d)\} = 104 = 4\pdot 26$, und da $385 \equiv 1 \;(\mathrm{mod.}\,3)$, also $\lambda = 11$, $\boldsymbol{P} + \lambda = 396 = 12\pdot 33$, so muß $26 + 33 = 59$ sein, wie in der That.

Sollte später einmal die Tabelle der reducirten Formen über ihre jetzigen Grenzen hinaus fortgesetzt werden, so besteht ein neuer in practischer Hinsicht nicht zu verachtender Vortheil der obigen Sätze darin, daß man durch Kenntniß der Formen-\emph{Anzahl} in Stand gesetzt ist, von vorn herein für jede Determinante den gerade nöthigen Raum zur Aufnahme der ihr zugehörigen Formen in der Tabelle beurtheilen zu können.

Bei den ternären Formen wird durch die hier aufgestellten Sätze und ähnliche, so wie auch durch die Sätze des vorigen Paragraphen, die Richtigkeit derjenigen Behauptung unzweifelhaft bewiesen, welche bei den binären Formen, wo sie von \emph{Gauß} angeregt worden ist, so großen Schwierigkeiten unterliegt: daß nämlich die Classenzahl mit der Determinante in solcher Weise individuell wächst, daß man immer eine Grenze finden kann, über welche hinaus die Anzahl der Classen für alle folgenden Determinanten größer ist, als eine vorher beliebig und noch so groß gegebene Zahl; es geht dies sowohl aus den Formeln für $\boldsymbol{H}$ selbst hervor, als auch daraus, daß offenbar $\boldsymbol{H} > \mathfrak{M}$ ist, und für $\mathfrak{M}(\boldsymbol{D})$ seinerseits eine einfache wachsende Function von $\boldsymbol{D}$ als untere Grenze angegeben werden kann. Bei wachsendem $\boldsymbol{D}$ ist von den beiden Bestandtheilen, aus welchen $\boldsymbol{H}$ zusammengesetzt ist, derjenige, welcher nur eine einfache Function der Determinante enthält, von höherer Ordnung, als der andere, welcher von den binären Classenzahlen abhängt, und $\boldsymbol{H}$ wird zuletzt mit ersterem allein proportional wachsen\footnote{z. B. für Det. ohne quadratischen Theiler ist immer $\boldsymbol{H}(\boldsymbol{P}) > \frac{1}{12}\boldsymbol{P}$, $\boldsymbol{H}(2\boldsymbol{P}) > \frac{1}{8}\boldsymbol{P}$ und im Unendl. genau $\boldsymbol{H}(\boldsymbol{P}) = \frac{1}{12}\boldsymbol{P}$, $\boldsymbol{H}(2\boldsymbol{P}) = \frac{1}{8}\boldsymbol{P}$.}; für ein unendlich großes $\boldsymbol{D}$ kann man $\boldsymbol{H} = \mathfrak{M}$ setzen; diese und ähnliche approximative oder asymptotische Gesetze gehen leicht aus den von \emph{Dirichlet} gegebenen Principien hervor. Folgende Tafel gewährt eine Übersicht über die Häufigkeit des Vorkommens der einzelnen Classenzahlen innerhalb der Grenzen der größeren Tabelle. Die Reihen von Determinanten, für welche $\boldsymbol{H} = 1, 2, 3, 4, 5, 6, 7$ oder 8, sind für die eigentlich primitiven Formen als abgeschlossen zu betrachten, und man wird bei der Fortsetzung der Tabelle keine Determinante finden, zu welcher weniger als neun reducirte Formen gehören. Um möglichst hohe Grenzen zu ziehen, wird man die verschiedenen Fälle der Determinante einzeln betrachten müssen.

\par\Needspace{5\baselineskip}%
\Pg{41:160}%
\Keep\Sub{Eigentlich primitive Formen.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|r|l}
Die Anzahl & kommt vor & Product & bei den Determinanten $-\boldsymbol{D}$, für $\boldsymbol{D} =$ \\
\hline
1 & 2 mal & 2 & 1, 2. \\
2 & 4 -- & 8 & 3, 4, 5, 6. \\
3 & 4 -- & 12 & 7, 10, 11, 14. \\
4 & 5 -- & 20 & 8, 9, 13, 17, 22. \\
5 & 4 -- & 20 & 19, 23, 26, 29. \\
6 & 7 -- & 42 & 12, 15, 18, 25, 34, 38, 46. \\
7 & 6 -- & 42 & 16, 21, 30, 31, 37, 41. \\
8 & 5 -- & 40 & 20, 43, 53, 58, 62. \\
9 & 8 -- & 72 & 27, 28, 33, 35, 42, 47, 49, 74. \\
10 & 6 -- & 60 & 24, 39, 50, 59, 61, 86. \\
11 & 6 -- & 66 & 51, 54, 67, 71, 82, 94. \\
12 & 8 -- & 96 & 32, 57, 65, 66, 70, 73, 78, 79. \\
13 & 5 -- & 65 & 44, 52, 55, 83, 89. \\
14 & 4 -- & 56 & 36, 40, 69, 77. \\
15 & 4 -- & 60 & 45, 85, 97, 98. \\
16 & 2 -- & 32 & 56, 81. \\
17 & 6 -- & 102 & 64, 68, 87, 91, 93, 95. \\
18 & 1 -- & 18 & 76. \\
19 & 2 -- & 38 & 63, 75. \\
20 & 2 -- & 40 & 48, 88. \\
21 & 2 -- & 42 & 90, 92. \\
22 & 2 -- & 44 & 60, 100. \\
24 & 1 -- & 24 & 99. \\
26 & 1 -- & 26 & 84. \\
28 & 2 -- & 56 & 72, 80. \\
33 & 1 -- & 33 & 96. \\
\cline{1-3}
Summa & 100 -- & 1116 & \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\par\Needspace{5\baselineskip}%
\Pg{41:161}%
\Keep\Sub{Uneigentlich primitive Formen.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|r|l}
Die Anzahl & kommt vor & Product & \multicolumn{1}{c}{bei den Determinanten $-\boldsymbol{D}$, für $\boldsymbol{D} =$} \\
\hline
1 & 9 mal & 9 & 4, 6, 10, 14, 16, 18, 26, 50, 98. \\
2 & 10 - & 20 & 12, 20, 22, 24, 34, 38, 40, 64, 72, 74. \\
3 & 11 - & 33 & 28, 30, 42, 44, 46, 48, 56, 58, 62, 80, 86. \\
4 & 6 - & 24 & 36, 52, 66, 68, 82, 96. \\
5 & 7 - & 35 & 54, 70, 76, 78, 88, 92, 94. \\
6 & 3 - & 18 & 60, 90, 100. \\
7 & 1 - & 7 & 84. \\
\cline{1-3}
Summa & 47 & 146 & \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

Im Ganzen umfaßt also die Tabelle 1116 eigentliche und 146 uneigentliche Formen, zusammen 1262, so daß für die Determinanten von $-1$ bis $-100$ die Anzahl der primitiven Classen ternärer positiver Formen 1262 beträgt.

Nach vollendetem Druck vorliegender Arbeit beabsichtige ich, die Eintheilung in \emph{Genera,} über welche ich schon im 35. Bande dieses Journals ziemlich ausführlich gesprochen habe, auf die in der Tabelle enthaltenen Formen anzuwenden; diese neue Anordnung wird sehr erleichtert, wenn man Gelegenheit findet, die Formen einzeln auszuschneiden, wozu wegen der ebenfalls bedruckten Rückseite jedes Blattes mindestens zwei Exemplare erforderlich sind. --- Die Anzahl der in jedem einzelnen Genus enthaltenen Formen läßt sich ebenfalls theoretisch angeben, z. B. wenn $\boldsymbol{D} = p$ Primzahl ist, so existiren zwei Genera ($\mathfrak{G}\boldsymbol{R}p$ und $\mathfrak{G}\boldsymbol{N}p$, siehe a. a. O.), und für beide wird der Ausdruck für die Anzahl der in ihnen enthaltenen Classen von der Form
\[ \gamma h(p) + \gamma' h(2p) + \gamma'' p + \gamma''', \]
wo $\gamma$, $\gamma'$, $\gamma''$, $\gamma'''$ numerische Constanten sind, die nur vom Reste von $p \;(\mathrm{mod.}\,24)$ abhangen.

\par\Needspace{10\baselineskip}%
\Sec{§.~6.}{§ 6}

\Keep\Heading{Berechnung der Transformations-Anzahlen $\delta$.}

Der Bestimmung der Transformations-Anzahlen (siehe §.~4.), durch welche die Tabelle einen ganz neuen Zuwachs gewonnen hat, liegen folgende beiden Tafeln zu Grunde, aus welchen man leicht die das Problem der Transformation für positive ternäre Formen vollständig erschöpfenden Lehrsätze ableiten könnte, die aber gerade in der hier vorliegenden Weise am besten zum practischen Gebrauche geeignet scheinen.

\par\Needspace{5\baselineskip}%
\Pg{41:162}%
\Keep\Heading{I. \emph{Tafel für die Formen} $\begin{pmatrix} a, & a', & a''\\ +b, & +b', & +b'' \end{pmatrix}$ \emph{mit positiven unteren Coëfficienten.}}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|l|c}
\multicolumn{1}{c|}{No.} & \multicolumn{1}{c|}{Bedingungen.} & $t$ \\
\hline
$\boldsymbol{A}$ (1) & keine Bedingung & 1 \\
(2) & $a = 2b' = 2b''$ & 1 \\
(3) & $a = 2b',\ b'' = 2b$ & 1 \\
(4) & $a = 2b'',\ b' = 2b$ & 1 \\
(5) & $a' = 2b,\ b'' = 2b'$ & 1 \\
$\boldsymbol{B}$ (6) & $a = a',\ b = b'$ & 1 \\
(7) & $a' = a'',\ b' = b''$ & 1 \\
(8) & $a = 2b' = 2b'',\ a' = a''$ & 1 \\
(9) & $a = 2b' = 2b'' = 4b,\ a' = a''$ & 2 \\
(10) & $a = a' = 2b = 2b' = 2b''$ & 3 \\
$\boldsymbol{C}$ (11) & $a = a' = a'',\ b = b' = b''$ & 3 \\
(12) & $a = a' = a'' = 2b = 2b' = 2b''$ & 13
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\Heading{II. \emph{Tafel für die Formen} $\begin{pmatrix} a, & a', & a''\\ -b, & -b', & -b'' \end{pmatrix}$ \emph{mit nicht positiven unteren Coëfficienten.}}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{lr|l|c}
 & \multicolumn{1}{c|}{No.} & \multicolumn{1}{c|}{Bedingungen} & $t$ \\
\hline
 & $\boldsymbol{A}$ (1) & keine Bedingung & 1 \\
 & (2) & $a = 2b',\ b'' = 0$ & 1 \\
 & (3) & $a = 2b'',\ b' = 0$ & 1 \\
 & (4) & $a' = 2b,\ b'' = 0$ & 1 \\
$(\sigma)$ & (5) & $a = 2b' + b'',\ a' = 2b + b''$ & 1 \\
 & $\boldsymbol{B}$ (6) & $a = a',\ b = b'$ & 1 \\
 & (7) & $a' = a'',\ b' = b''$ & 1 \\
$(\sigma)$ & (8) & $a = a' = b + b' + b''$ & 1 \\
$(\sigma)$ & (9) & $a = a' = 2b = 2b',\ b'' = 0$ & 2 \\
 & (10) & $a = a' = 2b'',\ b = b' = 0$ & 3 \\
 & (11) & $a' = a'' = 2b,\ b' = b'' = 0$ & 3 \\
$(\sigma)$ & (12) & $a' = a'',\ a = 2b' + b'',\ a' = 2b + b''\Sic{311}$ & 1 \\
$(\sigma)$ & (13) & $a' = a'',\ b' = b'',\ \sigma,\ a = 3b'$ & 2 \\
 & $\boldsymbol{C}$ (14) & $a = a' = a'',\ b = b' = b''$ & 3 \\
$(\sigma)$ & (15) & $a = a' = a'',\ \sigma$ & 2 \\
$(\sigma)$ & (16) & $a = a' = a'',\ \sigma,\ b = b'$ & 2 \\
$(\sigma)$ & (17) & $a = a' = a'',\ \sigma,\ b' = b''$ & 3 \\
$(\sigma)$ & (18) & $a = a' = a'' = 3b = 3b' = 3b''$ & 6
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:163}Folgendes ist der Gebrauch dieser beiden Tafeln. Neben jeder Nummer mit Ausnahme von No. (1) befindet sich ein Complex oder eine Gruppe von Bedingungen für die Coëfficienten der reducirten Formen; mit diesen vergleicht man jede zu untersuchende Form und zwar entweder in der Tafel I. oder II., je nachdem ihre drei unteren Coëfficienten, d. h. die der doppelten Producte $2yz$, $2xz$, $2xy$, positiv sind oder nicht; für alle Gruppen von Bedingungen, welche bei der vorgelegten Form wirklich erfüllt sind, addirt man die zugehörigen Werthe von $t$; die so gefundene Summe $\EISsum t$ giebt entweder selbst den Werth von $\delta$, wenn nicht mehr als einer (also entweder keiner oder nur einer) der unteren Coëfficienten der Form den Werth Null hat, oder diese Summe ist doppelt zu nehmen oder endlich mit 4 zu multipliciren, je nachdem zwei der unteren Coëfficienten oder alle drei $= 0$ sind. Die No. (1) (keine Bedingung) in beiden Tafeln dient nur dazu, um anzuzeigen, daß selbst dann Transformationen Statt finden, wenn keine der unter den folgenden Nummern verzeichneten Bedingungen erfüllt ist, man kann also sagen, daß \emph{diese} Nummer \emph{wenigstens} immer erfüllt ist, sie ist demnach bei allen Formen ohne Weiteres immer mitzuzählen. Bei diesem Verfahren sind zum richtigen Verständniß folgende beiden Bemerkungen wohl zu beachten. 1) darf \emph{keine} Rücksicht darauf genommen werden, ob ein Complex von Bedingungen unter einem andern umfassenderen schon logisch enthalten ist, sondern die zu untersuchende Form muß mit jeder einzelnen Nummer der Tafeln verglichen werden, abgesehen davon, daß vielleicht unter den Bedingungen einer späteren Nummer die einer früheren bereits vollständig oder zum Theil begriffen sind; so enthält z. B. der Complex von Bedingungen neben No. (8) in Tafel I. die sämmtlichen Bedingungen der beiden früheren Nummern (2) und (7), denn wenn $a = 2b' = 2b''$ und $a' = a''$ ist, so kann man dies so aussprechen, daß erstlich $a' = a''$ und $b' = b''$ wie bei (7), daß zweitens $a = 2b' = 2b''$ wie bei (2), dessen ungeachtet muß für jede Form, welche der (8) genügt, auch unter (2) und (7) noch außerdem nachgesehen werden, weil die Werthe von $t$, wie aus den zu Grunde liegenden theoretischen Betrachtungen hervorgeht, sich nur auf diejenigen Transformationen beziehen, welche der Totalität der in der Nummer befindlichen Bedingungen, ohne Rücksicht auf deren Zerlegung in einzelne Partialgruppen, ihre Entstehung verdanken; von No. (1) kann man sagen, daß sie unter allen folgenden Nummern enthalten ist, und doch ist der ihr zugehörige Werth $t = 1$ bei keiner Form zu vergessen, mag dieselbe übrigens keiner oder noch so vielen der folgenden Bedingungen Genüge leisten. 2) ist zu bemerken: um von einer Form behaupten zu \Pg{41:164}können, daß irgend eine Nummer für sie Statt findet, reicht es nicht hin, daß dieselbe einer oder mehreren der unter dieser Nummer verzeichneten Bedingungen genügt, sondern die letzteren müssen sämmtlich und zu gleicher Zeit erfüllt sein; so kann es geschehen, daß eine Menge der in den Tafeln vorkommenden Bedingungen bei einer reducirten Form angetroffen werden, und doch nicht in der Weise vereinigt erscheinen, daß irgend eine der auf (1) folgenden Nummern der Form zugeschrieben werden könnte; z. B. können alle drei oberen Coëfficienten einander gleich sein, wie bei der Form $\begin{pmatrix} 7, & 7 & 7 \\ -1, & -2, & -3 \end{pmatrix}$, und doch ist nur $\delta = 1$; namentlich ist bei den Formen der ersten Art (Tafel I.) häufig einzeln $a = 2b'$ oder $a = 2b''$ oder $a' = 2b$, tritt aber außer einer von diesen keine andere Eigenschaft der Form hinzu, so ist immer nur $\delta = 1$; bei No. (1) hätte daher statt „keine Bedingung” passender und vollständiger „kein Complex von zusammengehörigen Bedingungen” geschrieben werden können, doch genügt jene kürzere Andeutung, da es mir hier nur auf ein möglichst practisches Verfahren zur Bestimmung von $\delta$ ankommt.

Die Eintheilung jeder einzelnen Tafel in $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ bezieht sich auf das Verhalten der drei oberen Coëfficienten $a$, $a'$, $a''$ und dient um die Übersicht zu erleichtern, indem z. B. jede Form, für welche $a$, $a'$, $a''$ alle drei verschieden sind, nur mit den Bedingungen unter $\boldsymbol{A}$ zu vergleichen ist, während die unter $\boldsymbol{B}$ und $\boldsymbol{C}$ ganz unberücksichtigt bleiben; sind zwei jener oberen Coëfficienten einander gleich und von dem dritten verschieden, so braucht man nur die Nummern unter $\boldsymbol{A}$ und $\boldsymbol{B}$ nachzusehen und vernachlässigt die unter $\boldsymbol{C}$ befindlichen. Einen ähnlichen Zweck hat das Zeichen $\sigma$ in der zweiten Tafel, welches die nicht sehr häufig vorkommende Bedingung $a + a' = 2(b + b' + b'')$ bei den Formen zweiter Art andeuten soll, und ist dieser Fall, wo er vorkommt, in den Tafeln ausdrücklich vorn in der ersten Verticalcolumne angezeigt, damit man diese Nummern sofort übergehen kann, wenn die zu untersuchende Form, nachdem man sie hierauf zuvor geprüft hat, der in Rede stehenden Bedingung ($\sigma$) \emph{nicht} Genüge leistet. Hiernach wird man in den meisten Fällen bei einiger Übung ganze Reihen der in den Tafeln befindlichen Nummern auf einmal verwerfen und unter den wenigen übrig bleibenden Nummern mit Leichtigkeit die brauchbaren herausfinden können.

Einige Beispiele werden diese Regeln deutlicher machen. Für die Form $\begin{pmatrix} 2, & 3, & 4 \\ -1, & 0, & 0 \end{pmatrix}$ ist keine der vorkommenden Bedingungen erfüllt, also hat man nur aus No. (1) in Tafel II. $t = 1$, da aber zwei der unteren Coëfficienten Null sind, so wird $\delta = 2$; für die Form $\begin{pmatrix} 3, & 4, & 6 \\ 2, & 1, & 1 \end{pmatrix}$ ist zwar $a' = 2b$, nämlich $4 = 2\pdot 2$, da aber \Pg{41:165}nicht $b'' = 2b'$, so ist No. (5) in I., die einzige, welche zu vergleichen man veranlaßt wird, nicht erfüllt, und man hat daher nur aus (1) $t = 1$ und $\delta = 1$. Die Form $\begin{pmatrix} 4, & 5, & 6 \\ 1, & 2, & 2 \end{pmatrix}$ ist in der Tafel I. nur mit den unter $\boldsymbol{A}$ befindlichen Nummern, und zwar außer (1), was sich von selbst versteht, mit (2), (3) und (4) zu vergleichen, denn (5) fällt aus, weil nicht $a' = 2b$, d. h. 5 nicht das Doppelte von 1 ist; jene drei Bedingungen oder Gruppen von Bedingungen sind wirklich erfüllt, also sind im Ganzen (1), (2), (3) und (4) erfüllt, daher $\EISsum t = 1 + 1 + 1 + 1 = 4$, $\delta = 4$. Für die Form $\begin{pmatrix} 2, & 5, & 8 \\ -1, & -1, & 0 \end{pmatrix}$, welche unter die Categorie der Tafel II. fällt, ist weder $(\sigma)$ erfüllt, da $1 + 1 <$ als die Hälfte von $2 + 5$, noch findet Gleichheit der oberen Coëfficienten Statt, man wird also außer (1) nur (2), (3) und (4) prüfen, und da nur (1) und (2) erfüllt sind, so ist $\EISsum t = 1 + 1$, $\delta = 2$. Für die Form $\begin{pmatrix} 2, & 2, & 3 \\ 1, & 1, & 1 \end{pmatrix}$ sind in I. (1), (2), (6) und (10) erfüllt, folglich $\EISsum t = 1 + 1 + 1 + 3$, $\delta = 6$. Für die Form $\begin{pmatrix} 4, & 5, & 5 \\ 1, & 1, & 2 \end{pmatrix}$ ist zwar $a' = a''$ und auch $a = 2b''$, ferner $b = b'$, diese drei Eigenschaften der vorliegenden Form stehen aber nicht in solcher Beziehung, daß irgend eine der auf (1) folgenden Nummern in I. anzuwenden wäre, es ist also nur $\delta = 1$. Noch füge ich kurz folgende Formen als Beispiele hinzu nebst den auf sie anzuwendenden Nummern der beiden Tafeln:
\begin{gather*}
\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix} \;\mathrm{II.}\; (1),\; (4),\; (7),\; (11),\; \EISsum t = 6,\; \delta = 2\EISsum t = 12; \\
\begin{pmatrix} 2, & 2, & 3 \\ -1, & -1, & 0 \end{pmatrix} \;\mathrm{II.}\; (1),\; (2),\; (4),\; (5),\; (6),\; (8),\; (9),\; \delta = \EISsum t \tag*{($\sigma$)} \\
= 1 + 1 + 1 + 1 + 1 + 1 + 2 = 8; \\
\begin{pmatrix} 1, & 1, & 2 \\ 0, & 0, & 0 \end{pmatrix} \;\mathrm{II.}\; (1),\; (6),\; \delta = 4\EISsum t = 4\pdot 2 = 8; \\
\begin{pmatrix} 1, & 1, & 1 \\ 0, & 0, & 0 \end{pmatrix} \;\mathrm{II.}\; (1),\; (6),\; (7),\; (14),\; \EISsum t = 1 + 1 + 1 + 3 = 6, \\
\delta = 4\EISsum t = 24; \\
\begin{pmatrix} 3, & 3, & 3 \\ 1, & 1, & 1 \end{pmatrix} \;\mathrm{I.}\; (1),\; (6),\; (7),\; (11),\; \EISsum t = 1 + 1 + 1 + 3 = 6, \\
\delta = \EISsum t = 6; \\
\begin{pmatrix} 3, & 3, & 4 \\ -1, & -1, & -1 \end{pmatrix} \;\mathrm{II.}\; (1),\; (5),\; (6),\; (8),\; \EISsum t = 4,\; \delta = 4; \tag*{($\sigma$)} \\
\begin{pmatrix} 2, & 2, & 2 \\ 1, & 1, & 1 \end{pmatrix} \;\mathrm{I.}\; (1),\; (2),\; (6),\; (7),\; (8),\; (10),\; (11),\; (12),\; \delta = \EISsum t \\
= 1 + 1 + 1 + 1 + 1 + 3 + 3 + 13 = 24; \\
\begin{pmatrix} 3, & 3, & 3 \\ -1, & -1, & -1 \end{pmatrix} \;\mathrm{II.}\; (1),\; (5),\; (6),\; (7),\; (8),\; (12),\; (13),\; (14),\; (15),\; (16), \tag*{($\sigma$)} \\
(17),\; (18),\; \delta = \EISsum t = 1 + 1 + 1 + 1 + 1 + 1 + 2 + 3 + 2 + 2 + 3 + 6 = 24.
\end{gather*}

\leavevmode \Pg{41:166}Wäre es in der That nothwendig \emph{jede} der 1262 in der größeren Tabelle enthaltenen reducirten Formen in dieser Weise mit den Bedingungen der obigen Tafeln zu vergleichen, so würde dies ein zu langwieriges, überdies einer sicheren Controle entbehrendes Geschäft sein. Glücklicherweise sind jene Bedingungen der Art, daß jede einmal untersuchte Form als Muster oder Vorbild für unendlich viele andere dienen kann, denen man sogleich ansieht, daß sie denselben Bedingungen wie jene genügen, also auch in Bezug auf ihre Transformations-Anzahl $\delta$ mit jener übereinstimmen müssen. Nachdem man z. B. für die Form $\begin{pmatrix} 2, & 2, & 3 \\ 1, & 1, & 1 \end{pmatrix}$ die Zahl $\delta = 6$ gefunden hat, so geht ohne weitere Benutzung der Tafeln hervor, daß auch für die Formen $\begin{pmatrix} 2, & 2, & 4 \\ 1, & 1, & 1 \end{pmatrix}$, $\begin{pmatrix} 2, & 2, & 5 \\ 1, & 1, & 1 \end{pmatrix}$ und allgemein für alle Formen $\begin{pmatrix} 2, & 2, & a'' \\ 1, & 1, & 1 \end{pmatrix}$, in denen $a'' > 2$ (aber nicht $= 2$) ist, $\delta = 6$ sein wird; oder nachdem man gefunden hat, daß für $\begin{pmatrix} 2, & 2, & 3 \\ 0, & 0, & -1 \end{pmatrix}$ $\delta = 12$ ist, so folgt, daß für jede Form wie $\begin{pmatrix} 2, & 2, & a'' \\ 0, & 0, & -1 \end{pmatrix}$, in welcher $a'' > 2$ ist, ebenfalls $\delta = 12$ sein muß. Da die Determinanten solcher Formen eine arithmetische Progression bilden, so sind die Formen selbst in der größeren Tabelle leicht aufzufinden und mit den ihnen zugehörigen Transformations-Anzahlen zu versehen. Es wurde also der Gebrauch obiger Tafeln nur so weit ausgedehnt, als es durchaus erforderlich war, und bis man zu Formen gelangte, welche sich in der angegebenen Weise auf frühere zurückbeziehen ließen; spätere Werthe von $\delta$ wurden theils rückwärts gehend aus früheren bestimmt, theils wurde die ganze Tabelle der Formen vom Anfange ausgehend dem Ende zu mit ganzen Reihen von solchen aus einander hervorgehenden gleichen Werthen von $\delta$ gleichsam durchzogen. Bei diesem Verfahren erreichte man außer der bedeutenden Vereinfachung der Arbeit noch einen doppelten Vortheil: einmal fand man neue Gelegenheit, die in §.~3. vorkommenden arithmetischen Reihen wiederum zu durchlaufen und sich von dem Vorhandensein jeder Form in der größeren Tabelle zu überzeugen; sodann ergab sich eine nicht besser zu wünschende Controlirung der einzelnen $\delta$, indem jeder bei der Bestimmung derselben etwa begangene Fehler an mehreren Stellen sich wiederholen mußte, also eine Übereinstimmung von $\mathfrak{M} = \EISsum \frac{1}{\delta}$ (§.~4.) mit der Theorie an allen diesen Stellen zugleich durch bloße Compensation mindestens sehr unwahrscheinlich, wenn nicht unmöglich war.

Ferner bemerke man noch die Transformations-Anzahl für einige häufig vorkommenden speciellen Arten von Formen, wie sie sich aus den obigen \Pg{41:167}Tafeln ergiebt. Für die Formen $\begin{pmatrix} a, & a', & a'' \\ 0, & 0, & 0 \end{pmatrix}$ wird, wie schon \emph{Gauß} angegeben hat, $\delta = 4$, $\delta = 8$ oder $\delta = 24$, je nachdem resp. alle drei oberen Coëfficienten ungleich, oder zwei derselben einander gleich und vom dritten verschieden, oder endlich alle drei gleich sind; in der That ist für diese Formen immer $\delta = 4\EISsum t$ zu setzen und im ersten Falle ist in Tafel I\Sic{312}. nur No. (1) erfüllt, im zweiten sind entweder die Nummern (1) und (6) oder die Nummern (1) und (7) erfüllt, im dritten gleichzeitig die Nummern (1), (6), (7) und (14). Die Formen $\begin{pmatrix} a, & a', & a'' \\ -b, & 0, & 0 \end{pmatrix}$, in denen $b$ von 0 verschieden ist, geben $\delta = 4$, so oft in der binären Form $(a', b, a'')$ entweder $a' = a''$ oder $b$ genau die Hälfte von $a'$ ist; sie geben $\delta = 12$, wenn die letzteren beiden Bedingungen vereinigt erscheinen, wie z. B. bei der Form $\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix}$ mit der Determinante $-3$, in allen übrigen Fällen $\delta = 2$; $a = a'$ ist bei diesen Formen unzulässig und widerspricht den Bedingungen der Reducirtheit. Ähnliches gilt von den Formen $\begin{pmatrix} a, & a', & a'' \\ 0, & -b', & 0 \end{pmatrix}$, $\begin{pmatrix} a, & a', & a'' \\ 0, & 0, & -b'' \end{pmatrix}$, wenn man die binären Formen $(a, b', a'')$ resp. $(a, b'', a')$ betrachtet; sollte für die Formen $\begin{pmatrix} a, & a', & a'' \\ 0, & 0, & -b'' \end{pmatrix}$ vielleicht $a' = a''$ sein, so hat dieser Umstand durchaus keinen Einfluß auf die Transformations-Anzahl. Durch diese Regeln allein werden die so zahlreichen Formen erledigt, in denen $a = 1$ ist, da nur die beiden Arten $\begin{pmatrix} 1, & a', & a'' \\ 0, & 0, & 0 \end{pmatrix}$ und $\begin{pmatrix} 1, & a', & a'' \\ -b, & 0, & 0 \end{pmatrix}$ vorkommen; noch bequemer übersieht man für diese das Resultat, wenn man bemerkt, daß für $\begin{pmatrix} 1, & 1, & a'' \\ 0, & 0, & 0 \end{pmatrix}$, wenn $a'' > 1$ ist, $\delta = 8$ wird, daß $\begin{pmatrix} 1, & a', & a'' \\ 0, & 0, & 0 \end{pmatrix}$, wo $a'$ und $a''$ beide $> 1$ sind, $\delta = 8$ oder $\delta = 4$ ergiebt, je nachdem $a' = a''$ oder von $a''$ verschieden ist, und daß endlich für die Formen $\begin{pmatrix} 1, & a' & a'' \\ -b, & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 1, & a', & a' \\ -b, & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 1, & a', & a'' \\ -\frac{1}{2}a', & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 1, & a', & a' \\ -\frac{1}{2}a', & 0 & 0 \end{pmatrix}$ resp. $\delta = 2$, $\delta = 4$, $\delta = 4$, $\delta = 12$ wird, wenn man in jeder dieser vier Formen die nicht ausdrücklich durch die Bezeichnung selbst angedeuteten Bedingungen als nicht erfüllt voraussetzt. Die ebenfalls in der Tabelle sehr häufig vorkommenden Formen mit dem ersten Coëfficienten $a = 2$ können sämmtlich nach den folgenden Vorbildern beurtheilt werden:
\begin{gather*}
\EISform{6}{2,&2,&3\\1,&1,&1}, \;
\EISform{8}{2,&2,&3\\-1,&-1.&0}, \;
\EISform{12}{2,&2,&3\\0,&0,&-1}, \;
\EISform{4}{2,&2,&3\\0,&-1,&0}, \;
\EISform{8}{2,&2,&3\\0,&0,&0}; \\
\EISform{4}{2,&3,&3\\1,&1,&1}, \;
\EISform{2}{2,&3,&3\\-1,&0,&-1}, \;
\EISform{4}{2,&3,&3\\0,&0,&-1}, \;
\EISform{4}{2,&3,&3\\-1,&0,&0};
\end{gather*}
\Pg{41:168}%
\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
\EISform{2}{2,&3,&4\\1,&1,&1}, \EISform{2}{2,&3,&4\\-1,&0,&-1}, \EISform{2}{2,&3,&4\\-1,&-1,&0}, \EISform{4}{2,&3,&4\\0,&0,&-1}, \EISform{4}{2,&3,&4\\0,&-1,&0}, \EISform{2}{2,&3,&4\\-1,&0,&0}, \EISform{4}{2,&3,&4\\0,&0,&0}; \\
\EISform{2}{2,&4,&5\\2,&1,&1}, \EISform{4}{2,&4,&5\\-2,&-1,&0}, \EISform{4}{2,&4,&5\\-2,&0,&0};
\end{gathered}$}\]
$\EISform{4}{2,&4,&4\\2,&1,&1}$, mit Ausnahme der ganz einzeln stehenden, am Anfange vorkommenden $\EISform{24}{2,&2,&2\\1,&1,&1}$ und $\EISform{12}{2,&2,&2\\0,&0,&-1}$. --- Eine weitere Vermehrung dieser Fälle bietet zwar keine theoretischen Schwierigkeiten dar, verliert aber ihren practischen Werth durch die damit verbundene Überladung des Gedächtnisses; aus dem letzteren Grunde scheint auch eine Behandlung der Formen nach Vorbildern, welche sich auf unmittelbare Anschauung stützt, einer solchen nach beschreibenden Regeln in practischer Hinsicht bei Weitem vorzuziehen.

In theoretischer Beziehung namentlich in Hinsicht auf die Bestimmung der Formen-Anzahl war mir die Eintheilung der reducirten Formen in solche, für welche $\delta = 1$, und in die übrigen, für welche $\delta > 1$, also $\delta = 2, 4, 6, 8$, 12 oder 24 ist, von Wichtigkeit; die letzteren, welche man Ausnahmeformen nennen kann, haben die sehr bemerkenswerthe Eigenthümlichkeit, die den ersteren mit $\delta = 1$ nicht zukommt, daß sie sich stets in eine, zwar nicht nothwendig reducirte, aber doch äquivalente Form von einer der beiden folgenden Arten
\[
ax^2 + \varphi \quad \mathrm{oder} \quad a(x^2 + xy) + \varphi
\]
transformiren lassen, wo $\varphi$ eine \emph{binäre} Form bedeutet, die allein die Variabeln $y$ und $z$ und nicht mehr $x$ enthält. Diese Formen entsprechen denen, welche \emph{Gauß} ancipites genannt hat, und $a$ ist, wie leicht zu sehen, bei ihnen immer ein Divisor der doppelten Determinante.

\EISrule

Möge mir erlaubt sein, zum Beschluß hier eine Bemerkung hinzuzufügen, welche sich auf \emph{unbestimmte} ternäre Formen bezieht. Für diese Formen scheint die Anzahl der zu einer Determinante gehörigen Classen einem noch einfacheren Gesetze, als bei den bestimmten (positiven, negativen Formen) zu unterliegen, wenigstens, wenn die Determinante als eine ungerade Zahl ohne quadratischen Theiler angenommen wird. Ist letztere eine ungerade Primzahl, so scheinen immer genau zwei Classen vorhanden zu sein, und besteht die Determinante aus einem Product von $\mu$ verschiedenen ungeraden Primzahlen, so scheint die Anzahl der Classen $2^{\mu}$ zu betragen.

\EISrule

\par\Needspace{10\baselineskip}%
\Pg{41:169}%
\Keep\Sec{Zweite Abtheilung.}{Zweite Abtheilung.}

\Keep\Sec{Tabelle der reducirten positiven ternären Formen nebst ihren Transformations-Anzahlen für alle Determinanten von $-1$ bis $-100$ und für die einzelne Determinante $-385$.}{Tabelle der reducirten positiven ternären Formen nebst ihren Transformations-Anzahlen für alle Determinanten von -1 bis -100 und für die einzelne Determinante -385.}

\EISrule

\Heading{I. Tabelle der eigentlich primitiven positiven ternären Formen für alle negativen Determinanten von $-1$ bis $-100$.}

\noindent\EIStabstart\begin{adjustbox}{max width=\linewidth}
\begin{tabular}{r|c|l}
$\boldsymbol{D}$ & Anzahl & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
1 & 1 & $\EISform{24}{1,&1,&1\\0,&0,&0}.$ \\
2 & 1 & $\EISform{8}{1,&1,&2\\0,&0,&0}.$ \\
3 & 2 & $\EISform{8}{1,&1,&3\\0,&0,&0}, \EISform{12}{1,&2,&2\\-1,&0,&0}.$ \\
4 & 2 & $\EISform{8}{1,&1,&4\\0,&0,&0}, \EISform{8}{1,&2,&2\\0,&0,&0}.$ \\
5 & 2 & $\EISform{8}{1,&1,&5\\0,&0,&0}, \EISform{4}{1,&2,&3\\-1,&0,&0}.$ \\
6 & 2 & $\EISform{8}{1,&1,&6\\0,&0,&0}, \EISform{4}{1,&2,&3\\0,&0,&0}.$ \\
7 & 3 & $\EISform{8}{1,&1,&7\\0,&0,&0}, \EISform{4}{1,&2,&4\\-1,&0,&0}, \EISform{6}{2,&2,&3\\1,&1,&1}.$ \\
8 & 4 & $\EISform{8}{1,&1,&8\\0,&0,&0}, \EISform{4}{1,&2,&4\\0,&0,&0}, \EISform{4}{1,&3,&3\\-1,&0,&0}, \EISform{8}{2,&2,&3\\-1,&-1,&0}.$ \\
9 & 4 & $\EISform{8}{1,&1,&9\\0,&0,&0}, \EISform{4}{1,&2,&5\\-1,&0,&0}, \EISform{8}{1,&3,&3\\0,&0,&0}, \EISform{12}{2,&2,&3\\0,&0,&-1}.$ \\
10 & 3 & $\EISform{8}{1,&1,&10\\0,&0,&0}, \EISform{4}{1,&2,&5\\0,&0,&0}, \EISform{4}{2,&2,&3\\0,&-1,&0}.$
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:170}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
11 & 3 & $\EISform{8}{1,&1,&11\\0,&0,&0}, \EISform{4}{1,&2,&6\\-1,&0,&0}, \EISform{2}{1,&3,&4\\-1,&0,&0}.$ \\
12 & 6 & $\EISform{8}{1,&1,&12\\0,&0,&0}, \EISform{4}{1,&2,&6\\0,&0,&0}, \EISform{4}{1,&3,&4\\0,&0,&0}, \EISform{12}{1,&4,&4\\-2,&0,&0}, \EISform{8}{2,&2,&3\\0,&0,&0}, \EISform{4}{2,&3,&3\\1,&1,&1}.$ \\
13 & 4 & $\EISform{8}{1,&1,&13\\0,&0,&0}, \EISform{4}{1,&2,&7\\-1,&0,&0}, \EISform{6}{2,&2,&5\\1,&1,&1}, \EISform{2}{2,&3,&3\\-1,&0,&-1}.$ \\
14 & 3 & $\EISform{8}{1,&1,&14\\0,&0,&0}, \EISform{4}{1,&2,&7\\0,&0,&0}, \EISform{2}{1,&3,&5\\-1,&0,&0}.$ \\
15 & 6 & $\EISform{8}{1,&1,&15\\0,&0,&0}, \EISform{4}{1,&2,&8\\-1,&0,&0}, \EISform{4}{1,&3,&5\\0,&0,&0}, \EISform{4}{1,&4,&4\\-1,&0,&0}, \EISform{12}{2,&2,&5\\0,&0,&-1}, \EISform{4}{2,&3,&3\\0,&0,&-1}.$ \\
16 & 7 & $\EISform{8}{1,&1,&16\\0,&0,&0}, \EISform{4}{1,&2,&8\\0,&0,&0}, \EISform{8}{1,&4,&4\\0,&0,&0}, \EISform{4}{1,&4,&5\\-2,&0,&0}, \EISform{8}{2,&2,&5\\-1,&-1,&0}, \EISform{4}{2,&3,&3\\-1,&0,&0},$ \\
 & & $\EISform{24}{3,&3,&3\\-1,&-1,&-1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:171}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
22 & 4 & $\EISform{8}{1,&1,&22\\0,&0,&0}, \EISform{4}{1,&2,&11\\0,&0,&0}, \EISform{2}{2,&3,&4\\-1,&0,&0}, \EISform{2}{2,&3,&5\\1,&1,&1}.$ \\
23 & 5 & $\EISform{8}{1,&1,&23\\0,&0,&0}, \EISform{4}{1,&2,&12\\-1,&0,&0}, \EISform{2}{1,&3,&8\\-1,&0,&0}, \EISform{2}{1,&4,&6\\-1,&0,&0}, \EISform{2}{2,&3,&5\\-1,&0,&-1}.$ \\
24 & 10 & $\EISform{8}{1,&1,&24\\0,&0,&0}, \EISform{4}{1,&2,&12\\0,&0,&0}, \EISform{4}{1,&3,&8\\0,&0,&0}, \EISform{4}{1,&4,&6\\0,&0,&0}, \EISform{4}{1,&4,&7\\-2,&0,&0}, \EISform{4}{1,&5,&5\\-1,&0,&0},$ \\
 & & $\EISform{8}{2,&2,&7\\-1,&-1,&0}, \EISform{4}{2,&3,&4\\0,&0,&0}, \EISform{4}{3,&3,&3\\0,&0,&-1}, \EISform{4}{3,&3,&4\\-1,&-1,&-1}.$ \\
25 & 6 & $\EISform{8}{1,&1,&25\\0,&0,&0}, \EISform{4}{1,&2,&13\\-1,&0,&0}, \EISform{8}{1,&5,&5\\0,&0,&0}, \EISform{6}{2,&2,&9\\1,&1,&1}, \EISform{2}{2,&3,&5\\-1,&-1,&0}, \EISform{4}{2,&3,&5\\0,&0,&-1}.$ \\
26 & 5 & $\EISform{8}{1,&1,&26\\0,&0,&0}, \EISform{4}{1,&2,&13\\0,&0,&0}, \EISform{2}{1,&3,&9\\-1,&0,&0}, \EISform{2}{1,&5,&6\\-2,&0,&0}, \EISform{4}{2,&2,&7\\0,&-1,&0}.$ \\
27 & 9 & $\EISform{8}{1,&1,&27\\0,&0,&0}, \EISform{4}{1,&2,&14\\-1,&0,&0}, \EISform{4}{1,&3,&9\\0,&0,&0}, \EISform{2}{1,&4,&7\\-1,&0,&0}, \EISform{12}{1,&6,&6\\-3,&0,&0}, \EISform{12}{2,&2,&9\\0,&0,&-1},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:172}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
32 & 12 & $\EISform{8}{1,&1,&32\\0,&0,&0},\quad \EISform{4}{1,&2,&16\\0,&0,&0},\quad \EISform{2}{1,&3,&11\\-1,&0,&0},\quad \EISform{4}{1,&4,&8\\0,&0,&0},\quad \EISform{4}{1,&4,&9\\-2,&0,&0},\quad \EISform{4}{1,&6,&6\\-2,&0,&0},$ \\
 & & $\EISform{8}{2,&2,&9\\-1,&-1,&0},\quad \EISform{2}{2,&3,&7\\1,&1,&1},\quad \EISform{4}{2,&4,&5\\-2,&0,&0},\quad \EISform{4}{3,&3,&4\\0,&0,&-1},\quad \EISform{4}{3,&3,&5\\-1,&-1,&-1},\quad \EISform{2}{3,&4,&4\\2,&1,&1}.$ \\
33 & 9 & $\EISform{8}{1,&1,&33\\0,&0,&0},\quad \EISform{4}{1,&2,&17\\-1,&0,&0},\quad \EISform{4}{1,&3,&11\\0,&0,&0},\quad \EISform{4}{1,&6,&7\\-3,&0,&0},\quad \EISform{12}{2,&2,&11\\0,&0,&-1},\quad \EISform{4}{2,&3,&6\\0,&-1,&0},$ \\
 & & $\EISform{2}{2,&3,&7\\-1,&0,&-1},\quad \EISform{2}{2,&4,&5\\-1,&0,&-1},\quad \EISform{2}{3,&3,&4\\0,&-1,&0}.$ \\
34 & 6 & $\EISform{8}{1,&1,&34\\0,&0,&0},\quad \EISform{4}{1,&2,&17\\0,&0,&0},\quad \EISform{2}{1,&5,&7\\-1,&0,&0},\quad \EISform{4}{2,&2,&9\\0,&-1,&0},\quad \EISform{2}{2,&3,&6\\-1,&0,&0},\quad \EISform{2}{2,&4,&5\\-1,&-1,&0}.$ \\
35 & 9 & $\EISform{8}{1,&1,&35\\0,&0,&0},\quad \EISform{4}{1,&2,&18\\-1,&0,&0},\quad \EISform{2}{1,&3,&12\\-1,&0,&0},\quad \EISform{2}{1,&4,&9\\-1,&0,&0},\quad \EISform{4}{1,&5,&7\\0,&0,&0},\quad \EISform{4}{1,&6,&6\\-1,&0,&0},$ \\
 & & $\EISform{4}{2,&3,&7\\0,&0,&-1},\quad \EISform{4}{2,&4,&5\\0,&0,&-1},\quad \EISform{2}{3,&4,&4\\-1,&-1,&-1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:173}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|r|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
39 & s. o. & $\EISform{12}{2,&2,&13\\0,&0,&-1},\quad \EISform{4}{2,&3,&7\\0,&-1,&0},\quad \EISform{2}{3,&3,&5\\-1,&-1,&0},\quad \EISform{2}{3,&4,&4\\1,&1,&1}.$ \\
40 & 14 & $\EISform{8}{1,&1,&40\\0,&0,&0},\quad \EISform{4}{1,&2,&20\\0,&0,&0},\quad \EISform{4}{1,&4,&10\\0,&0,&0},\quad \EISform{4}{1,&4,&11\\-2,&0,&0},\quad \EISform{4}{1,&5,&8\\0,&0,&0},\quad \EISform{4}{1,&7,&7\\-3,&0,&0},$ \\
 & & $\EISform{8}{2,&2,&11\\-1,&-1,&0},\quad \EISform{2}{2,&3,&7\\-1,&0,&0},\quad \EISform{4}{2,&3,&8\\0,&0,&-1},\quad \EISform{4}{2,&4,&5\\0,&0,&0},\quad \EISform{4}{2,&5,&5\\1,&1,&1},\quad \EISform{4}{3,&3,&5\\0,&0,&-1},$ \\
 & & $\EISform{4}{3,&3,&6\\-1,&-1,&-1},\quad \EISform{2}{3,&4,&4\\0,&-1,&-1}.$ \\
41 & 7 & $\EISform{8}{1,&1,&41\\0,&0,&0},\quad \EISform{4}{1,&2,&21\\-1,&0,&0},\quad \EISform{2}{1,&3,&14\\-1,&0,&0},\quad \EISform{2}{1,&5,&9\\-2,&0,&0},\quad \EISform{2}{1,&6,&7\\-1,&0,&0},\quad \EISform{2}{2,&4,&7\\2,&1,&1},$ \\
 & & $\EISform{1}{3,&4,&4\\-1,&0,&-1}.$ \\
42 & 9 & $\EISform{8}{1,&1,&42\\0,&0,&0},\quad \EISform{4}{1,&2,&21\\0,&0,&0},\quad \EISform{4}{1,&3,&14\\0,&0,&0},\quad \EISform{4}{1,&6,&7\\0,&0,&0},\quad \EISform{4}{2,&2,&11\\0,&-1,&0},\quad \EISform{4}{2,&3,&7\\0,&0,&0},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:174}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|r|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
45 & s. o. & $\EISform{12}{2,&2,&15\\0,&0,&-1},\quad \EISform{4}{2,&3,&8\\0,&-1,&0},\quad \EISform{4}{2,&3,&9\\0,&0,&-1},\quad \EISform{2}{2,&4,&7\\1,&1,&1},\quad \EISform{4}{2,&5,&5\\0,&0,&-1},\quad \EISform{2}{2,&5,&6\\2,&1,&1},$ \\
 & & $\EISform{8}{3,&3,&5\\0,&0,&0},\quad \EISform{1}{3,&3,&6\\0,&-1,&-1},\quad \EISform{4}{3,&4,&4\\-1,&0,&0}.$ \\
46 & 6 & $\EISform{8}{1,&1,&46\\0,&0,&0},\quad \EISform{4}{1,&2,&23\\0,&0,&0},\quad \EISform{2}{1,&5,&10\\-2,&0,&0},\quad \EISform{2}{2,&3,&8\\-1,&0,&0},\quad \EISform{2}{2,&5,&6\\-2,&0,&-1},$ \\
 & & $\EISform{1}{3,&4,&5\\-1,&-1,&-1}.$ \\
47 & 9 & $\EISform{8}{1,&1,&47\\0,&0,&0},\quad \EISform{4}{1,&2,&24\\-1,&0,&0},\quad \EISform{2}{1,&3,&16\\-1,&0,&0},\quad \EISform{2}{1,&4,&12\\-1,&0,&0},\quad \EISform{2}{1,&6,&8\\-1,&0,&0},\quad \EISform{2}{1,&7,&8\\-3,&0,&0},$ \\
 & & $\EISform{2}{2,&3,&10\\1,&1,&1},\quad \EISform{2}{2,&4,&7\\-1,&0,&-1},\quad \EISform{2}{2,&5,&6\\-2,&-1,&0}.$ \\
48 & 20 & $\EISform{8}{1,&1,&48\\0,&0,&0},\quad \EISform{4}{1,&2,&24\\0,&0,&0},\quad \EISform{4}{1,&3,&16\\0,&0,&0},\quad \EISform{4}{1,&4,&12\\0,&0,&0},\quad \EISform{4}{1,&4,&13\\-2,&0,&0},\quad \EISform{4}{1,&6,&8\\0,&0,&0}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:175}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|r|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
51 & 11 & $\EISform{8}{1,&1,&51\\0,&0,&0}$, $\EISform{4}{1,&2,&26\\-1,&0,&0}$, $\EISform{4}{1,&3,&17\\0,&0,&0}$, $\EISform{2}{1,&4,&13\\-1,&0,&0}$, $\EISform{2}{1,&5,&11\\-2,&0,&0}$, $\EISform{4}{1,&6,&10\\-3,&0,&0}$, \\
 & & $\EISform{12}{2,&2,&17\\0,&0,&-1}$, $\EISform{4}{2,&3,&9\\0,&-1,&0}$, $\EISform{2}{3,&3,&6\\0,&-1,&0}$, $\EISform{1}{3,&4,&5\\0,&-1,&-1}$, $\EISform{2}{4,&4,&5\\2,&2,&1}$. \\
52 & 13 & $\EISform{8}{1,&1,&52\\0,&0,&0}$, $\EISform{4}{1,&2,&26\\0,&0,&0}$, $\EISform{4}{1,&4,&13\\0,&0,&0}$, $\EISform{4}{1,&4,&14\\-2,&0,&0}$, $\EISform{2}{1,&7,&8\\-2,&0,&0}$, $\EISform{8}{2,&2,&13\\0,&0,&0}$, \\
 & & $\EISform{2}{2,&3,&9\\-1,&0,&0}$, $\EISform{2}{2,&3,&11\\1,&1,&1}$, $\EISform{4}{2,&4,&7\\0,&-1,&0}$, $\EISform{2}{2,&5,&6\\-2,&0,&0}$, $\EISform{2}{2,&5,&6\\-1,&0,&-1}$, $\EISform{2}{3,&3,&7\\1,&1,&1}$, \\
 & & $\EISform{1}{3,&4,&5\\-1,&0,&-1}$. \\
53 & 8 & $\EISform{8}{1,&1,&53\\0,&0,&0}$, $\EISform{4}{1,&2,&27\\-1,&0,&0}$, $\EISform{2}{1,&3,&18\\-1,&0,&0}$, $\EISform{2}{1,&6,&9\\-1,&0,&0}$, $\EISform{2}{2,&3,&11\\-1,&0,&-1}$, $\EISform{2}{2,&5,&6\\-1,&-1,&0}$, \\
 & & $\EISform{1}{3,&3,&7\\0,&-1,&-1}$, $\EISform{1}{3,&4,&5\\-1,&-1,&0}$. \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:176}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|r|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
56 & s. o. & $\EISform{4}{3,&3,&8\\-1,&-1,&-1},\ \EISform{2}{3,&4,&5\\0,&-1,&0},\ \EISform{2}{3,&4,&6\\-2,&-1,&0},\ \EISform{2}{4,&4,&5\\1,&1,&2}.$ \\
57 & 12 & $\EISform{8}{1,&1,&57\\0,&0,&0},\ \EISform{4}{1,&2,&29\\-1,&0,&0},\ \EISform{4}{1,&3,&19\\0,&0,&0},\ \EISform{4}{1,&6,&11\\-3,&0,&0},\ \EISform{12}{2,&2,&19\\0,&0,&-1},\ \EISform{4}{2,&3,&10\\0,&-1,&0},$ \\
 & & $\EISform{2}{2,&3,&12\\1,&1,&1},\ \EISform{2}{2,&5,&7\\-2,&-1,&0},\ \EISform{2}{3,&3,&7\\-1,&-1,&0},\ \EISform{2}{3,&4,&5\\-1,&0,&0},\ \EISform{1}{3,&4,&6\\-1,&-1,&-1},\ \EISform{2}{3,&5,&5\\2,&1,&1}.$ \\
58 & 8 & $\EISform{8}{1,&1,&58\\0,&0,&0},\ \EISform{4}{1,&2,&29\\0,&0,&0},\ \EISform{4}{2,&2,&15\\0,&-1,&0},\ \EISform{2}{2,&3,&10\\-1,&0,&0},\ \EISform{2}{2,&3,&12\\-1,&0,&-1},\ \EISform{2}{2,&5,&6\\-1,&0,&0},$ \\
 & & $\EISform{2}{2,&5,&7\\1,&1,&1},\ \EISform{1}{3,&5,&5\\-2,&0,&-1}.$ \\
59 & 10 & $\EISform{8}{1,&1,&59\\0,&0,&0},\ \EISform{4}{1,&2,&30\\-1,&0,&0},\ \EISform{2}{1,&3,&20\\-1,&0,&0},\ \EISform{2}{1,&4,&15\\-1,&0,&0},\ \EISform{2}{1,&5,&12\\-1,&0,&0},\ \EISform{2}{1,&6,&10\\-1,&0,&0},$ \\
 & & $\EISform{2}{1,&7,&9\\-2,&0,&0},\ \EISform{2}{2,&4,&9\\1,&1,&1},\ \EISform{2}{2,&6,&7\\3,&1,&1},\ \EISform{1}{4,&4,&5\\1,&2,&1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:177}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
62 & s. o. & $\EISform{2}{2,&5,&7\\-2,&0,&0},\quad \EISform{1}{3,&4,&6\\0,&-1,&-1}.$ \\
63 & 19 & $\EISform{8}{1,&1,&63\\0,&0,&0},\quad \EISform{4}{1,&2,&32\\-1,&0,&0},\quad \EISform{4}{1,&3,&21\\0,&0,&0},\quad \EISform{2}{1,&4,&16\\-1,&0,&0},\quad \EISform{4}{1,&6,&12\\-3,&0,&0},\quad \EISform{4}{1,&7,&9\\0,&0,&0},$ \\
 & & $\EISform{4}{1,&8,&8,\\-1,&0,&0,},\quad \EISform{2}{1,&8,&9\\-3,&0,&0},\quad \EISform{12}{2,&2,&21\\0,&0,&-1},\quad \EISform{4}{2,&3,&11\\0,&-1,&0},\quad \EISform{2}{2,&3,&13\\-1,&0,&-1},\quad \EISform{4}{2,&4,&9\\0,&0,&-1},$ \\
 & & $\EISform{2}{2,&5,&7\\-1,&-1,&0},\quad \EISform{4}{2,&5,&7\\0,&0,&-1},\quad \EISform{2}{2,&5,&8\\2,&1,&1},\quad \EISform{8}{3,&3,&7\\0,&0,&0},\quad \EISform{1}{3,&4,&6\\-1,&0,&-1},\quad \EISform{4}{3,&5,&5\\-2,&0,&0},$ \\
 & & $\EISform{2}{3,&5,&6\\-2,&-1,&-1}.$ \\
64 & 17 & $\EISform{8}{1,&1,&64\\0,&0,&0},\quad \EISform{4}{1,&2,&32\\0,&0,&0},\quad \EISform{4}{1,&4,&16\\0,&0,&0},\quad \EISform{4}{1,&4,&17\\-2,&0,&0},\quad \EISform{2}{1,&5,&13\\-1,&0,&0},\quad \EISform{8}{1,&8,&8\\0,&0,&0},$ \\
 & & $\EISform{4}{1,&8,&10\\-4,&0,&0},\quad \EISform{8}{2,&2,&17\\-1,&-1,&0},\quad \EISform{2}{2,&3,&11\\-1,&0,&0},\quad \EISform{4}{2,&4,&9\\-2,&0,&0},\quad \EISform{2}{2,&5,&8\\-2,&0,&-1},\quad \EISform{4}{3,&3,&8\\0,&0,&-1},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:178}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
67 & s. o. & $\EISform{2}{2,&5,&8\\-2,&-1,&0}, \EISform{2}{2,&5,&8\\1,&1,&1}, \EISform{2}{2,&6,&7\\2,&1,&1}, \EISform{1}{3,&5,&5\\-1,&0,&-1}, \EISform{1}{4,&5,&5\\2,&1,&2}.$ \\
68 & 17 & $\EISform{8}{1,&1,&68\\0,&0,&0}, \EISform{4}{1,&2,&34\\0,&0,&0}, \EISform{2}{1,&3,&23\\-1,&0,&0}, \EISform{4}{1,&4,&17\\0,&0,&0}, \EISform{4}{1,&4,&18\\-2,&0,&0}, \EISform{2}{1,&6,&12\\-2,&0,&0},$ \\
 & & $\EISform{2}{1,&7,&11\\-3,&0,&0}, \EISform{2}{1,&8,&9\\-2,&0,&0}, \EISform{8}{2,&2,&17\\0,&0,&0}, \EISform{2}{2,&3,&14\\-1,&0,&-1}, \EISform{4}{2,&4,&9\\0,&-1,&0}, \EISform{2}{2,&5,&7\\-1,&0,&0},$ \\
 & & $\EISform{2}{3,&3,&9\\1,&1,&1}, \EISform{2}{3,&4,&6\\0,&-1,&0}, \EISform{2}{3,&4,&7\\-2,&-1,&0}, \EISform{1}{3,&4,&7\\-1,&-1,&-1}, \EISform{6}{4,&4,&7\\2,&2,&2}.$ \\
69 & 14 & $\EISform{8}{1,&1,&69\\0,&0,&0}, \EISform{4}{1,&2,&35\\-1,&0,&0}, \EISform{4}{1,&3,&23\\0,&0,&0}, \EISform{2}{1,&5,&14\\-1,&0,&0}, \EISform{4}{1,&6,&13\\-3,&0,&0}, \EISform{2}{1,&7,&10\\-1,&0,&0},$ \\
 & & $\EISform{12}{2,&2,&23\\0,&0,&-1}, \EISform{4}{2,&3,&12\\0,&-1,&0}, \EISform{2}{2,&4,&11\\2,&1,&1}, \EISform{2}{2,&6,&7\\-2,&0,&-1}, \EISform{2}{3,&3,&8\\0,&-1,&0}, \EISform{1}{3,&3,&9\\0,&-1,&-1},$ \\
 & & $\EISform{2}{3,&4,&6\\-1,&0,&0}, \EISform{2}{4,&4,&5\\1,&1,&1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:179}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
72 & s. o. & $\EISform{4}{3,&3,&9\\0,&0,&-1}, \EISform{4}{3,&3,&10\\-1,&-1,&-1}, \EISform{4}{3,&4,&6\\0,&0,&0}, \EISform{4}{3,&4,&7\\-2,&0,&0}, \EISform{1}{3,&4,&7\\1,&1,&1}, \EISform{4}{3,&5,&5\\-1,&0,&0},$ \\
 & & $\EISform{1}{3,&5,&6\\-2,&0,&-1}, \EISform{2}{4,&4,&5\\-1,&-1,&0}, \EISform{4}{4,&4,&7\\1,&2,&2}, \EISform{8}{5,&5,&5\\-1,&-2,&-2}.$ \\
73 & 12 & $\EISform{8}{1,&1,&73\\0,&0,&0}, \EISform{4}{1,&2,&37\\-1,&0,&0}, \EISform{2}{1,&7,&11\\-2,&0,&0}, \EISform{6}{2,&2,&25\\1,&1,&1}, \EISform{2}{2,&3,&13\\-1,&-1,&0}, \EISform{2}{2,&3,&15\\-1,&0,&-1},$ \\
 & & $\EISform{2}{2,&4,&11\\1,&1,&1}, \EISform{2}{2,&5,&8\\-1,&-1,&0}, \EISform{2}{2,&5,&9\\-2,&0,&-1}, \EISform{2}{2,&7,&7\\-3,&0,&-1}, \EISform{1}{3,&4,&7\\0,&-1,&-1},$ \\
 & & $\EISform{1}{3,&5,&6\\-2,&-1,&0}.$ \\
74 & 9 & $\EISform{8}{1,&1,&74\\0,&0,&0}, \EISform{4}{1,&2,&37\\0,&0,&0}, \EISform{2}{1,&3,&25\\-1,&0,&0}, \EISform{2}{1,&5,&15\\-1,&0,&0}, \EISform{2}{1,&6,&13\\-2,&0,&0}, \EISform{2}{1,&9,&10\\-4,&0,&0},$ \\
 & & $\EISform{4}{2,&2,&19\\0,&-1,&0}, \EISform{1}{3,&4,&7\\-1,&0,&-1}, \EISform{1}{3,&5,&6\\-1,&-1,&-1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:180}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
77 & 14 & $\EISform{8}{1,&1,&77\\0,&0,&0}, \EISform{4}{1,&2,&39\\-1,&0,&0}, \EISform{2}{1,&3,&26\\-1,&0,&0}, \EISform{2}{1,&6,&13\\-1,&0,&0}, \EISform{4}{1,&7,&11\\0,&0,&0}, \EISform{4}{1,&9,&9\\-2,&0,&0},$ \\
 & & $\EISform{2}{2,&3,&16\\1,&1,&1}, \EISform{4}{2,&4,&11\\0,&0,&-1}, \EISform{2}{2,&5,&9\\-2,&-1,&0}, \EISform{4}{2,&6,&7\\0,&0,&-1}, \EISform{1}{3,&3,&10\\0,&-1,&-1},$ \\
 & & $\EISform{1}{3,&4,&7\\-1,&-1,&0}, \EISform{2}{3,&4,&7\\0,&0,&-1}, \EISform{2}{3,&5,&7\\-2,&-1,&-1}.$ \\
78 & 12 & $\EISform{8}{1,&1,&78\\0,&0,&0}, \EISform{4}{1,&2,&39\\0,&0,&0}, \EISform{4}{1,&3,&26\\0,&0,&0}, \EISform{4}{1,&6,&13\\0,&0,&0}, \EISform{4}{2,&3,&13\\0,&0,&0}, \EISform{2}{2,&3,&16\\-1,&0,&-1},$ \\
 & & $\EISform{2}{2,&5,&8\\-1,&0,&0}, \EISform{4}{2,&6,&7\\0,&-1,&0}, \EISform{2}{3,&3,&9\\0,&-1,&0}, \EISform{2}{3,&5,&6\\-2,&0,&0}, \EISform{1}{3,&5,&6\\1,&1,&1}, \EISform{2}{4,&5,&5\\2,&1,&1}.$ \\
79 & 12 & $\EISform{8}{1,&1,&79\\0,&0,&0}, \EISform{4}{1,&2,&40\\-1,&0,&0}, \EISform{2}{1,&4,&20\\-1,&0,&0}, \EISform{2}{1,&5,&16\\-1,&0,&0}, \EISform{2}{1,&8,&10\\-1,&0,&0},$ \\
 & & $\EISform{2}{1,&8,&11\\-3,&0,&0}, \EISform{6}{2,&2,&27\\1,&1,&1}, \EISform{2}{2,&3,&14\\-1,&-1,&0}, \EISform{2}{2,&5,&9\\-1,&0,&-1}, \EISform{1}{3,&4,&8\\-1,&-1,&-1},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:181}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
81 & s. o. & $\EISform{2}{1,&9,&10\\-3,&0,&0},\ \EISform{12}{2,&2,&27\\0,&0,&-1},\ \EISform{4}{2,&3,&14\\0,&-1,&0},\ \EISform{4}{2,&5,&9\\0,&0,&-1},\ \EISform{2}{2,&5,&10\\2,&1,&1},\ \EISform{2}{2,&6,&9\\3,&1,&1},$ \\
 & & $\EISform{2}{3,&4,&7\\-1,&0,&0},\ \EISform{1}{3,&5,&6\\-1,&0,&-1},\ \EISform{2}{4,&4,&7\\2,&2,&1},\ \EISform{6}{5,&5,&5\\2,&2,&2}.$ \\
82 & 11 & $\EISform{8}{1,&1,&82\\0,&0,&0},\ \EISform{4}{1,&2,&41\\0,&0,&0},\ \EISform{2}{1,&7,&13\\-3,&0,&0},\ \EISform{4}{2,&2,&21\\0,&-1,&0},\ \EISform{2}{2,&3,&14\\-1,&0,&0},\ \EISform{2}{2,&3,&17\\1,&1,&1},$ \\
 & & $\EISform{2}{2,&4,&11\\-1,&-1,&0},\ \EISform{2}{2,&5,&9\\-2,&0,&0},\ \EISform{2}{2,&5,&10\\-2,&0,&-1},\ \EISform{2}{2,&6,&7\\-1,&0,&0},\ \EISform{1}{3,&5,&6\\-1,&-1,&0}.$ \\
83 & 13 & $\EISform{8}{1,&1,&83\\0,&0,&0},\ \EISform{4}{1,&2,&42\\-1,&0,&0},\ \EISform{2}{1,&3,&28\\-1,&0,&0},\ \EISform{2}{1,&4,&21\\-1,&0,&0},\ \EISform{2}{1,&6,&14\\-1,&0,&0},$ \\
 & & $\EISform{2}{1,&7,&12\\-1,&0,&0},\ \EISform{2}{1,&9,&11\\-4,&0,&0},\ \EISform{2}{2,&3,&17\\-1,&0,&-1},\ \EISform{2}{2,&4,&13\\2,&1,&1},\ \EISform{2}{2,&5,&9\\-1,&-1,&0},$ \\
 & & $\EISform{2}{2,&7,&7\\-2,&0,&-1},\ \EISform{1}{3,&4,&8\\1,&1,&1},\ \EISform{1}{4,&5,&6\\2,&1,&2}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:182}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
85 & s. o. & $\EISform{2}{3,&5,&6\\0,&-1,&0}, \EISform{1}{3,&5,&7\\2,&1,&1}, \EISform{2}{5,&5,&5\\0,&-2,&-2}.$ \\
86 & 10 & $\EISform{8}{1,&1,&86\\0,&0,&0}, \EISform{4}{1,&2,&43\\0,&0,&0}, \EISform{2}{1,&3,&29\\-1,&0,&0}, \EISform{2}{1,&5,&18\\-2,&0,&0}, \EISform{2}{1,&6,&15\\-2,&0,&0}, \EISform{2}{1,&9,&10\\-2,&0,&0},$ \\
 & & $\EISform{2}{2,&4,&11\\-1,&0,&0}, \EISform{2}{2,&7,&8\\-3,&0,&-1}, \EISform{1}{3,&5,&7\\-2,&0,&-1}, \EISform{1}{4,&5,&6\\2,&2,&1}.$ \\
87 & 17 & $\EISform{8}{1,&1,&87\\0,&0,&0}, \EISform{4}{1,&2,&44\\-1,&0,&0}, \EISform{4}{1,&3,&29\\0,&0,&0}, \EISform{2}{1,&4,&22\\-1,&0,&0}, \EISform{4}{1,&6,&16\\-3,&0,&0}, \EISform{2}{1,&7,&13\\-2,&0,&0},$ \\
 & & $\EISform{2}{1,&8,&11\\-1,&0,&0}, \EISform{2}{1,&8,&12\\-3,&0,&0}, \EISform{12}{2,&2,&29\\0,&0,&-1}, \EISform{4}{2,&3,&15\\0,&-1,&0}, \EISform{2}{2,&3,&18\\1,&1,&1}, \EISform{2}{2,&4,&13\\1,&1,&1},$ \\
 & & $\EISform{2}{2,&5,&10\\-2,&-1,&0}, \EISform{2}{2,&7,&8\\-3,&-1,&0}, \EISform{2}{3,&3,&10\\0,&-1,&0}, \EISform{1}{3,&4,&9\\2,&1,&1}, \EISform{2}{3,&5,&6\\-1,&0,&0}.$ \\
88 & 20 & $\EISform{8}{1,&1,&88\\0,&0,&0}, \EISform{4}{1,&2,&44\\0,&0,&0}, \EISform{4}{1,&4,&22\\0,&0,&0}, \EISform{4}{1,&4,&23\\-2,&0,&0}, \EISform{4}{1,&8,&11\\0,&0,&0}, \EISform{4}{1,&8,&13\\-4,&0,&0},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:183}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
90 & s. o. & $\EISform{4}{1,&9,&10\\0,&0,&0}, \EISform{2}{1,&9,&11\\-3,&0,&0}, \EISform{4}{2,&2,&23\\0,&-1,&0}, \EISform{4}{2,&3,&15\\0,&0,&0}, \EISform{4}{2,&3,&18\\0,&0,&-1}, \EISform{4}{2,&5,&9\\0,&0,&0},$ \\
 & & $\EISform{4}{2,&5,&10\\0,&0,&-1}, \EISform{2}{2,&5,&11\\2,&1,&1}, \EISform{4}{2,&6,&9\\-3,&0,&0}, \EISform{4}{2,&7,&7\\-2,&0,&0}, \EISform{8}{3,&3,&10\\0,&0,&0}, \EISform{1}{3,&4,&9\\-1,&-1,&-1},$ \\
 & & $\EISform{4}{3,&5,&6\\0,&0,&0}, \EISform{1}{3,&6,&6\\-2,&0,&-1}, \EISform{2}{4,&5,&5\\0,&-1,&-1}.$ \\
91 & 17 & $\EISform{8}{1,&1,&91\\0,&0,&0}, \EISform{4}{1,&2,&46\\-1,&0,&0}, \EISform{2}{1,&4,&23\\-1,&0,&0}, \EISform{2}{1,&5,&19\\-2,&0,&0}, \EISform{4}{1,&7,&13\\0,&0,&0}, \EISform{4}{1,&10,&10\\-3,&0,&0},$ \\
 & & $\EISform{6}{2,&2,&31\\1,&1,&1}, \EISform{2}{2,&3,&16\\-1,&-1,&0}, \EISform{4}{2,&4,&13\\0,&0,&-1}, \EISform{2}{2,&5,&11\\-2,&0,&-1}, \EISform{2}{2,&6,&9\\-2,&0,&-1}, \EISform{4}{2,&7,&7\\0,&0,&-1},$ \\
 & & $\EISform{2}{3,&5,&8\\-2,&-1,&-1}, \EISform{2}{3,&6,&6\\-1,&-1,&-1}, \EISform{1}{4,&5,&5\\-1,&0,&-1}, \EISform{1}{4,&5,&6\\1,&1,&2}, \EISform{2}{5,&5,&5\\-1,&-1,&-2}.$ \\
92 & 21 & $\EISform{8}{1,&1,&92\\0,&0,&0}, \EISform{4}{1,&2,&46\\0,&0,&0}, \EISform{2}{1,&3,&31\\-1,&0,&0}, \EISform{4}{1,&4,&23\\0,&0,&0}, \EISform{4}{1,&4,&24\\-2,&0,&0}, \EISform{2}{1,&6,&16\\-2,&0,&0},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:184}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
94 & s. o. & $\EISform{2}{2,&5,&11\\1,&1,&1}, \EISform{2}{2,&6,&9\\-2,&-1,&0}, \EISform{2}{2,&7,&8\\-3,&0,&0}, \EISform{1}{3,&4,&9\\1,&1,&1}, \EISform{1}{4,&5,&6\\1,&2,&1}.$ \\
95 & 17 & $\EISform{8}{1,&1,&95\\0,&0,&0}, \EISform{4}{1,&2,&48\\-1,&0,&0}, \EISform{2}{1,&3,&32\\-1,&0,&0}, \EISform{2}{1,&4,&24\\-1,&0,&0}, \EISform{4}{1,&5,&19\\0,&0,&0}, \EISform{2}{1,&6,&16\\-1,&0&0},$ \\
 & & $\EISform{2}{1,&8,&12\\-1,&0,&0}, \EISform{2}{1,&8,&13\\-3,&0,&0}, \EISform{2}{1,&9,&11\\-2,&0,&0}, \EISform{4}{1,&10,&12\\-5,&0,&0}, \EISform{4}{2,&3,&19\\0,&0,&-1}, \EISform{4}{2,&5,&10\\0,&-1,&0},$ \\
 & & $\EISform{1}{3,&4,&9\\0,&-1,&-1}, \EISform{1}{3,&5,&7\\-1,&0,&-1}, \EISform{2}{3,&6,&6\\1,&1,&1}, \EISform{2}{4,&4,&7\\-1,&-1,&-1}, \EISform{2}{4,&5,&5\\0,&0,&-1}.$ \\
96 & 33 & $\EISform{8}{1,&1,&96\\0,&0,&0}, \EISform{4}{1,&2,&48\\0,&0,&0}, \EISform{4}{1,&3,&32\\0,&0,&0}, \EISform{4}{1,&4,&24\\0,&0,&0}, \EISform{4}{1,&4,&25\\-2,&0,&0}, \EISform{2}{1,&5,&20\\-2,&0,&0},$ \\
 & & $\EISform{4}{1,&6,&16\\0,&0,&0}, \EISform{2}{1,&7,&15\\-3,&0,&0}, \EISform{4}{1,&8,&12\\0,&0,&0}, \EISform{4}{1,&8,&14\\-4,&0,&0}, \EISform{4}{1,&10,&10\\-2,&0,&0}, \EISform{4}{1,&11,&11\\-5,&0,&0},$ \\
 & & $\EISform{8}{2,&2,&25\\-1,&-1,&0}, \EISform{4}{2,&3,&16\\0,&0,&0}, \EISform{4}{2,&4,&13\\-2,&0,&0}, \EISform{4}{2,&7,&7\\-1,&0,&0}, \EISform{2}{2,&7,&8\\-2,&0,&-1}, \EISform{2}{3,&3,&11\\0,&-1,&0},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:185}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
98 & s. o. & $\EISform{4}{2,&2,&25\\0,&-1,&0},\quad \EISform{2}{2,&3,&20\\-1,&0,&-1},\quad \EISform{2}{2,&4,&13\\-1,&-1,&0},\quad \EISform{2}{2,&5,&10\\-1,&0,&0},\quad \EISform{8}{2,&7,&7\\0,&0,&0},$ \\
 & & $\EISform{2}{2,&7,&9\\3,&1,&1},\quad \EISform{1}{3,&4,&10\\2,&1,&1},\quad \EISform{2}{3,&5,&7\\0,&0,&-1},\quad \EISform{1}{4,&5,&6\\-2,&0,&-1}.$ \\
99 & 24 & $\EISform{8}{1,&1,&99\\0,&0,&0},\quad \EISform{4}{1,&2,&50\\-1,&0,&0},\quad \EISform{4}{1,&3,&33\\0,&0,&0},\quad \EISform{2}{1,&4,&25\\-1,&0,&0},\quad \EISform{2}{1,&5,&20\\-1,&0,&0},$ \\
 & & $\EISform{4}{1,&6,&18\\-3,&0,&0},\quad \EISform{4}{1,&9,&11\\0,&0,&0},\quad \EISform{2}{1,&9,&12\\-3,&0,&0},\quad \EISform{4}{1,&10,&10\\-1,&0,&0},\quad \EISform{12}{2,&2,&33\\0,&0,&-1},$ \\
 & & $\EISform{4}{2,&3,&17\\0,&-1,&0},\quad \EISform{4}{2,&5,&11\\0,&0,&-1},\quad \EISform{2}{2,&5,&12\\2,&1,&1},\quad \EISform{4}{2,&6,&9\\0,&0,&-1},\quad \EISform{2}{2,&7,&9\\-3,&0,&-1},$ \\
 & & $\EISform{8}{3,&3,&11\\0,&0,&0},\quad \EISform{2}{3,&4,&9\\0,&0,&-1},\quad \EISform{1}{3,&5,&8\\2,&1,&1},\quad \EISform{1}{3,&6,&6\\-1,&0,&-1},\quad \EISform{4}{3,&6,&7\\-3,&0,&0},\quad \EISform{2}{4,&4,&7\\1,&1,&1},$ \\
 & & $\EISform{1}{4,&5,&6\\-2,&-1,&0},\quad \EISform{1}{4,&5,&7\\2,&1,&2},\quad \EISform{2}{5,&5,&5\\1,&1,&2}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\par\Needspace{5\baselineskip}%
\Pg{41:186}%
\Keep\Heading{II. Tabelle der \emph{uneigentlich} primitiven positiven ternären Formen für alle negativen Determinanten von $-2$ bis $-100$.\footnote{Für diejenigen Determinanten unter 100, welche in dieser zweiten Tabelle \emph{nicht} vorkommen, finden keine \emph{uneigentlich} primitiven Formen Statt. Es sind dies alle ungeraden Zahlen und alle ungeraden Potenzen von 2.}}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|l}
$\boldsymbol{D}$ & Anzahl & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
4 & 1 & $\EISform{24}{2,&2,&2\\1,&1,&1}.$ \\
6 & 1 & $\EISform{12}{2,&2,&2\\0,&0,&-1}.$ \\
10 & 1 & $\EISform{6}{2,&2,&4\\1,&1,&1}.$ \\
12 & 2 & $\EISform{8}{2,&2,&4\\-1,&-1,&0}, \EISform{12}{2,&2,&4\\0,&0,&-1}.$ \\
14 & 1 & $\EISform{4}{2,&2,&4\\0,&-1,&0}.$ \\
16 & 1 & $\EISform{6}{2,&2,&6\\1,&1,&1}.$ \\
18 & 1 & $\EISform{12}{2,&2,&6\\0,&0,&-1}.$ \\
20 & 2 & $\EISform{8}{2,&2,&6\\-1,&-1,&0}, \EISform{4}{2,&4,&4\\2,&1,&1}.$ \\
22 & 2 & $\EISform{4}{2,&2,&6\\0,&-1,&0}, \EISform{6}{2,&2,&8\\1,&1,&1}.$ \\
24 & 2 & $\EISform{12}{2,&2,&8\\0,&0,&-1}, \EISform{4}{2,&4,&4\\1,&1,&1}.$ \\
26 & 1 & $\EISform{2}{2,&4,&4\\-1,&0,&-1}.$ \\
28 & 3 & $\EISform{8}{2,&2,&8\\-1,&-1,&0}, \EISform{6}{2,&2,&10\\1,&1,&1}, \EISform{4}{2,&4,&4\\0,&0,&-1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\Pg{41:187}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
30 & 3 & $\EISform{4}{2,&2,&8\\0,&-1,&0}, \EISform{12}{2,&2,&10\\0,&0,&-1}, \EISform{4}{2,&4,&4\\-1,&0,&0}.$ \\
34 & 2 & $\EISform{6}{2,&2,&12\\1,&1,&1}, \EISform{2}{2,&4,&6\\2,&1,&1}.$ \\
36 & 4 & $\EISform{8}{2,&2,&10\\-1,&-1,&0}, \EISform{12}{2,&2,&12\\0,&0,&-1}, \EISform{4}{2,&4,&6\\-2,&-1,&0}, \EISform{8}{4,&4,&4\\1,&2,&2}.$ \\
38 & 2 & $\EISform{4}{2,&2,&10\\0,&-1,&0}, \EISform{2}{2,&4,&6\\1,&1,&1}.$ \\
40 & 2 & $\EISform{6}{2,&2,&14\\1,&1,&1}, \EISform{2}{2,&4,&6\\-1,&0,&-1}.$ \\
42 & 3 & $\EISform{12}{2,&2,&14\\0,&0,&-1}, \EISform{2}{2,&4,&6\\-1,&-1,&0}, \EISform{4}{2,&4,&6\\0,&0,&-1}.$ \\
44 & 3 & $\EISform{8}{2,&2,&12\\-1,&-1,&0}, \EISform{4}{2,&4,&6\\0,&-1,&0}, \EISform{2}{4,&4,&4\\1,&1,&2}.$ \\
46 & 3 & $\EISform{4}{2,&2,&12\\0,&-1,&0}, \EISform{6}{2,&2,&16\\1,&1,&1}, \EISform{2}{2,&4,&6\\-1,&0,&0}.$ \\
48 & 3 & $\EISform{12}{2,&2,&16\\0,&0,&-1}, \EISform{2}{2,&4,&8\\2,&1,&1}, \EISform{4}{2,&6,&6\\3,&1,&1}.$ \\
50 & 1 & $\EISform{6}{4,&4,&4\\-1,&-1,&-1}.$ \\
52 & 4 & $\EISform{8}{2,&2,&14\\-1,&-1,&0}, \EISform{6}{2,&2,&18\\1,&1,&1}, \EISform{4}{2,&4,&8\\-2,&-1,&0}, \EISform{2}{2,&4,&8\\1,&1,&1}.$ \\
54 & 5 & $\EISform{4}{2,&2,&14\\0,&-1,&0}, \EISform{12}{2,&2,&18\\0,&0,&-1}, \EISform{2}{2,&4,&8\\-1,&0,&-1}, \EISform{12}{2,&6,&6\\-3,&0,&0}, \EISform{6}{4,&4,&4\\1,&1,&1}.$ \\
56 & 3 & $\EISform{4}{2,&4,&8\\0,&0,&-1}, \EISform{4}{2,&6,&6\\2,&1,&1},\ \EISform{2}{4,&4,&4\\0,&-1,&-1}.$ \\
58 & 3 & $\EISform{6}{2,&2,&20\\1,&1,&1}, \EISform{2}{2,&4,&8\\-1,&-1,&0}, \EISform{2}{2,&6,&6\\-2,&0,&-1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:188}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
60 & 6 & $\EISform{8}{2,&2,&16\\-1,&-1,&0}, \EISform{12}{2,&2,&20\\0,&0,&-1}, \EISform{4}{2,&4,&8\\0,&-1,&0}, \EISform{4}{2,&6,&6\\1,&1,&1}, \EISform{4}{4,&4,&4\\0,&0,&-1}, \EISform{4}{4,&4,&6\\1,&2,&2}.$ \\
62 & 3 & $\EISform{4}{2,&2,&16\\0,&-1,&0}, \EISform{2}{2,&4,&8\\-1,&0,&0}, \EISform{2}{2,&4,&10\\2,&1,&1}.$ \\
64 & 2 & $\EISform{6}{2,&2,&22\\1,&1,&1}, \EISform{2}{2,&6,&6\\-1,&0,&-1}.$ \\
66 & 4 & $\EISform{12}{2,&2,&22\\0,&0,&-1}, \EISform{2}{2,&4,&10\\1,&1,&1}, \EISform{4}{2,&6,&6\\0,&0,&-1}, \EISform{2}{4,&4,&6\\2,&2,&1}.$ \\
68 & 4 & $\EISform{8}{2,&2,&18\\-1,&-1,&0}, \EISform{4}{2,&4,&10\\-2,&-1,&0}, \EISform{2}{2,&4,&10\\-1,&0,&-1}, \EISform{2}{4,&4,&6\\1,&1,&2}.$ \\
70 & 5 & $\EISform{4}{2,&2,&18\\0,&-1,&0}, \EISform{6}{2,&2,&24\\1,&1,&1}, \EISform{4}{2,&4,&10\\0,&0,&-1}, \EISform{4}{2,&6,&6\\-1,&0,&0}, \EISform{2}{2,&6,&8\\3,&1,&1}.$ \\
72 & 2 & $\EISform{12}{2,&2,&24\\0,&0,&-1}, \EISform{4}{2,&6,&8\\-3,&-1,&0}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:189}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & Anz. & \multicolumn{1}{c}{Reducirte positive ternäre Formen für die Determinante $-\boldsymbol{D}$.} \\
\hline
86 & 3 & $\EISform{4}{2,&2,&22\\0,&-1,&0}, \EISform{2}{2,&6,&8\\-1,&0,&-1}, \EISform{1}{4,&4,&6\\0,&-1,&-1}$. \\
88 & 5 & $\EISform{6}{2,&2,&30\\1,&1,&1}, \EISform{2}{2,&6,&8\\-1,&-1,&0}, \EISform{4}{2,&6,&8\\0,&0,&-1}, \EISform{4}{2,&8,&8\\4,&1,&1}, \EISform{2}{4,&4,&6\\-1,&-1,&0}$. \\
90 & 6 & $\EISform{12}{2,&2,&30\\0,&0,&-1}, \EISform{2}{2,&4,&12\\-1,&-1,&0}, \EISform{2}{2,&4,&14\\2,&1,&1}, \EISform{4}{2,&6,&8\\0,&-1,&0}, \EISform{4}{4,&4,&6\\0,&0,&-1}, \EISform{2}{4,&6,&6\\3,&1,&2}$, \\
92 & 5 & $\EISform{8}{2,&2,&24\\-1,&-1,&0}, \EISform{4}{2,&4,&12\\0,&-1,&0}, \EISform{2}{2,&6,&10\\3,&1,&1}, \EISform{2}{4,&4,&6\\0,&-1,&0}, \EISform{2}{4,&4,&8\\1,&1,&2}$. \\
94 & 5 & $\EISform{4}{2,&2,&24\\0,&-1,&0}, \EISform{6}{2,&2,&32\\1,&1,&1}, \EISform{2}{2,&4,&12\\-1,&0,&0}, \EISform{2}{2,&4,&14\\1,&1,&1}, \EISform{2}{2,&6,&8\\-1,&0,&0}$. \\
96 & 4 & $\EISform{12}{2,&2,&32\\0,&0,&-1}, \EISform{2}{2,&4,&14\\-1,&0,&-1}, \EISform{4}{2,&6,&10\\-3,&-1,&0}, \EISform{2}{4,&4,&8\\2,&2,&1}$. \\
98 & 1 & $\EISform{4}{2,&4,&14\\0,&0,&-1}$. \\
100 & 6 & $\EISform{8}{2,&2,&26\\-1,&-1,&0}, \EISform{6}{2,&2,&34\\1,&1,&1}, \EISform{4}{2,&4,&14\\-2,&-1,&0}, \EISform{2}{2,&6,&10\\2,&1,&1}, \EISform{4}{2,&8,&8\\3,&1,&1}, \EISform{8}{4,&6,&6\\1,&2,&2}$.
\end{tabular}\end{adjustbox}\EIStabend

\EISrule

\par\Needspace{15\baselineskip}%
\Pg{41:190}%
\Keep\Heading{Reducirte Formen für die Determinante $-385 = -5\pdot 7\pdot 11$.}

\Keep\Sub{Formen-Anzahl $= 59$.}

\Keep\Heading{15 Formen mit der Determinante $-385$, deren Transformationszahl $\delta = 1$ ist.}

\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
%
.
\end{gathered}$}\]

\Heading{25 Formen, für welche $\delta = 2$.}

\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
%
.
\end{gathered}$}\]

\Heading{17 Formen, für welche $\delta = 4$.}

\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
%
.
\end{gathered}$}\]

\Heading{Je eine für welche $\delta = 6$ resp. $\delta = 8$.}

\[ \EISform{6}{2,&2,&129\\1,&1,&1}; \quad \EISform{8}{1,&1,&385\\0,&0,&0}. \]

\begin{center}
(Im nächsten Hefte folgt ein Anhang zu diesen Tafeln.)
\end{center}

\EISrule

\Sub{Berichtigungen in dieser Arbeit.}

Seite 142 Zeile 12 v. o. \emph{lese man} oberen Coëfficienten \emph{statt} Coëfficienten

--- 162 --- 7 v. u. \emph{lese man} $b' + 2b''$ \emph{statt} $2b' + b''$, \emph{und} $2b + b'$ \emph{statt} $2b + b''$

\par\Needspace{18\baselineskip}%
\Paper{E47}{15}{Anhang zu der „Tabelle der reducirten positiven ternären quadratischen Formen, etc.” im vorigen Hefte.}{(Von Herrn Dr. \emph{G. Eisenstein,} Docent an der Universität zu Berlin.)}{}{Journal für die reine und angewandte Mathematik 41 (1851), pp.~227--242 (\emph{Mathematische Werke}, no.~37)}{Crelle 41 (1851)}{Anhang zu der „Tabelle der reducirten positiven ternären quadratischen Formen, etc.” im vorigen Hefte.}%
\EIShyph{german}%
\leavevmode \Pg{41:227}Dieser Anhang enthält als Beilagen zu der vorhergehenden Arbeit zuerst einige Tafeln, welche sich auf die Theorie der Transformation der positiven ternären Formen beziehen und theils als eine Ergänzung zu §.~6. anzusehen sind; sodann einen Versuch zu einer Tabelle der unbestimmten oder indifferenten ternären quadratischen Formen.

\par\Needspace{10\baselineskip}%
\Sec{A. Tafeln über die Häufigkeit des Vorkommens der einzelnen Transformations-Anzahlen.}{A. Tafeln über die Häufigkeit des Vorkommens der einzelnen Transformations-Anzahlen.}

\Keep\Heading{1) \emph{Eigentlich primitive Formen.}}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c}{$\delta=$} \\
 & \multicolumn{7}{c|}{\downbracefill} \\
$\boldsymbol{D}$ & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
1 & & & & & & & 1 \\
2 & & & & & 1 & & \\
3 & & & & & 1 & 1 & \\
4 & & & & & 2 & & \\
5 & & & 1 & & 1 & & \\
6 & & & 1 & & 1 & & \\
7 & & & 1 & 1 & 1 & & \\
8 & & & 2 & & 2 & & \\
9 & & & 1 & & 2 & 1 & \\
10 & & & 2 & & 1 & & \\
11 & & 1 & 1 & & 1 & & \\
12 & & & 3 & & 2 & 1 & \\
13 & & 1 & 1 & 1 & 1 & & \\
14 & & 1 & 1 & & 1 & & \\
15 & & & 4 & & 1 & 1 & \\
16 & & & 3 & & 3 & & 1 \\
17 & & 2 & 1 & & 1 & & \\
18 & & 1 & 3 & & 2 & & \\
19 & & 2 & 1 & 1 & 1 & & \\
20 & & 1 & 4 & 1 & 2 & & \\
21 & & 1 & 4 & & 1 & 1 & \\
22 & & 2 & 1 & & 1 & & \\
23 & & 3 & 1 & & 1 & & \\
24 & & & 8 & & 2 & & \\
25 & & 1 & 2 & 1 & 2 & &
\end{tabular}\end{adjustbox}\EIStabend\qquad
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c}{$\delta=$} \\
 & \multicolumn{7}{c|}{\downbracefill} \\
$\boldsymbol{D}$ & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
26 & & 2 & 2 & & 1 & & \\
27 & & 3 & 3 & & 1 & 2 & \\
28 & & 3 & 4 & & 2 & & \\
29 & 1 & 2 & 1 & & 1 & & \\
30 & & 1 & 5 & & 1 & & \\
31 & & 4 & 1 & 1 & 1 & & \\
32 & & 3 & 7 & & 2 & & \\
33 & & 3 & 4 & & 1 & 1 & \\
34 & & 3 & 2 & & 1 & & \\
35 & & 3 & 5 & & 1 & & \\
36 & & 2 & 7 & & 4 & 1 & \\
37 & 1 & 3 & 1 & 1 & 1 & & \\
38 & & 4 & 1 & & 1 & & \\
39 & & 4 & 4 & & 1 & 1 & \\
40 & & 2 & 10 & & 2 & & \\
41 & 1 & 4 & 1 & & 1 & & \\
42 & & 2 & 6 & & 1 & & \\
43 & 1 & 4 & 1 & 1 & 1 & & \\
44 & & 6 & 4 & 1 & 2 & & \\
45 & 1 & 2 & 9 & & 2 & 1 & \\
46 & 1 & 3 & 1 & & 1 & & \\
47 & & 7 & 1 & & 1 & & \\
48 & & 2 & 13 & & 4 & 1 & \\
49 & & 3 & 2 & 2 & 2 & & \\
50 & 1 & 3 & 4 & & 2 & &
\end{tabular}\end{adjustbox}\EIStabend\qquad
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c}{$\delta=$} \\
 & \multicolumn{7}{c|}{\downbracefill} \\
$\boldsymbol{D}$ & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
51 & 1 & 4 & 4 & & 1 & 1 & \\
52 & 1 & 6 & 4 & & 2 & & \\
53 & 2 & 4 & 1 & & 1 & & \\
54 & 1 & 4 & 5 & & 1 & & \\
55 & & 6 & 5 & 1 & 1 & & \\
56 & & 6 & 8 & & 2 & & \\
57 & 1 & 5 & 4 & & 1 & 1 & \\
58 & 1 & 4 & 2 & & 1 & & \\
59 & 1 & 7 & 1 & & 1 & & \\
60 & & 4 & 15 & & 2 & 1 & \\
61 & 2 & 5 & 1 & 1 & 1 & & \\
62 & 1 & 5 & 1 & & 1 & & \\
63 & 1 & 6 & 9 & & 2 & 1 & \\
64 & & 5 & 8 & & 4 & & \\
65 & 2 & 4 & 5 & & 1 & & \\
66 & & 5 & 6 & & 1 & & \\
67 & 2 & 6 & 1 & 1 & 1 & & \\
68 & 1 & 9 & 4 & 1 & 2 & & \\
69 & 1 & 7 & 4 & & 1 & 1 & \\
70 & & 6 & 5 & & 1 & & \\
71 & 2 & 7 & 1 & & 1 & & \\
72 & 2 & 4 & 18 & & 4 & & \\
73 & 2 & 7 & 1 & 1 & 1 & & \\
74 & 2 & 4 & 2 & & 1 & & \\
75 & 1 & 6 & 8 & & 2 & 2 &
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\Pg{41:228}%
\[
\begin{array}{r|c|r|r|c|c|c|c|}
 & \multicolumn{7}{c|}{\overbrace{\hspace{10em}}^{\delta =}} \\
\boldsymbol{D} & 1 & \multicolumn{1}{c|}{2} & \multicolumn{1}{c|}{4} & 6 & 8 & 12 & 24 \\
\hline
76 & 1 & 11 & 4 & & 2 & & \\
77 & 2 & 6 & 5 & & 1 & & \\
78 & 1 & 5 & 5 & & 1 & & \\
79 & 3 & 6 & 1 & 1 & 1 & & \\
80 & & 8 & 16 & & 4 & & \\
81 & 1 & 6 & 5 & 1 & 2 & 1 & \\
82 & 1 & 7 & 2 & & 1 & & \\
83 & 2 & 9 & 1 & & 1 & & \\
84 & 1 & 7 & 15 & & 2 & 1 & \\
85 & 3 & 5 & 5 & 1 & 1 & & \\
86 & 2 & 6 & 1 & & 1 & & \\
87 & 1 & 10 & 4 & & 1 & 1 & \\
88 & 2 & 8 & 8 & & 2 & &
\end{array}
\qquad\qquad
\begin{array}{r|c|r|r|c|c|c|c|}
 & \multicolumn{7}{c|}{\overbrace{\hspace{10em}}^{\delta =}} \\
\boldsymbol{D} & 1 & \multicolumn{1}{c|}{2} & \multicolumn{1}{c|}{4} & 6 & 8 & 12 & 24 \\
\hline
89 & 3 & 8 & 1 & & 1 & & \\
90 & 2 & 4 & 13 & & 2 & & \\
91 & 2 & 8 & 5 & 1 & 1 & & \\
92 & 2 & 12 & 4 & 1 & 2 & & \\
93 & 2 & 9 & 4 & & 1 & 1 & \\
94 & 2 & 7 & 1 & & 1 & & \\
95 & 2 & 9 & 5 & & 1 & & \\
96 & 1 & 7 & 23 & & 2 & & \\
97 & 3 & 9 & 1 & 1 & 1 & & \\
98 & 2 & 8 & 3 & & 2 & & \\
99 & 4 & 8 & 9 & & 2 & 1 & \\
100 & 2 & 7 & 8 & 1 & 4 & & \\
 & & & & & & &
\end{array}
\]

\Heading{2) \emph{Uneigentlich primitive Formen}.}

\[
\begin{array}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c|}{\overbrace{\hspace{10em}}^{\delta =}} \\
\boldsymbol{D} & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
4 & & & & & & & 1 \\
6 & & & & & & 1 & \\
10 & & & & 1 & & & \\
12 & & & & & 1 & 1 & \\
14 & & & 1 & & & & \\
16 & & & & 1 & & & \\
18 & & & & & & 1 & \\
20 & & & 1 & & 1 & & \\
22 & & & 1 & 1 & & & \\
24 & & & 1 & & & 1 & \\
26 & & 1 & & & & & \\
28 & & & 1 & 1 & 1 & & \\
30 & & & 2 & & & 1 & \\
34 & & 1 & & 1 & & & \\
36 & & & 1 & & 2 & 1 & \\
38 & & 1 & 1 & & & & \\
40 & & 1 & & 1 & & & \\
42 & & 1 & 1 & & & 1 & \\
44 & & 1 & 1 & & 1 & & \\
46 & & 1 & 1 & 1 & & & \\
48 & & 1 & 1 & & & 1 & \\
50 & & & & 1 & & & \\
52 & & 1 & 1 & 1 & 1 & & \\
54 & & 1 & 1 & 1 & & 2 &
\end{array}
\qquad\qquad
\begin{array}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c|}{\overbrace{\hspace{10em}}^{\delta =}} \\
\boldsymbol{D} & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
56 & & 1 & 2 & & & & \\
58 & & 2 & & 1 & & & \\
60 & & & 4 & & 1 & 1 & \\
62 & & 2 & 1 & & & & \\
64 & & 1 & & 1 & & & \\
66 & & 2 & 1 & & & 1 & \\
68 & & 2 & 1 & & 1 & & \\
70 & & 1 & 3 & 1 & & & \\
72 & & & 1 & & & 1 & \\
74 & 1 & 1 & & & & & \\
76 & & 2 & 1 & 1 & 1 & & \\
78 & & 2 & 2 & & & 1 & \\
80 & & 3 & & & & & \\
82 & & 3 & & 1 & & & \\
84 & & 1 & 4 & & 1 & 1 & \\
86 & 1 & 1 & 1 & & & & \\
88 & & 2 & 2 & 1 & & & \\
90 & & 3 & 2 & & & 1 & \\
92 & & 3 & 1 & & 1 & & \\
94 & & 3 & 1 & 1 & & & \\
96 & & 2 & 1 & & & 1 & \\
98 & & & 1 & & & & \\
100 & & 1 & 2 & 1 & 2 & & \\
 & & & & & & &
\end{array}
\]

\leavevmode \Pg{41:229}Die Zahlen der vorstehenden kleinen Tafeln, welche durch ziemlich mühsames Abzählen der einzelnen $\delta$ aus der großen Tabelle erhalten worden sind, zeigen an, \emph{wie vielen} Formen mit der am Rande befindlichen Determinante die oben über der Spalte stehende Anzahl von Transformationen zukommt. Addirt man in diesen Tafeln die von der zweiten Spalte an in einer Zeile neben einander stehenden Zahlen, so giebt die Summe die Formenzahl für die in der ersten Spalte befindliche Determinante; multiplicirt man die in der 2ten, 3ten, 4ten, 5ten, 6ten, 7ten, 8ten Spalte stehenden Zahlen resp. mit 24, 12, 6, 4, 3, 2, 1, und dividirt die Summe der Producte durch 24, so erhält man das Maaß oder die Dichtigkeit für dieselbe Determinante.

Unter den allgemeinen Sätzen, welche man aus diesen Tafeln ziehen kann, bemerke ich beispielsweise nur den einen, daß die Transformations-Anzahl $\delta = 12$ nur dann vorkommt, wenn die Determinante durch 3 theilbar ist, und zwar bei den eigentlich primitiven Formen \emph{so oft,} als es Arten giebt $\boldsymbol{D}$ auf die Form $\boldsymbol{D} = 3mn^2$ zu bringen, während $m$ ungerade und zu $n$ relative Primzahl ist, bei den uneigentlich primitiven Formen \emph{so oft,} als es Arten giebt $\boldsymbol{D}$ auf die Form $\boldsymbol{D} = 6mn^2$ zu bringen, während $n$ ungerade und zu $m$ relative Primzahl ist.

\EISrule

\Sec{B.\quad Tafeln zur Aufstellung der Substitutionen, durch welche eine reducirte positive ternäre quadratische Form in sich selbst transformirt wird.}{B. Tafeln zur Aufstellung der Substitutionen, durch welche eine reducirte positive ternäre quadratische Form in sich selbst transformirt wird.}

Durch die in §.~6. aufgestellten Tafeln ist man in Stand gesetzt, für jede reducirte Form den zugehörigen Werth von $\delta$, d. h. die \emph{Anzahl} der Substitutionen zu finden, durch welche die Form in sich selbst transformirt werden kann. Dies war genügend für die Controlirung der Tabelle der reducirten Formen durch die Bestimmung des Maaßes oder der Dichtigkeit $\EISsum\frac{1}{\delta}$. Da es jedoch in anderer Hinsicht von Wichtigkeit sein kann, \emph{die Substitutionen selbst,} und nicht bloß ihre Anzahl kennen zu lernen, so füge ich hier die vollständigeren Tafeln hinzu, welche diesem Zwecke entsprechen. Der Gebrauch der Tafeln I\,\emph{b}. und II\,\emph{b}., welche aus I\,\emph{a}. resp. II\,\emph{a}. entsprungen sind, ist bis auf die Bezeichnung der hier auftretenden Substitutions-\emph{Systeme,} von denen sogleich die Rede sein wird, ganz analog dem der Tafeln I. und II. in §.~6.; man muß wieder jeden Complex von Bedingungen, welchen die Form \Pg{41:230}Genüge leistet, einzeln in den Tafeln aufsuchen und findet dann nach und nach alle der Form zugehörigen Substitutionen. Bei tabellarischer Anordnung der Formen gelten natürlich ähnliche Vortheile wie in §.~6. Um beiläufig auch der Transformation der \emph{nicht}-reducirten Formen zu erwähnen, so kann man jede solche Form in eine reducirte transformiren, und wenn man die hierdurch gewonnene Substitution mit allen Substitutionen der reducirten Form in sich selbst und sodann mit der jener ersten reciproken Substitution zusammensetzt, so findet man alle Transformationen der vorgelegten Form in sich selbst\footnote{\emph{Seeber} war in seinem Werke über die ternären Formen der Lösung der Aufgabe, alle Substitutionen einer reducirten Form in sich selbst zu finden, außerordentlich nahe. Nachdem er nämlich zum Beweise des Satzes, daß je zwei äquivalente reducirte Formen identisch sein müssen, zwei Tabellen von Substitutionen aufgestellt hat, welche man ohne gewissen zunächst liegenden Bedingungen zu widersprechen zwischen den beiden reducirten Formen annehmen kann, begnügt er sich zu zeigen, daß die erhaltenen Substitutionen theils wegen der ferneren Bedingungen unmöglich, theils von solcher Beschaffenheit sind, daß die zweite reducirte Form mit der ersten identisch wird. Er hätte aber weiter schließen können, daß diejenigen seiner Substitutionen, welche sich nicht als unmöglich erweisen, gerade diejenigen sind, durch welche die erste Form zwar nicht in eine von ihr verschiedene, aber wohl in eine mit ihr identische, also in sich selbst übergeht. Aus diesem Gesichtspuncte betrachtet hätten die \emph{Seeber}schen Tafeln auf Seite 111 ff. und S. 159 ff. jenes Werkes sehr wohl als Grundlage bei der Lösung des hier in Rede stehenden Problems benutzt werden können, wenn nicht bei der großen Complication, mit welcher der Gegenstand behandelt wird, sehr gegründete Zweifel an der Vollzähligkeit der dort aufgeführten Fälle entstanden wären. Bei dem Zwecke, welchen sich \emph{Seeber} vorgesetzt hatte, und welcher in dem Beweise eines Satzes negativer Art bestand, war allerdings die Auslassung einiger Fälle von keiner großen Erheblichkeit, während hier, wo es sich um positive und zuverlässige Resultate handelt, eine absolute Genauigkeit erfordert wird. Es schien daher rathsam, lieber die ganze Arbeit noch einmal und in einer mehr übersichtlichen Weise von vorn anzufangen, als die \emph{Seeber}schen Tafeln zu benutzen; und in der That wurden zwei Fälle auf Seite 160 vermißt, die keinesweges unmöglich sind, nämlich nach der dortigen Bezeichnung die Fälle $(1, f, \beta)$ und $(1, f, \gamma)$. Daß übrigens der genannte Verfasser auf den hier ausgesprochenen höchst einfachen Gedanken zur Lösung des Problems der Transformation nicht verfallen ist, geht daraus hervor, daß er an einer spätern Stelle seines Werkes (No.~33) dasselbe Problem unabhängig von den reducirten Formen und in einer Weise behandelt, welche freilich nicht tiefer in das Wesen der Sache eindringt, indem z. B. aus seinen Betrachtungen, welche eher eine Auseinandersetzung als eine Lösung des Problems genannt werden können, nicht einmal hervorgeht, daß die Zahl der Transformationen immer ein Divisor von 24 sein muß. Diese Bemerkung soll jedoch keinesweges einen Tadel des \emph{Seeber}schen Werkes enthalten, dieselbe soll nur darauf hinweisen, daß in dem \emph{Seeber}schen Beweise des Satzes über die Identität zweier äquivalenten reducirten Formen, welcher durch seine Länge wahrscheinlich die meisten Mathematiker abgeschreckt hat, dem Verfasser \emph{unbewußt} die Elemente zu noch anderen sehr nützlichen Untersuchungen enthalten sind.}.

\par\Needspace{5\baselineskip}%
\Pg{41:231}%
\Keep\Heading{I. \emph{Tafeln für die Formen} $\begin{pmatrix} a, & a', & a''\\ +b, & +b', & +b'' \end{pmatrix}$ \emph{mit} \emph{positiven} \emph{unteren Coëfficienten}.}

Da bei der Transformation dieser Formen in sich selbst nur solche Substitutions-Systeme $\left(\begin{array}{lll} \alpha, & \beta, & \gamma \\ \alpha', & \beta', & \gamma' \\ \alpha'', & \beta'', & \gamma'' \end{array}\right)$ vorkommen, deren drei Verticalreihen $\left\{\begin{array}{l} \alpha \\ \alpha' \\ \alpha'' \end{array}\right.$ sowohl, als $\left\{\begin{array}{l} \beta \\ \beta' \\ \beta'' \end{array}\right.$, als $\left\{\begin{array}{l} \gamma \\ \gamma' \\ \gamma'' \end{array}\right.$ sämmtlich mit einer oder der andern der 12 folgenden Verticalreihen übereinstimmen:
\[
\begin{array}{cccccc}
(1) & (2) & (3) & (4) & (5) & (6) \\
\left\{\begin{array}{r} 1 \\ 0 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 0 \\ 1 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 0 \\ 0 \\ 1 \end{array}\right., & \left\{\begin{array}{r} 1 \\ -1 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 1 \\ 0 \\ -1 \end{array}\right., & \left\{\begin{array}{r} 0 \\ 1 \\ -1 \end{array}\right., \\
(\overline{1}) & (\overline{2}) & (\overline{3}) & (\overline{4}) & (\overline{5}) & (\overline{6}) \\
\left\{\begin{array}{r} -1 \\ 0 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 0 \\ -1 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 0 \\ 0 \\ -1 \end{array}\right., & \left\{\begin{array}{r} -1 \\ 1 \\ 0 \end{array}\right., & \left\{\begin{array}{r} -1 \\ 0 \\ 1 \end{array}\right., & \left\{\begin{array}{r} 0 \\ -1 \\ 1 \end{array}\right.,
\end{array}
\]
so soll der Raumersparniß und größeren Übersichtlichkeit wegen jede Substitution nur durch drei Ziffern angedeutet werden, welche sich auf die eben geschriebenen Verticalreihen von Substitutions-Coëfficienten beziehen; so soll z. B. das Symbol $(1, 2, 3)$ die Substitution $\left(\begin{array}{ccc} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{array}\right)$ bedeuten, das Symbol $(2, \overline{4}, 6)$ die Substitution $\left(\begin{array}{rrr} 0, & -1, & 0 \\ 1, & 1, & 1 \\ 0, & 0, & -1 \end{array}\right)$, u. s. w. Die nachstehende Tafel enthält nun, systematisch geordnet, alle Substitutionen, welche überhaupt bei den reducirten Formen dieser Art vorkommen können. Ihre Zahl ist 29 und sie vereinigen folgende Eigenschaften in sich: 1) \emph{keine} reducirte Form dieser Art kann durch eine \emph{andere} Substitution (mit der Determinante $+1$) als eine von diesen 29 in sich selbst übergehen; 2) wenn auch bei keiner Form alle diese Substitutionen vereinigt angetroffen werden, so giebt es doch für jede der Substitutionen unendlich viele reducirte Formen, welche durch sie in sich selbst transformirt werden können; 3) jede einzelne dieser 29 Substitutionen findet bei \emph{allen} solchen und \emph{nur} bei solchen reducirten Formen Statt, deren Coëfficienten den der Substitution beigesetzten Relationen Genüge leisten.

\par\Needspace{5\baselineskip}%
\Pg{41:232}%
\Keep\Heading{I \emph{a}. Tafel der möglichen Substitutionen nebst den Bedingungen zwischen den Coëfficienten, welche erforderlich und zugleich hinreichend sind, damit durch eine solche Substitution eine reducirte Form mit \emph{positiven} unteren Coëfficienten in sich selbst übergeht.}\NoteText{d. h. durch die Substitution $(1, 2, 3)$ geht \emph{jede} Form in sich selbst über.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Substitutionen. & \multicolumn{1}{c}{Bedingungen.} \\
\hline
$(1, 2, 3)$ & keine Bedingung.\NoteMark \\
$(\overline{1}, \overline{2}, \overline{5})$ & $a = 2b', \quad b'' = 2b.$ \\
$(\overline{1}, \overline{2}, \overline{6})$ & $a' = 2b, \quad b'' = 2b'.$ \\
$(\overline{1}, \overline{3}, \overline{2})$ & $a' = a'', \quad b' = b''.$ \\
$(1, 3, 4)$ & $a' = a'', \quad a = 2b' = 2b'' = 4b.$ \\
$(\overline{1}, \overline{4}, \overline{3})$ & $a = 2b'', \quad b' = 2b.$ \\
$(1, 4, 5)$ & $a = 2b' = 2b''.$ \\
$(1, 5, 2)$ & $a\Sic{313} = a'', \quad a = 2b' = 2b'' = 4b.$ \\
$(\overline{1}, \overline{5}, \overline{4})$ & $a' = a'', \quad a = 2b' = 2b''.$ \\
$(\overline{2}, \overline{1}, \overline{3})$ & $a = a', \quad b = b'.$ \\
$(2, 3, 1)$ & $a = a' = a'', \quad b = b' = b''.$ \\
$(\overline{2}, 4, \overline{6})$ & $a = a' = 2b = 2b' = 2b''.$ \\
$(2, 6, \overline{4})$ & $a = a' = a'' = 2b = 2b' = 2b''.$ \\
$(3, 1, 2)$ & $a = a' = a'', \quad b = b' = b''.$ \\
$(\overline{3}, \overline{2}, \overline{1})$ & $a = a' = a'', \quad b = b' = b''.$ \\
$(3, \overline{5}, \overline{6})$ & $a = a' = a'' = 2b = 2b' = 2b''.$ \\
$(\overline{3}, 6, 5)$ & $a = a' = a'' = 2b = 2b' = 2b''.$ \\
$(\overline{4}, \overline{1}, \overline{5})$ & $a = a' = 2b = 2b' = 2b''.$ \\
$(\overline{4}, 2, 6)$ & $a = a' = 2b = 2b' = 2b''.$ \\
\multicolumn{1}{c}{$\left.\begin{array}{c}
(4, 5, 1) \\
(4, \overline{6}, \overline{2}) \\
(5, 1, 4) \\
(5, \overline{3}, 6) \\
(\overline{5}, \overline{4}, \overline{1}) \\
(\overline{5}, \overline{6}, 3) \\
(\overline{6}, \overline{2}, 4) \\
(\overline{6}, 3, \overline{5}) \\
(6, \overline{4}, 2) \\
(6, 5, \overline{3})
\end{array}\right\}$} & $a = a' = a'' = 2b = 2b' = 2b''.$
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:233}Hieraus geht durch umgekehrte Anordnung, indem man jedesmal alle diejenigen Substitutionen zusammenfaßt, welchen derselbe Complex von Bedingungen entspricht, die folgende Tafel hervor:

\Heading{I \emph{b}. Tafel zur Aufstellung aller Transformationen, durch welche eine vorgelegte reducirte Form mit \emph{positiven} unteren Coëfficienten in sich selbst übergeht.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{l|l}
\multicolumn{1}{c|}{Bedingungen.} & \multicolumn{1}{c}{Substitutionen.} \\
\hline
Keine Bedingung: & $(1, 2, 3)$. \\
$a = 2b' = 2b''$: & $(1, 4, 5)$. \\
$a = 2b'$, $b'' = 2b$: & $(\overline{1}, \overline{2}, \overline{5})$. \\
$a = 2b''$, $b' = 2b$: & $(\overline{1}, \overline{4}, \overline{3})$. \\
$a' = 2b$, $b'' = 2b'$: & $(\overline{1}, \overline{2}, \overline{6})$. \\
$a = a'$, $b = b'$: & $(\overline{2}, \overline{1}, \overline{3})$. \\
$a\Sic{314} = a''$, $b' = b''$: & $(\overline{1}, \overline{3}, \overline{2})$. \\
$a' = a''$, $a = 2b' = 2b''$: & $(\overline{1}, \overline{5}, \overline{4})$. \\
$a' = a''$, $a = 2b' = 2b'' = 4b$: & $(1, 3, 4)$, $(1, 5, 2)$. \\
$a = a' = 2b = 2b' = 2b''$: & $(\overline{2}, 4, \overline{6})$, $(\overline{4}, \overline{1}, \overline{5})$, $(\overline{4}, 2, 6)$. \\
$a = a' = a''$, $b = b' = b''$: & $(2, 3, 1)$, $(3, 1, 2)$, $(\overline{3}, \overline{2}, \overline{1})$. \\
\multicolumn{1}{l}{$a = a' = a'' = 2b = 2b' = 2b''$:} & $\left\{\begin{array}{l} (2, 6, \overline{4}), (3, \overline{5}, \overline{6}), (\overline{3}, 6, 5), \\ (4, 5, 1), (4, \overline{6}, \overline{2}), (5, 1, 4), \\ (5, \overline{3}, 6), (\overline{5}, \overline{4}, \overline{1}), (\overline{5}, \overline{6}, 3), \\ (\overline{6}, \overline{2}, 4), (\overline{6}, 3, \overline{5}), (6, \overline{4}, 2), (6, 5, \overline{3}). \end{array}\right.$
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

Die 29 in diesen Tafeln enthaltenen Substitutionen sind nicht ohne Mühe sämmtlich so ausgewählt, daß ihre Determinante $= +1$ wird, indem die Substitutionen mit der Determinante $-1$, welche unnöthiger Weise die Zahl der Systeme verdoppeln würden, ausgeschlossen worden sind; letztere gehen übrigens aus den obigen 29 hervor, wenn man alle neun Coëfficienten der Substitutionssysteme in ihre entgegengesetzten Werthe umwandelt. Ein Beispiel der Anwendung der Tafel I \emph{b}. scheint wegen der großen Einfachheit unnöthig zu sein, und verweise ich auf die Beispiele zu II \emph{b}. für den nun folgenden zweiten Fall der reducirten Formen, so wie auf §.~6.

\par\Needspace{5\baselineskip}%
\Pg{41:234}%
\Keep\Heading{II. \emph{Tafeln für die Formen} $\begin{pmatrix} a, & a', & a''\\ -b, & -b', & -b'' \end{pmatrix}$ \emph{mit} \emph{nicht positiven} \emph{unteren Coëfficienten.}}

Da bei diesen Formen die Substitutions-Systeme nur solche Verticalreihen von Coëfficienten enthalten, welche mit einer der folgenden 14 übereinstimmen,
\[
\begin{array}{ccccccc}
(1) & (2) & (3) & (4) & (5) & (6) & (7) \\
\left\{\begin{array}{l} 1 \\ 0, \\ 0 \end{array}\right. &
\left\{\begin{array}{l} 0 \\ 1, \\ 0 \end{array}\right. &
\left\{\begin{array}{l} 0 \\ 0, \\ 1 \end{array}\right. &
\left\{\begin{array}{l} 1 \\ 1, \\ 0 \end{array}\right. &
\left\{\begin{array}{l} 1 \\ 0, \\ 1 \end{array}\right. &
\left\{\begin{array}{l} 0 \\ 1, \\ 1 \end{array}\right. &
\left\{\begin{array}{l} 1 \\ 1, \\ 1 \end{array}\right. \\[2ex]
(\overline{1}) & (\overline{2}) & (\overline{3}) & (\overline{4}) & (\overline{5}) & (\overline{6}) & (\overline{7}) \\
\left\{\begin{array}{r} -1 \\ 0, \\ 0 \end{array}\right. &
\left\{\begin{array}{r} 0 \\ -1, \\ 0 \end{array}\right. &
\left\{\begin{array}{r} 0 \\ 0, \\ -1 \end{array}\right. &
\left\{\begin{array}{r} -1 \\ -1, \\ 0 \end{array}\right. &
\left\{\begin{array}{r} -1 \\ 0, \\ -1 \end{array}\right. &
\left\{\begin{array}{r} 0 \\ -1, \\ -1 \end{array}\right. &
\left\{\begin{array}{r} -1 \\ -1, \\ -1 \end{array}\right.
\end{array}
\]
so sollen, ähnlich wie oben, die Substitutionen durch Symbole mit drei Ziffern aus der Reihe $1, 2, \EISdots{3}$ bis $7$ und $\overline{1}, \overline{2}, \EISdots{3}$ bis $\overline{7}$ vorgestellt werden, welche sich auf die jetzt geltenden, eben aufgestellten Combinationen von Substitutions-Coëfficienten beziehen, so daß z. B. $(1, 2, \overline{7})$ das Substitutions-System $\begin{pmatrix} 1, & 0, & -1 \\ 0, & 1, & -1 \\ 0, & 0, & -1 \end{pmatrix}$ bedeutet u. s. w.

\Heading{II \emph{a}. Tafel der möglichen Substitutionen nebst den Bedingungen zwischen den Coëfficienten, welche erforderlich und zugleich hinreichend sind, damit durch eine solche Substitution eine reducirte Form mit \emph{nicht positiven} unteren Coëfficienten in sich selbst übergeht.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Substitutionen. & \multicolumn{1}{c}{Bedingungen.} \\
\hline
$(1, 2, 3)$ & keine Bedingung. \\
$(1, \overline{2}, \overline{5})$ & $a = 2b'$, $b'' = 0$. \\
$(\overline{1}, 2, \overline{6})$ & $a' = 2b$, $b'' = 0$. \\
$(\overline{1}, \overline{2}, 7)$ & $a = 2b' + b''$, $a' = 2b + b''$. \\
$(\overline{1}, \overline{3}, \overline{2})$ & $a' = a''$, $b' = b''$. \\
$(1, 3, \overline{6})$ & $a' = a'' = 2b$, $b' = b'' = 0$.
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}\NoteText{Der Buchstabe $\sigma$ bedeutet der Kürze halber so wie in §.~6. die Bedingung $a + a' = 2(b + b' + b'')$.}

\begin{EIStable}
\Pg{41:235}\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Substitutionen. & \multicolumn{1}{c}{Bedingungen.} \\
\hline
$(1, 3, \overline{7})$ & $a' = a''$, $b' = b''$, $\sigma$,\NoteMark{} $a = 3b'$. \\
$(1, \overline{4}, \overline{3})$ & $a = 2b''$, $b' = 0$. \\
$(1, 6, \overline{2})$ & $a' = a'' = 2b$, $b' = b'' = 0$. \\
$(\overline{1}, \overline{6}, 3)$ & $a' = a'' = 2b$, $b' = b'' = 0$. \\
$(1, \overline{7}, 2)$ & $a' = a''$, $b' = b''$, $\sigma$, $a = 3b'$. \\
$(\overline{1}, 7, \overline{3})$ & $a' = a''$, $b' = b''$, $\sigma$, $a = 3b'$. \\
$(\overline{2}, \overline{1}, \overline{3})$ & $a = a'$, $b = b'$. \\
$(2, \overline{1}, 5)$ & $a = a' = 2b = 2b'$, $b'' = 0$. \\
$(\overline{2}, 1, 6)$ & $a = a' = 2b = 2b'$, $b'' = 0$. \\
$(2, 1, \overline{7})$ & $a = a'$, $\sigma$. \\
$(2, 3, 1)$ & $a = a' = a''$, $b = b' = b''$. \\
$(\overline{2}, \overline{3}, 7)$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(2, \overline{4}, 3)$ & $a = a' = 2b''$, $b = b' = 0$. \\
$(\overline{2}, 7, \overline{1})$ & $a = a' = a''$, $\sigma$, $b' = b''$. \\
$(2, \overline{7}, 3)$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(3, 1, 2)$ & $a = a' = a''$, $b = b' = b''$. \\
$(\overline{3}, \overline{1}, 7)$ & $a = a' = a''$, $\sigma$, $b' = b''$. \\
$(\overline{3}, \overline{2}, \overline{1})$ & $a = a' = a''$, $b = b' = b''$. \\
$(3, 2, \overline{7})$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(3, \overline{7}, 1)$ & $a = a' = a''$, $\sigma$. \\
$(\overline{3}, 7, \overline{2})$ & $a = a' = a''$, $\sigma$, $b = b'$. \\
$(4, \overline{1}, 3)$ & $a = a' = 2b''$, $b = b' = 0$. \\
$(\overline{4}, 2, \overline{3})$ & $a = a' = 2b''$, $b = b' = 0$. \\
$(7, \overline{1}, \overline{2})$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(\overline{7}, 1, 3)$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(\overline{7}, 2, 1)$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(7, \overline{2}, \overline{3})$ & $a = a' = a''$, $\sigma$, $b' = b''$. \\
$(7, \overline{3}, \overline{1})$ & $a = a' = a''$, $\sigma$, $b = b'$. \\
$(\overline{7}, 3, 2)$ & $a = a' = a''$, $\sigma$.
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:236}Außer den hier aufgestellten 35 Substitutionen müssen aber, was in der Tabelle I. nicht der Fall ist, noch diejenigen zugelassen werden, welche aus ihnen entspringen, indem man den sämmtlichen sechs in irgend zwei Verticalreihen des Substitutions-Systems befindlichen Coëfficienten entgegengesetztes Vorzeichen ertheilt; doch treten für diese neuen 105 Substitutionen noch folgende sehr einfache Bedingungen hinzu. Ist nämlich $(p, q, r)$ eine der in der Tafel vorkommenden Substitutionen, so müssen für die Substitution $(\overline{p}, \overline{q}, r)$ außer den der Substitution $(p, q, r)$ entsprechenden in der Tafel angegebenen Bedingungen noch die beiden $b = b' = 0$, für die Substitution $(\overline{p}, q, \overline{r})$ noch die Bedingungen $b = b'' = 0$, und für die Substitution $(p, \overline{q}, \overline{r})$ noch die Bedingungen $b' = b'' = 0$ hinzugefügt werden, wobei rücksichtlich der Bezeichnung zu bemerken ist, daß ein bereits über einer Ziffer befindliches Minuszeichen durch ein neu hinzugesetztes --- wieder aufgehoben werden soll. So sind z. B., damit eine reducirte Form durch die Substitution $(\overline{3}, \overline{2}, \overline{1})$, welche in der Tafel vorkommt, in sich selbst übergehe, die Bedingungen $a = a' = a''$, $b = b' = b''$ erforderlich und hinreichend, und es ist nicht nöthig, daß irgend einer der drei unteren Coëfficienten $b$, $b'$ oder $b''$ verschwinde; soll aber die Substitution $(3, 2, \overline{1})$ anwendbar sein, so genügt nicht die Gleichheit der oberen und die der unteren Coëfficienten, sondern es muß außerdem $b = b' = 0$ also freilich auch $b'' = 0$ sein; für die Substitution $(3, \overline{2}, 1)$ muß $b = b'' = 0$ also auch $b' = 0$, endlich für die Substitution $(\overline{3}, 2, 1)$ muß $b' = b'' = 0$ also auch $b = 0$ sein, so daß eine reducirte Form wie $\begin{pmatrix} a, & a, & a \\ b, & b, & b \end{pmatrix}$ in Betreff der vier Substitutionen $(\overline{3}, \overline{2}, \overline{1})$, $(3, 2, \overline{1})$, $(3, \overline{2}, 1)$, $(\overline{3}, 2, 1)$ entweder durch alle vier oder nur durch die erste derselben in sich selbst übergeht, je nachdem $b = 0$ oder von Null verschieden ist. Die Substitutionen der Tafel sind in Bezug auf ihre Vorzeichen nach einem solchen Princip ausgewählt worden, daß die angegebenen Regeln stets gültig bleiben. So durfte in dem eben ausgeführten Beispiele von den vier einander entsprechenden und nur durch die Vorzeichen verschiedenen Substitutionen mit der Determinante $+1$ nur die Substitution $(\overline{3}, \overline{2}, \overline{1})$ in die Tafel aufgenommen werden, weil sie die einzige ist, welche auf Formen wie $\begin{pmatrix} a, & a, & a \\ b, & b, & b \end{pmatrix}$ \emph{unter allen Umständen} anwendbar bleibt. In gewissen Fällen war die Wahl zwischen zweien der vier zusammengehörigen Substitutionen gleichgültig, nämlich dann, wenn die hinzutretenden \Pg{41:237}Bedingungen $b = b' = 0$ oder $b = b'' = 0$ oder $b' = b'' = 0$ schon von selbst unter den Bedingungen der Tafel enthalten sind, wie z. B. bei den Substitutionen $(1, 6, \overline{2})$, $(\overline{1}, \overline{6}, 3)$, $(2, \overline{4}, 3)$ u. s. w., welche durch resp. $(1, \overline{6}, 2)$, $(\overline{1}, 6, \overline{3})$, $(\overline{2}, 4, 3)$ u. s. w. in der Tafel hätten ersetzt werden können. --- Daß, außer den theils in der Tafel befindlichen, theils durch die angegebene Zeichen-Änderung aus ihnen hervorgehenden 140 Substitutionen mit der Determinante $+1$, fernere 140 Substitutionen mit der Determinante $-1$ als sich von selbst verstehend auch hier gänzlich ausgeschlossen werden, wird gewiß Billigung finden.

Aus der vorhergehenden Tafel erhält man durch umgekehrte Anordnung, nämlich durch Zusammenfassen derjenigen Substitutionen, welchen derselbe Complex von Bedingungen entspricht, die folgende:

\Heading{II \emph{b}. Tafel zur Aufstellung aller Transformationen, durch welche eine reducirte Form mit \emph{nicht positiven} unteren Coëfficieuten\Sic{315} in sich selbst übergeht.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{l|l}
\multicolumn{1}{c|}{Bedingungen.} & \multicolumn{1}{c}{Substitutionen.} \\
\hline
Keine Bedingung. & $(1, 2, 3)$. \\
$a = 2b'$, $b'' = 0$: & $(1, \overline{2}, \overline{5})$. \\
$a = 2b''$, $b' = 0$: & $(1, \overline{4}, \overline{3})$. \\
$a' = 2b$, $b'' = 0$: & $(\overline{1}, 2, \overline{6})$. \\
$a = 2b' + b''$, $a' = 2b + b''$: & $(\overline{1}, \overline{2}, 7)$. \\
$a = a'$, $b = b'$: & $(\overline{2}, \overline{1}, \overline{3})$. \\
$a' = a''$, $b' = b''$: & $(\overline{1}, \overline{3}, \overline{2})$. \\
$a = a'$, $\sigma$ (d. h. $a + a' = 2(b + b' + b'')$): & $(2, 1, \overline{7})$. \\
$a = a' = 2b = 2b'$, $b'' = 0$: & $(2, \overline{1}, 5)$, $(\overline{2}, 1, 6)$. \\
$a = a' = 2b''$, $b = b' = 0$: & $(2, \overline{4}, 3)$, $(4, \overline{1}, 3)$, $(\overline{4}, 2, \overline{3})$. \\
$a' = a'' = 2b$, $b' = b'' = 0$: & $(1, 3, \overline{6})$, $(1, 6, \overline{2})$, $(\overline{1}, \overline{6}, 3)$. \\
$a' = a''$, $b' = b''$, $\sigma$, $a = 3b'$: & $(1, 3, \overline{7})$, $(1, \overline{7}, 2)$, $(\overline{1}, 7, \overline{3})$. \\
$a = a' = a''$, $b = b' = b''$: & $(2, 3, 1)$, $(3, 1, 2)$, $(\overline{3}, \overline{2}, \overline{1})$. \\
$a = a' = a''$, $\sigma$: & $(3, \overline{7}, 1)$, $(\overline{7}, 3, 2)$. \\
$a = a' = a''$, $\sigma$, $b = b'$: & $(\overline{3}, 7, \overline{2})$, $(7, \overline{3}, \overline{1})$. \\
$a = a' = a''$, $\sigma$, $b' = b''$: & $(\overline{2}, 7, \overline{1})$, $(\overline{3}, \overline{1}, 7)$, $(7, \overline{2}, \overline{3})$. \\
\multicolumn{1}{l}{$a = a' = a'' = 3b = 3b' = 3b''$:} & $\left\{\begin{array}{l} (\overline{2}, \overline{3}, 7),\ (2, \overline{7}, 3),\ (3, 2, \overline{7}), \\ (7, \overline{1}, \overline{2}),\ (\overline{7}, 1, 3),\ (\overline{7}, 2, 1). \end{array}\right.$ \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:238}Für den Fall, daß zwei der unteren Coëfficienten der Form verschwinden, verdoppelt sich die Zahl der aus dieser Tafel hervorgehenden Transformationen; jeder aus der Tafel erhaltenen Substitution muß dann eine zweite entsprechende hinzugefügt werden, welche aus ihr dadurch abgeleitet wird, daß man, wenn $b = b' = 0$ ist, die sechs Coëfficienten der ersten und zweiten Verticalreihe, wenn $b = b'' = 0$ ist, die sechs Coëfficienten der 1ten und 3ten Verticalreihe, wenn $b' = b'' = 0$ ist, die sechs Coëfficienten der 2ten und 3ten Verticalreihe des Substitutionssystems mit entgegengesetzten Vorzeichen annimmt, wobei es ganz gleichgültig ist, ob jene Bedingungen ($b = b' = 0$ u. s. w.) schon unter denen der Tafel begriffen sind, oder nicht. Für den Fall, daß alle drei unteren Coëfficienten verschwinden, also $b = b' = b'' = 0$ ist, liefert die Tafel nur den vierten Theil der Substitutionen, und die übrigen werden erhalten, indem man nach und nach und immer gleichzeitig sowohl in der 1ten und 2ten, als in der 1ten und 3ten, als auch endlich in der 2ten und 3ten Verticalreihe der Substitutions-Systeme die angegebene Zeichenänderung vornimmt. --- Zwei Beispiele werden nicht überflüssig sein, um den Gebrauch der Tafeln zu erläutern. Um alle Substitutionen der Form $\begin{pmatrix} 3, & 3, & 4 \\ -1, & -1, & -1 \end{pmatrix}$ in sich selbst zu finden, muß man die für sie stattfindenden Relationen (Bedingungen) zwischen den Coëfficienten: $a = a'$, $b = b'$, $b' = b''$, $a + a' = 2(b + b' + b'')\;(\sigma)$, zum Gebrauch der Tafel in folgende Gruppen zerlegen:
\begin{EIStable}
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}l@{\quad}l@{}}
ohne Rücksicht auf die Bedingungen erhält man die Substitution & $(1, 2, 3)$, \\
die Gruppe $a = 2b' + b''$, $a' = 2b + b''$ liefert \quad - \quad - \quad - & $(\overline{1}, \overline{2}, 7)$, \\
die Gruppe $a = a'$, $b = b'$ liefert \EISdots{4} \quad - \quad - \quad - & $(\overline{2}, \overline{1}, \overline{3})$, \\
die Gruppe $a = a'$, $\sigma$ liefert \EISdots{6} \quad - \quad - \quad - & $(2, 1, \overline{7})$,
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}
also geht die vorgelegte Form durch jede der vier Substitutionen
\[
\begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{pmatrix}, \quad
\begin{pmatrix} -1, & 0, & 1 \\ 0, & -1, & 1 \\ 0, & 0, & 1 \end{pmatrix}, \quad
\begin{pmatrix} 0, & -1, & 0 \\ -1, & 0, & 0 \\ 0, & 0, & -1 \end{pmatrix}, \quad
\begin{pmatrix} 0, & 1, & -1 \\ 1, & 0, & -1 \\ 0, & 0, & -1 \end{pmatrix}
\]
mit der Determinante $+1$ und nur durch diese in sich selbst über, insofern es überflüssig erscheint, die vier Substitutionen mit der Determinante $-1$, welche aus jenen durch Zeichenänderung sämmtlicher \emph{neun} Substitutions-Coëfficienten hervorgehen, noch besonders vorzuführen. Für die Form $\begin{pmatrix} 1, & 4, & 5 \\ -2, & 0, & 0 \end{pmatrix}$ ergiebt sich, außer der evidenten Substitution $(1, 2, 3)$, aus der Gruppe von \Pg{41:239}Bedingungen $a' = 2b$, $b'' = 0$ noch die Substitution $(\overline{1}, 2, \overline{6})$; da aber $b' = b'' = 0$ ist, so müssen diesen beiden aus der Tafel erhaltenen die beiden folgenden $(1, \overline{2}, \overline{3})$, $(\overline{1}, \overline{2}, 6)$ hinzugefügt werden, so daß die Form $\begin{pmatrix} 1, & 4, & 5 \\ -2, & 0, & 0 \end{pmatrix}$ und jede Form wie $\begin{pmatrix} 1, & 4, & a'' \\ -2, & 0, & 0 \end{pmatrix}$, in der $a'' > 4$ ist, durch jede der vier Substitutionen mit der Determinante $+1$:
\[ \begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{pmatrix}, \quad \begin{pmatrix} -1, & 0, & 0 \\ 0, & 1, & -1 \\ 0, & 0, & -1 \end{pmatrix}, \quad \begin{pmatrix} 1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & -1 \end{pmatrix}, \quad \begin{pmatrix} -1, & 0, & 0 \\ 0, & -1, & 1 \\ 0, & 0, & 1 \end{pmatrix} \]
und \emph{nur} durch diese in sich selbst transformirt werden kann.

\EISrule

\Sec{C. Versuch einer Tabelle der nicht äquivalenten unbestimmten (indifferenten) ternären quadratischen Formen für die Determinanten ohne quadratischen Theiler unter 20.}{C. Versuch einer Tabelle der nicht äquivalenten unbestimmten (indifferenten) ternären quadratischen Formen für die Determinanten ohne quadratischen Theiler unter 20.}\NoteText{Die in zweiter Zeile stehenden Formen für die \emph{geraden} Determinanten sind die \emph{uneigentlich} primitiven.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Determinante. & \multicolumn{1}{c}{Indifferente ternäre quadratische Formen.} \\
\hline
1 & $\begin{pmatrix} 0, & 0, & 1 \\ 0, & 0, & 1 \end{pmatrix}$. \\
2 & $\begin{pmatrix} 0, & 1, & 2 \\ 0, & 0, & 1 \end{pmatrix}$, \\
 & $\begin{pmatrix} 0, & 0, & 2 \\ 0, & 0, & 1 \end{pmatrix}$.\NoteMark \\
3 & $\begin{pmatrix} 0, & 0, & 3 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 1, & -3 \\ 0, & 0, & 0 \end{pmatrix}$. \\
5 & $\begin{pmatrix} 0, & 0, & 5 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 2, & -2 \\ 1, & 0, & 0 \end{pmatrix}$. \\
6 & $\begin{pmatrix} 0, & 1, & 6 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 1, & -6 \\ 0, & 0, & 0 \end{pmatrix}$, \\
 & $\begin{pmatrix} 0, & 0, & 6 \\ 0, & 0, & 1 \end{pmatrix}$. \\
7 & $\begin{pmatrix} 0, & 0, & 7 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 1, & -7 \\ 0, & 0, & 0 \end{pmatrix}$. \\
10 & $\begin{pmatrix} 0, & 1, & 10 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 2, & -5 \\ 0, & 0, & 0 \end{pmatrix}$, \\
 & $\begin{pmatrix} 0, & 0, & 10 \\ 0, & 0, & 1 \end{pmatrix}$.
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\begin{EIStable}
\Pg{41:240}\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Determinante. & \multicolumn{1}{c}{Indifferente ternäre quadratische Formen.} \\
\hline
11 & $\begin{pmatrix} 0, & 0, & 11 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 1, & -11 \\ 0, & 0, & 0 \end{pmatrix}.$ \\
13 & $\begin{pmatrix} 0, & 0, & 13 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 2, & -6 \\ 1, & 0, & 0 \end{pmatrix}.$ \\
14 & $\begin{pmatrix} 0, & 1, & 14 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 1, & -14 \\ 0, & 0, & 0 \end{pmatrix},$ \\
 & $\begin{pmatrix} 0, & 0, & 14 \\ 0, & 0, & 1 \end{pmatrix}.$ \\
15 & $\begin{pmatrix} 0, & 0, & 15 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 1, & -15 \\ 0, & 0, & 0 \end{pmatrix},\ \begin{pmatrix} 1, & -3, & 5 \\ 0, & 0, & 0 \end{pmatrix},\ \begin{pmatrix} 1, & 3, & -5 \\ 0, & 0, & 0 \end{pmatrix}.$ \\
17 & $\begin{pmatrix} 0, & 0, & 17 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} -1, & 3, & 6 \\ 1, & 0, & 0 \end{pmatrix}.$ \\
19 & $\begin{pmatrix} 0, & 0, & 19 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 1, & -19 \\ 0, & 0, & 0 \end{pmatrix}.$
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

Bei der Construction dieser kleinen Tabelle, welche noch während des Druckes vorliegender Abhandlung hinzugefügt worden ist, bestand die eigentliche Arbeit in dem strengen Nachweise, daß die hier aufgestellten Formen wirklich erschöpfend sind, d. h. daß jede andere unbestimmte Form mit derselben Determinante in eine von ihnen transformirt werden kann; denn daß sie selbst alle untereinander nicht-äquivalent sind, geht unmittelbar daraus hervor, daß sie sämmtlich in verschiedene \emph{Genera} (vergl. im 35ten Bande dieses Journals S. 125 ff.) gehören. Indem ich mir die Auseinandersetzung der hierbei angewandten eigenthümlichen Vortheile vorbehalte, bemerke ich nur, daß obige Formen als Repräsentanten der sie enthaltenden Classen immer so ausgewählt sind, daß ihr erster Coëfficient mit der absolut kleinsten durch die Form darstellbare\Sic{316} Zahl zusammenfällt. Was namentlich diejenigen Formen betrifft, durch welche \emph{Null} darstellbar ist und deren Repräsentanten oben in der Tabelle die erste Stelle einnehmen, so zeigt man durch eine einfache Reduction (vergl. \emph{Gauss} Disq. arithm. S. 317 der französischen Übersetzung), daß jede solche Form in eine äquivalente von folgender Art
\[ \begin{pmatrix} 0, & a', & a'' \\ b, & 0, & b'' \end{pmatrix} \]
transformirt werden kann, in welcher der erste und fünfte Coëfficient $= 0$ sind\footnote{Es kann dies als ein specieller Fall eines von \emph{Jacobi} neuerdings aufgestellten Satzes angesehen werden, daß man nämlich jede quadratische Form mit beliebig vielen Variabeln in eine äquivalente transformiren kann, in welcher alle Glieder fehlen, bis auf die Quadrate und die Producte je zweier unmittelbar auf einander folgenden Variabeln.}, \Pg{41:241}so daß die Determinante $\varDelta$ einfach $= a'' b''^2$ wird, während überdies $a'$ und $b$ noch besonderen Grenzbedingungen in Bezug auf $a''$ und $b''$ unterworfen werden können. Enthält die Determinante $\varDelta$ keine quadratischen Theiler, so muß $b'' = 1$, $a'' = \varDelta$ sein, und alle jene Formen reduciren sich dann für ein ungerades $\varDelta$ auf die einzige $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$, und für ein gerades $\varDelta$ auf die beiden $\begin{pmatrix} 0, & 1, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$. Bezeichnet man durch $\boldsymbol{F}$ die zugeordnete dieser Formen, so stellt $\boldsymbol{F}$ die Zahl $+1$ dar, es ist daher $\boldsymbol{F}$ quadratischer Rest zu allen in $\varDelta$ aufgehenden Primfactoren. Andrerseits folgt leicht aus dem von \emph{Legendre} aufgestellten Satze über die Lösbarkeit der unbestimmten Gleichung
\[ ax^2 + a'y^2 + a''z^2 = 0, \]
und aus der Entwicklung, welche \emph{Gauß} diesem Satze gegeben hat, daß umgekehrt \emph{Null} durch jede ternäre Form $f$ darstellbar ist, deren Determinante keinen quadratischen Theiler enthält, und für welche $\boldsymbol{F}\boldsymbol{R}\varDelta$, also $\boldsymbol{F}$ zu sämmtlichen Primfactoren von $\varDelta$ quadratischer Rest ist. Diese Bemerkung in Verbindung mit dem vorhergehenden Resultate, daß für einen ungeraden Werth von $\varDelta$ ohne quadratischen Theiler alle Formen, durch welche Null darstellbar ist, auf die einzige $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$ reducirt werden können, führte zu dem merkwürdigen Satze,

„\emph{daß für jede ungerade Determinante $\varDelta$ ohne quadratischen Theiler dasjenige \textit{Genus} unbestimmter ternärer quadratischer Formen, welchem die sämmtlichen in $\boldsymbol{F}\boldsymbol{R}\varDelta$ enthaltenen zugeordneten Charactere entsprechen, immer überhaupt nur \textit{eine einzige} Classe von Formen enthält, welche durch die Form $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$ oder auch durch die ihr äquivalente Form $\begin{pmatrix} 1, & -1, & \varDelta \\ 0, & 0, & 0 \end{pmatrix} = x^2 - y^2 + \varDelta z^2$ repräsentirt wird}\footnote{Für ein gerades $\varDelta$ ohne quadratischen Theiler existiren zwei solcher \emph{genera}, ein eigentlich primitives und ein uneigentlich primitives, welche ebenfalls jedes immer nur eine einzige Classe enthalten, ersteres die Classe der Form $\begin{pmatrix} 0, & 1, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$, letzteres die Classe der Form $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$.}. \Pg{41:242}Aus diesem (streng bewiesenen) Satze ergab sich die am Schlusse der ersten Abtheilung ausgesprochene Vermuthung, welche wenigstens durch die obigen allerdings nicht sehr zahlreichen Beispiele keine Widerlegung findet, daß auch die übrigen \emph{Genera} für eine solche Determinante nur \emph{eine} Classe von Formen enthalten, also die Zahl der Classen mit der Zahl der \emph{Genera} $= 2^{\mu}$ übereinstimmen möchte. Ist z. B. die Determinante eine ungerade Primzahl $\varDelta = p$, so existiren überhaupt nur 2 \emph{Genera} mit den zugeordneten Characteren $\boldsymbol{F}\boldsymbol{R}p$ und $\boldsymbol{F}\boldsymbol{N}p$, und für das erstere $\boldsymbol{F}\boldsymbol{R}p$ ist durch das Vorhergehende bereits bewiesen, daß es nur \emph{eine} Classe enthält; dasselbe wäre also nur noch für das zweite \emph{Genus} nachzuweisen; ist $p \equiv 3 \;(\mathrm{mod.}\,4)$, so enthält dieses zweite \emph{Genus} jedenfalls die Form $f = \begin{pmatrix} 1, & 1, & -p \\ 0, & 0, & 0 \end{pmatrix}$ mit der zugeordneten $\boldsymbol{F} = \begin{pmatrix} p, & p, & -1 \\ 0, & 0, & 0 \end{pmatrix}$, so daß für eine solche Primzahl nur die Frage bleibt, ob wirklich jede Form, für welche $\boldsymbol{F}\boldsymbol{N}p$ oder $-\boldsymbol{F}\boldsymbol{R}p$, jener $x^2 + y^2 - pz^2$ äquivalent ist. Die genauere Ergründung des hier angeregten schwierigen Problems muß jedoch ferneren Untersuchungen vorbehalten bleiben.

\par\Needspace{20\baselineskip}%
\Paper{E48}{}{Über eine neue Gattung zahlentheoretischer Functionen, welche von zwei Elementen abhängen und durch gewisse lineare Functional-Gleichungen definirt werden.}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1850, pp.~36--42 (\emph{Mathematische Werke}, no.~38)}{Berlin academy, Bericht 1850}{Über eine neue Gattung zahlentheoretischer Functionen, welche von zwei Elementen abhängen und durch gewisse lineare Functional-Gleichungen definirt werden.}%
\EIShyph{german}%
\leavevmode \Pg{B1850:36}Hierauf theilte Hr. \emph{Dirichlet} den folgenden Aufsatz des Hrn.~\emph{Eisenstein} mit, welchen die Klasse in den Monatsbericht einzurücken beschloß.

\leavevmode \Pg{B1850:37}Seit man bei dem Begriffe der Funktion, von der Nothwendigkeit der analytischen Zusammensetzung abgehend, das Wesen derselben in die tabellarische Zusammenstellung einer Reihe von zugehörigen Werthen mit den Werthen des oder der (mehrerer) Variabeln zu setzen anfing, war es möglich, auch solche Funktionen unter diesen Begriff mit aufzunehmen, welche aus Bedingungen arithmetischer Natur entspringend nur für ganze Werthe oder nur für gewisse aus der natürlichen Zahlenreihe hervorgehende Werthe und Werth-Combinationen der in ihnen vorkommenden Variabeln einen bestimmten Sinn erhalten, während sie für die Zwischenwerthe entweder unbestimmt und willkürlich oder ohne alle Bedeutung bleiben.

Untersuchungen über die höheren Reciprocitätsgesetze für Potenzreste mit beliebigem Exponenten führten den Verfasser auf eine neue Gattung solcher zahlentheoretischen Funktionen, welche von zwei Elementen abhängen und durch gewisse lineare Funktional-Gleichungen definirt werden, deren Auflösung, auch abgesehen von ihrem Gebrauche in der Theorie der höheren Potenzreste, als das erste Beispiel dieser Art hinreichendes Interresse\Sic{317} für eine besondere Mittheilung darzubieten scheint. Die Bedingungen, welchen die zu behandelnde Funktion genügen soll, sind die folgenden:
\begin{gather*}
f(m, n) = f(m, m + n) + f(m + n, n), \ \text{wenn} \ m + n \lessgtr \lambda; \tag*{1)} \\
f(m, n) = n, \ \text{wenn} \ m + n = \lambda; \tag*{2)} \\
f(m, n) = 0, \ \text{wenn} \ m + n > \lambda, \tag*{3)}
\end{gather*}
in denen $m$ und $n$ als positive ganze Zahlen vorausgesetzt werden, und $\lambda$ eine gegebene ungerade Primzahl bedeutet.

Die recurrirende Bildung der Werthe einer solchen Funktion, welche für die numerische Berechnung derselben wichtig ist, geschieht unmittelbar nach den Definitionsgleichungen und zwar am bequemsten wenn man von dem größten Werthe der Summe $m + n$ der beiden Variabeln aus- und zu immer kleineren Werthen dieser Summe zurückgeht. Das Tableau der Werthe der Funktion $f(m, n)$ wird z. B. für $\lambda = 13$ bei quadratischer Anordnung und wenn man nur diejenigen Werthe von $m$ und $n$ aufnimmt, die $< \lambda$ sind:
\Pg{B1850:38}%
\[
\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c}
\multicolumn{1}{r}{} & \multicolumn{12}{l}{n =} \\
 & 1 & 2 & 3 & 4 & 5 & 6 & 7b & 8 & 9 & 10 & 11 & 12 \\
\cline{2-13}
m = 1 & 0 & 6 & 12 & 9 & 5 & 5 & 12 & 12 & 12 & 12 & 12 & 12 \\
\hline
2 & 7 & 0 & 6 & 0 & 11 & 0 & 11 & 0 & 11 & 0 & 11 & 0 \\
\hline
3 & 1 & 7 & 0 & 10 & 5 & 0 & 10 & 0 & 0 & 10 & 0 & 0 \\
\hline
4 & 4 & 0 & 3 & 0 & 9 & 0 & 0 & 0 & 9 & 0 & 0 & 0 \\
\hline
5 & 8 & 2 & 8 & 4 & 0 & 0 & 0 & 8 & 0 & 0 & 0 & 0 \\
\hline
6 & 8 & 0 & 0 & 0 & 0 & 0 & 7 & 0 & 0 & 0 & 0 & 0 \\
\hline
7a & 1 & 2 & 3 & 0 & 0 & 6 & oc & 0 & 0 & 0 & 0 & 0 \\
\hline
8 & 1 & 0 & 0 & 0 & 5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
\hline
9 & 1 & 2 & 0 & 4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
\hline
10 & 1 & 0 & 3 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
\hline
11 & 1 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
\hline
12 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0
\end{array}
\]
Nachdem hier alle Felder jenseits der von links unten nach rechts oben führenden und die Zahlen $1, 2, 3 \EISdots{4}\, \lambda - 1$ in schräger Richtung enthaltenden Diagonalreihe mit Nullen ausgefüllt waren, wurden die Zahlen der übrigen Felder in \emph{der} Ordnung nach (1.) berechnet, daß man allmählig die jener Diagonalreihe parallelen Transversalreihen durchlief, und die in ihnen enthaltenen Zahlen aus bereits vorhandenen zusammensetzte, bis man endlich an der Ecke links oben anlangte; so entsprangen z. B. die Zahlen der Transversalreihe $ab$, nämlich $8, 2, 3, 10, 11, 5$ durch Addition aus den Zahlen der beiden Reihen $ac$ und $cb$, indem man jener ($ac$) von links nach rechts und gleichzeitig dieser ($cb$) von unten nach oben folgend, nach und nach $1 + 7 = 8$, $2 + 0 = 2$, $3 + 0 = 3$, $0 + 10 = 10$, $0 + 11 = 11$, $6 + 12 = 18 \equiv 5 \;(\mathrm{mod}\,13)$ erhielt. Die Natur der Probleme, bei denen diese Funktion eine Rolle spielt, gestattet, die Vielfachen von $\lambda$ bei der Bildung obiger Zahlen fortzulassen und nur die Reste $(\mathrm{mod}\,\lambda)$ beizubehalten. Zur Controllirung der Rechnung dient die Bemerkung, daß immer $f(m, n) + f(n, m) \equiv 0 \;(\mathrm{mod}\,\lambda)$ ist.

Viel schwieriger als diese unmittelbar aus der Definition hervorgehende recurrirende Bildungsweise war die Auffindung des independenten Gesetzes der Funktion $f(m, n)$ d. h. die eigentliche Lösung obiger Funktionalgleichungen. Haben $m$ und $n$ irgend einen gemeinschaftlichen Theiler $> 1$, so ergiebt sich \Pg{B1850:39}leicht mit Beachtung des Umstandes, daß auch die Summe $m + n$ diesen Theiler enthält, daß dann immer $f(m, n) = 0$ sein wird. Interessanter als dieser Nebenfall zeigt sich der Hauptfall, wenn $m$ zu $n$ relative Primzahl ist. Das auf diesen bezügliche Resultat soll hier aufgestellt und sodann durch wirkliches Einsetzen in die Gleichungen (1.), (2.) und (3.) verificirt werden, da die Analyse, welche zu demselben geführt hat, sich weniger für eine kurzgefaßte Mittheilung eignet.

Sind $m^\circ$, $n^\circ$ die kleinsten Lösungen der unbestimmten Gleichung
\[ \tag*{4)} n m^\circ - m n^\circ = 1, \]
bezeichnet ferner $r$ alle ganze Zahlen, welche der Ungleichheit
\[ \tag*{5)} \frac{n^\circ}{n} < \frac{r}{\lambda} < \frac{m^\circ}{m} \]
Genüge leisten, so wird
\[ \tag*{6)} f(m, n) = \EISsum \frac{1}{r} \;(\mathrm{mod}\,\lambda), \]
wo die Summation sich auf die eben definirten Werthe von $r$ bezieht, und die Nenner in den Brüchen $\frac{1}{r}$ vermittelst $\mathrm{mod}\,\lambda$ fortzuschaffen sind, so daß also nach der Bezeichnung von \emph{Gauß} in Disq. Arithm. $f(m, n) =$ der Summe der numeri socii derjenigen Glieder eines Restensystems $(\mathrm{mod}\,\lambda)$ wird, welche zwischen den Grenzen $\frac{n^\circ}{n}\lambda$ und $\frac{m^\circ}{m}\lambda$ liegen.

Die zu leistende Verification dieses Resultates ergiebt sich in Bezug auf die Gleichung 1) unmittelbar daraus, daß $m^\circ, n^\circ$ resp. in $m^\circ$, $m^\circ + n^\circ$ übergehen, wenn bei unverändertem $m$ das zweite Element $n$ der Funktion in $m + n$ verwandelt wird, daß aus $m^\circ$, $n^\circ$ resp. $m^\circ + n^\circ$, $n^\circ$ wird, wenn umgekehrt bei unverändertem $n$ statt des ersten Elementes $m + n$ geschrieben wird, indem 4) auch auf die beiden folgenden Arten dargestellt werden kann:
\begin{gather*}
(m + n)\, m^\circ - m\,(m^\circ + n^\circ) = 1,\\
n\,(m^\circ + n^\circ) - (m + n)\, n^\circ = 1,
\end{gather*}
und daraus, daß ferner, dem entsprechend das Intervall von $\frac{n^\circ}{n}$ bis $\frac{m^\circ}{m}$ für die Werthe von $\frac{r}{\lambda}$ in die beiden Theil-Intervalle von $\frac{n^0}{n}$ bis $\frac{m^0 + n^0}{m + n}$ und von $\frac{m^0 + n^0}{m + n}$ bis $\frac{m^0}{m}$ zerlegt werden kann, \Pg{B1850:40}welche letzteren auf die Summation in 6) bezogen die Werthe von $f(m + n, n)$ resp. $f(m, m + n)$ liefern. Die Verification für die 2) ergiebt sich daraus, daß, wenn $m + n = \lambda$ ist, bei der eben angegebenen Zerlegung des Intervalls von $\frac{n^0}{n}$ bis $\frac{m^0}{m}$, an der Trennungsstelle der Bruch $\frac{m^0 + n^0}{m + n} = \frac{r}{\lambda}$ mit dem Nenner $\lambda$ erscheint, für welchen $r = m^\circ + n^\circ$ also wegen $n\,(m^\circ + n^{\circ}) - \lambda n^\circ = 1$, was aus 4) hervorgeht, $\frac{1}{r} \equiv n \;(\mathrm{mod}\,\lambda)$ wird, und daß dieser Bruch zugleich der einzige mit dem Nenner $\lambda$ ist, der sich innerhalb jenes Intervalles befindet; für 3) endlich daraus daß sich, wie aus der Theorie der Kettenbrüche bekannt, zwischen den Grenzen $\frac{n^0}{n}$ und $\frac{m^0}{m}$ \emph{kein einziger} Bruch von der Form $\frac{r}{\lambda}$ befinden kann, dessen Nenner $\lambda$ von $m + n$ an Größe übertroffen wird. Diese Verification vertritt vollkommen die Stelle eines Beweises, da die Funktion $f(m, n)$, wie aus der recurrirenden Bildungsweise erhellt, durch 1), 2), 3) vollkommen bestimmt und für alle positiven ganzen Werthe von $m$ und $n$ gegeben ist, also eine Funktion, von der man a posteriori nachweisen kann, daß sie jenen Bedingungen genügt, die einzig richtige sein muß.

Auf dieselbe Art kann man zeigen, daß die Summe $\EISsum F(r')$, in der $r'$ den Inbegriff der Werthe von $\frac{1}{r} \;(\mathrm{mod}\,\lambda) < \lambda$ bedeutet, und die Summation durch dieselbe Ungleichheit 5) beschränkt wird, eine Funktion darstellt, welche den Bedingungen 1) und 3) Genüge leistet, während an Stelle von 2) die allgemeinere $f(m, n) = F(n)$ für den Fall $m + n = \lambda$ zu setzen ist; $F(n)$ ist eine beliebige aber gegebene Funktion eines Variabeln. Diese Resultate erleiden nur eine geringe Modification, wenn statt der Primzahl $\lambda$ eine beliebige zusammengesetzte Zahl gewählt wird; die Werthe von $r$ sind dann außer der Ungleichheit 5) nur noch der Beschränkung zu unterwerfen, mit jener Zahl keinen gemeinschaftlichen Theiler zu haben, welche für eine Primzahl $\lambda$ von selbst erfüllt ist.

Der Werth von $f(1, 2)$ der durch 6) gegebenen Funktion oder wenigstens sein Rest $(\mathrm{mod}\,\lambda)$ läßt sich durch wirkliche Summation auf eine sehr einfache Form bringen. Da für diesen \Pg{B1850:41}speciellen Fall $m = 1$, $n = 2$, also $m^{\circ} = 1$, $n^{\circ} = 1$, wird, so hat man nach 6) zunächst $f(1, 2) \equiv \EISsum \frac{1}{r}$, wo die Summation sich von $r = \frac{1}{2}(\lambda - 1\Sic{318})$ bis $r = \lambda - 1$ erstreckt; diese Summe läßt sich leicht so umformen, daß
\[ f(1,2) \equiv 1 - \frac{1}{2} + \frac{1}{3} - \frac{1}{4} + \EISdots{3} + \frac{1}{\lambda - 2} - \frac{1}{\lambda - 1} \;(\mathrm{mod}\,\lambda) \]
erhalten wird. Da nun allgemein
\begin{align*}
u - \frac{u^2}{2} + \frac{u^3}{3} - \frac{u^4}{4} + \EISdots{3} + \frac{u^{\lambda-2}}{\lambda - 2} - \frac{u^{\lambda-1}}{\lambda - 1} & \\
\equiv \frac{(1 + u)^{\lambda} - 1 - u^{\lambda}}{\lambda} \;(\mathrm{mod}\,\lambda), &
\end{align*}
wie man sich sofort durch die binomische Entwicklung von $(1 + u)^{\lambda}$ überzeugen kann, so kommt, wenn man $u = 1$ setzt, $f(1,2) \equiv \dfrac{(1 + 1)^{\lambda} - 1 - 1}{\lambda} \equiv \dfrac{2^{\lambda} - 2}{\lambda} \;(\mathrm{mod}\,\lambda)$. Dieses Resultat für die specielle Combination $m = 1$, $n = 2$ konnte um so weniger übergangen werden, da es bei den Untersuchungen über die höheren Reciprocitätsgesetze eine besonders wichtige Anwendung fand. Unter den mancherlei bei dieser Gelegenheit anzuknüpfenden Betrachtungen wird nur auf die durch die Congruenz $u^{\lambda-1} \equiv 1 + \lambda u' \;(\mathrm{mod}\,\lambda^2)$ gegebene Funktion $u' = \Lambda(u)$ aufmerksam gemacht, welche die Eigenschaften der Logarithmen theilt, indem $\Lambda(uv) \equiv \Lambda(u) + \Lambda(v) \;(\mathrm{mod}\,\lambda)$, $\Lambda(u^m) \equiv m\Lambda(u) \;(\mathrm{mod}\,\lambda)$ u. s. w.; für diese Funktion ist ferner $\Lambda(u + \lambda v) \equiv \Lambda(u) - \frac{v}{u} \;(\mathrm{mod}\,\lambda)$ und sie ändert sich nicht, wenn $u$ um Vielfache von $\lambda^2$ wächst; alle Lösungen der Congruenz $x^{\lambda-1} \equiv 1 \;(\mathrm{mod}\,\lambda^2)$ sind in der Formel $x \equiv u + \lambda u \Lambda(u) \;(\mathrm{mod}\,\lambda^2)$ enthalten, wo man $u$ beliebig positiv und $< \lambda$ annehmen kann. Nach diesen Eigenschaften ist es leicht, die Function $\Lambda(u)$ zu berechnen und zugleich die von Jacobi im 3ten Bande des Crelleschen Journals Seite 302 aufgestellte Tabelle zu construiren und fortzusetzen.

Die besondere Beschaffenheit der Formel 1), nach welcher statt der beiden Elemente $m, n$ die drei $m, m + n, n$ zu schreiben und diese paarweise zu verbinden sind, während statt dieser drei wiederum fünf andere gesetzt werden können u. s. f., brachte den Verfasser auf den Gedanken, allgemein eine Zahlenreihe zu untersuchen, welche aus zwei gegebenen Zahlen $m$ und $n$ ohne gemeinschaftlichen Theiler auf die Art entspringt, daß man fortgesetzt \Pg{B1850:42}zwischen je zwei bereits erhaltene Zahlen ihre Summe schreibt. Es ergab sich, daß in dem nach solchem Gesetze gebildeten durch fortwährendes Einschalten zu ergänzenden Progressus eine beliebige Zahl $N$ so oft erscheint, als es, mit Beibehaltung obiger Bezeichnungen in 4), Werthe von $r$ giebt, die zu $N$ relative Primzahl und zwischen den Grenzen $\frac{n^0}{n} N$ und $\frac{m^0}{m} N$ enthalten sind; daß ferner die bei ihrem jedesmaligen Auftreten unmittelbar auf die Zahl $N$ folgenden Zahlen die Werthe von $\frac{1}{r}\;(\mathrm{mod}\,N)$ sind für eben diese zwischen den angegebenen Grenzen liegenden Werthe von $r$. So erhält man z. B. für $m = 1$, $n = 2$, welches der einfachste Fall ist, zuerst 1, 3, 2 sodann 1, 4, 3, 5, 2, ferner 1, 5, 4, 7, 3, 8, 5, 7, 2 hiernach 1, 6, 5, 9, 4, 11, 7, 10, 3, 11, 8, 13, 5, 12, 7, 9, 2; setzt man die Einschaltungen hinreichend weit fort, so bemerkt man, daß die Zahlen 1, 2, 3, 4, 5, 6, 7 u. s. w. resp. 1 mal, 1, 1, 1, 2, 1, 3 mal u. s. w. vorkommen, und daß jede Zahl $N > 2$ genau $\frac{1}{2}\,\phi(N)$ mal vorkommt, das Zeichen $\phi$ in der Bedeutung des Art. 38 der Disq. Arithm. genommen; was ferner die vor $N$ je unmittelbar vorhergehenden und auf sie je unmittelbar folgenden Zahlen betrifft, so sind sie zusammengenommen die sämmtlichen $\phi(N)$ Glieder eines Restensystems relativer Primzahlen zu $\mathrm{mod}\,N$, und zwar die ersteren, die Vorgänger von $N$, sind diejenigen, deren numerus socius $< \frac{1}{2} N$, die letzteren, die Nachfolger von $N$, sind diejenigen, deren numerus socius $> \frac{1}{2} N$ ist. Der Beweis dieser Sätze ist in derselben Analyse mit enthalten, welche den Verfasser zu der Auflösung obiger Funktionalgleichungen geführt hat.

\par\Needspace{18\baselineskip}%
\Paper{E49}{}{Über den Beweis der allgemeinsten Reciprocitätsgesetze zwischen reellen und complexen Zahlen.}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1850, pp.~189--198 (\emph{Mathematische Werke}, no.~39)}{Berlin academy, Bericht 1850}{Über den Beweis der allgemeinsten Reciprocitätsgesetze zwischen reellen und complexen Zahlen.}%
\EIShyph{german}%
\leavevmode \Pg{B1850:189}Herr \emph{Jacobi} legte den Beweis \emph{der allgemeinsten Reciprocitätsgesetze zwischen reellen und complexen Zahlen} vor, welchen ihm Hr. Dr.~\emph{Eisenstein} im folgenden Schreiben mitgetheilt hat.

Da Sie den Gegenstand für wichtig genug zu einer besonderen Mittheilung halten, so gebe ich hier den Beweis desjenigen Falles des allgemeinen Reciprocitätssatzes für die höheren Potenzreste, in welchem die eine der beiden zu vergleichenden Zahlen \emph{reell} ist, wie ich denselben in der letzten Zeit vereinfacht und vervollständigt habe.

Bedeuten, um mich Ihren Bezeichnungen möglichst anzuschließen, $p$ eine ungerade Primzahl, $\lambda$ einen Primtheiler von $p - 1$, ferner $\alpha$ eine $\lambda^{\mathrm{te}}$, $x$ eine $p^{\mathrm{te}}$ prim. Wurzel der Einheit, endlich $g$ eine prim. Congruenzwurzel für den mod. $p$, so hat \emph{Kummer} die $\lambda^{\mathrm{te}}$ Potenz der Reihe
\[ \alpha x^{g} + \alpha^{2} x^{g^{2}} + \EISdots{4} + \alpha^{p-1} x^{g^{p-1}} \]
oder der gleichgeltenden $\EISsum_{k=1}^{k=\lambda-1}\Sic{319} \alpha^{\mathrm{Ind}\,k} x^{k}$, welche Sie durch $(\alpha, x)$ zu bezeichnen pflegen, auf folgende Weise dargestellt:
\begin{align*}
(\alpha, x)^{\lambda} &= \pm\, \alpha^{r} f(\alpha)^{m_1} f(\alpha^{2})^{m_2} \EISdots{3} f(\alpha^{\lambda-1})^{m_{\lambda-1}} \tag*{(1)}\\
&= \pm\, \alpha^{r} \pdot V.
\end{align*}
$f(\alpha)$ ist ein meist idealer complexer Primfaktor aus $\lambda^{\mathrm{ten}}$ Wurzeln der Einheit von
\[ p = f(\alpha) f(\alpha^{2}) \EISdots{3} f(\alpha^{\lambda-1}), \tag*{(2)} \]
dessen Zusammenhang mit der in $(\alpha, x)$ geltenden primitiven Congruenzwurzel $g$ durch die Congruenz
\[ g^{\pi} \equiv \alpha^{-1} \;(\mathrm{mod}\,f(\alpha)) \tag*{(3)} \]
festgestellt wird, in der, um Brüche in den Exponenten zu vermeiden, $p = \lambda\pi + 1$ gesetzt ist. \Pg{B1850:190}Was die Exponenten $m_1, m_2, \EISdots{4} m_{\lambda-1}$ in
\[
V = f(\alpha)^{m_1} f(\alpha^2)^{m_2} \EISdots{3} f(\alpha^{\lambda-1})^{m_{\lambda-1}} \tag*{(4)}
\]
betrifft, so ist allgemein $m_k$ positiv $< \lambda$ und durch die Bedingung $k m_k \equiv 1 \;(\mathrm{mod}\,\lambda)$ gegeben. Von der Bestimmung des zweifelhaften Vorzeichens $\pm$ und namentlich der Einheit $\alpha^r$ rechts in (1) wird weiter unten die Rede sein; daß die rechte Seite in (1) sich nicht wesentlich ändert, wenn man $f(\alpha)$ durch das Produkt dieser Zahl in eine beliebige complexe Einheit ersetzt, ist schon von \emph{Kummer} bemerkt worden; daß nämlich, wenn man $e(\alpha) f(\alpha)$ statt $f(\alpha)$ setzt, wo $e(\alpha)$ irgend eine complexe Einheit vorstellt, also auch gleichzeitig resp. $e(\alpha^2) f(\alpha^2)$, $e(a^3\Sic{320}) f(\alpha^3), \EISdots{3}$ statt $f(\alpha^2)$, $f(\alpha^3) \EISdots{5}$, hierdurch der Ausdruck $V$ keinen andern Faktor erhält, als eine bloße Potenz von $\alpha$.

Die Formel (1) mit der sie näher bestimmenden (3) bilden die Grundlage aller hier anzustellenden Betrachtungen. Einer allgemeineren Untersuchung schicke ich die Behandlung des speciellen Falles voraus, wenn $f(\alpha)$ ein \emph{wirklicher} Primfactor von $p$ ist, d. h. wenn $p$ \emph{wirklich} in das Produkt von $\lambda - 1$ conjugirten complexen Primfactoren (2) zerlegt werden kann.

\emph{A}) Unter dieser Voraussetzung, welche in dem ersten Theile dieser Untersuchungen nicht geändert werden soll, sei $q$ eine von $p$ und $\lambda$ verschiedene Primzahl, $\nu$ der kleinste Exponent, der $q^{\nu} \equiv 1 \;(\mathrm{mod}\,\lambda)$ macht, und $q^{\nu} = \lambda\varrho + 1$. Erhebt man beide Seiten der Gleichung (1) zur Potenz $\varrho + 1$, so kommt links
\[
(\alpha, x)^{\lambda\varrho+\lambda} = (\alpha, x)^{q^{\nu}} \pdot (\alpha, x)^{\lambda-1}.
\]
Die Potenz $(\alpha, x)^{q^{\nu}}$ kann man auf die Form $(\alpha^{q^{\nu}}, x^{q^{\nu}}) + qT$ bringen, wo $T$ eine ganze ganzzahlige Funktion von $\alpha$ und $x$ bedeutet; der erste Theil, welcher sich wegen $q^{\nu} \equiv 1 \;(\mathrm{mod}\,\lambda)$ auf $(\alpha, x^{q^{\nu}})$ reducirt, kann bekanntlich durch $\alpha^{-\mathrm{Ind}\,(q^{\nu})}(\alpha, x) = \alpha^{-\nu\,\mathrm{Ind}\,q}(\alpha, x)$ ersetzt werden, indem allgemein $(\alpha, x^n) = \alpha^{-\mathrm{Ind}\,n}(\alpha, x)$ ist; man erhält daher links, abgesehen von einer durch $q$ theilbaren Funktion: $\alpha^{-\nu\,\mathrm{Ind}\,q}(\alpha, x)^{\lambda}$. Auf der rechten Seite kommt $\varepsilon^{\varrho+1} \pdot V^{\varrho+1}$, wenn der Kürze halber $\varepsilon = \pm\alpha^r$ gesetzt wird. Schreibt man in der so erhaltenen Relation zwischen $\alpha^{-\nu\,\mathrm{Ind}\,q}(\alpha, x)^{\lambda}$ und $\varepsilon^{\varrho+1} V^{\varrho+1}$ für $(a\Sic{321}, x)^{\lambda}$ wieder seinen Werth $\varepsilon V$ und bedenkt, daß eine ganze Funktion von $\alpha$ allein ohne $x$, welche dem $q$fachen einer ganzen \Pg{B1850:191}ganzzahligen Funktion der beiden Größen $\alpha$ und $x$ gleich wird, wie dies hier mit der Differenz $\alpha^{-\nu\,\mathrm{Ind}\,q}\,\varepsilon{V} - \varepsilon^{\varrho+1}{V}^{\varrho+1}$ der Fall ist, durch $q$ theilbar sein muß, und läßt den gemeinschaftlichen Faktor $\varepsilon{V}$ fort, der mit $q$ keinen, auch keinen idealen, Faktor gemein hat, so erhält man als Resultat die Congruenz
\[ \alpha^{-\nu\,\mathrm{Ind}\,q} \equiv (\varepsilon{V})^{\varrho}\;(\mathrm{mod}\,q), \tag*{(5)} \]
wo $\varrho = \frac{1}{\lambda}(q^{\nu} - 1)$ ist, und aus welcher bald die gewünschte Reciprocitätsformel hervorgehen wird, wenn man ihre beiden Seiten den folgenden Umformungen unterwirft.

Aus (3) folgt, wenn man zur Potenz Ind $q$ erhebt, $\alpha^{-\mathrm{Ind}\,q} \equiv g^{\pi\,\mathrm{Ind}\,q} \equiv q^{\pi}\;\bigl(\mathrm{mod}\,f(\alpha)\bigr)$, wo $\pi = \frac{1}{\lambda}(p - 1)$; es ist also $\alpha^{-\mathrm{Ind}\,q}$ genau diejenige Potenz von $\alpha$, welche man in der Theorie der $\lambda^{\mathrm{ten}}$ Potenzreste durch das Symbol $\EISleg{q}{f(\alpha)}$ zu bezeichnen hat, und die linke Seite von (5) wird $= \EISleg{q}{f(\alpha)}^{\nu}$. Um die rechte Seite jener Congruenz durch ähnliche Symbole auszudrücken, sei jetzt $\phi(\alpha)$ einer der idealen compl. Primfaktoren von $q$, deren Anzahl, da $q$ zum Exponenten $\nu$ gehört, nach \emph{Kummer} $\frac{\lambda-1}{\nu}$ beträgt; es wird dann
\[ q^{\nu} = \phi(\alpha)\,\phi(\alpha^{2})\EISdots{4}\phi(\alpha^{\lambda-1}), \tag*{(6)} \]
wo je $\nu$ Faktoren identisch werden, in denen die Exponenten von $\alpha$ zu derselben $\nu$ gliedrigen Periode gehören. Die Congruenz (5), welche sich auf $\mathrm{mod}\,q$ bezieht, wird \emph{a fortiori} in Bezug auf $\mathrm{mod}\,\phi(\alpha)$ gültig sein; da nun $q^{\nu}$ das Produkt aller $\lambda - 1$ Werthe von $\phi(\alpha)$, und $q^{\nu} - 1 = \lambda\varrho$ ist, so hat man nach der Definition der symbolischen Zeichen
\[ (\varepsilon{V})^{\varrho} \equiv \EISleg{\varepsilon{V}}{\phi(\alpha)}\;\bigl(\mathrm{mod}\,\phi(\alpha)\bigr), \]
und man sieht, daß durch die Congruenz (5), wenn man sie auf $\mathrm{mod}\,\phi(\alpha)$ bezieht, folgende Relation zwischen symbolischen Zeichen angezeigt wird:
\[ \EISleg{q}{f(\alpha)}^{\nu} = \EISleg{\varepsilon{V}}{\phi(\alpha)}. \tag*{(7)} \]

Ehe ich dieser Gleichung, welche schon das Reciprocitätsgesetz enthält, ihre definitive Form gebe, wird es nöthig sein, \Pg{B1850:192}die Einheit $\varepsilon$, welche zu dem Produkte $V$ als Faktor hinzutritt, zu bestimmen, oder was auf dasselbe hinauskommt, eine Regel für die Wahl von $f(\alpha)$ unter den ihr associirten (d. h. durch eine Potenz von $\alpha$ als Faktor unterschiedenen) Zahlen aufzustellen; es geschieht dies durch folgende eigenthümliche Methode. Aus (1) kann man eine Congruenz $\mathrm{mod}\,\lambda$ ableiten; da nämlich $(\alpha, x)^{\lambda}$ auf die Form $(\alpha^{\lambda}, x^{\lambda}) + \lambda T = -1 + \lambda T$ gebracht werden kann, so erhält man nach demselben Princip, welches oben für $\mathrm{mod}\,q$ benutzt worden ist, $\varepsilon V \equiv -1 \;(\mathrm{mod}\,\lambda)$; es muß also $\varepsilon$ so bestimmt werden, daß dieser Congruenz Genüge geschieht. Dieser Bemerkung erwähnt auch Kummer als einer ihm von mir gemachten Mittheilung (Crelle’s Journal Band 35. S. 363); es ist dies aber keinesweges die definitive Form des Resultates, sondern nur der erste Schritt zu demselben, indem eine Relation zwischen $\varepsilon$ und $V$ nicht hinreicht, sondern eine solche zwischen $\varepsilon$ und $f(\alpha)$ gefordert wird. Ich setze $1 - \alpha = \eta$, dann ist bekanntlich $\eta^{\lambda-1}$ gleichgeltend mit $\lambda$ als Modul, folglich kann die erhaltene Congruenz so geschrieben werden: $\varepsilon V \equiv -1 \;(\mathrm{mod}\,\eta^{\lambda-1})$; ich benutze nur die \emph{a fortiori} geltende $\varepsilon V \equiv -1 \;(\mathrm{mod}\,\eta^{2})$. Die Faktoren von $V$ können in dieser Congruenz auf folgende Weise durch einfachere Größen ersetzt werden. Aus $1 - \alpha = \eta$ folgt $\alpha = 1 - \eta$ und wenn man zu einer beliebigen Potenz $h$ erhebt, $\alpha^{h} = 1 - h\eta + \mathrm{etc.}$, also $\alpha^{h} \equiv 1 - h\eta \;(\mathrm{mod}\,\eta^{2})$, und hieraus allgemein, wenn $\psi(\alpha) = a_0 + a_1\alpha + a_2\alpha^2 + \EISdots{5}$ gesetzt wird, $\psi(\alpha) \equiv a_0 + a_1 + a_2 + \EISdots{3} - (a_1 + 2a_2 + 3a_3 + \EISdots{3})\eta \;(\mathrm{mod}\,\eta^{2})$ oder kürzer ausgedrückt $\psi(\alpha) \equiv \psi(1) - d\psi(1) \cdot \eta \equiv \psi(1)\,(1 - d\log\psi(1) \cdot \eta) \;(\mathrm{mod}\,\eta^{2})$, wo $d\psi(1)$ den Werth der derivirten Funktion $\frac{d\psi(\alpha)}{d\alpha}$ für $\alpha = 1$ bedeuten soll. Nach dieser Bemerkung wird $f(\alpha) \equiv f(1)\,(1 - d\log f(1)\,\eta)$, $f(\alpha^2) \equiv f(1)\,(1 - 2d\log f(1)\,\eta)$, \EISdots{3}\,allgemein $f(\alpha^{k}) \equiv f(1)\,(1 - k\,d\log f(1) \cdot \eta) \;(\mathrm{mod}\,\eta^{2})$; erhebt man in einer solchen Congruenz beide Seiten zur Potenz $m_k$, so kommt
\begin{gather*}
f(\alpha^{k})^{m_k} \equiv f(1)^{m_k}(1 - k\,d\log f(1)\,\eta)^{m_k} \equiv f(1)^{m_k}(1 - k m_k\,d\log f(1)\,\eta)\\
\equiv f(1)^{m_k}(1 - d\log f(1)\,\eta) \;(\mathrm{mod}\,\eta^{2}),\quad \text{weil } k m_k \equiv 1 \;(\mathrm{mod}\,\lambda) \text{ ist.}
\end{gather*}
In Betracht der Zusammensetzung von $V$ ergiebt sich hieraus
\begin{gather*}
V = \EISprod f(\alpha^{k})^{m_k} \equiv f(1)^{\EISsum m_k}(1 - d\log f(1)\,\eta)^{\lambda-1}\\
\equiv f(1)^{\frac{\lambda(\lambda-1)}{2}}(1 + d\log f(1) \cdot \eta) \equiv f(1)^{\frac{\lambda-1}{2}}(1 + d\log f(1) \cdot \eta).
\end{gather*}
Setzt \Pg{B1850:193}man dies letztere für $V$ in die obige Congruenz $\varepsilon V \equiv -1$, und für $\varepsilon$ seinen Werth $\pm \alpha^r$ zurück, welcher $\equiv \pm (1 - r\eta)\;(\mathrm{mod}\,\eta^2)$ wird, so kommt nach einer leichten Reduction
\[ \pm f(1)^{\frac{\lambda-1}{2}}\, [1 + (d \log f(1) - r)\eta] \equiv -1 \;(\mathrm{mod}\,\eta^2), \]
eine Congruenz, welche nicht anders bestehen kann, als wenn einzeln $f(1)^{\frac{\lambda-1}{2}} \equiv \mp 1$ und $d \log f(1) - r \equiv 0 \;(\mathrm{mod}\,\lambda)$ ist. Die Bestimmung des zweifelhaften Vorzeichens ist für die Theorie der $\lambda^{\mathrm{ten}}$ Potenzreste von geringerem Interesse, da $-1$ als eine $\lambda^{\mathrm{te}}$ Potenz in der Form $(-1)^{\lambda}$ angesehen und daher unter den symbolischen Zeichen stets fortgelassen werden kann; von der größten Wichtigkeit ist dagegen die Bestimmung des Exponenten $r$ durch die Congruenz $f(1)\pdot r \equiv df(1) \;(\mathrm{mod}\,\lambda)$; es geht aus derselben namentlich hervor, daß dann und nur dann $r \equiv 0 \;(\mathrm{mod}\,\lambda)$ also $\alpha^r = 1$ und $\varepsilon = \pm 1$, mithin $(\alpha, x)^{\lambda} = \pm V$ ist, wenn $df(1)$ durch $\lambda$ theilbar ist, und dies geschieht, wenn $f(\alpha)$ einer reellen (gewöhnlichen) ganzen Zahl congruent ist $(\mathrm{mod}\,\eta^2)$. In diesem Falle soll $f(\alpha)$ als \emph{primäre} Zahl definirt werden\footnote{Das Characteristische einer \emph{primären} Zahl besteht also darin, daß, wenn man dieselbe statt nach Potenzen von $\alpha$ nach Potenzen von $\eta = 1 - \alpha$ ordnet, das Glied fortfällt, welches die erste Potenz von $\eta$ enthält.}, und es ist zu bemerken, daß unter je $\lambda - 1$ associirten Zahlen, wie $f(\alpha)$, $\alpha f(\alpha)$, $\alpha^2 f(\alpha), \EISdots{6}\, \alpha^{\lambda-2} f(\alpha)$ sich stets eine und nur eine von der angegebenen Art befindet.

Unter Voraussetzung eines \emph{primären} Werthes von $f(\alpha)$, d. h. eines solchen, welcher $\equiv f(1) \;(\mathrm{mod}\,\eta^2)$ und nicht bloß, wie sich von selbst versteht, $\equiv f(1) \;(\mathrm{mod}\,\eta)$ ist, wird aus (7) bloß
\[ \EISleg{q}{f(\alpha)}^{\nu} = \EISleg{V}{\phi(\alpha)} = \EISprod_{k=1}^{k=\lambda-1} \EISleg{f(\alpha^k)}{\phi(\alpha)}^{m_k}. \]
Zur definitiven Transformation dieser Formel müssen die zur Rechten stehenden Symbole, welche einen gemeinschaftlichen Nenner und verschiedene Zähler haben, durch solche mit gemeinschaftlichem Zähler $f(\alpha)$ ersetzt werden; es geschieht dies leicht nach einem bekannten schon bei den biquadratischen Resten zur Genüge angewandten Princip. Als Definition des Symbols $\EISleg{f(\alpha^k)}{\phi(\alpha)}$ welches ich für einen Augenblick durch $\beta = \alpha^{\tau}$ bezeichnen will, dient die Congruenz
\[ f(\alpha^k)^{\varrho} \equiv \alpha^{\tau} = \beta \;(\mathrm{mod}\,\phi(\alpha)). \]
\Pg{B1850:194}Da dieselbe für jede primitive $\lambda^{\mathrm{te}}$ Wurzel $\alpha$ gilt, so kann man $\alpha$ überall, d. h. zu beiden Seiten und auch im Modul durch $\alpha^{m_k}$ ersetzen und erhält dann mit Rücksicht auf $k m_k \equiv 1 \;(\mathrm{mod}\,\lambda)$:
\[ f(\alpha)^{\varrho} \equiv \alpha^{m_k \tau} = \beta^{m_k} \;(\mathrm{mod}\,\phi(\alpha^{m_k})); \]
geht man wieder zurück auf die Definition der Symbole, so folgt hieraus $\beta^{m_k} = \EISleg{f(\alpha)}{\phi(\alpha^{m_k})}$, d. h. $\EISleg{f(\alpha^k)}{\phi(\alpha)}^{m_k} = \EISleg{f(\alpha)}{\phi(\alpha^{m_k})}$. Durch Anwendung dieser Transformation geht das Produkt auf der rechten Seite der aus (7) abgeleiteten Formel in das viel einfachere $\EISprod_{k} \EISleg{f(\alpha)}{\phi(\alpha^{m_k})}$ über, welches bei anderer Faktorenfolge mit $\EISprod_{k} \EISleg{f(\alpha)}{\phi(\alpha^{k})}$ zusammenfällt und wegen (6) durch $\EISleg{f(\alpha)}{q^{\nu}} = \EISleg{f(\alpha)}{q}^{\nu}$ bezeichnet werden kann, so daß $\EISleg{q}{f(\alpha)}^{\nu} = \EISleg{f(\alpha)}{q}^{\nu}$ und wenn man schließlich auf beiden Seiten zur Potenz $m_{\nu}$ erhebt, die einfache Reciprocität
\[ \EISleg{q}{f(\alpha)} = \EISleg{f(\alpha)}{q} \tag*{(8)} \]
erhalten wird, in der $f(\alpha)$ primär vorauszusetzen ist. Daß die Bedingung des primären Verhaltens für $f(\alpha)$ in dieser Reciprocitätsformel vollkommen hinreicht, und daß auch gar keine andere nähere Bestimmung von $f(\alpha)$ gefordert werden kann, so lange es sich nur um Vergleichung mit einer rellen\Sic{322} Zahl $q$ handelt, geht schon aus der am Anfange erwähnten Eigenthümlichkeit des Ausdrucks $V$ hervor, und kann auch \emph{a posteriori} nachgewiesen werden, indem gezeigt wird, daß in der That $\EISleg{f(\alpha)}{q}$ gänzlich unverändert bleibt, wenn $e(\alpha)\, f(\alpha)$ an die Stelle von $f(\alpha)$ tritt, so lange nur dieses Produkt $e(\alpha)\, f(\alpha)$ nicht primär zu sein aufhört. Zu dem Ende ist nur zu zeigen, daß für eine primäre Einheit $e(\alpha)$ immer $\EISleg{e(\alpha)}{q} = 1$ wird, und dies folgt unmittelbar aus der von Kummer gemachten Bemerkung, daß $e(\alpha) = e(\alpha^{-1})$, denn diese giebt $\EISleg{e(\alpha)}{q} = \EISleg{e(\alpha^{-1})}{q} = \EISleg{e(\alpha)}{q}^{-1}$ \Pg{B1850:195}folglich $\EISleg{e(\alpha)}{q}^2 = 1$, und wenn man zur Potenz $\frac{1}{2}(\lambda + 1)$ erhebt, $\EISleg{e(\alpha)}{q}^{\lambda+1} = \EISleg{e(\alpha)}{q} = 1$.

Im Hinblick auf verwandte Theorien (z. B. Lemniscatentheilung), bei denen die gewöhnlichen Principien nicht ausreichen möchten, also neue aufzusuchen sind, bemerke ich noch, daß man, wenn die Reciprocitätsformel (8) als constirend vorausgesetzt wird, von dieser aus die obigen Schlußfolgen rückwärts durchlaufend, sehr wohl zu dem Gesetze der Exponenten $m_k$, also zu der Gleichung (1) hätte geführt werden können.

\emph{B}) Wenn, nach Erledigung des bis jetzt betrachteten Falles, $f(\alpha)$ kein wirklicher, sondern bloß ein idealer Primfaktor von $p$ ist, so hat die Formel (1) nur symbolische Bedeutung, und mehrere wesentliche Punkte, aus denen der vorhergehende Beweis sich zusammensetzt, werden illusorisch, namentlich die Bestimmung von $\alpha^r$, die Zerfällung von $\EISleg{V}{\phi(\alpha)}$ in das Produkt $\EISleg{f(\alpha)}{\phi(\alpha)}^{m_1} \EISleg{f(\alpha^2)}{\phi(\alpha)}^{m_2} \EISleg{f(\alpha^3)}{\phi(\alpha)}^{m_3} \EISdots{4}$ und die weitere Zurückführung dieses Produktes auf $\EISleg{f(\alpha)}{q^{\nu}}$, indem ja eine ideale Zahl nur als \emph{Modul} Bedeutung hat und daher nicht als Zähler in dem Zeichen (---) auftreten kann; aus dem eben erwähnten Grunde wird auch das Endresultat (8) ohne Sinn.

Diesen Schwierigkeiten zu entgehen, welche sich nicht überwinden lassen, so lange man bei der \emph{einen} Primzahl $f(\alpha)$ mit ihrer Norm $p$ stehen bleibt, betrachte ich gleichzeitig mehrere ideale Primfaktoren $f(\alpha)$, $f'(\alpha)$,\EISdots{3}, welche sich auf die gewöhnlichen (gleichen oder ungleichen) Primzahlen $p$, $p'$,\EISdots{4} von der Form $\lambda\pi + 1$ als ihre Normen beziehen, und \emph{deren} \emph{Produkt} \emph{wirklich} \emph{ist} und zwar irgend eine beliebige wirkliche complexe Zahl dieser Art bedeuten kann; indem ich dann mehrere Formeln von ähnlicher Art, wie (1) in einander multiplicire, erhalte ich eine der (1) analoge Gleichung, in der rechts die ideale Zahl $f(\alpha)$ durch eine wirkliche, wenn auch zusammengesetzte, ersetzt ist, und von welcher ausgehend die obigen Betrachtungen vollkommen analog und bis ans Ende durchgeführt werden können. Ist also das Produkt $f(\alpha) f'(\alpha) \EISdots{3} = F(\alpha)$ \emph{wirk-} \Pg{B1850:196}\emph{lich}, und bedeuten $x$, $x'$,\EISdots{5} prim. Wurzeln der Gleichungen resp. $x^p = 1$, $x'^{p'} = 1$, etc., ferner $g$, $g'$, etc. prim. Congruenzwurzeln, die sich auf die Moduln resp. $p, p'$ etc. beziehen und mit den idealen Primfaktoren $f(\alpha)$, $f'(\alpha)$ etc. durch die Congruenzen
\[ g^{\pi} \equiv \alpha^{-1} \;\bigl(\mathrm{mod}\,f(\alpha)\bigr), \quad g'^{\pi'} \equiv \alpha^{-1} \;\bigl(\mathrm{mod}\,f'(\alpha)\bigr), \ \mathrm{etc.} \tag*{(9)} \]
zusammenhängen, wo Kürze halber $p = \lambda\pi + 1$, $p' = \lambda\pi' + 1$ etc. gesetzt ist, so hat man als Folge der (1) und an Stelle derselben
\begin{align*}
[(\alpha, x)\,(\alpha, x')\EISdots{3}]^{\lambda} &= \pm\, \alpha^{r}\, V\pdot\alpha^{r'} V'\EISdots{4} \tag*{(10)} \\
&= \pm\, \alpha^{R}\, F(\alpha)^{m_1}\, F(\alpha^2)^{m_2}\, F(\alpha^3)^{m_3}\EISdots{3} F(\alpha^{\lambda-1})^{m_{\lambda-1}},
\end{align*}
wo die Bedeutung der links in einander multiplicirten Reihen $(\alpha, x)$, $(\alpha, x')$,\EISdots{3} nicht zu verkennen ist. Diese verallgemeinerte Formel ist übrigens, da $F(\alpha)$ als wirklich vorausgesetzt wird, auch ohne Einführung idealer Faktoren vollkommen verständlich und leicht direct so wie (1) für ein wirkliches $f(\alpha)$, abzuleiten.

Unterwirft man diese Gleichung (10) derselben Behandlung wie die (1) in \emph{A}), so tritt zunächst links das Produkt der Faktoren $\alpha^{-\nu\,\mathrm{Ind}\,q}\pdot\alpha^{-\nu\,\mathrm{Ind}'\,q}\EISdots{3}$ heraus, wo das Zeichen Ind in jedem Faktor auf eine andere der prim. Wurzeln $g$, $g'$,\EISdots{3} und auf einen andern der Moduln $p$, $p'$,\EISdots{3} zu beziehen ist, so daß dieses Produkt nach (9) durch $\left(\EISleg{q^{\nu}}{f(\alpha)}\right)\left(\EISleg{q^{\nu}}{f'(\alpha)}\right)\EISdots{5} = \left(\EISleg{q^{\nu}}{F(\alpha)}\right)$ ersetzt werden kann; auf der rechten Seite ist die Potenz $[\pm\, \alpha^{R} \EISprod F(\alpha^{k})^{m_k}]^{\varrho}$ durch $\left(\EISleg{\alpha^{R} \EISprod F(\alpha^{k})^{m_k}}{\phi(\alpha)}\right)$ zu ersetzen; die Einheit $\alpha^{R}$ wird genau so, wie oben $\alpha^{r}$ bestimmt, wenn man $F(\alpha)$ statt $f(\alpha)$ einführt, und fällt auch hier fort, wenn man $F(\alpha)$ primär annimmt. Man erhält so und durch weitere Transformation nach und nach
\begin{gather*}
\left(\EISleg{q^{\nu}}{F(\alpha)}\right) = \left(\EISleg{q}{F(\alpha)}\right)^{\nu} = \left(\EISleg{\EISprod F(\alpha^{k})^{m_k}}{\phi(\alpha)}\right) = \EISprod \left(\EISleg{F(\alpha^{k})}{\phi(\alpha)}\right)^{m_k} \\
= \EISprod \left(\EISleg{F(\alpha)}{\phi(\alpha^{m_k})}\right) = \EISprod \left(\EISleg{F(\alpha)}{\phi(\alpha^{k})}\right) = \left(\EISleg{F(\alpha)}{q^{\nu}}\right) = \left(\EISleg{F(\alpha)}{q}\right)^{\nu}, \ \text{endlich}
\end{gather*}
\[ \left(\EISleg{q}{F(\alpha)}\right) = \left(\EISleg{F(\alpha)}{q}\right), \tag*{(11)} \]
wenn man, wie dies schon oft geschehen ist, die Bedeutung der hier vorkommenden Symbole in der von Ihnen bei den Legendreschen \Pg{B1850:197}Zeichen angegebenen Art auf zusammengesetzte Nenner ausdehnt.

\emph{C}) Die Formel (11) gilt also, wenn $F(\alpha)$ wirklich ist und nur solche ideale Primfaktoren $f(\alpha)$ enthält, welche zum Exponenten 1 gehören. Für den allgemeinsten Fall, wenn $F(\alpha)$ ausser diesen auch zu größeren Exponenten gehörige ideale Primfaktoren enthält, kommt man am schnellsten zum Ziele, wenn man die von Kummer gemachte Bemerkung zu Hülfe nimmt, daß ein Produkt von der Form $V$ für einen solchen Werth von $f(\alpha)$ immer \emph{der} $\lambda^{\mathrm{ten}}$ \emph{Potenz} einer wirklichen complexen Zahl gleich wird. Man hat dann die (10) vor ihrem Gebrauche rechts mit den auf diese neuen idealen Primfaktoren bezüglichen Werthen von $V$ und links mit den ihnen gleichen $\lambda^{\mathrm{ten}}$ Potenzen zu multipliciren. Das Übrige wird auf dieselbe Weise durchgeführt, nur ist bei der definitiven Transformation des Resultates zu bemerken, daß immer $\EISleg{q}{f(\alpha)} = 1$ ist, wenn $f(\alpha)$ zu einem Exponenten $> 1$ gehört, denn es giebt dann einen von 1 verschiedenen Werth von $k$, der $f(\alpha^k) = f(\alpha)$ macht, und für diesen ist $\EISleg{q}{f(\alpha)} = \EISleg{q}{f(\alpha^k)} = \EISleg{q}{f(\alpha)}^{m_k}$, also $\EISleg{q}{f(\alpha)}^{m_k - 1} = 1$, wo $m_k - 1$ nicht mit $\lambda$ aufgeht.

Endlich erhält man durch Multiplication mehrerer Formeln wie (11) für verschiedene Werthe von $q$ das noch allgemeinere Resultat
\[ \EISleg{Q}{F(\alpha)} = \EISleg{F(\alpha)}{Q}, \tag*{(12)} \]
wo $Q$ eine beliebige (nicht durch $\lambda$ theilbare) reelle Zahl ist, die mit der primären complexen Zahl $F(\alpha)$ keinen gemeinschaftlichen Theiler hat.

Diese Art der Behandlung umfaßt alle Fälle. Es bietet sich zwar ein noch einfacherer Weg zur Behandlung des Falles eines idealen $f(\alpha)$ dar, indem man nämlich die Formel (1) vor ihrem weiteren Gebrauche auf beiden Seiten zu einem solchen Exponenten $h$ erhebt, daß die Potenz $f(\alpha)^h$ wirklich wird; wird dann die Rolle des $f(\alpha)$ von der wirklichen Zahl $f(\alpha)^h$ übernommen, so führt ein dem in \emph{A}) ganz analoges Verfahren zu \Pg{B1850:198}der Final-Formel $\EISleg{q}{f(\alpha)^h} = \EISleg{f(\alpha)^h}{q}$; es ist aber zu bedenken, daß diese letztere Formel illusorisch oder doch für den vorliegenden Zweck unbrauchbar wird, wenn $h$ durch $\lambda$ theilbar ist\footnote{Man kann in diesem Falle nur schließen, daß $\EISleg{f(\alpha)^h}{q} = \EISleg{q}{f(\alpha)}^h = 1$ ist, so daß allgemein, wenn $F(\alpha)^\lambda$ wirklich, aber $F(\alpha)$ nur ideal ist, doch $\EISleg{F(\alpha)^\lambda}{q} = 1$ wird.}, wie dies nach Kummer für solche Werthe von $\lambda$ stattfinden kann, die in dem Zähler einer der ersten $\frac{1}{2}(\lambda - 3)$ Bernouillischen Zahlen enthalten sind; im entgegengesetzten Falle, wenn $h$ \emph{nicht durch} $\lambda$ theilbar ist, kann man freilich mittelst \emph{einer neuen Definition} $\EISleg{f(\alpha)}{q}$ als den Werth der Potenz $\EISleg{f(\alpha)^h}{q}^{m_h}$ einführen, und hat dann $\EISleg{q}{f(\alpha)} = \EISleg{f(\alpha)}{q}$, wie für ein wirkliches $f(\alpha)$, welche Gleichung jedoch hier nichts anderes bedeutet, als $\EISleg{q}{f(\alpha)} = \EISleg{f(\alpha)^h}{q}^{m_h}$, wo wie immer $hm_h \equiv 1 \;(\mathrm{mod}\,\lambda)$. Da also auf diese Weise nur diejenigen complexen Zahlen in die Betrachtung eingeschlossen sind, für welche die kleinsten Exponenten, die ihre idealen Primfaktoren zu wirklichen Zahlen machen, nicht durch $\lambda$ aufgehen, so schien mir der oben eingeschlagene Weg der gleichzeitigen Betrachtung mehrerer Werthe von $f(\alpha)$ vorzuziehen.

Was nun endlich die auf zusammengesetzte Exponenten bezüglichen Potenzreste betrifft, so lassen sich die betreffenden Reciprocitätssätze zwischen reellen und complexen Zahlen ebenfalls vollständig aus den Formeln der Kreistheilung ableiten. Da jedoch die Theorie der complexen Zahlen aus solchen Wurzeln der Einheit, welche zu zusammengesetzten Wurzel-Exponenten gehören, noch fast gänzlich unbearbeitet ist, so erfordert die vollständige Durchführung dieses Gegenstandes, obwohl sie durchaus keine neuen principiellen Schwierigkeiten darbietet, allerdings ziemlich umfangreiche vorläufige Untersuchungen und eignet sich daher weniger für eine kurzgefaßte Mittheilung.

\Closing{Berlin, 23. Mai 1850. \hfill G. \emph{Eisenstein}.}

\Paper{E50}{}{}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1852, pp.~350--389 (\emph{Mathematische Werke}, no.~40)}{Berlin academy, Bericht 1852}{}%
\EIShyph{german}%
\leavevmode \Pg{B1852:350}Hr. \emph{Eisenstein} las \emph{über die Vergleichung von solchen ternären quadratischen Formen, welche verschiedene Determinanten haben.}

I. Eines der wirksamsten Hülfsmittel für die Ausbildung der Lehre von den homogenen Funktionen (Formen) ist unstreitig die zuerst von Lagrange bei den binären quadratischen Formen angewandte \emph{lineare Transformation}, d. h. die Verwandlung der ursprünglichen Variabeln oder unbestimmten Zahlen $x$, $y$, $z\EISdots{3}$ in lineare und homogene Verbindungen $\alpha x + \beta y + \gamma z\EISdots{3}$, $\alpha' x + \beta' y + \gamma' z\EISdots{3}$, $\alpha'' x + \beta'' y + \gamma'' z\EISdots{3}$, u. s. w. dieser Variabeln, ein Hülfsmittel, durch welches es möglich wird, aus \Pg{B1852:351}einer gegebenen Form unendlich viele neue abzuleiten, und umgekehrt unendlich viele Formen unter einem gemeinschaftlichen Gesichtspunkte zu vereinigen. Es steht dieses analytische Instrument, je nach der Natur der in der Substitution vorkommenden Coëfficienten $\alpha, \beta, \EISdots{3}$ zugleich im Dienste zweier mathematischer Disciplinen, der Algebra und der Zahlentheorie. In der Algebra, wo vollkommen \emph{beliebige} Werthe der Substitutions-Coëfficienten zugelassen werden, eröffnet dasselbe die Quelle zur Auffindung und Erforschung jener characteristischen Coëfficienten-Verbindungen der homogenen Funktionen, welche ich, um sie von den gewöhnlichen Substitutions-Determinanten zu unterscheiden, \emph{Formen-Determinanten} genannt habe, und welche bei allen algebraischen Untersuchungen die wichtigste Rolle spielen. In der Zahlentheorie werden die so erhaltenen algebraischen Beziehungen als ein nothwendiger Apparat vorausgesetzt; dagegen werden für $\alpha, \beta, \EISdots{3}$ Werthe von speciellem Character, bis jetzt immer nur ganze Zahlen, angenommen, und es knüpfen sich hieran die Begriffe der Aequivalenz, der Klassification und Reduction der Formen mit ihren weiteren fruchtbaren Entwicklungen. Indessen scheint dieses Princip namentlich in der Zahlenlehre noch nicht nach allen Seiten hin verarbeitet worden zu sein. So hat man z. B. die Substitutionen \emph{mit bloß} \emph{rationalen} Coëfficienten \emph{bisher} völlig vernachläßigt. Durch ihre Einführung wird ein auf Formen aller Grade anwendbarer gemeinschaftlicher Gesichtspunkt für die so wichtige Eintheilung in \emph{Genera} an die Hand gegeben, während der gewöhnliche Eintheilungsgrund nach den quadratischen und höheren Relationen der durch die Formen darstellbaren Zahlen \emph{für jeden Grad ja sogar für jede} Anzahl von Variabeln einer besonderen Modification bedarf. Nachstehende drei Sätze mit ihren Umkehrungen bezeichnen übersichtlich die Stellung dieser verschiedenen Arten von Substitutionen zur Theorie der homogenen Funktionen. Die aus den Substitutions-Coëfficienten $\alpha, \beta, \EISdots{3}$ gebildete Determinante, welche man \emph{kurz die Determinante der Substitution zu nennen pflegt}, soll hier und im Folgenden mit $k$ bezeichnet werden.

„Wenn zwei Formen oder homogene Funktionen sich durch eine Substitution mit irgend welchen Coëfficienten, \Pg{B1852:352}für die $k = 1$ ist, in einander transformiren lassen, so gehören sie zu demselben System von Formen-Determinanten, und umgekehrt.”

„Je zwei Formen, die durch eine Substitution mit rationalen Coëfficienten, für welche $k = 1$ ist, in einander übergehen, gehören zu demselben Genus, und umgekehrt.”

„Je zwei Formen, die durch eine Substitution mit ganzen Coëfficienten, für welche $k = 1$ ist, in einander übergehen, gehören zu derselben Klasse oder sind aequivalent, und umgekehrt.”

Aber auch ohne die Natur der Substitutions-Coëfficienten zu ändern, und indem man sich, wie im Folgenden stets geschehen wird, auf ganzzahlige Werthe derselben beschränkt, lassen sich neue Vortheile aus dem Princip der linearen Transformation ziehen, auf welche hinzuweisen die Untersuchungen des gegenwärtigen Aufsatzes bestimmt sind. Bei den quadratischen Formen, wo bekanntlich jeder Form nur eine einzige Determinante entspricht, werden nach dem jetzigen Stande der Theorie die linearen Substitutionen nur dazu verwandt, um Formen mit \emph{derselben} Determinante in Klassen zu bringen, während die Formen mit \emph{verschiedenen} Determinanten im Allgemeinen als ganz getrennt von einander stehen bleiben. Zwar wird gelegentlich bemerkt, daß durch eine Substitution, für welche $k = m$ ist, eine quadratische Form mit der Determinante $\Delta$ in eine solche mit der Determinante $m^2\Delta$ übergeht, und hat schon Gauss diesen Punkt einer genaueren Untersuchung unterzogen\footnote{Disq. Arithm. Art. \emph{213, 214}.}; aber gerade aus dieser Bemerkung scheint auf den ersten Blick zu folgen, daß nur ausnahmsweise solche Formen ineinander verwandelt werden können, deren Determinanten sich wie Quadratzahlen verhalten. Im Gegensatze hierzu wird im Folgenden bewiesen werden, daß wenigstens für \emph{drei} und allgemein für irgend eine \emph{ungerade} Anzahl von Variabeln (unbestimmten ganzen Zahlen) quadratische Formen mit \emph{beliebig verschiedenen} Determinanten mittelst eines sehr einfachen Verfahrens durch lineare Transformation verknüpft werden können.

Geht man z. B. von der Summe dreier Quadrate
\[ x^2 + y^2 + z^2 = \phi \]
\Pg{B1852:353}aus, welches eine positive ternäre quadratische Form mit der Determinante $-1$ und zugleich die einzige ist, auf welche sich alle andern mit derselben Determinante reduciren lassen, und wendet man auf diese Form eine ganzzahlige Substitution an, für welche $k = D^2$ ist, so gelangt man zunächst und im Allgemeinen zu einer ternären Form mit der Determinante $-D^4$; sucht man nun die Substitution so einzurichten, daß die sämmtlichen sechs Coëfficienten der neuen Form durch $D$ theilbar werden, so erscheint die Determinante, welche eine homogene Funktion dritter Ordnung jener Coëfficienten ist, als das Produkt aus $D^3$ und der Determinante einer andern Form mit ganzen Coëfficienten, d. h. das Resultat der Substitution wird das $D$fache einer Form mit der Determinante $-D$. So hat man die Form $\phi$ zu einer andern mit der ganz beliebigen Determinante $-D$ in Beziehung gesetzt. Wie leicht zu sehen, hängt das Verfahren davon ab, daß die Determinante der Form, als Funktion der Coëfficienten betrachtet, von einer ungeraden Ordnung sein muß, und wird dasselbe daher bei jeder ungeraden Anzahl von Variabeln angewendet werden können, indem wie bekannt bei quadratischen Formen die Ordnung der Determinante mit der Zahl der Variabeln übereinstimmt. In der That hat man bei $2n + 1$ Variabeln die Substitution nur so zu wählen, daß $k = D^{n+1}$ und die neue Form durch $D$ theilbar wird, um, durch Transformation und darauf folgende Division mit $D$, aus einer Form mit der Determinante $-1$ eine solche mit der Determinante $-D$, und allgemeiner um aus einer Form mit der Determinante $\Delta$ eine solche mit der Determinante $D\Delta$ zu erhalten. Die wichtigen Fragen, ob umgekehrt jede Form mit der Determinante $-D$ auf diese Weise aus einer gegebenen mit der Determinante $-1$ erzeugt werden kann, oder ob hierzu gewisse characteristische Bedingungen erfüllt sein müssen, ferner durch welche und durch wie viele Substitutionen dies geleistet werden kann, so wie endlich einige Folgerungen der aus der Lösung dieser Fragen hervorgehenden Theorie sollen, wenigstens für drei Variabeln, den Haupt-Gegenstand der nachstehenden Untersuchungen ausmachen. Bei der Beschaffenheit der hierzu angewandten Principien wird übrigens für den Kenner kein Zweifel bleiben, daß dieselben auch bei einer größeren \Pg{B1852:354}Anzahl von Variabeln zur Lösung ähnlicher Probleme benutzt werden können.

II. Es sind hier einige Betrachtungen über die \emph{Zusammensetzung} der linearen Transformationen vorauszuschicken, welche im Folgenden häufige Anwendung finden werden. Wenn nach Einführung einer linearen Substitution die Variabeln abermals durch lineare Verbindungen derselben ersetzt werden, so heißt die so erhaltene Substitution, welche auch als eine einzige angesehen werden kann, aus den beiden nach einander angewandten \emph{zusammengesetzt}, und ihre Determinante ist gleich dem Produkte der Determinanten jener beiden Componenten. Die Zusammensetzung der Transformationen hat bekanntlich die größte Analogie mit der Multiplication der Zahlen und soll auch durch das Zeichen dieser Operation angedeutet werden, wenn die Substitutions-Systeme selbst gleichsam als selbstständige Größen in der Rechnung auftreten\footnote{Auch eine Addition der Systeme läßt sich mit Vortheil einführen, indem man als Summe zweier Systeme ein solches annimmt, wo jeder Coëfficient aus der Summe der entsprechenden Coefficienten in den gegebenen Systemen besteht.}, nur daß man hier die Ordnung der Faktoren nicht vertauschen darf. An die Zusammensetzung der Substitutionen mit ganzen Coëfficienten knüpfen sich nun einige Begriffe, welche für die hier anzustellenden Untersuchungen und alle ähnlichen von der größten Wichtigkeit sind. Ist in der symbolischen Relation zwischen linearen Substitutionen mit ganzzahligen Coëfficienten
\[ S \times T = U \]
(welche bedeutet, daß die Substitution $U$ aus Zusammensetzung nämlich \emph{successive} Anwendung der beiden Substitutionen $S$ und $T$ entstanden ist) die Determinante von $T$ der \emph{Einheit} gleich oder kurz $\mathrm{Det}\,(T) = 1$, so nenne ich $S$ und $U$ \emph{aequivalente} Substitutionen; ist dagegen in derselben Relation $\mathrm{Det}\,(S) = 1$, so nenne ich $T$ und $U$ \emph{ähnliche} Substitutionen. Unter allen einander aequivalenten Substitutionen, welche in eine Klasse zusammengefaßt werden können, befindet sich wie leicht zu beweisen immer eine und nur eine, für welche das System der Coëfficienten folgende Form annimmt:
\Pg{B1852:355}%
\[ \begin{pmatrix} \alpha, & 0, & 0, & 0, \EISdots{2} \\ \alpha', & \beta', & 0, & 0, \EISdots{2} \\ \alpha'', & \beta'', & \gamma'', & 0, \EISdots{2} \\ \multicolumn{4}{c}{\EISdots{6}} \end{pmatrix}, \]
wo alle Plätze jenseits der Diagonalreihe durch Nullen ausgefüllt sind und wo überdies in jeder einzelnen Horizontalreihe die von Null verschiedenen Coëfficienten positiv und kleiner sind als derjenige von ihnen, welcher zur Diagonalreihe gehört. Solche Substitutionen nenne ich \emph{reducirt} und die zu ihnen gehörigen Systeme von Coëfficienten \emph{reducirte} Systeme. Alle unter einander aequivalenten Substitutionen einer Klasse werden dann aus einer reducirten erhalten, wenn man letztere nach und nach mit allen Substitutionen mit der Determinante 1 zusammensetzt. Die Zahl der Klassen für dieselbe Determinante $k$ ist daher gleich der Zahl der reducirten Systeme mit dieser Determinante, und letztere Anzahl, wie leicht zu übersehen, für $n$ Variabeln $= \EISsum \vartheta_1 \vartheta_2^2 \vartheta_3^3 \EISdots{3} \vartheta_{n-1}^{n-1}$, wenn in dieser $n - 1$ fachen Summation statt der Buchstaben $\vartheta_1, \vartheta_2, \EISdots{3} \vartheta_{n-1}$ unabhängig von einander alle Faktoren von $k$ gesetzt werden. Insbesondere für drei Variabeln nehmen die reducirten Systeme die Form an
\[ \begin{pmatrix} \alpha, & 0, & 0 \\ \alpha', & \beta', & 0 \\ \alpha'', & \beta'', & \gamma'' \end{pmatrix} (R), \]
wo $\alpha\beta'\gamma'' = k$ und $0 \leq \alpha' < \beta'$, $0 \leq \alpha'' < \gamma''$, $0 \leq \beta'' < \gamma''$, oder auch allgemeiner $\alpha'$ in irgend einem bestimmten Restensysteme $(\mathrm{mod}\,\beta')$, $\alpha''$ und $\beta''$ in einem bestimmten Restens. $(\mathrm{mod}\,\gamma'')$ enthalten sind. Auf diese Klassification und Reduction der zu einer Determinante gehörigen linearen Systeme habe ich schon im Jahre 1844 wenigstens für zwei Variabeln aufmerksam gemacht (Crelle's Journ. 28. Band S. 330); auch \emph{Hermite} in Paris hat sich mit diesem Gegenstande beschäftigt. Die Unterscheidung zwischen den beiden Beziehungen der Aequivalenz und Ähnlichkeit\footnote{Der Begriff der Ähnlichkeit läßt sich auch auf Formen beliebiger Grade ausdehnen, indem ein System wie $F_1, F_2, \EISdots{3} F_n$ einem anderen $f_1, f_2, \EISdots{3} f_n$ ähnlich genannt wird, wenn die Relationen \[ F_1 = \alpha f_1 + \beta f_2 + \EISdots{3}, F_2 = \alpha' f_1 + \beta' f_2 + \EISdots{3}, \ \mathrm{u.\ s.\ w.} \] stattfinden, wo $\alpha, \beta, \EISdots{3}$ ganzzahlige Coëfficienten vorstellen, deren Determinante $= 1$ ist.} möchte indessen \Pg{B1852:356}hier zum ersten Male hervorgehoben worden sein. Da diese Unterscheidung auf der Stellung beruht, welche die linearen Substitutionen mit der Determinante 1 (Substitutionen, welche wegen ihres häufigen Vorkommens wohl einen besonderen Namen verdienten) bei der Zusammensetzung einnehmen können, so könnte man wohl auch um die Entstehung dieser Begriffe ins Licht zu setzen, das eine Verhalten etwa als Aequivalenz \emph{nach rechts}, das andere als Aequivalenz \emph{nach links} bezeichnen; doch mag es einstweilen in diesem Aufsatze bei den gewählten kürzeren Benennungen sein Bewenden haben, und das Weitere dem Urtheile der Mathematiker überlassen bleiben. Noch bemerke ich, daß jede dieser beiden Beziehungen durch Transposition der Systeme auf die andere zurückgeführt werden kann, d. h. dadurch, daß man in den vorkommenden Substitutionen die Horizontalreihen der Coëfficienten mit den Verticalreihen vertauscht; sind nämlich zwei Systeme ähnlich, so sind die durch Transposition aus ihnen entstehenden aequivalent und umgekehrt; deshalb habe ich es auch für überflüßig gehalten, der Reduction der ähnlichen Substitutionen besonders zu erwähnen, da sie mittelst dieser Bemerkung von selbst aus der Reduction der aequivalenten Substitutionen hervorgeht.

Diese Begriffe lassen nun die ausgedehnteste Anwendung auf die Transformation der Formen zu. Sind $\Phi$ und $\Psi$ zwei Formen von einem beliebigen Grade und mit einer beliebigen Anzahl von Variabeln, so können die sämmtlichen ganzzahligen Substitutionen von $\Phi$ in $\Psi$, wofern dergleichen überhaupt vorhanden sind, auf \emph{doppelte} Weise in Gruppen gebracht werden. Bezeichnet $\Omega$ den Inbegriff aller dieser Substitutionen, $S$ eine derselben und $E$ eine Substitution mit der Determinante 1, so wird die der $S$ aequivalente Substitution $S \times E$ dann und nur dann zu $\Omega$ gehören, wenn $E$ eine solche Substitution ist, durch welche die Form $\Psi$ \emph{in sich selbst} übergeht; setzt man daher $S$ nach und nach mit allen Substitutionen von $\Psi$ in sich selbst zusammen, so ergeben sich die sämmtlichen in $\Omega$ befindlichen, der einen $S$ aequivalenten Substitutionen; nachdem die so erhaltenen Substitutionen aus $\Omega$ entfernt sind, kann man mit irgend einer der noch vorhandenen wie mit $S$ verfahren; indem man so fortfährt, ordnet sich die Gesammtheit $\Omega$ aller Substitutionen \Pg{B1852:357}von $\Phi$ in $\Psi$ derartig in Gruppen, daß je zwei derselben aequivalent sind oder nicht, je nachdem sie zu derselben oder zu verschiedenen Gruppen gehören, und daß alle Substitutionen einer Gruppe aus einer derselben erhalten werden, wenn man sie mit allen denen von $\Psi$ in sich selbst zusammensetzt. Von der andern Seite lassen sich dieselben Substitutionen auch so ordnen, daß jede Gruppe die unter einander ähnlichen Substitutionen enthält; zu dem Ende hat man nur immer diejenigen zu vereinigen, welche aus einander durch Zusammensetzung hervorgehen, bei der die Substitutionen von $\Phi$ in sich selbst die Stelle der ersten Componente einnehmen, und die Formel $E \times S$ ergiebt lauter verschiedene und zugleich die sämmtlichen in $\Omega$ enthaltenen Substitutionen, wenn statt $E$ alle diejenigen von $\Phi$ in sich selbst mit der Determinante 1 und statt $S$ alle unter einander unähnlichen von $\Phi$ in $\Psi$ gesetzt werden. Bei der ersten Art der Anordnung entspricht übrigens jeder Gruppe eine und nur eine reducirte Substitution, durch welche $\Phi$, wenn nicht in $\Psi$, so doch in eine ihr aequivalente Form transformirt werden kann. Besonders bemerkenswerth ist der Fall, wenn die Substitutionen von $\Phi$ in sich selbst und die von $\Psi$ in sich selbst in \emph{endlicher} Anzahl vorhanden sind. Bezeichnet man dann diese Anzahlen mit $\delta$ und $\varepsilon$ und die Anzahl aller Substitutionen von $\Phi$ in $\Psi$ mit $t$, so hat man in diesem Falle das eine Mal Gruppen von aequivalenten Substitutionen, deren Anzahl $\frac{t}{\varepsilon}$ beträgt, und deren jede $\varepsilon$ Substitutionen enthält, das andere Mal Gruppen von ähnlichen Substitutionen, deren Anzahl $\frac{t}{\delta}$ beträgt, und deren jede $\delta$ Substitutionen enthält, während die Gesammt-Zahl $t$ als ein Vielfaches sowohl von $\varepsilon$ als von $\delta$ erscheint.

III. Auf diese Voruntersuchungen gestützt, kehre ich zu dem schon weiter oben bezeichneten Haupt-Gegenstande dieses Aufsatzes zurück, indem ich mich mit der Lösung der folgenden beiden Aufgaben beschäftige:

(\emph{A}.) „Alle \emph{nicht aequivalenten} Substitutionen zu finden, durch welche $\phi = x^2 + y^2 + z^2$ überhaupt in das $D$ fache einer unbestimmt gelassenen ternären Form mit der Determinante $-D$ übergeht.”

(\emph{B}.) „Wenn $f$ eine vorgelegte positive ternäre quadratische Form ist, alle \emph{unähnlichen} Substitutionen zu finden, durch welche $\phi = x^2 + y^2 + z^2$ in $Df$ übergeht.”

\leavevmode \Pg{B1852:358}\emph{A}. Die erste Aufgabe läßt sich nach dem, was oben über die linearen Systeme gesagt worden ist, darauf zurückführen, alle \emph{reducirten} Substitutionen mit der Determinante $D^2$ zu finden, welche $\phi$ in eine durch $D$ theilbare ternäre Form verwandeln. Nach der oben angegebenen Form der reducirten Systeme (\emph{R}.) handelt es sich also darum, die Congruenz
\[ (\alpha x)^2 + (\alpha'x + \beta'y)^2 + (\alpha''x + \beta''y + \gamma''z)^2 \equiv 0 \;(\mathrm{mod}\,D) \]
unabhängig von den Variabeln $x$, $y$, $z$ durch solche ganze Werthe von $\alpha$, $\alpha'$ u. s. w. zu erfüllen, welche den Bedingungen $\alpha\beta'\gamma'' = D^2$, $0 \leq \alpha' < \beta'$, $0 \leq \alpha'' < \gamma''$, $0 \leq \beta'' < \gamma''$ Genüge leisten. Die Congruenz-Bedingung ergiebt zunächst, da die Variable $z$ nur in dem dritten Quadrate vorkommt, $\gamma''^2 \equiv \beta''\Sic{323}\gamma'' \equiv 0 \;(\mathrm{mod}\,D)$ und sie kann daher durch die einfachere
\[ (\alpha x)^2 + (\alpha'x + \beta'y)^2 + (\alpha''x + \beta''y)^2 \equiv 0 \;(\mathrm{mod}\,D) \]
ersetzt werden. Das Problem ist hiernach immer auf die Lösung der drei sehr einfachen Congruenzen zweiten Grades
\[ \alpha^2 + \alpha'^2 + \alpha''^2 \equiv 0, \; \alpha'\beta' + \alpha''\beta'' \equiv 0, \; \beta'^2 + \beta''^2 \equiv 0 \;(\mathrm{mod}\,D) \]
zurückgeführt.

Ich beschränke meine weitere Untersuchung in diesem Aufsatze auf ungerade Werthe von $D$ ohne quadratischen Theiler und gebe hier zunächst die vollständige Behandlung für den besondern Fall, wenn statt $D$ eine ungerade Primzahl $\partial$ angenommen wird. Für diesen Fall $D = \partial$ können wegen $\alpha\beta'\gamma'' = \partial^2$, und da $\gamma''$ durch $\partial$ aufgehen muß, nur folgende Annahmen über die Werthe der die Diagonalreihe des reducirten Systems bildenden Coëfficienten $\alpha$, $\beta'$, $\gamma''$ gemacht werden:

1) $\alpha = 1$, $\beta' = \partial$, $\gamma'' = \partial$. Die obigen Congruenzen werden unter dieser Voraussetzung $1 + \alpha'^2 + \alpha''^2 \equiv 0$, $\alpha''\beta'' \equiv 0$, $\beta''^2 \equiv 0 \;(\mathrm{mod}\,\partial)$ mit den Beschränkungen, welche die Natur der reducirten Systeme mit sich bringt, und die hier darauf hinauskommen, daß $\alpha'$, $\alpha''$, $\beta''$ nicht negativ und $< \partial$ sein müssen; die zweite und dritte Congruenz geben $\beta'' \equiv 0$, und dann wegen $0 \leq \beta'' < \partial$, $\beta'' = 0$; die erste, nämlich die Congruenz $\alpha'^2 + \alpha''^2 \equiv -1 \;(\mathrm{mod}\,\partial)$, ergiebt entweder $\partial + 1$ oder $\partial - 1$ zusammengehörige Lösungen $\alpha'$, $\alpha''$, je nachdem $\partial \equiv 3$ oder \Pg{B1852:359}$\equiv 1 \;(\mathrm{mod}\,4)$ ist, und somit ebenso viele reducirte Systeme von der Form
\[ \begin{pmatrix} 1, & 0, & 0 \\ \alpha', & \partial, & 0 \\ \alpha'', & 0, & \partial \end{pmatrix} \]
welche allen Forderungen der Aufgabe entsprechen.

2) $\alpha = \partial$, $\beta' = 1$, $\gamma'' = \partial$. Die zu erfüllenden Congruenzen werden hier, wenn man immer die durch $\partial$ theilbaren Glieder fortläßt, $\alpha'^2 + \alpha''^2 \equiv 0$, $\alpha' + \alpha''\beta'' \equiv 0$, $1 + \beta''^2 \equiv 0$. Da $\alpha'$ der Bedingung $0 \leq \alpha' < 1$ genügen, d. h. $= 0$ sein muß, so gehen die erste und zweite in $\alpha''^2 \equiv 0$ und $\alpha''\beta'' \equiv 0$ über und zeigen, daß $\alpha'' \equiv 0$, also wegen der Bedingung $0 \leq \alpha'' < \partial$, $\alpha'' = 0$ sein muß; die Congruenz $1 + \beta''^2 \equiv 0 \;(\mathrm{mod}\,\partial)$ endlich ist nur dann lösbar und somit diese ganze Annahme nur dann statthaft, wenn $\partial \equiv 1 \;(\mathrm{mod}\,4)$ ist. Für diesen Fall allein also erhält man zwei reducirte Systeme von der Form
\[ \begin{pmatrix} \partial, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & \beta'', & \partial \end{pmatrix}, \]
wo statt $\beta''$ die beiden Werthe von $\sqrt{-1} \;(\mathrm{mod}\,\partial)$ zu setzen sind. Werden diese beiden Systeme mit den obigen $\partial - 1$ vereinigt, so hat man auch für $\partial \equiv 1 \;(\mathrm{mod}\,4)$, so wie schon oben für $\partial \equiv 3 \;(\mathrm{mod}\,4)$, bis jetzt $\partial + 1$ Systeme, welche den Bedingungen der Aufgabe Genüge leisten.

3) $\alpha = 1$, $\beta' = 1$, $\gamma'' = \partial^2$. Diese Annahme ist unmöglich; da nämlich für dieselbe $\alpha' = 0$ sein müßte, so führt sie zu den einander widersprechenden Congruenz-Bedingungen $1 + \alpha''^2 \equiv 0$, $\alpha''\beta'' = 0\Sic{324}$, $1 + \beta''^2 \equiv 0$. Es giebt also überhaupt für jede Primzahl $\partial$ genau $\partial + 1$ nicht aequivalente Substitutionen, durch welche $\phi$, die Summe von drei Quadraten, in das $\partial$fache einer ternären Form mit der Determinante $-\partial$ übergeht.

Ich wende mich jetzt zu der Behandlung des allgemeineren Falles, in welchem $D$ als Produkt beliebig vieler verschiedener ungerader Primzahlen angenommen wird. Hier ist zuerst zu bemerken, daß wegen der Congruenz $\beta'^2 + \beta''^2 \equiv 0$, welche für alle Primzahlen von der Form $4n + 3$ nur unter der Voraussetzung $\beta' \equiv \beta'' \equiv 0$ lösbar ist, $\beta'$ und $\beta''$ durch alle in $D$ \Pg{B1852:360}enthaltenen Primfaktoren dieser Form theilbar sein müssen; da nun $\alpha\beta'\gamma'' = D^2$ werden soll, und $\gamma''$ schon allein mit $D$ aufgehen muß, so kann $\alpha$ keinen einzigen dieser Primfaktoren enthalten. Die Primfaktoren von der Form $4n + 1$ vertheilen sich dagegen so auf $\alpha$ und $\beta'$ daß $\alpha$ alle diejenigen enthält, welche in $\beta'$ nicht aufgehen, und umgekehrt; denn bezeichnet $p$ irgend einen derselben, der in $\beta'$ nicht enthalten ist, so folgt aus den Congruenzen
\[ \alpha^2 + \alpha'^2 + \alpha''^2 \equiv 0, \quad \alpha'\beta' + \alpha''\beta'' \equiv 0, \quad \beta'^2 + \beta''^2 \equiv 0 \;(\mathrm{mod}\,p), \]
wenn man die zweite in der Form $\alpha'\beta' \equiv - \alpha''\beta''$ auf beiden Seiten quadrirt und dann für $\beta''^2$ den Werth $- \beta'^2$ aus der dritten setzt, $\alpha'^2\beta'^2 \equiv - \alpha''^2\beta'^2 \;(\mathrm{mod}\,p)$, oder, da man mit $\beta'^2$ fortdividiren darf, welches nach der Voraussetzung den Modul nicht enthalten soll, $\alpha'^2 + \alpha''^2 \equiv 0 \;(\mathrm{mod}\,p)$, mithin endlich wegen der ersten Congruenz auch $\alpha^2 \equiv 0 \;(\mathrm{mod}\,p)$ und $\alpha \equiv 0 \;(\mathrm{mod}\,p)$. Bezeichnet man demnach das Produkt aller in $D$ aufgehenden Primfaktoren von der Form $4n + 3$ durch $Q$, und das Produkt aller derer von der Form $4n + 1$ in irgend einer Zerfällung durch $P = P_1 P_2$, so daß $D = P_1 P_2 Q$ wird, so ist die allgemeinste Annahme, die man machen kann, $\alpha = P_1$, $\beta' = P_2 Q$ und $\gamma'' = D$ zu setzen, und den reducirten Systemen die Form
\[ \begin{pmatrix} P_1, & 0, & 0 \\ \alpha', & P_2 Q, & 0 \\ \alpha'', & \beta'', & D \end{pmatrix} \]
zu geben, wo $0 \leq \alpha' < P_2 Q$, $\alpha''$ und $\beta''$ nicht negativ und $< D$ sind. Die Congruenz-Bedingungen, von denen die Lösung des Problems abhängt, zerfallen nun in folgende sechs:
\begin{gather*}
\text{(1)}\ \ \alpha'^2 + \alpha''^2 \equiv 0 \;(\mathrm{mod}\,P_1), \quad \text{(2)}\ \ P_1^2 + \alpha'^2 + \alpha''^2 \equiv 0 \;(\mathrm{mod}\,P_2 Q), \\
\text{(3)}\ \ P_2 Q \alpha' + \alpha''\beta'' \equiv 0 \;(\mathrm{mod}\,P_1), \quad \text{(4)}\ \ \alpha''\beta'' \equiv 0 \;(\mathrm{mod}\,P_2 Q), \\
\text{(5)}\ \ P_2^2 Q^2 + \beta''^2 \equiv 0 \;(\mathrm{mod}\,P_1), \quad \text{(6)}\ \ \beta''^2 \equiv 0 \;(\mathrm{mod}\,P_2 Q),
\end{gather*}
wenn man jede der drei nach dem Modul $D$ geltenden einzeln in Hinsicht auf die beiden Moduln $P_1$ und $P_2 Q$ betrachtet. Um zunächst (4) und (6) zu genügen, ist erforderlich und hinreichend, daß $\beta''$ ein Vielfaches von $P_2 Q$ werde; setzt man \Pg{B1852:361}demnach $\beta'' = P_2Q\pdot\lambda$, wobei $0 \leq \lambda < P_1$ anzunehmen ist, so wird aus (5) und (3) resp.
\[ \tag*{(5$'$)} 1 + \lambda^2 \equiv 0 \;(\mathrm{mod}\,P_1), \qquad \text{(3$'$)}\quad \alpha' + \lambda\alpha'' \equiv 0 \;(\mathrm{mod}\,P_1), \]
und die (1), welche sich wegen (3$'$) auf die Form $\alpha''^2(1 + \lambda^2) \equiv 0 \;(\mathrm{mod}\,P_1)$ bringen läßt, ist wegen (5$'$) von selbst erfüllt. Es ist also nur noch nöthig, den drei Congruenzen (2), (5$'$) und (3$'$) zu genügen. Die (5$'$) liefert für $\lambda$ alle Werthe von $\sqrt{-1} \;(\mathrm{mod}\,P_1)$ zwischen den Grenzen 0 und $P_1$, deren Anzahl bekanntlich $2^{\pi_1}$ beträgt, wenn $\pi_1$ die Anzahl der in $P_1$ enthaltenen Primfaktoren bezeichnet, und deren jeder nach und nach statt $\lambda$ in (3$'$) eingesetzt werden kann. Um die Lösungen der (2) zu finden, sei $P_2$ in seine Primfaktoren zerfällt $= p_2\, p'_2\, p''_2 \EISdots{3}$ und $Q = q\, q'\, q'' \EISdots{4}$, dann ergeben sich für die einzelnen Moduln $p_2, p'_2, \EISdots{3}$ resp. $p_2 - 1$, $p'_2 - 1, \EISdots{3}$, und für die einzelnen Moduln $q$, $q'$, \EISdots{4} resp. $q + 1$, $q' + 1$, u. s. w. incongruente zusammengehörige Werthe von $\alpha'$ und $\alpha''$, mithin durch die bekannte Combination der Moduln eine Anzahl von
\[ (p_2 - 1)\pdot(p'_2 - 1)\pdot(p''_2 - 1)\EISdots{3}\,(q + 1)\pdot(q' + 1)\pdot(q'' + 1)\EISdots{4} = \Pi \]
Lösungen der (2), für welche $\alpha'$ und $\alpha''$ in den Grenzen 0 bis $P_2Q$ enthalten sind. Da aber den Werthen von $\alpha''$ ein größerer Spielraum verstattet ist, indem dieselben nur in dem weiteren Intervall von 0 bis $D = P_1\pdot P_2Q$ eingeschlossen zu sein brauchen, so kann man diesen letzteren Umstand dazu benutzen, um gleichzeitig der (3$'$) Genüge zu leisten, indem man unter den Gliedern der arithmetischen Reihe
\[ \alpha'', \quad \alpha'' + P_2Q, \quad \alpha'' + 2P_2Q, \EISdots{3}, \alpha'' + (P_1 - 1)\,P_2Q \]
den hierzu geeigneten Werth als den von $\alpha''$ nimmt, was immer möglich, da $\lambda$ zum Modul $P_1$ relative Primzahl ist. Auf diese Weise erhält man, zu jedem der $2^{\pi_1}$ Werthe von $\lambda$ aus (5$'$) zwischen 0 und $P_1$ und zu jeder der hiemit zu combinirenden $\Pi$ Lösungen $\alpha'$, $\alpha''$ der (2) zwischen 0 und $P_2Q$, einen und nur einen Werth von $\alpha''$ aus (3$'$) zwischen 0 und $D$, und folglich im Ganzen $2^{\pi_1}\Pi$ zusammengehörige Werthe von $\alpha'$, $\alpha''$ und $\beta'' = P_2Q\pdot\lambda$, welche allen Bedingungen zugleich Genüge leisten. Eben so groß ist also die Anzahl der reducirten Systeme von der obigen Form, welche einer \emph{bestimmten} Zerfällungs-Weise \Pg{B1852:362}$P_1\pdot P_2$ des Produktes $P$ der in $D = PQ$ enthaltenen Primfaktoren $4n + 1$ entsprechen. Um endlich die Summation aller dieser auf die einzelnen Zerfällungs-Arten von $P$ bezüglichen Anzahlen zu bewerkstelligen, bringe man den eben gefundenen Ausdruck $2^{\pi_1}\Pi$ auf die Form
\[ 2^{\pi}\pdot(q + 1)\pdot(q' + 1)\pdot(q'' + 1)\EISdots{3}\times\frac{1}{2}(p_2 - 1)\pdot\frac{1}{2}(p'_2 - 1)\pdot\frac{1}{2}(p''\Sic{325} - 1)\EISdots{3}, \]
wo $\pi$ die Anzahl aller Primfaktoren von $P$ bezeichnet und der erste Faktor
\[ 2^{\pi}\pdot(q + 1)\pdot(q' + 1)\pdot(q'' + 1)\EISdots{3} \]
nichts auf die besondere Zerfällung Bezügliches enthält; dann braucht die auszuführende Summation nur auf den zweiten Faktor
\[ \frac{1}{2}(p_2 - 1)\pdot\frac{1}{2}(p'_2 - 1)\pdot\frac{1}{2}(p''_2 - 1)\EISdots{3} \]
bezogen zu werden. Setzt man $P = p\,p'p''\EISdots{3}$ und $p = 2g + 1$, $p' = 2g' + 1$, $p'' = 2g'' + 1$ u. s. w., so sind die Faktoren des eben geschriebenen Produktes nichts anderes als irgend eine Combination der Zahlen $g, g', g'', \EISdots{3}$, und die Summe aller den verschiedenen Zerfällungen von $P = P_1\,P_2$ entsprechenden Produkte nichts anderes, als die Entwickelung des Ausdruckes
\[ (1 + g)\pdot(1 + g')\pdot(1 + g'')\EISdots{3}, \]
der wegen $g = \frac{1}{2}(p - 1)$, $g' = \frac{1}{2}(p' - 1)$, $g'' = \frac{1}{2}(p'' - 1)$, u. s. w. den Werth
\begin{gather*}
\frac{1}{2}(p + 1)\pdot\frac{1}{2}(p' + 1)\pdot\frac{1}{2}(p'' + 1)\EISdots{3}, \quad \mathrm{oder} \\
\frac{1}{2^{\pi}}\pdot(p + 1)\pdot(p' + 1)\pdot(p'' + 1)\EISdots{3}
\end{gather*}
annimmt. Schließlich ergiebt sich also für die Total-Anzahl aller reducirten Systeme und mithin auch für die aller nichtaequivalenten Substitutionen, durch welche die Form $\phi$ in das $D$fache einer unbestimmt gelassenen ternären Form mit der Determinante $-D$ übergeht, das sehr einfache Resultat
\[ (p + 1)\pdot(p' + 1)\EISdots{3}(q + 1)\pdot(q' + 1)\EISdots{3}, \]
ein Ausdruck, in welchem alle Primfaktoren von $D$ auf gleiche Weise und ohne Unterschied ihrer Beziehung zum Modul 4 eingehen, welcher also, wenn man ohne diese Unterscheidung \Pg{B1852:363}die Primfaktoren von $D$ mit $\partial$, $\partial'$, $\partial''$, \EISdots{3} bezeichnet, so daß $D = \partial\,\partial'\,\partial''\EISdots{3}$ gesetzt wird, auf das Produkt
\[
(\partial + 1)\pdot(\partial' + 1)\pdot(\partial'' + 1)\EISdots{3}
\]
hinauskommt, und beiläufig gesagt mit der Summe aller Faktoren von $D$ übereinstimmt.

Alle diese so gefundenen reducirten Substitutionen, welche nun noch mit beliebigen Subst. mit der Determinante 1 zusammengesetzt werden können, geben Formen mit der Determinante $-D$. \emph{Welche} von ihnen und \emph{wie viele} aber zu einer \emph{bestimmten} Form oder Klasse mit der Determinante $-D$ führen, dies kann erst durch Behandlung der zweiten jener beiden oben gestellten Aufgaben entschieden werden.

$B$. Die Lösung dieser zweiten Aufgabe läßt sich am leichtesten dadurch bewerkstelligen, daß man sie auf eine andere zurückführt, welche die der gegebenen Form \emph{zugeordnete} Form (\emph{forma adjuncta}) betrifft. Es seien $a$, $a'$, $a''$, $b$, $b'$, $b''$ die Coëfficienten der gegebenen positiven ternären Form $f$ mit der Determinante
\[
-D = ab^2 + a'b'^2 + a''b''^2 - aa'a'' - 2b\,b'b'';
\]
sei $F$ die der $f$ zugeordnete Form, und ihre Coëfficienten, wie bei Gauß,
\begin{align*}
A &= b^2 - a'a'', & A' &= b'^2 - aa'', & A'' &= b''^2 - aa' \\
B &= ab - b'b'', & B' &= a'b' - bb'', & B'' &= a''b'' - bb'.
\end{align*}
Aus den von Gauß im Art. 268 der \emph{Disq. Arithm.} entwickelten Relationen geht nun hervor, daß jede Substitution mit der Determinante $k = D^2$, welche $\phi$ in $Df$ verwandelt, durch Transposition eine solche liefert, durch welche die zugeordnete Form von $Df$, nämlich $D^2F$ in $-k^2\phi = -D^4\phi$, also $F$ selbst in $-D^2\phi$ übergeht. Da das Umgekehrte ebenfalls stattfindet, und da, wie schon oben bemerkt, die durch Transposition entstehenden Substitutionen ähnlich oder unähnlich sind, je nachdem diejenigen, aus denen sie hervorgehen, aequivalent sind oder nicht: so genügt es offenbar, um, wie es die zweite Aufgabe verlangt, alle \emph{unähnlichen} Substitutionen von $\phi$ in $Df$ zu ermitteln, alle \emph{nicht aequivalenten} von $F$ in $-D^2\phi$, oder, da alle Formen mit der Determinante $-1$ der einzigen $\phi$ aequivalent \Pg{B1852:364}sind, alle \emph{reducirten} Substitutionen aufzusuchen, durch welche $F$ in das $-D^2$ fache irgend einer unbestimmt gelassenen Form mit der Determinante $-1$ übergeht, d. h. alle \emph{reducirten} Substitutionen mit der Determinante $D^2$, welche $F$ in das $D^2$ fache irgend einer andern Form verwandeln, oder kurz, welche $F \equiv 0 \;(\mathrm{mod}\,D^2)$ machen. Die zweite Aufgabe ist hierdurch auf eine der ersten, bereits gelösten, vollkommen analoge zurückgeführt, nur daß hier die Form $\phi$ durch $F$, die unbestimmt gelassene Form mit der Determinante $-D$ durch eine mit der Determinante $-1$, und der Modul $D$ durch $D^2$ ersetzt wird. Es müssen nun, um auf $F$ eine reducirte Substitution anzuwenden, statt der Variabeln $x$, $y$, $z$ dieser Form die linearen Verbindungen derselben
\[ \xi = \alpha x, \quad \eta = \alpha' x + \beta' y, \quad \zeta = \alpha'' x + \beta'' y + \gamma'' z \]
in $F$ eingeführt werden, wobei, ebenso wie oben, $0 \leq \alpha' < \beta'$, $0 \leq \alpha'' < \gamma''$, $0 \leq \beta'' < \gamma''$, $\alpha \beta' \gamma'' = D^2$ angenommen wird. Wegen einer daraus hervorgehenden Vereinfachung der folgenden Untersuchung ist es zweckmäßig, die Form $f$ zuvor so einzurichten, daß $A''$, und daß auch $a'$ zu $D$ relative Primzahl wird, zwei Forderungen, denen bekanntlich, wenn sie nicht schon von selbst erfüllt sind, namentlich für ungerade Werthe von $D$ stets durch eine einfache Transformation genügt werden kann. Unter dieser Voraussetzung ist es erlaubt, die Congruenz $F \equiv 0 \;(\mathrm{mod}\,D^2)$ zuvor mit $A''$ zu multipliciren, und statt ihrer die hierdurch nach bekannten algebraischen Beziehungen (\emph{Disq. Arithm.} Art. 267) sich ergebende
\[ (A''\zeta + B\eta + B'\xi)^2 + D\pdot(a'\eta^2 + 2b''\xi\eta + a\xi^2) \equiv 0 \;(\mathrm{mod}\,D^2) \]
als Ausgangspunkt der anzustellenden Discussion zu wählen. Diese Congruenz, welche die eigenthümliche Form $U^2 + D\pdot V \equiv 0 \;(\mathrm{mod}\,D^2)$ hat, erfordert zunächst, da der zweite Bestandtheil der linken Seite durch $D$ theilbar ist, daß $U^2 \equiv 0 \;(\mathrm{mod}\,D)$ und, wenn man auch hier nur Werthe von $D$ \emph{ohne quadratischen Theiler} berücksichtigt, daß $U$ selbst $\equiv 0 \;(\mathrm{mod}\,D)$ sein muß\footnote{Es bezieht sich diese Folgerung auf eine Theorie, in der statt ganzer Zahlen lineare ganzzahlige Verbindungen der Variabeln $x, y, \EISdots{4}$ betrachtet werden, und die der Theorie der gewöhnlichen Congruenzen ersten Grades vollkommen analog ist.}; dies giebt $U^2 \equiv 0 \;(\mathrm{mod}\,D^2)$, $DV \equiv 0 \;(\mathrm{mod}\,D^2)$ \Pg{B1852:365}und $V \equiv 0 \;(\mathrm{mod}\,D)$. Man erhält also einzeln, als hinreichende und für den vorgezeichneten Fall auch als nothwendige Bedingungen
\begin{align*}
A''\zeta &+ B\eta + B'\xi \equiv 0 \;(\mathrm{mod}\,D),\\
a'\eta^2 &+ 2b''\xi\eta + a\xi^2 \equiv 0 \;(\mathrm{mod}\,D),
\end{align*}
welche, nach den Variabeln $x$, $y$, $z$ zerfällt, die folgenden sechs liefern:
\begin{gather*}
\text{(1)}\ A''\alpha'' + B\alpha' + B'\alpha \equiv 0,\quad \text{(2)}\ A''\beta'' + B\beta' \equiv 0,\quad \text{(3)}\ A''\gamma'' \equiv 0,\\
\text{(4)}\ a'\alpha'^2 + 2b''\alpha\alpha' + a\alpha^2 \equiv 0,\quad \text{(5)}\ a'\alpha'\beta' + b''\alpha\beta' \equiv 0,\quad \text{(6)}\ a'\beta'^2 \equiv 0.
\end{gather*}

Aus (3) folgt $\gamma'' \equiv 0$, aus (6), da auch $a'$ als zu $D$ relative Primzahl vorausgesetzt worden ist, folgt $\beta' \equiv 0$; wegen $\alpha\beta'\gamma'' = D^2$ muß daher $\beta' = D$, $\gamma'' = D$ und dann also $\alpha = 1$ sein; (5) ist hierdurch von selbst erfüllt; aus (2) wird $A''\beta'' \equiv 0$ also $\beta'' \equiv 0$, so daß, wegen $0 \leq \beta'' < D$, $\beta'' = 0$ sein muß. Die reducirten Systeme haben hiernach die Form
\[
\begin{pmatrix} 1, & 0, & 0 \\ \alpha', & D, & 0 \\ \alpha'', & 0, & D \end{pmatrix},
\]
und es bleiben nur noch für $\alpha'$ und $\alpha''$ die beiden Bedingungen
\[
\text{(1)}\ A''\alpha'' + B\alpha' + B' \equiv 0,\quad \text{(4)}\ a'\alpha'^2 + 2b''\alpha' + a \equiv 0 \;(\mathrm{mod}\,D)
\]
zu erfüllen. Die zweite, mit $a'$ multiplicirt, giebt
\[
(a'\alpha' + b'')^2 \equiv b''^2 - aa' = A'' \;(\mathrm{mod}\,D),
\]
woraus hervorgeht, daß $A''$ zu $D$ \emph{quadratischer Rest} sein muß, wenn überhaupt das Problem lösbar sein soll. Ist diese \emph{Haupt-Bedingung}, $A''\mathrm{R}D$ nach der Bezeichnung von \emph{Gauß}, erfüllt, und bedeutet $\mu$ die Anzahl der in $D$ aufgehenden Primfaktoren, so giebt es $2^{\mu}$ Werthe von $\sqrt{A''} \;(\mathrm{mod}\,D)$, und jeder derselben liefert aus der linearen Congruenz
\[
a'\alpha' + b'' \equiv \sqrt{A''} \;(\mathrm{mod}\,D),
\]
in welcher der Coëfficient $a'$ zu $D$ relative Primzahl ist, \emph{einen} Werth von $\alpha'$, während endlich die ebenfalls lineare Congruenz (1), in der auch der Coëfficient des Unbekannten $\alpha''$ zum Modul \Pg{B1852:366}relative Primzahl ist, zu jedem dieser $2^\mu$ Werthe von $\alpha'$ einen und nur einen zugehörigen von $\alpha''$ ergiebt. In diesem Falle erhält man also $2^\mu$ reducirte Substitutionen, welche $F \equiv 0 \;(\mathrm{mod}\,D^2)$ machen, und eben so viele unähnliche Substitutionen giebt es, welche $\phi$ in $Df$ verwandeln. Um die letzteren zu erhalten, genügt es, die eben gefundenen reducirten Substitutionen auf $F$ anzuwenden, die sich ergebenden $2^\mu$ durch $D^2$ theilbaren ternären Formen wirklich durch $-D^2$ zu dividiren, und die als Quotienten hervorgehenden Formen mit der Determinante $-1$, und zwar jede nur auf eine Weise, auf die Grundform $\phi = x^2 + y^2 + z^2$ zurückzuführen. Mit den Transformationen zur Determinante 1, durch welche das letztere bewerkstelligt wird, sind dann endlich jene reducirten Substitutionen resp. zusammenzusetzen, die Resultate der Composition ergeben die \emph{nichtaequivalenten} Substitutionen von $F$ in $-D^2\phi$, und, wenn man sie \emph{transponirt}, die \emph{unähnlichen} Substitutionen von $\phi$ in $Df$. Würde man bei der Zurückführung der obigen Formen mit der Determinante $-1$ auf die Grundform $\phi$ sämmtliche dies leistenden Transformationen benutzen, so erhielte man auf diesem Wege \emph{alle} Substitutionen von $\phi$ in $Df$, die jedoch, wie weiter unten angegeben wird, leichter aus den unähnlichen abgeleitet werden können.

Die zur Lösung des Problems unerläßliche Bedingung $A''$ zu $D$ quadratischer Rest zieht die allgemeinere nach sich, daß jede durch $F$ theilbare\Sic{326} Zahl zu $D$ quadratischer Rest sein muß, oder kurz $F$ zu $D$ q. R. Alle Formen dieser Art gehören zu demselben Genus, dem \emph{Genus principale}, dessen einzelne Charactere in \emph{Legendreschen} Zeichen ausgedrückt folgende sind:
\[ \EISleg{F}{\partial} = 1,\; \EISleg{F}{\partial'} = 1,\; \EISleg{F}{\partial''} = 1, \EISdots{4}, \]
wenn wiederum, wie oben, durch $\partial$, $\partial'$, $\partial''$, \EISdots{4} die sämmtlichen $\mu$ in $D$ aufgehenden Primfaktoren bezeichnet werden\footnote{Über die Eintheilung der ternären Formen in Genera siehe das Nähere in meiner Abhandlung in Crelle's Journal, 35. Band, Seite 126.}. Es ergiebt sich also als Resultat dieser Untersuchung, daß $\phi$ in das $D$fache jeder Form $f$ des \emph{Genus principale} durch eine \emph{gleiche} Anzahl, nämlich $2^\mu$, unähnlicher Substitutionen übergeht \Pg{B1852:367}, während die Formen der übrigen Genera auf diese Weise gar nicht erzeugt werden können.

Um \emph{alle} Substitutionen von $\phi$ in $Df$ zu finden, kann man, nach dem, was in II. allgemein über die Transformation irgend zweier Formen $\Phi$ und $\Psi$ in einander gesagt worden ist, die Substitutionen von $\phi$ in sich selbst mit den bereits erhaltenen unähnlichen von $\phi$ in $Df$ so zusammensetzen, daß jene (von $\phi$ in sich selbst) die erste Stelle bei der Composition einnehmen. Da die Zahl derselben bekanntlich 24 beträgt (\emph{Disq. Arithm.} Art. 285), wenn man, wie sich hier immer von selbst versteht, nur die mit der Determinante $+1$ rechnet, so erhält man auf diese Weise im Ganzen $24\pdot 2^{\mu}$ Substitutionen von $\phi$ in $Df$, und gilt dies ebenfalls für alle Formen $f$ des \emph{Genus principale}. Unter diesen Substitutionen befinden sich nun aequivalente und nicht-aequivalente gemischt. Um sie von einander zu sondern, bedarf man der Substitutionen von $f$ in sich selbst. Bezeichnet man die Anzahl der letzteren, nämlich die von mir sogenannte Transformations-Zahl der Form $f$, mit $\delta$, so liefert das in II. angegebene Verfahren Gruppen von je $\delta$ aequivalenten Substitutionen; die Totalanzahl $24\pdot 2^{\mu}$ muß also durch $\delta$ dividirt werden, um die Zahl der \emph{nicht-aequivalenten} Substitutionen von $\phi$ in $Df$ zu erhalten, gerade so, wie umgekehrt jene Totalanzahl aus der Zahl der \emph{unähnlichen} Substitutionen durch Multiplication mit 24, der Transformations-Zahl der Form $\phi$, hervorgegangen ist. Dieses Resultat, daß die Zahl der nicht-aequivalenten Substitutionen von $\phi$ in $Df$, und somit auch die Zahl der reducirten Substitutionen, welche $\phi$ in das $D$fache irgend einer der $f$ aequivalenten Form übergehen lassen, durch den Quotienten $\frac{24\pdot 2^{\mu}}{\delta}$ ausgedrückt wird, gewährt nun die deutlichste Einsicht in Betreff der schon oben aufgeworfenen Frage, wie viele der in (\emph{A}.) aufgestellten reducirten Substitutionen auf jede einzelne Klasse von aequivalenten Formen $f$ fallen: indem die Vertheilung nach dem umgekehrten Verhältnisse der Transformations-Zahlen dieser Klassen oder nach directem Verhältnisse ihrer \emph{Dichtigkeiten} geschieht, unter Dichtigkeit einer Klasse den reciproken Werth der ihr zugehörigen Transformations-Zahl verstanden, ein Begriff, über dessen Entstehung man Näheres in der oben citirten Abhandlung (Crelle's Journal, 35. Band) findet.

\leavevmode \Pg{B1852:368}\emph{C.} Es seien jetzt, um sogleich aus dieser Bemerkung eine wichtige Folgerung zu ziehen,
\[ f,\quad f',\quad f'', \EISdots{4} \]
die sämmtlichen unter einander nicht-aequivalenten positiven ternären Formen, mit der Det. $-D$, in deren $D$faches die Form $\phi$ transformirt werden kann, also sämmtliche Formen des \emph{Genus principale,} und seien resp.
\[ \delta,\quad \delta',\quad \delta'', \EISdots{4} \]
die ihnen zugehörigen Transformations-Zahlen. Man kann als diese Repräsentanten des \emph{Genus principale} die \emph{reducirten} Formen wählen, welche ich in einem besonderen Werkchen\footnote{Tabelle der reducirten pos. ternären q. Formen nebst Resultaten neuer Forschungen etc. Berlin bei Reimer 1851.} bis zur Determinante $-100$ berechnet habe. Die Form $\begin{pmatrix} 1, & 0\Sic{327}, & D \\ 0, & 0, & 0 \end{pmatrix}$ kommt, beiläufig bemerkt, nur dann im \emph{Genus principale} vor, wenn die sämmtlichen in $D$ aufgehenden Primfaktoren $\equiv 1 \;(\mathrm{mod}\,4)$ sind. Für die Determinante $-43$ enthält dieses Genus mit dem Charakter $\EISleg{F}{43} = 1$ die folgenden drei reducirten Formen mit ihren entsprechenden Transformations-Zahlen:
\[ \EISform{4}{1,&2,&22\\-1,&0,&0},\quad \EISform{6}{2,&2,&15\\1,&1,&1},\quad \EISform{2}{2&3,&9\\-1,&0,&-1}, \]
während die übrigen fünf mit derselben Determinante
\begin{gather*}
\EISform{8}{1,&1,&43\\0,&0,&0},\quad \EISform{2}{1,&4,&11\\-1,&0,&0},\quad \EISform{2}{2&3,&8\\-1,&-1,&0},\quad \EISform{2}{2,&5&5\\-1,&0&-1}, \\
\EISform{1}{3,&4,&5\\2,&1,&1}
\end{gather*}
dem anderen Genus mit dem Character $\EISleg{F}{43} = -1$ angehören. Die Anzahl der nicht-aequivalenten Substitutionen von $\phi$ in $Df$, von $\phi$ in $Df'$, von $\phi$ in $Df''$, u. s. w. beträgt nun resp.
\[ \frac{24\pdot 2^{\mu}}{\delta},\quad \frac{24\pdot 2^{\mu}}{\delta'},\quad \frac{24\pdot 2^{\mu}}{\delta''}, \EISdots{4}, \]
\Pg{B1852:369}folglich wird die Anzahl der nicht-aequivalenten Substitutionen von $\phi$ in das $D$fache irgend einer unbestimmt gelassenen Form, eine Anzahl, welche durch die Lösung der ersten Aufgabe (\emph{A}.) schon besonders bestimmt worden ist, durch die Summe aller jener Quotienten ausgedrückt, und man erhält die merkwürdige Relation
\begin{gather*}
\frac{24\pdot 2^{\mu}}{\delta} + \frac{24\pdot 2^{\mu}}{\delta'} + \frac{24\pdot 2^{\mu}}{\delta''} + \EISdots{4} = (\partial + 1)\;(\partial' + 1)\pdot(\partial'' + 1)\EISdots{4},\\
\mathrm{oder}\qquad \EISsum \frac{1}{\delta} = \frac{1}{24\pdot 2^{\mu}}\pdot(\partial + 1)\;(\partial' + 1)\pdot(\partial'' + 1)\EISdots{4}
\end{gather*}

Es ist dies \emph{einer} von den Sätzen über die \emph{Dichtigkeit} der zu einer Determinante oder zu einem Genus gehörigen Formen, deren ich bereits eine ganze Reihe, aber ohne Beweis, in der Abhandlung im 35. Bd. des Cr. J. und in dem erwähnten besonderen Werkchen mitgetheilt habe. In der That war mir diese Gattung von Sätzen mit ihren Beweisen schon vor sieben Jahren zugänglich geworden, als ich meine Kräfte ohne Erfolg auf das, bei den binären Formen durch \emph{Dirichlet} gelöste, scheinbar weit näher liegende Problem gerichtet hatte, die \emph{Anzahl} der zu einer gegebenen Determinante gehörigen Klassen nicht aeq. pos. ternärer Formen zu bestimmen. Und so blieb meine Mühe, wie es häufig bei Untersuchungen über schwierige Punkte der Zahlentheorie zu gehen pflegt, zwar schon damals nicht unbelohnt, wenn ich auch das ursprünglich gesteckte Ziel nicht erreichte, aber neue unablässige Beschäftigung mit dem Gegenstande und drei Jahre des angestrengtesten Nachdenkens waren erforderlich, bis sich endlich im Sommer des Jahres 1848 durch ein übrigens sehr einfaches, nunmehr auf alle quadratischen Formen anwendbares, Princip die Lösung des zuerst gestellten Problems und zwar als ein bloßes Corollar zu den erwähnten, weit früher gefundenen, Sätzen ergab. Der Hauptgedanke, durch welchen es mir möglich wurde, die so lange verborgen gebliebene Verknüpfung zwischen den Formeln für die \emph{Dichtigkeit} und denen für die \emph{Klassenzahl} zu entdecken, bestand, kurz angedeutet, darin, die Anzahl derjenigen Klassen ternärer Formen \emph{einzeln} zu betrachten, für welche $\delta$ einen gegebenen Werth annimmt, und namentlich derjenigen, für \Pg{B1852:370}welche $\delta > 1$ ist. Bezeichnet man die Anzahl der Klassen, denen die Transformations-Zahl
\[ \delta = 1,\ 2,\ 4,\ 6,\ 8,\ 12,\ 24 \]
zugehört, und andere Werthe von $\delta$ kommen nicht vor, resp. durch:
\[ \sigma_1,\ \ \sigma_2,\ \ \sigma_4,\ \ \sigma_6,\ \ \sigma_8,\ \ \sigma_{12},\ \ \sigma_{24}, \]
so wird der Ausdruck für die Dichtigkeit $\EISsum\frac{1}{\delta}$ offenbar:
\[ \sigma_1 + \frac{1}{2}\sigma_2 + \frac{1}{4}\sigma_4 + \frac{1}{6}\sigma_6 + \frac{1}{8}\sigma_8 + \frac{1}{12}\sigma_{12} + \frac{1}{24}\sigma_{24}, \tag*{($\mathfrak{M}$.)} \]
und der für die Gesammt-Zahl aller Klassen:
\[ \sigma_1 + \sigma_2 + \sigma_4 + \sigma_6 + \sigma_8 + \sigma_{12} + \sigma_{24}. \tag*{(\textit{H}.)} \]
Gelingt es daher, diese Anzahlen $\sigma$ \emph{bis auf eine} von ihnen \emph{a priori} zu bestimmen, so kann man diese eine noch unbekannte mittelst der Formel für die Dichtigkeit eliminiren und auf diese Weise zur vollständigen Bestimmung von $H$ gelangen. Die Werthe von $\sigma_4$, $\sigma_6$ u. s. w. ergeben sich nun wirklich aus der Art, wie die Determinante in Betreff ihrer Faktoren zusammengesetzt ist, während $\sigma_2$ von der Anzahl der Klassen positiver \emph{binärer} quadratischer Formen abhängt, welche zu den Determinanten $-2D$, $-D$ und zu sämmtlichen negativ zu nehmenden Theilern der Zahl $2D$ gehören, und zwar müssen, wenn es sich um ein bestimmtes Genus ternärer Form handelt, nur diejenigen binären Formen mit den eben bezeichneten Determinanten zugelassen werden, welche ebenfalls in bestimmten Generibus enthalten sind, deren Charactere aus denen des gegebenen ternären Genus leicht abgeleitet werden können. Es beruhen diese Resultate auf dem besonders von mir bewiesenen Satze, daß jede pos. ternäre Form, welche mehr als eine\footnote{nämlich die evidente Transformation, bei welcher die Variabeln ganz unverändert bleiben.} Transformation in sich selbst zuläßt, einer Form von folgender Art:
\[ \begin{pmatrix} a, & a', & a'' \\ b, & 0, & 0 \end{pmatrix} \quad \mathrm{oder} \quad \begin{pmatrix} a, & a', & a'' \\ b, & 0, & \frac{1}{2}a \end{pmatrix} \]
aequivalent ist, deren characteristische Eigenschaften darin bestehen, daß, wenn man die erste so:
\[ a x^2 + \psi, \]
\Pg{B1852:371}und das Doppelte der zweiten wie folgt
\[ \frac{1}{2}\, a\, (2x + y)^2 + \psi \]
schreibt, $a$ resp. $\frac{1}{2}\, a$ ein Theiler von $D$, und $\psi$ eine binäre Form mit der Determinante $-\frac{D}{a}$ resp. $-\frac{2D}{\frac{1}{2}a}$ wird: während auch umgekehrt, wie man sogleich sieht, für die eben geschriebenen ternären Formen stets $\delta > 1$ ist. Die mit den ternären Formen von dieser speciellen Beschaffenheit anzustellende Discussion hat dann die größte Ähnlichkeit mit derjenigen, welche \emph{Gauß} bei den binären Formen unternommen hat, um die Anzahl der von ihm so genannten \emph{formae ancipites} zu bestimmen, und wird auf dieselbe bei einer späteren Gelegenheit näher eingegangen werden. Um diese Bemerkungen hier noch in aller Kürze an einem Beispiel zu erläutern, wähle ich den Fall, wenn für $D$ eine Primzahl $\partial > 3$ angenommen, und von den beiden hierbei stattfindenden Geschlechtern nur das \emph{Genus principale} betrachtet wird, weil für dieses allein der Werth von $\mathfrak{M}$ oben gefunden worden ist. In diesem Falle kommen die Transformations-Zahlen $\delta = 12$ und $\delta = 24$ gar nicht vor, so daß $\sigma_{12} = \sigma_{24} = 0$ zu setzen ist, und bloß
\begin{align*}
\mathfrak{M} &= \sigma_1 + \frac{1}{2}\sigma_2 + \frac{1}{4}\sigma_4 + \frac{1}{6}\sigma_6 + \frac{1}{8}\sigma_8\,, \\
H &= \sigma_1 + \sigma_2 + \sigma_4 + \sigma_6 + \sigma_8
\end{align*}
geschrieben werden kann. Dagegen existirt immer eine Klasse von Formen, welche durch 4 Substitutionen in sich selbst übergehen\footnote{Für $D = \partial\partial'\partial''\EISdots{3} \equiv \pm 1\,(0) \;(\mathrm{mod}\,3)$ giebt es $2\pdot 3^{\mu - 1} - 1\,(-2)$ solcher Klassen.}; sie kann \emph{a priori} angegeben werden, indem sie als Repräsentant die Form $\begin{pmatrix} 1, & 2, & \frac{1}{2}(\partial + 1) \\ -1, & 0, & 0 \end{pmatrix}$ enthält, welche zum \emph{Genus principale} gehört oder nicht, je nachdem $-2$ zu $\partial$ quadratischer Rest ist, oder nicht, so daß für dieses Genus $\sigma_4 = 1$, wenn $\partial \equiv 1, 3 \;(\mathrm{mod}\,8)$, $\sigma_4 = 0$, wenn $\partial \equiv 5, 7 \;(\mathrm{mod}\,8)$. Ebenso giebt es für alle Determinanten, welche negative Primzahlen sind, (und überhaupt für alle negativen Determinanten ohne quadratischen Theiler) eine Form mit der Transformationszahl $\delta = 8$, nämlich die folgende Form $\begin{pmatrix} 1, & 1, & \partial \\ 0, & 0, & 0 \end{pmatrix}$, welche im \emph{Genus principale} enthalten ist, wenn $\partial \equiv 1 \;(\mathrm{mod}\,4)$; während $\delta = 6$ nur für $\partial \equiv 1 \;(\mathrm{mod}\,3)$ und dann bei der einen Form $\begin{pmatrix} 2, & 2, & \frac{1}{3}(\partial + 2) \\ 1, & 1, & 1 \end{pmatrix}$ vorkommt \Pg{B1852:372}, welche immer zum \emph{Genus principale} gehört. Die Werthe von $\sigma_6$ und $\sigma_8$ werden hiernach:
\begin{gather*}
\sigma_6 = 1 \text{ oder } 0, \text{ je nachdem } \partial \equiv 1 \text{ oder } 2 \;(\mathrm{mod}\,3),\\
\sigma_8 = 1 \text{ oder } 0, \text{ je nachdem } \partial \equiv 1 \text{ oder } 3 \;(\mathrm{mod}\,4),
\end{gather*}
und es sind mithin die drei Anzahlen $\sigma_4$, $\sigma_6$, $\sigma_8$ vollkommen bestimmt, sobald der Rest von $\partial$ $(\mathrm{mod}\,24)$ gegeben ist. Endlich findet man:
\[
\sigma_2 = \tfrac{1}{2}\mathfrak{H},\ \tfrac{1}{2}\mathfrak{H} - 1,\ \tfrac{1}{2}\mathfrak{H} - 2 \text{ oder } \tfrac{1}{2}\mathfrak{H} - 3,
\]
wo $\mathfrak{H}$ gleich ist der Anzahl der Klassen eigentlich sowohl als uneigentlich primitiver pos. binärer Formen $\psi$ mit der Determinante $-\partial$, für welche $\EISleg{-\psi}{\partial} = 1$, vermehrt um die Anzahl derer mit der Determinante $-2\partial$, für welche $\EISleg{-2\psi}{\partial} = 1$, und wo die vier Fälle auf resp.
\[
\partial \equiv 23 \;(\mathrm{mod}\,24),\ \partial \equiv 7, 5, 11,\ \partial \equiv 13, 17, 19,\ \partial \equiv 1 \;(\mathrm{mod}\,24)
\]
bezogen werden. Setzt man nun die so gefundenen Werthe von $\sigma_2$, $\sigma_4$ u. s. w. in $\mathfrak{M}$ und $H$ hinein, und eliminirt $\sigma_1$ mit Hülfe der Formel
\[
\mathfrak{M} = \EISsum \frac{1}{\delta} = \tfrac{1}{48}(\partial + 1),
\]
welche als specieller Fall für $D = \partial$ in der oben bewiesenen enthalten ist, so ergiebt sich nach Vereinigung der den verschiedenen Resten von $\partial$ $(\mathrm{mod}\,24)$ entsprechenden Resultate:
\[
H = \tfrac{1}{4}\mathfrak{H} + \tfrac{1}{48}(\partial + \theta),
\]
wo in den Fällen
\begin{align*}
\partial &\equiv 1,\ \ 5,\ \ 7,\ 11,\ 13,\ 17,\ 19,\ 23 \;(\mathrm{mod}\,24) \text{ resp.}\\
\theta &= 47,\ 19,\ 17,\ 13,\ 35,\ 31,\ 29,\ 1
\end{align*}
zu setzen ist. Dies ist die Anzahl der nichtaeq. ternären Formen mit der Determinante $-\partial$, welche zum \emph{Genus principale} gehören, deren $\partial$faches also, wie oben gezeigt, aus der Summe dreier Quadrate erzeugt werden kann. Will man den Werth von $\mathfrak{H}$ in dieser Formel auf die gewöhnlichen binären Klassenzahlen, welche \emph{Dirichlet} bestimmt hat, zurückführen, so wird der Ausdruck dafür nach den Resten von $\partial$ $(\mathrm{mod}\,8)$ verschieden. Bezeichnet man zu dem Ende durch $h(\partial)$, $h'(\partial)$ die Anzahl aller pos. binären Klassen, mit der Det. $-\partial$, welche eigentl. \Pg{B1852:373}resp. uneigentl. primitive Formen enthalten, ferner durch $h(2\partial)$ die Anzahl aller pos. binären Klassen mit der Det. $-2\partial$, so wird für $\partial \equiv 1 \;(\mathrm{mod}\,4)$, wo bekanntlich $h'(\partial) = 0$ ist,
\[ \mathfrak{H} = \frac{1}{2} h(\partial) + \frac{1}{2} h(2\partial); \]
für $\partial \equiv 3 \;(\mathrm{mod}\,8)$, wo bekanntlich $h'(\partial) = \frac{1}{3} h(\partial)$, wird
\[ \mathfrak{H} = h'(\partial) + \frac{1}{2} h(2\partial) = \frac{1}{3} h(\partial) + \frac{1}{2} h(2\partial); \]
endlich für $\partial \equiv 7 \;(\mathrm{mod}\,8)$ wird bloß $\mathfrak{H} = \frac{1}{2} h(2\partial)$.

IV. Wie so eben die Bestimmung der ternären Klassenzahl, wenn auch nur andeutungsweise, aus der obigen Formel für die Dichtigkeit abgeleitet wurde, so läßt sich die Lösung eines anderen Problems auf dieselbe Formel zurückführen, und zwar durch Betrachtungen, welche in weit näherem Zusammenhange mit dem Haupt-Gegenstande dieses Aufsatzes stehen. Es betrifft dieses Problem die Frage nach der Anzahl der Darstellungen einer Zahl durch die Summe von \emph{vier} Quadraten. Obwohl die hierauf bezüglichen Resultate bereits von \emph{Jacobi} aus der Theorie der elliptischen Funktionen gezogen worden sind, und derselbe große Mathematiker die hiezu nöthigen Principien dieser Theorie später in das Gewand der Zahlenlehre gekleidet hat, so fehlte es doch bisher an einem seinem eigentlichen Wesen nach arithmetischen Beweise, an einer directen Methode, um die betreffenden Sätze aufzufinden, wenn dieselben noch unbekannt wären\footnote{Wie ich neuerdings aus einer mündlichen Mittheilung erfahren habe, befindet sich auch \emph{Dirichlet} im Besitz einer solchen Methode, die mir aber bis jetzt nicht bekannt geworden ist.}. Der Gesichtspunkt, unter dem die Aufgabe hier als eine Anwendung der obigen Untersuchungen über die ternären Formen behandelt wird, erscheint um so naturgemäßer, da die zu leistende Zurückführung derjenigen ganz analog ist, durch welche \emph{Gauß} die Darstellung der Zahlen durch 3 Quadrate auf die binären Klassenzahlen reducirt hat, und auf alle quadratischen Formen mit gleichem Erfolge ausgedehnt werden kann. Aus diesem Grunde werde ich mich in mancher Hinsicht kürzer fassen dürfen; zugleich werde ich einige der hierbei vorkommenden Betrachtungen in etwas allgemeinerer Weise anstellen, als es für den vorliegenden Zweck \Pg{B1852:374}erforderlich wäre, um mich bei späteren Arbeiten auf dieselben berufen zu können.

Als bekannt oder aus bekannten Principien hervorgehend wird hier zunächst vorausgesetzt, daß jede pos. quaternäre Form mit der Determinante $-1$ und den Variabeln $u$, $x$, $y$, $z$ der einfachsten Form mit dieser Determinante $u^2 + x^2 + y^2 + z^2 = u^2 + \phi$ aequivalent ist; die Anzahl der Substitutionen dieser Form in sich selbst und somit auch die Anzahl der Substitution von $u^2 + \phi$ in irgend eine ihr aequivalente Form beträgt $2^3 \cdot 2 \cdot 3 \cdot 4 = 8 \cdot 24 = 192$, indem allgemein für eine Summe von $n$ Quadraten die Transformations-Zahl durch $2^{n-1} \cdot 2 \cdot 3 \cdot 4 \EISdots{3} n$ ausgedrückt wird. Hat man nun irgend eine Darstellung der Zahl $D$ durch $u^2 + \phi$ oder allgemeiner durch irgend eine beliebige Form $\Phi$ mit den Variabeln $u$, $x$, $y$, $\EISdots{4}$, so läßt sich die vorgelegte Form sofort in eine aequivalente $\Psi$ transformiren, deren \emph{erster Coëfficient} mit $D$ \emph{übereinstimmt}, wenn man hierzu eine Substitution mit der Determinante 1 anwendet, in der die Coëfficienten der \emph{ersten Verticalreihe}, d. h. die Coëfficienten von $u$ in den für die Variabeln $u, x, y, \EISdots{3}$ zu setzenden linearen Ausdrücken, mit den jener Darstellung entsprechenden Werthen der Variabeln zusammenfallen; und umgekehrt liefert jede der vorgelegten $\Phi$ aequivalente Form $\Psi$ mit dem ersten Coëfficienten $D$ eine Darstellung von $D$ durch $\Phi$, wenn man als Werthe der Variabeln die in der ersten Verticalreihe einer Substitution von $\Phi$ in $\Psi$ vorkommenden Coëfficienten annimmt. Alle verschiedenen Darstellungen von $D$ durch $\Phi$ können daher erhalten werden, wenn man alle dieser Form aequivalenten Formen mit dem ersten Coëfficienten $D$ aufstellt, sodann alle Substitutionen aufsucht, durch welche diese letzteren Formen aus $\Phi$ hervorgehen, und unter ihnen von den zu ein und derselben ersten Verticalreihe gehörigen Substitutionen je eine auswählt, um endlich die Werthe der Variabeln in $\Phi$ den Coëfficienten der ersten Verticalreihe in den so sich ergebenden Substitutions-Systemen gleich zu setzen. Es versteht sich, daß hier immer nur von \emph{primitiven} Darstellungen die Rede ist, d. h. von solchen, bei denen die den Variabeln zu ertheilenden Werthe keinen allen gemeinschaftlichen Faktor enthalten, indem bekanntlich diejenigen Darstellungen, \Pg{B1852:375}welche dieser Bedingung nicht genügen, leicht auf die anderen zurückgeführt werden können. Nennt man Kürze halber \emph{zusammengehörige} Substitutionen je zwei solche, bei denen die Werthe der in der ersten Verticalreihe der ihnen entsprechenden Substitutions-Systeme befindlichen Coëfficienten übereinstimmen, so ist nach dem eben Gesagten die Anzahl der Darstellungen von $D$ durch $\Phi$, gleich der Anzahl der \emph{nicht-zusammengehörigen} Substitutionen, mit der Determinante 1, durch welche $\Phi$ in Formen mit dem ersten Coëfficienten $D$ übergeht. Alle zusammengehörigen Substitutions-Systeme $V$, d. h. alle diejenigen mit einer gegebenen ersten Verticalreihe, werden ans\Sic{328} einem derselben $U$ erhalten, wenn man dieses nach und nach mit allen Systemen von folgender Art zusammensetzt:
\[
\left(\begin{array}{ccccc}
1, & \mathfrak{m}, & \mathfrak{n}, & \mathfrak{p}, & \EISdots{2} \\
0, & \alpha, & \beta, & \gamma, & \EISdots{2} \\
0, & \alpha', & \beta', & \gamma', & \EISdots{2} \\
0, & \alpha'', & \beta'', & \gamma'', & \EISdots{2} \\
\multicolumn{5}{c}{\EISdots{6}}
\end{array}\right), \tag*{(1.)}
\]
wo $\mathfrak{m}, \mathfrak{n}, \mathfrak{p}, \EISdots{3}$ beliebige ganze Zahlen bedeuten, und für die übrigen unbestimmt gelassenen Coëfficienten ein beliebiges System mit der Determinante 1 gesetzt werden kann; man sehe hierüber meine Abhandlung in Crelle's Journal, 28. Band, Seite 328. Jede der in (1.) enthaltenen Substitutionen läßt sich wiederum als aus zwei Substitutionen zusammengesetzt ansehen, deren erste darin besteht, die Variabeln $x, y, \EISdots{3}$ mittelst einer beliebigen Substitution $(S.)$ mit den Coëfficienten $\alpha, \beta, \EISdots{3}$ und der Determinante 1 zu transformiren, wobei $u$ unverändert bleibt, während bei der zweiten, die ich allgemein durch $(T.)$ bezeichne, bloß $u + \mathfrak{m}x + \mathfrak{n}y + \mathfrak{p}z + \EISdots{4}$ an Stelle von $u$ gesetzt wird. Die allgemeine Formel für zusammengehörige Substitutionen wird hiernach:
\[
V = U \times (S.) \times (T.) \quad \mathrm{oder} \quad V = U \times (1.),
\]
und alle nicht in ein und derselben Formel dieser Art enthaltenen Substitutionen sind auch nicht zusammengehörig. Es ist daher für die Theorie der Darstellung der Zahlen von Wichtigkeit, wenn man, um die Aufsuchung der \emph{nicht-zusammengehörigen} Substitutionen von $\Phi$ in eine oder mehrere andere \Pg{B1852:376}Formen zu erleichtern, von vorn herein jedesmal alle diejenigen Formen mit dem ersten Coëfficienten $D$ zusammenstellt, welche durch Substitutionen wie die in (\emph{S}.) oder (\emph{T}.), d. h. wie die in (1.) enthaltenen aus einander hervorgehen.

Das Bisherige kann auf Formen beliebigen Grades bezogen werden. Was nun ins Besondere die quadratischen Formen betrifft, so lassen sich alle diejenigen, welche denselben ersten Coëfficienten $D$ haben, wenn man sie zuvor mit $D$ multiplicirt, in folgender Weise ausdrücken:
\[
\Psi = \frac{1}{D} \left((Du + \xi)^2 - F\right), \tag*{(2.)}
\]
wo $\xi$ eine lineare, $F$ eine quadratische ganzzahlige Verbindung der Variabeln $x, y, \EISdots{3}$ \emph{ohne} $u$ vorstellt. Die hinreichende und nothwendige Bedingung, damit aus (2.) eine Form $\Psi$ mit ganzzahligen Coëfficienten hervorgehe, besteht darin, daß die Congruenz
\[
\xi^2 \equiv F\;(\mathrm{mod}\,D) \tag*{(3.)}
\]
unabhängig von den Variabeln $x, y, \EISdots{3}$ erfüllt sei, und kommt darauf hinaus, daß $F$ zu $D$ quadratischer Rest sein und deshalb die Form $F$ in, hierdurch näher bestimmte, Genera gehören muß. Jeder solchen Form $F$ entsprechen dann unendlich viele Formen $\Psi$, die erhalten werden, wenn man nach und nach alle sowohl congruente als incongruente Lösungen der (3.) statt $\xi$ in (2) einsetzt. Übrigens ist, wenn es sich um \emph{positive} quadr. Formen mit $n$ Variabeln und der Determinante $-\Delta$ handelt, $F$ eine \emph{negative} Form mit $n - 1$ Variabeln und, wie sich aus einfachen algebraischen Beziehungen ergiebt, mit der Determinante $-D^{n-2}\pdot\Delta$. Wendet man jetzt, um unter allen möglichen Formen (2.) die je zusammengehörigen zu entdecken, auf (2.) die Substitutionen (\emph{S}.) an, d. h. verwandelt man $x, y, \EISdots{3}$ in beliebige lineare ganzzahlige Verbindungen dieser Variabeln mit der Determinante 1, ohne $u$ zu ändern, so durchläuft $F$ die ganze Reihe der aequivalenten Formen einer Klasse, und zwar kommt jede dieser Formen hierbei genau $\delta$ mal zum Vorschein, wenn $\delta$ die der Klasse zugehörige Transformations-Zahl, d. h. die Anzahl der Transformationen irgend einer ihrer Formen in sich selbst, bedeutet, eine Anzahl, die natürlich für verschiedene Klassen verschieden ausfallen kann. Läßt man \Pg{B1852:377}daher, bei der Bildung der Formen $\Psi$ mit dem ersten Coëfficienten $D$, in (2.) nur solche Formen $F$ zu, welche zu \emph{verschiedenen} Klassen gehören, so kommen unter den Substitutionen ($S$.) nur noch diejenigen zur Sprache, durch welche $F$ in sich selbst übergeht. Die Substitutionen ($T$.) ferner, bei denen $u + \mathfrak{m}x + \mathfrak{n}y + \mathfrak{p}z + \EISdots{4}$ statt $u$ gesetzt wird, haben, auf (1\Sic{329}.) angewendet, keine andere Wirkung, als $\xi$ in $\xi + D(\mathfrak{m}x + \mathfrak{n}y + \mathfrak{p}z + \EISdots{3})$, also in die ganze Reihe der unter einander \emph{congruenten} Werthe überzuführen. Diese Substitutionen werden daher einfach dadurch von der Untersuchung ausgeschlossen, daß man in (2.) nur solche lineare Verbindungen von $x, y, \EISdots{3}$ als Werthe von $\xi$ zuläßt, deren Coëfficienten zu einem bestimmten Restensysteme $(\mathrm{mod}\,D)$ gehören, also etwa zwischen $0$ und $D$ oder zwischen $-\frac{1}{2}D$ und $\frac{1}{2}D$ liegen. Die hier auftretende Frage, ob die noch zu untersuchenden $\delta$ Substitutionen ($S$.), durch welche $F$ in sich selbst übergeht also ungeändert bleibt, indem sie $\xi$ ändern, zu wesentlich verschiedenen Formen $\Psi$, oder nur zu solchen führen, welche wiederum durch eine der Substitutionen ($T$.) in einander verwandelt werden können, mit andern Worten ob jene $\delta$ Substitutionen congruente oder incongruente Werthe von $\xi$ liefern: diese Frage, welche näher erörtert zu vielfachen und lästigen Unterscheidungen der hierbei möglichen Fälle Anlaß geben würde, kann glücklicherweise dadurch umgangen werden, daß man die zu ein und derselben Form $F$ und zu incongruenten Werthen von $\xi$ gehörigen Formen $\Psi$ in (2.) in ihrer \emph{Gesammtheit} und nicht jede einzeln hinsichtlich ihrer Entstehung aus Transformation einer vorgelegten Form $\Phi$ untersucht, indem es bei der hier allein wichtigen Unterscheidung der zusammengehörigen und nicht zusammengehörigen Substitutionen ganz gleichgültig ist, ob die hervorgehenden Formen identisch sind oder nicht.

Aus diesen Betrachtungen ergiebt sich nun endlich folgendes Resultat für die Darstellungen der Zahl $D$ durch eine positive quadr. Form $\Phi$ mit $n$ Variabeln und der Determinante $-\Delta$. Es seien
\[ F_1,\quad F_2,\quad F_3, \EISdots{4} \]
\Pg{B1852:378}die sämmtlichen \emph{nicht aequivalenten} negativen quadr. Formen mit $n - 1$ Variabeln und der Determinante $-D^{n-2}\Delta$, für welche, wenn man sie statt $F$ setzt, die Congruenz (3.) lösbar wird; seien
\[ \varpi_1, \quad \varpi_2, \quad \varpi_3, \EISdots{4} \]
die Anzahlen derjenigen incongruenten Lösungen $\xi$ der Congruenzen resp. $\xi^2 \equiv F_1 \;(\mathrm{mod}\,D)$, $\xi^2 \equiv F_2 \;(\mathrm{mod}\,D)$, u. s. w., welche, nebst der entsprechenden Form $F$ in (2.) eingesetzt, solche Formen $\Psi$ ergeben, die mit der vorgelegten $\Phi$ zu derselben Klasse gehören, so daß die Gesammtheit der Formen $\Psi$ mit dem ersten Coëfficienten $D$, welche $\Phi$ aequivalent sind; $\varpi_1 + \varpi_2 + \varpi_3 + \EISdots{3}$ beträgt; seien ferner
\[ \delta_1, \quad \delta_2, \quad \delta_3, \EISdots{4} \]
die Transformations-Zahlen der Formen resp. $F_1, F_2, F_3, \EISdots{3}$; sei endlich $\varepsilon$ die Zahl der Transformationen von $\Phi$ in sich selbst, also auch von $\Phi$ in irgend eine ihr aequivalente Form: dann giebt es $\varpi_1\varepsilon$ Substitutionen von $\Phi$ in die eine oder andere der $\varpi_1$ Formen $\Psi$, welche aus $F_1$ hervorgehen, und unter ihnen befinden sich immer Gruppen von je $\delta_1$ zusammengehörigen (mit derselben ersten Verticalreihe der Substitutions-Coëfficienten), welche theils zu derselben, theils zu verschiedenen dieser $\varpi_1$ Formen $\Psi$ führen können; ebenso $\varpi_2\varepsilon$ Subst. von $\Phi$ in die $\varpi_2$ aus $F_2$ hervorgehenden Formen $\Psi$, und unter ihnen Gruppen von je $\delta_2$ zusammengehörigen, $\varpi_3\varepsilon$ Subst. von $\Phi$ in die $\varpi_3$ aus $F_3$ hervorgehenden $\Psi$ in Gruppen von je $\delta_3$ zusammengehörigen, und so weiter fort; und die Zahl der Darstellungen von $D$ durch $\Phi$ beträgt, in Übereinstimmung mit der Zahl der nicht-zusammengehörigen Substitutionen von $\Phi$ in die Gesammtheit aller $\varpi_1 + \varpi_2 + \varpi_3 + \EISdots{3}$ Formen $\Psi$:
\[ \frac{\varpi_1\varepsilon}{\delta_1} + \frac{\varpi_2\varepsilon}{\delta_2} + \frac{\varpi_3\varepsilon}{\delta_3} + \EISdots{4} \]

Für die weitere Entwickelung dieser Theorie in ihrer größten Allgemeinheit ist es von Wichtigkeit, statt der Zahl der Darstellungen von $D$ durch $\Phi$ lieber den Quotienten zu betrachten, welcher sich ergiebt, wenn man diese Zahl durch $\varepsilon$ dividirt, oder mit andern Worten das Produkt aus der Zahl der Darstellungen \Pg{B1852:379}in die Dichtigkeit der betreffenden Klasse. Dieser Quotient oder dieses Produkt wird dann durch die Formel
\[ \frac{\varpi_1}{\delta_1} + \frac{\varpi_2}{\delta_2} + \frac{\varpi_3}{\delta_3} + \EISdots{4}\ \mathrm{oder}\ \EISsum \frac{\varpi}{\delta} \tag*{(4.)} \]
ausgedrückt.

Für den Fall, welcher uns hier allein beschäftigt, wenn $n = 4$, und die vorgelegte Form $\Phi$ mit $u^2 + \phi$ zusammenfällt, wird $F$ eine negative ternäre Form mit der Determinante $- D^2$. Ihre zugeordnete Form wird, wie aus bloß algebraischen Eigenschaften der Coëfficienten-Verbindungen einer quaternären Form hervorgeht, eine durch $D$ theilbare positive ternäre Form, und setzt man dieselbe $= Df$, so ist $- D$ die Determinante von $f$, und $F$ selbst wiederum die zugeordnete Form von $f$. Da ferner wegen der Congruenz (3.) $F$ zu $D$ quadratischer Rest sein muß, so gehört die Form $f$ mit der Determinante $- D$ zum \emph{Genus principale.} Wir haben es daher hier mit denselben ternären Formen $f$ und ihren zugeordneten $F$ zu thun, welche oben unter III. $A$) und $B$) Gegenstand der Betrachtung waren, und von denen dort gezeigt worden ist, daß $Df$ aus $\phi$ und $- D^2\phi$ aus $F$ durch Transformationen mit der Determinante $D^2$ erhalten werden kann. Die Zahl der incongruenten Lösungen der Congruenz (3.) beträgt, wenn auch hier $D$ als Produkt von $\mu$ verschiedenen ungeraden Primzahlen $\partial$, $\partial'$, $\partial''$, \EISdots{4} angenommen wird, für jede der Formen $F$ : $2^{\mu}$, wie sich leicht durch Betrachtungen ergiebt, denen ähnlich, welche Gauß in Art. 233. der \emph{Disq. Arithm.} angedeutet hat. Da nun die sämmtlichen aus (2.) hervorgehenden quaternären Formen $\Psi$ mit der Determinante $- 1$ ohne Ausnahme der einen $u^2 + \phi$ aequivalent sind, so wird hier
\[ \varpi_1 = \varpi_2 = \varpi_3 = \EISdots{4} = 2^{\mu}, \]
und die obige allgemeine Formel für die Zahl der Darstellungen wird nach Einsetzung dieser Werthe und des Werthes von $\varepsilon = 8 \pdot 24$:
\[ 8 \pdot 24 \pdot 2^{\mu} \pdot \EISsum \frac{1}{\delta}\,. \]
Da sich endlich die hier vorkommende Summe $\EISsum \frac{1}{\delta}$ auf das \emph{Genus principale} für die pos. ternären Formen mit der Determinante \Pg{B1852:380}$-D$ bezieht, und da die Dichtigkeit für eben dieses Genus oben in III. \emph{C}) durch die Formel
\[ \EISsum \frac{1}{\delta} = \frac{1}{24\pdot 2^{\mu}}\pdot(\partial + 1)\pdot(\partial' + 1)\pdot(\partial'' + 1)\EISdots{4} \]
ausgedrückt worden ist, so ergiebt sich schließlich:
\[ 8\pdot(\partial + 1)\pdot(\partial' + 1)\pdot(\partial'' + 1)\EISdots{4} \]
als Anzahl der Darstellungen der Zahl $D = \partial\partial'\partial''\EISdots{4}$ durch die Summe von 4 Quadraten, zunächst für den in diesem Aufsatze allein vollständig entwickelten Fall, wenn $D$ ohne quadratischen Theiler angenommen wird. Um auch die übrigen Fälle zu erledigen, ist es nöthig, den Aufgaben (\emph{A}.) und (\emph{B}.) in III. ebenfalls eine größere Entwickelung zu geben. Man findet dann für
\[ D = \partial^{m}\partial'^{m'}\partial''^{m''}\EISdots{4} = N \]
das 8 fache, für $D = 2N$ das 24 fache, und für $D = 4N$ das 16 fache des folgenden Ausdrucks:
\[ \partial^{m-1}(\partial + 1)\pdot\partial'^{m'-1}(\partial' + 1)\pdot\partial''^{m''-1}(\partial'' + 1)\EISdots{4} \]
oder anders geschrieben:
\[ (\partial^{m} + \partial^{m-1})\pdot(\partial'^{m'} + \partial'^{m'-1})\pdot(\partial''^{m''} + \partial''^{m''-1})\EISdots{4} \]
als Anzahl der \emph{primitiven} Darstellungen, d. h. als Anzahl der Darstellungen durch 4 Quadrate \emph{ohne} gemeinschaftlichen Theiler. Die durch 8 oder höhere Potenzen von 2 theilbaren Zahlen lassen gar keine primitiven Darstellungen zu.

Um hieraus endlich die Anzahl \emph{aller} Darstellungen abzuleiten, gleichviel ob primitiv oder nicht, hat man nur die Formeln zu addiren, welche $D$ selbst und allen den Zahlen entsprechen, welche aus $D$ durch Division mit den darin aufgehenden quadratischen Theilern entspringen. Z. B. für den Fall $D = \partial^{m}$ erhält man resp.
\[ \partial^{m} + \partial^{m-1},\quad \partial^{m-2} + \partial^{m-3},\quad \partial^{m-4} + \partial^{m-5},\EISdots{5} \]
als 8ten Theil der Darstellungen, welche den quadratischen Divisoren 1, $\partial^{2}$, $\partial^{4}$, \EISdots{4} entsprechen, eine Reihe, welche entweder mit $\partial + 1$, oder mit 1 abbricht, je nachdem $m$ ungerade oder gerade ist, deren Summe also für beide Fälle
\[ \partial^{m} + \partial^{m-1} + \EISdots{4} + \partial + 1 \]
\Pg{B1852:381}beträgt und mit der Summe aller Faktoren von $\partial^m$ übereinstimmt. Allgemein hat man für $D = N = \partial^m \partial'^{m'} \partial''^{m''}\EISdots{4}$ alle Ausdrücke zu addiren, welche aus dem Produkte
\[ \Gamma \pdot \Gamma' \pdot \Gamma'' \EISdots{4} \]
hervorgehen, wenn man statt $\Gamma$ nach und nach alle Glieder der Reihe
\[ \partial^m + \partial^{m-1},\quad \partial^{m-2} + \partial^{m-3},\quad \partial^{m-4} + \partial^{m-5}, \EISdots{4} \tag*{($\Gamma$.)} \]
setzt, welche entweder mit $\partial + 1$ oder mit 1 abbricht; statt $\Gamma'$ nach und nach alle Glieder der Reihe
\[ \partial'^{m'} + \partial'^{m'-1},\quad \partial'^{m'-2} + \partial'^{m'-3},\quad \partial'^{m'-4} + \partial'^{m'-5}, \EISdots{4}, \tag*{($\Gamma'$.)} \]
welche entweder mit $\partial' + 1$ oder mit 1 abbricht; statt $\Gamma''$ alle Glieder der Reihe
\[ \partial''^{m''} + \partial''^{m''-1},\; \partial''^{m''-2} + \partial''^{m''-3},\; \partial''^{m''-4} + \partial''^{m''-5}, \EISdots{3}, \tag*{($\Gamma''$.)} \]
welche mit $\partial'' + 1$ oder 1 abbricht, u. s. w. Die Summation der so durch Combination der Reihen ($\Gamma$.), ($\Gamma'$.), ($\Gamma''$.) \EISdots{3} entstehenden Produkte führt offenbar zu demselben Resultate, als wenn man statt dessen schlechthin alle Glieder der Reihen
\[ \begin{array}{llll}
\partial^m, & \partial^{m-1}, & \partial^{m-2}, \EISdots{5}, & \partial, 1 \\
\partial'^{m'}, & \partial'^{m'-1}, & \partial'^{m'-2}, \EISdots{5}, & \partial', 1 \\
\partial''^{m''}, & \partial''^{m''-1}, & \partial''^{m''-2}, \EISdots{5}, & \partial'', 1 \\
\multicolumn{4}{c}{\EISdotline}
\end{array} \]
durch Multiplication mit einander combinirt hätte; in beiden Fällen erhält man das Produkt der Summen
\[ \begin{array}{llllll}
\partial^m & + \partial^{m-1} & + \EISdots{5} & + \partial & + 1 \\
\partial'^{m'} & + \partial'^{m'-1} & + \EISdots{5} & + \partial' & + 1 \\
\partial''^{m''} & + \partial''^{m''-1} & + \EISdots{5} & + \partial'' & + 1 \\
\multicolumn{5}{c}{\EISdotline\,,}
\end{array} \]
also wiederum die Summe aller Faktoren der Zahl $D$. Für die geraden Zahlen endlich ist zu bemerken, daß $D = 2^{2\tau+1} \pdot N$, $2^{2\tau+2} \pdot N$ genau ebenso viele Darstellungen als resp. $D = 2N$, $4N$ zulassen. $D = 2N$ wird wie $D = N$ behandelt, nur sind hier alle Ausdrücke mit 24 statt wie dort mit 8 zu multipliciren; für $D = 4N$ sind die durch 4 theilbaren von den ungeraden quadratischen Divisoren zu unterscheiden; erstere führen auf die 8fache, letztere auf die 16fache Faktorensumme der Zahl $N$. \Pg{B1852:382}Alle Fälle lassen sich also dahin vereinigen, daß die Anzahl der Darstellungen der Zahl $D$ durch beliebige vier Quadrate für ungerade Werthe von $D$ mit der 8 fachen, für gerade Werthe mit der 24 fachen Summe der \emph{ungeraden} Faktoren von $D$ übereinstimmt. Genau in derselben Form ergiebt sich dieses Resultat aus der Theorie der elliptischen Funktionen mittelst der Relation, durch welche die 4te Potenz der Reihe
\[
1 + 2q + 2q^4 + 2q^9 + 2q^{16} + \EISdots{4}
\]
in eine einfache Reihe ausgedrückt wird, eine Relation, welche nun wiederum umgekehrt als eine Folge aus jenem Resultate abgeleitet werden kann.

Die hier angewandte Methode, die primitiven Darstellungen einer Zahl $D$ durch die Summe von 4 Quadraten zu finden, erscheint, wie sie im Obigen vorgetragen worden ist, im genauesten Zusammenhange mit der Theorie der positiven ternären quadratischen Formen. Dem aufmerksamen Leser wird jedoch nicht entgangen sein, daß die ganze Betrachtung, wenn man alle erforderlichen Momente zusammenfaßt, darauf hinausläuft, die Form $u^2 + \phi$, d. h. $u^2 + x^2 + y^2 + z^2$ in das $D$ fache dieser selben Form zu transformiren. Das obige Verfahren fängt damit an, die Form $u^2 + \phi$ in
\[
\frac{1}{D}\left((Du + \xi)^2 - F\right) \tag*{(2.)}
\]
zu verwandeln; da nun wiederum $F$ vermöge der in III. (\emph{B}.) angestellten Betrachtungen in $-D^2\phi$ transformirt werden kann, so wird man, durch Zusammensetzung der Substitutionen, von $u^2 + \phi$ ausgehend, zu der Form
\[
\frac{1}{D}\left((Du + \xi')^2 + D^2\phi\right)
\]
geführt, welche, da $\xi'$, der aus $\xi$ hervorgehende lineare Ausdruck, nothwendig durch $D$ theilbar sein muß, mittelst einer einfachen auf $u$ allein bezüglichen Transformation in
\[
\frac{1}{D}\left((Du)^2 + D^2\phi\right),
\]
oder nach wirklicher Division mit $D$ in
\[
D\pdot(u^2 + \phi)
\]
\Pg{B1852:383}übergeht. Daß eine solche Transformation von $u^2 + \phi$ in $D\pdot(u^2 + \phi)$ immer möglich ist, und daß jeder Darstellung von $D$ durch die Summe von 4 Quadraten eine hierzu geeignete Substitution entspricht, geht schon aus der bekannten \emph{Euler}schen Formel für das Produkt zweier Summen von 4 Quadraten hervor, wenn man in dieser Formel die Quadrate der einen Summe als numerisch gegebene Werthe, und nur die der andern als variabel ansieht. Die \emph{Euler}sche Formel, unter diesem neuen Gesichtspunkte betrachtet, setzt jedoch bereits die Kenntniß der Darstellungen der Zahl $D$ voraus, und lehrt nur, wie aus ihnen die Transformationen von
\[ u^2 + x^2 + y^2 + z^2 \]
in
\[ D\pdot(u^2 + x^2 + y^2 + z^2) \]
abgeleitet werden können, während der Zweck der hier angestellten Untersuchungen gerade darin besteht, jene Transformationen unabhängig hiervon zu ermitteln und aus ihnen umgekehrt die Darstellungen hervorgehen zu lassen. Diese Aufgabe ist im Vorhergehenden gleichsam Schritt für Schritt zur Lösung gebracht worden. Eine mehr directe Lösung, welche ich hier noch kurz andeuten will, würde darin bestehen, zunächst alle reducirten Substitutionen aufzusuchen, durch welche $u^2 + \phi$ in das $D$fache irgend einer noch unbestimmt gelassenen quaternären Form mit der Determinante $-1$ übergeht, also die Congruenz
\begin{align*}
&(\alpha u)^2 + (\alpha' u + \beta' x)^2 + (\alpha'' u + \beta'' x + \gamma'' y)^2 \\
&\qquad + (\alpha''' u + \beta''' x + \gamma''' y + \delta''' z)^2 \equiv 0 \;(\mathrm{mod}\,D)
\end{align*}
unabhängig von den Variabeln $u$, $x$, $y$, $z$ durch solche Werthe von $\alpha$, $\alpha'$, \EISdots{5} zu erfüllen, welche den Bedingungen
\begin{gather*}
\alpha\beta'\gamma''\delta''' = D^2, \quad 0 \leq \alpha' < \beta', \quad 0 \leq \alpha'' < \gamma'', \quad 0 \leq \beta'' < \gamma'', \\
0 \leq \alpha''' < \delta''', \quad 0 \leq \beta''' < \delta''', \quad 0 \leq \gamma''' < \delta'''
\end{gather*}
Genüge leisten, ein Problem, welches dem in III. (\emph{A}.) behandelten analog ist; sodann die aus diesen reducirten Substitutionen und nachherige Division mit $D$ hervorgehenden Formen mit der Determinante $-1$ durch neue Substitutionen auf die ihnen allen aequivalente $u^2 + \phi$ zurückzuführen. Jeder der \Pg{B1852:384}reducirten Substitutionen entsprechen auf diese Weise $8\pdot 24$ Transformationen von $u^2 + \phi$ in $D\pdot(u^2 + \phi)$, von denen aber je 24, welche mittelst der Transformationen von $\phi$ in sich selbst mit einander zusammenhängen, dieselbe erste Verticalreihe haben und nur \emph{eine} Darstellung liefern. Merkwürdig bleibt bei diesen Betrachtungen der Umstand, daß die Aufgabe, eine Summe von Quadraten in das $D$ fache einer solchen Summe, und die allgemeinere, bei einer \emph{geraden} Anzahl von Variabeln \emph{stets} lösbare, nämlich irgend eine quadratische Form in das $D$ fache einer andern Form mit derselben Determinante zu transformiren, für 4 und auch schon für 2 Variabeln mit rein algebraischen Formeln, wie z. B. die \emph{Euler}sche, in unmittelbarer Verbindung steht, während z. B. für 6 Variabeln dergleichen die Multiplication betreffende identische Formeln nicht zu existiren scheinen; wogegen neuerdings von einigen Algebraikern eine Relation entdeckt worden ist, durch welche allgemein das Produkt zweier Summen von 8 Quadraten wiederum in die Summe von 8 Quadraten ausgedrückt wird, ein Resultat, dessen Ausdehnung auf den Fall, wo die Zahl der Quadrate irgend eine Potenz von 2 ist, noch fraglich bleibt. Es scheint daher, daß dergleichen Transformationen je nach der Zahl der Variabeln bald einen rein arithmetischen, bald einen algebraischen Character annehmen. Welcher von diesen beiden Fällen aber die Regel, welcher die Ausnahme ist, kann erst durch fernere diesen Gegenstand betreffende Untersuchungen ausgemacht werden.

V. Da fast bei allen in diesem Aufsatze behandelten Aufgaben die Substitutionen eine wesentliche Rolle spielen, mittelst welcher eine pos. ternäre quadr. Form in sich selbst transformirt werden kann, so füge ich zum Schlusse zwei Tafeln bei, aus welchen diese Substitutionen für \emph{reducirte} Formen, auf die sich bekanntlich alle anderen zurückführen lassen, sofort abgeschrieben werden können. Ich habe zwar schon in dem oben erwähnten besonderen Werkchen über die ternären Formen dergleichen Tafeln aufgestellt; ich hoffe aber, daß die hier beigefügten noch übersichtlicher und brauchbarer sein werden. Zum bessern Verständniß wiederhole ich hier erst noch kurz die Definition der reducirten Formen, wie dieselbe zuerst von \Pg{B1852:385}\emph{Seeber} aufgestellt, sodann von mir in einigen Punkten vereinfacht worden ist:

1) Die ternäre Form $\begin{pmatrix} a, & a', & a'' \\ +b, & +b', & +b'' \end{pmatrix}$, in der $a$, $a'$, $a''$, $b$, $b'$, $b''$ sämmtlich positiv sind, heißt \emph{reducirt}, wenn die Hauptbedingungen:
\[ a \leq a' \leq a'', \quad 2b \leq a', \quad 2b' \leq a, \quad 2b'' \leq a \]
stattfinden, und wenn ferner die Nebenbedingungen erfüllt sind:
\begin{align*}
b &\leq b', & \text{so oft }\; a &= a',\\
b' &\leq b'', & \text{so oft }\; a' &= a'',\\
b'' &\leq 2b', & \text{so oft }\; 2b &= a',\\
b'' &\leq 2b, & \text{so oft }\; 2b' &= a,\\
b' &\leq 2b, & \text{so oft }\; 2b'' &= a.
\end{align*}

2) Die ternäre Form $\begin{pmatrix} a, & a', & a'' \\ -b, & -b', & -b'' \end{pmatrix}$, in welcher $a$, $a'$, $a''$ positiv, $b$, $b'$, $b''$ nicht-negativ sind, heißt \emph{reducirt}, wenn ausser den Hauptbedingungen
\begin{gather*}
a \leq a' \leq a'', \quad 2b \leq a', \quad 2b' \leq a, \quad 2b'' \leq a,\\
2(b + b' + b'') \leq a + a'
\end{gather*}
die Nebenbedingungen:
\begin{align*}
b &\leq b', & \text{so oft }\; a &= a',\\
b' &\leq b'', & \text{so oft }\; a' &= a'',\\
b'' &= 0, & \text{so oft }\; 2b &= a',\\
b'' &= 0, & \text{so oft }\; 2b' &= a,\\
b' &= 0, & \text{so oft }\; 2b'' &= a,\\
a &\leq 2b' + b'', & \text{so oft }\; 2(b + b' + b'') &= a + a',
\end{align*}
erfüllt sind.

Der Gebrauch der nachfolgenden Tafeln besteht nun darin, daß man jede vorgelegte reducirte ternäre Form mit den links stehenden Gruppen von Bedingungen vergleicht, und zwar in der ersten oder zweiten Tafel, je nachdem die Coëfficienten der doppelten Produkte der Variabeln, die ich hier, wegen der Art die Form zu schreiben, die \emph{unteren} Coëfficienten nenne, positiv sind oder nicht. Jede solche Gruppe von Bedingungen liefert eine oder mehrere Transformationen, bei welchen die rechts daneben in jeder Zeile befindlichen drei linearen Ausdrücke resp. statt $x$, $y$, $z$ zu setzen sind. Wenn man auf diese \Pg{B1852:386}Weise alle Gruppen von Bedingungen durchläuft, denen die Coëfficienten der vorgelegten Form Genüge leisten, so erhält man \emph{sämmtliche} Substitutionen dieser Form in sich selbst. Hierbei ist jedoch folgender Vorbehalt zu machen: wenn nämlich zwei der unteren Coëfficienten, oder alle drei den Werth Null haben, so verdoppelt, resp. vervierfacht sich die Zahl der aus der zweiten Tafel zu entnehmenden Substitutionen nach einer leicht verständlichen Regel. Ist z. B. $b = b' = 0$, so müssen zu den unmittelbar aus der Tafel erhaltenen Substitutionen noch diejenigen hinzugefügt werden, welche aus ihnen durch nachträgliche Verwandlung von $x$, $y$ in resp. $-x$, $-y$ hervorgehen; z. B. zu der in der Tafel befindlichen Substitution
\[ -y, \quad -x, \quad -z \]
muß in diesem Falle die entsprechende
\[ y, \quad x, \quad -z, \]
und zu der Substitution
\[ -x, \quad y-x, \quad -z \]
die entsprechende
\[ x, \quad x-y, \quad -z \]
hinzugefügt werden. Ähnliches gilt in den übrigen Fällen; so müssen in dem Falle $b = b' = b'' = 0$ der Substitution
\[ y, \quad z, \quad x, \]
wenn sie stattfindet, noch die drei folgenden
\[ \begin{array}{rrr} -y, & z, & -x, \\ y, & -z, & -x, \\ -y, & -z, & x \end{array} \]
beigesellt werden.

Die Substitutionen der ersten Tafel haben das Gemeinschaftliche, daß sie alle durch bloße Vertauschung und Zeichen-Änderung der Variabeln in Verbindung mit solchen Substitutionen hervorgehen, in denen statt eines die Summe zweier oder aller drei Variabeln gesetzt wird; während bei denen der zweiten Tafel neben den bloßen Vertauschungen und Zeichen-Änderungen nur noch die drei Differenzen zwischen den drei Variabeln an Stelle eines oder zweier derselben auftreten. Daß durch die in den Tafeln angegebenen Transformationen eine \Pg{B1852:387}vorgelegte Form wirklich in sich selbst übergeht, also unverändert bleibt, sobald die voranstehenden Relationen zwischen den Coëfficienten erfüllt sind: dies wird durch die Substitution selbst unmittelbar evident, und kann man auch in jedem Falle die Form in solcher Weise darstellen, daß dies aus der bloßen Ansicht derselben ohne weitere Rechnung sofort einleuchtet. Z. B. alle Formen, für welche die Gruppe von Bedingungen $a = 2b' = 2b''$ erfüllt ist, lassen sich folgendermaßen darstellen
\[ b'(x + y + z)^2 + b'x^2 + a'y^2 + a''z^2 + 2(b - b')yz, \]
und man sieht sofort, daß eine solche Form unverändert bleibt, wenn man resp. $x + y + z$, $-y$, $-z$ an Stelle von $x$, $y$, $z$ setzt, weil dann zugleich $x + y + z - y - z$, d. h. $x$ an Stelle von $x + y + z$ tritt, also in dem nach $s$ und $x$ symmetrischen Ausdrucke
\[ b'(s^2 + x^2) + a'y^2 + a''z^2 + 2(b - b')yz \]
nur $s$ mit $x$ vertauscht, und das Zeichen von $y$ und $z$ geändert wird. Die eigentliche Schwierigkeit besteht in dem strengen Nachweise, daß die aus den Tafeln hervorgehenden Transformationen auch \emph{erschöpfend} sind, d. h. daß neben diesen keine andern existiren, welche ebenfalls eine reducirte Form unverändert lassen. Der Beweis dieses umgekehrten Satzes wird erst bei einer späteren Gelegenheit mitgetheilt werden, da ich denselben bisher noch nicht hinreichend vereinfacht habe, um ihn schon jetzt der Akademie vorlegen zu können. Schließlich verweise ich noch auf die vortreffliche Abhandlung von \emph{Dirichlet} im 40. Bande des Crelleschen Journals S. 209 ff., welche, wenn auch vorliegende Frage dort nicht speciell behandelt wird, durch die Art ihrer Darstellung in jeder Hinsicht über das Wesen der reducirten Formen Aufklärung zu geben geeignet ist. (Folgen umstehend die dem Aufsatze beigefügten Tafeln.)

\par\Needspace{5\baselineskip}%
\Pg{B1852:388}%
\Keep\Heading{\emph{Tafel der Transformationen, durch welche eine reducirte Form $\begin{pmatrix} a, & a', & a''\\ +b, & +b', & +b'' \end{pmatrix}$ mit positiven unteren Coëfficienten in sich selbst übergeht, wenn die hier aufgeführten Bedingungen erfüllt sind:}}

\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{lrrr}
\EISleaders & $x,$ & $y,$ & $z.$ \\
$a = 2b' = 2b''$ \EISleaders & $s$\,\footnote{Kurze halber ist die Summe $x + y + z = s$ gesetzt worden.}$,$ & $-y,$ & $-z.$ \\
$a = 2b',\ b'' = 2b$ \EISleaders & $-x-z,$ & $-y,$ & $z.$ \\
$a = 2b'',\ b' = 2b$ \EISleaders & $-x-y,$ & $y,$ & $-z.$ \\
$a' = 2b,\ b'' = 2b'$ \EISleaders & $-x,$ & $-y-z,$ & $z.$ \\
\hline
$a = a',\ b = b'$ \EISleaders & $-y,$ & $-x,$ & $-z.$ \\
$a' = a'',\ b' = b''$ \EISleaders & $-x,$ & $-z,$ & $-y.$ \\
$a = 2b' = 2b'',\ a' = a''$ \EISleaders & $-s,$ & $z,$ & $y.$ \\
$a = 2b' = 2b'' = 4b,\ a' = a''$ \EISleaders & \multicolumn{3}{l}{$\left\{\begin{array}{rrr} x+z, & -z, & y, \\ x+y, & z, & -y. \end{array}\right.$} \\
$a = a' = 2b = 2b' = 2b''$ \EISleaders & \multicolumn{3}{l}{$\left\{\begin{array}{rrr} -x, & s, & -z, \\ -s, & x, & z, \\ y, & -s, & z. \end{array}\right.$} \\
\hline
$a = a' = a'',\ b = b' = b''$ \EISleaders & \multicolumn{3}{l}{$\left\{\begin{array}{rrr} -z, & -y, & -x, \\ z, & x, & y, \\ y, & z, & x. \end{array}\right.$} \\
$a = a' = a'' = 2b = 2b' = 2b''$ \EISleaders & \multicolumn{3}{l}{$\left\{\begin{array}{rrr} -x, & -y, & s, \\ x, & -s, & y, \\ x, & z, & -s, \\ -s, & y, & x, \\ z, & y, & -s, \\ y, & x, & -s, \\ z, & -s, & x, \\ s, & -x, & -y, \\ -y, & s, & -x, \\ s, & -z, & -x, \\ -z, & -x, & s, \\ -y, & -z, & s, \\ -z, & s, & -y. \end{array}\right.$}
\end{tabular}\end{adjustbox}\EIStabend

\par\Needspace{5\baselineskip}%
\Pg{B1852:389}%
\Keep\Heading{\emph{Tafel der Transf., durch welche eine red. Form} $\begin{pmatrix} a, & a', & a''\\ -b, & -b' & -b'' \end{pmatrix}$\\ \emph{mit nicht pos. unteren Coëff. in sich selbst übergeht:}}

\[
\begin{array}{lrrr}
\EISleaders & x, & y, & z. \\
a = 2b',\ b'' = 0 \EISleaders & x - z, & -y, & -z. \\
a = 2b'',\ b' = 0 \EISleaders & x - y, & -y, & -z. \\
a' = 2b,\ b'' = 0 \EISleaders & -x, & y - z, & -z. \\
a = 2b' + b'',\ a' = 2b + b'' \EISleaders & z - x, & z - y, & z. \\
\hline
a = a',\ b = b' \EISleaders & -y, & -x, & -z. \\
a' = a'',\ b' = b'' \EISleaders & -x, & -z, & -y. \\
a = a' = b + b' + b'' \EISleaders & y - z, & x - z, & -z. \\
a = a' = 2b = 2b',\ b'' = 0 \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} z - y, & x, & z, \\ y, & z - x, & z. \end{array}\right.} \\
a = a' = 2b'',\ b = b' = 0 \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} -x, & y - x, & -z, \\ x - y, & x, & z, \\ -y, & x - y, & z. \end{array}\right.} \\
a' = a'' = 2b,\ b' = b'' = 0 \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} -x, & -y, & z - y, \\ x, & y - z, & y, \\ x, & -z, & y - z. \end{array}\right.} \\
a' = a'' = 2b + b',\ a = 3b' = 3b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} y - x, & y, & y - z, \\ x - y, & z - y, & -y, \\ x - z, & -z, & y - z. \end{array}\right.} \\
\hline
a = a' = a'',\ b = b' = b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} -z, & -y, & -x, \\ y, & z, & x, \\ z, & x, & y. \end{array}\right.} \\
a = a' = a'' = b + b' + b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} -x, & z - x, & y - x, \\ z - y, & -y, & x - y. \end{array}\right.} \\
a = a' = a'' = 2b + b'',\ b = b' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} x - z, & x, & x - y, \\ y, & y - z, & y - x. \end{array}\right.} \\
a = a' = a'' = b + 2b',\ b' = b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} x, & x - y, & x - z, \\ y - z, & y - x, & y, \\ z - y, & z, & z - x. \end{array}\right.} \\
a = a' = a'' = 3b = 3b' = 3b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} y - x, & -x, & z - x, \\ z - x, & y - x, & -x, \\ x - y, & x - z, & x, \\ -y, & x - y, & z - y, \\ -z, & y - z, & x - z, \\ z, & z - x, & z - y. \end{array}\right.}
\end{array}
\]

\Paper{E51}{}{}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1852, pp.~427--431 (\emph{Mathematische Werke}, no.~41)}{Berlin academy, Bericht 1852}{}%
\EIShyph{german}%
\leavevmode \Pg{B1852:427}Hierauf hielt Hr. \emph{Eisenstein} die übliche Antrittsrede:

Ihre durch Allerhöchste Königliche Huld bestätigte Wahl hat auch mich und zwar als das jüngste Mitglied in Ihren Kreis aufgenommen. Indem ich demgemäß heute zum ersten Male öffentlich als einer der Ihrigen in Ihrer Mitte erscheine, erfüllt mich das Gefühl der tiefsten Dankbarkeit für die große Ehre, deren Sie mich meines noch wenig vorgerückten Alters ungeachtet gewürdigt haben, wie auch für das hohe Vertrauen in meine wissenschaftlichen Bestrebungen, welche neu belebt und gekräftigt werden müssen durch das freudige Bewußtsein einem Vereine der hervorragendsten Geister einverleibt zu sein.

An diesem feierlichen Tage, an dem wir das Gedächtniß des großen Mathematikers \emph{Leibniz} festlich begehen, der überhaupt dem Andenken an die Vergangenheit geweiht ist, fühle auch ich mich gedrungen, einen Rückblick auf mein eigenes der Mathematik gewidmetes wissenschaftliches Leben zu werfen, fühle ich mich namentlich gedrungen, den Männern eine dankbare Erinnerung zu schenken, deren belebender Einfluß auf meine Studien mir ein Ziel zugänglich gemacht hat, welches meinen schwachen Kräften allein zu erreichen vielleicht unmöglich gewesen wäre.

Schon früh wurde ich von den Schönheiten eines Gebietes angezogen, welches sich nicht allein von andern durch seinen Gegenstand unterscheidet, sondern sich vor allen durch die Eigenthümlichkeit und Mannigfaltigkeit seiner Methoden auszeichnet, indem es hier nicht genügt, die Folgen eines einzigen Gedankens in einer langen Reihe von Entwicklungen darzulegen, sondern fast jeder Schritt die Überwindung neuer Schwierigkeiten, die Anwendung neuer Principien erfordert.

Die Zahlentheorie, vor nicht viel mehr als funfzig Jahren nur aus vereinzelten Sätzen bestehend, von den meisten Mathematikern kaum gekannt, von wenigen nur ausnahmsweise gepflegt, obwohl schon \emph{Euler} in ihr eine Erholung von seinen übrigen Beschäftitigungen\Sic{330} fand, hat durch \emph{Gauß} und einige seiner Nachfolger in \Pg{B1852:428}kurzer Zeit einen solchen Aufschwung genommen, daß sie nunmehr an Tiefe und Umfang keiner andern mathematischen Disciplin nachsteht, auf viele derselben befruchtend eingewirkt hat; es hat sich eine Schule gebildet, welche die hervorragendsten mathematischen Talente zu ihren Anhängern zählt, der auch ich mich, wenn auch als einer ihrer geringsten Jünger mit Stolz zurechne.

In einer Vorrede, mit welcher der große Göttinger Gelehrte eine Sammlung einiger meiner eigenen Abhandlungen einzuleiten gewürdigt hat, schildert er selbst die eigenthümlichen Reize dieses Theils der Wissenschaft, dessen erhöhte Ausbildung einen so gewaltigen Einfluß, wenn auch im Verborgenen und oft unbewußt, auf das ganze mathematische Denken unserer Zeit ausgeübt hat:

„Die höhere Arithmetik --- sagt er --- bietet einen unerschöpflichen Reichthum an interessanten Wahrheiten dar, und zwar an solchen, die nicht vereinzelt, sondern in innigem Zusammenhange stehen, und immer neue, ja unerwartete Verknüpfungen erkennen lassen, je weiter die Wissenschaft sich ausbildet. Ein großer Theil ihrer Lehren gewinnt auch einen neuen Reiz durch die Eigenthümlichkeit, daß gewichtige Lehrsätze in einfach ausgeprägtem Inhalt uns leicht durch Induction zugeführt werden, deren Begründung doch so tief liegt, daß man erst nach vielen vergeblichen Versuchen dazu gelangt, und dann meistens erst auf beschwerlichen künstlichen Wegen, während die einfacheren Methoden lange verborgen bleiben.” --- Auch darin glaube ich dem großen Meister nachgestrebt zu haben, daß ich meine Forschungen auf solche Probleme richtete, in denen die Zahlentheorie und andere Theile der Mathematik besonders die Lehre von den Functionen und die Integralrechnung in einandergreifen: hat er selbst doch zuerst die Möglichkeit einer solchen Verknüpfung nachgewiesen, indem er ein Problem der elementaren Geometrie, welches seit den Zeiten Euklids als unlösbar gegolten hatte, zur Lösung brachte --- durch die Hülfsmittel der Arithmetik.

Aber nicht allein aus der Ferne hat mir ein solches Vorbild geleuchtet, sondern auch aus Ihrem Kreise ist mir oft und von jeher belebende Anregung geworden, und jetzt wird mir das hohe Glück zu Theil, als einer der Ihrigen die begonnenen Forschungen fortsetzen zu dürfen. Leider knüpft sich hieran der betrübende Gedanke, daß gerade meinem Eintritte in Ihre Mitte vorhergehen \Pg{B1852:429}mußte der unersetzliche Verlust, den die Mathematik durch das frühe Dahinscheiden des Mannes erlitten hat, dessen Verdienste heute von einem würdigerm\Sic{331} Munde werden gepriesen werden, der auch mir nicht allein ein Muster der Nacheiferung in der Wissenschaft, sondern auch ein theurer Freund im Leben gewesen ist, der seinen Einfluß oft angewendet hat, um meinen Bemühungen eine aufmunternde Anerkennung zu verschaffen. Möchte es mir vergönnt sein, wenigstens einigermaßen zur Ausfüllung der Lücke beizutragen, welche durch einen solchen Verlust entstanden ist.

Hr. \emph{Encke}, als Sekretar für die mathematische Abtheilung der physikalisch-mathematischen Klasse, erwiederte folgendes:

Der ehrenvolle Auftrag, den ich meiner Stellung nach heute zu erfüllen habe, Sie, geehrter Hr. College, als neues Mitglied der Akademie zu begrüßen, erinnert mich unwillkürlich auf eine doppelte Art an meinen unvergeßlichen Lehrer, den Geh. Hofrath \emph{Gauß} in Göttingen, durch das Fach und zwar den speciellen Theil der Wissenschaft, welchem Sie hauptsächlich Ihre Kraft zugewandt haben, und durch das persönliche Verhältniß, in welchem Sie und auch ich zu jenem großen Mathematiker stehen. Als im Jahre 1814 der Hofrath \emph{Gauß} seinen Freund, den damaligen Director der Seeberger Sternwarte, Hrn. v. \emph{Lindenau}, besuchte und gleichzeitig auch ich den damaligen Gehülfen derselben Sternwarte, den jetzt verstorbenen Hofrath \emph{Nicolai}, der nachher Director der Mannheimer Sternwarte ward, kam in dem engen und vertrauten Kreise häufig das Verhältniß der verschiedenen Wissenschaften, besonders der reinen und angewandten Mathematik zur Sprache. Noch gegenwärtig ist mir der ungemein starke Eindruck lebhaft im Gedächtniß, den die feurige Anhänglichkeit von \emph{Gauß} an den Theil der reinen Mathematik, die Zahlenlehre, auf mich machte, dem Sie von Ihrem ersten Auftreten an sich vorzugsweise gewidmet und dessen reiches Feld Sie so erfolgreich bebaut und erweitert haben. Die Vorliebe, welche für ein Fach dem verbleiben mußte, der wie \emph{Gauß} die Zahlenlehre in gewissem Sinne erst wissenschaftlich geordnet und zu einem gegliederten Ganzen umgearbeitet, dabei aber auch so wesentlich umgestaltet und durch neue Fortschritte bereichert hatte, daß man sein in jugendlichem Alter geschriebenes Werk noch jetzt als das eigentliche Fundamentalwerk \Pg{B1852:430}der höheren Arithmetik ansieht, ließ ihn die Untersuchungen derselben als die abstracteste und den mathematischen Sinn am deutlichsten aussprechende Geistesthätigkeit bezeichnen, welche im Laufe der Zeit die übrigen Theile der Wissenschaft in demselben Grade überdauern würde, wenn man es so ausdrücken darf, als sie von sinnlicher Veranschaulichung und der daraus zu entnehmenden Hülfsleistung sich frei hält. Zwar hat diese Vorliebe ihn nicht verleitet, sein hervorragendes Talent für Anwendung ganz bei Seite zu setzen, wie die magnetischen Arbeiten der letzten zwanzig Jahre so glänzend es bezeugen, immer aber verweilte er und kehrte nach einer solchen, Zerstreuung möchte man es nennen, zurück zu den Speculationen, an welchen seine jugendliche Kraft sich erstarkt hatte.

Und eben diese Erinnerung an seinen eigenen Lebensgang ließ ihn auch, wenngleich Sie Ihre Ausbildung ganz unabhängig von persönlicher Annäherung an ihn verfolgt haben, mit einer Wärme an Ihrem Geschicke Theil nehmen, wie er sie nur bei seinen eigentlichen Schülern irgend hätte beweisen können. Von Ihren ersten Arbeiten an ist keine entfernte oder nahe liegende Gelegenheit vorüber gegangen, bei welcher er nicht Ihrer und des Einflusses, den irgendwelche selbst zufällige nnd\Sic{332} ganz außer der Wissenschaft stehende Begebenheit auf Ihren Lebensgang und Ihre Wirksamkeit zu äußern vermöchte, mit der regsten Theilnahme gedacht hätte.

In einem so speciellen Fache wie das Ihrige, welches wohl von Mehreren in seinen ersten Anfängen gekannt, aber nur von sehr Wenigen so bearbeitet wird, daß eine wirkliche und mit glänzenden Erfolgen begleitete Erweiterung daraus hervorgeht, ist diese ganz unpartheiische und durch keine äußere Veranlassung hervorgerufene Anerkennung und Hinneigung des bejahrten Meisters zu dem jüngeren Talente, das sicherste, ehrenvollste und für beide Theile am günstigsten sprechende Zeugniß des inneren Werthes der Bestrebungen, und in dieser Hinsicht, so wenig sonst auch in unsern Verhältnissen Empfehlungen und Autoritäten geltend gemacht werden dürfen, habe ich geglaubt daran erinnern zu dürfen.

Gerade in dem Fache der reinen Mathematik pflegt, mit wenigen Ausnahmen, das wahre Talent sich sehr frühe, in fast jugendlichem \Pg{B1852:431}Alter, schon entschieden auszusprechen, wie es bei Ihnen in so hohem Grade der Fall war, und die ersten Mannesjahre pflegen auch die zu sein, welche dem schöpferischen Geiste erlauben seine volle Kraft zu zeigen. Aber es fehlt auch nicht an Beispielen und viele große Mathematiker haben gezeigt, daß ein sehr langes Lebensalter doch nicht die Elasticität des Forschens zu lähmen vermag, sobald sie aus dem wahren innern Kerne des Menschen hervorgegangen ist. Der Mathematiker hat mit einiger Wahrscheinlichkeit zu hoffen, daß eine lange Reihe von Jahren ihm erlauben werde die Früchte zu erndten, welche er selbst noch in den ersten Keimen vorbereitet hat. Möge auch ein gleiches günstiges Geschick Ihnen und der Akademie diese ehrenvolle Genugthuung gewähren und der heutige Tag der Anfang sein von einer langen Periode, welche, wie bei den früheren Mitgliedern der Akademie in diesem Fache, die Neuheit, Frische und Gründlichkeit der Forschung durch den Reiz der Abwechselung belebt und auch den schwierigsten Problemen durch die unausgesetzt und beharrlich darauf gerichtete Aufmerksamkeit den Weg zur vollständigen Lösung bahnt.

\Paper{E52}{}{}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1852, pp.~441--443 (\emph{Mathematische Werke}, no.~42)}{Berlin academy, Bericht 1852}{}%
\EIShyph{german}%
\leavevmode \Pg{B1852:441}Hr. \emph{Eisenstein} las \emph{über eine allgemeine Eigenschaft der Reihen-Entwicklungen aller algebraischen Funktionen}.

Entwickelt man die Quadratwurzel aus $1 + x$, etwa nach dem binomischen Satze für gebrochene Exponenten, in eine unendliche Reihe nach steigenden Potenzen von $x$ und sucht die hier sich ergebenden rationalen Coëfficienten auf ihre \emph{kleinste Benennung} zu bringen, so bemerkt man, daß nur Potenzen von 2 in den Nennern derselben zurückbleiben, während alle übrigen Faktoren des Nenners gegen Faktoren des Zählers fortgehoben werden können; auch ist der Exponent der im Nenner des allgemeinen Gliedes verbleibenden Potenz von 2 immer kleiner als der doppelte Exponent von $x$ (und zwar beiläufig gesagt um so viel, als die Anzahl der Einheiten beträgt, \Pg{B1852:442}mit denen der Exponent von $x$ nach dem Dual-System geschrieben wird), so daß es genügt $4x$ statt $x$ zu setzen, um alle Nenner fortzuschaffen und die Coëfficienten der Reihe in ganze Zahlen zu verwandeln. Die Betrachtung dieses wahrscheinlich längst bekannten speciellen Falles führte mich auf die Entdeckung einer merkwürdigen allen algebraischen Funktionen gemeinschaftlichen Eigenthümlichkeit. In jeder Reihen-Entwicklung dieser Art, wenn sie nur aus einer \emph{algebraischen Funktion} stammt, mag dieselbe übrigens explicite oder implicite gegeben sein, kommen in sämmtlichen Coëfficienten, so fern dieselben rational sind, als nothwendige Nenner, d. h. als solche, die sich nicht weiter gegen Faktoren des Zählers fortheben lassen, stets nur eine \emph{endliche Anzahl ganz bestimmter Primfaktoren} und deren Potenzen vor; es sind diese Primzahlen zugleich die Divisoren einer aus der algebraischen Gleichung, der die Funktion Genüge leistet, leicht zu bildenden characteristischen Zahl, nämlich ihrer dem speciellen Werthe $x = 0$ entsprechenden von \emph{Gauß} so genannten Determinante, welche bekanntlich nicht verschwinden darf, wenn die Reihen-Entwicklung überhaupt möglich sein soll; endlich kann statt $x$ immer ein solches Vielfache von $x$ gesetzt werden, daß alle Coëfficienten der Reihe in ganze Zahlen übergehen. Nachdem diese allgemeine Eigenschaft erst erkannt war, fiel es nicht schwer, dieselbe durch die Methode der unbestimmten Coëfficienten zu erweisen und auch auf die aus der Auflösung eines Systems von beliebig vielen algebraischen Gleichungen hervorgehenden Entwicklungen auszudehnen. Die wichtigsten Anwendungen der so erhaltenen Sätze habe ich auf Fälle gemacht, in denen die algebraischen Funktionen als Integrale von Differential-Gleichungen definirt werden, und diese Differential-Gleichungen für einfache Reihen-Entwicklung geeignet sind, während die vielleicht sehr complicirte Darstellung in endlicher Form ganz unbekannt bleibt und für diesen Zweck auch wirklich ganz aus dem Spiele gelassen werden kann. Das Einzelne der hieranf\Sic{333} bezüglichen Untersuchungen mag für eine künftige Mittheilung vorbehalten bleiben. Eiue\Sic{334} andere sehr einfache Art der Anwendung beruht darauf, daß jede Reihen-Entwicklung mit rationalen Coëfficienten, für welche die obigen Bedingungen \Pg{B1852:443}nicht erfüllt sind, sicher aus einer transcendenten d. h. \emph{nicht} algebraischen Funktion hervorgegangen sein muß. Da z. B. in der bekannten logarithmischen Reihe
\[ \log (1 + x) = x - \frac{1}{2} x^2 + \frac{1}{3} x^3 - \EISdots{4}, \]
wenn man hinreichend weit fortgeht, jede beliebige noch so große Primzahl als Nenner eines Coëfficienten angetroffen wird, so schließt man hieraus, daß der Logarithmus keine algebraische, sondern eine wesentlich transcendente Funktion ist. Ähnliches gilt von der Reihe für $e^x$ und unendlich vielen anderen.

\par\Needspace{18\baselineskip}%
\Paper{E53}{}{\emph{Extrait d'une Lettre adressée à} M. Charles Hermite,\\ \emph{par} M. Eisenstein.}{}{}{Journal de mathématiques pures et appliquées 17 (1852), pp.~473--477 (\emph{Mathematische Werke}, no.~43)}{Liouville 17 (1852)}{Extrait d'une Lettre adressée à M. Charles Hermite, par M. Eisenstein.}%
\EIShyph{french}%
\leavevmode \Pg{L17:473}Dans la communication que vous me faites sur les formes ternaires, etc., vous vous êtes extrêmement approché d'une théorie que j'ai imaginée pour la comparaison des formes de déterminants \emph{quelconques différents,} et à laquelle je vous ai déjà fait une légère allusion lors de votre séjour à Berlin. Pour les formes binaires, on arrive par des transformations rationnelles toujours à des formes dont les déterminants sont en raison de \emph{nombres carrés,} mais vous verrez bientôt que la chose est toute différente pour les formes ternaires et pour toutes celles d'un nombre impair d'indéterminées. Soit proposée, par exemple, la forme
\[
x^2 + y^2 + z^2;
\]
$\mathrm{D}$ étant un entier quelconque, elle se change par une substitution $\mathrm{S}$ de déterminant $\mathrm{D}^2$, en général, dans une forme de déterminant $\mathrm{D}^4$; mais si l'on ajoute la condition que tous les coefficients de la forme transformée soient divisibles par $\mathrm{D}$, on obtient $\mathrm{DF}$, la forme $\mathrm{F}$ ayant le nombre $\mathrm{D}$ pour déterminant. Cette forme est alors exprimée ainsi :
\[
\mathrm{F} = \frac{1}{\mathrm{D}}\left[(\alpha x + \beta y + \gamma z)^2 + (\alpha' x + \beta' y + \gamma' z)^2 + (\alpha'' x + \beta'' y + \gamma'' z)^2\right],
\]
le système linéaire
\[
\mathrm{S} = \left| \begin{array}{ccc} \alpha, & \beta, & \gamma \\ \alpha', & \beta', & \gamma' \\ \alpha'', & \beta'', & \gamma'' \end{array} \right|,
\]
étant assujetti à la condition que tous les coefficients de $\mathrm{F}$ soient des entiers.

La question principale est maintenant celle-ci : Quelles sont ces formes $\mathrm{F}$ de déterminant $\mathrm{D}$ qui naissent de la forme très-simple
\[
\begin{pmatrix} \frac{1}{\mathrm{D}}, & \frac{1}{\mathrm{D}}, & \frac{1}{\mathrm{D}} \\ 0, & 0, & 0 \end{pmatrix},
\]
et pour chacune quelles sont les substitutions différentes?

\leavevmode \Pg{L17:474}Je trouve qu’en général toutes ces formes $\mathrm{F}$ appartiennent à des genres déterminés, et que, réciproquement, toutes les formes de ces genres ont la propriété dont il s’agit; pour le nombre des transformations il y a des théorèmes très-simples. Pour abréger, je suppose $\mathrm{D} = pp'p''\EISdots{3}$ égal au produit de plusieurs nombres premiers inégaux, deux excepté. On a, dans ce cas, les théorèmes qui suivent. Nommons deux systèmes $\mathrm{S}$ et $\mathrm{T}$ équivalents à droite si l’on a une relation de la forme $\mathrm{S} = \mathrm{T} \times \mathrm{E}$, et équivalents à gauche si ces systèmes sont liés par une relation de la forme $\mathrm{S} = \mathrm{E} \times \mathrm{T}$, le signe $\times$ dénotant la composition des systèmes, et $\mathrm{E}$ étant un système quelconque de déterminant 1. Il faut bien distinguer ces deux notions d’équivalence pour les systèmes linéaires, c’est-à-dire pour les substitutions ou transformations; au reste, il existe quelque chose d’analogue pour les formes simultanées de degrés supérieurs. Cela posé, j’espère que vous donnerez votre approbation aux théorèmes suivants :

\textbf{1}. Toute forme
\[ \mathrm{F} = \begin{pmatrix} a, & a', & a'' \\ b, & b', & b'' \end{pmatrix} \]
de déterminant $\mathrm{D} = pp'p''\EISdots{3}$ et à coefficients entiers qui se tire de la forme
\[ \mathrm{G} = \begin{pmatrix} \frac{1}{\mathrm{D}}, & \frac{1}{\mathrm{D}}, & \frac{1}{\mathrm{D}} \\ 0, & 0, & 0 \end{pmatrix} \]
par une transformation de déterminant $\mathrm{D}^2$, a la propriété que l’un des trois nombres $b^2 - a'a''$, $b'^2 - aa'\Sic{335}$, $b''^2 - aa'$ est résidu quadratique de $\mathrm{D}$; plus généralement $\Phi\mathrm{RD}$,\footnote{D’après la notation de M. Gauss, pour exprimer que la forme $\Phi$ est résidu quadratique du nombre $\mathrm{D}$. \hfill \textsc{Ch.} H.} $\Phi$ étant la forme adjointe de $\mathrm{F}$, savoir,
\[ \Phi = \begin{pmatrix} b^2 - a'a'', & b'^2 - aa'', & b''^2 - aa' \\ ab - bb''\Sic{336}, & a'b' - bb'', & a''b'' - bb' \end{pmatrix}, \]
c’est-à-dire que cette forme réunit les caractères $\Phi\mathrm{R}p$, $\Phi\mathrm{R}p'$, $\Phi\mathrm{R}p''$, \Pg{L17:475}et que tout nombre représentable par $\Phi$ et premier à $p$ est résidu quadratique de $p$, que tout nombre représentable par $\Phi$ et premier à $p'$ est résidu quadratique de $p'$, etc. Remarquez que $\Phi$ est une forme négative, et ainsi
\[
-\Phi = \begin{pmatrix} a'a'' - b^2, \EISdots{3} \\ \EISdots{7} \end{pmatrix}
\]
une forme positive.

\textbf{2}. Cette condition est nécessaire, mais elle est aussi \emph{suffisante}, et dans le genre auquel conviennent les caractères $\Phi\mathrm{R}p$, $\Phi\mathrm{R}p'$, $\Phi\mathrm{R}p''$, etc. (genre principal si vous voulez), toute forme est renfermée dans $\mathrm{G}$; ainsi \emph{toutes les formes non équivalentes de ce genre se dérivent de la même source}.

\textbf{3}. La forme $\mathrm{F}$ étant une quelconque de ce genre, le nombre $\mathrm{N}$ total des transformations de $\mathrm{G}$ en $\mathrm{F}$ est $= 24 \cdot 2^{\mu}$, $\mu$ étant le nombre des facteurs premiers $p, p', p'', \EISdots{3}$, de $\mathrm{D}$. Il est très-remarquable que ce nombre $24 \cdot 2^{\mu}$ est parfaitement indépendant de la classe individuelle à laquelle la forme $\mathrm{F}$ appartient, et toujours la même pour toutes les classes du genre entier. Le nombre des \emph{substitutions non équivalentes à droite} ne monte qu'à $\frac{24 \cdot 2^{\mu}}{\delta}$,\footnote{La quantité $\delta$ désigne, dans les travaux de M. Eisenstein, le nombre des transformations par lesquelles une forme quadratique ternaire se change en elle-même. \hfill \textsc{Ch. H.}} $\delta$ se rapportant à $\mathrm{F}$, car toutes ces $\mathrm{N}$ transformations de $\mathrm{G}$ en $\mathrm{F}$ se divisent naturellement en un nombre de groupes dont chacun contient $\delta$ substitutions équivalentes à droite, et qui se dérivent les unes des autres par la composition avec les transformations de $\mathrm{F}$ en elle-même dont le nombre est $\delta$. Pour arriver à ces résultats, je m'occupe d'abord du problème d'assigner toutes les classes de substitutions (ou, si vous voulez, toutes les substitutions réduites) de déterminant $\mathrm{D}^2$ par lesquelles la forme adjointe $\Phi$ d'une forme définie positive de déterminant $\mathrm{D}$, se change en une forme divisible par $\mathrm{D}^2$ (le quotient de la division sera une forme quelconque de déterminant $1$ et ainsi équivalente à \Pg{L17:476}$x^2 + y^2 + z^2$). Je trouve le nombre de ces classes de substitutions par lesquelles $\Phi$ devient divisible par $\mathrm{D}^2$, sans la moindre difficulté égal à $2^\mu$, supposé que la condition $\Phi\,\mathrm{R}\,\mathrm{D}$ soit remplie, autrement le problème n'a point de solution. Or vous verrez que le nombre des substitutions non équivalentes à gauche de $\mathrm{G}$ en $\mathrm{F}$ est le même que celui de ces classes de substitutions, c'est-à-dire égal à $2^\mu$ (pour voir cela, pensez à la transposition des systèmes); enfin, on déduit de là le nombre total $24\cdot 2^\mu$ des transformations de $\mathrm{G}$ en $\mathrm{F}$, 24 étant le nombre des transformations de $\mathrm{G}$ en elle-même qu'il faut composer avec les $2^\mu$ substitutions déjà trouvées. Dans ces recherches, il faut toujours bien distinguer l'ordre de la composition des substitutions.

\textbf{4.} $\mathrm{F}, \mathrm{F}', \mathrm{F}'', \EISdots{3}$ étant le système complet des formes non équivalentes de déterminant $\mathrm{D}$ et du genre dont il s'agit, et $\delta, \delta', \delta'', \EISdots{3}$ étant les nombres de transformations en elles-mêmes, bien connus pour ces différentes formes respectivement, on obtient d'après le n° 3 pour le nombre des substitutions non équivalentes à droite, de $\mathrm{G}$ en $\mathrm{F}$, de $\mathrm{G}$ en $\mathrm{F}'$, etc., respectivement $\frac{24\cdot 2^\mu}{\delta}$, $\frac{24\cdot 2^\mu}{\delta'}$, $\frac{24\cdot 2^\mu}{\delta''}, \EISdots{3}$, ces substitutions étant réparties en raison de la densité\footnote{Cette notion nouvelle et importante d'arithmétique transcendante se trouve exposée dans le Mémoire intitulé : \emph{Neue theoreme der hoherer arithmetik\Sic{337}}. \quad \textsc{Ch. H.}}.

Il suit de là que le nombre total de toutes les substitutions non équivalentes à droite, par lesquelles $\mathrm{G}$ se change dans une \emph{quelconque} des formes $\mathrm{F}, \mathrm{F}', \mathrm{F}'', \EISdots{3}$, monte à
\[ \frac{24\cdot 2^\mu}{\delta} + \frac{24\cdot 2^\mu}{\delta'} + \frac{24\cdot 2\Sic{338}}{\delta''} + \EISdots{3} = 24\cdot 2^\mu \EISsum \frac{1}{\delta}. \]
C'est donc aussi le nombre total des substitutions non équivalentes à droite par lesquelles la forme
\[ x^2 + y^2 + z^2 \]
se change en une forme divisible par $\mathrm{D}$.

\textbf{5.} On peut, d'un autre côté, trouver ces substitutions par un procédé bien différent, en cherchant directement toutes les classes de \Pg{L17:477}substitutions
\[
\left| \begin{array}{ccc} \alpha, & \beta, & \gamma \\ \alpha', & \beta', & \gamma' \\ \alpha'', & \beta'', & \gamma'' \end{array} \right|
\]
(toutes les substitutions réduites de déterminant $\mathrm{D}^2$), qui satisfont à la congruence
\begin{gather*}
(\alpha x + \beta y + \gamma z)^2 + (\alpha' x + \beta' y + \gamma' z)^2 \\
+ (\alpha'' x + \beta'' y + \gamma'' z)^2 \equiv 0 \quad (\mathrm{mod.}\,\mathrm{D}),
\end{gather*}
qu'il faut résoudre indépendamment de $x$, $y$, $z$; je trouve le nombre des substitutions essentiellement différentes, c'est-à-dire des systèmes $\alpha$, $\beta$, $\gamma, \EISdots{3}$, non équivalents à droite (ou réduits) égal à
\[
(p + 1)(p' + 1)(p'' + 1)\EISdots{4}
\]

\textbf{6}. Des n\textsuperscript{os} \textbf{5} et \textbf{4} comparés, on tire ce résultat remarquable,
\[
24 \pdot 2^{\mu} \EISsum \frac{1}{\delta} = (p + 1)(p' + 1)(p'' + 1)\EISdots{3},
\]
donc
\[
\EISsum \frac{1}{\delta} = \frac{1}{24 \pdot 2^{\mu}}(p + 1)(p' + 1)(p'' + 1)\EISdots{4}
\]

Voilà la démonstration d'un de mes théorèmes sur la quantité $\EISsum \frac{1}{\delta}$,\footnote{\emph{Voir} le Mémoire cité plus hant\Sic{339}. Journal de M. Crelle, tome XXXV. \textsc{Ch. H.}} du moins pour le genre dont les caractères sont $\Phi \mathrm{R}\, p$, $\Phi \mathrm{R}\, p'$, $\Phi \mathrm{R}\, p''$, etc.

\textbf{7}. Je fais une application de ce dernier résultat à la théorie des formes quaternaires, en démontrant que le nombre des représentations de $\mathrm{D}$ par la forme
\[
x^2 + y^2 + z^2 + u^2
\]
est égal à
\[
8 \pdot 24 \pdot 2^{\mu} \EISsum \frac{1}{\delta} = 8(p + 1)(p' + 1)(p'' + 1)\EISdots{3},
\]
comme le trouve aussi M. Jacobi par la théorie des fonctions elliptiques.

\par\Needspace{26\baselineskip}%
\Paper{E54}{14}{Auszug eines Schreibens des Herrn Dr. \emph{Eisenstein} in Berlin an den Herrn Prof. \emph{Richelot} in Königsberg, und eines Antwort-Schreibens des Herrn Prof. \emph{Richelot} an den Herrn Dr. \emph{Eisenstein}.}{}{}{Journal für die reine und angewandte Mathematik 44 (1852), pp.~261--272}{Crelle 44 (1852)}{Auszug eines Schreibens des Herrn Dr. Eisenstein in Berlin an den Herrn Prof. Richelot in Königsberg, und eines Antwort-Schreibens des Herrn Prof. Richelot an den Herrn Dr. Eisenstein.}%
\EIShyph{german}%
\par\Needspace{5\baselineskip}%
\Pg{44:261}%
\Keep\Sec{I.}{I.}

\Closing{Berlin, den 1. November 1851.}

\EISdots{4}\ Ich theile Ihnen ein Curiosum über die \emph{Abel}schen Integrale erster Classe mit, das ich bei einer ganz anderen Untersuchung, indem ich mich mit den linearen Systemen und ihren Determinanten beschäftigte, gefunden habe. Die von mir angestellte Betrachtung ist vielleicht für die fernere Theorie der \emph{Abel}schen Integrale von geringerer Wichtigkeit, jedoch scheint sie mir durch die große Einfachheit und den ganz elementaren Gesichtspunct bemerkenswerth.

Jedem Systeme von $(n+1)(n+1)$ Größen:
\[ \left\{\begin{array}{llll} a_1, & b_1, & c_1, & \EISdots{4} \\ a_2, & b_2, & c_2, & \EISdots{4} \\ \multicolumn{4}{l}{\EISdots{13}} \\ a_{n+1}, & b_{n+1}, & c_{n+1}, & \EISdots{4} \end{array}\right\} \quad (\boldsymbol{S}), \]
dessen Determinante von Null verschieden ist, entspricht bekanntlich ein anderes System:
\[ \left\{\begin{array}{lllll} \alpha_1, & \alpha_2, & \alpha_3, & \EISdots{4} & \alpha_{n+1} \\ \beta_1, & \beta_2, & \beta_3, & \EISdots{4} & \beta_{n+1} \\ \gamma_1, & \gamma_2, & \gamma_3, & \EISdots{4} & \gamma_{n+1} \\ \multicolumn{5}{l}{\EISdots{14}} \end{array}\right\} \quad \left(\frac{1}{\boldsymbol{S}}\right), \]
welches ich das \emph{umgekehrte} oder \emph{reciproke} System von jenem $(\boldsymbol{S})$ nennen will und welches die Eigenschaft hat, daß durch Auflösung der Gleichungen
\begin{align*}
a_1 u_1 + b_1 u_2 + c_1 u_3 + \EISdots{4} &= v_1, \\
a_2 u_1 + b_2 u_2 + c_2 u_3 + \EISdots{4} &= v_2, \quad \mathrm{etc.}
\end{align*}
\Pg{44:262}rückwärts:
\begin{align*}
u_1 &= \alpha_1 v_1 + \alpha_2 v_2 + \alpha_3 v_3 + \EISdots{4},\\
u_2 &= \beta_1 v_1 + \beta_2 v_2 + \beta_3 v_3 + \EISdots{4}, \ \mathrm{etc.},
\end{align*}
gefunden wird. Die Beziehungen solcher zwei Systeme zu einander sind bekanntlich in folgenden Gleichungen ausgesprochen:
\[
a_1 \alpha_1 + a_2 \alpha_2 + a_3 \alpha_3 + \EISdots{4} + a_{n+1} \alpha_{n+1} = 1,
\]
oder kürzer:
\[
\EISsum a\alpha = 1, \ \text{ferner} \ \EISsum a\beta = 0, \ \EISsum b\alpha = 0, \ \EISsum b\beta = 1, \ \text{u. s. w.},
\]
nämlich jede Summe dieser Art wird $= 1$ oder $= 0$, je nachdem die lateinischen Buchstaben mit \emph{entsprechenden} oder mit \emph{nicht entsprechenden} griechischen Buchstaben multiplicirt erscheinen; auf diesen Relationen, welche unter dem Namen der gewöhnlichen Determinanten-Eigenschaften bekannt sind, beruht alles folgende. Setzt man nämlich:
\begin{gather*}
p_\mu = a_\mu + b_\mu x \pdot \sqrt{n} + c_\mu x^2 \pdot \sqrt{\left(\frac{n(n-1)}{2}\right)} + d_\mu x^3 \pdot \sqrt{\left(\frac{n(n-1)(n-2)}{2\pdot 3}\right)} + \EISdots{4},\\
\varpi_\mu = \alpha_\mu + \beta_\mu \xi \pdot \sqrt{n} + \gamma_\mu \xi^2 \pdot \sqrt{\left(\frac{n(n+1\Sic{340})}{2}\right)} + \delta_\mu \xi^3 \pdot \sqrt{\left(\frac{n(n-1)(n-2)}{2\pdot 3}\right)} + \EISdots{4},
\end{gather*}
wobei $\mu$ irgend eine der ganzen Zahlen 1, 2, 3 bis $n + 1$ bedeuten kann, während $x$ und $\xi$ irgend zwei Variabeln vorstellen, deren Potenzen in den Functionen $p$ resp. $\varpi$ außer mit den Coëfficienten obiger Systeme noch mit den Quadratwurzeln der zum Exponenten $n$ gehörigen Binomialcoëfficienten multiplicirt sind: und bildet man dann die Summe der Producte $\EISsum p\varpi$, nämlich $p_1 \varpi_1 + p_2 \varpi_2 + p_3 \varpi_3 + \EISdots{4} + p_{n+1} \varpi_{n+1}$, so fallen wegen der obigen Relationen ($\EISsum a\beta = 0$, $\EISsum b\alpha = 0$, $\EISsum a\gamma = 0$, $\EISsum b\gamma = 0$, etc.) alle diejenigen Glieder heraus, in denen die Exponenten von $x$ und $\xi$ \emph{verschieden} sind, und man erhält wegen der Binomialcoëfficienten die $n$te Potenz von $1 + x\xi$, also $\EISsum p\varpi = (1 + x\xi)^n$. Dieser algebraische Satz, aus dem meine fernere Betrachtung hervorgegangen ist, und der auch eigentlich weiter nichts ist, als eine Zusammenfassung der Determinanten-Eigenschaften, läßt sich in Worten so aussprechen:

„Multiplicirt man die Horizontalreihen eines Systems von $(n + 1)(n + 1)$ Größen mit den aufeinanderfolgenden Potenzen von $x$ (nämlich 1, $x$, $x^2$, $x^3$, \EISdots{3}) und mit den Quadratwurzeln aus den Binomialcoëfficienten exponentis $n$, desgleichen die Verticalreihen des umgekehrten Systems mit den Potenzen von $\xi$ und denselben Quadratwurzeln der Binomialcoëfficienten, endlich die so aus den Horizontalreihen des ursprünglichen Systems erhaltenen ganzen Functionen von $x$ mit resp. den aus den Verticalreihen des umgekehrten Systems erhaltenen \Pg{44:263}ganzen Functionen von $\xi$, so wird die Summe dieser $n + 1$ Producte ($\EISsum f(x)\varphi(\xi)$) eine vollständige Potenz, nämlich die $n$te Potenz von $1 + x\xi$.”

Man könnte den Satz noch allgemeiner dahin aussprechen, daß, wenn man statt der Binomialcoëfficienten beliebige andere Größen nimmt, während alles Uebrige unverändert bleibt, zwar nicht eine Potenz von $1 + x\xi$, aber doch eine bloße Function des Productes $x\xi$ erhalten wird.

Um nun auf den Zusammenhang mit der Transformation der \emph{Abel}schen Integrale überzugehen, beschränke ich obige Betrachtung auf den Fall $n = 2$, in welchem die vollständige Potenz von $1 + x\xi$, von der so eben die Rede war, ein Quadrat wird. Man hat also in diesem Falle neun Größen:
\[ \left\{\begin{array}{lll} a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \\ a_3, & b_3, & c_3 \end{array}\right\} \quad \text{und neun andere} \quad \left\{\begin{array}{lll} \alpha_1, & \alpha_2, & \alpha_3 \\ \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \end{array}\right\}, \]
nämlich das umgekehrte System von jenem, von der Art, daß, wenn man
\[ p_1 = a_1 + \sqrt{2}\pdot b_1 x + c_1 x^2, \quad p_2 = a_2 + \sqrt{2}\pdot b_2 x + c_2 x^2, \quad p_3 = a_3 + \sqrt{2}\pdot b_3 x + c_3 x^2 \]
und
\[ \varpi_1 = \alpha_1 + \sqrt{2}\pdot \beta_1 \xi + \gamma_1 \xi^2, \quad \varpi_2 = \alpha_2 + \sqrt{2}\pdot \beta_2 \xi + \gamma_2 \xi^2, \quad \varpi_3 = \alpha_3 + \sqrt{2}\pdot \beta_3 \xi + \gamma_3 \xi^2 \]
setzt, dann folgende identische Gleichung stattfindet:
\[ p_1\varpi_1 + p_2\varpi_2 + p_3\varpi_3 = (1 + x\xi)^2. \tag*{(1.)} \]
In dieser Gleichung kann man $x$ und $\xi$ als zwei von einander unabhängige Variabeln annehmen. Ich zerfälle sie in zwei andere, indem ich
\[ p_1\varpi_1 + p_2\varpi_2 = 0 \tag*{(2.)} \]
setze, wodurch dann von selbst
\[ p_3\varpi_3 = (1 + x\xi)^2 \tag*{(3.)} \]
wird. In Folge dieser Annahme sind nun $x$ und $\xi$ nicht mehr von einander unabhängig, sondern es ist $x$ als Function von $\xi$ oder umgekehrt gesetzt, deren Zusammenhang eben durch die Gleichung (2.) oder durch (3.), welches nur eine andere Form von (2.) ist, ausgedrückt wird. Aus (2.) und (3.) ergiebt sich nun gerade die für die Transformation der \emph{Abel}schen Integrale wichtige Folgerung, daß $\sqrt{(p_1 p_2 p_3)}$ in $\sqrt{(\varpi_1\varpi_2\varpi_3)}$ rational ausgedrückt werden kann, indem $\sqrt{(p_1\varpi_1)} = \sqrt{(-p_2\varpi_2)}$, $\sqrt{(p_3\varpi_3)} = 1 + x\xi$, woraus leicht
\[ \sqrt{(p_1 p_2 p_3)} = \sqrt{(-\varpi_1\varpi_2\varpi_3)}\cdot\frac{p_1(1 + x\xi)}{\varpi_2\varpi_3} \]
geschlossen wird.

\emph{Man kann also hier die Quadratwurzel aus einer Function 6ten Grades von $x$, nämlich $p_1 p_2 p_3$, rational auf die Quadratwurzel aus einer} \Pg{44:264}\emph{analogen Function $\varpi_1\varpi_2\varpi_3$ von $\xi$ zurückführen,} und Sie werden wissen, daß bei der Transformation der Integrale das schwierigste und Haupt-Geschäft darin besteht, die algebraischen Irrationalitäten durch einander auszudrücken, während die Vergleichung der Differentiale sich dann gewissermaßen schon von selbst macht. Um die letztere vorzunehmen, genügt es in der That, die vorgelegte quadratische Gleichung zwischen $x$ und $\xi$, $\boldsymbol{F}(x, \xi) = 0$, welche sich in der Form $p_1\varpi_1 + p_2\varpi_2 = 0$ oder in der Form $(1 + x\xi)^2 - p_2\varpi_2\Sic{341} = 0$ darstellen läßt, zu differentiiren, und aus der abgeleiteten Gleichung
\[ \boldsymbol{F}'(x)\partial x + \boldsymbol{F}'(\xi)\partial\xi = 0 \]
das Differential $\partial x$ in das Differential $\partial\xi$ auszudrücken. Ohne weitere Rechnung sieht man dann ein, daß sich der Differential-Ausdruck $\frac{\partial x}{\sqrt{(p_1 p_2 p_3)}}$ in das Product aus $\frac{\partial\xi}{\sqrt{(\varpi_1\varpi_2\varpi_3)}}$ und einen andern Factor umformen läßt, der $x$ und $\xi$ beide rational enthält, und daß, wenn man statt $x$ seine beiden Werthe setzt, welche Wurzeln der quadratischen Gleichnng\Sic{342} $\boldsymbol{F}(x, \xi) = 0$ und beide Functionen von $\xi$ sind, dann die Summe $\EISsum\frac{\partial x}{\sqrt{(p_1 p_2 p_3)}}$, welche sich auf diese beiden Werthe von $x$ erstreckt, $= \frac{\partial\xi}{\sqrt{(\varpi_1\varpi_2\varpi_3)}}$ wird, multiplicirt mit einem Factor, der $\xi$ allein rational enthält, da ja die auf der rechten Seite der Gleichung auftretende symmetrische rationale Function der beiden Werthe von $x$ wiederum in eine rationale Function von $\xi$ allein umgesetzt werden kann. Ihnen genügt gewiß diese Andeutung, alles Übrige allein zu finden; auch werden Sie bemerken, daß hier derselbe Gedanke zu Grunde liegt, welcher \emph{Abel} bei der Addition und Multiplication geleitet hat, nur hier auf die Transformation übertragen. Jedoch will ich noch in Kürze angeben, wie ich die Rechnung selbst auf die einfachste Weise geführt habe.

Setzt man, wie oben, $p_1\varpi_1 + p_2\varpi_2 = \boldsymbol{F}(x, \xi)$, so ist auch
\[ \boldsymbol{F}(x, \xi) = \vartheta^2 - p_3\varpi_3, \]
wo $\vartheta$ von jetzt ab den Ausdruck $1 + x\xi$ bedeuten soll. Durch Differentiation nach $\xi$ kommt
\[ \boldsymbol{F}'(\xi) = 2\vartheta\left(\frac{\partial\vartheta}{\partial\xi}\right) - p_3\varpi'_3, \]
und wegen $p_3 = \frac{\vartheta^2}{\varpi_3}$ kann man diesem Resultate die Form
\[ \boldsymbol{F}'(\xi) = \frac{\vartheta}{\varpi_3}\left(2\varpi_3\left(\frac{\partial\vartheta}{\partial\xi}\right) - \vartheta\varpi'_3\right) \]
\Pg{44:265}geben. Der Ausdruck $-2\varpi_3\left(\frac{\partial\vartheta}{\partial\xi}\right) + \vartheta\varpi'_3 = -2x\varpi_3 + (1 + x\xi)\varpi'_3$ werde durch $\varTheta$ oder $\varTheta(x, \xi)$ bezeichnet, so daß demnach $\boldsymbol{F}'(\xi) = -\frac{\vartheta}{\varpi_3}\varTheta$ erhalten wird. Aus $\boldsymbol{F}'(x)\partial x + \boldsymbol{F}'(\xi)\partial\xi = 0$ ergiebt sich dann:
\[
\partial x = \frac{\vartheta\pdot\varTheta}{\varpi_3\boldsymbol{F}'(x)}\cdot\partial\xi,
\]
und wegen $\sqrt{(p_1p_2p_3)} = \sqrt{(-\varpi_1\varpi_2\varpi_3)}\cdot\frac{p_1\vartheta}{\varpi_2\varpi_3}$:
\[
\frac{\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\partial\xi}{(\sqrt{-\varpi_1\varpi_2\varpi_3})}\cdot\frac{\varTheta}{\boldsymbol{F}'(x)}\cdot\frac{\varpi_2}{p_1}.
\]
Nun sei
\[
p_1 = (x - r)(x - s),
\]
und man multiplicire die eben erhaltene Gleichung rechts und links mit $x - s$; dann kommt:
\[
\frac{(x - s)\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\varpi_2\cdot\frac{\varTheta}{\boldsymbol{F}'(x)(x - r)},
\]
und wenn man jetzt über die beiden Werthe von $x$, die der quadratischen Gleichung
\begin{gather*}
p_1\varpi_1 + p_2\varpi_2 = 0 \quad \mathrm{oder} \\
\boldsymbol{F}(x) = 0
\end{gather*}
genügen, summirt:
\[
\EISsum\frac{(x - s)\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\varpi_2\pdot\EISsum\frac{\varTheta}{\boldsymbol{F}'(x)(x - r)}.
\]

Die Function $\varTheta$ ist in Bezug auf $x$ vom ersten Grade, während $\boldsymbol{F}(x)$ vom zweiten Grade ist, also ergiebt sich nach der Theorie der Zerfällung in Partialbrüche:
\[
\EISsum\frac{\varTheta}{\boldsymbol{F}'(x)(x - r)} = \frac{\varTheta(r, \xi)}{\boldsymbol{F}(r, \xi)},
\]
wofür man auch $\frac{\varTheta(r, \xi)}{p_2(r)\pdot\varpi_2}$ setzen kann, indem $p_1$, also der Theil $p_1\varpi_1$ in $\boldsymbol{F}(x, \xi) = p_1\varpi_1 + p_2\varpi_2$ für $x = r$ verschwindet; man erhält also, da $\varpi_2$ sich aus Zähler und Nenner forthebt, schließlich:
\[
\EISsum\frac{(x - s)\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\varTheta(r, \xi)\pdot\partial\xi}{p_2(r)\pdot\sqrt{(-\varpi_1\varpi_2\varpi_3)}}. \tag*{(4.)}
\]

Der Formel (4.) analog erhält man noch, entweder durch Vertauschung von $r$ und $s$, oder durch ein dem bisherigen ähnliches Verfahren:
\[
\EISsum\frac{(x - r)\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\varTheta(s, \xi)\partial\xi}{p_2(s)\pdot\sqrt{(-\varpi_1\varpi_2\varpi_3)}}; \tag*{(5.)}
\]
\Pg{44:266}hierbei sind $p_2(r)$ und $p_2(s)$ zwei Constanten, nämlich die Werthe von $p_2$ für $x = r$ und $x = s$, während, um es zu wiederholen, $r$ und $s$ die beiden Wurzeln von $p_1 = 0$ sind, und allgemein
\[ \varTheta(x, \xi) = (1 + x\xi)\varpi'_3 - 2x\varpi_3 \]
gesetzt ist.

Um einzusehen, daß die beiden für die Transformation der ersten Gattung nöthigen und hinreichenden Formeln (4.) und (5.) wirklich auch rechter Hand nur die Differentiale von \emph{Abel}schen Integralen \emph{erster} Gattung enthalten, ist zu beweisen, daß die Function $\varTheta$, welche den Zähler der rechten Seite ausmacht, wenn $r$ statt $x$ gesetzt wird, nicht allein in Bezug auf $x$, sondern auch in Bezug auf $\xi$ vom \emph{ersten}, obwohl scheinbar vom \emph{zweiten} Grade ist. Man erkennt dies am leichtesten, wenn man das Product $\vartheta\pdot\varTheta$ in der Form
\[ \vartheta^2\left(\frac{\partial\varpi_3}{\partial\xi}\right) - \varpi_3\left(\frac{\partial(\vartheta^2)}{\partial\xi}\right) \]
schreibt, welches dann nicht vom dritten, sondern nur vom zweiten Grade ist, indem allgemein in einem Ausdruck wie $uv' - vu'$ die höchsten Glieder sich aufheben; die vollständige Ausrechnung ergiebt:
\[ \varTheta(x, \xi) = \beta_3\sqrt{2}\pdot(1 - x\xi) + 2\gamma_3\xi - 2\alpha_3 x; \]
und hierzu sind noch die Formeln zu bemerken:
\begin{align*}
\vartheta(r, \xi)\varTheta(r, \xi) &= p_2(r)(\varpi_2\varpi'_3 - \varpi_3\varpi'_2), \quad \text{so wie} \\
\vartheta(s, \xi)\varTheta(s, \xi) &= p_2(s)(\varpi_2\varpi'_3 - \varpi_3\varpi'_2).
\end{align*}

Was die \emph{dritte} Gattung betrifft, die man auch allein betrachten kann, da aus ihr die übrigen durch Entwicklung nach dem Parameter hervorgehen, so multiplicire ich die Gleichung, welche oben vor dem Summiren nach $x$ mit $x - s = \frac{p_1}{x - r}$ multiplicirt wurde, statt dessen allgemeiner mit $\frac{p_1}{x - k}$, wo $k$ ein beliebiger Parameter ist, summire dann und erhalte:
\[ \EISsum\frac{p_1\,\partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} = \frac{\varpi_2\,\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\cdot\EISsum\frac{\varTheta}{\boldsymbol{F}'(x)(x - k)} = \frac{-\varpi_2\,\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\cdot\frac{\varTheta(k, \xi)}{\boldsymbol{F}(k,\,\xi)}, \]
nach der Theorie der Zerfällung in Partialbrüche. Nach derselben Theorie kann man wiederum, wenn $\overset{1}{\varkappa}$ und $\overset{2}{\varkappa}$ die Wurzeln der Gleichung
\[ \boldsymbol{F}(k, \xi) = 0 \quad \mathrm{oder} \quad \boldsymbol{F}(k, \varkappa) = 0 \]
bezeichnen, den Bruch $\frac{\varTheta(k, \xi)}{\boldsymbol{F}(k, \xi)}$ in Partialbrüche mit den Nennern $\xi - \overset{1}{\varkappa}$ und $\xi - \overset{2}{\varkappa}$ zerfällen und erhält so:
\[ \EISsum\frac{p_1\,\partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} = \frac{-\varpi_2\,\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\left(\frac{\varTheta(k, \overset{1}{\varkappa})}{\boldsymbol{F}'(k, \overset{1}{\varkappa})(\xi - \overset{1}{\varkappa})} + \frac{\varTheta(k, \overset{2}{\varkappa})}{\boldsymbol{F}'(k, \overset{2}{\varkappa})(\xi - \overset{2}{\varkappa})}\right). \]
\Pg{44:267}Zur ferneren Vereinfachung dieser Formel dient die Bemerkung, daß, was oben für die zusammengehörigen Werthe $x$ und $\xi$ bewiesen ist, auch für $k$ und $\varkappa$ gilt, daß also, so wie oben, $\frac{\partial \boldsymbol{F}(x, \xi)}{\partial \xi} = -\frac{\vartheta(x, \xi)\, \varTheta(x, \xi)}{\varpi_3(\xi)}$ gefunden wurde, so auch $\frac{\partial \boldsymbol{F}(k, \varkappa)}{\partial \varkappa}$, was so eben mit $\boldsymbol{F}'(k, \varkappa)$ bezeichnet wurde, $= -\frac{\vartheta(k, \varkappa)\, \varTheta(k, \varkappa)}{\varpi_3(\varkappa)}$, also
\[ \frac{\varTheta(k, \varkappa)}{\boldsymbol{F}'(k, \varkappa)} = -\frac{\varpi_3(\varkappa)}{\vartheta(k, \varkappa)} = \frac{-\varpi_3(\varkappa)}{1 + k\varkappa} \]
werden muß, wofür man auch, wegen
\[ \boldsymbol{F}(k, \varkappa) = \vartheta(k, \varkappa)^2 - p_3(k)\, \varpi_3(\varkappa) = 0, \]
den Ausdruck $-\frac{\varpi_3(\varkappa)}{\sqrt{(p_3(k)\, \varpi_3(\varkappa))}} = -\sqrt{\frac{\varpi_3(\varkappa)}{p_3(k)}}$ setzen kann. Man erhält so endlich die elegante Formel für die dritte Gattung
\begin{gather*}
\EISsum \frac{p_1 \partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} \tag*{(6.)} \\
= \sqrt{\left(\frac{\varpi_3(\overset{1}{\varkappa})}{p_3(k)}\right)} \frac{\varpi_2 \partial \xi}{(\xi - \overset{1}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}} + \sqrt{\left(\frac{\varpi_3(\overset{2}{\varkappa})}{p_3(k)}\right)} \frac{\varpi_2 \partial \xi}{(\xi - \overset{2}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}}.
\end{gather*}

Die neuen Parameter $\varkappa$ hängen merkwürdiger Weise mit dem alten $k$ durch dieselbe Gleichung, wie $\xi$ mit $x$ zusammen, wie dies bei der Transformation der elliptischen Integrale bekanntlich auch der Fall ist. Was die Form betrifft, in der ich die dritte Gattung aufgestellt habe, nämlich mit einem Zähler zweiten Grades, statt daß man sonst eine Constante zum Zähler nimmt, so involvirt diese Form allerdings die erste Gattung, und hat man bei dieser Darstellung für die dritte Gattung, außer der vollkommenen Symmetrie auf beiden Seiten, auch noch den Vortheil, daß aus der Formel:
\begin{gather*}
\sqrt{(p_3(k))}\pdot \EISsum \int \frac{p_1 \partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} \tag*{(6'.)} \\
= \sqrt{(\varpi_3(\overset{1}{\varkappa}))}\pdot \int \frac{\varpi_2 \partial \xi}{(\xi - \overset{1}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}} + \sqrt{(\varpi_3(\overset{2}{\varkappa}))}\pdot \int \frac{\varpi_2 \partial \xi}{(\xi - \overset{2}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}}
\end{gather*}
oder aus der gleich bedeutenden
\begin{gather*}
\EISsum \int \frac{p_1 \partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} \tag*{(6''.)} \\
= \frac{\varpi_3(\overset{1}{\varkappa})}{1 + k\overset{1}{\varkappa}} \int \frac{\varpi_2 \partial \xi}{(\xi - \overset{1}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}} + \frac{\varpi_3(\overset{2}{\varkappa})}{1 + k\overset{2}{\varkappa}} \int \frac{\varpi_2 \partial \xi}{(\xi - \overset{2}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}}
\end{gather*}
sofort die beiden für die erste Gattung erhalten werden können, wenn man \Pg{44:268}den Parameter $k$ so wählt, daß $x - k$ in $p_1$ aufgeht, also wenn man $k = r$ oder $k = s$ setzt; dann werden die neuen Parameter $\overset{1}{\varkappa}$ und $\overset{2}{\varkappa}$ von selbst die Werthe von $\xi$, für welche $\varpi_2 = 0$ ist, und welche ich mit $\varrho$ und $\sigma$ bezeichne, indem sich die Gleichung $p_1\varpi_1 + p_2\varpi_2 = 0$ für $p_1 = 0$ auf $p_2\varpi_2 = 0$ oder bloß auf $\varpi_2 = 0$ reducirt; dann gehen also die Nenner rechts $\xi - \overset{1}{\varkappa}$ und $\xi - \overset{2}{\varkappa}$, nämlich $\xi - \varrho$ und $\xi - \sigma$ beide in $\varpi_2$ auf, und in den so entstehenden Formeln
\begin{gather*}
\EISsum\int\frac{p_1\partial x}{(x - r)\sqrt{(p_1 p_2 p_3)}} = \frac{\varpi_3(\varrho)}{1 + r\varrho}\int\frac{\varpi_2\partial\xi}{(\xi - \varrho)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} + \frac{\varpi_3(\sigma)}{1 + r\sigma}\int\frac{\varpi_2\partial\xi}{(\xi - \sigma)\sqrt{(-\varpi_1\varpi_2\varpi_3)}}, \\
\EISsum\int\frac{p_1\partial x}{(x - s)\sqrt{(p_1 p_2 p_3)}} = \frac{\varpi_3(\varrho)}{1 + s\varrho}\int\frac{\varpi_2\partial\xi}{(\xi - \varrho)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} + \frac{\varpi_3(\sigma)}{1 + s\sigma}\int\frac{\varpi_2\partial\xi}{(\xi - \sigma)\sqrt{(-\varpi_1\varpi_2\varpi_3)}}
\end{gather*}
sind nur Integrale \emph{erster} Gattung enthalten. Die constanten Factoren der Integrale können auch conform der (6'.) dargestellt werden, indem ja $(1 + x\xi)^2 = p_3\varpi_3$, wenn $x$ einen der Werthe $r$ oder $s$, und $\xi$ zugleich einen der Werthe $\varrho$ oder $\sigma$ erhält; mit Berücksichtigung der zusammengehörigen Zeichen der Quadratwurzeln erhält man hiernach:
\begin{gather*}
\sqrt{(p_3(r))}\pdot\EISsum\int\frac{p_1\partial x}{(x - r)\sqrt{(p_1 p_2 p_3)}} \\
= \sqrt{(\varpi_3(\varrho))}\int\frac{\varpi_2\partial\xi}{(\xi - \varrho)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} + \sqrt{(\varpi_3(\sigma))}\int\frac{\varpi_2\partial\xi}{(\xi - \sigma)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} \quad \mathrm{und} \\
\sqrt{(p_3(s))}\pdot\EISsum\int\frac{p_1\partial x}{(x - s)\sqrt{(p_1 p_2 p_3)}} \\
= \sqrt{(\varpi_3(\varrho))}\int\frac{\varpi_2\partial\xi}{(\xi - \varrho)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} - \sqrt{(\varpi_3(\sigma))}\int\frac{\varpi_2\partial\xi}{(\xi - \sigma)\sqrt{(-\varpi_1\varpi_2\varpi_3)}}.
\end{gather*}

Ich übergehe einige Bemerkungen betreffend die wiederholte Anwendung mehrerer solcher Transformationen, bei denen die Function $\varpi_1\varpi_2\varpi_3$ auf verschiedene Arten in das Product dreier Factoren zweiten Grades zu zerfällen sein wird, so wie die reciproke Transformation, bei der $\xi$ als Function von $x$ zu betrachten ist.

„Das Hauptresultat dieser Auseinandersetzungen besteht, um es kurz auszudrücken, darin, daß solche \emph{Abel}sche Integrale durch algebraische Transformation zusammenhängen, bei denen die eine Quadratwurzel (in $x$) eben so von den Horizontalreihen der Coëfficienten eines linearen Systems dritter Ordnung abhängt, wie die andere Quadratwurzel (in $\xi$) von den Verticalreihen der Coëfficienten des reciproken Systems, daß nämlich, wenn die Quadratwurzel in den zu transformirenden Integralen sich auf
\[
(a_1 + b_1 x\sqrt{2} + c_2\Sic{343} x^2)(a_2 + b_2 x\sqrt{2} + c_2 x^2)(a_3 + b_3 x\sqrt{2} + c_3 x^2)
\]
\Pg{44:269}bezieht, die in dem transformirten Integral die Function
\[ (\alpha_1 + \beta_1 \xi \sqrt{2} + \gamma_1 \xi^2)(\alpha_2 + \beta_2 \xi \sqrt{2} + \gamma_2 \xi^2)(\alpha_3 + \beta_3 \xi \sqrt{2} + \gamma_3 \xi^2) \]
enthält, wobei
\[ \left\{\begin{array}{ccc} a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \\ a_3, & b_3, & c_3 \end{array}\right\} \times \left\{\begin{array}{ccc} \alpha_1, & \alpha_2, & \alpha_3 \\ \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \end{array}\right\} = \left\{\begin{array}{ccc} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{array}\right\} \]
ist, und daß die algebraische Transformationsgleichung in separirter Form:
\[ \frac{a_1 + b_1 x \sqrt{2} + c_1 x^2}{a_2 + b_2 x \sqrt{2} + c_2 x^2} + \frac{\alpha_2 + \beta_2 \xi \sqrt{2} + \gamma_2 \xi^2}{\alpha_1 + \beta_1 \xi \sqrt{2} + \gamma_1 \xi^2} = 0, \]
die Gleichung zwischen den Parametern
\[ \frac{a_1 + b_1 k \sqrt{2} + c_1 k^2}{a_2 + b_2 k \sqrt{2} + c_2 k^2} + \frac{\alpha_2 + \beta_2 \varkappa \sqrt{2} + \gamma_2 \varkappa^2}{\alpha_1 + \beta_1 \varkappa \sqrt{2} + \gamma_1 \varkappa^2} = 0 \]
wird\footnote{Den obigen ähnliche Betrachtungen lassen sich an eine Relation von der Form $p_1\varpi_1 + p_2\varpi_2 + p_3\varpi_3 + p_4\varpi_4 = 0$ anknüpfen, wenn man sie in die beiden $p_1\varpi_1 + p_2\varpi_2 = 0$ und $p_3\varpi_3 + p_4\varpi_4 = 0$ zerfällt; die Functionen $p$ sind hier vom dritten Grade, doch ist ihr Product $p_1 p_2 p_3 p_4$ \emph{nicht} die allgemeinste Function 12ten Grades, da, wenn jene Relation möglich sein soll, die Determinante der 16 Coëfficienten verschwinden muß; die Coëfficienten der $\varpi$ werden hierbei die sogenannten \emph{kleinen} Determinanten.\\ Mai 1852.}.”

Mit dem Wunsche, Sie mögen dieses Schreiben einer freundlichen Antwort würdigen, erlaube mir zu zeichnen etc.

\Signed{\emph{G. Eisenstein.}}

\EISrule

\Sec{II.}{II.}

\Closing{Königsberg, den 21. November 1851.}

Ihr freundliches Schreiben vom 1. Nov. hat mich sehr erfreut, und die darin mitgetheilte Entwickelung mein Interesse in hohem Grade in Anspruch genommen. Der Zusammenhang der Transformationsgleichung zweiter Ordnung des \emph{Abel}schen Integrals erster Classe, mit den Coëfficienten zweier lineärer reciproker Gleichungssysteme ist neu, und daher, auch abgesehen von der weitern Entwickelung, deren Analogie mit der \emph{Abel}schen Methode mir zwar bekannt, aber in dieser Form mit allgemeinen Coëfficienten der Substitution sehr interessant ist, Grund genug die Sache sofort zu veröffentlichen. Was das Theorem selbst betrifft, so bitte ich Sie, meine alte Abhandlung Seite 18 aufzuschlagen, \Pg{44:270}und das Theorem unten nicht nur, sondern auch die Gl. 14. u. 15. anzusehen, um sich zu überzeugen, daß es mit dem Ihrigen übereinstimmt. Denn Ihr Product $p_1 p_2 p_3$ läßt sich, wie ich vorher gezeigt, auf die Form
\[
(1 - v^2)(1 - a^2 v^2)(1 - rv)(1 - sv)
\]
bringen, und die Transformationsformel:
\[
v^2 = \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{m + nt + pt^2}{m_1 + n_1 t + p_1 t^2},
\]
wodurch ich das Integral:
\[
\int \frac{\boldsymbol{F}_1(v^2) + v\boldsymbol{F}_2(v^2)}{\sqrt{(1 - v^2)(1 - a^2 v^2)(1 - rv)(1 - sv)}} \partial v
\]
auf die Summe zweier ähnlichen Integrale, unter deren Wurzel der Ausdruck
\[
(c + dt)(e + ft)(\boldsymbol{V} - \boldsymbol{U})(\boldsymbol{V} - a^2 \boldsymbol{U})
\]
steht, bringe, läßt sich wohl als nicht verschieden von der Formel
\[
\frac{1 - v^2}{1 - a^2 v^2} = \frac{\boldsymbol{V} - \boldsymbol{U}}{\boldsymbol{V} - a^2 \boldsymbol{U}}
\]
ansehn, welche mit Ihrer Formel übereinkommt.

Die bei jener Arbeit zu überwindenden Schwierigkeiten bezogen sich vor allem auf die Grenzen, und den zur Berechnung des Integrals anzuwendenden Algorithmus. Ich verfolgte daher damals weniger das zum Grunde liegende algebraische Princip. In mehreren bis jetzt nicht edirten Arbeiten, namentlich über die Umformung derjenigen Fälle, worin die von Ihnen durch $p_1$, $p_2$, $p_3$ bezeichneten Größen nicht alle drei in reelle lineäre Factoren zerlegbar sind, in die Normalform, so wie namentlich in einer größern über die Transformation der Summe zweier \emph{Abel}schen Integrale ersten Grades mit von einander unabhängigen Grenzen in eine ähnliche, bin ich veranlaßt gewesen, das algebraische Princip weiter zu verfolgen, jedoch nicht bis zu Ihrer Quelle gelangt. Da die Herausgabe beider Arbeiten, wenn sie ganz ordentlich und vollständig werden sollen, zeitraubend ist, so habe ich sie noch nicht ausführen können.

Wenn Sie eine Abschrift des mathematischen Theils Ihres geehrten Schreibens besitzen, so würde ich der Ansicht sein, daß Sie dieselbe sofort an \emph{Crelle,} als ein Schreiben an mich, zum Druck geben, wodurch zugleich die Erklärung sich von selbst ergiebt, weshalb der Gegenstand nicht weiter ausgeführt ist. In diesem Falle würden sie\Sic{344} es vielleicht geeignet finden, einen Auszug aus meiner Antwort in \emph{Crelle's} Journal folgen zu lassen, und hierfür \Pg{44:271}setze ich noch eine einfache Bemerkung her, die dann eine gute Stelle finden würde. Sie bezieht sich auf das Fundamentaltheorem der elliptischen Transcendente $\varTheta u$, für vier Argumente, oder vielmehr auf die Ableitung desselben aus dem \emph{Euler}schen Additionstheoreme.

Nach einer Anmerkung, welche ich im 36ten Bande des \emph{Crelle}schen Journals gemacht habe, bleibt der Ausdruck
\[ \frac{(1-k\,\mathrm{sin\,am}\,u_1\,\mathrm{sin\,am}\,u_2)(1+k\,\mathrm{sin\,am}\,u_3\,\mathrm{sin\,am}\,u_4)}{(1+k\,\mathrm{sin\,am}\,u_1\,\mathrm{sin\,am}\,u_2)(1-k\,\mathrm{sin\,am}\,u_3\,\mathrm{sin\,am}\,u_4)} \tag*{($\alpha$.)} \]
ungeändert, wenn man statt der vier Argumente
\begin{gather*}
u_1,\quad u_2,\quad u_3,\quad u_4,\\
\text{respective }\; \boldsymbol{U}_1,\quad \boldsymbol{U}_2,\quad \boldsymbol{U}_3,\quad \boldsymbol{U}_4
\end{gather*}
setzt, welche letztere aus den Gleichungen
\[ u_1+u_2=\boldsymbol{U}_1+\boldsymbol{U}_2,\quad u_3-u_4=\boldsymbol{U}_3-\boldsymbol{U}_4,\quad u_1-u_2=\boldsymbol{U}_3+\boldsymbol{U}_4,\quad u_3+u_4=\boldsymbol{U}_1-\boldsymbol{U}_2 \tag*{($\beta$.)} \]
folgen. Ich habe mich dabei der, aus der 7ten Formel des §.~18. der \emph{Fundamente} hervorgehenden Formel
\[ 1-k\,\mathrm{sin\,am}\,u\,\mathrm{sin\,am}\,v = \frac{(1-k\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u+v))(1+k\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u-v))}{1-k^2\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u+v)\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u-v)} \]
bedient, welche ich auch hier anwenden will.

Addirt man den obigen Ausdruck ($\alpha$.) zu 1, benutzt die eben erwähnte Formel zur Umformung des Nenners, auf welchen diese Summe gebracht wird, und bedenkt, daß das dabei vorkommende Product
\begin{gather*}
(1+k\,\mathrm{sin}^2\mathrm{am}\,\tfrac{1}{2}(u_1+u_2))(1-k\,\mathrm{sin}^2\mathrm{am}\,\tfrac{1}{2}(u_1-u_2))(1-k\,\mathrm{sin}^2\mathrm{am}\,\tfrac{1}{2}(u_3+u_4))\cdot\\
(1+k\,\mathrm{sin}^2\mathrm{am}\,\tfrac{1}{2}(u_3-u_4))
\end{gather*}
durch Substitution der Argumente $\boldsymbol{U}_1$, $\boldsymbol{U}_2$, $\boldsymbol{U}_3$, $\boldsymbol{U}_4$ der vier Gleichungen ($\beta$.) halber ungeändert bleibt, so folgt daraus, daß auch das Product der drei Factoren
\[ \left\{\begin{array}{l}
(1-k^2\,\mathrm{sin\,am}\,u_1\,\mathrm{sin\,am}\,u_2\,\mathrm{sin\,am}\,u_3\,\mathrm{sin\,am}\,u_4)\cdot\\
(1-k^2\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u_1+u_2)\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u_1-u_2))\cdot\\
(1-k^2\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u_3+u_4)\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u_3-u_4))
\end{array}\right. \tag*{(\textit{A}.)} \]
sich derselben Eigenschaft erfreut.

Aus der Definition der Function $\varTheta u$
\[ \frac{\varTheta u}{\varTheta o} = e^{\int_{0}^{u} \boldsymbol{Z}u\,\partial u}, \]
worin $\boldsymbol{Z}u = \boldsymbol{E}\,\mathrm{am}\,u - \frac{u\pdot \boldsymbol{E}}{k\Sic{345}}$ gesetzt ist, leitet man direct die Grundgleichung \Pg{44:272}derselben für zwei Argumente auf folgende Art ab. Wenn man in die aus dem \emph{Euler}schen Fundamentaltheorem der 2ten Gattung folgende Gleichung des §.~49. der \emph{Fundamente}
\[ 2\boldsymbol{E}\varphi - \boldsymbol{E}\sigma - \boldsymbol{E}\vartheta = \frac{2k^2\sin\varphi\cos\varphi\,\varDelta\varphi\sin^2\alpha}{1 - k^2\sin^2\alpha\sin^2\varphi} \]
die Werthe
\[ \alpha = \mathrm{am}\,a, \quad \varphi = \mathrm{am}\,u, \quad \sigma = \mathrm{am}(u + a), \quad \vartheta = \mathrm{am}(u - a) \]
zurücksetzt, so erhält man nach Einführung der Function $\boldsymbol{Z}$ folgende Gleichung
\[ 2\boldsymbol{Z}u - \boldsymbol{Z}(u + a) - \boldsymbol{Z}(u - a) = k^2\,\mathrm{sin}^2\mathrm{am}\,a\,\frac{\dfrac{\partial\,\mathrm{sin}^2\mathrm{am}\,u}{\partial u}}{1 - k^2\,\mathrm{sin}^2\mathrm{am}\,a\,\mathrm{sin}^2\mathrm{am}\,u}, \]
deren Integration nach $u$, von $u = 0$ an ausgeführt, nach Einführung der Function $\varTheta$ die bekannte Gleichung
\[ 1 - k^2\,\mathrm{sin}^2\mathrm{am}\,a\,\mathrm{sin}^2\mathrm{am}\,u = \frac{\varTheta(a + u)\,\varTheta(a - u)\,\varTheta 0\,\varTheta 0}{(\varTheta a)^2(\varTheta u)^2} \]
liefert.

Mit Hülfe derselben gehen die beiden letztern Factoren des Products (\emph{A}.) respective in folgende Ausdrücke über:
\begin{gather*}
\frac{\varTheta u_1\,\varTheta u_2\,\varTheta 0\,\varTheta 0}{(\varTheta\frac{1}{2}(u_1 + u_2))^2(\varTheta\frac{1}{2}(u_1 - u_2))^2}, \\
\frac{\varTheta u_3\,\varTheta u_4\,\varTheta 0\,\varTheta 0}{(\varTheta\frac{1}{2}(u_3 + u_4))^2(\varTheta\frac{1}{2}(u_3 - u_4))^2},
\end{gather*}
aus deren Substitution in dasselbe Product, da der dadurch entstehende Nenner
\[ \varTheta^2\tfrac{1}{2}(u_1 + u_2)\,\varTheta^2\tfrac{1}{2}(u_1 - u_2)\,\varTheta^2\tfrac{1}{2}(u_3 + u_4)\,\varTheta^2\tfrac{1}{2}(u_3 - u_4) \]
durch Substitution der Argumente $\boldsymbol{U}_1$, etc. wieder ungeändert bleibt, sich ergiebt, daß das Product
\[ (1 - k^2\,\mathrm{sin\,am}\,u_1\,\mathrm{sin\,am}\,u_2\,\mathrm{sin\,am}\,u_3\,\mathrm{sin\,am}\,u_4)\,\varTheta u_1\,\varTheta u_2\,\varTheta u_3\,\varTheta u_4 \]
dieselbe Eigenschaft besitzt, oder, nach Einführung der Function
\[ \boldsymbol{H}u = \sqrt{k}\,\mathrm{sin\,am}\,u\pdot\varTheta u, \]
daß die gesuchte Gleichung besteht:
\begin{align*}
& \varTheta u_1\,\varTheta u_2\,\varTheta u_3\,\varTheta u_4 - \boldsymbol{H}u_1\boldsymbol{H}u_2\boldsymbol{H}u_3\boldsymbol{H}u_4 \\
= {} & \varTheta \boldsymbol{U}_1\,\varTheta \boldsymbol{U}_2\,\varTheta \boldsymbol{U}_3\,\varTheta \boldsymbol{U}_4 - \boldsymbol{H}\boldsymbol{U}_1\boldsymbol{H}\boldsymbol{U}_2\boldsymbol{H}\boldsymbol{U}_3\boldsymbol{H}\boldsymbol{U}_4.
\end{align*}
Man kann wohl auch diese Fundamentalgleichung der Function $\varTheta$ direct durch \emph{eine} Integration finden.

Etc.

\Signed{\emph{F. Richelot.}}

%% file: english.tex
\par\Needspace{18\baselineskip}%
\Paper{E01}{2}{Theorems on cubic forms, and solution of an equation of the fourth degree in four unknowns}{By Mr.~G. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~75--79 (\emph{Mathematische Werke}, no.~1)}{Crelle 27 (1844)}{Theorems on cubic forms, and solution of an equation of the fourth degree in four unknowns}%
\leavevmode \Pg{27:75} In this note I want to state a most unusual theorem on \emph{cubic} forms that establishes a remarkable connection between the theory of these forms and that of the \emph{multiplication} of \emph{quadratic} forms.

By a cubic form I mean any expression of the form
\[ a x^3 + 3 b x^2 y + 3 c x y^2 + d y^3, \tag*{1.} \]
where $a$, $b$, $c$, $d$ are given integers and $x$, $y$ are indeterminates. If we collect all expressions of the same kind into which this form goes under all substitutions of the form
\[ x = \alpha x' + \beta y', \qquad y = \gamma x' + \delta y', \tag*{2.} \]
where the integers $\alpha$, $\beta$, $\gamma$, $\delta$ are such that
\[ \alpha\delta - \beta\gamma = 1, \tag*{3.} \]
we get what I call a \emph{class} of equivalent \emph{cubic} forms, or a \emph{cubic class.}

Every cubic form has a corresponding quadratic form
\[ \boldsymbol{A} x^2 + 2 \boldsymbol{B} x y + \boldsymbol{C} y^2 = \boldsymbol{F} = (\boldsymbol{A}, \boldsymbol{B}, \boldsymbol{C}) \tag*{4.} \]
whose coefficients are related to those of the cubic form by the very simple equations
\[ \boldsymbol{A} = b^2 - ac, \qquad 2\boldsymbol{B} = bc - ad, \qquad \boldsymbol{C} = c^2 - bd; \tag*{5.} \]
and if we apply any substitution (2.) to both the cubic form and the quadratic form, the same relation will hold between the coefficients of the two new forms we get by transforming both. Thus an entire class of \emph{cubic} forms will always have a complete class of \emph{quadratic} forms corresponding to it, and all the \emph{cubic} classes will be distributed among various \emph{quadratic} classes: a remarkable property that sheds new light on the nature of cubic forms.

These preliminaries will be enough to make my meaning clear, so here is the theorem.

\leavevmode \Pg{27:76} ``Let $\boldsymbol{D}$ be any determinant, but \emph{with no square divisor.} Among the classes of the principal genus, let us single out those whose \emph{\textit{triplication}} yields the \emph{principal class;} I say that there will always be a cubic class corresponding to each of these, and only one for each, whereas no cubic class will correspond to any of the remaining quadratic classes, either in the principal genus or in any of the other genera.''

Things are different if the determinant has a square divisor.

The general theory of how cubic classes are distributed among quadratic classes depends on considering, in general, the classes that yield by triplication any given quadratic class $\boldsymbol{K}$ of the primitive order, provided it can be produced by triplication. We might denote these classes by the symbol $\sqrt[3]{\boldsymbol{K}}$\emph{;} then, if the determinant is regular, this symbol will have a real meaning, and only one, for each class $\boldsymbol{K}$\emph{,} when the total number of (properly primitive) classes is not divisible by \emph{three;}\footnote{Mr.~\emph{Lejeune Dirichlet} was the first to determine this remarkable number, by a very ingenious method. See ``Recherches sur diverses applications etc.'' [Investigations on various applications, etc.], vols.~19 and 21 of this journal.} but when that number is a multiple of \emph{three,} for one third of the classes $\boldsymbol{K}$ the expression $\sqrt[3]{\boldsymbol{K}}$ has real values, \emph{three of them,} while for the other classes the symbol $\sqrt[3]{\boldsymbol{K}}$ has no real meaning.

The preceding theorem is closely tied to the following proposition.

With the letter $\boldsymbol{D}$ having the same meaning as above, the indeterminate equation in four variables
\[
x_1^2 x_4^2 - 3x_2^2 x_3^2 + 4x_1 x_3^3 + 4x_4 x_2^3 - 6x_1 x_2 x_3 x_4 = 4\boldsymbol{D}
\tag*{6.}
\]
has this property: a general formula lets us derive infinitely many solutions from a single one\Sic{3} assumed known. Indeed, suppose a solution of this equation is given by the system
\[
\xi_1, \quad \xi_2, \quad \xi_3, \quad \xi_4;
\tag*{7.}
\]
in general we have
\[
\left\{\begin{array}{lclclclcl}
x_1 & = & \alpha^3 \xi_1\Sic{4} & + & 3\alpha^2\gamma\xi_2 & + & 3\alpha\gamma^2\xi_3 & + & \gamma^3\xi_4, \\
x_2 & = & \alpha^2\beta\xi_1 & + & (\alpha^2\delta + 2\alpha\beta\gamma)\xi_2 & + & (2\alpha\gamma\delta + \beta\gamma^2)\xi_3 & + & \gamma^2\delta\xi_4, \\
x_3 & = & \alpha\beta^2\xi_1 & + & (\beta^2\gamma + 2\alpha\beta\delta)\xi_2 & + & (2\beta\gamma\delta + \alpha\delta^2)\xi_3 & + & \gamma\delta^2\xi_4, \\
x_4 & = & \beta^3\xi_1 & + & 3\beta^2\delta\xi_2 & + & 3\beta\delta^2\xi_3 & + & \delta^3\xi_4,
\end{array}\right.
\tag*{8.}
\]
\Pg{27:77} where the integers $\alpha$, $\beta$, $\gamma$, $\delta$\Sic{5} satisfy
\[ \alpha\delta - \beta\gamma = 1. \tag*{9.} \]
In this way the \emph{whole set} of solutions of the proposed equation can always be divided into a number of distinct groups, with two solutions put in the same group if they can be derived from one another by equations (8.). The number of these groups is exactly the number of quadratic classes of determinant $\boldsymbol{D}$ that yield the principal class by triplication. For a regular determinant that number is either \emph{three} or \emph{one,} according as the total number of classes is or is not divisible by \emph{three,} but for an irregular determinant it can be quite large.

Here is another theorem on expressing numbers by cubic forms, which I drew from the same source and which is no less elegant.

``Let
\[ ax^3 + 3bx^2y + 3cxy^2 + dy^3 = f \tag*{10.} \]
be a given cubic form for which $bc - ad$ is \emph{even;} put also
\[ b^2 - ac = \boldsymbol{A}, \quad bc - ad = 2\boldsymbol{B}, \quad c^2 - bd = \boldsymbol{C}, \quad \boldsymbol{B}^2 - \boldsymbol{A}\boldsymbol{C} = \boldsymbol{D}. \]
Now if we denote by
\[ \boldsymbol{N}, \quad \boldsymbol{N}', \quad \boldsymbol{N}'', \quad \boldsymbol{N}''', \ \mathrm{etc.} \tag*{11.} \]
the series of all the distinct numbers relatively prime to $2\boldsymbol{D}$ that can be represented by the quadratic form
\[ (\boldsymbol{A}, \boldsymbol{B}, \boldsymbol{C}) = \boldsymbol{A}x^2 + 2\boldsymbol{B}xy + \boldsymbol{C}y^2 \tag*{12.} \]
with relatively prime values of the indeterminates, I say that all \emph{numbers relatively prime to $2\boldsymbol{D}$ expressible by the cubic form $f$} with relatively prime values of the indeterminates will be given by the \emph{values} of $\boldsymbol{V}$ found among the solutions of the following equations:
\[ \boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2 = \boldsymbol{N}^3, \quad \boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2 = \boldsymbol{N}'^3, \ \mathrm{etc.}\ \mathrm{etc.}, \tag*{13.} \]
where $\boldsymbol{U}$ and $\boldsymbol{V}$ are relatively prime.''

This brief account will show that the new theory, of which I have just given a few results, can be developed in many directions and deserves mathematicians' attention.

Perhaps I will present later the full theory I have worked out for this entirely new part of number theory.

\leavevmode \Pg{27:78} I take this opportunity to give a few new formulas on elliptic functions, though they are only very special cases of a very general equation. Here they are. We have
\begin{gather*}
1 + \frac{x}{\boldsymbol{R}} + \frac{x^2}{\boldsymbol{R}^4} + \frac{x^3}{\boldsymbol{R}^9} + \EISdots{4} + \frac{x^n}{\boldsymbol{R}^{n^2}} + \mathrm{in\ inf.} \\
= \CFstep{1}{1 - }{\CFstep{x}{\boldsymbol{R} - }{\CFstep{(1-\boldsymbol{R}^2)\,x}{\boldsymbol{R}^2 - }{\CFstep{x}{\boldsymbol{R}^3 - }{\CFstep{(1-\boldsymbol{R}^4)\,x}{\boldsymbol{R}^4 - }{\CFstep{x}{\boldsymbol{R}^5 - }{\CFend{(1-\boldsymbol{R}^6)\,x}{\boldsymbol{R}^6 - \mathrm{etc.\ in\ inf.}}}}}}}}.
\end{gather*}

Let $m$ be an odd number and $\varrho$ a primitive root of the equation
\[ \boldsymbol{Z}^m = 1; \]
then we have
\begin{gather*}
1 + \varrho\, x + \varrho^4 x^2 + \varrho^9 x^3 + \EISdots{4} + \varrho^{(m-1)^2} x^{m-1} \\
= \CFlabel{\(\textstyle\ \text{a \textit{finite} continued fraction.}\)}\CFstep{1 - x^m}{1 - }{\CFstep{x}{\varrho^{m-1} - }{\CFstep{(1 - \varrho^{m-2})\,x}{\varrho^{m-2} - \mathrm{etc.}\;\ddots\;}{\CFstep{\;}{\varrho^2 - }{\CFstep{(1-\varrho)\,x}{\varrho - }{\CFstep{x}{1 - }{\CFstep{(1 - \varrho^{m-1})\,x}{\varrho^{m-1} - \mathrm{etc.}\;\ddots\;}{\CFstep{\;}{\varrho^3 - }{\CFstep{(1 - \varrho^2)\,x}{\varrho^2 - }{\CFend{x}{\varrho}}}}}}}}}}.
\end{gather*}

If we put
\begin{gather*}
\boldsymbol{K} = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k^2 \sin^2 \varphi)}}, \qquad \boldsymbol{K}' = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k'^2 \sin^2 \varphi)}}, \\
k^2 + k'^2 = 1, \qquad p = e^{\pi \frac{\boldsymbol{K}'}{\boldsymbol{K}}},
\end{gather*}
we have \Pg{27:79}
\begin{gather*}
\frac{2\boldsymbol{K}}{\pi} = \left(\vcenter{\hbox{$\displaystyle 1 + \CFstep{2}{p - }{\CFstep{1}{p^2 - }{\CFstep{1 - p^2}{p^3 - }{\CFstep{1}{p^4 - }{\CFstep{1 - p^4}{p^5 - }{\CFend{1}{p^6 - \mathrm{in\ inf.}}}}}}}$}}\right)^2 \\
= 1 + \CFstep{4p}{1 + p^2 - }{\CFstep{p(1 + p^2)^2}{1 + p^4 + }{\CFstep{p^3(1 - p^2)^2}{1 + p^6 - }{\CFstep{p^3(1 + p^4)^2}{1 + p^8 + }{\CFend{p^5(1 - p^4)^2}{1 + p^{10} - \mathrm{etc.}}}}}}.
\end{gather*}

I will not go into further detail on these results, hoping that I will have a chance to present mathematicians with the whole theory, which is quite extensive and will then include their proof.

\Closing{Berlin in December 1843.}

\par\Needspace{18\baselineskip}%
\Paper{E02}{4}{On the number of quadratic forms that belong to a real determinant in the theory of complex numbers}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), p.~80 (\emph{Mathematische Werke}, no.~2)}{Crelle 27 (1844)}{On the number of quadratic forms that belong to a real determinant in the theory of complex numbers}%
\leavevmode \Pg{27:80} The celebrated author of the proof concerning the infinite arithmetic progression, in his excellent investigations into the number of quadratic forms both in the ordinary real theory and in the theory of complex numbers of the form $a + b\sqrt{-1}$, not only solved the problem itself completely but was also led to discover a theorem that, for its simplicity and elegance, can no doubt be counted among the most beautiful truths of higher arithmetic.

What this great number theorist finds is that ``the number of quadratic forms for a real determinant $\boldsymbol{D}$ in the theory of complex numbers composed of fourth roots of unity is twice\Sic{9} the product of the two numbers of quadratic forms in the real theory for the two determinants $+\boldsymbol{D}$ and $-\boldsymbol{D}$ if the indeterminate equation $t^2 - \boldsymbol{D}u^2 = -1$ has a solution in real integers; otherwise it is just\Sic{10} that product.''

Since I suspected that an analogous theorem held in the theory of numbers composed of \emph{cube} roots of unity, I undertook the corresponding investigation for these complex numbers and was led to the following result.

``In the theory of numbers composed of \emph{cube} roots of unity, the number of forms for a real determinant $\boldsymbol{D}$ is always equal to half the product of the numbers of forms for the two determinants $\boldsymbol{D}$ and $-3\boldsymbol{D}$ in the real theory.''

\Closing{Berlin in December 1843.}

\par\Needspace{18\baselineskip}%
\Paper{E03}{5}{General solution of the equations of the first four degrees}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~81--83 (\emph{Mathematische Werke}, no.~3)}{Crelle 27 (1844)}{General solution of the equations of the first four degrees}%
\leavevmode \Pg{27:81} In solving equations of higher degree, people have generally been content, it seems, to show that a solution is possible, put off from actually giving the final results by the great length of the calculation. I give these final results here, worked out in full for the first four degrees; and I take the equations in all their generality, since any restriction on the coefficients, such as making the first coefficient equal to unity or the second equal to zero, only detracts from the elegance and true character of the results.

I. The equation of the first degree $ax + b = 0$ gives $x = -\frac{b}{a}$.

II. To solve equations of the second, third, and fourth degrees, we must introduce two new functions $\varphi(\lambda)$ and $\psi(\lambda)$, defined by the equations $\varphi^2 = \lambda$ and $\psi^3 = \lambda$, respectively. The function $\varphi(\lambda)$ has, for each $\lambda$, two values $\pm\varphi(\lambda)$, while the other, $\psi(\lambda)$, takes three values, which can be expressed in terms of one of them as follows:
\[ \psi(\lambda), \quad \varrho\psi(\lambda), \quad \varrho^2\psi(\lambda), \]
where $\varrho$ stands for the expression $\frac{1}{2}(-1 + \varphi(-3))$.

If, for brevity, we now also use $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$, $\boldsymbol{E}$, and $\boldsymbol{F}$ for the following homogeneous polynomials:
\begin{align*}
\boldsymbol{A} &= b^2 - ac,\\
\boldsymbol{B} &= 3abc - a^2d - 2b^3,\\
\boldsymbol{C} &= a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd,\\
\boldsymbol{D} &= ae + 3c^2 - 4bd,\\
\boldsymbol{E} &= ad^2 + b^2e - ace - 2bcd + c^3,\\
\boldsymbol{F} &= 27a^2d^4 + 27b^4e^2 + 18a^2c^2e^2 - 36b^2c^2d^2 - 54a^2cd^2e - 54ab^2ce^2\\
&\quad - 108abcd^3 - 108b^3cde + 6ab^2d^2e + 54ac^3d^2 + 54b^2c^3e + 180abc^2de\\
&\quad - 81ac^4e - a^3e^3 + 64b^3d^3 + 12a^2bde^2,
\end{align*}
\Pg{27:82} then the roots of the general quadratic equation are given by
\begin{gather*}
ax^2 + 2bx + c = 0: \\
x = \frac{1}{a}\,[-b \pm \varphi(\boldsymbol{A})].
\end{gather*}

III. For the general cubic equation
\[ ax^3 + 3bx^2 + 3cx + d = 0 \]
we find
\[ x = \left\{\begin{array}{l} \dfrac{1}{a}\,[-b + \psi(\alpha) + \psi(\beta)], \\[2ex] \dfrac{1}{a}\,[-b + \varrho\psi(\alpha) + \varrho^2\psi(\beta)], \\[2ex] \dfrac{1}{a}\,[-b + \varrho^2\psi(\alpha) + \varrho\psi(\beta)], \end{array}\right. \]
where
\[ \alpha = \tfrac{1}{2}(\boldsymbol{B} + a\varphi(\boldsymbol{C})), \qquad \beta = \tfrac{1}{2}(\boldsymbol{B} - a\varphi(\boldsymbol{C})) \]
and where the matching values of the two functions $\psi(\alpha)$ and $\psi(\beta)$ are fully determined by the equation
\[ \psi(\alpha)\psi(\beta) = \boldsymbol{A} = b^2 - ac. \]

IV. The general biquadratic equation
\[ ax^4 + 4bx^3 + 6cx^2 + 4dx + e = 0 \]
gives
\[ x = \left\{\begin{array}{l} \dfrac{1}{a}\,[-b + \varphi(\gamma) + \varphi(\delta) + \varphi(\varepsilon)], \\[2ex] \dfrac{1}{a}\,[-b + \varphi(\gamma) - \varphi(\delta) - \varphi(\varepsilon)], \\[2ex] \dfrac{1}{a}\,[-b - \varphi(\gamma) + \varphi(\delta) - \varphi(\varepsilon)], \\[2ex] \dfrac{1}{a}\,[-b - \varphi(\gamma) - \varphi(\delta) + \varphi(\varepsilon)], \end{array}\right. \]
where
\[ \left.\begin{array}{rcl} \gamma &=& \boldsymbol{A} + \frac{1}{2}a\,[\psi(\zeta) + \psi(\eta)], \\ \delta &=& \boldsymbol{A} + \frac{1}{2}a\,[\varrho\psi(\zeta) + \varrho^2\psi(\eta)], \\ \varepsilon &=& \boldsymbol{A} + \frac{1}{2}a\,[\varrho^2\psi(\zeta) + \varrho\psi(\eta)], \end{array}\right\} \begin{array}{rcl} \zeta &=& \dfrac{9\boldsymbol{E} + \varphi(3\boldsymbol{F})}{9}, \\[2ex] \eta &=& \dfrac{9\boldsymbol{E} - \varphi(3\boldsymbol{F})}{9}. \end{array} \]
To determine the matching values we use the two equations
\[ \psi(\zeta)\,\psi(\eta) = \tfrac{1}{3}\boldsymbol{D}, \quad \mathrm{and} \quad \varphi(\gamma)\,\varphi(\delta)\,\varphi(\varepsilon) = \tfrac{1}{2}\boldsymbol{B}. \]

The roots of the general equation of the fifth degree take a very similar form if, besides the functions $\varphi(\lambda)$ and $\psi(\lambda)$, we introduce yet a third new function $\chi(\lambda)$, given by the equation\NoteText{$\chi(\lambda) = \lambda - \lambda^5 + 10\,\frac{\lambda^9}{2!} - 15\pdot 14\,\frac{\lambda^{13}}{3!} + 20\pdot 19\pdot 18\,\frac{\lambda^{17}}{4!} - \mathrm{in\ inf.}$ \\ \hfill $= \sqrt[5]{(\lambda - \sqrt[5]{(\lambda - \mathrm{in\ inf.})})}.$} \Pg{27:83}
\[ \chi^5 + \chi = \lambda.\NoteMark \]

I will return on another occasion to the very remarkable properties and transformations of the homogeneous expressions that enter into the solution formulas for algebraic equations; we will then also see their usefulness in number theory.

\Closing{Berlin, January 1, 1844.}

\Paper{E04}{7}{Problems}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~86--88 (\emph{Mathematische Werke}, no.~17)}{Crelle 27 (1844)}{Problems}%
\leavevmode \Pg{27:86} 1. If $n$ and $k$ are two arbitrary given integers and $k < n$, the sum of the series
\[ \frac{x^k}{k!} + \frac{x^{k+n}}{(k+n)!} + \frac{x^{k+2n}}{(k+2n)!} + \mathrm{etc.\ in\ inf.} = \varphi(n, k, x) \]
can always be expressed in terms of exponential functions. In fact, if we denote a primitive root of the equation
\[ z^n = 1 \]
by $\varrho$, we find
\[ \varphi = \frac{1}{n}\,[e^x + \varrho^{-k}\,e^{\varrho x} + \varrho^{-2k}\,e^{\varrho^2 x} + \EISdots{4} + \varrho^{-(n-1)k}\,e^{\varrho^{n-1} x}]. \]
The problem now is to find all real and imaginary values of $x$, that is, all values of the form $\alpha + \beta\sqrt{-1}$, for which the function $\varphi$ vanishes. The problem has already been solved for the case $n = 2$.

2. With the help of \emph{Gauss}'s formulas we can likewise express the sum of the series
\[ \EISsum_{s=1}^{s=\infty} \EISleg{s}{\boldsymbol{D}} \frac{x^s}{s!} = \psi \]
in terms of circular functions. Here $\boldsymbol{D}$ is understood to be a given integer and $\EISleg{s}{\boldsymbol{D}}$ the familiar \emph{Legendre} symbol, or zero if $s$ has a common divisor with $\boldsymbol{D}$. Find all values of $x$ for which $\psi = 0$.

3. What conditions must be met for the two complementary elliptic quadrants
\[ \boldsymbol{K} = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k^2 \sin^2\varphi)}}, \qquad \boldsymbol{K}' = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k'^2 \sin^2\varphi)}}, \]
for which $k^2 + k'^2 = 1$, to have a rational ratio? This happens, for example, with the lemniscate, for which $k = k' = \sqrt{(\frac{1}{2})}$, and so $\boldsymbol{K} = \boldsymbol{K}'$.

4. If $\boldsymbol{D}$ is a positive integer of the form $8n + 5$, what criterion can we give to decide in advance whether the \Pg{27:87} equation $p^2 - \boldsymbol{D} q^2 = 4$ has a solution in \emph{odd} integers $p$ and $q$, or not? Or, what amounts to the same thing, is the number of \emph{properly\Sic{11}} primitive classes of quadratic forms for the determinant $\boldsymbol{D}$ equal to the number of \emph{improperly\Sic{12}} primitive classes for the same determinant, or three times as large?

5. We know the sum of the series
\[ \EISsum^{k} \boldsymbol{A}_k x^k = \varphi(x), \]
where the summation sign extends over a certain finite or infinite number of values of the integer $k$. How can we find the sum of the following series
\[ \psi = \EISsum \varrho^{\mathrm{Ind.}\,k} \boldsymbol{A}_k x^k \;\; (k \text{ relatively prime to } p), \]
in which $\mathrm{Ind.}\,k$ denotes the number $\mu$ that, for a given prime $p$ and a given primitive root $g$ for that prime, satisfies the congruence $g^{\mu} \equiv k \;(\mathrm{mod.}\,p)$, and in which $\varrho$ stands for any root of the equation $z^{p-1}\Sic{13} = 1$?

6. Prove that there are infinitely many primes of the form $2^{2^n} + 1$.

7. How can we interpolate, for a given integer $p$, the series whose general term is $\EISleg{n}{p}$?

8. Give a criterion for telling whether the number of classes of properly primitive quadratic forms for the regular\Sic{14} determinant $\boldsymbol{D}$ is divisible by 3 or not; and if it is, specify those classes that can be generated by triplication of other classes.

9. Let $\boldsymbol{D}$ be a regular determinant for which every genus contains an ambiguous form (forma ambigua); let $n$ be the number of properly primitive classes for this determinant, and let $\mu$ be an arbitrary odd number. Then there are two possibilities: either $\mu$ is a divisor of $n$ or it is not. In the second case, every class can be produced by composing another class with itself $\mu$ times, and can arise in this way from only a single class. If, on the other hand, $\mu$ is a divisor of $n$, there are only $\frac{n}{\mu}$ classes that can be produced by repeated composition of other classes. These $\frac{n}{\mu}$ classes, each of which can be produced from $\mu$ different classes by $\mu$-fold composition, and which \Pg{27:88} always include the fundamental class, are thus set apart from all the others by this property, and a closer look at their particular properties and relations might turn up some results of interest. In particular, the classes that generate the fundamental class when composed with themselves $\mu$ times, and that have some analogy with the $\mu$th roots of unity, seem to deserve attention too.

10. If $a$ and $b$ stand for two given \emph{rational} expressions, give the conditions under which two other \emph{rational} expressions $\alpha$ and $\beta$ can be found such that
\[\sqrt[3]{(a + \sqrt{(b)})} = \alpha + \beta\sqrt{(b)}.\]
In general, let us call an expression of the form $p + q\sqrt{-1}$ \emph{rational} if $p$ and $q$ are both real and rational.

11. \emph{Gauss} showed in his cyclotomy that for every prime $n$ the polynomial
\[4(x^{n-1} + x^{n-2} + \EISdots{4} + x + 1) = 4\boldsymbol{X}\]
can be brought into the form
\[\boldsymbol{Y}^{2} + (-1)^{\frac{1}{2}(n-3)}\pdot n\boldsymbol{Z}^{2}\Sic{15},\]
where $\boldsymbol{Y}$ and $\boldsymbol{Z}$ are polynomials in $x$. The question is whether this decomposition can be made in \emph{only one} way or in several ways, and in how many. For $n = 3$, for example, cyclotomy gives $4(x^2 + x + 1) = (2x + 1)^2 + 3$; but we also have $4(x^2 + x + 1) = (x - 1)^2 + 3(x + 1)^2$. The answer to this question is important for the proof of \emph{Fermat}'s theorem, of which \emph{Euler} and \emph{Lejeune Dirichlet} treated special cases.

\Closing{Berlin, in December 1843.}

\par\Needspace{20\baselineskip}%
\Paper{E05}{8}{Investigations on cubic forms in two variables}{By Mr.~Gotth. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~89--104 (\emph{Mathematische Werke}, no.~4)}{Crelle 27 (1844)}{Investigations on cubic forms in two variables}%
\par\Needspace{5\baselineskip}%
\Pg{27:89}%
\Keep\Sec{First Part.}{First Part.}

\EISrule

\Sec{§~1.}{§ 1}

Every expression of the form
\[ \tag*{1.} ax^3 + 3bx^2y + 3cxy^2 + dy^3 = (a, b, c, d) = f \]
in which $a, b, c, d$ are given integers and $x, y$ are indeterminate integers is called a \emph{cubic form}.

If we denote the combinations of coefficients
\[ \tag*{2.} b^2 - ac,\quad bc - ad,\quad c^2 - bd \]
by
\[ \boldsymbol{A},\qquad\quad \boldsymbol{B},\qquad\quad \boldsymbol{C}, \]
in that order, the quadratic form
\[ \tag*{3.} \boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2 = \boldsymbol{F} \]
is called the \emph{determining form} of the cubic form $f$. Finally, I call the determinant of the quadratic form $2\boldsymbol{F}$, namely\NoteText{According to \emph{Gauss}, $\boldsymbol{D}$ is the determinant of the form $2\boldsymbol{F} = 2\boldsymbol{A}x^2 + 2\boldsymbol{B}xy + 2\boldsymbol{C}y^2$.}
\[ \tag*{4.} \boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C} = \boldsymbol{D},\NoteMark \]
the \emph{determinant} of the cubic form $f$. This determinant can be expressed in terms of the coefficients of the cubic form as follows:
\begin{align*}
\tag*{5.} \boldsymbol{D} &= (bc - ad)^2 - 4(b^2 - ac)(c^2 - bd) \\
&= a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd.
\end{align*}
The determinant $\boldsymbol{D}$ is exactly the combination whose sign determines whether the equation
\[ ax^3 + 3bx^2 + 3cx + d = 0 \]
has only one real root or three.

Let $\omega$ be the greatest common divisor of $a, b, c, d$, let $\omega_1$ be that of $a$, $3b$, $3c$, and $d$, and let $\varOmega$ be that of $\boldsymbol{A}, \boldsymbol{B}, \boldsymbol{C}$. Then, as we can see from equations (2.), $\omega^2$ is always a divisor of $\varOmega$, while $\varOmega^2$ and \Pg{27:90} $\omega^4$ are in turn divisors of $\boldsymbol{D}$. So whenever $\boldsymbol{D}$ has no fourth-power divisor, $a, b, c, d$ cannot have a common divisor either.

\Sec{§~2.}{§ 2}

If we apply to the cubic form
\[ f = ax^3 + 3bx^2y + 3cxy^2 + dy^3 \]
the substitution
\[ x = \alpha x'\Sic{16} + \beta y', \qquad y = \gamma x' + \delta y' \quad \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \tag*{6.} \]
and arrange the result in the new variables $x'$ and $y'$, we get the new cubic form
\[ f' = a'x'^3 + 3b'x'^2y' + 3c'x'y'^2 + d'y'^3, \]
whose coefficients $a', b', c', d'$ can be expressed in terms of the old coefficients $a, b, c, d$ as follows:
\[ \setlength{\arraycolsep}{2.2pt}\left\{\begin{array}{@{}rcccccccl@{}}a' & = & a\alpha^3 & + & 3b\alpha^2\gamma & + & 3c\alpha\gamma^2 & + & d\gamma^3, \\ b' & = & a\alpha^2\beta & + & b(\alpha^2\delta + 2\alpha\beta\gamma) & + & c(2\alpha\gamma\delta + \beta\gamma^2) & + & d\gamma^2\delta, \\ c' & = & a\alpha\beta^2 & + & b(\beta^2\gamma + 2\alpha\beta\delta) & + & c(2\beta\gamma\delta + \alpha\delta^2) & + & d\gamma\delta^2, \\ d' & = & a\beta^3 & + & 3b\beta^2\delta & + & 3c\beta\delta^2 & + & d\delta^3. \end{array}\right. \tag*{7.} \]
The form $f'$ is said to be contained in the form $f$, because every number representable by $f'$ is also representable by $f$, but not conversely.

The transformation $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ is called proper or improper depending on whether $\alpha\delta - \beta\gamma$, which we may denote by $\varepsilon$, is positive or negative.

Solving equations (6.),
\[ \alpha x' + \beta y' = x \quad \mathrm{and} \quad \gamma x' + \delta y' = y, \]
for $x'$ and $y'\Sic{17}$ gives
\[ x' = \frac{\delta x - \beta y}{\varepsilon}, \qquad y' = \frac{-\gamma x + \alpha\Sic{18} y}{\varepsilon}. \]
If, then,
\[ \alpha\delta - \beta\gamma = \varepsilon = \pm 1, \tag*{8\Sic{19}.} \]
we also have a transformation from $f'$ to $f$, namely
\[ \begin{pmatrix} \delta, & -\beta \\ -\gamma\Sic{20}, & \alpha \end{pmatrix}. \]
In this case the two forms $f$ and $f'$ contain each other and are called equivalent cubic forms; their equivalence is called proper or improper depending on whether
\[ \alpha\delta - \beta\gamma = +1, \quad \mathrm{or} \quad \alpha\delta - \beta\gamma = -1 \quad \mathrm{holds}. \]

\leavevmode \Pg{27:91} It is now easy to prove the following theorems:

``If the form $f$ contains the form $f'$, and $f'$ contains $f''$, then $f$ contains $f''$ as well.''

``If $f$ and $f'$, and likewise $f'$ and $f''$, are equivalent forms, then $f$ and $f''$ are equivalent too'' and so on.

These theorems and their proofs are entirely analogous to their counterparts for quadratic forms. I will not dwell on them, then, since what I am especially concerned with is bringing out what is peculiar to and characteristic of cubic forms.

``If $f$ and $f'$ are equivalent, which I denote by
\[ f \backsim f', \]
then the two forms have the same $\omega$ and the same $\omega_1$.'' A mere glance at equations (7.) and the corresponding equations for going from $f'$ to $f$ shows this.

A cubic form, together with all the cubic forms equivalent to it, makes up a \emph{class} of cubic forms.

For each class of equivalent cubic forms, $\omega$ and $\omega_1$ each have a fixed value.

\Sec{§~3.}{§ 3}

\emph{Theorem}. ``If a cubic form $f$ contains a second form $f'$ and goes over into $f'$ by the transformation $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$, then the determining form $\boldsymbol{F}$ of the cubic form $f$ also contains the determining form $\boldsymbol{F}'$ of the form $f'$, and more precisely, $\boldsymbol{F}$ goes over into $\boldsymbol{F}'$ by the transformation
\[ \begin{pmatrix} \alpha\varepsilon, & \beta\varepsilon \\ \gamma\varepsilon, & \delta\varepsilon \end{pmatrix}. \]
And if the two cubic forms are equivalent, so are the determining forms; indeed, the latter go over into each other by the same transformation as the former.''

\emph{Proof}. If we use equations (7.) to express the coefficients of the determining form $\boldsymbol{F}'$, namely
\[ b'^2 - a'c', \quad b'c' - a'd', \quad c'^2 - b'd', \]
in terms of the coefficients of the cubic form $f$, namely $a$, $b$, $c$, $d$, we find, after the necessary simplifications,
\begin{align*}
b'^2 - a'c' &= \varepsilon^2[(b^2 - ac)\alpha^2 + (bc - ad)\alpha\gamma + (c^2 - bd)\gamma^2], \\
b'c' - a'd' &= \varepsilon^2[2(b^2 - ac)\alpha\beta + (bc - ad)(\alpha\delta + \beta\gamma) + 2(c^2 - bd)\gamma\delta], \\
c'^2 - b'd' &= \varepsilon^2[(b^2 - ac)\beta^2 + (bc - ad)\beta\delta + (c^2 - bd)\delta^2].
\end{align*}
\Pg{27:92} If $\boldsymbol{A}'$, $\boldsymbol{B}'$, and $\boldsymbol{C}'$ stand for the coefficients of $\boldsymbol{F}'\Sic{22}$, these equations can be written as follows:
\[
\left\{\begin{array}{l}
\boldsymbol{A}' = \phantom{2}\boldsymbol{A}(\alpha\varepsilon)^2 + \boldsymbol{B}\,\alpha\varepsilon\pdot\gamma\varepsilon + \boldsymbol{C}(\gamma\varepsilon)^2, \\
\boldsymbol{B}' = 2\boldsymbol{A}\,\alpha\varepsilon\pdot\beta\varepsilon + \boldsymbol{B}(\alpha\varepsilon\pdot\delta\varepsilon + \beta\varepsilon\pdot\gamma\varepsilon) + 2\boldsymbol{C}\,\gamma\varepsilon\pdot\delta\varepsilon, \\
\boldsymbol{C}' = \phantom{2}\boldsymbol{A}(\beta\varepsilon)^2 + \boldsymbol{B}\,\beta\varepsilon\pdot\delta\varepsilon + \boldsymbol{C}(\delta\varepsilon)^2.
\end{array}\right. \tag*{9.}
\]
But, remarkably, we find the very same equations if we apply to the form
\[
\boldsymbol{F} = \boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2\Sic{23}
\]
the substitution
\[
x = \alpha\varepsilon\pdot x' + \beta\varepsilon\pdot y', \qquad y = \gamma\varepsilon\pdot x' + \delta\varepsilon\pdot y', \qquad \mathrm{i.\ e.}\ \begin{pmatrix} \alpha\varepsilon, & \beta\varepsilon \\ \gamma\varepsilon, & \delta\varepsilon \end{pmatrix} \tag*{10.}
\]
and denote the coefficients of the new quadratic form by $\boldsymbol{A}'$, $\boldsymbol{B}'$, and $\boldsymbol{C}'$. So the form $\boldsymbol{F}$ does indeed go over into the form $\boldsymbol{F}'$ by the substitution
\[
\begin{pmatrix} \alpha\varepsilon, & \beta\varepsilon \\ \gamma\varepsilon, & \delta\varepsilon \end{pmatrix}.
\]
Now if, in particular, $\varepsilon = 1$, so that $f$ and $f'$ are properly equivalent, then $\boldsymbol{F}$ and $\boldsymbol{F}'$ are also equivalent and go over into each other by the substitution
\[
\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}.
\]
If, on the other hand, $\varepsilon = -1$, we have the transformation $\begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix}$ in passing from $\boldsymbol{F}$ to $\boldsymbol{F}'$; and this can be replaced by the other transformation $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$. Thus $\boldsymbol{F}$ and $\boldsymbol{F}'$ are improperly equivalent, just as $f$ and $f'$ are.

If we denote the determinants of $f$ and $f'$, namely the combinations
\begin{gather*}
a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd \quad \mathrm{and} \\
a'^2d'^2 - 3b'^2c'^2 + 4a'c'^3 + 4d'b'^3 - 6a'b'c'd',
\end{gather*}
by $\boldsymbol{D}$ and $\boldsymbol{D}'$, then, as the proof above also shows, we have the very simple relation
\[
\boldsymbol{D}' = (\alpha\delta - \beta\gamma)^6\pdot\boldsymbol{D}, \tag*{11.}
\]
so that in the case of equivalence
\[
\boldsymbol{D}' = \boldsymbol{D}.
\]

``\emph{Thus equivalent cubic forms have equivalent determining forms and the same determinant.}''

The theorem we have just proved can be taken as a fundamental theorem for the theory of cubic forms, since it gives us a very simple way to sort and classify all cubic forms. In \Pg{27:93} fact, since all forms in the same class have the same determinant, all possible cubic forms that belong to a given determinant $\boldsymbol{D}$ fall into a definite number $\boldsymbol{K}$ of classes, which could even be zero if there happened to be no cubic forms at all with determinant $\boldsymbol{D}$. If we now look in turn at all the quadratic forms belonging to the determinant $\boldsymbol{D} = \boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C}$,
\[ \boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2, \]
these too make up a number $h$ of classes,
\[ \varGamma_1,\quad \varGamma_2,\quad \varGamma_3,\quad \EISdots{4}\; \varGamma_h. \]
As \emph{Dirichlet}'s brilliant investigations show, for a negative determinant this number depends on how many quadratic residues for the modulus $\boldsymbol{D}$ lie below a certain bound, and for a positive determinant it depends on the exponent in the solution of \emph{Pell}'s equation that comes from cyclotomy. Now since the determining forms of all equivalent cubic forms belong to the same class, whereas cubic forms with equivalent determining forms need not all be equivalent, each of the above classes of quadratic forms $\varGamma_n$ will have a corresponding number $k_n$, which may itself be zero, of associated classes of cubic forms whose determining forms all belong to the class $\varGamma_n$, and we then have
\[ k_1 + k_2 + \EISdots{4} + k_h\Sic{24} = \boldsymbol{K}. \]
In this way we get a remarkable twofold classification of all classes of cubic forms: first we group together all the classes whose determining forms are equivalent, and then for each determinant we gather all the classes that belong to it into a higher order.

\Sec{§~4.}{§ 4}

The theory of quadratic forms shows that when two forms are equivalent there are usually several, sometimes infinitely many, transformations that take one into the other. This can never happen with cubic forms: if two cubic forms are equivalent, there is only \emph{a single transformation} that takes one to the other.

Let
\begin{align*}
f &= ax^3 + 3bx^2y + 3cxy^2 + dy^3 = (a,\ b,\ c,\ d) \quad \mathrm{and} \\
f' &= a'x'^3 + 3b'x'^2y' + 3c'x'y'^2 + d'\Sic{25}y'^3 = (a', b', c', d')
\end{align*}
\Pg{27:94} be two equivalent cubic forms, and let
\[ x = \alpha x' + \beta y', \quad y = \gamma x' + \delta y' \]
be a transformation from $f$ to $f'$. Now to prove the theorem with full rigor, that is, to show that there is no second transformation different from $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ that takes $f$ into $f'$, we must distinguish several cases.

First let the determinant $\boldsymbol{D}$ of the two cubic forms be a positive number. Since in this case the cubic equation
\[ \boldsymbol{L} = ax^3 + 3bx^2 + 3cx + d = 0, \]
like the other equation
\[ \boldsymbol{L}' = a'x^3 + 3b'x^2 + 3c'x + d' = 0, \]
has one real and two imaginary roots, let us write the real root as $\begin{matrix} p \\ p' \end{matrix}$ and the two imaginary roots as $\begin{matrix} q + ri, & q - ri \\ q' + r'i\Sic{26}, & q' - r'i \end{matrix}$.

Once we have found these roots, we can decompose the forms $f$ and $f'$\Sic{27} into linear factors and write
\[ \left.\begin{array}{l} f = a[x - py][x - (q + ri)y][x - (q - ri)y] \\ f' = a'[x' - p'y'][x' - (q' + r'i)y'][x' - (q' - r'i)y'] \end{array}\right\} i = \sqrt{-1}. \]
If we now actually apply the substitution $\begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}$ to $f$, we get
\begin{gather*}
a[(\alpha - \gamma p)x' + (\beta - \delta p)y'][(\alpha - \gamma q - \gamma ri)x' + (\beta - \delta q - \delta ri)y'] \\
\times[(\alpha - \gamma q + \gamma ri)x' + (\beta - \delta q + \delta\Sic{28} ri)y'].
\end{gather*}
This expression, then, must be $= f'$. Conversely, setting the expression we found
\[ = f' = a'[x' - p'y'][x' - (q' + r'i)y'][x' - (q' - r'i)y'] \]
gives us an equation which, together with the equation
\[ \alpha\delta - \beta\gamma = 1, \]
must, when solved for the unknowns $\alpha$, $\beta$, $\gamma$, and $\delta$, give all transformations from $f$ to $f'$, should there be more than one.

It can now be shown that these equations determine at most two systems of values for $\alpha$, $\beta$, $\gamma$, and $\delta$.

Indeed, since we can only match the real factor with the real one and the imaginary factors with one another, the only equations we can write are
\begin{align*}
a' &= a(\alpha - \gamma p)(\alpha - \gamma q - \gamma ri)(\alpha - \gamma q + \gamma ri), \tag*{1.} \\
\frac{\beta - \delta p}{\alpha - \gamma p} &= -\frac{a'}{a}p', \tag*{2.}
\end{align*}
\Pg{27:95}
\begin{align*}
\tag*{3.} \frac{\beta - \delta q - \delta r i}{\alpha - \gamma q - \gamma r i} = - \frac{a'}{a}(q' \pm r' i), \quad \mathrm{i.\,e.\ either} &= - \frac{a'}{a}(q' + r' i) \\
\mathrm{or} &= - \frac{a'}{a}(q' - r' i), \\
\tag*{4.} \mathrm{and}\quad \alpha\delta - \beta\gamma = 1.
\end{align*}

Equation (3.), with either sign for $r'$, represents two equations each time, since we must compare the real part with the real part and the imaginary with the imaginary. Thus equations (2.) and (3.) give us three linear equations for finding the values of
\[ \frac{\alpha}{\beta}, \quad \frac{\gamma}{\beta}, \quad \frac{\delta}{\beta}, \]
and so a single system of these values each time, for $+r'$ as well as for $-r'$. Let one of these two systems be
\[ \lambda, \quad \nu, \quad \varrho. \]
Then the equation $\alpha\delta - \beta\gamma = 1$ gives us
\[ \frac{\alpha}{\beta} \cdot \frac{\delta}{\beta} - \frac{\gamma}{\beta} = \frac{1}{\beta^2}, \quad \mathrm{hence} \quad \beta^2 = \frac{1}{\lambda\varrho - \nu}. \]
Of the two values $\beta$ and $-\beta$ that satisfy this equation, we may take only one. For each of these two values determines the values of $\alpha$, $\gamma$, and $\delta$ completely: from the value $\beta$ we get $\alpha = \lambda\beta$, $\gamma = \nu\beta$, $\delta = \varrho\beta$, and from the negative value $-\beta$ we get $\alpha = -\lambda\beta$, $\gamma = -\nu\beta$, $\delta = -\varrho\beta$. So if both values of the square root were admissible, it would have to be possible for the two substitutions of the form
\[ \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} \quad \begin{pmatrix} -\alpha, & -\beta \\ -\gamma, & -\delta \end{pmatrix} \]
both to take a cubic form into the same equivalent form. A mere glance at equations (7.) (§~2\Sic{29}) shows that this is impossible. It follows that at most \emph{one} system $\alpha$, $\beta$, $\gamma$, $\delta$ corresponds to each of the two opposite values of $r'\Sic{30}$, and so at most two such systems can exist in all.

What I have just proved is that a cubic form with positive determinant never admits more than two transformations into an equivalent form. Now to show that there are never two, but always only one, I will prove that if we assume two transformations between two equivalent forms, we can find two forms that go over into each other by \emph{three} different transformations, \Pg{27:96} contrary to what we have proved. Suppose, then, that the forms $f$ and $f'$ go over into each other by the two different transformations
\[ \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix} = t_1, \qquad \begin{pmatrix} \alpha', & \beta' \\ \gamma', & \delta' \end{pmatrix} = t_2. \]
Form the inverse transformation of $t_1$, namely
\[ t_3 = \begin{pmatrix} \delta, & -\beta \\ -\gamma, & \alpha \end{pmatrix}, \]
which takes $f'$ into $f$, and compose it with $t_2$. This gives the new transformation
\[ \tau_1 = \begin{pmatrix} \alpha'\delta - \beta'\gamma, & -\alpha'\beta + \beta'\alpha \\ \gamma'\delta - \delta'\gamma\Sic{31}, & -\gamma'\beta + \delta'\alpha \end{pmatrix}, \]
by which $f$ goes over into $f$, that is, $f$ goes over into itself. On the other hand, form the inverse transformation of $t_2$ and compose it with $t_1$. This again gives a transformation
\[ \tau_2 = \begin{pmatrix} \alpha\delta' - \beta\gamma', & -\alpha\beta' + \beta\alpha' \\ \gamma\delta' - \delta\gamma', & -\gamma\beta' + \delta\alpha' \end{pmatrix} \]
by which $f$ goes over into itself. Since besides these two transformations $\tau_1$ and $\tau_2$ we have the obvious one,
\[ \tau_3 = \begin{pmatrix} 1, & 0 \\ 0, & 1 \end{pmatrix}, \]
we would have \emph{three different}\footnote{That all three must be different is very easy to prove indirectly.} transformations by which $f$ could go over into itself, contrary to what we have proved.

Second, let $\boldsymbol{D}$ be negative. If we denote the determining quadratic forms of the two cubic forms $f$ and $f'$ by $\boldsymbol{F}$ and $\boldsymbol{F}'$, then every transformation that takes $f$ into $f'$ must also take $\boldsymbol{F}$ into $\boldsymbol{F}'$. If we now ask in how many ways the two quadratic forms $\boldsymbol{F}$ and $\boldsymbol{F}'$, or, what amounts to the same thing, the two quadratic forms
\[ (2\boldsymbol{A}, \boldsymbol{B}, 2\boldsymbol{C}) \quad \mathrm{and} \quad (2\boldsymbol{A}', \boldsymbol{B}', 2\boldsymbol{C}') \]
(in \emph{Gauss}'s notation), can go over into each other, we find that apart from a few special cases in which there are 4 or 6 transformations, and which for brevity we will leave aside for now, the two quadratic forms go over into each other by only two transformations, and these are opposite \emph{(Gauss, Disq., Art. 179.)}:
\[ \tau = \begin{pmatrix} \alpha, & \beta \\ \gamma, & \delta \end{pmatrix}, \qquad \tau' = \begin{pmatrix} -\alpha\Sic{32}, & -\beta \\ -\gamma, & -\delta \end{pmatrix}. \]
\Pg{27:97} Now if we notice that two equivalent cubic forms can never go over into each other by two opposite transformations at once, since the form $f$, transformed by $\tau'$, goes over into $-f'$ whenever the transformation $\tau$ turns it into $f'$, our theorem is proved in this case too.

\Sec{§~5.}{§ 5}

\emph{Theorem}. ``Four times the cube of the first coefficient of the determining quadratic form of a cubic form belonging to the determinant $\boldsymbol{D}$ can always be represented by the fundamental quadratic form
\[ \boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2.\text{”} \]

Let the cubic form be $f = ax^3 + 3bx^2y + 3cxy^2 + dy^3$. Then the first coefficient of its determining quadratic form is $b^2 - ac = \boldsymbol{A}$, and its determinant is
\[ \boldsymbol{D} = a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd. \]
Thus we have the identity
\[ \tag*{1.} (3abc - 2b^3 - a^2d)^2 - \boldsymbol{D}a^2 = 4\boldsymbol{A}^3, \]
which we can check by expanding it. This formula, then, contains the proof of the theorem.

Now let $\boldsymbol{A}'$ be any number representable by the form
\[ \boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2 = \boldsymbol{F}. \]
We can then transform $\boldsymbol{F}$ into a second quadratic form whose first coefficient is $= \boldsymbol{A}'$. Let that form, then, be
\[ \boldsymbol{A}'x'^2 + \boldsymbol{B}'x'y' + \boldsymbol{C}'y'^2 = \boldsymbol{F}'. \]
If we apply the very same transformation that gave us $\boldsymbol{F}'$ from $\boldsymbol{F}$ to the cubic form $f$, we get a second cubic form $f'$, and by what we proved in §~3 the form $\boldsymbol{F}'$ will be the determining form of the cubic form $f'$. Now since $\boldsymbol{A}'$ is the first coefficient of $\boldsymbol{F}'$, and $\boldsymbol{D}$ is the determinant of $f'$, it follows from the theorem above that $4\boldsymbol{A}'^3$ can be represented by the fundamental quadratic form $\boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2$. So we have the following general theorem.

\emph{Theorem}. ``If a number $\boldsymbol{N}$ can be represented by the determining form of a cubic form with determinant $\boldsymbol{D}$, then four times its cube, $4\boldsymbol{N}^3$, can be represented by the fundamental quadratic form
\[ \boldsymbol{U}^2 - \boldsymbol{D}\boldsymbol{V}^2.\text{”} \]

\leavevmode \Pg{27:98} In a very similar way we can also prove the following theorem:

\emph{Theorem}. ``If a number can be represented by the determining form $\boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2 = \boldsymbol{F}$ of a cubic form $f = (a, b, c, d)$ with determinant $\boldsymbol{D}$, then its \emph{square} can be represented by the opposite form $\boldsymbol{A}x^2 - \boldsymbol{B}xy + \boldsymbol{C}y^2$.''

For if $\boldsymbol{A}'$ denotes any number representable by the form $\boldsymbol{F}$, we can transform the form $\boldsymbol{F}$ into an equivalent form $\boldsymbol{F}'$ whose first coefficient is equal to $\boldsymbol{A}'$; let $\boldsymbol{F}' = \boldsymbol{A}'x'^2 + \boldsymbol{B}'x'y' + \boldsymbol{C}'y'^2$. But by §~3 the very same transformation gives us from $f$ the new cubic form
\[ f' = a'x'^3 + 3b'x'^2y' + 3c'x'y'^2 + d'y'^3, \]
whose determining form is the form $\boldsymbol{F}'$. Now by §~1 we have the following equations:
\[ \boldsymbol{A}' = b'^2 - a'c', \quad \boldsymbol{B}' = b'c' - a'd', \quad \boldsymbol{C}' = c'^2 - b'd', \]
and from these we get the following three immediately by pure algebra:
\begin{align*}
\boldsymbol{A}'^2 &= \boldsymbol{A}'b'^2 - \boldsymbol{B}'a'b' + \boldsymbol{C}'a'^2, \tag*{2.}\\
\boldsymbol{A}'\boldsymbol{C}' &= \boldsymbol{A}'c'^2 - \boldsymbol{B}'b'c' + \boldsymbol{C}'b'^2\Sic{33}, \tag*{3.}\\
\boldsymbol{C}'^2 &= \boldsymbol{A}'d'^2 - \boldsymbol{B}'d'c' + \boldsymbol{C}'c'^2. \tag*{4.}
\end{align*}
Equation (2.) shows that $\boldsymbol{A}'^2$ can be represented by the form
\[ \boldsymbol{A}'x^2 - \boldsymbol{B}'xy + \boldsymbol{C}'y^2. \]
Now since this form is equivalent to the form
\[ \boldsymbol{A}x^2 - \boldsymbol{B}xy + \boldsymbol{C}y^2, \]
$\boldsymbol{A}'^2$ must also be representable by this latter form, as we wanted to prove.

\Sec{§~6.}{§ 6}

With the help of the preceding theorems we will be able to show a remarkable connection between the theory of \emph{cubic forms} and the theory of the \emph{composition} or \emph{multiplication} of quadratic forms. But to carry out this investigation in full generality, that is, for any determinant whatever, we would have to look more closely at the nature of the latter theory, which, as far as I know, no one has developed further since the celebrated author of the ``Disquisitiones'' discovered it. So let us treat the subject for now in a special case.

\leavevmode \Pg{27:99} We take the case in which the determinant has the form $\boldsymbol{D} = -4p$ and $p$ is a positive prime of the form $4n + 3$ which, when regarded as the determinant of a quadratic form, is one of those that \emph{Gauss} calls regular.

I now set myself the problem of finding all quadratic forms that can be determining forms of cubic forms with determinant $-4p$; and since every quadratic form with this property shares it with all forms equivalent to it (§~3), it will suffice to look for all inequivalent quadratic forms of this kind. Let
\[ a x^3 + 3 b x^2 y + 3 c x y^2 + d y^3 = f \tag*{1.} \]
be a cubic form whose determining quadratic form is
\[ \boldsymbol{A} x^2 + \boldsymbol{B} x y + \boldsymbol{C} y^2 = \boldsymbol{F} \tag*{2.} \]
and whose determinant is $= \boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C} = -4p$. First, $\boldsymbol{B}$ must then be even, for otherwise the equation $\boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C} = -4p$ cannot hold. So we have $\boldsymbol{B} = 2\mathrm{B}$, and hence
\[ \mathrm{B}^2 - \boldsymbol{A}\boldsymbol{C} = -p. \tag*{3.} \]
Now $-p$ is the determinant of the quadratic forms
\[ (\boldsymbol{A}, \mathrm{B}, \boldsymbol{C}) = \boldsymbol{F} \tag*{4.} \]
in \emph{Gauss}'s notation.

By the theorem of the preceding section, four times the cube of every number representable by $\boldsymbol{F}$ can be represented by the form $x^2 + 4py^2$. So for every number representable by $\boldsymbol{F}$ the cube alone can be represented by the form $x^2 + py^2$, and therefore, in general, by all forms of the principal class belonging to the determinant $-p$. Or, more generally still, the cubes of all numbers representable by the class containing the form $\boldsymbol{F}$ can be represented by the principal class.

With the assumption we have made on the prime $p$, all classes of quadratic forms belonging to the determinant $-p$ can be built up from one of them by successive composition. Let $h = 2\lambda + 1$ be the number of these classes, which we will denote by $\boldsymbol{K}$ and distinguish from one another by indices. Then they can always be put in the following order:
\[ \boldsymbol{K}_{-\lambda},\quad \boldsymbol{K}_{-(\lambda-1)},\quad \EISdots{4}\quad \boldsymbol{K}_{-1},\quad \boldsymbol{K}_0,\quad \boldsymbol{K}_1,\quad \EISdots{4}\quad \boldsymbol{K}_{\lambda-1},\quad \boldsymbol{K}_{\lambda}. \tag*{5.} \]
We are to think of this sequence as looping back on itself, so that $\boldsymbol{K}_{\lambda}$ is followed again by $\boldsymbol{K}_{-\lambda}$. Each class is composed of the preceding class and the class $\boldsymbol{K}_1$, $\boldsymbol{K}_0$ is the principal class, and opposite \Pg{27:100} classes have opposite indices. Now Mr.~Professor \emph{Lejeune Dirichlet}, the author of the proof concerning the arithmetic progression, has shown by a new application of his splendid principle that each of these classes represents infinitely many primes; so we can think of them all as represented by forms whose first coefficients are primes.

Let $(\boldsymbol{A}, \mathrm{B}, \boldsymbol{C}) \backsim \boldsymbol{F}_\mu$, and let $q$, the first coefficient of $\boldsymbol{F}_\mu$, be an odd prime. Now since $q^3$ is to be representable by the class $\boldsymbol{K}_0$, the index $\mu$ must satisfy the condition
\[ 3\mu \equiv 0 \;(\mathrm{mod.}\,h). \tag*{6.} \]
So in the case at hand, no forms other than those that meet this condition can be determining forms of cubic forms.

Conversely, I will show that cubic classes do in fact correspond to all quadratic classes that satisfy condition (6.), and that only a single one corresponds to each of them.

Let $\boldsymbol{F}_\mu$, then, be a quadratic form whose index satisfies congruence (6.), or, what comes to the same thing, whose triplication produces the principal class, so that we can write
\[ q^3 = \boldsymbol{U}^2 + p\pdot \boldsymbol{V}^2, \tag*{7.} \]
where $\boldsymbol{U}$ and $\boldsymbol{V}$ are relatively prime.

On this assumption, let us consider the cubic form
\[ \boldsymbol{V}x^3 + 3bx^2y + 3\,\frac{b^2 - q}{\boldsymbol{V}}\,xy^2 + \frac{b^3 - 3qb + 2\boldsymbol{U}}{\boldsymbol{V}^2}\,y^3, \tag*{8.} \]
in which $b$ stands for an integer we leave undetermined for now. This cubic form meets the conditions that the first coefficient of its determining quadratic form is $= b^2 - \boldsymbol{V}\pdot \frac{b^2 - q}{\boldsymbol{V}} = q$ and that its determinant is $= 4\,\frac{\boldsymbol{U}^2 - q^3}{\boldsymbol{V}^2} = -4p$. Let us now try to determine $b$ so that the last two coefficients of the form are integers. To do so, we must satisfy both congruences
\begin{gather*}
b^2 - q \equiv 0 \;(\mathrm{mod.}\,\boldsymbol{V}), \tag*{9.} \\
b^3 - 3qb + 2\boldsymbol{U} \equiv 0 \;(\mathrm{mod.}\,\boldsymbol{V}^2). \tag*{10.}
\end{gather*}

If we denote the expression $b^3 - 3qb + 2\boldsymbol{U}$ by $\varphi(b)$, then its derivative is $\frac{d\varphi(b)}{db} = 3(b^2 - q)$, a fact of importance for solving the two \Pg{27:101} congruences. I also note that by equation (7.), $q^3$, and hence $q$, is a quadratic residue modulo $\boldsymbol{V}^2$ and consequently modulo every divisor of $\boldsymbol{V}$. Let us now turn to solving the two congruences.

I. Let $l$ be the highest power of an odd prime that divides $\boldsymbol{V}$. Then, as we know, the congruence $b^2 \equiv q \;(\mathrm{mod.}\,l)$ is satisfied by two values of $b$, incongruent modulo $l$ and opposite in sign, which we denote by $\pm z$. If we now form the list of numbers
\[ \tag*{11.} z,\quad z+l,\quad z+2l,\quad \EISdots{4}\quad z+(l-1)l, \]
there is just one among them that also satisfies the congruence $b^2 \equiv q \;(\mathrm{mod.}\,l^2)$. Denote it by $\zeta$. Then $\zeta^3 \equiv q\zeta \;(\mathrm{mod.}\,l^2)$ as well, and so $\varphi(\zeta) \equiv 2(\boldsymbol{U} - q\zeta) \;(\mathrm{mod.}\,l^2)$. Now by (7.) we have $q^3 \equiv \boldsymbol{U}^2 \;(\mathrm{mod.}\,l^2)$ and hence $\boldsymbol{U}^2 - q^2\zeta^2 \equiv 0 \;(\mathrm{mod.}\,l^2)$; that is, $(\boldsymbol{U} - q\zeta)(\boldsymbol{U} + q\zeta)$ is divisible by $l^2$. Since the two factors cannot have a common divisor that divides $l$, for it would then divide their sum\Sic{35} $2\boldsymbol{U}$ and thus both $\boldsymbol{U}$ and $\boldsymbol{V}$, one of the two expressions $\boldsymbol{U} \mp q\zeta$ must be divisible by $l^2$, while the other is relatively prime to $l$. The sign of $\zeta$ can therefore be chosen in one and only one way so that $\varphi(\zeta) \equiv 0 \;(\mathrm{mod.}\,l^2)$. The value $b = \zeta$ then satisfies both congruences
\[ \tag*{12.} b^2 - q \equiv 0 \;(\mathrm{mod.}\,l) \qquad \mathrm{and} \qquad 13.\quad b^3 - 3qb + 2\boldsymbol{U} \equiv 0 \;(\mathrm{mod.}\,l^2). \]

I claim, though, that every value of the form $\zeta + kl$, and so every value in the list (11.) if we choose the sign of $z$ appropriately, will also satisfy both congruences. Indeed, substitute $\zeta + kl$ for $b$ in the expression $\varphi(b)$ and we have
\[ \varphi(\zeta + kl) \equiv \varphi(\zeta) + kl\,\frac{d\varphi(\zeta)}{d\zeta} \;(\mathrm{mod.}\,l^2), \]
which will be divisible by $l^2$, since $\varphi(\zeta)$ is divisible by $l^2$ and $\frac{d\varphi(\zeta)}{d\zeta} = 3(\zeta^2 - q)$ by $l$.

So the result of this investigation is that for every highest power $l$ of an odd prime that divides $\boldsymbol{V}$, there is always one and only one integer $z$ with the property that substituting it and all integers congruent to it modulo $l$ for $b$ gives all the solutions of the two congruences (12. and 13.).

\leavevmode \Pg{27:102} II. If $\boldsymbol{V}$ is even, let $2^{\vartheta} = l$ be the highest power of 2 dividing $\boldsymbol{V}$. Then considerations very much like the preceding ones show that for this value of $l$ too a single value of $b$, together with all those congruent to it modulo $l$, satisfies the congruences (12. and 13.). If $\vartheta = 1$ or $= 2$, so that $l = 2$ or $= 4$, we see at once that this value is $b = 1$. Let $\vartheta \geqq 3$. There are then four values of $b$ incongruent modulo $l$ that satisfy the congruence $b^2 \equiv q$ $(\mathrm{mod.}\,l)$; and if we call one of them $z$, they can be grouped as follows:
\[\tag*{14.} +z,\quad -z,\quad z + 2^{\vartheta-1},\quad -z + 2^{\vartheta-1}\quad \text{(\textit{Gauss} Disq. 103).}\]
But of these four values only two, $\pm z$, also satisfy the congruence $b^2 \equiv q$ $(\mathrm{mod.}\,l^2)$. Let $z^2 \equiv q$ $(\mathrm{mod.}\,l^2)$, then. As above, it follows that
\[\varphi(z) \equiv 2(\boldsymbol{U} - qz)\;(\mathrm{mod.}\,l^2).\]
Now since by (7.) we have $q^3 \equiv \boldsymbol{U}^2$ $(\mathrm{mod.}\,l^2)$ and hence $\boldsymbol{U}^2 - q^2 z^2 \equiv 0$ $(\mathrm{mod.}\,l^2)$, and since the two factors $\boldsymbol{U} \mp qz$ can have at most 2 as a common divisor, the sign of $z$ can always be chosen in one and only one way so that $\boldsymbol{U} - qz$ is divisible by $\frac{1}{2}l^2$, and so $\varphi(z)$ is divisible by $l^2$. It remains to show that the value $b = z + 2^{\vartheta-1}$ cannot satisfy congruence (13.). If it did, we would have the congruence
\[\varphi(z) + 2^{\vartheta-1}\pdot 3(z^2 - q) + 2^{2\vartheta-2}\pdot 3z\Sic{36} \equiv 0\;(\mathrm{mod.}\,2^{2\vartheta}),\]
which cannot hold, since $q$, and hence $z$, is odd.

III. Now if we write $\boldsymbol{V}$ in the form
\[\tag*{15.} \boldsymbol{V} = l\pdot l'\pdot l''\EISdots{4},\]
where $l$, $l'$, $l''$, etc. are powers of distinct primes, including 2, we can solve congruences (12. and 13.) modulo each of $l$, $l'$, $l''$, \EISdots{4}, and get a single solution each time. Let us denote these solutions for the successive moduli by $z$, $z'$, $z''$, etc., and then look for a number that is at once $\equiv z$ $(\mathrm{mod.}\,l)$, $\equiv z'$ $(\mathrm{mod.}\,l')$, $\equiv z''$ $(\mathrm{mod.}\,l'')$, and so on. This number, when substituted for $b$, must satisfy both congruences (9. and 10.) at once, and all other numbers with the same property will be congruent to it modulo $\boldsymbol{V}$.

Now, moreover, all values of $b$ congruent modulo $\boldsymbol{V}$, when substituted in the cubic form (8.), give equivalent forms that go over into each other by substitutions of the following kind:
\[\tag*{16.} x = x' + ky',\quad y = 0\pdot x' + y',\]
\Pg{27:103} for which
\[ 1\pdot 1 - k\pdot 0 = 1. \]
So in this way we will always arrive at one, and only one, class of cubic forms that meets all the conditions.

Second, we can show that it is impossible to find a second class of cubic forms with the same properties by any other route. For suppose we have any cubic form
\[ ax^3 + 3bx^2y + 3cxy^2 + dy^3 = f \]
whose determining quadratic form has first coefficient $q$ and whose determinant is $= -4p$. Then, by decomposing $f$ into linear factors, we can put it in the form
\begin{align*}
f = \frac{1}{a^2} & \left\{ax + [b - \sqrt[3]{(\boldsymbol{E} + a\sqrt{-p})} - \sqrt[3]{(\boldsymbol{E} - a\sqrt{-p})}]y\right\} \tag*{17.} \\
& \times \left\{ax + [b - \varrho\sqrt[3]{(\boldsymbol{E} + a\sqrt{-p})} - \varrho^2\sqrt[3]{(\boldsymbol{E} - a\sqrt{-p})}]y\right\} \\
& \times \left\{ax + [b - \varrho^2\sqrt[3]{(\boldsymbol{E} + a\sqrt{-p})} - \varrho\sqrt[3]{(\boldsymbol{E} - a\sqrt{-p})}]y\right\},
\end{align*}
where $\boldsymbol{E}$ is an integer that has no common divisor with $a$, $\varrho = \frac{1}{2}(-1 + \sqrt{-3})$, and
\[ \boldsymbol{E}^2 + pa^2 = q^3. \tag*{18.} \]
Now since the indeterminate equation $\boldsymbol{U}^2 + p\boldsymbol{V}^2 = q^3$ can be solved in relatively prime integers in only one way, we must have $\boldsymbol{E} = \boldsymbol{U}$ and $a = \boldsymbol{V}$. With this in mind, if we actually multiply out the three factors in (17.), we are led back to the cubic form (8.) from which we started.

From all this we get the following.

``If $p$ is a prime of the form $4n + 3$ and $-p$ is one of the regular determinants, then every class of quadratic forms with determinant $-p$ that produces the principal class by triplication has a corresponding class of cubic forms with determinant $-4p$, while no cubic classes with that same determinant correspond to the other quadratic classes.''

With this elegant theorem I close this first part, in which I wanted only to set out the elements of a whole new field of number theory. If I could flatter myself that this first attempt \Pg{27:104} by a beginner might win the approval of mathematicians, I would gladly continue the work I have begun; all the more so since I had to hold back precisely the most interesting results, the ones that the full theory of the distribution of cubic classes among quadratic classes leads to, and that depend in a remarkable way on considering the forms that by triplication generate not just the principal or fundamental form but, quite generally, any given primitive quadratic form.

\Closing{Berlin in December 1843.}

\begin{center}
(To be continued.)
\end{center}

\Paper{E06}{9}{On a remarkable identity}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~105--106 (\emph{Mathematische Werke}, no.~5)}{Crelle 27 (1844)}{On a remarkable identity}%
\leavevmode \Pg{27:105} The function of four variables
\[ a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd \tag*{1.} \]
has, among other remarkable properties, this one: its \emph{\textit{cube}} can be expressed by the \emph{same function} if we give the variables values built up in a very simple way from the ones above. Indeed, the identity
\begin{gather*}
(a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd)^3 = \tag*{2.} \\
\boldsymbol{A}^2\boldsymbol{D}^2 - 3\boldsymbol{B}^2\boldsymbol{C}^2 + 4\boldsymbol{A}\boldsymbol{C}^3 + 4\boldsymbol{D}\boldsymbol{B}^3 - 6\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\boldsymbol{D}
\end{gather*}
holds if we set
\[ \left\{\begin{array}{l}
\boldsymbol{A} = 3abc - a^2d - 2b^3, \\
\boldsymbol{B} = 2ac^2 - abd - b^2c, \\
\boldsymbol{C} = acd - 2b^2d + bc^2, \\
\boldsymbol{D} = ad^2 - 3bcd + 2c^3.
\end{array}\right. \tag*{3.} \]

This formula can be taken as a sort of counterpart to the remarkable equation that \emph{Lagrange} set out in the Berlin Memoirs and that can be written as follows:
\begin{gather*}
[pp'p'' + 2qq'q'' - pq^2 - p'q'^2 - p''q''^2]^2 = \tag*{4.} \\
\boldsymbol{P}\boldsymbol{P}'\boldsymbol{P}'' + 2\boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}'' - \boldsymbol{P}\boldsymbol{Q}^2 - \boldsymbol{P}'\boldsymbol{Q}'^2 - \boldsymbol{P}''\boldsymbol{Q}''^2,
\end{gather*}
where we set
\[ \left\{\begin{array}{lll}
\boldsymbol{P} = p'p'' - q^2, & \boldsymbol{P}' = pp'' - q'^2, & \boldsymbol{P}'' = pp' - q''^2; \\
\boldsymbol{Q} = q'q'' - pq, & \boldsymbol{Q}' = qq'' - p'q', & \boldsymbol{Q}'' = qq' - p''q''.
\end{array}\right. \tag*{5.} \]

It seems we ought to attach all the more importance to identities of this kind because we have no general method for finding them, and because in number theory in particular they often form the basis for whole theories. We can point, in this connection, to the theories of quadratic and ternary forms, the theory of decomposing a number into the sum of four squares, and others.

\leavevmode \Pg{27:106} \emph{Postscript}. If from the four expressions $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$ we build up four new ones $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$, $\boldsymbol{D}'$ in just the same way as $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$ came from $a$, $b$, $c$, $d$, that is, if we set
\begin{align*}
\boldsymbol{A}' &= 3\boldsymbol{A}\boldsymbol{B}\boldsymbol{C} - \boldsymbol{A}^2\boldsymbol{D} - 2\boldsymbol{B}^3,\\
\boldsymbol{B}' &= 2\boldsymbol{A}\boldsymbol{C}^2 - \boldsymbol{A}\boldsymbol{B}\boldsymbol{D} - \boldsymbol{B}^2\boldsymbol{C},\\
\boldsymbol{C}' &= \boldsymbol{A}\boldsymbol{C}\boldsymbol{D} - 2\boldsymbol{B}^2\boldsymbol{D} + \boldsymbol{B}\boldsymbol{C}^2,\\
\boldsymbol{D}' &= \boldsymbol{A}\boldsymbol{D}^2 - 3\boldsymbol{B}\boldsymbol{C}\boldsymbol{D} + 2\boldsymbol{C}^3,
\end{align*}
then these new combinations $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$, $\boldsymbol{D}'$ can be expressed in a very simple and remarkable way in terms of the original elements $a$, $b$, $c$, $d$. For if we substitute the values of $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$ and carry out all the simplifications, we find
\[ \boldsymbol{A}' = -a\varDelta^2, \quad \boldsymbol{B}' = -b\varDelta^2, \quad \boldsymbol{C}' = -c\varDelta^2, \quad \boldsymbol{D}' = -d\Sic{37}\varDelta^2, \]
where for brevity we have set
\[ \varDelta = a^2d^2 - 3b^2c^2 + 4ac^3 + 4db^3 - 6abcd. \]

\par\Needspace{18\baselineskip}%
\Paper{E07}{12}{Remarks on the elliptic and Abelian transcendental functions}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~185--191 (\emph{Mathematische Werke}, no.~6)}{Crelle 27 (1844)}{Remarks on the elliptic and Abelian transcendental functions}%
\leavevmode \Pg{27:185} The infinite product
\[ \EISprod\left(1 - \frac{x}{\lambda}\right) = \left\{\begin{array}{l} \boldsymbol{P}(0; x) \\ \boldsymbol{P}(1; x) \end{array}\right., \tag*{1.} \]
which represents two expressions depending on whether we let the index $\lambda$ run through all even or all odd values, and in which we take the factor $1 - \frac{x}{0}\Sic{38}$ to be replaced by $x$, has for every real or imaginary value of $x$ a definite value of the form $p + q\sqrt{-1}$ that is easily expressed in terms of exponential functions, or, what amounts to the same thing, in terms of circular functions. Conversely, the two infinite products we are speaking of give a complete definition of the general sine and cosine functions, or the singly periodic functions.

The elliptic transcendental functions, this remarkable kind of function that has occupied mathematicians so much in recent times, are nothing but combinations formed by \emph{division} from the four infinite \emph{double products} that arise from the product
\[ \EISprod\left(1 - \frac{x}{\lambda + \lambda' \boldsymbol{A}}\right) \tag*{2.} \]
when the product sign $\EISprod$ is extended over all even or all odd values of $\lambda$ and likewise over all even or all odd values of $\lambda'$, while $\boldsymbol{A}$ stands for a given constant. For clarity, let us denote these four products by
\[ \boldsymbol{P}(0, 0; x), \quad \boldsymbol{P}(1, 0; x), \quad \boldsymbol{P}(0, 1; x), \quad \boldsymbol{P}(1, 1; x), \tag*{3.} \]
where in each position 0 is to stand for an even index and 1 for an odd one. Then the three elliptic functions that usually occur are given by the following three quotients:
\[ \frac{\boldsymbol{P}(0, 0; x)}{\boldsymbol{P}(0, 1; x)}, \quad \frac{\boldsymbol{P}(1, 0; x)}{\boldsymbol{P}(0, 1; x)}, \quad \frac{\boldsymbol{P}(1, 1; x)}{\boldsymbol{P}(0, 1; x)}, \tag*{4.} \]
which have the remarkable property of being doubly periodic.

\leavevmode \Pg{27:186} The constant $\boldsymbol{A}$ must never be given a real value. For if $\boldsymbol{A}$ had a real and irrational value, we could choose the integers $\lambda$ and $\lambda'$ in infinitely many ways so that the expression
\[ \lambda + \lambda'\boldsymbol{A} \]
became smaller than any given number, however small; and if $\boldsymbol{A}$ had a rational value, we could find a number that this expression would equal for infinitely many integer values of $\lambda$ and $\lambda'$. So in either case the infinite product cannot converge. It is usual to take $\boldsymbol{A}$ to be purely imaginary, that is, of the form $q\sqrt{-1}$, where $q$ is real; but whatever complex value we may give the constant $\boldsymbol{A}$, the infinite double product (2.) will always take a definite value for every value of $x$.

From the definition we have just given of the elliptic transcendental functions, which may be more comprehensive than the usual one, all their properties can be derived in a very simple way. I will sketch in a few words the path we might take to do this.

First, by actually carrying out the multiplication over one of the two indices using the familiar formulas for circular functions, we can turn the infinite double products into single infinite products in two different ways. This gives us the familiar expansions of the elliptic functions in infinite products (\emph{Evolutio prima} [First expansion], \emph{Jacobi}, \emph{Fundamenta nova}, p.~86). Looking more closely at the results, we see that they are made up of the two new functions:
\[ \left\{\begin{array}{l} \varphi(z) = \left(z + \varepsilon\frac{1}{z}\right)(1 + \varepsilon q^2 z^2)\left(1 + \varepsilon q^2\frac{1}{z^2}\right)(1 + \varepsilon q^4 z^2)\left(1 + \varepsilon q^4\frac{1}{z^2}\right) \text{ in inf.,} \\ \psi(z) = (1 + \varepsilon q z^2)\left(1 + \varepsilon q\frac{1}{z^2}\right)(1 + \varepsilon q^3 z^2)\left(1 + \varepsilon q^3\frac{1}{z^2}\right) \text{ in inf.,} \end{array}\right. \tag*{5.} \]
where $z$ is a new variable that appears as an exponential function of $x$, $q$ is a constant that depends on $\boldsymbol{A}$, and $\varepsilon = \pm 1$.

Just by substituting the values, we can now see that the two functions $\varphi$ and $\psi$ satisfy the equations
\[ \varphi(z) = \varepsilon q z^2 \varphi(qz) \quad \mathrm{and} \quad \psi(z) = \varepsilon q z^2 \psi(qz), \tag*{6.} \]
which let us expand them in series at once. Set \Pg{27:187}
\[ \varphi(z) = \EISsum_{n=-\infty}^{n=\infty} \boldsymbol{K}_{2n+1}\, z^{2n+1}, \qquad \psi(z) = \EISsum_{n=-\infty}^{n=\infty} \boldsymbol{L}_{2n}\, z^{2n}; \]
then by equations (6.) we get the equations for the coefficients
\begin{align*}
\boldsymbol{K}_{2n+3} &= \varepsilon q^{2n+2} \boldsymbol{K}_{2n+1}, \\
\boldsymbol{L}_{2n+2} &= \varepsilon q^{2n+1} \boldsymbol{L}_{2n},
\end{align*}
from which it follows that
\[ \tag*{7.} \left\{\begin{array}{l} \varphi(z) = \boldsymbol{K}_1 \EISsum_{n=-\infty}^{n=\infty} \varepsilon^n q^{n(n+1)} z^{2n+1}, \\ \psi(z) = \boldsymbol{L}_0 \EISsum_{n=-\infty}^{n=\infty} \varepsilon^n q^{n^2} z^{2n}. \end{array}\right. \qquad \left\{\begin{array}{l} \textit{Evolutio tertia; Fundamenta} \\ \quad \textit{pag. 183.} \end{array}\right\}. \]

It is quite remarkable that every power of $\varphi$ and $\psi$, indeed any homogeneous function whatever of the two functions $\varphi$ and $\psi$, can be expanded in a very similar series, so long as it is not of degree zero. Indeed, let $\boldsymbol{F}$ be a homogeneous function of degree $k$. By equations (6.) we have
\[ \boldsymbol{F}[\varphi(z), \psi(z)] = \boldsymbol{F}[\varepsilon q z^2 \varphi(qz), \varepsilon q z^2 \psi(qz)], \]
and by the properties of homogeneous functions,
\[ \boldsymbol{F}[\varepsilon q z^2 \varphi(qz), \quad \varepsilon q z^2 \psi(qz)] = \varepsilon^k q^k z^{2k} \boldsymbol{F}[\varphi(qz), \psi(qz)]. \]
If, then, we set $\boldsymbol{F}[\varphi(z), \psi(z)] = \boldsymbol{G}(z)$, we have the relation
\[ \tag*{8.} \boldsymbol{G}(z) = \varepsilon^k q^k z^{2k} \boldsymbol{G}(qz), \]
which is to be used as the fundamental formula for the expansion. A special application of the principle we have just outlined also lets us prove that the functions $\varphi$ and $\psi$ satisfy a differential equation of the form
\[ \tag*{9.} \left[\varphi \frac{\partial \psi}{\partial x} - \psi \frac{\partial \varphi}{\partial x}\right]^2 = p\varphi^4 + p'\varphi^3\psi + p''\varphi^2\psi^2 + p'''\varphi\psi^3 + p''''\psi^4, \]
or that the quotient $y = \frac{\varphi}{\psi}$ satisfies the differential equation
\[ \tag*{10.} \left(\frac{\partial y}{\partial x}\right)^2 = py^4 + p'y^3 + p''y^2 + p'''y + p'''', \]
where $p$, $p'$ etc. are constants that depend only on $\boldsymbol{A}$.

\Sec{§~2.}{§ 2}

The approach I have just sketched in a few words may appeal especially to those whom the very complicated considerations of integral calculus, the usual starting point in the theory of \Pg{27:188} elliptic transcendental functions, have put off studying these functions. In fact, these considerations do seem less suitable as the starting point for so important a theory, and may now do no more than mark the historical path on which the results were found. The usual definition of elliptic functions, quite contrary to the analogy with exponential functions, makes them the inverse functions of the familiar integrals in which the polynomial under the square root goes up to degree four. But even forming a clear idea of such an integral, whose differential suddenly goes from real to imaginary, is not particularly easy. So it may well seem almost impossible to a learner to form \emph{a priori} a clear notion of the inverse of such an integral function, especially since the geometric intuition we can still call to our aid, at least for circular functions, fails us here. Periodicity raises a particular difficulty. To speak of just one period, let us go back for a moment to circular functions. If, for example, we wanted to define the sine here as the function $y$ of $x$ given by the equation
\[ \int_{0} \frac{\partial y}{\sqrt{(1 - y^2)}} = x, \]
then, in keeping with the familiar properties of the sine, we would have to assert that the integral takes infinitely many different values for every given value of $y$, even though this contradicts the ordinary meaning attached to such an integral (e.g., for $y < 1$). In the same way, because $\mathrm{sin\,am}\,x$ is doubly periodic, we would have to assert that the elliptic integral
\[ \int_{0} \frac{\partial y}{\sqrt{(1 - y^2)}\sqrt{(1 - k^2 y^2)}} = x \]
takes, for every value of $y$, not just infinitely many but infinitely times infinitely many different values.

Still greater difficulties arise with Abelian integrals. The inverse functions of these integrals must be triply or more than triply periodic. Now we need only build, quite simply and consistently, on what \emph{Jacobi} says about triple periodicity in the thirteenth volume of this journal (\emph{De funct. duarum variab. quadr. per.} [On quadruply periodic functions of two variables]) to be convinced that on this assumption an \Pg{27:189} Abelian integral with a completely fixed lower limit can take all possible real and imaginary values for any given value of the variable. If we grant this, the Abelian integral ceases altogether to be a function of its variable. Since this is a contradiction, surely the only conclusion is that the Abelian integral either has no analytic meaning, or that the definition commonly given of an integral in general, from which we draw all these conclusions, is inadequate. To remedy this difficulty, the celebrated author of the \emph{Fundamenta,} in the case of Abelian integrals of the first order, for example, introduces two integrals at once by setting
\[ \int_{0} \frac{\partial x}{\sqrt{\boldsymbol{X}}} = \varphi(x), \quad \int_{0} \frac{x\,\partial x}{\sqrt{\boldsymbol{X}}} = \varphi_1(x), \tag*{1.} \]
where $\boldsymbol{X}$ is a polynomial in $x$ of the fifth or sixth degree, and then considers $x$ and $y$ as functions of the combinations
\[ \left\{\begin{array}{l} u = \varphi(x) + \varphi(y), \\ v = \varphi_1(x) + \varphi_1(y), \end{array}\right. \tag*{2.} \]
so that we have
\[ x = \lambda(u, v); \qquad y = \lambda_1(u, v). \tag*{3.} \]
But once we grant that the function $\varphi(x)$ can take every possible value for each value of $x$, the function $\varphi(y)$ will have the same property for each value of $y$; all the more, then, will the sum $u$ be able to take every possible value for every given pair of values of $x$ and $y$. The same holds for $v$; so it is not clear how we can speak of any dependence among $u$, $v$, $x$, and $y$ in this way. We could meet this objection only by saying that each of the infinitely many values of $u$ has a single matching value of $v$; but we would first have to show just what is meant by such matching values. In any case, it is as interesting as it is necessary to be perfectly clear about the principles of a subject of such great importance.

\Sec{§~3.}{§ 3}

The analogy we usually follow in trying to go from exponentials and elliptic transcendental functions to new functions concerns the form of the integrals, or, if you like, the \emph{form of the differential equations} that the functions satisfy \Pg{27:190}. Let us now look for another kind of analogy by going back to the considerations in §~1. From the remarks made there about single and double infinite products in connection with circular and elliptic functions, we must take the analogue, as it were one step higher, to be the \emph{quotients of quotients} of infinite \emph{triple products} of the form
\[ \EISprod \left(1 - \frac{x}{\lambda + \lambda' \boldsymbol{A} + \lambda'' \boldsymbol{A}'}\right), \]
where $\boldsymbol{A}$ and $\boldsymbol{A}'$ are constants and $\lambda$, $\lambda'$, and $\lambda''$ are indices in the usual sense of the word.

To pass to more general considerations, let
\[ \tag*{1.} \lambda_1, \quad \lambda_2, \quad \lambda_3, \EISdots{4}\, \lambda_n \]
be $n$ indices and
\[ \tag*{2.} \boldsymbol{A}_2, \quad \boldsymbol{A}_3, \quad \boldsymbol{A}_4, \EISdots{4}\, \boldsymbol{A}_n \]
be $n - 1$ constants. For brevity set
\[ \tag*{3.} \lambda_1 + \lambda_2 \boldsymbol{A}_2 + \lambda_3 \boldsymbol{A}_3 + \EISdots{4} + \lambda_n \boldsymbol{A}_n = \boldsymbol{N}, \]
and on this assumption consider the product
\[ \tag*{4.} \EISprod \left(1 - \frac{x}{\boldsymbol{N}}\right), \]
in which the product sign applies to the values of $\lambda_1$, $\lambda_2$, etc. In a product of this sort, as soon as $n > 2$, we must \emph{not} let the indices independently run through all possible values from $-\infty$ to $+\infty$. For the product could not converge, since infinitely many values of $\boldsymbol{N}$ would have their analytic modulus below any given bound, however small; and besides, we would be led to functions with triple or higher periodicity. The same is already true when $n = 2$ in the special case of a real value of the constant. Thus multiple products, unlike single and double products, would no longer have a definite analytic meaning if we allowed the indices to take all possible values. But nothing stops us from considering these multiple products once we put certain \emph{restrictions} on the indices, of a kind that removes the circumstances that cause the product not to converge. What we need, namely, are certain \emph{inequality conditions} to impose on the indices $\lambda_1$, $\lambda_2$, \EISdots{4} $\lambda_n$ and add to the product, so that we then take the product sign to apply only to those values of the indices \Pg{27:191} that satisfy these conditions, while the others are left out. In full generality there is nothing more to say here about how to choose these equations of condition. But there is a whole class of such functions that are very closely related to certain results of \emph{number theory}; and for just this particular kind the inequality conditions we are speaking of have a very distinctive character. For in these cases we always find a combination of a definite number of values of the expression $\boldsymbol{N}$ that takes a value both real and \emph{integral}. The inequality conditions come down to reducing a whole \emph{group} of infinitely many values of $\boldsymbol{N}$, for which this combination has the same value and which appear as the terms of geometric series, to a single $\boldsymbol{N}$. The functions to which this leads us seem to have very remarkable properties; they open up a field that offers material for investigations of the richest kind, and that seems to be the very ground on which the most difficult parts of analysis and number theory interlock.

By the way, the \emph{series} that the theory of elliptic functions leads to lend themselves to much the same considerations as the infinite products.

\Closing{Berlin, January 10, 1844.}

\Paper{E08}{14}{Remarkable transformations of some series}{By Mr.~G. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~193--197 (\emph{Mathematische Werke}, no.~7)}{Crelle 27 (1844)}{Remarkable transformations of some series}%
\leavevmode \Pg{27:193} I add to the formulas presented in the first issue of this volume\footnote{These formulas are at the end of a note entitled \emph{Theorems on cubic forms}, etc.} the following equation, which seems to me especially remarkable:
\[
\frac{\frac{1}{z} - \frac{1}{z^4} + \frac{1}{z^9} - \frac{1}{z^{16}} + \EISdots{4}}{1 - \frac{1}{z} + \frac{1}{z^4} - \frac{1}{z^9} + \EISdots{4}} = \cfrac{1}{z - 1 + \cfrac{z}{z^3 - 1 + \cfrac{z^3}{z^5 - 1 + \cfrac{z^5}{z^7 - 1 + \cfrac{z^7}{z^9 - 1 + \mathrm{etc.}}}}}}. \tag*{1.}
\]
This formula gives the following one just by changing the sign of $z$:
\[
\frac{\frac{1}{z} + \frac{1}{z^4} + \frac{1}{z^9} + \frac{1}{z^{16}} + \EISdots{4}}{1 + \frac{1}{z} + \frac{1}{z^4} + \frac{1}{z^9} + \EISdots{4}} = \cfrac{1}{z + 1 - \cfrac{z}{z^3 + 1 - \cfrac{z^3}{z^5 + 1 - \cfrac{z^5}{z^7 + 1 - \cfrac{z^7}{z^9 + 1 - \mathrm{etc.}}}}}}. \tag*{2.}
\]
The patterns of these series and continued fractions are plain to see.

The series and the continued fractions converge \emph{rapidly} if we assume, as we do here, that the variable $z$ is \emph{greater than one.}

We see that in this case the denominators of the continued fractions are always greater than the numerators. So if we set $z$ equal to an \emph{integer,} we can conclude, by a known principle, that the ratio of the two series that make up the left-hand side of equations (1.) and (2.) is \emph{irrational} for every integer value of $z$. From this we draw the following remarkable proposition: \Pg{27:194} \emph{Theorem}. ``\emph{If the letter $z$ denotes any integer, positive or negative, but greater than one, the series}
\[ 1 + \frac{1}{z} + \frac{1}{z^4} + \frac{1}{z^9} + \frac{1}{z^{16}} + \mathrm{in\ inf.} \]
\emph{will always have an \textit{irrational} value.}''

We can draw the same result from the first of the formulas I gave in the passage cited above, that is, from the formula
\[ 1 + \frac{x}{z} + \frac{x^2}{z^4} + \frac{x^3}{z^9} + \frac{x^4}{z^{16}} + \EISdots{4} = \cfrac{1}{1 - \cfrac{x}{z - \cfrac{(1 - z^2)x}{z^2 - \cfrac{x}{z^3 - \cfrac{(1 - z^4)x}{z^4 - \cfrac{x}{z^5 - \mathrm{etc.}}}}}}}. \tag*{3.} \]

We can even draw a much more general conclusion from this formula than the preceding one. Here it is:

\emph{Theorem}. ``\emph{If $z$ denotes any integer except} $\pm 1$, \emph{and $x$ is any \textit{rational} quantity less than, or at most equal to, one, I say that the sum of the infinite series}
\[ 1 + \frac{x}{z} + \frac{x^2}{z^4} + \frac{x^3}{z^9} + \frac{x^4}{z^{16}} + \mathrm{etc.} \]
\emph{will always have an \textit{irrational} value.}''

To see this, we need only suppose that $x = \frac{m}{n}$, where $m$ and $n$ are two integers and $n > m$.

With this substitution the continued fraction takes the form
\[ \frac{n}{m} \cdot \cfrac{m}{n - \cfrac{m}{z - \cfrac{(1 - z^2)m}{nz^2 - \cfrac{m}{z^3 - \cfrac{(1 - z^4)m}{nz^4 - \cfrac{m}{z^5 - \mathrm{etc.},}}}}}} \]
and we can see that from some point on the denominators exceed the numerators at every step.

We leave out a great many other formulas and similar consequences here.

\leavevmode \Pg{27:195} Mr.~\emph{Clausen} has stated that \emph{Lambert's celebrated series}
\[ \frac{z}{1-z} + \frac{z^2}{1-z^2} + \frac{z^3}{1-z^3} + \frac{z^4}{1-z^4} + \mathrm{etc.} \]
can be transformed into this one:
\[ z\,\frac{1+z}{1-z} + z^4\,\frac{1+z^2}{1-z^2} + z^9\,\frac{1+z^3}{1-z^3} + z^{16}\,\frac{1+z^4}{1-z^4} + \mathrm{etc.}, \]
a proposition for which Mr.~\emph{Scherk} has given a very simple proof.\footnote{Vol. IX of this journal.}

I note that we can also turn the \emph{Lambert} series into the quotient of another series by a product with infinitely many factors, as follows:
\begin{gather*}
\frac{z}{1-z} + \frac{z^2}{1-z^2} + \frac{z^3}{1-z^3} + \frac{z^4}{1-z^4} + \mathrm{etc.} = \tag*{4.} \\
\frac{\dfrac{z}{1-z} - \dfrac{2z^3}{(1-z)(1-z^2)} + \dfrac{3z^6}{(1-z)(1-z^2)(1-z^3)} - \dfrac{4z^{10}}{(1-z)(1-z^2)(1-z^3)(1-z^4)} + \mathrm{etc.}}{(1-z)(1-z^2)(1-z^3)(1-z^4)(1-z^5)\ \mathrm{in\ inf.}}.
\end{gather*}
The infinite product $(1-z)(1-z^2)(1-z^3)(1-z^4)$, and so on to infinity, is the same one that \emph{Euler} transformed so remarkably, by proving that this product is equivalent to the following series:
\[ 1 - z - z^2 + z^5 + z^7 - z^{12} - \mathrm{etc.}, \]
whose general term is
\[ (-1)^n z^{\frac{1}{2}(3n^2 \pm n)}. \]
This series can in turn be converted into this one:
\[ 1 - \frac{z}{1-z} + \frac{z^3}{(1-z)(1-z^2)} - \frac{z^6}{(1-z)(1-z^2)(1-z^3)} + \mathrm{etc.} \tag*{5.} \]

Perhaps some readers would like to see the expansion of the \emph{Lambert} series as a continued fraction. Here it is. We have
\begin{gather*}
\frac{z}{1-z} + \frac{z^2}{1-z^2} + \frac{z^3}{1-z^3} + \frac{z^4}{1-z^4} + \mathrm{etc.} \tag*{6.} \\
= \cfrac{1}{t-1-\cfrac{(t-1)^2}{t^2-1-\cfrac{t(t-1)^2}{t^3-1-\cfrac{t(t^2-1)^2}{t^4-1-\cfrac{t^2(t^2-1)^2}{t^5-1-\cfrac{t^2(t^3-1)^2}{t^6-1-\cfrac{t^3(t^3-1)^2}{t^7-1-\mathrm{etc.}}}}}}}},
\end{gather*}
where for simplicity we have put $t = \frac{1}{z}$.

\leavevmode \Pg{27:196} The \emph{Lambert} series converges for all values of $z$ whose absolute value is less than one, and diverges for all values of $z$ whose absolute value is $>1$; it is easy to see this by considering the limit of the ratio of two consecutive terms
\[ \frac{z^n}{1-z^n} : \frac{z^{n-1}}{1-z^{n-1}} = z\pdot\frac{1-z^{n-1}}{1-z^n} \]
for $n=\infty$. But for a value of $z$ whose absolute value is one, the series behaves quite strangely. Indeed, if we put $z=e^{2\alpha\pi i}$, we can say that for a \emph{rational} value of $\alpha$ the series has an infinitely large value, since it then contains infinitely many terms of the form $\frac{1}{0}$; but for an \emph{irrational} value of $\alpha$ the value of the series is indeterminate, in the sense that the sum of any given number of terms will always be a definite expression, but will not converge to a fixed limit as that number grows beyond all bounds.

In the passage cited I gave the continued fraction expansion of the finite series
\[ 1+\varrho x+\varrho^4 x^2+\varrho^9 x^3+\EISdots{4}+\varrho^{(m-1)^2} x^{m-1}, \]
where $\varrho$ denotes a primitive root of the equation
\[ \boldsymbol{Z}^m = 1, \]
with $m$ an \emph{odd} number. The expansion becomes simpler still for an \emph{even} value of the exponent. Let $\sigma$ be a primitive root of the equation
\[ \boldsymbol{Z}^{2m} = 1; \]
then we have
\begin{align*}
\tag*{7.} & 1+\sigma x+\sigma^4 x^2+\sigma^9 x^3+\EISdots{4}+\sigma^{(2m-1)^2} x^{2m-1} \\
& = \cfrac{1-x^{2m}}{1-\cfrac{x}{\sigma^{2m-1}-\cfrac{(1-\sigma^{2m-2})x}{\sigma^{2m-2}-\cfrac{x}{\sigma^{2m-3}-\cfrac{(1-\sigma^{2m-4})x}{\sigma^{2m-4}-\mathrm{etc.}}}}}} \\
& \hspace{18em} \ddots \\
& \hspace{17em} \cfrac{\phantom{x}}{\sigma^3-\cfrac{(1-\sigma^2)x}{\sigma^2-\cfrac{x}{\sigma}}}\,.
\end{align*}
\Pg{27:197} We can take $m = 2$ as an example. This gives the equation
\[ 1 + ix + x^2 + ix^3 = \CFstep{1 - x^4}{1 - }{\CFstep{x}{-i - }{\CFstep{2x}{-1 - }{\CFend{x}{i},}}} \]
which is easily checked by calculation.

\EISrule

By other means I have arrived at a formula for \emph{ternary} (quadratic) forms that seems to me to deserve some attention.

Let
\[ ax^2 + a'x'^2 + a''x''^2 + 2bx'x'' + 2b'xx'' + 2b''xx' = \begin{pmatrix} a, & a', & a'' \\ b, & b', & b'' \end{pmatrix} = f \]
be a ternary form, where $a$, $a'$, $a''$, $b$, $b'$, $b''$ denote given integers and $x$, $x'$, $x''$ are indeterminates.

Putting
\begin{gather*}
b^2 - a'a'' = \boldsymbol{A}, \qquad b'^2 - aa'' = \boldsymbol{A}', \qquad b''^2 - aa' = \boldsymbol{A}'', \\
ab - b'b'' = \boldsymbol{B}, \qquad a'b' - bb'' = \boldsymbol{B}', \qquad a''b'' - bb' = \boldsymbol{B}''
\end{gather*}
gives another ternary form
\[ \begin{pmatrix} \boldsymbol{A}, & \boldsymbol{A}', & \boldsymbol{A}'' \\ \boldsymbol{B}, & \boldsymbol{B}', & \boldsymbol{B}'' \end{pmatrix} = \boldsymbol{F}, \]
which, following Mr.~\emph{Gauss}, we will call the \emph{adjoint} of the form $f$. Let $\boldsymbol{D}$ also stand for the number
\[ \boldsymbol{D} = ab^2 + a'b'^2 + a''b''^2 - aa'a'' - 2bb'b''; \]
$\boldsymbol{D}$ is the determinant of the ternary form $f$. Now if the form $f$ is positive, that is, if the numbers $a$, $a'$, $a''$ are positive and $\boldsymbol{A}$, $\boldsymbol{A}'$, $\boldsymbol{A}''$, $\boldsymbol{D}$ negative, I say that the form $f$ and its adjoint $\boldsymbol{F}$ satisfy this remarkable reciprocity relation:
\[ m\sqrt{m}\,\EISsum e^{f\cdot\frac{m\pi}{n\boldsymbol{D}}} + n\boldsymbol{D}\sqrt{n}\,\EISsum e^{\boldsymbol{F}\cdot\frac{n}{m}\pi} = 0, \tag*{8.} \]
where the series are triple and the sums indicated by the sign $\EISsum$ run over all integer values of the indeterminates $x$, $x'$, $x''$ in the ternary forms $f$ and $\boldsymbol{F}$. As for $m$ and $n$, they denote any two positive quantities.

There are analogous relations for \emph{quaternary}, \emph{quinary} forms, and so on.

\par\Needspace{20\baselineskip}%
\Paper{E09}{17}{Contributions to cyclotomy}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~269--278 (\emph{Mathematische Werke}, no.~8)}{Crelle 27 (1844)}{Contributions to cyclotomy}%
\par\Needspace{5\baselineskip}%
\Pg{27:269}%
\Keep\Sec{I.}{I.}

Let $p$ be a positive odd prime, $r$ a root of the equation
\[ \tag*{1.} \frac{x^p - 1}{x - 1} = 0 \]
and $\omega$ a \emph{primitive} root of the equation
\[ \tag*{2.} x^{p-1} = 1. \]
With this understood, the whole theory of \emph{cyclotomy}, or of solving equation (1.), can, as we know, be reduced to the study of the following series:
\[ \tag*{3.} \varphi(\alpha, \beta) = \EISsum_{k=1}^{k=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k}\, r^{\beta k} \, \]
which we will examine here.

If we know the values of these series for every integer value of $\alpha$ and $\beta$, we can easily deduce all the rest. To determine the periods of the $p$th roots of unity and find the roots themselves, we then need only solve \emph{linear systems} of equations whose coefficients, and hence whose multipliers as well, are $(p - 1)$th roots of unity. (\emph{Gauss}, Disq. arithm., art.~360.)

First, as we can see just by looking at the series, we have
\[ \tag*{4.} \varphi(\alpha, \beta) = \varphi(\alpha', \beta') \]
if $\alpha \equiv \alpha'\;(\mathrm{mod.}\,p - 1)$ and $\beta \equiv \beta'\;(\mathrm{mod.}\,p)$; further,
\[ \tag*{5.} \varphi(\alpha, 0) = 0 \]
if $\alpha$ is not divisible by $p - 1$, and
\[ \tag*{6.} \varphi(0, \beta) = -1 \]
if $\beta$ is not divisible by $p$; on the other hand,
\[ \tag*{7.} \varphi(0, 0) = p - 1. \]
It follows that only those series in which $\alpha$ and $\beta$ have the values
\begin{align*}
\alpha &= 1,\ \ 2,\ \ 3,\ \EISdots{4}\ p - 2, \\
\beta &= 1,\ \ 2,\ \ 3,\ \EISdots{4}\ p - 1
\end{align*}
\Pg{27:270} need be considered. The relations between these series are of two kinds, according as we let $\alpha$ or $\beta$ vary.

To begin with the functions $\varphi(\alpha, \beta)$ when we take $\beta$ as variable, I claim that any such series can always be reduced to the simpler series $\varphi(\alpha, 1)$. Indeed, if we set $\beta k = k'$, then the values that $k'$ runs through are again, up to multiples of $p$, the terms of the series
\[ 1,\; 2,\; 3,\; \EISdots{4}\, p - 1, \]
though in a different order. From $\beta k = k'$ it now follows that
\[ \mathrm{Ind.}\,\beta + \mathrm{Ind.}\,k \equiv \mathrm{Ind.}\,k' \;(\mathrm{mod.}\,p - 1) \]
so we have
\[ \EISsum_{k=1}^{k=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k}\, r^{\beta k} = \EISsum_{k'=1}^{k'=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k'}\, \omega^{-\alpha\,\mathrm{Ind.}\,\beta}\, r^{k'} \]
and hence
\[ \tag*{8.} \varphi(\alpha, \beta) = \omega^{-\alpha\,\mathrm{Ind.}\,\beta}\, \varphi(\alpha, 1). \]
Thus all the series of the form $\varphi(\alpha, \beta)$ reduce to the following $p - 2$:
\[ \tag*{9.} \varphi(1, 1), \quad \varphi(2, 1), \quad \EISdots{4} \quad \varphi(p - 2, 1). \]
If $\alpha$ is a divisor of $p - 1$ and $p - 1 = m\alpha$, then $\omega^{m\alpha} = 1$. So if we give $\beta$ the values
\[ 1,\; 2,\; 3,\; \EISdots{4}\, m \]
in turn, formula (8.) gives
\[ \varphi(\alpha, 1)\, \varphi(\alpha, 2) \EISdots{4} \varphi(\alpha, m) = \varphi(\alpha, 1)^m = \varphi(\alpha, \beta)^m. \]
Now the expression on the left is obviously a symmetric combination of all the roots of equation (1.). Thus the power $\varphi(\alpha, 1)^m$ will be a function of $\omega^\alpha$ alone, that is, equal to an expression of the form
\[ \tag*{10.} \boldsymbol{A} + \boldsymbol{B}\omega^{\alpha} + \boldsymbol{C}\omega^{2\alpha} + \EISdots{4} + \boldsymbol{L}\omega^{p-\alpha-1}, \]
where $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, etc. stand for \emph{real integers}. From this we find at once the following value for $\varphi(\alpha t, 1)^m$:
\[ \tag*{11.} \boldsymbol{A} + \boldsymbol{B}\omega^{t\alpha} + \boldsymbol{C}\omega^{2t\alpha} + \EISdots{3} + \boldsymbol{L}\omega^{(p-\alpha-1)t}. \]
If $t$ is relatively prime to $p - 1$, we must go as far as the $(p - 1)$th power of $\varphi(t, 1)$ before reaching an expression of the form (10.).

To find new relations, let us multiply the two series $\varphi(\alpha, 1)$ and $\varphi(-\alpha, 1)$ together. We have
\[ \varphi(\alpha, 1)\, \varphi(-\alpha, 1) = \EISsum_{k=1}^{k=p-1} \EISsum_{k'=1}^{k'=p-1} \omega^{\alpha(\mathrm{Ind.}\,k - \mathrm{Ind.}\,k')}\, r^{k+k'}. \]
Here, for each fixed value of $k'$, $k$ is to take the values $1, 2, \EISdots{4}\, p - 1$ \Pg{27:271} in turn, so we can also replace $k$ by $k'\sigma$, letting $\sigma$ run through the same values 1, 2, \EISdots{4} $p - 1$ for each value of $k'$. If we also note that
\[ \alpha(\mathrm{Ind.}k'\sigma - \mathrm{Ind.}\,k') = \alpha\,\mathrm{Ind.}\,\sigma, \]
we see that this substitution turns the double series above into
\[ \EISsum^{\sigma}\EISsum^{k'}\omega^{\alpha\,\mathrm{Ind.}\,\sigma}\,r^{k'(\sigma+1)}. \]
We can now sum over $k'$. For every value of $\sigma$ except $\sigma = p - 1$ we have
\[ \EISsum_{k'=1}^{k'=p-1} r^{k'(\sigma+1)} = r + r^2 + \EISdots{4} + r^{p-1} = -1 \]
whereas for the value $\sigma = p - 1$ we have
\[ \EISsum_{k'=1}^{k'=p-1} r^{k'(\sigma+1)} = \EISsum_{k'=1}^{k'=p-1} r^{k'p} = p - 1 \]
so the value of the double series becomes
\begin{gather*}
-\omega^{\alpha\,\mathrm{Ind.}\,1} - \omega^{\alpha\,\mathrm{Ind.}\,2} - \mathrm{etc.} - \omega^{\alpha\,\mathrm{Ind.}(p-2)} + (p-1)\,\omega^{\alpha\,\mathrm{Ind.}\,(p-1)} \\
= -(\omega^{\alpha} + \omega^{2\alpha} + \EISdots{4} + \omega^{(p-1)\alpha}) + \omega^{\alpha\,\mathrm{Ind.}\,(p-1)}p = \omega^{\alpha\,\mathrm{Ind.}\,(p-1)}p = (-1)^{\alpha}p
\end{gather*}
since $\mathrm{Ind.}(p - 1) = \frac{1}{2}(p - 1)$ and $\omega^{\frac{1}{2}(p-1)} = -1$. We therefore have the remarkable result:
\[ \varphi(\alpha, 1)\,\varphi(-\alpha, 1) = (-1)^{\alpha}\pdot p. \tag*{12.} \]

Let us show with a couple of examples how to use this result. First take $\alpha = \frac{1}{2}(p - 1)$, so $\omega^{\alpha} = -1$. In this case $\alpha \equiv -\alpha\;(\mathrm{mod.}\,p - 1)$, so $\varphi(\alpha, 1) = \varphi\Sic{42}(-\alpha, 1)$. Thus (12.) gives
\begin{align*}
\varphi(\tfrac{1}{2}(p-1), 1)^2 &= (-1)^{\frac{1}{2}(p-1)}\pdot p, \ \text{ whence} \\
\varphi(\tfrac{1}{2}(p-1), 1) &= \sqrt{((-1)^{\frac{1}{2}(p-1)}\pdot p)}, \ \text{ i.e.} \\
\EISsum_{k=1}^{k=p-1}\EISleg{k}{p}r^{k} &= \sqrt{((-1)^{\frac{1}{2}(p-1)}\pdot p)}. \tag*{13.}
\end{align*}
This is Gauss's familiar formula. Equation (8.) adds to this
\[ \EISsum_{k=1}^{k=p-1}\EISleg{k}{p}r^{\beta k} = \EISleg{\beta}{p}\sqrt{((-1)^{\frac{1}{2}(p-1)}\pdot p)}. \tag*{14.} \]
The \emph{sign of the square root} remains \emph{undetermined}, as one might expect, and by the nature of the matter cannot be determined by cyclotomy itself. All other ambiguities can easily be cleared up by suitable considerations; but those introduced by radical signs call for quite special investigations, and resolving them is one of the hardest problems in arithmetic. In the case at hand, \emph{Gauss} and \emph{Lejeune Dirichlet} overcame the \Pg{27:272} difficulty by most singular and remarkable arguments, which show the admirable genius of these two famous mathematicians in the brightest light; but their principles, devised as it were for this particular case, seem no longer to apply in other cases.

Second, when $p$ is of the form $3m + 1$, let $\alpha = \frac{1}{3}(p - 1)$, so that $\omega^{\alpha}$ is an imaginary cube root of unity, which we will denote by $\varrho$. In this case formula (12.) gives
\[ \varphi(\tfrac{1}{3}(p - 1), 1)\,\varphi(\tfrac{2}{3}(p - 1), 1) = p. \]
Now the cubes of the two factors on the left can be put in the form
\[ \varphi(\tfrac{1}{3}(p - 1), 1)^3 = \boldsymbol{A} + \boldsymbol{B}\varrho, \qquad \varphi(\tfrac{2}{3}(p - 1), 1)^3 = \boldsymbol{A} + \boldsymbol{B}\varrho^2, \]
where $\boldsymbol{A}$ and $\boldsymbol{B}$ are real integers. On the other hand, we know that the factorizations of $p^3$ (considered as a norm) into complex integers composed of cube roots of unity can all be derived from the factorizations of $p$. For if $p = p_1 p_2$, where $p_1 = a + b\varrho$, $p_2 = a + b\varrho^2$ and $a$, $b$ are integers, we can write only one of the following two factorizations:
\begin{gather*}
p^3 = p_1^3 \times p_2^3, \quad \mathrm{or} \\
p^3 = pp_1 \times pp_2.
\end{gather*}
Now since $\varphi(\frac{1}{3}(p - 1), 1)$ is not itself a complex integer, the first factorization is ruled out, and we must therefore set
\[ \boldsymbol{A} + \boldsymbol{B}\varrho = pp_1, \qquad \boldsymbol{A} + \boldsymbol{B}\varrho^2 = pp_2 \]
from which
\[ \tag*{15.} \EISsum \varrho^{\mathrm{Ind.}k} r^k = \sqrt[3]{(pp_1)}, \qquad \EISsum \varrho^{2\mathrm{Ind.}k} r^k = \sqrt[3]{(pp_2)} \]
follows. The cube roots of course remain undetermined, but we must choose them so that
\[  \sqrt[3]{(pp_1)} \times \sqrt[3]{(pp_2)}\Sic{43}  = p. \]

The ambiguity that comes from not knowing which of the complex numbers in the same group to take for $p_1$ is easily cleared up by considerations we will come to later.

We return now to the general investigation and set ourselves the problem of finding the value of the product
\[ \varphi(\alpha, 1)\,\varphi(\beta, 1), \]
assuming that neither $\alpha$ nor $\beta$ nor their sum \Pg{27:273} $\alpha + \beta$ is divisible by $p - 1$. This value is given by the double series
\[ \EISsum_{k=1}^{k=p-1} \EISsum_{k'=1}^{k'=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k + \beta\,\mathrm{Ind.}\,k'} r^{k+k'} = \boldsymbol{S}. \]
If, as above, we replace $k$ by $k'\sigma$ here, which we may do because for each fixed value of $k'$ the residues of the multiples $k'\sigma$ modulo $p$ coincide with the values of $k$, we get
\[ \boldsymbol{S} = \EISsum_{\sigma=1}^{\sigma=p-1} \EISsum_{k'=1}^{k'=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k' + \alpha\,\mathrm{Ind.}\,\sigma + \beta\,\mathrm{Ind.}\,k'} r^{k'(\sigma+1)}. \]
To sum over $k'$ here, we use the two formulas (5. and 8.). Formula (5.) shows that for $\sigma = p - 1$ the sum over $k'$ vanishes, because it becomes
\[ \varphi(\alpha + \beta, p) = \varphi(\alpha + \beta, 0). \]
For the other values of $\sigma$ we have
\[ \EISsum^{k'} \omega^{(\alpha+\beta)\,\mathrm{Ind.}\,k'} r^{(\sigma+1)k'} = \varphi(\alpha + \beta, \sigma + 1) = \omega^{-(\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)} \varphi(\alpha + \beta, 1), \text{ by (8.).} \]
Thus, since the expression $\varphi(\alpha + \beta, 1)$ no longer contains $\sigma$ and so comes out as a common factor of all the terms, we get
\[ \boldsymbol{S} = \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)} \pdot \varphi(\alpha + \beta, 1). \]
This leads us to the remarkable new fundamental formula:
\[ \frac{\varphi(\alpha, 1)\varphi(\beta, 1)}{\varphi(\alpha + \beta, 1)} = \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)}. \tag*{16.} \]
The expression on the right is obviously a \emph{complex integer,} made up of the roots $\omega$; thus the expression $\dfrac{\varphi(\alpha, 1)\varphi(\beta, 1)}{\varphi(\alpha + \beta, 1)}$ is always equal to a complex integer composed of $(p - 1)$th roots of unity.

Combining the two results (12. and 16.) gives
\begin{gather*}
\frac{\varphi(\alpha, 1)\varphi(\beta, 1)}{\varphi(\alpha + \beta, 1)} \cdot \frac{\varphi(-\alpha, 1)\varphi(-\beta, 1)}{\varphi(-\alpha - \beta, 1)} = \frac{(-1)^{\alpha} p \pdot (-1)^{\beta} p}{(-1)^{\alpha+\beta} p} = \\
\EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)} \times \EISsum \omega^{-\alpha\,\mathrm{Ind.}\,\sigma + (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)}
\end{gather*}
and hence
\[ p = \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)} \times \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{-\alpha\,\mathrm{Ind.}\,\sigma + (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)}. \tag*{17.} \]

We see from this that if $m$ is any divisor of $p - 1$, the prime $p$ can always be factored into a product of two complex integers composed of \Pg{27:274} $m$th roots of unity. We pass from either one to the other by replacing the root by its reciprocal, so that the prime $p$ appears as the \emph{norm} of each.

Applying this formula to the two particular cases in which $p$ is a prime of the form $4n+1$ or $3n+1$, and taking $\alpha$ and $\beta$ to be divisible by $n$ in both cases, we get the following two interesting theorems.

\emph{Theorem}. ``\emph{If $p$ is a prime of the form} $4n+1$, \emph{$i$ denotes the square root} $\sqrt{-1}$\emph{, and we set}
\[ \EISsum_{k=1}^{k=p-2} i^{\mathrm{Ind.}(k^2+k)} = \boldsymbol{A}+\boldsymbol{B}i \]
\emph{then}
\[ p = \boldsymbol{A}^2+\boldsymbol{B}^2.\text{”} \]

\emph{Theorem}. ``\emph{If $p$ is a prime of the form} $3n+1$, \emph{$\varrho$ denotes an imaginary cube root of unity, and we set}
\[ \EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}(k^2+k)} = \boldsymbol{A}+\boldsymbol{B}\varrho \]
\emph{then}
\[ p = \boldsymbol{A}^2-\boldsymbol{A}\boldsymbol{B}+\boldsymbol{B}^2.\text{”} \]

We see that these theorems not only give a new proof that the prime $p$ can be represented by the quadratic forms with determinants $-1$ and $-3$, respectively. They also express the \emph{values of the variables} that give these representations, and that at first sight seem to be very complicated numerical transcendentals, by a remarkably simple analytic formula, from which, if we wish, we can even compute them with great ease.

For $p = 13$, for example, we have
\[ \begin{array}{rcrrrrrrrrrrrr}
k & = & 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11, & 12; \\
\mathrm{Ind.}\,k & = & 0, & 5, & 8, & 10, & 9, & 1, & 7, & 3, & 4, & 2, & 11, & 6; \\
\mathrm{Ind.}(k^2+k) & = & & & & & & & & & & & & \\
\mathrm{Ind.}\,k+\mathrm{Ind.}(k+1) & = & & 5, & 13, & 18, & 19, & 10, & 8, & 10, & 7, & 6, & 13, & 17; \\
\mathrm{Ind.}\,k+\mathrm{Ind.}(k+1) & \equiv & & 1, & 1, & 2, & 3, & 2, & 0, & 2, & 3, & 2, & 1, & 1\;(\mathrm{mod.}\,4)
\end{array} \]
so
\[ \boldsymbol{A}+\boldsymbol{B}i = i^0+4i^1+4i^2+2i^3 = 1+4i-4-2i = -3+2i \]
and thus
\[ 13 = 3^2+2^2 = 9+4;\ \text{as is indeed the case.} \]
\Pg{27:275} The values of $\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k + 1)$, once computed, also serve to find the decomposition
\[ 13 = \boldsymbol{A}^2 - \boldsymbol{A}\boldsymbol{B} + \boldsymbol{B}^2. \]
To do this, just as we found their residues $\mathrm{mod.}\,4$ above, we must now take the residues of the same numbers $\mathrm{mod.}\,3$. These residues are
\[ 2,\; 1,\; 0,\; 1,\; 1,\; 2,\; 1,\; 1,\; 0,\; 1,\; 2 \]
and hence
\[ \boldsymbol{A} + \boldsymbol{B}\varrho = 2 + 6\varrho + 3\varrho^2 = -1 + 3\varrho, \quad 13 = 1 + 1\pdot 3 + 3^2. \]

If $p - 1 = m\alpha$ and $m > 2$, nothing prevents us from setting $\beta = -2\alpha$ in formula (17.), since for this value none of the three numbers $\alpha$, $\beta$, $\alpha + \beta$ is divisible by $p - 1$. The formula then becomes, if for brevity we also set $\omega^\alpha = \zeta$, so that $\zeta$ is a \emph{primitive} $m$th root of unity,
\[ p = \EISsum_{k=1}^{k=p-2} \zeta^{\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k+1)} \times \EISsum_{k=1}^{k=p-2} \zeta^{-[\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k+1)]}. \tag*{18.} \]
We see from this that we can find \emph{all} the decompositions of a given prime $p$ into complex integers by a \emph{single algorithm}, if we compute the \emph{values} of $\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k + 1)$ once and for all for this prime. \emph{From these values} we find in turn all the decompositions corresponding to the different divisors $m$ of $p - 1$: we take the residues of the computed values modulo each divisor and then simply count how often zero occurs among the residues, how often one occurs, how often two occurs, and so on. The counts we find are then the elements of the complex integer composed of $m$th roots of unity. In this way, for example, the table below gives the decompositions of the prime $p = 61$ into products of two complex integers composed of cube, fourth, fifth, and twelfth roots of unity. The same table can also give the decompositions into complex integers composed of fifteenth, twentieth, and sixtieth roots of unity, and thus all the possible decompositions. The symbols $\varrho$, $i$, $\lambda$ denote a primitive cube root, fourth root, and fifth root of unity, in that order.

\begin{EIStable}
\Pg{27:276}\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|c|c|c|c|r||r|r|c|c|c|c|r}
\multicolumn{14}{c}{$p = 61$} \\
\multicolumn{14}{c}{\downbracefill} \\
& & & \multicolumn{4}{c||}{Residues of the numbers} & & & & \multicolumn{4}{c}{Residues of the numbers} \\
$k$ & $\mathrm{Ind.}\,k$ & $\mathrm{Ind.}\,k +{}$ & \multicolumn{4}{c||}{$\mathrm{Ind.}\,k + \mathrm{Ind.}(k+1)\;(\mathrm{mod.}\,m)$} & $k$ & $\mathrm{Ind.}\,k$ & $\mathrm{Ind.}\,k +{}$ & \multicolumn{4}{c}{$\mathrm{Ind.}\,k + \mathrm{Ind.}(k+1)\;(\mathrm{mod.}\,m)$} \\
& & $\mathrm{Ind.}(k+1)$ & \multicolumn{4}{c||}{\downbracefill} & & & $\mathrm{Ind.}(k+1)$ & \multicolumn{4}{c}{\downbracefill} \\
& & & $m = 3$ & $m = 4$ & $m = 5$ & $m = 12$ & & & & $m = 3$ & $m = 4$ & $m = 5$ & $m = 12$ \\
\hline
1 & 0 & & & & & & 31 & 59 & 88 & 1 & 0 & 3 & 4 \\
2 & 1 & 1 & 1 & 1 & 1 & 1 & 32 & 5 & 64 & 1 & 0 & 4 & 4 \\
3 & 6 & 7 & 1 & 3 & 2 & 7 & 33 & 21 & 26 & 2 & 2 & 1 & 2 \\
4 & 2 & 8 & 2 & 0 & 3 & 8 & 34 & 48 & 69 & 0 & 1 & 4 & 9 \\
5 & 22 & 24 & 0 & 0 & 4 & 0 & 35 & 11 & 59 & 2 & 3 & 4 & 11 \\
6 & 7 & 29 & 2 & 1 & 4 & 5 & 36 & 14 & 25 & 1 & 1 & 0 & 1 \\
7 & 49 & 56 & 2 & 0 & 1 & 8 & 37 & 39 & 53 & 2 & 1 & 3 & 5 \\
8 & 3 & 52 & 1 & 0 & 2 & 4 & 38 & 27 & 66 & 0 & 2 & 1 & 6 \\
9 & 12 & 15 & 0 & 3 & 0 & 3 & 39 & 46 & 73 & 1 & 1 & 3 & 1 \\
10 & 23 & 35 & 2 & 3 & 0 & 11 & 40 & 25 & 71 & 2 & 3 & 1 & 11 \\
11 & 15 & 38 & 2 & 2 & 3 & 2 & 41 & 54 & 79 & 1 & 3 & 4 & 7 \\
12 & 8 & 23 & 2 & 3 & 3 & 11 & 42 & 56 & 110 & 2 & 2 & 0 & 2 \\
13 & 40 & 48 & 0 & 0 & 3 & 0 & 43 & 43 & 99 & 0 & 3 & 4 & 3 \\
14 & 50 & 90 & 0 & 2 & 0 & 6 & 44 & 17 & 60 & 0 & 0 & 0 & 0 \\
15 & 28 & 78 & 0 & 2 & 3 & 6 & 45 & 34 & 51 & 0 & 3 & 1 & 3 \\
16 & 4 & 32 & 2 & 0 & 2 & 8 & 46 & 58 & 92 & 2 & 0 & 2 & 8 \\
17 & 47 & 51 & 0 & 3 & 1 & 3 & 47 & 20 & 78 & 0 & 2 & 3 & 6 \\
18 & 13 & 60 & 0 & 0 & 0 & 0 & 48 & 10 & 30 & 0 & 2 & 0 & 6 \\
19 & 26 & 39 & 0 & 3 & 4 & 3 & 49 & 38 & 48 & 0 & 0 & 3 & 0 \\
20 & 24 & 50 & 2 & 2 & 0 & 2 & 50 & 45 & 83 & 2 & 3 & 3 & 11 \\
21 & 55 & 79 & 1 & 3 & 4 & 7 & 51 & 53 & 98 & 2 & 2 & 3 & 2 \\
22 & 16 & 71 & 2 & 3 & 1 & 11 & 52 & 42 & 95 & 2 & 3 & 0 & 11 \\
23 & 57 & 73 & 1 & 1 & 3 & 1 & 53 & 33 & 75 & 0 & 3 & 0 & 3 \\
24 & 9 & 66 & 0 & 2 & 1 & 6 & 54 & 19 & 52 & 1 & 0 & 2 & 4 \\
25 & 44 & 53 & 2 & 1 & 3 & 5 & 55 & 37 & 56 & 2 & 0 & 1 & 8 \\
26 & 41 & 85 & 1 & 1 & 0 & 1 & 56 & 52 & 89 & 2 & 1 & 4 & 5 \\
27 & 18 & 59 & 2 & 3 & 4 & 11 & 57 & 32 & 84 & 0 & 0 & 4 & 0 \\
28 & 51 & 69 & 0 & 1 & 4 & 9 & 58 & 36 & 68 & 2 & 0 & 3 & 8 \\
29 & 35 & 86 & 2 & 2 & 1 & 2 & 59 & 31 & 67 & 1 & 3 & 2 & 7 \\
30 & 29 & 64 & 1 & 0 & 4 & 4 & 60 & 30 & 61 & 1 & 1 & 1 & 1
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\Sub{Number of residues.}

\begin{align*}
&m = 3 \left\{\begin{array}{crrr} \mathrm{Residues} & 0, & 1, & 2 \\ \mathrm{Count} & 20, & 15, & 24 \end{array}\right\}, \quad m = 4 \left\{\begin{array}{crrrr} \mathrm{Residues} & 0, & 1, & 2, & 3 \\ \mathrm{Count} & 17, & 12, & 12, & 18 \end{array}\right\}, \\
&m = 5 \left\{\begin{array}{crrrrr} \mathrm{Residues} & 0, & 1, & 2, & 3, & 4 \\ \mathrm{Count} & 12, & 12, & 6, & 15, & 14 \end{array}\right\}, \\
&m = 12 \left\{\begin{array}{crrrrrrrrrrrr} \mathrm{Residues} & 0, & 1, & 2, & 3, & 4, & 5, & 6, & 7, & 8, & 9, & 10, & 11 \\ \mathrm{Count} & 6, & 6, & 6, & 6, & 5, & 4, & 6, & 4, & 6, & 2, & 0, & 8 \end{array}\right\}
\end{align*}
\Pg{27:277} So the complex integers are
\begin{align*}
m &= 3, \quad 20 + 15\varrho + 24\varrho^2 = -4 - 9\varrho,\\
m &= 4, \quad 17 + 12i - 12 - 18i = 5 - 6i,\\
m &= 5, \quad 12 + 12\lambda + 6\lambda^2 + 15\lambda^3 + 14\lambda^4 = -6\lambda^2 + 3\lambda^3 + 2\lambda^4,\\
m &= 12, \quad 6 + 6i\varrho + 6i^2\varrho^2 + 6i^3\varrho^3 + 5i^4\varrho^4 + 4i^5\varrho^5 + 6i^6\varrho^6 + 4i^7\varrho^7 + 6i^8\varrho^8\\
&\qquad\qquad + 2i^9\varrho^9 + 8i^{11}\varrho^{11} = \varrho(5 + 6i).
\end{align*}

\EISrule

If $\alpha$ is a divisor of $p - 1$ and $p - 1 = m\alpha$, the $m$th power of $\varphi(\alpha, 1)$ is equal to a complex integer composed of $m$th roots of unity. We can now \emph{write down this complex integer directly}. For brevity, let us write in general
\[ \varphi(\alpha, 1) = \psi(\alpha), \quad \EISsum_{k=1}^{k=p-2} \omega^{\alpha\,\mathrm{Ind.}\,k - (\alpha+\beta)\,\mathrm{Ind.}\,(k+1)} = \boldsymbol{S}[\alpha, \beta] \]
then equation (16.) takes the form
\[ \psi(\alpha)\psi(\beta) = \psi(\alpha + \beta)\boldsymbol{S}[\alpha, \beta] \]
for any values of $\alpha$ and $\beta$, provided only that neither of the two numbers themselves nor their sum is divisible by $p - 1$. If we now set in this formula, in turn,
\[ \beta = \alpha, \quad 2\alpha, \quad 3\alpha, \quad \EISdots{4} \quad (n - 1)\alpha \]
multiply all the resulting equations together, and cancel the factors common to both sides, we get
\[ \psi(\alpha)^n = \boldsymbol{S}[\alpha, \alpha]\,\boldsymbol{S}[\alpha, 2\alpha]\,\boldsymbol{S}[\alpha, 3\alpha] \EISdots{4} \boldsymbol{S}[\alpha, (n - 1)\alpha]\,\psi(n\alpha) \tag*{19.} \]
and this formula holds if \emph{none} of the numbers
\[ \alpha, \quad 2\alpha, \quad 3\alpha, \quad \EISdots{4} \quad n\alpha \qquad \text{(\textit{A}.)} \]
is divisible by $p - 1$. In particular, then, if $\alpha$ is a divisor of $p - 1$ and $p - 1 = m\alpha$, we can take $n = m - 1$, and combining (19.) with the formula proved above,
\[ \psi((m - 1)\alpha)\psi(\alpha) = \psi(-\alpha)\psi(\alpha) = (-1)^\alpha p, \]
gives us the following:
\[ \psi(\alpha)^m = (-1)^\alpha p\,\boldsymbol{S}[\alpha, \alpha]\,\boldsymbol{S}[\alpha, 2\alpha]\,\boldsymbol{S}[\alpha, 3\alpha] \EISdots{4} \boldsymbol{S}[\alpha, (m - 2)\alpha]. \]
So if we set $\omega^\alpha = \zeta$, making $\zeta$ a \emph{primitive} $m$th root of unity, then, when $p - 1 = m\alpha$, we have
\begin{align*}
\psi(\alpha)^m &= (-1)^\alpha p \EISsum \zeta^{\mathrm{Ind.}\,k_1 - 2\,\mathrm{Ind.}\,(k_1+1) + \mathrm{Ind.}\,k_2 - 3\,\mathrm{Ind.}\,(k_2+1) + \EISdots{4} + \mathrm{Ind.}\,k_{m-2} - (m-1)\,\mathrm{Ind.}\,(k_{m-2}+1)} \tag*{20.}\\
&= (-1)^\alpha p \EISsum \zeta^{\mathrm{Ind.}\,[k_1 k_2 \EISdots{4} k_{m-2}] - \mathrm{Ind.}\,[(k_1+1)^2 (k_2+1)^3 \EISdots{4} (k_{m-2}+1)^{m-1}]}
\end{align*}
\Pg{27:278} where the summation runs simultaneously over all values of $k_1$, $k_2$, \EISdots{4} $k_{m-2}$ from the series
\[ 1,\ 2,\ 3,\ \EISdots{4}\, p - 2. \]
This formula is remarkable when we consider that it gives directly:

1. all the values of $\psi(\alpha)$, and thus, by replacing $\zeta$ with $\zeta^t$, all the values of $\psi(\alpha t)$ when $\alpha$ is a divisor of $p - 1$; so in general the values of $\varphi(\alpha, 1)$ for every value of $\alpha$, and hence by (8.) the values of all the series $\varphi(\alpha, \beta)$. Hence also

2. all the periods of the roots of the equation $\frac{x^p - 1}{x - 1} = 0$; consequently

3. the solution of all the auxiliary equations, and

4. the complete solution of equation (1.), if, as is usual, we assume the solution of the equation $x^{p-1} = 1$ to be known.

If we set $\alpha = 1$ in formula (19.), we see that all the series $\psi(n)$ can be expressed \emph{rationally} in terms of the \emph{single} series $\psi(1)$, that is, using only $(p - 1)$th roots of unity. Thus, in general, all the series $\varphi(\alpha, \beta)$ can be expressed \emph{rationally} in terms of the \emph{single} series $\varphi(1, 1)$.

We can now find the expression for $\psi(1)$ quite simply. By formula (20.), the power $\psi(1)^{p-1}$ is equal to a complex integer composed of $(p - 1)$th roots of unity. We can easily compute it with the help of the table of indices, and we will denote it by $\boldsymbol{T}$. Now if
\[ p - 1 = a^{\alpha} b^{\beta} c^{\gamma} \EISdots{4} \]
where $a$, $b$, $c$, \EISdots{4} denote \emph{distinct} primes, we can write
\[ \frac{1}{p - 1} = \frac{m}{a^{\alpha}} + \frac{m'}{b^{\beta}} + \frac{m''}{c^{\gamma}} + \EISdots{4} \pm t \]
and then we have
\[ \psi(1) = \sqrt[a^{\alpha}]{\boldsymbol{T}^{m}} \pdot \sqrt[b^{\beta}]{\boldsymbol{T}^{m'}} \pdot \sqrt[c^{\gamma}]{\boldsymbol{T}^{m''}} \EISdots{4}\, \boldsymbol{T}^{\pm t} \tag*{21.} \]
here $m$, $m'$, $m''$, \EISdots{4} $t$ stand for positive integers.

So apart from the radicals appearing here, among whose various values we can choose at will, \emph{no new} radicals appear anywhere in the solution of the equation $\frac{x^p - 1}{x - 1}$; and so every ambiguity disappears.

\Closing{Berlin, February 1844.}

\Paper{E10}{19}{Problems and theorems. Arithmetical theorems}{By Mr.~Gotth. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~281--283 (\emph{Mathematische Werke}, no.~16)}{Crelle 27 (1844)}{Problems and theorems. Arithmetical theorems}%
\leavevmode \Pg{27:281} Letting $\boldsymbol{E}(\varOmega)$ denote \emph{the integer} immediately less than $\varOmega$, I have found the following theorems.

I. If $\boldsymbol{M}$ and $\boldsymbol{N}$ are any two \emph{integers}, the second of which does not divide the first, we have
\[ \boldsymbol{E}\left(\frac{\boldsymbol{M}}{\boldsymbol{N}}\right) = \frac{\boldsymbol{M}}{\boldsymbol{N}} - \frac{1}{2} + \frac{1}{2\boldsymbol{N}} \EISsum_{k=1}^{k=\boldsymbol{N}-1} \sin\frac{2\boldsymbol{M}k\pi}{\boldsymbol{N}} \cot\frac{k\pi}{\boldsymbol{N}}. \]

II. The \emph{least residue} of $\boldsymbol{M}$ modulo $\boldsymbol{N}$ is equal to
\[ \frac{1}{2}\left[\boldsymbol{N} - \EISsum_{k=1}^{k=\boldsymbol{N}-1} \sin\frac{2\boldsymbol{M}k\pi}{\boldsymbol{N}} \cot\frac{k\pi}{\boldsymbol{N}}\right]. \]

III. If $\boldsymbol{M}$ and $\boldsymbol{N}$ are both \emph{odd and relatively prime}, we have
\[ \EISsum_{k=1}^{k=\frac{1}{2}(\boldsymbol{N}-1)} \boldsymbol{E}\left(\frac{k\boldsymbol{M}}{\boldsymbol{N}}\right) = \frac{\boldsymbol{N}^2-1}{8}\cdot\frac{\boldsymbol{M}}{\boldsymbol{N}} - \frac{\boldsymbol{N}-1}{4} - \frac{1}{2\boldsymbol{N}} \EISsum_{k=1}^{k=\frac{1}{2}(\boldsymbol{N}-1)} \frac{\mathrm{tang}\,\frac{k\boldsymbol{M}\pi}{\boldsymbol{N}}}{\mathrm{tang}\,\frac{2k\pi}{\boldsymbol{N}}}. \]

IV. If $p$ is a \emph{prime} and $a$ an \emph{odd} number not divisible by $p$, we have the elegant equation
\[ \EISleg{a}{p} = (-1)^{\boldsymbol{T}}, \quad \text{where} \quad \boldsymbol{T} = \frac{1}{2p}\left\{\frac{(a-2)p^2+2p-a}{4} - \EISsum_{k=1}^{k=\frac{1}{2}(p-1)} \frac{\mathrm{tang}\,k\,\frac{a\pi}{p}}{\mathrm{tang}\,k\,\frac{2\pi}{p}}\right\}. \]

V. If $\boldsymbol{M}$ and $\boldsymbol{N}$ are relatively prime and both $\equiv 1\;(\mathrm{mod.}\,\mu)$, we have
\[ \EISsum_{h=1}^{h=\frac{\boldsymbol{N}-1}{\mu}} \boldsymbol{E}\left(\frac{h\boldsymbol{M}}{\boldsymbol{N}}\right) + \EISsum_{k=1}^{k=\frac{\boldsymbol{M}-1}{\mu}} \boldsymbol{E}\left(\frac{k\boldsymbol{N}}{\boldsymbol{M}}\right) = \frac{(\boldsymbol{M}-1)(\boldsymbol{N}-1)}{\mu^2}. \]

\EISrule

\par\Needspace{5\baselineskip}%
\Pg{27:282}%
\Keep\Sec{Problem. (By the same author.)}{Problem. (By the same author.)}

To derive \emph{Gauss}'s formulas for the finite series from the familiar formula
\[ 1 + 2z + 2z^4 + 2z^9 + 2z^{16} + \mathrm{in\ inf.} = \sqrt{\left(1 + \frac{4z}{1+z^2} + \frac{4z^2}{1+z^4} + \frac{4z^3}{1+z^6} + \mathrm{in\ inf.}\right)}. \]

\EISrule

\Sec{Theorem. (By the same author.)}{Theorem. (By the same author.)}

If $p$ is a prime, then all the coefficients in the expansion of the expression
\[ \frac{1 + z + z^2 + \EISdots{4} + z^{p-1}}{(1-z)^{p-1}} - 1 \]
are divisible by $p$.

\EISrule

\Sec{Theorems. (By the same author.)}{Theorems. (By the same author.)}

1. The function of two variables
\[ \boldsymbol{F}(p, q) = \frac{\mathrm{tang}\,\frac{p\pi}{q}}{\mathrm{tang}\,\frac{2\pi}{q}} + \frac{\mathrm{tang}\,\frac{2p\pi}{q}}{\mathrm{tang}\,\frac{4\pi}{q}} + \EISdots{4} + \frac{\mathrm{tang}\,\frac{\frac{1}{2}(q-1)p\pi}{q}}{\mathrm{tang}\,\frac{(q-1)\pi}{q}} \]
has a remarkable property. If $p$ and $q$ are any two relatively prime odd numbers, then
\[ p\boldsymbol{F}(p, q) + q\boldsymbol{F}(q, p) = -\frac{1}{4\Sic{44}}(p - q)^2. \]

2. Let $\varphi$ and $\psi$ be any two functions of any number of variables, taking only \emph{positive} values for all values of the variables. Let $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$ count the \emph{integer} values of the variables for which the three functions $\varphi$, $\psi$, $\varphi\psi$, respectively, lie below the bound $k$. Then if, for $k = \infty$, $\boldsymbol{K}$ is of order $k^m$ and $\boldsymbol{K}'$ of order $k^n$, $\boldsymbol{K}''$ will be of order
\[ k^{\frac{mn}{m+n}}. \]

3. Let $\varPhi$ be a homogeneous polynomial of the $n$th degree in $n$ variables, with real coefficients, that can be factored into a product of $n$ linear factors. Denote the real linear factors by
\[ \boldsymbol{L}, \quad \boldsymbol{L}', \quad \boldsymbol{L}'' \quad \mathrm{etc.} \]
\Pg{27:283} and the real double factors formed by combining the imaginary factors in pairs by
\[ \boldsymbol{M}, \quad \boldsymbol{M}', \quad \boldsymbol{M}''. \]
If we then subject all these factors, \emph{except one}, to inequalities of the form
\begin{gather*}
a < \boldsymbol{L}^2 < b, \quad a' < \boldsymbol{L}'^2 < b', \quad a'' < \boldsymbol{L}''^2 < b'' \;\; \mathrm{etc.}, \\
c < \boldsymbol{M}' < d, \quad c' < \boldsymbol{M}'' < d' \;\; \mathrm{etc.},
\end{gather*}
where $a$, $a'\,\EISdots{4}$, $b$, $b'\,\EISdots{4}$, $c$, $c'\,\EISdots{4}$, $d$, $d'\,\EISdots{4}$ denote arbitrary positive constants, then the number of integer\Sic{45} values of the variables for which the absolute value of $\varPhi$ lies below the bound $k$ is, for $k = \infty$, of the \emph{same} order of infinity as $k$, and the product $\varrho \EISsum \frac{1}{\varPhi^{1+\varrho}}$ remains finite for $\varrho = 0$.

4. Let $p$ be an odd prime of the form $4n + 1$, let $g$ be any primitive root $\mathrm{mod.}\,p$, and let $a$, $b$, $c$, $d$ count the terms in the series of doubled triangular numbers
\[ 2, \; 6, \; 12, \; 20, \; 30, \; \EISdots{4}\; (p - 2)(p - 1) \]
whose indices are of the forms
\[ 4n, \quad 4n + 1, \quad 4n + 2, \quad 4n + 3, \]
in that order. Then
\[ (a - c)^2 + (b - d)^2 = p. \]

\Closing{Berlin, Feb. 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E11}{20}{Elementary derivation of a remarkable relation between two infinite\Sic{46} products}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~285--288 (\emph{Mathematische Werke}, no.~9)}{Crelle 27 (1844)}{Elementary derivation of a remarkable relation between two infinite products}%
\leavevmode \Pg{27:285} The fruitful principle used in integral calculus to find the values of single definite integrals with the help of double integrals can also be used with success in the theory of series and infinite products. To find relations between series or infinite products, we can start with infinite double series or infinite double products and carry out the summation or multiplication in both orders, taking each index in turn as the first. By this quite elementary route we sometimes reach very remarkable results.

One example, to stand for all, will be enough to show the spirit of the method.

As we know, for every real or imaginary value of $x$ we have
\[
\EISprod \left(1 - \frac{x}{\mu}\right) = \tfrac{1}{2}\left(e^{\frac{1}{2}(x\pi i)} + e^{-\frac{1}{2}(x\pi i)}\right)
\]
when the multiplication on the left runs over all positive and negative \emph{odd} values of the index $\mu$. If we write $\frac{z-q}{p}$ for $x$ in this formula and note that
\[
1 - \frac{z-q}{p\mu} = \left(1 + \frac{q}{p\mu}\right)\left(1 - \frac{z}{p\mu+q}\right),
\]
we get
\[
\EISprod \left(1 + \frac{q}{p\mu}\right) \EISprod \left(1 - \frac{z}{p\mu+q}\right) = \tfrac{1}{2}\left(e^{\frac{z-q}{2p}\pi i} + e^{\frac{q-z}{2p}\pi i}\right)
\]
and hence
\[
\EISprod \left(1 - \frac{z}{p\mu+q}\right) = \frac{e^{\frac{z-q}{2p}\pi i} + e^{\frac{q-z}{2p}\pi i}}{e^{-\frac{q\pi i}{2p}} + e^{+\frac{q\pi i}{2p}}}. \tag*{1.}
\]
Now take the infinite double product
\[
\EISprod \left(1 - \frac{z}{\mu \boldsymbol{A} + \mu' \boldsymbol{A}'}\right) \tag*{2.}
\]
in which the multiplication is to run over all positive and negative \emph{odd} \Pg{27:286} values of the two indices $\mu$ and $\mu'$. The two constants $\boldsymbol{A}$ and $\boldsymbol{A}'$ can be chosen arbitrarily complex, subject, however, to the restriction that the imaginary part of $\frac{\boldsymbol{A}'}{\boldsymbol{A}}$ must not vanish. This restriction is necessary because otherwise the infinite double product would not converge. This is easy to see if we consider that the analytic modulus of the expression
\[
\mu \boldsymbol{A} + \mu' \boldsymbol{A}' = \boldsymbol{A}\left(\mu + \mu'\Sic{48} \frac{\boldsymbol{A}'}{\boldsymbol{A}}\right)
\]
can become arbitrarily small if the imaginary part of $\frac{\boldsymbol{A}'}{\boldsymbol{A}}$ vanishes, or can at least take the same fixed value for infinitely many values of $\mu$ and $\mu'$ if $\frac{\boldsymbol{A}'}{\boldsymbol{A}}$ happens to have a \emph{rational} value. By contrast, for a nonzero value of the imaginary part\Sic{49} of the quotient $\frac{\boldsymbol{A}'}{\boldsymbol{A}}$, this modulus, first, always lies above some nonzero bound and so has a positive minimum, and, second, can lie below any larger bound we choose for only finitely many values of the indices.

With this understood, we can now carry out the multiplication in product (2.) over the one index $\mu$ by setting $p = \boldsymbol{A}$, $q = \mu' \boldsymbol{A}'$ in formula (1.). The infinite double product (2.) thus becomes a single product whose general factor has the form
\[
\frac{e^{\frac{z - \mu' \boldsymbol{A}'}{2\boldsymbol{A}}\pi i} + e^{\frac{\mu' \boldsymbol{A}' - z}{2\boldsymbol{A}}\pi i}}{e^{-\frac{\mu' \boldsymbol{A}' \pi i}{2\boldsymbol{A}}} + e^{\frac{\mu' \boldsymbol{A}' \pi i}{2\boldsymbol{A}}}}.
\]
Here $\mu'$ must take all positive and negative odd values, so let us actually multiply together the factors that correspond to opposite values of the index. This turns the general factor into
\[
\frac{1 + \left(e^{\frac{z\pi i}{\boldsymbol{A}}} + e^{-\frac{z\pi i}{\boldsymbol{A}}}\right) e^{\frac{\mu' \boldsymbol{A}' \pi i}{\boldsymbol{A}}} + e^{\frac{2\mu' \boldsymbol{A}' \pi i}{\boldsymbol{A}}}}{\left(1 + e^{\frac{\mu' \boldsymbol{A}' \pi i}{\boldsymbol{A}}}\right)^2}
\]
but now $\mu'$ is to take only positive values. We thus find the following expression for the infinite double product (2.):
\[
\EISprod \frac{1 + \left(h^2 + \frac{1}{h^2}\right) k^{\mu'} + k^{2\mu'}}{(1 + k^{\mu'})^2} \tag*{3.}
\]
\Pg{27:287} where for brevity we have set $h = e^{\frac{z\pi i}{2\boldsymbol{A}}}$, $k = e^{\frac{\boldsymbol{A}'\pi i}{\boldsymbol{A}}}$, and where the product sign ranges over all positive odd values of $\mu'$.

If we start again from the infinite double product (2.), but carry out the multiplication over the index $\mu'$, we are led, as we can already tell from the symmetry of the product in the two constants $\boldsymbol{A}$ and $\boldsymbol{A}'$, to a result just like (3.), except that $\boldsymbol{A}$ and $\boldsymbol{A}'$ are interchanged. We have, then, the following remarkable relation between two infinite products:
\[ \EISprod\left\{\frac{1+\left(h^2+\frac{1}{h^2}\right)k^{\mu}+k^{2\mu}}{(1+k^{\mu})^2}\right\} = \EISprod\left\{\frac{1+\left(h'^2+\frac{1}{h'^2}\right)k'^{\mu}+k'^{2\mu}}{(1+k'^{\mu})^2}\right\} \tag*{4.} \]
where for brevity we have set
\begin{align*}
h &= e^{\frac{z\pi i}{2\boldsymbol{A}}}, & h' &= e^{\frac{z\pi i}{2\boldsymbol{A}'}},\\
k &= e^{\frac{\boldsymbol{A}'\pi i}{\boldsymbol{A}}}, & k' &= e^{\frac{\boldsymbol{A}\pi i}{\boldsymbol{A}'}},
\end{align*}
and where both products, on the left and on the right, range over all \emph{positive odd} values of $\mu$.

We can proceed in much the same way from the two infinite double products
\[ z\EISprod\left(1-\frac{z}{\lambda \boldsymbol{A}+\lambda' \boldsymbol{A}'}\right) \quad \mathrm{and} \quad \EISprod\left(1-\frac{z}{\lambda \boldsymbol{A}+\mu \boldsymbol{A}'}\right), \tag*{5.} \]
where the two indices $\lambda$ and $\lambda'$ stand for all the even numbers $0$, $\pm 2$, $\pm 4$, and so on, while $\mu$ runs through $\pm 1$, $\pm 3$, $\pm 5$, and so on. In the first of these two products, however, the combination $\lambda = 0$, $\lambda' = 0$ is excluded. Since the calculation is very like the one above for product (2.), it will be enough to write down the results. We get
\begin{align*}
& \boldsymbol{A}\left(h-\frac{1}{h}\right)\EISprod\left\{\frac{1-\left(h^2+\frac{1}{h^2}\right)k^{\lambda}+k^{2\lambda}}{(1-k^{\lambda})^2}\right\} \tag*{6.}\\
& = \boldsymbol{A}'\left(h'-\frac{1}{h'}\right)\EISprod\left\{\frac{1-\left(h'^2+\frac{1}{h'^2}\right)k'^{\lambda}+k'^{2\lambda}}{(1-k'^{\lambda})^2}\right\}
\end{align*}
and
\[ \EISprod\left\{\frac{1-\left(h^2+\frac{1}{h^2}\right)k^{\mu}+k^{2\mu}}{(1-k^{\mu})^2}\right\} = \frac{1}{2}\left(h'+\frac{1}{h'}\right)\EISprod\left\{\frac{1+\left(h'^2+\frac{1}{h'^2}\right)k'^{\lambda}+k'^{2\lambda}}{(1+k'^{\lambda})^2}\right\}. \tag*{7.} \]
\Pg{27:288} The letters $h$, $h'$, $k$, $k'$ stand for exactly the same things here as in equation (4.), and $\lambda$ and $\mu$ take the values
\[ \lambda = 2,\ 4,\ 6\ \mathrm{etc.}; \qquad \mu = 1,\ 3,\ 5\ \mathrm{etc.} \]

By simply dividing the products set out in (2. and 5.), we get the \emph{elliptic functions}. These infinite double products seem all the more important to study because they show at once both the double periodicity of the elliptic functions and the values of the variable at which these functions vanish or become infinite. So here we have a complete picture of the behavior of these important functions. In general, infinite products seem to express the character of a function better than any other expansion.

The investigation here is, by the way, so elementary that it might serve to introduce a beginner to the theory of elliptic functions.

\Closing{Berlin, February 10, 1844.}

\par\Needspace{20\baselineskip}%
\Paper{E12}{21}{Proof of the reciprocity law for cubic residues in the theory of the complex numbers composed of cube roots of unity}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~289--310 (\emph{Mathematische Werke}, no.~10)}{Crelle 27 (1844)}{Proof of the reciprocity law for cubic residues in the theory of the complex numbers composed of cube roots of unity}%
\leavevmode \Pg{27:289} The reciprocity law for quadratic residues, for which the most distinguished mathematicians of earlier times had sought a rigorous proof in vain until \emph{Gauss}, was proved by the famous author of the \emph{Disquisitiones arithmeticae} in \emph{six} entirely different ways. These six proofs, each of which deserves to be called a priceless jewel, now lie before us with their principles, six models waiting to be used in investigations of a higher kind. But the reasoning of this unsurpassed mathematician, who stands quite alone in the greatness of his genius, is so utterly his own and so delicate that even the mere study of it seems granted only to a favored few, while pursuing his ideas further and putting them to use is beset with the greatest difficulties. Nonetheless, the principles laid down in these proofs can no doubt be applied to more difficult investigations of the same kind, and that, after all, is the unmistakable sign of genius: on the paths it takes it not only reaches its goal without fail, it also prepares, on the way, the means to conquer greater difficulties. In examining closely the last and most remarkable proof of the great master and following the train of thought that seems to have led its author to it, we noticed that a series of very general theorems could be drawn from a similar source much closer at hand, theorems that play the same part for residues of higher powers that the familiar reciprocity law plays for quadratic residues.

In the present paper we limit our investigation to cubic residues, and in particular we will prove the beautiful reciprocity law communicated by Mr.~Professor \emph{Jacobi}, which, \Pg{27:290} as far as I know, no one has yet tried to prove. So here, for the first time, more general theorems on residues of higher powers and on divisors of expressions of higher order are derived not by induction but by rigorous deduction, and we venture to hope that number theorists will find this paper of some interest.

The elementary theorems in the theory of \emph{complex} integers of the form
\[ a + b\varrho \]
where $\varrho$ denotes an imaginary \emph{cube root} of unity, have not yet been written down anywhere. Still, since these complex numbers are so closely analogous to what are ordinarily called complex numbers of the form
\[ a + b\sqrt{(-1)}, \]
we think we may assume these theorems known here insofar as they concern the divisibility of the numbers by one another, their decomposition into simple factors, the theory of complex primes, and so on.\footnote{The lack of a complete compendium of \emph{number theory} is keenly felt here.} See also the second paper by \emph{Gauss} on biquadratic residues, in vol.~7 of the \emph{Commentationes Goettingenses rec.}, and the first 5 sections of \emph{Dirichlet}'s \emph{Recherches sur les formes quadratiques à coëfficients et à indéterminées complexes} [Investigations on quadratic forms with complex coefficients and complex indeterminates], in vol.~24 of this journal. In the second section we have set out, as briefly as possible, a few less simple considerations that concern the theory of cubic residues in particular.

\EISrule

\Sec{§~1.}{§ 1}

We begin our investigation with the following lemmas.

\Sub{Lemmas.}

1. ``If $p$ is an odd (real) prime, $r$ an imaginary $p$th root of unity, and we have an equation of the form
\[ \boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{M}r^{p-2} = 0 \]
where $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} $\boldsymbol{M}$ are \emph{rational} numbers, then necessarily
\[ \boldsymbol{A} = \boldsymbol{B} = \boldsymbol{C} = \EISdots{4} = \boldsymbol{M} = 0.\text{”} \]

\leavevmode \Pg{27:291} For if these latter equations did not hold, it would not be \emph{identically} true for every value of $x$ that
\[ \boldsymbol{A} + \boldsymbol{B}x + \boldsymbol{C}x^2 + \EISdots{4} + \boldsymbol{M}x^{p-2} = 0 \]
but rather $x = r$ would be a root of this equation. If we denote the left-hand side of this equation by $\varPhi$, the two equations
\[ \varPhi = 0 \quad \mathrm{and} \quad \frac{x^p - 1}{x - 1} = \boldsymbol{X} = 0 \]
would then have at least one common root. If we look for the greatest common divisor $\varPsi$ of the two polynomials $\varPhi$ and $\boldsymbol{X}$ in the usual way, the nature of the operation itself makes it clear that the coefficients of $\varPsi\Sic{50}$ must be rational. So $\boldsymbol{X}$ would have a rational divisor $\varPsi$; which is absurd (\emph{Disquisitiones Arithm. Art. 341.}).

2. ``If a polynomial in the $p$th roots of unity with integer coefficients is equal to a \emph{rational} number $\mu$, then $\mu$ is necessarily an \emph{integer}.''

Any polynomial of the kind described can be put, with the help of \emph{Newton}'s theorem and the equation $1 + r + r^2 + \EISdots{4} + r^{p-1} = 0$, in the form
\[ a + br + cr^2 + \EISdots{4} + mr^{p-2} = \mu, \]
where $a$, $b$, $c$, \EISdots{4} $m$ are \emph{integers}. Now if $\mu$ is rational, we infer from
\[ a - \mu + br + cr^2 + \EISdots{4} + mr^{p-2} = 0 \]
by the preceding theorem that
\[ a - \mu = 0, \quad b = 0 \quad \mathrm{etc.}: \]
so $\mu$ is equal to the integer $a$, as we had to prove.

The same theorem can also be extended to complex numbers of the form $a + b\varrho$, where $\varrho$ stands for an imaginary cube root of unity, as follows.

3. ``If a polynomial in the $p$th roots of unity whose coefficients are complex integers is equal to the rational complex number $\mu + \nu\varrho$, and this equality holds for both values of the cube root, then $\mu + \nu\varrho$ is necessarily a complex integer.''

For if we put the polynomial in the form
\[ a + a'\varrho + (b + b'\varrho)r + (c + c'\varrho)r^2 + \EISdots{4} + (m + m'\varrho)r^{p-2} \]
where $a$, $a'$, $b$, $b'$ and so on are integers, and set
\begin{align*}
a + br + cr^2 + \EISdots{4} + mr^{p-2} &= \boldsymbol{U}, \\
a' + b'r + c'r^2 + \EISdots{4} + m'r^{p-2} &= \boldsymbol{V},
\end{align*}
\Pg{27:292} then by assumption we have
\[ \boldsymbol{U} + \boldsymbol{V}\varrho = \mu + \nu\varrho, \qquad \boldsymbol{U} + \boldsymbol{V}\varrho^2 = \mu + \nu\varrho^2 \]
so that, on adding and subtracting,
\[ 2\boldsymbol{U} - \boldsymbol{V} = 2\mu - \nu, \quad \boldsymbol{V} = \nu, \quad \mathrm{hence\ also} \quad \boldsymbol{U} = \mu \]
thus, by the preceding theorem, $\mu$ and $\nu$ are integers.

If, then, $\alpha$ and $\beta$ are two complex integers of the form $a + b\varrho$, and $\boldsymbol{W}$ is a polynomial in the $p$th roots of unity with complex integer coefficients, we conclude from an equation of the form
\[ \alpha\boldsymbol{W} = \beta, \]
if it holds independently of the choice of the cube root $\varrho$, that $\beta$ must be \emph{divisible} by $\alpha$. The theorem can also be stated as follows.

4. ``If the value of a polynomial in the $p$th roots of unity whose coefficients are complex integers all divisible by the complex integer $\alpha$ is equal to the complex integer $\beta$, then the congruence
\[ \beta \equiv 0 \;(\mathrm{mod.}\,\alpha) \text{ holds.”} \]

Applying this theorem will be particularly important in what follows.

Besides these simple theorems we will need the following two.

5. ``If $p$ is an odd real prime, then for every number $m$ \emph{not} divisible by $p - 1$ the sum satisfies the congruence
\[ \EISsum_{\sigma=1}^{\sigma=p-1} \sigma^m \equiv 0 \;(\mathrm{mod.}\,p) \]
whereas the same sum is $\equiv -1 \;(\mathrm{mod.}\,p)$ if $m$ is divisible by $p - 1$.''

The second assertion is clear on its own, since for all values of $\sigma$ over which the summation runs we have $\sigma^{p-1} \equiv 1 \;(\mathrm{mod.}\,p)$, and hence also, for every integer $\mu$, $\sigma^{\mu(p-1)} \equiv 1$, so that
\[ \EISsum_{\sigma=1}^{\sigma=p-1} \sigma^{\mu(p-1)} \equiv p - 1 \equiv -1 \;(\mathrm{mod.}\,p). \]

But if $m$ is not divisible by $p - 1$, let $g$ denote any primitive root $\mathrm{mod.}\,p$, and let $\boldsymbol{T}$ denote the value of the sum in question. Then, since $\sigma \equiv g^{\mathrm{Ind.}\,\sigma}$, we obviously have
\[ \boldsymbol{T} \equiv \EISsum_{\sigma=1}^{\sigma=p-1} g^{m\,\mathrm{Ind.}\,\sigma} \quad (\mathrm{mod.}\,p). \]
\Pg{27:293} $\mathrm{Ind.}\,\sigma$ runs through the following values, though in a different order:
\[ 0,\quad 1,\quad 2,\quad 3,\quad \EISdots{4}\; p-2 \]
so we have
\[ \EISsum_{\sigma=1}^{\sigma=p-1} g^{m\,\mathrm{Ind.}\,\sigma} = \EISsum_{k=0}^{k=p-2} g^{mk} = \frac{1-g^{m(p-1)}}{1-g^m} \]
and therefore
\begin{gather*}
\boldsymbol{T} \equiv \frac{1-g^{m(p-1)}}{1-g^m} \;(\mathrm{mod.}\,p) \quad \mathrm{and} \\
(1-g^m)\boldsymbol{T} \equiv 1-g^{m(p-1)} \;(\mathrm{mod.}\,p).
\end{gather*}

The right-hand side of this congruence is divisible by $p$, since $g^{m(p-1)} \equiv 1$ $(\mathrm{mod.}\,p)$. Now $m$ is not divisible by $p-1$, so $1-g^m$ is not divisible by $p$, and we must have
\[ \boldsymbol{T} \equiv 0 \;(\mathrm{mod.}\,p). \]
In particular, then, for every integer $m$ from 1 to $p-2$ we have
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^m \equiv -(p-1)^m \equiv (-1)^{m+1} \;(\mathrm{mod.}\,p). \]

6. ``If $m$ and $n$ are integers $<p-1$ and $>0$, then for the sum we have
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^m(\sigma+1)^n \equiv 0 \;(\mathrm{mod.}\,p) \]
if $m+n<p-1$; on the other hand, we have
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^m(\sigma+1)^n \equiv -\frac{n!}{(m+n-p+1)!(p-1-m)!} \;(\mathrm{mod.}\,p) \]
if $m+n=p-1$ or $m+n>p-1$.''

If we expand the general term by the binomial theorem and write
\[ \sigma^m(\sigma+1)^n = \sigma^{m+n} + n_1\sigma^{m+n-1} + n_2\sigma^{m+n-2} + \mathrm{etc.} \]
where
\begin{gather*}
n_1,\quad n_2 \text{ etc. denote the binomial coefficients} \\
n,\quad \tfrac{1}{2}(n(n-1)) \text{,}
\end{gather*}
we get the double series
\[ \EISsum_{\sigma=1}^{\sigma=p-2}\;\EISsum_{\tau=0}^{\tau=n} n_\tau\,\sigma^{m+n-\tau}. \]

In this double series let us first look at the summation over $\sigma$. If $m+n<p-1$, then all the exponents $m+n-\tau$ are $<p-1$, but $>0$. So in this case, by the \Pg{27:294} fifth lemma, for each fixed value of $\tau$ we have
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^{m+n-\tau} \equiv -(p-1)^{m+n-\tau} \;(\mathrm{mod.}\,p). \]
If, on the other hand, $m+n \geqq p-1$, there is one and only one value of $\tau$ for which $m+n-\tau$ is divisible by $p-1$, namely $m+n-p+1$. For this particular value of $\tau$, the congruence above, which still holds for the other values of $\tau$ in this second case too, must be replaced by the following:
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^{m+n-\tau} \equiv -(p-1)^{m+n-\tau}-1 \;(\mathrm{mod.}\,p). \]
So after discarding multiples of $p$, our double series takes the value
\[ -\EISsum_{\tau=0}^{\tau=n} n_\tau (p-1)^{m+n-\tau} \]
or
\[ -\EISsum_{\tau=0}^{\tau=n} n_\tau (p-1)^{m+n-\tau} - n_{m+n-p+1}, \]
according as $m+n<p-1$ or $m+n \geqq p-1$.

Now, again by the binomial theorem,
\[ \EISsum_{\tau=0}^{\tau=n} n_\tau (p-1)^{m+n-\tau} = (p-1)^m p^n \]
so this is divisible by $p$. Thus, for the series whose value we want, we have in the two cases
\[ \equiv 0 \quad \mathrm{or} \quad \equiv -n_{m+n-p+1}, \quad \text{q.e.d.} \]

\Sec{§~2.}{§ 2}

For any given complex integer $a+b\varrho = l$ taken as modulus, we can divide all the complex integers into partial series, on the principle that we put any two complex numbers in the same series or in different ones according as their difference is or is not divisible by the modulus $l$. If we choose one term arbitrarily from each of these partial series, we get a \emph{complete system of residues} $\mathrm{mod.}\,l$. The \emph{number} of terms in such a system of residues is always equal to the norm of the modulus $= \boldsymbol{N}(l) = (a+b\varrho)(a+b\varrho^2) = a^2-ab+b^2 = p$; this is easy to see from considerations like those used by \emph{Gauss} and \emph{Dirichlet} for the complex numbers of the form $a+b\sqrt{-1}$.

Suppose $l$ is a \emph{complex prime} different from $1-\varrho$ and $1-\varrho^2$, and \Pg{27:295}
\[ \boldsymbol{R}_1, \quad \boldsymbol{R}_2, \quad \EISdots{4} \quad \boldsymbol{R}_{p-1} \tag*{1.} \]
is a complete system of residues for the modulus $l$, \emph{excluding} the term divisible by the modulus. If we multiply all the terms of this system of residues by a complex integer $\boldsymbol{A}$ not divisible by $l$, the multiples
\[ \boldsymbol{A}\boldsymbol{R}_1, \quad \boldsymbol{A}\boldsymbol{R}_2, \quad \EISdots{4} \quad \boldsymbol{A}\boldsymbol{R}_{p-1} \]
again form a system of residues of the same kind as (1.), and each multiple will have a corresponding term in (1.) to which it is congruent. Multiplying, then, we get
\[ \boldsymbol{A}^{p-1}\boldsymbol{R}_1\boldsymbol{R}_2\EISdots{4}\boldsymbol{R}_{p-1} \equiv \boldsymbol{R}_1\boldsymbol{R}_2\EISdots{4}\boldsymbol{R}_{p-1} \;(\mathrm{mod.}\,l) \]
and hence, since the product
\[ \boldsymbol{R}_1\boldsymbol{R}_2 \;\EISdots{4}\; \boldsymbol{R}_{p-1} \]
is not divisible by $l$,
\[ \boldsymbol{A}^{p-1} \equiv 1 \;(\mathrm{mod.}\,l). \tag*{2.} \]

The function $\boldsymbol{A}^{p-1} - 1$, which is thus divisible by $l$ for every value of $\boldsymbol{A}$ not divisible by $l$, factors into the product of three expressions
\[ (\boldsymbol{A}^{\frac{1}{3}(p-1)} - 1)(\boldsymbol{A}^{\frac{1}{3}(p-1)} - \varrho)(\boldsymbol{A}^{\frac{1}{3}(p-1)} - \varrho^2). \tag*{3.} \]

For the same value of $\boldsymbol{A}$, no two of these three expressions can ever both be divisible by $l$, for then the differences $1 - \varrho$, $1 - \varrho^2$ or $\varrho - \varrho^2$ would also have to be divisible by $l$. This cannot be, since $l$ is different from $1 - \varrho$ and $1 - \varrho^2$. Nor can any of these three expressions be divisible by $l$ for more than $\frac{1}{3}(p - 1)$ incongruent values of $\boldsymbol{A}$. So if in the product (3.) we substitute all the terms of the system of residues (1.) for $\boldsymbol{A}$ in turn, each of the three factors will be divisible by $l$ for \emph{exactly} $\frac{1}{3}(p - 1)$ values of $\boldsymbol{A}$. In this way all the terms $\boldsymbol{R}$ of the system of residues (1.) fall into \emph{three} separate classes. For the terms of the first class we have $\boldsymbol{R}^{\frac{1}{3}(p-1)} \equiv 1 \;(\mathrm{mod.}\,l)$; for those of the second, $\boldsymbol{R}^{\frac{1}{3}(p-1)} \equiv \varrho \;(\mathrm{mod.}\,l)$; and for those of the third, $\boldsymbol{R}^{\frac{1}{3}(p-1)} \equiv \varrho^2 \;(\mathrm{mod.}\,l)$; and each class contains exactly $\frac{1}{3}(p - 1)$ terms. The same classification extends to all possible complex integers, in such a way that any two complex integers belong to the same class or to different classes according as they are congruent or not modulo $l$.

By the symbol
\[ \left[\frac{\boldsymbol{A}}{l}\right] \]
we denote one or another of the three complex units \Pg{27:296}
\[ 1, \quad \varrho \quad \mathrm{or} \quad \varrho^2, \]
according as for the complex number $\boldsymbol{A}$ we have
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)}\Sic{51} \equiv 1 \quad \mathrm{or} \quad \equiv \varrho \quad \mathrm{or} \quad \equiv \varrho^2 \;(\mathrm{mod.}\,l), \]
where $l$, as always, denotes a complex prime, and $p$ its norm.

We then have in all cases
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \left[\frac{\boldsymbol{A}}{l}\right] \;(\mathrm{mod.}\,l). \tag*{4.} \]
The \emph{cubic character} of the number $\boldsymbol{A}$ relative to the modulus is the exponent $k$ of $\varrho$ for which
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \varrho^k \;(\mathrm{mod.}\,l) \;\; \mathrm{holds}. \]

Cubic characters that differ by multiples of the number 3 are therefore to be treated as equivalent. The number $\boldsymbol{A}$ has cubic character 0, 1, or 2 relative to the modulus $l$ according as it belongs to the first, second, or third of the classes described above, or, what amounts to the same thing, according as
\[ \left[\frac{\boldsymbol{A}}{l}\right] = 1 \quad \mathrm{or} \quad = \varrho \quad \mathrm{or} \quad = \varrho^2 \;\; \mathrm{holds}. \]

With the notation we have just introduced, we get the following simple theorems at once.

``If $\boldsymbol{A} \equiv \boldsymbol{A}' \;(\mathrm{mod.}\,l)$, then we have
\[ \left[\frac{\boldsymbol{A}}{l}\right] = \left[\frac{\boldsymbol{A}'}{l}\right]. \text{”} \tag*{5.} \]
For from the assumption $\boldsymbol{A} \equiv \boldsymbol{A}'$ it follows at once that $\boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \boldsymbol{A}'^{\frac{1}{3}(p-1)}$.

``All the values of $\boldsymbol{A}$ for which $\left[\frac{\boldsymbol{A}}{l}\right]$ takes the same value are contained in $\frac{1}{3}(p-1)$ linear forms.''

``If $\left[\frac{\boldsymbol{A}}{l}\right] = 1$, then $\boldsymbol{A}$ is a \emph{cubic residue} for the modulus $l$; conversely, if $\boldsymbol{A}$ is a cubic residue for $l$, then necessarily $\left[\frac{\boldsymbol{A}}{l}\right] = 1$.''

The second assertion is the easiest to prove, for if $\boldsymbol{A}$ is a cubic residue for $l$, we have a congruence of the form
\[ \boldsymbol{A} \equiv z^3 \;(\mathrm{mod.}\,l) \]
where $z$ is a complex integer. Raising both sides to the power $\frac{1}{3}(p-1)$, we see from this that
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv z^{p-1} \equiv 1 \;(\mathrm{mod.}\,l) \]
so $\left[\frac{\boldsymbol{A}}{l}\right] = 1$. The converse follows when we consider that \Pg{27:297} the number of terms in the system of residues (1.) that can be cubic residues $\mathrm{mod.}\,l$ is exactly $\frac{1}{3}(p-1)$. Indeed, any three associated complex numbers, such as
\[ \boldsymbol{R}, \quad \varrho\boldsymbol{R}, \quad \varrho^{2}\boldsymbol{R} \]
are incongruent but give the same result when cubed. Conversely, $\boldsymbol{R}^{3} \equiv \boldsymbol{A}^{3}$ necessarily implies that either $\boldsymbol{A} \equiv \boldsymbol{R}$ or $\boldsymbol{A} \equiv \varrho\boldsymbol{R}$ or $\boldsymbol{A} \equiv \varrho^{2}\boldsymbol{R}$. So we see that the number of incongruent cubic residues comes to exactly one third of all the complex numbers that are incongruent to one another (and not divisible by the modulus). Now we have already proved that the equation $\left[\frac{\boldsymbol{R}}{l}\right] = 1$ holds for all cubic residues. So if this equation were also true for even one cubic nonresidue, there would be more than $\frac{1}{3}(p-1)$ roots of the congruence
\[ \boldsymbol{R}^{\frac{1}{3}(p-1)} \equiv 1 \;(\mathrm{mod.}\,l), \]
which is not possible.

``Thus the congruence and the equation
\[ z^{3} \equiv \boldsymbol{A} \;(\mathrm{mod.}\,l), \quad \left[\frac{\boldsymbol{A}}{l}\right] = 1 \tag*{6.} \]
imply each other.''

``The cubic character of a product is equal, apart from multiples of the number 3, to the sum of the cubic characters of the individual factors.''

Indeed, from
\begin{gather*}
(\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\EISdots{4})^{\frac{1}{3}(p-1)} = \boldsymbol{A}^{\frac{1}{3}(p-1)}\pdot\boldsymbol{B}^{\frac{1}{3}(p-1)}\pdot\boldsymbol{C}^{\frac{1}{3}(p-1)}\EISdots{4} \quad \mathrm{and} \\
(\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\EISdots{4})^{\frac{1}{3}(p-1)} \equiv \left[\frac{\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\EISdots{4}}{l}\right], \quad \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \left[\frac{\boldsymbol{A}}{l}\right] \;\mathrm{etc.}\;(\mathrm{mod.}\,l)
\end{gather*}
we get at once
\[ \left[\frac{\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\EISdots{4}}{l}\right] = \left[\frac{\boldsymbol{A}}{l}\right]\left[\frac{\boldsymbol{B}}{l}\right]\left[\frac{\boldsymbol{C}}{l}\right]\EISdots{4} \tag*{7.} \]
and that proves the theorem.

So once we know the cubic characters of all complex \emph{primes,} we can easily find the cubic character of any complex integer.

Here are some particular cases that often come up in working with these symbolic expressions:
\begin{gather*}
\left[\frac{\boldsymbol{A}^{2}}{l}\right] = \left[\frac{\boldsymbol{A}}{l}\right]^{2} = \frac{1}{\left[\frac{\boldsymbol{A}}{l}\right]}, \\
\left[\frac{\boldsymbol{A}^{3m+n}}{l}\right] = \left[\frac{\boldsymbol{A}^{n}}{l}\right] = \left[\frac{\boldsymbol{A}}{l}\right]^{n}.
\end{gather*}

\leavevmode \Pg{27:298} ``If the modulus $l$ is \emph{real}, and hence equal to a real prime of the form $3n + 2$, and $\boldsymbol{A}$ is also \emph{real}, then we always have $\left[\frac{\boldsymbol{A}}{l}\right] = 1$.''

In this case $\boldsymbol{N}(l) = l^2$; on the other hand, the power $\boldsymbol{A}^{\frac{1}{3}(l^2-1)}$ can be written as $(\boldsymbol{A}^{\frac{1}{3}(l+1)})^{l-1}$. Thus, since $\boldsymbol{A}$ is real and $\frac{1}{3}(l+1)$ is an integer, by \emph{Fermat}'s theorem we have $\boldsymbol{A}^{\frac{1}{3}(l^2-1)} \equiv 1 \;(\mathrm{mod.}\,l)$.

``If $a + b\varrho$ is any complex integer and $\alpha + \beta\varrho$ is a complex prime that does not divide $a + b\varrho$, then the relation
\[ \left[\frac{a+b\varrho}{\alpha+\beta\varrho}\right] = \left[\frac{a+b\varrho^2}{\alpha+\beta\varrho^2}\right]^2 = \left[\frac{(a+b\varrho^2)^2}{\alpha+\beta\varrho^2}\right] \tag*{8.} \]
holds.'' For if $p$ denotes the common norm of the two complex primes $\alpha + \beta\varrho$ and $\alpha + \beta\varrho^2$, we get
\begin{align*}
\left[\frac{a+b\varrho}{\alpha+\beta\varrho}\right] = \varrho^k &\equiv (a+b\varrho)^{\frac{1}{3}(p-1)} \;(\mathrm{mod.}\,\alpha+\beta\varrho)\\
&= (a+b\varrho)^{\frac{1}{3}(p-1)} + (m+n\varrho)(\alpha+\beta\varrho)
\end{align*}
and hence, on interchanging $\varrho$ and $\varrho^2$,
\begin{align*}
\varrho^{2k} &= (a+b\varrho^2)^{\frac{1}{3}(p-1)} + (m+n\varrho^2)(\alpha+\beta\varrho^2), \quad \mathrm{hence}\\
\varrho^{2k} &\equiv (a+b\varrho^2)^{\frac{1}{3}(p-1)} \;(\mathrm{mod.}\,\alpha+\beta\varrho^2),\\
\varrho^{k} &\equiv (a+b\varrho^2)^{\frac{2}{3}(p-1)} \;(\mathrm{mod.}\,\alpha+\beta\varrho^2)
\end{align*}
and hence the rest.

Here is a theorem we do not need for what follows, but it is too remarkable to pass over.

``If we arrange the terms of the system of residues (1.) in the following order:
\[ \begin{array}{c|c|c}
\mathrm{I.} & \mathrm{II.} & \mathrm{III.} \\
\boldsymbol{R}_1 & \varrho \boldsymbol{R}_1 & \varrho^2 \boldsymbol{R}_1 \\
\boldsymbol{R}_2 & \varrho \boldsymbol{R}_2 & \varrho^2 \boldsymbol{R}_2 \\
\boldsymbol{R}_3 & \varrho \boldsymbol{R}_3 & \varrho^2 \boldsymbol{R}_3 \\
\vdots & \vdots & \vdots \\
\boldsymbol{R}_{\frac{1}{3}(p-1)} & \varrho \boldsymbol{R}_{\frac{1}{3}(p-1)} & \varrho^2 \boldsymbol{R}_{\frac{1}{3}(p-1)}
\end{array} \tag*{9.} \Sic{52}\]
and let $\alpha$, $\beta$, $\gamma$ denote the numbers of terms in the series
\[ \boldsymbol{A}\boldsymbol{R}_1, \quad \boldsymbol{A}\boldsymbol{R}_2, \quad \boldsymbol{A}\boldsymbol{R}_3, \quad \EISdots{4} \quad \boldsymbol{A}\boldsymbol{R}_{\frac{1}{3}(p-1)} \]
that have congruent numbers in (I.), (II), (III.), respectively, then
\[ \left[\frac{\boldsymbol{A}}{l}\right] = \varrho^{\beta+2\gamma}.\text{”} \tag*{10.} \]

\leavevmode \Pg{27:299} To see that such an arrangement is possible, take any term $\boldsymbol{R}_1$ from (1.) and form its associates $\varrho\boldsymbol{R}_1$, $\varrho^2\boldsymbol{R}_1$. These are obviously incongruent to each other and to $\boldsymbol{R}_1$, so each will have its corresponding term in (1.), different from $\boldsymbol{R}_1$. After striking out these three terms from (1.), take any term $\boldsymbol{R}_2$ from those that remain and form the residues of $\varrho\boldsymbol{R}_2$ and $\varrho^2\boldsymbol{R}_2$. The three new terms so found are distinct from one another and from the previous three. After striking them out, choose $\boldsymbol{R}_3$ from the remaining terms and form the residues of $\varrho\boldsymbol{R}_3$ and $\varrho^2\boldsymbol{R}_3$; the three new terms will be distinct from one another and from all the earlier ones. If we continue in this way, we will at last have exhausted the whole system of residues (1.).

The multiples $\boldsymbol{A}\boldsymbol{R}_1$, $\boldsymbol{A}\boldsymbol{R}_2$ and so on up to $\boldsymbol{A}\boldsymbol{R}_{\frac{1}{3}(p-1)}\Sic{53}$ are all incongruent modulo $l$; but I claim, further, that no two of them can have their residues in the same row of the system of residues (9.). For if they could, there would have to be a congruence of the form $\boldsymbol{A}\boldsymbol{R}_\mu \equiv \varrho^k\boldsymbol{A}\boldsymbol{R}_\nu$, with $k$ not divisible by 3 and $\mu$ and $\nu$ distinct and lying in the series from 1 to $\frac{1}{3}(p-1)$. But since $\boldsymbol{A}$ is not divisible by $l$, it would follow that $\boldsymbol{R}_\mu \equiv \varrho^k\boldsymbol{R}_\nu \;(\mathrm{mod.}\,l)$, which is contrary to the nature of the system of residues (9.). Those multiples of $\boldsymbol{A}$ therefore fall into three groups, according as their residues are of the form
\[ \boldsymbol{R}_\lambda, \quad \boldsymbol{R}_{\lambda'}, \quad \boldsymbol{R}_{\lambda''}, \quad \EISdots{4} \]
or of the form
\[ \varrho\boldsymbol{R}_\mu, \quad \varrho\boldsymbol{R}_{\mu'}, \quad \varrho\boldsymbol{R}_{\mu''}, \quad \EISdots{4} \]
or finally of the form
\[ \varrho^2\boldsymbol{R}_\nu, \quad \varrho^2\boldsymbol{R}_{\nu'}, \quad \varrho^2\boldsymbol{R}_{\nu''}, \quad \EISdots{4}, \]
but in such a way that all the numbers
\[ \boldsymbol{R}_\lambda, \ \boldsymbol{R}_{\lambda'}, \ \boldsymbol{R}_{\lambda''}, \ \EISdots{4}, \quad \boldsymbol{R}_\mu, \ \boldsymbol{R}_{\mu'}, \ \boldsymbol{R}_{\mu''}, \ \EISdots{4}, \quad \boldsymbol{R}_\nu, \ \boldsymbol{R}_{\nu'}, \ \boldsymbol{R}_{\nu''}, \ \EISdots{4} \]
taken together again form the complete series
\[ \boldsymbol{R}_1, \quad \boldsymbol{R}_2, \quad \boldsymbol{R}_3, \quad \EISdots{4} \quad \boldsymbol{R}_{\frac{1}{3}(p-1)}. \]
Hence, since we have denoted the numbers of terms in these groups by $\alpha$, $\beta$, $\gamma$, in that order, we have
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)}\boldsymbol{R}_1\boldsymbol{R}_2\boldsymbol{R}_3 \;\EISdots{4}\; \boldsymbol{R}_{\frac{1}{3}(p-1)} \equiv \varrho^{\beta+2\gamma}\boldsymbol{R}_1\boldsymbol{R}_2\boldsymbol{R}_3 \;\EISdots{4}\; \boldsymbol{R}_{\frac{1}{3}(p-1)} \]
and so, since the product
\[ \boldsymbol{R}_1\boldsymbol{R}_2\boldsymbol{R}_3 \;\EISdots{4}\; \boldsymbol{R}_{\frac{1}{3}(p-1)} \]
is \Pg{27:300} not divisible by the modulus $l$,
\[ \boldsymbol{A}^{\frac{1}{3}(p-1)} \equiv \varrho^{\beta+2\gamma} \;(\mathrm{mod.}\,l) \]
as we had to prove.

\Sec{§~3.}{§ 3}

We now refer back to some formulas proved in an earlier paper (\emph{Contributions to cyclotomy}). Let $p$ be a real prime, let $\omega$ and $r$ denote primitive $(p-1)$th and $p$th roots of unity, in that order, and let Ind. $k$ denote, for a primitive root $g$ of the prime $p$, the number $\mu$ satisfying the congruence $g^{\mu} \equiv k \;(\mathrm{mod.}\,p)$. Setting, just as in the paper cited,
\begin{gather*}
\varphi(\alpha, \beta) = \EISsum_{k=1}^{k=p-1} \omega^{\alpha\,\mathrm{Ind.}\,k}\, r^{\beta k} \quad \mathrm{and} \tag*{1.} \\
\boldsymbol{S}[\alpha, \beta] = \EISsum_{\sigma=1}^{\sigma=p-2} \omega^{\alpha\,\mathrm{Ind.}\,\sigma - (\alpha+\beta)\,\mathrm{Ind.}\,(\sigma+1)} \tag*{2.}
\end{gather*}
we found that
\begin{gather*}
\varphi(\alpha, \beta) = \omega^{-\alpha\,\mathrm{Ind.}\,\beta}\, \varphi(\alpha, 1) \quad \mathrm{and} \tag*{3.} \\
\frac{\varphi(\alpha, 1)\,\varphi(\beta, 1)}{\varphi(\alpha+\beta, 1)} = \boldsymbol{S}[\alpha, \beta] \tag*{4.}
\end{gather*}
when none of the three numbers $\alpha$, $\beta$, and $\alpha+\beta$ is divisible by $p-1$; further, that
\[ \boldsymbol{S}[\alpha, \beta]\, \boldsymbol{S}[-\alpha, -\beta] = p \tag*{5.} \]
and finally, if $\alpha$ is a divisor of $p-1$ and $p-1 = m\alpha$, that
\[ \varphi(\alpha, 1)^{m} = (-1)^{\alpha} p\, \boldsymbol{S}[\alpha, \alpha]\, \boldsymbol{S}[\alpha, 2\alpha] \EISdots{4} \boldsymbol{S}[\alpha, (m-2)\alpha]. \tag*{6.} \]

The proofs given for these formulas were extremely simple and assumed nothing from cyclotomy itself. They rested only on the principle that for every number $m$ not divisible by $p$, the residues of the multiples
\[ m, \quad 2m, \quad 3m, \quad \EISdots{4}\, (p-1)m \]
reproduce the series
\[ 1, \quad 2, \quad 3, \quad \EISdots{4}\, p-1, \]
and on the fact that we can reverse the order of summation in a double series.

Applying these formulas to the particular case in which $p$ is a prime of the form $3n+1$ and $\alpha = \frac{1}{3}(p-1)$, we get from formula (6.), since $\alpha$ is now even and the power $\omega^{\frac{1}{3}(p-1)}$ can be replaced by the imaginary cube root $\varrho$,
\[ \left(\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k}\, r^{k}\right)^{3} = p \EISsum_{\sigma=1}^{\sigma=p-2} \varrho^{\mathrm{Ind.}\,\sigma + \mathrm{Ind.}\,(\sigma+1)} = p(\mu+\nu\varrho) \tag*{7.} \]
\Pg{27:301} and likewise, if we put $\varrho^2$ in place of $\varrho$,
\[
\left(\EISsum_{k=1}^{k=p-1}\varrho^{2\,\mathrm{Ind.}\,k}\,r^k\right)^3 = p\EISsum_{\sigma=1}^{\sigma=p-2}\varrho^{2(\mathrm{Ind.}\,\sigma+\mathrm{Ind.}\,(\sigma+1))} = p(\mu+\nu\varrho^2) \tag*{8.}
\]
here $\mu$ and $\nu$ are real numbers.

Further, in this case (5.) gives
\[
(\mu+\nu\varrho)(\mu+\nu\varrho^2) = p, \tag*{9.}
\]
and (3.) gives
\[
\EISsum_{k=1}^{k=p-1}\varrho^{\mathrm{Ind.}\,k}\,r^{\beta k} = \varrho^{2\,\mathrm{Ind.}\,\beta}\EISsum_{k=1}^{k=p-1}\Sic{54}\varrho^{\mathrm{Ind.}\,k}\,r^k. \tag*{10.}
\]

I now claim that the integers $\mu$ and $\nu$ computed from
\[
\EISsum_{\sigma=1}^{\sigma=p-2}\varrho^{\mathrm{Ind.}\,\sigma+\mathrm{Ind.}\,(\sigma+1)} = \mu+\nu\varrho
\]
always satisfy the two congruences
\[
\mu\equiv 2\;(\mathrm{mod.}\,3), \qquad \nu\equiv 0\;(\mathrm{mod.}\,3). \tag*{11.}
\]
Indeed, if we expand the cube of the series
\[
\EISsum\varrho^{\mathrm{Ind.}\,k}\,r^k,
\]
which is $=p(\mu+\nu\varrho)$, by the multinomial theorem, and separate out of the full expansion the cubes of the individual terms of the series, namely
\[
r^3,\quad r^6,\quad r^9,\quad \EISdots{4}\quad r^{3(p-1)}
\]
the coefficients of all the remaining terms will be divisible by 3, and the sum of these remaining terms will have the form $3\boldsymbol{W}$, where $\boldsymbol{W}$ is a polynomial in the $p$th roots of unity whose coefficients are complex integers. Now since
\[
r^3+r^6+r^9+\EISdots{4}+r^{3(p-1)} = -1,
\]
we have
\[
3\boldsymbol{W} = p\mu+1+p\nu\varrho
\]
and hence, by the \emph{fourth lemma} (§~1),
\[
p\mu+1+p\nu\varrho\equiv 0\;(\mathrm{mod.}\,3).\quad \text{But we have}\quad p\equiv 1\;(\mathrm{mod.}\,3)
\]
so $\mu+1$ and $\nu$ must be divisible by 3.

If we call every complex prime that is $\equiv 2\;(\mathrm{mod.}\,3)$ a \emph{primary} complex prime, then by this definition and what we have just proved, $\mu+\nu\varrho$ and $\mu+\nu\varrho^2$ are primary complex primes.

Obviously every real prime $p$ of the form $3n+1$ can be factored into two primary complex primes \emph{in only one way}, if we count the two factorizations \Pg{27:302} $p = (a + b\varrho)(a + b\varrho^2) = p_1 p_2$ and $p = p_2 p_1$, which differ by a mere permutation, as identical.

Suppose, then, that $p$ has been factored \emph{a priori} as the product $p_1 p_2$ of the two primary complex primes. Then by (9.) $\mu + \nu\varrho$ must coincide with one of the two primes $p_1$ or $p_2$; but whether $\mu + \nu\varrho = p_1$ or $\mu + \nu\varrho = p_2$ depends solely on the choice of the primitive root $g$.

To get definite results independent of the choice of primitive root, let us suppose $g$ is chosen to satisfy the congruence
\[ g^{\frac{1}{3}(p-1)} \equiv \varrho \;(\mathrm{mod.}\,p_1). \tag*{12.} \]
This condition can always be imposed, and exactly half of all primitive roots satisfy it. Indeed, first of all, we can never have $g^{\frac{1}{3}(p-1)} \equiv 1 \;(\mathrm{mod.}\,p_1)$, for then $g^{\frac{1}{3}(p-1)} - 1$ would be divisible by $p_1$, and hence, since the expression is real, by $p_2$ as well, and so by $p$, which contradicts the definition of a primitive root. Thus there are only two possibilities:
\begin{align*}
g^{\frac{1}{3}(p-1)} &\equiv \varrho \;(\mathrm{mod.}\,p_1), \quad \mathrm{or} \tag*{(\textit{A}.)} \\
g^{\frac{1}{3}(p-1)} &\equiv \varrho^2 \;(\mathrm{mod.}\,p_1). \tag*{(\textit{B}.)}
\end{align*}
Since raising both sides of congruences (\emph{A}.) and (\emph{B}.) to the power $p - 2$ gives congruences of the forms (\emph{B}.) and (\emph{A}.) in that order, with only $g^{p-2}$ in place of $g$, and since $g^{p-2}$ is also a primitive root whenever $g$ is, it follows that half of all primitive roots $g$ satisfy congruence (\emph{A}.) and the other half satisfy congruence (\emph{B}.).

Under assumption (12.), for every value of $k$ from 1 to $p - 1$, we have
\begin{align*}
g^{\frac{1}{3}(p-1)\,\mathrm{Ind.}\,k} &\equiv \varrho^{\mathrm{Ind.}\,k} \;(\mathrm{mod.}\,p_1), \quad \mathrm{hence} \\
k^{\frac{1}{3}(p-1)} &\equiv \varrho^{\mathrm{Ind.}\,k} \;(\mathrm{mod.}\,p_1), \tag*{13.} \\
\varrho^{\mathrm{Ind.}\,k} &= \left[\frac{k}{p_1}\right]. \tag*{14.}
\end{align*}

I now claim that under the assumption made in (12.) we must have
\[ \EISsum_{\sigma=1}^{\sigma=p-2} \varrho^{\mathrm{Ind.}\,\sigma + \mathrm{Ind.}\,(\sigma+1)} = p_1, \]
and that it is \emph{not} possible for the same sum to be $= p_2$.

Since there are only the two values $p_1$ and $p_2$ to choose from, we have only to show that the value $p_2$ is inadmissible. By \Pg{27:303} equation (13.) we have
\[
\tag*{15.} \EISsum_{\sigma=1}^{\sigma=p-2} \varrho^{\mathrm{Ind.}\,\sigma+\mathrm{Ind.}\,(\sigma+1)} \equiv \EISsum_{\sigma=1}^{\sigma=p-2} \sigma^{\frac{1}{3}(p-1)}(\sigma+1)^{\frac{1}{3}(p-1)} \;(\mathrm{mod.}\,p_1).
\]
The series on the right is exactly of the form we considered in the sixth lemma of the first section. Here $m = \frac{1}{3}(p-1)$, $n = \frac{1}{3}(p-1)$, and $m+n = \frac{2}{3}(p-1) < p-1$. By that theorem, then, the value of the series on the right-hand side of congruence (15.) is divisible by $p$, and hence certainly by $p_1$. From this, by (15.), it follows that
\[
\EISsum_{\sigma=1}^{\sigma=p-2} \varrho^{\mathrm{Ind.}\,\sigma+\mathrm{Ind.}\,(\sigma+1)} \equiv 0 \;(\mathrm{mod.}\,p_1).
\]
Now if, contrary to the claim, this series were $= p_2$, then $p_2$ would be divisible by $p_1$, which is impossible, since $p_2$ is a complex prime and is not associated to $p_1$. Hence the series is necessarily $= p_1$.

Now that we have satisfied ourselves that the claim above is correct, let us replace $\varrho^{\mathrm{Ind.}\,k}$ in formulas (7.) and (10.) by the symbolic notation of equation (14.). This gives
\begin{gather*}
\tag*{16.} \left(\EISsum_{k=1}^{k=p-1} \left[\frac{k}{p_1}\right] r^k\right)^3 = p p_1 \quad \mathrm{and} \\
\tag*{17.} \EISsum \left[\frac{k}{p_1}\right] r^{\beta k} = \left[\frac{\beta^2}{p_1}\right] \EISsum \left[\frac{k}{p_1}\right] r^k \left\{\begin{array}{l} k = 1 \;\; \mathrm{to} \\ k = p-1 \end{array}\right\}
\end{gather*}
and there is nothing in either result to recall the choice of a primitive root.

With these preparations we can now turn to the main subject of this paper.

\par\Needspace{15\baselineskip}%
\Sec{§~4.}{§ 4}

\Keep\Sub{Proof of the cubic reciprocity theorem.}

\Keep\Sec{Fundamental theorem.}{Fundamental theorem.}

\emph{``If $l$ and $l'$ are any two primary complex primes with different norms} (so that $l \equiv l' \equiv 2 \;(\mathrm{mod.}\,3)$), \emph{then the cubic character of the first relative to the second is always equal to the cubic character of the second relative to the first; or in symbols, we always have}
\[
\left[\frac{l}{l'}\right] = \left[\frac{l'}{l}\right]\text{.”}
\]

\par\Needspace{5\baselineskip}%
\Pg{27:304}%
\Keep\Sec{Proof.}{Proof.}

All primary complex primes fall into two large classes. Primes of the first class are \emph{one-term} and coincide with the real primes of the form $3n + 2$; their norm is the square of the prime. Primes of the second class are \emph{two-term} and arise when the real primes of the form $3n + 1$ are factored into their two primary complex prime factors; the real prime of the form $3n + 1$ then appears as the common norm of its two complex prime factors.\footnote{Thus, for example, we have $7 = (2 + 3\varrho)(2 + 3\varrho^2)$, $13 = (-1 + 3\varrho)(-1 + 3\varrho^2)$, $19 = (5 + 3\varrho)(5 + 3\varrho^2)$, and so on. Thus $\begin{array}{lll} 2 + 3\varrho, & -1 + 3\varrho, & 5 + 3\varrho \\ 2 + 3\varrho^2, & -1 + 3\varrho^2, & 5 + 3\varrho^2 \end{array}$, etc., are primary complex primes of the second class, while 2, 5, 11, 17, etc., are primary complex primes of the first class.}

So when the question, as it is here, is the cubic character of each of two primary complex primes relative to the other, we must distinguish three cases.

I. When both primes are one-term.

II. When one prime is one-term and the other two-term; and finally:

III. When both primes are two-term.

\Sec{Proof of the first case.}{Proof of the first case.}

If $p$ and $q$ are two real primes of the form $3n + 2$, then by §~2 we have
\[ \left[\frac{p}{q}\right] = 1 \quad \mathrm{and} \quad \left[\frac{q}{p}\right] = 1 \]
and so certainly
\[ \left[\frac{p}{q}\right] = \left[\frac{q}{p}\right]. \quad (\text{First case.}) \]

\Sec{Proof of the second case.}{Proof of the second case.}

Let $p$ be a real prime of the form $3n + 1$ and $q$ a real prime of the form $3n + 2$; let $p_1$ and $p_2$ be the two primary complex primes into which $p$ can be factored, so that $p = p_1 p_2$.

If we set
\[ \EISsum \Sic{55}\left[\frac{k}{p_1}\right] r^k = \boldsymbol{T}, \qquad \EISsum \left[\frac{k}{p_1}\right] r^{\beta k} = \boldsymbol{T}_\beta, \]
the sums running from $k = 1$ to $k = p - 1$, and \Pg{27:305} here take $\beta = q^2$, then by (16.) and (17.) of the preceding section we have
\begin{gather*}
\boldsymbol{T}^3 = pp_1, \tag*{(\textit{A}.)}\\
\boldsymbol{T}_{q^2} = \left[\frac{q}{p_1}\right] \boldsymbol{T}. \tag*{(\textit{B}.)}
\end{gather*}
Raising formula (\emph{A}.) to the power $\frac{1}{3}(q^2 - 1)$ gives
\[ \boldsymbol{T}^{q^2-1} = (pp_1)^{\frac{1}{3}(q^2-1)}. \tag*{(\textit{C}.)} \]
Now if we multiply (\emph{C}.) by $\boldsymbol{T}^3$ and (\emph{B}.) by $\boldsymbol{T}^2$ and subtract the second result from the first, we get
\[ \boldsymbol{T}^2(\boldsymbol{T}^{q^2} - \boldsymbol{T}_{q^2}) = \boldsymbol{T}^3\pdot\left\{(pp_1)^{\frac{1}{3}(q^2-1)} - \left[\frac{q}{p_1}\right]\right\} \tag*{(\textit{D}.)} \]
and if in this equation we use (\emph{A}.) to replace $\boldsymbol{T}^3$ by $pp_1$,
\[ \boldsymbol{T}^2(\boldsymbol{T}^{q^2} - \boldsymbol{T}_{q^2}) = pp_1\left\{(pp_1)^{\frac{1}{3}(q^2-1)} - \left[\frac{q}{p_1}\right]\right\}. \tag*{(\textit{E}.)} \]
If we expand the power $\boldsymbol{T}^{q^2}$ by the multinomial theorem, all its terms are divisible by $q$ except those that represent the $q^2$th powers of the individual terms of $\boldsymbol{T}$ itself, namely the terms of the form
\[ \left(\left[\frac{k}{p_1}\right] r^k\right)^{q^2} = \left[\frac{k}{p_1}\right]^{q^2} r^{q^2k} = \left[\frac{k}{p_1}\right] r^{q^2k}. \]
But these are precisely the terms that make up the series
\[ \boldsymbol{T}_{q^2}; \]
so all the terms of the difference
\[ \boldsymbol{T}^{q^2} - \boldsymbol{T}_{q^2} \]
and hence all the terms of the expanded left-hand side of (\emph{E}.) are divisible by $q$. From (\emph{E}.), then, by the fourth lemma (§~1), we infer the congruence
\[ pp_1\cdot\left\{(pp_1)^{\frac{1}{3}(q^2-1)} - \left[\frac{q}{p_1}\right]\right\} \equiv 0 \;(\mathrm{mod.}\,q) \]
and hence, since the factor $pp_1$ is not divisible by $q$,
\[ (pp_1)^{\frac{1}{3}(q^2-1)} \equiv \left[\frac{q}{p_1}\right] \;(\mathrm{mod.}\,q). \tag*{(\textit{F}.)} \]
If we put this congruence into the symbolic notation, it gives
\[ \left[\frac{pp_1}{q}\right] = \left[\frac{q}{p_1}\right] \]
and hence, since
\begin{gather*}
\left[\frac{pp_1}{q}\right]  = \left[\frac{p}{q}\right]\left[\frac{p_1}{q}\right]  \quad \mathrm{and} \quad \left[\frac{p}{q}\right] = 1,\\
\left[\frac{p_1}{q}\right] = \left[\frac{q}{p_1}\right]. \quad \text{(Second case.)}
\end{gather*}

\par\Needspace{5\baselineskip}%
\Pg{27:306}%
\Keep\Sec{Proof of the third case.}{Proof of the third case.}

Let $p$ and $q$ be two distinct real primes of the form $3n + 1$; let both be factored into their primary complex primes, namely
\[
p = p_1 p_2, \qquad q = q_1 q_2
\]
so that $p_1$, $p_2$, $q_1$, $q_2$ are two-term primary complex primes.

If we set again, as above,
\[
\EISsum \left[\frac{k}{p_1}\right] r^k = \boldsymbol{T}, \qquad \EISsum \left[\frac{k}{p_1}\right] r^{\beta k} = \boldsymbol{T}_\beta
\]
with the sums again running from $k = 1$ to $k = p - 1$, but this time take $\beta = q$, then by (16.) and (17.) (§~3) we have
\begin{gather*}
\boldsymbol{T}^3 = p p_1 \quad \mathrm{and} \tag*{(\textit{A}.)} \\
\boldsymbol{T}_q = \left[\frac{q^2}{p_1}\right] \boldsymbol{T}. \tag*{(\textit{B}.)}
\end{gather*}
Raising equation (\emph{A}.) to the power $\frac{1}{3}(q - 1)$ gives
\[
\boldsymbol{T}^{q-1} = (p p_1)^{\frac{1}{3}(q-1)}. \tag*{(\textit{C}.)}
\]
If we multiply (\emph{C}.) by $\boldsymbol{T}^3$ and (\emph{B}.) by $\boldsymbol{T}^2$ and subtract, we get
\[
\boldsymbol{T}^2(\boldsymbol{T}^q - \boldsymbol{T}_q) = \boldsymbol{T}^3 \left\{(p p_1)^{\frac{1}{3}(q-1)} - \left[\frac{q^2}{p_1}\right]\right\} \tag*{(\textit{D}.)}
\]
hence, putting the value $p p_1$ for $\boldsymbol{T}^3$ on the right,
\[
\boldsymbol{T}^2(\boldsymbol{T}^q - \boldsymbol{T}_q) = p p_1 \left\{(p p_1)^{\frac{1}{3}(q-1)} - \left[\frac{q^2}{p_1}\right]\right\}. \tag*{(\textit{E}.)}
\]
If we expand the expression on the left by the multinomial theorem, we readily see that the coefficients of all its terms are divisible by $q$. We infer from this, by the fourth lemma (§~1), that the congruence
\[
p p_1 \left\{(p p_1)^{\frac{1}{3}(q-1)} - \left[\frac{q^2}{p_1}\right]\right\} \equiv 0 \;(\mathrm{mod.}\,q)
\]
holds, or, since $p p_1$ is relatively prime to the modulus $q$,
\[
(p p_1)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_1}\right] \;(\mathrm{mod.}\,q). \tag*{(\textit{F}.)}
\]
Since the expression $(p p_1)^{\frac{1}{3}(q-1)} - \left[\frac{q^2}{p_1}\right]$ is thus divisible by $q$, and $q = q_1 q_2$, that same expression is certainly divisible by $q_1$ and by $q_2$ separately. Congruence (\emph{F}.) therefore splits into the following two:
\begin{gather*}
(p p_1)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_1}\right] \;(\mathrm{mod.}\,q_1), \tag*{(\textit{G}.)} \\
(p p_1)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_1}\right] \;(\mathrm{mod.}\,q_2). \tag*{(\textit{H}.)}
\end{gather*}
\Pg{27:307} From these two congruences and the ones we get from them by interchanging $p_1$ and $p_2$, namely
\begin{gather*}
(pp_2)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_2}\right] \;(\mathrm{mod.}\,q_1) \quad \mathrm{and} \tag*{(\textit{I}.)}\\
(pp_2)^{\frac{1}{3}(q-1)} \equiv \left[\frac{q^2}{p_2}\right] \;(\mathrm{mod.}\,q_2), \tag*{(\textit{K}.)}
\end{gather*}
we draw the following equations:
\begin{gather*}
\left[\frac{pp_1}{q_1}\right] = \left[\frac{pp_1}{q_2}\right] = \left[\frac{q^2}{p_1}\right] = \left[\frac{q}{p_2}\right], \tag*{($\alpha$.)}\\
\left[\frac{pp_2}{q_1}\right] = \left[\frac{pp_2}{q_2}\right] = \left[\frac{q^2}{p_2}\right] = \left[\frac{q}{p_1}\right]. \tag*{($\beta$.)}
\end{gather*}
Now let us interchange the real primes $p$ and $q$. We can obviously do this, since $p$ and $q$ are both of the form $3n + 1$, and throughout the investigation we could just as well have taken $q$ as $p$ for the initial prime. Then $p_1$ and $q_1$, as well as $p_2$ and $q_2$, must in turn be interchanged. Equations ($\alpha$.) and ($\beta$.) give us two more in this way:
\begin{gather*}
\left[\frac{qq_1}{p_1}\right] = \left[\frac{qq_1}{p_2}\right] = \left[\frac{p^2}{q_1}\right] = \left[\frac{p}{q_2}\right], \tag*{($\gamma$.)}\\
\left[\frac{qq_2}{p_1}\right] = \left[\frac{qq_2}{p_2}\right] = \left[\frac{p^2}{q_2}\right] = \left[\frac{p}{q_1}\right]. \tag*{($\delta$.)}
\end{gather*}
Multiplying equation ($\beta$.) by $\left[\frac{q_1}{p_1}\right]$ gives
\[
\left[\frac{pp_2}{q_1}\right]\left[\frac{q_1}{p_1}\right] = \left[\frac{q}{p_1}\right]\left[\frac{q_1}{p_1}\right] = \left[\frac{qq_1}{p_1}\right].
\]
But by ($\gamma$.) we have
\[
\left[\frac{qq_1}{p_1}\right] = \left[\frac{p^2}{q_1}\right], \quad \mathrm{hence} \quad \left[\frac{pp_2}{q_1}\right]\left[\frac{q_1}{p_1}\right] = \left[\frac{p^2}{q_1}\right] = \left[\frac{pp_2}{q_1}\right]\left[\frac{p_1}{q_1}\right]
\]
so when we cancel the common factor
\[
\left[\frac{pp_2}{q_1}\right]
\]
from both sides, we get
\[
\left[\frac{q_1}{p_1}\right] = \left[\frac{p_1}{q_1}\right]. \quad \text{(Third case.)}.
\]

This proves, for all cases, the cubic reciprocity law that holds between any two primary complex primes $a + b\varrho$.

Since $-1$ is a cubic residue for every modulus, as $(-1)^3 = -1$, we have $\left[\frac{-1}{l}\right] = 1$ and $\left[\frac{-1}{l'}\right] = 1$, and hence \Pg{27:308}
\[ \left[\frac{-l\Sic{56}}{l'}\right] = \left[\frac{l}{l'}\right], \qquad \left[\frac{-l'}{l}\right] = \left[\frac{l'}{l}\right] \]
and since the sign of the modulus itself is obviously immaterial, we see that the condition imposed above in the reciprocity law, that $l$ and $l'$ be primary, need not be retained. We need only require that
\[ l \equiv \pm 1 \;(\mathrm{mod.}\,3) \quad \mathrm{and} \quad l' \equiv \pm 1 \;(\mathrm{mod.}\,3), \]
so that for any two complex primes in which the coefficient of $\varrho$ is divisible by 3 and whose norms are different, the equation
\[ \left[\frac{l}{l'}\right] = \left[\frac{l'}{l}\right] \]
holds.

\EISrule

The consequences we can draw from this remarkable theorem are very numerous. It follows at once that all the complex prime divisors of expressions of the form
\[ z^3 - l \]
where $z$ denotes an indeterminate\Sic{57} complex integer, are contained in certain linear forms, that is, are terms of complex arithmetic progressions whose initial terms are complex integers and whose common difference is $l$.

Thus, for example, the divisors of the expression
\[ z^3 - (2 + 3\varrho) \]
are contained in the two forms
\[ (2 + 3\varrho)(m + n\varrho) + 1, \qquad (2 + 3\varrho)(m + n\varrho) - 1 \]
where $m$ and $n$ stand for all possible real integers.

The same theorem can also easily be extended to composite numbers, that is, in general to expressions of the form
\[ z^3 - \boldsymbol{D} \]
where $\boldsymbol{D}$ denotes any given complex integer, in just the same way as for quadratic residues in the real theory.

The beautiful extension that Professor \emph{Jacobi} gave to \emph{Legendre}'s symbol can also be applied to the expressions $\left[\frac{\boldsymbol{A}}{l}\right]$, which up to now have been assigned a meaning only when $l$ was a prime number \Pg{27:309}. Suppose
\[ \boldsymbol{L} = l l' l'' \EISdots{4} \]
where $l, l', l'', \EISdots{4}$ represent equal or unequal complex primes. Let the definition of the generalized symbol
\[ \left[\frac{\boldsymbol{A}}{\boldsymbol{L}}\right], \]
where $\boldsymbol{A}$ and $\boldsymbol{L}$ are relatively prime to each other, be established by the following equation:
\[ \left[\frac{\boldsymbol{A}}{\boldsymbol{L}}\right] = \left[\frac{\boldsymbol{A}}{l}\right]\left[\frac{\boldsymbol{A}}{l'}\right]\left[\frac{\boldsymbol{A}}{l''}\right]\EISdots{4} \]
Then if $\boldsymbol{L}$ and $\boldsymbol{L}'$ are any two complex integers for which the coefficients of $\varrho$ are divisible by 3 and whose norms are relatively prime to each other, one has, just as for primes,
\[ \left[\frac{\boldsymbol{L}}{\boldsymbol{L}'}\right] = \left[\frac{\boldsymbol{L}'}{\boldsymbol{L}}\right]. \]
For one can always set
\begin{align*}
\boldsymbol{L} &= l_1 l_2 l_3 \EISdots{4} l_m = \EISprod l_\sigma \quad \mathrm{and} \\
\boldsymbol{L}' &= l'_1 l'_2 l'_3 \EISdots{4} l'_n = \EISprod l'_\tau
\end{align*}
where $l_1$ etc., $l'_1$ etc. are complex primes and all $\equiv \pm 1 \;(\mathrm{mod.}\,3)$, and where none of the norms of the $l$ is identical with any of the norms of the $l'$. Then, by the definition, by a theorem proved in §~2, and by the fundamental theorem, one has
\[ \left[\frac{\boldsymbol{L}}{\boldsymbol{L}'}\right] = \EISprod^{\tau}\left[\frac{\boldsymbol{L}}{l'_\tau}\right] = \EISprod^{\tau}\EISprod^{\sigma}\left[\frac{l_\sigma}{l'_\tau}\right] = \EISprod^{\tau}\EISprod^{\sigma}\left[\frac{l'_\tau}{l_\sigma}\right] = \EISprod^{\sigma}\left[\frac{\boldsymbol{L}'}{l_\sigma}\right] = \left[\frac{\boldsymbol{L}'}{\boldsymbol{L}}\right], \]
\begin{center}
q.e.d.
\end{center}

All these theorems form the foundation of one of the most beautiful theories in higher arithmetic, namely the theory of divisors of expressions of the form
\[ x^3 + \boldsymbol{D}\boldsymbol{D}'y^3 + \boldsymbol{D}\boldsymbol{D}''z^3 - 3\boldsymbol{D}xyz \]
where $\boldsymbol{D}$, $\boldsymbol{D}'$, $\boldsymbol{D}''$ are given complex integers, $\boldsymbol{D}'\boldsymbol{D}'' = \boldsymbol{D}$, and $x$, $y$, $z$ are indeterminate complex integers. We have investigated these expressions and will have the honor of setting out that work later.

An important complement to this theory is the theorem that each of the linear forms containing the divisors actually represents infinitely many primes, or, more generally, that every arithmetic progression \Pg{27:310} whose initial term and common difference are complex integers $a + b\varrho$ with no common divisor contains infinitely many complex primes. This theorem can be proved with the help of the beautiful \emph{principles of Dirichlet}. The series we need to use in this investigation, which also appear when we determine the number of quadratic forms in the theory of these complex numbers, are connected with the division of the elliptic functions that consist of infinite double products of the form
\[ \EISprod\left(1 - \frac{x}{\lambda + \lambda'\varrho}\right) \]
just as the corresponding series in the theory of the numbers $a + b\sqrt{-1}$ depend on the division of the lemniscate. The division of the elliptic functions just mentioned can be carried out \emph{algebraically}, that is, the roots of the equations on which the division depends can be expressed by radicals.

\Closing{Berlin, March 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E13}{22}{On the number of quadratic forms in the different complex theories}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~311--316 (\emph{Mathematische Werke}, no.~12)}{Crelle 27 (1844)}{On the number of quadratic forms in the different complex theories}%
\leavevmode \Pg{27:311} In an earlier note we stated the theorem that, in the theory of complex numbers composed of cube roots of unity, the number of quadratic forms for a real determinant $+\boldsymbol{D}$ is half the product of the numbers of forms for the two determinants
\[ +\boldsymbol{D} \quad \mathrm{and} \quad -3\boldsymbol{D} \]
in the real theory.\footnote{The cases in which $\boldsymbol{D}$ is a square are of course excluded.}

In \emph{general}, that is, for any complex determinant, finding the number of forms for these complex numbers depends on the \emph{division} of those elliptic functions that are quotients of infinite double products of the form
\[ \EISprod \left(1 - \frac{x}{\lambda + \lambda'\varrho}\right), \]
where $\varrho$ is an imaginary cube root of unity and $\lambda$, $\lambda'$ denote indices. (Cf.~\emph{Remarks on the elliptic and Abelian transcendental functions}.)

The theorem above concerned \emph{positive} determinants; negative determinants behave quite differently in this theory. For these determinants the following theorem holds:

``For a negative determinant $-\boldsymbol{D}$, where $\boldsymbol{D}$ is real and positive, the number of inequivalent quadratic forms in the theory of numbers $a + b\varrho$ is equal to the full product, or to half the product, of the numbers of forms for the two determinants
\[ -\boldsymbol{D} \quad \mathrm{and} \quad 3\boldsymbol{D} \]
in the real theory, according as the indeterminate equation
\[ \boldsymbol{D}t^2 - 3u^2 = 1 \]
is or is not solvable in real integers''.\footnote{The cases in which $3\boldsymbol{D}$ is a square are excluded.}

\leavevmode \Pg{27:312} To find these remarkable results I needed, in particular, the following lemma on the number of complex numbers with one and the same real number as norm. By \emph{dissimilar} complex numbers I mean numbers that cannot be obtained from one another by multiplication by
\[ \pm 1, \quad \pm\varrho \quad \mathrm{or} \quad \pm\varrho^2. \]

``If $\boldsymbol{M}$ is any given positive integer and $m$ is the general term of the list of all its divisors, including 1 and $\boldsymbol{M}$, then the series
\[ \EISsum\EISleg{-3}{m}, \]
where $\EISleg{-3}{m} = 0$, 1, or $-1$ according as the divisor $m$ is of the form $3n$, $3n+1$, or $3n-1$, gives the number of dissimilar complex integers with norm $\boldsymbol{M}$.''

This theorem can be derived directly from the elements of the theory of complex numbers $a+b\varrho$.

Let $\boldsymbol{N}(a+b\varrho)$ denote the norm of the complex number $a+b\varrho$; and let

$\mu$ range over all possible dissimilar complex integers;

$\lambda$ over all dissimilar complex primes;

$\boldsymbol{M}$ over all positive (real) integers;

$\boldsymbol{L}$ over all positive real primes, and among them

$\boldsymbol{P}$ the primes $3n+1$,

$\boldsymbol{Q}$ the primes $3n+2$.

Obviously every complex number $\mu$ can be put in the form
\[ \mu = \lambda_1^{\alpha}\lambda_2^{\beta}\EISdots{4} \]
in one and only one way; thus
\[ \EISsum^{\mu}\frac{1}{\boldsymbol{N}(\mu)^s} = \EISsum\frac{1}{\boldsymbol{N}(\lambda_1^{\alpha}\lambda_2^{\beta}\EISdots{4})^s} = \EISprod^{\lambda}\EISsum_{\alpha=0}^{\alpha=\infty}\frac{1}{\boldsymbol{N}(\lambda)^{\alpha s}} = \EISprod^{\lambda}\frac{1}{1-\frac{1}{\boldsymbol{N}(\lambda)^s}} = \boldsymbol{S}. \]
Now $\boldsymbol{N}(\lambda)$ obviously takes the following real values:

1) The number 3,

2) The squares of all real primes $3n+2=\boldsymbol{Q}$,

3) All real primes $3n+1=\boldsymbol{P}$, but each \emph{twice}; consequently we have
\[ \boldsymbol{S} = \frac{1}{1-\frac{1}{3^s}}\EISprod\frac{1}{1-\frac{1}{\boldsymbol{Q}^{2s}}}\left(\EISprod\frac{1}{1-\frac{1}{\boldsymbol{P}^s}}\right)^2. \]
\Pg{27:313} If we split this expression into the product of the two factors
\[\frac{1}{1-\frac{1}{3^s}}\EISprod\frac{1}{1-\frac{1}{\boldsymbol{Q}^s}}\EISprod\frac{1}{1-\frac{1}{\boldsymbol{P}^s}} \quad \mathrm{and} \quad \EISprod\frac{1}{1+\frac{1}{\boldsymbol{Q}^s}}\EISprod\frac{1}{1-\frac{1}{\boldsymbol{P}^s}},\]
the first factor gives
\[\EISprod\frac{1}{1-\frac{1}{\boldsymbol{L}^s}} = \EISsum\frac{1}{\boldsymbol{M}^s},\]
and the second
\[\EISprod\frac{1}{1-\EISleg{-3}{\boldsymbol{L}}\frac{1}{\boldsymbol{L}^s}} = \EISsum\EISleg{-3}{\boldsymbol{M}}\frac{1}{\boldsymbol{M}^s}.\]
We thus get the formula
\[\EISsum\frac{1}{\boldsymbol{N}(\mu)^s} = \EISsum\frac{1}{\boldsymbol{M}^s}\pdot\EISsum\EISleg{-3}{\boldsymbol{M}}\frac{1}{\boldsymbol{M}^s},\]
from which the theorem above follows at once if we actually multiply out the two series on the right. With the help of this theorem, the general result for the number of forms, in the special case of a real determinant, split into a product of two series, which coincide exactly with the series by which, according to \emph{Dirichlet}, the number of forms is determined in the real theory. Once the equation $x^2 - \varDelta y^2 = 1$, whose fundamental solution enters into the general result, had also been examined separately for this special case, the theorems stated followed easily. To forestall misunderstandings, I expressly point out that by the words \emph{number of forms} alone, when applied to a \emph{negative} determinant, I always mean only the number of \emph{positive} forms, that is, the numbers given in Article 303 of the \emph{Disquisitiones arithm.} From the theorems stated one can also conclude, as a corollary, that for every positive nonsquare $\boldsymbol{D}$ the product of the numbers of forms for the two determinants $\boldsymbol{D}$ and $-3\boldsymbol{D}$ is always an \emph{even} number. Although this theorem asserts a property that concerns only real forms, it still takes the main theorems of the 5th Section of the \emph{Disquisitiones arithm.} working together to prove it from the principles of the real theory alone. It follows from these theorems that the number of \emph{genera} for any real determinant, depending on the form of that determinant with respect to the modulus 8, is either \Pg{27:314} $2^{m-1}$, or $2^{m}$, or $2^{m+1}$ (where for the moment $m$ denotes the number of distinct odd primes dividing the determinant), namely
\begin{align*}
2^{m-1},\ \text{if the determinant} &\equiv 1,\ 5 \;(\mathrm{mod.}\,8),\\
2^{m},\ \text{\quad -\quad\quad -\quad\quad -\quad\quad -\quad} &\equiv 2,\ 3,\ 4,\ 6,\ 7 \;(\mathrm{mod.}\,8),\\
2^{m+1},\ \text{\quad -\quad\quad -\quad\quad -\quad\quad -\quad} &\equiv 0 \;(\mathrm{mod.}\,8).
\end{align*}
Applying this result to the two cases in which the determinant is $\boldsymbol{D}$ and $-3\boldsymbol{D}$ gives the theorem in question with little trouble.

Since I carried out these investigations, I have also given particular attention to the theory of complex numbers composed of eighth, sixteenth, thirty-second, and higher roots of unity; these numbers call for new principles. In this work I have been led to a series of results about quadratic forms that seem to me very remarkable.

For brevity, let $\varphi(\boldsymbol{D})$ denote the number of properly primitive, inequivalent quadratic forms with determinant $\boldsymbol{D}$ in the \emph{real theory}.

Let us write down the following four numbers of forms:
\[ \varphi(\boldsymbol{D}),\quad \varphi(-\boldsymbol{D}),\quad \varphi(2\boldsymbol{D}),\quad \varphi(-2\boldsymbol{D}). \]
The product of any two, as well as the product of all four, has a number-theoretic meaning of its own.

The product of all four numbers determines the number of forms for the determinant $\boldsymbol{D}$ in the theory of complex numbers composed of \emph{eighth} roots of unity.

The two products $\varphi(\boldsymbol{D})\pdot\varphi(-\boldsymbol{D})$ and $\varphi(2\boldsymbol{D})\pdot\varphi(-2\boldsymbol{D})$ give the numbers of forms for the determinants $\boldsymbol{D}$ and $2\boldsymbol{D}$, respectively, in the theory of numbers $a+b\sqrt{-1}$, as is already known.

The two products $\varphi(\boldsymbol{D})\pdot\varphi(-2\boldsymbol{D})$ and $\varphi(-\boldsymbol{D})\pdot\varphi(2\boldsymbol{D})$ give the numbers of forms for the determinants $\boldsymbol{D}$ and $-\boldsymbol{D}$ in the theory of numbers of the form $a+b\sqrt{-2}$.

Finally, the two products $\varphi(\boldsymbol{D})\pdot\varphi(2\boldsymbol{D})$ and $\varphi(-\boldsymbol{D})\pdot\varphi(-2\boldsymbol{D})$ find their meaning in the theory of complex numbers $a+b\sqrt{2}$.

The following theorem is more general.

``If $\varDelta$ is a complex number composed of \emph{fourth} roots of unity, then the number of forms for the determinant $\varDelta$ in the \Pg{27:315} theory of numbers composed of \emph{eighth} roots of unity is determined by the product of the numbers of forms for the two determinants
\[ \varDelta \quad \mathrm{and} \quad \varDelta\sqrt{-1} \]
in the theory of numbers composed of \emph{fourth} roots of unity.''

In all these theorems, simple criteria tell us how the numbers depend on one another, and these criteria turn on whether certain indeterminate equations are solvable or not.

There are similar theorems connecting numbers composed of sixteenth roots of unity with those composed of eighth roots of unity; and so on.

Whether all these theorems, as seems to be the case, are special cases of a much more general theorem is a question that only further investigations can be expected to settle, especially investigations that also take in the higher forms.

Finding the numbers of forms in general in the theories of numbers composed of eighth, sixteenth, and higher roots of unity depends on a completely new kind of function. These functions in a way come after the elliptic functions, and we have already given some hints of them in the \emph{Remarks on the elliptic and Abelian transcendental functions}.

In vol.~19 of this journal Mr.~Prof.~\emph{Jacobi} noted that every real prime of the form $8n + 1$ or $12n + 1$ can be factored into four complex integer primes composed of eighth or twelfth roots of unity, respectively. My investigations have led me to two theorems that not only determine all real numbers that can be factored in this way but also give the number of factorizations for each real number. To state these theorems more clearly and briefly, let me give a few definitions first. For any complex number composed of eighth or twelfth roots of unity, call the product of its four values the \emph{norm product} of the complex number; call any of the infinitely many complex integers with norm product $= +1$ a complex unit; and call complex numbers \emph{dissimilar} if they cannot be obtained from one another by multiplication by a complex unit. The theorems are as follows.

\leavevmode \Pg{27:316} ``If we factor a positive real integer $\boldsymbol{M}$ in every possible way into \emph{four} real factors, as in
\[ \boldsymbol{M} = pqrs, \]
subject to the restriction that $q$, $r$, $s$ must be odd, then the sum
\[ \EISsum \EISleg{-1}{q} \EISleg{-2}{r} \EISleg{2}{s}, \]
taken over all combinations $q$, $r$, $s$, gives the number of dissimilar complex integers composed of eighth roots of unity that have norm product $\boldsymbol{M}$.''

``If we factor a positive real integer $\boldsymbol{M}$ in every possible way into four real factors, as in
\[ \boldsymbol{M} = pqrs, \]
subject to the restriction that $q$ is odd, $r$ is not divisible by 3, and $s$ is divisible by neither 2 nor 3, then the sum
\[ \EISsum \EISleg{-1}{q} \EISleg{-3}{r} \EISleg{3}{s}, \]
taken over all combinations $q$, $r$, $s$ as just defined, gives the number of dissimilar complex integers composed of twelfth roots of unity that have the same norm product $\boldsymbol{M}$.''

\Closing{Berlin, March 1844.}

\Paper{E14}{23}{A simple algorithm for finding the value of $\EISleg{a}{b}$}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~317--318 (\emph{Mathematische Werke}, no.~13)}{Crelle 27 (1844)}{A simple algorithm for finding the value of (a/b)}%
\leavevmode \Pg{27:317} If $p$ and $p_1$ are any two odd numbers with no common divisor, form the system of equations
\[
\tag*{(\textit{A}.)}
\left\{\begin{array}{lcl}
p & = & k p_1 + \varepsilon p_2, \\
p_1 & = & k_1 p_2 + \varepsilon_1 p_3, \\
p_2 & = & k_2 p_3 + \varepsilon_2 p_4, \\
\multicolumn{3}{l}{\EISdots{12}} \\
p_n & = & k_n p_{n+1} + \varepsilon_n,
\end{array}\right.
\]
where $p$, $p_1$, $p_2$, $p_3$, and so on are all positive and \emph{odd}, and where
\begin{gather*}
\varepsilon = \pm 1, \quad \varepsilon_1 = \pm 1, \quad \varepsilon_2 = \pm 1 \quad \mathrm{etc.}, \\
p > p_1 > p_2 > p_3 \;\mathrm{etc.}
\end{gather*}
Beside each of the equations thus formed,
\[
p_\mu = k_\mu p_{\mu+1} + \varepsilon_\mu p_{\mu+2},
\]
write a \emph{marginal number}, \emph{zero} or \emph{one}: zero if both, or at least one, of the two numbers $p_{\mu+1}$ and $\varepsilon_\mu p_{\mu+2}$ are $\equiv 1 \;(\mathrm{mod.}\,4)$; \emph{one}, on the other hand, if both $p_{\mu+1} \equiv -1$ and $\varepsilon_\mu p_{\mu+2} \equiv -1 \;(\mathrm{mod.}\,4)$. The \emph{sum} of all these \emph{marginal numbers} then determines the value of $\EISleg{p}{p_1}$. According as this sum is \emph{even} or \emph{odd}, we have
\[
\EISleg{p}{p_1} = +1 \quad \mathrm{or} \quad \EISleg{p}{p_1} = -1.
\]
Indeed, from the system of equations above we get the following:
\[
\tag*{(\textit{B}.)}
\left\{\begin{array}{l}
\EISleg{p}{p_1} = \EISleg{\varepsilon p_2}{p_1} = (-1)^{\frac{1}{2}(p_1-1)\pdot\frac{1}{2}(\varepsilon p_2-1)} \EISleg{p_1}{p_2}, \\
\EISleg{p_1}{p_2} = \EISleg{\varepsilon_1 p_3}{p_2} = (-1)^{\frac{1}{2}(p_2-1)\pdot\frac{1}{2}(\varepsilon_1 p_3-1)} \EISleg{p_2}{p_3}, \\
\EISleg{p_2}{p_3} = \EISleg{\varepsilon_2 p_4}{p_3} = (-1)^{\frac{1}{2}(p_3-1)\pdot\frac{1}{2}(\varepsilon_2 p_4-1)} \EISleg{p_3}{p_4}, \\
\EISdots{16} \\
\EISleg{p_n}{p_{n+1}} = \EISleg{\varepsilon_n}{p_{n+1}} = (-1)^{\frac{1}{2}(p_{n+1}-1)\pdot\frac{1}{2}(\varepsilon_n-1)}.
\end{array}\right.
\]
\Pg{27:318} Successive substitution gives the formula
\[ \EISleg{p}{p_1} = (-1)^{\frac{1}{2}(p_1-1)\pdot\frac{1}{2}(\varepsilon p_2-1)+\frac{1}{2}(p_2-1)\cdot\frac{1}{2}(\varepsilon_1 p_3-1)+\EISdots{4}+\frac{1}{2}(p_{n+1}-1)\cdot\frac{1}{2}(\varepsilon_n-1)}, \]
which proves that the theorem is correct.

From equations (\emph{A}.) it is easy to find the following:
\[ \frac{p}{p_1} = k + \cfrac{\varepsilon}{k_1 + \cfrac{\varepsilon_1}{k_2 + \cfrac{\varepsilon_2}{\begin{array}{c} \mathrm{etc.} \\ \ddots \\ \hline k_n + \varepsilon_n, \end{array}}}}. \]
And since $k$, $k_1$, and so on must all be \emph{even} numbers, we see that finding the value of $\EISleg{p}{p_1}$ comes down to expanding $\frac{p}{p_1}$ as a continued fraction whose numerators have the form $\pm 1$ and whose denominators are all even numbers.

\emph{Example}. Suppose we want to find the value of $\EISleg{773}{343}$. The calculation goes as follows:
\[ \begin{array}{rrrrrr}
\multicolumn{1}{r|}{343} & \multicolumn{1}{r|}{773} & 2 & & & \\
 & \multicolumn{1}{r|}{686} & & & & \\ \cline{2-2}
 & \multicolumn{1}{r|}{87} & \multicolumn{1}{r|}{343} & 4 & & \\
 & & \multicolumn{1}{r|}{348} & & & \\ \cline{3-3}
 & & \multicolumn{1}{r|}{-5} & \multicolumn{1}{r|}{87} & 18 & \\
 & & & \multicolumn{1}{r|}{90} & & \\ \cline{4-4}
 & & & \multicolumn{1}{r|}{-3} & \multicolumn{1}{r|}{5} & 2 \\
 & & & & \multicolumn{1}{r|}{6} & \\ \cline{5-5}
 & & & & \multicolumn{1}{r|}{-1} &. \\
\end{array} \]
Now use this to form the system
\[ \begin{array}{rcr@{}rcr|c}
 & & & & & \multicolumn{1}{r}{} & \text{Marginal numbers.} \\
773 & = & 2\pdot & 343 & + & 87 & 1 \\
343 & = & 4\pdot & 87 & - & 5 & 1 \\
87 & = & 18\pdot & 5 & - & 3 & 0 \\
5 & = & 2\pdot & 3 & - & 1 & 1 \\ \cline{2-7}
\multicolumn{7}{c}{\text{Sum of the marginal numbers} = 3}.
\end{array} \]
Thus
\[ \EISleg{773}{343} = -1. \]

\Closing{Berlin, February 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E15}{24}{Properties and relations of the expressions that appear in the solution of the general cubic equations}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~319--321 (\emph{Mathematische Werke}, no.~14)}{Crelle 27 (1844)}{Properties and relations of the expressions that appear in the solution of the general cubic equations}%
\leavevmode \Pg{27:319} When I gave the general solution of equations of the first 4 degrees in the first issue of vol.~27 of this journal, I promised to return on another occasion to the properties of the expressions that enter into the solution formulas. Some readers might not be sorry if I keep that promise here, at least for cubic equations.

Solving a general cubic equation is the same problem as splitting the homogeneous function
\[
a x^3 + 3 b x^2 y + 3 c x y^2 + d y^3 = \varPhi
\]
into its 3 \emph{linear} factors. This splitting can be done in two ways, according as we take $x$ or $y$ as the unknown in the equation
\[
\varPhi = 0.
\]
In the first case we find that $a^2 \varPhi$ splits into a product of three factors, each of the form
\[
a x + \left(b + \sqrt[3]{\left(\frac{1}{2}\left(a_1 + a \sqrt{\boldsymbol{D}}\right)\right)} + \sqrt[3]{\left(\frac{1}{2}\left(a_1 - a \sqrt{\boldsymbol{D}}\right)\right)}\right) y, \tag*{1.}
\]
where the values of the cube roots must be chosen so that their product
\[
= \boldsymbol{A} = b^2 - a c.
\]

In the second case we get the factorization of $d^2 \pdot \varPhi$ into a product of three linear factors of the form
\[
d y + \left(c + \sqrt[3]{\left(\frac{1}{2}\left(d_1 + d \sqrt{\boldsymbol{D}}\right)\right)} + \sqrt[3]{\left(\frac{1}{2}\left(d_1 - d \sqrt{\boldsymbol{D}}\right)\right)} \right) x, \tag*{2.}
\]
with the requirement that the product of the cube roots
\[
= \boldsymbol{C} = c^2 - b d.
\]

\leavevmode \Pg{27:320} The values of $a_1$, $d_1$, $\boldsymbol{D}$ are
\begin{align*}
a_1 &= a^2 d - 3abc + 2b^3,\\
d_1 &= d^2 a - 3dcb + 2c^3,\\
\boldsymbol{D} &= a^2 d^2 - 3b^2 c^2 + 4ac^3 + 4db^3 - 6abcd.
\end{align*}
Alongside the two expressions $a_1$ and $d_1$ go these two others:
\begin{align*}
b_1 &= abd - 2ac^2 + b^2 c,\\
c_1 &= dca - 2db^2 + c^2 b;
\end{align*}
and alongside $\boldsymbol{A}$ and $\boldsymbol{C}$ goes the following:
\[ \boldsymbol{B} = bc - ad. \]
The expressions for $a_1$, $b_1$, $c_1$, $d_1$, $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, and $\boldsymbol{D}$ form, with the coefficients $a$, $b$, $c$, $d$, a self-contained whole.

If we form four new expressions from those for $-a_1$, $-b_1$, $c_1$, and $d_1$ in the same way that these were formed from $a$, $b$, $c$, $d$, we get, in that order,
\[ -a\boldsymbol{D}^2, \quad -b\boldsymbol{D}^2, \quad -c\boldsymbol{D}^2, \quad -d\boldsymbol{D}^2. \]
The expressions $a_1$, $b_1$, $c_1$, $d_1$ come from the \emph{partial derivatives} of $\boldsymbol{D}$ with respect to $d$, $c$, $b$, $a$, on multiplying the derivatives, in order, by
\[ \tfrac{1}{2}, \quad -\tfrac{1}{6}, \quad -\tfrac{1}{6} \quad \mathrm{and} \quad \tfrac{1}{2}. \]

The three forms
\begin{align*}
ax^3 + 3bx^2y + 3cxy^2 + dy^3 &= \varPhi,\\
-a_1x^3 - 3b_1x^2y + 3c_1xy^2 + d_1y^3 &= \varPhi_1,\\
\boldsymbol{A}x^2 + \boldsymbol{B}xy + \boldsymbol{C}y^2 &= \boldsymbol{F}
\end{align*}
are very closely connected. If we apply to all three a linear substitution
\begin{align*}
x &= \lambda x' + \mu y',\\
y &= \nu x' + \varrho y'
\end{align*}
with denominator
\[ \lambda\varrho - \mu\nu = 1, \]
we notice something remarkable: the relations among the coefficients of the \emph{three new forms} $\varPhi'$, $\varPhi'_1$, and $\boldsymbol{F}'$ in $x'$, $y'$ are \emph{exactly the same} as those among the coefficients of $\varPhi$, $\varPhi_1$, $\boldsymbol{F}$. This fact, in particular, provides an important foundation for number-theoretic investigations. \Pg{27:321} The expression $\boldsymbol{D}$, which one can call the \emph{determinant} of $\varPhi$, is also the determinant of $\boldsymbol{F}$, since
\[ \boldsymbol{D} = \boldsymbol{B}^2 - 4\boldsymbol{A}\boldsymbol{C}. \]
The determinant of $\varPhi_1$ is then $\boldsymbol{D}^3$. This determinant remains \emph{unchanged} under any linear substitution whose denominator $= 1$.

Among several others, the following identities are remarkable:
\begin{gather*}
4\boldsymbol{A}^3 = a_1^2 - \boldsymbol{D}a^2, \qquad 4\boldsymbol{C}^3 = d_1^2 - \boldsymbol{D}d^2,\\
\begin{aligned}
\boldsymbol{A}^2 &= \boldsymbol{A}b^2 - \boldsymbol{B}ab + \boldsymbol{C}a^2,\\
\boldsymbol{A}\boldsymbol{C} &= \boldsymbol{A}c^2 - \boldsymbol{B}bc + \boldsymbol{C}b^2,\\
\boldsymbol{C}^2 &= \boldsymbol{A}d^2 - \boldsymbol{B}cd + \boldsymbol{C}c^2,
\end{aligned}\\
\boldsymbol{A}c - \boldsymbol{B}b + \boldsymbol{C}a = \boldsymbol{A}d - \boldsymbol{B}c + \boldsymbol{C}b = 0,
\end{gather*}

\begin{align*}
a_1 &= 2\boldsymbol{A}b - \boldsymbol{B}a,\\
b_1 &= \phantom{-}\boldsymbol{A}c - \boldsymbol{C}a = +2\boldsymbol{A}c - \boldsymbol{B}b = +\boldsymbol{B}b - 2\boldsymbol{C}a,\\
c_1 &= -\boldsymbol{A}d + \boldsymbol{C}b = -2\boldsymbol{A}d + \boldsymbol{B}c = -\boldsymbol{B}c + 2\boldsymbol{C}b,\\
d_1 &= -\boldsymbol{B}d + 2\boldsymbol{C}c.
\end{align*}

There is still the interesting problem of proving \emph{a posteriori} that the two factorizations (1.) and (2.) are \emph{identical}; I leave it to the reader.

\Closing{Berlin, March 3, 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E16}{25}{A new and elementary proof of Legendre's law of reciprocity}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 27 (1844), pp.~322--329 (\emph{Mathematische Werke}, no.~15)}{Crelle 27 (1844)}{A new and elementary proof of Legendre's law of reciprocity}%
\leavevmode \Pg{27:322} There can hardly be a theorem in mathematics with a more interesting history than the famous fundamental theorem on quadratic residues. We know how the greatest mathematicians before \emph{Gauss} were all wrecked on this steep cliff, until at last this one man found the hidden path and pushed on to the goal. And he is still the only one who has achieved anything here. In nearly thirty years, not a single new proof has been added to the six that \emph{Gauss} gave of the theorem. This seems to be due less to people regarding the subject as settled than to the difficulty of finding a new path, even after all that had already been achieved.

The new proof we will give in this paper is entirely elementary. Besides its simplicity, it may claim this as a particular advantage: an operation on whose feasibility the truth of the theorem depends is made possible in general by a purely analytic transformation.

Indeed, if $p$ and $q$ denote any two odd primes and $\EISleg{q}{p}$ is the familiar Legendre symbol, then the whole proof comes down to actually carrying out the indicated division
\[ \frac{(-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}\cdot p^{\frac{1}{2}(q-1)} - \EISleg{q}{p}}{q}, \]
that is, to transforming the dividend so that it really is divisible by the divisor, or to finding the integer $\mathfrak{G}$ in general so \Pg{27:323} that for the expression ($\varDelta$) we have
\[(-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}\pdot p^{\frac{1}{2}(q-1)} - \EISleg{q}{p} = \mathfrak{G}q.\]

I. Let $\alpha_1, \alpha_2, \alpha_3, \EISdots{4}\, \alpha_\mu$ be general terms of the sequence
\[1,\ 2,\ 3,\ \EISdots{4}\ p-1. \tag*{($\omega$.)}\]
Form the expression
\[\EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_\mu}{p} = \boldsymbol{E},\]
whose value can obviously only be \emph{one} with a positive or negative sign, and denote by $\psi(\mu)$ the sum
\[\EISsum\EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_\mu}{p} \tag*{2.}\]
taken over all values of
\[\alpha_1,\ \alpha_2,\ \alpha_3,\ \EISdots{4}\ \alpha_\mu. \tag*{($\alpha$.)}\]
Since this sum is nothing other than the power
\[\left[\EISsum_{\sigma=1}^{\sigma=p-1}\EISleg{\sigma}{p}\right]^{\mu},\]
and since $\EISsum_{\sigma=1}^{\sigma=p-1}\EISleg{\sigma}{p} = 0$, we have
\[\psi(\mu) = 0. \tag*{3.}\]

II. The terms of the sum $\psi(\mu)$ can be divided into $p$ partial groups. For in each term $\boldsymbol{E}$ of the sum, the sum
\[\alpha_1+\alpha_2+\alpha_3+\EISdots{4}+\alpha_\mu = s\]
must be congruent, modulo $p$, to one of the $p$ numbers $0,\ 1,\ 2,\ \EISdots{4}\ p-1$. So we put into the first partial group all the terms $\boldsymbol{E}$ for which $s \equiv 0\;(\mathrm{mod.}\,p)$, into the second all those for which $s \equiv 1\;(\mathrm{mod.}\,p)$, and so on; in general, into the $(\nu+1)$th partial group we put all the terms $\boldsymbol{E}$ for which
\[\alpha_1+\alpha_2+\alpha_3+\EISdots{4}+\alpha_\mu \equiv \nu\;(\mathrm{mod.}\,p). \tag*{4.}\]
We denote the $p$ partial series into which $\psi(\mu)$ is split in this way, in order, by
\[\psi(\mu,0),\ \ \psi(\mu,1),\ \ \psi(\mu,2),\ \ \EISdots{4}\ \ \psi(\mu,\nu),\ \ \EISdots{4}\ \ \psi(\mu,p-1). \tag*{5.}\]

\leavevmode \Pg{27:324} III. The series $\psi(\mu, \nu)$ have several remarkable properties. First, we obviously have
\[ \psi(\mu, 0) + \psi(\mu, 1) + \EISdots{4} + \psi(\mu, p - 1) = \psi(\mu) = 0. \tag*{6.} \]
I claim further that for every value of $k$ \emph{not divisible by $p$},
\[ \psi(\mu, k) = \EISleg{k}{p}^{\mu} \psi(\mu, 1) \quad \mathrm{holds.} \tag*{7.} \]
Indeed, in the congruence condition for $\psi(\mu, k)$,
\[ \alpha_1 + \alpha_2 + \EISdots{4} + \alpha_\mu \equiv k \;(\mathrm{mod.}\,p), \]
and in the general term of the sum itself, make the substitutions
\[ \alpha_1 \equiv k\beta_1, \quad \alpha_2 \equiv k\beta_2, \quad \EISdots{4} \quad \alpha_\mu \equiv k\beta_\mu \;(\mathrm{mod.}\,p). \]
We need only bear in mind that $\beta_1$, $\beta_2$, \EISdots{4} $\beta_\mu$ then themselves again range over the terms of the sequence ($\omega$.) to see that formula (7.) is correct. It follows that for an \emph{even value} of $\mu$,
\[ \psi(\mu, 1) = \psi(\mu, 2) = \mathrm{etc.} \EISdots{4} = \psi(\mu, p - 1), \tag*{8.} \]
and, by (6.), also
\begin{gather*}
\psi(\mu, 0) + (p - 1)\psi(\mu, 1) = 0 \quad \mathrm{and} \tag*{9.} \\
\psi(\mu, 0) - \psi(\mu, 1) = -p\psi(\mu, 1); \tag*{10.}
\end{gather*}
for an \emph{odd value} of $\mu$, on the other hand,
\begin{gather*}
\psi(\mu, k) = \EISleg{k}{p} \psi(\mu, 1), \tag*{11.} \\
\psi(\mu, 1) + \psi(\mu, 2) + \EISdots{4} + \psi(\mu, p - 1) = 0 \quad \mathrm{and} \tag*{12.} \\
\psi(\mu, 0) = 0 \quad \mathrm{holds.} \tag*{13.}
\end{gather*}

IV. To find the values of the sums $\psi(\mu, \nu)$ completely, form a recurrence formula expressing the sums $\psi(\mu, \nu)$ in terms of the simpler sums $\psi(\mu - 1, \nu)$.

From the definition we get
\begin{align*}
\psi(\mu, \nu) = {} & \EISsum \EISleg{\alpha_1}{p} \EISleg{\alpha_2}{p} \EISdots{4} \EISleg{\alpha_{\mu-1}}{p} \EISleg{\alpha_\mu}{p} \\
& \qquad \{\alpha_1 + \alpha_2 + \EISdots{4} + \alpha_{\mu-1} + \alpha_\mu \equiv \nu \;(\mathrm{mod.}\,p)\}.
\end{align*}
Write the general term $\boldsymbol{E}$ of the sum as
\[ \EISleg{\alpha_\mu}{p} \times \EISleg{\alpha_1}{p} \EISleg{\alpha_2}{p} \EISdots{4} \EISleg{\alpha_{\mu-1}}{p}, \]
\Pg{27:325} and the congruence condition as
\[ \alpha_1 + \alpha_2 + \EISdots{4} + \alpha_{\mu-1} \equiv \nu - \alpha_\mu \;(\mathrm{mod.}\,p). \]
It is immediately clear that the relation
\[ \tag*{14.} \psi(\mu, \nu) = \EISsum \EISleg{\alpha_\mu}{p} \psi(\mu - 1, \nu - \alpha_\mu) \]
holds, where the $\EISsum$ on the right denotes a \emph{single} sum over the values of $\alpha_\mu$. To apply this recurrence formula, first let $\nu = 0$. In this case the formula gives
\[ \psi(\mu, 0) = \EISsum \EISleg{\alpha_\mu}{p} \psi(\mu - 1, -\alpha_\mu). \]
Since $-\alpha_\mu$ is not divisible by $p$, we have by (7.)
\[ \psi(\mu - 1, -\alpha_\mu) = \EISleg{-\alpha_\mu}{p}^{\mu-1} \psi(\mu - 1, 1). \]
Substituting this value gives
\[ \psi(\mu, 0) = \EISsum \EISleg{-\alpha_\mu}{p}^{\mu} \pdot \EISleg{-1}{p} \psi(\mu - 1, 1). \]
But we obviously have $\EISsum \EISleg{-\alpha_\mu}{p}^{\mu}$ $= p - 1$ or $= 0$, according as $\mu$ is \emph{even} or \emph{odd}; so at last we get
\[ \tag*{15.} \psi(\mu, 0) = \EISleg{-1}{p} (p - 1) \psi(\mu - 1, 1), \quad \mathrm{or} \quad = 0 \]
according as $\mu$ is \emph{even} or \emph{odd}.

To find $\psi(\mu, k)$ as well when $k$ is not divisible by $p$, I note that for an \emph{even} value of $\mu$ this sum has already been given by (15.). Indeed, formula (9.) gives
\[ \psi(\mu, k) = \frac{-1}{p - 1} \psi(\mu, 0), \]
so from (15.) we get
\[ \tag*{16.} \psi(\mu, k) = - \EISleg{-1}{p} \psi(\mu - 1, 1); \quad \mu \text{ \textit{even}.} \]
Finally, to express the value of $\psi(\mu, k)$ when $\mu$ is \emph{odd}, we use the recurrence formula (14.) again. It gives
\[ \psi(\mu, k) = \EISsum \EISleg{\alpha_\mu}{p} \psi(\mu - 1, k - \alpha_\mu). \]
The term of the series on the right that corresponds to the value $\alpha_\mu = k$ gives $\EISleg{k}{p} \psi(\mu - 1, 0)$; for all the other terms $k - \alpha_\mu$ is \emph{not} \Pg{27:326} divisible by $p$, and since $\mu - 1$ is an \emph{even} number we can use equations (8.). We see that all the terms of the series above, apart from the one we already have, are found by multiplying the common factor $\psi(\mu - 1, 1)$ in turn by
\[ \EISleg{1}{p}, \; \EISleg{2}{p}, \; \EISdots{4}\; \EISleg{k-1}{p}, \; \EISleg{k+1}{p}, \; \EISdots{4}\; \EISleg{p-1}{p}, \]
so that the series can be written as follows:
\begin{align*}
\EISleg{k}{p}\psi(\mu - 1, 0) + \EISsum_{\sigma=1}^{\sigma=p-1}\EISleg{\sigma}{p}\psi(\mu - 1, 1) - \EISleg{k}{p}\psi(\mu - 1, 1)& \\
&= \EISleg{k}{p}\pdot[\psi(\mu - 1, 0) - \psi(\mu - 1, 1)] \\
&= -\EISleg{k}{p}p\psi(\mu - 1, 1) \quad (\text{by (10.)}).
\end{align*}
So we get
\[ \psi(\mu, k) = -\EISleg{k}{p}p\psi(\mu - 1, 1); \quad \mu \text{ \textit{odd};} \tag*{17.} \]
and, in particular, for $k = 1$,
\[ \psi(\mu, 1) = -\EISleg{-1}{p}\psi(\mu - 1, 1), \text{ or } = -p\psi(\mu - 1, 1) \tag*{18.} \]
according as $\mu$ is \emph{even} or \emph{odd}.

V. Formula (18.) gives, one after another, the equations in the system
\begin{align*}
\psi(2\lambda + 1, 1) &= -p\psi(2\lambda, 1), \\
\psi(2\lambda, 1) &= -\EISleg{-1}{p}\psi(2\lambda - 1, 1), \\
\psi(2\lambda - 1, 1) &= -p\psi(2\lambda - 2, 1), \\
\psi(2\lambda - 2, 1) &= -\EISleg{-1}{p}\psi(2\lambda - 3, 1), \\
\EISdotline \\
\psi(3, 1) &= -p\psi(2, 1), \\
\psi(2, 1) &= -\EISleg{-1}{p}\psi(1, 1).
\end{align*}
If we multiply all these equations together, cancel the common factor
\[ \psi(2\lambda, 1)\psi(2\lambda - 1, 1)\EISdots{4}\psi(2, 1) \]
on both sides, and note that $\psi(1, 1) = \EISleg{1}{p} = 1$ and $\EISleg{-1}{p} = (-1)^{\frac{1}{2}(p-1)}$, \Pg{27:327} we get
\[ \psi(2\lambda + 1, 1) = (-1)^{\frac{1}{2}(p-1)\pdot\lambda}\pdot p^{\lambda}, \tag*{19.} \]
and from this, by (18.),
\[ \psi(2\lambda, 1) = -(-1)^{\frac{1}{2}(p-1)\pdot\lambda}\pdot p^{\lambda-1}. \tag*{20.} \]

VI. If $q$ is now a second odd prime, different from $p$, then by (19.) we have
\[ \psi(q, 1) = (-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}\pdot p^{\frac{1}{2}(q-1)}. \tag*{21.} \]

Let us now see whether the sum
\begin{gather*}
\psi(q, 1) = \EISsum \EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_q}{p} \\
\{\alpha_1 + \alpha_2 + \EISdots{4} + \alpha_q \equiv 1 \;(\mathrm{mod.}\,p)\}
\end{gather*}
can contain terms for which the following equalities all hold at once:
\[ \alpha_1 = \alpha_2 = \alpha_3 = \mathrm{etc.} = \alpha_q. \tag*{22.} \]
These conditions require the congruence
\[ q\alpha_1 \equiv 1 \;(\mathrm{mod.}\,p), \]
which holds for just one value, $\alpha_1 = r$. So there is only a single term in $\psi(q, 1)$ for which all the elements $\alpha$ are equal to one another, and its value is
\[ \EISleg{r}{p}^{q} = \EISleg{r}{p} = \EISleg{q}{p}. \]
If we \emph{exclude} this term from the sum $\psi(q, 1)$, we get
\[ (-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}\pdot p^{\frac{1}{2}(q-1)} - \EISleg{q}{p} = \varDelta = \EISsum \EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_q}{p}, \tag*{23.} \]
where in the sum on the right $\alpha_1$, $\alpha_2$, $\EISdots{4}$ $\alpha_q$ are all general terms of the sequence 1, 2, 3, \EISdots{4} $p - 1$, and where we must take all combinations that satisfy the two conditions: first, that
\[ \alpha_1 + \alpha_2 + \EISdots{4} + \alpha_q \equiv 1 \;(\mathrm{mod.}\,p), \tag*{24.} \]
and second, that
\[ \text{\emph{it is not the case that}} \quad \alpha_1 = \alpha_2 = \mathrm{etc.} = \alpha_q. \tag*{25.} \]

The expression $\varDelta$ is presented here in the \emph{most elementary} form into which an integer can be split: as \emph{an aggregate of positive and negative \textit{units}.} Let us see now whether, in this form, we can carry out the \emph{division} by the prime $q$.

\leavevmode \Pg{27:328} VII. Let
\[ \alpha_1 = m_1, \quad \alpha_2 = m_2, \quad \EISdots{4} \quad \alpha_q = m_q \]
be any system of values satisfying the conditions imposed on the elements $\alpha$ in (24.) and (25.), so that
\begin{gather*}
m_1 + m_2 + \EISdots{4} + m_q \equiv 1 \;(\mathrm{mod.}\,p), \tag*{26.} \\
\text{\textit{but it is not the case that}}\quad m_1 = m_2 = \mathrm{etc.} = m_q. \tag*{27.}
\end{gather*}
Then the following $q$ systems, which arise from one another by cyclic permutation of the elements and of which the first is the one we started with, namely
\[ \left\{\begin{array}{llllll}
m_1, & m_2, & m_3, & \EISdots{4} & m_{q-1}, & m_q, \\
m_2, & m_3, & m_4, & \EISdots{4} & m_q, & m_1, \\
m_3, & m_4, & m_5, & \EISdots{4} & m_1, & m_2, \\
\multicolumn{6}{l}{\EISdots{13}} \\
m_q, & m_1, & m_2, & \EISdots{4} & m_{q-2}, & m_{q-1},
\end{array}\right. \tag*{28.} \]
obviously satisfy all the conditions (24.) and (25.), as is clear at once from the symmetry of (26.) and (27.) in their elements. These $q$ systems are all \emph{distinct from one another}, because $q$ is prime and \emph{not} all the elements are equal to one another. But they all give the general term of the sum (23.) exactly \emph{the same} value. It follows that the total sum (23.) can be divided into a number of groups, each containing $q$ \emph{equal} terms, and so the divisibility of our expression $\varDelta$ by $q$ is proved. From this it is easy to write down the quotient itself. It is
\[ \frac{(-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}\, p^{\frac{1}{2}(q-1)} - \EISleg{q}{p}}{q} = \mathfrak{G} = \EISsum \EISleg{\alpha_1}{p}\EISleg{\alpha_2}{p}\EISdots{4}\EISleg{\alpha_q}{p\Sic{58}}, \tag*{29.} \]
where the sum extends over all values of the various $\alpha$ that satisfy the conditions stated in (24.) and (25.), but with this further restriction: from each group of $q$ systems obtained from one another by \emph{cyclic} permutation of the elements as in (28.), we must always take \emph{only one}.

VIII. Legendre's reciprocity law follows at once from the transformation we have just carried out. Indeed, as we just showed, \Pg{27:329}
\[ (-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}\,p^{\frac{1}{2}(q-1)} - \EISleg{q}{p} \quad \text{is divisible by } q \text{;} \]
but we also have
\[ p^{\frac{1}{2}(q-1)} \equiv \EISleg{p}{q} \;(\mathrm{mod.}\,q); \]
consequently
\[ (-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}\EISleg{p}{q} - \EISleg{q}{p} \]
is divisible by $q$ as well, which is possible only if
\[ \EISleg{q}{p} = (-1)^{\frac{1}{2}(p-1)\cdot\frac{1}{2}(q-1)}\EISleg{p}{q\Sic{59}}; \tag*{30.} \]
this is what we had to prove.

\Closing{Berlin, April 1844.}

\par\Needspace{22\baselineskip}%
\Paper{E17}{4}{Supplement to the cubic reciprocity law for the complex numbers composed of cube roots of unity. Criteria for the cubic character of the number 3 and its divisors}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~28--35 (\emph{Mathematische Werke}, no.~11)}{Crelle 28 (1844)}{Supplement to the cubic reciprocity law for the complex numbers composed of cube roots of unity. Criteria for the cubic character of the number 3 and its divisors}%
\leavevmode \Pg{28:28} We have seen (4th issue, vol.~27 of this journal) that the question of the cubic character of any complex integer can always be reduced to a simpler problem, in which only the cubic character of \emph{primes} is at issue. For if $\boldsymbol{M}$ is any given complex integer, we can always write
\[ \boldsymbol{M} = (-1)^{\lambda}\varrho^{\mu}(1-\varrho)^{\nu}f^{\alpha}f'^{\beta}f''^{\gamma}\,\EISdots{4}, \]
where all the exponents are positive integers and $f, f', f'', \EISdots{3}$ denote primary complex primes. Then, by a theorem proved in the paper (§~2), we have
\[ \left[\frac{\boldsymbol{M}}{l}\right] = \left[\frac{-1}{l}\right]^{\lambda}\left[\frac{\varrho}{l}\right]^{\mu}\left[\frac{1-\varrho}{l}\right]^{\nu}\left[\frac{f}{l}\right]^{\alpha}\left[\frac{f'}{l}\right]^{\beta}\left[\frac{f''}{l}\right]^{\gamma}, \]
where $l$ denotes a given modulus, which is always assumed to be primary, that is, $\equiv -1 \;(\mathrm{mod.}\,3)$, and not to divide $\boldsymbol{M}$. So there are only \emph{four} questions left to answer: to give criteria for the cubic character:

1) for the number $-1$,

2) for the complex unit $\varrho$,

3) for $1-\varrho$, and finally

4) for the primary complex primes.

The first problem is solved at once: since $(-1)^3 = -1$, we always have $\left[\frac{-1}{l}\right] = 1$. The second problem is solved by the formula
\[ \left[\frac{\varrho}{l}\right] = \varrho^{\frac{1}{3}(\boldsymbol{N}(l)-1)}, \]
which follows directly from the definition of the symbol. It can be stated in the following theorem:

``The cubic character of $\varrho$ with respect to the primary complex prime $l$ is 0, 1, or 2, according as the norm of $l$ is of the form $9n+1$, $9n+4$, or $9n+7$.''

\leavevmode \Pg{28:29} The fourth of the problems above is solved by the reciprocity law, namely by the theorem:

``If $l \equiv l' \equiv -1 \;(\mathrm{mod.}\,3)$ are two primary complex primes with different norms, then $\left[\frac{l'}{l}\right] = \left[\frac{l}{l'}\right]$.''

We have given the rigorous and general proof of this theorem. But this theorem tells us nothing about the number 3 and its divisors. So to complete the theory of cubic characters we still have to solve the third problem, that is, to establish a theorem giving criteria by which all primary primes $l$ can easily be divided into three classes, according as $\left[\frac{1-\varrho}{l}\right] = 1$, or $= \varrho$, or $= \varrho^2$. As far as I know, this theorem is still missing, even though it is indispensable to a complete theory; the prime $1 - \varrho$ plays the same role here as the number 2 in the theory of quadratic residues. The considerations that follow will get us where we want to go. We have $(1 - \varrho)^2 = 1 - 2\varrho + \varrho^2 = -3\varrho$, so
\begin{align*}
\left[\frac{1-\varrho}{l}\right]^2 &= \left[\frac{3}{l}\right]\left[\frac{\varrho}{l}\right] = \left[\frac{3}{l}\right]\cdot\varrho^{\frac{1}{3}(\boldsymbol{N}(l)-1)} \quad \mathrm{and} \\
\left[\frac{1-\varrho}{l}\right] &= \left[\frac{3}{l}\right]^2\cdot\varrho^{\frac{2}{3}(\boldsymbol{N}(l)-1)}.
\end{align*}
First, if $l$ is a real prime $3n + 2$, then $\left[\frac{3}{l}\right] = 1$, so quite simply
\[ \left[\frac{1-\varrho}{l}\right] = \varrho^{\frac{2}{3}(\boldsymbol{N}(l)-1)}. \]
But if $l$ is a two-term primary prime $= a + b\varrho$, then to find the value of $\left[\frac{1-\varrho}{l}\right]$ we need to find that of the expression $\left[\frac{3}{l}\right]$. This last value is given by the following theorem.

``If $l = a + b\varrho$ is a primary complex prime, so that $a \equiv -1 \;(\mathrm{mod.}\,3)$, $b \equiv 0 \;(\mathrm{mod.}\,3)$, we have
\[ \left[\frac{3}{a + b\varrho}\right] = \varrho^{\frac{2}{3}b}, \]
or
\begin{align*}
\left[\frac{3}{l}\right] &= 1 \text{ for } l \equiv 2,\ 5,\ 8 \;(\mathrm{mod.}\,9), \\
\left[\frac{3}{l}\right] &= \varrho, \text{ for } l \equiv 2 + 6\varrho,\ 5 + 6\varrho,\ 8 + 6\varrho \;(\mathrm{mod.}\,9), \\
\left[\frac{3}{l}\right] &= \varrho^2, \text{ for } l \equiv 2 + 3\varrho,\ 5 + 3\varrho,\ 8 + 3\varrho \;(\mathrm{mod.}\,9).\text{”}
\end{align*}
The proof of this theorem comes at the end of this paper.

\leavevmode \Pg{28:30} Now if we put $a = 3m - 1$, $b = 3n$, it follows that $\boldsymbol{N}(l) = a^2 - ab + b^2 = 9m^2 - 6m + 1 - 9mn + 3n + 9n^2 \equiv 3(m + n) + 1 \;(\mathrm{mod.}\,9)$, and hence $\frac{1}{3}(\boldsymbol{N}(l) - 1) \equiv m + n \;(\mathrm{mod.}\,3)$. So we have
\[
\left[\frac{\varrho}{l}\right] = \varrho^{m+n}, \qquad \left[\frac{3}{l}\right] = \varrho^{2n}, \qquad \left[\frac{1-\varrho}{l}\right] = \varrho^{2m+2n} \cdot \varrho^{4n} = \varrho^{2m} = \varrho^{\frac{2}{3}(a+1)}.
\]

``If $l$ is a primary complex prime $= a + b\varrho$, then $\left[\frac{1-\varrho}{a+b\varrho}\right] = \varrho^{\frac{2}{3}(a+1)}$, namely
\begin{align*}
\left[\frac{1-\varrho}{l}\right] &= 1, &&\mathrm{if}\ l \equiv 8,\ 8 + 3\varrho,\ 8 + 6\varrho \;(\mathrm{mod.}\,9),\\
\left[\frac{1-\varrho}{l}\right] &= \varrho, &&\mathrm{if}\ l \equiv 5,\ 5 + 3\varrho,\ 5 + 6\varrho \;(\mathrm{mod.}\,9),\\
\left[\frac{1-\varrho}{l}\right] &= \varrho^2, &&\mathrm{if}\ l \equiv 2,\ 2 + 3\varrho,\ 2 + 6\varrho \;(\mathrm{mod.}\,9)
\end{align*}
and this theorem also holds if $l$ is a one-term prime.''

The theorems proved so far for primes, like the reciprocity law, can be extended to primary composite numbers. If $\boldsymbol{L} = \boldsymbol{A} + \boldsymbol{B}\varrho$ is any primary complex number, I claim that, just as for primes, we will have
\begin{align*}
\left[\frac{\varrho}{\boldsymbol{L}}\right] &= \varrho^{\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L})-1)}, & \left[\frac{\varrho}{\boldsymbol{L}}\right] &= \varrho^{\frac{1}{3}(\boldsymbol{A}+\boldsymbol{B}+1)},\\
\left[\frac{3}{\boldsymbol{L}}\right] &= \varrho^{\frac{2}{3}\boldsymbol{B}}, & \left[\frac{1-\varrho}{\boldsymbol{L}}\right] &= \varrho^{\frac{2}{3}(\boldsymbol{A}+1)}.
\end{align*}
These formulas will clearly be proved as soon as we show that they hold for the primary number $-\boldsymbol{L}\boldsymbol{L}'$ if they hold for the two primary numbers $\boldsymbol{L}$ and $\boldsymbol{L}'$; for since they hold for primary primes, they will then remain valid for primary composite numbers too. So assume that the formulas above have been proved for the two denominators $\boldsymbol{L}$, $\boldsymbol{L}'$, and let us try to derive them from this assumption for the denominator $-\boldsymbol{L}\boldsymbol{L}'$. For the first formula, we have by assumption
\[
\left[\frac{\varrho}{\boldsymbol{L}}\right] = \varrho^{\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L})-1)}, \quad \left[\frac{\varrho}{\boldsymbol{L}'}\right] = \varrho^{\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L}')-1)}
\]
so, if we put $\boldsymbol{N}(\boldsymbol{L}) = 3\mu + 1$, $\boldsymbol{N}(\boldsymbol{L}') = 3\mu' + 1$, we have
\[
\left[\frac{\varrho}{\boldsymbol{L}}\right]\left[\frac{\varrho}{\boldsymbol{L}'}\right] = \left[\frac{\varrho}{-\boldsymbol{L}\boldsymbol{L}'}\right] = \varrho^{\mu+\mu'}.
\]
But $\boldsymbol{N}(\boldsymbol{L})\boldsymbol{N}(\boldsymbol{L}') = 9\mu\mu' + 3\mu + 3\mu' + 1 \equiv 3(\mu + \mu') + 1 \;(\mathrm{mod.}\,9)$, so \Pg{28:31} $\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L}\boldsymbol{L}') - 1) \equiv \mu + \mu'\;(\mathrm{mod.}\,3)$, and hence also $\left[\frac{\varrho}{-\boldsymbol{L}\boldsymbol{L}'}\right] = \varrho^{\frac{1}{3}(\boldsymbol{N}(\boldsymbol{L}\boldsymbol{L}') - 1)}$, which was to be proved.

To prove the remaining formulas, put $\boldsymbol{L} = \boldsymbol{A} + \boldsymbol{B}\varrho$ and $\boldsymbol{L}' = \boldsymbol{A}' + \boldsymbol{B}'\varrho$, so that $-\boldsymbol{L}\boldsymbol{L}' = \boldsymbol{A}'' + \boldsymbol{B}''\varrho$, $\boldsymbol{A}'' = \boldsymbol{B}\boldsymbol{B}' - \boldsymbol{A}\boldsymbol{A}'$, $\boldsymbol{B}'' = \boldsymbol{B}\boldsymbol{B}' - \boldsymbol{A}\boldsymbol{B}' - \boldsymbol{A}'\boldsymbol{B}$; put also $\boldsymbol{A} = 3m - 1$, $\boldsymbol{B} = 3n$, $\boldsymbol{A}' = 3m' - 1$, $\boldsymbol{B}' = 3n'$, $\boldsymbol{A}'' = 3m'' - 1$, $\boldsymbol{B}'' = 3n''$. Then
\begin{align*}
\boldsymbol{A}'' &= 9nn' - 9mm' + 3m + 3m' - 1 \equiv 3(m + m') - 1\;(\mathrm{mod.}\,9),\\
\boldsymbol{B}'' &= 9nn' - 9m'n + 3n - 9mn' + 3n' \equiv 3(n + n')\;(\mathrm{mod.}\,9)
\end{align*}
so $m + m' \equiv m''\;(\mathrm{mod.}\,3)$ and $n + n' \equiv n''\;(\mathrm{mod.}\,3)$.

If, then, we have by assumption
\begin{gather*}
\left[\frac{\varrho}{\boldsymbol{L}}\right] = \varrho^{m+n}, \qquad \left[\frac{\varrho}{\boldsymbol{L}'}\right] = \varrho^{m'+n'},\\
\left[\frac{3}{\boldsymbol{L}}\right] = \varrho^{2n}, \qquad \left[\frac{3}{\boldsymbol{L}'}\right] = \varrho^{2n'},\\
\left[\frac{1 - \varrho}{\boldsymbol{L}}\right] = \varrho^{2m}, \qquad \left[\frac{1 - \varrho}{\boldsymbol{L}'}\right] = \varrho^{2m'}
\end{gather*}
it follows that
\begin{align*}
\left[\frac{\varrho}{-\boldsymbol{L}\boldsymbol{L}'}\right] &= \varrho^{m+m'+n+n'} = \varrho^{m''+n''},\\
\left[\frac{3}{-\boldsymbol{L}\boldsymbol{L}'}\right] &= \varrho^{2n+2n'} = \varrho^{2n''},\\
\left[\frac{1 - \varrho}{-\boldsymbol{L}\boldsymbol{L}'}\right] &= \varrho^{2m+2m'} = \varrho^{2m''}
\end{align*}
which was to be proved.

For practical use, it is good to note that the reciprocity law for primes still holds when the two primes are two-term primes and have \emph{the same norm}. For if $a + b\varrho$, $a + b\varrho^2$ are two two-term \emph{conjugate} complex primes, with $a$ and $b$ both different from 0 and, as always, $b \equiv 0\;(\mathrm{mod.}\,3)$, we have $\left[\frac{a + b\varrho}{a + b\varrho^2}\right] = \left[\frac{a + b\varrho^2}{a + b\varrho}\right] = 1$. To see this, it is enough to set up the two congruences
\[ a(a + b\varrho) \equiv a^2 - b^2\;(\mathrm{mod.}\,a + b\varrho^2), \qquad a(a + b\varrho^2) \equiv a^2 - b^2\;(\mathrm{mod.}\,a + b\varrho), \]
from which we get, step by step,
\[ \left[\frac{a + b\varrho}{a + b\varrho^2}\right] = \left[\frac{a}{a + b\varrho^2}\right]^2 \left[\frac{a^2 - b^2}{a + b\varrho^2}\right], \qquad \left[\frac{a + b\varrho^2}{a + b\varrho}\right] = \left[\frac{a}{a + b\varrho}\right]^2 \left[\frac{a^2 - b^2}{a + b\varrho}\right], \]
\Pg{28:32}
\begin{gather*}
\left[\frac{a+b\varrho^2}{a+b\varrho}\right]^2 = \left[\frac{a}{a+b\varrho^2}\right]^2 \left[\frac{a^2-b^2}{a+b\varrho^2}\right], \qquad \left[\frac{a+b\varrho}{a+b\varrho^2}\right]\left[\frac{a+b\varrho^2}{a+b\varrho}\right]^2 = \\
\left[\frac{a}{a+b\varrho^2}\right]\left[\frac{a^2-b^2}{(a+b\varrho^2)^2}\right] = \left[\frac{a+b\varrho^2}{a}\right]\left[\frac{a^2-b^2+(2ab-b^2)\varrho^2}{a^2-b^2}\right] = \\
\left[\frac{b\varrho^2}{a}\right]\left[\frac{(2ab-b^2)\varrho^2}{a^2-b^2}\right] = \left[\frac{\varrho^2}{a}\right]\left[\frac{\varrho^2}{a^2-b^2}\right] = \left[\frac{\varrho}{a^2}\right]\left[\frac{\varrho}{a^2-b^2}\right]^2 = \left[\frac{\varrho}{a^2}\right]^3 = 1.
\end{gather*}

On the other hand, $\left[\frac{a+b\varrho}{a+b\varrho^2}\right] = \left[\frac{a+b\varrho^2}{a+b\varrho}\right]^2$, so $\left[\frac{a+b\varrho}{a+b\varrho^2}\right] = \left[\frac{a+b\varrho^2}{a+b\varrho}\right] = 1$. In the simple reciprocity law, and consequently in the generalized one too, we can therefore drop the condition that the \emph{norms} of the two complex numbers be relatively prime to each other. Thus if the imaginary parts of the two complex numbers $\boldsymbol{P}$ and $\boldsymbol{Q}$ are divisible by 3 and the numbers themselves are relatively prime to one another, we will always have $\left[\frac{\boldsymbol{P}}{\boldsymbol{Q}}\right] = \left[\frac{\boldsymbol{Q}}{\boldsymbol{P}}\right]$, whether or not the norms of $\boldsymbol{P}$ and $\boldsymbol{Q}$ have common divisors. This supplement is needed because we can now find the value of $\left[\frac{\boldsymbol{P}}{\boldsymbol{Q}}\right]$ in general with the greatest ease using only a division scheme, that is, the same operation we use to compute the greatest common divisor of $\boldsymbol{P}$ and $\boldsymbol{Q}$, without having to check whether the norm of each remainder is relatively prime to the norm of the preceding divisor. Compare \emph{A simple algorithm for finding the value of $\EISleg{a}{b}$} in the 4th issue of vol.~27 of this journal.

We come now, finally, to the proof of the theorem stated above on the criteria for the cubic character of the number 3.

\emph{Proof}. If $p$ is a real prime $3n+1$ and $p_1 = a+b\varrho$, $p_2 = a+b\varrho^2$ are its two primary complex prime factors, so that $p_1 \equiv p_2 \equiv 2 \;(\mathrm{mod.}\,3)$; if, further, $r$ is an imaginary $p$th root of unity and $t$ stands for an arbitrary integer not divisible by $p$, then we found above (\emph{Proof of the reciprocity law for cubic residues}):
\begin{gather*}
\EISsum_{k=1}^{k=p-1}\left[\frac{k}{p_1}\right] r^k = \eta = \sqrt[3]{(pp_1)}, \qquad \EISsum\left[\frac{k^2}{p_1}\right] r^k = \vartheta = \sqrt[3]{(pp_2)}, \\
\EISsum\left[\frac{k}{p_1}\right] r^{tk} = \left[\frac{t^2}{p_1}\right]\eta, \qquad \EISsum\left[\frac{k^2}{p_1}\right] r^{tk} = \left[\frac{t}{p_1}\right]\vartheta
\end{gather*}
where all the sums run from $k = 1$ to $k = p-1$, and where \Pg{28:33} the two cube roots are to be chosen so that their product $\eta\vartheta = p$. If we denote by $\boldsymbol{P}_0$, $\boldsymbol{P}_1$, $\boldsymbol{P}_2$ the aggregates of those roots $r^k$ for which $\left[\frac{k}{p_1}\right] = 1$, $\varrho$, or $\varrho^2$, respectively, so that $\boldsymbol{P}_0$, $\boldsymbol{P}_1$, $\boldsymbol{P}_2$ are the three \emph{periods} (in \emph{Gauss}'s sense) into which all the roots $\varOmega$ of the equation
\[ \frac{x^p - 1}{x - 1} = 0 \]
are divided, then we can write down the three equations
\[ \boldsymbol{P}_0 + \varrho\boldsymbol{P}_1 + \varrho^2\boldsymbol{P}_2 = \eta, \quad \boldsymbol{P}_0 + \varrho^2\boldsymbol{P}_1 + \varrho\boldsymbol{P}_2 = \vartheta, \quad \boldsymbol{P}_0 + \boldsymbol{P}_1 + \boldsymbol{P}_2 = -1. \]
Solving these three equations for $\boldsymbol{P}_0$, $\boldsymbol{P}_1$, $\boldsymbol{P}_2$ as the unknowns, we find
\[ \boldsymbol{P}_0 = \frac{1}{3}[-1 + \eta + \vartheta], \quad \boldsymbol{P}_1 = \frac{1}{3}[-1 + \varrho^2\eta + \varrho\vartheta], \quad \boldsymbol{P}_2 = \frac{1}{3}[-1 + \varrho\eta + \varrho^2\vartheta]. \]
Likewise, if $\boldsymbol{S}_t$ denotes the sum of the $t$th powers of the roots contained in the period $\boldsymbol{P}_0$, we find
\[ \boldsymbol{S}_t = \frac{1}{3}\left[-1 + \left[\frac{t^2}{p_1}\right]\eta + \left[\frac{t}{p_1}\right]\vartheta\right]. \]

Consider the equation of degree $\frac{1}{3}(p - 1)$ whose roots are the roots of unity contained in the period $\boldsymbol{P}_0$. Let this equation be
\[ x^{\frac{1}{3}(p-1)} + \boldsymbol{K}_1 x^{\frac{1}{3}(p-1)-1} + \boldsymbol{K}_2 x^{\frac{1}{3}(p-1)-2} + \mathrm{etc.} = 0. \]
The coefficients of this equation will all have the form
\[ \boldsymbol{A}\boldsymbol{P}_0 + \boldsymbol{B}\boldsymbol{P}_1 + \boldsymbol{C}\boldsymbol{P}_2, \]
where $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ are \emph{real} \emph{\textit{integers}}; so they can also be put in the form
\[ \frac{1}{3}(\boldsymbol{D} + \boldsymbol{E}\eta + \boldsymbol{F}\vartheta), \]
where $\boldsymbol{D}$, $\boldsymbol{E}$, $\boldsymbol{F}$ are \emph{complex} \emph{\textit{integers}}.

By \emph{Newton}'s theorem we can now express the \emph{coefficients} of an equation in terms of the \emph{power sums} of the roots. According to this theorem,
\begin{gather*}
\boldsymbol{K}_1 = -\boldsymbol{S}_1, \quad 2\boldsymbol{K}_2 = -\boldsymbol{K}_1\boldsymbol{S}_1 - \boldsymbol{S}_2 = \boldsymbol{S}_1^2 - \boldsymbol{S}_2,\\
3\boldsymbol{K}_3 = -\boldsymbol{K}_2\boldsymbol{S}_1 - \boldsymbol{K}_1\boldsymbol{S}_2 - \boldsymbol{S}_3 = \frac{1}{2}(3\boldsymbol{S}_1\boldsymbol{S}_2 - \boldsymbol{S}_1^3 - 2\boldsymbol{S}_3) \text{ etc.}
\end{gather*}
Now put, in general,
\[ \boldsymbol{K}_t = \frac{1}{3}(\boldsymbol{D}_t + \boldsymbol{E}_t\eta + \boldsymbol{F}_t\vartheta), \]
substitute the values found above for $\boldsymbol{S}_1$, $\boldsymbol{S}_2$, $\boldsymbol{S}_3$, and so on into the equations just obtained, and note also that $\eta\vartheta = p$, $\eta^2 = p_1\vartheta$, $\vartheta^2 = p_2\eta$, $\eta^3 = pp_1$, $\vartheta^3\Sic{60} = pp_2$. We get
\begin{gather*}
\boldsymbol{D}_1 = 1, \quad \boldsymbol{E}_1 = -1, \quad \boldsymbol{F}_1 = -1,\\
\boldsymbol{D}_2 = \frac{1}{3}(p + 2), \quad \boldsymbol{E}_2 = \frac{1}{6}\left(p_2 - 2 - 3\left[\frac{4}{p_1}\right]\right), \quad \boldsymbol{F}_2 = \frac{1}{6}\left(p_1 - 2 - 3\left[\frac{2}{p_1}\right]\right),
\end{gather*}
\Pg{28:34}
\begin{gather*}
\boldsymbol{D}_3 = \frac{1}{2\pdot 27}\left\{28 + 6p - pp_1 - pp_2 + 9p\left[\frac{4}{p_1}\right] + 9p\left[\frac{2}{p_1}\right]\right\},\\
\boldsymbol{E}_3 = \frac{1}{2\pdot 27}\left\{-12 - 3p + 3p_2 - 9\left[\frac{4}{p_1}\right] + 9p_2\left[\frac{2}{p_1}\right] - 18\left[\frac{9}{p_1}\right]\right\},\\
\boldsymbol{F}_3 = \frac{1}{2\pdot 27}\left\{-12 - 3p + 3p_1 - 9\left[\frac{2}{p_1}\right] + 9p_1\left[\frac{4}{p_1}\right] - 18\left[\frac{3}{p_1}\right]\right\},\\
\text{etc.}
\end{gather*}

The equation for $\boldsymbol{F}_2$ proves that $p_1 - 2 - 3\left[\frac{2}{p_1}\right]$ is divisible by 6. So we have $p_1 \equiv 3\left[\frac{2}{p_1}\right] \equiv \left[\frac{2}{p_1}\right] \;(\mathrm{mod.}\,2)$; that is, $\left[\frac{2}{p_1}\right] = 1$, $\varrho$, or $\varrho^2$, according as $p_1 \equiv 1$, $\varrho$, or $\varrho^2 \;(\mathrm{mod.}\,2)$. That is, $\left[\frac{2}{p_1}\right] = \left[\frac{p_1}{2}\right]$, as followed from the reciprocity law but has now been found by a new route.

The formula for $\boldsymbol{F}_3$ proves that
\[ -4 - p + p_1 - 3\left[\frac{2}{p_1}\right] + 3p_1\left[\frac{4}{p_1}\right] - 6\left[\frac{3}{p_1}\right] \equiv 0 \;(\mathrm{mod.}\,9). \]
Now $p_1 \equiv -1 \;(\mathrm{mod.}\,3)$, so $3p_1 \equiv -3 \;(\mathrm{mod.}\,9)$; and the sum $\left[\frac{2}{p_1}\right] + \left[\frac{4}{p_1}\right]$ can only be $= -1$ or $= 2$, so it is always $\equiv -1 \;(\mathrm{mod.}\,3)$. Taking this into account, we get $-3\left[\frac{2}{p_1}\right] + 3p_1\left[\frac{4}{p_1}\right] \equiv 3 \;(\mathrm{mod.}\,9)$. Consequently the congruence above goes over into
\begin{gather*}
-1 - p + p_1 - 6\left[\frac{3}{p_1}\right] \equiv 0 \;(\mathrm{mod.}\,9) \quad \mathrm{or}\\
\tfrac{1}{3}(-1 - p + p_1) \equiv 2\left[\frac{3}{p_1}\right] \;(\mathrm{mod.}\,3), \qquad \left[\frac{3}{p_1}\right] \equiv \tfrac{1}{3}(p + 1 - p_1) \;(\mathrm{mod.}\,3).
\end{gather*}

So if we put $p_1 = a + b\varrho$, $a = 3\alpha\Sic{61} + 2$, $b = 3\beta$, we have $\left[\frac{3}{p_1}\right] \equiv \tfrac{1}{3}(p - 1) - \alpha - \beta\varrho \;(\mathrm{mod.}\,3)$. Further,
\[ p = a^2 - ab + b^2 = 9\alpha^2 + 12\alpha + 4 - 9\alpha\beta - 6\beta + 9\beta^2 \equiv 3\alpha + 3\beta + 4 \;(\mathrm{mod.}\,9), \]
and hence
\[ \tfrac{1}{3}(p - 1) \equiv \alpha + \beta + 1 \;(\mathrm{mod.}\,3). \]
Combining this congruence with the previous one gives
\[ \left[\frac{3}{p_1}\right] \equiv 1 + \beta(1 - \varrho) \quad (\mathrm{mod.}\,3). \]
So, according as $\beta \equiv 0, 1, 2 \;(\mathrm{mod.}\,3)$, we get
\[ \left[\frac{3}{p_1}\right] \equiv 1,\ \varrho^2,\ \varrho \;(\mathrm{mod.}\,3). \]
This can happen only if in the three cases, respectively, \Pg{28:35} $\left[\frac{3}{p_1}\right] = 1,\ \varrho^2,\ \varrho$. So in all cases
\[ \left[\frac{3}{p_1}\right] = \varrho^{2\beta}; \quad \text{which was to be proved.} \]

If we continue the formulas above for the various $\boldsymbol{D}$, $\boldsymbol{E}$, $\boldsymbol{F}$ as far as we like, we can derive as many theorems as we like by the same route. The principle used here, however, is also important for the theory of higher power residues, and in particular yields the supplementary theorems that are not contained in the general reciprocity laws. In this way, for example, we get with the greatest ease the theorem that \emph{Gauss} proved in the last 9 sections of his second paper on biquadratic residues.

\emph{Note}. There is a \emph{misprint} in the formula I gave on p.~282 of the third issue of vol.~27. The formula is in fact
\begin{align*}
& p\left\{\frac{\mathrm{tang}\,\frac{p\pi}{q}}{\mathrm{tang}\,\frac{2\pi}{q}} + \frac{\mathrm{tang}\,\frac{2p\pi}{q}}{\mathrm{tang}\,\frac{4\pi}{q}} + \EISdots{3} + \frac{\mathrm{tang}\,\frac{\frac{1}{2}(q-1)p\pi}{q}}{\mathrm{tang}\,\frac{(q-1)\pi}{q}}\right\} \\
& + q\left\{\frac{\mathrm{tang}\,\frac{q\pi}{p}}{\mathrm{tang}\,\frac{2\pi}{p}} + \frac{\mathrm{tang}\,\frac{2q\pi}{p}}{\mathrm{tang}\,\frac{4\pi}{p}} + \EISdots{3} + \frac{\mathrm{tang}\,\frac{\frac{1}{2}(p-1)q\pi}{p}}{\mathrm{tang}\,\frac{(p-1)\pi}{p}}\right\} = -\frac{1}{4}(p-q)^2
\end{align*}
on the right it incorrectly reads $-\frac{1}{2}(p-q)^2$.

Please also correct a misprint in the second issue on p.~106. The sign $-$ has been omitted there in front of $a\varDelta^2$, $b\varDelta^2$, $c\varDelta^2$, $d\varDelta^2$.

\par\Needspace{20\baselineskip}%
\Paper{E18}{5}{Remarkable transformations of some series}{By Mr.~G. Eisenstein of Berlin.}{Continuation of the article No.~14, volume 27 of this journal. That article begins in issue 3 of volume 27.}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~36--40 (\emph{Mathematische Werke}, no.~7)}{Crelle 28 (1844)}{Remarkable transformations of some series}%
\par\Needspace{5\baselineskip}%
\Pg{28:36}%
\Keep\Sec{New expansions of the elliptic functions.}{New expansions of the elliptic functions.}

Putting $\boldsymbol{K} = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k^2 \sin^2 \varphi)}}$, $\boldsymbol{K}' = \int_0^{\frac{1}{2}\pi} \frac{d\varphi}{\sqrt{(1 - k'^2 \sin^2 \varphi)}}$, $k^2 + k'^2 = 1$, $p = e^{\pi \frac{\boldsymbol{K}'}{\boldsymbol{K}}}$, we have these very simple formulas:
\begin{gather*}
\sqrt{\left(\frac{2\boldsymbol{K}}{\pi}\right)} = 1 + \cfrac{2}{p - \cfrac{p}{p^3 + 1 - \cfrac{p^3}{p^5 + 1 - \cfrac{p^5}{p^7 + 1 - \mathrm{etc.}}}}}
\\
\sqrt{\left(\frac{2k'\boldsymbol{K}}{\pi}\right)} = 1 - \cfrac{2}{p + \cfrac{p}{p^3 - 1 + \cfrac{p^3}{p^5 - 1 + \cfrac{p^5}{p^7 - 1 + \mathrm{etc.}}}}}.
\end{gather*}
We can therefore express \emph{the square} of the first continued fraction by another continued fraction with just as simple a pattern, namely the following:
\begin{gather*}
1 + 4p : (1 + p^2 - p(1 + p^2)^2 : (1 + p^4 + p^3(1 - p^2)^2 : (1 + p^6 - p^3(1 + p^4)^2
\\
: (1 + p^8 + p^5(1 - p^4)^2 : (1 + p^{10} - \mathrm{etc.}))))),
\end{gather*}
whose value is $\frac{2\boldsymbol{K}}{\pi}$.

Giving the symbols
\[
\mathrm{sin\,am}, \quad \mathrm{cos\,am}, \quad \varDelta\,\mathrm{am}, \quad \mathrm{tang\,am}
\]
the same meaning as in Mr.~\emph{Jacobi}'s ``\emph{Fundamenta nova}'', and writing for short
\[
\sqrt{-1} = i, \qquad z = e^{\frac{\pi x}{2\boldsymbol{K}} i}, \qquad p = e^{\frac{\boldsymbol{K}'\pi}{\boldsymbol{K}}} \quad (\text{which assumes } p > 1),
\]
we have
\[
\mathrm{sin\,am}\, x = \frac{2}{\sqrt[4]{p} \cdot \sqrt{k}} \sin \frac{\pi x}{2\boldsymbol{K}} \cdot (\boldsymbol{A}^2 + \boldsymbol{B}^2),
\]
\Pg{28:37}
\[ \boldsymbol{A}+\boldsymbol{B}i = \cfrac{1}{1-\cfrac{z^2}{1+p-\cfrac{pz^2}{1+p^2-\cfrac{p^2z^2}{1+p^3-\cfrac{p^3z^2}{1+p^4-\cfrac{p^4z^2}{1+p^5-\mathrm{etc.\ in\ inf.}}}}}}}. \]

\[ \mathrm{cos\,am}\,x = \frac{2}{\sqrt[4]{p}}\sqrt{\left(\frac{k'}{k}\right)}\cos\frac{\pi x}{2\boldsymbol{K}}\pdot(\boldsymbol{C}^2+\boldsymbol{D}^2), \]

\[ \boldsymbol{C}+\boldsymbol{D}i = \cfrac{1}{1+\cfrac{z^2}{1-p-\cfrac{pz^2}{1+p^2+\cfrac{p^2z^2}{1-p^3-\cfrac{p^3z^2}{1+p^4+\cfrac{p^4z^2}{1-p^5-\mathrm{etc.}}}}}}} \]

\[ \frac{\mathrm{sin\,am}\,x}{\varDelta\,\mathrm{am}\,x} = \frac{2}{\sqrt[4]{p}\,\sqrt{(kk')}}\sin\frac{\pi x}{2\boldsymbol{K}}\pdot(\boldsymbol{E}^2+\boldsymbol{F}^2), \]

\[ \boldsymbol{E}+\boldsymbol{F}i = \cfrac{1}{1-\cfrac{z^2}{1-p+\cfrac{pz^2}{1+p^2-\cfrac{p^2z^2}{1-p^3+\cfrac{p^3z^2}{1+p^4-\cfrac{p^4z^2}{1-p^5+\mathrm{etc.}}}}}}} \]

\[ \frac{\mathrm{cos\,am}\,x}{\varDelta\,\mathrm{am}\,x} = \frac{2}{\sqrt[4]{p}\,\sqrt{k}}\cos\frac{\pi x}{2\boldsymbol{K}}\pdot(\boldsymbol{G}^2+\boldsymbol{H}^2), \]

\[ \boldsymbol{G}+\boldsymbol{H}i = \cfrac{1}{1+\cfrac{z^2}{1+p+\cfrac{pz^2}{1+p^2+\cfrac{p^2z^2}{1+p^3+\cfrac{p^3z^2}{1+p^4+\cfrac{p^4z^2}{1+p^5+\mathrm{etc.}}}}}}} \]

\[ \varDelta\,\mathrm{am}\,x = \sqrt{k'}\pdot(\boldsymbol{P}^2+\boldsymbol{Q}^2), \]

\[ \boldsymbol{P}+\boldsymbol{Q}i = \cfrac{1}{1+\cfrac{2pz^2}{1-p^2-\cfrac{(1-p^4)pz^2}{1-p^4+\cfrac{(1-p^4)p^3z^2}{1-p^6-\cfrac{(1-p^8)p^3z^2}{1-p^8+\cfrac{(1-p^8)p^5z^2}{1-p^{10}-\mathrm{etc.}}}}}}} \]
\Pg{28:38}%
\[
\mathrm{tang\,am}\,x = \frac{1}{\sqrt{k'}}\,\mathrm{tang}\,\frac{\pi x}{2\boldsymbol{K}}\cdot(\boldsymbol{R}^2 + \boldsymbol{S}^2),
\]
\[
\boldsymbol{R} + \boldsymbol{S}i = \cfrac{1}{1 - \cfrac{2z^2}{1 - p^2 + \cfrac{(1 - p^4)z^2}{1 - p^4 - \cfrac{(1 - p^4)p^2z^2}{1 - p^6 + \cfrac{(1 - p^8)p^2z^2}{1 - p^8 - \cfrac{(1 - p^8)p^4z^2}{1 - p^{10} + \mathrm{etc.}}}}}}}
\]

There are a great many other new expansions of elliptic functions, which I am saving for another paper, where I will try to explain them and the principles behind them.

\EISrule

For the case where $n$ is an \emph{odd} integer and $\omega$ denotes a \emph{primitive} root of the equation $\omega^n = 1$, Mr.~\emph{Gauss} has given the formula
\[
1 + \omega^{-1} + \omega^{-3} + \omega^{-6} + \EISdots{4} + \omega^{-\frac{1}{2}(n(n-1))} = (1 - \omega)(1 - \omega^3)(1 - \omega^5)\EISdots{4}(1 - \omega^{n-2}).
\]
By transforming this product into the following series
\[
1 + \frac{1 - \omega}{1 - \omega^2} + \frac{(1 - \omega)(1 - \omega^3)}{(1 - \omega^2)(1 - \omega^4)} + \frac{(1 - \omega)(1 - \omega^3)(1 - \omega^5)}{(1 - \omega^2)(1 - \omega^4)(1 - \omega^6)} + \mathrm{etc.}
\]
and expanding that series as a continued fraction, I find
\[
\cfrac{1}{1 - \cfrac{1}{1 + \omega - \cfrac{\omega}{1 + \omega^2 - \cfrac{\omega^2}{1 + \omega^3 - \EISdots{4} - \cfrac{\omega^{n-2}}{1 + \omega^{n-1}}}}}}.
\]
This gives the remarkable equation
\begin{gather*}
1 + \omega^{-1} + \omega^{-3} + \omega^{-6} + \EISdots{4} + \omega^{-\frac{1}{2}(n(n-1))} \\
= \cfrac{1}{1 - \cfrac{1}{1 + \omega - \cfrac{\omega}{1 + \omega^2 - \cfrac{\omega^2}{1 + \omega^3 - \EISdots{4} - \cfrac{\omega^{n-2}}{1 + \omega^{n-1}}}}}}.
\end{gather*}
On the other hand, as we know,
\[
1 + \omega^{-1} + \omega^{-3} + \omega^{-6} + \EISdots{4} + \omega^{-\frac{1}{2}(n(n-1))} = \omega^{-\frac{1}{8}(n^2-1)}\sqrt{((-1)^{\frac{1}{2}(n-1)}\pdot n)},
\]
where the sign of the radical can be determined by the known methods. Thus we also have \Pg{28:39}
\[
\sqrt{((-1)^{\frac{1}{2}(n-1)}\pdot n)} = \CFstep{\omega^{\frac{1}{8}(n^2-1)}}{1 - }{\CFstep{1}{1 + \omega - }{\CFstep{\omega}{1 + \omega^2 - }{\CFstep{\omega^2}{1 + \omega^3 - \EISdots{4} - }{\CFend{\omega^{n-2}}{1 + \omega^{n-1}}.}}}}.
\]

This expression for the radical $\sqrt{(\pm n)}$ as a finite continued fraction with so simple a pattern seems very remarkable to me, and I do not believe that any formula like it is already known.

I note further that we have
\begin{gather*}
\left(1 - \frac{z}{p}\right)\left(1 - \frac{z}{p^2}\right)\left(1 - \frac{z}{p^3\Sic{63}}\right) \mathrm{in\ inf.} = \varphi(z) \\
= 1 + \CFstep{z}{1 - p - }{\CFstep{z}{\frac{1 - p^2}{1 - p} + }{\CFstep{p^2 z}{1 - p^3 - }{\CFstep{p z}{\frac{1 - p^4}{1 - p^2} + }{\CFstep{p^4 z}{1 - p^5 - }{\CFend{p^2 z}{\frac{1 - p^6}{1 - p^3} + \mathrm{etc.}}}}}}}.
\end{gather*}

All the denominators here are polynomials in $p$. If we set $z = 1$ and take $p$ to be an integer, all the denominators and all the numerators will be integers, and the former will always exceed the latter. We conclude that the value of the infinite product $\left(1 - \frac{1}{p}\right)\left(1 - \frac{1}{p^2}\right)\left(1 - \frac{1}{p^3}\right)\EISdots{4}$ is always \emph{irrational,} when $p$ is an integer and $> 1$. Using the formula $\varphi(z) = \left(1 - \frac{z}{p}\right)\varphi\left(\frac{z}{p}\right)$, we can express $\varphi(z)$ rationally in terms of another function $\varphi(\zeta)$ whose variable can be made as small as we please. So by looking closely at the continued fraction we can easily draw a more general proposition from it; we leave this to the reader.

All the continued fractions we have presented here are only special examples. The methods we used to arrive at them gave us continued fractions of such generality that I venture to say that, besides a host of new and very remarkable results as special cases, they include all the continued fractions found up to \Pg{28:40} now, especially every one of Mr.~\emph{Gauss}'s. We will explain this on another occasion.

What interested me greatly in these investigations was the identities that appear when we compare the results. For example, since the continued fraction into which we expanded the series $1 + \omega^{-1} + \omega^{-3} + \EISdots{3}$ $\EISdots{3} + \omega^{-\frac{1}{2}(n(n-1))}\Sic{66}$ can also be found without the help of Mr.~\emph{Gauss}'s transformation, we have a new way to verify that ingenious transformation. There are analogous results for the formulas that concern elliptic functions.

\par\Needspace{18\baselineskip}%
\Paper{E19}{6}{The law of reciprocity drawn from Mr.~Gauss's formulas, without first finding the sign of the radical}{By Mr.~G. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~41--43 (\emph{Mathematische Werke}, no.~18)}{Crelle 28 (1844)}{The law of reciprocity drawn from Mr. Gauss's formulas, without first finding the sign of the radical}%
\leavevmode \Pg{28:41} Mr.~\emph{Gauss} derived the law of reciprocity between any two odd primes from the remarkable formulas in his fine paper entitled ``Summatio quarundam serierum singularium'' [Summation of certain singular series]. This proof, which can also be found in an excellent paper by Mr.~\emph{Dirichlet},\footnote{``Sur l'usage des intégrales définies dans la sommation des séries finies ou infinies'' [On the use of definite integrals in the summation of finite or infinite series], vol.~XVII of this journal.} is now well known, and we know that Mr.~\emph{Gauss}'s argument necessarily requires \emph{determining the sign of the radical} that occurs in the formulas cited. But determining this sign is one of the hardest problems in the science of numbers, and the investigations needed beforehand to overcome this difficulty seem to take much away from the simplicity of the proof. We will show here how to derive the law of reciprocity from Mr.~\emph{Gauss}'s formulas \emph{without having determined the sign of the radical}.

Let $p$ and $q$ be two odd primes, and suppose $q > p$; let $r$ also be an imaginary root of the equation $x^p = 1$, and put, for short,
\[ \EISsum_{k=1}^{k=p-1} \EISleg{k}{p} r^k = \boldsymbol{S}, \qquad \EISsum_{k=1}^{k=p-1} \EISleg{k}{p} r^{qk} = \boldsymbol{S}_q. \]
Mr.~\emph{Gauss}'s formulas give the two equations
\begin{gather*}
\boldsymbol{S}_q = \EISleg{q}{p} \boldsymbol{S}, \tag*{($\alpha$.)} \\
\boldsymbol{S}^2 = (-1)^{\frac{1}{2}(p-1)} p. \tag*{($\beta$.)}
\end{gather*}
If we raise the second of these equations to the power $\frac{1}{2}(q+1)$ and subtract the first after multiplying it by $\boldsymbol{S}$, we find
\[ \boldsymbol{S}^{q+1} - \boldsymbol{S} \boldsymbol{S}_q\Sic{68} = (-1)^{\frac{1}{2}(p-1)\,\frac{1}{2}(q+1)} p^{\frac{1}{2}(q+1)} - \EISleg{q}{p} \boldsymbol{S}^2. \]
Substituting the value of the square $\boldsymbol{S}^2$ given by equation ($\beta$.), we have \Pg{28:42}
\[ \boldsymbol{S}(\boldsymbol{S}^{q}\Sic{69} - \boldsymbol{S}_q) = (-1)^{\frac{1}{2}(p-1)} p \left((-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} p^{\frac{1}{2}(q-1)} - \EISleg{q}{p}\right). \tag*{($\gamma$.)} \]
For short, we will denote the expression on the right\Sic{70} by $\chi$.

Expanding the power $\boldsymbol{S}^q$, we can easily see that it contains: 1) The $q$th powers of all the individual terms of the series $\boldsymbol{S}$, that is, the terms of the form $\EISleg{k}{p}^{q} r^{qk} = \EISleg{k}{p} r^{qk}$. The sum of these terms will be $= \boldsymbol{S}_q$. 2) A number of terms whose coefficients are divisible by $q$.

So we see that the expression $\boldsymbol{S}(\boldsymbol{S}^q - \boldsymbol{S}_q)$ can be written in the form
\[ q(\boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{K}r^{p-2}), \]
where $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} $\boldsymbol{K}$ are real integers. We therefore have
\[ \chi = q(\boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{K}r^{p-2}). \]

Since nothing prevents us from replacing $r$ throughout these results by its other values
\[ r^2,\; r^3,\; r^4,\; \EISdots{4}\; r^{p-1}, \]
we also have
\begin{align*}
\chi &= q(\boldsymbol{A} + \boldsymbol{B}r^2 + \boldsymbol{C}r^4 + \EISdots{4}), \\
\chi &= q(\boldsymbol{A} + \boldsymbol{B}r^3 + \boldsymbol{C}r^6 + \EISdots{4}), \\
\EISdotline \\
\chi &= q\Sic{71}(\boldsymbol{A} + \boldsymbol{B}r^{p-1} + \boldsymbol{C}r^{2(p-1)} + \EISdots{4}).
\end{align*}
Adding these $p - 1$ equations gives
\[ (p-1)\chi = q((p-1)\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} - \EISdots{4} - \boldsymbol{K}), \]
which proves that $(p-1)\chi$ is divisible by $q$. Since $p(p-1)$ is not divisible by $q$, we conclude from this that
\begin{align*}
(-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} p^{\frac{1}{2}(q-1)} &\equiv \EISleg{q}{p} \;(\mathrm{mod.}\,q), \\
p^{\frac{1}{2}(q-1)} &\equiv (-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} \EISleg{q}{p} \;(\mathrm{mod.}\,q),
\end{align*}
which gives
\[ \EISleg{p}{q} = (-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} \EISleg{q}{p}, \]
just what we had to prove.

\EISrule

By a similar argument we will prove the theorem about the number 2, that is, the formula $\EISleg{2}{q} = (-1)^{\frac{1}{8}(q^2-1)}$.

Combining the two equations
\[ (\EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{\gamma})^2 = 8, \qquad \EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{q\gamma} = (-1)^{\frac{1}{8}(q^2-1)} \EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{\gamma}, \]
\Pg{28:43} where $\zeta$ denotes a primitive root of the equation $x^8 = 1$ and the sums are to run over the four integers $\gamma$ less than 8 and relatively prime to it, we easily get
\begin{align*}
&(\EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{\gamma})\,[(\EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{\gamma})^{q} - \EISsum(-1)^{\frac{1}{8}(\gamma^2-1)}\zeta^{q\gamma}] \\
&\qquad = 8\,(8^{\frac{1}{2}(q-1)} - (-1)^{\frac{1}{8}(q^2-1)}).
\end{align*}
By the same reasoning as above, we conclude that the right-hand side is divisible by $q$, which gives the congruence
\[ 8^{\frac{1}{2}(q-1)} \equiv (-1)^{\frac{1}{8}(q^2-1)} \;(\mathrm{mod.}\,q), \]
and hence
\[ \EISleg{8}{q} = \EISleg{2}{q} = (-1)^{\frac{1}{8}(q^2-1)}. \]

\Closing{Berlin, May 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E20}{7}{A new proof and a generalization of the binomial theorem}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~44--48 (\emph{Mathematische Werke}, no.~19)}{Crelle 28 (1844)}{A new proof and a generalization of the binomial theorem}%
\leavevmode \Pg{28:44} \emph{Lemma}. ``If $m$ and $n$ are two positive integers, the expression
\[ \frac{p^m - 1}{p^n - 1} \]
goes over into $\frac{m}{n}$ for $p = 1$.''

Indeed, if we divide the numerator and denominator of this expression by $p - 1$, we get
\[ \frac{p^{m-1} + p^{m-2} + \EISdots{4} + p + 1}{p^{n-1} + p^{n-2} + \EISdots{4} + p + 1}, \]
and this quotient obviously goes over into $\frac{m}{n}$ for $p = 1$. From this it follows easily that the same is true when $m$ and $n$ are arbitrary.

Consider the expression
\[ \tag*{1.} \varphi(x, \alpha) = (1 + x)(1 + px)(1 + p^2 x) \EISdots{4} (1 + p^{\alpha-1} x). \]
It obviously satisfies the relation
\[ \tag*{2.} (1 + p^\alpha x)\varphi(x) = (1 + x)\varphi(px). \]
Since $\varphi(x, \alpha)$ is a polynomial of degree $\alpha$ in $x$, we can set
\[ \tag*{3.} \varphi(x, \alpha) = \boldsymbol{A}_0 + \boldsymbol{A}_1 x + \boldsymbol{A}_2 x^2 + \EISdots{4} + \boldsymbol{A}_\alpha x^\alpha, \]
and the question is to find the coefficients $\boldsymbol{A}$. First, $\boldsymbol{A}_0 = 1$. To find $\boldsymbol{A}_t$ in general, substitute the series for $\varphi(x)$ and $\varphi(px)$ into relation (2.). This gives
\[ (1 + p^\alpha x)\EISsum_{t=0}^{t=\alpha} \boldsymbol{A}_t x^t = (1 + x)\EISsum_{t=0}^{t=\alpha} \boldsymbol{A}_t p^t x^t. \]
Comparing the terms multiplied on the two sides by the same power of $x$ therefore gives the equation for the coefficients
\[ \boldsymbol{A}_t + p^\alpha \boldsymbol{A}_{t-1} = \boldsymbol{A}_t p^t + \boldsymbol{A}_{t-1} p^{t-1}, \]
and from this we get
\[ \tag*{4.} \boldsymbol{A}_t = \frac{p^\alpha - p^{t-1}}{p^t - 1} \boldsymbol{A}_{t-1}, \]
and hence
\[ \boldsymbol{A}_t = \frac{p^\alpha - p^{t-1}}{p^t - 1} \cdot \frac{p^\alpha - p^{t-2}}{p^{t-1} - 1} \EISdots{4} \frac{p^\alpha - 1}{p - 1} \boldsymbol{A}_0. \]
\Pg{28:45} Since $\boldsymbol{A}_0 = 1$ and $1 + 2 + 3 + \EISdots{4} + t - 1 = \frac{1}{2}t(t - 1)$, we can also write the expression for $\boldsymbol{A}_t$ as follows:
\[ \boldsymbol{A}_t = \frac{p^\alpha - 1}{p - 1} \cdot \frac{p^{\alpha-1} - 1}{p^2 - 1} \EISdots{4} \frac{p^{\alpha-t+1} - 1}{p^t - 1} \cdot p^{\frac{1}{2}t(t-1)}. \tag*{5.} \]
Thus we have
\begin{align*}
\varphi(x, \alpha) &= (1 + x)(1 + px)(1 + p^2 x) \EISdots{4} (1 + p^{\alpha-1} x) \tag*{6.} \\
&= \EISsum_{t=0}^{t=\alpha} \boldsymbol{A}_t x^t = \EISsum_{t=0}^{t=\alpha} \frac{p^\alpha - 1}{p - 1} \cdot \frac{p^{\alpha-1} - 1}{p^2 - 1} \EISdots{4} \frac{p^{\alpha-t+1} - 1}{p^t - 1} \, p^{\frac{1}{2}t(t-1)} x^t.
\end{align*}
If we put $p = 1$ in this formula, which holds for every value of $p$, we get $(1 + x)^\alpha$ on the left, while on the right the general coefficient $\boldsymbol{A}_t$ goes over, by the \emph{lemma} above, into
\[ \frac{\alpha}{1} \cdot \frac{\alpha - 1}{2} \cdot \frac{\alpha - 2}{3} \EISdots{4} \frac{\alpha - t + 1}{t}, \]
so that
\[ (1 + x)^\alpha = 1 + \frac{\alpha}{1} x + \frac{\alpha(\alpha - 1)}{1\pdot 2} x^2 + \EISdots{3} + x^\alpha. \tag*{7.} \]

This example shows how useful it is to look at expressions as \emph{special cases} of other, \emph{more general} ones. Introducing the new variable $p$ made it possible to establish a relation of the form (2.), which remains valid in the special case $p = 1$ too, to be sure, but then gives us nothing for the expansion, because the two sides become identical.

\EISrule

The coefficients $\boldsymbol{A}_t$, which are themselves at bottom functions of the form $\varphi(x)$, have properties much like those of the binomial coefficients, and, as we see, include the latter as special cases. If $\alpha$ and $\beta$ are any two positive integers, and if in the relation
\begin{gather*}
(1 + x)(1 + px) \EISdots{4} (1 + p^{\alpha+\beta-1} x) = \\
(1 + x)(1 + px) \EISdots{4} (1 + p^{\alpha-1} x) \times (1 + p^\alpha x)(1 + p\pdot p^\alpha x) \EISdots{4} (1 + p^{\beta-1}\pdot p^\alpha x),
\end{gather*}
that is, in
\[ \varphi(x, \alpha + \beta) = \varphi(x, \alpha)\pdot\varphi(p^\alpha x, \beta), \]
we substitute the series from (6.) for the three functions $\varphi$, then compare corresponding terms, we get
\[ \boldsymbol{C}_t = \boldsymbol{A}_t + \boldsymbol{A}_{t-1} \boldsymbol{B}_1 p^\alpha + \boldsymbol{A}_{t-2} \boldsymbol{B}_2 p^{2\alpha} + \EISdots{4} + \boldsymbol{B}_t p^{t\alpha}. \tag*{8.} \]
Here $\boldsymbol{B}_t$, $\boldsymbol{C}_t$ denote what $\boldsymbol{A}_t$ becomes when we put $\beta$, $\alpha + \beta$, respectively, in place of $\alpha$. If we put $p^\alpha = u$, $p^\beta = v$ throughout (8.), both sides become polynomials in $u$ and $v$, and $\alpha$ and $\beta$ no longer appear \Pg{28:46} anywhere except implicitly in $u$ and $v$. Now bring everything to one side of the equation. We then have a \emph{polynomial} in $u$ and $v$ that \emph{vanishes} for \emph{infinitely many} values of these two variables (corresponding to all positive integer values of $\alpha$ and $\beta$), and for that very reason must vanish \emph{identically}, that is, for every value of $u$ and $v$.\footnote{A polynomial must already vanish \emph{identically} as soon as we know that the number of values of the variables for which it vanishes exceeds its degree by one.} This proves that formula (8.) holds for every value of $\alpha$ and $\beta$. Now extend the meaning of $\varphi(x, \alpha)$ by letting this symbol stand, for every value of $\alpha$, for the series $\EISsum_{t=0}^{t=\infty} \boldsymbol{A}_t x^t$ (whenever it converges). It then follows, working back from what we have just proved, that the relation
\[ \varphi(x, \alpha + \beta) = \varphi(x, \alpha)\pdot\varphi(p^{\alpha} x, \beta) \tag*{9.} \]
holds not only for integer but also for arbitrary values of $\alpha$ and $\beta$. And from this it follows in turn, if we put $p = 1$, that the series
\[ 1 + \frac{\alpha}{1} x + \frac{\alpha(\alpha - 1)}{1\pdot 2} x^2 + \frac{\alpha(\alpha - 1)(\alpha - 2)}{1\pdot 2\pdot 3} x^3 \ \mathrm{etc.} = \psi(\alpha) \]
satisfies the relation
\[ \psi(\alpha + \beta) = \psi(\alpha)\psi(\beta) \tag*{10.} \]
for every value of $\alpha$ and $\beta$. This relation gives at once, by familiar arguments (used, for example, by \emph{Dirichlet} and \emph{Ohm}), the proof of the \emph{general binomial theorem} for \emph{arbitrary} exponents.

The function $\varphi(x, \alpha)$ as defined in (1.) is only a special case of the infinite product
\[ \frac{(1 + x)(1 + px)(1 + p^2 x)\ \mathrm{in\ inf.}}{(1 + p^{\alpha} x)(1 + p^{\alpha+1} x)(1 + p^{\alpha+2} x)\ \mathrm{in\ inf.}}, \]
which goes over into the $\varphi(x, \alpha)$ of (1.) whenever $\alpha$ is a \emph{positive integer}. This infinite product always converges if we take $\boldsymbol{N}\Sic{75}(p) < 1$, which we will therefore do here. If we try to expand it in a series in powers of $x$ by the principle used above, we find exactly the same expansion as for $\varphi(x, \alpha)$, only now $\alpha$ is arbitrary, and for every value of $\alpha$ we have
\[ \frac{(1 + x)(1 + px)(1 + p^2 x)\ \mathrm{in\ inf.}}{(1 + p^{\alpha} x)(1 + p^{\alpha+1} x)(1 + p^{\alpha+2} x)\ \mathrm{in\ inf.}} = \varphi(x, \alpha) = \EISsum_{t=0}^{t=\infty} \boldsymbol{A}_t x^t, \tag*{11.} \]
where
\[ \boldsymbol{A}_t = \frac{(p^{\alpha} - 1)(p^{\alpha} - p)(p^{\alpha} - p^2)\EISdots{4}(p^{\alpha} - p^{t-1})}{(p - 1)(p^2 - 1)(p^3 - 1)\EISdots{4}(p^t - 1)};\quad \boldsymbol{N}(p) < 1. \]
\Pg{28:47} This formula at the same time gives a new confirmation of relation (9.).

Relation (9.) gives interesting results for special values of $\alpha$ and $\beta$. For example, we see that dividing one by a series of the form $\EISsum \boldsymbol{A}_t x^t$ again gives a series of a similar form, and so on.

Putting $\alpha = \infty$ in (11.), we get $p^{\alpha} = 0$ and hence
\[
(1 + x)(1 + px)(1 + p^2 x)\ \mathrm{in\ inf.} = \EISsum_{t=0}^{t=\infty} \frac{(-1)^t p^{\frac{1}{2}t(t-1)}}{(p - 1)(p^2 - 1)\EISdots{4}(p^t - 1)}\, x^t. \tag*{12.}
\]
The infinite series on the right is one of the few that \emph{converge for all values of $x$.} Indeed, the ratio of two successive coefficients is
\[
-\frac{p^t}{p^{t+1} - 1},
\]
which, since $\boldsymbol{N}(p) < 1$, converges to zero for $t = \infty$.

Putting $p = 1\Sic{76}$ in (8.) gives the relation between the binomial coefficients that is also known as the \emph{binomial theorem for factorials}.

The product on the left in (12.) obviously vanishes for the following values of $x$:
\[
x = -1,\quad -\frac{1}{p},\quad -\frac{1}{p^2},\quad -\frac{1}{p^3},\ \mathrm{etc.}
\]
and for no others. So these are all the roots of the transcendental equation
\[
\EISsum_{t=0}^{t=\infty} \frac{(-1)^t p^{\frac{1}{2}t(t-1)}}{(p - 1)(p^2 - 1)\EISdots{4}(p^t - 1)}\, x^t = 0.
\]
This observation gives infinitely many series, all $= 0$, for example,
\begin{gather*}
1 + \frac{1}{p - 1} + \frac{p}{(p - 1)(p^2 - 1)} + \frac{p^3}{(p - 1)(p^2 - 1)(p^3 - 1)} + \mathrm{in\ inf.} = 0,\\
1 + \frac{1}{p - 1}\cdot\frac{1}{p} + \frac{p}{(p - 1)(p^2 - 1)}\cdot\frac{1}{p^2} + \frac{p^3}{(p - 1)(p^2 - 1)(p^3 - 1)}\cdot\frac{1}{p^3} + \mathrm{in\ inf.} = 0
\end{gather*}
and so on, or in general
\[
\EISsum_{t=0}^{t=\infty} \frac{p^{\frac{1}{2}t(t-1)}}{(p - 1)(p^2 - 1)\EISdots{4}(p^t - 1)}\cdot\frac{1}{p^{mt}} = 0
\]
for every \emph{positive integer} value of $m$. Since these series vanish for every value of $p$, each individual coefficient must also vanish when we expand them in ascending powers of $p$ with constant coefficients. This gives a series of rather interesting theorems. For example, the \Pg{28:48} first series gives, by
\[ \frac{1}{1-p} = \EISsum_{s=0}^{s=\infty} p^{s}, \qquad \frac{1}{1-p^{2}} = \EISsum_{s=0}^{s=\infty} p^{2s}, \quad \mathrm{etc.}, \]

\begin{gather*} 1 - \EISsum p^{s_1} + p \EISsum p^{s_1+2s_2} - p^{3} \EISsum p^{s_1+2s_2+3s_3} + \EISdots{4} + (-1)^{t} p^{\frac{1}{2}t(t-1)} \EISsum p^{s_1+2s_2+\EISdots{4}+ts_t} \\ + \mathrm{in\ inf.} = 0 \end{gather*}
where each of the numbers $s_1$, $s_2$, \EISdots{4} $s_t$ runs through all values from 0 to $\infty$. If we denote by $f(k, t)$ the number of solutions of the equation
\[ k = s_1 + 2s_2 + 3s_3 + \EISdots{4} + ts_t \]
then the coefficient of $p^k$ is obviously
\begin{gather*} = -f(k, 1) + f(k-1, 2) - f(k-3, 3) + f(k-6, 4) - \EISdots{4} \\ \EISdots{4} + (-1)^{t} f(k - \tfrac{1}{2}t(t-1), t) + \mathrm{etc.} \end{gather*}
so
\[ 0 = f(k, 1) - f(k-1, 2) + f(k-3, 3) - f(k-6, 4) + \mathrm{etc.} \]
until the series breaks off of its own accord.

In general we get in the same way:
\[ f(k+m, 1) - f(k+2m-1, 2) + f(k+3m-3, 3) - f(k+4m-6, 4) + \mathrm{etc.} = 0. \]

Similar consequences can be drawn from the more general formulas (11.).

\Closing{Berlin, May 1844.}

\par\Needspace{18\baselineskip}%
\Paper{E21}{8}{Expansion of $\alpha^{\alpha^{\alpha^{\cdot^{\cdot^{\cdot}}}}}$}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~49--52 (\emph{Mathematische Werke}, no.~20)}{Crelle 28 (1844)}{Expansion of α\textasciicircum{}α\textasciicircum{}α…}%
\leavevmode \Pg{28:49} If $\alpha$ is positive and $< 1$, then from
\begin{align*}
\alpha^{\alpha^{\alpha\ \mathrm{in\ inf.}}} &= \beta: \\
\alpha^{\beta} &= \beta
\end{align*}
it follows that $\beta$ is to be found from the transcendental equation
\[ \sqrt[\beta]{\beta} = \alpha. \]
Instead of this equation, consider the more general equation
\[ \tag*{(1.)} x^{x^n} = y. \]
Put $x = e^{\xi}$, $y = e^{\eta}$, giving $\xi = \log x$, $\eta = \log y$. Equation (1.) then goes over into
\[ \tag*{(2.)} \xi e^{n\xi} = \eta. \]
To express $\xi$, or more generally $\xi^m$, in terms of $\eta$, let us put
\[ \tag*{(3.)} \xi^m = \eta^m \EISsum_{t=0}^{t=\infty} \boldsymbol{A}_t \eta^t \]
and try to find the coefficients $\boldsymbol{A}_t$. Differentiating equation (3.) on both sides with respect to $\xi$ gives
\[ m\xi^{m-1} = \EISsum (t+m) \boldsymbol{A}_t \eta^{t+m-1}\pdot\frac{\partial\eta}{\partial\xi}. \]
Let $p$ be a positive integer (or zero), and multiply the last equation on both sides by $\eta^{-(m+p)}$, so that
\begin{gather*}
\tag*{(4.)} m\xi^{m-1}\eta^{-(m+p)} = \EISsum_{t=0}^{t=\infty} (t+m) \boldsymbol{A}_t \eta^{t-p-1}\pdot\frac{\partial\eta}{\partial\xi} \\
= \EISsum_{t=0}^{t=p-1} \frac{t+m}{t-p} \boldsymbol{A}_t \frac{\partial(\eta^{t-p})}{\partial\xi} + (p+m) \boldsymbol{A}_p \pdot \frac{\partial(\log\eta)}{\partial\xi}\Sic{78} + \EISsum_{t=p+1}^{t=\infty} \frac{t+m}{t-p} \boldsymbol{A}_t \frac{\partial(\eta^{t-p})}{\partial\xi}.
\end{gather*}
From (2.) we get
\begin{align*}
\xi^{m-1}\eta^{-(m+p)} &= \xi^{-p-1} e^{-(m+p)n\xi} = \EISsum_{s=0}^{s=\infty} \frac{(-1)^s n^s (m+p)^s}{s!} \xi^{s-p-1}; \\
\eta^{t-p} &= \xi^{t-p} e^{(t-p)n\xi} = \EISsum_{s=0}^{s=\infty} \frac{n^s (t-p)^s}{s!} \xi^{s+t-p}, \\
\frac{\partial(\eta^{t-p})}{\partial\xi} &= \EISsum_{s=0}^{s=\infty} (s+t-p) \frac{n^s (t-p)^s}{s!} \xi^{s+t-p-1}
\end{align*}
\Pg{28:50} and finally $\log\eta = \log\xi + n\xi$, so
\[ \frac{\partial(\log\eta)}{\partial\xi} = \xi^{-1} + n. \]
Substitute all these values into equation (4.). It will then contain only the variable $\xi$, and we get
\begin{align*}
\tag*{(5.)} & m \EISsum_{s=0}^{s=\infty} \frac{(-1)^s n^s (m+p)^s}{s!}\,\xi^{s-p-1} \\
& = \EISsum_{t=0}^{t=\infty} \left(\frac{t+m}{t-p} \boldsymbol{A}_t \EISsum_{s=0}^{s=\infty} (s+t-p)\frac{n^s (t-p)^s}{s!}\,\xi^{s+t-p-1}\right) + (p+m)\boldsymbol{A}_p\xi^{-1} + n(p+m)\boldsymbol{A}_p.
\end{align*}
The value $t = p$ is to be excluded from the sum on the right. Comparing all the terms multiplied by $\xi^{-1}$ on the two sides, we find
\[ m\frac{(-1)^p n^p (m+p)^p}{p!} = (p+m)\boldsymbol{A}_p, \]
and hence
\[ \tag*{(6.)} \boldsymbol{A}_p = m\pdot\frac{(-1)^p n^p (m+p)^{p-1}}{p!}, \]
so that
\[ \tag*{(7.)} \xi^m = m\,\eta^m\Sic{81} \EISsum_{t=0}^{t=\infty} \frac{(-1)^t n^t (m+t)^{t-1}}{t!}\,\eta^t. \]
Once we substitute the values of $\boldsymbol{A}_t$ into equation (5.), comparing the other powers of $\xi$ gives infinitely many more equations, which we do not need for our purpose.

From the equation $\xi e^{n\xi} = \eta$ we get $e^{\lambda\xi} = \left(\frac{\eta\Sic{82}}{\xi}\right)^{\frac{\lambda}{n}} = \frac{\xi^{-\frac{\lambda}{n}}}{\eta^{-\frac{\lambda}{n}}}$; but by equation (7.),
\[ \frac{\xi^{-\frac{\lambda}{n}}}{\eta^{-\frac{\lambda}{n}}} = \EISsum_{t=0}^{t=\infty} \lambda\,\frac{(\lambda - nt)^{t-1}}{t!}\,\eta^t \]
so
\[ \tag*{(8.)} x^\lambda = \lambda \EISsum_{t=0}^{t=\infty} \frac{(\lambda - nt)^{t-1}}{t!}\,(\log y)^t \]
for $x^{x^n} = y$.

These series are rather remarkable, because the bases and exponents advance \emph{at the same time} in arithmetic progression. For example, we get
\[ x = 1 + \log y - \frac{(\log y)^2}{2!} + 2^2\frac{(\log y)^3}{3!} - 3^3\Sic{83}\frac{(\log y)^4}{4!} + \mathrm{etc.} \]
when $x^x = y$, \Pg{28:51}
\[ x = 1 + \log y + 3^1\frac{(\log y)^2}{2!} + 4^2\frac{(\log y)^3}{3!} + 5^3\Sic{84}\frac{(\log y)^4}{4!} + \mathrm{etc.}\;, \]
when $\sqrt[x]{x} = y$, and so on. We also see that the product of any number of such series again gives a series of the same form.

To investigate the \emph{convergence} of the series in (8.), let us consider the ratio of the $(t+1)$th coefficient to the $t$th. This ratio is
\[ = \frac{1}{t+1}\cdot\frac{(\lambda - nt - n)^t}{(\lambda - nt)^{t-1}} = \frac{-n}{1+\frac{1}{t}} \times \frac{\left(1 - \frac{\lambda - n}{nt}\right)^t}{\left(1 - \frac{\lambda}{nt}\right)^{t-1}\Sic{85}}. \]
For $t = \infty$ the first factor converges to $-n$, while by a familiar theorem the numerator and denominator of the second factor converge to $e^{-\frac{\lambda-n}{n}}$ and $e^{-\frac{\lambda}{n}}$, respectively. So the limit of the whole expression is
\[ = -n\,\frac{e^{-\frac{\lambda-n}{n}}}{e^{-\frac{\lambda}{n}}} = -ne \]
for $t = \infty$.

``\emph{The series} (8.) \emph{therefore converges for all values of} $\log y$ \emph{that lie between} $-\frac{1}{ne}$ \emph{and} $+\frac{1}{ne}$\emph{, and thus for all values of} $y$ \emph{between}
\[ \frac{1}{\sqrt[ne]{e}} \quad \textit{and} \quad \sqrt[ne]{e}.\text{”} \]
The first of these two limiting values obviously corresponds to the value $x = e^{-\frac{1}{n}}$. It is remarkable that this value is the very one at which the curve whose equation in rectangular coordinates is
\[ y = x^{x^n} \]
has a \emph{minimum} or a \emph{maximum}, according as $n$ is \emph{positive} or \emph{negative}. See Figures 1 and 2 (Plate I).

We had found from $\alpha^{\alpha^{\alpha^{\cdot^{\cdot^{\cdot}}}}} = \beta$, when $\alpha < 1$, that $\sqrt[\beta]{\beta} = \alpha$. So we now get
\[ \alpha^{\alpha^{\alpha\;\mathrm{in\;inf.}}} = 1 + \log\alpha + 3\,\frac{(\log\alpha)^2}{2!} + 4^2\,\frac{(\log\alpha)^3\Sic{86}}{3!} + 5^3\,\frac{(\log\alpha)^4}{4!} + 6^4\,\frac{(\log\alpha)^5}{5!} + \mathrm{etc.}, \]
and this result holds
\[ \textit{from}\quad \alpha = \frac{1}{\sqrt[e]{e}} = 0{,}6922\;(\mathrm{excl.})\quad \textit{to}\quad \alpha = 1\;(\mathrm{incl.}). \]

\leavevmode \Pg{28:52} The series given here were a first attempt at mathematics in my fifteenth year. At the time I also computed a small table that gives the corresponding $x$ from the equation $x^x = y$ for a given $y$. I will add it here to the present paper.

\begin{EIStable}
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{rcrcrcrcrc}
$y$ & $x$ & $y$ & $x$ & $y$ & $x$ & $y$ & $x$ & $y$ & $x$ \\
1 & 1,000000 & 11 & 2,555605 & 21 & 2,879069 & 31 & 3,065491 & 50 & 3,287261 \\
2 & 1,559611 & 12 & 2,600295 & 22 & 2,901638 & 32 & 3,080448 & 60 & 3,370040 \\
3 & 1,825456 & 13 & 2,641062 & 23 & 2,923122 & 33 & 3,094912 & 99 & 3,592876 \\
4 & 2,000000 & 14 & 2,678524 & 24 & 2,943622 & 34 & 3,108915 & 100 & 3,597285 \\
5 & 2,129373 & 15 & 2,713164 & 25 & 2,963220 & 35 & 3,122484 & 101 & 3,601647 \\
6 & 2,231829 & 16 & 2,745381 & 26 & 2,981991 & 36 & 3,135642 & 102 & 3,605960 \\
7 & 2,316455 & 17 & 2,775449 & 27 & 3,000000 & 37 & 3,148415 & 103 & 3,610241 \\
8 & 2,388427 & 18 & 2,803663 & 28 & 3,017306 & 38 & 3,160828 & 104 & 3,614468 \\
9 & 2,450954 & 19 & 2,830223 & 29 & 3,033959 & 39 & 3,172894 & 105 & 3,618654 \\
10 & 2,506186 & 20 & 2,855309 & 30 & 3,050009 & 40 & 3,184633 & &
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

The curves whose equation is $x^{x^n} = y$ should make an instructive exercise for a beginner in analytic geometry.

\Closing{Berlin, May 1844.}

\Paper{E22}{9}{Laws of reciprocity}{By Mr.~G. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~53--67 (\emph{Mathematische Werke}, no.~21)}{Crelle 28 (1844)}{Laws of reciprocity}%
\leavevmode \Pg{28:53} A new proof of the fundamental theorem on quadratic residues in the theory of complex numbers. A proof of the fundamental theorem on biquadratic residues. The most general theorem on biquadratic characters, which includes the fundamental theorem as a special case.

\EISrule

Let $p$ be a real prime of the form $4n+1$, and let $p_1$, $p_2$ be two\Sic{87} \emph{complex} primes of the form $\alpha+\beta i$ with common norm $p$, such that $p_1 \equiv p_2 \equiv 1 \;(\mathrm{mod.}\,2)$ and $p_1 p_2 = p$. Let $r$ also be a root of the equation $\frac{x^p-1}{x-1} = 0$, and let $\EISbiq{k}{p_1}$ denote the obviously unique power of $i$ that satisfies the congruence
\[
k^{\frac{1}{4}(p-1)} \equiv \EISbiq{k}{p_1} \;(\mathrm{mod.}\,p_1).
\]

Now, as is known and as we have already proved,
\begin{gather*}
\left(\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1} r^k\right)^4 = \boldsymbol{S}^4 = p(a+bi)^2; \quad (a+bi)(a-bi) = p,\\
\left(\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}^3 r^k\right)^4 = \boldsymbol{T}^4 = p(a-bi)^2; \quad a+bi \equiv a-bi \equiv 1 \;(\mathrm{mod.}\,2).
\end{gather*}
I say that we may put $a+bi = p_1$. We have proved elsewhere\footnote{See \emph{Contributions to cyclotomy}, issue 3, vol.~27 of this journal.} that
\[
a+bi = \EISsum_{\sigma=1}^{\sigma=p-2}\EISbiq{\sigma}{p_1}\EISbiq{\sigma+1}{p_1}^2, \quad a-bi = \EISsum_{\sigma=1}^{\sigma=p-2}\EISbiq{\sigma}{p_1}^3\EISbiq{\sigma+1}{p_1}^2,
\]
which gives
\begin{align*}
a+bi &\equiv \EISsum_{\sigma=1}^{\sigma=p-2}\sigma^{\frac{1}{4}(p-1)}(\sigma+1)^{\frac{1}{2}(p-1)} \quad (\mathrm{mod.}\,p_1),\\
a-bi &\equiv \EISsum_{\sigma=1}^{\sigma=p-2}\sigma^{\frac{3}{4}(p-1)}(\sigma+1)^{\frac{1}{2}(p-1)} \quad (\mathrm{mod.}\,p_1);
\end{align*}
but it has also been proved that these last two sums are, respectively,
\[
\equiv 0 \;(\mathrm{mod.}\,p), \qquad \equiv -\frac{(\frac{1}{2}(p-1))!}{(\frac{1}{4}(p-1))!\,(\frac{1}{4}(p-1))!} \;(\mathrm{mod.}\,p),
\]

\leavevmode \Pg{28:54} where $m!$ denotes the product $1\pdot 2\pdot 3\EISdots{4}m$. We thus have
\[
a+bi \equiv 0 \;(\mathrm{mod.}\,p_1), \qquad a-bi \equiv -\frac{(\frac{1}{2}(p-1))!}{(\frac{1}{4}(p-1))!\,(\frac{1}{4}(p-1))!} \;(\mathrm{mod.}\,p_1).
\]
But since $p_2$ is not divisible by $p_1$, we must have $a+bi=p_1$. This gives us $a-bi=p_2$ as well, and therefore
\[
p_2 \equiv -\frac{(\frac{1}{2}(p-1))!}{(\frac{1}{4}(p-1))!\,(\frac{1}{4}(p-1))!} \;(\mathrm{mod.}\,p_1)
\]
and likewise
\[
p_1 \equiv -\frac{(\frac{1}{2}(p-1))!}{(\frac{1}{4}(p-1))!\,(\frac{1}{4}(p-1))!} \;(\mathrm{mod.}\,p_2),
\]
as I note in passing.

In what follows we will make particular use of these two equations:
\begin{gather*}
\left(\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}r^k\right)^4 = \boldsymbol{S}^4 = pp_1^2, \tag*{(1.)}\\
\left(\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}^3 r^k\right)^4 = \boldsymbol{T}^4 = pp_2^2. \tag*{(2.)}
\end{gather*}

Let $q$ be a \emph{real} prime of the form $4n+3$. Raising both sides of equation (1.) to the power $\frac{1}{4}(q^2+3)$ gives
\[
\boldsymbol{S}^{q^2+3} = (pp_1^2)^{\frac{1}{4}(q^2+3)}. \tag*{(3.)}
\]
On the other hand, as we also know,
\[
\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}r^{q^2k} = \boldsymbol{S}_{q^2} = \EISbiq{q^2\Sic{88}}{p_1}\pdot \boldsymbol{S}. \tag*{(4.)}
\]
Multiplying this equation by $\boldsymbol{S}^3$ and combining it with equation (1.) gives
\[
\boldsymbol{S}^3 \boldsymbol{S}_{q^2} = \EISbiq{q^2}{p_1}pp_1^2. \tag*{(5.)}
\]
Subtracting equation (5.) from (3.) gives
\[
\boldsymbol{S}^3\{\boldsymbol{S}^{q^2} - \boldsymbol{S}_{q^2}\} = pp_1^2\left\{(pp_1^2)^{\frac{1}{4}(q^2-1)} - \EISbiq{q^2}{p_1}\right\}. \tag*{(6.)}
\]
It is easy to see that the left-hand side of this last equation can be written in the form
\[
q(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4}),
\]
where $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} are complex \emph{integers}. We therefore have
\[
pp_1^2\pdot\left\{(pp_1^2\Sic{89})^{\frac{1}{4}(q^2-1)} - \EISbiq{q^2}{p_1}\right\} = q(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4}). \tag*{(7.)}
\]
Since this equation holds for every value of the root $r$, it proves that the complex integer on the left-hand side is divisible by $q$ (see the Remark at the end of this paper)\Sic{91}. If we also note that $pp_1^2$ is not divisible by the prime $q$, we have the congruence

\leavevmode \Pg{28:55}
\[ (pp_1^2)^{\frac{1}{4}(q^2-1)} \equiv \EISbiq{q^2}{p_1} \;(\mathrm{mod.}\,q), \tag*{(8.)} \]
which, since $q^2$ is the norm of $q$, gives
\[ \EISbiq{pp_1^2}{q} = \EISbiq{q^2}{p_1}. \]
Since evidently $\EISbiq{p}{q} = 1$, it follows that
\[ \EISbiq{p_1}{q}^2 = \EISbiq{q}{p_1}^2. \tag*{(9.)} \]
Now $\EISbiq{p_1}{q}^2 = 1$, or $= -1$, according as $p_1$ is a quadratic residue or a nonresidue of $q$ (in the theory of complex numbers), and $\EISbiq{q}{p_1}^2 = +1$, or $= -1$, according as $q$ is a quadratic residue or a nonresidue of $p_1$; and since the expression $\EISbiq{p_1}{q}^2$ does not change when $p_1$ is replaced by $-p_1$, the equation we have just found gives the following theorem:

\emph{\textit{Theorem} I. ``Given two complex primes, one of the first kind and one of the second, both with odd real parts, the first is or is not a quadratic residue of the second according as the second is or is not a quadratic residue of the first.''}

Now let $h$ be another real prime of the form $4n+1$, different from $p$, and let $h_1$, $h_2$ (which we assume to be $\equiv 1 \;(\mathrm{mod.}\,2)$) be the two conjugate complex primes with common norm $h$. Raising both sides of equation (1.) to the power $\frac{1}{4}(h+3)$, we have
\[ \boldsymbol{S}^{h+3} = (pp_1^2)^{\frac{1}{4}(h+3)}. \tag*{(10.)} \]
On the other hand, we have
\[ \EISsum_{k=1}^{k=p-1} \EISbiq{k}{p_1} r^{hk} = \boldsymbol{S}_h = \EISbiq{h}{p_1}^3 \boldsymbol{S}. \tag*{(11.)} \]
Multiplying by $\boldsymbol{S}^3$ and substituting the value of $\boldsymbol{S}^4$ given by (1.) gives
\[ \boldsymbol{S}^3 \boldsymbol{S}_h = \EISbiq{h}{p_1}^3 pp_1^2. \tag*{(12.)} \]
Finally, subtracting equation (12.) from (10.) gives
\[ \boldsymbol{S}^3\{\boldsymbol{S}^h - \boldsymbol{S}_h\} = pp_1^2\left\{(pp_1^2)^{\frac{1}{4}(h-1)} - \EISbiq{h}{p_1}^3\right\}. \tag*{(13.)} \]
When expanded, the left-hand side of this equation can be written in the form
\[ h(\boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4}), \]
where $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} are complex \emph{integers}; and so we have

\Pg{28:56}\[ pp_1^2\left\{(pp_1^2)^{\frac{1}{4}(h-1)}-\EISbiq{h}{p_1}^3\right\} = h(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4}). \tag*{(14.)} \]

Since this equation holds for every root $r$, we can conclude that the left-hand side is divisible by $h$. Since $pp_1^2$ has no factor in common with $h$, this gives
\[ (pp_1^2)^{\frac{1}{4}(h-1)} \equiv \EISbiq{h}{p_1}^3 \;(\mathrm{mod.}\,h). \tag*{(15.)} \]
All the more, then, we have
\[ (pp_1^2)^{\frac{1}{4}(h-1)} \equiv \EISbiq{h}{p_1}^3 \;(\mathrm{mod.}\,h_1), \tag*{(16.)} \]
which gives, since $h$ is the norm of $h_1$,
\[ \EISbiq{pp_1^2}{h_1} = \EISbiq{h^3}{p_1}. \tag*{(17.)} \]
Likewise, interchanging the real primes $p$ and $h$ of the form $4n+1$, we have
\[ \EISbiq{hh_1^2}{p_1} = \EISbiq{p^3}{h_1}. \tag*{(18.)} \]
Thus
\[ \EISbiq{pp_1^2}{h_1} = \EISbiq{h^3}{p_1} \quad \mathrm{and} \quad \EISbiq{p^3}{h_1} = \EISbiq{hh_1^2}{p_1}, \]
which gives, on multiplying,
\[ \EISbiq{p^4p_1^2}{h_1} = \EISbiq{h^4h_1^2}{p_1}. \]

\[ \mathrm{Now}\; \EISbiq{p^4}{h_1} = \EISbiq{h^4}{p_1} = 1, \quad \mathrm{hence} \]

\[ \EISbiq{p_1}{h_1}^2 = \EISbiq{h_1}{p_1}^2. \tag*{(19.)} \]
This equation gives the following theorem:

\emph{\textit{Theorem} II. ``Of two complex primes of the second kind whose real parts are odd, the first is or is not a quadratic residue of the second according as the second is or is not a quadratic residue of the first.''}

If the primes $q$ and $q'$ are both of the first kind, that is, $\equiv 3 \;(\mathrm{mod.}\,4)$, then by \emph{Fermat}'s theorem we have $q'^{\frac{1}{4}(q^2-1)} = (q'^{\frac{1}{4}(q+1)})^{q-1} \equiv 1 \;(\mathrm{mod.}\,q)$, so we must have $\EISbiq{q'}{q} = 1$, and likewise $\EISbiq{q}{q'} = 1$. Thus in this case too we have $\EISbiq{q'}{q} = \EISbiq{q}{q'}$ and $\EISbiq{q'}{q}^2 = \EISbiq{q}{q'}^2$. With this \Pg{28:57}observation we can combine the two theorems we have just found in the following statement.

\emph{\textit{Theorem} III.} \emph{``Let $\alpha+\beta i$, $\gamma+\delta i$ (with $\beta$ and $\delta$ even and possibly zero) be any two complex primes. The first is or is not a quadratic residue of the second according as the second is or is not a quadratic residue of the first.''}

We owe this remarkable theorem, which covers almost all there is to say about the theory of quadratic residues, to Mr.~\emph{Gauss}. It was first proved by Mr.~\emph{Dirichlet} in the 9\textsuperscript{th} vol. of this journal. The proof this great mathematician gives is based on the analogous theorem in the theory of real numbers, generally known as ``\emph{Legendre}'s law of reciprocity,'' whereas ours is entirely independent of that other theorem.

Let us turn to \emph{biquadratic} residues. With all the letters having the same meanings as before, raising equation (1.) to the power $\frac{1}{8}(q^2-1)$ gives
\[ \boldsymbol{S}^{\frac{1}{2}(q^2-1)}\Sic{95} = p^{\frac{1}{8}(q^2-1)}\, p_1^{\frac{1}{4}(q^2-1)}. \tag*{(20.)} \]
The power $\boldsymbol{S}^{\frac{1}{2}(q^2-1)}$ can be written $(\boldsymbol{S}^{q+1})^{\frac{1}{2}(q-1)}$. Expanding $\boldsymbol{S}^q$ by the multinomial theorem, we can write it in the form
\[ q(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4})+\EISsum_{k=1}^{k=p-1}\EISbiq{k}{p_1}^q r^{qk}, \]
where $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} are complex integers. Now $q\equiv 3\;(\mathrm{mod.}\,4)$, so
\[ \EISbiq{k}{p_1}^q = \EISbiq{k}{p_1}^3, \quad \text{and therefore} \quad \EISsum\EISbiq{k}{p_1}^q r^{qk} = \EISsum\EISbiq{k}{p_1}^3 r^{qk} = \EISbiq{q}{p_1}\boldsymbol{T}. \]
Substituting, we have
\[ \boldsymbol{S}^q = q(\boldsymbol{A}+\boldsymbol{B}r+\boldsymbol{C}r^2+\EISdots{4})+\EISbiq{q}{p_1}\boldsymbol{T}. \]
Multiplying by $\boldsymbol{S}$ and raising to the power $\frac{1}{2}(q-1)$, we have
\begin{align*}
\boldsymbol{S}^{\frac{1}{2}(q^2-1)} &= \boldsymbol{S}^{\frac{1}{2}(q-1)}\left\{q(\boldsymbol{A}'+\boldsymbol{B}'r+\boldsymbol{C}'r^2+\EISdots{4})+\EISbiq{q}{p_1}^{\frac{1}{2}(q-1)}\boldsymbol{T}^{\frac{1}{2}(q-1)}\right\}\\
&= q(\boldsymbol{A}''+\boldsymbol{B}''r+\boldsymbol{C}''r^2+\EISdots{4})+\EISbiq{q}{p_1}^{\frac{1}{2}(q-1)}(\boldsymbol{S}\boldsymbol{T})^{\frac{1}{2}(q-1)}\\
&= q(\boldsymbol{A}''+\boldsymbol{B}''r+\boldsymbol{C}''r^2+\EISdots{4})+\EISbiq{q}{p_1}^{\frac{1}{2}(q-1)} p^{\frac{1}{2}(q-1)}(-1)^{\frac{1}{4}(p-1)\frac{1}{2}(q-1)},
\end{align*}
where $\boldsymbol{A}'$ and so on, $\boldsymbol{A}''$ and so on, are also complex integers. It follows from this and \Pg{28:58}from equation (20.) that the difference
\[
p^{\frac{1}{8}(q^2-1)}p_1^{\frac{1}{4}(q^2-1)} - \EISbiq{q}{p_1}^{\frac{1}{2}(q-1)} p^{\frac{1}{2}(q-1)}(-1)^{\frac{1}{4}(p-1)\frac{1}{2}(q-1)}
\]
is \emph{divisible by $q$}. On the other hand, using \emph{Legendre}'s notation, we have
\begin{gather*}
p^{\frac{1}{2}(q-1)} \equiv \EISleg{p}{q} \;(\mathrm{mod.}\,q),\\
p^{\frac{1}{8}(q^2-1)} = (p^{\frac{1}{2}(q-1)})^{\frac{1}{4}(q+1)} \equiv \EISleg{p}{q}^{\frac{1}{4}(q+1)} \;(\mathrm{mod.}\,q);
\end{gather*}
so, noting that $\frac{1}{2}(q-1)$ is odd, we have
\[
\tag*{(21.)} p_1^{\frac{1}{4}(q^2-1)} \equiv \EISbiq{q}{p_1}^{\frac{1}{2}(q-1)} \EISleg{p}{q}^{\frac{1}{4}(q-3)} (-1)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,q).
\]
This congruence gives the equation
\[
\tag*{(22.)} \EISbiq{p_1}{q} = \EISbiq{q}{p_1}^{\frac{1}{2}(q-1)} \EISleg{p}{q}^{\frac{1}{4}(q-3)} (-1)^{\frac{1}{4}(p-1)}.
\]

Suppose first that $q$ is of the form $8n+3$. We have $\frac{1}{2}(q-1) \equiv 1 \;(\mathrm{mod.}\,4)$ and $\frac{1}{4}(q-3) \equiv 0\Sic{96} \;(\mathrm{mod.}\,2)$, so
\[
\EISbiq{p_1}{q} = \EISbiq{q}{p_1}(-1)^{\frac{1}{4}(p-1)}, \quad \mathrm{now} \quad (-1)^{\frac{1}{4}(p-1)} = \EISbiq{-1}{p_1}, \quad \mathrm{hence}  \quad \EISbiq{p_1}{q\Sic{97}} = \EISbiq{-q}{p_1}.
\]

Suppose next that $q$ is of the form $8n+7$. We have $\frac{1}{2}(q-1) \equiv 3 \;(\mathrm{mod.}\,4)$ and $\frac{1}{4}(q-3) \equiv 1 \;(\mathrm{mod.}\,2)$, so
\[
\EISbiq{p_1}{q} = \EISbiq{q}{p_1}^3 \EISleg{p}{q} \EISbiq{-1}{p_1}.
\]
Now since $p$ is of the form $4n+1$, we can replace $\EISleg{p}{q}$ by $\EISleg{q}{p}$. I say now that $\EISleg{q}{p} = \EISbiq{q}{p_1}^2$. Indeed, $\EISleg{q}{p} \equiv (q^2)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p)$, so all the more $\EISleg{q}{p} \equiv (q^2)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p_1)$, which gives $\EISleg{q}{p} = \EISbiq{q^2}{p_1} = \EISbiq{q}{p_1}^2$. Substituting this value, we get
\[
\EISbiq{p_1}{q} = \EISbiq{q}{p_1}^5 \EISbiq{-1}{p_1} = \EISbiq{-q}{p_1}.
\]

Since the two cases we have distinguished lead to the same result, we can state the following theorem:

\emph{\textit{Theorem} IV.} ``\emph{Let $q$ be a positive real prime of the form} $4n+3$, \emph{and $p_1$ a complex prime of the second kind whose real part is odd. The biquadratic character of $-q$ relative to $p_1$ is always the same as the biquadratic character of $p_1$ relative to $q$.}''

\leavevmode \Pg{28:59} That is the first part of the fundamental theorem on biquadratic residues.

For the investigations we still have to present, it will be convenient to give the symbol $\EISbiq{\boldsymbol{M}}{l}$ a more general meaning. As we have used it so far, this symbol assumes that $l$ is an odd complex prime and $\boldsymbol{M}$ is any complex integer not divisible by $l$; by it we have meant the obviously unique power of $i$ that satisfies the congruence
\[ \boldsymbol{M}^{\frac{1}{4}(\boldsymbol{N}(l)-1)} \equiv \EISbiq{\boldsymbol{M}}{l} \;(\mathrm{mod.}\,l), \]
where $\boldsymbol{N}(l)$ is the norm of $l$.

Let $l, l', l'', \EISdots{4}$ be odd complex primes that do not divide $\boldsymbol{M}$ but may otherwise be equal or unequal, and let $l\,l'\,l''\EISdots{4} = \boldsymbol{L}$. From now on we will denote by
\[ \EISbiq{\boldsymbol{M}}{\boldsymbol{L}} \]
the product
\[ \EISbiq{\boldsymbol{M}}{\boldsymbol{L}} = \EISbiq{\boldsymbol{M}}{l}\EISbiq{\boldsymbol{M}}{l'}\EISbiq{\boldsymbol{M}}{l''} \EISdots{4}. \tag*{(23.)} \]
The exponent of the power of $i$ equal to $\EISbiq{\boldsymbol{M}}{\boldsymbol{L}}$ will be called the \emph{biquadratic character} of $\boldsymbol{M}$ relative to $\boldsymbol{L}$.

For our symbol in this more general sense, we have the following formulas, whose proof is immediate and which are used very often:
\begin{gather*}
\EISbiq{\boldsymbol{M}}{\boldsymbol{L}} = \EISbiq{\boldsymbol{P}}{\boldsymbol{L}}, \quad \EISbiq{\boldsymbol{M}\boldsymbol{M}'}{\boldsymbol{L}} = \EISbiq{\boldsymbol{M}}{\boldsymbol{L}}\EISbiq{\boldsymbol{M}'}{\boldsymbol{L}}, \quad \EISbiq{\boldsymbol{M}}{\boldsymbol{L}\boldsymbol{L}'} = \EISbiq{\boldsymbol{M}}{\boldsymbol{L}}\EISbiq{\boldsymbol{M}}{\boldsymbol{L}'}, \tag*{(24.)} \\
\EISbiq{\boldsymbol{M}}{\boldsymbol{L}}^2 = \pm 1, \quad \EISbiq{\boldsymbol{M}}{\boldsymbol{L}}^4 = 1.
\end{gather*}
The first of these equations assumes that $\boldsymbol{M}$, still with no common divisor with the odd complex integer $\boldsymbol{L}$, is $\equiv \boldsymbol{P} \;(\mathrm{mod.}\,\boldsymbol{L})$; the second, that $\boldsymbol{M}$ and $\boldsymbol{M}'$ are relatively prime to $\boldsymbol{L}\Sic{100}$; and the third, that $\boldsymbol{M}$ is relatively prime to the odd integers $\boldsymbol{L}$ and $\boldsymbol{L}'$.

\emph{Lemma I.} ``If $\alpha + \beta i$ and $\gamma + \delta i$ are any two complex integers with no common divisor, we always have\NoteText{Here and throughout what follows it is tacitly assumed that the denominators of the symbols $[=]$ are odd and have no nontrivial common divisor with the numerators. It is also assumed that all odd complex integers are taken so that their real parts are odd.}
\[ \EISbiq{\alpha + \beta i}{\gamma + \delta i} = \EISbiq{\alpha - \beta i}{\gamma - \delta i}^3.\text{”}\;\NoteMark \]

\leavevmode \Pg{28:60} The lemma will be obvious if we can verify it in the special case where $\gamma + \delta i$ is a prime. With this restriction we have
\[
\EISbiq{\alpha - \beta i}{\gamma - \delta i} \equiv (\alpha - \beta i)^{\frac{1}{4}(\gamma^2 + \delta^2 - 1)} \;(\mathrm{mod.}\,(\gamma - \delta i)),
\]
that is,
\[
\EISbiq{\alpha - \beta i}{\gamma - \delta i} = (m + n i)(\gamma - \delta i) + (\alpha - \beta i)^{\frac{1}{4}(\gamma^2 + \delta^2 - 1)} = i^k,
\]
where $m$ and $n$ are two real integers. Replacing $i$ by $-i$ throughout then gives
\[
(-i)^k = \EISbiq{\alpha - \beta i}{\gamma - \delta i}^3 \equiv (\alpha + \beta i)^{\frac{1}{4}(\gamma^2 + \delta^2 - 1)} \;(\mathrm{mod.}\,\gamma + \delta i),
\]
which is what we had to prove.

\emph{Lemma II.} ``If $\boldsymbol{A}$ and $\boldsymbol{B}$ are two \emph{\textit{real}} integers with no common divisor, we always have $\EISbiq{\boldsymbol{A}}{\boldsymbol{B}} = 1$.''

First let $q$ be a real prime of the form $4n + 3$ (regardless of sign). We obviously have $\EISbiq{\boldsymbol{A}}{q} = 1$, since $\EISbiq{\boldsymbol{A}}{q} \equiv (\boldsymbol{A}^{\frac{1}{4}(q+1)}\Sic{103})^{q-1} \equiv 1 \;(\mathrm{mod.}\,q)$ by \emph{Fermat}'s theorem. Next, let $p_1$ and $p_2$ be two conjugate primes of the second kind with common norm $p$. Since $\boldsymbol{A}$ is real, we have (Lemma I.)
\[
\EISbiq{\boldsymbol{A}}{p_1} = \EISbiq{\boldsymbol{A}}{p_2}^3, \quad \mathrm{hence} \quad \EISbiq{\boldsymbol{A}}{p_1}\EISbiq{\boldsymbol{A}}{p_2} = \EISbiq{\boldsymbol{A}}{p} = \EISbiq{\boldsymbol{A}}{p_2}^4 = 1.
\]
So if we suppose $\boldsymbol{B} = q q' q'' \EISdots{4} p p' p'' \EISdots{4}$, where $q, q', q'', \EISdots{4}$ are \emph{real} primes of the form $4n + 3$ and $p, p', p'', \EISdots{4}$ are \emph{real} primes of the form $4n + 1$, we have
\[
\EISbiq{\boldsymbol{A}}{\boldsymbol{B}} = \EISbiq{\boldsymbol{A}}{q}\EISbiq{\boldsymbol{A}}{q'}\EISbiq{\boldsymbol{A}}{q''} \EISdots{4} \EISbiq{\boldsymbol{A}}{p}\EISbiq{\boldsymbol{A}}{p'}\EISbiq{\boldsymbol{A}}{p''} \EISdots{4} = 1.
\]

\emph{Lemma III.} ``Let $\boldsymbol{A}$ be a \emph{real} integer that, with its sign, is $\equiv 1 \;(\mathrm{mod.}\,4)$, and let $\boldsymbol{L}$ be any complex integer. I say that we have the equation $\EISbiq{\boldsymbol{L}}{\boldsymbol{A}} = \EISbiq{\boldsymbol{A}}{\boldsymbol{L}}$.''

Since the real integer $\boldsymbol{A}$ is $\equiv 1 \;(\mathrm{mod.}\,4)$, we can decompose it into a number of real prime factors $q$ of the form $4n + 3$, each taken with \Pg{28:61}the \emph{minus} sign, and a number of real prime factors $p$ of the form $4n+1$, each taken with the \emph{plus} sign. By the second and third equations (24.), the whole thing thus comes down to proving that
\[ \EISbiq{\boldsymbol{L}}{-q} = \EISbiq{-q}{\boldsymbol{L}} \quad \mathrm{and} \quad \EISbiq{\boldsymbol{L}}{p} = \EISbiq{p}{\boldsymbol{L}}. \]
Using the second and third decomposition formulas (24.) again, the first proposition follows immediately from Theorem IV. and Lemma II. As for the second, it follows from equation (18.), that is, from the equation $\EISbiq{h_1^3 h_2}{p_1} = \EISbiq{p^3}{h_1}$, where $p$, $h$ are real primes of the form $4n+1$, and where $p = p_1 p_2$, $h = h_1 h_2$; $p_1$, $p_2$, $h_1$, $h_2$ are complex primes of the second kind, the first pair with common norm $p$ and the second with common norm $h$. Indeed, since $h_1$, $h_2$ are conjugate and $p$ is real, Lemma I. gives
\[ \EISbiq{h_1^3}{p_1} = \EISbiq{h_2}{p_2}, \quad \EISbiq{p^3}{h_1} = \EISbiq{p}{h_2}; \]
so we get
\[ \EISbiq{h_2}{p_2}\EISbiq{h_2}{p_1} = \EISbiq{h_2}{p} = \EISbiq{p}{h_2}. \]
Now if we denote by $\boldsymbol{B}$ the greatest real integer that divides $\boldsymbol{L}$, and by $h_2$, $h'_2$, $h''_2$ and so on the other prime factors of the second kind of $\boldsymbol{L}$, we have
\begin{gather*}
\boldsymbol{L} = \boldsymbol{B} h_2 h'_2 h''_2 \EISdots{4}, \\
\EISbiq{\boldsymbol{L}}{p} = \EISbiq{\boldsymbol{B}}{p}\EISbiq{h_2}{p}\EISbiq{h'_2}{p}\EISbiq{h''_2}{p} \EISdots{4} \\
\EISbiq{p}{\boldsymbol{L}} = \EISbiq{p}{\boldsymbol{B}}\EISbiq{p}{h_2}\EISbiq{p}{h'_2}\EISbiq{p}{h''_2} \EISdots{4};
\end{gather*}
but $\EISbiq{\boldsymbol{B}}{p} = \EISbiq{p}{\boldsymbol{B}} = 1$ (Lemma II.), and also $\EISbiq{h_2}{p} = \EISbiq{p}{h_2}$, $\EISbiq{h'_2}{p} = \EISbiq{p}{h'_2}$, $\EISbiq{h''_2}{p} = \EISbiq{p}{h''_2}$ and so on, by what we have just found. Therefore we also have
\[ \EISbiq{\boldsymbol{L}}{p} = \EISbiq{p}{\boldsymbol{L}}. \]

\emph{Lemma IV.} ``If $m$ is a positive or negative odd real integer, we have $\EISbiq{i}{m} = 1$ for $m \equiv 1, 7 \;(\mathrm{mod.}\,8)$ and $\EISbiq{i}{m} = -1$ for $m \equiv 3, 5 \;(\mathrm{mod.}\,8)$, or, what amounts to the same thing, we always have $\EISbiq{i}{m} = \EISleg{2}{m}$. It follows as a corollary that

\Pg{28:62}\begin{gather*}
\EISbiq{i}{m}\EISbiq{i}{m'} = 1,\ \text{when}\ m \equiv m' \;(\mathrm{mod.}\,8),\ \text{and}\\
\EISbiq{i}{m}\EISbiq{i\Sic{104}}{m'} = -1,\ \text{when}\ m \equiv m' + 4 \;(\mathrm{mod.}\,8).\text{”}
\end{gather*}

Let $p = p_1 p_2$ be a positive prime of the form $4n + 1$. We have (Lemma I.) $\left[\frac{i}{p_2}\right] = \left[\frac{-i}{p_1}\right]^3$; multiplying by $\left[\frac{i}{p_1}\right]$ gives
\[
\EISbiq{i}{p} = \left[\frac{-i}{p_1}\right]^3\left[\frac{i}{p_1}\right] = \left[\frac{-1}{p_1}\right] = (-1)^{\frac{1}{4}(p-1)}.
\]
Thus $\EISbiq{i}{p} = +1$ or $= -1$, according as $p \equiv 1$ or $\equiv 5 \;(\mathrm{mod.}\,8)$, and consequently $\EISbiq{i}{\pm p} = +1$ or $= -1$, according as $p \equiv \pm 1$ or $p \equiv \pm 5 \;(\mathrm{mod.}\,8)$, that is, according as $\pm p \equiv 1, 7$ or $\pm p \equiv 3, 5 \;(\mathrm{mod.}\,8)$. Next let $q$ be a positive prime of the form $4n + 3$. We have
\[
\EISbiq{i}{\pm q} = i^{\frac{1}{4}(q^2-1)} = (-1)^{\frac{1}{8}(q^2-1)},\ \text{hence}\ \EISbiq{i}{\pm q} = \EISleg{2}{\pm q}.
\]
So whatever the real prime $(\mathrm{a})$ may be, we always have $\EISbiq{i}{\pm \mathrm{a}} = \EISleg{2}{\pm \mathrm{a}}$. This established, we can always suppose
\[
m = \pm \mathrm{a}\,\mathrm{a}'\,\mathrm{a}''\EISdots{4},
\]
where $\mathrm{a}$, $\mathrm{a}'$, $\mathrm{a}''$, \EISdots{4} are the real prime factors of $m$. It follows, then, that
\[
\EISbiq{i}{m} = \EISbiq{i}{\mathrm{a}}\EISbiq{i}{\mathrm{a}'}\EISbiq{i}{\mathrm{a}''}\EISdots{4} = \EISleg{2}{\mathrm{a}}\EISleg{2}{\mathrm{a}'}\EISleg{2}{\mathrm{a}''}\EISdots{4} = \EISleg{2}{m},
\]
which is what we had to prove.

From now on, following Mr.~\emph{Gauss}, we will take as the \emph{\textit{primary}} number among four odd \emph{associated} complex integers forming a single group the obviously unique one $a + bi$ for which we have
\begin{align*}
\text{either}\quad a &\equiv 1 \;(\mathrm{mod.}\,4),\quad \text{and at the same time}\quad b \equiv 0 \;(\mathrm{mod.}\,4),\\
\text{or}\quad a &\equiv 3 \;(\mathrm{mod.}\,4),\quad \text{and at the same time}\quad b \equiv 2 \;(\mathrm{mod.}\,4).
\end{align*}
But this expression is not to be confused with what Mr.~\emph{Dirichlet} calls a primary number. We can easily conclude from the convention we have just adopted that the product of two primary integers, and therefore of any number of them, is itself a primary integer. All primary integers can be divided into two distinct classes, putting in the \emph{first class} all those that are $\equiv 1 \;(\mathrm{mod.}\,4)$ and in the

\leavevmode \Pg{28:63} \emph{second} all those that are $\equiv 3 + 2i \;(\mathrm{mod.}\,4)$. This distinction is very useful in the theory of biquadratic residues, and it will be good to apply it to some examples.

Odd \emph{real} integers, to be \emph{primary,} must be taken with the \emph{plus} sign or the \emph{minus} sign, according as, apart from their sign, they are $\equiv 1 \;(\mathrm{mod.}\,4)$ or $\equiv 3 \;(\mathrm{mod.}\,4)$. So real primary integers always belong to the first class, since their imaginary part is zero and therefore $\equiv 0 \;(\mathrm{mod.}\,4)$.

With these preliminaries in place, let $a + bi$ and $c + di$ be two relatively prime primary complex integers whose components, $a$ and $b$ in one case and $c$ and $d$ in the other, \emph{have no common divisor.} We then obviously have the congruence
\[ c^4(a + bi) \equiv c^3(ac + bd) \;(\mathrm{mod.}\,c + di). \tag*{(\textit{A}.)} \]
Indeed, the difference of the two sides is $= ac^4 + bc^4 i - ac^4 - bc^3 d = bc^4 i - bc^3 d = bc^3 i(c + di)$ and is therefore divisible by the modulus $c + di$. By our assumption about the integers $c$ and $d$, $c$ will have no common divisor with the modulus. But $a + bi$ too is relatively prime to $c + di$, so the left-hand side of congruence (\emph{A}.), and hence the right-hand side as well, will have no common divisor with the modulus. This therefore gives the equation
\[ \EISbiq{a + bi}{c + di} = \EISbiq{c}{c + di}^3 \EISbiq{ac + bd}{c + di}. \tag*{(\textit{B}.)} \]
Since the integers $a$ and $b$ likewise have no common divisor, we have in the same way
\[ \EISbiq{c + di}{a + bi} = \EISbiq{a}{a + bi}^3 \EISbiq{ac + bd}{a + bi}, \tag*{(\textit{C}.)} \]
and hence (Lemma I.)
\[ \EISbiq{c + di}{a + bi}^3 = \EISbiq{a}{a + bi} \EISbiq{ac + bd}{a - bi}. \tag*{(\textit{D}.)} \]
Multiplying equations (\emph{B}.) and (\emph{D}.) gives
\[ \EISbiq{a + bi}{c + di} \EISbiq{c + di}{a + bi}^3 = \left[\frac{c}{c + di}\right]^3 \EISbiq{a}{a + bi} \EISbiq{ac + bd}{(c + di)(a - bi)}. \tag*{(\textit{E}.)} \]

To be able to apply \emph{the third lemma} to the right-hand side of this equation, we need the numerators of the symbols in it to be $\equiv 1 \;(\mathrm{mod.}\,4)$. So for short let $\delta = \pm 1$, $\varepsilon = \pm 1$, taking the signs so that
\[ a \equiv \delta \;(\mathrm{mod.}\,4), \qquad c \equiv \varepsilon \;(\mathrm{mod.}\,4). \]
Then we have $\varepsilon c \equiv 1 \;(\mathrm{mod.}\,4)$, $\delta a \equiv 1 \;(\mathrm{mod.}\,4)$, $\delta\varepsilon(ac + bd) \equiv \delta\varepsilon ac \equiv 1 \;(\mathrm{mod.}\,4)$. Let us therefore write the right-hand side of equation (\emph{E}.) in the form

\leavevmode \Pg{28:64}
\[ \EISbiq{\varepsilon c}{c+di}^3 \EISbiq{\delta a}{a+bi}\EISbiq{\delta\varepsilon(ac+bd)}{ac+bd+i(ad-bc)}\EISbiq{\varepsilon}{a+bi}\EISbiq{\delta}{c+di}, \tag*{(\textit{F}.)} \]
which is legitimate because $\delta^2 = \varepsilon^2 = 1$. Since the numerators of the first three symbols here are real integers and $\equiv 1\;(\mathrm{mod.}\,4)$, we can (Lemma III.) replace each of these three symbols by the one with numerator and denominator interchanged:
\[ \EISbiq{c+di}{c}^3, \quad \EISbiq{a+bi}{a}, \quad \EISbiq{ac+bd+i(ad-bc)}{ac+bd}. \tag*{(\textit{G}.)} \]
These are equivalent, in the same order, to
\[ \EISbiq{di}{c}^3 = \EISbiq{i}{c}^3 = \EISbiq{i}{c}, \quad \EISbiq{bi}{a} = \EISbiq{i}{a}, \quad \EISbiq{i(ad-bc)}{ac+bd} = \EISbiq{i}{ac+bd}, \]
so the value of the product of the first three terms in expression (\emph{F}.) reduces to
\[ \EISbiq{i}{ac}\EISbiq{i}{ac+bd}. \tag*{(\textit{H}.)} \]

The last two factors of the product (\emph{F}.) remain. I say that the product of these two factors always reduces to unity with the positive sign. Indeed, since $\varepsilon = (-1)^{\frac{1}{2}(c-1)}$, $\delta = (-1)^{\frac{1}{2}(a-1)}$, the product in question can be written as
\[ \EISbiq{-1}{a+bi}^{\frac{1}{2}(c-1)} \left[\frac{-1}{c+di}\right]^{\frac{1}{2}(a-1)}. \]
Now
\[ \EISbiq{-1}{a+bi} = (-1)^{\frac{1}{2}(a-1)}, \quad \EISbiq{-1}{c+di} = (-1)^{\frac{1}{2}(c-1)}, \]
so
\[ (-1)^{\frac{1}{2}(a-1)\,\frac{1}{2}(c-1)}\pdot(-1)^{\frac{1}{2}(c-1)\,\frac{1}{2}(a-1)} = +1. \]

The whole value of the right-hand side of equation (\emph{E}.) thus reduces to expression (\emph{H}.). Let us find the value of this expression. When the primary complex integers $a+bi$ and $c+di$ do not both belong to the second class, the product $bd$ must be divisible by 8, so $ac \equiv ac+bd\;(\mathrm{mod.}\,8)$, and expression (\emph{H}.) will have the value $+1$. But if $a+bi$ and $c+di$ both belong to the second class, $b$ and $d$ will be of the form $4n+2$, so $bd$ will be of the form $8n+4$. It follows that $ac \equiv ac+bd+4\;(\mathrm{mod.}\,8)$, and expression (\emph{H}.) will reduce to $-1$ (Lemma IV.).

Now, multiplying both sides of equation (\emph{E}.) by $\EISbiq{c+di}{a+bi\Sic{105}}$ and \Pg{28:65}noting that $\EISbiq{c+di}{a+bi}^4 = 1$, we see that the two expressions
\[
\tag*{(\textit{I}.)} \EISbiq{a+bi}{c+di} \quad \mathrm{and} \quad \EISbiq{c+di}{a+bi}
\]
\emph{are equal or opposite, according as the two primary integers in them \textit{do not both belong} or both belong to the second class.}

To make the result we have just found more general still, let
\[
\boldsymbol{A}+\boldsymbol{B}i = \mu(a+bi), \quad \boldsymbol{C}+\boldsymbol{D}i = \nu(c+di)
\]
be any two relatively prime primary complex integers, where $\mu$ and $\nu$ are two real integers that we assume are both $\equiv 1 \;(\mathrm{mod.}\,4)$, and $a+bi$, $c+di$ have the same meaning as before. There is no primary number that cannot be represented in this form. Equations (24.) then give
\begin{gather*}
\EISbiq{\boldsymbol{A}+\boldsymbol{B}i}{\boldsymbol{C}+\boldsymbol{D}i} = \EISbiq{\mu}{\nu}\EISbiq{\mu}{c+di}\EISbiq{a+bi}{\nu}\EISbiq{a+bi}{c+di}, \\
\EISbiq{\boldsymbol{C}+\boldsymbol{D}i}{\boldsymbol{A}+\boldsymbol{B}i} = \EISbiq{\nu}{\mu}\EISbiq{c+di}{\mu}\EISbiq{\nu}{a+bi}\EISbiq{c+di}{a+bi}.
\end{gather*}
Now $\EISbiq{\mu}{\nu} = \EISbiq{\nu}{\mu}$ (Lemma II.), $\EISbiq{\mu}{c+di} = \EISbiq{c+di}{\mu}$, $\EISbiq{\nu}{a+bi} = \EISbiq{a+bi}{\nu}$ (Lemma III.), and finally, by what we have just found,
\[
\EISbiq{a+bi}{c+di} = -\EISbiq{c+di}{a+bi} \quad \mathrm{or} \quad = +\EISbiq{c+di}{a+bi},
\]
according as $a+bi$ and $c+di$ do or do not both belong to the second class, or, what amounts to the same thing, since $\mu$ and $\nu$ are $\equiv 1 \;(\mathrm{mod.}\,4)$, according as $\boldsymbol{A}+\boldsymbol{B}i$ and $\boldsymbol{C}+\boldsymbol{D}i$ do or do not both belong to the second class. Thus in these two cases we have
\[
\EISbiq{\boldsymbol{A}+\boldsymbol{B}i}{\boldsymbol{C}+\boldsymbol{D}i} = \mp\EISbiq{\boldsymbol{C}+\boldsymbol{D}i}{\boldsymbol{A}+\boldsymbol{B}i},
\]
that is,
\[
\EISbiq{\boldsymbol{A}+\boldsymbol{B}i}{\boldsymbol{C}+\boldsymbol{D}i} = (-1)^{\frac{1}{2}(\boldsymbol{A}-1)\,\frac{1}{2}(\boldsymbol{C}-1)} \cdot \EISbiq{\boldsymbol{C}+\boldsymbol{D}i}{\boldsymbol{A}+\boldsymbol{B}i}.
\]

\emph{\textit{Fundamental theorem}.} ``\emph{If we denote by} $\boldsymbol{A}+\boldsymbol{B}i$ \emph{and} $\boldsymbol{C}+\boldsymbol{D}i$ \emph{two} \emph{primary complex integers with no common divisor, that is, such that} \emph{we have either both} $\boldsymbol{A} \equiv 1$, $\boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,4)$, \emph{or both} $\boldsymbol{A} \equiv 3$, $\boldsymbol{B} \equiv 2 \;(\textit{mod.}\,4)$, \emph{or, what amounts to the same thing, such that we have} $\boldsymbol{A}+\boldsymbol{B}i \equiv \boldsymbol{C}+\boldsymbol{D}i \equiv 1 \;(\textit{mod.}\,2+2i)$, \emph{the biquadratic character of the first}

\leavevmode \Pg{28:66} \emph{relative to the second is equal to the biquadratic character of the second relative to the first, when both are, or at least one of the two is,} $\equiv 1\;(\mathrm{mod.}\,4)$; \emph{but these biquadratic characters differ by two units when $\boldsymbol{A} + \boldsymbol{B}i$ and $\boldsymbol{C} + \boldsymbol{D}i$ are both} $\equiv 3 + 2i$ $(\mathrm{mod.}\,4)$.''

As you can see, this theorem includes as a special case the famous theorem of Mr.~\emph{Gauss,} which that profound analyst stated in §~67 of his investigations on biquadratic residues. Here, then, is the rigorous and general proof of this famous theorem, a proof that the illustrious author we have just cited thinks so difficult that he consigns it to the deepest mysteries of higher arithmetic.\footnote{Here are his own words: ``At non obstante summa hujus theorematis simplicitate, ipsius demonstratio inter mysteria arithmeticae sublimioris maxime recondita referenda est, ita ut, saltem ut nunc res est, subtilissimas tantummodo investigationes enodari possit, quae limites praesentis commentationis longe transgrederentur.'' [Yet for all the great simplicity of this theorem, its proof must be counted among the most deeply hidden mysteries of higher arithmetic, so that, at least as things now stand, it can be unraveled only by the subtlest investigations, which would go far beyond the limits of the present paper.] The third part of these investigations, to which the illustrious author defers his proof, has not yet appeared.} Still, it is all the more surprising that no one has thought to set out a proof, since the whole theory of complex numbers seems to have been invented, so to speak, for the sake of this theorem.

The proof we have just presented is very simple, and although it looks a little long, you will notice that we have assumed hardly anything to be known apart from a few very simple formulas that we proved elsewhere, in a place already cited. Their proof rests on this one principle: a system of residues, multiplied by an integer relatively prime to the modulus, gives a system of residues again. Besides, I have arrived at yet another proof of this excellent theorem, which I will set out later.

Of the many consequences of the theorem we have just stated, we will mention only one, which is especially remarkable and whose proof comes easily.

``Let $\boldsymbol{L}$ be a given odd complex integer and $z$ a variable complex integer: all the complex prime factors relatively prime to $\boldsymbol{L}$ that divide the form $z^4 - \boldsymbol{L}$ are contained in a definite number of linear formulas of the form $4\boldsymbol{L}y + b$, where $y$ is a variable complex integer and $b$ a fixed complex integer.''

\emph{Remark.} In the foregoing investigations we have often used the following inference:

\leavevmode \Pg{28:67} ``If the product of a complex integer $\alpha$ and a polynomial in $r$ with complex integer coefficients is equal to another complex integer $\beta$, and this equality holds for every root $r$ of the equation $\frac{x^p - 1}{x - 1} = 0$, it follows that $\beta$ is necessarily divisible by $\alpha$.''

We can easily justify this inference as follows. Every polynomial in $r$ of the kind we have just defined can be put in the form
\[ \boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{K}r^{p-1}, \]
where $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} $\boldsymbol{K}$ are complex integers; so by hypothesis we have
\begin{align*}
\alpha(\boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 + \EISdots{4} + \boldsymbol{K}r^{p-1}) &= \beta, \\
\alpha(\boldsymbol{A} + \boldsymbol{B}r^2 + \boldsymbol{C}r^4 + \EISdots{4} + \boldsymbol{K}r^{2(p-1)}) &= \beta, \\
\EISdotline \\
\alpha(\boldsymbol{A} + \boldsymbol{B}r^{p-1} + \boldsymbol{C}r^{2(p-1)} + \EISdots{4} + \boldsymbol{K}r^{(p-1)^2}) &= \beta.
\end{align*}
If we multiply these equations by $r$, $r^2$, \EISdots{4} $r^{p-1}$, in that order, and add them, we get
\[ \alpha(-\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} - \EISdots{4} + (p - 1)\boldsymbol{K}) = -\beta, \]
so $\beta$ is divisible by $\alpha$, which is what we set out to prove.

\Closing{Berlin, June 1844.}

\Paper{E23}{16}{Problems}{1. By Mr.~Eisenstein, student.}{}{Journal für die reine und angewandte Mathematik 28 (1844), p.~191 (\emph{Mathematische Werke}, no.~25)}{Crelle 28 (1844)}{Problems}%
\leavevmode \Pg{28:191} Expand the two products
\begin{gather*}
(1 + x \sin \varphi)(1 + x \sin 2\varphi)(1 + x \sin 3\varphi)\EISdots{4}(1 + x \sin n\varphi),\\
(1 + x \cos \varphi)(1 + x \cos 2\varphi)(1 + x \cos 3\varphi)\EISdots{4}(1 + x \cos n\varphi)
\end{gather*}
in powers of $x$.

\par\Needspace{18\baselineskip}%
\Paper{E24}{19}{A simple proof and a generalization of the fundamental theorem for biquadratic residues}{By Mr.~G. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~223--245 (\emph{Mathematische Werke}, no.~22)}{Crelle 28 (1844)}{A simple proof and a generalization of the fundamental theorem for biquadratic residues}%
\leavevmode \Pg{28:223} The main problem to which all questions about biquadratic residues can be reduced is this: given any two complex primes $a + bi$ and $c + di$, with the first assumed odd, find the residue of the power $(c + di)^{\frac{1}{4}(a^2 + b^2 - 1)}$ modulo $a + bi$; that is, determine to which of the four complex units $1$, $i$, $-1$, $-i$ that power is congruent modulo $a + bi$. There is a simple idea for solving this problem: transform the power in question analytically, so that the division by the modulus can really be carried out in general and the remainder can be read off directly. This works, as we shall see, in the simplest cases, while the more complicated ones can be reduced to them.

Guided by this main idea, I undertook the investigations that follow. The present proof assumes absolutely nothing beyond the first elements of the theory of complex numbers. In this paper I have tried to explain everything so clearly that even a reader with less experience can follow.

\par\Needspace{10\baselineskip}%
\Sec{§~1.}{§ 1}

\Keep\Sec{Definitions and simple consequences.}{Definitions and simple consequences.}

If $p_1 = a + bi$ is an odd complex prime (the case $b = 0$ is not excluded), $p = a^2 + b^2 = \boldsymbol{N}(a + bi)$ is its norm, and $\alpha$ stands for any complex integer not divisible by $p_1$, let the symbol $[\alpha;\, p_1]$ denote, for brevity, the complex unit $\equiv \alpha^{\frac{1}{4}(p-1)}\;(\mathrm{mod.}\,p_1)$. If $\alpha$ is divisible by $p_1$, the same symbol is to denote \emph{zero}, so that in all cases
\[
\alpha^{\frac{1}{4}(p-1)} \equiv [\alpha;\, p_1]\;(\mathrm{mod.}\,p_1).
\]

\leavevmode \Pg{28:224} When the modulus stays the same throughout an investigation, let us for convenience replace the symbol $[\alpha; p_1]$ by the simpler $[\alpha]$, leaving out the modulus. We have used this abbreviation throughout, especially in the second section. All the symbols that appear there refer to the modulus $p_1$, so there is no danger of misunderstanding.

A few simple properties of the notation just introduced are apparent at once; let us collect them here for later use. If $\alpha$ is not divisible by $p_1$, we have $[\alpha; p_1]^2 = \pm 1 \equiv \alpha^{\frac{1}{2}(p-1)}\;(\mathrm{mod.}\,p_1)$, so whether $\alpha$ is a \emph{quadratic} residue modulo $p_1$ or not depends on the value of the square $[\alpha; p_1]^2$. The first or the second case occurs according as the upper or the lower sign holds in the equation just written; further, we always have $[\alpha; p_1]^4 = 1$.

If $\alpha$ and $\beta$ are any two complex integers, we have $[\alpha; p_1]\pdot[\beta; p_1] = [\alpha\beta; p_1]$, and from $\alpha \equiv \beta\;(\mathrm{mod.}\,p_1)$ it follows that $[\alpha; p_1] = [\beta; p_1]$. From this we have further $[\alpha]^\mu = [\alpha^\mu]$, $[\alpha]^{4\nu+\mu} = [\alpha^\mu]$ when $\mu$ and $\nu$ are any two real integers; $\dfrac{1}{[\alpha]} = [\alpha]^3$, and so on.

We can multiply the modulus $p_1$ by any of the complex units without changing the value of the symbol $[\alpha; p_1]$, since every number divisible by $p_1$ is also divisible by $i^\mu p_1$, and conversely; consequently $[\alpha; p_1] = [\alpha; i^\mu p_1]$. We cannot, however, exchange $[\alpha; p_1]$ for $[i^\mu \alpha; p_1]$ in the same way; but we have $[i^\mu \alpha; p_1] = [i; p_1]^\mu [\alpha; p_1]$. It is therefore useful to find the value of $[i; p_1]$ at once. Directly from the definition of $[i; p_1]$ we get $[i; p_1] = i^{\frac{1}{4}(p-1)}$. If we choose $p_1 = a + bi$ from among the associated complex primes so that either $a \equiv 1\;(\mathrm{mod.}\,4)$, $b \equiv 0\;(\mathrm{mod.}\,4)$, or $a \equiv -1\;(\mathrm{mod.}\,4)$, $b \equiv 2\;(\mathrm{mod.}\,4)$, as we always can, then in the first case we have $a = 4\mu + 1$, $b = 4\nu$, $a^2 \equiv 8\mu + 1\;(\mathrm{mod.}\,16)$, $b^2\Sic{110} \equiv 0\;(\mathrm{mod.}\,16)$, so $p = a^2 + b^2 \equiv 8\mu + 1\;(\mathrm{mod.}\,16)$, $\frac{1}{4}(p - 1) \equiv 2\mu \equiv -2\mu \equiv -\frac{1}{2}(a\Sic{111} - 1)\;(\mathrm{mod.}\,4)$, and hence
\[ [i; p_1] = i^{-\frac{1}{2}(a-1)}. \]
In the second case we have $a = 4\mu - 1$, $b = 4\nu + 2$, $a^2 \equiv -8\mu + 1\;(\mathrm{mod.}\,16)$, $b^2 \equiv 4\;(\mathrm{mod.}\,16)$, so $p \equiv -8\mu + 5\;(\mathrm{mod.}\,16)$, $\frac{1}{4}(p - 1) \equiv -2\mu + 1\;(\mathrm{mod.}\,4)$, and hence again, as before, $[i; p_1] = i^{-\frac{1}{2}(a-1)}$. Any complex integer $a + b\,i$ that is $\equiv 1\;(\mathrm{mod}\,2 + 2i)$, that is, for which either \Pg{28:225} $a \equiv 1 \;(\mathrm{mod.}\,4)$, $b \equiv 0 \;(\mathrm{mod.}\,4)$, or $a \equiv -1$, $b \equiv 2 \;(\mathrm{mod.}\,4)$, is called \emph{primary}. So if $a+bi$ is a primary complex prime, we have $[i; a+bi] = i^{-\frac{1}{2}(a-1)} = i^{\frac{3}{2}(a-1)}$.

Since by definition $[c+di; a+bi] \equiv (c+di)^{\frac{1}{4}(a^2+b^2-1)} \;(\mathrm{mod.}\,a+bi)$, it follows, on replacing $i$ by $-i$ throughout, that
\[ [c+di; a+bi]^3 \equiv (c-di)^{\frac{1}{4}(a^2+b^2-1)} \;(\mathrm{mod.}\,a-bi) \]
and hence
\[ [c-di; a-bi] = [c+di; a+bi]^3. \]

If $q$ is a one-term complex prime, that is, a real prime which apart from its sign has the form $4n+3$, and $\boldsymbol{A}$ is real and not divisible by $q$, then we always have $[\boldsymbol{A}; q] = 1$. For $q^2$ is the norm of $q$, so we have $[\boldsymbol{A}; q] \equiv \boldsymbol{A}^{\frac{1}{4}(q^2-1)} \;(\mathrm{mod.}\,q)$. Consequently, since $\frac{1}{4}(q+1)$ is an integer,
\[ [\boldsymbol{A}; q] \equiv (\boldsymbol{A}^{q-1})^{\frac{1}{4}(q+1)} = 1 \;(\mathrm{mod.}\,q) \]
by \emph{Fermat}'s theorem, and so $[\boldsymbol{A}; q] = 1$.

If $\boldsymbol{P}$ is any complex integer and $\omega$, $\omega'$, $\omega''$, \EISdots{4} are any number of complex primes, equal or unequal, extend the meaning of the symbol
\[ [\boldsymbol{P};\ \omega\omega'\omega''\EISdots{4}] \]
so that it now denotes the product
\[ [\boldsymbol{P}; \omega][\boldsymbol{P}; \omega'][\boldsymbol{P}; \omega''] \EISdots{4}. \]
The meaning of $[\boldsymbol{P}; \boldsymbol{Q}]$ is thus fixed in general when $\boldsymbol{P}$ and $\boldsymbol{Q}$ are any two complex integers and $\boldsymbol{Q}$ is odd. The value of the generalized symbol is still one of the four complex units if $\boldsymbol{P}$ and $\boldsymbol{Q}$ are relatively prime, but zero if $\boldsymbol{P}$ and $\boldsymbol{Q}$ have a common divisor.

If $\boldsymbol{P}$ and $\boldsymbol{Q}$ are relatively prime, the exponent of the power of $i$ giving the value of $[\boldsymbol{P}; \boldsymbol{Q}]$ is to be called the \emph{biquadratic character} of $\boldsymbol{P}$ with respect to $\boldsymbol{Q}$.

For the generalized symbols, theorems like those above hold. If $\boldsymbol{P}$, $\boldsymbol{P}'$, $\boldsymbol{Q}$, $\boldsymbol{Q}'$ are any four complex numbers, the last two assumed odd, we have, as is easy to see,
\begin{align*}
[\boldsymbol{P}; \boldsymbol{Q}][\boldsymbol{P}'; \boldsymbol{Q}] &= [\boldsymbol{P}\boldsymbol{P}'; \boldsymbol{Q}],\ [\boldsymbol{P}; \boldsymbol{Q}][\boldsymbol{P}; \boldsymbol{Q}'] = [\boldsymbol{P}; \boldsymbol{Q}\boldsymbol{Q}'],\\
[\boldsymbol{P}\boldsymbol{P}'; \boldsymbol{Q}\boldsymbol{Q}'] &= [\boldsymbol{P}; \boldsymbol{Q}][\boldsymbol{P}'; \boldsymbol{Q}][\boldsymbol{P}; \boldsymbol{Q}'][\boldsymbol{P}'; \boldsymbol{Q}'],\\
[\boldsymbol{P}; i^{\mu} \boldsymbol{Q}] &= [\boldsymbol{P}; \boldsymbol{Q}].
\end{align*}
\Pg{28:226} From $\boldsymbol{P} \equiv \boldsymbol{P}' \;(\mathrm{mod.}\,\boldsymbol{Q})$ it follows that $[\boldsymbol{P}; \boldsymbol{Q}] = [\boldsymbol{P}'; \boldsymbol{Q}]$. Further,
\[ [\boldsymbol{C} - \boldsymbol{D}i; \boldsymbol{A} - \boldsymbol{B}i] = [\boldsymbol{C} + \boldsymbol{D}i; \boldsymbol{A} + \boldsymbol{B}i]^3. \]

If $\boldsymbol{A} + \boldsymbol{B}i$ is primary, that is, $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$, then, in agreement with the formula proved above for primary primes, we have
\[ [i; \boldsymbol{A} + \boldsymbol{B}i] = i^{\frac{3}{2}(\boldsymbol{A}-1)} \]
for if we put $\boldsymbol{A} + \boldsymbol{B}i = (a + bi)(a' + b'i)(a'' + b''i) \EISdots{4}$, where $a + bi$ and so on stand for primary complex primes, we have, on the one hand,
\begin{align*}
[i; \boldsymbol{A} + \boldsymbol{B}i] &= [i; a + bi][i; a' + b'i][i; a'' + b''i] \EISdots{4} \\
&= i^{3(\frac{1}{2}(a-1) + \frac{1}{2}(a'-1) + \frac{1}{2}(a''-1) + \EISdots{4})}
\end{align*}
and on the other hand, as is easy to prove by \emph{Kästner}'s method, $\frac{1}{2}(a - 1) + \frac{1}{2}(a' - 1) + \frac{1}{2}(a'' - 1) + \EISdots{4} \equiv \frac{1}{2}(\boldsymbol{A} - 1) \;(\mathrm{mod.}\,4)$; and the rest follows.

Note also the formula
\[ [-1; \boldsymbol{A} + \boldsymbol{B}i] = (-1)^{\frac{1}{2}(\boldsymbol{A}-1)}. \]

We saw that for a real prime $q$ of the form $4n + 3$, and a real number $\boldsymbol{A}$ not divisible by $q$, we always have $[\boldsymbol{A}; q] = 1$. The same holds if $q$ has the form $4n + 1$: for if in this case we put $q = q_1 q_2$, where $q_1$ and $q_2$ are conjugate complex primes, then, since $\boldsymbol{A}$ is real and so does not change when we replace $i$ by $-i$, we get $[\boldsymbol{A}; q_2] = [\boldsymbol{A}; q_1]^3$, and thus $[\boldsymbol{A}; q_1][\boldsymbol{A}; q_2] = [\boldsymbol{A}; q] = [\boldsymbol{A}; q_1]^4 = 1$. Consequently, in general, if $\boldsymbol{A}$ and $\boldsymbol{B}$ are any two real integers with no common divisor and $\boldsymbol{B}$ is odd, so that $\boldsymbol{A}$ and $\boldsymbol{B}$ are composed only of real primes, some of the form $4n + 1$, others of the form $4n + 3$, then we have
\[ [\boldsymbol{A}; \boldsymbol{B}] = 1. \]

These preliminary considerations were necessary so as not to interrupt the later investigations. Before we leave them and come closer to the main subject, however, there is one more point to make. If $p_1$ is a complex prime and $\alpha$ represents the general term of a complete system of residues for the modulus $p_1$, that is, if $\alpha$ ranges over a sequence of $p$ values that are incongruent modulo $p_1$, then $\beta\alpha$ likewise ranges over $p$ values incongruent modulo $p_1$, and so is also the general term of a complete system of residues modulo $p_1$, provided that $\beta$ is \emph{constant and not} divisible by the modulus $p_1$. So if we have an expression whose variables and elements range over complete systems of residues modulo $p_1$, and if the individual terms of the expression do not change for congruent values of the variables, we can multiply each of the variables \Pg{28:227} by its own arbitrary constant complex integer not divisible by $p_1$ without changing the value of the expression in question.

\Sec{§~2. Consideration of a particular kind of sum.}{§ 2. Consideration of a particular kind of sum.}

Let $p_1 = a + bi$, $p_2 = a - b\Sic{112}i$ be two conjugate two-term complex primes. Let their common norm be the real prime $p$ of the form $4n + 1$, and let $\alpha_1, \alpha_2, \alpha_3, \EISdots{4}\, \alpha_\mu$ be \emph{general terms of a complete system of residues} modulo $p_1$. Consider the expression
\[
\EISsum[\alpha_1][\alpha_2][\alpha_3] \EISdots{4} [\alpha_\mu] = \psi(\mu),
\]
where the sums run over the values of $\alpha_1, \alpha_2, \alpha_3 \EISdots{4} \alpha_\mu$, while all the symbols refer to the modulus $p_1$. Since this expression $\psi(\mu)$ is obviously nothing but the $\mu$th power of $\EISsum[\alpha_1]$, and since $\EISsum[\alpha_1] = 0$, we have
\[
\psi(\mu) = 0.
\]

For each term of the expression $\psi(\mu)$ the sum of the elements
\[
\alpha_1 + \alpha_2 + \alpha_3 + \EISdots{4} + \alpha_\mu = \boldsymbol{S}
\]
must be congruent to one of the terms of the complete system of residues modulo $p_1$. If we collect the terms of $\psi(\mu)$ for which $\boldsymbol{S}$ is congruent to the same term of the system of residues, we split $\psi(\mu)$ into $p$ partial sums. We denote by $\psi(\mu, \beta)$ the one all of whose terms satisfy the condition
\[
\boldsymbol{S} \equiv \beta \;(\mathrm{mod.}\,p_1).
\]
From the definition, when $\beta$ is the general term of a complete system of residues modulo $p_1$, we have for these partial sums, first,
\[
\psi(\mu) = \EISsum \psi(\mu, \beta) = 0, \tag*{1.}
\]
where the sum is over $\beta$.

Whenever $k$ is not divisible by $p_1$, we can, in the partial sum
\[
\psi(\mu, k) = \EISsum_{\{\alpha_1 + \alpha_2 + \alpha_3 + \EISdots{3} + \alpha_\mu \equiv k \;(\mathrm{mod.}\,p_1)\}} [\alpha_1][\alpha_2][\alpha_3] \EISdots{4} [\alpha_\mu],
\]
replace $\alpha_1, \alpha_2, \alpha_3, \EISdots{4}\, \alpha_\mu$ by $k\beta_1, k\beta_2, k\beta_3, \EISdots{4}\, k\beta_\mu$, respectively, and let the various $\beta$ again range over complete systems of residues modulo $p_1$, so far as the other conditions allow. This gives \Pg{28:228}
\[
\EISsum_{\{k\beta_1 + k\beta_2 + k\beta_3 + \EISdots{4} + k\beta_\mu \equiv k \;(\mathrm{mod.}\,p_1)\}} [k\beta_1][k\beta_2][k\beta_3] \EISdots{4} [k\beta_\mu].
\]
Dividing $k$ out\Sic{113} of the congruence condition and taking the factor $[k]^{\mu}$ out of the general term of the sum gives
\begin{gather*}
[k]^{\mu}\EISsum[\beta_1][\beta_2][\beta_3]\EISdots{4}[\beta_{\mu}],\\
\{\beta_1+\beta_2+\beta_3+\EISdots{4}+\beta_{\mu}\equiv 1\;(\mathrm{mod.}\,p_1)\}.
\end{gather*}
So whenever $k$ is not divisible by $p_1$,
\[
\psi(\mu, k) = [k]^{\mu}\psi(\mu, 1). \tag*{2.}
\]
By (1.) it follows that $\psi(\mu, 0)+\EISsum[\beta]^{\mu}\psi(\mu, 1) = 0$ and
\[
\psi(\mu, 0) = -(p-1)\psi(\mu, 1), \quad \mathrm{or} \quad = 0 \tag*{3.}
\]
according as $\mu$ is or is not of the form $4n$.

To find the values of the sums $\psi(\mu, k)$ more precisely, form the recurrence formula
\[
\psi(\mu, k) = \EISsum[\alpha]\psi(\mu-1, k-\alpha), \tag*{4.}
\]
in which $\alpha$ is the general term of a complete system of residues $\mathrm{mod.}\,p_1$. Its correctness is clear from the equation
\begin{gather*}
\psi(\mu, k) = \EISsum[\alpha_{\mu}]\times[\alpha_1][\alpha_2][\alpha_3]\EISdots{4}[\alpha_{\mu-1}]\\
\{\alpha_1+\alpha_2+\alpha_3+\EISdots{4}+\alpha_{\mu-1}\equiv k-\alpha_{\mu}\;(\mathrm{mod.}\,p_1)\}.
\end{gather*}
The recurrence formula first gives, for $\mu = 4n$,
\[
\psi(4n, 0) = \EISsum[\alpha]\psi(4n-1, -\alpha) = \psi(4n-1, 1)\EISsum[\alpha][-\alpha]^{3}
\]
by (2.), and hence
\[
\psi(4n, 0) = [-1]^{3}(p-1)\psi(4n-1, 1) = (p-1)[-1]\psi(4n-1, 1).
\]
So by (3.) we also have
\[
\psi(4n, 1) = -[-1]\psi(4n-1, 1).
\]
The recurrence formula gives further, using (2.) and (3.),
\begin{align*}
\psi(4n+1, 1) &= \EISsum[\alpha]\psi(4n, 1-\alpha) = \psi(4n, 0)+\EISsum[\alpha]\psi(4n, 1)-\psi(4n, 1)\\
&= -p\psi(4n, 1).
\end{align*}
Finally, for $\mu = 4n+2, 4n+3$ we get
\begin{align*}
\psi(4n+2, 1) &= \EISsum[\alpha]\psi(4n+1, 1-\alpha) = \psi(4n+1, 1)\EISsum[\alpha][1-\alpha],\\
\psi(4n+3, 1) &= \EISsum[\alpha]\psi(4n+2, 1-\alpha) = \psi(4n+2, 1)\EISsum[\alpha][1-\alpha]^{2}.
\end{align*}

If for brevity we put
\[
\EISsum[\alpha][1-\alpha] = \boldsymbol{P}, \quad \EISsum[\alpha][1-\alpha]^{2} = \boldsymbol{Q} \tag*{5.}
\]
and $\psi(\mu, 1) = \chi(\mu)$, we get
\begin{gather*}
\chi(1) = [1] = 1, \quad \chi(2) = \boldsymbol{P}, \quad \chi(3) = \boldsymbol{P}\boldsymbol{Q}, \quad \chi(4) = -[-1]\boldsymbol{P}\boldsymbol{Q},\\
\chi(5) = p[-1]\boldsymbol{P}\boldsymbol{Q}, \quad \chi(6) = p[-1]\boldsymbol{P}^{2}\boldsymbol{Q}, \quad \chi(7) = p[-1]\boldsymbol{P}^{2}\boldsymbol{Q}^{2},\\
\chi(8) = -p[-1]^{2}\boldsymbol{P}^{2}\boldsymbol{Q}^{2}, \quad \mathrm{etc.}
\end{gather*}
and so in general \Pg{28:229}
\[
\tag*{6.}
\left\{\begin{array}{l}
\psi(4n + 1, 1) = p^n[-1]^n \boldsymbol{P}^n \boldsymbol{Q}^n, \\
\psi(4n + 2, 1) = p^n[-1]^n \boldsymbol{P}^{n+1} \boldsymbol{Q}^n, \\
\psi(4n + 3, 1) = p^n[-1]^n \boldsymbol{P}^{n+1} \boldsymbol{Q}^{n+1}, \\
\psi(4n + 4, 1) = -p^n[-1]^{n+1} \boldsymbol{P}^{n+1} \boldsymbol{Q}^{n+1},
\end{array}\right.
\]
where $n$ denotes zero or any positive integer. The values of $\psi(\mu, \beta)$ when $\beta$ is different from 1 can now be found at once with the help of (2) and (3.).

Let us also find the number of nonzero terms in the sum $\psi(\mu, k)$. Denote this number by $\boldsymbol{Z}(\mu, k)$. Then, obviously, if $k$ is not divisible by $p_1$, $\boldsymbol{Z}(\mu, k) = \boldsymbol{Z}\Sic{115}(\mu, 1)$, and it follows, as is easy to see, that
\begin{align*}
\boldsymbol{Z}(\mu + 1, 1) &= \boldsymbol{Z}(\mu, 0) + \boldsymbol{Z}(\mu, 2) + \boldsymbol{Z}(\mu, 3) + \EISdots{4} + \boldsymbol{Z}(\mu, p - 1) \\
&= \boldsymbol{Z}(\mu, 0) + (p - 2)\boldsymbol{Z}(\mu, 1), \qquad \mathrm{and} \\
\boldsymbol{Z}(\mu + 1, 0) &= \boldsymbol{Z}(\mu, 1) + \boldsymbol{Z}(\mu, 2) + \EISdots{4} + \boldsymbol{Z}(\mu, p - 1) = (p - 1)\boldsymbol{Z}(\mu, 1).
\end{align*}
This gives $\boldsymbol{Z}(1, 0) = 0$, $\boldsymbol{Z}(1, 1) = 1$, $\boldsymbol{Z}(2, 0) = p - 1$, $\boldsymbol{Z}(2, 1) = p - 2$, $\boldsymbol{Z}(3, 0) = (p - 1)(p - 2)$, $\boldsymbol{Z}(3, 1) = (p - 1) + (p - 2)^2$, $\boldsymbol{Z}(4, 0) = (p - 1)^2 + (p - 1)(p - 2)^2$, $\boldsymbol{Z}(4, 1) = 2(p - 1)(p - 2) + (p - 2)^3$, and so on. By solving the difference equation
\[
\boldsymbol{Z}(\mu, 1) = (p - 2)\boldsymbol{Z}(\mu - 1, 1) + (p - 1)\boldsymbol{Z}(\mu - 2, 1)
\]
it is not hard to find the value of $\boldsymbol{Z}(\mu, 1)$, and from it that of $\boldsymbol{Z}(\mu, 0)$, in general. In fact we get $\boldsymbol{Z}(\mu, 1) = \frac{1}{p}((p - 1)^\mu - (-1)^\mu)$.

\par\Needspace{10\baselineskip}%
\Sec{§~3.}{§ 3}

\Keep\Sec{On the residue of the sums $\psi(q, 1)$ (mod.\,$q$).}{On the residue of the sums ψ(q, 1) (mod. q).}

For what follows, we need to find the remainder left by the sum $\psi(q, 1)$ when it is divided by a real prime $q$. This division can in fact be carried out in general. Let $q$ be a real, odd (positive) prime different from $p$. First let us see whether the sum
\begin{align*}
\psi(q, 1) &= \EISsum[\alpha_1][\alpha_2][\alpha_3] \EISdots{4} [\alpha_q] \\
&\qquad\qquad \{\alpha_1 + \alpha_2 + \alpha_3 + \EISdots{4} + \alpha_{q}\Sic{116} \equiv 1 \;(\mathrm{mod.}\,p_1)\}
\end{align*}
can contain terms for which $\alpha_1 = \alpha_2 = \EISdots{4} = \alpha_q$, that is, for which all the elements are equal to one another. For all terms that meet this last condition we also have $q\alpha_1 \equiv 1 \;(\mathrm{mod.}\,p_1)$, a congruence that always has one and only one solution for $\alpha_1$. If this value is denoted by $r$, so that $qr \equiv 1 \;(\mathrm{mod.}\,p_1)$, then in $\psi(q, 1)$ we find the term \Pg{28:230} $[r][r][r]\EISdots{4}[r] = [r]^q = [q]^{3q}$, and this is the only term for which all the elements are equal. All the other\Sic{117} terms occur in groups of $q$. For if
\[ [\alpha_1][\alpha_2][\alpha_3] \EISdots{4} [\alpha_{q-2}][\alpha_{q-1}][\alpha_q] \]
is any one of these terms, so that it satisfies the two conditions that the sum of the elements is $\equiv 1 \;(\mathrm{mod.}\,p_1)$ and that not all the elements are equal to one another, it comes with the following $q - 1$ terms:
\begin{gather*}
[\alpha_2][\alpha_3][\alpha_4] \EISdots{4} [\alpha_{q-1}][\alpha_q][\alpha_1], \\
[\alpha_3][\alpha_4][\alpha_5] \EISdots{4} [\alpha_q][\alpha_1][\alpha_2], \\
[\alpha_4][\alpha_5][\alpha_6] \EISdots{4} [\alpha_1][\alpha_2][\alpha_3], \\
\EISdotline \\
[\alpha_q][\alpha_1][\alpha_2] \EISdots{4} [\alpha_{q-3}][\alpha_{q-2}][\alpha_{q-1}],
\end{gather*}
which arise from it by a \emph{cyclic} or \emph{similar} permutation of the elements. All these $q$ terms actually occur in the sum $\psi(q, 1)$, and no two are identical, that is, \emph{none} of them \emph{is already given} by another. For on the one hand all these terms satisfy the required conditions, and on the other hand two similar permutations can never be identical, since $q$ is prime and not all the elements are equal to one another. We can therefore gather into one group every $q$ terms of the difference $\psi(q, 1) - [q]^{3q}$ that arise from one another by a cyclic permutation of the elements. And since all the terms in any one group are equal, this difference can be put in the form $q\boldsymbol{U}$, where $\boldsymbol{U}$ is a complex integer, namely a sum of complex units. We get it by \emph{excluding} from the sum $\EISsum_{\{\alpha_1+\alpha_2+\EISdots{4}+\alpha_q \equiv 1 \;(\mathrm{mod.}\,p_1)\}} [\alpha_1][\alpha_2] \EISdots{4} [\alpha_q]$ the term for which all the elements are equal to one another, and then, among the terms that remain, taking \emph{only one} each time from every $q$ terms obtained from one another by cyclic permutation of the elements. So when we divide the sum $\psi(q, 1)$ by $q$, we get the quotient $\boldsymbol{U}$ and the remainder $[q]^{3q}$ or $[q; p_1]^{3q}$, that is,
\[ \psi(q, 1) = q\boldsymbol{U} + [q; p_1]^{3q}. \]

We can also find a priori the residues of $\psi(2, 1)$ and $\psi(4, 1)$ modulo $2 + 2i$. For $\psi(2, 1) = [2][p-1] + [3]\Sic{119}[p-2] + \EISdots{4}$ $\EISdots{3} + [p-1][2] = 2\pdot\{[2][-1] + [3][-2] + \EISdots{4} + [\frac{1}{2}(p-1)][-\frac{1}{2}(p-3)]\} + [\frac{1}{2}(p+1)]^2$. The expression within the braces $\{\}$ is a sum of $\frac{1}{2}(p - 3)$ complex \Pg{28:231} units. Now $1-1$, $1-i$, $1+1$, and $1+i$ are all four divisible by $1+i$, so that every complex unit is $\equiv 1 \;(\mathrm{mod.}\,1+i)$. Thus the expression between the braces is $\equiv \frac{1}{2}(p-3) \;(\mathrm{mod.}\,1+i)$, and hence $\psi(2, 1) \equiv 2\cdot\frac{1}{2}(p-3)+[\frac{1}{2}(p+1)]^2 \;(\mathrm{mod.}\,2+2i)$. But $[\frac{1}{2}(p+1)] = \frac{[1]}{[2]} = [2]^3 = [1+i]^6[-i]^3$, and $p-3 \equiv -2 \;(\mathrm{mod.}\,4)$, so $\psi(2, 1) \equiv -2+[-1] \equiv \pm 2+[-1] \equiv -[-1] \;(\mathrm{mod.}\,2+2i)$.

In the sum $\psi(4, 1) = \EISsum_{\{\alpha_1+\alpha_2+\alpha_3+\alpha_4 \equiv 1 \;(\mathrm{mod.}\,p_1)\}} [\alpha_1]\,[\alpha_2]\,[\alpha_3]\,[\alpha_4]$ there is one term for which all the elements are equal to one another, since the congruence $4\alpha_1 \equiv 1 \;(\mathrm{mod.}\,p_1)$ has exactly one solution; the value of this term is $[\alpha_1]^4 = 1$. All the other terms come in pairs, since of any four terms such as
\begin{gather*}
[\alpha_1]\,[\alpha_2]\,[\alpha_3]\,[\alpha_4], \\
[\alpha_2]\,[\alpha_3]\,[\alpha_4]\,[\alpha_1], \\
[\alpha_3]\,[\alpha_4]\,[\alpha_1]\,[\alpha_2], \\
[\alpha_4]\,[\alpha_1]\,[\alpha_2]\,[\alpha_3],
\end{gather*}
for which not all the elements are equal to one another, either all four are distinct or at most they can coincide in pairs. So the sum $\psi(4, 1)$ can be put in the form $2\boldsymbol{V}+1$, where $\boldsymbol{V}$ is a complex integer containing $\frac{1}{2}(\boldsymbol{Z}(4, 1)-1) = (p-1)(p-2)+\frac{1}{2}((p-2)^3-1)$ complex units. Consequently, since every complex unit is $\equiv 1$ $(\mathrm{mod.}\,1+i)$, we have $\boldsymbol{V} \equiv (p-1)\Sic{120}(p-2)+\frac{1}{2}((p-2)^3-1) \;(\mathrm{mod.}\,1+i)$, and so $\psi(4, 1) \equiv 2(p-1)(p-2)+(p-2)^3 \;(\mathrm{mod.}\,2+2i) \equiv (p-2)^3 \equiv (-1)^3 \equiv -1 \;(\mathrm{mod.}\,2+2i)$.

One point calls for particular attention, as it will have an important application in a moment. For an odd prime $q$ different from $p$, the complex number $\psi(q, 1)$ cannot be divisible by $q$: when divided by $q$, $\psi(q, 1)$ leaves the remainder $[q]^{3q}$, which is a complex unit and so cannot be divisible by $q$. Nor, in the case $q \equiv 1 \;(\mathrm{mod.}\,4)$, can $\psi(q, 1)$ be divisible by either of the two complex prime factors of $q$, since otherwise the complex unit $[q]^{3q}$ would also be divisible by the same complex prime, which is impossible. In the same way, neither $\psi(2, 1)$ nor $\psi(4, 1)$ can be divisible by $1+i$. It follows further that the norm of $\psi(q, 1)$ is never divisible by $q$, and that the norms of $\psi(2, 1)$ and $\psi(4, 1)$ are not divisible by 2.

\par\Needspace{5\baselineskip}%
\Pg{28:232}%
\Keep\Sec{§~4.}{§ 4}

\emph{Lemma}. ``If $\alpha$ represents the general term of a complete system of residues modulo $p_1$, and $m$, $n$ are two positive integers $> 0$ and $< p - 1$, then
\[ \EISsum \alpha^m (1-\alpha)^n \equiv 0 \quad \mathrm{or} \quad \equiv -(-1)^{p-1-m} n_{p-1-m} \;(\mathrm{mod.}\,p_1) \]
according as $m + n < p - 1$ or $m + n \geqq p - 1$. For the moment the symbol $n_\tau$ denotes the binomial coefficient $\frac{n(n-1)\EISdots{4}(n-\tau+1)}{1\pdot 2\EISdots{4}\tau}$.''

\emph{Proof}. Let $\boldsymbol{T}$ be the value of the sum whose residue modulo $p_1$ we are to find. Given the nature of the question, it is obviously quite immaterial which system of residues we let $\alpha$ run through, and we can leave out the term divisible by $p_1$ just as well as keep it. So we may choose a primitive root $\gamma$ modulo $p_1$ and give the summation letter $\alpha$ the values
\[ 1,\ \gamma,\ \gamma^2,\ \gamma^3,\ \EISdots{4}\ \gamma^{p-2}, \]
which gives
\[ \boldsymbol{T} \equiv \EISsum_{\sigma=0}^{\sigma=p-2} \gamma^{\sigma m}(1-\gamma^\sigma)^n \;(\mathrm{mod.}\,p_1). \]
Expanding the power $(1-\gamma^\sigma)^n$ by the binomial theorem yields
\[ (1-\gamma^\sigma)^n = \EISsum_{\tau=0}^{\tau=n} n_\tau (-1)^\tau \gamma^{\sigma\tau}, \]
so
\[ \boldsymbol{T} \equiv \EISsum_{\sigma=0}^{\sigma=p-2} \EISsum_{\tau=0}^{\tau=n} n_\tau (-1)^\tau \gamma^{\sigma(m+\tau)} \;(\mathrm{mod.}\,p_1). \]
But
\[ \EISsum_{\sigma=0}^{\sigma=p-2} \gamma^{\sigma(m+\tau)} = \frac{1-\gamma^{(p-1)(m+\tau)}}{1-\gamma^{m+\tau}} \equiv 0 \;(\mathrm{mod.}\,p_1) \]
if $m + \tau$ is \emph{not} divisible by $p - 1$, whereas
\[ \EISsum_{\varrho=0}^{\varrho=p-2} \gamma^{\varrho(m+\tau)}\Sic{121} \equiv 1+1+\EISdots{4}+1 \equiv p-1 \equiv -1 \;(\mathrm{mod.}\,p_1) \]
if $m + \tau$ is divisible by $p - 1$.

The greatest value $m + \tau$ can take is $m + n$. So if $m + n$ is less than $p - 1$, there is not a single value of $m + \tau$ divisible by $p - 1$. Then $\boldsymbol{T}$ is congruent to a sum of $n + 1$ zeros, and is therefore itself $\equiv 0 \;(\mathrm{mod.}\,p_1)$. If, on the other hand, $m + n \geqq p - 1$, there is one value of $m + \tau$ divisible by $p - 1$, namely when $m + \tau = p - 1$, and so for $\tau = p - 1 - m$, and we get
\[ \boldsymbol{T} \equiv -n_{p-1-m}(-1)^{p-1-m} \;(\mathrm{mod.}\,p_1);\quad \text{which was to be proved.} \]

\par\Needspace{5\baselineskip}%
\Pg{28:233}%
\Keep\Sec{§~5. Determination of $\boldsymbol{P}$ and $\boldsymbol{Q}$.}{§ 5. Determination of P and Q.}

The values of the sums $\psi(\mu, 1)$ were expressed above in terms of the two sums $\boldsymbol{P}$ and $\boldsymbol{Q}$. We now go on to find the values of these last two sums completely. Since
\[ [\alpha] \equiv \alpha^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p_1), \qquad [1-\alpha] \equiv (1-\alpha)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p_1), \]
we have
\begin{align*}
\boldsymbol{P} &= \EISsum[\alpha][1-\alpha] \equiv \EISsum\alpha^{\frac{1}{4}(p-1)}(1-\alpha)^{\frac{1}{4}(p-1)} \;(\mathrm{mod.}\,p_1), \\
\boldsymbol{Q} &= \EISsum[\alpha][1-\alpha]^2 \equiv \EISsum\alpha^{\frac{1}{4}(p-1)}(1-\alpha)^{\frac{1}{2}(p-1)} \;(\mathrm{mod.}\,p_1).
\end{align*}
Now $\frac{1}{4}(p-1)+\frac{1}{4}(p-1)=\frac{1}{2}(p-1)<p-1$ and $\frac{1}{4}(p-1)+\frac{1}{2}(p-1) =\frac{3}{4}(p-1)$ is also $<p-1$, so by the lemma just proved both sums to which $\boldsymbol{P}$ and $\boldsymbol{Q}$ are congruent are divisible by $p_1$. Consequently $\boldsymbol{P}$ and $\boldsymbol{Q}$ are also divisible by $p_1$, and we have
\[ \boldsymbol{P} \equiv 0 \;(\mathrm{mod.}\,p_1), \qquad \boldsymbol{Q} \equiv 0 \;(\mathrm{mod.}\,p_1). \]
This is the first step in finding $\boldsymbol{P}$ and $\boldsymbol{Q}$.

Let us now try to find the norms of $\boldsymbol{P}$ and $\boldsymbol{Q}$. Neither norm can be divisible by any prime other than $p$. For if, for example, one or both of the two norms were divisible by the odd prime $q>1$ different from $p$, then $\boldsymbol{N}(\psi(q, 1))$, which by §~2 contains both factors $\boldsymbol{N}(\boldsymbol{P})$ and $\boldsymbol{N}(\boldsymbol{Q})$, would also have to be divisible by $q$, which is impossible (end of §~3). And if $\boldsymbol{N}(\boldsymbol{P})$ or $\boldsymbol{N}(\boldsymbol{Q})$ were divisible by 2, then $\boldsymbol{N}(\psi(4, 1))=\boldsymbol{N}(\boldsymbol{P})\boldsymbol{N}(\boldsymbol{Q})$ would also be divisible by 2, which is likewise impossible (§~3).

On the other hand, $\boldsymbol{P}$ and $\boldsymbol{Q}$ are divisible by $p_1$, so their norms are divisible by $p$. Thus $\boldsymbol{N}(\boldsymbol{P})$ and $\boldsymbol{N}(\boldsymbol{Q})$ can only be powers of $p$, with exponents $\geqq 1$. But $\boldsymbol{P}$ and $\boldsymbol{Q}$ each consist of $p-2$ complex units, and since the norm of every complex unit $=1$, we have $\boldsymbol{N}(\boldsymbol{P})\leqq(p-2)^2$; $\boldsymbol{N}(\boldsymbol{Q})\leqq(p-2)^2$.\footnote{If $u$ and $u'$ are any two complex numbers, then, as is known from elementary algebra, $\sqrt{(\boldsymbol{N}(u+u'))}\leqq\sqrt{(\boldsymbol{N}(u))}+\sqrt{(\boldsymbol{N}(u'))}$. Consequently, in general, $\sqrt{(\boldsymbol{N}(u+u'+u''+\EISdots{4}))} \leqq \sqrt{(\boldsymbol{N}(u))}+\sqrt{(\boldsymbol{N}(u'))}+\sqrt{(\boldsymbol{N}(u''))}+\EISdots{4}$, from which the assertion in the text follows.} So the exponent of $p$\Sic{122} we have just been discussing cannot exceed one, and hence $\boldsymbol{N}(\boldsymbol{P})=p$, $\boldsymbol{N}(\boldsymbol{Q})=p$.

Since the arguments we have just made are somewhat unusual, it will be good to go over them briefly. First we showed that $\boldsymbol{P}$ and $\boldsymbol{Q}$ are divisible by $p_1$. We did this by finding sums \Pg{28:234} congruent to them modulo $p_1$ but themselves divisible by $p_1$. So the norms of $\boldsymbol{P}$ and $\boldsymbol{Q}$ are divisible by $p$. But they cannot be divisible by any other prime, because otherwise other sums containing these as factors would be divisible by that same prime, and we already know the contrary (§~3). The only possibility left for our norms, then, is a power of $p$. And it cannot be higher than the first power, because we can give a bound that $\boldsymbol{N}(\boldsymbol{P})$ and $\boldsymbol{N}(\boldsymbol{Q})$ cannot exceed, and that bound is still below $p^2$.

Now since $\boldsymbol{P}$ and $\boldsymbol{Q}$ are divisible by $p_1$, with norms $=p$, both $\boldsymbol{P}$ and $\boldsymbol{Q}$ must be either $=p_1$ or at least associated with $p_1$. There will be no further doubt on this point once we can find the residues of $\boldsymbol{P}$ and $\boldsymbol{Q}$ modulo $2+2i$. By §~3 we have $\psi(2,1) = \boldsymbol{P} \equiv -[-1]\;(\mathrm{mod.}\,2+2i)$, $\psi(4,1) = -[-1]\boldsymbol{P}\boldsymbol{Q} \equiv -1\;(\mathrm{mod.}\,2+2i)$, so by substitution we also have $\boldsymbol{Q} \equiv -1\;(\mathrm{mod.}\,2+2i)$, and thus
\[ \boldsymbol{P} \equiv -[-1], \qquad \boldsymbol{Q} \equiv -1\;(\mathrm{mod.}\,2+2i). \]
Since nothing has been specified up to now about choosing $p_1$ from among the associated numbers, let us agree to take $p_1$ primary, that is, $\equiv 1\;(\mathrm{mod.}\,2+2i)$. On this assumption we find
\[ \boldsymbol{P} = -[-1]\,p_1 \quad \mathrm{and} \quad \boldsymbol{Q} = -p_1, \]
so the values of $\boldsymbol{P}$ and $\boldsymbol{Q}$ are now completely determined.

Finally, substituting the values just found for $\boldsymbol{P}$ and $\boldsymbol{Q}$ into the formulas of §~2, we get, since $[-1]^n \boldsymbol{P}^n \boldsymbol{Q}^n = p_1^{2n}$,
\begin{align*}
\psi(4n+1,1) &= +p^n p_1^{2n}, \\
\psi(4n+2,1) &= -[-1]\,p^n p_1^{2n+1}, \\
\psi(4n+3,1) &= +[-1]\,p^n p_1^{2n+2}, \\
\psi(4n+4,1) &= -p^n p_1^{2n+2}
\end{align*}
and these formulas require that $p_1$ be taken primary, that is, $\equiv 1\;(\mathrm{mod.}\,2+2i)$.

\emph{Corollary}. Since $\EISsum[\alpha][1-\alpha] = -[-1]\,p_1 = -(-1)^{\frac{1}{4}(p-1)}p_1$, we also have $\EISsum[\alpha]^3[1-\alpha]^3 = -(-1)^{\frac{1}{4}(p-1)}p_2$. But $\EISsum[\alpha]^3[1-\alpha]^3 \equiv \EISsum\alpha^{\frac{3}{4}(p-1)}(1-\alpha)^{\frac{3}{4}(p-1)}\;(\mathrm{mod.}\,p_1)$; and if in this last sum we put, for brevity, $\frac{1}{4}(p-1) = r$, then in the notation of §~4 we have $m = 3r$, $n = 3r$, so $m+n = 6r > p-1$ and $p-1-m = r$. By the lemma (§~4) we therefore have:
\begin{gather*}
-(-1)^{\frac{1}{4}(p-1)}p_2 \equiv -\frac{3r\pdot(3r-1)\pdot(3r-2)\EISdots{4}(2r+1)}{1\pdot 2\pdot 3\EISdots{4}r}(-1)^r, \quad \mathrm{hence} \\
p_2 \equiv \frac{3r\pdot(3r-1)\pdot(3r-2)\EISdots{4}(2r+1)}{1\pdot 2\pdot 3\EISdots{4}r}\;(\mathrm{mod.}\,p_1).
\end{gather*}
\Pg{28:235} Further, we found $\EISsum[\alpha]\,[1 - \alpha]^2 = -p_1$, so we also have $\EISsum[\alpha]^3\,[1 - \alpha]^2 = -p_2 \equiv \EISsum\alpha^{\frac{3}{4}(p-1)}(1 - \alpha)^{\frac{1}{2}(p-1)}\;(\mathrm{mod.}\,p_1)$. Here $m = 3r$, $n = 2r$, $m + n = 5r > p - 1$, and $p - 1 - m = r$, so by §~4 we have
\[ p_2 \equiv (-1)^{\frac{1}{4}(p-1)}\,\frac{2r\pdot 2r - 1\pdot 2r - 2\EISdots{4}r + 1}{1\pdot 2\pdot 3\EISdots{4}r}\;(\mathrm{mod.}\,p_1). \]
Incidentally, the one result follows directly from the other.

\Sec{§~6. The fundamental theorem in its simplest form.}{§ 6. The fundamental theorem in its simplest form.}

We now know, for every real odd prime $q$ different from $p$, the values of the sums $\psi(q, 1)$ and also their residues modulo $q$. Combining these two results gives the following.

\emph{A.} If $q$ is a prime $4n + 3$, then by (§~5) we have $\psi(q, 1) = [-1]\,p^{\frac{1}{4}(q-3)}\,p_1^{\frac{1}{2}(q+1)}$, and by (§~3) $\psi(q, 1) \equiv [q; p_1]\;(\mathrm{mod.}\,q)$, since $3q \equiv 1\;(\mathrm{mod.}\,4)$. So we get
\[ [-1]\,p^{\frac{1}{4}(q-3)}\,p_1^{\frac{1}{2}(q+1)} \equiv [q; p_1]\;(\mathrm{mod.}\,q). \tag*{1.} \]

\emph{B.} If, secondly, $q$ is of the form $4n + 1$, then by (§~5) $\psi(q, 1) = p^{\frac{1}{4}(q-1)}\,p_1^{\frac{1}{2}(q-1)}$, and by (§~3) $\psi(q, 1) \equiv [q; p_1]^3\;(\mathrm{mod.}\,q)$, since now $3q \equiv 3\;(\mathrm{mod.}\,4)$. So we have
\[ p^{\frac{1}{4}(q-1)}\,p_1^{\frac{1}{2}(q-1)} \equiv [q; p_1]^3\;(\mathrm{mod.}\,q) \tag*{2.} \]
and in both formulas (1.) and (2.) we can write down the quotient of the division by $q$ in general, by (§~3). An example of a division that can be carried out in general like this, without needing to know the numerical values of the dividend and divisor, seems rather remarkable, and confirms the correctness of the result in the strongest possible way.

\emph{C.} If, again, $q = 4n + 3$, we raise both sides of (1.) to the power $\frac{1}{2}(q - 1)$ and bear in mind that $\frac{1}{2}(q - 1)$ is odd, so that $[-1]^{\frac{1}{2}(q-1)} = [-1]$. This gives
\[ [-1]\,p^{\frac{1}{4}(q-3)\cdot\frac{1}{2}(q-1)}\,p_1^{\frac{1}{4}(q^2-1)} \equiv [q; p_1]^{\frac{1}{2}(q-1)}\;(\mathrm{mod.}\,q). \tag*{3.} \]
Now, using the Legendre symbol familiar from the theory of quadratic residues, we have
\[ p^{\frac{1}{2}(q-1)} \equiv \EISleg{p}{q}\;(\mathrm{mod.}\,q). \]
Since $p \equiv 1\;(\mathrm{mod.}\,4)$, we have $\EISleg{p}{q} = \EISleg{q}{p}$ (fundamental theorem on quadratic residues); further, $\EISleg{q}{p} \equiv q^{\frac{1}{2}(p-1)}\;(\mathrm{mod.}\,p)$, and so also $\EISleg{q}{p} \equiv q^{\frac{2}{4}(p-1)}\;(\mathrm{mod.}\,p_1)$, \Pg{28:236} consequently $\EISleg{q}{p} = [q^2; p_1] = [q; p_1]^2$, hence $\EISleg{p}{q} = [q; p_1]^2$ and
\[ p^{\frac{1}{4}(q-3)\cdot\frac{1}{2}(q-1)} \equiv [q; p_1\Sic{123}]^{\frac{1}{2}(q-3)} \;(\mathrm{mod.}\,q). \]
Substituting this value into congruence (3.) and canceling the common factor $[q; p_1\Sic{124}]^{\frac{1}{2}(q-3)}$ from both sides gives\NoteText{This formula (4.) can be derived still more simply from (1.). Equation (1.) can be given the form $p_1^{\frac{1}{4}(3q-1)} p_2^{\frac{1}{4}(q-3)} \equiv [-q; p_1]$ (mod. $q$). If we now consider that $p_2 \equiv p_1^q$ (mod. $q$), we obtain equation (4.) immediately from this by substituting $p_1^q$ for $p_2$.}
\begin{gather*}
[-1]\, p_1^{\frac{1}{4}(q^2-1)} \equiv [q; p_1\Sic{125}] \;(\mathrm{mod.}\,q), \quad \mathrm{or} \\
p_1^{\frac{1}{4}(q^2-1)} \equiv [-q; p_1] \;(\mathrm{mod.}\,\pm q).\NoteMark \tag*{4.}
\end{gather*}
Now $q^2$ is the norm of the real prime $-q$, which is also a complex prime, and we denote the complex unit to which $p_1^{\frac{1}{4}(q^2-1)}$ is congruent (mod. $-q$) by $[p_1; -q]$. Thus from (4.) we have the remarkable reciprocity formula
\[ [p_1; -q] = [-q; p_1]. \tag*{5.} \]
\emph{``If $p_1$ is a primary two-term prime with norm $p$, and $-q$ is a primary one-term prime, that is, a real prime which apart from its sign has the form $4n+3$, then the residue of the power $p_1^{\frac{1}{4}(q^2-1)}$ modulo $-q$ is the same as the residue of the power $(-q)^{\frac{1}{4}(p-1)}$ modulo $p_1$.''}

\emph{D.} If again, as in (\emph{B.}), $q$ has the form $4n+1$ and $q_1$ and $q_2$ are the two primary prime factors of $q$, then congruence (2.) gives
\[ (p p_1^2)^{\frac{1}{4}(q-1)} \equiv [q; p_1]^3 \;(\mathrm{mod.}\,q_1) \]
and hence, since $q$ is the norm of $q_1\Sic{127}$,
\[ [p p_1^2; q_1] = [q; p_1]^3, \quad \mathrm{or} \quad [p_1^3 p_2; q_1] = [q; p_1\Sic{128}]^3. \]
Raising both sides to the third power gives
\[ [p_1 p_2^3; q_1] = [q; p_1]. \tag*{6.} \]
But by a remark in §~1, since $p_1$ and $p_2$, and $q_1$ and $q_2$, are \emph{conjugate}, we have
\[ [p_2^3; q_1] = [p_2; q_1]^3 = [p_1; q_2] \]
and hence by (6.)
\begin{gather*}
[p_1; q_1][p_1; q_2] = [q; p_1], \quad \mathrm{or} \\
[p_1; q] = [q; p_1]. \tag*{7.}
\end{gather*}
This result is exactly analogous to the one we found earlier in (5.) for a real prime $4n+3$. So take any real prime different from $p$ that is \Pg{28:237} primary, and call it $l$. Whether it is positive and of the form $4n+1$, or negative and apart from its sign of the form $4n+3$, we always have
\[ [p_1; l] = [l; p_1]. \tag*{8.} \]

\par\Needspace{10\baselineskip}%
\Sec{§~7.}{§ 7}

\Keep\Sec{The fundamental theorem when one number is \emph{real}.}{The fundamental theorem when one number is real.}

We go on to generalize and supplement the results found in the preceding section. Every primary real number $\boldsymbol{L}$, that is, every real number $\boldsymbol{L}$ that, with its sign, is $\equiv 1\;(\mathrm{mod.}\,4)$, can be factored into real primes $l_1$, $l_2$, $l_3$, $l_4$, \EISdots{4}, some positive and $\equiv 1\;(\mathrm{mod.}\,4)$, others negative and, apart from their sign, $\equiv 3\;(\mathrm{mod.}\,4)$, and then we have
\[ [p_1; \boldsymbol{L}] = \EISprod[p_1; l], \qquad [\boldsymbol{L}; p_1] = \EISprod[l; p_1], \]
where the products run over the various $l$. But by the preceding section, for each of the $l$ just defined, all of which we assume different from $p$, we have $[p_1; l] = [l; p_1]$, hence also $\EISprod[p_1; l] = \EISprod[l; p_1]$, that is,
\[ [p_1; \boldsymbol{L}] = [\boldsymbol{L}; p_1]. \]
The equation $[t; \boldsymbol{L}] = [\boldsymbol{L}; t]$ therefore holds when $t$ is a primary two-term complex prime and $\boldsymbol{L}$ is any primary \emph{real} number not divisible by $t$. But it holds also when $t$ is a primary one-term prime, that is, a real prime $4n+3$ taken with the negative sign. In fact, in this second case we already have by (§~1) $[t; \boldsymbol{L}] = 1$, $[\boldsymbol{L}; t] = 1$, so certainly $[t; \boldsymbol{L}] = [\boldsymbol{L}; t]$.

Any primary complex number $\boldsymbol{T}$ can be put in the form $t_1 t_2 t_3 t_4 \EISdots{4}$\Sic{129}, where $t_1$ etc. are primary complex primes, some two-term and some one-term. We may therefore write
\[ [\boldsymbol{T}; \boldsymbol{L}] = \EISprod[t; \boldsymbol{L}] \quad \mathrm{and} \quad [\boldsymbol{L}; \boldsymbol{T}] = \EISprod[\boldsymbol{L}; t], \]
and since, by what we have just proved, $[t; \boldsymbol{L}] = [\boldsymbol{L}; t]$, it follows that
\[ [\boldsymbol{T}; \boldsymbol{L}] = [\boldsymbol{L}; \boldsymbol{T}], \]
provided $\boldsymbol{T}$ and $\boldsymbol{L}$ have no common factor.

\emph{``Thus if $\boldsymbol{T}$ is any primary complex number, and $\boldsymbol{L}$ any primary \textit{real} number relatively prime to it, we always have $[\boldsymbol{T}; \boldsymbol{L}] = [\boldsymbol{L}; \boldsymbol{T}]$.''}

\leavevmode \Pg{28:238} It is hardly necessary to point out that this equation still holds when $\boldsymbol{T}$ and $\boldsymbol{L}$ have a common factor; for in that case $[\boldsymbol{T}; \boldsymbol{L}] = 0$ and $[\boldsymbol{L}; \boldsymbol{T}] = 0$.

\par\Needspace{10\baselineskip}%
\Sec{§~8.}{§ 8}

\Keep\Sec{The most general fundamental theorem.}{The most general fundamental theorem.}

It remains to compare two two-term numbers. Let $\boldsymbol{A} + \boldsymbol{B}i$ and $\boldsymbol{C} + \boldsymbol{D}i$ be any two primary complex numbers (not excluding the case $\boldsymbol{B} = 0$ or $\boldsymbol{D} = 0$) with no common divisor. Let $m$ be the greatest primary common divisor of $\boldsymbol{A}$ and $\boldsymbol{B}$, and $n$ the greatest primary common divisor of $\boldsymbol{C}$ and $\boldsymbol{D}$, so that we can write
\[ \boldsymbol{A} + \boldsymbol{B}i = m(a + bi), \qquad \boldsymbol{C} + \boldsymbol{D}i = n(c + di), \]
where $a$ is relatively prime to $b$ and $c$ to $d$, while $m \equiv 1$, $n \equiv 1 \;(\mathrm{mod.}\,4)$, $a + bi \equiv 1$, $c + di \equiv 1 \;(\mathrm{mod.}\,2 + 2i)$. To begin with we have
\begin{gather*}
[\boldsymbol{A} + \boldsymbol{B}i; \boldsymbol{C} + \boldsymbol{D}i] = [m; n][m; c + di][a + bi; n][a + bi; c + di], \\
[\boldsymbol{C} + \boldsymbol{D}i; \boldsymbol{A} + \boldsymbol{B}i] = [n; m][n; a + bi][c + di; m][c + di; a + bi].
\end{gather*}
Now, since by what we have already proved $[m; n] = [n; m]$, $[m; c + di] = [c + di; m]$ and $[a + bi; n] = [n; a + bi]$, everything comes down to comparing $[a + bi; c + di]$ with $[c + di; a + bi]$. The identity
\[ \tag*{1.} c(a + bi) = ac + bd + bi(c + di) \]
will lead us to this comparison. From it we have $c(a + bi) \equiv ac + bd \;(\mathrm{mod.}\,c + di)$, and since $c$ has no common divisor with $d$, hence none with $c + di$, and $a + bi$ has none with $c + di$, it follows further that
\[ \tag*{2.} [c; c + di][a + bi; c + di] = [ac + bd; c + di]. \]
In exactly the same way we have
\[ [a; a + bi][c + di; a + bi] = [ac + bd; a + bi], \]
and hence, by (§~1),
\[ \tag*{3.} [a; a - bi][c + di; a + bi]^3 = [ac + bd; a - bi]. \]
Multiplying equations (2.) and (3.) together by the familiar formulas gives
\begin{gather*}
\tag*{4.} [c; c + di][a; a - bi][a + bi; c + di][c + di; a + bi]^3 \\
= [ac + bd; ac + bd + (ad - bc)i].
\end{gather*}

To put the symbols that occur here in a form suited to our present purpose and to the theorems already proved, let the \Pg{28:239} letters $\delta$, $\varepsilon$, $\zeta$ all stand for $\pm 1$, chosen so that
\[ a \equiv \delta \;(\mathrm{mod.}\,4), \quad c \equiv \varepsilon \;(\mathrm{mod.}\,4), \quad ac + bd \equiv \zeta \;(\mathrm{mod.}\,4). \]
Then, since $\delta a$, $\varepsilon c$, $\zeta(ac + bd)$ are primary and real, we have
\[ [\delta a; a - bi] = [a - bi; a] = [-bi; a] = [i; a], \]
because $a - bi \equiv -bi \;(\mathrm{mod.}\,a)$ and $-b$ is real. Likewise,
\begin{gather*}
[\varepsilon c; c + di] = [c + di; c] = [di; c] = [i; c], \\
[\zeta(ac + bd); ac + bd + i(ad - bc)] = [ac + bd + i(ad - bc); ac + bd] \\
= [i(ad - bc); ac + bd] = [i; ac + bd].
\end{gather*}
With these values, we can derive the following equation from (4.):
\begin{gather*}
[i; ac][\zeta; ac + bd + i(ad - bc)][a + bi; c + di][c + di; a + bi]^3 \tag*{5.} \\
= [\delta; a - bi][\varepsilon; c + di][i; ac + bd].
\end{gather*}
But $b$ and $d$ are both even, so $ac + bd \equiv ac \;(\mathrm{mod.}\,4)$ and $\zeta = \delta\varepsilon$. This gives
\[ [\zeta; ac + bd + i(ad - bc)] = [\delta; a - bi][\delta; c + di][\varepsilon; a - bi][\varepsilon; c + di], \]
and if we also note that, by (§~1),
\begin{gather*}
[\delta; c + di] = \delta^{\frac{1}{2}(c-1)} = (-1)^{\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)}, \quad [\varepsilon; a - bi] = \varepsilon^{\frac{1}{2}(a-1)} = (-1)^{\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)}, \\
[i; ac] = \frac{1}{[i; ac]}, \quad [c + di; a + bi]^3 = \frac{1}{[c + di; a + bi]},
\end{gather*}
we can put equation (5.) in the simpler form
\[ [a + bi; c + di] = [c + di; a + bi][i; ac(ac + bd)]. \tag*{6.} \]
Now the number $ac(ac + bd) = a^2c^2 + abcd$, which for a moment we will call $e$, is $\equiv 1 \;(\mathrm{mod.}\,4)$ and therefore primary. So we have $[i; e] = i^{\frac{3}{2}(e-1)} = (-1)^{\frac{1}{4}(e-1)}$, that is, $= +1$ or $= -1$ according as $e \equiv 1$, or $\equiv 5 \;(\mathrm{mod.}\,8)$. The first case occurs when the even numbers $b$ and $d$ are both divisible by 4, or at least one of them is; in this case we have $[a + bi; c + di] = [c + di; a + bi]$. But if $b$ and $d$ are both $\equiv 2 \;(\mathrm{mod.}\,4)$, then $e \equiv 5 \;(\mathrm{mod.}\,8)$, so $[i; e] = -1$, and (6.) gives in this case
\[ [a + bi; c + di] = -[c + di; a + bi]. \]

The two cases we have just considered can be combined in the following formula:
\[ [a + bi; c + di] = (-1)^{\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)}[c + di; a + bi]. \tag*{7.} \]
For the two cases can also be distinguished in this way: in the one, the odd numbers $a$ and $c$ are both $\equiv 1 \;(\mathrm{mod.}\,4)$, or at least one of them is; in the other, $a$ and $c$ are both $\equiv 3 \;(\mathrm{mod.}\,4)$.

\leavevmode \Pg{28:240} To return to the complex numbers $\boldsymbol{A}+\boldsymbol{B}i$ and $\boldsymbol{C}+\boldsymbol{D}\Sic{130}i$, we combine equations (7.) with the equations set down at the beginning of this section, which gives
\[ [\boldsymbol{A}+\boldsymbol{B}i; \boldsymbol{C}+\boldsymbol{D}i] = (-1)^{\frac{1}{2}(a-1)\cdot\frac{1}{2}(c-1)}[\boldsymbol{C}+\boldsymbol{D}i; \boldsymbol{A}+\boldsymbol{B}i]; \]
or, since $m$ and $n\equiv 1\;(\mathrm{mod.}\,4)$ and hence $\boldsymbol{A}\equiv a$ and $\boldsymbol{C}\equiv c\;(\mathrm{mod.}\,4)$, we can also write
\[ [\boldsymbol{A}+\boldsymbol{B}i; \boldsymbol{C}+\boldsymbol{D}i] = (-1)^{\frac{1}{2}(\boldsymbol{A}-1)\cdot\frac{1}{2}(\boldsymbol{C}-1)}[\boldsymbol{C}+\boldsymbol{D}i; \boldsymbol{A}+\boldsymbol{B}i]. \tag*{8.} \]
This formula covers all cases and contains the most general reciprocity law that can be stated in the theory of biquadratic residues.

``\emph{If $\boldsymbol{A}+\boldsymbol{B}i$ and $\boldsymbol{C}+\boldsymbol{D}i$ denote any two complex integers} $\equiv 1\;(\mathrm{mod.}\,2+2i)$, \emph{then}
\[ [\boldsymbol{A}+\boldsymbol{B}i; \boldsymbol{C}+\boldsymbol{D}i] = [\boldsymbol{C}+\boldsymbol{D}i; \boldsymbol{A}+\boldsymbol{B}i](-1)^{\frac{1}{2}(\boldsymbol{A}-1)\cdot\frac{1}{2}(\boldsymbol{C}-1)}, \]
\emph{or the biquadratic character of the first with respect to the second} \emph{is identical to the biquadratic character of the second with respect} \emph{to the first if both of them are, or at least one of them is,} $\equiv 1\;(\mathrm{mod.}\,4)$; \emph{but if both complex} \emph{numbers are} $\equiv 3+2i\;(\mathrm{mod.}\,4)$, \emph{the two biquadratic characters differ by two units.}''

By considerations much like those we have used here, we can also prove the reciprocity law for cubic residues.

\par\Needspace{10\baselineskip}%
\Sec{§~9.}{§ 9}

\Keep\Sec{Criteria for the complex number $1+i$.}{Criteria for the complex number 1+i.}

To leave nothing to be desired in the theory of biquadratic residues, we will use the same principles we have used so far in this paper to deal also with the criteria for the biquadratic character of the complex number $1+i$.

Let us first consider the case where the modulus is real. Let $a$ be a real prime $\equiv 1\;(\mathrm{mod.}\,4)$, and let us find the value of $[1+i; a]$. There are two cases to distinguish: either $a=p=p_1p_2$, where $p$ is a positive prime $4n+1$, or $a=-q$, where $q$ is a positive prime $4n+3$. In the first case we find
\begin{align*}
[1+i; p] &= [1+i; p_1][1+i; p_2] = [1+i; p_1][1-i; p_1]^3 \\
&= [-4; p_1][i; p_1] = [i; p_1],
\end{align*}
since $-4=(1+i)^4$ and is therefore a fourth power. But $[i; p_1]=i^{\frac{1}{4}(p-1)}$, so for $a=p$ we have
\[ [1+i; a] = i^{\frac{1}{4}(a-1)}. \]

\leavevmode \Pg{28:241} In the second case, that is, for $a = -q$, we have
\[ [1+i; -q] \equiv (1+i)^{\frac{1}{4}(q^2-1)} \;(\mathrm{mod.}\,q). \]
Now since $q \equiv 3 \;(\mathrm{mod.}\,4)$, we plainly have
\begin{align*}
(1+i)^{q} &\equiv 1-i \;(\mathrm{mod.}\,q), \quad \text{hence} \\
(1+i)^{q-1} &\equiv \frac{1-i}{1+i} \equiv -i \;(\mathrm{mod.}\,q),
\end{align*}
so that
\[ [1+i; -q] \equiv (1+i)^{(q-1)\pdot\frac{1}{4}(q+1)} \equiv (-i)^{\frac{1}{4}(q+1)} \;(\mathrm{mod.}\,q); \]
thus, just as in the first case, we get
\[ [1+i; a] = (-i)^{\frac{1}{4}(q+1)} = i^{\frac{1}{4}(a-1)}. \]

Now let $a, a', a'', \EISdots{4}$ be any number of real primary primes, equal or unequal, with real primes $4n+1$ taken with the positive sign and real primes $4n+3$ with the negative sign, and let $aa'a''\EISdots{4} = \boldsymbol{A}$. If we set
\[ \frac{1}{4}(a-1) = \mu, \quad \frac{1}{4}(a'-1) = \mu', \quad \frac{1}{4}(a''-1) = \mu'', \quad \mathrm{etc.}, \]
then
\[ a = 4\mu+1, \quad a' = 4\mu'+1, \quad a'' = 4\mu''+1, \quad \mathrm{etc.} \]
Multiplying all these equations together gives
\[ aa'a''\EISdots{4} = 1+4(\mu+\mu'+\mu''+\EISdots{4})+ \text{ a sum of terms,} \]
with all the terms in the sum divisible by 16. Hence
\begin{gather*}
\frac{1}{4}(aa'a''\EISdots{4}-1) \equiv \mu+\mu'+\mu''+\EISdots{4} \;(\mathrm{mod.}\,4), \quad \text{i.e.} \\
\frac{1}{4}(\boldsymbol{A}-1) \equiv \frac{1}{4}(a-1)+\frac{1}{4}(a'-1)+\frac{1}{4}(a''-1)+\EISdots{4} \;(\mathrm{mod.}\,4).
\end{gather*}

On the other hand, from what we proved above we have
\[ [1+i; a] = i^{\mu}, \quad [1+i; a'] = i^{\mu'}, \quad [1+i; a''] = i^{\mu''}, \quad \mathrm{etc.}; \]
so, multiplying and using the congruence we have just derived, we find
\[ [1+i; \boldsymbol{A}] = i^{\mu+\mu'+\mu''+\EISdots{4}} = i^{\frac{1}{4}(\boldsymbol{A}-1)}. \]
But $\boldsymbol{A}$ stands for any real primary number. We therefore have the following theorem on the biquadratic character of the number $1+i$ with respect to real numbers:

``\emph{If $\boldsymbol{A}$ is any real primary number, then the biquadratic character of} $1+i$ \emph{with respect to $\boldsymbol{A}$ is equal to} $\frac{1}{4}(\boldsymbol{A}-1)$.''

We now compare $1+i$ with a \emph{two-term} primary number $a+bi$, first assuming that $a$ and $b$ have no common divisor. Just as in the transition in §~8, with the help of the theorems already proved everything here follows from looking at an identity, namely the following:\NoteText{It should be noted that the four numbers $a$, $1+i$, $a+b$, $a+bi$, taken two at a time, have no nontrivial common divisor. This follows immediately from the fact that $a$ is odd and that $a$ is assumed to be relatively prime to $b$.} \Pg{28:242}
\[ a(1+i)-(a+b) = i(a+bi).\NoteMark \tag*{($\alpha$.)} \]

This equation gives the two congruences
\begin{gather*}
a(1+i) \equiv a+b \;(\mathrm{mod.}\,a+bi), \tag*{($\beta$.)} \\
a+bi \equiv -ai(1+i) \;(\mathrm{mod.}\,a+b). \tag*{($\gamma$.)}
\end{gather*}
From congruence ($\beta$.) we get $[a; a+bi][1+i; a+bi] = [a+b; a+bi]$. Since $a+bi$ is primary and hence $a+b \equiv 1 \;(\mathrm{mod.}\,4)$, the theorem in §~7 gives $[a+b; a+bi] = [a+bi; a+b]$, and congruence ($\gamma$.) in turn gives $[a+bi; a+b] = [-ai; a+b][1+i; a+b]$, which by the theorems in §~1 and the theorem just proved is $= i^{\frac{3}{2}(a+b-1)} \pdot i^{\frac{1}{4}(a+b-1)} = i^{\frac{3}{4}(a+b-1)}$; substituting this value, we have
\[ [a; a+bi][1+i; a+bi] = i^{\frac{3}{4}(a+b-1)}. \tag*{($\delta$.)} \]
Suppose first that $a+bi \equiv 1 \;(\mathrm{mod.}\,4)$, so that $a \equiv 1$, $b \equiv 0 \;(\mathrm{mod.}\,4)$. Then by the theorem in §~7 and the theorems in §~1 we have
\[ [a; a+bi] = [a+bi; a] = [bi; a] = [i; a]\Sic{131} = i^{\frac{3}{2}(a-1)}, \]
so ($\delta$.) becomes
\[ [1+i; a+bi] = i^{\frac{3}{4}(a+b-1)} \pdot i^{-\frac{2}{4}(a-1)}, \tag*{($\varepsilon$.)} \]
or, since $b$ is divisible by 4,
\[ [1+i; a+bi] = i^{\frac{1}{4}(a-b-1)}, \qquad (a+bi \equiv 1 \;(\mathrm{mod.}\,4)). \tag*{(I.)} \]
But if $a+bi \equiv 3+2i \;(\mathrm{mod.}\,4)$, so that $a \equiv 3$, $b \equiv 2 \;(\mathrm{mod.}\,4)$, then $-a \equiv 1 \;(\mathrm{mod.}\,4)$, and hence $[a; a+bi] = [-1; a+bi][-a; a+bi] = -[a+bi; -a] = -[bi; -a] = -[i; -a] = -i^{\frac{3}{2}(-a-1)}\Sic{132}$. Substituting this value in equation ($\delta$.), combining the exponents of $i$, and noting that $b-2$ is divisible by 4, we get
\[ [1+i; a+bi] = i^{\frac{1}{4}(a-b-5)}, \qquad (a+bi \equiv 3+2i \;(\mathrm{mod.}\,4)). \tag*{(II.)} \]
These two results (I.) and (II.), which are easily combined in the expression
\[ [1+i; a+bi] = i^{\frac{1}{4}(a-b-b^2-1)}, \tag*{(III.)} \]
are the same as those that \emph{Gauss} found by induction for primes in No.~63 of his investigations on biquadratic residues and proved in the last 9 sections of the same paper by a method entirely different from ours.

To pass to the most general case, let $\boldsymbol{A}+\boldsymbol{B}i = m(a+bi)$, with $m$ real and $\equiv 1 \;(\mathrm{mod.}\,4)$, and $a+bi$ of the same form as before, namely \Pg{28:243} primary and with $a$ and $b$ having no common divisor. Then we have
\[ [1+i;\, \boldsymbol{A}+\boldsymbol{B}i] = [1+i;\, m][1+i;\, a+bi]. \]
But from what we have already proved,
\[ [1+i;\, m] = i^{\frac{1}{4}(m-1)}, \quad [1+i;\, a+bi] = i^{\frac{1}{4}(a-b-b^2-1)}. \]
Now since clearly
\[ \tfrac{1}{4}(m-1)+\tfrac{1}{4}(a-b-b^2-1) \equiv \tfrac{1}{4}(am-bm-b^2m^2-1) \;(\mathrm{mod.}\,4), \]
we get, in analogy with formula (III.) and including it as a special case,
\[ [1+i;\, \boldsymbol{A}+\boldsymbol{B}i] = i^{\frac{1}{4}(\boldsymbol{A}-\boldsymbol{B}-\boldsymbol{B}^2-1)}, \tag*{(IV.)} \]
for every primary complex number $\boldsymbol{A}+\boldsymbol{B}i$.

\emph{``For every primary complex number $\boldsymbol{A}+\boldsymbol{B}i$, not excluding the case $\boldsymbol{B}=0$, the biquadratic character of $1+i$ with respect to $\boldsymbol{A}+\boldsymbol{B}i$ is therefore equal to $\frac{1}{4}(\boldsymbol{A}-\boldsymbol{B}-\boldsymbol{B}^2-1)$.''}

\Sec{§~10. Algorithm.}{§ 10. Algorithm.}

Since every complex integer $\boldsymbol{Q}$ can be put in the form
\[ i^{\alpha}\pdot(1+i)^{\beta}\pdot\boldsymbol{P}, \]
where $\boldsymbol{P}$ is primary, and in every symbol of the form $[\boldsymbol{Q};\, \boldsymbol{R}]$ we may assume without loss of generality that $\boldsymbol{R}$ is primary, the fundamental theorem and the theorems on the complex numbers $i$ and $1+i$ allow us to solve all questions about biquadratic characters.

With the four equations
\begin{align*}
[\boldsymbol{A}+\boldsymbol{B}i;\, \boldsymbol{C}+\boldsymbol{D}i] &= (-1)^{\frac{1}{2}(\boldsymbol{A}-1)\pdot\frac{1}{2}(\boldsymbol{C}-1)}[\boldsymbol{C}+\boldsymbol{D}i;\, \boldsymbol{A}+\boldsymbol{B}i], \tag*{(1.)}\\
[i;\, \boldsymbol{A}+\boldsymbol{B}i] &= i^{\frac{3}{2}(\boldsymbol{A}-1)}, \tag*{(2.)}\\
[1+i;\, \boldsymbol{A}+\boldsymbol{B}i] &= i^{\frac{1}{4}(\boldsymbol{A}-\boldsymbol{B}-\boldsymbol{B}^2-1)}, \tag*{(3.)}\\
[\boldsymbol{L};\, \boldsymbol{M}] &= [\boldsymbol{L}';\, \boldsymbol{M}], \tag*{(4.)}
\end{align*}
in which $\boldsymbol{A}+\boldsymbol{B}i$ and $\boldsymbol{C}+\boldsymbol{D}i$ are assumed primary and $\boldsymbol{L}\equiv\boldsymbol{L}'\;(\mathrm{mod.}\,\boldsymbol{M})$ is assumed, we can give a simple algorithm for determining the biquadratic character of any two given complex numbers with respect to one another. Let us call the numbers $\boldsymbol{Q}$ and $\boldsymbol{R}$ in the symbol $[\boldsymbol{Q};\, \boldsymbol{R}]$ its \emph{elements,} and the factor that must be taken out (for example, in (1.), $(-1)^{\frac{1}{2}(\boldsymbol{A}-1)\pdot\frac{1}{2}(\boldsymbol{C}-1)}$) so that we can interchange the elements, or \emph{reverse} the symbol, the \emph{modular factor}. Then the algorithm, to describe it in two words, consists in repeatedly reversing the symbol, taking out the modular factor, and finding the least \Pg{28:244} remainder of the first element when divided by the second, always applying equations (1.) through (4.) until we reach the smallest complex numbers.

Let $\boldsymbol{P}$ and $\boldsymbol{P}_1$ be two given \emph{primary} complex numbers, and suppose we are to find the value of $[\boldsymbol{P}; \boldsymbol{P}_1]$; for equations (2.) and (3.) at once reduce every other case to this one. Set up a division scheme of the form
\begin{align*}
\boldsymbol{P} &= k_1\boldsymbol{P}_1 + \varepsilon_1\boldsymbol{P}_2,\\
\boldsymbol{P}_1 &= k_2\boldsymbol{P}_2 + \varepsilon_2\boldsymbol{P}_3,\\
\boldsymbol{P}_2 &= k_3\boldsymbol{P}_3 + \varepsilon_3\boldsymbol{P}_4,\\
&\EISdotline\quad (\varphi.) \tag*{($\varphi$.)}\\
\boldsymbol{P}_{\mu-2} &= k_{\mu-1}\boldsymbol{P}_{\mu-1} + \varepsilon_{\mu-1}\boldsymbol{P}_{\mu},\\
\boldsymbol{P}_{\mu-1} &= k_{\mu}\boldsymbol{P}_{\mu},
\end{align*}
where $\boldsymbol{P}, \boldsymbol{P}_1, \boldsymbol{P}_2, \boldsymbol{P}_3$ etc. are all \emph{primary} complex numbers. The quantities $\varepsilon_1, \varepsilon_2, \varepsilon_3$ etc. are all of the form $i^{\alpha}(1+i)^{\beta}$, while $\varepsilon_1\boldsymbol{P}_2$, $\varepsilon_2\boldsymbol{P}_3$, $\varepsilon_3\boldsymbol{P}_4$, etc. are the remainders of least absolute value when $\boldsymbol{P}$ is divided by $\boldsymbol{P}_1$, when $\boldsymbol{P}_1$ is divided by $\boldsymbol{P}_2$, when $\boldsymbol{P}_2$ is divided by $\boldsymbol{P}_3$, and so on. To find the remainder of least absolute value, say of $\boldsymbol{P}$ with divisor $\boldsymbol{P}_1$, choose for the quotient $\frac{\boldsymbol{P}}{\boldsymbol{P}_1}$ the complex integer $k_1$ so that in the difference $\frac{\boldsymbol{P}}{\boldsymbol{P}_1} - k_1$ the real part and the coefficient of $i$ are both $\leqq\frac{1}{2}$, and then set $\varepsilon_1\boldsymbol{P}_2 = \boldsymbol{P} - k_1\boldsymbol{P}_1$. This operation in scheme $(\varphi.)$ must lead to a last equation $\boldsymbol{P}_{\mu-1} = k_{\mu}\boldsymbol{P}_{\mu}$ in which the remainder is $= 0$: the norm of each remainder is no more than half the norm of the preceding divisor, so the norms of the remainders form a rapidly decreasing sequence whose last term must be zero. Now either $\boldsymbol{P}_{\mu} = 1$, or it is not $= 1$. In the second case $\boldsymbol{P}$ and $\boldsymbol{P}_1$ have a common factor, and we get $[\boldsymbol{P}; \boldsymbol{P}_1] = 0$. In the first case, to find $[\boldsymbol{P}; \boldsymbol{P}_1]$, we have the following chain of equations:
\begin{align*}
[\boldsymbol{P}; \boldsymbol{P}_1] &= [\varepsilon_1\boldsymbol{P}_2; \boldsymbol{P}_1] = [\varepsilon_1; \boldsymbol{P}_1][\boldsymbol{P}_1; \boldsymbol{P}_2]\,\mathfrak{M}(\boldsymbol{P}_1, \boldsymbol{P}_2),\\
[\boldsymbol{P}_1; \boldsymbol{P}_2] &= [\varepsilon_2\boldsymbol{P}_3; \boldsymbol{P}_2] = [\varepsilon_2; \boldsymbol{P}_2][\boldsymbol{P}_2; \boldsymbol{P}_3]\,\mathfrak{M}(\boldsymbol{P}_2, \boldsymbol{P}_3),\\
[\boldsymbol{P}_2; \boldsymbol{P}_3] &= [\varepsilon_3\boldsymbol{P}_4; \boldsymbol{P}_3] = [\varepsilon_3; \boldsymbol{P}_3][\boldsymbol{P}_3; \boldsymbol{P}_4]\,\mathfrak{M}(\boldsymbol{P}_3, \boldsymbol{P}_4),\\
&\EISdotline\\
[\boldsymbol{P}_{\mu-2}; \boldsymbol{P}_{\mu-1}] &= [\varepsilon_{\mu-1}; \boldsymbol{P}_{\mu-1}],
\end{align*}
where in general $\mathfrak{M}(\boldsymbol{A}+\boldsymbol{B}i, \boldsymbol{C}+\boldsymbol{D}i)$ denotes the modular factor $(-1)^{\frac{1}{2}(\boldsymbol{A}-1)\pdot\frac{1}{2}(\boldsymbol{C}-1)}$ \Pg{28:245}; and from this we get
\begin{gather*}
[\boldsymbol{P}; \boldsymbol{P}_1] = [\varepsilon_1; \boldsymbol{P}_1][\varepsilon_2; \boldsymbol{P}_2][\varepsilon_3; \boldsymbol{P}_3] \EISdots{4} [\varepsilon_{\mu-1}; \boldsymbol{P}_{\mu-1}] \\
\times \mathfrak{M}(\boldsymbol{P}_1, \boldsymbol{P}_2)\mathfrak{M}(\boldsymbol{P}_2, \boldsymbol{P}_3)\mathfrak{M}(\boldsymbol{P}_3, \boldsymbol{P}_4) \EISdots{4} \mathfrak{M}(\boldsymbol{P}_{\mu-2}, \boldsymbol{P}_{\mu-1}).
\end{gather*}

The values of $[\varepsilon_1; \boldsymbol{P}_1]$, $[\varepsilon_2; \boldsymbol{P}_2]$ and so on follow directly from equations (2.) and (3.), while to find the product of the modular factors $\mathfrak{M}$ we need only count how many of them have two \emph{successive} $\boldsymbol{P}$'s both $\equiv 3 + 2i\;(\mathrm{mod.}\,4)$. So we can read off the value of $[\boldsymbol{P}; \boldsymbol{P}_1]$ just by looking at the complex numbers $\boldsymbol{P}$, $\boldsymbol{P}_1$, $\boldsymbol{P}_2$, $\boldsymbol{P}_3$, etc. A division scheme ($\varphi$.), then, which does such essential work elsewhere in number theory by converting an ordinary fraction to a continued fraction, giving the greatest common divisor of two numbers, and solving congruences of the first degree, also lets us determine the biquadratic character of any complex number in the simplest way. This simple algorithm, in a sense, puts the finishing touch on the theory of biquadratic residues.

It is almost superfluous to point out that the theory of biquadratic residues also fully settles the theory of quadratic residues for complex numbers.

\par\Needspace{18\baselineskip}%
\Paper{E25}{20}{Geometric proof of the fundamental theorem for quadratic residues}{By Mr.~Gotth. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~246--248 (\emph{Mathematische Werke}, no.~23)}{Crelle 28 (1844)}{Geometric proof of the fundamental theorem for quadratic residues}%
\leavevmode \Pg{28:246} Let $p$ be a positive odd prime, and let $a$ be the collection of all \emph{even} numbers $<p$ and $>0$, so that $a = 2, 4, 6, \EISdots{4}\Sic{133}\, p - 1$. Let $q$ be any integer not divisible by the modulus $p$. If $r$ denotes the general term of the residues of the multiples $qa$ modulo $p$, the numbers in the series with general term $(-1)^{r}\pdot r$ clearly agree with the numbers in the series $a$ up to multiples of $p$. We therefore have the two congruences
\[
q^{\frac{1}{2}(p-1)} \EISprod a \equiv \EISprod r \;(\mathrm{mod.}\,p), \qquad \mathrm{and} \qquad \EISprod a \equiv (-1)^{\EISsum r} \EISprod r \;(\mathrm{mod.}\,p),
\]
from which it follows that
\[
q^{\frac{1}{2}(p-1)} \equiv (-1)^{\EISsum r} \;(\mathrm{mod.}\,p), \qquad \mathrm{hence} \qquad \EISleg{q}{p} = (-1)^{\EISsum r}.
\]

If $\boldsymbol{E}\left(\frac{qa}{p}\right)$ denotes the greatest integer contained in the fraction $\frac{qa}{p}$, then clearly $\EISsum qa = p \EISsum \boldsymbol{E}\left(\frac{qa}{p}\right) + \EISsum r$; and since all the $a$'s are \emph{even}, and $p \equiv 1 \;(\mathrm{mod.}\,2)$, this gives $\EISsum r \equiv \EISsum \boldsymbol{E}\left(\frac{qa}{p}\right) \;(\mathrm{mod.}\,2)$. So we also have
\[
\EISleg{q}{p} = (-1)^{\EISsum \boldsymbol{E}\left(\frac{qa}{p}\right)}.
\]

If $q = 2$, this formula at once gives the value of $\EISleg{2}{p}$; but if $q$ is odd, so that $q - 1$ is even, a simple transformation gives
\begin{align*}
\EISsum \boldsymbol{E}\left(\frac{qa}{p}\right) &\equiv - \boldsymbol{E}\left(\frac{q}{p}\right) + \boldsymbol{E}\left(\frac{2q}{p}\right) - \boldsymbol{E}\left(\frac{3q}{p}\right) + \EISdots{4} \pm \boldsymbol{E}\left(\frac{\frac{1}{2}(p - 1)q}{p}\right) \\
&\equiv \quad \boldsymbol{E}\left(\frac{q}{p}\right) + \boldsymbol{E}\left(\frac{2q}{p}\right) + \boldsymbol{E}\left(\frac{3q}{p}\right) + \EISdots{4} + \boldsymbol{E}\left(\frac{\frac{1}{2}(p - 1)q\Sic{134}}{p}\right) \;(\mathrm{mod.}\,2).
\end{align*}
If we denote the latter sum by $\mu$, we also have $\EISleg{q}{p} = (-1)^{\mu}$.

Picture a rectangular coordinate system $(x, y)$ in the plane, with the whole plane divided into squares of side $= 1$ by lines parallel to the axes and at distances $= 1$ from one another. \Pg{28:247} By \emph{lattice points} we will mean all vertices of the squares that do not lie on either coordinate axis (Plate II, Figs. 1 and 2).

Take a point of ordinate $y$ on any vertical parallel. Then $\boldsymbol{E}(y)$ gives the number of lattice points between that point and the horizontal axis; and if we take a point of abscissa $x$ on any horizontal parallel, $\boldsymbol{E}(x)$ gives the number of lattice points between that point and the vertical axis. So if we draw any curve in the plane whose equation is $y = \varphi(x)$ (Fig. 1), the sum
\[ \boldsymbol{E}\varphi(1) + \boldsymbol{E}\varphi(2) + \boldsymbol{E}\varphi(3) + \boldsymbol{E}\varphi(4) + \mathrm{etc.} \]
gives the number of lattice points between this curve and the $x$-axis, including any lattice points that happen to lie on the curve itself.

Now, to return to our subject, let $\boldsymbol{AB}$ (Fig. 2) be the straight line whose equation is $y = \frac{q}{p}x$, where $p$ and $q$ are now both assumed to be positive odd \emph{primes}. Let $\boldsymbol{AD} = \boldsymbol{FB}$ be $= p$, $\boldsymbol{AF} = \boldsymbol{DB}$ be $= q$, $\boldsymbol{AC} = \boldsymbol{EG} = \frac{1}{2}(p-1)$, and $\boldsymbol{AE} = \boldsymbol{CG} = \frac{1}{2}(q-1)$. If we denote by $\mu$ the number of lattice points between $\boldsymbol{AB}$ and $\boldsymbol{AD}$ up to and including the ordinate $\boldsymbol{CG}$ (the points marked with asterisks ($*$) in the figure), then what we proved above gives $\EISleg{q}{p} = (-1)^{\mu}$. Since the equation of our line can also be written $x = \frac{p}{q}y$, in the same way, if $\nu$ denotes the number of lattice points between $\boldsymbol{AB}$ and $\boldsymbol{AF}$ up to and including the abscissa $\boldsymbol{EG}$ (the points marked with little zeros (${}^{\circ}$)), we have $\EISleg{p}{q} = (-1)^{\nu}$. But clearly all the lattice points marked with $*$ and all those marked with ${}^{\circ}$, taken together, that is, all lattice points to the \emph{right} and all those to the \emph{left} of $\boldsymbol{AB}$, account for \emph{every} lattice point in the rectangle $\boldsymbol{AEGC}$, of which there are $\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)$. So we get $\mu + \nu = \frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)$, and
\[ \EISleg{q}{p}\EISleg{p}{q} = (-1)^{\mu+\nu} = (-1)^{\frac{1}{2}(p-1)\pdot\frac{1}{2}(q-1)}, \]
as we set out to prove.

\leavevmode \Pg{28:248} By the way, the transformation above, $\EISsum\boldsymbol{E}\left(\frac{qa}{p}\right) \equiv \mu \;(\mathrm{mod.}\,2)$, can also be proved by a very simple geometric argument. We need only remember that $\EISsum\boldsymbol{E}\left(\frac{qa}{p}\right)$ is just the number of lattice points on the \emph{even} ordinates (those with abscissas $x = 2, 4, 6, \EISdots{4} p - 1$) between $\boldsymbol{AB}$ and $\boldsymbol{AD}$ as far as $\boldsymbol{BD}$, and that each ordinate from the axis $\boldsymbol{AD}$ up to but not including $\boldsymbol{FB}$ contains $q - 1$, hence an even number of lattice points. We need only remember, too, that the two triangles $\boldsymbol{BAD}$ and $\boldsymbol{ABF}$ are congruent, and that the latter lies in exactly the same position relative to $\boldsymbol{BF}$ and $\boldsymbol{BD}$ as the former does relative to $\boldsymbol{AD}$ and $\boldsymbol{AF}$. The details can be left to the reader.

\emph{Remark}. There are figures for which simple formulas tell us the number of lattice points lying inside them. Suppose, for example, that we have a circle with its center at the origin and radius $= \sqrt{m}$. The number of lattice points $\boldsymbol{S}$ enclosed by this circle, including those on the axes, is given by the following formula:
\[ \boldsymbol{S} = 1 + 4(\boldsymbol{E}(m) - \boldsymbol{E}(\tfrac{1}{3}m) + \boldsymbol{E}(\tfrac{1}{5}m) - \boldsymbol{E}(\tfrac{1}{7}m) + \EISdots{4}), \]
with the series going on until it breaks off of its own accord. As is easy to see, this equation expresses a relation between the number of lattice points in a \emph{circle} and the number in a segment enclosed between two \emph{hyperbolas}. If in the formula
\[ \frac{1}{m}\boldsymbol{S} = \frac{1}{m} + 4\left(\frac{1}{m}\boldsymbol{E}(m) - \frac{1}{m}\boldsymbol{E}(\tfrac{1}{3}m) + \frac{1}{m}\boldsymbol{E}(\tfrac{1}{5}m) - \mathrm{etc.}\right) \]
we set $m = \infty$, the left side becomes $\pi$, while the right side goes over into $4(1 - \frac{1}{3} + \frac{1}{5} - \mathrm{etc.})$, so that we get \emph{Leibniz}'s formula for $\pi$. There are similar formulas for the number of lattice points in a system of ellipses or sectors of hyperbolas; similar relations also hold in space and in cases of more than 3 dimensions. We will come back on another occasion to this important subject, which is very closely connected with the properties of higher forms.

\Closing{Berlin, July 1844.}

\par\Needspace{24\baselineskip}%
\Paper{E26}{24}{General investigations on the forms of the third degree in three variables that owe their origin to cyclotomy}{By Mr.~Gotth. Eisenstein, student in Berlin.}{}{Journal für die reine und angewandte Mathematik 28 (1844), pp.~289--374 (\emph{Mathematische Werke}, no.~24)}{Crelle 28 (1844)}{General investigations on the forms of the third degree in three variables that owe their origin to cyclotomy}%
\par\Needspace{10\baselineskip}%
\Pg{28:289}%
\Keep\Heading{Representation of the expression $27\pdot\frac{x^p - 1}{x - 1}$ by a cubic form in three variables.}

\Keep\Sec{§~1.}{§ 1}

It is well known that for every prime $p$ the expression
\[
\boldsymbol{X} = \frac{x^p - 1}{x - 1} = x^{p-1} + x^{p-2} + \EISdots{4} + x + 1 \tag*{(1.)}
\]
can be put in the form
\[
\tfrac{1}{4}[\boldsymbol{Y}^2 - (-1)^{\frac{1}{2}(p-1)} p \boldsymbol{Z}^2], \tag*{(2.)}
\]
where $\boldsymbol{Y}$ and $\boldsymbol{Z}$ are polynomials in $x$ with integer coefficients; and it is known that this splitting depends on dividing the full set $\varOmega$ of roots of the equation
\[
\frac{x^p - 1}{x - 1} = 0 \tag*{(3.)}
\]
into two periods. --- In this paper we will first consider a new splitting of the same expression $\boldsymbol{X}$, which owes its origin to the division of $\varOmega$ into \emph{three} periods for a prime $p$ of the form $3m + 1$. Taken independently of how it arises, the form of this new splitting will lead later to a whole series of new and wide-ranging results.

If $p$ is a prime of the form $3m + 1$, then, as is known, these three periods are the roots of the cubic equation
\[
y^3 + y^2 - \tfrac{1}{3}(p - 1) y - \boldsymbol{C} = 0,
\]
where we have set
\begin{gather*}
4p = \boldsymbol{M}^2 + 3\boldsymbol{N}^2, \qquad \boldsymbol{N} \equiv 0 \;(\mathrm{mod.}\,3) \quad \mathrm{and} \\
\boldsymbol{C} = \frac{1}{27}\left(3p - 1 + \EISleg{\boldsymbol{M}}{3} \boldsymbol{M} p\right).
\end{gather*}
This equation simplifies if we set
\[
z = 3y + 1;
\]
\Pg{28:290} we then get the following equation in $z$:
\[ z^3 = 3pz + \EISleg{\boldsymbol{M}}{3}\boldsymbol{M}p. \]

Solving this reduced cubic equation in the usual way would give the values of the three periods. But we do not need to know the cubic equation at all, and getting to it is rather complicated. By very simple considerations, of the kind we have already used in the \emph{Contributions to cyclotomy} and in the \emph{Proof of the reciprocity law for cubic residues}, we can find the values of the three periods \emph{a priori}.

Indeed, let $r$ be a root of equation (3.), let $\varrho$ be an imaginary cube root of unity, and set
\begin{gather*}
\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k} r^{\alpha k} = \varphi(\alpha), \\
\EISsum_{k=1}^{k=p-1} \varrho^{2\pdot\mathrm{Ind.}\,k} r^{\alpha k} = \psi(\alpha),
\end{gather*}
where $\mathrm{Ind.}\,k$ refers to the prime $p$ and to a primitive root $g$, chosen at will, and $\alpha$ stands for any integer not divisible by $p$. If we set
\begin{gather*}
\alpha k \equiv t \;(\mathrm{mod.}\,p), \quad t < p, \quad \mathrm{whence} \\
\mathrm{Ind.}\,\alpha + \mathrm{Ind.}\,k \equiv \mathrm{Ind.}\,t \;(\mathrm{mod.}\,p - 1) \quad \mathrm{and\ hence} \\
r^{\alpha k} = r^t, \quad \varrho^{\mathrm{Ind.}\,k} = \varrho^{-\mathrm{Ind.}\,\alpha}\varrho^{\mathrm{Ind.}\,t}, \quad \varrho^{2\,\mathrm{Ind.}\,k} = \varrho^{-2\,\mathrm{Ind.}\,\alpha}\varrho^{2\,\mathrm{Ind.}\,t},
\end{gather*}
with $t$ again running through the values
\[ 1,\ \ 2,\ \ 3\ \EISdots{4}\ p - 1\,(\mu), \]
we get
\begin{align*}
\varphi(\alpha) &= \varrho^{-\mathrm{Ind.}\,\alpha} \EISsum_{t=1}^{t=p-1} \varrho^{\mathrm{Ind.}\,t} r^t = \varrho^{2\,\mathrm{Ind.}\,\alpha}\varphi(1), \tag*{(4.)} \\
\psi(\alpha) &= \varrho^{-2\,\mathrm{Ind.}\,\alpha} \EISsum_{t=1}^{t=p-1} \varrho^{2\,\mathrm{Ind.}\,t} r^t = \varrho^{\mathrm{Ind.}\,\alpha}\psi(1).
\end{align*}
The product of the two series $\varphi(1)$ and $\psi(1)$ is
\[ \varphi(1)\psi(1) = \EISsum_{s=1}^{s=p-1} \EISsum_{t=1}^{t=p-1} \varrho^{\mathrm{Ind.}\,s - \mathrm{Ind}\,t} r^{s+t}. \]
If for a moment we take $s$ to be fixed in this double sum and set $t \equiv sk \;(\mathrm{mod.}\,p)$, $k < p$, from which $\mathrm{Ind.}\,s - \mathrm{Ind.}\,t \equiv -\mathrm{Ind.}\,k \;(\mathrm{mod.}\,p - 1)$ follows, then, since $k$ in turn runs through the values $(\mu)$ for every value of $s$, we get
\[ \varphi(1)\psi(1) = \EISsum_{s=1}^{s=p-1} \EISsum_{k=1}^{k=p-1} \varrho^{-\mathrm{Ind.}\,k} r^{s(1+k)}. \]

\leavevmode \Pg{28:291} We can now carry out the sum over $s$, and for every value of $k$ except the single value $k = p - 1$ we get
\[ \EISsum_{s=1}^{s=p-1} r^{s(1+k)} = r + r^2 + \EISdots{4} + r^{p-1} = -1; \]
but for $k = p - 1$, since in this special case $1 + k = p$ and therefore $r^{1+k} = 1$, we get
\[ \text{the same sum} = 1 + 1 + \EISdots{4} + 1 = p - 1. \]
Altogether we have
\[ \varphi(1)\psi(1) = -\EISsum_{k=1}^{k=p-1} \varrho^{-\mathrm{Ind.}\,k} + p\pdot\varrho^{-\mathrm{Ind.}\,(p-1)}. \]
The sum over $k$ vanishes because $\mathrm{Ind.}\,k$ runs through the values $0, 1, 2, \EISdots{4}\, p - 4$, $p - 3$, $p - 2$; besides, $\mathrm{Ind.}(p - 1) = \frac{1}{2}(p - 1)$ is divisible by 3, so $\varrho^{-\mathrm{Ind.}\,(p-1)} = 1$, and the equation we have just found gives
\[ \tag*{(5.)} \varphi(1)\psi(1) = p. \]

Next form the square of the series $\varphi(1)$, namely
\[ \varphi(1)^2 = \EISsum_{s=1}^{s=p-1} \EISsum_{t=1}^{t=p-1} \varrho^{\mathrm{Ind.}\,s + \mathrm{Ind.}\,t} r^{s+t}. \]
If we take $s$ to be fixed, set $t \equiv sk \;(\mathrm{mod.}\,p)$, $k < p$, which gives $\mathrm{Ind.}\,t \equiv \mathrm{Ind.}\,s + \mathrm{Ind.}\,k \;(\mathrm{mod.}\,p - 1)$, and recall that $k$ now runs through the values $(\mu)$ for every value of $s$, the equation becomes
\[ \varphi(1)^2 = \EISsum_{s=1}^{s=p-1} \EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,s + \mathrm{Ind.}\,k} r^{s(1+k)}. \]
But by (4.) we have $\EISsum_{s=1}^{s=p-1} \varrho^{2\,\mathrm{Ind.}\,s} r^{(k+1)s} = \varrho^{\mathrm{Ind.}\,(k+1)} \psi(1)$ for every value of $k$ except $k = p - 1$, in which case the same sum clearly vanishes. So $\psi(1)$ comes out as a common factor of all the terms, and we get
\[ \varphi(1)^2 = \psi(1) \EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}\,k + \mathrm{Ind.}(k+1)}. \]

The series $\EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}\,k + \mathrm{Ind}\,(k+1)}$ can plainly be put in the form $a + b\varrho$, where $a$ and $b$ are real integers; it therefore equals a complex integer composed of cube roots of unity, and we have
\[ \tag*{(6.)} \frac{\varphi(1)^2}{\psi(1)} = \EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}\,k + \mathrm{Ind.}\,(k+1)} = a + b\varrho. \]
In the same way we get
\[ \tag*{(7.)} \frac{\psi(1)^2}{\varphi(1)} = \EISsum_{k=1}^{k=p-2} \varrho^{2\,\mathrm{Ind.}\,k + 2\,\mathrm{Ind.}\,(k+1)} = a + b\varrho^2. \]
\Pg{28:292} Multiplying these two results (6.) and (7.) together and noting that by (5.) $\varphi(1)\psi(1) = p$, we get
\[ \tag*{(8.)} (a + b\varrho)(a + b\varrho^2) = p, \]
which shows that the real prime $p$ of the form $3m + 1$ can be factored into two complex integers composed of cube roots of unity. The condition that their common norm is $= p$ does not yet completely determine the two complex integers $a + b\varrho$ and $a + b\varrho^2$. To determine them completely, note that by (6.) $\varphi(1)^3 = \varphi(1)\psi(1)(a + b\varrho) = p(a + b\varrho)$. If we expand the cube of the series $\varphi(1)$ by the multinomial theorem, the expansion first gives the cubes of all the individual terms of the series, and then further terms whose coefficients are all divisible by 3. Since $\varrho^3 = 1$, the sum of the cubes of the individual terms is $= \EISsum_{k=1}^{k=p-1} r^{3k} = -1$, and we get an equation of the form
\[ -1 + 3\boldsymbol{L} = p(a + b\varrho), \quad \mathrm{where} \quad \boldsymbol{L} = \boldsymbol{A} + \boldsymbol{B}r + \boldsymbol{C}r^2 \EISdots{4}, \]
with $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, \EISdots{4} complex integers. From this follows the congruence\NoteText{Since $\boldsymbol{L}$ is a polynomial in the roots of equation (3.) with complex integer coefficients, and since $\boldsymbol{L}$ is also equal to a rational complex number, $\boldsymbol{L}$ must necessarily be equal to a complex integer. For this, see the lemmas in the \emph{Proof of the reciprocity law for cubic residues}.}
\begin{gather*}
p(a + b\varrho) \equiv -1 \;(\mathrm{mod.}\,3), \quad \mathrm{but} \quad p \equiv 1 \;(\mathrm{mod.}\,3), \quad \mathrm{therefore} \\
\tag*{(9.)} a + b\varrho \equiv -1 \;(\mathrm{mod.}\,3), \quad \mathrm{likewise} \quad a + b\varrho^2 \equiv -1 \;(\mathrm{mod.}\,3).\NoteMark
\end{gather*}

Let every complex integer of the form $\boldsymbol{A} + \boldsymbol{B}\varrho$ ($\boldsymbol{A}$ and $\boldsymbol{B}$ real integers) that is $\equiv -1 \;(\mathrm{mod.}\,3)$ be called a \emph{primary} complex number. Since every complex integer $l$ that is divisible neither by 3 nor by $1 - \varrho$ can only be congruent modulo 3 to one of the six units
\[ 1, \quad \varrho, \quad \varrho^2, \quad -1, \quad -\varrho, \quad -\varrho^2, \]
we see that among six associated complex numbers such as
\[ l, \quad \varrho l, \quad \varrho^2 l, \quad -l, \quad -\varrho l, \quad -\varrho^2 l, \]
there is always one and only one \emph{primary} number. So if we factor the prime $p$ into the product $p_1 p_2$ of its two primary complex prime factors $p_1$ and $p_2$, those factors give the values of $a + b\varrho$ and $a + b\varrho^2$. It remains only to decide which of the two complex numbers $a + b\varrho$ \Pg{28:293} and $a + b\varrho^2$ is to be taken as $p_1$ and which as $p_2$. To that end, let $p_1$ denote the one of the two primary prime factors into which we have factored $p$ \emph{a priori} for which the congruence $k^{\frac{1}{3}(p-1)} \equiv \varrho^{\mathrm{Ind.}\,k}\;(\mathrm{mod.}\,p_1)$ holds, in which case $k^{\frac{1}{3}(p-1)} \equiv \varrho^{2\,\mathrm{Ind.}\,k}\;(\mathrm{mod.}\,p_2)$ will hold for the other.

On this assumption we get
\[ a + b\varrho = \EISsum_{k=1}^{k=p-2} \varrho^{\mathrm{Ind.}\,k}\varrho^{\mathrm{Ind.}\,(k+1)} \equiv \EISsum_{k=1}^{k=p-2} k^{\frac{1}{3}(p-1)}(k + 1)^{\frac{1}{3}(p-1)}\;(\mathrm{mod.}\,p_1). \]
But the value of the second sum is a real integer divisible by $p$, as we see easily if, in the sum
\[ \EISsum_{k=1}^{k=p-1} k^{\frac{1}{3}(p-1)}(k + 1)^{\frac{1}{3}(p-1)}, \]
which differs from the sum above only by multiples of $p$, we expand $(k + 1)^{\frac{1}{3}(p-1)}$ by the binomial theorem. Each of the partial sums into which this splits the sum is then divisible by $p$. The sum above is thus all the more divisible by $p_1$; so $a + b\varrho$ is also divisible by $p_1$. Now if $a + b\varrho = p_2$, then $p_2$ would have to be divisible by $p_1$, which is impossible, since $p_1$ and $p_2$ are conjugate complex primes.\footnote{The only conjugate complex primes that divide each other are $1 - \varrho$ and $1 - \varrho^2$, whose common norm is the number 3.} So necessarily $a + b\varrho = p_1$.

We therefore get
\begin{gather*}
\varphi(1)^3 = pp_1, \quad \psi(1)^3 = pp_2, \quad \mathrm{consequently} \\
\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k} r^k = \sqrt[3]{(pp_1)}, \tag*{(10.)} \\
\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k} r^k = \sqrt[3]{(pp_2)}, \tag*{(11.)}
\end{gather*}
where the two cube roots are to be chosen so that, for their product,
\[ \sqrt[3]{(pp_1)}\sqrt[3]{(pp_2)} = \varphi(1)\psi(1) = p \quad \mathrm{holds}. \]
These two equations will now give the values of the three periods at once.

Let $\boldsymbol{P}$ denote the sum of all the roots $e^{\frac{2k\pi}{p}i}$ of equation (3.) for which $\mathrm{Ind.}\,k$ is divisible by 3; let $\boldsymbol{P}'$ denote the sum of those roots of the same equation for which $\mathrm{Ind.}\,k \equiv -1\;(\mathrm{mod.}\,3)$; and finally let $\boldsymbol{P}''$ denote the sum of all the roots $e^{\frac{2k\pi}{p}i}$ for which $\mathrm{Ind.}\,k \equiv 1\;(\mathrm{mod.}\,3)$. \Pg{28:294} Setting $r = e^{\frac{2\pi}{p}i}$, we can write equations (10.) and (11.) as follows:
\begin{gather*}
\boldsymbol{P} + \varrho^2\boldsymbol{P}' + \varrho\boldsymbol{P}'' = \sqrt[3]{(pp_1)},\\
\boldsymbol{P} + \varrho\boldsymbol{P}' + \varrho^2\boldsymbol{P}'' = \sqrt[3]{(pp_2)}.
\end{gather*}
Since these two equations are joined by the further equation
\[ \boldsymbol{P} + \boldsymbol{P}' + \boldsymbol{P}'' = -1, \]
we now have a system of linear equations that can be solved for $\boldsymbol{P}$, $\boldsymbol{P}'$, $\boldsymbol{P}''$ as the unknowns. Solving these equations gives the following result:

\Sub{Theorem 1.}

\emph{``If we factor the real prime $p$ of the form $3m + 1$ into the product of its two primary complex prime factors composed of cube roots of unity, and denote by $p_1$ the one that satisfies, for a primitive root $g$ chosen beforehand at will, the congruence $g^{\frac{1}{3}(p-1)} \equiv \varrho$ $(\mathrm{mod.}\,p_1)$, and by $p_2$ the other, then the three periods $\boldsymbol{P}$, $\boldsymbol{P}'$, $\boldsymbol{P}''$ are given by the following equations:}
\begin{align*}
3\boldsymbol{P} &= -1 + \sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)},\\
3\boldsymbol{P}' &= -1 + \varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)},\\
3\boldsymbol{P}'' &= -1 + \varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)},
\end{align*}
\emph{where the two cube roots are to be chosen so that their product is real and equal to the prime $p$.''}

If the symbol $\left[\frac{k}{p_1}\right]$ denotes the power of $\varrho$ that is $\equiv k^{\frac{1}{3}(p-1)}\;(\mathrm{mod.}\,p_1)$, then we have $\varrho^{\mathrm{Ind.}\,k} = \left[\frac{k}{p_1}\right]$, and we can now eliminate the primitive root and the indices altogether from the result, giving it the following independent form.

``Let the real prime $p \equiv 1\;(\mathrm{mod.}\,3)$ be factored into the product of its two primary complex prime factors $p_1$ and $p_2$; denote by
\[ \boldsymbol{P},\quad \boldsymbol{P}',\quad \boldsymbol{P}'' \]
the sums of all the roots $e^{\frac{2k\pi i}{p}}$ of equation (3.) for which, respectively, \Pg{28:295}
\[ \left[\frac{k}{p_1}\right] = 1, \quad \left[\frac{k}{p_1}\right] = \varrho^2, \quad \left[\frac{k}{p_1}\right] = \varrho. \]
Then we have
\begin{align*}
3\boldsymbol{P} &= -1 + \sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)}, \\
3\boldsymbol{P}' &= -1 + \varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)}, \\
3\boldsymbol{P}'' &= -1 + \varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)},
\end{align*}
where the two cube roots $\sqrt[3]{(pp_1)}$ and $\sqrt[3]{(pp_2)}$ are to be chosen so that their product is $= p$.''

We always take $p_1$ so that the coefficient of $\varrho$ is \emph{positive,} so that the coefficient of $\varrho^2$ in $p_2$ is also \emph{positive}. (Cf. the table in §~3)

\Sec{§~2.}{§ 2}

Now that we have found the values of the three periods $\boldsymbol{P}, \boldsymbol{P}', \boldsymbol{P}''$, we can split the function $\boldsymbol{X} = \frac{x^p - 1}{x - 1}$ into a product of three polynomials $\xi$, $\eta$, $\zeta$ in $x$, whose coefficients are \emph{linear} combinations of $\boldsymbol{P}, \boldsymbol{P}', \boldsymbol{P}''$. If instead of ordering these three factors by powers of $x$ we group the terms according to which of $\boldsymbol{P}, \boldsymbol{P}', \boldsymbol{P}''$ they are multiplied by, they take the form
\[ \xi = \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P} + \boldsymbol{C}\boldsymbol{P}' + \boldsymbol{D}\boldsymbol{P}'', \]
where $\boldsymbol{A}, \boldsymbol{B}, \boldsymbol{C}, \boldsymbol{D}$ are polynomials in $x$ with real integer coefficients. It follows from the theory given by \emph{Gauss} that, when $\xi$ has this value, we can at once find the values of $\eta$, $\zeta$ by cyclic permutation of $\boldsymbol{P}, \boldsymbol{P}', \boldsymbol{P}''$, namely:
\begin{align*}
\eta &= \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P}' + \boldsymbol{C}\boldsymbol{P}'' + \boldsymbol{D}\boldsymbol{P}, \\
\zeta &= \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P}'' + \boldsymbol{C}\boldsymbol{P} + \boldsymbol{D}\boldsymbol{P}'.
\end{align*}
Using the identity
\[ 1 + \boldsymbol{P} + \boldsymbol{P}' + \boldsymbol{P}'' = 0, \]
we can eliminate any one of the four coefficients. To eliminate $\boldsymbol{D}$, for example, subtract the following expression from the expressions above for $\xi$, $\eta$, $\zeta$:
\[ 0 = \boldsymbol{D} + \boldsymbol{D}\boldsymbol{P} + \boldsymbol{D}\boldsymbol{P}' + \boldsymbol{D}\boldsymbol{P}''. \]
We then have
\begin{align*}
\xi &= \boldsymbol{A} - \boldsymbol{D} + (\boldsymbol{B} - \boldsymbol{D})\boldsymbol{P} + (\boldsymbol{C} - \boldsymbol{D})\boldsymbol{P}', \\
\eta &= \boldsymbol{A} - \boldsymbol{D} + (\boldsymbol{B} - \boldsymbol{D})\boldsymbol{P}' + (\boldsymbol{C} - \boldsymbol{D})\boldsymbol{P}'', \\
\zeta &= \boldsymbol{A} - \boldsymbol{D} + (\boldsymbol{B} - \boldsymbol{D})\boldsymbol{P}'' + (\boldsymbol{C} - \boldsymbol{D})\boldsymbol{P},
\end{align*}
\Pg{28:296} so that $\xi$, $\eta$, $\zeta$ can always be put in the form
\[
\xi = \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P} + \boldsymbol{C}\boldsymbol{P}', \quad \eta = \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P}' + \boldsymbol{C}\boldsymbol{P}''; \quad \zeta = \boldsymbol{A} + \boldsymbol{B}\boldsymbol{P}'' + \boldsymbol{C}\boldsymbol{P}, \tag*{(1.)}
\]
where $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ are polynomials in $x$ with real integer coefficients.

Now substituting in these expressions the values of the three periods as we found them above, namely
\begin{align*}
\boldsymbol{P} &= \frac{1}{3}(-1 + \sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)}), \\
\boldsymbol{P}' &= \frac{1}{3}(-1 + \varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)}), \\
\boldsymbol{P}'' &= \frac{1}{3}(-1 + \varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)}),
\end{align*}
we get
\begin{align*}
3\xi &= 3\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} + \boldsymbol{B}(\sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)}) + \boldsymbol{C}(\varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)}), \\
3\eta &= 3\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} + \boldsymbol{B}(\varrho\sqrt[3]{(pp_1)} + \varrho^2\sqrt[3]{(pp_2)}) + \boldsymbol{C}(\varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)}), \\
3\zeta &= 3\boldsymbol{A} - \boldsymbol{B} - \boldsymbol{C} + \boldsymbol{B}(\varrho^2\sqrt[3]{(pp_1)} + \varrho\sqrt[3]{(pp_2)}) + \boldsymbol{C}(\sqrt[3]{(pp_1)} + \sqrt[3]{(pp_2)}),
\end{align*}
which can also be written as follows:
\[
\left\{\begin{array}{l}
3\xi = \boldsymbol{U} + \boldsymbol{Y}\sqrt[3]{(pp_1)} + \boldsymbol{Z}\sqrt[3]{(pp_2)}, \\
3\eta = \boldsymbol{U} + \boldsymbol{Y}\varrho\sqrt[3]{(pp_1)} + \boldsymbol{Z}\varrho^2\sqrt[3]{(pp_2)}, \\
3\zeta = \boldsymbol{U} + \boldsymbol{Y}\varrho^2\sqrt[3]{(pp_1)} + \boldsymbol{Z}\varrho\sqrt[3]{(pp_2)}, \\
\quad\boldsymbol{Y} = \boldsymbol{V} + \boldsymbol{W}\varrho, \quad \boldsymbol{Z} = \boldsymbol{V} + \boldsymbol{W}\varrho^2,
\end{array}\right. \tag*{(2.)}
\]
where $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ are three polynomials in $x$ with real integer coefficients. If we actually multiply the three expressions $3\xi$, $3\eta$, $3\zeta$ together using the formula
\[
(\lambda + \mu + \nu)(\lambda + \varrho\mu + \varrho^2\nu)(\lambda + \varrho^2\mu + \varrho\nu) = \lambda^3 + \mu^3 + \nu^3 - 3\lambda\mu\nu,
\]
and note that $\sqrt[3]{(pp_1)}\cdot\sqrt[3]{(pp_2)} = p$, we get
\[
27\xi\eta\zeta = \boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\,\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z}. \tag*{(3.)}
\]

\Sub{Theorem 2.}

\emph{``For every prime} $p$ \emph{of the form} $3m + 1$ \emph{we can therefore put the expression}
\[
27(x^{p-1} + x^{p-2} + \EISdots{4} + x + 1)
\]
\emph{in the form}
\[
\boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\,\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z},
\]
\emph{where} $\boldsymbol{Y} = \boldsymbol{V} + \boldsymbol{W}\varrho$, $\boldsymbol{Z} = \boldsymbol{V} + \boldsymbol{W}\varrho^2$ \emph{and} $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ \emph{are polynomials in} $x$ \emph{with real integer coefficients.}''

Let me add that we always have
\[
\boldsymbol{U} + \boldsymbol{V} + \boldsymbol{W} \equiv 0 \;(\mathrm{mod.}\,3);
\]
for $\boldsymbol{U} + \boldsymbol{V} + \boldsymbol{W} = 3\boldsymbol{A}$.

\leavevmode \Pg{28:297}\emph{Examples}. For $p = 7$ we have $p_1 = 2 + 3\varrho$, $p_2 = 2 + 3\varrho^2$, $\boldsymbol{U} = 3x^2 + x + 3$, $\boldsymbol{V} = -x$, $\boldsymbol{W} = 0$.

For $p = 13$ we have $p_1 = -1 + 3\varrho$, $p_2 = -1 + 3\varrho^2$, $\boldsymbol{U} = 3x^4 + x^3 + 5x^2 + x + 3$, $\boldsymbol{V} = -x^3 - x^2 - x$, $\boldsymbol{W} = -x^2$.

With the aid of Newton's theorem on the power sums of the roots of an equation, we can use the symbol $\left[\frac{k}{p_1}\right]$ to express the coefficients of the three polynomials $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ by general analytic formulas. One thing I point out in passing: as the formulas give them, the coefficients appear as fractions, and one does not see how the numerators cancel the denominators. But since we know \emph{a priori} that these coefficients must be integers, we get from this a series of remarkable theorems about symbols of the form $\left[\frac{k}{p_1}\right]$, which taken together lead to the cubic reciprocity law and the criteria for the cubic character of the number 3, and thus implicitly contain the whole theory of cubic residues.

\par\Needspace{10\baselineskip}%
\Sub{Properties of expressions of the form $\varPhi$.}

\Keep\Sec{§~3.}{§ 3}

The expressions of the form
\[
u^3 + pp_1 y^3 + pp_2 z^3 - 3puyz = \varPhi, \tag*{(1.)}
\]
in which we set $y = v + w\varrho$, $z = v + w\varrho^2$ and take $u$, $v$, $w$ to be real integers, and which on that assumption can only represent real integers, have remarkable properties. Their fundamental property is that any two expressions of this form, when multiplied together, reproduce an expression of the very same form. Let
\begin{align*}
\varPhi &= u^3 + pp_1 y^3 + pp_2 z^3 - 3puyz,\\
\varPhi' &= u'^3 + pp_1 y'^3 + pp_2 z'^3 - 3pu'y'z'
\end{align*}
be two expressions of this form. Now, to form the product $\varPhi\varPhi' = \varPhi''$, write $\varPhi$ and $\varPhi'$ as follows:
\begin{align*}
\varPhi &= (u + y\sqrt[3]{(pp_1)} + z\sqrt[3]{(pp_2)})(u + y\varrho\sqrt[3]{(pp_1)} + z\varrho^2\sqrt[3]{(pp_2)})\\
&\qquad\qquad\qquad\qquad \times (u + y\varrho^2\sqrt[3]{(pp_1)} + z\varrho\sqrt[3]{(pp_2)}),\\
\varPhi' &= (u' + y'\sqrt[3]{(pp_1)} + z'\sqrt[3]{(pp_2)})(\mathrm{etc.})(\mathrm{etc.}),
\end{align*}
\Pg{28:298} and actually multiply each pair of factors standing one above the other. This plainly gives an expression of exactly the same shape as $\varPhi$ and $\varPhi'$, but with new variables $u''$, $y''$, $z''$, namely:
\[ \tag*{(2.)} \left\{\begin{array}{rcl} u'' & = & uu' + pyz' + pzy', \\ y'' & = & uy' + yu' + p_2zz', \\ z'' & = & uz' + zu' + p_1yy'. \end{array}\right. \]
We see that, if we set $y = v + w\varrho$, $z = v + w\varrho^2$, $y' = v' + w'\varrho$, $z' = v' + w'\varrho^2$, we get $y'' = v'' + w''\varrho$, $z'' = v'' + w''\varrho^2$, and that $u''$, $v''$, $w''$ will also be integers.

From this we can draw some interesting conclusions at once. If the indeterminate equation
\[ \tag*{(3.)} u^3 + pp_1y^3 + pp_2z^3 - 3puyz = 1, \]
with $y = v + w\varrho$, $z = v + w\varrho^2$, is solvable in real integers $u$, $v$, $w$ (apart from the obvious solution $u = 1$, $y = z = 0$), then, as with the familiar \emph{Pell} equation, \emph{infinitely many solutions can be derived from one}, and here even a \emph{double infinity} of them. Indeed, if $u$, $y$, $z$ is any system satisfying equation (3.), we need only set
\begin{gather*}
\tag*{(4.)} (u + y\sqrt[3]{(pp_1)} + z\sqrt[3]{(pp_2)})^m (u + y\varrho\sqrt[3]{(pp_1)} + z\varrho^2\sqrt[3]{(pp_2)})^n \\
= \boldsymbol{U} + \boldsymbol{Y}\sqrt[3]{(pp_1)} + \boldsymbol{Z}\sqrt[3]{(pp_2),}
\end{gather*}
where $m$ and $n$ are any positive or negative integers, and all the systems
\[ \boldsymbol{U}, \quad \boldsymbol{Y}, \quad \boldsymbol{Z} \]
corresponding to the different values of $m$ and $n$ will also satisfy equation (3.).

If $\boldsymbol{M}$ is an integer that can be represented by the form $\varPhi$, and we know all the solutions of equation (3.), we can derive infinitely many representations from one. If, for example,
\[ \boldsymbol{M} = \alpha^3 + pp_1\beta^3 + pp_2\gamma^3 - 3p\alpha\beta\gamma, \]
and
\[ \boldsymbol{U}, \quad \boldsymbol{Y}, \quad \boldsymbol{Z} \]
range over all systems satisfying equation (3.), set
\begin{gather*}
\tag*{(5.)} (\alpha + \beta\sqrt[3]{(pp_1)}\Sic{138} + \gamma\sqrt[3]{(pp_2)})(\boldsymbol{U} + \boldsymbol{Y}\sqrt[3]{(pp_1)} + \boldsymbol{Z}\sqrt[3]{(pp_2)}) \\
= \boldsymbol{A} + \boldsymbol{B}\sqrt[3]{(pp_1)} + \varGamma\sqrt[3]{(pp_2)};
\end{gather*}
then we also have
\[ \boldsymbol{M} = \boldsymbol{A}^3 + pp_1\boldsymbol{B}^3 + pp_2\varGamma^3 - 3p\boldsymbol{A}\boldsymbol{B}\varGamma. \]
\Pg{28:299} At the same time we see that in all the representations we get this way, which we call a \emph{group} of representations, $\boldsymbol{A}$, $\boldsymbol{B}$, $\varGamma$ can be expressed linearly in any one of them, $\alpha$, $\beta$, $\gamma$. For this we need only expand the left side of formula (5.) and equate the real part with the real part and the coefficients of $\sqrt[3]{(pp_1)}$, $\sqrt[3]{(pp_2)}$ with their respective counterparts. In these calculations we must always keep in mind the simple equations
\[ \eta\vartheta = p, \quad \eta^2 = p_1\vartheta, \quad \vartheta^2 = p_2\eta, \quad \eta^3 = pp_1, \quad \vartheta^3 = pp_2, \quad p_1p_2 = p, \]
where here and in what follows the frequently occurring cube roots $\sqrt[3]{(pp_1)}$, $\sqrt[3]{(pp_2)}$ are denoted for brevity by $\eta$, $\vartheta$, in that order.

If the two integers $\boldsymbol{M}$ and $\boldsymbol{M}'$ are representable by the form $\varPhi$, their product $\boldsymbol{M}\boldsymbol{M}'$ is also representable by $\varPhi$. More generally, if $\boldsymbol{M}$, $\boldsymbol{M}'$, $\boldsymbol{M}''$, etc. stand for a series of integers representable by the form $\varPhi$, then the expression
\[ \boldsymbol{M}^m \boldsymbol{M}'^{m'} \boldsymbol{M}''^{m''} \EISdots{4}, \]
in which the exponents stand for zero and all the positive integers, gives infinitely many integers that can be represented by the form $\varPhi$.

That is about all that lies on the surface, so to speak, when one explores the properties of the forms $\varPhi$. As we turn now to more difficult and deeper investigations, we begin by looking into the nature of the divisors of the numbers representable by the form $\varPhi$.

Let an integer $q$ be called a \emph{divisor of the form}
\[ \varPhi = u^3 + pp_1(v + w\varrho)^3 + pp_2(v + w\varrho^2)^3 - 3pu(v + w\varrho)(v + w\varrho^2) \]
if there is a number $\boldsymbol{M}$ that $q$ divides and that can be represented by the form $\varPhi$ without the variables $u$, $v$, $w$ having a common divisor. This last condition is necessary, because otherwise the divisors would lose their distinctive character and every number could be a divisor of the form $\varPhi$. In the opposite case, that is, if there is no such number $\boldsymbol{M}$ representable by $\varPhi$ in relatively prime integers and $\equiv 0 \;(\mathrm{mod.}\,q)$, let $q$ be called a \emph{nondivisor} of the form $\varPhi$.

If an integer is a divisor of the form $\varPhi$, then, as we see at once, each of its prime factors is also a divisor of the form $\varPhi$. We will therefore first look for all the primes that can be divisors of this form.

\leavevmode \Pg{28:300} Let $q$ be a positive real prime for which $\varPhi \equiv 0 \;(\mathrm{mod.}\,q)$ while $u$, $v$, $w$ are relatively prime, that is, not all three divisible by one and the same number. We assume $q$ different from 3 and from $p$, because $q = 3$, $q = p$ are always divisors of $\varPhi$. Let us see what we can infer from such an assumption. If we set $v + w\varrho = y$, $v + w\varrho^2 = z$, then $u$, $y$, $z$ cannot have a common factor either, except perhaps the factor $1 - \varrho$. So these variables cannot all three have the same common divisor with $q$; nor can just two of them, for the congruence $\varPhi \equiv 0 \;(\mathrm{mod.}\,q)$ would then give the same for the third. Let $\delta$ be either $= q$ if $q$ is of the form $3n + 2$, or equal to $q_1$, one of the two complex prime factors of $q$, if $q = 3n + 1$. There are now two possibilities: either one of the three variables $u$, $y$, $z$ is divisible by $\delta$, or \emph{none} of the three is divisible by $\delta$. Suppose $u$ is divisible by $\delta$. Then $y$ and $z$ are not divisible by $\delta$, and in place of $\varPhi \equiv 0 \;(\mathrm{mod.}\,\delta)$ we can simply write $pp_1 y^3 + pp_2 z^3 \equiv 0 \;(\mathrm{mod.}\,\delta)$. This gives
\begin{gather*}
\left[\frac{pp_1 y^3}{\delta}\right] = \left[\frac{-pp_2 z^3}{\delta}\right], \qquad \left[\frac{pp_1}{\delta}\right] = \left[\frac{pp_2}{\delta}\right],\\
\left[\frac{pp_1}{\delta}\right]^2 = \left[\frac{p^3}{\delta}\right] = 1, \quad \left[\frac{pp_2}{\delta}\right]^2 = \left[\frac{p^3}{\delta}\right] = 1, \quad \text{therefore} \quad \left[\frac{pp_1}{\delta}\right] = \left[\frac{pp_2}{\delta}\right] = 1.
\end{gather*}
We get the same result if $y$ or $z$ is divisible by $\delta$; for in that case we have either $u^3 + pp_2 z^3 \equiv 0$, or $u^3 + pp_1 y^3 \equiv 0 \;(\mathrm{mod.}\,\delta)$, and hence $\left[\frac{pp_2}{\delta}\right] = 1$ or $\left[\frac{pp_1}{\delta}\right] = 1$, respectively; and each of these last two equations follows from the other.

It remains to consider the case in which none of $u$, $y$, $z$ is divisible by $\delta$. In that case set
\[ \varPhi' = u'^3 + pp_1 y'^3 + pp_2 z'^3 - 3pu'y'z', \]
and look for \emph{complex} integers $u'$, $y'$, $z'$ that will make the product
\[ \varPhi\varPhi' = \mathfrak{u}^3 + pp_1 \mathfrak{y}^3 + pp_2 \mathfrak{z}^3 - 3p\,\mathfrak{u}\mathfrak{y}\mathfrak{z} \]
take the simplest shape. The values of $\mathfrak{u}$, $\mathfrak{y}$, $\mathfrak{z}$ are given by
\[ \mathfrak{u} = uu' + pyz' + pzy', \quad \mathfrak{y} = uy' + yu' + p_2 zz', \quad \mathfrak{z} = uz' + zu' + p_1 yy'. \]
There are now two ways to proceed: we can set either $\mathfrak{z} = 0$ or $\mathfrak{y} = 0$. The calculation will show at once which of the two to prefer in each case. Setting $\mathfrak{z} = 0$ gives the two equations
\[ uy' + yu' = -p_2 zz' + \mathfrak{y}, \qquad p_1 yy' + zu' = -uz', \]
\Pg{28:301} which, when solved for $y'$ and $u'$, give
\begin{gather*}
(uz - p_1y^2)y' = (uy - p_2z^2)z' + z\mathfrak{y} \quad \mathrm{and} \\
(uz - p_1y^2)u' = (pyz - u^2)z' - p_1y\mathfrak{y}.
\end{gather*}
Now if the determinant $uz - p_1y^2$ is not divisible by $\delta$, set $z' = \mathfrak{y} = uz - p_1y^2$, and these equations will give \emph{integer} values for $y'$ and $u'$, while $\mathfrak{y}$ will not be divisible by $\delta$. So we can then choose $\varPhi'$ so that $\mathfrak{z} = 0$ and $\mathfrak{y}$ is not divisible by $\delta$; but since $\varPhi\varPhi' \equiv 0\;(\mathrm{mod.}\,\delta)$, we have $\mathfrak{u}^3 + pp_1\mathfrak{y}^3 \equiv 0\;(\mathrm{mod.}\,\delta)$, and hence $\left[\frac{pp_1}{\delta}\right] = 1$.

But if $uz - p_1y^2$ is divisible by $\delta$, we must abandon this system of equations altogether and set $\mathfrak{y} = 0$; this gives
\[ (uy - p_2z^2)z' = (uz - p_1y^2)y' + y\mathfrak{z}, \quad (uy - p_2z^2)u' = (pyz - u^2)y' - p_2z\mathfrak{z}. \]
Now if $uy - p_2z^2$ is not divisible by $\delta$, we need only set $y' = \mathfrak{z} = uy - p_2z^2$, and we will get integer values for $z'$, $u'$, a value of $\mathfrak{z}$ \emph{not} divisible by $\delta$, and $\mathfrak{u}^3 + pp_2\mathfrak{z}^3 \equiv 0 \;(\mathrm{mod.}\,\delta)$. This last congruence then gives $\left[\frac{pp_2}{\delta}\right] = 1$.

But if the two congruences
\[ uz - p_1y^2 \equiv 0, \qquad uy - p_2z^2 \equiv 0\;(\mathrm{mod.}\,\delta) \]
hold at the same time, it is precisely by combining them that we can draw the conclusion they do not allow us to draw any other way. Indeed, multiplying the first by $2py$ and the second by $pz$, and adding, gives
\[ 3puyz - pp_1y^3 - pp_2z^3 - pp_1y^3 \equiv 0\;(\mathrm{mod.}\,\delta), \quad \mathrm{or} \quad u^3 - pp_1y^3 - \varPhi \equiv 0; \]
but $\varPhi \equiv 0\;(\mathrm{mod.}\,\delta)$, so $u^3 \equiv pp_1y^3\;(\mathrm{mod.}\,\delta)$; and since $y$ is not divisible by $\delta$, we get $\left[\frac{pp_1}{\delta}\right] = 1$.

We see, then, that in all cases the two equations
\[ \left[\frac{pp_1}{\delta}\right] = 1, \quad \left[\frac{pp_2}{\delta}\right] = 1, \tag*{(6.)} \]
each of which follows immediately from the other, contain the necessary condition for $q$ to be a divisor of $\varPhi$. I claim that this condition is also sufficient. Indeed, if the two equations (6.) hold, there are two real integers $\alpha$ and $\beta$ such that $\alpha + \beta\varrho^2$ is relatively prime to $p$ and $(\alpha + \beta\varrho^2)^3 \equiv pp_1\;(\mathrm{mod.}\,\delta)$, or, in other words, such that
\[ (\alpha + \beta\varrho^2 - \eta)(\alpha + \beta\varrho^2 - \varrho\eta)(\alpha + \beta\varrho^2 - \varrho^2\eta) \]
is divisible by $\delta$; the norm of this expression will therefore be divisible by $q$ \Pg{28:302}. The norm of the first factor is $= (\alpha + \beta\varrho^2 - \eta)(\alpha + \beta\varrho - \vartheta) = \alpha^2 - \alpha\beta + \beta^2 + p\Sic{139} - (\alpha + \beta\varrho)\eta - (\alpha + \beta\varrho^2)\vartheta$, and the norms of the other two factors are found from this by writing in place of $\eta$, $\vartheta$ first $\varrho\eta$, $\varrho^2\vartheta$, then $\varrho^2\eta$, $\varrho\vartheta$. Thus the product of these three norms, that is, the norm of the entire expression above, appears in the form $\varPhi$, and $\varPhi$ is therefore divisible by $q$. It remains to show that the variables $u = \alpha^2 - \alpha\beta + \beta^2 + p\Sic{140}$, $v = -\alpha$, $w = -\beta$ have no common divisor: any such divisor would have to divide $p$ as well, and so divide both $\alpha + \beta\varrho^2$ and $p$, contrary to our assumption.

We now turn to transforming equations (6.) using the reciprocity law for cubic residues, which we proved in vol.~27 of this journal (p.~289). If first $q = 3n + 2$ and $\delta = q$, we have $\left[\frac{pp_1}{q}\right] = \left[\frac{q}{p_1}\right]$ (cf. the same paper, p.~305). If, second, $q = 3n + 1 = q_1 q_2$ and $\delta = q_1$, we have $\left[\frac{pp_2}{q_1}\right] = \left[\frac{q}{p_1}\right]$ (same paper, p.~307 ($\alpha$.)). In all cases, then, we can replace conditions (6.) by the following:
\[ \left[\frac{q}{p_1}\right] = 1. \tag*{(7.)} \]
If condition (7.) is satisfied, then $q$ is a cubic residue modulo $p_1$, that is, there is a cube $\lambda^3$ (which can always be taken to be real) that is $\equiv q \;(\mathrm{mod.}\,p_1)$. But the \emph{real} expression $\lambda^3 - q$ cannot be divisible by $p_1$ unless it is also divisible by $p$; therefore $q$ is a cubic residue modulo $p$. The result of the investigation is therefore as follows:

\Sub{Theorem 3.}

``\emph{All primes $q$ that are cubic residues modulo $p$} (in the real theory), \emph{and only these, can be divisors of the form $\varPhi$; the cubic nonresidues are the nondivisors.}''

If, then, any composite number $\boldsymbol{M}$ relatively prime to $3p$ is a divisor of the form $\varPhi$, all its prime factors must be cubic residues modulo $p$. With the principles we have used up to now, it is easy to prove that this condition is also sufficient and that the formula
\[ q^{\alpha} q'^{\beta} q''^{\gamma} \EISdots{4} \]
does indeed represent all the divisors of the form $\varPhi$ (those relatively prime to $3p$), if $q$, $q'$, $q''$, \EISdots{4} stand for all possible primes that \Pg{28:303} are cubic residues modulo $p$. For brevity, though, we leave this to the reader.

The result we have just stated contains the important truth that, just as with the quadratic forms $x^2 \pm py^2$, all the prime divisors of the form $\varPhi$ are contained in a definite number, namely $\frac{1}{3}(p - 1)$, of \emph{linear forms}. Following our theorem, we have drawn up the little table below for the prime divisors of the forms $\varPhi$.

\Heading{Prime divisors of the form of the third degree $u^3 + pp_1y^3 + pp_2z^3 - 3puyz = \varPhi$,\\ where $y = v + w\varrho$, $z = v + w\varrho^2$, and $u$, $v$, $w$ are real integers.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|r|l}
$p =$ & \multicolumn{1}{c|}{$p_1 =$} & \multicolumn{1}{c|}{$p_2 =$} & \multicolumn{1}{c}{Forms of the prime divisors of $\varPhi$.} \\
\hline
7 & $2 + 3\varrho$ & $2 + 3\varrho^2$ & $7n \pm 1$. \\
13 & $-1 + 3\varrho$ & $-1 + 3\varrho^2$ & $13n \pm 1$, $\pm 5$. \\
19 & $5 + 3\varrho$ & $5 + 3\varrho^2$ & $19n \pm 1$, $\pm 7$, $\pm 8$. \\
31 & $5 + 6\varrho$ & $5 + 6\varrho^2$ & $31n \pm 1$, $\pm 2$, $\pm 4$, $\pm 8$, $\pm 15\Sic{141}$. \\
37 & $-4 + 3\varrho$ & $-4 + 3\varrho^2$ & $37n \pm 1$, $\pm 6$, $\pm 8$, $\pm 10$, $\pm 11$, $\pm 14$. \\
43 & $-1 + 6\varrho$ & $-1 + 6\varrho^2$ & $43n \pm 1$, $\pm 2$, $\pm 4$, $\pm 8$, $\pm 11$, $\pm 16$, $\pm 21$. \\
61 & $5 + 9\varrho$ & $5 + 9\varrho^2$ & $61n \pm 1$, $\pm 3$, $\pm 8$, $\pm 9$, $\pm 11$, $\pm 20$, $\pm 23$, $\pm 24$, \\
 & & & \quad $\pm 27$, $\pm 28$. \\
67 & $2 + 9\varrho$ & $2 + 9\varrho^2$ & $67n \pm 1$, $\pm 3$, $\pm 5$, $\pm 8$, $\pm 9$, $\pm 14$, $\pm 15$, $\pm 22$, \\
 & & & \quad $\pm 24$, $\pm 25$, $\pm 27$. \\
73 & $8 + 9\varrho$ & $8 + 9\varrho^2$ & $73n \pm 1$, $\pm 3$, $\pm 7$, $\pm 8$, $\pm 9$, $\pm 10$, $\pm 17$, $\pm 21$, \\
 & & & \quad $\pm 22$, $\pm 24$, $\pm 27$, $\pm 30$. \\
79 & $-7 + 3\varrho$ & $-7 + 3\varrho^2$ & $79n \pm 1$, $\pm 8$, $\pm 10$, $\pm 12$, $\pm 14$, $\pm 15$, $\pm 17$, $\pm 18$, \\
 & & & \quad $\pm 21$, $\pm 22$, $\pm 27$, $\pm 33$, $\pm 38$. \\
97 & $11 + 3\varrho$ & $11 + 3\varrho^2$ & $97n \pm 1$, $\pm 8$, $\pm 12$, $\pm 18$, $\pm 19$, $\pm 20$, $\pm 22$, $\pm 27$, \\
 & & & \quad $\pm 28$, $\pm 30$, $\pm 33$, $\pm 34$, $\pm 42$, $\pm 45$, $\pm 46$, $\pm 47$. \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\par\Needspace{10\baselineskip}%
\Sec{§~4.}{§ 4}

\Keep\Sub{Theory of the equation $\varPhi = 1$.}

Since the theory of the indeterminate equation $\varPhi = 1$ is of great importance for what follows, and since it connects directly with what we said in §~2, in this section we will first show that this equation always has integer solutions $u$, $v$, $w$ for which the three linear factors of $\varPhi$ are irrational, and then look for the common bond linking all its infinitely many solutions.

\leavevmode \Pg{28:304} I. First note that if, for brevity, we set
\begin{gather*}
u + (v + w\varrho)\eta + (v + w\varrho^2)\vartheta = \psi(u, v, w), \\
u + (v + w\varrho)\varrho\eta + (v + w\varrho^2)\varrho^2\vartheta = \psi'(u, v, w), \\
u + (v + w\varrho)\varrho^2\eta + (v + w\varrho^2)\varrho\vartheta = \psi''(u, v, w),
\end{gather*}
then two expressions such as $\psi(u, v, w)$, $\psi(u', v', w')$, whose variables are assumed to be \emph{integers} or even just \emph{rational} numbers, can be equal only if $u = u'$, $v = v'$, $w = w'$. To prove this we have to show that the assumption $\psi(u, v, w) = 0$ necessarily gives $u = v = w = 0$. If this were not so, the two algebraic equations in $\eta$
\[
u + (v + w\varrho)\eta + \frac{v + w\varrho^2}{p_1}\eta^2 = 0 \qquad \mathrm{and} \qquad \eta^3 - pp_1 = 0,
\]
with rational complex coefficients, would have the common root $\eta = \sqrt[3]{(pp_1)}$. By finding their greatest common divisor we could then conclude that $\sqrt[3]{(pp_1)}$ must equal a rational complex number. So $pp_1$ would have to be a rational cube, and since it is an integer it would have to be the cube of a (complex) integer. This is absurd, since in $pp_1 = p_1^2 p_2$ the exponents of the complex prime factors are not divisible by 3. But assuming $\psi(u, v, w) = \psi(u', v', w')$ gives $\psi(u - u', v - v', w - w') = 0$, and hence $u - u' = 0$, $v - v' = 0$, $w - w' = 0$, as we set out to prove. Of course the same theorem holds for the other two linear expressions $\psi'$ and $\psi''$. Incidentally, $\psi'$ and $\psi''$ can always be put in the form $\psi$, for, as we see,
\begin{align*}
\psi'(u, v, w) &= \psi(u, -w, v - w), \\
\psi''(u, v, w) &= \psi(u, w - v, -v).
\end{align*}
Since this last transformation is so simple, we will always take it as understood from now on. So the value of $\psi$, once given, completely determines the \emph{rational} numbers $u, v, w$, and $\psi$ also fully determines $\psi'$, $\psi''$, provided that such a value of $\psi$ does in fact have rational values of $u, v, w$ corresponding to it; for there is no doubt that we can give the expression $\psi$ infinitely many values for which $u, v, w$ cannot possibly be chosen rational. This also shows that $\psi$ can take a \emph{rational} value only when $v$ and $w$ vanish; the rational value is then always $= u$. Thus, for the equation $\varPhi = 1$, $u = 1$, $v = 0$, $w = 0$ is the only solution for which $\psi$ takes a rational value. For all other \Pg{28:305} solutions, however many there may be, all three of $\psi$, $\psi'$, $\psi''$ are irrational, and $v$, $w$ cannot both vanish. We may as well note at once that for real values of $u$, $v$, $w$ the three linear factors $\psi$, $\psi'$, $\psi''$ of $\varPhi$ always take real values, and that when the equation $\varPhi = 1$ is satisfied, either all three must be positive or one must be positive and the other two negative.

II. We saw in §~2 that the polynomial $27\frac{x^p - 1}{x - 1}$ can be put in the form
\begin{align*}
\tag*{(1.)} & 27(x^{p-1} + x^{p-2} + \EISdots{4} + x + 1) \\
& = \boldsymbol{U}^3 + pp_1(\boldsymbol{V} + \boldsymbol{W}\varrho)^3 + pp_2(\boldsymbol{V} + \boldsymbol{W}\varrho^2)^3 - 3p\boldsymbol{U}(\boldsymbol{V} + \boldsymbol{W}\varrho)(\boldsymbol{V} + \boldsymbol{W}\varrho^2) \\
& = \psi(\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W})\psi'(\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W})\psi''(\boldsymbol{U}, \boldsymbol{V}, \boldsymbol{W}),
\end{align*}
where $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ are polynomials in $x$ with real integer coefficients. Substituting $x = 1$ in equation (1.), we get $27p$ on the left; the polynomials $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ become real integers, which we denote in turn by $\boldsymbol{U}_1$, $\boldsymbol{V}_1$, $\boldsymbol{W}_1$, and we get
\[ \tag*{(2.)} 27p = \psi_1\psi'_1\psi''_1, \]
where for brevity $\psi_1$ and so on stand for $\psi(\boldsymbol{U}_1, \boldsymbol{V}_1, \boldsymbol{W}_1)$ and so on. The expression $\psi_1$ is necessarily \emph{irrational}: if $\psi_1$ were rational, then from what we proved in the preceding part we would have $\psi_1 = \boldsymbol{U}_1$ and also $\psi'_1 = \psi''_1 = \boldsymbol{U}_1$, and hence $27p = \boldsymbol{U}_1^3$. This is absurd, since $p$ is prime and therefore $27p$ cannot be a cube. The integer $\boldsymbol{U}_1$ must be divisible by $p$, as we see from the equation
\[ 27p = \boldsymbol{U}_1^3 + pp_1\boldsymbol{Y}_1^3 + pp_2\boldsymbol{Z}_1^3 - 3p\boldsymbol{U}_1\boldsymbol{Y}_1\boldsymbol{Z}_1, \]
where we have set $\boldsymbol{Y}_1 = \boldsymbol{V}_1 + \boldsymbol{W}_1\varrho$, $\boldsymbol{Z}_1 = \boldsymbol{V}_1 + \boldsymbol{W}_1\varrho^2$. If, then, we divide each of the three factors $\psi_1$, $\psi'_1$, $\psi''_1$ by $\sqrt[3]{p}$, we get the number 27 represented by a cubic form that splits into the product of three linear factors, the first of which is
\[ \boldsymbol{T}_1\sqrt[3]{p^2} + \boldsymbol{Y}_1\sqrt[3]{p_1} + \boldsymbol{Z}_1\sqrt[3]{p_2}, \]
where $\boldsymbol{U}_1 = p\boldsymbol{T}_1$; the other two come from this one by taking the other values of the two cube roots $\sqrt[3]{p_1}$, $\sqrt[3]{p_2}$, always with the restriction that their product must be real. Raising the expression just written to the \emph{cube}, we get an expression of the form
\[ 3\psi(u, v, w), \]
\Pg{28:306} where we have set
\begin{align*}
u &= \tfrac{1}{3}(p^2\boldsymbol{T}_1^3 + p_1\boldsymbol{Y}_1^3 + p_2\boldsymbol{Z}_1^3 + 6p\,\boldsymbol{T}_1\boldsymbol{Y}_1\boldsymbol{Z}_1),\\
v + w\varrho = y &= p\,\boldsymbol{T}_1^2\boldsymbol{Y}_1 + p_2\boldsymbol{T}_1\boldsymbol{Z}_1^2 + \boldsymbol{Y}_1^2\boldsymbol{Z}_1,\\
v + w\varrho^2 = z &= p\,\boldsymbol{T}_1^2\boldsymbol{Z}_1 + p_1\boldsymbol{T}_1\boldsymbol{Y}_1^2 + \boldsymbol{Y}_1\boldsymbol{Z}_1^2;
\end{align*}
cubing the other two linear factors in the same way gives $3\psi'(u, v, w)$, $3\psi''(u, v, w)$. That $u$ is an integer follows from the fact that $p^2\boldsymbol{T}_1^3 + p_1\boldsymbol{Y}_1^3 + p_2\boldsymbol{Z}_1^3 - 3\boldsymbol{T}_1\boldsymbol{Y}_1\boldsymbol{Z}_1 = 27$, so that $u = \frac{1}{3}(27 + (3 + 6p)\boldsymbol{T}_1\boldsymbol{Y}_1\boldsymbol{Z}_1)$. I now claim that $u$, $v$, and $w$ are divisible by 3. To prove this first for $v$ and $w$, or, what amounts to the same thing, for $y$ and $z$, note first that the congruences $p^2\boldsymbol{T}_1^3 + p_1\boldsymbol{Y}_1^3 + p_2\boldsymbol{Z}_1^3 \equiv 0 \;(\mathrm{mod.}\,3)$, $p \equiv 1$, $p_1 \equiv p_2 \equiv -1$, $\boldsymbol{T}_1^3 \equiv \boldsymbol{T}_1$, $\boldsymbol{Y}_1^3 \equiv \boldsymbol{Z}_1^3 \equiv \boldsymbol{V}_1 + \boldsymbol{W}_1 \;(\mathrm{mod.}\,3)$ give the following: $\boldsymbol{T}_1 - 2\boldsymbol{V}_1 - 2\boldsymbol{W}_1 \equiv 0 \;(\mathrm{mod.}\,3)$, or $\boldsymbol{T}_1 + \boldsymbol{V}_1 + \boldsymbol{W}_1 \equiv 0 \;(\mathrm{mod.}\,3)$, or, as follows at once since $\boldsymbol{Y}_1 + \boldsymbol{Z}_1 = 2\boldsymbol{V}_1 - \boldsymbol{W}_1$, $\boldsymbol{T}_1 \equiv \boldsymbol{Y}_1 + \boldsymbol{Z}_1 \;(\mathrm{mod.}\,3)$. On the other hand, the expressions above for $y$ and $z$ give
\[
y \equiv \boldsymbol{T}_1^2\boldsymbol{Y}_1 - \boldsymbol{T}_1\boldsymbol{Z}_1^2 + \boldsymbol{Y}_1^2\boldsymbol{Z}_1, \qquad z \equiv \boldsymbol{T}_1^2\boldsymbol{Z}_1 - \boldsymbol{T}_1\boldsymbol{Y}_1^2 + \boldsymbol{Y}_1\boldsymbol{Z}_1^2 \;(\mathrm{mod.}\,3).
\]
If we now substitute for $\boldsymbol{T}_1$ in these expressions using $\boldsymbol{T}_1 \equiv \boldsymbol{Y}_1 + \boldsymbol{Z}_1 \;(\mathrm{mod.}\,3)$, we get the following:
\[
\boldsymbol{Y}_1^3 + 3\boldsymbol{Y}_1^2\boldsymbol{Z}_1 - \boldsymbol{Z}_1^3, \qquad \boldsymbol{Z}_1^3 + 3\boldsymbol{Y}_1\boldsymbol{Z}_1^2 - \boldsymbol{Y}_1^3.
\]
Since $\boldsymbol{Y}_1^3 \equiv \boldsymbol{Z}_1^3 \;(\mathrm{mod.}\,3)$, we see that $y$ and $z$, and therefore also $v$ and $w$, are indeed divisible by 3. To show the same thing for $u$, note that
\[
u^3 = 27^2 - pp_1y^3 - pp_2z^3 + 3upyz.
\]
Every term on the right side is divisible by 27, so $u^3$ is also divisible by 27, and hence $u$ by 3. Thus $\frac{1}{3}u$, $\frac{1}{3}v$, $\frac{1}{3}w$ are integers and give a solution of the equation $\varPhi = 27$. To avoid introducing too many new letters, let us once more denote these three integers simply by $u$, $v$, $w$.

We will now show how cubing this solution gives a new solution of the equation $\varPhi = 27$. If we cube the expression $\psi(u, v, w)$, we again get an expression of the form $\psi$ for which $\psi\psi'\psi'' = 27^3$; I claim that all three new variables are divisible by 9, so that we can divide by $9\pdot 9\pdot 9 = 27^2$ and indeed get a new solution of the equation $\varPhi = 27$. Once this claim is proved, it is clear that we can keep going in this way: from each solution already found we can always derive a new one by cubing, and so derive infinitely many solutions \Pg{28:307} of the equation $\varPhi = 27$. The values of the new variables are given by the formulas
\begin{align*}
u' &= u^3 + pp_1y^3 + pp_2z^3 + 6puyz = 27 + 9puyz,\\
y' &= v' + w'\varrho = 3(u^2y + p_2uz^2 + py^2z),\\
z' &= v' + w'\varrho^2 = 3(u^2z + p_1uy^2 + pyz^2).
\end{align*}
For $u'$ there is therefore nothing to prove, and for $y'$ and $z'$ we can at least see that they contain a factor 3. It remains to show that $\frac{1}{3}y' \equiv \frac{1}{3}z' \equiv 0 \;(\mathrm{mod.}\,3)$. But this becomes clear at once if we use the congruences $p \equiv 1$, $p_1 \equiv p_2 \equiv -1 \;(\mathrm{mod.}\,3)$, $u^3 \equiv u$, $y^3 \equiv z^3 \equiv v + w \;(\mathrm{mod.}\,3)$, together with the congruence that follows by combining them with the equation $\varPhi = 27$, namely $u \equiv y + z \;(\mathrm{mod.}\,3)$, and substitute them in the formulas for $\frac{1}{3}y'$ and $\frac{1}{3}z'$. The claim above is thus beyond doubt. In any case, the calculation just indicated is quite similar to the one already carried out above, and there is no need to repeat it.

All the solutions of the equation $\varPhi = 27$ that can be derived in this way from one another by repeated cubing are contained in the formula
\[
u + y\eta + z\vartheta = 3\left(\frac{\boldsymbol{U}_1 + \boldsymbol{Y}_1\eta + \boldsymbol{Z}_1\vartheta}{3\sqrt[3]{p}}\right)^{3^n}, \tag*{(3.)}
\]
where $\boldsymbol{U}_1$, $\boldsymbol{Y}_1$, $\boldsymbol{Z}_1$ have the same meaning as above, namely the values of the polynomials $\boldsymbol{U}$, $\boldsymbol{Y}$, $\boldsymbol{Z}$ from §~2 at $x = 1$, while $n$, the exponent of the exponent 3, runs through all positive integer values. As is clear from what we have proved, this formula always gives integer values for $u$, $y = v + w\varrho$, $z = v + w\varrho^2$, and thus also for $v$ and $w$. Of course, in using this formula, as always with formulas of this kind involving irrational expressions, we must compare corresponding terms in pairs, so that the formula implicitly represents \emph{three} equations. We must also remember the equations $\eta^3 = pp_1$, $\vartheta^3 = pp_2$, $\eta\vartheta = p$, $\eta^2 = p_1\vartheta$, $\vartheta^2 = p_2\eta$, which ensure that every expansion of this kind always reduces to three essentially different terms and no more.

It remains to show that all the solutions of the equation $\varPhi = 27$ contained in formula (3.) are different from one another. All we need for this is to prove that the expression $\dfrac{\boldsymbol{U}_1 + \boldsymbol{Y}_1\eta + \boldsymbol{Z}_1\vartheta}{3\sqrt[3]{p}}$, which is always real, has a value different from \emph{unity}; for different powers of a real expression different from unity are \Pg{28:308} always distinct. Let $\boldsymbol{U}_1 + \boldsymbol{Y}_1\eta + \boldsymbol{Z}_1\vartheta = \boldsymbol{A}$ for brevity, and let $\boldsymbol{B}$ and $\boldsymbol{C}$ be the \emph{corresponding}\footnote{Let the corresponding expressions of an expression of the form $u + y\eta + z\vartheta$ mean, once and for all, the expressions $u + y\varrho\eta + z\varrho^2\vartheta$, $u + y\varrho^2\eta + z\varrho\vartheta$, which come from it when we replace the cube roots $\eta$, $\vartheta$ by the other ones whose product is again real and $= p$. Note that if $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ are corresponding expressions, and so are $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$, and $\boldsymbol{A} = \boldsymbol{A}'$, then necessarily $\boldsymbol{B} = \boldsymbol{B}'$, $\boldsymbol{C} = \boldsymbol{C}'$, as follows at once from (I.), provided the variables are rational, as they always are in these investigations. These two derived relations are called the \emph{corresponding} relations.} expressions of $\boldsymbol{A}$. If, contrary to the assumption, we had $\boldsymbol{A} = 3\sqrt[3]{p}$, then we would also have $\boldsymbol{A}^3 = 27p$. On the other hand, $\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}$ is likewise $= 27p$ (2.), so $\boldsymbol{A}^2 = \boldsymbol{B}\boldsymbol{C}$, and hence also $\boldsymbol{B}^2 = \boldsymbol{A}\boldsymbol{C}$, $\boldsymbol{C}^2 = \boldsymbol{A}\boldsymbol{B}$, which are the corresponding relations. From this we get
\[ \boldsymbol{A}^4 = \boldsymbol{B}^2\boldsymbol{C}^2 = \boldsymbol{A}\boldsymbol{C}^3, \qquad \boldsymbol{A}^8 = \boldsymbol{A}^2\boldsymbol{C}^6 = \boldsymbol{A}^5\boldsymbol{B}^3, \]
and hence $\boldsymbol{A}^3 = \boldsymbol{B}^3$. But since $\boldsymbol{A}$ and $\boldsymbol{B}$ are real, this gives $\boldsymbol{A} = \boldsymbol{B}$, and then, since $\boldsymbol{A}^2 = \boldsymbol{B}\boldsymbol{C}$, also $\boldsymbol{A} = \boldsymbol{C}$. Adding the three equations $\boldsymbol{A} = \boldsymbol{A}$, $\boldsymbol{A} = \boldsymbol{B}$, $\boldsymbol{A} = \boldsymbol{C}$ gives $3\boldsymbol{A} = 3\boldsymbol{U}_1$, $\boldsymbol{A} = \boldsymbol{U}_1$, so $\boldsymbol{A}$ would be rational, contrary to what we proved above. Formula (3.) really does, then, give all distinct solutions.

III. We showed in the preceding part that the equation $\varPhi = 27$ always has infinitely many solutions. Let us now see how to derive solutions of the equation $\varPhi = 1$ from them. We will say for brevity that two complex expressions such as $u + y\eta + z\vartheta$, $u' + y'\eta + z'\vartheta$ are congruent modulo $\mu$ if all three congruences $u \equiv u'$, $y \equiv y'$, $z \equiv z' \;(\mathrm{mod.}\,\mu)$ hold at the same time; otherwise they are called incongruent. Since, when the modulus is set $= 27$, there can be only $27^3$ complex expressions incongruent modulo it, any $27^3 + 1$ such expressions must include at least two that are congruent. So if we take from formula (3.), which gives infinitely many distinct solutions of the equation $\varPhi = 27$, just $27^3 + 1$ such solutions, we are sure to find among them two congruent ones, $\boldsymbol{P} \equiv \boldsymbol{Q} \;(\mathrm{mod.}\,27)$. Let $\boldsymbol{P}'$, $\boldsymbol{P}''$ be the expressions corresponding to $\boldsymbol{P}$ and $\boldsymbol{Q}'$, $\boldsymbol{Q}''$ those corresponding to $\boldsymbol{Q}$; if we then multiply both sides of the congruence just written by $\boldsymbol{Q}'\boldsymbol{Q}''$, we have
\[ \boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}'' \equiv \boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}'' \;(\mathrm{mod.}\,27). \]
But $\boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}'' = 27$, so $\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}'' \equiv 0 \;(\mathrm{mod.}\,27)$; therefore the three variables in the expression $\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}''$ are divisible by 27. We \Pg{28:309} therefore get, on dividing by 27, in the expression
\[ \frac{\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}''}{27} = u + y\eta + z\vartheta = \frac{\boldsymbol{P}}{\boldsymbol{Q}} \]
a solution of the equation $\varPhi = 1$. Indeed, $u$ is a real integer, $y$, $z$ are conjugate complex integers, and on the other hand the expressions corresponding to $\frac{\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}''}{27}$ are the following: $\frac{\boldsymbol{P}'\boldsymbol{Q}''\boldsymbol{Q}}{27}$, $\frac{\boldsymbol{P}''\boldsymbol{Q}\boldsymbol{Q}'}{27}$, and the product of all three is $= \frac{\boldsymbol{P}\boldsymbol{P}'\boldsymbol{P}''\pdot \boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}''\pdot \boldsymbol{Q}\boldsymbol{Q}'\boldsymbol{Q}''}{27^3} = 1$, as we set out to prove. But this solution must also be irrational; otherwise we would have $\frac{\boldsymbol{P}\boldsymbol{Q}'\boldsymbol{Q}''}{27} = 1$, that is, $\frac{\boldsymbol{P}}{\boldsymbol{Q}} = 1$, $\boldsymbol{P} = \boldsymbol{Q}$, and the two solutions $\boldsymbol{P}$ and $\boldsymbol{Q}$ would not be distinct, as we assumed they were.

IV. Now that we have convinced ourselves in this way that the equation $\varPhi = 1$ can always be solved in real integers $u$, $v$, $w$ for which the three linear factors of $\varPhi$ take irrational values, we come to the much harder investigation of how actually to give all the solutions and arrange them suitably. The \emph{Pell} equation is so far the only example of such an arrangement of infinitely many solutions. But our equation, though very similar to it in several respects, shows so little analogy here that, despite the great simplicity and elegance of the result, as you will see, it was only after many laborious attempts that I managed to discover the law.

If $u$, $v$, $w$ is any solution of the equation $\varPhi = 1$ for which the first linear factor $\boldsymbol{A} = u + (v + w\varrho)\eta + (v + w\varrho^2)\vartheta$ has an irrational value, and $\boldsymbol{B}$ and $\boldsymbol{C}$ are the factors corresponding to $\boldsymbol{A}$, then I claim that no integer power of $\boldsymbol{A}$ can ever equal any integer power of $\boldsymbol{B}$; that is, the equation $\boldsymbol{A}^m = \boldsymbol{B}^n$ can never be satisfied by any positive or negative integer values of $m$ and $n$ ($m = n = 0$ excluded). For if, contrary to the claim, an equation of this form really did hold, there would be only two possible cases. Either we have $m = n$, so $\boldsymbol{A}^m = \boldsymbol{B}^m$, and therefore also the corresponding relations $\boldsymbol{B}^m = \boldsymbol{C}^m$, $\boldsymbol{C}^m = \boldsymbol{A}^m$, that is, $\boldsymbol{A}^m = \boldsymbol{B}^m = \boldsymbol{C}^m$; but since we also have $\boldsymbol{A}^m \boldsymbol{B}^m \boldsymbol{C}^m = 1$, this would give $\boldsymbol{A}^m = 1$, $\boldsymbol{A} = 1$, and $\boldsymbol{A}$ would be rational\Sic{144}, against our assumption. Or $m$ and $n$ are different. From $\boldsymbol{A}^m = \boldsymbol{B}^n$ follow the corresponding relations $\boldsymbol{B}^m = \boldsymbol{C}^n$, $\boldsymbol{C}^m = \boldsymbol{A}^n$; raising the \Pg{28:310} first of these three equations to the power $m^2$ and using the second and third gives
\[ \boldsymbol{A}^{m^3} = \boldsymbol{B}^{m^2 n} = \boldsymbol{C}^{mn^2} = \boldsymbol{A}^{n^3}, \qquad \mathrm{thus} \qquad \boldsymbol{A}^{m^3} = \boldsymbol{A}^{n^3}, \]
which is plainly impossible, since $\boldsymbol{A}$ is real and different from unity, so two different powers of $\boldsymbol{A}$, namely the $m^3$th and the $n^3$th, cannot be equal. Since neither case can occur, the claim is proved. --- In what follows we will often speak of the natural logarithm of the \emph{absolute} value of a real expression. For this purpose we will use the sign $\mathrm{Log}$, so that for any real value $k$, we have $\mathrm{Log}\,k = \log k$ if $k$ is positive, and $\mathrm{Log}\,k = \log(-k)$ if $k$ is negative, or, if you like, in every case $\mathrm{Log}\,k = \frac{1}{2}\log(k^2) = \log(+\sqrt{k^2})$. We have already seen in (I.) that every solution $u$, $v$, $w$ of the equation $\varPhi = 1$ is completely determined by the value of $\boldsymbol{A}$; but it is just as fully determined by the value of $\mathrm{Log}\,\boldsymbol{A}$. For $\mathrm{Log}\,\boldsymbol{A}$ determines $\boldsymbol{A}$ except that its sign could be in doubt; yet of the two linear factors $\pm \boldsymbol{A}$ only one can satisfy the equation, while the other, for which the variables $u$, $v$, $w$ go over into $-u$, $-v$, $-w$, satisfies the equation $\varPhi = -1$, so the sign of $\boldsymbol{A}$ is completely determined as well.

For all solutions of our equation except the single one $u = 1$, $v = w = 0$, the value of $\frac{\mathrm{Log}\,\boldsymbol{A}}{\mathrm{Log}\,\boldsymbol{B}}$ is necessarily irrational. For if $\frac{\mathrm{Log}\,\boldsymbol{A}}{\mathrm{Log}\,\boldsymbol{B}} = \frac{n}{m}$, where $m$ and $n$ are integers, then $m\,\mathrm{Log}\,\boldsymbol{A} = n\,\mathrm{Log}\,\boldsymbol{B}$; passing from logarithms to numbers, we would therefore have $(\pm \boldsymbol{A})^m = (\pm \boldsymbol{B})^n$ and $\boldsymbol{A}^{2m} = \boldsymbol{B}^{2n}$, contrary to what we proved above, that no power of $\boldsymbol{A}$ can be equal to a power of $\boldsymbol{B}$. It follows immediately, by a well-known and important theorem on which \emph{Jacobi} also based his investigations of multiple periodicity, that there are always infinitely many pairs of integers $m$ and $n$ for which the absolute value of the expression
\[ m\,\mathrm{Log}\,\boldsymbol{A} + n\,\mathrm{Log}\,\boldsymbol{B} = \mathrm{Log}\,\boldsymbol{B}\Sic{145}\left(m\frac{\mathrm{Log}\,\boldsymbol{A}}{\mathrm{Log}\,\boldsymbol{B}} + n\right) \]
lies below any given positive bound $\varepsilon$, however small. We can now prove the theorem:

\emph{There are always infinitely many solutions of our equation for which the absolute value of the first linear factor of $\varPhi$ comes as close to unity as we please.}

\leavevmode \Pg{28:311} Indeed, let $\boldsymbol{A}$ be the value of the first linear factor for any (irrational) solution of our equation that we already know, and let $\boldsymbol{B}$ and $\boldsymbol{C}$ be the other two linear factors. If we set $\boldsymbol{A}' = \boldsymbol{A}^m \boldsymbol{B}^n$, then $\boldsymbol{A}'$ gives solutions of our equation for all integer values of $m$ and $n$. For positive values of $m$ and $n$ this is clear in itself, and for negative values of the exponents we need only replace $\frac{1}{\boldsymbol{A}}$, $\frac{1}{\boldsymbol{B}}$ by $\boldsymbol{B}\boldsymbol{C}$, $\boldsymbol{A}\boldsymbol{C}$, respectively. Now $\mathrm{Log}\,\boldsymbol{A}' = m\,\mathrm{Log}\,\boldsymbol{A} + n\,\mathrm{Log}\,\boldsymbol{B}$, so we can choose $m$ and $n$ in infinitely many ways so as to have, in absolute value, $\mathrm{Log}\,\boldsymbol{A}' < \varepsilon$. Consequently for infinitely many solutions we can bring the absolute value of $\mathrm{Log}\,\boldsymbol{A}'$ as close to zero as we please, and thus bring the absolute value of $\boldsymbol{A}'$ as close to unity as we please.

\emph{On the other hand, there are only finitely many solutions, or perhaps none at all, for which both conditions} $\pm\,\mathrm{Log}\,\boldsymbol{A} < \varepsilon$, $\pm\,\mathrm{Log}\,\boldsymbol{B} < \varepsilon'$ \emph{hold at the same time, where} $\varepsilon$ \emph{and} $\varepsilon'$ \emph{are any two given positive constants.}

This can of course be shown easily by analysis, by giving bounds for the variables $u$, $v$, $w$ themselves that correspond to the conditions we have imposed; but the point is clearest if we look at it geometrically. Indeed, if we express all points in space in rectangular coordinates $u$, $v$, $w$, and regard $\boldsymbol{A}$, $\boldsymbol{B}$, as well as $\varPhi$, as functions of them, then the simplest theorems of analytic geometry show that all points in space for which the two inequalities stated above and the third, $0 < \varPhi \leqq 1$, hold form a completely bounded solid enclosed on all sides. If we divide infinite space by equally spaced planes parallel to the axes into equal cubes of side $= 1$, the vertices of the cubes correspond to integer values of $u$, $v$, $w$; but there can plainly be only a \emph{finite} number of cube vertices inside the bounded solid and on the portion of the surface $\varPhi = 1$ that bounds it. So our claim is beyond doubt.

\emph{Consequently there are only finitely many solutions for which}\NoteText{By the norm of a complex expression $\mu + \nu i$, $\boldsymbol{N}(\mu + \nu i)$, we always mean the expression $(\mu + \nu i)(\mu - \nu i) = \mu^2 + \nu^2$ when $\mu$ and $\nu$ are real.}
\[
\tag*{(4.)} \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) < \varepsilon \quad \textit{holds}.\NoteMark
\]

\leavevmode \Pg{28:312} For condition (4.) is equivalent to $(2\,\mathrm{Log}\,\boldsymbol{A} + \mathrm{Log}\,\boldsymbol{B})^2 + 3(\mathrm{Log}\,\boldsymbol{B})^2 < 4\varepsilon$, or equally to $(2\,\mathrm{Log}\,\boldsymbol{B} + \mathrm{Log}\,\boldsymbol{A})^2 + 3(\mathrm{Log}\,\boldsymbol{A})^2 < 4\varepsilon$, which imply the following two inequalities: $(\mathrm{Log}\,\boldsymbol{B})^2 < \frac{4}{3}\varepsilon$, $(\mathrm{Log}\,\boldsymbol{A})^2 < \frac{4}{3}\varepsilon$. This brings us back to the previous theorem.

If, then, we let the positive constant $\varepsilon$ decrease continuously, we must eventually reach a value of $\varepsilon$ so small that there is no irrational solution at all of the equation $\varPhi = 1$ for which condition (4.) is satisfied. If we then increase $\varepsilon$ again continuously from such a value, we must eventually reach a solution for which precisely $\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) = \varepsilon$, with no other solution satisfying condition (4.) corresponding to this completely determined value of $\varepsilon$, which we denote by $\sigma$. There may be several solutions for which
\[ \tag*{(5.)} \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) = \sigma, \]
but at least this shows that apart from the solution $u = 1$, $v = w = 0$, which we always exclude from consideration, there is no other for which
\[ \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) < \sigma. \]

All solutions corresponding to the \emph{minimum} of $\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$, that is, those satisfying equation (5.), are called \emph{fundamental solutions} of the equation $\varPhi = 1$.

V. If $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ are the three linear factors of $\varPhi$ corresponding to an arbitrary but fixed \emph{fundamental solution}, I claim that all possible solutions of our equation are contained in the formula
\[ \tag*{(6.)} u + (v + w\varrho)\eta + (v + w\varrho^2)\vartheta = \boldsymbol{A}' = \boldsymbol{A}^m\boldsymbol{B}^n, \]
where $m$, $n$ must take all possible positive and negative integer values and zero.

First, all the values of $u$, $v$, $w$ that formula (6.) gives really are solutions of the equation $\varPhi = 1$; for on the one hand the formula gives only integer values for the variables, and on the other hand the linear factors corresponding to $\boldsymbol{A}'$ are
\[ \boldsymbol{B}' = \boldsymbol{B}^m\boldsymbol{C}^n, \qquad \boldsymbol{C}' = \boldsymbol{C}^m\boldsymbol{A}^n, \]
so the product of all three is
\[ \boldsymbol{A}'\boldsymbol{B}'\boldsymbol{C}' = (\boldsymbol{A}\boldsymbol{B}\boldsymbol{C})^{m+n} = 1. \]

Second, different values of the exponents give different solutions. For the assumption $\boldsymbol{A}^m\boldsymbol{B}^n = \boldsymbol{A}^{m'}\boldsymbol{B}^{n'}$ implies $\boldsymbol{A}^{m-m'} = \boldsymbol{B}^{n'-n}$, \Pg{28:313} which, by what we already proved in (IV.), cannot hold unless $m - m' = 0$, $n' - n = 0$, and therefore $m = m'$, $n = n'$, that is, unless the exponents agree.

For all solutions given by formula (6.) we have
\[ \boldsymbol{A}' = \boldsymbol{A}^m \boldsymbol{B}^n, \qquad \boldsymbol{B}' = \boldsymbol{B}^m \boldsymbol{C}^n = \frac{\boldsymbol{B}^m}{\boldsymbol{A}^n \boldsymbol{B}^n} = \boldsymbol{A}^{-n} \boldsymbol{B}^{m-n}, \]
and hence
\[ \mathrm{Log}\,\boldsymbol{A}' = m\,\mathrm{Log}\,\boldsymbol{A} + n\,\mathrm{Log}\,\boldsymbol{B}, \qquad \mathrm{Log}\,\boldsymbol{B}' = -n\,\mathrm{Log}\,\boldsymbol{A} + (m - n)\,\mathrm{Log}\,\boldsymbol{B}. \tag*{(7.)} \]
Combining these two equations gives the remarkable formula
\[ \mathrm{Log}\,\boldsymbol{A}' - \varrho\,\mathrm{Log}\,\boldsymbol{B}' = (m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}). \tag*{(8.)} \]
Thus all the values of $\mathrm{Log}\,\boldsymbol{A}' - \varrho\,\mathrm{Log}\,\boldsymbol{B}'$ come from the single value $\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}$ that corresponds to the fundamental solution and hence to the minimum: they are \emph{found by multiplying it by all possible complex integers $m + n\varrho$.} For brevity, for each solution we will call the expression $\mathrm{Log}\,\boldsymbol{A}' - \varrho\,\mathrm{Log}\,\boldsymbol{B}'$ the \emph{regulator}.

Equation (8.) is a necessary consequence of equation (6.); but conversely (6.) is also a necessary consequence of (8.). For since $\mathrm{Log}\,\boldsymbol{A}'$ and $\mathrm{Log}\,\boldsymbol{B}'$ are real, equation (8.) splits into \emph{two} equations, which are exactly equations (7.), and the first of these in turn is just another form of equation (6.). So if we want to show, as is now all that remains, that there are no other solutions of the equation $\varPhi = 1$ than those contained in (6.), we can reduce this at once to another problem: proving that the regulator of every solution has the form $(m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$.

Let $a, b, c$ be the linear factors corresponding to any solution we have found, however we found it. If we set
\[ a' = a\boldsymbol{A}^m \boldsymbol{B}^n, \qquad b' = b\boldsymbol{B}^m \boldsymbol{C}^n, \qquad c' = c\boldsymbol{C}^m \boldsymbol{A}^n, \]
then $a', b', c'$ are the corresponding linear factors for as many new solutions as there are integer choices for the exponents $m, n$. From $a' = a\boldsymbol{A}^m \boldsymbol{B}^n$, $b' = b\boldsymbol{B}^m \boldsymbol{C}^n = b\boldsymbol{A}^{-n} \boldsymbol{B}^{m-n}$ it follows that
\begin{align*}
\mathrm{Log}\,a' &= \mathrm{Log}\,a + m\,\mathrm{Log}\,\boldsymbol{A} + n\,\mathrm{Log}\,\boldsymbol{B} \quad \mathrm{and} \\
\mathrm{Log}\,b' &= \mathrm{Log}\,b - n\,\mathrm{Log}\,\boldsymbol{A} + (m - n)\,\mathrm{Log}\,\boldsymbol{B}.
\end{align*}
So we can express the regulator of all these new solutions as follows:
\[ \mathrm{Log}\,a' - \varrho\,\mathrm{Log}\,b' = \mathrm{Log}\,a - \varrho\,\mathrm{Log}\,b + (m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}), \]
\Pg{28:314} from which
\[ \tag*{9.} \frac{\mathrm{Log}\,a' - \varrho\,\mathrm{Log}\,b'}{\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}} = \frac{\mathrm{Log}\,a - \varrho\,\mathrm{Log}\,b}{\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}} + m + n\varrho \quad \text{follows.} \]

Now there are two possible cases: either the quotient $\frac{\mathrm{Log}\,a - \varrho\,\mathrm{Log}\,b}{\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}}$, which we set $= \alpha + \beta\varrho$, is equal to a complex \emph{integer}, or it is not. The first case is the one we claim. In the second case we can always choose integers $m$ and $n$ so that the absolute values of the two real numbers $\alpha + m$ and $\beta + n$ are below the bound $\frac{1}{2}$; that is, so that the absolute values of the real part and of the coefficient of $\varrho$ in expression (9.) are both below the bound $\frac{1}{2}$, without both parts being zero, since $\alpha$ and $\beta$ are not both integers. For such values of $m$ and $n$ the norm of expression (9.) will be $\leqq \frac{3}{4}$, but $> 0$. In this second case there would therefore be a solution for which the norm of the regulator is
\[ > 0 \text{ and at the same time } \leqq \frac{3}{4}\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) \text{.} \]
This is plainly impossible and contradicts the definition of a fundamental solution, which was to be precisely the one for which the norm of the regulator is a minimum. Since the second case cannot occur, the claim is proved.

As an application of the result we have just found, let us look for all the fundamental solutions. Fundamental solutions are all those for which the norm of the regulator is $= \sigma$. Since all regulators are contained in the formula $(m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$, we must set $\boldsymbol{N}(m + n\varrho)\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) = \sigma$; but $\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$ is itself $= \sigma$, so we must set $\boldsymbol{N}(m + n\varrho) = 1$. Thus for $m + n\varrho$ we must take all the complex units, which gives the following six systems of values for $m$ and $n$: $1, 0$; $0, 1$; $-1, -1$; $-1, 0$; $0, -1$; $1, 1$. So there are exactly \emph{six} fundamental solutions: those for which the first linear factor of $\varPhi$ has the following values:
\begin{gather*}
\boldsymbol{A}, \quad \boldsymbol{B}, \quad \boldsymbol{A}^{-1}\boldsymbol{B}^{-1}, \\
\boldsymbol{A}^{-1}, \quad \boldsymbol{B}^{-1}, \quad \boldsymbol{A}\boldsymbol{B},
\end{gather*}
or, what is the same thing, the following:
\begin{gather*}
\boldsymbol{A}, \quad \boldsymbol{B}, \quad \boldsymbol{C}, \\
\frac{1}{\boldsymbol{A}}, \quad \frac{1}{\boldsymbol{B}}, \quad \frac{1}{\boldsymbol{C}}.
\end{gather*}

The result of the whole investigation can be stated as follows:

\par\Needspace{5\baselineskip}%
\Pg{28:315}%
\Keep\Sub{Theorem 4.}

\emph{``The equation $\varPhi = 1$ always has six fundamental solutions, three at a time arising from a mere cyclic permutation of the corresponding linear factors $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, and making the norm of the regulator $\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$ a minimum $\sigma > 0$. If, for one of these fundamental solutions, $\boldsymbol{A}$ and $\boldsymbol{B}$ are two corresponding linear factors, then the formula $\boldsymbol{A}^m \boldsymbol{B}^n$, or the formula $(m + n\varrho)(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$, gives all solutions of the equation $\varPhi = 1$.''}

It would still remain to give a simple algorithm by which one could easily determine a fundamental solution of the equation $\varPhi = 1$ for every value of $p$. But since this question is of less interest for the theory, and the method we have found still leaves much to be desired in practice, we will leave the solution of this problem for another occasion and be content here to have shown the possibility and existence of fundamental solutions. (Cf.~§~9 at the end.)

\par\Needspace{10\baselineskip}%
\Sub{On associated forms.}

\Keep\Sec{§~5.}{§ 5}

I. The most important properties of the form $\varPhi$ cannot be fully understood and rigorously proved unless we bring in a whole domain of new forms and consider them together with the form $\varPhi$. If we apply to the form $\varPhi$, whose three linear factors we denote by $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, a substitution of the form
\[
\tag*{(1.)}
\left\{\begin{array}{rcl}
u & = & \alpha\mathfrak{u} + \alpha'\mathfrak{v} + \alpha''\mathfrak{w}, \\
v & = & \beta\mathfrak{u} + \beta'\mathfrak{v} + \beta''\mathfrak{w}, \\
w & = & \gamma\mathfrak{u} + \gamma'\mathfrak{v} + \gamma''\mathfrak{w},
\end{array}\right.
\qquad
\left\{\begin{array}{l}
\alpha,\ \alpha',\ \alpha'' \\
\beta,\ \beta',\ \beta'' \\
\gamma,\ \gamma',\ \gamma''
\end{array}\right\},
\]
whose coefficients are real integers and whose determinant is
\[
\tag*{(2.)}
\alpha\beta'\gamma'' - \alpha\beta''\gamma' + \alpha'\beta''\gamma - \alpha'\beta\gamma'' + \alpha''\beta\gamma' - \alpha''\beta'\gamma = \varDelta,
\]
then the form $\varPhi$ goes over into a new cubic form in the three variables $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$, with integer coefficients, all divisible by 3 except those of $\mathfrak{u}^3$, $\mathfrak{v}^3$, $\mathfrak{w}^3$. Under this substitution the linear factor $\boldsymbol{A}$ goes over into
\begin{align*}
\tag*{(3.)}
& \{\alpha + (\beta + \gamma\varrho)\eta + (\beta + \gamma\varrho^2)\vartheta\}\mathfrak{u} + \{\alpha' + (\beta' + \gamma'\varrho)\eta + (\beta' + \gamma'\varrho^2)\vartheta\}\mathfrak{v} \\
& \qquad + \{\alpha'' + (\beta'' + \gamma''\varrho)\eta + (\beta'' + \gamma''\varrho^2)\vartheta\}\mathfrak{w} = \mathfrak{A},
\end{align*}
\Pg{28:316} while the other two linear factors $\boldsymbol{B}$, $\boldsymbol{C}$ become the expressions corresponding to $\mathfrak{A}$, which we denote by $\mathfrak{B}$, $\mathfrak{C}$. For brevity, set
\begin{align*}
\alpha + (\beta + \gamma\varrho)\eta + (\beta + \gamma\varrho^2)\vartheta &= \boldsymbol{P},\\
\alpha + (\beta + \gamma\varrho)\varrho\eta + (\beta + \gamma\varrho^2)\varrho^2\vartheta &= \boldsymbol{Q},\\
\alpha + (\beta + \gamma\varrho)\varrho^2\eta + (\beta + \gamma\varrho^2)\varrho\vartheta &= \boldsymbol{R},
\end{align*}
set $\boldsymbol{PQR}$, which is a real integer, $= a$, and multiply $\mathfrak{A}$ by $\boldsymbol{QR}$, $\mathfrak{B}$ by $\boldsymbol{PR}$, and $\mathfrak{C}$ by $\boldsymbol{PQ}$. Then the three products $\boldsymbol{QR}\mathfrak{A}$, $\boldsymbol{PR}\mathfrak{B}$, $\boldsymbol{PQ}\mathfrak{C}$ take the forms
\[
\left\{\begin{array}{l}
\boldsymbol{QR}\mathfrak{A} = a\mathfrak{u} + \{b + (c + d\varrho)\eta + (c + d\varrho^2)\vartheta\}\mathfrak{v} + \{b' + (c' + d'\varrho)\eta + (c' + d'\varrho^2)\vartheta\}\mathfrak{w},\\
\boldsymbol{PR}\mathfrak{B} = a\mathfrak{u} + \{b + (c + d\varrho)\varrho\eta + (c + d\varrho^2)\varrho^2\vartheta\}\mathfrak{v} + \{b' + (c' + d'\varrho)\varrho\eta + (c' + d'\varrho^2)\varrho^2\vartheta\}\mathfrak{w},\\
\boldsymbol{PQ}\mathfrak{C} = a\mathfrak{u} + \{b + (c + d\varrho)\varrho^2\eta + (c + d\varrho^2)\varrho\vartheta\}\mathfrak{v} + \{b' + (c' + d'\varrho)\varrho^2\eta + (c' + d'\varrho^2)\varrho\vartheta\}\mathfrak{w},
\end{array}\right. \tag*{(4.)}
\]
so that the new form $\boldsymbol{F}$ into which $\varPhi$ goes over can be written as follows:
\begin{gather*}
\frac{1}{a^2}\left(a\mathfrak{u} + \{b + (c + d\varrho)\eta + (c + d\varrho^2)\vartheta\}\mathfrak{v} + \{b' + (c' + d'\varrho)\eta + (c' + d'\varrho^2)\vartheta\}\mathfrak{w}\right) \tag*{(5.)}\\
(\mathrm{etc.})\,(\mathrm{etc.}),
\end{gather*}
namely as the product of the three expressions on the right in (4.), divided by $a^2$. The letters
\[
a,\ b,\ c,\ d,\ b',\ c',\ d' \tag*{($5\textsuperscript{a}$.)}
\]
denote real integers. Let us see what properties these integers (5\textsuperscript{a}.) have. First, if we expand the product of the three factors in parentheses in (5.) and arrange it by powers and products of the variables $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$, we see that every coefficient will be divisible by $a^2$. For if we actually divide each coefficient by $a^2$, we get exactly the form $\boldsymbol{F}$, which plainly has integer coefficients. If we look on the expressions for $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ as a linear system of equations in the unknowns $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$ ($\boldsymbol{S}$.), this system is plainly composed of the system
\[
\left\{\begin{array}{rcl}
\boldsymbol{A} &=& u + (v + w\varrho)\eta + (v + w\varrho^2)\vartheta,\\
\boldsymbol{B} &=& u + (v + w\varrho)\varrho\eta + (v + w\varrho^2)\varrho^2\vartheta,\\
\boldsymbol{C} &=& u + (v + w\varrho)\varrho^2\eta + (v + w\varrho^2)\varrho\vartheta
\end{array}\right. \tag*{(6.)}
\]
and of system (1.). System (6.) can in turn be viewed as composed of the two systems
\[
\left.\begin{array}{rcl}
\boldsymbol{A} &=& u + \eta y + \vartheta z,\\
\boldsymbol{B} &=& u + \varrho\eta y + \varrho^2\vartheta z,\\
\boldsymbol{C} &=& u + \varrho^2\eta y + \varrho\vartheta z,
\end{array}\right\}
\;\mathrm{and}\;
\left\{\begin{array}{rcl}
u &=& u,\\
y &=& v + w\varrho,\\
z &=& v + w\varrho^2,
\end{array}\right.
\]
\Pg{28:317} that is, of the two systems
\[ \left\{\begin{array}{lll} 1, & \eta, & \vartheta \\ 1, & \varrho\eta, & \varrho^2\vartheta \\ 1, & \varrho^2\eta, & \varrho\vartheta \end{array}\right\} \qquad \mathrm{and} \qquad (8.) \quad \left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & 1, & \varrho \\ 0, & 1, & \varrho^2 \end{array}\right\}. \tag*{(7.)} \]

By a familiar theorem, the \emph{determinant} of the system (\emph{S}.) is therefore the product of the three determinants of the three systems (7.), (8.), and (1.). The determinant of (7.) is obviously $= \eta\vartheta(\varrho^2 - \varrho + \varrho^2 - \varrho + \varrho^2 - \varrho) = 3p(\varrho^2 - \varrho)$; that of (8.) is $= \varrho^2 - \varrho$, and that of (1.) is $= \varDelta$. Thus the determinant of the system (\emph{S}.) is $= -9p\varDelta$, and hence the determinant of the system (4.) is $= -9a^2p\varDelta$, since (4.) is formed from (\emph{S}.) by multiplying its three rows by $\boldsymbol{QR}$, $\boldsymbol{PR}$, $\boldsymbol{PQ}$ in that order.

But we can also think of the system (4.) as formed in quite a different way, by composing (7.), (8.), and
\[ \left\{\begin{array}{lll} a, & b, & b' \\ 0, & c, & c' \\ 0, & d, & d' \end{array}\right\}. \tag*{(9.)} \]
Since the determinant of this last system is obviously $= a(cd' - c'd)$, we also find for the determinant of the system (4.) the value
\[ = -9ap(cd' - c'd). \]
Comparing this expression with the one we found before for the same determinant gives
\[ cd' - c'd = a\varDelta. \tag*{(10.)} \]
So this equation is always satisfied by the integers $c$, $c'$, $d$, $d'$ that occur in the linear factors of the new form. In particular, if $\varDelta = 1$, the inverse system of (1.), which expresses the new variables in terms of the old, also has integer coefficients; for this inverse system is then
\[ \left\{\begin{array}{lll} \beta'\gamma'' - \beta''\gamma', & \alpha''\gamma' - \alpha'\gamma'', & \alpha'\beta'' - \alpha''\beta' \\ \beta''\gamma\Sic{147} - \beta\gamma'', & \alpha\gamma'' - \alpha''\gamma, & \alpha''\beta - \alpha\beta'' \\ \beta\gamma' - \beta'\gamma, & \alpha'\gamma - \alpha\gamma', & \alpha\beta' - \alpha'\beta \end{array}\right\}, \]
and with it we can transform the form $\boldsymbol{F}$ back into the form $\varPhi$. In this case we call the two forms $\varPhi$ and $\boldsymbol{F}$ \emph{equivalent}, and we have simply
\[ cd' - c'd = a. \tag*{(11.)} \]

II. If we bring together all the properties developed in (I.) of the forms equivalent to the form $\varPhi$, and set aside only \Pg{28:318} the fact that these forms came from $\varPhi$ by a substitution (1.), we arrive at the following definition of the forms we call \emph{forms associated with the form} $\varPhi$.

\Sub{Definition.}

\emph{``Any homogeneous polynomial of the third degree in three variables $u$, $v$, $w$ whose real integer coefficients have no common divisor, which has the form}
\[ au^3+3bu^2v+3b'u^2w+3kuv^2+3k'uvw+3k''uw^2+lv^3+3l'v^2w+3l''vw^2+l'''w^3 \]
\emph{and which, when multiplied by $a^2$, the square of its first coefficient, can be written as a product of three corresponding linear factors, as follows:}
\begingroup\medmuskip=1.5mu\begin{gather*}
au+\{b+(c+d\varrho)\sqrt[3]{(pp_1)}+(c+d\varrho^2)\sqrt[3]{(pp_2)}\}v+\{b'+(c'+d'\varrho)\sqrt[3]{(pp_1)}+(c'+d'\varrho^2)\sqrt[3]{(pp_2)}\}w,\\
au+\{b+(c+d\varrho)\varrho\sqrt[3]{(pp_1)}+(c+d\varrho^2)\varrho^2\sqrt[3]{(pp_2)}\}v+\{b'+(c'+d'\varrho)\varrho\sqrt[3]{(pp_1)}+(c'+d'\varrho^2)\varrho^2\sqrt[3]{(pp_2)}\}w,\\
au+\{b+(c+d\varrho)\varrho^2\sqrt[3]{(pp_1)}+(c+d\varrho^2)\varrho\sqrt[3]{(pp_2)}\}v+\{b'+(c'+d'\varrho)\varrho^2\sqrt[3]{(pp_1)}+(c'+d'\varrho^2)\varrho\sqrt[3]{(pp_2)}\}w
\end{gather*}\endgroup
\emph{in which $a$, $b$, $c$, $d$, $b'$, $c'$, $d'$ are real integers satisfying the condition}
\[ cd'-c'd = a \tag*{(11.)} \]
\emph{is called an \textit{associated form} of $\varPhi$.''}

\emph{``Any two homogeneous polynomials of the third degree in 3 variables with integer coefficients are called \textit{equivalent} if one can pass from one to the other by a substitution} (1.) \emph{whose determinant $\varDelta$ is equal to the unit $= +1$. This relation is always mutual.''}

Note that the linear system that expresses the linear factors of an associated form in terms of its variables can be regarded as composed of the following three systems:
\[ \left\{\begin{array}{lll} 1, & \eta, & \vartheta \\ 1, & \varrho\eta, & \varrho^2\vartheta \\ 1, & \varrho^2\eta, & \varrho\vartheta \end{array}\right\}, \qquad \left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & 1, & \varrho \\ 0, & 1, & \varrho^2 \end{array}\right\} \qquad \mathrm{and} \qquad \left\{\begin{array}{lll} a, & b, & b' \\ 0, & c, & c' \\ 0, & d, & d' \end{array}\right\}, \]
where we have again written $\sqrt[3]{(pp_1)}=\eta$, $\sqrt[3]{(pp_2)}=\vartheta$ for short, and where $\eta\vartheta=p$ is always assumed. The determinant of the third system is
\[ = a(cd'-c'd) = a^2. \]

Any form associated with the form $\varPhi$,
\[ \boldsymbol{F} = au^3+3bu^2v+3b'u^2w+3kuv^2+3k'uvw+3k''uw^2+lv^3+3l'v^2w+3l''vw^2+l'''w^3 \]
can be put in the form \Pg{28:319}
\[ \boldsymbol{F} = \frac{1}{a^2}\{au + \lambda'v + \lambda''w\}\{au + \mu'v + \mu''w\}\{au + \nu'v + \nu''w\} \]
where
\begin{gather*}
\begin{aligned}
\lambda' &= b + e\eta + f\vartheta, & \qquad \lambda'' &= b' + e'\eta + f'\vartheta,\\
\mu' &= b + e\varrho\eta + f\varrho^2\vartheta, & \qquad \mu'' &= b' + e'\varrho\eta + f'\varrho^2\vartheta,\\
\nu' &= b + e\varrho^2\eta + f\varrho\vartheta, & \qquad \nu'' &= b' + e'\varrho^2\eta + f'\varrho\vartheta,
\end{aligned}\\
e = c + d\varrho; \quad e' = c' + d'\varrho, \quad f = c + d\varrho^2, \quad f' = c' + d'\varrho^2
\end{gather*}
is, while $b, c, d, b', c', d'$ are integers and the equation $cd' - c'd = a$ is satisfied. If we expand the product expression for $\boldsymbol{F}$ in the second form and compare the expansion with the first form, we find that the following seven congruences
\[ \left\{\begin{array}{c}
b^2 \equiv p\,ef \;(\mathrm{mod.}\,a), \quad 2bb' \equiv p(ef' + e'f), \quad b'^2 \equiv pe'f' \;(\mathrm{mod.}\,a);\\
b^3 + pp_1e^3 + pp_2f^3 - 3pbef \equiv 0 \;(\mathrm{mod.}\,a^2),\\
b^2b' + pp_1e^2e' + pp_2f^2f' \equiv p(bef' + be'f + b'ef) \;(\mathrm{mod.}\,a^2),\\
bb'^2 + pp_1ee'^2 + pp_2ff'^2 \equiv p(be'f' + b'ef' + b'e'f) \;(\mathrm{mod.}\,a^2),\\
b'^3 + pp_1e'^3 + pp_2f'^3 - 3pb'e'f' \equiv 0 \;(\mathrm{mod.}\,a^2)
\end{array}\right. \tag*{(12.)} \]
hold.

If we expand the product of the three factors
\[ \{au + \lambda'v + \lambda''w\}\{au + \mu'v + \mu''w\}\{au + \nu'v + \nu''w\} \tag*{(13.)} \]
and arrange the expansion by powers and products of the variables, then $a^2$ is a common divisor of all the coefficients, and at the same time their greatest common divisor; for otherwise the coefficients of the form $\boldsymbol{F}$ would also have a common divisor, contrary to the assumption.

The seven congruences (12.), together with the equation $cd' - c'd = a$, which is equivalent to $ef' - e'f = (\varrho^2 - \varrho)a$, are what characterize the associated forms. The latter equation can also be stated by saying that the determinant of the linear system formed from the 9 coefficients of the three linear factors of $a^2\boldsymbol{F}$ is $= -9pa^2$.

If any two ternary cubic forms are equivalent, the greatest common divisor of the coefficients of one equals the greatest common divisor of the coefficients of the other. For since the two forms are equivalent, we have a linear system (1.) that transforms the first into the second, and an inverse system that transforms the second into the first. On the other hand, under any transformation the coefficients of the new form can be expressed as homogeneous linear functions of the coefficients of the old form, so that any common divisor of the old coefficients must also divide the new ones. Thus for two equivalent forms any common \Pg{28:320} divisor of the coefficients of either must also be a common divisor of the coefficients of the other. If, then, the coefficients of one of the two have \emph{no} common divisor, the same holds for the other.

The coefficients of the form $\varPhi$ have no common divisor, so the same holds for every form equivalent to $\varPhi$. From this and from what was said at the beginning of this section it follows \emph{that the form $\varPhi$ is associated with itself and that every form equivalent to the form $\varPhi$ is an associated form;} but there may be other associated forms besides these.

\Sub{Theorem 5.}

``\emph{If, of two equivalent ternary cubic forms, the} \emph{first is associated with the form $\varPhi$, then the second is also an} \emph{associated form.}''

\emph{Proof}. Let $\boldsymbol{F}$ be an associated form that goes over into the form $\boldsymbol{G}$ under substitution (1.), for whose determinant we assume $\varDelta = 1$. We have to prove that $\boldsymbol{G}$ is an associated form. First, it is clear that all the coefficients of the form $\boldsymbol{G}$ will be integers, that, as the substitution itself shows, all these coefficients except those multiplying the cubes of the new variables will be divisible by 3, and that, as we saw above, the coefficients will have no common divisor. It remains only to show that $\boldsymbol{G}$ can be put in the form peculiar to associated forms.

Since $\boldsymbol{F}$ goes over into $\boldsymbol{G}$ under substitution (1.), $a^2\boldsymbol{F}$, where $a$ denotes the first coefficient of $\boldsymbol{F}$, goes over under the same substitution into $a^2\boldsymbol{G}$. But by assumption $a^2\boldsymbol{F}$ is the product of three corresponding factors like those in (13.). Let us see what happens to these three linear factors under substitution (1.). Under this substitution the three factors plainly go over into three new linear expressions in the new variables of the form $\boldsymbol{G}$. These expressions, however, no longer have the property of those in (13.) that the coefficients of the first variable are integers; instead, all nine coefficients have the same form as the expressions $\lambda'$, $\mu'$, $\nu'$. If we denote by $\lambda$, $\mu$, $\nu$, respectively, the first coefficients, that is, the coefficients of the \Pg{28:321} first new variable, in these three new linear expressions, then the product $\lambda\mu\nu$ is plainly nothing other than the first coefficient of the form $\boldsymbol{G}$, which we denote by $a_1$, multiplied by $a^2$. So we can write $\lambda\mu\nu = a^2 a_1$. If we now multiply the first of the three new corresponding expressions by $\mu\nu$, the second by $\lambda\nu$, and the third by $\lambda\mu$, we get a third system of linear expressions. These once again have the same property as the linear expressions in (13.): the coefficients of the first variable are integers. In fact, in all three the coefficient of the first variable is $= a^2 a_1$, since $\lambda\mu\nu = a^2 a_1$; and in every respect this third system has exactly the same form as the one in (13.). Let this third system, then, be
\[
\left\{\begin{array}{l}
a^2 a_1 \mathfrak{u} + \lambda'_1 \mathfrak{v} + \lambda''_1 \mathfrak{w} \\
a^2 a_1 \mathfrak{u} + \mu'_1 \mathfrak{v} + \mu''_1 \mathfrak{w} \\
a^2 a_1 \mathfrak{u} + \nu'_1 \mathfrak{v} + \nu''_1 \mathfrak{w},
\end{array}\right. \tag*{(14.)}
\]
where we may set
\begin{align*}
\lambda'_1 &= b_1 + e_1 \eta + f_1 \vartheta, & \lambda''_1 &= b'_1 + e'_1 \eta + f'_1 \vartheta, \\
\mu'_1 &= b_1 + e_1 \varrho \eta + f_1 \varrho^2 \vartheta, & \mu''_1 &= b'_1 + e'_1 \varrho \eta + f'_1 \varrho^2 \vartheta, \\
\nu'_1 &= b_1 + e_1 \varrho^2 \eta + f_1 \varrho \vartheta, & \nu''_1 &= b'_1 + e'_1 \varrho^2 \eta + f'_1 \varrho \vartheta,
\end{align*}

\[
e_1 = c_1 + d_1 \varrho, \qquad f_1 = c_1 + d_1 \varrho^2, \qquad e'_1 = c'_1 + d'_1 \varrho, \qquad f'_1 = c'_1 + d'_1 \varrho^2.
\]
The product of these three factors in (14.) is $= \lambda^2 \mu^2 \nu^2 a^2 \boldsymbol{G} = a^6 a_1^2 \boldsymbol{G}$, so we have
\[
a_1^2 \boldsymbol{G} = \left\{a_1 \mathfrak{u} + \frac{\lambda'_1}{a^2} \mathfrak{v} + \frac{\lambda''_1}{a^2} \mathfrak{w}\right\} \left\{a_1 \mathfrak{u} + \frac{\mu'_1}{a^2} \mathfrak{v} + \frac{\mu''_1}{a^2} \mathfrak{w}\right\} \left\{a_1 \mathfrak{u} + \frac{\nu'_1}{a^2} \mathfrak{v} + \frac{\nu''_1}{a^2} \mathfrak{w}\right\}.
\]

We now have two claims to prove: first, that
\[
\frac{b_1}{a^2}, \quad \frac{c_1}{a^2}, \quad \frac{d_1}{a^2}, \quad \frac{b'_1}{a^2}, \quad \frac{c'_1}{a^2}, \quad \frac{d'_1}{a^2}
\]
are \emph{integers}, and second, that
\[
\frac{c_1}{a^2} \cdot \frac{d'_1}{a^2} - \frac{c'_1}{a^2} \cdot \frac{d_1}{a^2} = a_1.
\]
Once these two claims have been proved, the truth of the theorem, as we can see, will be beyond doubt. We begin with the proof of the second claim.

For this we need only prove that the determinant of the linear system \Pg{28:322}
\[ \left\{\begin{array}{lll} a_1, & \frac{\lambda'_1}{a^2}, & \frac{\lambda''_1}{a^2} \\[1ex] a_1, & \frac{\mu'_1}{a^2}, & \frac{\mu''_1}{a^2} \\[1ex] a_1\Sic{149}, & \frac{\nu'_1}{a^2}, & \frac{\nu''_1}{a^2} \end{array}\right\} = (\boldsymbol{S}.), \]

$= -9pa_1^2$. The determinant of the system $(\boldsymbol{S}.)$, whose value we are looking for and which we may for the moment denote by $\boldsymbol{D}$, is plainly $= \frac{1}{a^6}$ times the determinant of the system formed from the 9 coefficients of the three corresponding expressions (14.). This last determinant is in turn equal to $\lambda^2\mu^2\nu^2$ times the determinant of the system into which the three corresponding factors of $a^2\boldsymbol{F}$ go over under substitution (1.). This system is thus composed of the two systems
\[ \left\{\begin{array}{lll} a, & \lambda', & \lambda'' \\ a, & \mu', & \mu'' \\ a, & \nu', & \nu'' \end{array}\right\} = (\boldsymbol{T}.) \]
and (1.). Since the determinant of (1.) is $= 1$ and that of $(\boldsymbol{T}.)$ is by assumption $= -9pa^2$, we get $\boldsymbol{D} = \frac{1}{a^6}\pdot\lambda^2\mu^2\nu^2\pdot(-9pa^2)$. But $\lambda^2\mu^2\nu^2 = a^4a_1^2$, so $\boldsymbol{D} = -9pa_1^2$, as was to be proved.

To prove the first claim, I expand the product of the three factors (14.). Since this product is $= a^6a_1^2\boldsymbol{G}$, when it is arranged by powers and products of the variables $\mathfrak{u}$, $\mathfrak{v}$, $\mathfrak{w}$, all the coefficients, even with the numerical multipliers 3 left out, will be divisible by $a^6a_1^2$. If we look in particular at the coefficients of $\mathfrak{u}^2\mathfrak{v}$, $\mathfrak{u}\mathfrak{v}^2$, and $\mathfrak{v}^3$ in the expansion of this product, we find that the following three congruences
\begin{gather*}
b_1 \equiv 0 \;(\mathrm{mod.}\,a^2), \qquad b_1^2 \equiv pe_1f_1 \;(\mathrm{mod.}\,a^4), \\
b_1^3 + pp_1e_1^3 + pp_2f_1^3 - 3pb_1e_1f_1 \equiv 0 \;(\mathrm{mod.}\,a^6)
\end{gather*}
hold. The first already shows that $b_1$ is divisible by $a^2$. By the first and second congruences, the third takes the simpler form
\[ pp_1e_1^3 + pp_2f_1^3 \equiv 0 \;(\mathrm{mod.}\,a^6) \quad \text{.} \tag*{(15.)} \]

I claim that the complex numbers $e_1$ and $f_1$ are both divisible by $a^2$. Indeed, let $\omega$ be any \emph{complex} prime factor of $a^2$, and let $\omega^n$ be the highest power of $\omega$ dividing $a^2$. Now if, for example, \Pg{28:323} $e_1$ were not divisible by $\omega^n$ but only by a lower power of $\omega$, the exponent of the highest power of $\omega$ dividing $e_1^3$ would have to be at least 3 less than $3n$, so the exponent for $pp_1e_1^3$ would have to be at least 1 less than $3n$. Consequently, by congruence (15.), which also holds modulo $\omega^{3n}$, the highest exponent of $\omega$ for $pp_2f_1^3$ would likewise have to be at least 1 less than $3n$, and this would hold all the more for $f_1^3$.\footnote{Since $pp_1 = p_1^2p_2$, this factor can contribute at most the square of $\omega$: namely, $\omega^2$ if $\omega = p_1$, $\omega$ if $\omega = p_2$, and no new $\omega$ at all if $\omega$ is different from both $p_1$ and $p_2$.} Since the highest exponent of $\omega$ in both $e_1$ and $f_1$ would then be less than $n$, it would have to be at least 2 below $2n$ in the product $e_1f_1$, and thus at least 1 below $2n$ in $pe_1f_1$.\footnote{The factor $p = p_1p_2$ contributes a single new $\omega$ if $\omega = p_1$ or $= p_2$; in other cases this factor contributes no new $\omega$ at all.} But this contradicts the congruence $pe_1f_1 \equiv 0 \;(\mathrm{mod.}\,a^4)$, which follows from the first two of the congruences above. So our assumption was false, and $e_1$ is indeed divisible by $\omega^n$. Since this reasoning holds for every complex prime factor of $a^2$, $e_1$ is divisible by $a^2$. But $e_1 = c_1 + d_1\varrho$, and $a^2$ is real, so $c_1$ and $d_1$ are also divisible by $a^2$. If, instead of the coefficients of $\mathfrak{u}^2\mathfrak{v}$, $\mathfrak{u}\mathfrak{v}^2$, $\mathfrak{v}^3$, we examine those of $\mathfrak{u}^2\mathfrak{w}$, $\mathfrak{u}\mathfrak{w}^2$, $\mathfrak{w}^3$ and follow exactly the same chain of deductions, changing only the letters $b_1$, $e_1$, $f_1$ by putting primes on them, we find that $b'_1$, $c'_1$, $d'_1$ are divisible by $a^2$. This completes the proof of the theorem.

We note that everything asserted in the theorem can also be derived by calculation, that is, by actually carrying out substitution (1.). But since this calculation is very laborious and lengthy, and every result reached by calculation looks more or less like an accident, we thought it better to base the proof of the theorem on a chain of deductions alone.

The fundamental theorem we have just proved is what makes it possible to deal with associated forms at all. The following considerations follow from it.

If a series of arbitrarily many \emph{equivalent} ternary cubic forms contains a single \emph{associated} form, they are all associated forms; and conversely, if any one of them is \emph{not associated} with the form $\varPhi$, none of them can be.

\leavevmode \Pg{28:324} If an associated form is equivalent to a second and this second form to a third, then the first is also equivalent to the third. Let the form $\boldsymbol{F}$ go over into the form $\boldsymbol{G}$ under a substitution $\boldsymbol{S}$ whose determinant is $=1$, and let the form $\boldsymbol{G}$ go over into the form $\boldsymbol{H}$ under a substitution $\boldsymbol{T}$ whose determinant is also $=1$. Then plainly $\boldsymbol{F}$ goes over into $\boldsymbol{H}$ under the substitution composed of $\boldsymbol{S}$ and $\boldsymbol{T}$, which we denote by $\boldsymbol{S}\times\boldsymbol{T}$. The coefficients of this new substitution must be integers, since those of $\boldsymbol{S}$ and $\boldsymbol{T}$ are assumed to be integers, and its determinant equals the product of the determinants of the two substitutions $\boldsymbol{S}$ and $\boldsymbol{T}$ and so is $=1$. Thus the two forms $\boldsymbol{F}$ and $\boldsymbol{H}$ are indeed equivalent.

If in a series of arbitrarily many associated forms each is equivalent to the next, then the first is equivalent to the last, and any form in the series is equivalent to any other.

All the forms associated with the form $\varPhi$ can therefore be divided into \emph{classes}: we put any two associated forms in the same class if they are equivalent, and in different classes if they are not. The form $\varPhi$ itself, together with all the forms equivalent to it, makes up the first class. If there are any other associated forms, take any one of them; it makes up the second class with all the forms equivalent to it. Then take any of the forms still left and put it together with all those equivalent to it in the third class, and so on until all the associated forms have been exhausted. Once this classification has been carried out, if we pick \emph{one} form at will from each class, the resulting system will plainly have this double property: every associated form is equivalent to one of its forms, but to only one.

III. If we form two other forms from an associated form $\boldsymbol{F}$ by taking the three linear factors into which $a^2\boldsymbol{F}$ can be split and making the \emph{second} the \emph{first} (and thus the third the second and the first the third), or making the \emph{third} the \emph{first} (and thus the first the second and the second the third), then these three forms, counting $\boldsymbol{F}$ itself, are called \emph{corresponding forms}. If we denote the three linear forms of $a^2\boldsymbol{F}$ by 1, 2, 3, the scheme for corresponding forms is
\[ \begin{array}{ccc} 1, & 2, & 3 \\ \hline 2, & 3, & 1 \\ \hline 3, & 1, & 2 \\ \hline. \end{array} \]
\Pg{28:325} Although corresponding forms agree perfectly in their coefficients, in the present theory they are treated as \emph{different} forms. For two associated forms to count as \emph{identical}, the products of the forms by the squares of their first coefficients must be understood as factored so that the first factor agrees with the first, the second with the second, and the third with the third. Everything said later about transforming associated forms is to be taken in the same sense. For example, when we speak of transformations that make an associated form $\boldsymbol{F}$ go over into itself, we always mean ones that, apart from constant multipliers, take each of the three linear factors into itself. The other substitutions (if there are any) that permute the linear factors are treated not so much as transformations of $\boldsymbol{F}$ into itself as transformations of $\boldsymbol{F}$ into one of its corresponding forms. Likewise, if the associated form $\boldsymbol{F}$ goes over into the form $\boldsymbol{G}$ under the substitution $\boldsymbol{S}$ and we look for all substitutions that have the same effect, we mean only those that keep the linear factors belonging to $\boldsymbol{G}$ in the \emph{same} order that they received under the substitution $\boldsymbol{S}$. The others are treated instead as substitutions taking $\boldsymbol{F}$ into a form corresponding to $\boldsymbol{G}$. The importance of this distinction is particularly clear when we classify associated forms, and neglecting it can cause great confusion. With quadratic forms such a distinction is unnecessary because a quadratic form can \emph{never} be (properly) equivalent to itself in the sense that its linear factors are interchanged by the substitution (cf.~\emph{Dirichlet}, ``Sur les formes quadratiques'' [On quadratic forms], §~11, remark, in vol.~24 of this journal). Thus any two forms that arise from one another by permuting the two linear factors would always belong to different classes, and all we would achieve would be to write out every class twice, which would be no advantage at all. Things are quite different here with cubic forms. For certain associated forms the three corresponding forms can be equivalent, while for others this is not the case. So in certain cases three corresponding forms can belong to the same class, while in others they must be counted in three different \Pg{28:326} classes. The form $\varPhi$, for example, is always in the first case, since it goes over into its corresponding forms under the respective substitutions
\[
\left\{\begin{array}{rrr} 1, & 0, & 0 \\ 0, & 0, & -1 \\ 0, & 1, & -1 \end{array}\right\}, \qquad
\left\{\begin{array}{rrr} 1, & 0, & 0 \\ 0, & -1, & 1 \\ 0, & -1, & 0 \end{array}\right\},
\]
both of which have determinant $= +1$. We have gone into this at some length because it concerns a distinction that has no parallel in the earlier branches of number theory and is important for the whole theory of higher forms. It is simple enough; but leaving it out, as we have said, is bound to cause confusion by making classes of forms that are by nature separate fall together.

For simplicity, we exclude from our investigation, as \emph{improper forms}, all associated forms in which the coefficients of $u^3$, $v^3$, $w^3$, $uvw$ are all even and in which at the same time, in each of the three binary cubic forms formed by setting $u = 0$, $v = 0$, $w = 0$ in turn, the two middle coefficients are either both even or both odd. Such improper forms can take only \emph{even} values, whatever values the variables are given, while the other forms, which we call \emph{proper}, can take both even and odd values. It follows that every form equivalent to an improper form must also be improper. Thus the improper forms are all contained in certain classes, while the remaining classes, which always include the class of the fundamental form $\varPhi$ (the fundamental class), contain the proper forms. We consider only proper forms; and when from now on we speak simply of associated forms, we mean forms in which the following conditions are \emph{not} both satisfied: that the coefficients of $u^3$, $v^3$, $w^3$, $uvw$ are all even, and that in each of the binary forms described above the middle coefficients are both even or both odd. By the way, we recommend the study of improper associated forms to anyone who wants practice in these investigations.

\par\Needspace{10\baselineskip}%
\Pg{28:327}%
\Keep\Sub{On the representation of numbers by associated forms.}

\Keep\Sec{§~6.}{§ 6}

Having dealt with the simplest properties of associated forms in the preceding section, we turn to the theory of representing integers by associated forms.

A real integer $\boldsymbol{M}$ is said to be \emph{representable} by an associated form $\boldsymbol{F}$ if we can give its variables real integer values $u = \alpha$, $v = \beta$, $w = \gamma$ for which the value of the form is $= \boldsymbol{M}$. The representation is called \emph{proper} if the values $\alpha$, $\beta$, $\gamma$ of the variables have no common divisor, and \emph{improper} otherwise. If $\boldsymbol{M}$ is representable by $\boldsymbol{F}$, then $-\boldsymbol{M}$ is also representable by $\boldsymbol{F}$, and in just as many ways; we need only give the variables the opposite values $-\alpha$, $-\beta$, $-\gamma$. We consider proper representations first, and improper ones later.

I. \emph{Lemma.} ``If $\alpha$, $\beta$, $\gamma$ are three given integers with no common divisor, one can always find, in infinitely many ways, 6 integers $\alpha'$, $\beta'$, $\gamma'$, $\alpha''$, $\beta''$, $\gamma''$ such that the determinant of the linear system
\[
\tag*{(1.)} \left\{\begin{array}{lll} \alpha, & \alpha', & \alpha'' \\ \beta, & \beta', & \beta'' \\ \gamma, & \gamma', & \gamma'' \end{array}\right\} = \boldsymbol{S}
\]
equals the positive unit.''

We denote the linear system just written by $\boldsymbol{S}$ and its determinant
\[
\alpha(\beta'\gamma'' - \beta''\gamma') + \beta(\alpha''\gamma' - \alpha'\gamma'') + \gamma(\alpha'\beta'' - \alpha''\beta')
\]
by $\varDelta$; then $\alpha'$ etc. are to be chosen so that $\varDelta = 1$. According to \emph{Gauss}, ``Disquisitiones arithm. No.~40.'', since $\alpha$, $\beta$, $\gamma$ have no common divisor, we can find three integers $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ such that $\alpha\boldsymbol{A} + \beta\boldsymbol{B} + \gamma\boldsymbol{C} = 1$, and according to Disq. arithm. No.~279. we can find integer values for $\alpha'$, $\beta'$ etc. satisfying the equations $\beta'\gamma'' - \beta''\gamma' = \boldsymbol{A}$, $\alpha''\gamma' - \alpha'\gamma'' = \boldsymbol{B}$, $\alpha'\beta'' - \alpha''\beta' = \boldsymbol{C}$. So we can indeed find integer values of $\alpha'$, $\beta'$ etc. that make $\varDelta = 1$. All that remains is to derive every possible solution of the problem from \emph{one} solution. To do this, let us take a particular one of the systems $\boldsymbol{S}$ in which the first coefficients of the three rows are $\alpha$, $\beta$, $\gamma$ in that order, compose it \Pg{28:328} with the system
\[ \left\{\begin{array}{lll} \boldsymbol{I}, & \boldsymbol{K}, & \boldsymbol{L} \\ \boldsymbol{I}', & \boldsymbol{K}', & \boldsymbol{L}' \\ \boldsymbol{I}'', & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} = \boldsymbol{T}, \]
and see what condition the coefficients of the system $\boldsymbol{T}$ must satisfy if the resulting system is also to have $\alpha$, $\beta$, $\gamma$ as the first coefficients of its three rows in that order. This condition is expressed by the following three equations:
\[ \alpha\boldsymbol{I} + \alpha'\boldsymbol{I}' + \alpha''\boldsymbol{I}'' = \alpha, \quad \beta\boldsymbol{I} + \beta'\boldsymbol{I}' + \beta''\boldsymbol{I}'' = \beta, \quad \gamma\boldsymbol{I} + \gamma'\boldsymbol{I}' + \gamma''\boldsymbol{I}'' = \gamma, \]
which give the completely determined values $\boldsymbol{I} = 1$, $\boldsymbol{I}' = 0$, $\boldsymbol{I}'' = 0$ for $\boldsymbol{I}, \boldsymbol{I}', \boldsymbol{I}''$. But if the determinant of the composed system is also to be $= 1$, the determinant of the system $\boldsymbol{T}$, namely that of the system
\[ \tag*{(2.)} \left\{\begin{array}{lll} 1, & \boldsymbol{K}, & \boldsymbol{L} \\ 0, & \boldsymbol{K}', & \boldsymbol{L}' \\ 0, & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} = \boldsymbol{T}, \]
must be $= 1$, so $\boldsymbol{K}'\boldsymbol{L}'' - \boldsymbol{K}''\boldsymbol{L}' = 1$. If, then, we let $\boldsymbol{K}$ and $\boldsymbol{L}$ run through all possible integers and $\boldsymbol{K}'$, $\boldsymbol{L}'$, $\boldsymbol{K}''$, $\boldsymbol{L}''$ through all integers satisfying the condition
\[ \tag*{(3.)} \boldsymbol{K}'\boldsymbol{L}'' - \boldsymbol{K}''\boldsymbol{L}' = 1, \]
and compose the original system $\boldsymbol{S}$ with all these infinitely many systems $\boldsymbol{T}$, we get new systems that all have $\alpha$, $\beta$, $\gamma$ for their first three coefficients and determinant $= 1$. Conversely, I claim that this gives us every system satisfying the two conditions just mentioned, and none twice. To prove this, we need only show that if $\boldsymbol{S}'$ denotes any second system different from $\boldsymbol{S}$ whose first coefficients (and by this we always mean the three coefficients of the first column) are $\alpha$, $\beta$, $\gamma$ and whose determinant is $= 1$, we can always set up one and only one system of the form $\boldsymbol{T}$ (2.) which, when composed with $\boldsymbol{S}$, produces the system $\boldsymbol{S}'$. Form the inverse system of $\boldsymbol{S}$, which we may aptly denote by $\frac{1}{\boldsymbol{S}}$. This system has integer coefficients and the unit for its determinant, since the determinant of $\boldsymbol{S}$ equals the unit. Composing this last system with $\boldsymbol{S}'$ gives a third system, again with integer coefficients and \Pg{28:329} determinant $= 1$, which we denote by $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$. The system $\boldsymbol{S}$, composed with this third system, produces the system $\boldsymbol{S}'$. Indeed,
\[
\boldsymbol{S} \times \left(\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'\right) = \boldsymbol{S} \times \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}' = \left\{\begin{array}{l} 1, 0, 0 \\ 0, 1, 0 \\ 0, 0, 1 \end{array}\right\} \times \boldsymbol{S}' = \boldsymbol{S}'.
\]
But this is also the only system with which $\boldsymbol{S}$ can be composed to produce $\boldsymbol{S}'$. For let $\boldsymbol{X}$ be any system, still unknown, satisfying the condition $\boldsymbol{S} \times \boldsymbol{X} = \boldsymbol{S}'$. If we compose $\frac{1}{\boldsymbol{S}}$ with both sides of this equation and note that $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S} \times \boldsymbol{X} = \boldsymbol{X}$, we get $\boldsymbol{X} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$. It remains only to show that the system $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$ is included in the form (2.). Let this system be $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}' = \left\{\begin{array}{lll} \boldsymbol{I}, & \boldsymbol{K}, & \boldsymbol{L} \\ \boldsymbol{I}', & \boldsymbol{K}', & \boldsymbol{L}' \\ \boldsymbol{I}'', & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\}$. Since $\boldsymbol{S}$, composed with the system just written, produces $\boldsymbol{S}'$, a system whose first coefficients are $\alpha$, $\beta$, $\gamma$, we have, as above, $\boldsymbol{I} = 1$, $\boldsymbol{I}' = 0$, $\boldsymbol{I}'' = 0$; and since the determinant of the system $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$ equals the unit, we must have $\boldsymbol{K}' \boldsymbol{L}'' - \boldsymbol{K}'' \boldsymbol{L}' = 1$. This completes the proof of our claim.

Since the system (2.) can itself be split into the two systems
\[
\left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & \boldsymbol{K}', & \boldsymbol{L}' \\ 0, & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} \times \left\{\begin{array}{lll} 1, & \boldsymbol{K}, & \boldsymbol{L} \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{array}\right\},
\]
we can state the result of the investigation in the following theorem:

``There are always infinitely many linear systems of the third order, that is, with three variables and integer coefficients, whose first three coefficients are $\alpha$, $\beta$, $\gamma$ and whose determinant is $= 1$. If we denote any one of them by $\boldsymbol{S}$, we get them all in turn by composing the system $\boldsymbol{S}$ with the two systems
\[
\left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & \varphi, & \chi \\ 0, & \psi, & \omega \end{array}\right\} \times \left\{\begin{array}{lll} 1, & m, & n \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{array}\right\}, \tag*{(4.)}
\]
in which $\varphi$, $\chi$, $\psi$, $\omega$ run through all integers satisfying the \Pg{28:330} equation $\varphi\omega - \chi\psi = 1$, and $m$, $n$ through all possible integers.''

II. \emph{Problem.} ``Given an integer $a$, find all integers $c$, $c'$, $d$, $d'$ satisfying the condition $cd' - c'd = a$.''

The problem comes down to finding all linear systems of the second order $\left\{\begin{array}{ll} c, & c' \\ d, & d' \end{array}\right\}$ whose coefficients are integers and whose determinant is $= a$. It is easy to see that such systems exist. We need only choose $c$, $c'$ as we please, except that their greatest common divisor must divide $a$, and we can always find corresponding values of $d$, $d'$ in infinitely many ways. If we compose one of these systems $\left\{\begin{array}{ll} c, & c' \\ d, & d' \end{array}\right\}$ with all possible systems $\left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\}$ whose determinant $\varphi\omega - \chi\psi = 1$, we get infinitely many systems whose determinant is $= a$. We call all the systems $\left\{\begin{array}{ll} \boldsymbol{C}, & \boldsymbol{C}' \\ \boldsymbol{D}, & \boldsymbol{D}' \end{array}\right\}$ formed in this way a \emph{group} of systems. All the systems in a group are therefore given by the formulas
\begin{align*}
\boldsymbol{C} &= c\varphi + c'\psi, & \boldsymbol{C}' &= c\chi + c'\omega, \\
\boldsymbol{D} &= d\varphi + d'\psi, & \boldsymbol{D}' &= d\chi + d'\omega.
\end{align*}
Let $t$ be the greatest common divisor of the two numbers $c$ and $c'$, so that, by the equation $cd' - c'd = a$, $t$ is a factor of $a$; write $a = tt'$. Since $\frac{c}{t}$, $\frac{c'}{t}$ are relatively prime, the equation $\frac{c}{t}\varphi + \frac{c'}{t}\psi = 1$, that is, the equation $\boldsymbol{C} = t$, has infinitely many solutions $\varphi$ and $\psi$. If one of these solutions is denoted by $\varphi_0$, $\psi_0$, the general solution of the equation $\boldsymbol{C} = t$ is
\[ \varphi = \varphi_0 - k\frac{c'}{t}, \quad \psi = \psi_0 + k\frac{c}{t}. \]
If we now also\Sic{152} want $\boldsymbol{C}' = 0$, then to satisfy the equation $\varphi\omega - \chi\psi = 1$ we must set $\chi = -\frac{c'}{t}$, $\omega = \frac{c}{t}$. Putting the values just written for $\varphi$ and $\psi$ into the expression for $\boldsymbol{D}$ gives
\[ \boldsymbol{D} = d\varphi_0 + d'\psi_0 + k\frac{cd' - c'd}{t} = d\varphi_0 + d'\psi_0 + kt', \]
from which we see that there is always one and only one value of $k$, and hence always one and only one system $\varphi$, $\psi$, for which $\boldsymbol{D}$ satisfies the condition \Pg{28:331}
\[ 0 \leqq \boldsymbol{D} < t'. \]

Putting the values of $\chi$ and $\omega$ into the expression for $\boldsymbol{D}'$ gives
\[ \boldsymbol{D}' = \frac{cd' - c'd}{t} = \frac{a}{t} = t'. \]
It follows that there is always one and only one system $\left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\}$ that can be composed with $\left\{\begin{array}{ll} c, & c' \\ d, & d' \end{array}\right\}$ to produce a system of the form
\[ \left\{\begin{array}{ll} t, & 0 \\ \xi, & t' \end{array}\right\}, \tag*{(5.)} \]
in which $t$ is the greatest common divisor of $c$ and $c'$, $t' = \frac{a}{t}$, and $\xi$ is an integer from the series
\[ 0,\ 1,\ 2,\ 3,\ \EISdots{4}\, t' - 1. \]
Every group therefore contains a system of this form (5.) that can serve to characterize the whole group. And if we recall that composing any system of the form $\left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\}$ with all systems of this form again produces all systems of this form, we see that the formula
\[ \left\{\begin{array}{ll} t, & 0 \\ \xi, & t' \end{array}\right\} \times \left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\} \tag*{(6.)} \]
expresses every system in the group containing the system (5.).

On the other hand, we see that all the systems given by (5.) when we take for $t$ each factor of the number $a$ in turn, put $t' = \frac{a}{t}\Sic{153}$, and for each value of $t$ take for $\xi$ each term of the series $0, 1, 2, 3, \EISdots{4}\, t' - 1$, satisfy the condition that their determinant is $= a$; for this determinant is $= tt' - 0\pdot\xi = a$. So there really is a group of systems corresponding to each of these systems (5.). Thus the number of groups of systems whose determinant is $= a$ equals the number of systems (5.), and we get all the groups of systems by taking in formula (6.) all the factors of $a$ for $t$ and, for each factor, all the numbers in the series 0, 1, 2, 3, \EISdots{4} $t' - 1$ for $\xi$. It follows that the number of groups equals the \emph{sum of the factors} of the number $a$, namely $= \EISsum t'$. The $\EISsum t'$ systems included in (5.) are called \emph{reduced systems with determinant $a$}.

\leavevmode \Pg{28:332} After these preliminary investigations we come to the representation of numbers.

III. Let $a$ be a positive real integer representable by the associated form $\boldsymbol{G}$ when we give the variables the values $\alpha$, $\beta$, $\gamma$ in that order, which are assumed to have no common divisor. If we choose 6 integers $\alpha'$, $\beta'$, $\gamma'$, $\alpha''$, $\beta''$, $\gamma''$ such that the determinant of the system (1.) is $= 1$, and apply substitution (1.) to the form $\boldsymbol{G}$, we get a new form $\boldsymbol{F}$ equivalent to $\boldsymbol{G}$. \emph{The first coefficient of this new form will be $= a$}, for this first coefficient is nothing other than the value of the form $\boldsymbol{G}$ when we substitute $\alpha$, $\beta$, $\gamma$ for the variables in that order. Since, by what we saw above, we can choose $\alpha'$, $\beta'$ etc. in infinitely many ways, let us see how all the infinitely many new forms into which $\boldsymbol{G}$ goes over are related when we apply all substitutions whose first column is $\begin{array}{c} \alpha \\ \beta \\ \gamma \end{array}$ and whose determinant is $= 1$. All substitutions of this kind can be found from any one of them by composing it with all the possible substitutions in formula (4.). Thus all the new forms, whose collection we denote by ($\mathfrak{F}$), come from any one of them, $\boldsymbol{F}$, if we apply all substitutions (4.) to it in turn. Since substitution (4.) is a composite substitution, let us apply the two substitutions into which it splits one after the other: first the substitution
\[ v = \varphi v_1 + \chi w_1, \qquad w = \psi v_1 + \omega w_1, \tag*{(7.)} \]
in which $\varphi\omega - \chi\psi = 1$, and then the substitution
\[ u = u_1 + m v_1 + n w_1, \tag*{(8.)} \]
in which $m$ and $n$ run through all possible integers. Since $\boldsymbol{F}$ is an associated form and has first coefficient $a$, let
\begin{gather*}
a^2 \boldsymbol{F} = (au + \lambda v + \lambda' w)(au + \mu v + \mu' w)(au + \nu v + \nu' w), \\
\lambda = b + (c + d\varrho)\eta \;\; + (c + d\varrho^2)\vartheta, \qquad \lambda' = b' + (c' + d'\varrho)\eta \;\; + (c' + d'\varrho^2)\vartheta, \\
\mu = b + (c + d\varrho)\varrho\eta + (c + d\varrho^2)\varrho^2\vartheta, \quad \mu' = b' + (c' + d'\varrho)\varrho\eta + (c' + d'\varrho^2)\varrho^2\vartheta, \\
\nu = b + (c + d\varrho)\varrho^2\eta + (c + d\varrho^2)\varrho\vartheta, \quad \nu' = b' + (c' + d'\varrho)\varrho^2\eta + (c' + d'\varrho^2)\varrho\vartheta,
\end{gather*}
where $b$, $c$, $d$, $b'$, $c'$, $d'$ are integers and $cd' - c'd = a$. Let $\boldsymbol{F}$ go over into $\boldsymbol{F}_1$ under substitution (7.), and $\boldsymbol{F}_1$ into the associated form $\boldsymbol{F}_2$ under substitution (8.). Then $a^2 \boldsymbol{F}_1$, $a^2 \boldsymbol{F}_2$ will have exactly the same form \Pg{28:333} as $a^2\boldsymbol{F}$, only with other integer values in place of $b$, $c$, $d$, $b'$, $c'$, $d'$. For $a^2\boldsymbol{F}_1$, these integers $b$, $c$, etc. go over, respectively, into
\begin{align*}
b_1 &= b\varphi + b'\psi, & c_1 &= c\varphi + c'\psi, & d_1 &= d\varphi + d'\psi,\\
b'_1 &= b\chi + b'\omega, & c'_1 &= c\chi + c'\omega, & d'_1 &= d\chi + d'\omega.
\end{align*}
If we look more closely at the values of $c_1$, $c'_1$, $d_1$, $d'_1$, we see that the system $\left\{\begin{array}{ll} c_1, & c'_1 \\ d_1, & d'_1 \end{array}\right\}$ can be regarded as composed of the two systems
\[
\left\{\begin{array}{ll} c, & c' \\ d, & d' \end{array}\right\} \times \left\{\begin{array}{ll} \varphi, & \chi \\ \psi, & \omega \end{array}\right\}.
\]
And since $cd' - c'd = a$, what we said above about groups of systems with determinant $a$ shows that among all substitutions (7.) there is one and only one for which
\[
c_1 = t, \quad c'_1 = 0, \quad d_1 = \xi, \quad d'_1 = t', \tag*{($\mathfrak{A}$.)}
\]
where $tt' = a$ and $\xi$ is a number from the series $0, 1, 2, 3, \EISdots{4}\, t' - 1$. If from all substitutions (7.) we choose this particular one and apply it to the form $\boldsymbol{F}$, then in the form $\boldsymbol{F}_1$ the numbers $c_1$, $c'_1$, $d_1$, $d'_1$ have exactly the values just written.

We now turn to substitution (8.), which transforms the form $\boldsymbol{F}_1$ into the form $\boldsymbol{F}_2$. Applied to $\boldsymbol{F}_1$, it plainly leaves $c_1$, $c'_1$, $d_1$, and $d'_1$ unchanged, so that
\[
c_2 = c_1 = t, \qquad c'_2 = c'_1 = 0, \qquad d_2 = d_1 = \xi, \qquad d'_2 = d'_1 = t',
\]
while $b_1$, $b'_1$ go over, respectively, into
\[
b_2 = b_1 + ma, \qquad b'_2 = b'_1 + na. \tag*{($\mathfrak{B}$.)}
\]
In these last formulas there is one and only one value of $m$ for which $0 \leqq b_2 < a$, and likewise one and only one value of $n$ for which $0 \leqq b'_2 < a$. Thus among the infinitely many substitutions (8.) there is one and only one that takes $\boldsymbol{F}_1$ into a form satisfying the two conditions just written.

It follows from this discussion that among all the forms ($\mathfrak{F}$.) we can \emph{always find one,} and \emph{only one}, for which we have at the same time
\[
0 \leqq b < a, \quad c = t, \quad 0 \leqq d < t', \quad 0 \leqq b' < a, \quad c' = 0, \quad d' = t'. \tag*{(9.)}
\]
Any associated form whose first coefficient is $a$ and for which the 6 conditions just written are satisfied, with $tt'$ standing for any decomposition of the number $a$ into the product of two (real) factors, is called \Pg{28:334} a \emph{reduced form with first coefficient $a$}, or a \emph{reduced form belonging to $a$}.

Thus among all the forms ($\mathfrak{F}$.) there is always a \emph{reduced form}, and only one.

The result we have just found can also be stated as follows: \emph{given a proper representation $\alpha$, $\beta$, $\gamma$ of the number $a$ by the form $\boldsymbol{G}$, we can always set up one and only one reduced form belonging to $a$ that is equivalent to the form $\boldsymbol{G}$ and into which $\boldsymbol{G}$ goes over under a substitution whose first three coefficients are $\alpha$, $\beta$, $\gamma$, in that order.}

Conversely: \emph{if the form $\boldsymbol{G}$ is equivalent to any reduced form $\boldsymbol{R}$ belonging to $a$, then every transformation that takes $\boldsymbol{G}$ into $\boldsymbol{R}$ gives a representation of the number $a$ by the form $\boldsymbol{G}$ when we set the variables of the form $\boldsymbol{G}$ equal to the first three coefficients of this transformation in order; and all the representations that can be derived in this way from substitutions taking $\boldsymbol{G}$ into $\boldsymbol{R}$ are distinct.}

Indeed, if, for example, $\boldsymbol{G}$ goes over into $\boldsymbol{R}$ under substitution (1.), the transformation shows that the first coefficient of $\boldsymbol{R}$ is exactly the value $\boldsymbol{G}$ takes when we substitute the values $\alpha$, $\beta$, $\gamma$ for its variables in that order. But the first coefficient of $\boldsymbol{R}$ is by assumption $= a$, so $\alpha$, $\beta$, $\gamma$, that is, the first three coefficients of the substitution, really do give a representation of the number $a$ by the form $\boldsymbol{G}$. Now if two of the representations derived in this way from the different transformations of $\boldsymbol{G}$ into $\boldsymbol{R}$ could be identical, there would have to be two different systems with the same first three coefficients in the same order, both taking the form $\boldsymbol{G}$ into the form $\boldsymbol{R}$. This contradicts what we proved above: among the infinitely many systems given by composing the systems (7.), (8.), there is \emph{only one} that leads to a \emph{reduced} form. Since $\alpha$, $\beta$, $\gamma$ cannot have a common divisor, as otherwise the determinant of the transformation systems could not equal the unit, all representations found in this way are \emph{proper}.

\leavevmode \Pg{28:335} All the representations that can be derived in this way from a particular reduced form $\boldsymbol{R}$ equivalent to the form $\boldsymbol{G}$, by finding all substitutions that take $\boldsymbol{G}$ into $\boldsymbol{R}$, make up \emph{a \textit{group} of representations \textit{belonging} to the reduced form $\boldsymbol{R}$}.

What we have discussed so far gives us the following general rule for finding all proper representations of a given positive number $a$ by a given associated form $\boldsymbol{G}$.

``Find all reduced forms with first coefficient $a$ that are equivalent to the form $\boldsymbol{G}$; let them be
\[ \boldsymbol{R}, \quad \boldsymbol{R}', \quad \boldsymbol{R}'', \quad \EISdots{4}. \]
Find all possible transformations of $\boldsymbol{G}$ into $\boldsymbol{R}$; the first three coefficients of each of these transformations (the first column) give a representation of $a$ by $\boldsymbol{G}$. Then find all possible transformations of $\boldsymbol{G}$ into $\boldsymbol{R}'$; the first three coefficients of each transformation give a representation. Continue in this way until all the reduced forms equivalent to $\boldsymbol{G}$ have been exhausted. There can be no proper representations other than those found in this way.''

All these representations are distinct. We have already proved this for representations in the same group; and representations from different groups cannot be identical either, for otherwise there would be two substitutions with the same first three coefficients under which $\boldsymbol{G}$ went over into \emph{two} different \emph{reduced} forms. This contradicts what we proved above.

The representation of numbers depends on finding the reduced forms and on transforming the forms. We will deal with these two matters in the next two sections.

\Sec{§~7.}{§ 7}

I. ``By any given associated form we can always represent numbers relatively prime to any given number $\boldsymbol{K}$.''

First let us prove that in every binary cubic form
\[ kx^3 + 3lx^2y + 3mxy^2 + ny^3 \]
we can give the variables $x$, $y$ real integer values for which the value of the form is not divisible by a given prime $q$: provided \Pg{28:336} that $k$, $3l$, $3m$, $n$ are not all four divisible by $q$, and that we do not have both $k$ and $n$ even and $l$ and $m$ odd when we take $q = 2$.

For $q = 2$, either one of the outer coefficients, say $k$, is odd, in which case take $x = 1$, $y = 0$; or both outer coefficients $k$ and $n$ are even. In that case one of the two numbers $l$ and $m$ must be even and the other odd, so take $x = 1$, $y = 1$.

For $q = 3$, $k$ and $n$ cannot both be divisible by 3. If $k$ is divisible by 3, take $x = 0$, $y = 1$; if $n$ is divisible by 3, take $x = 1$, $y = 0$; and if neither $k$ nor $n$ is divisible by 3, both systems will do.

For $q > 3$, either one (or both) of the two outer coefficients, say $k$, is not divisible by $q$, in which case take $x = 1$, $y = 0$, and the value of the form will not be divisible by $q$; or $k$ and $n$ are both divisible by $q$. In the second case $l$ and $m$ cannot both be divisible by $q$. Suppose, for example, that $l$ is not divisible by $q$, whether $m$ is divisible by it or not. Since the first and fourth terms of the form are divisible by $q$ for every value of the variables, all we need to do is choose the variables so that the product of the three factors
\[ x \cdot y(lx + my) \]
is not $\equiv 0 \;(\mathrm{mod.}\,q)$. Since $l$ is not divisible by $q$, among the $q^2$ systems we get by letting $x$ and $y$ both run through all the values in the series
\[ 0,\quad 1,\quad 2,\quad 3,\quad \EISdots{4}\quad q - 1, \]
there are only $q$ for which the expression $lx + my$ is divisible by $q$. For each given $y$ there is only a single $x$ satisfying the congruence $lx + my \equiv 0$ $(\mathrm{mod.}\,q)$. Among the $q^2$ systems there are therefore $q^2 - q$ for which $lx + my$ is not divisible by $q$. On the other hand, among all the $q^2$ systems there are only $2q - 1$ for which one or both of the variables are $\equiv 0 \;(\mathrm{mod.}\,q)$. But $q^2 > 3q$, so all the more $q^2 - q > 2q - 1$. There are therefore still systems left for which none of the three factors $x$, $y$, $lx + my$, and hence not their product, is divisible by $q$.

Now let $\boldsymbol{F}$ be a given associated form, and let its variables $u$, $v$, $w$ be chosen so that $\boldsymbol{F}$ is not divisible by the prime $q$. From the form $\boldsymbol{F}$ we can make three binary cubic forms with variables $v$, $w$; $u$, $w$; $u$, $v$, respectively, by setting first $u = 0$, then \Pg{28:337} $v = 0$, then $w = 0$. Two cases are possible. Either in at least one of these three binary forms not all four coefficients are divisible by $q$, or in all three forms all the coefficients are divisible by $q$. In the second case the coefficient of $uvw$ must not be divisible by $q$, since otherwise all 10 coefficients of the associated form would have the common divisor $q$. So we need only take $u = v = w = 1$, and then $\boldsymbol{F} \equiv$ the coefficient of $uvw\;(\mathrm{mod.}\,q)$, so the form is not divisible by $q$, as required. In the first case take the one of the three binary forms, or one of those binary forms, for which not all four coefficients are divisible by $q$, and choose the values of its two variables as above so that the value of the binary form is not divisible by $q$. Set the third variable of the associated form $= 0$, and the value of the whole associated form will equal that of the binary form, and so will likewise not be divisible by $q$. For the case $q = 2$ in particular, note that among the three binary forms there must always be at least one in which it is not the case that both outer coefficients are even and both middle coefficients odd. Otherwise the associated form $\boldsymbol{F}$ would be an \emph{improper} form, which we excluded from the investigation. So in this special case $q = 2$ too, we can make at least one of the three binary forms not divisible by $q$, that is, odd.

Now write $\boldsymbol{K} = q^{n} q'^{n'} q''^{n''}\EISdots{4}$, where $q$, $q'$, $q''$, \EISdots{4} are distinct primes, and denote by $\alpha$, $\beta$, $\gamma$; $\alpha'$, $\beta'$, $\gamma'$; $\alpha''$, $\beta''$, $\gamma''$; etc. etc., systems of values of $u$, $v$, $w$ for which, respectively, $\boldsymbol{F}$ is not divisible by $q$, $\boldsymbol{F}$ is not divisible by $q'$, $\boldsymbol{F}$ is not divisible by $q''$, and so on. Then we need only make $u$ congruent simultaneously to the numbers $\alpha$, $\alpha'$, $\alpha''$, \EISdots{4} modulo $q$, $q'$, $q''$, \EISdots{4}, respectively, with $v \equiv \beta$, $\beta'$, $\beta''$, \EISdots{4} and $w \equiv \gamma$, $\gamma'$, $\gamma''$, \EISdots{4}, respectively, modulo the same moduli, which is always possible by \emph{Disq. arithm.} 33. For such values of $u$, $v$, $w$ the value of the form $\boldsymbol{F}$ will be divisible by none of $q$, $q'$, $q''$, and so on, and will therefore be relatively prime to $\boldsymbol{K}$. We can always assume that the representation is \emph{proper}, for otherwise we need only divide by the cube of the greatest common divisor of $u$, $v$, $w$.

II. ``If $\boldsymbol{I}$, $\boldsymbol{K}$, $\boldsymbol{L}$, $\boldsymbol{I}'$, $\boldsymbol{K}'$, $\boldsymbol{L}'$, $\boldsymbol{I}''$, $\boldsymbol{K}''$, $\boldsymbol{L}''$ are nine integers, $q$ is a prime $> 3$, and, when the product of the three linear factors
\[ (\boldsymbol{I}u + \boldsymbol{K}v + \boldsymbol{L}w)(\boldsymbol{I}'u + \boldsymbol{K}'v + \boldsymbol{L}'w)(\boldsymbol{I}''u + \boldsymbol{K}''v + \boldsymbol{L}''w) \tag*{(10.)} \]
is expanded and arranged by powers and products of the variables, \Pg{28:338} all 10 coefficients are divisible by $q^n$, this can happen only if the $n$ factors $q$ are distributed among the three linear factors in such a way that in the first all three coefficients $\boldsymbol{I}$, $\boldsymbol{K}$, $\boldsymbol{L}$ are divisible by $q^\alpha$, in the second all three coefficients $\boldsymbol{I}'$, $\boldsymbol{K}'$, $\boldsymbol{L}'$ by $q^\beta$, and in the third all three coefficients $\boldsymbol{I}''$, $\boldsymbol{K}''$, $\boldsymbol{L}''$ by $q^\gamma$, and that
\[ \alpha + \beta + \gamma = n, \]
where one or two of the integers $\alpha$, $\beta$, $\gamma$ may of course be zero.''

For an expression of the form $\boldsymbol{I}u + \boldsymbol{K}v + \boldsymbol{L}w$ whose coefficients are not all divisible by $q$, among the $q^3$ systems $u$, $v$, $w$ that we get by letting each of the three variables run through the terms of the series
\[ 0,\ 1,\ 2,\ 3,\ \EISdots{4}\ q - 1, \]
and whose collection we denote by $\varOmega$, there are only $q^2$ for which the expression is $\equiv 0 \;(\mathrm{mod.}\,q)$. For if, for example, $\boldsymbol{I}$ is not divisible by $q$, for each given pair of values of $v$ and $w$, of which there are $q^2$, there is only a single value of $u$ that makes the expression $\equiv 0 \;(\mathrm{mod.}\,q)$; or if $\boldsymbol{K}$ is not divisible by $q$, for each pair of values of $u$ and $w$ there is only one value of $v$; or if $\boldsymbol{L}$ is not divisible by $q$, for each pair of values $u$, $v$ there is only one corresponding $w$.

From this I claim first that, under the assumption made in the theorem, in at least one of the three factors (10.) all three coefficients will be divisible by $q$. Indeed, if this were not the case, then for each of the three factors (10.) there could be only $q^2$ systems among $\varOmega$ that make it divisible by $q$. So there could be at most $3q^2$ systems altogether for which any one of these three factors is $\equiv 0 \;(\mathrm{mod.}\,q)$, and hence at most $3q^2$ systems among $\varOmega$ that make the product of the three factors (10.) $\equiv 0 \;(\mathrm{mod.}\,q)$. On the other hand, this product is divisible by $q$ for all $q^3$ systems $\varOmega$, since by assumption all its coefficients are $\equiv 0 \;(\mathrm{mod.}\,q)$. We would thus have to have
\[ 3q^2 \geqq q^3, \]
contrary to the assumption $q > 3$.

Since all the coefficients of one of the three linear factors in (10.) must therefore be divisible by $q$, divide those coefficients by $q$ and write the resulting expression in \Pg{28:339} place of the old one. In the product of the three factors left after this operation, all 10 coefficients will plainly still be divisible by $q^{n-1}$. So again one of the three factors will have all three of its coefficients divisible by $q$. If we divide them by $q$ and put the new expression in place of the old one, all 10 coefficients in the product of the three expressions we now have will still be divisible by $q^{n-2}$. Thus once again one of the three factors will have all three coefficients divisible by $q$, and we can divide them by $q$ again; and so on. If we continue until all $n$ factors $q$ have been used up, these $n$ factors $q$ must, as we can easily see, be distributed among the three linear factors (10.) in just the way the theorem asserts. Indeed, each step assigns a factor $q$ to one of the three expressions (10.). So if the three expressions are assigned $\alpha$, $\beta$, $\gamma$ factors $q$, respectively, then $\alpha + \beta + \gamma = n$, since the operation consists of $n$ steps.

If we extend the theorem just proved for powers of primes to composite numbers with several prime factors by applying it to each prime factor separately, it reads as follows.

``If all 10 coefficients of the product of the three linear factors in (10.) are divisible by
\[ a = q^{n} q'^{n'} q''^{n''} \EISdots{4}, \]
where $q$, $q'$, $q''$, \EISdots{4} denote distinct primes $> 3$, the most general assumption we can make is divisibility of
\begin{gather*}
\boldsymbol{I}, \quad \boldsymbol{K}, \quad \boldsymbol{L} \quad \mathrm{by} \quad q^{\alpha} q'^{\alpha'} q''^{\alpha''} \EISdots{4}, \\
\boldsymbol{I}', \quad \boldsymbol{K}', \quad \boldsymbol{L}' \quad \mathrm{by} \quad q^{\beta} q'^{\beta'} q''^{\beta''} \EISdots{4}, \\
\boldsymbol{I}'', \quad \boldsymbol{K}'', \quad \boldsymbol{L}'' \quad \mathrm{by} \quad q^{\gamma} q'^{\gamma'} q''^{\gamma''} \EISdots{4},
\end{gather*}
where
\[ \alpha + \beta + \gamma = n, \quad \alpha' + \beta' + \gamma' = n', \quad \alpha'' + \beta'' + \gamma'' = n'', \quad \textnormal{etc.}\text{”} \]

III. ``For every real integer $a$ relatively prime to $3p$ whose \emph{complex} prime factors $\delta$, $\delta'$, $\delta''$, \EISdots{4} all satisfy the conditions
\[ \left[\frac{pp_1}{\delta}\right] = 1, \quad \left[\frac{pp_1}{\delta'}\right] = 1, \quad \left[\frac{pp_1}{\delta''}\right] = 1, \quad \mathrm{etc.}, \]
and hence also the conditions
\[ \left[\frac{pp_2}{\delta}\right] = 1, \quad \left[\frac{pp_2}{\delta'}\right] = 1, \quad \left[\frac{pp_2}{\delta''}\right] = 1, \quad \mathrm{etc.}, \]
we can find two \emph{conjugate} complex numbers $\zeta_1$ and $\zeta_2$ that satisfy \Pg{28:340} the three congruences
\[ \zeta_1^3 \equiv pp_1, \quad \zeta_2^3 \equiv pp_2, \quad \zeta_1\zeta_2 \equiv p \;(\mathrm{mod.}\,a).\text{”} \]

It is easy to see that the truth of our theorem in general, that is, for any value of $a$, depends on its truth in the special case where $a$ is a power of a real prime. For if $a$ and $a'$ are two real numbers with no common divisor and
\begin{gather*}
\zeta_1^3 \equiv pp_1, \quad \zeta_2^3 \equiv pp_2, \quad \zeta_1\zeta_2 \equiv p \;(\mathrm{mod.}\,a) \quad \mathrm{and} \\
\zeta_1'^3 \equiv pp_1, \quad \zeta_2'^3 \equiv pp_2, \quad \zeta_1'\zeta_2' \equiv p \;(\mathrm{mod.}\,a'),
\end{gather*}
where $\zeta_1$ is conjugate to $\zeta_2$ and $\zeta_1'$ to $\zeta_2'$, we need only choose $\zeta_1''$ so that it is both $\equiv \zeta_1 \;(\mathrm{mod.}\,a)$ and $\equiv \zeta_1' \;(\mathrm{mod.}\,a')$, and take $\zeta_2''$ to be the conjugate of $\zeta_1''$. Since $a$, $a'$ are real, $\zeta_2''$ will then be both $\equiv \zeta_2 \;(\mathrm{mod.}\,a)$ and $\equiv \zeta_2' \;(\mathrm{mod.}\,a')$, and we will have
\[ \zeta_1''^3 \equiv pp_1 \;(\mathrm{mod.}\,aa'), \quad \zeta_2''^3 \equiv pp_2 \;(\mathrm{mod.}\,aa'), \quad \zeta_1''\zeta_2'' \equiv p \;(\mathrm{mod.}\,aa'). \]
So the matter can always be reduced to powers of real primes.

Let $q$ be a real prime $> 3$ different from $p$, and let $a = q^n$. First suppose $q \equiv 2 \;(\mathrm{mod.}\,3)$, so that $q$ is also a complex prime. Since $\left[\frac{pp_1}{q}\right] = 1$, there is a complex number $\zeta_1$ for which $\zeta_1^3 \equiv pp_1 \;(\mathrm{mod.}\,q^n)$ (cf.~\emph{Proof of the reciprocity law for cubic residues}, §~2, in vol.~27 of this journal), and by adding multiples of the modulus we can always arrange for $\zeta_1$ to be relatively prime to $p$.\footnote{One first finds $\zeta_1$ so that $\zeta_1^3 \equiv pp_1 \;(\mathrm{mod.}\,q)$, and then passes to higher powers of the modulus by a familiar method. (Cf.~\emph{Gauss}, Disq. arithm. 88, 101, or \emph{Dirichlet}, Recherches sur les formes quadr. §~9)} If $\zeta_2$ denotes the conjugate of $\zeta_1$, then, since $q^n$ is real, we also have $\zeta_2^3 \equiv pp_2 \;(\mathrm{mod.}\,q^n)$. Multiplying the two congruences just written, if we set $\zeta_1\zeta_2 = \psi$ so that $\psi = \boldsymbol{N}(\zeta_1)$ is \emph{real}, we get $\psi^3 \equiv p^3 \;(\mathrm{mod.}\,q^n)$, or
\[ (\psi - p)(\psi^2 + p\psi + p^2) \equiv 0 \;(\mathrm{mod.}\,q^n). \]
The second factor, which is a quadratic form with determinant $-3$, cannot be divisible by the prime $q$ of the form $3m + 2$. So necessarily $\psi \equiv p \;(\mathrm{mod.}\,q^n)$, that is, $\zeta_1\zeta_2 \equiv p \;(\mathrm{mod.}\,q^n)$.

Now suppose, secondly, that $q \equiv 1 \;(\mathrm{mod.}\,3)$ and $q = \delta_1\delta_2$, where $\delta_1$, $\delta_2$ are conjugate complex primes. Since \Pg{28:341}
\[ \left[\frac{pp_1}{\delta_1}\right] = 1 \quad \mathrm{and} \quad \left[\frac{pp_1}{\delta_2}\right] = 1, \]
the two congruences
\[ z^3 \equiv pp_1 \;(\mathrm{mod.}\,\delta_1^n), \qquad z'^3 \equiv pp_1 \;(\mathrm{mod.}\,\delta_2^n) \]
can be satisfied, and indeed by real values of $z$ and $z'$. If we interchange $\varrho$ and $\varrho^2$ throughout, these two congruences give the following two as well:
\[ z^3 \equiv pp_2 \;(\mathrm{mod.}\,\delta_2^n), \qquad z'^3 \equiv pp_2 \;(\mathrm{mod.}\,\delta_1^n). \]
Multiplying the first by the fourth and setting $zz' = \psi$ gives
\[ \psi^3 \equiv p^3 \;(\mathrm{mod.}\,\delta_1^n), \quad \mathrm{or} \quad (\psi - p)(\psi - \varrho p)(\psi - \varrho^2 p) \equiv 0 \;(\mathrm{mod.}\,\delta_1^n). \]
No two of these three factors can both be divisible by $\delta_1$, for otherwise their difference $(1 - \varrho)p$ or $(1 - \varrho^2)p$ or $(\varrho - \varrho^2)p$ would also be divisible by $\delta_1$, contrary to the assumption about $q$. So one of the three factors must be divisible by the whole modulus $\delta_1^n$, and we can always choose $z$ and $z'$ so that it is the \emph{first}. For since $\varrho$ and $\varrho^2$ are themselves congruent to real numbers modulo $\delta_1^n$, if the values found for $z$ and $z'$ do not already make the first factor $\psi - p$ divisible by $\delta_1^n$, we can make it so by replacing $z'$ by the real number congruent to the complex number $\varrho^2 z'$ or to the complex number $\varrho z'$. Once this is done, choose a complex number $\zeta_1$ that is both $\equiv z \;(\mathrm{mod.}\,\delta_1^n)$ and $\equiv z' \;(\mathrm{mod.}\,\delta_2^n)$, and take $\zeta_2$ to be its conjugate. The three congruences
\[ \zeta_1^3 \equiv pp_1 \;(\mathrm{mod.}\,q^n), \qquad \zeta_2^3 \equiv pp_2 \;(\mathrm{mod.}\,q^n), \qquad \zeta_1 \zeta_2 \equiv p \;(\mathrm{mod.}\,q^n) \]
will then be satisfied. Indeed, $\zeta_1 \equiv z \;(\mathrm{mod.}\,\delta_1^n)$, so $\zeta_1^3 \equiv z^3 \equiv pp_1 \;(\mathrm{mod.}\,\delta_1^n)$, and $\zeta_1 \equiv z' \;(\mathrm{mod.}\,\delta_2^n)$, so $\zeta_1^3 \equiv z'^3 \equiv pp_1 \;(\mathrm{mod.}\,\delta_2^n)$. The difference $\zeta_1^3 - pp_1$ is therefore divisible by the two relatively prime numbers $\delta_1^n$ and $\delta_2^n$, and hence also by their product $q^n$. Further, since $\zeta_2$ is conjugate to $\zeta_1$ and $z$, $z'$ are real and therefore each its own conjugate, we have
\[ \zeta_2 \equiv z \;(\mathrm{mod.}\,\delta_2^n), \qquad \zeta_2 \equiv z' \;(\mathrm{mod.}\,\delta_1^n), \]
and consequently
\[ \zeta_2^3 \equiv z^3 \equiv pp_2 \;(\mathrm{mod.}\,\delta_2^n), \qquad \zeta_2^3 \equiv z'^3 \equiv pp_2 \;(\mathrm{mod.}\,\delta_1^n), \]
and hence also
\[ \zeta_2^3 \equiv pp_2 \;(\mathrm{mod.}\,q^n). \]
Finally, we have $\zeta_1 \zeta_2 \equiv zz' \;(\mathrm{mod.}\,\delta_1^n)$, so $\zeta_1 \zeta_2 \equiv \psi \equiv p \;(\mathrm{mod.}\,\delta_1^n)$. But $\zeta_1 \zeta_2$ and $p$ are real, so the difference $\zeta_1 \zeta_2 - p$ can be divisible by $\delta_1^n$ only if it is also divisible by $q^n$, as was to be proved.

\leavevmode \Pg{28:342} It would not be hard to determine the number of solutions of the congruences, but since knowing this number is of no use for our purpose, we pass over it for brevity and turn to the main subject of this section, finding the reduced forms.

IV. The investigations so far in this section lead to the solution of the following important problem:

\emph{Find all reduced forms whose first coefficient $a$ is a given positive integer with no common divisor with $2(pp_1 - pp_2)$.}

In general, let $\boldsymbol{F}$ be any associated form with first coefficient $a$. Set
\[ a^2\boldsymbol{F} = (au + \lambda v + \lambda' w)(au + \mu v + \mu' w)(au + \nu v + \nu' w), \tag*{(11.)} \]

\[ \lambda = b + (c + d\varrho)\eta + (c + d\varrho^2)\vartheta, \quad \lambda' = b' + (c' + d'\varrho)\eta + (c' + d'\varrho^2)\vartheta \;\; \text{etc.,} \]
as in §~6, where
\[ b, \;\; c, \;\; d, \;\; b', \;\; c', \;\; d' \tag*{(12.)} \]
are real integers satisfying the condition
\[ cd' - c'd = a. \tag*{(13.)} \]
The problem plainly asks for nothing more than finding all possible ways to choose the integers (12.) so that

1) in the expanded and arranged product of the three factors on the right-hand side of (11.), all 10 coefficients have greatest common divisor $a^2$ (\emph{A}.),

2) condition (13.) is satisfied (\emph{B}.) and

3) conditions (9.) are satisfied, namely that
\[ 0 \leqq b < a, \quad c = t, \quad 0 \leqq d < t', \quad 0 \leqq b' < a, \quad c' = 0, \quad d' = t', \tag*{(9.)} \]
where $tt'$ can stand for any decomposition of the number $a$ into a product of two factors (\emph{C}).

Let us attend first and chiefly to condition (\emph{A}.). Since in the expanded product of the three factors (11.) all coefficients are to be divisible by $a^2$, this will hold in particular for the coefficients of $v^3$ and $w^3$, which are as follows:
\[ \left\{\begin{array}{l} b^3 + pp_1(c + d\varrho)^3 + pp_2(c + d\varrho^2)^3 - 3pb(c + d\varrho)(c + d\varrho^2), \\ b'^3 + pp_1(c' + d'\varrho)^3 + pp_2(c' + d'\varrho^2)^3 - 3pb'(c' + d'\varrho)(c' + d'\varrho^2). \end{array}\right. \tag*{(14.)} \]
Let $q$ be any real prime factor of $a$ and let $q^n$ be the highest power of $q$ dividing $a$. Then both expressions in (14.) will be divisible by \Pg{28:343} $q^{2n}$. Since by equation (13.) the highest power of $q$ dividing all four numbers $c$, $d$, $c'$, $d'$ must be $\leqq \sqrt{q^n}$, either for the two numbers $c$, $d$ or for the two numbers $c'$, $d'$ the highest power of $q$ dividing both must be $\leqq \sqrt{q^n}$. Suppose, for example, that this is the case for the two numbers $c$ and $d$. Then all the more, the highest power of $q$ dividing all three numbers $b$, $c$, $d$, which we denote by $q^{\mu}$, will be $\leqq \sqrt{q^n}$. So if we divide the first of the two forms (14.) by $q^{3\mu}$, which is $\leqq \sqrt{q^{3n}}$ and therefore certainly $< q^{2n}$, and by the cubes of the other common factors of $b$, $c$, $d$, the form left after this operation will still be divisible by $q$. Had we assumed that for $c'$, $d'$ the highest power of $q$ dividing both was $\leqq \sqrt{q^n}$, we would have reached the same result for the second form (14.). We infer from this, by §~3, that the prime $q$ must be a divisor of the form $\varPhi$ and hence that for every complex prime factor $\delta$ of $a$ the condition
\[
\left[\frac{pp_1}{\delta}\right] = \left[\frac{pp_2}{\delta}\right] = 1 \tag*{(15.)}
\]
must be satisfied, or, what comes to the same thing by the cubic reciprocity law, that for every real prime factor $q$ of $a$ the condition
\[
\left[\frac{q}{p_1}\right] = 1 \quad \text{must be satisfied.} \tag*{(16.)}
\]

\emph{So if there is any prime factor of $a$ for which conditions} (15.), (16.) \emph{are not satisfied, there are no reduced forms belonging to $a$ at all.}

Let us assume, then, that the number $a$ satisfies all the conditions contained in equation (15.) or (16.). Since every complex prime factor $\delta$ of $a$ satisfies equation (15.), by III. we can find two conjugate complex numbers $\zeta_1$ and $\zeta_2$ satisfying the three congruences
\[
\zeta_1^3 \equiv pp_1, \quad \zeta_2^3 \equiv pp_2, \quad \zeta_1\zeta_2 \equiv p \quad (\mathrm{mod.}\,a^3). \tag*{(17.)}
\]
If, for short, we set
\begin{align*}
au + bv + b'w &= \boldsymbol{U},\\
cv + c'w &= \boldsymbol{V},\\
dv + d'w &= \boldsymbol{W},
\end{align*}

\[
\boldsymbol{V} + \boldsymbol{W}\varrho = \boldsymbol{Y}, \quad \boldsymbol{V} + \boldsymbol{W}\varrho^2 = \boldsymbol{Z},
\]
the expanded product of the three factors in (11.) takes the form
\begin{gather*}
(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta)(\boldsymbol{U} + \boldsymbol{Y}\varrho\eta + \boldsymbol{Z}\varrho^2\vartheta)(\boldsymbol{U} + \boldsymbol{Y}\varrho^2\eta + \boldsymbol{Z}\varrho\vartheta) \tag*{(18.)}\\
= \boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z}.
\end{gather*}
\Pg{28:344} By congruences (17.) this expression (18.) is congruent to the following expression $(\mathrm{mod.}\,a^3)$
\[
\boldsymbol{U}^3 + \zeta_1^3 \boldsymbol{Y}^3 + \zeta_2^3 \boldsymbol{Z}^3 - 3\, \boldsymbol{U}\zeta_1 \boldsymbol{Y}\zeta_2 \boldsymbol{Z}, \tag*{(19.)}
\]
whatever values we give the variables $u, v, w$; and if we arrange both (18.) and (19.) by $u, v, w$, every pair of corresponding coefficients in the two expressions will be congruent modulo $a^3$. Now since all ten coefficients of expression (18.), when arranged, are to be divisible by $a^2$, it is necessary and sufficient that the same hold for expression (19.). Expression (19.) equals the product of the three real and \emph{rational} factors
\[
(\boldsymbol{U} + \boldsymbol{Y}\zeta_1 + \boldsymbol{Z}\zeta_2)(\boldsymbol{U} + \boldsymbol{Y}\varrho\zeta_1 + \boldsymbol{Z}\varrho^2\zeta_2)(\boldsymbol{U} + \boldsymbol{Y}\varrho^2\zeta_1 + \boldsymbol{Z}\varrho\zeta_2). \tag*{(20.)}
\]
Thus it is necessary and sufficient that all ten coefficients in the product of the three factors (20.), expanded and arranged by $u, v, w$, be divisible by $a^2$. The problem is now reduced to finding all possible ways to choose the integers (12.) so that, in the product (20.) expanded and arranged by the variables $u, v, w$, all ten coefficients are divisible by $a^2$ and conditions (\emph{B}.) and (\emph{C}.) are satisfied. Then the condition that $a^2$ be not only a common divisor but the greatest common divisor of the coefficients of the expanded product (11.) will be satisfied of itself, as we shall see later.

V. In the product (20.), arranged by $u, v, w$, which we write as
\[
(au + \boldsymbol{K}v + \boldsymbol{L}w)(au + \boldsymbol{K}'v + \boldsymbol{L}'w)(au + \boldsymbol{K}''v + \boldsymbol{L}''w), \tag*{(21.)}
\]
with
\begin{align*}
\boldsymbol{K} &= b + (c + d\varrho)\zeta_1 + (c + d\varrho^2)\zeta_2; & \boldsymbol{L} &= b' + (c' + d'\varrho)\zeta_1 + (c' + d'\varrho^2)\zeta_2;\\
&= b + c(\zeta_1\Sic{155} + \zeta_2) + d(\varrho\zeta_1 + \varrho^2\zeta_2); & &= b' + c'(\zeta_1 + \zeta_2) + d'(\varrho\zeta_1 + \varrho^2\zeta_2);\\
\boldsymbol{K}' &= b + c(\varrho\zeta_1 + \varrho^2\zeta_2) + d(\varrho^2\zeta_1 + \varrho\zeta_2); & \boldsymbol{L}' &= b' + c'(\varrho\zeta_1 + \varrho^2\zeta_2) + d'(\varrho^2\zeta_1 + \varrho\zeta_2);\\
\boldsymbol{K}'' &= b + c(\varrho^2\zeta_1 + \varrho\zeta_2) + d(\zeta_1 + \zeta_2); & \boldsymbol{L}'' &= b' + c'(\varrho^2\zeta_1 + \varrho\zeta_2) + d'(\zeta_1 + \zeta_2),
\end{align*}
all nine coefficients of the three factors are real integers. We therefore conclude from II. that the most general assumption we can make for all ten coefficients of the expanded product to be divisible by
\[
a^2 = q^{2n} q'^{\,2n'} q''^{\,2n''} \EISdots{4}
\]
is the following:
\[
\left\{\begin{array}{llll}
a, & \boldsymbol{K}, & \boldsymbol{L} & \mathrm{divisible\ by}\ q^{\alpha} q'^{\,\alpha'} q''^{\,\alpha''} \;\EISdots{4},\\
a, & \boldsymbol{K}', & \boldsymbol{L}' & \mathrm{divisible\ by}\ q^{\beta} q'^{\,\beta'} q''^{\,\beta''} \;\EISdots{4},\\
a, & \boldsymbol{K}'', & \boldsymbol{L}'' & \mathrm{divisible\ by}\ q^{\gamma} q'^{\,\gamma'} q''^{\,\gamma''} \;\EISdots{4}
\end{array}\right. \tag*{(\textit{D}.)}
\]
\Pg{28:345} where
\[ \alpha + \beta + \gamma = 2n, \quad \alpha' + \beta' + \gamma' = 2n', \quad \alpha'' + \beta'' + \gamma'' = 2n'' \;\; \mathrm{etc.\ hold.} \]
Let us see what values can be given to the exponents $\alpha$, $\beta$, $\gamma$, and so on.

The linear system
\[ \left\{\begin{array}{lll} a, & \boldsymbol{K}, & \boldsymbol{L} \\ a, & \boldsymbol{K}', & \boldsymbol{L}' \\ a, & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} \tag*{(22.)} \]
is plainly composed of the three systems
\[ \left\{\begin{array}{lll} 1, & \zeta_1, & \zeta_2 \\ 1, & \varrho\,\zeta_1, & \varrho^2\zeta_2 \\ 1, & \varrho^2\zeta_1, & \varrho\,\zeta_2 \end{array}\right\}, \qquad \left\{\begin{array}{lll} 1, & 0, & 0 \\ 0, & 1, & \varrho \\ 0, & 1, & \varrho^2 \end{array}\right\} \quad \mathrm{and} \quad \left\{\begin{array}{lll} a, & b, & b' \\ 0, & c, & c' \\ 0, & d, & d' \end{array}\right\}, \]
whose determinants are, respectively,
\[ 3(\varrho^2 - \varrho)\zeta_1\zeta_2; \quad \varrho^2 - \varrho; \quad a(cd' - c'd) = a^2. \]
Thus the determinant of the system (22.) is
\[ = -9a^2\zeta_1\zeta_2, \]
and hence that of the system
\[ \left\{\begin{array}{lll} 1, & \boldsymbol{K}, & \boldsymbol{L} \\ 1, & \boldsymbol{K}', & \boldsymbol{L}' \\ 1, & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\}, \quad = -9a\zeta_1\zeta_2. \tag*{(23.)} \]

But since $a$ is relatively prime to $2(pp_1 - pp_2)$ and $p_1 - p_2$ is divisible by 3, $a$ is also relatively prime to 9. Likewise, $a$ is relatively prime to $\zeta_1\zeta_2$; for if it were not, by the third of the three congruences (17.) $p$ would also have to have a common divisor with $a$, contrary to the assumption. So the determinant of the system (23.) cannot contain any prime factor of $a$ to a higher power than it occurs in $a$. The determinant is therefore divisible by $q^n$, $q'^{n'}$ etc., but by no higher power of $q$, $q'$, etc. On the other hand, the way the determinant is formed shows that if, for example, for the prime factor $q$, $\alpha$ is the greatest of the three numbers $\alpha$, $\beta$, $\gamma$, or at least no smaller than either of the other two, then the determinant must be divisible by $q^{\beta+\gamma}$. Indeed, this determinant has six terms, each made up of three factors: a unit taken from one of the rows, and a $\boldsymbol{K}$ ($\boldsymbol{K}'$, $\boldsymbol{K}''$) and an $\boldsymbol{L}$ ($\boldsymbol{L}'$, $\boldsymbol{L}''$) taken from the other two rows\Sic{156}. Each of the 6 terms \Pg{28:346} must therefore be divisible by one of the three powers
\[q^{\alpha+\beta}, \quad q^{\alpha+\gamma}\Sic{157}, \quad q^{\beta+\gamma}.\]
Now since $q^{\beta+\gamma}$ is the least of the three powers, it divides the other two and hence all six terms of the determinant. From this and what we noted above it follows that
\[\beta + \gamma \leqq n.\]
On the other hand, $\alpha \leqq n$, since $a$ is divisible by $q^{\alpha}$; and from the first inequality we have $\alpha + \beta + \gamma \leqq \alpha + n$, so, since $\alpha + \beta + \gamma = 2n$, we have $2n \leqq \alpha + n$, $n \leqq \alpha$. Thus we must have both $n \geqq \alpha$ and $n \leqq \alpha$, which requires
\[\alpha = n.\]
\emph{So one of the three numbers $\alpha$, $\beta$, $\gamma$ must be $= n$, while the sum of the other two is also $= n$}. In the same way we prove that one of the numbers $\alpha'$, $\beta'$, $\gamma'$ must be $= n'$ and the sum of the other two must likewise be $= n'$; and so on (\emph{E}.).

Condition (\emph{E}.) considerably limits the number of possible combinations. I now claim, however, that all the combinations $\alpha, \beta, \gamma;\ \alpha', \beta', \gamma';$ etc. that satisfy condition (\emph{E}.) can actually occur in (\emph{D}.), and that \emph{one} and \emph{only one} reduced form corresponds to each of them.

VI. To prove this claim, let us put the values $c = t$, $c' = 0$, $d' = t'$ from (9.) into the expressions for $\boldsymbol{K}$, $\boldsymbol{L}$, and so on. This gives
\[\left\{\begin{array}{rl|rl}
\boldsymbol{K} & = b + t(\zeta_1 + \zeta_2) + d(\varrho\zeta_1 + \varrho^2\zeta_2), & \boldsymbol{L} & = b' + t'(\varrho\zeta_1 + \varrho^2\zeta_2), \\
\boldsymbol{K}' & = b + t(\varrho\zeta_1 + \varrho^2\zeta_2) + d(\varrho^2\zeta_1 + \varrho\zeta_2), & \boldsymbol{L}' & = b' + t'(\varrho^2\zeta_1 + \varrho\zeta_2), \\
\boldsymbol{K}'' & = b + t(\varrho^2\zeta_1 + \varrho\zeta_2) + d(\zeta_1 + \zeta_2), & \boldsymbol{L}'' & = b' + t'(\zeta_1 + \zeta_2),
\end{array}\right. \tag*{(24.)}\]
and all we need to show is that there is always one and only one system of values $b$, $b'$, $t$, $t'$, $d$ for which $b$ and $b'$ lie in the series
\[0,\ 1,\ 2,\ 3,\ \EISdots{4}\, a - 1,\]
$tt' = a$, $d$ lies in the series
\[0,\ 1,\ 2,\ 3,\ \EISdots{4}\, t' - 1,\]
and the congruences
\begin{gather*}
\boldsymbol{K} \equiv \boldsymbol{L} \equiv 0 \;(\mathrm{mod.}\,q^{\alpha} q'^{\alpha'} q''^{\alpha''} \EISdots{4}), \\
\boldsymbol{K}' \equiv \boldsymbol{L}' \equiv 0 \;(\mathrm{mod.}\,q^{\beta} q'^{\beta'} q''^{\beta''} \EISdots{4}), \\
\boldsymbol{K}'' \equiv \boldsymbol{L}'' \equiv 0 \;(\mathrm{mod.}\,q^{\gamma} q'^{\gamma'} q''^{\gamma''} \EISdots{4})
\end{gather*}
are satisfied, where $\alpha$, $\beta$, $\gamma$ are any given combination of (nonnegative \Pg{28:347}) integers, one of which is $= n$ and the sum of the other two is also $= n$, and $\alpha'$, $\beta'$, $\gamma'$ are any given combination of integers, one of which is $= n'$ and the sum of the other two is also $= n'$, and so on.

Of the many cases that can be distinguished here, let us pick one at will that will throw the most light on the matter. It will then be easy to follow this example in examining the other cases.

Let there be three primes $q$, $q'$, $q''$. Of the three exponents $\alpha$, $\beta$, $\gamma$, let $\alpha$ be the least, $\gamma = n$, and $\alpha + \beta = n$; of the three exponents $\alpha'$, $\beta'$, $\gamma'$, let $\beta'$ be the least, $\alpha' = n'$, and $\beta' + \gamma' = n'$; of the three exponents $\alpha''$, $\beta''$, $\gamma''$, let $\gamma''$ be the least, $\beta'' = n''$, and $\alpha'' + \gamma'' = n''$. This is one of the cases that offer the greatest variety.

If we solve the three equations for $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$ with $b$, $t$, $d$ as the unknowns, by the familiar method of determinants, then, since $-9\zeta_1\zeta_2$ is the determinant of the system, we get
\[ -9\zeta_1\zeta_2 b, \qquad -9\zeta_1\zeta_2 t, \qquad -9\zeta_1\zeta_2 d \]
expressed as linear functions of $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$ with integer coefficients. Now since $-9\zeta_1\zeta_2$ is relatively prime to $a$, every common divisor of $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$ that divides $a$ will also divide all three of $b$, $t$, $d$. On the other hand, $q^{\alpha}$ is the least of the three powers $q^{\alpha}$, $q^{\beta}$, $q^{n}$ and therefore divides all three, $q'^{\beta'}$ is the least of the three powers $q'^{n'}$, $q'^{\beta'}$, $q'^{\gamma'}$ and therefore divides all three, and finally $q''^{\gamma''}$ is the least of the three powers $q''^{\alpha''}$, $q''^{n''}$, $q''^{\gamma''}$ and therefore divides all three. So $\boldsymbol{K}$, $\boldsymbol{K}'$, $\boldsymbol{K}''$, and hence also $b$, $t$, $d$, must all three be divisible by
\[ q^{\alpha}\, q'^{\beta'}\, q''^{\gamma''}. \]

If we solve the two equations for $\boldsymbol{L}'$ and $\boldsymbol{L}''$ for $b'$ and $t'$, we get
\[ (1-\varrho^2)(\zeta_1-\varrho\zeta_2)\pdot b', \qquad (1-\varrho^2)(\zeta_1-\varrho\zeta_2)\pdot t' \]
as linear functions of $\boldsymbol{L}'$, $\boldsymbol{L}''$. Likewise, solving the equations for $\boldsymbol{L}$, $\boldsymbol{L}''$ and those for $\boldsymbol{L}$, $\boldsymbol{L}'$ for $b'$, $t'$ gives
\[ (1-\varrho)(\zeta_1-\varrho^2\zeta_2)\pdot b', \qquad (1-\varrho)(\zeta_1-\varrho^2\zeta_2)\pdot t' \]
as linear functions of $\boldsymbol{L}$, $\boldsymbol{L}''$ and
\[ (\varrho^2-\varrho)(\zeta_1-\zeta_2)\pdot b', \qquad (\varrho^2-\varrho)(\zeta_1-\zeta_2)\pdot t' \]
as linear functions of $\boldsymbol{L}$, $\boldsymbol{L}'$. I claim that the three multipliers
\[ (1-\varrho^2)(\zeta_1-\varrho\zeta_2), \qquad (1-\varrho)(\zeta_1-\varrho^2\zeta_2), \qquad (\varrho^2-\varrho)(\zeta_1-\zeta_2) \]
are \Pg{28:348} relatively prime to $a$. Indeed, since $1 - \varrho$, $1 - \varrho^2$, $\varrho^2 - \varrho$ do not divide $a$, we need only show that $\zeta_1$ cannot be congruent to any of the three numbers $\zeta_2$, $\varrho\zeta_2$, $\varrho^2\zeta_2$ modulo a divisor of $a$. If it were, we would also have $\zeta_1^3 \equiv \zeta_2^3$ modulo the same divisor. But $\zeta_1^3 \equiv pp_1$, $\zeta_2^3 \equiv pp_2 \;(\mathrm{mod.}\,a)$, so $pp_1 - pp_2$ would also have to have a common divisor with $a$, contrary to the assumption.

Now since $\boldsymbol{L}'$ and $\boldsymbol{L}''$ are both to be divisible by $q^{\beta}$, $\boldsymbol{L}$ and $\boldsymbol{L}''$ both by $q'^{\gamma'}$, and $\boldsymbol{L}$ and $\boldsymbol{L}'$ both by $q''^{\alpha''}$, $b'$ and $t'$ must both be divisible by
\[ q^{\beta}\, q'^{\gamma'}\, q''^{\alpha''}. \]
But the product of
\[ q^{\alpha}\, q'^{\beta'}\, q''^{\gamma''} \quad \mathrm{and} \quad q^{\beta}\, q'^{\gamma'}\, q''^{\alpha''} \quad \mathrm{is} \quad = a \]
and on the other hand $tt' = a$, so we can only set
\[ t = q^{\alpha}\, q'^{\beta'}\, q''^{\gamma''}, \qquad t' = q^{\beta}\Sic{158}\, q'^{\gamma'}\, q''^{\alpha''}. \]
\emph{Thus $t$ and $t'$ necessarily have the two values just written, $b$, $d$ are divisible by $t$, and $b'$ is divisible by $t'$.}

The congruences
\[ \boldsymbol{K} \equiv 0 \;(\mathrm{mod.}\,q^{\alpha}), \qquad \boldsymbol{L} \equiv 0 \;(\mathrm{mod.}\,q^{\alpha}), \qquad \boldsymbol{L}' \equiv 0 \;(\mathrm{mod.}\,q^{\beta}), \]
and likewise the congruences
\begin{gather*}
\boldsymbol{K}' \equiv 0 \;(\mathrm{mod.}\,q'^{\beta'}), \quad \boldsymbol{L}' \equiv 0 \;(\mathrm{mod}\,q'^{\beta'}), \quad \boldsymbol{L}'' \equiv 0 \;(\mathrm{mod.}\,q'^{\gamma'}), \quad \mathrm{and} \\
\boldsymbol{K}'' \equiv 0 \;(\mathrm{mod.}\,q''^{\gamma''}), \quad \boldsymbol{L}'' \equiv 0 \;(\mathrm{mod.}\,q''^{\gamma''}), \quad \boldsymbol{L} \equiv 0 \;(\mathrm{mod.}\,q''^{\alpha''}),
\end{gather*}
are already satisfied by this choice, so there remain three congruences to solve for each of the three primes.

The first thing now is to choose $b'$ so that
\[ \boldsymbol{L}'' \equiv 0 \;(\mathrm{mod.}\,q^{n}), \qquad \boldsymbol{L} \equiv 0 \;(\mathrm{mod.}\,q'^{n'}), \qquad \boldsymbol{L}' \equiv 0 \;(\mathrm{mod.}\,q''^{n''}). \]
The first of these last three congruences is plainly satisfied by one and only one value of $b'$ for which $0 \leqq b' < q^{n}$; the second by one and only one value for which $0 \leqq b' < q'^{n'}$; and finally the third by one and only one value for which $0 \leqq b' < q''^{n''}$. Hence by \emph{Disq. arithm.} 33. all three are satisfied at once by one and only one value of $b'$ for which
\[ 0 \leqq b' < q^{n}\, q'^{n'}\, q''^{n''}, \quad \mathrm{that\ is,} \quad 0 \leqq b' < a \;\; \mathrm{holds.} \]
For $b'$, just as for $t$ and $t'$, the result thus agrees completely with the claim. It remains to consider $b$ and $d$, which must satisfy the following three systems of congruences:
\[ \left\{\begin{array}{l|l|l}
\boldsymbol{K}' \equiv 0 \;(\mathrm{mod.}\,q^{\beta}), & \boldsymbol{K} \equiv 0 \;(\mathrm{mod.}\,q'^{\alpha'}), & \boldsymbol{K} \equiv 0 \;(\mathrm{mod.}\,q''^{\alpha''}), \\
\boldsymbol{K}'' \equiv 0 \;(\mathrm{mod.}\,q^{\gamma}), & \boldsymbol{K}''\Sic{159} \equiv 0 \;(\mathrm{mod.}\,q'^{\gamma'}), & \boldsymbol{K}' \equiv 0 \;(\mathrm{mod.}\,q''^{\beta''}).
\end{array}\right. \tag*{(25.)} \]

\leavevmode \Pg{28:349} Let us examine the first of these three systems in particular; the other two lead to quite similar considerations. Since $\gamma = n \geqq \beta$, the congruence $\boldsymbol{K}'' \equiv 0$ will also be satisfied modulo $q^{\beta}$. If we eliminate first $b$, then $d$ from the two congruences $\boldsymbol{K}' \equiv 0 \;(\mathrm{mod.}\,q^{\beta})$, $\boldsymbol{K}'' \equiv 0 \;(\mathrm{mod.}\,q^{\beta})$, and note that after this elimination the multiplier of $b$ and $d$ is relatively prime to $a$, we see that the two congruences determine $b$, $d$ completely modulo $q^{\beta}$. So we can make $d$ satisfy the condition $0 \leqq d < q^{\beta}$; likewise we can set $b = b_0 + k q^{\beta}$, where $0 \leqq b_0 < q^{\beta}$ and $k$ is an undetermined integer, and $d$ and $b_0$ will be completely determined. It remains to satisfy the congruence $\boldsymbol{K}'' \equiv 0 \;(\mathrm{mod.}\,q^{\gamma})$, that is, the congruence
\[ b_0 + k q^{\beta} + t(\varrho^2 \zeta_1 + \varrho \zeta_2) + d(\zeta_1 + \zeta_2) \equiv 0 \;(\mathrm{mod.}\,q^{\gamma} = q^{n}), \]
or
\[ k \equiv -\frac{b_0 + t(\varrho^2 \zeta_1 + \varrho \zeta_2) + d(\zeta_1 + \zeta_2)}{q^{\beta}} \;(\mathrm{mod.}\,q^{n-\beta} = q^{\alpha}). \]
Since, by what precedes, the fraction on the right equals an integer, this gives a completely determined value of $k$ for which $0 \leqq k < q^{\alpha}$. Thus $b$, too, is completely determined and satisfies the condition $0 \leqq b < q^{n}$.

So the first of the three systems (25.) completely determines $b$, $d$ modulo $q^{n}$, $q^{\beta}$, in that order; likewise, the other two systems (25.) completely determine $b$, $d$ modulo $q'^{\alpha'} = q'^{n'}$, $q'^{\gamma'}$ and modulo $q''^{\beta''} = q''^{n''}$, $q''^{\alpha''}$, respectively. Since $b$ and $d$ must satisfy all three systems at once, it follows that

$b$ is completely determined modulo $q^{n}$, $q'^{n'}$, $q''^{n''}$, and hence also modulo their product $a$;

$d$ is completely determined modulo $q^{\beta}$, $q'^{\gamma'}$, $q''^{\alpha''}$, and hence also modulo their product $q^{\beta} q'^{\gamma'} q''^{\alpha''} = t'$:

consequently there is only one value of $b$ and only one value of $d$ for which
\[ 0 \leqq b < a, \quad 0 \leqq d < t' \]
and the six congruences (25.) hold.

We get the same result however many distinct prime factors $a$ has and whichever combination (\emph{E}.) of the exponents we take. To make ourselves clearer, by the smallest factor we mean the smallest of three powers such as $q^{\alpha}$, $q^{\beta}$, $q^{\gamma}$; likewise, by the \Pg{28:350} largest and middle factors we mean the largest and the middle of three such powers; and similarly when the letters all carry any number of primes. Now, however many prime factors $a$ may have and whatever combinations of exponents we may form, the same considerations as above will always show \emph{that $t$ must equal the product of all the smallest factors and $t'$ the product of all the middle factors, and that $b$, $d$ must be divisible by $t$ and $b'$ by $t'$.} These assumptions already satisfy one half of all the congruences. Of the other half, one third completely determines the number $b'$ modulo all the largest factors, and hence also modulo their product $a$; the other two thirds completely determine the numbers $b$, $d$ modulo all the largest and middle factors, respectively, and hence also modulo $a$ and $t'$ in that order. So to each combination there corresponds a completely determined $t$ and $t'$, and one, but only one, system of values for $b$, $d$, and $b'$ for which
\[ 0 \leqq b < a, \qquad 0 \leqq d < t', \qquad 0 \leqq b' < a \quad \text{hold.} \]

All the systems found in this way satisfy condition (\emph{B}.), since $cd' - c'd = tt' - 0\pdot d = tt' = a$.

So if we could also show that for all these systems the 10 coefficients of the expanded product (18.) are divisible by $a^2$, but by no other number besides, our claim would be fully proved. Whatever the greatest common divisor $h$ of these 10 coefficients may be, it must be a divisor of $a^3$, since $a^3$ is the first of the 10 coefficients. But the product of the three factors in (20.) is congruent to the product (18.) in all ten coefficients modulo $a^3$, so $h$ is also the greatest common divisor of the coefficients of the product (20.). Now if any prime factor of $a$, say $q$, occurred to a higher power in $h$ than it does in $a^2$, then by II. this power of $q$ would have to be distributed among the three linear factors (20.) in such a way that the three coefficients of the first, second, and third factors were divisible by $q^{\alpha}$, $q^{\beta}$, $q^{\gamma}$, respectively, with $\alpha + \beta + \gamma > 2n$. From this assumption we conclude, just as above in V., that the sum of the two smallest of the three numbers $\alpha$, $\beta$, $\gamma$ must satisfy, say, $\beta + \gamma \leqq n$, so that also $\alpha + \beta + \gamma \leqq n + \alpha$. But now we do not have $2n = \alpha + \beta + \gamma$ as above; instead we have $2n < \alpha + \beta + \gamma$, which gives $2n < n + \alpha$, $n < \alpha$. Yet we also have $n \geqq \alpha$, since $a$ is to be divisible by $q^{\alpha}$; so we have $n < \alpha$ and $n \geqq \alpha$ at the same time, a contradiction. Thus necessarily $h = a^2$; for \Pg{28:351} the highest power occurring in $h$ of any prime factor $q$ of $a$ cannot be $< q^{2n}$ either, as is already clear from how the values of $b$, $d$, $b'$, $t$, $t'$ were determined above.

VII. Since to each combination of nonnegative integers
\[
\tag*{(\textit{E}.)}
\left\{\begin{array}{lll}
\alpha, & \beta, & \gamma, \\
\alpha', & \beta', & \gamma', \\
\alpha'', & \beta'', & \gamma'', \\
\alpha''', & \beta''', & \gamma''', \\
\multicolumn{3}{l}{\EISdots{10},}
\end{array}\right.
\]
where in the first row one entry and the sum of the other two both equal $n$, in the second row one entry and the sum of the other two both equal $n'$, and so on, there corresponds one and only one reduced form; and since all these reduced forms are distinct (for any given reduced form completely determines the three factors of the product (20.), and since all the coefficients of this product are divisible by $a^2$ and only by $a^2$, each reduced form corresponds to only one completely determined distribution of the factors of $a^2$ among the three factors of the product (20.), and hence to one and only one combination (\emph{E}.)); the \emph{number of all reduced forms is equal to the number of possible combinations} (\emph{E}). Clearly we find the latter number by counting separately the combinations $\alpha$, $\beta$, $\gamma$, the combinations $\alpha'$, $\beta'$, $\gamma'$, the combinations $\alpha''$, $\beta''$, $\gamma''$, and so on, and taking the product of all these counts. All combinations $\alpha$, $\beta$, $\gamma$ are listed in the following table:
\[
\begin{array}{ccc|ccc|ccc}
\alpha, & \beta, & \gamma & \alpha, & \beta, & \gamma & \alpha, & \beta, & \gamma \\
n, & 0, & n & n, & n, & 0 & 0, & n, & n \\
n, & 1, & n-1 & n-1, & n, & 1 & 1, & n-1, & n \\
n, & 2, & n-2 & n-2, & n, & 2 & 2, & n-2, & n \\
n, & 3, & n-3 & n-3, & n, & 3 & 3, & n-3, & n \\
\EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} \\
\EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} & \EISdots{1} \\
n, & n-2, & 2 & 2, & n, & n-2 & n-2, & 2, & n \\
n, & n-1, & 1 & 1, & n, & n-1 & n-1, & 1, & n.
\end{array}
\]
Their number is therefore $= 3n$; likewise $3n'$ is the number of combinations $\alpha'$, $\beta'$, $\gamma'$, $3n''$ the number of combinations $\alpha''$, $\beta''$, $\gamma''$, and so on. Hence the number of all combinations (\emph{E}.) is \Pg{28:352}
\[ = 3n\pdot 3n'\pdot 3n''\pdot 3n'''\EISdots{4}; \]
the number of reduced forms is therefore just as large.

The result of the investigation, then, is this:

``\emph{For there to be reduced forms with first coefficient} $a$, \emph{which is assumed to be relatively prime to} $2(pp_1\Sic{160} - pp_2)$, \emph{it is necessary and sufficient that every real prime factor of} $a$ \emph{be a cubic residue modulo} $p$. \emph{If this condition is met, all the reduced forms can be found by following the instructions in IV., V., and VI.; and if we put}
\[ a = q_1^{n_1}\, q_2^{n_2}\, q_3^{n_3} \EISdots{4} q_\mu^{n_\mu}, \]
\emph{the number of reduced forms belonging to} $a$ \emph{is given by the formula}
\[ 3^{\mu}\pdot n_1\pdot n_2\pdot n_3 \EISdots{4} n_\mu, \]
\emph{that is, by the product of all the exponents of the distinct prime factors of} $a$, \emph{multiplied by a power of} $3$ \emph{whose exponent is the number of these prime factors.}''

Note that the result still holds when $a = 1$; in this special case there are no prime factors $q > 1$ at all, so our formula gives $3^0 = 1$. And indeed there is only one reduced form with first coefficient 1, namely the fundamental form $\varPhi$, for which $b = 0$, $c = 1$, $d = 0$, $b' = 0$, $c' = 0$, $d' = 1$, $t = t' = 1$.

We turn to the transformation of the associated forms.

\par\Needspace{10\baselineskip}%
\Sec{§~8.}{§ 8}

\Keep\Sub{Theory of the transformation of associated forms.}

I. ``If two linear systems in 3 variables, $\boldsymbol{S}$ and $\boldsymbol{T}$, whose determinants we assume to be $= 1$, give the system $\boldsymbol{S}'$ by composition, I claim the following: 1) If the coefficients of both systems $\boldsymbol{S}$ and $\boldsymbol{T}$ are integers, then the coefficients of the system $\boldsymbol{S}'$ are integers. 2) If the coefficients of one of the systems being composed and of the resulting system are integers, then so are the coefficients of the other system being composed. 3) If the coefficients of one of the systems being composed are integers and those of the other are fractions with denominator $m$, which cannot be reduced any further in at least one coefficient, then the coefficients of $\boldsymbol{S}'$ cannot all be integers either. Instead, some or all will have denominator $m$ and no other denominator, and at least one coefficient of the system $\boldsymbol{S}'$ will be an irreducible fraction. 4) If $\boldsymbol{S}$ and $\boldsymbol{S}'$ are given systems \Pg{28:353} with integer coefficients, then we can always find one and only one system $\boldsymbol{T}$ with integer coefficients such that composing $\boldsymbol{S}$ with it gives $\boldsymbol{S}'$; and if $\boldsymbol{T}$ and $\boldsymbol{S}'$ are given with integer coefficients, we can always find one and only one system $\boldsymbol{S}$ such that composing it with $\boldsymbol{T}$ gives $\boldsymbol{S}'$. In other words, in the symbolic equation between systems with integer coefficients
\[ \boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}', \]
any two of the three systems completely determine the third.''

All these claims follow easily from the fact that the coefficients of a composed system are linear functions of the coefficients of either of the two systems being composed, with the other held fixed. This gives the first claim at once. For the second, note that the determinant of the system $\boldsymbol{S}$, like that of the system $\boldsymbol{T}$, is equal to one. Consequently their inverse systems, which we denote in the same order by $\frac{1}{\boldsymbol{S}}$, $\frac{1}{\boldsymbol{T}}$, have integer coefficients whenever $\boldsymbol{S}$, $\boldsymbol{T}$, respectively, do. Now since clearly $\boldsymbol{S} = \boldsymbol{S}' \times \frac{1}{\boldsymbol{T}}$, $\boldsymbol{T} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$, the second claim reduces to the first. Further, the linear dependence of the coefficients of $\boldsymbol{S}'$ shows that, if either $\boldsymbol{S}$ or $\boldsymbol{T}$ has integer coefficients, the common denominator of the coefficients of the other must be divisible by the common denominator of the coefficients of $\boldsymbol{S}'$. Conversely, since $\boldsymbol{S} = \boldsymbol{S}' \times \frac{1}{\boldsymbol{T}}$, or $\boldsymbol{T} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$, the same reasoning shows that the first common denominator is a divisor of the second. So each of these common denominators divides the other, and they are therefore equal. This proves the third claim as well. The fourth is easy to prove too. If the two systems $\boldsymbol{S}$ and $\boldsymbol{T}$ are given, they completely determine $\boldsymbol{S}'$; and if the first two have integer coefficients, then by 1) so does the last. Let $\boldsymbol{T}$ be an as yet unknown system satisfying the equation $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$. Since the systems on the left and right of this equation are to be identical, they will remain identical if we compose the system $\frac{1}{\boldsymbol{S}}$ with both. This gives $\boldsymbol{T} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$, so for $\boldsymbol{T}$ we must take this completely determined system, and no other. Likewise, when $\boldsymbol{T}$ and $\boldsymbol{S}'$ \Pg{28:354} are given, composing both sides of the equation $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$ with the system $\frac{1}{\boldsymbol{T}}$ gives for $\boldsymbol{S}$ the completely determined system
\[ \boldsymbol{S} = \boldsymbol{S}' \times \frac{1}{\boldsymbol{T}}. \]

All this holds for linear systems in $n$ variables with determinant $= 1$ as well. In passing, we can base an algorithm for calculating with linear systems on this: apply the ordinary rules for multiplying, dividing, and raising to powers to symbolic equations between linear systems. This always gives correct symbolic equations; the only precaution is that the order of the factors, that is, the order of the systems being composed, must \emph{not} be changed.

Let $\boldsymbol{F}, \boldsymbol{G}, \boldsymbol{F}'$ be three equivalent associated forms. Let $\boldsymbol{S}$ be a fixed transformation taking $\boldsymbol{F}$ into $\boldsymbol{G}$, and let $\boldsymbol{T}$ stand for all possible transformations taking $\boldsymbol{G}$ into $\boldsymbol{F}'$. Then I claim that $\boldsymbol{S}'$, given by the symbolic equation $\boldsymbol{S}' = \boldsymbol{S} \times \boldsymbol{T}$, will stand for all possible transformations from $\boldsymbol{F}$ to $\boldsymbol{F}'$. For on the one hand $\boldsymbol{F}$ goes over into $\boldsymbol{G}$ under $\boldsymbol{S}$, and $\boldsymbol{G}$ into $\boldsymbol{F}'$ under $\boldsymbol{T}$, so $\boldsymbol{F}$ goes over into $\boldsymbol{F}'$ under the composed substitution $\boldsymbol{S}'$. On the other hand, to each $\boldsymbol{S}'$ there corresponds a completely determined $\boldsymbol{T}$ that satisfies the equation above and takes $\boldsymbol{G}$ into $\boldsymbol{F}'$. Solving the equation above for $\boldsymbol{T}$ gives the completely determined system $\boldsymbol{T} = \frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$, and this substitution does indeed take $\boldsymbol{G}$ into $\boldsymbol{F}'$. For under the substitution $\frac{1}{\boldsymbol{S}}$, $\boldsymbol{G}$ goes over into $\boldsymbol{F}$, and under the substitution $\boldsymbol{S}'$, by hypothesis, $\boldsymbol{F}$ goes over into $\boldsymbol{F}'$; so under the composed substitution $\frac{1}{\boldsymbol{S}} \times \boldsymbol{S}'$ the form $\boldsymbol{G}$ goes over into $\boldsymbol{F}'$. Conversely, if $\boldsymbol{S}$ stands for a fixed substitution from $\boldsymbol{F}$ to $\boldsymbol{G}$, and $\boldsymbol{S}'$ stands in turn for all possible substitutions from $\boldsymbol{F}$ to $\boldsymbol{F}'$, then the equation $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$ gives for $\boldsymbol{T}$ all the substitutions that take $\boldsymbol{G}$ into $\boldsymbol{F}'$. For this equation gives for every $\boldsymbol{T}$ a completely determined $\boldsymbol{S}'$, and for every $\boldsymbol{S}'$ a completely determined $\boldsymbol{T}$ which, as we have already proved, transforms $\boldsymbol{G}$ into $\boldsymbol{F}'\Sic{161}$. So if we put in place of $\boldsymbol{S}'$ all possible substitutions that transform $\boldsymbol{F}$ into $\boldsymbol{F}'$, the equation gives for each of them one and only one substitution $\boldsymbol{T}$ that transforms $\boldsymbol{G}$ into $\boldsymbol{F}'$. Nor can there be any other transformation from $\boldsymbol{G}$ to $\boldsymbol{F}'$ that cannot be derived in this way, by the equation, from a transformation from $\boldsymbol{F}$ to $\boldsymbol{F}'$; for \Pg{28:355} suppose, if possible, that $\boldsymbol{T}$ is one of these other transformations. Since $\boldsymbol{G}$ goes over under $\boldsymbol{T}$ into $\boldsymbol{F}'$, and $\boldsymbol{F}$ into $\boldsymbol{G}$ under $\boldsymbol{S}$, it follows that $\boldsymbol{F}$ goes over into $\boldsymbol{F}'$ under $\boldsymbol{S} \times \boldsymbol{T}$. So once again $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$ is one of the transformations that take $\boldsymbol{F}$ into $\boldsymbol{F}'$. The following theorems are proved in exactly the same way. If in the symbolic equation $\boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}'$, $\boldsymbol{S}$ stands for all possible transformations from $\boldsymbol{F}$ to $\boldsymbol{G}$ and $\boldsymbol{T}$ for a fixed transformation from $\boldsymbol{G}$ to $\boldsymbol{F}'$, then $\boldsymbol{S}'$ gives all possible transformations from $\boldsymbol{F}$ to $\boldsymbol{F}'\Sic{162}$. Conversely, if $\boldsymbol{S}'$ denotes all possible transformations from $\boldsymbol{F}$ to $\boldsymbol{F}'$, while $\boldsymbol{T}$ retains the same meaning, then $\boldsymbol{S}$ gives all possible transformations from $\boldsymbol{F}$ to $\boldsymbol{G}$. Finally, if in the equation we have written so often $\boldsymbol{S}$ denotes all possible transformations from $\boldsymbol{F}$ to $\boldsymbol{G}$ and $\boldsymbol{S}'$ a fixed transformation from $\boldsymbol{F}$ to $\boldsymbol{F}'$, then $\boldsymbol{T}$ gives all possible transformations from $\boldsymbol{G}$ to $\boldsymbol{F}'$. And if $\boldsymbol{T}$ denotes all possible transformations from $\boldsymbol{G}$ to $\boldsymbol{F}'$ and $\boldsymbol{S}'$ a fixed transformation from $\boldsymbol{F}$ to $\boldsymbol{F}'$, then $\boldsymbol{S}$ gives all possible transformations from $\boldsymbol{F}$ to $\boldsymbol{G}$. All these results can be stated briefly as follows.

``If in the symbolic equation
\[ \boldsymbol{S} \times \boldsymbol{T} = \boldsymbol{S}' \]
any one of the three letters runs through all its values while a second stays fixed, then the third also runs through all its values.''

If in the results we have just found we take any two of the three forms to be identical, that is, if we set either $\boldsymbol{F} = \boldsymbol{G}$, or $\boldsymbol{G} = \boldsymbol{F}'$, or $\boldsymbol{F} = \boldsymbol{F}'$, we get the following results. We find all substitutions from a form $\boldsymbol{F}$ to a form $\boldsymbol{G}$ by composing any one of them with all substitutions of $\boldsymbol{G}$ \emph{into itself}, or by composing all substitutions of $\boldsymbol{F}$ into itself with that one. Conversely, if $\boldsymbol{S}$ denotes all substitutions from $\boldsymbol{F}$ to $\boldsymbol{G}$ and $\boldsymbol{S}_0$ a particular one of them, we find all substitutions of $\boldsymbol{F}$ into itself by looking, for each substitution $\boldsymbol{S}$, for one that, when composed with $\boldsymbol{S}_0$, gives $\boldsymbol{S}$; and we find all substitutions of $\boldsymbol{G}$ into itself by looking, for each $\boldsymbol{S}$, for a substitution with which $\boldsymbol{S}_0$ can be composed to give $\boldsymbol{S}$.

The following consideration is more general. We are given five equivalent associated forms
\[ \boldsymbol{F},\ \ \boldsymbol{G},\ \ \boldsymbol{H},\ \ \boldsymbol{I},\ \ \boldsymbol{K} \]
and know a transformation $\mathfrak{A}$ of $\boldsymbol{F}$ into $\boldsymbol{G}$, one $\mathfrak{B}$ of $\boldsymbol{F}$ \Pg{28:356}into $\boldsymbol{H}$, one $\mathfrak{C}$ of $\boldsymbol{F}$ into $\boldsymbol{I}$, one $\mathfrak{D}$ of $\boldsymbol{F}$ into $\boldsymbol{K}$, and in addition all possible transformations $\boldsymbol{S}$ of $\boldsymbol{I}$ into $\boldsymbol{K}$. From these data we are to find all substitutions of $\boldsymbol{G}$ into $\boldsymbol{H}$.
\begin{EIStable}
\EIStabstart\begin{adjustbox}{max width=\linewidth}\renewcommand{\arraystretch}{1.3}\begin{tabular}{r|l}
Transformation: & by the substitution \\
\hline
$\boldsymbol{F}$ into $\boldsymbol{G}$ & $\mathfrak{A}$, \\
hence $\boldsymbol{G}$ into $\boldsymbol{F}$ & $\frac{1}{\mathfrak{A}}$; \\
$\boldsymbol{F}$ into $\boldsymbol{I}$ & $\mathfrak{C}$, \\
hence $\boldsymbol{G}$ into $\boldsymbol{I}$ & $\frac{1}{\mathfrak{A}} \times \mathfrak{C}$; \\
$\boldsymbol{I}$ into $\boldsymbol{K}$ & $\boldsymbol{S}$, \\
hence $\boldsymbol{G}$ into $\boldsymbol{K}$ & $\frac{1}{\mathfrak{A}} \times \mathfrak{C} \times \boldsymbol{S}$; \\
$\boldsymbol{K}$ into $\boldsymbol{F}$ & $\frac{1}{\mathfrak{D}}$, \\
hence $\boldsymbol{G}$ into $\boldsymbol{F}$ & $\frac{1}{\mathfrak{A}} \times \mathfrak{C} \times \boldsymbol{S} \times \frac{1}{\mathfrak{D}}$; \\
$\boldsymbol{F}$ into $\boldsymbol{H}$ & $\mathfrak{B}$, \\
hence $\boldsymbol{G}$ into $\boldsymbol{H}$ & $\frac{1}{\mathfrak{A}} \times \mathfrak{C} \times \boldsymbol{S} \times \frac{1}{\mathfrak{D}} \times \mathfrak{B} = \boldsymbol{T}$. \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}
This last formula thus gives transformations of $\boldsymbol{G}$ into $\boldsymbol{H}$. Following the same path backward, we see that to each $\boldsymbol{T}$ there corresponds a completely determined $\boldsymbol{S}$, so $\boldsymbol{T}$ gives \emph{all} transformations of $\boldsymbol{G}$ into $\boldsymbol{H}$.

We see, then, that all problems about transformations of forms can be reduced to transforming any two forms of the same class into one another, or, since these two can be taken to be identical, to transforming any one form of that class into itself.

II. \emph{Problem}. ``Find all transformations (with integer coefficients) under which an associated form goes over into itself.''

Let $\boldsymbol{F}$ be the given associated form, let $a$ be its first coefficient, and let
\[ a^2\boldsymbol{F} = (au + \lambda v + \lambda' w)(au + \mu v + \mu' w)(au + \nu v + \nu' w) = \varphi(u, v, w)\,\psi(u, v, w)\,\chi(u, v, w), \]

\begin{align*}
\lambda &= b + e\eta + f\vartheta, & \lambda' &= b' + e'\eta + f'\vartheta,\\
\mu &= b + e\varrho\eta + f\varrho^2\vartheta, & \mu' &= b' + e'\varrho\eta + f'\varrho^2\vartheta,\\
\nu &= b + e\varrho^2\eta + f\varrho\vartheta, & \nu' &= b' + e'\varrho^2\eta + f'\varrho\vartheta,
\end{align*}
\Pg{28:357}
\begin{gather*}
e = c + d\varrho, \qquad f = c + d\varrho^2,\\
e' = c' + d'\varrho, \qquad f' = c' + d'\varrho^2,\\
cd' - c'd = a; \qquad \eta = \sqrt[3]{(pp_1)}, \qquad \vartheta = \sqrt[3]{(pp_2)}.
\end{gather*}
If the form $\boldsymbol{F}$ goes over into itself under the substitution
\[
\left\{\begin{array}{l} \alpha,\ \alpha',\ \alpha'' \\ \beta,\ \beta',\ \beta'' \\ \gamma,\ \gamma',\ \gamma'' \end{array}\right\}, \tag*{(1.)}
\]
then $a^2\boldsymbol{F}$ also remains unchanged under this substitution, and conversely. So we have to find all substitutions (1.) that leave $a^2\boldsymbol{F}$ unchanged. Under substitution (1.) the three linear factors of $a^2\boldsymbol{F}$ go over into
\[
(\boldsymbol{I}u + \boldsymbol{K}v + \boldsymbol{L}w), \qquad (\boldsymbol{I}'u + \boldsymbol{K}'v + \boldsymbol{L}'w), \qquad (\boldsymbol{I}''u + \boldsymbol{K}''v + \boldsymbol{L}''w),
\]
where
\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
\boldsymbol{I} = a\alpha + \lambda\beta + \lambda'\gamma = \varphi(\alpha,\beta,\gamma), \;\; \boldsymbol{K} = a\alpha' + \lambda\beta' + \lambda'\gamma' = \varphi(\alpha',\beta',\gamma'), \;\; \boldsymbol{L} = a\alpha'' + \lambda\beta'' + \lambda'\gamma'' = \varphi(\alpha'', \beta'', \gamma''),\\
\boldsymbol{I}' = a\alpha + \mu\beta + \mu'\gamma = \psi(\alpha,\beta,\gamma), \;\; \boldsymbol{K}' = a\alpha' + \mu\beta' + \mu'\gamma' = \psi(\alpha',\beta',\gamma'), \;\; \boldsymbol{L}' = a\alpha'' + \mu\beta'' + \mu'\gamma'' = \psi(\alpha'', \beta'', \gamma''),\\
\boldsymbol{I}'' = a\alpha + \nu\beta + \nu'\gamma = \chi(\alpha,\beta,\gamma), \;\; \boldsymbol{K}'' = a\alpha' + \nu\beta' + \nu'\gamma' = \chi(\alpha',\beta',\gamma'), \;\; \boldsymbol{L}'' = a\alpha'' + \nu\beta'' + \nu'\gamma'' = \chi(\alpha'', \beta'', \gamma'')
\end{gathered}$}.\]
The product of these three factors must therefore be identically equal to the product of the three original factors of $a^2\boldsymbol{F}$. Since we are looking only for all the substitutions under which $\boldsymbol{F}$ goes over \emph{into itself}, and \emph{not} at the same time for all those under which $\boldsymbol{F}$ goes over into one of its \emph{corresponding forms}, it is enough, by what was said in §~5, III, to make the following assumptions: first,
\[
\frac{\boldsymbol{I}}{a} \pdot \frac{\boldsymbol{I}'}{a} \pdot \frac{\boldsymbol{I}''}{a} = 1, \tag*{(2.)}
\]
and second,
\[
\frac{\boldsymbol{I}}{a} = \frac{\boldsymbol{K}}{\lambda} = \frac{\boldsymbol{L}}{\lambda'}; \qquad \frac{\boldsymbol{I}'}{a} = \frac{\boldsymbol{K}'}{\mu} = \frac{\boldsymbol{L}'}{\mu'}; \qquad \frac{\boldsymbol{I}''}{a} = \frac{\boldsymbol{K}''}{\nu} = \frac{\boldsymbol{L}''}{\nu'}, \tag*{(3.)}
\]
where clearly all the denominators are nonzero. These assumptions are necessary and sufficient for our two products to be identical. We can see, by the way, that the first system of equations in (3.) implicitly contains the second and third as corresponding relations, so we need to consider only the first. The task now is to find all integer values of the transformation coefficients in (1.) that satisfy equations (2.) and (3.) and make the determinant of system (1.) equal to one.

If we put, as we plainly may, \Pg{28:358}
\begin{align*}
\frac{\boldsymbol{I}}{a} &= \boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta = \boldsymbol{A},\\
\frac{\boldsymbol{I}'}{a} &= \boldsymbol{U} + \boldsymbol{Y}\varrho\eta + \boldsymbol{Z}\varrho^2\vartheta = \boldsymbol{B},\\
\frac{\boldsymbol{I}''}{a} &= \boldsymbol{U} + \boldsymbol{Y}\varrho^2\eta + \boldsymbol{Z}\varrho\vartheta = \boldsymbol{C},
\end{align*}
where $\boldsymbol{Y} = \boldsymbol{V} + \boldsymbol{W}\varrho$, $\boldsymbol{Z} = \boldsymbol{V} + \boldsymbol{W}\varrho^2$ and $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ stand for real numbers that are in general only \emph{rational}, equation (2.) becomes
\[
\boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z} = 1, \tag*{(4.)}
\]
and the first system of equations in (3.) gives
\[
\boldsymbol{I} = a\boldsymbol{A}, \quad \boldsymbol{K} = \lambda \boldsymbol{A}, \quad \boldsymbol{L} = \lambda' \boldsymbol{A}. \tag*{(5.)}
\]
Comparing separately the real parts and the coefficients of $\eta$ and of $\vartheta$ in each of these last three equations, we get the following nine:
\[
\left.\begin{array}{r@{\qquad}r@{\;}l}
\text{(6.)} & a\alpha + b\beta + b'\gamma & = a\boldsymbol{U},\\
\text{(7.)} & e\beta + e'\gamma & = a\boldsymbol{Y},\\
\text{(8.)} & f\beta + f'\gamma & = a\boldsymbol{Z},
\end{array}\right\}\quad (\mathfrak{A}.),
\]

\[
\left.\begin{array}{r@{\qquad}r@{\;}l}
\text{(9.)} & a\alpha' + b\beta' + b'\gamma' & = b\boldsymbol{U} + pf\boldsymbol{Y} + pe\boldsymbol{Z},\\
\text{(10.)} & e\beta' + e'\gamma' & = e\boldsymbol{U} + b\boldsymbol{Y} + p_2f\boldsymbol{Z},\\
\text{(11.)} & f\beta' + f'\gamma' & = f\boldsymbol{U} + p_1e\boldsymbol{Y} + b\boldsymbol{Z},
\end{array}\right\}\quad (\mathfrak{B}.),
\]

\[
\left.\begin{array}{r@{\qquad}r@{\;}l}
\text{(12.)} & a\alpha'' + b\beta'' + b'\gamma'' & = b'\boldsymbol{U} + pf'\boldsymbol{Y} + pe'\boldsymbol{Z},\\
\text{(13.)} & e\beta'' + e'\gamma'' & = e'\boldsymbol{U} + b'\boldsymbol{Y} + p_2f'\boldsymbol{Z},\\
\text{(14.)} & f\beta'' + f'\gamma'' & = f'\boldsymbol{U} + p_1e'\boldsymbol{Y} + b'\boldsymbol{Z}.
\end{array}\right\}\quad (\mathfrak{C}.).
\]

These nine equations serve to determine the 9 transformation coefficients. They fall into three systems of three, since (6.), (7.), (8.) contain only $\alpha$, $\beta$, $\gamma$; (9.), (10.), (11.) only $\alpha'$, $\beta'$, $\gamma'$, and (12.), (13.), (14.) only $\alpha''$, $\beta''$, $\gamma''$. We must now find all rational values of $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ that satisfy equation (4.) and that, when put into equations (6.) through (14.), make those equations, on being solved for $\alpha$, $\beta$, $\gamma$, $\alpha'$, $\beta'$, $\gamma'$, $\alpha''$, $\beta''$, $\gamma''$, give 1) \emph{integer} values for these transformation coefficients, and 2) values for which the determinant of system (1.) is equal to one. To settle the second condition first, let $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ be any fixed rational values satisfying equation (4.), and let the systems ($\mathfrak{A}$.), ($\mathfrak{B}$.), ($\mathfrak{C}$.) be solved for the transformation coefficients. They give completely determined values, since the determinant of all three systems is $= a(ef' - e'f) = a(\varrho^2 - \varrho)(cd' - c'd) = (\varrho^2 - \varrho)a^2$, and so is nonzero. I claim \Pg{28:359} that the values found in this way always make the determinant of (1.) $=1$. Let this determinant be denoted for a moment by $\varDelta$. The system
\[ \left\{\begin{array}{lll} \boldsymbol{I}, & \boldsymbol{K}, & \boldsymbol{L} \\ \boldsymbol{I}', & \boldsymbol{K}', & \boldsymbol{L}' \\ \boldsymbol{I}'', & \boldsymbol{K}'', & \boldsymbol{L}'' \end{array}\right\} = \boldsymbol{S}, \]
whose determinant we denote by $\varDelta'$, is plainly the composition of the system
\[ \left\{\begin{array}{lll} a, & \lambda, & \lambda' \\ a, & \mu, & \mu' \\ a, & \nu, & \nu' \end{array}\right\} = \boldsymbol{T}, \]
with determinant $=\varDelta''$, and (1.); so we have $\varDelta'=\varDelta\pdot\varDelta''$. Dividing the three rows of the system $\boldsymbol{S}$ by $\frac{\boldsymbol{I}}{a}$, $\frac{\boldsymbol{I}'}{a}$, $\frac{\boldsymbol{I}''}{a}$ in that order gives the system
\[ \left\{\begin{array}{lll} a, & \dfrac{a\boldsymbol{K}}{\boldsymbol{I}}, & \dfrac{a\boldsymbol{L}}{\boldsymbol{I}} \\[2ex] a, & \dfrac{a\boldsymbol{K}'}{\boldsymbol{I}'}, & \dfrac{a\boldsymbol{L}'}{\boldsymbol{I}'} \\[2ex] a, & \dfrac{a\boldsymbol{K}''}{\boldsymbol{I}''}, & \dfrac{a\boldsymbol{L}''}{\boldsymbol{I}''} \end{array}\right\} = \boldsymbol{S}', \]
whose determinant is plainly equal to $\frac{a}{\boldsymbol{I}}\cdot\frac{a}{\boldsymbol{I}'}\cdot\frac{a}{\boldsymbol{I}''}\cdot\varDelta' = \frac{a}{\boldsymbol{I}}\cdot\frac{a}{\boldsymbol{I}'}\cdot\frac{a}{\boldsymbol{I}''}\cdot\varDelta\pdot\varDelta''$. Now since we assume that equations (6.) through (14.) and equation (4.) are satisfied, equations (3.) and equation (2.) will be satisfied as well. Equations (3.) show that the two systems $\boldsymbol{S}'$ and $\boldsymbol{T}$ are identical, so their determinants are identical too. It follows that
\[ \varDelta'' = \frac{a}{\boldsymbol{I}}\cdot\frac{a}{\boldsymbol{I}'}\cdot\frac{a}{\boldsymbol{I}''}\pdot\varDelta\pdot\varDelta'', \]
hence, by (2.), $\varDelta=1$, as we wanted to prove. Since the second of the conditions above is always met, only the first remains to be satisfied. To that end we make the following two claims:

1) \emph{For equations} (6.) \emph{through} (14.) \emph{to give \textit{integer} values for all nine transformation coefficients, $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ must themselves be \textit{integers},} and \Pg{28:360} 2) \emph{if $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ stand for any \textit{integers} that satisfy equation} (4.), \emph{then equations} (6.) \emph{through} (14.) \emph{always give \textit{integer} values for all 9 transformation coefficients.}

We cannot yet prove these two claims in full. Their truth will become clear only later, and for now we must be content with the following remarks. It follows from equations $(\mathfrak{A}.)$ that integer values of the transformation coefficients always give integer values of $a\boldsymbol{U}$, $a\boldsymbol{V}$, $a\boldsymbol{W}$, and that conversely, to get integer values of the former, we must use no values of $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ other than those of the form
\[ \boldsymbol{U} = \frac{\boldsymbol{U}'}{a}, \quad \boldsymbol{V} = \frac{\boldsymbol{V}'}{a}, \quad \boldsymbol{W} = \frac{\boldsymbol{W}'}{a}, \tag*{(15.)} \]
where $\boldsymbol{U}'$, $\boldsymbol{V}'$, $\boldsymbol{W}'$ are integers. If we solve equations (6.) through (14.) for $\alpha$, $\beta$, $\gamma$; $\alpha'$, $\beta'$, $\gamma'$; $\alpha''$, $\beta''$, $\gamma''$, we see, even without actually carrying out the operation, that the only denominators that can enter the formulas for these unknowns are, first, the denominator $a$ already present in $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$, and second, the determinant of the systems $(\mathfrak{A}.)$, $(\mathfrak{B}.)$, $(\mathfrak{C}.)$, whose value, as we already noted, is $= a(ef' - e'f) = (\varrho^2 - \varrho)a^2$. And since $\varrho^2 - \varrho$ can plainly be removed (this is easiest to see if we split equations (6.) through (14.) into equations containing only real quantities), we see that the values of $\alpha$, $\beta$, and so on found in this way can have at most $a^3$, or a divisor of $a^3$, as their common denominator.

From all this we can at least conclude the following. ``There are no transformations of $\boldsymbol{F}$ into itself other than those contained in equations (5.), that is, in the equations
\[ \varphi(\alpha, \beta, \gamma) = a\pdot\boldsymbol{A}; \quad \varphi(\alpha', \beta', \gamma') = \lambda\pdot\boldsymbol{A}; \quad \varphi(\alpha'', \beta'', \gamma'') = \lambda'\pdot\boldsymbol{A}, \tag*{(16.)} \]
which implicitly stand for the nine equations (6.) through (14.), where
\[ \boldsymbol{A} = \boldsymbol{U} + (\boldsymbol{V} + \boldsymbol{W}\varrho)\eta + (\boldsymbol{V} + \boldsymbol{W}\varrho^2)\vartheta \]
and $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ denote all rational numbers with denominator $a$ or a divisor of $a$ that satisfy equation (4.). And of all the systems of $\alpha$, $\beta$, and so on that we get for the various systems of $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ by solving (16.), only the \emph{integer} ones may be admitted as solutions to the problem. Even when their entries are fractions, these systems can have no common denominator other than $a^3$ or a divisor of $a^3$.''

\leavevmode \Pg{28:361} We repeat, so as not to sacrifice anything in rigor and to prevent any misunderstanding, that as far as we have gone, formula (16.) might perhaps fail to give even a single integer transformation system (1.) for any values of $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ whose common denominator is a divisor of $a$. But we know for certain that there can be no other transformations of $\boldsymbol{F}$ into itself than those given by (16.), and that the fractional values of $\alpha$, $\beta$, and so on given by (16.) can have no common denominator except one that divides $a^3$. All these results hold for any second form distinct from $\boldsymbol{F}$ if we put the first coefficient of this new form in place of $a$ and its first linear factor in place of $\varphi$.

III. ``We are given two equivalent associated forms $\boldsymbol{F}_1$ and $\boldsymbol{F}$, together with a transformation (with integer coefficients, of course)
\[
\left\{\begin{array}{l}
\alpha_1, \;\; \alpha'_1, \;\; \alpha''_1 \\
\beta_1, \;\; \beta'_1, \;\; \beta''_1 \\
\gamma_1, \;\; \gamma'_1, \;\; \gamma''_1
\end{array}\right\} \tag*{(17.)}
\]
from $\boldsymbol{F}_1$ to $\boldsymbol{F}$. Find all transformations that have the same effect.''

Let $a^2\boldsymbol{F}$ be put in the same form as in II. above; let $a_1$ be the first coefficient of $\boldsymbol{F}_1$, and let
\begin{align*}
a_1^2\boldsymbol{F}_1 &= (a_1u_1 + \lambda_1v_1 + \lambda'_1w_1)(a_1u_1 + \mu_1v_1 + \mu'_1w_1)(a_1u_1 + \nu_1v_1 + \nu'_1w_1) \\
&= \varphi_1(u_1, v_1, w_1)\,\psi_1(u_1, v_1, w_1)\,\chi_1(u_1, v_1, w_1),
\end{align*}
where $\lambda_1$, $\lambda'_1$, and so on are to be formed from $b_1$, $c_1$, and so on just as $\lambda$, $\lambda'$, and so on were formed above from $b$, $c$, and so on. By I. of this section we get all the required substitutions, and each only once, by composing system (17.) with all the substitutions of $\boldsymbol{F}$ into itself, that is, with all the systems (1.) that come from formulas (16.) as integer systems (that is, systems with integer coefficients). Further, I. shows that if in making this composition we were to take from formulas (16.) not just the integer systems but all the systems (1.), the common denominator of the composed system (that is, the common denominator of its coefficients) would equal the common denominator of the system (1.) used, and so, like that denominator, would be a divisor of $a^3$. Since by hypothesis $\boldsymbol{F}_1$ goes over into $\boldsymbol{F}$ under (17.), we can, as the proof of theorem 5 in §~5 shows, express $a$, $\lambda$, $\lambda'$ as follows: \Pg{28:362}
\begin{align*}
a &= \frac{\varphi_1(\alpha_1, \beta_1, \gamma_1)\psi_1(\alpha_1, \beta_1, \gamma_1)\chi_1(\alpha_1, \beta_1, \gamma_1)}{a_1^2}, \\
\lambda &= \frac{\varphi_1(\alpha'_1, \beta'_1, \gamma'_1)\psi_1(\alpha_1, \beta_1, \gamma_1)\chi_1(\alpha_1, \beta_1, \gamma_1)}{a_1^2}, \\
\lambda' &= \frac{\varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\psi_1(\alpha_1, \beta_1, \gamma_1)\chi_1(\alpha_1, \beta_1, \gamma_1)}{a_1^2}.
\end{align*}

Substituting these values in formulas (16.) gives
\[
\left\{\begin{array}{l}
\varphi_1(\alpha_1, \beta_1, \gamma_1)\alpha + \varphi_1(\alpha'_1, \beta'_1, \gamma'_1\Sic{163})\beta + \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\gamma = \varphi_1(\alpha_1, \beta_1, \gamma_1)\cdot\boldsymbol{A}, \\
\varphi_1(\alpha_1, \beta_1, \gamma_1)\alpha' + \varphi_1(\alpha'_1, \beta'_1, \gamma'_1\Sic{164})\beta' + \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\gamma' = \varphi_1(\alpha'_1, \beta'_1, \gamma'_1)\cdot\boldsymbol{A}, \\
\varphi_1(\alpha_1, \beta_1, \gamma_1)\alpha'' + \varphi_1(\alpha'_1, \beta'_1, \gamma'_1\Sic{165})\beta'' + \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\gamma'' = \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\cdot\boldsymbol{A}.
\end{array}\right. \tag*{(18.)}
\]
The composition of systems (17.) and (1.) gives the following system:
\[
\left\{\begin{array}{lll}
\alpha_2, & \alpha'_2, & \alpha''_2 \\
\beta_2, & \beta'_2, & \beta''_2 \\
\gamma_2, & \gamma'_2, & \gamma''_2
\end{array}\right\}, \tag*{(18$^{a}$.)}
\]
where
\[
\left\{\begin{array}{lll}
\alpha_2 = \alpha_1\alpha + \alpha'_1\beta + \alpha''_1\gamma, & \alpha'_2 = \alpha_1\alpha' + \alpha'_1\beta' + \alpha''_1\gamma', & \alpha''_2 = \alpha_1\alpha'' + \alpha'_1\beta'' + \alpha''_1\gamma'', \\
\beta_2 = \beta_1\alpha + \beta'_1\beta + \beta''_1\gamma, & \beta'_2 = \beta_1\alpha' + \beta'_1\beta' + \beta''_1\gamma', & \beta''_2 = \beta_1\alpha'' + \beta'_1\beta'' + \beta''_1\gamma'', \\
\gamma_2 = \gamma_1\alpha + \gamma'_1\beta + \gamma''_1\gamma, & \gamma'_2 = \gamma_1\alpha' + \gamma'_1\beta' + \gamma''_1\gamma', & \gamma''_2 = \gamma_1\alpha'' + \gamma'_1\beta'' + \gamma''_1\gamma''.
\end{array}\right. \tag*{(19.)}
\]
The task now is to determine the letters $\alpha, \beta, \gamma, \alpha', \beta', \gamma', \alpha'', \beta'', \gamma''$ from equations (18.) and put their values into (19.), or, what comes to the same thing, to eliminate the letters we have just written, in any way we please, between equations (18.) and (19.). This elimination is easy: the letters drop out of (18.) by themselves when we carry out the multiplication throughout the left-hand sides, and we get the simple formulas
\begin{align*}
a_1\alpha_2 + \lambda_1\beta_2 + \lambda'_1\gamma_2 &= \varphi_1(\alpha_1, \beta_1, \gamma_1)\cdot\boldsymbol{A}, \\
a_1\alpha'_2 + \lambda_1\beta'_2 + \lambda'_1\gamma'_2 &= \varphi_1(\alpha'_1, \beta'_1, \gamma'_1)\cdot\boldsymbol{A}, \\
a_1\alpha''_2 + \lambda_1\beta''_2 + \lambda'_1\gamma''_2 &= \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\cdot\boldsymbol{A},
\end{align*}
or
\[
\left\{\begin{array}{l}
\varphi_1(\alpha_2, \beta_2, \gamma_2) = \varphi_1(\alpha_1, \beta_1, \gamma_1)\cdot\boldsymbol{A}, \\
\varphi_1(\alpha'_2, \beta'_2, \gamma'_2) = \varphi_1(\alpha'_1, \beta'_1, \gamma'_1)\cdot\boldsymbol{A}, \\
\varphi_1(\alpha''_2, \beta''_2, \gamma''_2) = \varphi_1(\alpha''_1, \beta''_1, \gamma''_1)\cdot\boldsymbol{A}.
\end{array}\right. \tag*{(20.)}
\]

These very simple formulas, which represent nine equations, give, when solved for $\alpha_2$, $\beta_2$, and so on, all transformations from $\boldsymbol{F}_1$ to $\boldsymbol{F}$, expressed in terms of one of them. The calculation shows that $\boldsymbol{A}$ has the same meaning in these formulas as in (16.), and that all values of $\boldsymbol{A}$ that give integer systems in (16.) will also give integer \Pg{28:363} systems here in (20.), while all values of $\boldsymbol{A}$ that give fractional systems there will give fractional systems here as well, with the very same common denominator as there. Thus this denominator will always be a divisor of $a^3$. Finally, the calculation shows that there are no transformations from $\boldsymbol{F}_1$ to $\boldsymbol{F}$ other than those contained in formulas (20.).

We now want to use formulas (20.) to find all substitutions under which \emph{the form $\boldsymbol{F}_1$ goes over into itself}. Clearly, by I., we can find all these substitutions by composing all substitutions from $\boldsymbol{F}_1$ to $\boldsymbol{F}$ (and these are given by (20.)) with any fixed substitution from $\boldsymbol{F}$ to $\boldsymbol{F}_1$. Now we are given a substitution from $\boldsymbol{F}$ to $\boldsymbol{F}_1$, namely the inverse of (17.), that is, the following:
\[
\left\{\begin{array}{lll}
\beta'_1\gamma''_1 - \beta''_1\gamma'_1, & \alpha''_1\gamma'_1 - \alpha'_1\gamma''_1, & \alpha'_1\beta''_1 - \alpha''_1\beta'_1 \\
\beta''_1\gamma_1 - \beta_1\gamma''_1, & \alpha_1\gamma''_1 - \alpha''_1\gamma_1, & \alpha''_1\beta_1 - \alpha_1\beta''_1 \\
\beta_1\gamma'_1 - \beta'_1\gamma_1, & \alpha'_1\gamma_1 - \alpha_1\gamma'_1, & \alpha_1\beta'_1 - \alpha'_1\beta_1
\end{array}\right\}
=
\left\{\begin{array}{lll}
\alpha_3, & \alpha'_3, & \alpha''_3 \\
\beta_3, & \beta'_3, & \beta''_3 \\
\gamma_3, & \gamma'_3, & \gamma''_3
\end{array}\right\},
\]
which plainly has integer coefficients. The substitutions (18$^a$.), composed with the one just written, give
\[
\left\{\begin{array}{lll}
\alpha_4, & \alpha'_4, & \alpha''_4 \\
\beta_4, & \beta'_4, & \beta''_4 \\
\gamma_4, & \gamma'_4, & \gamma''_4
\end{array}\right\},
\]
where the equations for $\alpha_4$, $\alpha'_4$, and so on, which we do not write out to make the printing easier, can readily be formed on the pattern of (19.); for example, we find
\[
\alpha_4 = \alpha_2(\beta'_1\gamma''_1 - \beta''_1\gamma'_1) + \alpha'_2(\beta''_1\gamma_1 - \beta_1\gamma''_1) + \alpha''_2(\beta_1\gamma'_1 - \beta'_1\gamma_1),
\]
and so on. What we now want is to eliminate the letters $\alpha_2$, $\beta_2$, and so on, and, if possible, the letters $\alpha_1$, $\beta_1$, and so on as well, from the equations just mentioned, of which only the first has been written out, and from equations (20.). This elimination is just as easy as the one we carried out above. Indeed, if we take formulas (20.), that is, the formulas
\begin{align*}
a_1\alpha_2 + \lambda_1\beta_2 + \lambda'_1\gamma_2 &= \boldsymbol{A}(a_1\alpha_1 + \lambda_1\beta_1 + \lambda'_1\gamma_1), \\
a_1\alpha'_2 + \lambda_1\beta'_2 + \lambda'_1\gamma'_2 &= \boldsymbol{A}(a_1\alpha'_1 + \lambda_1\beta'_1 + \lambda'_1\gamma'_1), \\
a_1\alpha''_2 + \lambda_1\beta''_2 + \lambda'_1\gamma''_2 &= \boldsymbol{A}(a_1\alpha''_1 + \lambda_1\beta''_1 + \lambda'_1\gamma''_1),
\end{align*}
multiply the first by $\alpha_3$, the second by $\beta_3$, and the third by $\gamma_3$, add them, and use the simplest properties of the determinant (of system (17.)) when adding, we get simply
\[
a_1\alpha_4 + \lambda_1\beta_4 + \lambda'_1\gamma_4 = a_1\boldsymbol{A}.
\]
\Pg{28:364} If instead we multiply the first, second, and third of the three equations by $\alpha'_3$, $\beta'_3$, $\gamma'_3$ in that order and add, we get
\[ a_1\alpha'_4 + \lambda_1\beta'_4 + \lambda'_1\gamma'_4 = \lambda_1\boldsymbol{A}; \]
and if finally we multiply those three equations by $\alpha''_3$, $\beta''_3$, $\gamma''_3$ in that order and add, we get
\[ a_1\alpha''_4 + \lambda_1\beta''_4 + \lambda'_1\gamma''_4 = \lambda'_1\boldsymbol{A}. \]
So these three formulas, from which all the superfluous letters have dropped out by themselves and which can be written more briefly as
\[ \left\{\begin{array}{l} \varphi_1(\alpha_4,\, \beta_4,\, \gamma_4) = a_1\boldsymbol{A}, \\ \varphi_1(\alpha'_4,\, \beta'_4,\, \gamma'_4) = \lambda_1\boldsymbol{A}, \\ \varphi_1(\alpha''_4,\, \beta''_4,\, \gamma''_4) = \lambda'_1\boldsymbol{A}, \end{array}\right. \tag*{(21.)} \]
give, when solved for $\alpha_4$ and so on, all substitutions of $\boldsymbol{F}_1$ into itself. In these formulas $\boldsymbol{A}$ has the same meaning as in (20.) and in (16.), and everything said above about (20.) applies to (21.) as well. Notice that formulas (21.) would be quite independent of the form $\boldsymbol{F}$, which we needed to derive them, were they not still linked to formulas (16.) by the values we have to give to $\boldsymbol{A}$. This last remarkable circumstance will now let us prove both claims made above in II. in full and free all our results from the uncertainty that has hung over them until now: we did not know exactly what values $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$, and hence $\boldsymbol{A}$, must take in equations (16.) for those equations to give integer values for the transformation coefficients $\alpha$, $\beta$, and so on.

In fact, we have made no assumption so far about the form $\boldsymbol{F}_1$ except that it is equivalent to the form $\boldsymbol{F}$; and by §~7, I, we can always represent by $\boldsymbol{F}$ numbers that are relatively prime to any given number, say $a$. Hence by §~6, $\boldsymbol{F}$ can always be transformed into an equivalent form whose first coefficient is relatively prime to $a$. We may therefore assume \emph{that $a_1$ is relatively prime to $a$.} Let us make that assumption. If we now find all substitutions of $\boldsymbol{F}_1$ into itself, without any reference to what went before and independently of formulas (21.), following only II. of this section, we find that they are contained in the following formulas: \Pg{28:365}
\[ \left\{\begin{array}{rcl} \varphi_1(\alpha_4, \beta_4, \gamma_4) & = & a_1\boldsymbol{A}_4, \\ \varphi_1(\alpha'_4, \beta'_4, \gamma'_4) & = & \lambda_1\boldsymbol{A}_4, \\ \varphi_1(\alpha''_4, \beta''_4, \gamma''_4) & = & \lambda'_1\boldsymbol{A}_4, \end{array}\right. \tag*{(22.)} \]
where $\boldsymbol{A}_4 = \boldsymbol{U}_4 + (\boldsymbol{V}_4 + \boldsymbol{W}_4\varrho)\eta + (\boldsymbol{V}_4 + \boldsymbol{W}_4\varrho^2)\vartheta$, and $\boldsymbol{U}_4$, $\boldsymbol{V}_4$, $\boldsymbol{W}_4$ stand for all rational numbers with denominator $a_1$ or a divisor of $a_1$ that satisfy equation (4.). Now if, contrary to our first claim in II. above, it were possible for fractional values of $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ (with denominator $a$ or a divisor of $a$) to give integer systems in formulas (16.), then in equations (21.) the same fractional values of $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ would also have to give integer systems for $\alpha_4$, $\beta_4$, and so on. But these particular integer systems plainly cannot be contained in equations (22.), since there $\boldsymbol{U}_4$, $\boldsymbol{V}_4$, $\boldsymbol{W}_4$ can only have denominators that divide $a_1$, and $a$ and $a_1$ have no common divisor. So there would have to be integer systems for $\alpha_4$, $\beta_4$, and so on that were not contained in formulas (22.), contrary to what we proved above in II. Thus all fractional values of $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ must be excluded from formulas (16.), and hence also from formulas (20.) and (21.); so all fractional values of $\boldsymbol{U}_4$, $\boldsymbol{V}_4$, $\boldsymbol{W}_4$ must also be excluded from formulas (22.). Second, we have to prove that for all integer values of $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$, formula (16.) always gives integer values of the transformation coefficients. If a particular system of integer values of $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ could give fractional values of the transformation coefficients in (16.), their common denominator could still only be a divisor of $a^3$, and for the same system $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$, the same common denominator would have to follow from (21.) for the transformation coefficients $\alpha_4$, $\beta_4$, and so on. But if, as we may, we set $\boldsymbol{U}_4 = \boldsymbol{U}$, $\boldsymbol{V}_4 = \boldsymbol{V}$, $\boldsymbol{W}_4 = \boldsymbol{W}$ in formulas (22.), that is, take them equal to the particular system we have in mind just now, then by II. these formulas (22.) show that the common denominator of $\alpha_4$, $\beta_4$, and so on can only be a divisor of $a_1^3\Sic{166}$. The common denominator of these numbers $\alpha_4$, $\beta_4$, and so on would therefore have to be a divisor of $a^3$ by (21.) and at the same time a divisor of $a_1^3$ by (22.). This is a contradiction, since $a$ and $a_1$ are relatively prime.

Now that the two claims in II. have been proved beyond doubt, we can complete our results by adding that in formulas (16.), (20.), (21.), (22.), $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ stand only for integer values, and that all integer systems $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ satisfying equation \Pg{28:366}(4.) always give integer values of the transformation coefficients when put into these formulas one after another. With this observation, formulas (21.) and (22.) are identical, and express for the form $\boldsymbol{F}_1$ nothing other than what (16.) already gives for the form $\boldsymbol{F}$, while formulas (20.) in turn contain (16.) as a special case if we take for system (17.) the following:
\[ \left\{\begin{array}{l} 1,\ 0,\ 0 \\ 0,\ 1,\ 0 \\ 0,\ 0,\ 1 \end{array}\right\}, \]
under which every form goes over into itself. We can therefore state the following remarkable fundamental theorem for the transformation of the associated forms.

\Sub{Theorem 6.}

\emph{``If two equivalent forms} $\boldsymbol{F}$ \emph{and} $\boldsymbol{G}$ \emph{go over into one another under the substitution} $\left\{\begin{array}{l} \alpha,\ \alpha',\ \alpha'' \\ \beta,\ \beta',\ \beta'' \\ \gamma,\ \gamma',\ \gamma'' \end{array}\right\}$, \emph{and we put}
\[ a^2\boldsymbol{F} = \varphi(u, v, w)\,\psi(u, v, w)\,\chi(u, v, w), \]
\emph{then we get all possible substitutions from} $\boldsymbol{F}$ \emph{to} $\boldsymbol{G}$ \emph{from the formulas}
\begin{gather*}
\left\{\begin{array}{l} \varphi(\alpha_1,\ \beta_1,\ \gamma_1) = \varphi(\alpha,\ \beta,\ \gamma)(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta), \\ \varphi(\alpha'_1,\ \beta'_1,\ \gamma'_1) = \varphi(\alpha',\ \beta',\ \gamma')(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta), \\ \varphi(\alpha''_1,\ \beta''_1,\ \gamma''_1) = \varphi(\alpha'',\ \beta'',\ \gamma'')(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta), \end{array}\right. \tag*{(I.)} \\
\boldsymbol{Y} = \boldsymbol{V} + \boldsymbol{W}\varrho, \qquad \boldsymbol{Z} = \boldsymbol{V} + \boldsymbol{W}\varrho^2
\end{gather*}
\emph{if in these formulas we put, one after another, in place of} $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$ \emph{all the real integers that satisfy the equation}
\[ \boldsymbol{U}^3 + pp_1\boldsymbol{Y}^3 + pp_2\boldsymbol{Z}^3 - 3p\boldsymbol{U}\boldsymbol{Y}\boldsymbol{Z} = 1 \tag*{(II.)} \]
\emph{(whose general solution was given in §~4), and if for each system of solutions of this indeterminate equation we determine, from the nine equations implicit in} (I.), \emph{the values of} $\alpha_1$, $\beta_1$, \emph{and so on, which these nine equations always give as integers.''}

This result lets us complete the solution of all the questions we have considered so far. That will be the subject of the next section.

\Sec{§~9.}{§ 9}

We begin with the question of representing numbers. For a given positive number $\boldsymbol{M}$ to be (properly) representable by an \Pg{28:367} associated form $\boldsymbol{F}$, also given, it is necessary and sufficient, by §~6, that there be a reduced form with first coefficient $\boldsymbol{M}$ that is equivalent to the form $\boldsymbol{F}$. From each such reduced form we derive a group of representations by setting the variables of the form $\boldsymbol{F}$ equal in order to the first three coefficients in each of the possible substitutions that transform $\boldsymbol{F}$ into this particular reduced form. Let $\alpha$, $\beta$, $\gamma$ be a particular representation of $\boldsymbol{M}$ by $\boldsymbol{F}$, so that $\boldsymbol{F}$ necessarily goes over into a reduced form with first coefficient $\boldsymbol{M}$ under a substitution whose first coefficients are $\alpha$, $\beta$, $\gamma$. To find all representations in the same group, we need only find all substitutions that have the same effect, or rather only all the first coefficients of these substitutions. By the preceding section, these first coefficients are given by the following formula:
\[ \varphi(\alpha_1, \beta_1, \gamma_1) = \varphi(\alpha, \beta, \gamma)(\boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta), \tag*{(1.)} \]
where, as above,
\[ a^2\boldsymbol{F} = \varphi(u, v, w)\,\psi(u, v, w)\,\chi(u, v, w) \;\; \mathrm{holds}. \]
This formula implicitly contains 3 equations. If we solve these 3 equations for $\alpha_1$, $\beta_1$, $\gamma_1$ for each solution of the indeterminate equation $\varPhi = 1$ (II.), we get all representations $\alpha_1$, $\beta_1$, $\gamma_1$ of a group expressed in terms of a particular representation $\alpha$, $\beta$, $\gamma$ of the same group.

For brevity, put
\[ \boldsymbol{U} + \boldsymbol{Y}\eta + \boldsymbol{Z}\vartheta = \boldsymbol{A} \]
and let the two corresponding expressions be $= \boldsymbol{B}$ and $= \boldsymbol{C}$. If we denote the values of $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ corresponding to a fundamental solution of the equation $\varPhi = 1$ by
\[ \mathfrak{A}, \quad \mathfrak{B}, \quad \mathfrak{C}, \]
then by §~4 all values of $\boldsymbol{A}$ are given by the formula
\[ \boldsymbol{A} = \mathfrak{A}^m\,\mathfrak{B}^n, \]
where $m$ and $n$ run through all integer values from $-\infty$ to $+\infty$; hence we get
\[ \varphi(\alpha_1, \beta_1, \gamma_1) = \varphi(\alpha, \beta, \gamma)\,\mathfrak{A}^m\,\mathfrak{B}^n = \varphi(\alpha, \beta, \gamma)\,\boldsymbol{A}. \tag*{(2.)} \]
For short, put
\begin{align*}
\varphi(\alpha_1, \beta_1, \gamma_1) &= \varphi, & \psi(\alpha_1, \beta_1, \gamma_1) &= \psi, & \chi(\alpha_1, \beta_1, \gamma_1) &= \chi, \\
\varphi(\alpha, \beta, \gamma) &= \varphi_0, & \psi(\alpha, \beta, \gamma) &= \psi_0, & \chi(\alpha, \beta, \gamma) &= \chi_0.
\end{align*}
Using the notation Log in the same sense as in \Pg{28:368} §~4, namely to denote the natural logarithm of the absolute value of a real number, we have, from the equation
\begin{gather*}
\varphi = \varphi_0\pdot\boldsymbol{A} \quad\text{and its corresponding equation}\quad \psi = \psi_0\pdot\boldsymbol{B}\text{:}\\
\mathrm{Log}\,\varphi - \varrho\,\mathrm{Log}\,\psi = \mathrm{Log}\,\varphi_0 - \varrho\,\mathrm{Log}\,\psi_0 + \mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}.
\end{gather*}
But by §~4 all values of $\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}$ are given by the formula
\[
\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B} = (m + n\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}),
\]
so we get
\[
\mathrm{Log}\,\varphi - \varrho\,\mathrm{Log}\,\psi = \mathrm{Log}\,\varphi_0 - \varrho\,\mathrm{Log}\,\psi_0 + (m + n\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}),
\]
or
\[
\tag*{(3.)} \frac{\mathrm{Log}\,\varphi - \varrho\,\mathrm{Log}\,\psi}{\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}} = m + n\varrho + \frac{\mathrm{Log}\,\varphi_0 - \varrho\,\mathrm{Log}\,\psi_0}{\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}}.
\]
Equation (3.) is a necessary consequence of (2.); but conversely, (2.) is just as much a necessary consequence of (3.). Thus (3.), just like (2.), gives all the representations of $\boldsymbol{M}$ by $\boldsymbol{F}$ in a group, and each just once.

If we imagine the two quotients on the right and on the left in (3.) written in the form $\mu + \nu\varrho$, we see that there is one and only one value of $m$ and one and only one value of $n$ that make both the real part and the coefficient of $\varrho$ in the quotient on the left $\geqq 0$ and $< 1$. So there is \emph{one} and \emph{only one} representation in each group for which this last condition is met.

If, before taking logarithms, we first multiply the equations $\varphi = \varphi_0\pdot\boldsymbol{A}$, $\psi = \psi_0\pdot\boldsymbol{B}$ by an arbitrary positive constant $k$, we get the following equation in place of (3.):
\[
\tag*{(4.)} \frac{\mathrm{Log}(k\varphi) - \varrho\,\mathrm{Log}(k\psi)}{\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}} = m + n\varrho + \frac{\mathrm{Log}(k\varphi_0) - \varrho\,\mathrm{Log}(k\psi_0)}{\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}}.
\]
In this equation too there is always one and only one system $m$, $n$ for which the real part and the coefficient of $\varrho$ in the quotient on the left are $\geqq 0$ and $< 1$. Now the real part and the coefficient of $\varrho$ in this quotient are, in that order, equal to
\begin{gather*}
\frac{1}{\sigma}\,[(\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\,\mathrm{Log}(k\varphi) + \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}(k\psi)],\\
\frac{1}{\sigma}\,[\mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}(k\varphi) - \mathrm{Log}\,\mathfrak{A}\pdot\mathrm{Log}(k\psi)],
\end{gather*}
where
\[
\sigma = (\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})(\mathrm{Log}\,\mathfrak{A} - \varrho^2\,\mathrm{Log}\,\mathfrak{B}) = \boldsymbol{N}(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})
\]
denotes, as in §~4, the norm of the regulator of the fundamental solutions of the equation $\varPhi = 1$, that is, the \emph{minimum} of all the values that \Pg{28:369} $\boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B})$ can take. This completely determined constant $\sigma$, which is always positive and depends only on the value of the prime $p$, will often come up in the investigations that follow. We conclude from this the following theorem.

\Sub{Theorem 7.}

``\emph{Among all the representations in a group there is always one, and only one, for which the conditions}
\[ \tag*{(5.)} \left\{\begin{array}{l} 0 \leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\,\mathrm{Log}\,(k\varphi) + \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,(k\psi) < \sigma, \\ 0 \leqq \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,(k\varphi) - \mathrm{Log}\,\mathfrak{A}\pdot\mathrm{Log}\,(k\psi) < \sigma \end{array}\right. \]
\emph{are satisfied, where $k$ denotes an arbitrary positive constant.}''

We should note that the constant $k$, though independent of the variables of the form $\boldsymbol{F}$, can still be regarded as a function of $\boldsymbol{M}$ and of any other numbers, and that the representation singled out from its whole group by the inequalities (5.) \emph{varies} with the value of $k$.

Look once more at equation (4.). Besides the system $m$, $n$ we considered just now, there is another with a remarkable property of its own: it makes the real part and the coefficient of $\varrho$ on the left both $\leqq \frac{1}{2}$ in \emph{absolute} value. For this system $m$, $n$, the norm of the quotient on the left in (4.) is plainly $\leqq \frac{3}{4}$, so that
\[ \tag*{(6.)} \boldsymbol{N}(\mathrm{Log}\,(k\varphi) - \varrho\,\mathrm{Log}\,(k\psi)) \leqq \frac{3}{4}\sigma. \]
Thus there are always representations in each group that satisfy this last condition (6.), although we cannot say that there is only one such representation. Only conditions (5.) have that advantage; for (6.), depending on the nature of the group, there may be \emph{one}, \emph{two}, or \emph{three} representations that satisfy it, but never more. This has to do with a property of the ellipse whose equation in rectangular coordinates is $x^2 + xy + y^2 = \frac{3}{4}$: when drawn on a \emph{lattice}, as defined in the paper \emph{Geometric proof}, etc., in various positions and displacements, it can take in sometimes \emph{one}, sometimes \emph{two}, sometimes \emph{three} lattice points, but never more, within its area. It would be interesting to give, in general, the \emph{probability} of each of these three cases.

\emph{Problem}. ``A positive integer $\boldsymbol{M}$ and an associated form $\boldsymbol{F}$ are given. Decide whether $\boldsymbol{M}$ can be represented by $\boldsymbol{F}$ or \Pg{28:370} not; and in the first of these two cases give all the representations of $\boldsymbol{M}$ that this form admits.''

By theorem 7 the problem plainly comes down to asking whether there are integer values of the variables of the form, with no common divisor, for which the condition
\[ \varphi\psi\chi = a^2\boldsymbol{M} \tag*{(7.)} \]
and the conditions (5) are satisfied together. If there are no such values at all, there are no representations of $\boldsymbol{M}$ by $\boldsymbol{F}$ either. Otherwise, each system of values of the variables satisfying these conditions gives a group of representations when put into formula (2.) in place of $\alpha$, $\beta$, $\gamma$. All these groups will be distinct, and there can be no groups that cannot be found in this way. So it all comes down to satisfying conditions (5.) and (7.) at the same time.

The inequalities (5.) give
\[ \boldsymbol{N}(\mathrm{Log}(k\varphi) - \varrho\,\mathrm{Log}(k\psi)) < 2\sigma. \]
Since this condition can also be written in the following two ways:
\begin{gather*}
\{\mathrm{Log}(k\varphi) + 2\,\mathrm{Log}(k\psi)\}^2 + 3\,\mathrm{Log}(k\varphi)^2 < 8\sigma, \\
\{2\,\mathrm{Log}(k\varphi) + \phantom{2}\,\mathrm{Log}(k\psi)\}^2 + 3\,\mathrm{Log}(k\psi)^2 < 8\sigma,
\end{gather*}
we have all the more reason to conclude that
\[ \mathrm{Log}(k\varphi)^2 < \tfrac{8}{3}\sigma, \qquad \mathrm{Log}(k\psi)^2 < \tfrac{8}{3}\sigma, \]
and hence
\[ -\sqrt{(\tfrac{8}{3}\sigma)} < \mathrm{Log}(k\varphi) < \sqrt{(\tfrac{8}{3}\sigma)}, \qquad -\sqrt{(\tfrac{8}{3}\sigma)} < \mathrm{Log}(k\psi) < \sqrt{(\tfrac{8}{3}\sigma)}. \]
These last conditions give quite definite lower and upper bounds for the \emph{absolute} values (that is, without regard to sign) of $\varphi$ and $\psi$, and hence also for the absolute value of $\frac{1}{\varphi\psi}$. But (7.) gives $\chi = \frac{a^2\boldsymbol{M}}{\varphi\psi}$, so $\pm\chi$ likewise lies between quite definite lower and upper bounds. For brevity, denote these bounds for the absolute value of $\varphi$ by $\lambda$, $\lambda'$, those for $\psi$ by $\mu$, $\mu'$, and those for $\chi$ by $\nu$, $\nu'$. Then $\lambda$, $\lambda'$, $\mu$, $\mu'$, $\nu$, $\nu'$ will be completely determined positive constants, and in fact exponential functions of $\sigma$. Now since $\varphi\psi\chi = a^2\boldsymbol{M}$, so that the product is always positive, the only possible sign combinations for $\varphi$, $\psi$, $\chi$ are
\[ +,\ +,\ +;\quad +,\ -,\ -;\quad -,\ +,\ -;\quad -,\ -,\ +. \]
We must therefore consider the following four systems of inequalities: \Pg{28:371}
\[
\begin{array}{c|c|c|c}
\lambda < \varphi < \lambda' & \lambda < \varphi < \lambda' & -\lambda' < \varphi < -\lambda & -\lambda' < \varphi < -\lambda \\
\mu < \psi < \mu' & -\mu' < \psi < -\mu & \mu < \psi < \mu' & -\mu' < \psi < -\mu \\
\nu < \chi < \nu' & -\nu' < \chi < -\nu & -\nu' < \chi < -\nu & \nu < \chi < \nu'.
\end{array}
\]
Since all four can be treated in the same way, we consider only the first. As $\varphi, \psi, \chi$ are plainly homogeneous linear functions of the variables of the form $\boldsymbol{F}$ with \emph{real} coefficients, all that remains is to give a rule for finding, from a system of inequalities of the form
\[
\left\{\begin{array}{l}
\lambda < \alpha u + \alpha'v + \alpha''w < \lambda', \\
\mu < \beta u + \beta'v + \beta''w < \mu', \\
\nu < \gamma u + \gamma'v + \gamma''w < \nu',
\end{array}\right. \tag*{($\varOmega$.)}
\]
all integer values of $u$, $v$, $w$ that satisfy it; $\alpha$, $\alpha'$, $\alpha''$, $\beta$, and so on are given real values. We see first that the number of these integer systems $u$, $v$, $w$ is always finite. For if we look at the problem geometrically, we see that all points $u$, $v$, $w$ (referred to rectangular coordinates) that satisfy these three conditions lie inside a \emph{parallelepiped}, whose parallel faces lie in the planes given by the equations
\begin{align*}
\alpha u + \alpha'v + \alpha''w &= \lambda \quad \mathrm{and} \quad = \lambda', \\
\beta u + \beta'v + \beta''w &= \mu \quad \mathrm{and} \quad = \mu', \\
\gamma u + \gamma'v + \gamma''w &= \nu \quad \mathrm{and} \quad = \nu',
\end{align*}
in that order. So all we are asked to do is find the points of the cubic lattice lying inside this parallelepiped (cf.~§~4, IV). We could base a solution on this by using geometric principles to find the farthest points of the parallelepiped up and down, forward and back, right and left, and so getting bounds for $u$, $v$, $w$ themselves. But we want to treat the problem purely analytically. From the above inequalities eliminate two of the three variables at a time, just as in a linear system of equations, by the familiar method of multipliers. The only precaution is that when a multiplier is \emph{negative}, all the $<$ signs must be changed to $>$; or, what is most convenient in practice, in this case write the three members of the inequality in reverse order. So, for example, if we want to eliminate $v$ and $w$ and the multiplier $\beta'\gamma'' - \beta''\gamma'$ is negative, we have to write as the first line
\[
(\beta'\gamma'' - \beta''\gamma')\lambda' < (\beta'\gamma'' - \beta''\gamma')\alpha u + \mathrm{etc.} < (\beta'\gamma'' - \beta''\gamma')\lambda.
\]
\Pg{28:372} If we follow this procedure, multiplying each of the three inequalities by suitable multipliers and then adding the results each time, we arrive at three inequalities of the form
\[
\varLambda < u < \varLambda', \qquad \varLambda_1 < v < \varLambda'_1, \qquad \varLambda_2 < w < \varLambda'_2,
\]
which follow necessarily from the ones above. The integer values of $u$, $v$, $w$ are now confined within quite definite bounds. Note that this method applies just as well to linear inequalities in any number of variables, and that here too, as with equations, the sufficient condition for a solution to be possible is that the determinant of the system be nonzero. This condition is met in our four systems above, since, as we have noted several times, their determinant is $= -9pa^2$.

From the integer values for $u, v, w$ found in this way from the four systems above we must first discard those that have a common divisor. All the rest must be substituted in both conditions (5.) and (7.); each of those that satisfy both conditions gives a solution to the problem, and all the others must be rejected. --- We come now to the equivalence of forms.

\emph{Problem}. ``Two associated forms $\boldsymbol{F}$ and $\boldsymbol{G}$ are given. Decide whether or not they are equivalent, and in the first case find all transformations from $\boldsymbol{F}$ to $\boldsymbol{G}$.''

Let $a$ be the first coefficient of $\boldsymbol{F}$. Following §~6, transform $\boldsymbol{F}$ into a reduced form with first coefficient $a$; call it $\boldsymbol{R}$. According as $\boldsymbol{G}$ and $\boldsymbol{R}$ are equivalent or not, $\boldsymbol{F}$ and $\boldsymbol{G}$ will be equivalent or not. But for $\boldsymbol{G}$ and $\boldsymbol{R}$ to be equivalent, it is necessary and sufficient, by §~6, that there be a representation of $a$ by $\boldsymbol{G}$ whose group belongs to the reduced form $\boldsymbol{R}$. So, using the preceding problem, find all groups of representations of the number $a$ by the form $\boldsymbol{G}$, or rather one representation from each group. For each representation $\alpha$, $\beta$, $\gamma$ found in this way, of which there are plainly only finitely many, determine as in §~6 six integers $\alpha', \beta', \gamma', \alpha'', \beta'', \gamma''$ such that the determinant of the system
\[
\left\{\begin{array}{lll} \alpha, & \alpha', & \alpha'' \\ \beta, & \beta', & \beta'' \\ \gamma, & \gamma', & \gamma'' \end{array}\right\}
\]
\Pg{28:373} equals one and such that $\boldsymbol{G}$ goes over under the substitution just written into a reduced form with first coefficient $a$. Applying this operation in turn to all the representations we have found plainly gives, by §~6, all the reduced forms belonging to $a$ that are equivalent to the form $\boldsymbol{G}$. So we need only check whether one of these reduced forms is identical with $\boldsymbol{R}$. If so, the substitution $\boldsymbol{S}$ from $\boldsymbol{G}$ to $\boldsymbol{R}$, now known, together with the substitution $\boldsymbol{T}$ from $\boldsymbol{F}$ to $\boldsymbol{R}$, which is also known, gives a substitution from $\boldsymbol{F}$ to $\boldsymbol{G}$, namely the substitution $\boldsymbol{T} \times \frac{1}{\boldsymbol{S}}$, from which all the others can be calculated by the formulas of §~8. In the opposite case, that is, if \emph{none} of the reduced forms just mentioned is identical with $\boldsymbol{R}$, then $\boldsymbol{F}$ and $\boldsymbol{G}$ cannot be equivalent either.

We see that answering all the questions we have just considered depends on knowing a fundamental solution of the equation $\varPhi = 1$, that is, of the equation
\begin{gather*}
u^3 + pp_1 y^3 + pp_2 z^3 - 3puyz = 1, \tag*{(8.)} \\
y = v + w\varrho, \qquad z = v + w\varrho^2.
\end{gather*}
It will be good, then, to give a procedure that can be carried out at least in theory, even if it is not convenient in practice, for finding a fundamental solution of this equation.

Let $u, v, w$ be any solution of equation (8.), which can be sought in any way we please, for example by the principles of cyclotomy as in §~4, III, and which can therefore always be found. Let $\boldsymbol{A}_0$, $\boldsymbol{B}_0$, $\boldsymbol{C}_0$ be the values of the three corresponding linear factors of $\varPhi$ for this particular solution, and set the now completely known expression
\[ \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A}_0 - \varrho\,\mathrm{Log}\,\boldsymbol{B}_0), \quad = \tau. \]
To find a fundamental solution, then, by its definition we need only look for integer values of $u, v, w$ for which, first, the norm of the regulator is $\leqq \tau$, so that
\[ \boldsymbol{N}(\mathrm{Log}\,\boldsymbol{A} - \varrho\,\mathrm{Log}\,\boldsymbol{B}) \leqq \tau; \tag*{(9.)} \]
second, these values must satisfy equation (8.), so that
\[ \boldsymbol{A}\boldsymbol{B}\boldsymbol{C} = 1; \tag*{(10.)} \]
and third, the norm of the regulator must also be a \emph{minimum}. A necessary consequence of condition (9.) is that $(\mathrm{Log}\,\boldsymbol{A})^2 < \frac{4}{3}\tau$, $(\mathrm{Log}\,\boldsymbol{B})^2 < \frac{4}{3}\tau$, and hence
\[ -\sqrt{(\tfrac{4}{3}\tau)} < \mathrm{Log}\,\boldsymbol{A} < \sqrt{(\tfrac{4}{3}\tau)}, \qquad -\sqrt{(\tfrac{4}{3}\tau)} < \mathrm{Log}\,\boldsymbol{B} < \sqrt{(\tfrac{4}{3}\tau)}. \]
\Pg{28:374} On passing from the logarithms to $\boldsymbol{A}$ and $\boldsymbol{B}$ themselves, we get quite definite positive upper and lower bounds for the absolute values of $\boldsymbol{A}$ and $\boldsymbol{B}$; and so, since $\boldsymbol{C} = \frac{1}{\boldsymbol{A}\boldsymbol{B}}$, we also get quite definite lower and upper bounds for the absolute value of $\boldsymbol{C}$. These bounds are the same for $\boldsymbol{A}$ and $\boldsymbol{B}$, namely $e^{-\sqrt{(\frac{4}{3}\tau)}}$, $e^{\sqrt{(\frac{4}{3}\tau)}}$, and $e^{\mp 4\sqrt{(\frac{1}{3}\tau)}}$ for $\boldsymbol{C}$, where for a moment $e$ denotes the base of the natural logarithms. We thus get four systems of inequalities for $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ themselves, all of the same form as those in ($\varOmega$.) and therefore solvable by the rule above. This gives bounds for $u$, $v$, $w$, and all integer values of these variables between the bounds must be put into (8.) one after another. After rejecting all those for which this last equation is not satisfied, form the norms of the regulators for all the others. The \emph{smallest} of these norms will be $= \sigma$, and the corresponding solutions are the fundamental solutions.

\begin{center}
(The conclusion follows.)
\end{center}

\par\Needspace{24\baselineskip}%
\Paper{E27}{2}{General investigations on the forms of the third degree in three variables that owe their origin to cyclotomy}{By Mr.~Gotth. Eisenstein, student in Berlin.}{Conclusion of the paper No.~24 in the fourth issue of volume 28.}{Journal für die reine und angewandte Mathematik 29 (1845), pp.~19--53 (\emph{Mathematische Werke}, no.~24)}{Crelle 29 (1845)}{General investigations on the forms of the third degree in three variables that owe their origin to cyclotomy}%
\par\Needspace{10\baselineskip}%
\Pg{29:19}%
\Keep\Sub{On the classification of the associated forms.}

\Keep\Sec{§~10.}{§ 10}

I. As already noted, the principle for classifying associated forms is to put any two forms in the same class or in different classes according as they are equivalent or not. We will first show by a purely arithmetical argument that the number of these classes is always \emph{finite}; later, when we look for the general law relating the prime $p$ to the number of classes, an analytic proof will confirm this important theorem once more. For the sake of brevity, however, we can give only the main lines of the proof here and must leave the rest to the reader.

1. \emph{``The \textit{least} positive number that a given associated form can represent is always} $< \frac{8}{3}p$.''

Let $\boldsymbol{G}$ be a given associated form and $a$ the least positive number it can represent, so that $-a$ is also the least negative number it can represent. Since the representation must be proper, by §~6 we can find infinitely many forms equivalent to $\boldsymbol{G}$ with first coefficient $a$, for which $b$, $c$, $d$ are given by the formulas
\[ b = b_0\varphi + b'_0\psi + ma, \quad c = c_0\varphi + c'_0\psi, \quad d = d_0\varphi + d'_0\psi, \]
where $m$\Sic{169} ranges over all integers and $\varphi$ and $\psi$ over all integers with no common divisor. When we collect the terms of $2\boldsymbol{N}(c + d\varrho)$ in $\varphi$ and $\psi$, we get a \emph{quadratic form} in the variables $\varphi$ and $\psi$ \Pg{29:20} with real integer coefficients, whose determinant is obviously $= -3(c_0 d'_0 - c'_0 d_0)^2\Sic{170} = -3a^2$. So we can choose $\varphi$ and $\psi$ (by Disq. arithm., art.~171) so that $\boldsymbol{N}(c + d\varrho)$, and hence also $\boldsymbol{N}(c + d\varrho^2)$, is $< a$. (Here the sign $<$ always allows equality as well.) We can further choose $m$ so that $\boldsymbol{N}(b) < \frac{1}{4}\boldsymbol{N}(a)$. For brevity, put $c + d\varrho = e$, $c + d\varrho^2 = f$. We can thus find a form equivalent to $\boldsymbol{G}$ in which $\boldsymbol{N}(b) < \frac{1}{4}a^2$ and $\boldsymbol{N}(e) = \boldsymbol{N}(f) < a$. Since $a$ is the least number this form can represent, the coefficient of $v^3$ in it, which is also \emph{representable} by this form, must in absolute value be $> a$, so that
\[ \boldsymbol{N}(a^3) < \boldsymbol{N}(b + e\eta + f\vartheta)\, \boldsymbol{N}(b + e\varrho\eta + f\varrho^2\vartheta)\, \boldsymbol{N}(b + e\varrho^2\eta + f\varrho\vartheta). \]
All the more, then, by a well-known theorem and because $\boldsymbol{N}(\eta) = \boldsymbol{N}(\vartheta) = p$, we have
\begin{gather*}
\boldsymbol{N}(a^3) < \{\boldsymbol{N}(b) + 2p\boldsymbol{N}(e)\}^3, \\
\boldsymbol{N}(a) < \boldsymbol{N}(b) + 2p\boldsymbol{N}(e).
\end{gather*}
Hence, since $\boldsymbol{N}(b) < \frac{1}{4}a^2$ and $\boldsymbol{N}(e) < a$, we get
\[ a^2 < \tfrac{1}{4}a^2 + 2pa, \quad a < \tfrac{1}{4}a + 2p, \quad \tfrac{3}{4}a < 2p, \quad a < \tfrac{8}{3}p; \ \text{which was to be proved.} \]

2. Since every associated form thus represents at least one positive number $< \frac{8}{3}p$, we can transform every associated form into an equivalent \emph{reduced} form (§~6) whose first coefficient is $< \frac{8}{3}p$. If, then, we form all the reduced forms whose first coefficient is $< \frac{8}{3}p$, their number will be greater than the number of classes if any of them are equivalent. But the definition of reduced forms (§~6, (9.)) shows that their number is finite: all the more, then, \emph{the number of classes is finite}, and at the same time we have a method for constructing a complete system of inequivalent forms. If we could linger over this most important result we have just found, we could base new and elegant solutions of the problems of §~4 and §~9 on it; we will, however, save this subject for another occasion. As we have already noted, an analytic proof of the theorem will emerge below; for the time being, therefore, we are to disregard what has been developed so far.

II. Let
\[ \tag*{(1.)} \boldsymbol{F}, \quad \boldsymbol{F}', \quad \boldsymbol{F}'', \quad \boldsymbol{F}''' \quad \mathrm{etc.} \]
be a system of inequivalent associated forms, with the property, then, that every associated form is equivalent to one and only one of them. Find all the integers that the forms (1.) \Pg{29:21} can represent, and determine for each the number of proper representations it admits by the forms (1.) taken together. For a positive integer $\boldsymbol{M}$, assumed relatively prime to $2(pp_1 - pp_2)$, to be representable by one of the forms (1.), there must be a reduced form with first coefficient $\boldsymbol{M}$ equivalent to one of those forms. Thus by §~7, every prime factor of $\boldsymbol{M}$ must be a \emph{cubic residue} modulo $p$. But this condition is also sufficient, and I maintain that if we write
\[
\boldsymbol{M} = q_1^{n_1}\, q_2^{n_2}\, q_3^{n_3} \EISdots{4}\, q_\mu^{n_\mu},
\tag*{(2.)}
\]
where $q_1$, $q_2$, and so on are distinct prime factors of $\boldsymbol{M}$ and are all cubic residues modulo $p$, the number of groups of representations of $\boldsymbol{M}$ by the forms (1.) taken together is finite and is given by the formula
\[
3n_1 \pdot 3n_2 \pdot 3n_3 \EISdots{4}\, 3n_\mu.
\tag*{(3.)}
\]
Indeed, under the assumption made about the prime factors $q$ of $\boldsymbol{M}$, the formula (3.) just written gives, by §~7, the number of reduced forms whose first coefficient is $\boldsymbol{M}$; and since each of these reduced forms is equivalent to one and only one of the forms (1.), by §~6 each of these reduced forms corresponds to one and only one group of representations of the number $\boldsymbol{M}$ by the forms (1.) taken together. If, for example, $\alpha$ of the reduced forms are equivalent to $\boldsymbol{F}$, $\beta$ are equivalent to $\boldsymbol{F}'$, and so on, then we have $\alpha$ groups of representations of $\boldsymbol{M}$ by $\boldsymbol{F}$, $\beta$ groups of representations of $\boldsymbol{M}$ by $\boldsymbol{F}'$, and so on. Now since $\alpha + \beta + \EISdots{4}$ is equal to the expression in (3.), formula (3.) gives the number of groups of representations that $\boldsymbol{M}$ admits by the forms (1.) taken together.

By the preceding section, we can now impose conditions on the variables of each associated form that reduce all the representations in a group to one of them. For the form $\boldsymbol{F}$, if we let $a$ denote its first coefficient and set $a^2\boldsymbol{F} = \varphi\psi\chi$, these conditions are
\[
\left\{\begin{array}{l}
0 \leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B}) \pdot \mathrm{Log}\,(k\varphi) + \mathrm{Log}\,\mathfrak{B} \pdot \mathrm{Log}\,(k\psi) < \sigma, \\
0 \leqq \mathrm{Log}\,\mathfrak{B} \pdot \mathrm{Log}\,(k\varphi) - \mathrm{Log}\,\mathfrak{A} \pdot \mathrm{Log}\,(k\psi) < \sigma,
\end{array}\right.
\tag*{(4.)}
\]
and they have a similar form for the other forms. Thus, as we can see, if we give the variables in the forms (1.) only sets of relatively prime values that satisfy conditions (4.), the number of \Pg{29:22} representations of $\boldsymbol{M}$ by the forms (1.) is finite and is given by formula (3.).

Now form two series of numbers. On the one hand, in the forms (1.) let the variables run through all possible integer values that, first, have no common divisor, second, satisfy conditions (4.), and finally, third, give the forms (1.) values that are relatively prime to $2(pp_1 - pp_2)$ and positive. On the other hand, write down all the integers $\boldsymbol{M}$ whose prime factors are all cubic residues modulo $p$, writing each $\boldsymbol{M}$ \emph{as many times} as formula (3.) indicates. These two series will be completely identical and differ only in the order of their terms; and they will remain identical if we take any function we please of each term of both series. It is easy, then, to see that the following general formula is correct. We will write it now, distinguishing two cases according as the number of terms in the series (1.) is assumed finite or infinite:\NoteText{Although the second of these two cases is inadmissible, we are for now disregarding what was said in I., and must therefore allow it until its impossibility has been established analytically.}
\[ \tag*{(5.)} \EISsum \frac{3n_1 \pdot 3n_2 \EISdots{4} 3n_\mu}{\boldsymbol{M}^{\varepsilon}} \EISeqgt \EISsum \frac{1}{\boldsymbol{F}^{\varepsilon}} + \EISsum \frac{1}{\boldsymbol{F}'^{\varepsilon}} + \EISsum \frac{1}{\boldsymbol{F}''^{\varepsilon}} + \mathrm{etc.}\;\NoteMark \]
In this formula the exponent $\varepsilon$ denotes an arbitrary constant $> 1$. The sign $=$ refers to the case in which we grant that the number of forms (1.) is \emph{finite}, and the sign $>$ to the other case, in which the opposite is asserted. In both cases we take the number of partial sums on the right to be \emph{finite} and $= \boldsymbol{H}$; in the first of the two cases just distinguished, $\boldsymbol{H}$ is the number of forms (1.), and in the second it is an \emph{arbitrarily large} integer. The sum on the left extends over all positive integers $\boldsymbol{M}$ that are relatively prime to $\frac{2(pp_1 - pp_2)}{\varrho - \varrho^2} = \boldsymbol{E}$ and all of whose prime factors $q$ satisfy the condition
\[ \tag*{(6.)} \left[\frac{q}{p_1}\right] = 1, \]
while for each of these infinitely many $\boldsymbol{M}$ just defined, $\mu$ denotes the number of its prime factors and $n_1$, $n_2$, \EISdots{4} $n_\mu$ denote their exponents. \Pg{29:23} The sums on the right extend over all integer values of the variables in the forms $\boldsymbol{F}$, $\boldsymbol{F}'$, \EISdots{4} $\boldsymbol{F}^{(\boldsymbol{H}-1)}$ that have no common divisor, satisfy conditions (4.), and give the forms values relatively prime to $\boldsymbol{E}$ and positive. The formula follows from the identity of the two series just considered and from the fact that the sum on the left consists entirely of positive terms and has a perfectly definite value, hence one independent of the order of its terms, as long as the constant $\varepsilon$ is greater than one. First, if the number of forms (1.) is finite and $= \boldsymbol{H}$, then in (5.) to each term on the left there corresponds one and only one term on the right, and conversely, to each term on the right one and only one term on the left. Since the sum on the left is independent of the order of its terms, the two sides of the formula in this first case are exactly equal. If, on the other hand, there are infinitely many forms (1.), there will not be as many terms on the right as on the left; and since all the terms are positive, the sum on the left will obviously exceed the $\boldsymbol{H}$ sums on the right taken together. For if we drop some terms from a sum of positive terms, even infinitely many, whose value is perfectly definite and independent of the order of its terms, we decrease the value of the sum.

Let us first take up the series on the left-hand side of (5.). Let $q$ be the general term of the series of all real primes that do not divide $\boldsymbol{E}$ and satisfy condition (6.). Recalling that every integer $\boldsymbol{M}$ admits one and only one decomposition into prime factors as in (2.), we can easily see that the series on the left in (5.) can be put in the form of the infinite product
\[ \EISprod\left(1 + \frac{3\pdot 1}{q^{\varepsilon}} + \frac{3\pdot 2}{q^{2\varepsilon}} + \frac{3\pdot 3}{q^{3\varepsilon}} + \frac{3\pdot 4}{q^{4\varepsilon}} + \frac{3\pdot 5}{q^{5\varepsilon}} + \mathrm{in\ inf.}\right), \]
in which $\EISprod$ extends over all $q$.

Since in general
\[ 1 + 3z + 3\pdot 2z^2 + 3\pdot 3z^3 + 3\pdot 4z^4 + 3\pdot 5z^5 + \mathrm{in\ inf.} = \frac{1+z+z^2}{(1-z)^2} = \frac{1-z^3}{(1-z)^3}, \]
the product above is equal to
\[ \frac{\EISprod\left(1 - \frac{1}{q^{3\varepsilon}}\right)}{\EISprod\left(1 - \frac{1}{q^{\varepsilon}}\right)^3} = \frac{\EISprod\left(\frac{1}{1 - \frac{1}{q^{\varepsilon}}}\right)^3}{\EISprod\left(\frac{1}{1 - \frac{1}{q^{3\varepsilon}}}\right)}. \]
\Pg{29:24} All possible primes $g$ that do not divide $\boldsymbol{E}$ fall into three classes. Those of the first class, already denoted by $q$, satisfy condition (6.), while those of the other two classes, denoted by $r$ and $s$, satisfy the conditions
\[ \left[\frac{r}{p_1}\right] = \varrho, \quad \left[\frac{s}{p_1}\right] = \varrho^2 \tag*{(7.)} \]
in that order, and are thus the cubic nonresidues modulo $p$. As we can see, all $q$, all $r$, and all $s$ taken together exhaust all $g$. If we now multiply the numerator and denominator of the product just written by
\[ \EISprod\left(\frac{1}{1-\frac{1}{r^{3\varepsilon}}}\right)\EISprod\left(\frac{1}{1-\frac{1}{s^{3\varepsilon}}}\right) \]
and bear in mind that
\begin{align*}
\left(1-\frac{1}{q^{\varepsilon}}\right)^3 &= \left(1-\frac{1}{q^{\varepsilon}}\right)\left(1-\frac{1}{q^{\varepsilon}}\right)\left(1-\frac{1}{q^{\varepsilon}}\right), \\
1-\frac{1}{r^{3\varepsilon}} &= \left(1-\frac{1}{r^{\varepsilon}}\right)\left(1-\frac{\varrho}{r^{\varepsilon}}\right)\left(1-\frac{\varrho^2}{r^{\varepsilon}}\right), \\
1-\frac{1}{s^{3\varepsilon}} &= \left(1-\frac{1}{s^{\varepsilon}}\right)\left(1-\frac{\varrho^2}{s^{\varepsilon}}\right)\left(1-\frac{\varrho}{s^{\varepsilon}}\right),
\end{align*}
we get
\begin{gather*}
\EISprod\frac{1}{1-\frac{1}{q^{\varepsilon}}}\EISprod\frac{1}{1-\frac{1}{r^{\varepsilon}}}\EISprod\frac{1}{1-\frac{1}{s^{\varepsilon}}}\times\EISprod\frac{1}{1-\frac{1}{q^{\varepsilon}}}\EISprod\frac{1}{1-\frac{\varrho}{r^{\varepsilon}}}\EISprod\frac{1}{1-\frac{\varrho^2}{s^{\varepsilon}}} \\
\times\EISprod\frac{1}{1-\frac{1}{q^{\varepsilon}}}\EISprod\frac{1}{1-\frac{\varrho^2}{r^{\varepsilon}}}\EISprod\frac{1}{1-\frac{\varrho}{s^{\varepsilon}}} \qquad \mathrm{divided\ by} \qquad \EISprod\frac{1}{1-\frac{1}{g^{3\varepsilon}}};
\end{gather*}
or, what comes to the same thing by (6.) and (7.), since
\[ \left[\frac{g}{p_1}\right] = 1 \quad \mathrm{or} \quad = \varrho \quad \mathrm{or} \quad = \varrho^2 \]
according as $g = q$ or $= r$ or $= s$, we get
\[ \frac{\EISprod\frac{1}{1-\frac{1}{g^{\varepsilon}}}\EISprod\frac{1}{1-\left[\frac{g}{p_1}\right]\frac{1}{g^{\varepsilon}}}\EISprod\frac{1}{1-\left[\frac{g}{p_1}\right]^2\frac{1}{g^{\varepsilon}}}}{\EISprod\frac{1}{1-\frac{1}{g^{3\varepsilon}}}}. \]

We now have four products to consider, three making up the numerator and one the denominator of the expression just written. Each of these four products can be transformed into a remarkable and very simple \Pg{29:25} series by expanding its general term by the formula
\[ \frac{1}{1 - z} = 1 + z + z^2 + z^3 + \;\mathrm{in\ inf.} \]
and then actually carrying out the multiplications over all $g$. Indeed, every product of primes such as $g$ gives an integer $m$ that has no common divisor with $\boldsymbol{E}$, and conversely every positive integer $m$ that satisfies this last condition can be decomposed into primes $g$ in one and only one way. If we also take into account the general formula (cf.~\emph{Proof of the reciprocity law for cubic residues})
\[ \left[\frac{g_1}{p_1}\right]^{n_1} \left[\frac{g_2}{p_1}\right]^{n_2} \EISdots{4} = \left[\frac{g_1^{n_1} g_2^{n_2} \EISdots{4}}{p_1}\right], \]
we obviously get, with $m$ denoting the general term of all positive integers relatively prime to $\boldsymbol{E}$,
\begin{align*}
\tag*{(8.)} \EISprod \frac{1}{1 - \dfrac{1}{g^{\varepsilon}}} &= \EISsum \frac{1}{m^{\varepsilon}}, \\
\tag*{(9.)} \EISprod \frac{1}{1 - \left[\dfrac{g}{p_1}\right] \dfrac{1}{g^{\varepsilon}}} &= \EISsum \left[\frac{m}{p_1}\right] \frac{1}{m^{\varepsilon}}, \\
\tag*{(10.)} \EISprod \frac{1}{1 - \left[\dfrac{g}{p_1}\right]^2 \dfrac{1}{g^{\varepsilon}}} &= \EISsum \left[\frac{m}{p_1}\right]^2 \frac{1}{m^{\varepsilon}}, \\
\tag*{(11.)} \EISprod \frac{1}{1 - \dfrac{1}{g^{3\varepsilon}}} &= \EISsum \frac{1}{m^{3\varepsilon}}.
\end{align*}
Thus the original series in (5.) that we set out to transform takes the form
\[ \frac{\EISsum \dfrac{1}{m^{\varepsilon}} \cdot \EISsum \left[\dfrac{m}{p_1}\right] \dfrac{1}{m^{\varepsilon}} \EISsum \left[\dfrac{m}{p_1}\right]^2 \dfrac{1}{m^{\varepsilon}}}{\EISsum \dfrac{1}{m^{3\varepsilon}}}, \]
where each of the four sums extends over all positive integers having no common divisor with $\boldsymbol{E} = \frac{2(pp_1 - pp_2)}{\varrho - \varrho^2}$. Now look back at (5.) and multiply across to the right by the denominator of the expression just written (which is obviously allowed, since the value of this denominator, made up entirely of positive terms, is positive). \Pg{29:26} On the left we now have the product of the three series in the numerator of that expression, while on the right we get a collection of $\boldsymbol{H}$ terms, each of which can be transformed as follows. If we carry out the multiplication, the first term is obviously equal to the quadruple series
\[
\EISsum \frac{1}{(m^3 \boldsymbol{F})^{\varepsilon}}.
\]
Now $\boldsymbol{F}$ is a homogeneous function of the third degree in the three variables $u$, $v$, $w$; so $m^3 \boldsymbol{F}$ is just what we get from $\boldsymbol{F}$ by putting $mu = u_1$, $mv = v_1$, $mw = w_1$ in place of the original variables. Since $m$ is obviously quite independent of the values of $u$, $v$, $w$, we may treat the constant $k$ in the inequalities (4.) as a function of $m$. Put $km$ there in place of $k$ and take the new $k$ to be independent of $m$. Then $k\varphi$ and $k\psi$ become $km\varphi$ and $km\psi$ in that order. But since $\varphi$ and $\psi$ are linear functions of $u$, $v$, $w$, $m\varphi$ is just $\varphi(u_1, v_1, w_1)$ and $m\psi$ is just $\psi(u_1, v_1, w_1)$. Thus under this new assumption the conditions (4.) retain exactly the form they had before, with the new variables $u_1$, $v_1$, $w_1$ in place of $u$, $v$, $w$. Let us now see what these new systems $u_1$, $v_1$, $w_1$ are like. Since $u$, $v$, $w$ have no common divisor, $m$ is the greatest common divisor of $u_1$, $v_1$, $w_1$. But $m$ denotes every positive integer relatively prime to $\boldsymbol{E}$, and since $\boldsymbol{F}$ is to be relatively prime to $\boldsymbol{E}$, it is necessary and sufficient that $m^3 \boldsymbol{F}$, that is, $\boldsymbol{F}$ with $u_1$, $v_1$, $w_1$ in place of $u$, $v$, $w$ in that order, be relatively prime to $\boldsymbol{E}$. Now the only values of $u_1$, $v_1$, $w_1$ that give $\boldsymbol{F}$ a value relatively prime to $\boldsymbol{E}\Sic{173}$ are those whose greatest common divisor is relatively prime to $\boldsymbol{E}$. So $u_1$, $v_1$, $w_1$ represent all possible systems of integers that, when put in place of the variables in $\boldsymbol{F}$, make $\boldsymbol{F}$ relatively prime to $\boldsymbol{E}$ and positive and, when put in place of the variables in $\varphi$ and $\psi$, satisfy conditions (4.). Now that we know what these new systems are, we can again write $u$, $v$, $w$ in place of $u_1$, $v_1$, $w_1$. This gives
\[
\EISsum \frac{1}{\boldsymbol{F}^{\varepsilon}},
\]
where the summation extends over all integer values of $u$, $v$, $w$ that make $\boldsymbol{F}$ relatively prime to $\boldsymbol{E}$ and positive and satisfy conditions (4.). Since the other $\boldsymbol{H} - 1$ terms admit a very similar reduction, \Pg{29:27} we get the following result from (5.):
\[
\EISsum\frac{1}{m^{\varepsilon}}\pdot\EISsum\frac{\varrho^{\mathrm{Ind.}\,m}}{m^{\varepsilon}}\pdot\EISsum\frac{\varrho^{2\,\mathrm{Ind.}\,m}\Sic{174}}{m^{\varepsilon}} \EISeqgt \EISsum\frac{1}{\boldsymbol{F}^{\varepsilon}} + \EISsum\frac{1}{\boldsymbol{F}'^{\varepsilon}} + \EISsum\frac{1}{\boldsymbol{F}''^{\varepsilon}} + \;\mathrm{etc.}
\tag*{(12.)}
\]
Here the equivalent expression $\varrho^{\mathrm{Ind.}\,m}$ is written in place of $\left[\frac{m}{p_1}\right]$, and it makes no difference at all which primitive root we refer $\mathrm{Ind.}\,m$ to, since choosing another can at most interchange the second and third series on the left in (12.), and so does not change the value of their product. The three sums on the left extend over all positive integers $m$ that have no common divisor with $\boldsymbol{E}$; on the right, in each of the $\boldsymbol{H}$ forms $\boldsymbol{F}$ and so on, the variables run through all integer values that make the value of the corresponding form positive and relatively prime to $\boldsymbol{E}$ and satisfy conditions (4.) for that form.

Formula (12.) will now serve to determine the number of classes. To do this we use the very expeditious and extraordinarily fruitful arguments with limits introduced by \emph{Dirichlet}. Replace $\varepsilon$ by $1 + \varepsilon$ and multiply both sides of the formula by $\varepsilon$. For all values of $\varepsilon > 0$, the equality or inequality will remain unchanged, according to which of the two cases we are in. If we can now show that each side of the formula so transformed is a perfectly \emph{continuous} function of $\varepsilon$ that remains continuous even at $\varepsilon = 0$, then the equality or inequality still holds at $\varepsilon = 0$, and in the second case the sign $>$ at least cannot turn into $<$, but can at most turn into $=$. The function $\varepsilon\EISsum\frac{1}{m^{1+\varepsilon}}$ is continuous as $\varepsilon$ decreases through all positive values down to and \emph{including} $\varepsilon = 0$, and takes a perfectly definite finite value at $\varepsilon = 0$, provided we let the values of $m$ follow one another in their natural order, that is, in order of size. Under the same assumption the series $\EISsum\frac{\varrho^{\mathrm{Ind.}\,m}}{m^{1+\varepsilon}}$ and $\EISsum\frac{\varrho^{2\,\mathrm{Ind.}\,m}}{m^{1+\varepsilon}}$ are continuous even down to $\varepsilon = -1$ (exclusive), and likewise take finite values at $\varepsilon = 0$. Finally, the functions
\[
\varepsilon\EISsum\frac{1}{\boldsymbol{F}^{1+\varepsilon}}, \qquad \varepsilon\EISsum\frac{1}{\boldsymbol{F}'^{1+\varepsilon}}, \quad \mathrm{etc.}
\]
are continuous down to and \emph{including} $\varepsilon = 0$ and at $\varepsilon = 0$ are finite and all \emph{equal} \Pg{29:28} \emph{to one another}, so that their sum at $\varepsilon = 0$ becomes a product of $\boldsymbol{H}$ and a finite expression. It follows plainly that the number of forms in (1.) cannot be infinite: for if it could, with $\boldsymbol{H}$ standing for an arbitrarily large integer, we could derive from the formula at $\varepsilon = 0$ a formula of the following shape:
\[ \boldsymbol{L} \geqq \boldsymbol{H}\pdot\boldsymbol{L}', \]
whereas $\boldsymbol{L}$ and $\boldsymbol{L}'$ are perfectly definite finite positive values. But such a formula plainly contains a contradiction, since we could have chosen $\boldsymbol{H} > \dfrac{\boldsymbol{L}}{\boldsymbol{L}'}$ from the outset.

\emph{``The number of classes into which all associated forms fall is therefore always finite.''}

This way of arguing is quite similar to the one by which \emph{Dirichlet} proved that for quadratic forms all \emph{possible} genera really exist.

\par\Needspace{10\baselineskip}%
\Sub{Expression for the number of classes as the product of two conjugate infinite series.}

\Keep\Sec{§~11.}{§ 11}

I. To carry out the investigations indicated at the end of the preceding section, we have to find what each of the functions mentioned above becomes as we let $\varepsilon$ converge to its limit zero. The two series $\EISsum \dfrac{\varrho^{\mathrm{Ind.}\,m}}{m^{1+\varepsilon}}$ and $\EISsum \dfrac{\varrho^{2\,\mathrm{Ind.}\,m}}{m^{1+\varepsilon}}$ present no difficulty, for they simply become the series we get by setting $\varepsilon = 0$, namely the series
\[ \tag*{(13.)} \EISsum \frac{\varrho^{\mathrm{Ind.}\,m}}{m}\Sic{175} \quad \mathrm{and} \quad \EISsum \frac{\varrho^{2\,\mathrm{Ind.}\,m}}{m}. \]
(Cf.~\emph{Dirichlet}, ``Recherches sur diverses applications de l'analyse infinitésimale etc.'' [Investigations on various applications of infinitesimal analysis, etc.], in vol.~19 of this journal, p.~330.)

To find the value of the function $\varepsilon \EISsum \dfrac{1}{m^{1+\varepsilon}}$ at $\varepsilon = 0$, note that all the values of $m$ can be divided into finitely many groups whose general terms have the form
\[ m'\boldsymbol{E} + \alpha = \boldsymbol{E}m_1, \]
where $m'$ ranges over all positive integers and $\alpha$ stands for a fixed integer \Pg{29:29} $< \boldsymbol{E}$, so that $m_1$ is the general term of an arithmetic progression with common difference 1. If we denote all the primes dividing $\boldsymbol{E}$ by $f_1$, $f_2$, \EISdots{4}, the number of these groups is given by
\[ \boldsymbol{E}\left(1-\frac{1}{f_1}\right)\left(1-\frac{1}{f_2}\right)\EISdots{4} = \boldsymbol{E}\EISprod\left(1-\frac{1}{f}\right); \]
for $\alpha$ takes in turn all the values $< \boldsymbol{E}$ and relatively prime to $\boldsymbol{E}$. Accordingly, the sum $\varepsilon\EISsum\frac{1}{m^{1+\varepsilon}}$ splits into just as many partial sums of the form
\[ \frac{1}{\boldsymbol{E}^{1+\varepsilon}}\pdot\varepsilon\EISsum\frac{1}{m_1^{1+\varepsilon}}, \]
and since $\frac{1}{\boldsymbol{E}^{1+\varepsilon}}$ becomes $\frac{1}{\boldsymbol{E}}$ at $\varepsilon = 0$, all that remains is to see what $\varepsilon\EISsum\frac{1}{m_1^{1+\varepsilon}}$ becomes. We do this by the theorem stated by \emph{Dirichlet} (R. s. d. a. etc., p.~327). The number of values of $m_1$ that are $< \boldsymbol{K}$, with $\boldsymbol{K}$ an arbitrarily large positive bound, always lies between $\boldsymbol{K}$ and $\boldsymbol{K}+1$; hence the ratio of this number to $\boldsymbol{K}$ in the limit $\boldsymbol{K} = \infty$ is $=1$. So by \emph{Dirichlet}'s theorem the value of the partial sum is $= \frac{1}{\boldsymbol{E}}\pdot 1 = \frac{1}{\boldsymbol{E}}$ at $\varepsilon = 0$; consequently the value of the whole sum at $\varepsilon = 0$ is
\[ \tag*{(14.)} = \EISprod\left(1-\frac{1}{f}\right), \]
namely a finite product taken over all real prime factors $f$ of $\boldsymbol{E} = \frac{2(pp_1 - pp_2)}{\varrho - \varrho^2}$.

II. \emph{Problem}. ``Find all systems of values of the variables that make an associated form relatively prime to $\boldsymbol{E}$.''

Let us begin with a more general assumption and take $\boldsymbol{G}$ to be an arbitrary ternary cubic form with integer coefficients. Since congruent values of the variables (mod. $\boldsymbol{E}$) give the form $\boldsymbol{G}$ itself congruent values, all systems of values of the variables $u$, $v$, $w$ that make $\boldsymbol{G}$ relatively prime to $\boldsymbol{E}$ can obviously be described by finitely many congruences of the form
\[ u \equiv u_0, \quad v \equiv v_0, \quad w \equiv w_0 \;(\mathrm{mod.}\,\boldsymbol{E}), \]
with $u_0$, $v_0$, $w_0$ taken from some fixed system of residues (mod. $\boldsymbol{E}$) and likewise satisfying the condition. We call any two systems \emph{congruent} or \emph{incongruent} according as they are included in \Pg{29:30} one and the same formula or in different ones. I maintain now that if the form $\boldsymbol{G}'$ goes over into $\boldsymbol{G}$ under a substitution
\[
\left\{\begin{array}{l}
\alpha u + \alpha'v + \alpha''w = u', \\
\beta u + \beta'v + \beta''w = v', \\
\gamma u + \gamma'v + \gamma''w = w'
\end{array}\right. \tag*{(15.)}
\]
whose coefficients are integers and whose determinant $\varDelta$ is relatively prime to $\boldsymbol{E}$, there will be exactly as many incongruent systems satisfying the condition for $\boldsymbol{G}'$ as for $\boldsymbol{G}$. Indeed, if we treat the equations (15.) just written as congruences (mod. $\boldsymbol{E}$) and solve them by elimination for $u$, $v$, $w$, we get a system of congruences of the form
\[
\left\{\begin{array}{l}
\varDelta u \equiv \alpha_1u' + \alpha'_1v' + \alpha''_1w' \;(\mathrm{mod.}\,\boldsymbol{E}), \\
\varDelta v \equiv \beta_1u' + \beta'_1v' + \beta''_1w' \;(\mathrm{mod.}\,\boldsymbol{E}), \\
\varDelta w \equiv \gamma_1u' + \gamma'_1v' + \gamma''_1w' \;(\mathrm{mod.}\,\boldsymbol{E}).
\end{array}\right. \tag*{(16.)}
\]
And since $\varDelta$ is relatively prime to $\boldsymbol{E}$, we see from (16.) that to each system $u'$, $v'$, $w'$ there corresponds one and only one perfectly definite system $u$, $v$, $w$; and from (15.) we see that to each system $u$, $v$, $w$ there corresponds a perfectly definite system $u'$, $v'$, $w'$. On the other hand, if we take the variables of $\boldsymbol{G}$ and $\boldsymbol{G}'$ to be linked by (15.) or (16.), in every case we have $\boldsymbol{G} \equiv \boldsymbol{G}'$ (mod. $\boldsymbol{E}$). Thus to each system $u$, $v$, $w$ that makes $\boldsymbol{G}$ relatively prime to $\boldsymbol{E}$ there corresponds a system $u'$, $v'$, $w'$ that makes $\boldsymbol{G}'$ relatively prime to $\boldsymbol{E}$; and conversely, to each system $u'$, $v'$, $w'$ that makes $\boldsymbol{G}'$ relatively prime to $\boldsymbol{E}$ there corresponds a system $u$, $v$, $w$ that makes $\boldsymbol{G}$ relatively prime to $\boldsymbol{E}$, always disregarding multiples of the modulus. Consequently, the number of incongruent systems of variables that make $\boldsymbol{G}'$ relatively prime to $\boldsymbol{E}$ equals the number of incongruent systems that make $\boldsymbol{G}$ relatively prime to $\boldsymbol{E}$.

By §~7 and §~6, every associated form can be transformed into an equivalent one whose first coefficient is relatively prime to $\boldsymbol{E}$; and by what we have just seen, the number of incongruent systems that make the new form relatively prime to $\boldsymbol{E}$ is the same as for the old form, since the determinant of the system of transformation is here $= 1$, and hence certainly relatively prime to $\boldsymbol{E}$. Let $\boldsymbol{F}$, then, be an associated form whose first coefficient $a$ is relatively prime to $\boldsymbol{E}$. It is obviously necessary and sufficient for our condition that $a^2\boldsymbol{F}$ be relatively prime to $\boldsymbol{E}$. If we factor \Pg{29:31} $a^2\boldsymbol{F}$ in the way so often used in this paper, we see from §~5 that we can get $a^2\boldsymbol{F}$ from the simple basic form
\[ u^3 + pp_1(v + w\varrho)^3 + pp_2(v + w\varrho^2)^3 - 3pu(v + w\varrho)(v + w\varrho^2) = \varPhi \]
by a substitution whose determinant is $= a^2$, and hence relatively prime to $\boldsymbol{E}$. So we can again apply the theorem just proved, and see that all we need now is to find the number of incongruent systems $u$, $v$, $w$ for which $\varPhi$ is relatively prime to $\boldsymbol{E}$. Let
\[ \boldsymbol{E} = f_1^{n_1} f_2^{n_2} f_3^{n_3} \EISdots{4}. \]
Determine separately the number of systems $(\mathrm{mod.}\,f_1^{n_1})$, $(\mathrm{mod.}\,f_2^{n_2})$, and so on, for which $\varPhi$ is relatively prime to $f_1^{n_1}$, $f_2^{n_2}$, and so on, in that order. The product of all these individual numbers gives the number sought, for each combination of the systems found with the individual moduli gives a system with modulus $\boldsymbol{E}$. But to find all the incongruent systems with modulus $f^n$ for which $\varPhi$ is relatively prime to $f^n$, we need only discard, from all $f^{3n}$ possible systems that are incongruent $(\mathrm{mod.}\,f^n)$, those for which $\varPhi \equiv 0 \;(\mathrm{mod.}\,f)$. Suppose there are $\mu$ systems whose variables lie in the series
\[ 0,\ 1,\ 2,\ 3,\ \EISdots{4}\, f - 1 \]
and which satisfy this last congruence. From each of them, obviously, by adding multiples of $f$ we can derive $f^{3(n-1)}$ systems that lie in the series
\[ 0,\ 1,\ 2,\ 3,\ \EISdots{4}\, f^n - 1. \]
Hence for modulus $f^n$ there are in all $\mu\pdot f^{3(n-1)}$ systems for which $\varPhi \equiv 0 \;(\mathrm{mod.}\,f)$, and so the difference $f^{3n} - \mu f^{3(n-1)} = f^{3n}\left(1 - \frac{\mu}{f^3}\right)$ gives the number of all incongruent systems with modulus $f^n$ for which $\varPhi$ is relatively prime to $f^n$. Thus in general the number sought is
\[ = f_1^{3n_1}\left(1 - \frac{\mu_1}{f_1^3}\right) f_2^{3n_2}\left(1 - \frac{\mu_2}{f_2^3}\right)\EISdots{4} = \boldsymbol{E}^3\left(1 - \frac{\mu_1}{f_1^3}\right)\left(1 - \frac{\mu_2}{f_2^3}\right)\EISdots{4}, \]
where $\mu_1$, $\mu_2$, \EISdots{4} stand for the numbers of incongruent solutions of $\varPhi \equiv 0 \;(\mathrm{mod.}\,f_1)$, $\varPhi \equiv 0 \;(\mathrm{mod.}\,f_2\Sic{176})$, and so on, in that order. It remains to find the corresponding $\mu$ for each prime factor $f$ of $\boldsymbol{E}$.

For $f = 2$ we have $(v + w\varrho)^3 \equiv v^3 + v^2w\varrho + vw^2\varrho^2 + w^3 \equiv v + w + vw(\varrho + \varrho^2) \equiv v + w + vw \;(\mathrm{mod.}\,2)$; likewise $(v + w\varrho^2)^3 \equiv v + w + vw \;(\mathrm{mod.}\,2)$; further, $u^3 \equiv u$, $(v + w\varrho)(v + w\varrho^2) \equiv v + w + vw$, and $p \equiv 1$, $-3p \equiv 1 \;(\mathrm{mod.}\,2)$; so we get $\varPhi \equiv u + (p_1 + p_2 + u)(v + w + vw) \;(\mathrm{mod.}\,2)$. \Pg{29:32} It remains, then, to find all systems $u$, $v$, $w$ from the series 0, 1 for which the expression just written is even. Now if, first, $p_1 + p_2$, or what amounts to the same thing, $p_1 - p_2$, is \emph{even}, we need only make $u(1 + v + w + vw) = u(1 + v)(1 + w) \equiv 0 \;(\mathrm{mod.}\,2)$. If we set $u = 0$, then $v$ and $w$ can take either value; and if we set $u = 1$, we can take for $v$ and $w$ the pairs 0, 1; 1, 0; 1, 1. Thus we get \emph{seven} systems in all that satisfy the condition. If, second, $p_1 \pm p_2$ is \emph{odd}, the expression $u + (p_1 + p_2 + u)(v + w + vw)$ is always odd when we set $u = 1$; and for $u = 0$ we must make $v + w + vw$ even, which requires $v = 0$, $w = 0$. Hence in this second case there is only \emph{a single} system $u = 0$, $v = 0$, $w = 0$ that makes $\varPhi \equiv 0 \;(\mathrm{mod.}\,2)$. So we have $\mu = 7$ or $\mu = 1$, according as $p_1 - p_2$ is even or odd.

For $f = 3$ we have $pp_1 \equiv -1 \equiv pp_2 \;(\mathrm{mod.}\,3)$, $u^3 \equiv u$, $(v + w\varrho)^3 \equiv v^3 + w^3 \equiv v + w \;(\mathrm{mod.}\,3)$; likewise $(v + w\varrho^2)^3 \equiv v + w$. So $\varPhi \equiv u + v + w$ $(\mathrm{mod.}\,3)$, and consequently for each choice of $v$ and $w$ from 0, 1, 2 there is one and only one value of $u$ that makes $\varPhi \equiv 0 \;(\mathrm{mod.}\,3)$. Thus $\mu = 9$.

For $f = p$ we obviously have $\varPhi \equiv u^3 \;(\mathrm{mod.}\,p)$; so we must set $u = 0$, and $v$ and $w$ may then take arbitrary values from $0, 1, 2, \EISdots{4}\, p - 1$. This gives $\mu = p^2$.

Other prime factors $f$ of $\boldsymbol{E}$, distinct from 2, 3, and $p$, and hence divisors of $\frac{p_1 - p_2}{\varrho - \varrho^2}$, that is, of the coefficient of $\varrho$ in $p_1$, either do not occur at all or occur only in small numbers unless $p$ is very large. If, for example, we look at the little table at the end of §~3, we see that for all values of $p$ below a hundred, the coefficient of $\varrho$ in $p_1$ has not a single divisor other than 2 and 3. I maintain now that all these divisors, whenever they occur, are \emph{cubic residues} modulo $p$. For since for every one of these divisors $f$ we have $p_1 \equiv p_2 \;(\mathrm{mod.}\,f)$, multiplying both sides by $p_1^2$ gives $p_1^3 \equiv pp_1 \;(\mathrm{mod.}\,f)$. Hence if $f \equiv 2 \;(\mathrm{mod.}\,3)$, we have $\left[\frac{pp_1}{f}\right] = 1$, and if $f \equiv 1 \;(\mathrm{mod.}\,3)$ and $\delta$ is a complex prime factor of $f$, we have $\left[\frac{pp_1}{\delta}\right] = 1$. In both cases, then, by the cubic reciprocity law (cf. vol.~27, pp.~305 and 307 of this journal), we have $\left[\frac{f}{p_1}\right] = 1$, so $f$ is a cubic residue modulo $p$ and hence by \Pg{29:33} §~3 a divisor of $\varPhi$. This theorem, neat enough in itself, simplifies the later results considerably. Since, then, $pp_1 \equiv p_1^3$ and likewise $pp_2 \equiv p_2^3 \;(\mathrm{mod.}\,f)$, it follows that
\[ \varPhi \equiv u^3 + (p_1(v + w\varrho))^3 + (p_2(v + w\varrho^2))^3 - 3u(p_1(v + w\varrho))(p_2(v + w\varrho^2)). \]
The latter expression, however, can be factored into the following three rational factors:
\begin{gather*}
u + p_1 \pdot (v + w\varrho) + p_2 \pdot (v + w\varrho^2),\\
u + p_1\varrho\,(v + w\varrho) + p_2\varrho^2(v + w\varrho^2),\\
u + p_1\varrho^2(v + w\varrho) + p_2\varrho\,(v + w\varrho^2).
\end{gather*}
Setting each of these three factors $\equiv 0 \;(\mathrm{mod.}\,f)$ gives one perfectly definite $u$ for each $v$ and $w$, hence $f^2$ systems $u, v, w$; so there are $3f^2$ systems that make one or another of the three factors divisible by $f$. But among these $3f^2$ systems, those that make two of the three factors $\equiv 0 \;(\mathrm{mod.}\,f)$ at once but do not make all three divisible by $f$ occur twice; and the system $u = 0$, $v = 0$, $w = 0$ that makes all three divisible by $f$ actually occurs three times. Now it is easy to see that setting any two of the three factors above $\equiv 0 \;(\mathrm{mod.}\,f)$ at the same time gives, for every given $u$, one perfectly definite pair $v$ and $w$, hence $f$ systems. So there are $3f - 3$ systems that make two, but not all three, of the factors divisible by $f$: for there is only one system $u, v, w$ that makes all three divisible by $f$, as follows at once from the fact that the determinant of the linear system expressing the three factors in $u, v, w$ is $= -9p$, and hence relatively prime to $f$. We get from this $\mu = 3f^2 - (3f - 3) - 2 = 3f^2 - 3f + 1$, and on putting this value of $\mu$ into $1 - \frac{\mu}{f^3}$ we get
\[ \frac{f^3 - 3f^2 + 3f - 1}{f^3} = \left(1 - \frac{1}{f}\right)^3. \]
Now $\left[\frac{f}{p_1}\right] = 1$ always, so we can also write this formula as follows:
\[ \left(1 - \frac{1}{f}\right)\left(1 - \left[\frac{f}{p_1}\right]\frac{1}{f}\right)\left(1 - \left[\frac{f}{p_1}\right]^2\frac{1}{f}\right). \]
The corresponding values for $f = 2, 3, p$, on the other hand, are in order
\[ 1 - \frac{7}{8} = \frac{1}{8} \;\;\mathrm{or}\;\; 1 - \frac{1}{8} = \frac{7}{8};\quad 1 - \frac{9}{27} = 1 - \frac{1}{3};\quad 1 - \frac{p^2}{p^3} = 1 - \frac{1}{p}. \]
With these values we can express the number of incongruent systems that make $\varPhi$ relatively prime to $\boldsymbol{E}$, and hence also the number that make the original associated form relatively prime to it, by the formula \Pg{29:34}
\[ \boldsymbol{E}^3\,\frac{\EISprod\left(1-\frac{1}{f}\right)\EISprod\left(1-\left[\frac{f}{p_1}\right]\frac{1}{f}\right)\EISprod\left(1-\left[\frac{f}{p_1}\right]^2\frac{1}{f}\right)}{\left(1-\left[\frac{3}{p_1}\right]\frac{1}{3}\right)\left(1-\left[\frac{3}{p_1}\right]^2\frac{1}{3}\right)}, \tag*{(17.)} \]
where the products run over all prime factors $f$ of $\boldsymbol{E}$, not excluding $f = 2, 3$ and $p$, and where the symbol $\left[\frac{f}{p_1}\right]$, as before, denotes the residue of $f^{\frac{1}{3}(p-1)}\;(\mathrm{mod.}\,p_1)$, hence \emph{zero} when $f$ is the same as $p$. We see at once from what precedes that this formula is correct if we bear in mind that for $f = 2$ the case $\mu = 1$ cannot occur at all whenever 2 is a divisor of $p_1 - p_2$ and hence also a divisor of $p_1 + p_2$. For then $1 - \frac{\mu}{8} = \frac{1}{8} = \left(1 - \frac{1}{2}\right)^3 = \left(1 - \frac{1}{2}\right)\left(1 - \left[\frac{2}{p_1}\right]\frac{1}{2}\right)\left(1 - \left[\frac{2}{p_1}\right]^2\frac{1}{2}\right)$, because for $p_1 - p_2 \equiv 0\;(\mathrm{mod.}\,2)$ we always have $\left[\frac{2}{p_1}\right] = 1$. If, on the other hand, 2 divides $\boldsymbol{E}$ but not $p_1 - p_2$, then $\mu = 1$, $1 - \frac{\mu}{8} = 1 - \frac{1}{8} = \left(1 - \frac{1}{2}\right)\left(1 - \varrho\frac{1}{2}\right)\left(1 - \varrho^2\frac{1}{2}\right)$. And in fact in this second case $\left[\frac{2}{p_1}\right] = \varrho$ or $= \varrho^2$, so that one and the same formula covers both cases. For if in the second case we had $\left[\frac{2}{p_1}\right] = 1$, then because $\left[\frac{2}{p_1}\right] = \left[\frac{p_1}{2}\right] \equiv p_1\;(\mathrm{mod.}\,2)$ and because $\left[\frac{2}{p_1}\right]^2 = \left[\frac{2}{p_2}\right] = \left[\frac{p_2}{2}\right] \equiv p_2\;(\mathrm{mod.}\,2)$, we would have both $p_1 \equiv 1\;(\mathrm{mod.}\,2)$ and $p_2 \equiv 1\;(\mathrm{mod.}\,2)$, and hence $p_1 - p_2 \equiv 0\;(\mathrm{mod.}\,2)$, contrary to the assumption. Finally, for the divisor 3 it is clear that the two factors in the denominator are superfluous in the numerator of the formula above, so we must divide by them.

III. Now that we have solved this preliminary problem, we come to finding the values of the functions
\[ \varepsilon\pdot\EISsum\frac{1}{\boldsymbol{F}^{1+\varepsilon}}, \qquad \varepsilon\EISsum\frac{1}{\boldsymbol{F}'^{1+\varepsilon}}, \ \mathrm{etc.} \]
at $\varepsilon = 0$. Since the various forms $\boldsymbol{F}$, $\boldsymbol{F}'$, \EISdots{4} in these functions differ from one another only in their coefficients, and since in each of them the variables are subject to conditions quite similar to those in the first, we will consider only the first of the functions just written, as a representative of all the others. We will see later that the result for this particular form is quite independent of the values of its coefficients and depends only on the prime $p$, which has the same effect on all $\boldsymbol{H}$ \Pg{29:35} forms. Once this claim is proved, we can conclude that the result we found holds just as well for the other $\boldsymbol{H} - 1$ functions, and what is more, that we find the sum of all $\boldsymbol{H}$ functions at $\varepsilon = 0$ by multiplying the result for one of them by $\boldsymbol{H}$.

Since the variables of the form $\boldsymbol{F}$ must first satisfy the condition that $\boldsymbol{F}$ be relatively prime to $\boldsymbol{E}$, they fall into a number of systems of the form
\[ u = \boldsymbol{E}u_1, \quad v = \boldsymbol{E}v_1, \quad w = \boldsymbol{E}w_1, \tag*{(18.)} \]
where the new variables $u_1$, $v_1$, $w_1$ take fractional values and run through arithmetic progressions extending without bound in both directions, with common difference $= 1$; the number of these systems is given by (17.). Let us now examine the partial sums into which the sum $\EISsum\frac{1}{\boldsymbol{F}^{1+\varepsilon}}\Sic{177}$ thus splits. Each of these partial sums has the same form as the original sum, if only we put the formulas from (18.) in place of $u$, $v$, $w$. When we make this substitution, the homogeneity of the function $\boldsymbol{F}$ shows that we get nothing other than $\boldsymbol{E}^3$ times the $\boldsymbol{F}$ that comes from the original $\boldsymbol{F}$ when we write $u_1$, $v_1$, $w_1$ in place of $u$, $v$, $w$ in that order. If, on the other hand, we put $\frac{k}{\boldsymbol{E}}$ in place of the constant $k$, which has still been left undetermined, in the inequalities (4.), these too remain quite unchanged, except that because $\varphi$ and $\psi$ are linear, $u_1$, $v_1$, $w_1$ take the place of $u$, $v$, $w$ in the inequalities; for $u_1 = \frac{u}{\boldsymbol{E}}$, $v_1 = \frac{v}{\boldsymbol{E}}$, $w_1 = \frac{w}{\boldsymbol{E}}$. Each of the partial sums therefore takes the form
\[ \frac{1}{\boldsymbol{E}^{3(1+\varepsilon)}} \EISsum \frac{1}{\boldsymbol{F}^{1+\varepsilon}}, \]
subject to the condition
\[ \left\{\begin{array}{l} 0 \leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\,\mathrm{Log}\,k\varphi + \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,k\psi < \sigma \;\;\mathrm{and} \\ 0 \leqq \;\mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,k\varphi - \mathrm{Log}\,\mathfrak{A}\pdot\mathrm{Log}\,k\psi < \sigma, \end{array}\right. \tag*{19.} \]
where the variables in $\boldsymbol{F}$ as well as in $\varphi$ and $\psi$ run through arithmetic progressions extending without bound in both directions, with common difference 1, and $\boldsymbol{F}$ must be positive. Since $\boldsymbol{E}^{3(1+\varepsilon)}$ becomes $\boldsymbol{E}^3$ at $\varepsilon = 0$, we now have only to find the value of
\[ \varepsilon \EISsum \frac{1}{\boldsymbol{F}^{1+\varepsilon}} \tag*{(20.)} \]
and then divide it by $\boldsymbol{E}^3$.

\leavevmode \Pg{29:36} To apply \emph{Dirichlet}'s theorem, we must find the number of values of the variables for which $\boldsymbol{F}$ in the sum (20.) lies below the bound $\boldsymbol{K}$, or rather the value of the ratio of this number to $\boldsymbol{K}$ as $\boldsymbol{K}$ grows to infinity. For brevity let $\boldsymbol{K} = \frac{1}{\zeta^3}$, $k = \zeta$, with $\zeta$ infinitely small. We have to find, then, how many values of the variables defined above give $\boldsymbol{F} \leqq \frac{1}{\zeta^3}$, that is, give $\zeta^3 \boldsymbol{F} \leqq 1$ with $\boldsymbol{F}$ positive, and satisfy conditions (19.) when we put $\zeta$ in place of $k$ there. But $\zeta^3 \boldsymbol{F}$ is just $\boldsymbol{F}$ with the variables multiplied by $\zeta$, and $\zeta\varphi$ and $\zeta\psi$ likewise come from $\varphi$ and $\psi$. So we have to count the values of variables that run through unbounded arithmetic progressions with common difference $\zeta$ and satisfy the conditions
\[ \tag*{(21.)} 0 < \varphi\psi\chi \leqq a^2, \]

\[ \tag*{(22.)} \left\{\begin{array}{l} 0 \leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\,\mathrm{Log}\,\varphi + \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,\psi < \sigma, \\ 0 \leqq \mathrm{Log}\,\mathfrak{B}\pdot\mathrm{Log}\,\varphi - \mathrm{Log}\,\mathfrak{A}\pdot\mathrm{Log}\,\psi < \sigma, \end{array}\right. \]
where $a$ denotes the first coefficient of $\boldsymbol{F}$ and $a^2 \boldsymbol{F} = \varphi\psi\chi$. This count, divided by $\boldsymbol{K}\Sic{178}$ or multiplied by $\zeta^3$, is obviously nothing other than the value of the following triple integral:
\[ \tag*{(23.)} \int\!\!\int\!\!\int \partial u\, \partial v\, \partial w = \boldsymbol{A}, \]
taken over all continuous values of $u, v, w$ that satisfy conditions (21.) and (22.). Indeed, if we look at the conditions on the variables of the integral just written, we see that when $u, v, w$ are referred to rectangular coordinate axes, the integral represents a solid bounded on every side. For a moment let $\zeta$ still be \emph{finite}, though very small, and let the product of $\zeta^3$ and the count we have so often mentioned be $= \boldsymbol{B}$. Let $n$ be the finite integer giving the greatest number of times a straight line can cut the surface of the solid whose volume is $= \boldsymbol{A}$. Imagine all of space divided into little cubes $= \zeta^3$ by planes parallel to the three coordinate planes, at intervals $= \zeta$. At each vertex of a cube choose by a fixed rule \emph{one} of the 8 little cubes around it as \emph{belonging} to that vertex, for example the one \emph{above}, \emph{to the right}, and \Pg{29:37} \emph{in front}. The collection of all little cubes belonging to vertices inside or on the surface of the solid $\boldsymbol{A}$ forms a solid whose volume is $= \boldsymbol{B}$. The surface of this new solid $\boldsymbol{B}$, which is very complicated but consists of plane faces, can cut the surface of the solid $\boldsymbol{A}$ in many ways, lying now outside it and now inside. Look at one of the three coordinate planes. It will be cut into little squares $\zeta^2$, and from each of these squares a quadrangular prism extends in both directions. Each little prism will cut through the surface of the solid $\boldsymbol{A}$ at most $n$ times and cut little pieces out of it, which we denote by $\omega$; likewise, each of these prisms will cut cube faces $\zeta^2$ out of the surface of the solid $\boldsymbol{B}$. Let $a$ be the part of such a prism $k$ that belongs to $\boldsymbol{A}$, and $b$ the part that belongs to $\boldsymbol{B}$. If we move up or down in one of the prisms $k$ until, for a given $\omega$, we reach for the \emph{first} time a cube face lying entirely outside $\omega$, this face will either be the very face that bounds $b$ or be the next one after it. Thus the piece $c$ of the prism bounded by these new cube faces will exceed $b$ by at most $2\zeta^3$. If, instead of the first cube faces lying entirely outside $\omega$, we take the first ones lying entirely inside, the piece $d$ of the prism with this boundary will be smaller than $b$ by at most $2\zeta^3$. In any case, $a$ and $b$ both lie between $c$ and $d$, so the absolute value of the difference $a - b$ will be less than $c - d$. The little piece $c - d = e$ contains the entire portion $\omega$ of the surface and is equal to the product of $\zeta$ and one of its side faces; but the highest and lowest points at which these side faces bound $\omega$ are less than $\zeta$ from the corresponding highest and lowest points of the side face itself, and since $\omega$ is curved, each side face of $e$ is necessarily $< \omega + 2\zeta^2$. So $e$ itself is $< \zeta\pdot\omega + 2\zeta^3$, and is therefore smaller than a cylindrical solid of height $\zeta$ and base area $\omega +$ twice the base area of the quadrangular prism. The sum of all the pieces $e$ within the prism $k$ will thus be less than the volume of a cylindrical solid whose height is $\zeta$ and whose base area equals the entire portion within $k$ of the surface of $\boldsymbol{A} +$ $2n$ times the base section of $k$. All the more, then, will the absolute value of the difference between all the pieces $a$ and all the pieces $b$ within $k$ be less than the volume of the solid just described. This result holds for all the quadrangular prisms $k$. \Pg{29:38} Adding over all $k$, then, we find that $\pm(\boldsymbol{A} - \boldsymbol{B})$ is less than the volume of a cylindrical solid whose height is $\zeta$ and whose base area equals the entire curved surface area $\boldsymbol{O}$ of $\boldsymbol{A}$, increased by $2n$ times the enclosing area of its base section. We call the curve that lies closest to a plane curve, but entirely outside it, and is made up entirely of straight elements $= \zeta$, its \emph{enclosure}; and we call the part of the plane bounded by this enclosure the \emph{enclosing area}. Now by just the same argument as for solids above, we can show that the difference between the enclosing area of a plane curve and the area of the curve itself is less than a rectangle whose height is $= \zeta$ and whose base is equal to the perimeter of the curve, increased by $2n$ times the piece of a coordinate axis that lies within the enclosure. This last piece in turn is smaller than the piece of the coordinate axis that lies within the curve itself, with $2n\zeta$ added. So if we denote by $\boldsymbol{O}$, $\boldsymbol{P}$, $q$, and $\lambda$, in that order, the curved surface area of $\boldsymbol{A}$ and the area, perimeter, and axis of the base section of $\boldsymbol{A}$, we get
\begin{gather*}
\pm(\boldsymbol{A} - \boldsymbol{B}) < \zeta \boldsymbol{O} + 2n\zeta[\boldsymbol{P} + q\zeta + 2n\zeta(\lambda + 2n\zeta)], \quad \mathrm{i.e.} \\
\pm(\boldsymbol{A} - \boldsymbol{B}) < (\boldsymbol{O} + 2n\boldsymbol{P})\pdot\zeta + (2nq + 4n^2\lambda)\pdot\zeta^2 + 8n^3\pdot\zeta^3;
\end{gather*}
and this holds strictly for all \emph{finite} values of $\zeta$. Now since $\boldsymbol{O}$, $\boldsymbol{P}$, $q$, $\lambda$, $n$ are perfectly definite values quite independent of $\zeta$, we can make $\pm(\boldsymbol{A} - \boldsymbol{B})$ as small as we please by decreasing $\zeta$. Thus we have exactly $\boldsymbol{B} = \boldsymbol{A}$ for infinitely small $\zeta$, which was to be proved. One could give the proof in more detail with the help of a figure; still, anyone can see the matter more clearly for themselves by looking at it than words can make it.

Once we have found the value of the integral $\boldsymbol{A}$, it follows from \emph{Dirichlet}'s theorem (vol.~19, p.~327 of this journal) that the value of (20.) is finite and likewise $= \boldsymbol{A}$.

IV. The general fundamental theorem on which every transformation of integrals rests is as follows.

``If in an integral with element
\[ \partial u\; \partial v\; \partial w \EISdots{4} \]
the variables $u$, $v$, $w$, \EISdots{4} are replaced by new variables $x$, $y$, $z$, \EISdots{4} of which the old variables are functions, then the element just written must be replaced by
\[ \varDelta\pdot\partial x\; \partial y\; \partial z \EISdots{4}, \]
\Pg{29:39} where $\varDelta$ is the so-called \emph{functional determinant}, namely the absolute value of the determinant of the system of partial derivatives
\[
\left\{\begin{array}{llll}
\frac{\partial u}{\partial x}, & \frac{\partial u}{\partial y}, & \frac{\partial u}{\partial z}, & \EISdots{4} \\[1ex]
\frac{\partial v}{\partial x}, & \frac{\partial v}{\partial y}, & \frac{\partial v}{\partial z}, & \EISdots{4} \\[1ex]
\frac{\partial w}{\partial x}, & \frac{\partial w}{\partial y}, & \frac{\partial w}{\partial z}, & \EISdots{4} \\
\multicolumn{4}{l}{\EISdots{12}}
\end{array}\right\}.\text{”}
\]
If the old variables are expressed in terms of the new ones merely by linear systems
\begin{align*}
u &= \alpha x + \alpha' y + \alpha'' z + \EISdots{4}, \\
v &= \beta x + \beta' y + \beta''\Sic{180} z + \EISdots{4}, \\
w &= \gamma x + \gamma' y + \gamma'' z + \EISdots{4}, \\
\EISdotline,
\end{align*}
then $\frac{\partial u}{\partial x} = \alpha$, $\frac{\partial u}{\partial y} = \alpha'$, $\frac{\partial u}{\partial z} = \alpha''$, $\frac{\partial v}{\partial x} = \beta$, and so on. Thus for such a substitution the functional determinant is nothing other than the determinant of the linear system expressing $u, v, w, \EISdots{4}$ in terms of $x, y, z, \EISdots{4}$, and hence a constant by which the whole integral is to be multiplied. It happens much more often, though, that the new variables are introduced as linear combinations of the old ones. In that case we would first have to solve the equations for the old variables and find the determinant of the inverse system thus obtained. But since we know \emph{a priori} that the determinant of an inverse system is the reciprocal of the determinant of the original system, we can state the following general theorem, in which we assume, as in the preceding one, that the integrals are perfectly definite and independent of the order of their elements.

``If we want to substitute for the variables $u, v, w, \EISdots{4}$ in a multiple integral linear combinations of them $x, y, z, \EISdots{4}$, then apart from introducing the new variables themselves, all we have to do is replace $\partial u\;\partial v\;\partial w\;\EISdots{4}$ by $\partial x\;\partial y\;\partial z\;\EISdots{4}$ and divide the new integral by the absolute value of the determinant of the linear system expressing the new variables in terms of the old ones.''

It goes without saying that all the coefficients here must have \emph{real} values.

\leavevmode \Pg{29:40} To apply this theorem to the integral (23.) before us, we first introduce $\varphi$, $\psi$, $\chi$ in place of $u$, $v$, $w$. Since the determinant of the system expressing $\varphi$, $\psi$, $\chi$ in terms of $u$, $v$, $w$ is, as we have so often noted, $= -9pa^2$, we get
\[ \boldsymbol{A} = \frac{1}{9pa^2}\iiint \partial\varphi\;\partial\psi\;\partial\chi, \]
with the inequalities remaining as in (21.) and (22.). Since the product $\varphi\psi\chi$ is positive, the only possible combinations of signs for $\varphi$, $\psi$, $\chi$ are the following four:
\[ +,\ +,\ +;\quad +,\ -,\ -;\quad -,\ +,\ -;\quad -,\ -,\ +. \]
And since the integral takes the same value for each of these four combinations of signs, we may multiply it by 4 and take $\varphi$, $\psi$, $\chi$ to be positive. Further, since (21.) gives
\[ 0 < \chi \leqq \frac{a^2}{\varphi\psi}, \]
and there is no other condition at all on $\chi$, we can integrate with respect to $\chi$ from $\chi = 0$ to $\chi = \frac{a^2}{\varphi\psi}$, and so get
\[ \boldsymbol{A} = \frac{4}{9p}\iint\frac{\partial\varphi\,\partial\psi}{\varphi\psi}, \]
subject to the condition
\begin{align*}
0 &\leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})\log\varphi + \mathrm{Log}\,\mathfrak{B}\pdot\log\psi < \sigma \quad \mathrm{and}\\
0 &\leqq \mathrm{Log}\,\mathfrak{B}\pdot\log\varphi - \mathrm{Log}\,\mathfrak{A}\pdot\log\psi < \sigma,
\end{align*}
where $\varphi$ and $\psi$ take only positive values, and where we have therefore written $\log\varphi$ and $\log\psi$ in place of $\mathrm{Log}\,\varphi$ and $\mathrm{Log}\,\psi$.

Now set $\log\varphi = y$, $\log\psi = z$, so that $\varphi = e^y$, $\psi = e^z$. For this substitution the functional determinant is
\[ \frac{\partial\varphi}{\partial y}\cdot\frac{\partial\psi}{\partial z} - \frac{\partial\psi}{\partial y}\cdot\frac{\partial\varphi}{\partial z} = e^y\pdot e^z = \varphi\psi, \]
so we get
\[ \boldsymbol{A} = \frac{4}{9p}\iint\partial y\,\partial z, \]
subject to
\begin{align*}
0 &\leqq (\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B})y + \mathrm{Log}\,\mathfrak{B}\pdot z < \sigma,\\
0 &\leqq \mathrm{Log}\,\mathfrak{B}\pdot y - \mathrm{Log}\,\mathfrak{A}\pdot z < \sigma.
\end{align*}

Finally, introduce as new variables $u$ and $v$ the linear expressions in $y$ and $z$ that lie between 0 and $\sigma$ in the inequalities just written. Noting that the determinant of the linear system for this substitution is $= -\mathrm{Log}\,\mathfrak{A}\pdot(\mathrm{Log}\,\mathfrak{A} + \mathrm{Log}\,\mathfrak{B}) - (\mathrm{Log}\,\mathfrak{B})^2 = -\sigma$, \Pg{29:41} we get
\begin{gather*}
\boldsymbol{A} = \frac{4}{9p\sigma}\int\!\!\int \partial u\, \partial v,\\
0 \leqq u < \sigma, \qquad 0 \leqq v < \sigma.
\end{gather*}
So when we carry out the integrations with respect to $u$ and $v$, which are now quite independent of each other, we get
\[ \boldsymbol{A} = \frac{4\sigma}{9p}. \]
This is the value of $\boldsymbol{A}$. Since it is quite independent both of the particular partial series and of the full series from which that partial series arose, we find the value of the sum of all the functions set down at the beginning of III. by dividing $\boldsymbol{A}$ by $\boldsymbol{E}^3$ and multiplying by the number of partial series (17.) and by $\boldsymbol{H}$, thus:
\[ \tag*{(24.)} \frac{4\boldsymbol{H}\sigma}{9p}\cdot\frac{\EISprod\left(1-\frac{1}{f}\right)\EISprod\left(1-\left[\frac{f}{p_1}\right]\frac{1}{f}\right)\EISprod\left(1-\left[\frac{f}{p_1}\right]^2\frac{1}{f}\right)}{\left(1-\left[\frac{3}{p_1}\right]\frac{1}{3}\right)\left(1-\left[\frac{3}{p_1}\right]^2\frac{1}{3}\right)}. \]
Since this expression does in fact have the property predicted at the end of the preceding section, the conclusions drawn there hold in full force, and so in equations (5.) and (12.) of the preceding section the two signs $\EISeqgt$ must be replaced by the sign $=$ alone. The expression in (24.) is thus equal to the product of the expressions in (13.) and (14.). The expression (14.) cancels with the corresponding factor in (24.), and by equations (9.) and (10.), which hold also for $\varepsilon = 1$, we have
\[ \frac{\EISsum\left[\frac{m}{p_1}\right]\frac{1}{m}}{\EISprod\left(1-\left[\frac{f}{p_1}\right]\frac{1}{f}\right)} = \EISprod\frac{1}{1-\left[\frac{f}{p_1}\right]\frac{1}{f}}\EISprod\frac{1}{1-\left[\frac{g}{p_1}\right]\frac{1}{g}}, \]
and likewise if $[-]^2$ is written everywhere in place of $[-]$. But all $f$ and $g$ taken together exhaust the whole series of positive primes without exception. Thus by the same principle used in the preceding section, the expressions on the right can take the simpler form
\[ \EISsum\left[\frac{n}{p_1}\right]\frac{1}{n} \quad \mathrm{and} \quad \EISsum\left[\frac{n}{p_1}\right]^2\frac{1}{n}, \]
where $n$ denotes all positive integers without exception.

Putting all this together, we get from (13.), (14.), and (24.):
\[ \tag*{(25.)} \boldsymbol{H} = \frac{9p}{4\sigma}\left(1-\left[\frac{3}{p_1}\right]\frac{1}{3}\right)\left(1-\left[\frac{3}{p_1}\right]^2\frac{1}{3}\right)\EISsum\left[\frac{n}{p_1}\right]\frac{1}{n}\cdot\EISsum\left[\frac{n}{p_1}\right]^2\frac{1}{n}. \]
\Pg{29:42} This expresses the number of inequivalent associated forms as the product of two sums that are conjugate to one another, so that their product can be written as the \emph{norm} of either of them. Note that $9\left(1-\left[\frac{3}{p_1}\right]\frac{1}{3}\right)\left(1-\left[\frac{3}{p_1}\right]^2\frac{1}{3}\right)=(3-1)(3-1)=4$, or $=(3-\varrho)(3-\varrho^2)=13$, according as the coefficient of $\varrho$ in $p_1$ is divisible by 3 or not. (Cf. the paper \emph{Supplement to the cubic reciprocity law}, p.~34 in vol.~28 of this journal.)

\Sub{Theorem 8.}

\emph{``The number of classes of associated forms is given by the equation}
\[
\tag*{(26.)} \boldsymbol{H} = \frac{\lambda p}{4\sigma}\EISsum\left[\frac{n}{p_1}\right]\frac{1}{n}\EISsum\left[\frac{n}{p_1}\right]^2\frac{1}{n},
\]
\emph{where $\sigma$ is the norm of the regulator of a fundamental solution of $\varPhi = 1$ and $n$ denotes all positive integers, and where $\lambda = 4$ or $\lambda = 13$ according as the coefficient of $\varrho$ in $p_1$ is divisible by} 3 \emph{or not.}''

V. Before we sum the two series that express the number of classes, we must look once more at equation (12.) of the preceding section, in which we are to put $=$ in place of $\EISeqgt$, and point out a remarkable consequence of that equation. If in the second and third sums on the left of this equation we put $m'$ and $m''$ in place of $m$, in that order, and carry out the multiplication, we get the triple series
\[
\EISsum\frac{\varrho^{\mathrm{Ind.}\,m'+2\,\mathrm{Ind.}\,m''}}{(mm'm'')^{\varepsilon}}\,.
\]
If we set
\[
mm'm'' = \boldsymbol{M},
\]
then for a given value of $\boldsymbol{M}$ the term $\frac{1}{\boldsymbol{M}^{\varepsilon}}$ occurs in this triple series exactly as many times as the sum
\[
\EISsum\varrho^{\mathrm{Ind.}\,m'+2\,\mathrm{Ind.}\,m''}
\]
indicates, where we sum over all values of $m'$ and $m''$ that we get by decomposing the integer $\boldsymbol{M}$, which is relatively prime to $\boldsymbol{E}$, in all possible ways into a product of three (positive) factors $\boldsymbol{M}=mm'm''$. So in all the sums on the right in (12.) taken together, if we order them by the size of their denominators, that is, if \Pg{29:43} we let their terms follow one another in order of the size of the denominator, the term $\frac{1}{\boldsymbol{M}^{\varepsilon}}$ must appear exactly as many times. And so the number $\boldsymbol{M}$ can be represented properly or improperly by the forms (1.) taken together exactly as many times if we subject the variables of these forms to the inequalities (4.). This gives the following remarkable theorem:

\Sub{Theorem 9.}

\emph{``Every positive integer $\boldsymbol{M}$ that is relatively prime to $\boldsymbol{E} = \frac{2(pp_1 - pp_2)}{\varrho - \varrho^2}$, that is, that is divisible neither by} 2, \emph{nor by $p$, nor by any prime factor of the coefficient of $\varrho$ in $p_1$, always admits exactly as many representations by the inequivalent associated forms subject to the inequalities (4.) as the formula}
\[
\tag*{(27.)} \EISsum \varrho^{\mathrm{Ind.}\,m' + 2\,\mathrm{Ind.}\,m''}
\]
\emph{indicates, when Ind. refers to the prime $p$ and $m m' m''$ ranges over all possible decompositions of $\boldsymbol{M}$ into a product of three factors.}''

Thus, whereas the analogous number for quadratic forms is given by a single sum (by the excess and so on), here it appears as a double sum.

\emph{Example}. Let $\boldsymbol{M}$ be a prime. Then we have only the three decompositions $1\pdot 1\pdot \boldsymbol{M}$, $1\pdot \boldsymbol{M}\pdot 1$, $\boldsymbol{M}\pdot 1\pdot 1$, and since $\mathrm{Ind.}\,1 = 0$, formula (27.) gives just $\varrho^{2\,\mathrm{Ind.}\,\boldsymbol{M}} + \varrho^{\mathrm{Ind.}\,\boldsymbol{M}} + 1$; that is, either 3 or 0, according as $\mathrm{Ind.}\,\boldsymbol{M}$ is divisible by 3 or not. Thus if $\boldsymbol{M}$ is not a cubic residue modulo $p$, there are no representations at all; and if $\boldsymbol{M}$ is a cubic residue modulo $p$, there are 3 representations, which always belong either to one and the same form or to corresponding forms and can be derived from one another by permuting the linear factors. We see, then, that all primes can be divided into classes according to the forms that can represent them.

The case in which there is only one class, that is, in which $\boldsymbol{H} = 1$, is particularly remarkable. In this special case the one class is always represented by the form $\varPhi$, and theorem 9 holds for this basic form $\varPhi$ alone. The arguments developed at the beginning of §~10 then likewise apply to the form $\varPhi$ alone, and on this fact one can found a theory of complex numbers of the form
\[
u + (v + w\varrho)\sqrt[3]{(pp_1)} + (v + w\varrho^2)\sqrt[3]{(pp_2),}
\]
which in this case share all the properties of ordinary numbers as far as decomposition into complex prime factors \Pg{29:44} and the like is concerned. One could also set up a theory of quadratic forms for these new complex numbers by taking the coefficients and variables of the forms themselves to be of this complex form, and so on.

The result of theorem 9 can be stated analytically by the identity of the following two series, in which $\varLambda$ denotes an entirely arbitrary function:
\[ \EISsum \varrho^{\mathrm{Ind.}\,m' + 2\,\mathrm{Ind.}\,m''} \varLambda(m m' m'') = \EISsum \varLambda(\boldsymbol{F}) + \EISsum \varLambda(\boldsymbol{F}') + \mathrm{etc.} \tag*{(28.)} \]
All the sums here are triple series. The variables $m, m', m''$ independently denote all positive integers relatively prime to $\boldsymbol{E}$, and the sums on the right extend over all integer values of the variables in the forms $\boldsymbol{F}$, $\boldsymbol{F}'$, \EISdots{4}\, $\boldsymbol{F}^{(\boldsymbol{H}-1)}$ that satisfy the inequalities (4.) and give the forms values that are positive and relatively prime to $\boldsymbol{E}$. If, for example, we set $\varLambda(z) = q^z$, where $q < 1$, we get
\[ \EISsum \varrho^{\mathrm{Ind.}\,m' + 2\,\mathrm{Ind.}\,m''} q^{m\,m'\,m''} = \EISsum q^{\boldsymbol{F}} + \EISsum q^{\boldsymbol{F}'} + \mathrm{etc.} \tag*{(29.)} \]
\emph{One} of the three summations on the left can be carried out with the help of the \emph{circular functions}, and a \emph{second} with the help of the \emph{elliptic} functions. We then get single series on the left that run in \emph{elliptic functions of multiples of an argument}, and so in this way we arrive at a remarkable transformation of a transcendental function that analysts have not yet studied. We touch on all this only in passing here, though, since these theorems are only very special cases of much more general truths, which we will discuss in full detail in the proper place. We want only to show that the triple series in (29.) converges and is quite independent of the arrangement of its terms, and hence also of the order in which we carry out the two summations. Indeed, the series will have the property just mentioned all the more if the series $\EISsum q^{m_1 m_2 m_3}$ has it, where $m_1, m_2, m_3$ now take not only the values relatively prime to $\boldsymbol{E}$, but all possible positive integers. But one can show in general that every series of the form
\[ \EISsum q^{m_1 m_2 m_3 \EISdots{4} m_\mu} = \boldsymbol{S}, \qquad q < 1, \]
in which $m_1$, \EISdots{4}\, $m_\mu$ independently take all positive integer values, converges and is independent of the order of its terms. Let $\boldsymbol{M}$ be a fixed positive integer. Then the power $q^{\boldsymbol{M}}$ occurs in the series as many times \Pg{29:45} as the number we get by setting
\[ \boldsymbol{M} = m_1 m_2 \EISdots{4}\, m_\mu \]
in all possible ways, writing in place of each product $m_1 m_2 \EISdots{4}\, m_\mu$ the following $1\pdot 1 \EISdots{4}\, 1$, and taking the sum of all these units. But this number is certainly smaller than the one we would get if, instead of letting the elements of the product $m_1 m_2 \EISdots{4}\, m_\mu$ run only through factors of $\boldsymbol{M}$, we gave them all the values in the series 1, 2, 3, 4 up to $\boldsymbol{M}$; this latter number is obviously $= \boldsymbol{M}^\mu$. Now since the series
\[ \EISsum_{\boldsymbol{M}=1}^{\boldsymbol{M}=\infty} \boldsymbol{M}^\mu q^{\boldsymbol{M}} \]
always converges, the series $\boldsymbol{S}$ will have the same property all the more.

We note also that, analogously to equation (28.), the following holds:
\[ \EISprod\bigl(\varLambda(m m' m'')^{\varrho^{\mathrm{Ind.}\,m' + 2\,\mathrm{Ind.}\,m''}}\bigr) = \EISprod\varLambda(\boldsymbol{F})\pdot\EISprod\varLambda(\boldsymbol{F}') \EISdots{4}, \tag*{(30.)} \]
where again, as for the sums in (28.), the form of the general function $\varLambda$ must make the infinite products independent of the order of their factors.

\par\Needspace{10\baselineskip}%
\Sub{Definitive determination of the number of classes.}

\Keep\Sec{§~12.}{§ 12}

We come now to summing the two series whose product expresses the number of classes. Since the second of these two series comes from the first by interchanging $\varrho$ and $\varrho^2$, we need only find the sum of the first, and we will get that of the second by interchanging $\varrho$ and $\varrho^2$ in the result.

The sum $\EISsum\left[\frac{n}{p_1}\right]\frac{1}{n}$ is quite equivalent to $\EISsum\varrho^{\mathrm{Ind.}\,n}\frac{1}{n}$, if only we stipulate that $\varrho^{\mathrm{Ind.}\,n}$ is to denote \emph{zero} in the case $n \equiv 0 \;(\mathrm{mod.}\,p)$, where this power in itself has no meaning. To carry out the summation, we must use the formulas in §~1.

By the first section, if $r$ denotes an imaginary $p$th root of unity, we have $\EISsum_{k=1}^{k=p-1}\varrho^{2\,\mathrm{Ind.}\,k}r^{nk} = \varrho^{\mathrm{Ind.}\,n}\pdot\EISsum_{k=1}^{k=p-1}\varrho^{2\,\mathrm{Ind.}\,k}r^{k}$, hence
\[ \varrho^{\mathrm{Ind.}\,n} = \frac{\EISsum\varrho^{2\,\mathrm{Ind.}\,k}r^{nk}}{\EISsum\varrho^{2\,\mathrm{Ind.}\,k}r^{k}}. \]
\Pg{29:46} This formula holds, as was proved there, for all values of $n$ not divisible by $p$; but as we can see, under the convention we have made, it also holds for $n \equiv 0 \;(\mathrm{mod.}\,p)$. Putting this value of $\varrho^{\mathrm{Ind.}\,n}$ into the sum over $n$ gives
\[ \EISsum_{n=1}^{n=\infty} \varrho^{\mathrm{Ind.}\,n} \frac{1}{n} = \frac{\EISsum_{k=1}^{k=p-1} \EISsum_{n=1}^{n=\infty} \varrho^{2\,\mathrm{Ind.}\,k} \frac{r^{nk}}{n}}{\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k}\, r^k}. \]

We can now carry out the summation over $n$ by known formulas. If Log denotes the natural logarithm of the analytic modulus of an imaginary expression, then since $r^k$ and $r^{-k} = r^{(p-k)}$ are conjugate values, we have
\[ \left.\begin{array}{l} r^k + \frac{r^{2k}}{2} + \frac{r^{3k}}{3} + \frac{r^{4k}}{4} + \EISdots{4} \\ + r^{p-k} + \frac{r^{2(p-k)}}{2} + \frac{r^{3(p-k)}}{3} + \frac{r^{4(p-k)}}{4} + \EISdots{4} \end{array}\right\} = -\mathrm{Log}(1-r^k) - \mathrm{Log}(1-r^{p-k}). \]
Thus, since $\mathrm{Ind.}(-1) = \frac{1}{2}(p-1) \equiv 0 \;(\mathrm{mod.}\,3)$ and hence $\varrho^{2\,\mathrm{Ind.}\,(p-k)} = \varrho^{2\,\mathrm{Ind.}\,k}$, we get
\[ \EISsum_{k=1}^{k=p-1} \EISsum_{n=1}^{n=\infty} \varrho^{2\,\mathrm{Ind.}\,k} \frac{r^{nk}}{n} = \EISsum_{k=1}^{k=p-1} [-\varrho^{2\,\mathrm{Ind.}\,k}\, \mathrm{Log}(1-r^k)], \quad \text{hence} \]

\[ \EISsum_{n=1}^{n=\infty} \varrho^{\mathrm{Ind.}\,n} \frac{1}{n} = -\frac{\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k}\, \mathrm{Log}(1-r^k)}{\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k}\, r^k}. \tag*{(31.)} \]
We similarly get for the sum of the other series:
\[ \EISsum_{n=1}^{n=\infty} \varrho^{2\,\mathrm{Ind.}\,n} \frac{1}{n} = -\frac{\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k}\, \mathrm{Log}(1-r^k)}{\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k}\, r^k}. \tag*{(32.)} \]
The product of the two denominators on the right in (31.) and (32.) is $= p$ by formula (5.) of §~1, and the numerators can be transformed as follows. If, as in §~2, we set
\[ \frac{x^p - 1}{x - 1} = \xi\eta\zeta, \]
where $\xi$, $\eta$, $\zeta$ are to have the same meaning as in §~2, and denote by $r^{\alpha}$, $r^{\alpha'}$, $r^{\alpha''}$, \EISdots{4}; $r^{\beta}$, $r^{\beta'}$, $r^{\beta''}$, \EISdots{4}; $r^{\gamma}$, $r^{\gamma'}$, $r^{\gamma''}$, \EISdots{4} the roots of unity in the first, second, and third periods in that order, so that for all $\alpha$ we have $\mathrm{Ind.}\,\alpha \equiv 0 \;(\mathrm{mod.}\,3)$, for all $\beta$ we have $\mathrm{Ind.}\,\beta \equiv 1 \;(\mathrm{mod.}\,3)$, and for all $\gamma$ we have $\mathrm{Ind.}\,\gamma \equiv 2 \;(\mathrm{mod.}\,3)$, then we get \Pg{29:47}
\[ \left.\begin{array}{l} \xi = (1-r^{\alpha})(1-r^{\alpha'})(1-r^{\alpha''})\EISdots{4} \\ \eta = (1-r^{\beta})(1-r^{\beta'})(1-r^{\beta''})\EISdots{4} \\ \zeta = (1-r^{\gamma})(1-r^{\gamma'})(1-r^{\gamma''})\EISdots{4} \end{array}\right\} \;\begin{array}{c} \text{when the value $x = 1$ is} \\ \text{substituted in $\xi$, $\eta$, $\zeta$}; \end{array} \]
consequently,
\begin{gather*}
\EISsum_{k=1}^{k=p-1} \varrho^{\mathrm{Ind.}\,k}\,\mathrm{Log}(1-r^k) = \mathrm{Log}\,\xi + \varrho\,\mathrm{Log}\,\eta + \varrho^2\,\mathrm{Log}\,\zeta, \\
\EISsum_{k=1}^{k=p-1} \varrho^{2\,\mathrm{Ind.}\,k}\,\mathrm{Log}(1-r^k) = \mathrm{Log}\,\xi + \varrho^2\,\mathrm{Log}\,\eta + \varrho\,\mathrm{Log}\,\zeta,
\end{gather*}
with $\xi$, $\eta$, $\zeta$ taken at the particular value $x = 1$. If we now substitute the values from (31.) and (32.) for the series in (26.) and use what we have just seen, we get
\[ \boldsymbol{H} = \frac{\lambda}{4\sigma}(\mathrm{Log}\,\xi + \varrho\,\mathrm{Log}\,\eta + \varrho^2\,\mathrm{Log}\,\zeta)(\mathrm{Log}\,\xi + \varrho^2\,\mathrm{Log}\,\eta + \varrho\,\mathrm{Log}\,\zeta), \tag*{(33.)} \]
where $\lambda = 4$ or $= 13$ according as the coefficient of $\varrho$ in $p_1$ is divisible by 3 or not.

It remains to put the result we have just found in its final form.

First notice that the expressions we denote here by $\xi$, $\eta$, $\zeta$ are none other than the respective expressions in §~4:
\begin{gather*}
\tfrac{1}{3}(\boldsymbol{U}_1 + \boldsymbol{Y}_1\,\sqrt[3]{(pp_1)} + \boldsymbol{Z}_1\,\sqrt[3]{(pp_2)}) = \xi, \\
\tfrac{1}{3}(\boldsymbol{U}_1 + \boldsymbol{Y}_1\,\varrho\,\sqrt[3]{(pp_1)} + \boldsymbol{Z}_1\,\varrho^2\sqrt[3]{(pp_2)}) = \eta, \\
\tfrac{1}{3}(\boldsymbol{U}_1 + \boldsymbol{Y}_1\,\varrho^2\sqrt[3]{(pp_1)} + \boldsymbol{Z}_1\,\varrho\,\sqrt[3]{(pp_2)}) = \zeta.
\end{gather*}
Consequently, formula (3.) in the section just cited, which gave infinitely many solutions of the equation $\varPhi = 27$, can also be written as follows:
\[ 3\pdot\left(\frac{\xi}{\sqrt[3]{p}}\right)^{3^n}. \]
Now in §~4, III, we saw that from two of the solutions of $\varPhi = 27$ contained in this formula we can derive a solution of the equation $\varPhi = 1$. For brevity, let
\[ \frac{\xi}{\sqrt[3]{p}} = \xi', \quad \frac{\eta}{\sqrt[3]{p}} = \eta', \quad \frac{\zeta}{\sqrt[3]{p}} = \zeta', \]
and let
\[ 3(\xi')^{3^m} \quad \mathrm{and} \quad 3(\xi')^{3^n} \]
be two such solutions of the equation $\varPhi = 27$ whose quotient, by §~4, III, gives the first linear factor of a solution of the equation $\varPhi = 1$. Since, then,
\[ (\xi')^{3^m - 3^n} \]
\Pg{29:48} gives the first linear factor $\boldsymbol{A}$ for a solution of the equation $\varPhi = 1$, the regulator of this expression must have the form $(k + l\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})$, where $k$ and $l$ are integers. Now the linear factors corresponding to $\boldsymbol{A}$ are
\[ \boldsymbol{B} = (\eta')^{3^m - 3^n}, \qquad \boldsymbol{C} = (\zeta')^{3^m - 3^n}, \]
so the regulator is
\[ = (3^m - 3^n)(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta'), \]
so that we may set
\[ (3^m - 3^n)(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta') = (k + l\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}). \tag*{(34.)} \]

On the other hand,
\[ \mathrm{Log}\,\xi + \varrho\,\mathrm{Log}\,\eta + \varrho^2\,\mathrm{Log}\,\zeta = \mathrm{Log}\,\xi' + \varrho\,\mathrm{Log}\,\eta' + \varrho^2\,\mathrm{Log}\,\zeta' = \mathrm{Log}\left(\frac{\xi'}{\eta'}\right) - \varrho^2\,\mathrm{Log}\left(\frac{\eta'}{\zeta'}\right). \]
But since $\xi'\eta'\zeta' = 1$, we obviously have
\[ \mathrm{Log}\left(\frac{\xi'}{\eta'}\right) - \varrho^2\,\mathrm{Log}\left(\frac{\eta'}{\zeta'}\right) = (1 - \varrho^2)(\mathrm{Log}\,\xi' - \varrho^2\,\mathrm{Log}\,\eta'). \]
So we get
\begin{align*}
\mathrm{Log}\,\xi + \varrho\,\mathrm{Log}\,\eta + \varrho^2\,\mathrm{Log}\,\zeta &= (1 - \varrho^2)(\mathrm{Log}\,\xi' - \varrho^2\,\mathrm{Log}\,\eta'), \quad \text{likewise} \\
\mathrm{Log}\,\xi + \varrho^2\,\mathrm{Log}\,\eta + \varrho\,\mathrm{Log}\,\zeta &= (1 - \varrho)(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta'),
\end{align*}
and hence from (33.)
\[ 4\boldsymbol{H}\sigma = 3\lambda(\mathrm{Log}\,\xi' - \varrho^2\,\mathrm{Log}\,\eta')(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta') = 3\lambda\boldsymbol{N}(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta'), \tag*{(35.)} \]
and thus with the help of (34.)
\begin{gather*}
\boldsymbol{H}\sigma = \frac{3\lambda\boldsymbol{N}(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B})\boldsymbol{N}(k + l\varrho)}{4\boldsymbol{N}(3^m - 3^n)}, \qquad \boldsymbol{H} = \frac{3\lambda\boldsymbol{N}(k + l\varrho)}{4\boldsymbol{N}(3^m - 3^n)}, \quad \text{since} \\
\boldsymbol{N}(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}) = \sigma.
\end{gather*}
Now since 3, $\lambda$, and 4 are themselves norms of complex integers, the integer $\boldsymbol{H}$ is a quotient of two norms, and so, by well-known elementary theorems on complex numbers, is itself a norm. We can therefore set
\[ \boldsymbol{H} = \mu^2 - \mu\nu + \nu^2, \tag*{(36.)} \]
where $\mu$ and $\nu$ are integers. If we put this value into (35.), it follows that
\[ \boldsymbol{N}(\mu + \nu\varrho)\sigma = \frac{3\lambda\boldsymbol{N}(\mathrm{Log}\,\xi' - \varrho\,\mathrm{Log}\,\eta')}{4}. \]
We see, then, that the expression on the right in the equation just written, which is completely determined by cyclotomy, represents \emph{the norm of a regulator for a solution of the equation} $\varPhi = 1$. We call this solution the \emph{cyclotomic solution}. So to find the number of classes we divide the norm of the regulator of such a cyclotomic solution by $\sigma$.

\par\Needspace{5\baselineskip}%
\Pg{29:49}%
\Keep\Sub{Theorem 10.}

\emph{``If we find any solution of the equation}
\[ u^3 + pp_1(v + w\varrho)^3 + pp_2(v + w\varrho^2)^3 - 3pu(v + w\varrho)(v + w\varrho^2) = 1 \]
\emph{for which the norm of the regulator is}
\[ = \frac{3\lambda \boldsymbol{N}\left\{\mathrm{Log}\left(\frac{\xi}{\sqrt[3]{p}}\right) - \varrho\,\mathrm{Log}\left(\frac{\eta}{\sqrt[3]{p}}\right)\right\}}{4} \]
(where $\lambda = 4$ or $= 13$ according as the coefficient of $\varrho$ in $p_1$ is divisible by 3 or not, and where $\xi$ and $\eta$ denote the values that the first two of the three linear factors of
\[ \frac{x^p - 1}{x - 1} \;\;(\S.\;2.) \]
take at $x = 1$), \emph{and write the regulator for this solution as}
\[ = (\mu + \nu\varrho)(\mathrm{Log}\,\mathfrak{A} - \varrho\,\mathrm{Log}\,\mathfrak{B}), \]
\emph{then $\mu^2 - \mu\nu + \nu^2 = \boldsymbol{H}$ gives the number of classes of associated forms.}''

Or more briefly:

\emph{``The number of classes is equal to the quotient of the norm of the regulator of a \textit{cyclotomic solution} by the norm of the regulator of a \textit{fundamental solution} of the equation $\varPhi = 1$.}''

This result, if we are not mistaken, is one of the most interesting and remarkable in higher arithmetic, and it reveals yet another of those hidden relationships that give investigations in number theory their great appeal. The most remarkable thing about the theorem is that the number of classes turns out to be expressed by a \emph{quadratic form} $\mu^2 - \mu\nu + \nu^2$; and this gives us a deep insight into investigations of a similar but higher kind.

The forms considered in this paper stand to a more general kind much as quadratic forms whose determinant is a prime stand to the other quadratic forms, although the comparison is not quite exact, since cubic forms are much more varied. In a subsequent paper we will treat decomposable forms of the third degree in three variables in their full generality, and will also pay particular attention to their remarkable division into \emph{genera} (their number is always a power of 3).

\leavevmode \Pg{29:50} Finally, I note that formula (26.) of the preceding section is not without importance for the proof \emph{Dirichlet} gave of the theorem on arithmetic progressions: for since $\boldsymbol{H} \geqq 1$, and so is different from \emph{zero}, the product of the two series on the right, and hence each of them, is also different from \emph{zero}. In general, by a similar and remarkable argument, we have proved that the \emph{product of all} the series considered by \emph{Dirichlet} in his paper on arithmetic progressions, and therefore \emph{each} of them, is different from \emph{zero}.

\Closing{Berlin, September 1844.}

\EISrule

\Sec{Additions and corrections.}{Additions and corrections.}

In §~4, IV, for ``and $\boldsymbol{A}$ is \emph{irrational}, contrary to the assumption'' read ``and $\boldsymbol{A}$ is \emph{rational}, contrary to the assumption''.

In §~7, I, line 13, for ``the others are odd'' read ``the other is odd''.

On §~10, I. It is asserted there in 1. that the least positive number that can be represented by an associated form is always $< \frac{8}{3}p$; read instead that this least number is always $< 16p$. In the proof of this theorem, after the inequality
\[ \boldsymbol{N}(a^3) < \boldsymbol{N}(b + e\eta + f\vartheta)\,\boldsymbol{N}(b + e\varrho\eta + f\varrho^2\vartheta)\,\boldsymbol{N}(b + e\varrho^2\eta + f\varrho\vartheta), \]
read the following in place of what stands there. ``From this we get
\[ a^3 < \sqrt{\boldsymbol{N}(b + e\eta + f\vartheta)}\,\sqrt{\boldsymbol{N}(b + e\varrho\eta + f\varrho^2\vartheta)}\,\sqrt{\boldsymbol{N}(b + e\varrho^2\eta + f\varrho\vartheta)}, \]
and all the more, by a well-known theorem and because $\boldsymbol{N}(\eta) = \boldsymbol{N}(\vartheta) = p$, $\boldsymbol{N}(\varrho) = \boldsymbol{N}(\varrho^2) = 1$, $\boldsymbol{N}(e) = \boldsymbol{N}(f)$, we get
\begin{align*}
a^3 &< \{\sqrt{\boldsymbol{N}(b)} + 2\sqrt{p}\,\sqrt{\boldsymbol{N}(e)}\}^3, \\
a &< \sqrt{\boldsymbol{N}(b)} + 2\sqrt{p}\,\sqrt{\boldsymbol{N}(e)}.
\end{align*}
But $\sqrt{\boldsymbol{N}(b)} < \frac{1}{2}a$ and $\sqrt{\boldsymbol{N}(e)} < \sqrt{a}$, and consequently
\[ a < \tfrac{1}{2}a + 2\sqrt{p}\,\sqrt{a}, \quad \tfrac{1}{2}a < 2\sqrt{p}\,\sqrt{a}, \quad a < 4\sqrt{p}\,\sqrt{a}, \]
so that on dividing by $\sqrt{a}$ we have $\sqrt{a} < 4\sqrt{p}$ and $a < 16p$.'' In I. 2., \Pg{29:51} then, we must likewise read $< 16p$ everywhere in place of $< \frac{8}{3}p$. But by giving the proof a different turn, we can reduce the bound for $a$ considerably further. This is of no great importance for our purpose, though, since all we need is a bound for $a$ that is independent of $a$ itself and depends only on $p$. To find, for any given associated form, an equivalent one whose first coefficient lies below such a bound, for example below $16p$, proceed as follows. Let $a$ be the first coefficient of the given form. Transform it into an equivalent form with first coefficient $a$ in which the integers $b$, $c$, $d$ that occur in the linear factors satisfy the conditions laid down in §~10, I. 1. If in this new form the coefficient of $v^3$, that is, of the cube of the second variable, is in absolute value $\geqq a$, then necessarily $a < 16p$. In the opposite case, that is, if the coefficient of $v^3$, which we denote by $a_1$, is in absolute value $< a$, transform the second form into a third, whose first coefficient is $a_1$ and in which $b$, $c$, $d$ satisfy the conditions mentioned, now with reference to $a_1$. This transformation is obviously possible, since $a_1$ is properly representable by the second form if we give the variables the values $u = 0$, $v = 1$, $w = 0$. If in the third form the coefficient of $v^3$ is $a_2 \geqq a_1$, this is the form we want; if, on the other hand, once again $a_2 < a_1$, transform the third form into a fourth whose first coefficient is $= a_2$ and in which $b$, $c$, $d$ again satisfy the conditions $\boldsymbol{N}(b) \leqq \frac{1}{4} a_2^2$, $\boldsymbol{N}(c + d\varrho) \leqq a_2$. Continue this procedure until we finally reach a form in which $a_{\mu+1} \geqq a_\mu$. This must happen, since the series of integers
\[ a, \quad a_1, \quad a_2, \quad a_3, \quad \EISdots{4} \]
is to keep decreasing in absolute value, but zero cannot occur in it. The last form, whose first coefficient is $= a_\mu$, will satisfy all the required conditions. Instead of the numbers $b$, $c$, $d$ we can in the same way take the numbers $b'$, $c'$, $d'$; we must then subject the coefficient of $w^3$ in the successive forms to the same procedure that we have just applied to the coefficient of $v^3$. The quickest way to reach the goal is to apply the indicated reduction alternately to the coefficient of $v^3$ and to that of $w^3$. A reader experienced in these arguments will, by the way, easily see that this last part of the problem is quite analogous to the familiar method of reduction for \Pg{29:52} quadratic forms, and that the main difficulty lies only in giving bounds for the numbers $b$, $c$, $d$ in terms of the first coefficient.

The \emph{construction of a complete system of inequivalent associated forms} goes as follows. Form all systems of \emph{nonnegative integer} values of the numbers $a$, $b$, $c$, $d$, $b'$, $c'$, $d'$, $t$, $t'$ that satisfy the following conditions:
\begin{align*}
0 < a < 16p, \quad tt' = a, \quad & b < a, \quad c = t, \quad d < t', \\
& b' < a, \quad c' = 0, \quad d' = t'.
\end{align*}
Substitute each of these systems, of which there are obviously only finitely many, into the product of the three linear factors (13.) in §~5, and see whether, for that system, $a^2$ is the greatest common divisor of the coefficients of the expanded product (13.). All systems that satisfy this last condition give just as many associated forms, and every other associated form will be equivalent to one of these. After arranging the forms thus found in an arbitrary order, compare the first (by §~9) with all those that follow, to cross out the ones equivalent to it. Then, among the forms left by this first operation, compare the second in turn with all those that follow and cross out the ones equivalent to it, and so on. By the way, we need to admit only those values of $a$ whose prime factors are 3 or $p$ or cubic residues modulo $p$; and we can also be sure of leaving no forms out if we consider only those values of $a$ below the bound $4p$.

If $\boldsymbol{F}$ is any associated form whose first coefficient is $= a$, then $a^2\boldsymbol{F}$ can be brought to the form $u^3 + pp_1y^3 + pp_2z^3 - 3puyz$. Thus we have $a^2\boldsymbol{F} \equiv u^3 \;(\mathrm{mod.}\,p_1)$, and hence $\left[\frac{a^2\boldsymbol{F}}{p_1}\right] = 1$, $\left[\frac{\boldsymbol{F}}{p_1}\right] = \left[\frac{a}{p_1}\right]$: that is, all numbers representable by the form $\boldsymbol{F}$ have \emph{the same cubic character} modulo $p_1$ (we assume that $a$ and the value of $\boldsymbol{F}$ are relatively prime to $p$). Since a whole class of forms represents the same numbers as any form in it, each class has \emph{one definite cubic character} with respect to the complex prime $p_1$. On this one could base a division of all the classes of associated forms into \emph{three genera}. Now it is easy, using the cubic reciprocity law \Pg{29:53}and the theorem proved in §~7 that for every complex prime divisor $\delta$ of a number representable by an associated form we have $\left[\frac{pp_1}{\delta}\right] = 1$, to show that \emph{only one of these 3 genera actually exists.} But this last result can also be derived without the reciprocity law, by a route like the one \emph{Gauss} took in the second part of the fifth section of his \emph{Disq. arithm.}, a part so rich in the deepest ideas and, unfortunately, still so little known.\footnote{Namely, by considering the corresponding forms of the classes (§~5, III).} Finally, by going back the other way, we get a new proof of the cubic reciprocity law.

\Paper{E28}{5}{A theorem}{By Gotth. Eisenstein, student of philosophy in Berlin.}{}{Journal für die reine und angewandte Mathematik 29 (1845), p.~96 (\emph{Mathematische Werke}, no.~26)}{Crelle 29 (1845)}{A theorem}%
\leavevmode \Pg{29:96}The celebrated \emph{Gauss} has found this equality between two rather recondite expressions:
\[ 1 + x + x^3 + x^6 + x^{10} + \mathrm{etc.} = \frac{1 - x^2}{1 - x} \cdot \frac{1 - x^4}{1 - x^3} \cdot \frac{1 - x^6}{1 - x^5} \cdot \frac{1 - x^8}{1 - x^7}\;\mathrm{etc.} \]

No less remarkable, perhaps, is the following expansion of the same series:
\[ 1 + x + x^3 + x^6 + x^{10} + \mathrm{etc.} = \CFstep{1}{1 - }{\CFstep{x}{1 - }{\CFstep{x^2 - x}{1 - }{\CFstep{x^3}{1 - }{\CFstep{x^4 - x^2}{1 - }{\CFstep{x^5}{1 - }{\CFstep{x^6 - x^3}{1 - }{\CFstep{x^7}{1 - }{\CFend{x^8 - x^4}{1 - \mathrm{etc.}},}}}}}}}} \]
or this one:
\[ 1 + \frac{1}{z} + \frac{1}{z^3} + \frac{1}{z^6} + \frac{1}{z^{10}} + \mathrm{etc.} = \CFstep{1}{1 - }{\CFstep{1}{z - }{\CFstep{1 - z}{z - }{\CFstep{1}{z^2 - }{\CFstep{1 - z^2}{z^2 - }{\CFstep{1}{z^3 - }{\CFstep{1 - z^3}{z^3 - }{\CFstep{1}{z^4 - }{\CFend{1 - z^4}{z^4 - \mathrm{etc.}}}}}}}}}} \]

The first must be restricted to values of $x$ less than 1, the second to values of $z$ greater than 1. The law of these formulas is plain to see. --- Let me add a more general formula:
\[ \medmuskip=2.5mu\thickmuskip=3mu\relax \frac{(1 - x)(1 - px)(1 - p^2 x)\EISdots{4}\,\mathrm{in\ inf.}}{(1 - y)(1 - py)(1 - p^2 y)\EISdots{4}\,\mathrm{in\ inf.}} = \CFstep{1}{1 + }{\CFstep{x - y}{1 - p + }{\CFstep{py - x}{1 + p + }{\CFstep{p^2 x - py}{1 - p^3 + }{\CFstep{p^3 y - px}{1 + p^2 + }{\CFend{p^4 x - p^2 y}{1 - p^5 + \mathrm{etc.}}}}}}} \]

This formula holds under the conditions:
\begin{align*}
& \boldsymbol{N}(p) < 1, \quad \boldsymbol{N}(y) < 1, \quad \mathrm{or\ also\ under\ these\ conditions:} \\
& \boldsymbol{N}(p) > 1, \quad \boldsymbol{N}(x) < \boldsymbol{N}(p).
\end{align*}

\par\Needspace{18\baselineskip}%
\Paper{E29}{8}{Applications of algebra to transcendental arithmetic}{By Mr.~G. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 29 (1845), pp.~177--184 (\emph{Mathematische Werke}, no.~27)}{Crelle 29 (1845)}{Applications of algebra to transcendental arithmetic}%
\leavevmode \Pg{29:177} Given any two algebraic equations, we can eliminate the unknown $x$ from them in two different ways, either by substituting in the second equation the value of $x$ taken from the first, or by substituting in the first equation the value of $x$ taken from the second, without essentially changing the result of the elimination. We will show in what follows that the reciprocity laws for quadratic, cubic, and biquadratic residues (theorems as famous for the difficulty of proving them as for the persistence with which the greatest mathematicians have worked on them) are nothing but the arithmetic interpretation of the simple algebraic fact we have just mentioned. So, for example, if we set $\mathrm{sin}\, v = x$, let $p$ and $q$ be two odd (real) primes, and write $x = \pm \alpha$, $x = \pm \beta$ for the sets of roots of the two equations $\frac{\mathrm{sin}\, p v}{\mathrm{sin}\, v} = 0$, $\frac{\mathrm{sin}\, q v}{\mathrm{sin}\, v} = 0$, respectively, we will see that the residues of $p^{\frac{1}{2}(q-1)}$ and $q^{\frac{1}{2}(p-1)}$ for the moduli $q$, $p$ depend respectively on the two expressions $\varPi(\beta^2 - \alpha^2)$ and $\varPi(\alpha^2 - \beta^2)$, with the product taken over all values of $\alpha$ and $\beta$; there are analogous results for cubic and biquadratic residues. The method that will lead us to these results is very simple: it treats the two numbers to be compared in a perfectly symmetric way and preserves in the proofs the analogy between the theorems for residues of different powers. We can, moreover, take what we are about to set out as the first elements of a new doctrine in which we refer arithmetic questions to algebra and analysis, so that all the difficulties then come down to those of the calculation. I will take up the subject, starting with quadratic residues.

\par\Needspace{5\baselineskip}%
\Pg{29:178}%
\Keep\Sec{§~1. Quadratic residues.}{§ 1. Quadratic residues.}

Given an odd (real and positive) prime $p$, we can always think of a system of residues for the modulus $p$\,\footnote{Excluding the term in such a system that is a multiple of the modulus. This is always tacitly assumed.} divided into two groups such that the terms of the second group are the negatives of those of the first; we will denote the general terms of the two groups by $r$ and $-r$. For example, we can take for $r$ the numbers $1, 2, 3, \EISdots{4}\,\frac{1}{2}(p-1)$ and for $-r$ the numbers $-1, -2, -3, \EISdots{4}\, -\frac{1}{2}(p-1)$. Now if we multiply all the $r$ by any integer $q$ not divisible by $p$, the residues of the products $qr$ will be distributed between the $r$ and the $-r$. Writing, according to the two cases we have just distinguished,
\[ \mathrm{either}\quad qr \equiv r' \quad \mathrm{or} \quad qr \equiv -r' \quad (\mathrm{mod.}\,p), \]
so that $r'$ is always among the $r$, we have, respectively,
\[ \sin\frac{qr\omega}{p} = \sin\frac{r'\omega}{p}, \quad \mathrm{or}\ \sin\frac{qr\omega}{p} = -\sin\frac{r'\omega}{p}, \]
where for short we have set $\omega = 2\pi$. So in either case we have
\[ qr \equiv r'\pdot\frac{\sin\dfrac{qr\omega}{p}}{\sin\dfrac{r'\omega}{p}} \quad (\mathrm{mod.}\,p). \]
We now substitute for $r$ in this expression all its $\frac{1}{2}(p-1)$ values and multiply together all the expressions this gives. Noting also that the $r'$ are just the $r$ in some order, we get
\[ q^{\frac{1}{2}(p-1)}\EISprod r \equiv \EISprod r'\pdot\frac{\EISprod\sin\dfrac{qr\omega}{p}}{\EISprod\sin\dfrac{r'\omega}{p}} \equiv \EISprod r\pdot\EISprod\left\{\frac{\sin\dfrac{qr\omega}{p}}{\sin\dfrac{r\omega}{p}}\right\} \quad (\mathrm{mod.}\,p). \]
So if we divide both sides of this congruence by $\EISprod r$, which we may do because $\EISprod r$ is not divisible by the modulus $p$, we have
\[ q^{\frac{1}{2}(p-1)} \equiv \EISprod\left\{\frac{\sin\dfrac{qr\omega}{p}}{\sin\dfrac{r\omega}{p}}\right\} \quad (\mathrm{mod.}\,p). \tag*{(1.)} \]

This formula gives the quadratic character of $q$ relative to $p$. If we now suppose that $q$ too is an odd prime, the quadratic character of $p$ relative to $q$ will likewise be given by the formula \Pg{29:179}
\[ \tag*{(2.)} p^{\frac{1}{2}(q-1)} \equiv \EISprod \left\{ \frac{\sin\frac{p\varrho\omega}{q}}{\sin\frac{\varrho\omega}{q}} \right\} \;(\mathrm{mod.}\,q), \]

(the product being taken over $\varrho$, which is the general term of a sequence of numbers that, together with the $-\varrho$, make up a system of residues for the modulus $q$).

So all we have to do is compare the two quadratic characters on the right in formulas (1.) and (2.). If we set $\sin v = x$, the quantities
\[ \frac{\sin p v}{\sin v} = \boldsymbol{P}, \qquad \frac{\sin q v}{\sin v} = \boldsymbol{Q} \]
will be polynomials in $x$ of degrees $p - 1$ and $q - 1$, respectively; moreover, if we set $\sin\frac{r\omega}{p} = \alpha$, $\sin\frac{\varrho\omega}{q} = \beta$, the roots of the equation $\boldsymbol{P} = 0$ will be denoted by $\pm\alpha$ and those of the equation $\boldsymbol{Q} = 0$ by $\pm\beta$. It follows that the right-hand side of formula (1.) will be equal to the product of the values that $\boldsymbol{Q}$ takes as we substitute for $x$ each of the values of $\alpha$; likewise, we get the right-hand side of formula (2.) by substituting into $\boldsymbol{P}$ all the values of $\beta$ and multiplying the resulting expressions together. Now we have
\[ \boldsymbol{P} = \frac{(-1)^{\frac{1}{2}(p-1)}}{2^{p-1}} \EISprod(x^2 - \alpha^2), \qquad \boldsymbol{Q} = \frac{(-1)^{\frac{1}{2}(q-1)}}{2^{q-1}} \EISprod(x^2 - \beta^2), \]
so we get
\begin{align*}
\tag*{(3.)} q^{\frac{1}{2}(p-1)} &\equiv \boldsymbol{C}\EISprod(\alpha^2 - \beta^2) \;(\mathrm{mod.}\,p), \\
\tag*{(4.)} p^{\frac{1}{2}(q-1)} &\equiv \boldsymbol{C}\EISprod(\beta^2 - \alpha^2) \;(\mathrm{mod.}\,q),
\end{align*}
where each value of $\alpha$ is to be paired with each value of $\beta$. $\boldsymbol{C}$ is a constant that turns out to be $\boldsymbol{C} = \frac{(-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)}}{2^{\frac{1}{2}(p-1)(q-1)}}$. Now the number of values of $\alpha$ is $= \frac{1}{2}(p - 1)$ and the number of values of $\beta$ is $= \frac{1}{2}(q - 1)$, so the number of pairs of $\alpha$ and $\beta$ will be $= \frac{1}{2}(p - 1)\frac{1}{2}(q - 1)$, from which we finally get
\[ \EISprod(\alpha^2 - \beta^2) = (-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)} \EISprod(\beta^2 - \alpha^2). \]
Comparing this last equation with (3.) and (4.) gives at once the reciprocity law for quadratic residues. If we want to avoid the constant $\boldsymbol{C}$, we must use tangents instead of sines.

\Sec{§~2. Biquadratic residues.}{§ 2. Biquadratic residues.}

Biquadratic residues can be treated in exactly the same way. Elliptic functions, or rather the particular kind of \Pg{29:180} elliptic functions associated with the lemniscate, play the role of sines here; so first we must say a few words about these functions.

We will write $x = \mathrm{sin\,am}\,v$ for the function of $v$ that satisfies the differential equation
\[ dx = dv\pdot\sqrt{(1 - x^4)} \]
and also vanishes when $v$ does. This function is doubly periodic; indeed, if we set $\omega = 4\int_0^1 \frac{dx}{\sqrt{(1 - x^4)}}$, we have $\mathrm{sin\,am}(v + k\omega) = \mathrm{sin\,am}\,v$, where $k$ is any complex integer of the form $a + bi$, with $a$ and $b$ real integers. Another property of this function is expressed by
\[ \mathrm{sin\,am}\,iv = i\,\mathrm{sin\,am}\,v, \]
a property very important to our investigation and one that follows at once from the differential equation, which does not change when we replace $x$ by $ix$ and $v$ by $iv$ at the same time. We know in addition from the work of \emph{Abel} and Mr.~\emph{Jacobi}\footnote{See, for example, the 2\textsuperscript{nd}, 3\textsuperscript{rd}, and 4\textsuperscript{th} volumes of this journal. It seems that by the end of the last century Mr.~\emph{Gauss} already knew the main theorems on these functions; indeed, in his disq. arithm. he promised an extensive work on them, but it seems that circumstances and other work kept him from carrying out his plan.} that $\mathrm{sin\,am}(u + v)$ can be expressed algebraically in terms of $\mathrm{sin\,am}\,u$ and $\mathrm{sin\,am}\,v$, and above all that, by taking $m$ to be an \emph{odd} complex integer, we can reduce $\mathrm{sin\,am}\,mv$ to a \emph{rational} function of $\mathrm{sin\,am}\,v$.

Let $m = a + bi$ be an odd complex prime, and let the norm of $m$, that is, the positive real integer $a^2 + b^2$, be $= p = \boldsymbol{N}(m)$. We can always divide a system of residues for the modulus $m$, which has $p - 1$ terms if we exclude the one divisible by the modulus, into four groups so that we get the terms of the 2\textsuperscript{nd}, 3\textsuperscript{rd}, and 4\textsuperscript{th} groups by multiplying those of the first by $i$, by $-1$, and by $-i$, respectively. We will write $r$, $ir$, $-r$, $-ir$ for general terms of these four groups, in that order. If we now multiply all the $r$ by any complex integer $n$ not divisible by $m$, the residues of the products $nr$ will fall partly among the $r$ and partly among the $ir$, $-r$, or $-ir$. Let us write, according to the four cases we have to distinguish,
\[ nr \equiv r',\quad ir',\ -r',\ -ir',\quad (\mathrm{mod.}\,m), \]
where $r'$ is among the $r$. Then in the four cases we have, respectively,
\[ \frac{\mathrm{sin\,am}\,\frac{nr\omega}{m}}{\mathrm{sin\,am}\,\frac{r'\omega}{m}} = 1,\ i,\ -1,\ \mathrm{or}\ -i. \]
\Pg{29:181} So we have \emph{in every case}
\[ nr \equiv r'\,\frac{\mathrm{sin\,am}\,\frac{nr\omega}{m}}{\mathrm{sin\,am}\,\frac{r'\omega}{m}} \;(\mathrm{mod.}\,m), \]
from which, noting that the $r'$ are just the $r$ in some order and that $\EISprod r$ is not divisible by $m$, we get
\[ n^{\frac{1}{4}(p-1)} \equiv \EISprod \left\{ \frac{\mathrm{sin\,am}\,\frac{nr\omega}{m}}{\mathrm{sin\,am}\,\frac{r\omega}{m}} \right\} \;(\mathrm{mod.}\,m), \tag*{(1.)} \]
where the product sign $\EISprod$ extends over all the $r$. If we suppose that $n$, like $m$, is an odd complex prime and that the system of residues for the modulus $n$ is also divided into four groups whose general terms are denoted by $\varrho$, $i\varrho$, $-\varrho$, $-i\varrho$, we have similarly
\[ m^{\frac{1}{4}(q-1)} \equiv \EISprod \left\{ \frac{\mathrm{sin\,am}\,\frac{m\varrho\omega}{n}}{\mathrm{sin\,am}\,\frac{\varrho\omega}{n}} \right\} \;(\mathrm{mod.}\,n), \tag*{(2.)} \]
where $q$ is the norm of $n$ and the product is taken over all values of $\varrho$.

We have already noted that we can express $\mathrm{sin\,am}\,mv$, and therefore $\frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v}$ as well, as a rational function of $\mathrm{sin\,am}\,v$. There is a remarkable relation between the numerator and the denominator of this rational function, both of degree $p-1$, that depends on the residue of $m$ for the modulus $2+2i$. The relation takes its simplest form if we suppose \emph{$m$ to be primary}, that is, $\equiv 1 \;(\mathrm{mod.}\,2+2i)$; in this case the value of $\frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v}$ takes the form $\frac{\varphi(x)}{x^{p-1}\varphi\left(\frac{1}{x}\right)}$, with $x$ being $= \mathrm{sin\,am}\,v$ and $\varphi(x)$ a polynomial in $x$ of degree $p-1$. To see this, assume, as we may, that the fraction $\frac{\varphi(x)}{\psi(x)}$ is in lowest terms and that the coefficient of the highest power in the numerator is one. If we set
\[ \frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v} = \frac{\varphi(x)}{\psi(x)}, \]
the expression $y = x\,\frac{\varphi(x)}{\psi(x)}$, which vanishes when $x$ does, will satisfy the differential equation $\frac{dy}{\sqrt{(1-y^4)}} = \frac{m\,dx}{\sqrt{(1-x^4)}}$, from which we see that all the exponents of the different powers in $\varphi(x)$ and in $\psi(x)$ are multiples of \emph{four;} if we set \Pg{29:182} $y = \frac{1}{\eta}$, $x = \frac{1}{i^{\mu}\xi}$, where $\mu$ denotes an undetermined integer, this substitution changes the differential equation we have just written into $\frac{i^{\mu}\,d\eta}{\sqrt{(\eta^4 - 1)}} = \frac{m\,d\xi}{\sqrt{(\xi^4 - 1)}}$, and we can choose $\mu$ so that $\frac{d\eta}{\sqrt{(1 - \eta^4)}} = \frac{m\,d\xi}{\sqrt{(1 - \xi^4)}}$. This last equation is therefore satisfied by the integral $\eta = i^{\mu}\xi\frac{\psi\left(\frac{1}{\xi}\right)}{\varphi\left(\frac{1}{\xi}\right)}$, and since it is easy to see that this integral, put in the form $i^{\mu}\xi\frac{\xi^{p-1}\psi\left(\frac{1}{\xi}\right)}{\xi^{p-1}\varphi\left(\frac{1}{\xi}\right)}$, must coincide with the integral $y$ that satisfies the same differential equation, we can equate the numerators and the denominators of the two integrals separately, up to a complex unit. This gives $\psi(x) = i^{\nu}x^{p-1}\varphi\left(\frac{1}{x}\right)$, where $\nu$ is a real integer. To determine its value, we need only give $v$ a particular value. If, for example, we set $v = \frac{1}{4}\omega$, we find $x = \mathrm{sin\,am}\,\frac{1}{4}\omega = 1$ and $\mathrm{sin\,am}\,\frac{1}{4}(m\omega) = \frac{\varphi(1)}{i^{\nu}\varphi(1)} = i^{-\nu}$; now for a primary value of $m$ we have $\mathrm{sin\,am}\,\frac{1}{4}(m\omega) = +1$ (vol.~II, p.~111 of this journal), so $i^{\nu} = 1$. Thus in the end we have $\frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v} = \frac{\varphi(x)}{x^{p-1}\varphi\left(\frac{1}{x}\right)}$ for a \emph{primary} value of $m$, which is what we set out to prove.

So if we suppose that both $m$ and $n$ are $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$ and set
\begin{gather*}
\frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v} = \frac{\varphi(x)}{x^{p-1}\varphi\left(\frac{1}{x}\right)}, \qquad \frac{\mathrm{sin\,am}\,nv}{\mathrm{sin\,am}\,v} = \frac{f(x)}{x^{q-1}f\left(\frac{1}{x}\right)}, \\
\mathrm{sin\,am}\,\frac{r\omega}{m} = \alpha, \qquad \mathrm{sin\,am}\,\frac{\varrho\omega}{n} = \beta,
\end{gather*}
the roots of the equation $\varphi(x) = 0$ will be given by $\pm\alpha$, $\pm i\alpha$, and those of the equation $f(x) = 0$ by $\pm\beta$, $\pm i\beta$, so that we can write
\[ \frac{\mathrm{sin\,am}\,mv}{\mathrm{sin\,am}\,v} = \frac{\EISprod(x^4 - \alpha^4)}{\EISprod(1 - \alpha^4x^4)}, \qquad \frac{\mathrm{sin\,am}\,nv}{\mathrm{sin\,am}\,v} = \frac{\EISprod(x^4 - \beta^4)}{\EISprod(1 - \beta^4x^4)}. \]
From this and formulas (1.) and (2.) we get
\[ n^{\frac{1}{4}(p-1)} \equiv \frac{\EISprod(\alpha^4 - \beta^4)}{\EISprod(1 - \beta^4\alpha^4)} \;(\mathrm{mod.}\,m) \tag*{(3.)} \]
and \Pg{29:183}
\[ m^{\frac{1}{4}(q-1)} \equiv \frac{\EISprod(\beta^4 - \alpha^4)}{\EISprod(1 - \alpha^4\beta^4)} \;(\mathrm{mod.}\,n), \tag*{(4.)} \]
where we have to pair each value of $\alpha$ with each value of $\beta$. Since the number of these pairs is $\frac{1}{4}(p - 1)\frac{1}{4}(q - 1)$, we need only look at formulas (3.) and (4.) to deduce the fundamental theorem on biquadratic residues at once.

\Sec{§~3. Remarks.}{§ 3. Remarks.}

To prove the reciprocity law for cubic residues, we need only replace the differential equation $dx = dv\sqrt{(1 - x^4)}$ with $dx = dv\sqrt{(1 - x^3)}$ or with $dx = dv\sqrt{(x(1 - x^3))}$, and instead of taking complex numbers of the form $a + bi$, consider numbers formed from the roots of the equation $\zeta^2 + \zeta + 1 = 0$; otherwise the proof runs exactly parallel to the one we have just gone through for biquadratic residues. For this reason, and because we think we have made the spirit of our method clear, we will leave a more detailed examination and the further investigations we have undertaken into these applications of algebra to arithmetic for another occasion. Then we will deal especially with residues of higher powers, whose fundamental theorems depend on eliminating several variables from three or more algebraic equations.

One might object to the use of circular and elliptic functions in arithmetic reasoning; but notice that these functions come in only, so to speak, \emph{symbolically}, and that we could get rid of them altogether without destroying the substance and the foundations of the proofs. To show this for quadratic residues, let us go back to the congruence $q^{\frac{1}{2}(p-1)} \equiv \boldsymbol{C}\EISprod(\alpha^2 - \beta^2) \;(\mathrm{mod.}\,p)$, where all the letters are to have the same meaning as in §~1. Since this formula gives the quadratic character of $q$ relative to $p$, everything hinges on the sign of the right-hand side. So if we replace the $\alpha$ and the $\beta$ by other quantities $\alpha'$, $\beta'$ subject only to the condition that $\alpha'^2 - \beta'^2$ always have the same sign as $\alpha^2 - \beta^2$, the sign of the product $\boldsymbol{C}\EISprod(\alpha'^2 - \beta'^2)$ will still give the character of $q$. This leads us to the following remarkable theorem:

``Construct any closed curve, but make it symmetric about two perpendicular axes, so that it has four \Pg{29:184} congruent parts, with the ordinates increasing in the first quarter. Then divide the circumference of this curve into $p$ and into $q$ equal parts and let $\alpha$ and $\beta$ denote the positive ordinates corresponding to the two divisions, respectively. I say that $q$ will or will not be a quadratic residue of $p$ according as the product $(-1)^{\frac{1}{2}(p-1)\frac{1}{2}(q-1)}\EISprod(\alpha^2 - \beta^2) = \EISprod(\beta^2 - \alpha^2)$, in which each value of $\alpha$ is to be paired with each value of $\beta$, has the sign \emph{plus} or the sign \emph{minus}.''

This theorem, from which the reciprocity law follows at once, can be proved by purely arithmetic means. There is something similar but more complicated for cubic and biquadratic residues, and we can say that to prove their reciprocity laws we have no need at all for the multiplication formula for elliptic functions. Still, it does not always seem better to avoid analytic functions in arithmetic investigations, especially when we see after the fact that they are not essential to the proofs and serve only to fix ideas and shorten the deductions.

\Closing{Berlin, February 13, 1845.}

\par\Needspace{28\baselineskip}%
\Paper{E30}{14}{Contributions to the theory of elliptic functions. I. Derivation of the biquadratic fundamental theorem from the theory of the lemniscate functions, with remarks on the multiplication and transformation formulas}{By Dr. phil. G. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 30 (1846), pp.~185--210 (\emph{Mathematische Werke}, no.~28a)}{Crelle 30 (1846)}{Contributions to the theory of elliptic functions. I. Derivation of the biquadratic fundamental theorem from the theory of the lemniscate functions, with remarks on the multiplication and transformation formulas}%
\par\Needspace{5\baselineskip}%
\Pg{30:185}%
\Keep\Sec{1.}{1.}

If $a + bi = m$ is any odd complex integer, and we put $a^2 + b^2 = p = \boldsymbol{N}(m)$, then the integral of the differential equation
\[
\tag*{(1.)} \frac{\partial y}{\sqrt{(1 - y^4)}} = (a + bi)\cdot\frac{\partial x}{\sqrt{(1 - x^4)}}
\]
for which $y$ vanishes along with $x$ has the form
\[
\tag*{(2.)} y = x\,\frac{\boldsymbol{A}_0 + \boldsymbol{A}_1 x^4 + \boldsymbol{A}_2 x^8 + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)} x^{p-1}}{1 + \boldsymbol{B}_1 x^4 + \boldsymbol{B}_2 x^8 + \EISdots{4} + \boldsymbol{B}_{\frac{1}{4}(p-1)} x^{p-1}} = \frac{\boldsymbol{U}}{\boldsymbol{V}},
\]
where the coefficients $\boldsymbol{A}_0$, $\boldsymbol{A}_1$, etc., $\boldsymbol{B}_1$, $\boldsymbol{B}_2$, etc. are \emph{complex integers}. In this form of the integral, the numerator and denominator have no common algebraic divisor, or even a common numerical divisor. The point is to find the still unknown integral coefficients, or at least to discover those of their properties that we shall need here.

It is easy to show that $\boldsymbol{A}_0 = m$: for $\boldsymbol{A}_0$ is the value of $\frac{y}{x}$ at $x = 0$, so $\boldsymbol{A}_0 = \frac{\partial y}{\partial x}$ at $x = 0$. Now $y$ vanishes along with $x$, so at $x = 0$ the differential equation (1.) gives $\frac{\partial y}{\partial x} = m$.

If we put $x = \frac{1}{i^\mu \xi}$, $y = \frac{1}{\eta}$ in (1.) and (2.) and choose the integer $\mu$ suitably, we get
\begin{gather*}
\frac{\partial \eta}{\sqrt{(1 - \eta^4)}} = m\,\frac{\partial \xi}{\sqrt{(1 - \xi^4)}}, \\
\eta = i^\mu \xi\,\frac{\boldsymbol{B}_{\frac{1}{4}(p-1)} + \boldsymbol{B}_{\frac{1}{4}(p-5)} \xi^4 + \EISdots{4} + \boldsymbol{B}_1 \xi^{p-5} + \xi^{p-1}}{\boldsymbol{A}_{\frac{1}{4}(p-1)} + \boldsymbol{A}_{\frac{1}{4}(p-5)} \xi^4 + \EISdots{4} + \boldsymbol{A}_1 \xi^{p-5} + \boldsymbol{A}_0 \Sic{189}\xi^{p-1}}.
\end{gather*}
\Pg{30:186} Thus
\[ y = i^{\mu}\, x\, \frac{\boldsymbol{B}_{\frac{1}{4}(p-1)} + \EISdots{4} + x^{p-1}}{\boldsymbol{A}_{\frac{1}{4}(p-1)} + \EISdots{4} + \boldsymbol{A}_0\, x^{p-1}} \tag*{(3.)} \]
is also an integral of the differential equation (1.). Since this too vanishes along with $x$, it must be identical with (2.); and since the numerator and denominator have no common divisor, the numerator and denominator of the new and the old $y$, in (3.) and (2.), must agree when compared separately, apart from a complex unit. Such a comparison gives
\[ \boldsymbol{A}_0 = i^{\nu} \boldsymbol{B}_{\frac{1}{4}(p-1)}, \quad \boldsymbol{A}_1 = i^{\nu} \boldsymbol{B}_{\frac{1}{4}(p-5)}, \quad \EISdots{4}\, \boldsymbol{A}_{\frac{1}{4}(p-5)} = i^{\nu} \boldsymbol{B}_1, \quad \boldsymbol{A}_{\frac{1}{4}(p-1)} = i^{\nu}. \tag*{(4.)} \]
The exponent $\nu$ is an integer still to be determined. To find it and make the investigations that follow easier to carry out, let $\varphi(t)$ in general be the function of $t$ that vanishes along with $t$ and satisfies the differential equation
\[ \frac{\partial \varphi(t)}{\partial t} = \sqrt{(1 - \varphi(t)^4)}. \]
Also put
\[ \omega = 4\int_0^1 \frac{\partial z}{\sqrt{(1 - z^4)}} = \frac{\varGamma(\frac{1}{4})^2}{\sqrt{(2\pi)}}, \text{ so that } \varphi\left(\frac{\omega}{4}\right) = 1. \]
The function $\varphi(t)$ has complex periods, and we have $\varphi(t + k\omega) = \varphi(t)$ whenever $k$ is a complex integer. The fundamental properties of the function $\varphi$ are given by the two equations
\begin{gather*}
\varphi(it) = i\varphi(t) \quad \mathrm{and} \\
\varphi(t + t') = \frac{\varphi(t)\sqrt{(1 - \varphi(t')^4)} + \varphi(t')\sqrt{(1 - \varphi(t)^4)}}{1 + \varphi(t)^2\, \varphi(t')^2}.
\end{gather*}
From these and the periodicity just mentioned, which follows immediately from the fundamental equations, we can easily derive the formula
\[ \varphi\left[(2\alpha + 1 + 2\beta i)\frac{\omega}{4}\right] = (-1)^{\alpha+\beta}, \]
where $\alpha$ and $\beta$ are two real integers. The integral (2.) of the differential equation (1.) can now be written in the following form:
\[ \varphi(mt) = \varphi(t) \cdot \frac{\boldsymbol{A}_0 + \boldsymbol{A}_1\, \varphi(t)^4 + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)}\varphi(t)^{p-1}}{1 + \boldsymbol{B}_1\, \varphi(t)^4 + \EISdots{4} + \boldsymbol{B}_{\frac{1}{4}(p-1)}\varphi(t)^{p-1}}. \]
To find the value of $\nu$ in (4.), put the particular value $\frac{\omega}{4}$ in place of $t$, so that $\varphi(t) = 1$. At this value, if we also take $a$ odd, $= 2\alpha + 1$, and $b$ even, $= 2\beta$, then, as we noted above, \Pg{30:187}$\varphi(mt) = \varphi\left(m\cdot\frac{\omega}{4}\right)$ goes over into $(-1)^{\alpha+\beta}$. The formula we have just written therefore gives
\[
(-1)^{\alpha+\beta} = \frac{\boldsymbol{A}_0 + \boldsymbol{A}_1 + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)}}{1 + \boldsymbol{B}_1 + \EISdots{4} + \boldsymbol{B}_{\frac{1}{4}(p-1)}}
\]
for a value of $m$ whose real part is odd and whose coefficient of $i$ is even. So if we substitute the values of $\boldsymbol{A}_0$, $\boldsymbol{A}_1$, etc. in terms of the $\boldsymbol{B}$'s from (4.), we get
\[
(-1)^{\alpha+\beta} = i^{\nu}\frac{\boldsymbol{B}_{\frac{1}{4}(p-1)} + \boldsymbol{B}_{\frac{1}{4}(p-5)} + \EISdots{4} + \boldsymbol{B}_1 + 1}{1 + \boldsymbol{B}_1 + \EISdots{4} + \boldsymbol{B}_{\frac{1}{4}(p-5)} + \boldsymbol{B}_{\frac{1}{4}(p-1)}}, \quad \text{which } = i^{\nu},
\]
since the numerator and denominator here are equal and cannot both vanish. Hence $i^{\nu} = (-1)^{\alpha+\beta}$.

In every case it is enough to take $m$ to be \emph{primary,} in the sense \emph{Gauss} gave the word, that is, $\equiv 1\;(\mathrm{mod.}\,2 + 2i)$, since all odd complex numbers can be derived from the primary ones by multiplying by the complex units $\pm 1$, $\pm i$. For a primary value of $m$, $\alpha + \beta$ is even, so $i^{\nu} = +1$. Thus for a \emph{primary} value of $m$, \emph{but only for such a value,} the multiplication formulas have the form
\begin{gather*}
\varphi(mt) = \varphi(t)\frac{m + \boldsymbol{A}_1\varphi(t)^4 + \EISdots{4} + \varphi(t)^{p-1}}{1 + \boldsymbol{A}_{\frac{1}{4}(p-5)}\varphi(t)^4 + \EISdots{4} + m\varphi(t)^{p-1}}, \tag*{(5.)}\\
y = \frac{mx + \boldsymbol{A}_1 x^5 + \EISdots{4} + x^p}{1 + \boldsymbol{A}_{\frac{1}{4}(p-5)}x^4 + \EISdots{4} + mx^{p-1}} = \frac{\boldsymbol{U}}{\boldsymbol{V}}.
\end{gather*}

We come now to a theorem that seems to be the foundation of every application of the division of the lemniscate to number theory. It is all the more remarkable because it follows quite simply from the differential equation. Here it is:

``If $m$ is a \emph{two-term} complex \emph{prime,} so that $p$ is a real prime $\equiv 1\;(\mathrm{mod.}\,4)$, then every coefficient of the numerator $\boldsymbol{U}$ except the last, and every coefficient of the denominator $\boldsymbol{V}$ except the first, is divisible by $m$.''

In fact, putting $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ into the differential equation (1.) gives
\[
\boldsymbol{V}\frac{\partial \boldsymbol{U}}{\partial x} - \boldsymbol{U}\frac{\partial \boldsymbol{V}}{\partial x} = m\cdot\frac{\sqrt{(\boldsymbol{V}^4 - \boldsymbol{U}^4)}}{\sqrt{(1 - x^4)}}.
\]
On the one hand, it follows that the expression $\frac{\sqrt{(\boldsymbol{V}^4 - \boldsymbol{U}^4)}}{\sqrt{(1 - x^4)}}$ is equal to a polynomial in $x^4$, which we shall call $\boldsymbol{T}$. On the other hand, $\boldsymbol{V}^4 - \boldsymbol{U}^4$ is a polynomial in $x^4$ with \emph{integral} complex coefficients, \Pg{30:188}with constant term $=1$, and it vanishes at $x^4 = 1$. Thus $\boldsymbol{V}^4 - \boldsymbol{U}^4$ is divisible by $1 - x^4$, and $\frac{\boldsymbol{V}^4 - \boldsymbol{U}^4}{1 - x^4} = \boldsymbol{T}^2$ is a polynomial in $x^4$ with \emph{integral} coefficients and constant term (first coefficient) $= 1$. So $\boldsymbol{T}$ itself, which we already know to be a polynomial, must have only \emph{integral} coefficients. Now since we had
\[ \boldsymbol{V}\frac{\partial \boldsymbol{U}}{\partial x} - \boldsymbol{U}\frac{\partial \boldsymbol{V}}{\partial x} = m\boldsymbol{T}, \]
it follows that
\[ \boldsymbol{V}\frac{\partial \boldsymbol{U}}{\partial x} - \boldsymbol{U}\frac{\partial \boldsymbol{V}}{\partial x} \equiv 0 \;(\mathrm{mod.}\,m), \]
a congruence to be understood in the sense that each coefficient on the left, when it is arranged in powers of $x$, is divisible by $m$. If we actually expand using the formulas
\begin{align*}
\frac{\partial \boldsymbol{U}}{\partial x} &= \boldsymbol{A}_0 + 5\boldsymbol{A}_1x^4 + 9\boldsymbol{A}_2x^8 + 13\boldsymbol{A}_3x^{12} + \EISdots{4} \\
\frac{\partial \boldsymbol{V}}{\partial x} &= 4\boldsymbol{B}_1x^3 + 8\boldsymbol{B}_2x^7 + 12\boldsymbol{B}_3x^{11} + \EISdots{4},
\end{align*}
we get
\begin{align*}
\boldsymbol{V}\frac{\partial \boldsymbol{U}}{\partial x} - \boldsymbol{U}\frac{\partial \boldsymbol{V}}{\partial x} &= \boldsymbol{A}_0 + (-3\boldsymbol{A}_0\boldsymbol{B}_1 + 5\boldsymbol{A}_1)x^4 + (-7\boldsymbol{A}_0\boldsymbol{B}_2 + \boldsymbol{A}_1\boldsymbol{B}_1 + 9\boldsymbol{A}_2)x^8 \\
&\quad + (-11\boldsymbol{A}_0\boldsymbol{B}_3 - 3\boldsymbol{A}_1\boldsymbol{B}_2 + 5\boldsymbol{A}_2\boldsymbol{B}_1 + 13\boldsymbol{A}_3)x^{12} + \mathrm{etc.}
\end{align*}
Now every single coefficient here is to be divisible by $m$, and for a \emph{two-term prime} $m$ the numerical factors $5, 9, 13, \EISdots{4}, p-4$ are not divisible by $m$. So, using at each step the congruences we have already found, we see that $\boldsymbol{A}_0, \boldsymbol{A}_1, \boldsymbol{A}_2, \EISdots{4}\, \boldsymbol{A}_{\frac{1}{4}(p-5)}$ must be divisible by $m$. For example, $\boldsymbol{A}_0$ and $-3\boldsymbol{A}_0\boldsymbol{B}_1 + 5\boldsymbol{A}_1$ are both divisible by $m$, and so is $5\boldsymbol{A}_1$; but 5 is not divisible by $m$, so $\boldsymbol{A}_1$ must be. Again, $m$ divides $-7\boldsymbol{A}_0\boldsymbol{B}_2 + \boldsymbol{A}_1\boldsymbol{B}_1 + 9\boldsymbol{A}_2$, but it also divides $\boldsymbol{A}_0$ and $\boldsymbol{A}_1$, as we just found. Hence it divides $9\boldsymbol{A}_2$ and therefore $\boldsymbol{A}_2$, since 9 is not divisible by $m$, and so on in the same way. This way of arguing no longer applies to the last coefficient $\boldsymbol{A}_{\frac{1}{4}(p-1)}$, since $p\boldsymbol{A}_{\frac{1}{4}(p-1)}$ may perfectly well be, and must be, divisible by $m$ without $\boldsymbol{A}_{\frac{1}{4}(p-1)}$ having to be divisible by it. Nor can we use these arguments when $m$ is a \emph{one-term} prime: in that case several of the numbers
\[ 5, 9, 13, \EISdots{4}, p-4 \]
are divisible by $m$.

\leavevmode \Pg{30:189} We see, then, ``that for every primary \emph{two-term} complex \emph{prime} $m$, $\varphi(mt)$ can be brought to the form
\[ \varphi(mt) = \varphi(t)\cdot\frac{m\mathfrak{F}+\varphi(t)^{p-1}}{1+m\mathfrak{G}}, \tag*{(6.)} \]
where $\mathfrak{F}$ and $\mathfrak{G}$ are \emph{polynomials} in $\varphi(t)^4$ with \emph{integral} complex coefficients.''

\emph{Examples}. For $m = -1+2i$, $p = 5$ we get $y = \frac{(-1+2i)x+x^5}{1+(-1+2i)x^4}$; for $m = 3+2i$, $p = 13$ we get
\[ y = \frac{(3+2i)x+(7-4i)x^5+(-11+10i)x^9+x^{13}}{1+(-11+10i)x^4+(7-4i)x^8+(3+2i)x^{12}}, \]
and we have
\[ 7-4i = (3+2i)(1-2i), \qquad -11+10i = (3+2i)(-1+4i), \]
so that
\begin{align*}
\mathfrak{F} &= 1+(1-2i)x^4+(-1+4i)x^8, \\
\mathfrak{G} &= (-1+4i)x^4+(1-2i)x^8+x^{12}.
\end{align*}
For $m = 1+4i$, $p = 17$, the coefficients of the numerator $\boldsymbol{U}$ are, in order,
\begin{gather*}
1+4i, \quad -20-12i=(1+4i)(-4+4i), \quad -10+28i=(1+4i)(6+4i), \\
12-20i=(1+4i)(-4-4i), \quad 1.
\end{gather*}
To give an example, too, of how the theorem fails for nonprimes, consider the coefficients of the numerator for $m = 5$, $p = 25$. They are
\[ 5, \ -62, \ -105, \ 300, \ -125, \ 50, \ 1, \]
where $-62$ is not divisible by 5.

\Sec{2.}{2.}

Once the term divisible by the modulus has been left out, a complex system of residues for the (odd, primary) modulus $m$ can be grouped as follows in many ways:
\[ \left\{\begin{array}{l|l|l|l}
r_1 & ir_1 & -r_1 & -ir_1 \\
r_2 & ir_2 & -r_2 & -ir_2 \\
r_3 & ir_3 & -r_3 & -ir_3 \\
\vdots & \quad\vdots & \quad\vdots & \quad\vdots \\
r_{\frac{1}{4}(p-1)} & ir_{\frac{1}{4}(p-1)} & -r_{\frac{1}{4}(p-1)} & -ir_{\frac{1}{4}(p-1)}.
\end{array}\right. \tag*{(7.)} \]
Indeed, if we take any term of the system of residues for $r_1$, the four numbers in the first row of the array are pairwise incongruent. If they do not exhaust the system of residues, take for $r_2$ any \Pg{30:190}of the remaining terms. The four terms of the second row will then be incongruent to one another and to those of the first, and so on until all the terms of the system of residues have been used.\footnote{In passing, it follows that the norm of a complex number formed from fourth roots of unity is $\equiv 1 \;(\mathrm{mod.}\,4)$. In the special case of fourth roots of unity the observation is of little consequence, to be sure, but it is interesting that an analogous argument applies to complex numbers formed from roots of unity of arbitrarily high order.} We call this grouping \emph{the division of a system of residues into four \textit{associated} parts,} and each of these four parts, for short, a \emph{quarter-system of residues.} Once we have made this division in any one way, we can derive all the others from it by cyclically permuting the terms in each row separately, so that the number of ways is $= 4^{\frac{1}{4}(p-1)}$. The idea of dividing a system of residues in this way, first given by \emph{Gauss}, is just as important as the concept of congruence itself. It rests on considering numbers that stand to associated numbers as congruent numbers stand to equal ones. In short, a \emph{quarter-system of residues} is any list of $\frac{1}{4}(p-1)$ numbers from which, by adding multiples of the modulus and multiplying by complex units, we can generate \emph{all} numbers not divisible by the modulus, and each just once.

After this preliminary remark we turn to the roots of the equation $\frac{\boldsymbol{U}}{x} = 0$. $\frac{\boldsymbol{U}}{x}$ is a polynomial in $x^4$ of degree $\frac{1}{4}(p-1)$, so the equation $\frac{\boldsymbol{U}}{x} = 0$, if we take $x^4 = z$ as its unknown, that is, the equation
\[ z^{\frac{1}{4}(p-1)} + \boldsymbol{A}_{\frac{1}{4}(p-5)}\, z^{\frac{1}{4}(p-1)-1} + \EISdots{4} + \boldsymbol{A}_1 z + m = 0, \tag*{(8.)} \]
has $\frac{1}{4}(p-1)$ roots $z$. Since equation (8.) implies $\varphi(mt) = 0$, these roots are plainly given by the formula $z = \varphi\left(\frac{r\omega}{m}\right)^4$, where $r$ ranges over the numbers $r_1$, $r_2$, \EISdots{4} $r_{\frac{1}{4}(p-1)}$ in the first column of the array (7.). Since the coefficients of equation (8.) are integral, so is every symmetric polynomial in its roots. Thus ``\emph{every} \emph{symmetric function} of the $\frac{1}{4}(p-1)$ quantities
\[ \varphi\left(\frac{r_1\,\omega}{m}\right)^4, \quad \varphi\left(\frac{r_2\,\omega}{m}\right)^4, \quad \varphi\left(\frac{r_3\,\omega}{m}\right)^4, \quad \mathrm{etc.}, \]
\Pg{30:191} collectively denoted by $\varphi\left(\frac{r\omega}{m}\right)^4$, is a complex \emph{integer},'' and since the product of all the roots equals the last coefficient with a positive or negative sign according as the degree of the equation is even or odd, we have in particular
\begin{align*}
\EISprod\varphi\left(\frac{r\,\omega}{m}\right)^4 &= (-1)^{\frac{1}{4}(p-1)}\cdot m, \quad \mathrm{or} \tag*{(9.)}\\
\sqrt[4]{((-1)^{\frac{1}{4}(p-1)}\cdot m)} &= \EISprod\varphi\left(\frac{r\,\omega}{m}\right), \tag*{(9'.)}
\end{align*}
where the product sign $\EISprod$ extends over all values of $r$. The importance of formula (9'.) is that it is the only one so far by which \emph{the fourth root of a complex number} can be expressed \emph{rationally}, so to speak; it takes the place, in part, of \emph{Gauss}'s formulas in the complex theory. --- What we have said here holds, by the way, whether $m$ is one-term or two-term, as long as it is primary.

\Sec{3.}{3.}

To turn to biquadratic residues, keep the notation we have used so far and let $m$ be any primary prime, one-term or two-term, but let $n$ be a primary two-term prime different from $m$; let $p$ and $q$ be the norms of $m$ and $n$, respectively. --- If we multiply all the $r$'s by $n$, the residues of the various products $nr$ are found partly among the $r$'s and partly among the $ir$, $-r$, or $-ir$; so in general we can write
\[ nr \equiv i^{\mu} r' \;(\mathrm{mod.}\,m), \]
where the different $r'$ corresponding to the different $r$ are all among the $r$ and are all distinct from one another.\footnote{Because we cannot have $nr_\sigma \equiv \pm nr_\tau$ or $\equiv \pm inr_\tau$ without having $r_\sigma \equiv \pm r_\tau$ or $\equiv \pm ir_\tau$, and the latter plainly contradicts the way we constructed our array (7.).} Thus they coincide with all the $r$, possibly in a different order. It follows from the congruence just written, by the complex periodicity of the function $\varphi$ and because $\varphi(it) = i\varphi(t)$, that
\[ \varphi\left(\frac{n\,r\,\omega}{m}\right) = \varphi\left(\frac{i^{\mu}\,r'\,\omega}{m}\right) = i^{\mu}\,\varphi\left(\frac{r'\,\omega}{m}\right), \qquad i^{\mu} = \frac{\varphi\left(\frac{n\,r\,\omega}{m}\right)}{\varphi\left(\frac{r'\,\omega}{m}\right)}. \]
\Pg{30:192} Substituting this value of $i^{\mu}$ in the congruence, we thus have in every case
\[ nr \equiv r'\pdot\frac{\varphi\left(\dfrac{nr\omega}{m}\right)}{\varphi\left(\dfrac{r'\omega}{m}\right)}\;(\mathrm{mod.}\,m); \]
and since all the $r'$ coincide with all the $r$, possibly in a different order, multiplying over all $r$ gives
\[ n^{\frac{1}{4}(p-1)}\EISprod(r) \equiv \EISprod(r)\frac{\EISprod\varphi(nt)}{\EISprod\varphi(t)}\;(\mathrm{mod.}\,m), \]
where to make the printing easier $t$ has been written in place of $\frac{r\omega}{m}$. Since none of the numbers $r$ is divisible by $m$, we can cancel $\EISprod(r)$ on both sides and get
\[ \tag*{(10.)} n^{\frac{1}{4}(p-1)} \equiv \frac{\EISprod\varphi(nt)}{\EISprod\varphi(t)}\;(\mathrm{mod.}\,m), \]
which can also be written as
\[ \tag*{(10'.)} \left[\frac{n}{m}\right] = \EISprod\frac{\varphi(nt)}{\varphi(t)} \]
if we use $\left[\frac{n}{m}\right]$ to denote the \emph{complex unit} to which the power $n^{\frac{1}{4}(p-1)}\;(\mathrm{mod.}\,m)$ is congruent.

To work further with the analytic formula for $\left[\frac{n}{m}\right]$ set out in (10'.), we use the result found in §~1, according to which
\[ \frac{\varphi(nt)}{\varphi(t)} = \frac{n\boldsymbol{F}[\varphi(t)^4]+\varphi(t)^{q-1}}{1+n\boldsymbol{G}[\varphi(t)^4]}, \]
since $n$ is assumed to be a two-term primary prime; $\boldsymbol{F}$ and $\boldsymbol{G}$ are polynomials in $\varphi(t)^4$ with integral complex coefficients. By (10'.) this gives
\[ \tag*{(11.)} \left[\frac{n}{m}\right]\cdot\EISprod\left\{1+n\boldsymbol{G}\left[\varphi\left(\frac{r\omega}{m}\right)^4\right]\right\} = \EISprod\left\{n\boldsymbol{F}\left[\varphi\left(\frac{r\omega}{m}\right)^4\right]+\varphi\left(\frac{r\omega}{m}\right)^{q-1}\right\}. \]
The two products on the left and right of this formula both run over all values of $r$. If we carry out the multiplication, we can arrange them in powers of $n$ by pure algebra, and we then see that each coefficient of these expansions is a symmetric function of the quantities $\varphi\left(\frac{r\omega}{m}\right)^4$, and so, by §~2, is equal to a complex integer \Pg{30:193}. Thus we get
\begin{gather*}
\left[\frac{n}{m}\right]\cdot\{1 + a_1 n + a_2 n^2 + \EISdots{4} + a_{\frac{1}{4}(p-1)}\, n^{\frac{1}{4}(p-1)}\} = \\
\EISprod\varphi\left(\frac{r\omega}{m}\right)^{q-1} + b_1 n + b_2 n^2 + \EISdots{4} + b_{\frac{1}{4}(p-1)}\, n^{\frac{1}{4}(p-1)},
\end{gather*}
where $a_1$, $a_2$, etc., $b_1$, $b_2$, etc. are all complex integers, being all symmetric polynomials in the roots of equation (8.). If we now replace $\EISprod\varphi\left(\frac{r\omega}{m}\right)^{q-1}$ by its value $[(-1)^{\frac{1}{4}(p-1)}m]^{\frac{1}{4}(q-1)}$ from (9.) and drop the terms divisible by $n$ on both sides, we are there: we get
\begin{gather*}
\left[\frac{n}{m}\right] \equiv (-1)^{\frac{1}{4}(p-1)\pdot\frac{1}{4}(q-1)}\pdot m^{\frac{1}{4}(q-1)}\;(\mathrm{mod.}\,n),\quad \mathrm{i.e.} \\
\left[\frac{n}{m}\right] = (-1)^{\frac{1}{4}(p-1)\pdot\frac{1}{4}(q-1)}\pdot\left[\frac{m}{n}\right]. \tag*{(12.)}
\end{gather*}

This is \emph{Gauss's} reciprocity law in every case but one, when both numbers are real (one-term). In this last case the theorem follows directly, with no further work, from \emph{Fermat}'s theorem: for if $m$ and $n$ are both real primes $\equiv 3\;(\mathrm{mod.}\,4)$, then $m^2$ and $n^2$ are their norms, and we have
\begin{gather*}
(\pm m)^{\frac{1}{4}(n^2-1)} = (\pm m^{\frac{1}{4}(n+1)})^{n-1} \equiv 1\;(\mathrm{mod.}\,n),\quad \mathrm{and} \\
(\pm n)^{\frac{1}{4}(m^2-1)} = (\pm n^{\frac{1}{4}(m+1)})^{m-1} \equiv 1\;(\mathrm{mod.}\,m),\quad \mathrm{so}\ \left[\frac{m}{n}\right] = \left[\frac{n}{m}\right].
\end{gather*}

To give the reciprocity law (12.) the form in which \emph{Gauss} presented it, we need only note that for $m = a + bi$, $p = a^2 + b^2$, we have $\frac{1}{4}(p-1) = \frac{1}{4}(a^2-1) + \frac{1}{4}b^2 = \frac{1}{4}(a^2-1) + (\frac{1}{2}b)^2$, and that $a^2$, being the square of an odd number, is $\equiv 1\;(\mathrm{mod.}\,8)$, so $\frac{1}{4}(a^2-1)$ is even. Hence $\frac{1}{4}(p-1) \equiv (\frac{1}{2}b)^2 \equiv \frac{1}{2}b\;(\mathrm{mod.}\,2)$. Since $a + bi$ is primary, we have $\frac{1}{2}b \equiv \frac{1}{2}(a-1)\;(\mathrm{mod.}\,2)$, and so also $\frac{1}{4}(p-1) \equiv \frac{1}{2}(a-1)\;(\mathrm{mod.}\,2)$. If we likewise put $n = c + di$, then in the same way $\frac{1}{4}(q-1) \equiv \frac{1}{2}(c-1)\;(\mathrm{mod.}\,2)$. Thus in (12.) we can replace $\frac{1}{4}(p-1)\pdot\frac{1}{4}(q-1)$ by $\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)$, giving
\[
\left[\frac{n}{m}\right] = (-1)^{\frac{1}{2}(a-1)\pdot\frac{1}{2}(c-1)}\pdot\left[\frac{m}{n}\right];
\]
and this is \emph{Gauss's} form of the theorem.

Notice also that combining formulas (9'.) and (10'.) \Pg{30:194}
\begin{gather*}
\varPi\varphi\left(\frac{r\omega}{m}\right) = \sqrt[4]{((-1)^{\frac{1}{4}(p-1)}m)},\\
\varPi\varphi\left(\frac{nr\omega}{m}\right) = \left[\frac{n}{m}\right]\cdot\varPi\varphi\left(\frac{r\omega}{m}\right), \quad \text{gives}\\
\varPi\varphi\left(\frac{nr\omega}{m}\right) = \left[\frac{n}{m}\right]\sqrt[4]{((-1)^{\frac{1}{4}(p-1)}m)}.
\end{gather*}
The first of these last three formulas holds for arbitrary primary $m$, but the other two only for primes $m$; $n$ is quite arbitrary, as long as it is not divisible by $m$; in the product, $r$ runs through a quarter-system of residues (mod. $m$).

\Sec{4.}{4.}

This may be a good place to give a simple method for computing the coefficients in the numerator and denominator of the multiplication formulas for the lemniscate. --- The complex integer $m$ is subject here to the single restriction that it be primary, that is, $\equiv 1\;(\mathrm{mod.}\,2+2i)$.

If
\[ \frac{\partial x}{\partial t} = \sqrt{(1-x^4)} \quad \mathrm{and} \quad \frac{\partial y}{\partial t} = m\sqrt{(1-y^4)}, \tag*{(1.)} \]
which two equations take the place of the single equation $\frac{\partial y}{\partial x} = \frac{m\sqrt{(1-y^4)}}{\sqrt{(1-x^4)}}$, then
\[ y = \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{x^p + \boldsymbol{B}_1 x^{p-4} + \EISdots{4} + \boldsymbol{A}_1 x^5 + mx}{mx^{p-1} + \boldsymbol{A}_1 x^{p-5} + \EISdots{4} + \boldsymbol{B}_1 x^4 + 1}. \]
If in the equation
\begin{gather*}
\boldsymbol{U} - \boldsymbol{V}y = 0, \quad \text{i.e.}\\
x^p - my\cdot x^{p-1} + \boldsymbol{B}_1 x^{p-4} - \boldsymbol{A}_1 y\cdot x^{p-5} + \EISdots{4} + mx - y = 0 \tag*{(2.)}
\end{gather*}
we treat $x$ as a function of $y$, the $p$ roots of this equation, which we denote by
\[ x_1,\; x_2,\; x_3,\; \EISdots{4}\, x_p, \tag*{(3.)} \]
give $p$ functions of $y$, all of which satisfy the differential equations (1.). Every symmetric function of the quantities $x_1$, $x_2$, etc. can be expressed in terms of the coefficients of equation (2.). If, conversely, we could find every symmetric function of these quantities directly in some way, we would also have the coefficients of equation (2.), and hence the coefficients $\boldsymbol{A}_1$ etc., $\boldsymbol{B}_1$ etc. of the numerator and denominator.

\leavevmode \Pg{30:195} Since in equation (2.) the coefficient of $x^{p-1}$ is $-my$ and that of $x^{p-2}$ is \emph{zero}, the sum of the quantities (3.) is $= my$, and the sum of their products taken two at a time is $=0$, so the sum of their squares is $= m^2 y^2$. We can write this very familiar result as
\[ \EISsum x = my, \qquad \EISsum x^2 = m^2 y^2, \tag*{(4.)} \]
using $\EISsum \boldsymbol{F}(x)$ in general to denote the sum
\[ \boldsymbol{F}(x_1) + \boldsymbol{F}(x_2) + \EISdots{4} + \boldsymbol{F}(x_p). \]

By continuing to differentiate (4.), we shall be able to determine all the symmetric combinations of the quantities (3.); but since all symmetric combinations can be expressed in terms of the \emph{power sums}, it is enough to find the latter. Let the power sums of the quantities (3.) be denoted by $\boldsymbol{S}_0$, $\boldsymbol{S}_1$, $\boldsymbol{S}_2$, etc., so that
\[ \boldsymbol{S}_\mu = \EISsum x^\mu = x_1^\mu + x_2^\mu + \EISdots{4} + x_p^\mu; \]
$\boldsymbol{S}_0$ is $= 1 + 1 + \EISdots{4} + 1 = p$.

In trigonometry one of the most important principles for arriving at \emph{linear expressions} is to expand powers of circular functions in sines or cosines of multiple arcs. Since there is no such device for elliptic functions, \emph{Jacobi} gave another in his \emph{Fundamenta}, based on the possibility of expressing the higher derivatives of elliptic functions \emph{linearly} in terms of powers of those functions, and conversely the powers in terms of the derivatives. Like many a fine mathematical idea that bears no fruit for lack of hands to do the analytical work, this principle too seems to have found no use beyond the one \emph{Jacobi} made of it. The device just mentioned can be used to good effect in our problem. Let us differentiate equations (4.) $\mu$ times with respect to $t$, giving
\[ \EISsum \frac{\partial^\mu x}{\partial t^\mu} = m \frac{\partial^\mu y}{\partial t^\mu}, \qquad \EISsum \frac{\partial^\mu (x^2)}{\partial t^\mu} = m^2 \frac{\partial^\mu (y^2)}{\partial t^\mu}; \tag*{(5.)} \]
for even values of $\mu$, let us convert the derivatives on the right into powers of $y$, and then put the sums on the left into the formulas that express the powers of $x$ in terms of the derivatives of $x$ or $x^2$, and thus the power sums $\EISsum x^\mu$ in terms of sums of derivatives. We then get all the power sums $\boldsymbol{S}_\mu$ directly as functions \Pg{30:196}of $y$. If we next put $y = 0$, we get the power sums of the quantities that make the numerator of the multiplication formula vanish.

In fact, differentiating the equation $\frac{\partial x}{\partial t} = \sqrt{(1 - x^4)}$ once, 3 times, 5 times, and so on with respect to $t$ gives
\begin{gather*}
\frac{\partial^2 x}{\partial t^2} = -2x^3, \qquad \frac{\partial^4 x}{\partial t^4} = -12x + 24x^5,\\
\frac{\partial^6 x}{\partial t^6} = 72\cdot(7x^3 - 10x^7), \text{ etc.}
\end{gather*}
Further, differentiating the equation $\frac{\partial(x^2)}{\partial t} = 2x\sqrt{(1 - x^4)}$ gives
\begin{gather*}
\frac{\partial^2 (x^2)}{\partial t^2} = 2 - 6x^4, \qquad \frac{\partial^4 (x^2)}{\partial t^4} = 24(-3x^2 + 5x^6),\\
\frac{\partial^6 (x^2)}{\partial t^6} = 144(-1 + 28x^4 - 35x^8), \quad \text{etc.}
\end{gather*}
Each equation can be derived from the preceding one by using the formula
\[
\frac{\partial^2 \psi}{\partial t^2} = (1 - x^4)\cdot\frac{\partial^2 \psi}{\partial x^2} - 2x^3\cdot\frac{\partial \psi}{\partial x}.
\]
Thus the even-order derivatives of $x$ and $x^2$ with respect to $t$ are expressed by odd and even polynomials in $x$, respectively. For brevity, let us call the equations that give these expressions (\emph{E}.).

Treating the equation $\frac{\partial y}{\partial t} = m\sqrt{(1 - y^4)}$ in the same way gives
\[
\left\{\begin{array}{l}
\dfrac{\partial^2 y}{\partial t^2} = -2m^2 y^3, \qquad \dfrac{\partial^4 y}{\partial t^4} = 12m^4(-y + 2y^5),\\[2ex]
\dfrac{\partial^6 y}{\partial t^6} = 72m^6(7y^3 - 10y^7), \quad \text{etc.,}\\[2ex]
\dfrac{\partial^2 (y^2)}{\partial t^2} = 2m^2(1 - 3y^4), \qquad \dfrac{\partial^4 (y^2)}{\partial t^4} = 24m^4(-3y^2 + 5y^6),\\[2ex]
\dfrac{\partial^6 (y^2)}{\partial t^6} = 144m^6(-1 + 28y^4 - 35y^8), \quad \text{etc.}
\end{array}\right. \tag*{(\textit{F}.)}
\]
These equations, which we denote by (\emph{F}.), express the even-order derivatives of $y$ and $y^2$ with respect to $t$ in terms of odd and even polynomials in $y$, respectively, and follow from one another by means of the formula
\[
\frac{\partial^2 \psi}{\partial t^2} = m^2(1 - y^4)\frac{\partial^2 \psi}{\partial y^2} - 2m^2 y^3 \frac{\partial \psi}{\partial y}.
\]

\leavevmode \Pg{30:197} Equations (\emph{E}.) can be solved for $x^3$, $x^5$, and so on, $x^4$, $x^6$, and so on, and then give the odd powers of $x$ in terms of the derivatives of $x$, and the even powers of $x$ in terms of the derivatives of $x^2$, namely:
\[
\left\{\begin{array}{ll}
x^3 = -\frac{1}{2}\frac{\partial^2 x}{\partial t^2}, \qquad & x^5 = \frac{1}{2}x + \frac{1}{24}\frac{\partial^4 x}{\partial t^4}, \ \mathrm{etc.} \\[2ex]
x^4 = \frac{1}{3} - \frac{1}{6}\frac{\partial^2 (x^2)}{\partial t^2}, \qquad & x^6 = \frac{3}{5}x^2 + \frac{1}{120}\frac{\partial^4 (x^2)}{\partial t^4}, \ \mathrm{etc.}
\end{array}\right. \tag*{(\textit{G}.)}
\]
The easiest way to form equations (\emph{G}.) is to use the formula
\[
x^{\mu} = \frac{\mu-3}{\mu-1}x^{\mu-4} - \frac{1}{(\mu-1)(\mu-2)}\,\frac{\partial^2 (x^{\mu-2})}{\partial t^2},
\]
which gives each from the two preceding ones. This formula gives us any number of equations (\emph{G}.) with the greatest ease. To get $x^{\mu}$, all we need to do is raise every order of differentiation in the expression for $x^{\mu-2}$ by 2 and subtract $\frac{1}{(\mu-1)(\mu-2)}$ times the expression so obtained from $\frac{\mu-3}{\mu-1}$ times the expression for $x^{\mu-4}$.

If we substitute the values $x_1$, $x_2$ \EISdots{4} $x_p$ for $x$ in (\emph{G}.) and sum, we get equations (\emph{H}.),
\[
\left\{\begin{array}{ll}
\EISsum x^3 = -\frac{1}{2}\EISsum\frac{\partial^2 x}{\partial t^2}, \qquad & \EISsum x^5 = \frac{1}{2}\EISsum x + \frac{1}{24}\EISsum\frac{\partial^4 x}{\partial t^4}, \ \mathrm{etc.}, \\[2ex]
\EISsum x^4 = \frac{1}{3}p - \frac{1}{6}\EISsum\frac{\partial^2 (x^2)}{\partial t^2}, & \EISsum x^6 = \frac{3}{5}\EISsum x^2 + \frac{1}{120}\EISsum\frac{\partial^4 (x^2)}{\partial t^4}, \ \mathrm{etc.},
\end{array}\right. \tag*{(\textit{H}.)}
\]
which follow from one another by the formula
\[
\EISsum x^{\mu} = \frac{\mu-3}{\mu-1}\EISsum x^{\mu-4} - \frac{\partial^2 \EISsum x^{\mu-2}}{(\mu-1)(\mu-2)\partial t^2}.
\]
Finally, if in these last equations (\emph{H}.) we substitute, according to (5.), for
\begin{gather*}
\EISsum x, \qquad \EISsum\frac{\partial^2 x}{\partial t^2}, \qquad \EISsum\frac{\partial^4 x}{\partial t^4}, \quad \mathrm{etc.,\ \ respectively\ \ the\ \ values} \\
m\cdot y, \quad m\cdot\frac{\partial^2 y}{\partial t^2}, \quad m\cdot\frac{\partial^4 y}{\partial t^4}, \quad \textnormal{etc.,\ \ and\ \ for} \\
\EISsum x^2, \quad \EISsum\frac{\partial^2 (x^2)}{\partial t^2}, \quad \EISsum\frac{\partial^4 (x^2)}{\partial t^4}, \quad \mathrm{etc.,\ \ respectively\ \ the\ \ values} \\
m^2 y^2\Sic{191}, \quad m^2\frac{\partial^2 (y^2)}{\partial t^2}, \quad m^2\cdot\frac{\partial^4 (y^2)}{\partial t^4}, \quad \mathrm{etc.,\ \ we\ \ obtain:}
\end{gather*}\NoteText{The right-hand sides of these equations (\emph{I}.) have exactly the same form as those of equations (\emph{H}.) and follow immediately from the latter if on the right we omit the summation signs $\EISsum$ and everywhere write, in place of $x$, the expression $my$, and in place of $x^2$, the expression $m^2 y^2$.}
\Pg{30:198}
\[
\left\{\begin{array}{l}
\EISsum x^3 = \boldsymbol{S}_3 = -\frac{1}{2} m \frac{\partial^2 y}{\partial t^2}, \quad \boldsymbol{S}_5 = \frac{1}{2} m y + \frac{m}{24} \frac{\partial^4 y}{\partial t^4}, \text{ etc.,} \\[2ex]
\quad \boldsymbol{S}_4 = \frac{1}{3} p - \frac{m^2}{6} \frac{\partial^2 (y^2)}{\partial t^2}, \qquad \boldsymbol{S}_6 = \frac{3 m^2}{5} y^2 + \frac{m^2}{120} \frac{\partial^4 (y^2)}{\partial t^4}, \text{ etc.,\NoteMark}
\end{array}\right. \tag*{(\textit{I}.)}
\]
and if we now use (\emph{F}.) to convert the derivatives of $y$ and $y^2$ into odd and even powers of $y$, respectively, we get $\boldsymbol{S}_3$, $\boldsymbol{S}_5$, $\boldsymbol{S}_7$, and so on, as odd polynomials in $y$, and $\boldsymbol{S}_4$, $\boldsymbol{S}_6$, $\boldsymbol{S}_8$, and so on, as even polynomials in $y$, for example,
\[
\boldsymbol{S}_3 = m^3 y^3, \quad \boldsymbol{S}_4 = \frac{1}{3}(p - m^4) + m^4 y^4, \text{ etc.}
\]

Now that we know the nature of the power sums $\boldsymbol{S}_\mu$---that they are polynomials in $y$ of degree $\mu$, containing only odd or only even powers of $y$ according as $\mu$ is odd or even---let us set up a recurrence formula for computing each power sum directly from the earlier ones. --- Since $\boldsymbol{S}_\mu$ is a polynomial in $y$ of degree $\mu$, differentiating twice with respect to $t$ gives
\[
\frac{\partial^2 \boldsymbol{S}_\mu}{\partial t^2} = \frac{\partial^2 \boldsymbol{S}_\mu}{\partial y^2} \left(\frac{\partial y}{\partial t}\right)^2 + \frac{\partial \boldsymbol{S}_\mu}{\partial y} \cdot \frac{\partial^2 y}{\partial t^2} = m^2 (1 - y^4) \cdot \frac{\partial^2 \boldsymbol{S}_\mu}{\partial y^2} - 2 m^2 y^3 \cdot \frac{\partial \boldsymbol{S}_\mu}{\partial y},
\]
where $\frac{\partial \boldsymbol{S}_\mu}{\partial y}$ and $\frac{\partial^2 \boldsymbol{S}_\mu}{\partial y^2}$ are again polynomials in $y$, of degrees $\mu - 1$ and $\mu - 2$, respectively. On the other hand, we also have $\frac{\partial^2 \boldsymbol{S}_\mu}{\partial t^2} = \EISsum \frac{\partial^2 (x^\mu)}{\partial t^2}$; but
\begin{align*}
\frac{\partial^2 (x^\mu)}{\partial t^2} &= \mu(\mu - 1) x^{\mu-2} \left(\frac{\partial x}{\partial t}\right)^2 + \mu x^{\mu-1} \cdot \frac{\partial^2 x}{\partial t^2} \\
&= \mu(\mu - 1) x^{\mu-2} (1 - x^4) - 2 \mu x^{\mu+2} \\
&= \mu(\mu - 1) x^{\mu-2} - \mu(\mu + 1) x^{\mu+2}, \quad \mathrm{so} \\
\frac{\partial^2 \boldsymbol{S}_\mu}{\partial t^2} &= \mu(\mu - 1) \boldsymbol{S}_{\mu-2} - \mu(\mu + 1) \boldsymbol{S}_{\mu+2}.
\end{align*}
Comparing this value of $\frac{\partial^2 \boldsymbol{S}_\mu}{\partial t^2}$ with the one we just found gives
\[
m^2 (1 - y^4) \cdot \frac{\partial^2 \boldsymbol{S}_\mu}{\partial y^2} - 2 m^2 y^3 \cdot \frac{\partial \boldsymbol{S}_\mu}{\partial y} = \mu(\mu - 1) \boldsymbol{S}_{\mu-2} - \mu(\mu + 1) \boldsymbol{S}_{\mu+2}.
\]
It follows, if we now put $\mu - 2$ in place of $\mu$, that \Pg{30:199}
\[ \boldsymbol{S}_\mu = \frac{\mu-3}{\mu-1}\boldsymbol{S}_{\mu-4} + \frac{m^2}{(\mu-1)(\mu-2)}\left\{2y^3\frac{\partial \boldsymbol{S}_{\mu-2}}{\partial y} - (1-y^4)\frac{\partial^2 \boldsymbol{S}_{\mu-2}}{\partial y^2}\right\}. \tag*{(6.)} \]

This is the recurrence formula we wanted: from $\boldsymbol{S}_{\mu-4}$ and $\boldsymbol{S}_{\mu-2}$ it gives $\boldsymbol{S}_\mu$ at once. Since we have already found $\boldsymbol{S}_0 = p$, $\boldsymbol{S}_1 = my$, $\boldsymbol{S}_2 = m^2y^2$, $\boldsymbol{S}_3 = m^3y^3$, we can use it to derive the following power sums:
\begin{align*}
\boldsymbol{S}_4 &= \tfrac{1}{3}\boldsymbol{S}_0 + \frac{m^2}{2\cdot 3}\left(2y^3\frac{\partial \boldsymbol{S}_2}{\partial y} - (1-y^4)\frac{\partial^2 \boldsymbol{S}_2}{\partial y^2}\right) \\
&= \tfrac{1}{3}p + \frac{m^2}{2\cdot 3}(4m^2y^4 - 2m^2(1-y^4)) = \tfrac{1}{3}(p-m^4) + m^4y^4, \\
\boldsymbol{S}_5 &= \tfrac{1}{2}(m-m^5)y + m^5y^5, \\
\boldsymbol{S}_6 &= \frac{3m^2-3m^6}{5}y^2 + m^6y^6, \text{ etc., and for example also} \\
\boldsymbol{S}_8 &= \frac{25p-28m^4+3m^8}{3\cdot 5\cdot 7} + \tfrac{4}{5}(m^4-m^8)y^4 + m^8y^8, \\
\boldsymbol{S}_{10} &= \frac{7m^2-9m^6+2m^{10}}{15}y^2 + \frac{5(m^6-m^{10})}{5}y^6 + m^{10}y^{10}, \\
&\qquad\qquad \text{and so on.}
\end{align*}

If we look at how these expressions are formed, we can easily see that the following remarks are correct. The coefficients of the various powers of $y$ in $\boldsymbol{S}_\mu$ are polynomials in $m$, so $\boldsymbol{S}_\mu$ can be treated as a polynomial in the two quantities $m$ and $y$. Moreover, the only powers of either $m$ or $y$ that occur are those whose exponents are $\equiv \mu \;(\mathrm{mod.}\,4)$. The norm $p$ appears only when $\mu$ is divisible by 4, and then it appears only linearly and is not multiplied by either $m$ or $y$. The coefficient of $p$ in $\boldsymbol{S}_{4\mu}$ is
\[ = \frac{1\cdot 5\cdot 9\cdot 13\EISdots{4}(4\mu-3)}{3\cdot 7\cdot 11\cdot 15\EISdots{4}(4\mu-1)}, \]
and that of $m^2y^2$ in $\boldsymbol{S}_{4\mu-2}$ is
\[ = \frac{3\cdot 7\cdot 11\EISdots{4}(4\mu-5)}{5\cdot 9\cdot 13\EISdots{4}(4\mu-3)}. \]
The coefficient of $y^\mu$ in $\boldsymbol{S}_\mu$ is $= m^\mu$, that of $y^{\mu-4}$ is $\dfrac{\mu m^{\mu-4}(1-m^4)}{10}$, and that of $y^{\mu-8}$, again in $\boldsymbol{S}_\mu$, is
\[ = \frac{\mu m^{\mu-8}(1-m^4)[3\mu-2-(3\mu-22)m^4]}{24\cdot 25}, \quad \text{etc.} \]

As we noted above, we can arrange the power sums $\boldsymbol{S}_\mu$ by derivatives of $y$ or $y^2$ rather than by powers of $y$. \Pg{30:200} In this second representation, which is the simpler one, they are formed successively by the formula
\[ \boldsymbol{S}_\mu = \frac{\mu - 3}{\mu - 1}\boldsymbol{S}_{\mu-4} - \frac{m^2}{(\mu - 1)(\mu - 2)}\,\frac{\partial^2 \boldsymbol{S}_{\mu-2}}{\partial u^2}, \tag*{(7.)} \]
where we have put $\partial u = m\partial t$, so that the derivatives of $y$ with respect to $u$ are to be derived from the equation $\frac{\partial y}{\partial u} = \sqrt{(1 - y^4)}$. Notice, then, that we get them from the derivatives of $x$ with respect to $t$ by putting $y$ in place of $x$ after differentiating: that is, from (\emph{E}.) by writing $y$ instead of $x$ on the right. This gives
\begin{gather*}
\boldsymbol{S}_4 = \tfrac{1}{3}p - \tfrac{1}{6}m^4\frac{\partial^2(x^2)}{\partial t^2}, \qquad \boldsymbol{S}_5 = \tfrac{1}{2}mx + \tfrac{1}{24}m^5\frac{\partial^4 x}{\partial t^4}, \\
\boldsymbol{S}_6 = \tfrac{3}{5}m^2 x^2 + \tfrac{1}{120}m^6\frac{\partial^4(x^2)}{\partial t^4}, \quad \mathrm{etc.},
\end{gather*}
where after differentiating we are to write $y$ everywhere in place of $x$. Since the numerical coefficients in these expressions are exactly the same as in (\emph{G}.), we get the following general theorem:

``The sum of the $\mu$th powers $\boldsymbol{S}_\mu$ of the roots of the equation $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ is found by expressing $x^\mu$ in terms of the derivatives of $x$ or $x^2$ with respect to $t$,\footnote{Where $x$ is given by the equation $\frac{\partial x}{\partial t} = \sqrt{(1 - x^4)}$.} then multiplying the constant terms by $p$, the $k$th derivatives of $x$ by $m^{k+1}$, and the $k$th derivatives of $x^2$ by $m^{k+2}$, and finally, after differentiating, putting $y$ in place of $x$.''

The law of the coefficients in the expansion of $x^\mu$ was given by \emph{Jacobi} (Fundamenta nova pag. 126 seq.); he shows that they come from the expansion of powers of $t$ in powers of $x$, and so, in our case, from the expansion of powers of $\int_0^x \frac{\partial x}{\sqrt{(1 - x^4)}}$. While on the subject, I want to point out a misprint in the formulas in question so that it can be corrected: in ``Fundamenta nova etc.'' on p.~126, the constant in line 15 should read
\[ -\left(\boldsymbol{R}^{(4)}_{n-2}\frac{\boldsymbol{U}^{(2)}}{\varPi 4} + \boldsymbol{R}^{(6)}_{n-3}\frac{\boldsymbol{U}^{(4)}}{\varPi 6} + \EISdots{4} + \frac{\boldsymbol{U}^{(2n-2)}}{\varPi 2n}\right), \]
\Pg{30:201} or, what amounts to the same thing in the notation used there,
\[ -\left(\boldsymbol{R}^{(4)}_{n-2}\cdot\frac{1}{3\cdot 4}+\boldsymbol{R}^{(6)}_{n-3}\,\frac{\boldsymbol{S}^{(2)}_{1}}{5\cdot 6}+\EISdots{4}+\frac{\boldsymbol{S}^{(2)}_{n-2}}{(2n-1)2n}\right); \]
the factors $\boldsymbol{R}^{(4)}_{n-2}$, $\boldsymbol{R}^{(6)}_{n-3}$, and so on have been left out there. For the lemniscate, by the way, this constant reduces to a single term and, as we have already noted, is $=0$ or $=\frac{1\cdot 5\cdot\,9\EISdots{4}(4\mu-3)}{3\cdot 7\cdot 11\EISdots{4}(4\mu-1)}$. The quickest way to get the formulas in question is to put first $\psi=\frac{t^n}{n!}$ in the general equation
\[ \frac{\partial^2\psi}{\partial t^2}=(1-x^4)\frac{\partial^2\psi}{\partial x^2}-2x^3\frac{\partial\psi}{\partial x}; \tag*{($\alpha$.)} \]
this gives
\[ \frac{t^{n-2}}{(n-2)!}=(1-x^4)\,\frac{\partial^2\left(\frac{t^n}{n!}\right)}{\partial x^2}-2x^3\frac{\partial\left(\frac{t^n}{n!}\right)}{\partial x}. \]
Differentiate this equation $\mu$ times on both sides with respect to $x$ and then put $x=0$, bearing in mind that the derivatives of $1-x^4$ vanish except for the 0th and 4th, and those of $x^3$ except for the third. We get
\[ \frac{\partial^\mu\left(\frac{t^{n-2}}{(n-2)!}\right)}{\mu!\,\partial x^\mu}=\frac{\partial^{\mu+2}\left(\frac{t^n}{n!}\right)}{\mu!\,\partial x^{\mu+2}}-\frac{\partial^{\mu-2}\left(\frac{t^n}{n!}\right)}{(\mu-4)!\,\partial x^{\mu-2}}-\frac{2\,\partial^{\mu-2}\left(\frac{t^n}{n!}\right)}{(\mu-3)!\,\partial x^{\mu-2}}, \]
or
\[ \frac{\partial^\mu\left(\frac{t^{n-2}}{(n-2)!}\right)}{(\mu-1)!\,\partial x^\mu}=\mu(\mu+1)\,\frac{\partial^{\mu+2}\left(\frac{t^n}{n!}\right)}{(\mu+1)!\,\partial x^{\mu+2}}-\mu(\mu-1)\,\frac{\partial^{\mu-2}\left(\frac{t^n}{n!}\right)}{(\mu-3)!\,\partial x^{\mu-2}}, \tag*{($\beta$.)} \]
at $x=0$. Next, take $\psi=x^\mu$ in the formula above, so that
\[ \frac{\partial^2(x^\mu)}{\partial t^2}=-\mu(\mu+1)\,x^{\mu+2}+\mu(\mu-1)\,x^{\mu-2}. \tag*{($\gamma$.)} \]
Finally, if we set
\begin{gather*}
x^\mu=(-1)^{\frac{1}{2}(\mu-1)}\EISsum_{n=0}\boldsymbol{P}^{(\mu)}_{n}\,\frac{\partial^n x}{\partial t^n},\quad\mathrm{or}\\
x^\mu=(-1)^{\frac{1}{2}(\mu-2)}\EISsum_{n=0}\boldsymbol{P}^{(\mu)}_{n}\,\frac{\partial^n(x^2)}{\partial t^n}+\mathrm{Const.},
\end{gather*}
according as $\mu$ is odd or even, we get from ($\gamma$.)
\[ (-1)^{\frac{1}{2}(\mu-1)}\boldsymbol{P}^{(\mu)}_{n-2}=-\mu(\mu+1)(-1)^{\frac{1}{2}(\mu+1)}\boldsymbol{P}^{(\mu+2)}_{n}+\mu(\mu-1)(-1)^{\frac{1}{2}(\mu-3)}\boldsymbol{P}^{(\mu-2)}_{n}, \]
\Pg{30:202} or, respectively,
\[ (-1)^{\frac{1}{2}(\mu-2)}\boldsymbol{P}^{(\mu)}_{n-2} = -\mu(\mu+1)(-1)^{\frac{1}{2}\mu}\boldsymbol{P}^{(\mu+2)}_{n} + \mu(\mu-1)(-1)^{\frac{1}{2}(\mu-4)}\boldsymbol{P}^{(\mu-2)}_{n}, \]
and hence in both cases
\[ \boldsymbol{P}^{(\mu)}_{n-2} = \mu(\mu+1)\boldsymbol{P}^{(\mu+2)}_{n} - \mu(\mu-1)\boldsymbol{P}^{(\mu-2)}_{n}. \tag*{($\delta$.)} \]
By ($\beta$.), this recurrence equation is satisfied by
\[ \boldsymbol{P}^{(\mu)}_{n} = \frac{\partial^{\mu}\left(\frac{t^{n+1}}{(n+1)!}\right)}{(\mu-1)!\,\partial x^{\mu}}, \quad \mathrm{or} \quad = \frac{\partial^{\mu}\left(\frac{t^{n+2}}{(n+2)!}\right)}{(\mu-1)!\,\partial x^{\mu}} \;(\text{for } x = 0), \tag*{($\varepsilon$.)} \]
and since this value agrees when we put $\mu = 1$, $\mu = 2$, 3, and 4 and leave $n$ unrestricted,\footnote{For with $\mu = 1$, $\mu = 2$ the successive values of $n$ give 1, 0, 0, 0, etc. on both sides of the formula; for $\mu = 3$ we get 0, 0, $\frac{1}{2}$, 0, 0, \EISdots{4}, and for $\mu = 4$: 0, 0, $\frac{1}{6}$, 0, 0, \EISdots{4}} it holds for all values of $\mu$ and $n$, and we get
\[ x^{\mu} = (-1)^{\frac{1}{2}(\mu-1)}\EISsum_{n=0}\frac{1}{(\mu-1)!(n+1)!}\,\frac{\partial^{n}x}{\partial t^{n}}\left(\frac{\partial^{\mu}(t^{n+1})}{\partial x^{\mu}}\right)_{x=0}, \tag*{(8.)} \]
or
\[ = (-1)^{\frac{1}{2}(\mu-2)}\EISsum_{n=0}\frac{1}{(\mu-1)!(n+2)!}\,\frac{\partial^{n}(x^{2})}{\partial t^{n}}\left(\frac{\partial^{\mu}(t^{n+2})}{\partial x^{\mu}}\right)_{x=0} + \boldsymbol{C}, \]
according as $\mu$ is odd or even. Moreover, $\boldsymbol{C} = 0$ or $\boldsymbol{C} = \frac{1\cdot 5\cdot 9\EISdots{4}(\mu-3)}{3\cdot 7\cdot 11\EISdots{4}(\mu-1)}$, according as $\mu \equiv 2$ or $\equiv 0 \;(\mathrm{mod.}\,4)$. Notice that in these formulas (8.) those coefficients vanish of themselves for which the condition $n + 1$ or, respectively, $n + 2 \equiv \mu \;(\mathrm{mod.}\,4)$ does not hold.

Applying the general theorem stated above now gives, for the $\mu$th power sums,
\[ \boldsymbol{S}_{\mu} = \EISsum x^{\mu} = (-1)^{\frac{1}{2}(\mu-\sigma)}\EISsum_{n=0}\frac{m^{n+\sigma}}{(\mu-1)!\,(n+\sigma)!}\,\frac{\partial^{\mu}(t^{n+\sigma})}{\partial x^{\mu}}\,\frac{\partial^{n}(y^{\sigma})}{\partial u^{n}} + \boldsymbol{C}p, \tag*{(9.)} \]
where $\sigma = 1$ or $= 2$ according as $\mu$ is odd or even, $\frac{\partial y}{\partial u} = \sqrt{(1-y^{4})}$, $\boldsymbol{C} = 0$ for $\mu \equiv 1, 2, 3 \;(\mathrm{mod.}\,4)$, but $\boldsymbol{C} = \frac{1\cdot 5\cdot 9\EISdots{4}(\mu-3)}{3\cdot 7\cdot 11\EISdots{4}(\mu-1)}$ for $\mu \equiv 0$ $(\mathrm{mod.}\,4)$, and where after differentiating we must put $x = 0$ on the right. --- We can also get the sums of the negative powers $\EISsum x^{-\mu}$ by writing $\frac{1}{y}$ instead of $y$: for since $y$ goes over into $\frac{1}{y}$ when $\frac{1}{x}$ \Pg{30:203} is put in place of $x$, we get $\EISsum x^{-\mu}$ from the value of $\EISsum x^{\mu}$ by writing $\frac{1}{y}$ in place of $y$ in the latter. --- From the general power sums $\boldsymbol{S}_{\mu}$, which still contain the variable $y$, we get in particular the power sums for the numerator of the multiplication formula $\boldsymbol{U} = 0$, which we denote by $\boldsymbol{S}'_{\mu}$, by putting $y = 0$. But if we put $y = 0$, then in (9.) we may also write $\frac{\partial^{n}(x^{\sigma})}{\partial t^{n}}$ in place of $\frac{\partial^{n}(y^{\sigma})}{\partial u^{n}}$, as long as we then put $x = 0$ after differentiating. $\boldsymbol{S}'_{\mu}$ always vanishes when $\mu \equiv 1, 2,$ or $3 \;(\mathrm{mod.}\,4)$; for values of $\mu$ divisible by 4, on the other hand, we get
\begin{gather*}
\tag*{(10.)} \boldsymbol{S}'_{\mu} = -\EISsum \frac{m^{n+2}}{(\mu - 1)!\,(n+2)!}\,\frac{\partial^{\mu}(t^{n+2})}{\partial x^{\mu}}\,\frac{\partial^{n}(x^{2})}{\partial t^{n}} \qquad \{x = t = 0\} \\
+ \frac{1\cdot 5\cdot 9\EISdots{4}(\mu - 3)}{3\cdot 7\cdot 11\EISdots{4}(\mu - 1)}\,p.
\end{gather*}

All terms of the sum for which $n \equiv 2 \;(\mathrm{mod.}\,4)$ does not hold vanish, so that the only powers of $m$ left are those whose exponents are divisible by 4. We can therefore also write
\[ \tag*{(10'.)} \boldsymbol{S}'_{4\mu} = -\EISsum_{n=1}^{n=\mu} \frac{m^{4n}}{(4\mu - 1)!\,(4n)!}\,\frac{\partial^{4\mu}(t^{4n})}{\partial x^{4\mu}}\,\frac{\partial^{4n-2}(x^{2})}{\partial t^{4n-2}} + \frac{1\cdot 5\EISdots{4}(4\mu - 3)}{3\cdot 7\EISdots{4}(4\mu - 1)}\,p. \]

At the same time we have written $4\mu$ instead of $\mu$, since we are concerned only with values of $\mu$ divisible by 4. These formulas (10.) or (10'.) give the nonzero power sums of the roots of the equation
\[ x^{p-1} + \boldsymbol{B}_{1} x^{p-5} + \boldsymbol{B}_{2} x^{p-9} + \EISdots{4} + \boldsymbol{A}_{1} x^{4} + m = 0. \]
If we set $\boldsymbol{S}'_{4\mu} = 4\cdot \boldsymbol{T}_{\mu}$, then $\boldsymbol{T}_{\mu}$ plainly represents the sum of the $\mu$th powers for the following equation:
\[ z^{\frac{1}{4}(p-1)} + \boldsymbol{B}_{1} z^{\frac{1}{4}(p-1)-1} + \EISdots{4} + \boldsymbol{A}_{1} z + m = 0, \]
which comes from the preceding one by the substitution $x^{4} = z$. These power sums of the roots of the equation in $z$ can also be written as
\[ \boldsymbol{T}_{\mu} = \frac{1}{4}\boldsymbol{S}'_{4\mu} = \EISsum \varphi\left(\frac{r\,\omega}{m}\right)^{4\mu}, \]
where $r$ in the sum represents a quarter-system of residues $(\mathrm{mod.}\,m)$. This gives: \Pg{30:204}
\begin{align*}
\EISsum\varphi\left(\frac{r\omega}{m}\right)^4 &= \boldsymbol{T}_1 = \frac{p - m^4}{12},\\
\EISsum\varphi\left(\frac{r\omega}{m}\right)^8 &= \boldsymbol{T}_2 = \frac{1}{4}\cdot\frac{1\cdot 5}{3\cdot 7}p - \frac{1}{15}m^4 + \frac{1}{4}\cdot\frac{1}{35}m^8,\\
\EISsum\varphi\left(\frac{r\omega}{m}\right)^{12} &= \boldsymbol{T}_3 = \frac{1}{4}\cdot\frac{1\cdot 5\cdot 9}{3\cdot  7\cdot 11}p - \frac{17m^4\Sic{192}}{3\cdot 4\cdot 25} + \frac{3m^8}{2\cdot 7\cdot 25} - \frac{m^{12}}{2\cdot 3\cdot 11\cdot 25}\\
&\qquad \mathrm{etc.}
\end{align*}

From the power sums $\boldsymbol{T}_1$, $\boldsymbol{T}_2$, and so on, we can now compute the coefficients $\boldsymbol{B}_1$, $\boldsymbol{B}_2$, and so on, using the formulas given by \emph{Newton}:
\begin{gather*}
\boldsymbol{B}_1 = -\boldsymbol{T}_1, \quad 2\boldsymbol{B}_2 = -\boldsymbol{T}_2 - \boldsymbol{B}_1\boldsymbol{T}_1, \quad 3\boldsymbol{B}_3 = -\boldsymbol{T}_3 - \boldsymbol{B}_1\boldsymbol{T}_2 - \boldsymbol{B}_2\boldsymbol{T}_1,\\
4\boldsymbol{B}_4 = -\boldsymbol{T}_4 - \boldsymbol{B}_1\boldsymbol{T}_3 - \boldsymbol{B}_2\boldsymbol{T}_2 - \boldsymbol{B}_3\boldsymbol{T}_1, \ \mathrm{etc.}
\end{gather*}
This gives, for example,
\begin{align*}
\boldsymbol{B}_1 &= \frac{-p + m^4}{12},\\
\boldsymbol{B}_2 &= \frac{p^2}{2\cdot 144} - \frac{5}{14\cdot 12}p + m^4\left(\frac{-p}{144} + \frac{1}{30}\right) - \frac{m^8}{8\cdot 35\cdot 36}\\
&= \frac{1}{56\cdot 180}(-m^8 - 70m^4p + 35p^2 + 336m^4 - 300p), \ \mathrm{etc.}
\end{align*}
The coefficients $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, and so on are found in much the same way:
\begin{align*}
\boldsymbol{A}_1 &= \frac{m}{60}(-m^4 - 5p + 6),\\
\boldsymbol{A}_2 &= \frac{m}{56\cdot 180}(-m^8 + 14m^4p + 35p^2 - 84m^4 - 384p + 420), \ \mathrm{etc.}
\end{align*}
If we put, as we may,
\[ \boldsymbol{B}_\mu = \alpha_\mu + \beta_\mu m^4 + \gamma_\mu m^8 + \EISdots{4} + \lambda_\mu m^{4\mu}, \]
then combining (10$'$.) with \emph{Newton}'s formulas gives, for example,
\[ \mu\alpha_\mu = -\frac{1}{4}p\left[\frac{1\cdot 5\EISdots{4}(4\mu-3)}{3\cdot 7\EISdots{4}(4\mu-1)} + \frac{1\cdot 5\EISdots{4}(4\mu-7)}{3\cdot 7\EISdots{4}(4\mu-5)}\alpha_1 + \EISdots{4} + \frac{1\cdot 5}{3\cdot 7}\alpha_{\mu-2} + \frac{1}{3}\alpha_{\mu-1}\right], \]
and similarly for $\beta_\mu$, $\gamma_\mu$, etc.

Let us bring together a few more remarks on the coefficients of the numerator and denominator of the multiplication formulas for the lemniscate:

\emph{a}) The general coefficient $\boldsymbol{B}_\mu$ of the denominator can be treated as a polynomial of order $\mu$ in the two variables $m^4$ and $p$, with no constant term. The general coefficient $\boldsymbol{A}_\mu$ of the numerator is $m$ times a polynomial of order $\mu$ in the two variables $m^4$ and $p$. The coefficients of the powers and products of $m^4$ and $p$ in these polynomials are purely \emph{numerical}, \emph{real}, and depend on neither $m$ nor $p$. Their law is still unknown and can scarcely be found by a route like the one we have taken \Pg{30:205}here. One could, to be sure, substitute the values of $\boldsymbol{T}_\mu = \frac{1}{4}\boldsymbol{S}'_{4\mu}$ from (10'.) into the independent expressions for the coefficients in terms of the power sums,
\begin{gather*}
\boldsymbol{B}_\mu = \EISsum \frac{(-1)^{\alpha+\beta+\gamma+\EISdots{4}}\, \boldsymbol{T}_1^\alpha\, \boldsymbol{T}_2^\beta\, \boldsymbol{T}_3^\gamma \EISdots{4}}{1^\alpha\cdot 2^\beta\cdot 3^\gamma \EISdots{4}\, \alpha!\, \beta!\, \gamma! \EISdots{4}} \\
\{\text{under the condition } \alpha + 2\beta + 3\gamma + \EISdots{4} = \mu\Sic{193}\},
\end{gather*}
but a law of the coefficients found in this way would do more to conceal their nature than to reveal it.

\emph{b}) Although the norm $p$ occurs up to degree $\mu$ in the coefficients, the power sums of the roots formed from them contain $p$ only \emph{linearly}, and not multiplied by powers of $m$ either.

\emph{c}) By their very form the coefficients stop of their own accord as soon as $\mu$ exceeds $\frac{1}{4}(p - 1)$. Together with \emph{b}), this observation lets us compute any number of coefficients independently of the preceding considerations and without knowing the power sums: we can introduce the numerical coefficients that occur in them as unknowns and form as many equations as there are unknowns. For example, $\boldsymbol{B}_1 = \frac{1}{12}(m^4 - p)$ and $\boldsymbol{A}_1 = \frac{1}{60} m(-m^4 - 5p + 6)$ vanish for $m = 1$ and become $\boldsymbol{B}_1 = -1 \pm 2i$, $\boldsymbol{A}_1 = 1$ for $m = -1 \pm 2i$, $p = 5$. These two coefficients could have been found from this alone: for if we set $\boldsymbol{B}_1 = \alpha m^4 + \beta p$, $\boldsymbol{A}_1 = m(\gamma m^4 + \delta p + \varepsilon)$, we get the five equations
\begin{align*}
\alpha + \beta = 0, \quad & (-1 + 2i)^4 \alpha + 5\beta = -1 + 2i, \\
\gamma + \delta + \varepsilon = 0, \quad & (-1 + 2i)^5 \gamma + 5(-1 + 2i)\delta + (-1 + 2i)\varepsilon = 1, \\
& (-1 - 2i)^5 \gamma + 5(-1 - 2i)\delta + (-1 - 2i)\varepsilon = 1,
\end{align*}
which completely determine the 5 unknowns $\alpha$, $\beta$, $\gamma$, $\delta$, $\varepsilon$. For later coefficients, as we have already noted, we must also use property \emph{b}) to get enough equations. We can also make good use here of the relation between the coefficients of the numerator and denominator (§~1).

\emph{d}) As we proved above, for a two-term prime $m$ the values of $\boldsymbol{A}_\mu$ and $\boldsymbol{B}_\mu$ are divisible by $m$.

\emph{e}) In $\boldsymbol{B}_\mu$ the coefficient of $p$ is $= \frac{-1}{4\mu}\, \frac{1\cdot 5\cdot 9 \EISdots{4} (4\mu - 3)}{3\cdot 7\cdot 11 \EISdots{4} (4\mu - 1)}$, the coefficient of $p^\mu$ is $= \frac{(-1)^\mu}{\mu!\, 12^\mu}$, and that of $p^{\mu-1}$ is $= \frac{5}{14}\, \frac{(-1)^{\mu-1}}{(\mu - 2)!\, 12^{\mu-1}}$. \Pg{30:206} \emph{f}) If we put an \emph{arbitrary} quantity in place of $p$ in the coefficients, the multiplication formula is still correct; but the numerator and denominator terminate only when $p$ is the norm of $m$.

I offer this attempt, imperfect as it may be, because with a subject of such difficulty any contribution may be of interest.

We get another useful formula by differentiating (9.) on both sides with respect to $t$:
\[ \EISsum(x^{\mu-1}\cdot\sqrt{(1-x^4)}) = \frac{(-1)^{\frac{1}{2}(\mu-\sigma)}}{\mu!}\EISsum\left\{\frac{m^{n+\sigma+1}}{(n+\sigma)!}\left(\frac{\partial^{\mu}(t^{n+\sigma})}{\partial x^{\mu}}\right)_{x=0}\cdot\frac{\partial^{n+1}(y^{\sigma})}{\partial u^{n+1}}\right\}. \tag*{(11.)} \]

\Sec{5.}{5.}

The method of the preceding section for finding the symmetric functions of the roots of equations that satisfy a given differential equation goes much further than we have shown here. It applies to several problems in elliptic functions and to many other forms of integrals of algebraic functions. Here we shall use it only to find, very briefly, the symmetric combinations of the roots of the equations that arise in the transformation of elliptic functions with arbitrary moduli.\footnote{See also, in particular, ``Notices sur les fonct. ellipt.'' [Notes on elliptic functions] by \emph{Jacobi} in volumes 3 and 4 of \emph{Crelle}'s journal.}

I. If $\frac{\partial x}{\partial t} = \sqrt{((1-x^2)(1-k^2x^2))}$, and thus $\frac{\partial^2 x}{\partial t^2} = -(1+k^2)x + 2k^2x^3$, we have the general equation
\[ \frac{\partial^2\psi}{\partial t^2} = \frac{\partial^2\psi}{\partial x^2}(1-(1+k^2)x^2+k^2x^4) + \frac{\partial\psi}{\partial x}(-(1+k^2)x+2k^2x^3), \tag*{(1.)} \]
where $\psi$ is any function of $x$ or of $t$. If we first put $\psi = x^{\mu}$ and then $\psi = t^h$, we get
\begin{gather*}
\frac{\partial^2(x^{\mu})}{\partial t^2} = \mu(\mu+1)\alpha x^{\mu+2} - \mu^2\beta x^{\mu} + \mu(\mu-1)x^{\mu-2}, \tag*{(2.)} \\
h(h-1)t^{h-2} = \frac{\partial^2(t^h)}{\partial x^2}(1-\beta x^2+\alpha x^4) + \frac{\partial(t^h)}{\partial x}(-\beta x+2\alpha x^3), \tag*{(3.)}
\end{gather*}
where for brevity we have put $k^2 = \alpha$, $1+k^2 = \beta$. If we differentiate this last equation (3.) $\mu$ times with respect to $x$ and after differentiating put $x = 0$, we get \Pg{30:207}
\begin{align*}
h(h-1)\frac{\partial^{\mu}(t^{h-2})}{\mu!\,\partial x^{\mu}} &= \frac{\partial^{\mu+2}(t^{h})}{\mu!\,\partial x^{\mu+2}} - \beta\frac{\partial^{\mu}(t^{h})}{(\mu-2)!\,\partial x^{\mu}} + \alpha\frac{\partial^{\mu-2}(t^{h})}{(\mu-4)!\,\partial x^{\mu-2}} \qquad (x = 0)\\
&\phantom{= \frac{\partial^{\mu+2}(t^{h})}{\mu!\,\partial x^{\mu+2}}} - \beta\frac{\partial^{\mu}(t^{h})}{(\mu-1)!\,\partial x^{\mu}} + 2\alpha\frac{\partial^{\mu-2}(t^{h})}{(\mu-3)!\,\partial x^{\mu-2}},
\end{align*}
or, after simplifying,
\begin{gather*}
\frac{\partial^{\mu}\left(\frac{t^{h-2}}{(h-2)!}\right)}{(\mu-1)!\,\partial x^{\mu}} = \tag*{(4.)}\\
\mu(\mu+1)\frac{\partial^{\mu+2}\left(\frac{t^{h}}{h!}\right)}{(\mu+1)!\,\partial x^{\mu+2}} - \mu^{2}\beta\frac{\partial^{\mu}\left(\frac{t^{h}}{h!}\right)}{(\mu-1)!\,\partial x^{\mu}} + \mu(\mu-1)\alpha\frac{\partial^{\mu-2}\left(\frac{t^{h}}{h!}\right)}{(\mu-3)!\,\partial x^{\mu-2}}.
\end{gather*}
If we now put $\frac{\partial^{\mu}\left(\frac{t^{h}}{h!}\right)}{(\mu-1)!\,\partial x^{\mu}} = \boldsymbol{R}_{h}^{(\mu)}$ at $x = 0$, we have
\[ \boldsymbol{R}_{h-2}^{(\mu)} = \mu(\mu+1)\boldsymbol{R}_{h}^{(\mu+2)} - \mu^{2}\beta \boldsymbol{R}_{h}^{(\mu)} + \mu(\mu-1)\alpha \boldsymbol{R}_{h}^{(\mu-2)}. \tag*{(4'.)} \]

II. By (2.) we may assume an expansion of the form
\[ \alpha^{\frac{1}{2}(\mu-\sigma)}x^{\mu} = \EISsum_{h=0} \boldsymbol{P}_{h}^{(\mu)}\frac{\partial^{h}(x^{\sigma})}{\partial t^{h}} - \mathrm{Const.}, \]
where $\sigma = 1$ or $= 2$ according as $\mu$ is odd or even. For example, for $\mu = 1$ we have $x = x$, so $\boldsymbol{P}_{h}^{(1)} = 1$ for $h = 0$ and $= 0$ for $h > 0$; for $\mu = 2$ we have $x^{2} = x^{2}$, so $\boldsymbol{P}_{h}^{(2)} = 1$ for $h = 0$ and $= 0$ for $h > 0$; for $\mu = 3$ we have $\alpha x^{3} = \frac{1}{2}\beta x + \frac{1}{2}\frac{\partial^{2}x}{\partial t^{2}}$, so for successive values of $h$, $\boldsymbol{P}_{h}^{(3)}$ takes the values $\frac{1}{2}\beta$, $0$, $\frac{1}{2}$, $0$, $0$, $0$, and so on. For $\mu = 4$ we get
\[ \alpha x^{4} = \frac{2}{3}\beta x^{2} + \frac{1}{6}\frac{\partial^{2}(x^{2})}{\partial t^{2}} - \frac{1}{3}, \]
so the values of $\boldsymbol{P}_{h}^{(4)}$ are $\frac{2}{3}\beta$, $0$, $\frac{1}{6}$, $0$, $0$, $0$, and so on. Putting the expansion above into equation (2.) gives
\[ \boldsymbol{P}_{h-2}^{(\mu)} = \mu(\mu+1)\boldsymbol{P}_{h}^{(\mu+2)} - \mu^{2}\beta \boldsymbol{P}_{h}^{(\mu)} + \mu(\mu-1)\alpha \boldsymbol{P}_{h}^{(\mu-2)}. \tag*{(5.)} \]
By (4'.), this relation is satisfied by
\[ \boldsymbol{P}_{h}^{(\mu)} = \boldsymbol{R}_{h+\sigma}^{(\mu)}. \tag*{(6.)} \]
If we can show that this agreement holds for 4 initial values of $\mu$, with $h$ unrestricted, it must hold in general, since $\boldsymbol{P}^{(\mu+2)}$ is computed from the $\boldsymbol{P}$'s with upper indices $\mu$ and $\mu - 2$ in just the same way as $\boldsymbol{R}^{(\mu+2)}$ is computed from the $\boldsymbol{R}$'s with upper indices $\mu$ and $\mu - 2$. The agreement does in fact hold for $\mu = 1, 2, 3, 4$, since $\boldsymbol{R}_{h+1}^{(1)}$, $\boldsymbol{R}_{h+2}^{(2)}$, $\boldsymbol{R}_{h+1}^{(3)}$, $\boldsymbol{R}_{h+2}^{(4)}$ take, for $h = 0, 1, 2, 3, \EISdots{4}$ to infinity, the respective values \Pg{30:208}
\begin{align*}
\boldsymbol{R}^{(1)}_{h+1} &= 1,\quad 0,\ 0,\ 0,\ 0,\ \EISdots{4},\\
\boldsymbol{R}^{(2)}_{h+2} &= 1,\quad 0,\ 0,\ 0,\ 0,\ \EISdots{4},\\
\boldsymbol{R}^{(3)}_{h+1} &= \tfrac{1}{2}\beta,\ 0,\ \tfrac{1}{2},\ 0,\ 0,\ \EISdots{4},\\
\boldsymbol{R}^{(4)}_{h+2} &= \tfrac{2}{3}\beta,\ 0,\ \tfrac{1}{6},\ 0,\ 0,\ \EISdots{4},
\end{align*}
and these values agree exactly with the initial values above of $\boldsymbol{P}^{(\mu)}_{h}$ for $\mu = 1, 2, 3$ and $4$. Thus (6.) holds in general. We therefore get
\[
k^{\mu-\sigma}x^{\mu} = \EISsum_{h=0}\boldsymbol{R}^{(\mu)}_{h+\sigma}\frac{\partial^{h}(x^{\sigma})}{\partial t^{h}} - \mathrm{Const.}, \tag*{(7.)}
\]
where
\[
\boldsymbol{R}^{(\mu)}_{h+\sigma} = \frac{1}{(h+\sigma)!(\mu-1)!}\left(\frac{\partial^{\mu}(t^{h+\sigma})}{\partial x^{\mu}}\right)_{x=0}.
\]
The constant is found from the particular case $x = 0$, $t = 0$; we get
\[
\mathrm{Const.} = \EISsum_{h=0}\boldsymbol{R}^{(\mu)}_{h+\sigma}\cdot\left(\frac{\partial^{h}(x^{\sigma})}{\partial t^{h}}\right)_{t=0}.
\]

III. For every odd number $n$, as we know from \emph{Jacobi} and \emph{Abel}, we can give several values of $\lambda$ and corresponding values of $\boldsymbol{N}$ such that
\[
\frac{\partial y}{\partial t} = \boldsymbol{N}\cdot\sqrt{((1-y^{2})(1-\lambda^{2}y^{2}))} = \boldsymbol{N}\cdot\frac{\partial y}{\partial u}, \qquad \partial u = \boldsymbol{N}\cdot\partial t,
\]
while $y$ is a rational function of $x$ that vanishes along with $x$ and whose numerator and denominator are of degrees $n$ and $n-1$, respectively. Let
\[
y = \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{k}{\boldsymbol{N}\lambda}\,\frac{x^{n}+\boldsymbol{B}x^{n-2}+\boldsymbol{B}_{2}x^{n-4}+\EISdots{4}}{x^{n-1}+\boldsymbol{A}_{1}x^{n-3}+\boldsymbol{A}_{2}x^{n-5}+\EISdots{4}}.
\]
That $y$ must take this form follows immediately by substituting it into the differential equation, and was noted by \emph{Jacobi} in several places. Let the roots of the equation
\begin{gather*}
\boldsymbol{U}-\boldsymbol{V}y = 0, \quad \mathrm{i.e.}\\
x^{n} - \frac{\boldsymbol{N}\lambda}{k}y\cdot x^{n-1}+\boldsymbol{B}x^{n-2} - \mathrm{etc.} = 0
\end{gather*}
be denoted by
\[
x_{1},\ x_{2},\ x_{3},\ \EISdots{4}\, x_{n},
\]
and denote the sum
\[
\boldsymbol{F}(x_{1})+\boldsymbol{F}(x_{2})+\boldsymbol{F}(x_{3})+\EISdots{4}+\boldsymbol{F}(x_{n}) \quad \mathrm{by} \quad \EISsum_{x}\boldsymbol{F}(x).
\]
The sum of the quantities $x_{1}$, $x_{2}$, $x_{3}$, \EISdots{4}\, $x_{n}$ is $= \frac{\boldsymbol{N}\lambda}{k}y$, and the sum of their products taken two at a time is $= \boldsymbol{B}$, so the sum of their squares \Pg{30:209}is $= \frac{\boldsymbol{N}^2\lambda^2}{k^2}y^2 - 2\boldsymbol{B}$. This gives two equations that can be combined into the single equation
\[
\EISsum_{x} x^\sigma = \frac{\boldsymbol{N}^\sigma\lambda^\sigma}{k^\sigma}y^\sigma - c, \tag*{(8.)}
\]
where we take $\sigma = 1$ and $= 2$, and in these two cases put $c$ respectively $= 0$ or $= 2\boldsymbol{B}$. Differentiate equation (8.) $h$ times on both sides with respect to $t$, bearing in mind that $\partial u^h = \boldsymbol{N}^h\partial t^h$, and we get
\[
\EISsum_{x} \frac{\partial^h(x^\sigma)}{\partial t^h} = \frac{\boldsymbol{N}^{h+\sigma}\lambda^\sigma}{k^\sigma}\,\frac{\partial^h(y^\sigma)}{\partial u^h}. \tag*{(9.)}
\]
For $h = 0$, equation (8.) takes the place of (9.).

IV. If we now put the values $x_1$, $x_2$, $x_3$, \EISdots{4} $x_n$ in turn in place of $x$ in (7.), sum, and finally substitute for
\[
\EISsum_{x} \frac{\partial^h(x^\sigma)}{\partial t^h}
\]
the values from (8.) and (9.), we get
\[
k^{\mu-\sigma}\EISsum_{x} x^\mu = \EISsum_{h=0}^{h=\mu-\sigma} \boldsymbol{R}^{(\mu)}_{h+\sigma}\frac{\boldsymbol{N}^{h+\sigma}\lambda^\sigma}{k^\sigma}\,\frac{\partial^h(y^\sigma)}{\partial u^h} - n\EISsum_{h=0}^{h=\mu-\sigma} \boldsymbol{R}^{(\mu)}_{h+\sigma}\left(\frac{\partial^h(x^\sigma)}{\partial t^h}\right)_{t=0} - c\boldsymbol{R}^{(\mu)}_{\sigma}. \tag*{(10.)}
\]
As we have already noted, $\sigma$ is $= 1$ or $= 2$ according as $\mu$ is odd or even. The meaning of the coefficients $\boldsymbol{R}^{(\mu)}_{h+\sigma}$ was given above, and on the right $x$ is determined as a function of $t$ and $y$ as a function of $u$ by the differential equations
\[
\frac{\partial x}{\partial t} = \sqrt{((1 - x^2)(1 - k^2x^2))} \quad \mathrm{and} \quad \frac{\partial y}{\partial u} = \sqrt{((1 - y^2)(1 - \lambda^2y^2))}.
\]
Since the latter equation lets us convert the derivatives $\frac{\partial^h(y^\sigma)}{\partial u^h\Sic{194}}$ that occur into powers of $y$, formula (10.) gives the $\mu$th power sums of the roots of the equation $\boldsymbol{U} - \boldsymbol{V}y = 0$ expressed entirely as polynomials in $y$. All the other symmetric combinations of these roots can be derived from the power sums. In particular, we can find all the coefficients of the numerator and denominator $\boldsymbol{U}$ and $\boldsymbol{V}$ of the transformation formula, using the four quantities
\[
k, \quad \lambda, \quad \boldsymbol{N} \quad \mathrm{and} \quad \boldsymbol{B}.
\]
This last, difficult problem was first solved by \emph{Jacobi} in quite a different way (vol.~4).

For multiplication, we must put $n^2$ in place of $n$; further, $\boldsymbol{N} = n$, $\lambda = k$, and $\boldsymbol{B} = 0$, so the symmetric functions are then expressed in $n$ and $k$ alone, without the help of other quantities.

\leavevmode \Pg{30:210} Using \emph{Lagrange}'s theorem on the inversion of series, we can give equation (10.) several other forms.

V. If $n$ is prime, we can put in (9.) all $n+1$ values of $\lambda$ in its place, and the corresponding values in place of $\boldsymbol{N}$. If we then sum both sides over all these values of $\lambda$ and $\boldsymbol{N}$, on the left we get the analogous series for multiplication, which in turn can be found directly from (9.) by putting $\lambda = k$, $\boldsymbol{N} = n$. If we further take $t = 0$ and $u = 0$, we have functions of $k$ alone on the left, while on the right we have symmetric combinations of $\lambda$ and $\boldsymbol{N}$. In this way we can express infinitely many symmetric combinations of the transformed moduli and their corresponding multipliers in terms of $k$. But we do not get the coefficients of the modular equation from this, because it is very difficult to separate the values of $\boldsymbol{N}$ from those of $\lambda$.

On the other hand, we can eliminate all the coefficients from \emph{Newton}'s formulas and form any number of equations containing only power sums and no coefficients. Suppose we have formed $\nu$ such equations, where we must take $\nu > 3$. Now substitute into these $\nu$ equations the values of the power sums of the roots of the equation $\boldsymbol{U} = 0$, which follow from (10.) if we put $y = 0$ on the right after differentiating. Besides $k$, the $\nu$ equations then contain the three quantities $\lambda$, $\boldsymbol{N}$, and $\boldsymbol{B}$. If we eliminate $\boldsymbol{N}$ and $\boldsymbol{B}$ from them, the greatest common divisor of the resulting $\nu - 2$ equations is the modular equation. The greatest common divisor of the $\nu - 2$ equations that come from eliminating $\lambda$ and $\boldsymbol{B}$ is the equation between $\boldsymbol{N}$ and $k$, and the greatest common divisor of those that come from eliminating $\lambda$ and $\boldsymbol{N}$ is an equation between $\boldsymbol{B}$ and $k$.

We admit that this method of finding the modular equation still needs a good deal of work if it is not to prove futile for a \emph{general} $n$.

\Closing{October 1845.}

\par\Needspace{18\baselineskip}%
\Paper{E31}{}{Contributions to the theory of elliptic functions. II. A new proof of the addition formulas}{}{}{Journal für die reine und angewandte Mathematik 30 (1846), pp.~211--214 (\emph{Mathematische Werke}, no.~28b)}{Crelle 30 (1846)}{Contributions to the theory of elliptic functions. II. A new proof of the addition formulas}%
\leavevmode \Pg{30:211} Proofs of the addition formulas for elliptic functions must always be heuristic: for formulas whose correctness we can check a posteriori by direct substitution, there can be no question of verification. Their heuristic nature gives these proofs the advantage that they enrich mathematics with methods that can be useful beyond the immediate purpose. So although the proofs given long ago by other mathematicians may be taken to have settled the matter entirely, the following new treatment of it, for the sake of the method, may not seem altogether superfluous.

Here is how to derive the addition formulas for sines. If we define $x = \sin t$ as the function of $t$ that vanishes along with $t$ and satisfies the differential equation $\frac{\partial x}{\partial t} = \sqrt{(1 - x^2)}$, we have
\[ \frac{\partial^2 x}{\partial t^2} = -x, \qquad \frac{\partial^3 x}{\partial t^3} = -\sqrt{(1 - x^2)}, \quad \text{etc.,} \]
so that the even-order derivatives of $x$ with respect to $t$ have the values $= \pm x$ and the odd-order derivatives the values $= \pm\sqrt{(1 - x^2)}$. Now by \emph{Taylor}'s theorem, if we put $y = \sin u$, $\sin(t + u)$ equals a series of the form
\[ \alpha y + \beta \frac{\partial y}{\partial u} + \gamma \frac{\partial^2 y}{\partial u^2} + \delta \frac{\partial^3 y}{\partial u^3} + \mathrm{etc.}, \]
where the coefficients depend only on $t$. We can collect all the terms with even-order derivatives of $y$ with respect to $u$ into one term of the form $\boldsymbol{A}y$, and all those with odd-order derivatives into one term of the form $\boldsymbol{B}\sqrt{(1 - y^2)}$, giving
\[ \sin(t + u) = \boldsymbol{A}y + \boldsymbol{B}\sqrt{(1 - y^2)}, \]
where $\boldsymbol{A}$ and $\boldsymbol{B}$ depend only on $t$. Differentiating this equation on both sides with respect to $u$ gives
\[ \frac{\partial \sin(t + u)}{\partial u} = \boldsymbol{A}\sqrt{(1 - y^2)} - \boldsymbol{B}y. \]
Finally, to find $\boldsymbol{A}$ and $\boldsymbol{B}$, put $u = 0$ in both equations, bearing in mind that for $u = 0$ we have $y = 0$, $\sqrt{(1 - y^2)} = 1$, \Pg{30:212} $\sin(t+u) = \sin t = x$, and $\frac{\partial \sin(t+u)}{\partial u} = \frac{\partial x}{\partial t} = \sqrt{(1-x^2)}$. We get $\boldsymbol{B} = x$ and $\boldsymbol{A} = \sqrt{(1-x^2)}$, so finally
\[ \sin(t+u) = x\sqrt{(1-y^2)} + y\sqrt{(1-x^2)}, \]
where $x = \sin t$, $y = \sin u$.

In what follows we shall apply a similar method to elliptic functions.

We define the elliptic function $x = \varphi(t)$, which vanishes along with $t$, by the differential equation
\[ \frac{\partial x}{\partial t} = \varDelta x = \sqrt{(1 - \alpha x^2 + x^4)}. \tag*{(1.)} \]
This form goes over at once into the usual one if we take $\alpha = k + \frac{1}{k}$ and put $x\sqrt{k}$ and $t\sqrt{k}$ in place of $x$ and $t$, respectively. --- Differentiating equation (1.) with respect to $t$ gives
\[ \frac{\partial^2 x}{\partial t^2} = \frac{\partial \varDelta(x)}{\partial t} = -\alpha x + 2x^3. \]
Let $\boldsymbol{F}$ be any function of $x$; then
\begin{gather*}
\frac{\partial^2 \boldsymbol{F}}{\partial t^2} = \frac{\partial^2 \boldsymbol{F}}{\partial x^2}\left(\frac{\partial x}{\partial t}\right)^2 + \frac{\partial \boldsymbol{F}}{\partial x}\,\frac{\partial^2 x}{\partial t^2}, \quad \text{i.e.} \\
\frac{\partial^2 \boldsymbol{F}}{\partial t^2} = (1 - \alpha x^2 + x^4)\frac{\partial^2 \boldsymbol{F}}{\partial x^2} + (-\alpha x + 2x^3)\frac{\partial \boldsymbol{F}}{\partial x}. \tag*{(2.)}
\end{gather*}

If $\boldsymbol{F}$ is a \emph{polynomial} in $x$, formula (2.) shows that $\frac{\partial^2 \boldsymbol{F}}{\partial t^2}$ is also a polynomial in $x$, of degree 2 higher than that of $\boldsymbol{F}$; and this new polynomial is even or odd along with $\boldsymbol{F}$. Now $\frac{\partial^2 x}{\partial t^2}$ is a polynomial in $x$, so each even-order derivative of $x$ with respect to $t$ also equals a polynomial in $x$, and that polynomial contains only odd powers of $x$. Each odd-order derivative of $x$ with respect to $t$, on the other hand, is the product of an even polynomial in $x$ and $\varDelta(x)$. Of course the same relations hold between $y$ and $u$ if we put $\varphi(u) = y$, so that $\frac{\partial^{2\mu} y}{\partial u^{2\mu}} = \boldsymbol{P}$, $\frac{\partial^{2\mu+1} y}{\partial u^{2\mu+1}} = \boldsymbol{Q}\varDelta(y)$, where $\boldsymbol{P}$ is an odd polynomial in $y$ and $\boldsymbol{Q}$ an even one.

By \emph{Taylor}'s theorem we may assume the following expansion:
\[ \varphi(t+u) = \alpha y + \beta\frac{\partial y}{\partial u} + \gamma\frac{\partial^2 y}{\partial u^2} + \delta\frac{\partial^3 y}{\partial u^3} + \mathrm{etc.}, \]
\Pg{30:213} whose coefficients depend only on $t$, that is, on $x$. In view of what we have just noted about the derivatives of $y$ with respect to $u$, we can give this expansion the form
\[ \varphi(t+u) = \boldsymbol{U}+\boldsymbol{V}\varDelta(y). \]
$\boldsymbol{U}$ and $\boldsymbol{V}$ are series in integral powers of $y$: $\boldsymbol{U}$ contains only odd powers of $y$, and $\boldsymbol{V}$ only even ones. Clearly we also have
\begin{gather*}
\varphi(t-u) = -\boldsymbol{U}+\boldsymbol{V}\varDelta(y), \quad \mathrm{hence} \\
\varphi(t+u)+\varphi(t-u) = 2\boldsymbol{V}\varDelta(y).
\end{gather*}

Write $\varphi(t+u)+\varphi(t-u) = 2\boldsymbol{W}$ for short. We can then put
\[ \boldsymbol{W} = \EISsum_{\mu=0}^{\mu=\infty}\boldsymbol{C}_\mu y^{2\mu}\varDelta(y). \tag*{(3.)} \]
It follows, on differentiating both sides with respect to $u$, that
\begin{align*}
\frac{\partial\boldsymbol{W}}{\partial u} &= \EISsum\boldsymbol{C}_\mu\{2\mu y^{2\mu-1}(1-\alpha y^2+y^4)+y^{2\mu}(-\alpha y+2y^3)\} \\
&= \EISsum 2\mu\boldsymbol{C}_\mu y^{2\mu-1}-\EISsum(2\mu+1)\alpha\boldsymbol{C}_\mu y^{2\mu+1}+\EISsum(2\mu+2)\boldsymbol{C}_\mu y^{2\mu+3} \\
&= \EISsum\{(2\mu+2)\boldsymbol{C}_{\mu+1}-(2\mu+1)\alpha\boldsymbol{C}_\mu+2\mu\boldsymbol{C}_{\mu-1}\}y^{2\mu+1}.
\end{align*}
Differentiating once more with respect to $u$ gives
\[ \frac{\partial^2\boldsymbol{W}}{\partial u^2} = \EISsum\{(2\mu+1)(2\mu+2)\boldsymbol{C}_{\mu+1}-(2\mu+1)^2\alpha\boldsymbol{C}_\mu+2\mu(2\mu+1)\boldsymbol{C}_{\mu-1}\}y^{2\mu}\varDelta(y). \]
On the other hand, clearly
\[ \frac{\partial^2\boldsymbol{W}}{\partial u^2} = \frac{\partial^2\boldsymbol{W}}{\partial t^2}, \qquad \mathrm{hence} \qquad \frac{\partial^2\boldsymbol{W}}{\partial u^2} = \EISsum\frac{\partial^2\boldsymbol{C}_\mu}{\partial t^2}y^{2\mu}\varDelta(y). \]
Comparing these two series for $\frac{\partial^2\boldsymbol{W}}{\partial u^2}$ gives the recurrence formula
\[ (2\mu+1)(2\mu+2)\boldsymbol{C}_{\mu+1} = (2\mu+1)^2\alpha\boldsymbol{C}_\mu-2\mu(2\mu+1)\boldsymbol{C}_{\mu-1}+\frac{\partial^2\boldsymbol{C}_\mu\Sic{196}}{\partial t^2}. \tag*{(4.)} \]
This formula lets us compute the second coefficient of the series $\boldsymbol{W}$ from the first, and each later one from the two preceding ones. To find the first coefficient $\boldsymbol{C}_0$, put $u = 0$; all terms of the series for $\boldsymbol{W}$ then vanish except the first, $\varDelta(y)$ becomes $= 1$, and $\boldsymbol{W} = \frac{1}{2}(\varphi(t)+\varphi(t)) = x$, so we get
\[ \boldsymbol{C}_0 = x. \]

Finally, putting $\boldsymbol{F} = x^{2\mu+1}$ in (2.) gives
\begin{align*}
\frac{\partial^2(x^{2\mu+1})}{\partial t^2} &= 2\mu(2\mu+1)x^{2\mu-1}(1-\alpha x^2+x^4)+(2\mu+1)x^{2\mu}(-\alpha x+2x^3) \\
&= 2\mu(2\mu+1)x^{2\mu-1}-(2\mu+1)^2\alpha x^{2\mu+1}+(2\mu+1)(2\mu+2)x^{2\mu+3},
\end{align*}
and hence
\[ (2\mu+1)(2\mu+2)x^{2\mu+3} = (2\mu+1)^2\alpha x^{2\mu+1}-2\mu(2\mu+1)x^{2\mu-1}+\frac{\partial^2(x^{2\mu+1})}{\partial t^2}. \tag*{(5.)} \]

\leavevmode \Pg{30:214} Comparing this formula with (4.) and recalling that $\boldsymbol{C}_0 = x$, we get
\[ \boldsymbol{C}_1 = x^3, \quad \boldsymbol{C}_2 = x^5, \quad \text{etc.}, \]
and in general
\[ \boldsymbol{C}_\mu = x^{2\mu+1}, \]
so that
\[ \boldsymbol{W} = x\varDelta(y) + x^3y^2\varDelta(y) + x^5y^4\varDelta(y) + \mathrm{etc.} = \frac{x\varDelta(y)}{1-x^2y^2}, \quad \text{i.e.} \]

\[ \tag*{(6.)} \varphi(t+u) + \varphi(t-u) = \frac{2x\varDelta(y)}{1-x^2y^2}. \]
If we interchange $t$ and $u$, $\varphi(t+u)$ is unchanged and $\varphi(t-u)$ goes over into $\varphi(u-t) = -\varphi(t-u)$, so we also get
\[ \tag*{(7.)} \varphi(t+u) - \varphi(t-u) = \frac{2y\varDelta(x)}{1-x^2y^2}. \]
Adding and subtracting (6.) and (7.) gives
\[ \tag*{(8.)} \left\{\begin{array}{l} \varphi(t+u) = \dfrac{x\varDelta(y)+y\varDelta(x)}{1-x^2y^2}, \\[2ex] \varphi(t-u) = \dfrac{x\varDelta(y)-y\varDelta(x)}{1-x^2y^2}. \end{array}\right. \]
These are the formulas we wanted. They take their usual form if, as we have already noted, we put $\varphi(t) = \sqrt{k}\cdot\mathrm{sin\,am}\left(\frac{t}{\sqrt{k}}\right)$.

\par\Needspace{18\baselineskip}%
\Paper{E32}{4}{Contributions to the theory of elliptic functions. III. Further remarks on the transformation formulas}{By Dr. phil. G. Eisenstein of Berlin.}{Continuation of the paper No.~14 in volume 30, issue 3.}{Journal für die reine und angewandte Mathematik 32 (1846), pp.~59--70 (\emph{Mathematische Werke}, no.~28c)}{Crelle 32 (1846)}{Contributions to the theory of elliptic functions. III. Further remarks on the transformation formulas}%
\leavevmode \Pg{32:59} At the end of No.~I of these Contributions, I gave a simple method for computing the symmetric functions of the roots of the equations that arise in transformation and multiplication, and from these the coefficients of the numerator and denominator of the transformation formulas. In the same issue of \emph{Crelle}'s journal in which those formulas appeared, \emph{Jacobi} shows that they can also be derived from the theorems by which this famous mathematician expressed the numerator and denominator of the transformation formulas in terms of a new transcendental function $\varOmega$. But to prove those theorems of \emph{Jacobi}'s one needs the full analytic representation of the transformation formulas, which in turn rests on the periodicity of elliptic functions, as well as knowledge of the addition theorem. In my treatment, by contrast, everything is derived directly from the differential equation alone. Here I want to give another, exceedingly simple method for doing the same thing, finding the symmetric functions in question. Its advantage is that it applies not just to the canonical form but just as easily to the most general elliptic forms.

Let
\begin{gather*}
\varphi(x) = \boldsymbol{A} + \boldsymbol{B}x + \boldsymbol{C}x^2 + \boldsymbol{D}x^3 + \boldsymbol{E}x^4,\\
\psi(y) = \mathfrak{A} + \mathfrak{B}y + \mathfrak{C}y^2 + \mathfrak{D}y^3 + \mathfrak{E}y^4
\end{gather*}
be polynomials of the fourth degree in $x$ and $y$, respectively, and let $y$ be a rational function of $x$,
\[ y = \frac{\boldsymbol{U}(x)}{\boldsymbol{V}(x)}, \]
satisfying the differential equation
\[ \frac{\partial y}{\sqrt{\psi(y)}} = \frac{\partial x}{\sqrt{\varphi(x)}}. \tag*{(1.)} \]
\Pg{32:60} For simplicity, suppose the numerator $\boldsymbol{U}(x)$ is of degree $n$ and the denominator $\boldsymbol{V}(x)$ of degree $n-1$.

If we put
\[ \boldsymbol{U}(x) = (x-\alpha_1)(x-\alpha_2)\EISdots{4}(x-\alpha_n) = \EISprod(x-\alpha), \]
then, since $\boldsymbol{V}(x)$ is assumed to be of lower degree than $\boldsymbol{U}(x)$, the familiar theory of decomposition into partial fractions gives
\begin{gather*}
\tag*{(2.)} \frac{1}{y} = \frac{\boldsymbol{V}(x)}{\boldsymbol{U}(x)} = \EISsum\frac{\boldsymbol{V}(\alpha)}{\boldsymbol{U}'(\alpha)(x-\alpha)} \quad \mathrm{and} \\
\tag*{(2'.)} \frac{1}{y^2} = \left(\frac{\boldsymbol{V}(x)}{\boldsymbol{U}(x)}\right)^2 = \EISsum\frac{\boldsymbol{V}(\alpha)^2}{\boldsymbol{U}'(\alpha)^2(x-\alpha)^2} + \EISsum\frac{\boldsymbol{V}(\alpha)[2\boldsymbol{V}'(\alpha)\boldsymbol{U}'(\alpha) - \boldsymbol{V}(\alpha)\boldsymbol{U}''(\alpha)]}{\boldsymbol{U}'(\alpha)^3(x-\alpha)},
\end{gather*}
where the summation on the right extends over all values of $\alpha$, and the primes indicate differentiation. This formula requires all the roots $\alpha$ of the equation $\boldsymbol{U} = 0$ to be distinct. That has to be the case here, since otherwise, as is easy to show, $\boldsymbol{U}$ and $\boldsymbol{V}$ would have a common divisor. As for these roots $\alpha$, we assume nothing about them to be known, and they enter only as intermediate quantities in the calculation.

The values of $\frac{\boldsymbol{V}}{\boldsymbol{U}'}$ and $\frac{\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'')}{\boldsymbol{U}'^3}$ at $x = \alpha$ can be found from the differential equation (1.) as follows. Substituting $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ puts it in the form
\begin{gather*}
\frac{\boldsymbol{V}\boldsymbol{U}' - \boldsymbol{U}\boldsymbol{V}'}{\boldsymbol{V}^2\sqrt{(\psi(y))}} = \frac{1}{\sqrt{(\varphi(x))}}, \quad \mathrm{or} \\
\tag*{(3.)} \varphi(x)(\boldsymbol{V}\boldsymbol{U}' - \boldsymbol{U}\boldsymbol{V}')^2 = \psi(y)\boldsymbol{V}^4.
\end{gather*}
Differentiating this equation (3.) with respect to $x$ and writing $\boldsymbol{V}\boldsymbol{U}' - \boldsymbol{U}\boldsymbol{V}' = \boldsymbol{T}$ for short gives
\[ \tag*{(4.)} \varphi'(x)\boldsymbol{T}^2 + 2\varphi(x)\boldsymbol{T}\boldsymbol{T}' = \psi'(y)\boldsymbol{T}\boldsymbol{V}^2 + 4\psi(y)\boldsymbol{V}^3\boldsymbol{V}'. \]
Now put $x = \alpha$ in equations (3.) and (4.), so that $y = 0$, $\boldsymbol{U} = 0$. Then $\boldsymbol{T} = \boldsymbol{V}\boldsymbol{U}'$, $\boldsymbol{T}' = \boldsymbol{V}\boldsymbol{U}'' - \boldsymbol{U}\boldsymbol{V}'' = \boldsymbol{V}\boldsymbol{U}''$, and from (3.) we get
\begin{gather*}
\varphi(\alpha)\boldsymbol{U}'^2 = \psi(0)\boldsymbol{V}^2 \quad \mathrm{and\ from}\ (4.) \\
\varphi'(\alpha)\boldsymbol{U}'^2 + 2\varphi(\alpha)\boldsymbol{U}'\boldsymbol{U}'' = \psi'(0)\boldsymbol{V}\boldsymbol{U}' + 4\psi(0)\boldsymbol{V}\boldsymbol{V}'.
\end{gather*}
Multiply this last equation by $\boldsymbol{U}'$, and from the preceding equation put $\psi(0)\boldsymbol{V}^2$ in place of $\varphi(\alpha)\boldsymbol{U}'^2$. This gives
\begin{align*}
\varphi'(\alpha)\boldsymbol{U}'^3 + 2\psi(0)\boldsymbol{V}^2\boldsymbol{U}'' &= \psi'(0)\boldsymbol{V}\boldsymbol{U}'^2 + 4\psi(0)\boldsymbol{V}\boldsymbol{V}'\boldsymbol{U}' \\
&= \psi'(0)\frac{\sqrt{(\varphi(\alpha))}}{\sqrt{(\psi(0))}}\boldsymbol{U}'^3 + 4\psi(0)\boldsymbol{V}\boldsymbol{V}'\boldsymbol{U}', \quad \mathrm{or}
\end{align*}

\[ 2\psi(0)\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'') = \boldsymbol{U}'^3\left(\varphi'(\alpha) - \psi'(0)\frac{\sqrt{(\varphi(\alpha))}}{\sqrt{(\psi(0))}}\right). \]
\Pg{32:61} We thus find
\begin{gather*}
\frac{\boldsymbol{V}}{\boldsymbol{U}'} = \frac{\sqrt{(\varphi(\alpha))}}{\sqrt{(\psi(0))}} = \frac{\sqrt{(\varphi(\alpha))}}{\sqrt{\mathfrak{A}}}, \qquad \frac{\boldsymbol{V}^2}{\boldsymbol{U}'^2} = \frac{\varphi(\alpha)}{\psi(0)} = \frac{\varphi(\alpha)}{\mathfrak{A}}, \\
\frac{\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'')}{\boldsymbol{U}'^3} = \frac{\varphi'(\alpha)}{2\psi(0)} - \frac{\psi'(0)}{2\psi(0)} \cdot \frac{\sqrt{(\varphi(\alpha))}}{\sqrt{(\psi(0))}} = \frac{\varphi'(\alpha)}{2\mathfrak{A}} - \frac{\mathfrak{B}}{2\mathfrak{A}} \cdot \frac{\sqrt{(\varphi(\alpha))}}{\sqrt{\mathfrak{A}}}
\end{gather*}
at $x = \alpha$. Putting these values into the right-hand sides of (2.) and (2$'$.) gives
\begin{gather*}
\frac{1}{y} = \frac{1}{\sqrt{\mathfrak{A}}} \EISsum \frac{\sqrt{(\varphi(\alpha))}}{x - \alpha}. \tag*{(5.)} \\
\frac{1}{y^2} = \frac{1}{\mathfrak{A}} \EISsum \frac{\varphi(\alpha)}{(x - \alpha)^2} + \frac{1}{2\mathfrak{A}} \EISsum \frac{\varphi'(\alpha)}{x - \alpha} - \frac{\mathfrak{B}}{2\mathfrak{A}\sqrt{\mathfrak{A}}} \EISsum \frac{\sqrt{(\varphi(\alpha))}}{x - \alpha}, \tag*{(6.)}
\end{gather*}
and combining these two equations gives further
\begin{gather*}
\frac{1}{y^2} + \frac{\mathfrak{B}}{2\mathfrak{A}} \cdot \frac{1}{y} = \frac{1}{\mathfrak{A}} \EISsum \frac{\varphi(\alpha)}{(x - \alpha)^2} + \frac{1}{2\mathfrak{A}} \EISsum \frac{\varphi'(\alpha)}{x - \alpha}, \\
\frac{2\mathfrak{A}}{y^2} + \frac{\mathfrak{B}}{y} = 2 \EISsum \frac{\varphi(\alpha)}{(x - \alpha)^2} + \EISsum \frac{\varphi'(\alpha)}{x - \alpha}. \tag*{(7.)}
\end{gather*}

If we now expand $\frac{1}{(x - \alpha)^2}$ and $\frac{1}{x - \alpha}$ in ascending powers of $\frac{1}{x}$,
\begin{gather*}
\frac{1}{(x - \alpha)^2} = \frac{1}{x^2} + \frac{2\alpha}{x^3} + \frac{3\alpha^2}{x^4} + \frac{4\alpha^3}{x^5} + \EISdots{4}, \\
\frac{1}{x - \alpha} = \frac{1}{x} + \frac{\alpha}{x^2} + \frac{\alpha^2}{x^3} + \frac{\alpha^3}{x^4} + \frac{\alpha^4}{x^5} + \EISdots{4},
\end{gather*}
then the coefficient of $\frac{1}{x^{\mu+1}}$ on the right of (7.) is $2\mu \EISsum \alpha^{\mu-1} \varphi(\alpha) + \EISsum \alpha^{\mu} \varphi'(\alpha)$, where $\mu$ can take the values 0, 1, 2, 3, and so on to infinity. Thus, by (7.),
\[ 2\mu \EISsum \alpha^{\mu-1} \varphi(\alpha) + \EISsum \alpha^{\mu} \varphi'(\alpha) \]
$=$ the coefficient of $\frac{1}{x^{\mu+1}}$ in the expansion of
\[ \frac{2\mathfrak{A}}{y^2} + \frac{\mathfrak{B}}{y}. \]

It is quite an elementary problem to expand $\frac{2\mathfrak{A}}{y^2} + \frac{\mathfrak{B}}{y}$ in powers of $\frac{1}{x}$; the expansion can be derived from differential equation (1.) by the method of undetermined coefficients. If, then, we put
\[ \frac{2\mathfrak{A}}{y^2} + \frac{\mathfrak{B}}{y} = \frac{a_0}{x} + \frac{a_1}{x^2} + \frac{a_2}{x^3} + \mathrm{in\ inf.}, \tag*{(8.)} \]
we have the following series of equations: \Pg{32:62}
\begin{align*}
\boldsymbol{B}n + 2\boldsymbol{C}\boldsymbol{S}_1 + 3\boldsymbol{D}\boldsymbol{S}_2 + 4\boldsymbol{E}\boldsymbol{S}_3 &= a_0, \\
2\boldsymbol{A}n + 3\boldsymbol{B}\boldsymbol{S}_1 + 4\boldsymbol{C}\boldsymbol{S}_2 + 5\boldsymbol{D}\boldsymbol{S}_3 + 6\boldsymbol{E}\boldsymbol{S}_4 &= a_1, \\
4\boldsymbol{A}\boldsymbol{S}_1 + 5\boldsymbol{B}\boldsymbol{S}_2 + 6\boldsymbol{C}\boldsymbol{S}_3 + 7\boldsymbol{D}\boldsymbol{S}_4 + 8\boldsymbol{E}\boldsymbol{S}_5 &= a_2, \\
6\boldsymbol{A}\boldsymbol{S}_2 + 7\boldsymbol{B}\boldsymbol{S}_3 + 8\boldsymbol{C}\boldsymbol{S}_4 + 9\boldsymbol{D}\boldsymbol{S}_5 + 10\boldsymbol{E}\boldsymbol{S}_6 &= a_3, \\
\EISdotline,
\end{align*}
and in general
\begin{gather*}
2\mu\boldsymbol{A}\boldsymbol{S}_{\mu-1} + (2\mu+1)\boldsymbol{B}\boldsymbol{S}_{\mu} + (2\mu+2)\boldsymbol{C}\boldsymbol{S}_{\mu+1} + (2\mu+3)\boldsymbol{D}\boldsymbol{S}_{\mu+2} + (2\mu+4)\boldsymbol{E}\boldsymbol{S}_{\mu+3} \tag*{(9.)} \\
= a_{\mu},
\end{gather*}
where for short we have put $\EISsum\alpha^{\mu} = \boldsymbol{S}_{\mu}$; $\boldsymbol{S}_0$ is $= n$. With these equations we can express $\boldsymbol{S}_3$, $\boldsymbol{S}_4$, $\boldsymbol{S}_5$, etc. to infinity, one after another, in terms of the expansion coefficients $a_0$, $a_1$, etc., which can be taken as known, and of $\boldsymbol{S}_1$ and $\boldsymbol{S}_2$. The expansion coefficients just mentioned are algebraic combinations of $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$, $\boldsymbol{E}$, $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$, $\mathfrak{D}$, $\mathfrak{E}$ alone. As for $\boldsymbol{S}_1$ and $\boldsymbol{S}_2$, they remain undetermined and \emph{can be taken as the two arbitrary quantities in the problem.}

In this way we can find all the power sums of the roots of the equation $\boldsymbol{U} = 0$, and from these we can in turn derive all the other symmetric combinations of the roots, in particular, by \emph{Newton}'s formulas, the \emph{coefficients} of the polynomial $\boldsymbol{U}(x)$. Knowing the power sums through $\boldsymbol{S}_{\mu}$ is enough to determine the first $\mu$ coefficients of $\boldsymbol{U}(x)$, starting from the highest power. But a finite number of equations is enough to find all the coefficients of $\boldsymbol{U}(x)$, and there are infinitely many equations (9.), so we can use a further set of them to express the coefficients of $\psi(y)$ in terms of those of $\varphi(x)$. Once this has been done, all the remaining equations (9.) must hold \emph{identically}, on to infinity. This last circumstance might lead to remarkable consequences if one could get further into the nature of these equations. Here it may be enough to commend the matter to the attention of mathematicians. --- Once we have found $\boldsymbol{U}(x)$, we can derive $\boldsymbol{V}(x)$ from it by the equation
\[
\boldsymbol{V}(x) = \frac{\boldsymbol{U}(x)}{y};
\]
we can also find $\boldsymbol{V}(x)$ on its own by the following method, if we put $\frac{1}{y}$ in place of $y$.

\leavevmode \Pg{32:63} If we take the denominator of $y$ to be not of degree $n-1$, as before, but of degree $n$ or $n+1$, we can write
\[
y = \frac{\boldsymbol{U}(x)}{\boldsymbol{V}(x)+(p+qx)\,\boldsymbol{U}(x)},
\]
where $p$ and $q$ are constants and, as before, $\boldsymbol{U}(x)$ and $\boldsymbol{V}(x)$ are of degrees $n$ and $n-1$, respectively. We then have
\[
\frac{1}{y} = p+qx+\frac{\boldsymbol{V}(x)}{\boldsymbol{U}(x)}.
\]
The decomposition of $\frac{\boldsymbol{V}}{\boldsymbol{U}}$ and $\frac{\boldsymbol{V}^2}{\boldsymbol{U}^2}$ into partial fractions stays the same as before, so all we have to do in equation (7.) is put
\[
\frac{1}{y}-p-qx \;\text{ in place of }\; \frac{1}{y};
\]
in other words, when using equation (7.) in this more general case, we must allow only negative powers of $x$ in the expansion of $\frac{1}{y}$.

\EISrule

These considerations can be made simpler and more general, as follows.

Let $\boldsymbol{P}=0$ be any algebraic integral of a differential equation of the form (1.). We may assume, without loss of generality, that the function $\boldsymbol{P}$ of the two variables $x$ and $y$ is a polynomial of degree $n$ in $x$, with unity as the coefficient of $x^n$. If we denote by
\[
x_1,\; x_2,\; x_3,\; \EISdots{4}\; x_n
\]
the $n$ roots of the equation $\boldsymbol{P}=0$, which are to be treated as so many functions of $y$, then for every value of $x$ and $y$ we have
\begin{gather*}
\boldsymbol{P} = (x-x_1)(x-x_2)\EISdots{4}(x-x_n) = \EISprod_{\mu=1}^{\mu=n}(x-x_\mu),\\
\log\boldsymbol{P} = \EISsum_{\mu=1}^{\mu=n}\log(x-x_\mu),
\end{gather*}
and if we differentiate this equation on both sides with respect to $y$, holding $x$ constant, we have
\begin{gather*}
\left(\frac{\partial\log\boldsymbol{P}}{\partial y}\right) = \EISsum\frac{\partial x_\mu}{\partial y}\cdot\frac{1}{x_\mu-x}, \tag*{(\textit{a}.)}\\
\left(\frac{\partial^2\log\boldsymbol{P}}{\partial y^2}\right) = \EISsum\frac{\partial^2 x_\mu}{\partial y^2}\cdot\frac{1}{x_\mu-x}-\EISsum\left(\frac{\partial x_\mu}{\partial y}\right)^2\frac{1}{(x_\mu-x)^2}. \tag*{(\textit{b}.)}
\end{gather*}
\Pg{32:64} By (1.), for $x = x_\mu$ we have
\begin{align*}
\frac{\partial x}{\partial y} &= \frac{\sqrt{(\varphi(x))}}{\sqrt{(\psi(y))}},\\
\frac{\partial^2 x}{\partial y^2} &= -\frac{\sqrt{(\varphi(x))}}{\sqrt{(\psi(y))}}\cdot\frac{\psi'(y)}{2\psi(y)} + \frac{\varphi'(x)}{2\sqrt{(\varphi(x))}\sqrt{(\psi(y))}}\cdot\frac{\partial x}{\partial y}\\
&= -\frac{\sqrt{(\varphi(x))}}{\sqrt{(\psi(y))}}\cdot\frac{\psi'(y)}{2\psi(y)} + \frac{\varphi'(x)}{2\psi(y)}.
\end{align*}
Substituting the resulting values of $\frac{\partial x_\mu}{\partial y}$ and $\frac{\partial^2 x_\mu}{\partial y^2}$ in (\emph{a}.) and (\emph{b}.) gives
\begin{align*}
\left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) &= \frac{1}{\sqrt{(\psi(y))}}\EISsum\frac{\sqrt{(\varphi(x_\mu))}}{x_\mu - x}, \tag*{(\textit{c}.)}\\
\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) &= \frac{1}{2\psi(y)}\EISsum\frac{\varphi'(x_\mu)}{x_\mu - x} - \frac{1}{\sqrt{(\psi(y))}}\cdot\frac{\psi'(y)}{2\psi(y)}\EISsum\frac{\sqrt{(\varphi(x_\mu))}}{x_\mu - x} \tag*{(\textit{d}.)}\\
&\phantom{=}\; - \frac{1}{\psi(y)}\EISsum\frac{\varphi(x_\mu)}{(x_\mu - x)^2},
\end{align*}
and combining these two equations gives
\[ 2\psi(y)\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) + \psi'(y)\left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) = \EISsum\frac{\varphi'(x_\mu)}{x_\mu - x} - 2\EISsum\frac{\varphi(x_\mu)}{(x_\mu - x)^2}. \tag*{(\textit{e}.)} \]
In the special case $\boldsymbol{P} = \boldsymbol{U} - \boldsymbol{V}y$, where $\boldsymbol{U}$ and $\boldsymbol{V}$ are polynomials in $x$ of degrees $n$ and $n - 1$, respectively, we have
\[ \left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) = \frac{-\boldsymbol{V}}{\boldsymbol{U} - \boldsymbol{V}y}, \qquad \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) = \frac{-\boldsymbol{V}^2}{(\boldsymbol{U} - \boldsymbol{V}y)^2}, \]
and (\emph{e}.) becomes
\[ 2\psi(y)\left(\frac{\boldsymbol{V}}{\boldsymbol{U} - \boldsymbol{V}y}\right)^2 + \psi'(y)\frac{\boldsymbol{V}}{\boldsymbol{U} - \boldsymbol{V}y} = 2\EISsum\frac{\varphi(x_\mu)}{(x_\mu - x)^2} - \EISsum\frac{\varphi'(x_\mu)}{x_\mu - x}. \]
For $y = 0$ this gives equation (7.).

We can now transform the right-hand side of equation (\emph{e}.) as follows. By \emph{Taylor}'s theorem,
\begin{gather*}
\varphi(x_\mu) = \\
\varphi(x) + \varphi'(x)(x_\mu - x) + \frac{1}{2}\varphi''(x)(x_\mu - x)^2 + \frac{1}{6}\varphi'''(x)(x_\mu - x)^3 + \frac{1}{24}\varphi^{\mathrm{IV}}(x)(x_\mu - x)^4,\\
\varphi'(x_\mu) = \\
\varphi'(x) + \varphi''(x)(x_\mu - x) + \frac{1}{2}\varphi'''(x)(x_\mu - x)^2 + \frac{1}{6}\varphi^{\mathrm{IV}}(x)(x_\mu - x)^3,
\end{gather*}
since the derivatives of $\varphi(x)$ above the fourth vanish. It now follows that
\begin{gather*}
\frac{\varphi'(x_\mu)}{x_\mu - x} - 2\frac{\varphi(x_\mu)}{(x_\mu - x)^2} = \\
\frac{-2\varphi(x)}{(x_\mu - x)^2} - \frac{\varphi'(x)}{x_\mu - x} + \frac{1}{6}\varphi'''(x)(x_\mu - x) + \frac{1}{12}\varphi^{\mathrm{IV}}(x)(x_\mu - x)^2.
\end{gather*}
\Pg{32:65} If we put in turn the $n$ values of $x_\mu$ here and sum, we get, in combination with (\emph{e}.),
\begin{align*}
2\psi(y)\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) + \psi'(y)\left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) = -2\varphi(x) \EISsum \frac{1}{(x_\mu - x)^2} &- \varphi'(x) \EISsum \frac{1}{x_\mu - x} \tag*{(\textit{f}.)} \\
&+ \frac{1}{6}\varphi'''(x)(\boldsymbol{X}_1 - nx) \\
&+ \frac{1}{12}\varphi^{\mathrm{IV}}(x)(\boldsymbol{X}_2 - 2\boldsymbol{X}_1 x + nx^2).
\end{align*}
For short we have put
\[ x_1 + x_2 + x_3 + \EISdots{4} + x_n = \boldsymbol{X}_1, \qquad x_1^2 + x_2^2 + x_3^2 + \EISdots{4} + x_n^2 = \boldsymbol{X}_2; \]
also, $\frac{1}{6}\varphi'''(x) = \boldsymbol{D} + 4\boldsymbol{E}x$, $\frac{1}{12}\varphi^{\mathrm{IV}}(x) = 2\boldsymbol{E}$, so the polynomial in $x$ that appears as an extra term on the right in (\emph{f}.), and which I denote by $\varrho$, can also be written as follows:
\begin{align*}
\varrho &= (\boldsymbol{D} + 4\boldsymbol{E}x)(\boldsymbol{X}_1 - nx) + 2\boldsymbol{E}(\boldsymbol{X}_2 - 2\boldsymbol{X}_1 x + nx^2) \\
&= \boldsymbol{D}\boldsymbol{X}_1 + 2\boldsymbol{E}\boldsymbol{X}_2 - n(\boldsymbol{D}x + 2\boldsymbol{E}x^2) = \boldsymbol{D}\EISsum(x_\mu - x) + 2\boldsymbol{E}\EISsum(x_\mu^2 - x^2).
\end{align*}

On the other hand, differentiating $\log \boldsymbol{P} = \EISsum \log(x - x_\mu)$ with respect to $x$, holding $y$ constant, gives
\[ \frac{\partial \log \boldsymbol{P}}{\partial x} = \EISsum \frac{1}{x - x_\mu}, \qquad \frac{\partial^2 \log \boldsymbol{P}}{\partial x^2} = -\EISsum \frac{1}{(x - x_\mu)^2}. \]
If we now put the values of these sums into the right-hand side of (\emph{f}.), we finally get
\[ 2\psi(y)\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial y^2}\right) + \psi'(y)\left(\frac{\partial \log \boldsymbol{P}}{\partial y}\right) = 2\varphi(x)\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial x^2}\right) + \varphi'(x)\left(\frac{\partial \log \boldsymbol{P}}{\partial x}\right) + \varrho, \tag*{(\textit{g}.)} \]
an equation, then, that every algebraic integral $\boldsymbol{P}$ of (1.) satisfies.

This partial differential equation for $\boldsymbol{P}$, which can also be put in the elegant form
\begin{gather*}
\frac{\sqrt{(\psi(y))}\,\partial\cdot[\sqrt{(\psi(y))}\,\partial \log \boldsymbol{P}]}{\partial y^2} \tag*{(\textit{g}'.)} \\
= \frac{\sqrt{(\varphi(x))}\,\partial\cdot[\sqrt{(\varphi(x))}\,\partial \log \boldsymbol{P}]}{\partial x^2} + \frac{1}{2}\boldsymbol{D}(\boldsymbol{X}_1 - nx) + \boldsymbol{E}(\boldsymbol{X}_2 - nx^2),
\end{gather*}
breaks up into a series of ordinary differential equations for the coefficients, which are functions of $x$, as soon as we specify the form of $\boldsymbol{P}$ in the variable $y$, since the differentiation with respect to $y$ can then be carried out. This determines all these functions of $x$ completely, apart from certain constants that enter the calculation through the quantities $\boldsymbol{X}_1$ and $\boldsymbol{X}_2$, which are independent of $x$ and depend only on $y$. --- The differential equations that \emph{Jacobi} gave in volume 4 of this journal, p.~376, are special cases. --- Equation (\emph{g}'.) is easier to handle and easier to remember \Pg{32:66}if we put $\frac{\partial y}{\sqrt{(\psi(y))}} = \partial u$, $\frac{\partial x}{\sqrt{(\varphi(x))}} = \partial t$ and give it the form
\[ \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial u^2}\right) = \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial t^2}\right) + \tfrac{1}{2} \boldsymbol{D}(\boldsymbol{X}_1 - nx) + \boldsymbol{E}(\boldsymbol{X}_2 - nx^2), \tag*{(\textit{h}.)} \]
or, in symbols,\NoteText{If for a function $\boldsymbol{W}$ of several variables $t$, $u$, $v$, \EISdots{4} one denotes the partial derivatives symbolically by $[t]\,\boldsymbol{W}$, $[u]\,\boldsymbol{W}$, $[v]\,\boldsymbol{W}$, etc., what is otherwise expressed by $\frac{\partial^{\mu+\nu+\EISdots{4}}\boldsymbol{W}}{\partial t^{\mu}\partial u^{\nu}\EISdots{4}}$ by $[t^{\mu}u^{\nu}\EISdots{4}]\,\boldsymbol{W}$, and $[t]\,\boldsymbol{W} + [u]\,\boldsymbol{W}$ by $[t + u]\,\boldsymbol{W}$, then $[tu]\,\boldsymbol{W} = [ut]\,\boldsymbol{W}$, $[t][u + v]\,\boldsymbol{W} = [tu + tv]\,\boldsymbol{W}$, that is, the order of the differentiations is immaterial, and differentiating $\boldsymbol{W}$ both with respect to $u$ and with respect to $v$, and differentiating the sum of the derivatives with respect to $t$, gives the same result as adding $[tu]\,\boldsymbol{W}$ and $[tv]\,\boldsymbol{W}$. Thus all algebraic transformations apply to such symbolic expressions, e.g., the binomial theorem and the like, and one can calculate with them as with actual quantities. \emph{Cayley} has recently made some very fine applications of this principle, but unfortunately his notation is difficult to understand.}
\[ [u^2 - t^2] \log \boldsymbol{P} = \tfrac{1}{2} \boldsymbol{D}(\boldsymbol{X}_1 - nx) + \boldsymbol{E}(\boldsymbol{X}_2 - nx^2).\NoteMark \]

To take the simplest example, let $\boldsymbol{P} = \boldsymbol{U} - \boldsymbol{V}y$ again, with $\boldsymbol{U}$, $\boldsymbol{V}$ polynomials in $x$ of degrees $n$ and $n - 1$, respectively, and with unity as the coefficient of the highest power $x^n$ in $\boldsymbol{U}$. The left-hand side of (\emph{h}.) becomes
\[ \frac{-\psi(y\Sic{197})\boldsymbol{V}^2}{\boldsymbol{P}^2} - \tfrac{1}{2}\psi'(y)\frac{\boldsymbol{V}}{\boldsymbol{P}}, \]
and if we denote by $\boldsymbol{U}'$, $\boldsymbol{V}'$ the derivatives of $\boldsymbol{U}$, $\boldsymbol{V}$ with respect to $t$, which can easily be converted to derivatives with respect to $x$, then
\[ \frac{\partial^2 \log \boldsymbol{P}}{\partial t^2} = -\frac{(\boldsymbol{U}' - \boldsymbol{V}'y)^2}{(\boldsymbol{U} - \boldsymbol{V}y)^2} + \frac{\boldsymbol{U}'' - \boldsymbol{V}''y}{\boldsymbol{U} - \boldsymbol{V}y}. \]
Further, clearly
\[ \boldsymbol{D}\boldsymbol{X}_1 + 2\boldsymbol{E}\boldsymbol{X}_2 \quad \mathrm{of\ the\ form} \quad a + by + cy^2, \]
where $a$, $b$, $c$ are constants, for since we can write
\[ \boldsymbol{P} = x^n + (a_1 - b_1 y)x^{n-1} + (a_2 - b_2 y)x^{n-2} + \EISdots{4}, \]
we get
\[ \boldsymbol{X}_1 = -a_1 + b_1 y, \qquad \boldsymbol{X}_2 = (a_1 - b_1 y)^2 - 2(a_2 - b_2 y). \]
Equation (\emph{h}.) thus gives, after we clear the denominators,
\begin{gather*}
2\psi(y)\boldsymbol{V}^2 + \psi'(y)\boldsymbol{V}(\boldsymbol{U} - \boldsymbol{V}y) + (a + by + cy^2 - \boldsymbol{D}nx - 2\boldsymbol{E}nx^2)(\boldsymbol{U} - \boldsymbol{V}y)^2 \\
= 2(\boldsymbol{U}' - \boldsymbol{V}'y)^2 - 2(\boldsymbol{U} - \boldsymbol{V}y)(\boldsymbol{U}'' - \boldsymbol{V}''y).
\end{gather*}
Since this equation must hold regardless of the value of $y$, it \Pg{32:67} breaks up, when we substitute for $\psi(y)$ and $\psi'(y)$ their values
\begin{align*}
\psi(y) &= \mathfrak{A} + \mathfrak{B}y + \mathfrak{C}y^2 + \mathfrak{D}y^3 + \mathfrak{E}y^4,\\
\psi'(y) &= \mathfrak{B} + 2\mathfrak{C}y + 3\mathfrak{D}y^2 + 4\mathfrak{E}y^3,
\end{align*}
arrange in powers of $y$, and compare coefficients of like powers of $y$, into 5 equations. Two of these, given by the coefficients of $y^3$ and $y^4$, show only that $b = \mathfrak{D}$, $c = 2\mathfrak{E}$, while the other three are ordinary differential equations that determine $\boldsymbol{U}$ and $\boldsymbol{V}$, namely:
\[ \left\{\begin{array}{r@{\;=\;}l}
2\mathfrak{A}\boldsymbol{V}^2 + \mathfrak{B}\boldsymbol{U}\boldsymbol{V} + \gamma\boldsymbol{U}^2 & 2(\boldsymbol{U}'^2 - \boldsymbol{U}\boldsymbol{U}''),\\
\mathfrak{B}\boldsymbol{V}^2 + 2(\mathfrak{C} - \gamma)\boldsymbol{U}\boldsymbol{V} + \mathfrak{D}\boldsymbol{U}^2 & 2(-2\boldsymbol{U}'\boldsymbol{V}' + \boldsymbol{U}\boldsymbol{V}'' + \boldsymbol{V}\boldsymbol{U}''),\\
\gamma\boldsymbol{V}^2 + \mathfrak{D}\boldsymbol{U}\boldsymbol{V} + 2\mathfrak{E}\boldsymbol{U}^2 & 2(\boldsymbol{V}'^2 - \boldsymbol{V}\boldsymbol{V}''),
\end{array}\right. \tag*{(\textit{k}.)} \]
where $\gamma = a - \boldsymbol{D}nx - 2\boldsymbol{E}nx^2$. If we add these three equations after multiplying the first by $\frac{1}{2}\boldsymbol{V}^2$, the second by $\frac{1}{2}\boldsymbol{U}\boldsymbol{V}$, and the third by $\frac{1}{2}\boldsymbol{U}^2$, we get the following:
\[ \mathfrak{A}\boldsymbol{V}^4 + \mathfrak{B}\boldsymbol{V}^3\boldsymbol{U} + \mathfrak{C}\boldsymbol{V}^2\boldsymbol{U}^2 + \mathfrak{D}\boldsymbol{V}\boldsymbol{U}^3 + \mathfrak{E}\boldsymbol{U}^4 = (\boldsymbol{U}'\boldsymbol{V} - \boldsymbol{U}\boldsymbol{V}')^2, \]
which is nothing other than equation (1.). So equation (1.) follows directly from the three equations above, but it is better to use the \emph{three} equations above than to use two of them together with (1.). If $\mathfrak{B}$ and $\mathfrak{D}$, as well as $\boldsymbol{B}$ and $\boldsymbol{D}$, are zero, the first and third of the equations above give the differential equations set up by \emph{Jacobi}. The second becomes especially simple in this case, since its left-hand side reduces to the single term $2(\mathfrak{C} - \gamma)\boldsymbol{U}\boldsymbol{V}$.

Let us also look at the next simplest case, in which $\boldsymbol{P}$ is of the second degree in $y$. Let, then,
\[ \boldsymbol{P} = \boldsymbol{U} + \boldsymbol{V}y + \boldsymbol{W}y^2. \]
That integrals of this form exist can be seen, for example, from the form in which \emph{Euler} first stated the summation or addition theorem. The left-hand side of (\emph{h}.) becomes
\begin{align*}
\frac{\partial^2 \log\boldsymbol{P}}{\partial u^2} &= \psi(y)\frac{\partial^2 \log\boldsymbol{P}}{\partial y^2} + \frac{1}{2}\psi'(y)\frac{\partial \log\boldsymbol{P}}{\partial y}\\
&= \psi(y)\left(\frac{\boldsymbol{P}_{,,}}{\boldsymbol{P}} - \frac{\boldsymbol{P}_{,}^2}{\boldsymbol{P}^2}\right) + \frac{1}{2}\psi'(y)\frac{\boldsymbol{P}_{,}}{\boldsymbol{P}}\\
&= \frac{1}{\boldsymbol{P}^2}\Big\{\psi(y)(2\boldsymbol{W}\boldsymbol{P} - (\boldsymbol{V} + 2\boldsymbol{W}y)^2) + \frac{1}{2}\psi'(y)(\boldsymbol{V} + 2\boldsymbol{W}y)\boldsymbol{P}\Big\};
\end{align*}
\Pg{32:68} further, if we again use primes to denote derivatives with respect to $t$, we get
\[ \frac{\partial^2 \log \boldsymbol{P}}{\partial t^2} = \frac{1}{\boldsymbol{P}^2}\left\{(\boldsymbol{U}+\boldsymbol{V}y+\boldsymbol{W}y^2)(\boldsymbol{U}''+\boldsymbol{V}''y+\boldsymbol{W}''y^2)-(\boldsymbol{U}'+\boldsymbol{V}'y+\boldsymbol{W}'y^2)^2\right\}; \]
and finally $\frac{1}{2}\boldsymbol{D}\boldsymbol{X}_1+\boldsymbol{E}\boldsymbol{X}_2$ becomes a polynomial in $y$ with constant coefficients, which we shall call $\eta$, and which at first sight goes up to the fourth degree. For if we arrange $\boldsymbol{P}$ in descending powers of $x$, it takes the form
\[ \boldsymbol{P} = x^n + p_1 x^{n-1} + p_2 x^{n-2} + \EISdots{4}, \]
where $p_1$, $p_2$, \EISdots{4} are of the second degree in $y$, while $\boldsymbol{X}_1 = -p_1$, $\boldsymbol{X}_2 = p_1^2 - 2p_2$, so that $\boldsymbol{X}_2$ is of the fourth degree. It will be clear in a moment, however, that $p_1$ can only be of the first degree and $\boldsymbol{X}_2$, and hence $\eta$ too, can only be of the second degree; that is, $\boldsymbol{W}$ can only be of degree $n-2$ in $x$, while $\boldsymbol{V}$ is of degree $n-1$. If we expand (\emph{h}.) in this way and clear the denominator $\boldsymbol{P}^2$ on both sides, we get an equation that holds for every value of $y$, and in which just one term, $\boldsymbol{P}^2\eta$, could be of degree higher than the sixth in $y$, while all the other terms go only as high as the sixth. So all the higher powers of $y$ must cancel in this one term, and since $\boldsymbol{P}^2$ is of the fourth degree, because $\boldsymbol{W}$ is assumed to be nonzero, $\eta$ can be at most of the second degree and cannot, therefore, be of the fourth. Thus $p_1$ must also be of the first degree, and $\boldsymbol{W}$ of degree $n-2$ in $x$. Finally, arranging the resulting equation in powers of $y$ and breaking it up gives seven separate equations: two to determine two of the three constants in $\eta$, while the third remains undetermined, and five ordinary differential equations to determine the three functions $\boldsymbol{U}$, $\boldsymbol{V}$, $\boldsymbol{W}$, which I do not write out, to avoid going on at length.

The main steps of the argument leading to the fundamental equation (\emph{h}.) can be set out still more clearly. The procedure works chiefly because, if we put
\[ \frac{\partial x}{\partial t} = \sqrt{(\varphi(x))}, \quad \frac{\partial \xi}{\partial \tau} = \sqrt{(\varphi(\xi))}, \]
where $\varphi(x)$ is any polynomial in $x$, it follows that
\[ \left(\frac{\partial^2 \log(x-\xi)}{\partial t^2}\right) = \left(\frac{\partial^2 \log(x-\xi)}{\partial \tau^2}\right) + r, \]
where $r$ is a polynomial in $x$ and $\xi$ whose degree in \Pg{32:69} each of the two variables is two less than that of $\varphi(x)$. For from the given equations $\left(\frac{\partial x}{\partial t}\right)^2 = \varphi(x)$, $\left(\frac{\partial \xi}{\partial \tau}\right)^2 = \varphi(\xi)$ we get $\frac{\partial^2 x}{\partial t^2} = \frac{1}{2}\varphi'(x)$, $\frac{\partial^2 \xi}{\partial \tau^2} = \frac{1}{2}\varphi'(\xi)$ and, on putting $h = x - \xi$,
\begin{align*}
h\frac{\partial^2 x}{\partial t^2} - \left(\frac{\partial x}{\partial t}\right)^2 &= -\varphi(x) + \tfrac{1}{2}h\varphi'(x) = -\varphi(\xi) - \tfrac{1}{2}h\varphi'(\xi) + h^2 r \\
&= -h\frac{\partial^2 \xi}{\partial \tau^2} - \left(\frac{\partial \xi}{\partial \tau}\right)^2 + h^2 r, \ \ \text{hence}
\end{align*}

\[
\frac{1}{x - \xi}\cdot\frac{\partial^2 x}{\partial t^2} - \frac{1}{(x - \xi)^2}\left(\frac{\partial x}{\partial t}\right)^2 = \frac{1}{\xi - x}\cdot\frac{\partial^2 \xi}{\partial \tau^2} - \frac{1}{(\xi - x)^2}\left(\frac{\partial \xi}{\partial \tau}\right)^2 + r,
\]
or, what is the same thing,
\[
\left(\frac{\partial^2 \log(x - \xi)}{\partial t^2}\right) = \left(\frac{\partial^2 \log(x - \xi)}{\partial \tau^2}\right) + r.
\]
Now if we are given a differential equation of the form
\[
\frac{\partial \xi}{\sqrt{\varphi(\xi)}} = f(y)\,\partial y,
\]
and consider $y$ as a function of $u$ such that $\frac{\partial y}{\partial u} = \frac{1}{f(y)}$, we have
\[
\partial \tau = \partial u,
\]
so the formula we just derived becomes
\[
\left(\frac{\partial^2 \log(x - \xi)}{\partial t^2}\right) = \left(\frac{\partial^2 \log(x - \xi)}{\partial u^2}\right) + r.
\]
If an algebraic integral $\boldsymbol{P} = 0$ of the given differential equation exists, where we can take $\boldsymbol{P}$ to be a polynomial in $x$ and $y$ that vanishes at $x = \xi$, then $\log \boldsymbol{P} = \EISsum \log(x - \xi)$ when the sum extends over all roots $\xi$ of the equation $\boldsymbol{P} = 0$. Hence we get
\[
\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial t^2}\right) = \left(\frac{\partial^2 \EISsum \log(x - \xi)}{\partial t^2}\right) = \left(\frac{\partial^2 \EISsum \log(x - \xi)}{\partial u^2}\right) + \EISsum r = \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial u^2}\right) + \EISsum r.
\]
As a symmetric polynomial in all the $\xi$ and also a polynomial in $x$ of the degree given above, $\EISsum r$ is equal to a polynomial in $x$ and $y$ whose degree in $y$ is the same as that of $\boldsymbol{P}$ and whose degree in $x$ is two less than that of $\varphi(x)$. Thus every algebraic integral $\boldsymbol{P} = 0$ of the differential equation
\[
\frac{\partial x}{\sqrt{\varphi(x)}} = f(y)\,\partial y
\]
satisfies the formula just found,
\[
\left(\frac{\partial^2 \log \boldsymbol{P}}{\partial t^2}\right) = \left(\frac{\partial^2 \log \boldsymbol{P}}{\partial u^2}\right) + \EISsum r,
\]
\Pg{32:70} and in this formula $\boldsymbol{P}$ is a function, polynomial in $x$, of the variables $x$ and $y$, which are to be treated as independent in it. The coefficient of the highest power of $x$ in $\boldsymbol{P}$ is $= 1$, and $x$ and $y$ are functions of $t$ and $u$, respectively, with their dependence given by the equations
\[
\frac{\partial x}{\partial t} = \sqrt{\varphi(x)}, \qquad \frac{\partial y}{\partial u} = \frac{1}{f(y)}.
\]

\Closing{February 1846.}

\Paper{E33}{5}{A note on partial fractions}{By Dr. phil. G. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 32 (1846), pp.~71--74 (\emph{Mathematische Werke}, no.~29)}{Crelle 32 (1846)}{A note on partial fractions}%
\leavevmode \Pg{32:71} Let $\varOmega$ be a polynomial in $x$ of degree $n$ whose highest term $x^n$ has coefficient one, while the other coefficients are taken to be functions of $y$. Let $x_1$, $x_2$, \EISdots{4} $x_n$ denote the $n$ roots of the equation
\[ \varOmega = 0, \]
each to be treated as a function of $y$. Then for every value of $x$ and $y$ we have the identities
\[ \varOmega = \EISprod(x - x_\mu), \qquad \log\varOmega = \EISsum\log(x - x_\mu), \]
so on differentiating both sides with respect to $y$, holding $x$ constant, we have
\[ \frac{1}{\varOmega}\left(\frac{\partial\varOmega}{\partial y}\right) = -\EISsum\frac{\partial x_\mu}{\partial y}\cdot\frac{1}{x - x_\mu}. \tag*{(1.)} \]
The derivative $\frac{\partial x_\mu}{\partial y}$ can be expressed using the equation $\varOmega = 0$, for at $x = x_\mu$ this equation gives
\begin{gather*}
\left(\frac{\partial\varOmega}{\partial y}\right) + \frac{\partial\varOmega}{\partial x}\cdot\frac{\partial x}{\partial y} = 0, \text{ hence} \\
\frac{\partial x}{\partial y} = -\frac{\left(\frac{\partial\varOmega}{\partial y}\right)}{\left(\frac{\partial\varOmega}{\partial x}\right)} = -\frac{\varOmega_1}{\varOmega'},
\end{gather*}
in \emph{Lagrange}'s notation. Equation (1.) therefore becomes
\[ \frac{1}{\varOmega}\left(\frac{\partial\varOmega}{\partial y}\right) = \EISsum\frac{\varOmega_1}{\varOmega'}\cdot\frac{1}{x - x_\mu}, \tag*{(2.)} \]
where on the right we set $x = x_\mu$ in $\frac{\varOmega_1}{\varOmega'}$ after differentiating. In the special case where $\varOmega$ has the form
\[ \varOmega = \boldsymbol{U} + \boldsymbol{V}y, \]
with $\boldsymbol{U}$, $\boldsymbol{V}$ polynomials in $x$ of degrees $n$ and $n - 1$, respectively, with \Pg{32:72} constant coefficients, we have
\[ \varOmega_1 = \left(\frac{\partial\varOmega}{\partial y}\right) = \boldsymbol{V} \quad \mathrm{and} \quad \varOmega' = \boldsymbol{U}' + \boldsymbol{V}'y, \]
so in this case (2.) gives
\[ \frac{\boldsymbol{V}}{\boldsymbol{U} + \boldsymbol{V}y} = \EISsum \frac{\boldsymbol{V}}{\boldsymbol{U}' + \boldsymbol{V}'y} \cdot \frac{1}{x - x_\mu}, \tag*{(3.)} \]
where on the right we set $x = x_\mu$ in $\frac{\boldsymbol{V}}{\boldsymbol{U}' + \boldsymbol{V}'y}$ after differentiating.

As long as $y$ is left general, the roots of the equation $\varOmega = 0$ are all distinct, and $\varOmega'$ cannot vanish at $x = x_\mu$. If the roots of the equation $\boldsymbol{U} = 0$ are also all distinct, we can simply set $y = 0$ in (3.) and get
\[ \frac{\boldsymbol{V}}{\boldsymbol{U}} = \EISsum \frac{\boldsymbol{V}}{\boldsymbol{U}'} \cdot \frac{1}{x - x_\mu}, \tag*{(4.)} \]
where $x_1$, $x_2$, \EISdots{4} $x_n$ are the roots of the equation $\boldsymbol{U} = 0$, and in $\frac{\boldsymbol{V}}{\boldsymbol{U}'}$ we set $x = x_\mu$ after differentiating. This is the familiar decomposition into partial fractions. If we go on differentiating equation (1.) with respect to $y$ and determine the values of
\[ \frac{\partial^2 x_\mu}{\partial y^2}, \quad \frac{\partial^3 x_\mu}{\partial y^3}, \quad \mathrm{etc.} \]
from the equation $\varOmega = 0$, we get in the same way the decomposition of $\frac{\boldsymbol{V}^2}{\boldsymbol{U}^2}$, $\frac{\boldsymbol{V}^3}{\boldsymbol{U}^3}$, and so on. For example, differentiating equation (1.) once gives
\[ \frac{1}{\varOmega^2}\left(\frac{\partial\varOmega}{\partial y}\right)^2 - \frac{1}{\varOmega} \cdot \frac{\partial^2\varOmega}{\partial y^2} = \EISsum\left(\frac{\partial x_\mu}{\partial y}\right)^2 \frac{1}{(x - x_\mu)^2} + \EISsum \frac{\partial^2 x_\mu}{\partial y^2} \cdot \frac{1}{x - x_\mu}; \]
now at $x = x_\mu$ we have
\begin{align*} \left(\frac{\partial x}{\partial y}\right)^2 = \frac{\varOmega_,^2}{\varOmega'^2}, \qquad \frac{\partial^2 x}{\partial y^2} &= \frac{-\varOmega'\left(\varOmega_{,,} + \varOmega'_,\frac{\partial x}{\partial y}\right) + \varOmega_,\left(\varOmega'_, + \varOmega''\frac{\partial x}{\partial y}\right)}{\varOmega'^2} \\ &= \frac{-\varOmega'^2\varOmega_{,,} + \varOmega_,(2\varOmega'_,\varOmega' - \varOmega_,\varOmega'')}{\varOmega'^3}, \end{align*}
and these values must be substituted on the right. If $\varOmega = \boldsymbol{U} + \boldsymbol{V}y$, we have $\varOmega_, = \boldsymbol{V}$, $\varOmega_{,,} = 0$, so we get
\[ \frac{\boldsymbol{V}^2}{(\boldsymbol{U} + \boldsymbol{V}y)^2} = \EISsum \frac{\boldsymbol{V}^2}{\varOmega'^2} \cdot \frac{1}{(x - x_\mu)^2} + \EISsum \frac{\boldsymbol{V}(2\boldsymbol{V}'\varOmega' - \boldsymbol{V}\varOmega'')}{\varOmega'^3} \cdot \frac{1}{x - x_\mu}, \]
\Pg{32:73} and for $y = 0$ we get
\[\frac{\boldsymbol{V}^2}{\boldsymbol{U}^2} = \EISsum \frac{\boldsymbol{V}^2}{\boldsymbol{U}'^2}\cdot\frac{1}{(x - x_\mu)^2} + \EISsum \frac{\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'')}{\boldsymbol{U}'^3}\cdot\frac{1}{x - x_\mu},\]
where on the right, in $\frac{\boldsymbol{V}^2}{\boldsymbol{U}'^2}$ and $\frac{\boldsymbol{V}(2\boldsymbol{V}'\boldsymbol{U}' - \boldsymbol{V}\boldsymbol{U}'')}{\boldsymbol{U}'^3}$, we set $x = x_\mu$; and so on. I will not dwell on the familiar derivation for the case of repeated roots, by differentiating with respect to those roots; on this, cf.~\emph{Jacobi}'s ``Analytische Untersuchungen über Partialbrüche'' [Analytical investigations on partial fractions], Berlin: Herbig, 1825.

The sum of the roots $x_1$, $x_2$, \EISdots{4} $x_n$ is the negative of the coefficient of $x^{n-1}$ in $\varOmega$, so if we denote this coefficient by $k$, we have
\[\EISsum x_\mu = -k \quad \mathrm{and} \quad \EISsum \frac{\partial x_\mu}{\partial y} = -\frac{\partial k}{\partial y}.\]
In the case $\varOmega = \boldsymbol{U} + \boldsymbol{V}y$, we have $\frac{\partial k}{\partial y} =$ the coefficient of the highest power in $\boldsymbol{V}$, while
\[\frac{\partial x_\mu}{\partial y} = \frac{-\boldsymbol{V}}{\varOmega'} \quad \textnormal{for} \quad x = x_\mu,\]
so that
\[\EISsum \frac{\boldsymbol{V}}{\varOmega'},\]
with all the roots of the equation $\varOmega = 0$ substituted for $x$ in the sum, equals the coefficient of $x^{n-1}$ in $\boldsymbol{V}$. If, then, we let $\boldsymbol{V}$ start with $ax^{n-1}$ and set $y = 0$, we have
\[\EISsum \frac{\boldsymbol{V}}{\boldsymbol{U}'} = a,\]
with all the roots of the equation $\boldsymbol{U} = 0$ substituted for $x$ in the sum. This includes the special formulas
\[\EISsum \frac{1}{\boldsymbol{U}'} = 0, \quad \EISsum \frac{x}{\boldsymbol{U}'} = 0, \quad \EISsum \frac{x^2}{\boldsymbol{U}'} = 0, \quad \EISdots{4} \quad \EISsum \frac{x^{n-2}}{\boldsymbol{U}'} = 0, \quad \EISsum \frac{x^{n-1}}{\boldsymbol{U}'} = 1,\]
a system of equations known to be very important and often used. \emph{Jacobi} says of it: ``E theorematis, quae in elementis algebraicis traduntur, vix exstat aliud magis utile in quaestionibus maxime diversis.'' [Among the theorems taught in the elements of algebra there is hardly another that is more useful in questions of the most varied kinds.] (\emph{Crelle's} Journal, vol.~14, p.~281.)

Suppose, for example, that the roots of the equation $\boldsymbol{U} = 0$ are the $n$ consecutive integers $1, 2, 3, \EISdots{4}\, n$, so that
\[\boldsymbol{U} = (x - 1)(x - 2)(x - 3)\EISdots{4}(x - n);\]
\Pg{32:74} then $\boldsymbol{U}'$ at $x = \mu$ is given by
\begin{align*}
&= (\mu - 1)(\mu - 2)\EISdots{4}(\mu - (\mu - 1))(\mu - (\mu + 1))\EISdots{4}(\mu - n)\\
&= (-1)^{n-\mu}\, 1\cdot 2\cdot 3\EISdots{4}(\mu - 1) \times 1\cdot 2\cdot 3\EISdots{4}(n - \mu)\\
&= \frac{(-1)^{\mu}}{\mu\, n_{\mu}}(-1)^{n} n!,
\end{align*}
where $n_{\mu}$ denotes the $\mu$th binomial coefficient for the exponent $n$. The formulas above now give
\begin{gather*}
\EISsum(-1)^{\mu} n_{\mu}\mu = 0, \quad \EISsum(-1)^{\mu} n_{\mu}\mu^{2} = 0, \quad \EISdots{4}, \quad \EISsum(-1)^{\mu} n_{\mu}\mu^{n-1} = 0,\\
\EISsum(-1)^{\mu} n_{\mu}\mu^{n} = (-1)^{n} n!,
\end{gather*}
which are usually derived by the calculus of finite differences. As is well known, \emph{Lagrange} proved \emph{Wilson}'s theorem from the last of these formulas,
\[ \EISsum_{\mu=1}^{\mu=n}(-1)^{\mu} n_{\mu}\mu^{n} = (-1)^{n} n!. \]
For if $n + 1 = p$ is an odd prime, then by \emph{Fermat}'s theorem $\mu^{n} \equiv 1 \;(\mathrm{mod.}\,p)$, so
\begin{align*}
n! &\equiv \EISsum(-1)^{\mu} n_{\mu} \;(\mathrm{mod.}\,p), \text{ but}\\
\EISsum(-1)^{\mu} n_{\mu} &= (1 - 1)^{n}\Sic{198} - 1 = -1, \text{ hence}\\
n! &\equiv -1 \;(\mathrm{mod.}\,p), \text{ i.e. } (p - 1)! \equiv -1 \;(\mathrm{mod.}\,p).
\end{align*}
We get similar formulas if we take the consecutive squares, and the like, as roots of the equation $\boldsymbol{U} = 0$.

\Closing{February 1846.}

\Paper{E34}{9}{New theorems of higher arithmetic}{By Dr. phil. G. Eisenstein, Privatdozent in Berlin.}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~117--136 (\emph{Mathematische Werke}, no.~30)}{Crelle 35 (1847)}{New theorems of higher arithmetic}%
\leavevmode \Pg{35:117} Prompted by the weighty words in No.~266 of \emph{Gauss}'s ``Disquisitiones Arithmeticae'', I undertook some time ago a detailed investigation of quadratic forms in several variables. So far, other work and the wish to simplify the theories further have both kept me from publishing the fruits of my research in this vast field. So before I set about publishing a long paper on this subject, I think the friends of number theory might not be sorry if I share a few new theorems with them in the meantime, chiefly about positive ternary quadratic forms.

The outlines of a theory of ternary forms, which \emph{Seeber} later pursued further in a separate work, are to be found in the second half of the fifth section of Disq. Arithm., from No.~266 onward. It is very likely that \emph{Gauss} carried his investigations much farther than he shows in the passage cited; but he introduces ternary forms there not for their own sake, only in a digression and as an aid to the theory of binary forms, to shed more light on the latter through the former. --- The terminology that \emph{Seeber} uses in his book differs in some points from \emph{Gauss}'s; I will keep to the terminology that \emph{Gauss} introduced. In that terminology a ternary quadratic form, or simply a ternary form, is an expression of the following shape:
\[ ax^2 + a'x'^2 + a''x''^2 + 2bx'x'' + 2b'xx'' + 2b''xx' = f, \]
in which the coefficients $a$, $a'$, $a''$, $b$, $b'$, $b''$ are given integers, and the quantities $x$, $x'$, $x''$ are indeterminate or variable integers. The form
\[ \boldsymbol{A}x^2 + \boldsymbol{A}'x'^2 + \boldsymbol{A}''x''^2 + 2\boldsymbol{B}x'x'' + 2\boldsymbol{B}'xx'' + 2\boldsymbol{B}''xx' = \boldsymbol{F}, \]
in which
\begin{align*}
\boldsymbol{A} &= b^2 - a'a'', & \boldsymbol{A}' &= b'^2 - aa'', & \boldsymbol{A}'' &= b''^2 - aa', \\
\boldsymbol{B} &= ab - b'b'', & \boldsymbol{B}' &= a'b' - bb'', & \boldsymbol{B}'' &= a''b'' - bb',
\end{align*}
\Pg{35:118} is what \emph{Gauss} calls the adjoint form of $f$. The determinant of the form $f$ is the combination of coefficients
\[ ab^2 + a'b'^2 + a''b''^2 - aa'a'' - 2bb'b'' = \boldsymbol{D}. \]
It is also the negative of the determinant of the linear system
\[ \begin{pmatrix} a, & b'', & b' \\ b'', & a', & b \\ b', & b, & a'' \end{pmatrix}, \]
which I call the coefficient system of the form $f$. Multiplying the inverse system of the coefficient system by the determinant of the latter, that is, by $-\boldsymbol{D}$, gives the coefficient system of the adjoint form. The determinant of the adjoint form is $= \boldsymbol{D}^2$, and the adjoint of the adjoint is $= \boldsymbol{D}f$; that is, it comes from $f$ by multiplying all six coefficients by $\boldsymbol{D}$. If $f$ goes over into another ternary form $f'$ under a linear substitution
\[ \begin{pmatrix} \alpha, & \alpha', & \alpha'' \\ \beta, & \beta', & \beta'' \\ \gamma, & \gamma', & \gamma'' \end{pmatrix} = \boldsymbol{S} \]
whose coefficients are integers and whose determinant is $= +1$, so that we can also go back from $f'$ to $f$ by the inverse system of $\boldsymbol{S}$, which likewise has integer coefficients, then the two forms $f$ and $f'$ are called \emph{equivalent}. Their adjoint forms $\boldsymbol{F}$ and $\boldsymbol{F}'$ are then equivalent as well, and we get the substitution taking $\boldsymbol{F}$ into $\boldsymbol{F}'$ by inverting the system $\boldsymbol{S}$ and then transposing it, that is, turning columns into rows and rows into columns. Equivalent forms have the same determinant, for we get the coefficient system of $f'$ by composing the transpose of the system $\boldsymbol{S}$, the coefficient system of $f$, and the system $\boldsymbol{S}$ itself, in that order, into a new system. To these algebraic relations we must add that the coefficients of the coefficient systems of equivalent forms have the same greatest common divisor. All forms equivalent to one another are grouped into a class. All forms in a class have the same determinant, but the converse does not hold: to each determinant there belongs a certain number of classes of ternary forms, and as \emph{Gauss} proved, this number is always finite. The latter result holds in general, by the way. If we extend the notions of a coefficient system, determinant, and equivalence to \Pg{35:119} forms in $n$ variables, then to each determinant there belongs a \emph{finite} number of classes of quadratic forms in $n$ variables.

The division of ternary forms into definite and indefinite forms, and of the former into positive and negative forms, is not restricted to integer values of the coefficients and variables. In fact, any ternary form with real coefficients and real variables can be transformed by a linear substitution with \emph{real} coefficients into a form such as
\[ \varepsilon\xi^2 + \varepsilon'\xi'^2 + \varepsilon''\xi''^2, \]
in which $\varepsilon$, $\varepsilon'$, $\varepsilon''$ have the values $\pm 1$. If $\varepsilon$, $\varepsilon'$, $\varepsilon''$ are all $= +1$, the form we started with is positive. If $\varepsilon$, $\varepsilon'$, $\varepsilon''$ are all three $= -1$, it is negative; in the other six cases it is indefinite. This holds in general as well: any quadratic form in $n$ real variables with real coefficients can be transformed by a real substitution into a sum of $n$ squares linked by either $+$ or $-$. If the $n$ squares here all carry $+$ or all $n$ carry $-$, the form is definite, positive in the first case and negative in the second. If the signs change, on the other hand, the form is indefinite, and we can subdivide indefinite forms further by the number of changes of sign. In this way, moreover, any indefinite form can be turned into a sum of definite forms, whose number for ternary forms is always $= 2$. Considering the positive forms also takes care of the negative ones, which come from the former by multiplying all the coefficients by $-1$. The characteristic properties of positive forms are these (besides the fact that they cannot take negative values for any real values of the variables): all real values of the variables for which a positive form takes one and the same value are confined within definite bounds, and the form can take the value zero only when all the variables are set $= 0$.

If we put into the substitution system $\boldsymbol{S}$, for the coefficients $\alpha$, $\alpha'$ and so on, all possible integer values that make the determinant of the system $= +1$, and apply all the resulting transformations in turn to a given form $f$, we will not always get different forms. The form $f$ will come back, and in general forms that have already appeared will appear again. In this way we get all the forms in the class $\boldsymbol{K}$ \Pg{35:120} of the form $f$, but each appears not once but several times, even infinitely often. If any one of these forms appears only a \emph{finite} number of times, as happens with positive (negative) forms, then every other form of the same class appears just as often, namely as often as any form of this class can be transformed into itself. Let that number be $\delta$. Now take a form in some other class $\boldsymbol{K}'$ and likewise apply all possible substitutions $\boldsymbol{S}$ to it. We get each form in this class $\delta'$ times, where $\delta'$ denotes the number of ways in which any form in the class $\boldsymbol{K}'$ can be transformed into itself or into any other form in the same class. The substitutions $\boldsymbol{S}$ are the same for both classes, but in the class $\boldsymbol{K}$ there is \emph{a single form} for every $\delta$ substitutions, while in the class $\boldsymbol{K}'$ there is \emph{just one form} for every $\delta'$ substitutions. Thus, although each class does in fact contain infinitely many forms, if $\delta$ and $\delta'$ are different, it is not right to say that the class $\boldsymbol{K}$ contains as many forms as the class $\boldsymbol{K}'$. On the contrary, we can say that the numbers of forms in the two classes are in the inverse ratio of the two numbers $\delta$ and $\delta'$, and that the reciprocal of $\delta$ is the true \emph{measure} of the totality of forms in a \emph{class}, or, so to speak, of the \emph{density} of the class. So it is wrong, in comparing or bringing together several classes, to count each class as one, because, if I may put it this way, not every class has an equal claim. Instead, each class must be counted according to its \emph{measure} $\frac{1}{\delta}$. Bringing in this new notion of the \emph{measure} of classes makes the whole theory of ternary and all other quadratic forms much simpler and, I venture to think, more beautiful; without it one could scarcely make any headway at all. For binary forms all classes have the \emph{same} measure, the same density. At least this holds for all classes of the same order and, with few exceptions, also when classes from different orders are compared;\footnote{These exceptions occur when the determinant is a square or three times a square. Cf.~Disq. Arithm., No.~179.} that is why for binary forms we can disregard the measures of the classes altogether and count each class as one. For the notion of measure is not absolute, but has only a relative meaning when we compare classes with one another, and instead of the quantity $\frac{1}{\delta}$ we may take $\frac{c}{\delta}$ \Pg{35:121} as the measure of the classes, if $c$ is a constant that stays the same for all classes.

By the measure of a collection of several classes I mean the sum of the measures of all the classes that make up the collection. For example, by the measure of all the classes belonging to the same determinant I mean the sum of the measures of all those classes; by the measure of an order or a genus, the sum of the measures of all the classes that make up that order or that genus. The main problem I set myself in my investigations, to say it at once, is to find the measure of all the classes belonging to a determinant, and I have succeeded in expressing this measure for all determinants by general formulas. If one wishes, as some readers may find more convenient, to define the quantity I have determined independently of the new notion of the measure of classes, one must say that it is found by setting up a system of inequivalent ternary forms $f$, $f'$, $f''$, etc. for a given determinant $\boldsymbol{D}$, computing for each of these forms the number of its transformations $\delta$, $\delta'$, $\delta''$, \EISdots{4} into itself, and taking the sum of the reciprocals of these numbers, that is, the sum
\[ \frac{1}{\delta} + \frac{1}{\delta'} + \frac{1}{\delta''} + \mathrm{etc.} \]
As I do not mean to exhaust the subject in this note, I will assume the determinant is \emph{odd}; this lets me avoid dividing the forms into proper and improper, a distinction that arises only for even determinants. But before I go on to state the theorems that are the main subject of this note, I must first explain how the classes belonging to the same determinant are grouped into orders.

\Sec{Division into orders.}{Division into orders.}

The principle on which the division into orders rests in ternary forms is essentially different from the one for binary forms. If we consider only forms whose coefficients have no common divisor, as we will do throughout from now on, the division of binary forms into orders drops out altogether; all that remains is the distinction between proper and improper forms (Disq. Arithm., Nos.~226, 227). For ternary forms \Pg{35:122} the division into orders remains even when we consider only primitive forms, and here it rests on an entirely new basis. Even when we assume that the coefficients of a ternary form $f$ have no common divisor, the coefficients of its adjoint form $\boldsymbol{F}$ may still have a common divisor that cannot be removed in any way. Let $\varOmega$ be the greatest (positive) common divisor of the coefficients of the form $\boldsymbol{F}$. Then $\varOmega$ is the same for all forms $f$ in a class, since the adjoint forms of equivalent forms are themselves equivalent and so their coefficients have the same greatest common divisor. Thus each class has a definite value of $\varOmega$, which, for short, I will call the adjoint factor of that class. We can group all the classes that have the same factor, that is, the same greatest common divisor of the coefficients of their adjoint forms, into an order, so that all the classes belonging to the same determinant $\boldsymbol{D}$ divide into a number of orders according to the different values the adjoint factor $\varOmega$ can take. Let us see what values this adjoint factor can take for a given odd determinant $\boldsymbol{D}$. Since we are dealing here only with positive forms, $\boldsymbol{F}$ is negative. Set $\boldsymbol{F} = -\varOmega\mathfrak{F}$; then $\mathfrak{F}$ is a positive and primitive form. The adjoint form of $-\varOmega\mathfrak{F}$ is the product of $\varOmega^2$ and the adjoint of $\mathfrak{F}$. On the other hand, the adjoint of $\boldsymbol{F}$ is $\boldsymbol{D}f$, and since we have assumed $f$ primitive, $\varOmega^2$ must divide $\boldsymbol{D}$. Thus $\varOmega^2$ must be a square divisor of $\boldsymbol{D}$; if, then, $\boldsymbol{D}$ has no square divisors, there is only one order, namely the order $\varOmega = 1$. In general, since $\boldsymbol{D}$ is negative, let
\[ \boldsymbol{D} = -\varOmega^2\varDelta. \]
Then the adjoint of $\mathfrak{F}$ is plainly $-\varDelta f$, whose coefficients have greatest common divisor $\varDelta$, and the determinant of $\mathfrak{F}$ is $-\varDelta^2\varOmega$, so that the numbers $\varOmega$ and $\varDelta$ on the one hand, and the forms $f$ and $\mathfrak{F}$ on the other, stand in a reciprocal relation. The roots of all the square divisors of $\boldsymbol{D}$ are thus possible values of $\varOmega$; but it does not yet follow that orders actually exist for all these values of $\varOmega$. The assertion that an order corresponds to each of those values follows only from the fact that I have found the measure for all orders and have never found it to be zero.

\leavevmode \Pg{35:123} First, if $\boldsymbol{D}$ is a product of distinct primes and $= -\varDelta$, there is only one order for such a determinant, and its measure is
\[ = \frac{2\varDelta - 1}{24} = \frac{1}{12}\varDelta - \frac{1}{24}. \]
We can also state this result as follows:

``If $\varDelta$ is a positive product of distinct prime factors, and one finds for all the inequivalent positive ternary forms with determinant $-\varDelta$ the number of their transformations into themselves, then twelve times the sum of the reciprocals of these numbers of transformations, increased by $\frac{1}{2}$, equals $\varDelta$, that is, the negative of the determinant.''

An induction from a few examples will make this clearer. For determinant $-1$ there is only the one form $x^2 + y^2 + z^2$, whose number of transformations is 24, and we have $\frac{12}{24} + \frac{1}{2} = 1$. For determinant $-3$ there are the two forms $\begin{pmatrix} 1, & 1, & 3 \\ 0, & 0, & 0 \end{pmatrix}$ and $\begin{pmatrix} 1, & 2, & 2 \\ 1, & 0, & 0 \end{pmatrix}$, with numbers of transformations $\delta = 8$, $\delta' = 12$, and indeed
\[ 12(\tfrac{1}{8} + \tfrac{1}{12}) + \tfrac{1}{2} = 3; \]
while for determinant $-5$ the numbers of transformations, 8 and 4, of the two forms $\begin{pmatrix} 1, & 1, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ and $\begin{pmatrix} 1, & 2, & 3 \\ 1, & 0, & 0 \end{pmatrix}$ give $12(\frac{1}{8} + \frac{1}{4}) + \frac{1}{2} = 5$. To determinant $-7$ belong three classes, which can be represented by the simplest forms $\begin{pmatrix} 1, & 1, & 7 \\ 0, & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 1, & 2, & 4 \\ 1, & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 2, & 2, & 3 \\ 1, & 1, & 1 \end{pmatrix}$; the first can be transformed into itself in 8 ways, the second in 4, and the third in 6, and we have $12(\frac{1}{8} + \frac{1}{4} + \frac{1}{6}) + \frac{1}{2} = 12\left(\frac{3 + 6 + 4}{24}\right) + \frac{1}{2} = 7$.

In general, however, I have found the following theorem for determining the measure of every order; it includes the one above as a special case.

\Sub{Theorem.}

``\emph{Let} $\boldsymbol{D} = -\varOmega^2\varDelta$ \emph{be any negative odd determinant, with any square divisor} $\varOmega^2$ \emph{factored out. If} $\boldsymbol{R}$ \emph{denotes the greatest common divisor of} $\varOmega$ \emph{and} $\varDelta$, \emph{and} $r, r', r''$, \emph{etc. the distinct prime factors of} $\boldsymbol{R}$, \emph{then the measure} $\mathfrak{M}$ \emph{of the order of positive ternary forms of determinant} $\boldsymbol{D}$ \Pg{35:124} \emph{whose adjoint factor is $\varOmega$ is}
\[ = \tfrac{1}{12}\varOmega\varDelta\left(1 - \frac{1}{r^2}\right)\left(1 - \frac{1}{r'^2}\right)\left(1 - \frac{1}{r''^2}\right)\EISdots{4} \]
\emph{if $\boldsymbol{R}$ is \textit{not a square}; if, on the other hand, $\boldsymbol{R}$ is \textit{a square}, the following formula holds:}
\[ \mathfrak{M} = \tfrac{1}{24}(2\varOmega\varDelta - \boldsymbol{Q})\left(1 - \frac{1}{r^2}\right)\left(1 - \frac{1}{r'^2}\right)\left(1 - \frac{1}{r''^2}\right)\EISdots{4}, \]
\emph{where $\boldsymbol{Q}$ denotes the largest square dividing $\varOmega\varDelta$.}''

If $\varOmega$ and $\varDelta$ are relatively prime, we take $\boldsymbol{R} = 1$, and then we have $\mathfrak{M} = \frac{1}{24}(2\varOmega\varDelta - \boldsymbol{Q})$, since $\boldsymbol{R} = 1$ is a square and so the second case applies.

\emph{Example}. For determinant $-9$ there are two orders, since 9 has the two square divisors 1 and $3^2$. The first order, whose adjoint factor is 1, that is, for which $\varOmega = 1$, $\varDelta = 9$, contains two classes that can be represented by the forms
\[ \begin{pmatrix} 1, & 1, & 9 \\ 0, & 0, & 0 \end{pmatrix} \;\mathrm{and}\; \begin{pmatrix} 1, & 2, & 5 \\ 1, & 0, & 0 \end{pmatrix}. \]
Their numbers of transformations are 8 and 4, and their measures $\frac{1}{8}$ and $\frac{1}{4}$, respectively, so the measure of this order is $= \frac{3}{8}$. To check the formula, recall that here $\boldsymbol{R} = 1$, so the second case of the theorem applies, and that $\boldsymbol{Q} = 9$, because the largest square dividing $\varOmega\varDelta = 9$ is 9. The formula therefore gives $\mathfrak{M} = \frac{1}{24}(2\cdot 9 - 9) = \frac{9}{24} = \frac{3}{8}$, in agreement with what we observe. --- The second order, which has $\varOmega = 3$, $\varDelta = 1$, contains the two forms
\[ \EISform{8}{1,&3,&3\\0,&0,&0} \;\mathrm{and}\; \EISform{12}{2,&2,&3\\0,&0,&1}; \]
its measure is $\frac{1}{8} + \frac{1}{12} = \frac{5}{24}$. As for the formula, the second case applies again, because $\varOmega = 3$ and $\varDelta = 1$ have no common divisor, so $\boldsymbol{R} = 1$. Also $\boldsymbol{Q} = 1$, since $\varOmega\varDelta = 3$ has no square divisor, so the formula $\mathfrak{M} = \frac{1}{24}(2\varOmega\varDelta - \boldsymbol{Q})$ gives $\mathfrak{M} = \frac{1}{24}(2\cdot 3 - 1) = \frac{5}{24}$, as it should. Unfortunately I cannot give an example of the first case of the theorem, in which $\boldsymbol{R}$ is not a square, for \emph{Seeber}'s table, from which the forms are taken,\footnote{But transcribed into \emph{Gauss's} notation.} appears to go up to 100 but in fact goes only \Pg{35:125} as far as determinant $-25$. This is due to \emph{Seeber}'s different definition of a determinant. It would be a very good thing if someone skilled at calculation undertook to extend \emph{Seeber}'s table. Of course the numbers of transformations of the forms, whose reciprocals are the measures of the individual classes, are not in \emph{Seeber}'s table. I have found a very simple and quick method of computing these numbers without knowing the transformations themselves. --- Although I have no observed example of the first case of the general theorem, I will still compute an example from the theory, one that offers more variety, to show the theorem in a clearer light. For determinant $-675 = -25\cdot 27$ I choose the order with adjoint factor 3; so I set $\varOmega = 3$ and $\varDelta = 75$. Here $\boldsymbol{R} = 3$, $r = 3$, and the theorem gives $\mathfrak{M} = \frac{1}{12}\cdot 3\cdot 75(1 - \frac{1}{9}) = \frac{1}{12}\cdot 3\cdot 75\cdot \frac{8}{9} = \frac{8\cdot 25}{12} = \frac{50}{3}$, so $\frac{50}{3}$ is the measure of the order for determinant $-675$ whose adjoint factor is 3. --- From the general theorem one easily draws the conclusion that the order belonging to determinant $-\varOmega^2\varDelta$ and factor $\varOmega$ has the same measure as the order belonging to determinant $-\varDelta^2\varOmega$ and factor $\varDelta$, something that is also evident a priori. At the same time we see that it is not so much the number $\boldsymbol{D}$ as the number $\varOmega\varDelta$ that is the real determining quantity for ternary forms, and that the latter could very aptly be introduced as the determinant in place of the former.

There are, by the way, quite similar theorems for even determinants if we distinguish proper from improper forms, as was already suggested above.

\Sec{Division into genera.}{Division into genera.}

The subdivision of orders into genera is much more varied for ternary forms than for binary forms. For the latter, the division rests on the quadratic relations that the numbers represented by the forms have to the various prime divisors of the determinant, and on the quadratic relations of those numbers to four or to eight, when such relations occur. For ternary forms we must consider not only the quadratic relations of the forms themselves but also those of their adjoint forms if we are to get a complete and exhaustive \Pg{35:126} division into genera. Let $\boldsymbol{D} = -\varOmega^2\varDelta$ be the (odd) determinant of a given ternary order whose adjoint factor is $\varOmega$. The division of this order into genera rests on the following principles.

1. For each prime divisor $\omega$ of $\varOmega$, the numbers that a form $f$ of the order can represent and that are not divisible by $\omega$ are either all quadratic residues or all quadratic nonresidues. In the first case I assign to the form $f$ the character $f\mathfrak{R}\omega$, $\EISleg{f}{\omega} = 1$, and in the second case the character $f\mathfrak{N}\omega$, $\EISleg{f}{\omega} = -1$. All forms in the class containing $f$ have the same character as $f$, so the character can also be assigned to the whole class.

2. If $\boldsymbol{F} = -\varOmega\mathfrak{F}$ denotes the adjoint form of $f$, then $\mathfrak{F}$ is primitive and positive, and the numbers that $\mathfrak{F}$ can represent and that are not divisible by a given prime divisor $d$ of $\varDelta$ are either all quadratic residues or all nonresidues with respect to that prime divisor $d$. According as the first or the second case holds, I assign to the form $f$ the adjoint quadratic relation or adjoint character $\mathfrak{F}\mathfrak{R}d$, $\EISleg{\mathfrak{F}}{d} = 1$, or the adjoint character $\mathfrak{F}\mathfrak{N}d$, $\EISleg{\mathfrak{F}}{d} = -1$.

3. Apart from the prime factors of $\varOmega$, there is no odd prime to which $f$ has such a fixed quadratic relation. Rather, with a prime that does not divide $\varOmega$ as modulus, $f$ can represent both quadratic residues and nonresidues. And apart from the prime factors dividing $\varDelta$, there is no odd prime to which $\mathfrak{F}$ has a fixed quadratic relation: with respect to a prime that does not divide $\varDelta$, the numbers that $\mathfrak{F}$ can represent can be quadratic residues or nonresidues without distinction.

4. No ternary form with odd determinant represents exclusively numbers $4n+1$ or exclusively numbers $4n+3$. Still less can a ternary form represent exclusively numbers of any one of the four forms $8n+1$, $8n+3$, $8n+5$, $8n+7$; nor can it represent exclusively numbers for which $+2$ or $-2$ is a quadratic residue or nonresidue.

5. In this way every ternary form in the order $\varOmega, \varDelta$ has fixed characters of its own at all the prime divisors of $\varOmega$ and only at these, and fixed adjoint characters at all the prime divisors of $\varDelta$ and only at these. All these characters of its own and all these \Pg{35:127}adjoint characters with respect to the various prime divisors of $\varOmega$ and $\varDelta$, respectively, make up the \emph{complete character} of the form in question, as well as of the class that contains it. If, then, we denote by $\omega$, $\omega'$, $\omega''$, etc. the prime factors of $\varOmega$ that do not divide $\varDelta$, by $\partial$, $\partial'$, $\partial''$, \EISdots{4} the prime factors of $\varDelta$ that do not divide $\varOmega$, and by $r$, $r'$, $r''$, \EISdots{4} the common prime\Sic{200} factors of $\varOmega$ and $\varDelta$, then the \emph{complete character} consists of the values of the following symbols (\emph{Legendre} symbols):
\[
\tag*{($\sigma$.)}
\left\{\begin{array}{l}
\EISleg{f}{\omega}, \EISleg{f}{\omega'}, \EISleg{f}{\omega''}, \EISdots{4}, \quad \EISleg{f}{r}, \EISleg{f}{r'}, \EISleg{f}{r''}, \EISdots{4}, \\
\EISleg{\mathfrak{F}}{\partial}, \EISleg{\mathfrak{F}}{\partial'}, \EISleg{\mathfrak{F}}{\partial''}, \EISdots{4}, \quad \EISleg{\mathfrak{F}}{r}, \EISleg{\mathfrak{F}}{r'}, \EISleg{\mathfrak{F}}{r''}, \EISdots{4},
\end{array}\right.
\]
where each $\omega$ and each $\partial$ gives rise to \emph{one} character, but each $r$ gives rise to \emph{two}.

6. All the forms, or all the classes, that have the same complete character make up a genus. We get all the complete characters of the different genera by giving each of the symbols in the scheme ($\sigma$.) its two values $\pm 1$ and forming all combinations of these pairs of values. The number of these combinations, and hence the number of genera, is a power of 2 whose exponent is the number of all $\omega$ plus the number of all $\partial$ plus twice the number of all $r$. It is by no means evident a priori, of course, that a genus actually corresponds to each of these complete characters, but I have not found the measure of any of these genera to be zero. Among other things, it follows that determinant $-1$ is the only determinant with just \emph{one} genus of positive ternary forms, and that every other determinant has at least two genera in every order.

For determinant $-9$, for example, each of the two orders splits into two genera, each containing one class, so the four classes of this determinant are divided up as follows:
\[
\boldsymbol{D} = -9
\]

\[
\begin{array}{c|c|c|c}
\multicolumn{1}{c}{\varOmega = 1,} & \varDelta = 9 & \multicolumn{1}{c}{\varOmega = 3,} & \varDelta = 1 \\
\EISleg{\mathfrak{F}}{3} = 1 & \EISleg{\mathfrak{F}}{3} = -1 & \EISleg{f}{3} = 1 & \EISleg{f}{3} = -1 \\
\begin{pmatrix} 1, & 1, & 9 \\ 0, & 0, & 0 \end{pmatrix} & \begin{pmatrix} 1, & 2, & 5 \\ 1, & 0, & 0 \end{pmatrix} & \begin{pmatrix} 1, & 3, & 3 \\ 0, & 0, & 0 \end{pmatrix} & \begin{pmatrix} 2, & 2, & 3 \\ 0, & 0, & 1 \end{pmatrix} \\
\delta = 8 & \delta = 4 & \delta = 8 & \delta = 12.
\end{array}
\]
The measures of these four genera are $\frac{1}{8}$, $\frac{1}{4}$, $\frac{1}{8}$, $\frac{1}{12}$, in that order.

\leavevmode \Pg{35:128} When the determinant is a negative prime, there are always only two genera. For example, determinant $-7$ gives one genus with $\EISleg{\mathfrak{F}}{7} = 1$, which contains two classes, and a second with $\EISleg{\mathfrak{F}}{7} = -1$, with one class:
\[
\begin{array}{c|c}
\multicolumn{2}{c}{\boldsymbol{D} = -7} \\
\EISleg{\mathfrak{F}}{7} = 1 & \EISleg{\mathfrak{F}}{7} = -1 \\
\EISform{8}{1,&1,&7\\0,&0,&0}, \quad \EISform{4}{1,&2,&4\\1,&0,&0} & \EISform{6}{2,&2,&3\\1,&1,&1}.
\end{array}
\]
The measures of these two genera are $\frac{3}{8}$ and $\frac{1}{6}$, respectively. Similarly, for determinants $-3$ and $-5$ we have:
\[
\begin{array}{c|c|c|c}
\multicolumn{2}{c|}{\boldsymbol{D} = -3} & \multicolumn{2}{c}{\boldsymbol{D} = -5} \\
\EISleg{\mathfrak{F}}{3} = 1 & \EISleg{\mathfrak{F}}{3} = -1 & \EISleg{\mathfrak{F}}{5} = 1 & \EISleg{\mathfrak{F}}{5} = -1 \\
\EISform{8}{1,&1,&3\\0,&0,&0} & \EISform{12}{1,&2,&2\\1,&0,&0} & \EISform{8}{1,&1,&5\\0,&0,&0} & \EISform{4}{1,&2,&3\\1,&0,&0}.
\end{array}
\]

In general, when $\varOmega = 1$, only the relations of $\mathfrak{F}$ to the prime factors of $\varDelta$ serve as the basis for dividing into genera; when $\varDelta = 1$, only those of $f$ to $\varOmega$ do. But when $\varOmega$ and $\varDelta$ are both different from 1, the two kinds of relations combine to give a twofold basis for the division.

The following general theorem gives the measure of all these genera:

\Sub{Theorem.}

\emph{``Let $\boldsymbol{D} = -\varOmega^2\varDelta$ be an odd determinant containing the square divisor $\varOmega^2$. Let $\omega, \omega', \omega'', \EISdots{4}$ be the distinct prime factors of $\varOmega$ not contained in $\varDelta$; let $\partial, \partial', \partial'', \EISdots{4}$ be those of $\varDelta$ that do not divide $\Omega$; and finally let $r, r', r'', \EISdots{4}$ be the common prime factors of $\Omega$ and $\varDelta$. If we give all the symbols in the scheme ($\sigma$.) definite values, so that we get a definite genus of the order $\varOmega, \varDelta$ whose complete character is expressed by all those values together, then the measure of that genus is given by the following formula:}
\[
\mathfrak{M} = \frac{\varOmega\varDelta}{24}(2 - \varepsilon)\,\EISprod\left\{\frac{\omega + \EISleg{-\varDelta f}{\omega}}{2\omega}\right\}\EISprod\left\{\frac{\partial + \EISleg{-\varOmega\mathfrak{F}}{\partial}}{2\partial}\right\}\EISprod\left\{\frac{r^2 - 1}{4r^2}\right\},
\]
\Pg{35:129} \emph{where $\varepsilon = \pm 1$ is determined by the equation}
\[ \varepsilon = (-1)^{\frac{\varOmega-1}{2}\cdot\frac{\varDelta-1}{2}}\EISleg{-f}{\varOmega}\EISleg{-\mathfrak{F}}{\varDelta}.\text{”} \]

The three products $\varPi$ in the theorem's formula run, respectively, over all the $\omega$, all the $\partial$, and all the $r$ defined above. The denominators 2 and 4 under $\varPi$ must not be taken outside the sign, since they are meant to occur in every factor of the product. Further, in the formula, $\EISleg{-\varDelta f}{\omega}$ and $\EISleg{-\varOmega\mathfrak{F}}{\partial}$ are \emph{Legendre} symbols whose values are given by the complete character of the genus, for $f$ here means any form at all in the genus whose measure we wish to determine, and $-\varOmega\mathfrak{F}$ the adjoint form of any such form. The meaning of the symbols $\EISleg{-f}{\varOmega}$ and $\EISleg{-\mathfrak{F}}{\varDelta}$ in the value of $\varepsilon$ is plain as well: these are generalized \emph{Legendre} symbols. --- So the formula for $\mathfrak{M}$ includes the individual characters of the genus at the primes $\omega$ and $\partial$, and those at the $r$ also figure, at least in the value of $\varepsilon$, which they help determine. Thus the measure of the whole order is \emph{not} distributed uniformly among its individual genera, as it is for binary forms. The distribution is uneven: in general the measure of the genus changes with its characters. We can, however, give a condition under which genera have equal measure. Since the relations to the $r$ occur in the general formula only in the value of $\varepsilon$ and nowhere else, we can derive from the complete character of any genus the complete character of another genus with the same measure by keeping the relations to all the $\omega$ and all the $\partial$ unchanged and altering only the relations to the $r$, taking care that $\varepsilon$ does not change. This last requirement can impose at most one condition among the relations to the $r$. The number of genera with the same measure in each case is therefore either $2^{\mu-1}$ or $2^{\mu}$, where $\mu$ is the number of all the $r$, and it is too easy to say a priori which of the two cases holds each time for me to dwell on it any longer.

To make the theorem clear in a special case, let $\boldsymbol{D} = -q$, where $q$ is an odd prime. In this case $\varOmega = 1$, $\varDelta = q$, \Pg{35:130} so there are no $\omega$ and no $r$, and all the $\partial$ reduce to the single prime $q$. Further, $\varepsilon = \left(\frac{-\mathfrak{F}}{q}\right)$, so the theorem's formula gives
\[ \mathfrak{M} = \frac{1}{48}\left\{2 - \left(\frac{-\mathfrak{F}}{q}\right)\right\}\left\{q + \left(\frac{-\mathfrak{F}}{q}\right)\right\}, \]
that is, for the genus with character $\mathfrak{F}\mathfrak{R}q$ or $\left(\frac{\mathfrak{F}}{q}\right) = 1$,
\[ \mathfrak{M} = \frac{1}{48}\left\{2 - (-1)^{\frac{q-1}{2}}\right\}\left\{q + (-1)^{\frac{q-1}{2}}\right\}, \]
and for the other genus, whose character is $\mathfrak{F}\mathfrak{N}q$ or $\left(\frac{\mathfrak{F}}{q}\right) = -1$,
\[ \mathfrak{M} = \frac{1}{48}\left\{2 + (-1)^{\frac{q-1}{2}}\right\}\left\{q - (-1)^{\frac{q-1}{2}}\right\}. \]
We may leave it to the reader to compare this formula with the examples above for determinants $-3$, $-5$, and $-7$.

Since, according to a remark of \emph{Seeber}'s, the theory of positive ternary forms is supposed to be of importance for crystallography, I hope that the new theorems I have managed to add to this theory may be of some use to physics. At the same time I ask crystallographers to enlighten me on this point, so that in my investigations on this subject I may keep as close as possible to what will be of use to them.

To make what I have said easier to understand, and for practical use, I have added a table giving, for the thirteen odd determinants from $-1$ to $-25$, the classes belonging to them, divided into orders and genera. It is convenient to be able to tell, at a glance at one of the first three coefficients of a form and one of the first three coefficients of its adjoint form, its complete character and hence the genus in which it belongs. So we will try to represent the classes by forms $f$ in which at least one of the first three coefficients is relatively prime to the determinant, or at least to $\varOmega$, and whose adjoint forms $-\varOmega\mathfrak{F}$ are such that at least one of the first three coefficients of $\mathfrak{F}$ is relatively prime to the determinant, or at least to $\varDelta$. Either a given form already has both properties, or we can secure both at once by an easily found transformation into an equivalent form, if \Pg{35:131} we bear in mind that whichever of the first three coefficients in $f$ we choose, we can at once make it relatively prime to any arbitrary number, and that it does not change if we leave its corresponding variable unchanged and transform only the other two. This gives us control over one of the first three coefficients of the adjoint form as well. Thus, for example, for the form $\begin{pmatrix} 1, & 3, & 3 \\ 0, & 0, & 0 \end{pmatrix}$, which belongs to the order $\varOmega = 3$, $\varDelta = 1$, we can see at once from its first coefficient 1 that this form can represent only numbers that are quadratic residues modulo 3. And from the first or second coefficient, 2, of the form $\begin{pmatrix} 2, & 2, & 3 \\ 0, & 0, & 1 \end{pmatrix}$, which belongs to the same order, we see at once that this form can represent only numbers that are quadratic nonresidues modulo 3. The form $\begin{pmatrix} 2, & 3, & 5 \\ 0, & 0, & -1 \end{pmatrix}$ belongs to the order $\varOmega = 5$, $\varDelta = 1$. Its first and second coefficients, 2 and 3, are not divisible by 5 and are nonresidues modulo 5, so the only numbers the form can represent at all are numbers $\mathfrak{N}5$, that is, of the form $5n \pm 2$. The adjoint of the form $f = \begin{pmatrix} 1, & 2, & 13 \\ -1, & 0, & 0 \end{pmatrix}$, which belongs to the order $\varOmega = 1$, $\varDelta = 25$, is the form $\begin{pmatrix} -25, & -13, & -2 \\ -\;1, & 0, & 0 \end{pmatrix}$, so $\mathfrak{F} = \begin{pmatrix} 25, & 13, & 2 \\ 1, & 0, & 0 \end{pmatrix}$, and from either of the two coefficients 13 or 2 of $\mathfrak{F}$ we can see that the adjoint character of the form $\begin{pmatrix} 1, & 2, & 13 \\ -1, & 0, & 0 \end{pmatrix}$ is $\mathfrak{F}\mathfrak{N}5$, $\EISleg{\mathfrak{F}}{5} = -1$. --- Since from any given form we can very easily compute its adjoint form $\boldsymbol{F} = -\varOmega\mathfrak{F}$, and hence $\mathfrak{F}$ as well, I did not think it necessary to include the adjoint forms or the forms $\mathfrak{F}$ in the table. --- Dividing into genera greatly simplifies the task of deciding whether two given ternary forms of the same determinant are equivalent or not. Before doing anything else to the two forms, we first check whether or not they belong to the same genus, which is very easy to do. If their complete characters do not agree in every respect, the two forms cannot possibly be equivalent. But if their complete characters agree, so that the forms belong to the same genus, it may happen that this genus contains just one class, in which case the given forms are certainly equivalent. If, on the other hand, the genus contains several classes, we must of course resort to another method. So even if we do not always reach our goal by this means, \Pg{35:132} the procedure does at least have the negative advantage that in many cases it can save us a great deal of trouble. Of the 33 genera into which the 52 classes of the table are divided, there are 17, or about half, in which only one class occurs; 14 genera contain 2 classes, 1 genus contains 3, and 1 genus contains 4 classes. As the determinants increase, the measures of the genera and the numbers of classes they contain form a progression that grows much faster than for binary forms. The number of determinants to which a given classification corresponds is always finite, and in general smaller than for binary forms.

Note one more general property of the genera. I said above that no genus can represent exclusively numbers of any one of the four forms $8n + 1, 3, 5, 7$, or exclusively numbers of two of these forms. There are, on the other hand, genera in every order that cannot represent numbers of one of these four forms in \emph{any way}, though they represent the other three without distinction, while the remaining genera in the same order, which lack this property, represent all four forms without distinction. In fact, between the individual characters that make up the complete character of a genus in any order, either the relation
\[ \EISleg{f}{\varOmega}\EISleg{\mathfrak{F}}{\varDelta} = +(-1)^{\frac{\varOmega+1}{2}\cdot\frac{\varDelta+1}{2}} \]
or the opposite relation
\[ \EISleg{f}{\varOmega}\EISleg{\mathfrak{F}}{\varDelta} = -(-1)^{\frac{\varOmega+1}{2}\cdot\frac{\varDelta+1}{2}} \]
holds. This divides all the genera of the same order into two groups. The genera in the first group, for which the first of the two relations just written holds, represent all numbers of the four forms $8n + 1, 3, 5, 7$. But no genus of the second group can represent a number that is $\equiv 7\varDelta \;(\mathrm{mod.}\,8)$, whereas the genera in the second group do represent without distinction numbers that are $\equiv \varDelta$, $3\varDelta$ or $5\varDelta \;(\mathrm{mod.}\,8)$. The special case that no number $8n + 7$ can be represented by the sum of three squares is very well known. The determinant $-1$ is the only one for which the first group is altogether absent. For determinant $-3$ the form $\begin{pmatrix} 1, & 1, & 3 \\ 0, & 0, & 0 \end{pmatrix}$, for which $\EISleg{\mathfrak{F}}{3} = 1$, makes up the first group; this form represents numbers $8n + 1, 3, 5, 7$ without distinction. The form $\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix}$, on the other hand, for \Pg{35:133} which $\EISleg{\mathfrak{F}}{3} = -1$, makes up the second group and represents only numbers $8n + 1, 3, 7$ and not numbers $8n + 5$. I will not dwell on the very similar distinctions and the very similar criteria for the four forms $8n$, $8n + 2, 4, 6$. These are echoes, carried over into ternary forms, of the law of quadratic reciprocity, or of the fundamental theorem that makes only half the a priori possible genera actually exist for binary forms. Moreover, every genus \emph{actually} represents all the (positive) numbers it is capable of representing according to these criteria and its complete character. Thus, for example, the form $\begin{pmatrix} 1, & 1, & 3 \\ 0, & 0, & 0 \end{pmatrix}$ really does represent \emph{every} odd number, and the form $\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix}$ \emph{every} odd number that is not $\equiv 5 \;(\mathrm{mod.}\,8)$. The form $\begin{pmatrix} 1, & 5, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ does indeed represent every odd number that is a quadratic residue modulo 5 and is not $\equiv 7 \;(\mathrm{mod.}\,8)$; that is, all numbers $10n \pm 1$ not of the form $8n + 7$ can be represented by a square plus five times the sum of two squares. Finally, the form $\begin{pmatrix} 2, & 3, & 5 \\ 0, & 0, & -1 \end{pmatrix}$ really does represent all odd numbers that are quadratic nonresidues modulo 5, that is, all numbers $10n \pm 3$.

I will close this summary with a few special theorems on the representation of numbers by quaternary forms. In these theorems the variables of the forms take all integer values from $-\infty$ to $\infty$, without further restriction, when representations in general are in question. For \emph{proper} representations the restriction is that the variables must have no common divisor.

``The number of proper representations of any odd number $m$ by the form $x^2 + y^2 + z^2 + u^2$ is
\[ 8a^{\alpha-1}(a+1)b^{\beta-1}(b+1)c^{\gamma-1}(c+1)\EISdots{4} = 8m\left(1+\frac{1}{a}\right)\left(1+\frac{1}{b}\right)\left(1+\frac{1}{c}\right)\EISdots{4}, \]
if $m = a^{\alpha} b^{\beta} c^{\gamma} \EISdots{4}$ and $a$, $b$, $c$, \EISdots{4} are the distinct prime factors of $m$.''

``The number of all representations of the odd number $m$ as a sum of 4 squares is eight times the sum of the divisors of that number.\footnote{This theorem is not new; \emph{Jacobi} derived it from the theory of elliptic functions long ago.}''

\leavevmode \Pg{35:134} ``Let $m$ be a number of one of the four forms $12n + 1$, $12n + 5$, $12n + 7$, $12n + 11$. Then the number of proper representations of $m = a^{\alpha} b^{\beta} c^{\gamma} \EISdots{4}$ by
\[ x^2 + y^2 + z^2 + 3u^2 \]
is, for these four linear forms of $m$ in order, 6, 12, 2, or 4 times the following product:
\[ a^{\alpha-1}\left(a + (-1)^{\frac{a-1}{2}} \EISleg{a}{3}\right) b^{\beta-1}\left(b + (-1)^{\frac{b-1}{2}} \EISleg{b}{3}\right) c^{\gamma-1}\left(c + (-1)^{\frac{c-1}{2}} \EISleg{c}{3}\right) \EISdots{4}.\text{”} \]

``The number of all representations of $m$, again by the sum of three squares and three times a square, is, for the same four linear forms of $m$ in order, 6, $-12$, $-2$, or 4 times the difference between the sum of those divisors of $m$ that have one of the two forms $12n \pm 1$ and the sum of those divisors of $m$ that have one of the two forms $12n \pm 5$.''

``For the same four linear forms $12n + 1$, 5, 7, 11 of $m$, the number of proper representations of $m$ by the form
\[ x^2 + y^2 + 2z^2 - 2uz + 2u^2 \]
is 4, 2, 12, or 6 times, in that order, the product
\[ a^{\alpha-1}\left(a + (-1)^{\frac{a-1}{2}} \EISleg{a}{3}\right) b^{\beta-1}\left(b + (-1)^{\frac{b-1}{2}} \EISleg{b}{3}\right) c^{\gamma-1}\left(c + (-1)^{\frac{c-1}{2}} \EISleg{c}{3}\right) \EISdots{4}, \]
and the number of all representations of $m$ by the same form is 4, $-2$, $-12$, or 6 times, in that order, the difference between the sum of those divisors of $m$ that have one of the two forms $12n \pm 1$ and the sum of the remaining divisors of $m$, which have one of the two forms $12n \pm 5$.''

``For an odd number $m$ not divisible by 5, the number of proper representations by the form
\[ x^2 + y^2 + z^2 + 5u^2 \]
is, if $m = a^{\alpha} b^{\beta} c^{\gamma} \EISdots{4}$, either
\begin{gather*}
6a^{\alpha-1}\left(a + \EISleg{a}{5}\right) b^{\beta-1}\left(b + \EISleg{b}{5}\right) c^{\gamma-1}\left(c + \EISleg{c}{5}\right) \EISdots{4} \quad \mathrm{or} \\
4a^{\alpha-1}\left(a + \EISleg{a}{5}\right) b^{\beta-1}\left(b + \EISleg{b}{5}\right) c^{\gamma-1}\left(c + \EISleg{c}{5}\right) \EISdots{4},
\end{gather*}
according as $m$ is a quadratic residue or nonresidue modulo 5.

For an odd number $m$ not divisible by 5, the number of all representations by the form $x^2 + y^2 + z^2 + 5u^2$ is, if $m$ is a quadratic \Pg{35:135} residue modulo 5, 6 times, and if $m$ is a nonresidue modulo 5, $-4$ times, the difference between the sum of those divisors of $m$ that are quadratic residues modulo 5 and the sum of those divisors of $m$ that are nonresidues modulo 5.''

These theorems are only special cases of a general theorem, but it would take too much preliminary discussion and too many definitions to explain it.

Following \emph{Jacobi}'s lead, we can draw some remarkable theorems about representing numbers by the sum of two, four, six, and eight squares from the theory of elliptic functions, namely from the expansions given in ``Fundamenta nova etc.'' of the second, fourth, sixth, and eighth powers of $\sqrt{\frac{2\boldsymbol{K}}{\pi}}$. In my investigations these theorems are proved by purely arithmetic considerations and appear as special cases of more general theorems. At the same time we see why those expansions stop at the eighth power: 8 is in fact the largest number of variables for which only one class of forms belongs to determinant $-1$, and it can be represented by the sum of squares. Besides the familiar theorems for 2 and 4 squares, we have the following:

``The number of representations of an odd number as a sum of six squares is, if the number has the form $4n+1$, 12 times, and if it has the form $4n+3$, $-20$ times, the difference between the sum of the squares of those of its divisors that have the form $4n+1$ and the sum of the squares of those of its divisors that have the form $4n+3$.''

``The number of representations of an odd number as a sum of eight squares is sixteen times the sum of the cubes of its divisors.''

For 10 squares I have also found ``that the numbers of the form $4n+3$ can be represented by 10 squares in as many ways as twelve times the difference between the sum of the fourth powers of those of their divisors that have the form $4n+3$ and the sum of the fourth powers of those that have the form $4n+1$.'' But for the numbers of the form $4n+1$ there is no similar theorem.

I cannot let the occasion pass without mentioning the great help and excellent guidance I have had in my investigations not only from the work of \emph{Gauss}, but also from that of \emph{Dirichlet,} in vols.~19 and 21 of this journal.

\Closing{Berlin, February 1847.}

\par\Needspace{10\baselineskip}%
\Pg{35:136}%
\Keep\Heading{\emph{Table for the division into genera of the positive ternary forms\\ belonging to the 13 odd determinants from $-1$ to $-25$.}}

\Keep\Heading{$\boldsymbol{D} = -\varOmega^2\varDelta$, adjoint form of $f$ equal to $-\varOmega\mathfrak{F}$.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|c|c|c|l}
\hline
$\boldsymbol{D}$ & $\varOmega$ & $\varDelta$ & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Character\\ of $f$\end{tabular}\end{adjustbox}\EIStabend & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Character\\ of $\mathfrak{F}$\end{tabular}\end{adjustbox}\EIStabend & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Genera of positive ternary forms, represented\\ by the simplest forms contained\\ in their classes.\end{tabular}\end{adjustbox}\EIStabend \\
\hline
$-1$ & 1 & 1 & \EISdots{2} & \EISdots{3} & $\begin{pmatrix} 1, & 1, & 1 \\ 0, & 0, & 0 \end{pmatrix}$ \\
$-3$ & 1 & 3 & \EISdots{2} & $\mathfrak{R}3$ & $\begin{pmatrix} 1, & 1, & 3 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ & $\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix}$ \\
$-5$ & 1 & 5 & \EISdots{2} & $\mathfrak{R}5$ & $\begin{pmatrix} 1, & 1, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}5$ & $\begin{pmatrix} 1, & 2, & 3 \\ -1, & 0, & 0 \end{pmatrix}$ \\
$-7$ & 1 & 7 & \EISdots{2} & $\mathfrak{R}7$ & $\begin{pmatrix} 1, & 1, & 7 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 2, & 4 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}7$ & $\begin{pmatrix} 2, & 2, & 3 \\ 1, & 1, & 1 \end{pmatrix}$ \\
$-9$ & 1 & 9 & \EISdots{2} & $\mathfrak{R}3$ & $\begin{pmatrix} 1, & 1, & 9 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ & $\begin{pmatrix} 1, & 2, & 5 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & 3 & 1 & $\mathfrak{R}3$ & \EISdots{3} & $\begin{pmatrix} 1, & 3, & 3 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & $\mathfrak{N}3$ & \EISdots{3} & $\begin{pmatrix} 2, & 2, & 3 \\ 0, & 0, & -1 \end{pmatrix}$ \\
$-11$ & 1 & 11 & \EISdots{2} & $\mathfrak{R}11$ & $\begin{pmatrix} 1, & 1, & 11 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 3, & 4 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}11$ & $\begin{pmatrix} 1, & 2, & 6 \\ -1, & 0, & 0 \end{pmatrix}$ \\
$-13$ & 1 & 13 & \EISdots{2} & $\mathfrak{R}13$ & $\begin{pmatrix} 1, & 1, & 13 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 2, & 5 \\ 1, & 1, & 1 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}13$ & $\begin{pmatrix} 1, & 2, & 7 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 3 \\ -1, & 0, & -1 \end{pmatrix}$ \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}
\begin{EIStable}
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|c|c|c|l}
\hline
$\boldsymbol{D}$ & $\varOmega$ & $\varDelta$ & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Character\\ of $f$\end{tabular}\end{adjustbox}\EIStabend & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Character\\ of $\mathfrak{F}$\end{tabular}\end{adjustbox}\EIStabend & \EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}c@{}}Genera of positive ternary forms, represented\\ by the simplest forms contained\\ in their classes.\end{tabular}\end{adjustbox}\EIStabend \\
\hline
$-15$ & 1 & 15 & \EISdots{2} & $\mathfrak{R}3$ $\mathfrak{R}5$ & $\begin{pmatrix} 1, & 1, & 15 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 4, & 4 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{R}3$ $\mathfrak{N}5$ & $\begin{pmatrix} 2, & 2, & 5 \\ 0, & 0, & -1 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ $\mathfrak{R}5$ & $\begin{pmatrix} 2, & 3, & 3 \\ 0, & 0, & -1 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ $\mathfrak{N}5$ & $\begin{pmatrix} 1, & 2, & 8 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 3, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ \\
$-17$ & 1 & 17 & \EISdots{2} & $\mathfrak{R}17$ & $\begin{pmatrix} 1, & 1, & 17 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 2, & 9 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}17$ & $\begin{pmatrix} 1, & 3, & 6 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 4 \\ 1, & 1, & 1 \end{pmatrix}$ \\
$-19$ & 1 & 19 & \EISdots{2} & $\mathfrak{R}19$ & $\begin{pmatrix} 1, & 1, & 19 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 4, & 5 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 4 \\ -1, & -1, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}19$ & $\begin{pmatrix} 1, & 2, & 10 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 2, & 7 \\ 1, & 1, & 1 \end{pmatrix}$ \\
$-21$ & 1 & 21 & \EISdots{2} & $\mathfrak{R}3$ $\mathfrak{R}7$ & $\begin{pmatrix} 1, & 1, & 21 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{R}3$ $\mathfrak{N}7$ & $\begin{pmatrix} 1, & 3, & 7 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 4 \\ 0, & -1, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ $\mathfrak{R}7$ & $\begin{pmatrix} 1, & 2, & 11 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 3, & 3, & 3 \\ 0, & -1, & -1 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}3$ $\mathfrak{N}7$ & $\begin{pmatrix} 1, & 5, & 5 \\ -2, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 2, & 7 \\ 0, & 0, & -1 \end{pmatrix}$ \\
$-23$ & 1 & 23 & \EISdots{2} & $\mathfrak{R}23$ & $\begin{pmatrix} 1, & 1, & 23 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 2, & 12 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 3, & 8 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 1, & 4, & 6 \\ -1, & 0, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}23$ & $\begin{pmatrix} 2, & 3, & 5 \\ -1, & 0, & -1 \end{pmatrix}$ \\
$-25$ & 1 & 25 & \EISdots{2} & $\mathfrak{R}5$ & $\begin{pmatrix} 1, & 1, & 25 \\ 0, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 3, & 5 \\ -1, & -1, & 0 \end{pmatrix}$ \\
 & & & & $\mathfrak{N}5$ & $\begin{pmatrix} 1, & 2, & 13 \\ -1, & 0, & 0 \end{pmatrix} \quad \begin{pmatrix} 2, & 2, & 9 \\ 1, & 1, & 1 \end{pmatrix}$ \\
 & 5 & 1 & $\mathfrak{R}5$ & \EISdots{3} & $\begin{pmatrix} 1, & 5, & 5 \\ 0, & 0, & 0 \end{pmatrix}$ \\
 & & & $\mathfrak{N}5$ & \EISdots{3} & $\begin{pmatrix} 2, & 3, & 5 \\ 0, & 0, & -1 \end{pmatrix}$ \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\par\Needspace{20\baselineskip}%
\Paper{E35}{10}{Contributions to the theory of elliptic functions. IV. On a general theorem that contains the addition theorem for elliptic functions as a special case}{By Dr. phil. G. Eisenstein, Privatdozent in Berlin.}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~137--146 (\emph{Mathematische Werke}, no.~28d)}{Crelle 35 (1847)}{Contributions to the theory of elliptic functions. IV. On a general theorem that contains the addition theorem for elliptic functions as a special case}%
\leavevmode \Pg{35:137} \emph{Gauss} added a series of new proofs of the law of quadratic reciprocity to the ones he had already found, partly to ease the way to the far more difficult theory of biquadratic residues. Following his example, it may not be out of place to keep bringing out new sides of the fundamental theorems on elliptic functions, in the hope that one turn or another may help clarify the properties of \emph{Abel}ian functions and make them easier to investigate. --- Thus we recently saw \emph{Hermite,} starting from the trigonometric series that make up the numerator and denominator of the elliptic functions, arrive at \emph{Abel}'s theorem for these functions. He relied on the same principle to which I called attention in vol.~27 of this journal, p.~187: every homogeneous combination of those series gives another similar series. --- Here too belongs the elegant method by which \emph{Richelot} extended \emph{Lagrange}'s method of integration to \emph{Abel}ian functions.

In No.~II of these contributions I gave a proof of the addition theorem that rests chiefly on the fact that the derivatives of even order of elliptic functions can be expressed as polynomial expressions in these functions, and their derivatives of odd order as products of polynomial expressions and the radical. The proof that follows rests on the same principle but differs from the first in essential points. It also shows clearly why the method fails when the function under the square root \Pg{35:138} rises to a degree higher than the fourth, although the property of the derivatives just mentioned still holds even then.

Let $x = \varphi(t)$ be the function of $t$ for which
\[ t = \int_0 \frac{\partial x}{\varDelta(x)}, \]
where for brevity $\varDelta(x)$ denotes the square root of the even polynomial of degree $2n$
\[ x^{2n} + bx^{2n-2} + \EISdots{4} + ex^2 + 1 = \lambda(x), \]
namely $\varDelta(x) = \sqrt{(\lambda(x))}$. Since by this assumption $\frac{\partial x}{\partial t} = \varDelta(x)$, $\left(\frac{\partial x}{\partial t}\right)^2 = \lambda(x)$, $\frac{\partial^2 x}{\partial t^2} = \frac{1}{2}\cdot\frac{\lambda'(x)}{\varDelta(x)}\cdot\frac{\partial x}{\partial t} = \frac{1}{2}\lambda'(x) = nx^{2n-1} + (n-1)bx^{2n-3} + \mathrm{etc.}$, the first two derivatives of any function $\boldsymbol{F}(x)$ of $x$ with respect to $t$ are expressed as follows:
\begin{align*}
\frac{\partial \boldsymbol{F}(x)}{\partial t} = \boldsymbol{F}'(x)\varDelta(x), \qquad \frac{\partial^2 \boldsymbol{F}(x)}{\partial t^2} &= \boldsymbol{F}'(x)\frac{\partial^2 x}{\partial t^2} + \boldsymbol{F}''(x)\left(\frac{\partial x}{\partial t}\right)^2 \\
&= \boldsymbol{F}'(x)(nx^{2n-1} + (n-1)bx^{2n-3} + \mathrm{etc.}) \\
&\quad + \boldsymbol{F}''(x)(x^{2n} + bx^{2n-2} + \mathrm{etc.}).
\end{align*}
We see at once that if $\boldsymbol{F}(x)$ is a polynomial in $x$, then $\frac{\partial^2 \boldsymbol{F}(x)}{\partial t^2}$ will also be a polynomial in $x$, of degree $2n - 2$ higher than that of $\boldsymbol{F}(x)$ (higher by 2 for elliptic functions, by 0 for sines). In fact, if $\boldsymbol{A}x^{\mu}$ is the highest term in $\boldsymbol{F}(x)$, the highest term in $\frac{\partial^2 \boldsymbol{F}(x)}{\partial t^2}$ will be
\[ \mu \boldsymbol{A}x^{\mu-1}\cdot nx^{2n-1} + \mu(\mu-1)\boldsymbol{A}x^{\mu-2}\cdot x^{2n} = \mu(\mu+n-1)\boldsymbol{A}x^{\mu+2n-2}. \]
If, then, we start from $x$ itself as the simplest polynomial and successively form its derivatives of even order with respect to $t$, they will all be polynomials in $x$ whose degrees keep rising by $2n - 2$, and the highest terms of
\[ x, \quad \frac{\partial^2 x}{\partial t^2}, \quad \frac{\partial^4 x}{\partial t^4}, \quad \mathrm{etc.}, \quad \frac{\partial^{2\mu} x}{\partial t^{2\mu}}, \ \text{are, respectively:} \]

\begin{gather*}
x, \quad nx^{2n-1}, \quad n(2n-1)(3n-2)x^{4n-3}, \quad \mathrm{etc.}, \\
n(2n-1)(3n-2)\EISdots{4}((2\mu-1)n-2\mu+2)x^{2\mu n-2\mu+1},
\end{gather*}
so we can write:
\[ \tag*{(1.)} \frac{\partial^{2\mu} x}{\partial t^{2\mu}} = n(2n-1)(3n-2)\EISdots{4}((2\mu-1)n-2\mu+2)x^{2\mu n-2\mu+1} + \boldsymbol{N}, \]
where the number of numerical factors whose product forms the coefficient \Pg{35:139} of the highest term is $2\mu - 1$, and $\boldsymbol{N}$ stands for all the terms containing powers of $x$ lower than the $(2\mu n - 2\mu + 1)$th. Here and in what follows, whenever only the highest term of a polynomial concerns me, I will write that term alone and indicate the sum of all the remaining terms by $+\boldsymbol{N}$. Conversely, whenever only the lowest or initial term of a polynomial or an infinite series arranged in \emph{ascending} powers of the variable concerns me, I will append the sum of the higher terms to it as $+\boldsymbol{H}$. --- For elliptic functions $n = 2$, and for them formula (1.) becomes
\[
\tag*{(1$'$.)} \frac{\partial^{2\mu}x}{\partial t^{2\mu}} = (2\mu)!\,x^{2\mu+1} + \boldsymbol{N}.
\]
It is also easy to see that the polynomial on the right in (1.) or (1$'$.) contains only odd powers of $x$.

To get the general expression for the derivatives of odd order of $x$ with respect to $t$, differentiate (1.) once more with respect to $t$:
\[
\tag*{(2.)} \frac{\partial^{2\mu+1}x}{\partial t^{2\mu+1}} = \varDelta(x)\{n(2n-1)(3n-2)\EISdots{4}(2\mu n-2\mu+1)\,x^{2\mu n-2\mu} + \boldsymbol{N}\},
\]
that is, the product of $\varDelta(x)$ and an even polynomial in $x$. The new $\boldsymbol{N}$, however, is one degree lower than the one above in (1.), and for just that reason plays the same role in (2.) as the other does in (1.). For elliptic functions we have
\[
\tag*{(2$'$.)} \frac{\partial^{2\mu+1}x}{\partial t^{2\mu+1}} = \varDelta(x)\{(2\mu+1)!\,x^{2\mu} + \boldsymbol{N}\}.
\]

Besides these expansions of the derivatives of $x$ in \emph{descending} powers of $x$, in which only the highest terms are computed and the rest merely indicated, we also need the expansions of $t^h$ and $\frac{t^h}{\varDelta(x)}$ in \emph{ascending} powers of $x$, or rather only the lowest, that is, the initial terms of these expansions. Since $\lambda(x)$, arranged in ascending powers of $x$, is to begin with 1, $\varDelta(x)$ and $\frac{1}{\varDelta(x)}$ also begin with 1, and $\int_0 \frac{\partial x}{\varDelta(x)} = t$ begins with $x$. Consequently $t^h$ begins with $x^h$, and $\frac{t^h}{\varDelta(x)}$ also begins with $x^h$. By the convention above we can therefore write:
\begin{gather*}
\tag*{(3.)} t^h = x^h + \boldsymbol{H}, \\
\tag*{(4.)} \frac{t^h}{\varDelta(x)} = x^h + \boldsymbol{H}.
\end{gather*}
\Pg{35:140} These series contain only even or only odd powers of $x$, according as $h$ is even or odd.

By \emph{Taylor}'s theorem we may write the following four expansions, in which we set $\varphi(u) = y$, so that $y$ is the same function of $u$ as $x$ is of $t$, and $u$ is the same function of $y$ as $t$ is of $x$:
\begin{align*}
\varphi(t + u) &= x + \frac{\partial x}{\partial t} \cdot \frac{u}{1!} + \frac{\partial^2 x}{\partial t^2} \cdot \frac{u^2}{2!} + \mathrm{etc.} = \EISsum_{\mu=0}^{\mu=\infty} \frac{\partial^\mu x}{\partial t^\mu} \cdot \frac{u^\mu}{\mu!}, \\
\varphi(t - u) &= x - \frac{\partial x}{\partial t} \cdot \frac{u}{1!} + \frac{\partial^2 x}{\partial t^2} \cdot \frac{u^2}{2!} - \mathrm{etc.} = \EISsum_{\mu=0}^{\mu=\infty} (-1)^\mu \frac{\partial^\mu x}{\partial t^\mu} \cdot \frac{u^\mu}{\mu!}, \\
\varphi(u + t) &= y + \frac{\partial y}{\partial u} \cdot \frac{t}{1!} + \frac{\partial^2 y}{\partial u^2} \cdot \frac{t^2}{2!} + \mathrm{etc.} = \EISsum_{\mu=0}^{\mu=\infty} \frac{\partial^\mu y}{\partial u^\mu} \cdot \frac{t^\mu}{\mu!}, \\
\varphi(u - t) &= y - \frac{\partial y}{\partial u} \cdot \frac{t}{1!} + \frac{\partial^2 y}{\partial u^2} \cdot \frac{t^2}{2!} - \mathrm{etc.} = \EISsum_{\mu=0}^{\mu=\infty} (-1)^\mu \frac{\partial^\mu y}{\partial u^\mu} \cdot \frac{t^\mu}{\mu!}.
\end{align*}
If we add the second of these four equations to the first and subtract the fourth from the third, note that $\varphi(u + t) = \varphi(t + u)$ and $\varphi(u - t) = -\varphi(t - u)$, and divide in each case by $2\varDelta(y)$, we get two results:
\begin{align*}
\frac{\varphi(t + u) + \varphi(t - u)}{2\varDelta(y)} &= \EISsum_{\mu=0}^{\mu=\infty} \frac{\partial^{2\mu} x}{\partial t^{2\mu}} \cdot \frac{u^{2\mu}}{\varDelta(y)(2\mu)!}, \tag*{(5.)} \\
\frac{\varphi(t + u) + \varphi(t - u)}{2\varDelta(y)} &= \EISsum_{\mu=0}^{\mu=\infty} \frac{\partial^{2\mu+1} y}{\varDelta(y)\,\partial u^{2\mu+1}} \cdot \frac{t^{2\mu+1}}{(2\mu + 1)!}. \tag*{(6.)}
\end{align*}
Since the left-hand side is the same in both equations, we can equate the two series on the right in (5.) and (6.). As we are about to see, for $n = 2$, that is, for elliptic functions, this comparison gives the addition theorem at once. For larger values of $n$ it gives a rather remarkable general theorem, which also shows why in this case there is no addition theorem of the same kind as for elliptic functions. --- In fact, we will show that the series on the right in (5.) and (6.) can be rewritten as ascending double series in powers and products of $x$ and $y$. For the series in (5.) first, use (4.) to replace $\frac{u^{2\mu}}{\varDelta(y)(2\mu)!}$ by the expansion in ascending even powers of $y$ that begins with $\frac{y^{2\mu}}{(2\mu)!}$, and use (1.) to replace the derivatives $\frac{\partial^{2\mu} x}{\partial t^{2\mu}}$ by the odd polynomials in $x$ to which they are equal, \Pg{35:141} arranging these here in ascending powers of $x$, in the reverse order from (1.). Any given power of $y$, say the $2k$th, occurs only in the first $k+1$ terms of (5.), namely for the values $\mu = 0$ to $\mu = k$, while all the terms that follow contain only powers of $y$ \emph{higher} than the $2k$th, by (4.). On the other hand, none of the odd polynomials that express the derivatives in these first $k+1$ terms contains a power of $x$ with exponent $>$ $2kn - 2k + 1$, by (1.), and this maximum exponent $2kn - 2k + 1$ occurs in just one term of the series, the $(k+1)$th. The power of $x$ corresponding to this exponent has coefficient $n(2n-1)(3n-2)\EISdots{4}((2k-1)n-2k+2)$, which for short I will call $\boldsymbol{K}$. So if we arrange the whole series (5.) in ascending powers of $y$ (with series in $x$ as coefficients), the coefficient of $y^{2k}$ contains only powers of $x$ whose exponents are $\leqq 2kn - 2k + 1$. Its highest power of $x$, the $(2kn - 2k + 1)$th, is multiplied by $\frac{\boldsymbol{K}}{(2k)!}$. In other words, if we denote by $x^{2h+1}y^{2k}$ the general term for products of powers of $x$ and $y$ in a double series in $x$ and $y$ that is odd in $x$ and even in $y$, so that in general $h$ and $k$ can independently take all integer values from 0 to $\infty$, then for the series (5.) we have
\[ 2h + 1 \leqq 2kn - 2k + 1, \]
or, what amounts to the same thing,
\[ h \leqq (n-1)k. \tag*{($\alpha$.)} \]
That is, only terms, only products of powers $x^{2h+1}y^{2k}$, that satisfy condition ($\alpha$.) can occur. Moreover, for $h = (n-1)k$ the coefficient of the product of powers is $= \frac{\boldsymbol{K}}{(2k)!}$, \emph{which for $n = 2$ reduces to} 1.

Looking at the series (6.) gives a similar result. Here we must use (3.) to expand the powers of $t$ in $\frac{t^{2\mu+1}}{(2\mu+1)!}$ in ascending odd powers of $x$, with each series beginning with $\frac{x^{2\mu+1}}{(2\mu+1)!}$. Following (2.), we must express the derivatives of odd order divided by $\varDelta(y)$, $\frac{\partial^{2\mu+1}y}{\varDelta(y)\partial u^{2\mu+1}}$, \Pg{35:142} as
\[ n(2n-1)(3n-2)\EISdots{4}(2\mu n - 2\mu + 1)y^{2\mu n - 2\mu} + \boldsymbol{N}, \]
that is, as even polynomials in $y$ of degree $2\mu n - 2\mu$ in each case. If we now fix a particular power of $x$, say the $(2h + 1)$th, we find it only in the first $h + 1$ terms of the series (6.), which correspond to $\mu = 0, 1, 2,$ through $h$, for in the remaining terms $\frac{t^{2\mu+1}}{(2\mu+1)!}$ already begins with higher powers of $x$. The powers of $y$ that multiply this particular power of $x$ in those first $h + 1$ terms nowhere exceed the $(2hn - 2h)$th, and this last power itself occurs in just one term, the $(h + 1)$th, multiplied by $n(2n - 1)(3n - 2)\EISdots{4}(2hn - 2h + 1)$. Thus the product of powers $y^{2hn-2h}x^{2h+1}$ has for its coefficient the quotient of the number just written by $(2h + 1)!$. In the series (6.) arranged in $x$ and $y$, then, each power $x^{2h+1}$ of $x$ occurs multiplied only by powers of $y$ of exponent $\leqq 2(n - 1)h$. That is, the general product of powers $x^{2h+1}y^{2k}$ of the expanded series (6.) satisfies the condition
\[ \tag*{($\beta$.)} k \leqq (n - 1)h, \]
and when $k = (n - 1)h$ we can determine the coefficient of the product a priori. For elliptic functions it is $= 1$.

Since the two double series (5.) and (6.) must agree for every value of $x$ and $y$, and are only different arrangements of one and the same double series in ascending powers and products of powers of $x$ and $y$, no terms missing from the first can occur in the second, and vice versa. The single double series into which the two series obtained by expanding (5.) and (6.) merge therefore satisfies both conditions ($\alpha$.) and ($\beta$.), and we have the following theorem. One more thing to note: from the expansion of $\frac{\varphi(t + u) + \varphi(t - u)}{2\varDelta y}$ we get at once that of $\frac{\varphi(t + u) - \varphi(t - u)}{2\varDelta(x)}$ by interchanging $t$ with $u$ and $x$ with $y$; and from these two expansions we get $\varphi(t + u)$ and $\varphi(t - u)$ themselves by multiplying the first by $\varDelta(y)$ and the second by $\varDelta(x)$, and adding in one case and subtracting in the other.

\Sub{Theorem.}

\emph{Let $x = \varphi(t)$ be the function of $t$ that vanishes when $t$ does and satisfies the differential equation $\frac{\partial x}{\partial t} = \varDelta(x)$, or, what} \Pg{35:143} \emph{amounts to the same thing, for which}
\[ t = \int_{0} \frac{\partial x}{\varDelta(x)}, \]
\emph{where $\varDelta(x)$ denotes the square root of an even polynomial in $x$ of degree $2n$, in which we take the first and last coefficients to be $=1$. If we set $\varphi(u) = y$ and take the following expansions for $\varphi(t+u)$ and $\varphi(t-u)$:}
\begin{align*}
\varphi(t+u) &= \EISsum \boldsymbol{C}_{h,k} x^{2h+1} y^{2k} \varDelta(y) + \EISsum \boldsymbol{C}_{h,k} y^{2h+1} x^{2k} \varDelta(x), \\
\varphi(t-u) &= \EISsum \boldsymbol{C}_{h,k} x^{2h+1} y^{2k} \varDelta(y) - \EISsum \boldsymbol{C}_{h,k} y^{2h+1} x^{2k} \varDelta(x),
\end{align*}
\emph{then in these series, which range over positive integer and zero values of $h$ and $k$, the only values of $h$ and $k$ that occur are those that satisfy both conditions}
\[ h \leqq (n-1)k, \qquad k \leqq (n-1)h. \]
\emph{For all other values of $h$ and $k$ we have $\boldsymbol{C}_{h,k} = 0$. Moreover, for $h = (n-1)k$ the coefficient $\boldsymbol{C}_{h,k}$ takes the value}
\[ \frac{n\cdot(2n-1)(3n-2)\EISdots{4}((2k-1)n-2k+2)}{1\cdot 2\cdot 3\EISdots{4}\;2k}, \]
\emph{and for $k = (n-1)h$ the value}
\[ \frac{n\cdot(2n-1)(3n-2)\EISdots{4}(2hn-2h+1)}{1\cdot 2\cdot 3\EISdots{4}(2h+1)}. \]

In the special case of elliptic functions, where $n = 2$, the conditions of the theorem become
\[ h \leqq k \quad \mathrm{and} \quad k \leqq h; \]
so they reduce to $k = h$, and the coefficient $\boldsymbol{C}_{h,h}$ is $= 1$. The series therefore become simple geometric series in this case, and summing them gives the addition theorem, namely:
\begin{align*}
\varphi(t+u) &= \EISsum x^{2h+1} y^{2h} \varDelta(y) + \EISsum y^{2h+1} x^{2h} \varDelta(x) = \frac{x\varDelta(y) + y\varDelta(x)}{1 - x^2 y^2}, \\
\varphi(t-u) &= \EISsum x^{2h+1} y^{2h} \varDelta(y) - \EISsum y^{2h+1} x^{2h} \varDelta(x) = \frac{x\varDelta y - y\varDelta x}{1 - x^2 y^2}.
\end{align*}

\EISrule

To put the proof of our theorem in a still clearer light, I will use separate letters for the coefficients in the expansions of the derivatives and of the powers of the integrals $t$ and $u$. Let \Pg{35:144}
\begin{gather*}
\frac{\partial^{2\mu} x}{\partial t^{2\mu}} = \alpha_0^{(\mu)} x + \alpha_1^{(\mu)} x^3 + \alpha_2^{(\mu)} x^5 + \mathrm{etc.}, \\
\frac{\partial^{2\mu+1} y}{\varDelta(y)\,\partial u^{2\mu+1}} = \beta_0^{(\mu)} \quad + \beta_1^{(\mu)} y^2 + \beta_2^{(\mu)} y^4 + \mathrm{etc.}, \\
\frac{t^{2\mu+1}}{(2\mu+1)!} = \gamma_0^{(\mu)} x + \gamma_1^{(\mu)} x^3 + \gamma_2^{(\mu)} x^5 + \mathrm{etc.}, \\
\frac{u^{2\mu}}{\varDelta(y)(2\mu)!} = \delta_0^{(\mu)} \quad + \delta_1^{(\mu)} y^2 + \delta_2^{(\mu)} y^4 + \mathrm{etc.};
\end{gather*}
then, and this is the heart of the proof, $\alpha_\sigma^{(\mu)}$ and $\beta_\sigma^{(\mu)}$ vanish as soon as $\sigma > (n-1)\mu$, that is, when $(n-1)\mu < \sigma$; and $\gamma_\sigma^{(\mu)}$, $\delta_\sigma^{(\mu)}$ vanish when $\sigma < \mu$, that is, as soon as $\mu > \sigma$. Substituting these series, we now get the following for the right-hand sides of (5.) and (6.):
\begin{gather*}
\frac{\varphi(t+u) + \varphi(t-u)}{2\varDelta(y)} \tag*{(5.)} \\
= \EISsum_{\mu=0}^{\mu=\infty} \{[\alpha_0^{(\mu)} x + \alpha_1^{(\mu)} x^3 + \mathrm{etc.}]\,[\delta_0^{(\mu)} + \delta_1^{(\mu)} y^2 + \delta_2^{(\mu)} y^4 + \mathrm{etc.}]\},
\end{gather*}
\begin{gather*}
\frac{\varphi(t+u) + \varphi(t-u)}{2\varDelta(y)} \tag*{(6.)} \\
= \EISsum_{\mu=0}^{\mu=\infty} \{[\beta_0^{(\mu)} + \beta_1^{(\mu)} y^2 + \beta_2^{(\mu)} y^4 + \mathrm{etc.}]\,[\gamma_0^{(\mu)} x + \gamma_1^{(\mu)} x^3 + \gamma_2^{(\mu)} x^5 + \mathrm{etc.}]\}.
\end{gather*}

The coefficient of $x^{2h+1} y^{2k}$ in (5.) is therefore
\[ \EISsum_{\mu=0}^{\mu=\infty} \alpha_h^{(\mu)} \delta_k^{(\mu)} = \boldsymbol{C}_{h,k}, \]
and the coefficient of the same product of powers in (6.) is
\[ \EISsum_{\mu=0}^{\mu=\infty} \beta_k^{(\mu)} \gamma_h^{(\mu)} = \boldsymbol{C}_{h,k}. \]
Now $\delta_k^{(\mu)}$ vanishes for all values of $\mu$ greater than $k$, and $\gamma_h^{(\mu)}$ for all values of $\mu$ greater than $h$, so instead of running both sums for $\boldsymbol{C}_{h,k}$ from $\mu = 0$ to $\mu = \infty$, we need only run the first from $\mu = 0$ to $\mu = k$ and the second from $\mu = 0$ to $\mu = h$. Thus
\[ \boldsymbol{C}_{h,k} = \EISsum_{\mu=0}^{\mu=k} \alpha_h^{(\mu)} \delta_k^{(\mu)} = \EISsum_{\mu=0}^{\mu=h} \beta_k^{(\mu)} \gamma_h^{(\mu)}. \]
Since, on the other hand, $\alpha_h^{(\mu)}$ vanishes for all values of $\mu$ that make $(n-1)\mu < h$, and $\beta_k^{(\mu)}$ for all values of $\mu$ that make $(n-1)\mu < k$, the entire first sum vanishes if $(n-1)k < h$, and the entire second sum if $(n-1)h < k$. If $(n-1)k = h$, the first sum reduces to the single term
\[ \alpha_{(n-1)k}^{(k)} \delta_k^{(k)} = \frac{n(2n-1)(3n-2)\EISdots{4}((2k-1)n - 2k + 2)}{1 \cdot 2 \cdot 3 \EISdots{4}\, 2k}, \]
\Pg{35:145} which corresponds to $\mu = k$; and if $(n - 1)h = k$, the second sum reduces to its last term
\[ \beta^{(h)}_{(n-1)h}\gamma^{(h)}_{h} = \frac{n(2n - 1)(3n - 2)\EISdots{4}(2hn - 2h + 1)}{1 \cdot 2 \cdot 3\EISdots{4}(2h + 1)}. \]
In general, in the first sum for $\boldsymbol{C}_{h,k}$ we will omit all the initial values of $\mu$ that make $(n - 1)\mu < h$, and instead of starting the sum at $\mu = 0$, start it at the smallest value of $\mu$ for which $(n - 1)\mu \geqq h$ first holds. If this minimum for $\mu$ is already greater than $k$, the sum has no terms, of course, and vanishes. But if the minimum lies between 0 and $k$ or coincides with $k$, the sum actually has as many terms as there are integers from this minimum through $k$, both inclusive. That is, for $\mu$ we must take all integer values that satisfy
\[ \frac{h}{n - 1} \leqq \mu \leqq k; \]
their number, by the way, is $1 + \boldsymbol{E}\left(k - \frac{h}{n - 1}\right)$, which becomes 1 for elliptic functions. In the same way, instead of starting the second sum at $\mu = 0$, we can start it at the smallest value of $\mu$ for which $(n - 1)\mu \geqq k$ first holds, and the sum has no terms if this minimum for $\mu$ is already greater than $h$, since the sum goes only as far as $h$. If, on the other hand, this minimum is below $h$ or coincides with $h$, as happens when $(n - 1)h \geqq k$, we must take for $\mu$ all the values that satisfy
\[ \frac{k}{n - 1} \leqq \mu \leqq h. \]
Their number is $1 + \boldsymbol{E}\left(h - \frac{k}{n - 1}\right)$; for elliptic functions, 1.

There are just a few consequences of these considerations that I will pause over for a moment, leaving the rest to the reader. I multiply the equation
\[ \boldsymbol{C}_{h,k} = \EISsum_{\mu=0}^{\mu=k} \alpha^{(\mu)}_{h}\delta^{(\mu)}_{k} = \EISsum_{\mu=0}^{\mu=h} \beta^{(\mu)}_{k}\gamma^{(\mu)}_{h} \]
by $x^{2h+1}$, sum over $h$ from $h = 0$ to $h = \infty$, and get
\[ \EISsum_{\mu=0}^{\mu=k} \delta^{(\mu)}_{k} \cdot \frac{\partial^{2\mu} x}{\partial t^{2\mu}} = \EISsum_{h=0}^{h=\infty}\Sic{204} \Bigl(\EISsum_{\mu=0}^{\mu=h} \beta^{(\mu)}_{k}\gamma^{(\mu)}_{h}\Bigr) x^{2h+1}\Sic{205} = \EISsum_{h=\boldsymbol{E}\left(\frac{k}{n-1}\right)}^{h=(n-1)k} \boldsymbol{C}_{h,k}\, x^{2h+1}, \]
which for elliptic functions reduces to $x^{2k+1}$. I multiply the same equation by $y^{2k}$, sum over $k$ from $k = 0$ to $k = \infty$, and get \Pg{35:146}
\begin{gather*}
\EISsum_{k=\boldsymbol{E}\left(\frac{h}{n-1}\right)}^{k=(n-1)h} \boldsymbol{C}_{h,k}\, y^{2k} = \EISsum_{\mu=0}^{\mu=h} \gamma_h^{(\mu)} \cdot \frac{\partial^{2\mu+1} y}{\varDelta(y)\, \partial u^{2\mu+1}}, \quad \text{and consequently also} \\
\varDelta(x) \EISsum_{k=\boldsymbol{E}\left(\frac{h}{n-1}\right)}^{k=(n-1)h} \boldsymbol{C}_{h,k}\, x^{2k} = \EISsum_{\mu=0}^{\mu=h} \gamma_h^{(\mu)} \cdot \frac{\partial^{2\mu+1} x}{\partial t^{2\mu+1}},
\end{gather*}
which on the left reduces to $x^{2h}$ for elliptic functions. Cf. also \emph{Jacobi}, ``Fundamenta nova theoriae functionum ellipticarum'', p.~126.

I will also set up the following expansions to substitute into the formula of the theorem:
\begin{align*}
x^{2\mu+1} &= \eta_0^{(\mu)} t + \eta_1^{(\mu)} t^3 + \eta_2^{(\mu)} t^5 + \mathrm{etc.}, \\
x^{2\mu} \varDelta(x) &= \vartheta_0^{(\mu)} + \vartheta_1^{(\mu)} t^2 + \vartheta_2^{(\mu)} t^4 + \mathrm{etc.},
\end{align*}
and the analogous ones for $y$ and $u$. If we put these series, in which $\eta_\sigma^{(\mu)}$ and $\vartheta_\sigma^{(\mu)}$ are zero as soon as $\mu > \sigma$, into the formula
\[ \varphi(t+u) = \EISsum \boldsymbol{C}_{h,k}\, x^{2h+1} y^{2k} \varDelta(y) + \EISsum \boldsymbol{C}_{h,k}\, y^{2h+1} x^{2k} \varDelta(x), \]
we get
\begin{gather*}
\varphi(t+u) = \EISsum \boldsymbol{C}_{h,k}\, x^{2h+1} (\vartheta_0^{(k)} + \vartheta_1^{(k)} u^2 + \mathrm{etc.}) + \EISsum \boldsymbol{C}_{h,k}\, x^{2k} \varDelta(x) (\eta_0^{(h)} u + \eta_1^{(h)} u^3 + \mathrm{etc.}), \\
\varphi(t+u) = \EISsum \boldsymbol{C}_{h,k}\, y^{2k} \varDelta(y) (\eta_0^{(h)} t + \eta_1^{(h)} t^3 + \mathrm{etc.}) + \EISsum \boldsymbol{C}_{h,k}\, y^{2h+1} (\vartheta_0^{(k)} + \vartheta_1^{(k)} t^2 + \mathrm{etc.}).
\end{gather*}
Now arrange the first series in powers of $u$ and the second in powers of $t$, and compare them with the expansions of $\varphi(t+u)$ given by \emph{Taylor}'s theorem. Then it follows that
\begin{align*}
\frac{1}{(2\mu)!} \cdot \frac{\partial^{2\mu} x}{\partial t^{2\mu}} &= \EISsum_{h,k} \vartheta_\mu^{(k)} \boldsymbol{C}_{h,k}\, x^{2h+1}, & \frac{1}{(2\mu+1)!} \cdot \frac{\partial^{2\mu+1} x}{\partial t^{2\mu+1}} &= \EISsum_{h,k} \eta_\mu^{(h)} \boldsymbol{C}_{h,k}\, x^{2k} \varDelta(x), \\
\frac{1}{(2\mu+1)!} \cdot \frac{\partial^{2\mu+1} y}{\partial u^{2\mu+1}} &= \EISsum \eta_\mu^{(h)} \boldsymbol{C}_{h,k}\, y^{2k} \varDelta(y), & \frac{1}{(2\mu)!} \cdot \frac{\partial^{2\mu} y}{\partial u^{2\mu}} &= \EISsum \vartheta_\mu^{(k)} \boldsymbol{C}_{h,k}\, y^{2h+1}.
\end{align*}
In these series $\eta_\mu^{(h)}$ and $\vartheta_\mu^{(k)}$ vanish as soon as $h > \mu$ and $k > \mu$, respectively. Since $\boldsymbol{C}_{h,k}$ vanishes as soon as $k > (n-1)h$ and as soon as $h > (n-1)k$, we get back by this route the expansion of the $2\mu$th derivative of $x$ with respect to $t$, or of $y$ with respect to $u$, as a polynomial of degree $2\mu(n-1)+1$, and that of the $(2\mu+1)$th derivative as the product of a polynomial of degree $2\mu(n-1)$ and $\varDelta(x)$. It is easy to prove from this that the property stated in the general theorem above is an \emph{exclusive} property of \emph{Abel}ian integrals, so that every function satisfying the theorem is necessarily the inversion of an \emph{Abel}ian integral.

\Closing{Berlin, February 1847.}

\par\Needspace{22\baselineskip}%
\Paper{E36}{}{Contributions to the theory of elliptic functions. V. On the differential equations satisfied by the numerator and the denominator in the elliptic transformation formulas}{}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~147--152 (\emph{Mathematische Werke}, no.~28e)}{Crelle 35 (1847)}{Contributions to the theory of elliptic functions. V. On the differential equations satisfied by the numerator and the denominator in the elliptic transformation formulas}%
\leavevmode \Pg{35:147} The second-order differential equations that \emph{Jacobi} set up to determine the numerator and denominator of the transformation formulas for elliptic functions have always held the greatest interest for me. In an earlier paper I already tried to reach them by a route different from the one \emph{Jacobi} took.\footnote{\emph{Jacobi's} proof rests on the theory of transforming elliptic integrals of the second kind.} If I now return to the same subject, it is because I believe I have found the simplest principles, and the true ones, for deriving those differential equations: principles that may be useful in other investigations too, and that I therefore want to set out here.

If any differential equation between two variables $x$ and $y$ is satisfied by an algebraic integral, we can always put that integral in the form $\boldsymbol{U} = 0$, where $\boldsymbol{U}$ is a polynomial in $x$ and $y$. We assume that the differential equation itself is algebraic, that is, that the coefficients of the differentials or derivatives are algebraic combinations of $x$ and $y$; in fact, we can always put the differential equation in a form in which the differentials or derivatives occur only rationally and the coefficients are rational with respect to one of the variables, say $x$. If we use the equations derived from $\boldsymbol{U} = 0$, namely $\partial \boldsymbol{U} = 0$, $\partial^2 \boldsymbol{U} = 0$, and so on, to eliminate all the differentials of $x$ and $y$ from the given differential equation, we will arrive at a result of elimination $\boldsymbol{R} = 0$, where $\boldsymbol{R}$ is a polynomial in $x$ with coefficients that depend on $y$. Now the equation $\boldsymbol{R} = 0$ is satisfied whenever we substitute a root of the equation $\boldsymbol{U} = 0$ for $x$ in $\boldsymbol{R}$, so $\boldsymbol{R} = 0$ has all the roots of the equation $\boldsymbol{U} = 0$; all these roots are functions of $y$ alone, and since the equation $\boldsymbol{U} = 0$, solved for $x$, cannot have \emph{equal} roots as long as $y$ remains general, \emph{$\boldsymbol{R}$ must be algebraically divisible by $\boldsymbol{U}$}; \Pg{35:148} so if we set the quotient of the division $= \boldsymbol{R}_1$, we get
\[ \boldsymbol{R} = \boldsymbol{U}\boldsymbol{R}_1, \]
where $\boldsymbol{R}_1$ is a new polynomial in $x$ whose degree is lower than that of $\boldsymbol{R}$ by the degree of $\boldsymbol{U}$; moreover, $\boldsymbol{R}_1$ is also a polynomial in $y$ provided that $\boldsymbol{R}$ has this property and the highest power of $x$ in $\boldsymbol{U}$ has coefficient 1. Since repeated differentiation of the given differential equation gives new equations that the algebraic integral $\boldsymbol{U} = 0$ also satisfies, we can get infinitely many such results of elimination $\boldsymbol{R} = 0$, each of which is satisfied whenever $\boldsymbol{U} = 0$, and we pick out the one, or try to combine several to get a result $\boldsymbol{R} = 0$, in which the degree of $\boldsymbol{R}$, and hence that of $\boldsymbol{R}_1$, is as low as possible. Now to find $\boldsymbol{R}_1$, differentiate the equation $\boldsymbol{R} = \boldsymbol{U}\boldsymbol{R}_1$, in which $x$ and $y$ can be treated as independent variables, with respect to $x$ alone; this gives
\[ \boldsymbol{R}' = \boldsymbol{U}\boldsymbol{R}'_1 + \boldsymbol{U}'\boldsymbol{R}_1, \]
so for all values of $x$ that make $\boldsymbol{U} = 0$, we have $\boldsymbol{R}' = \boldsymbol{U}'\boldsymbol{R}_1$ and $\boldsymbol{R}_1 = \frac{\boldsymbol{R}'}{\boldsymbol{U}'}$. If, with the aid of the given differential equation, we succeed in expressing this particular value of $\boldsymbol{R}_1$, which appears as a quotient, on the assumption that $\boldsymbol{U} = 0$, by a polynomial in $x$ that I will denote by $\boldsymbol{S}_1$, then the two polynomials $\boldsymbol{R}_1$ and $\boldsymbol{S}_1$ are equal for all values of $x$ that make $\boldsymbol{U} = 0$, and for those same values of $x$ we have $\boldsymbol{R}_1 - \boldsymbol{S}_1 = 0$. Hence $\boldsymbol{R}_1 - \boldsymbol{S}_1$ is algebraically divisible by $\boldsymbol{U}$ for all values of $x$; we therefore have an equation of the form
\[ \boldsymbol{R}_1 = \boldsymbol{U}\boldsymbol{R}_2 + \boldsymbol{S}_1, \]
where $\boldsymbol{R}_2$ is again a polynomial in $x$ and of lower degree than $\boldsymbol{R}_1$. If we go on in this way, reducing the task of finding $\boldsymbol{R}_2$ to finding a function of lower degree, and so on, we finally come either to a constant with respect to $x$ or to a function that can be found by other methods. If the procedure succeeds, it is easy to see that it leads to an expression for $\boldsymbol{R}$ arranged, as it were, in powers of $\boldsymbol{U}$, and since $\boldsymbol{R}$ is made up only of the partial derivatives of $\boldsymbol{U}$ with respect to $x$ and $y$, we get a partial differential equation for finding $\boldsymbol{U}$. If we actually carry out the differentiations with respect to $y$ \Pg{35:149} in this partial differential equation, we get an ordinary differential equation in $x$ which, since it holds quite independently of the value of $y$, can be split appropriately with respect to $y$ and then gives a series of ordinary differential equations from which to find the coefficients in $\boldsymbol{U}$ as functions of $x$ alone.

To return from these general considerations, which can also be extended to more than two variables, to our subject, let $\boldsymbol{U} = 0$ be, if possible, an algebraic integral of a differential equation of the form
\[ \frac{\partial x}{\sqrt{\varphi(x)}} = \frac{\partial y}{\sqrt{\psi(y)}}, \]
where $\varphi(x)$ is a polynomial in $x$ of degree $\mu$ and $\psi(y)$ may be any function of $y$. Let the degree of $\boldsymbol{U}$ in $x$, which, following \emph{Abel}, I will denote by $\delta \boldsymbol{U}$, be $= n$. To shorten the calculation, introduce in place of $x$ a new variable $t$ by the relation $\frac{\partial x}{\sqrt{\varphi(x)}} = \partial t$, so that our differential equation becomes
\[ \frac{\partial y}{\partial t} = \sqrt{\psi(y)}, \qquad \partial y^2 = \psi(y)\partial t^2. \]
Differentiating the equation $\boldsymbol{U} = 0$ gives
\[ \left(\frac{\partial \boldsymbol{U}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial y}{\partial t} = 0, \]
and if we eliminate the irrational function $\sqrt{\varphi(x)}$ contained in $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)$, we get
\[ \left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2 = 0. \]
The expression on the left of this equation really is a polynomial in $x$ of degree $2n + \mu - 2$, for we have $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 = \left(\frac{\partial \boldsymbol{U}}{\partial x}\right)^2\left(\frac{\partial x}{\partial t}\right)^2 = \varphi(x)\left(\frac{\partial \boldsymbol{U}}{\partial x}\right)^2$, where $\varphi(x)$ is of degree $\mu$, $\left(\frac{\partial \boldsymbol{U}}{\partial x}\right)$ of degree $n - 1$, $\left(\frac{\partial \boldsymbol{U}}{\partial x}\right)^2$ of degree $2n - 2$, and hence $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2$ of degree $2n + \mu - 2$, while $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)$ is of the same degree as $\boldsymbol{U}$, so that $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2$ is of degree $2n$; as soon, then, as $\mu \geqq 2$, the whole expression above is of degree $2n + \mu - 2$. Now since the polynomial
\[ \left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2 \]
\Pg{35:150} vanishes for every value of $x$ satisfying the equation $\boldsymbol{U} = 0$, it is algebraically divisible by $\boldsymbol{U}$. Let
\[ \left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2 = \boldsymbol{U}\boldsymbol{V}; \]
then $\boldsymbol{V}$ is of degree $n + \mu - 2$, namely $\delta \boldsymbol{V} = 2n + \mu - 2 - \delta \boldsymbol{U} = n + \mu - 2$. To find $\boldsymbol{V}$, or at least the particular value that $\boldsymbol{V}$ takes when a root of the equation $\boldsymbol{U} = 0$ is substituted for $x$, differentiate with respect to $t$ alone, treating $y$ as constant, and then set $\boldsymbol{U} = 0$; this gives
\[ 2\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) - 2\psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right) = \boldsymbol{V}\left(\frac{\partial \boldsymbol{U}}{\partial t}\right). \]
To divide the expression on the left by $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)$, we must substitute for $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)$ its value from the equation $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial y}{\partial t} = 0$, or $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\sqrt{\psi(y)} = 0\Sic{209}$; if we divide at once by $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)$, we get
\[ 2\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) + 2\sqrt{\psi(y)}\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right) = \boldsymbol{V}. \]
Simple as this expression for the \emph{particular} value of $\boldsymbol{V}$ is, it still cannot take us any further or help us find the \emph{general} value of $\boldsymbol{V}$, for it is not a polynomial in $x$;\footnote{A value is general here if the variables $x$ and $y$ in it can be taken to be entirely independent of one another; it is particular if it holds only insofar as the variables $x$ and $y$ are linked by the equation $\boldsymbol{U} = 0$.} $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right)$ is indeed a polynomial, but $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right)$ is not, since it still contains the radical $\sqrt{\varphi(x)}$; we must therefore replace $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right)$ by another expression. Now if we take the total derivative of the equation $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial y}{\partial t} = 0$ once more with respect to $t$, we get
\[ \left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) + 2\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right)\frac{\partial y}{\partial t} + \left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right)\left(\frac{\partial y}{\partial t}\right)^2 + \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial^2 y}{\partial t^2} = 0. \]
Subtracting this from the expression for $\boldsymbol{V}$,
\begin{align*}
\boldsymbol{V} &= 2\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) + 2\left(\frac{\partial^2 \boldsymbol{U}}{\partial t\,\partial y}\right)\frac{\partial y}{\partial t} \quad \text{gives} \\
\boldsymbol{V} &= \left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) - \left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right)\left(\frac{\partial y}{\partial t}\right)^2 - \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial^2 y}{\partial t^2}.
\end{align*}
\Pg{35:151} This expression for $\boldsymbol{V}$ is certainly a polynomial in $x$, for
\[
\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) = \left(\frac{\partial^2 \boldsymbol{U}}{\partial x^2}\right)\left(\frac{\partial x}{\partial t}\right)^2 + \left(\frac{\partial \boldsymbol{U}}{\partial x}\right)\frac{\partial^2 x}{\partial t^2} = \left(\frac{\partial^2 \boldsymbol{U}}{\partial x^2}\right)\varphi(x) + \frac{1}{2}\left(\frac{\partial \boldsymbol{U}}{\partial x}\right)\varphi'(x)
\]
is a polynomial of degree $n + \mu - 2$; $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)$ and $\left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right)$, like $\boldsymbol{U}$, are polynomials of degree $n$, because partial differentiation with respect to $y$ cannot change anything in this respect; finally, $\left(\frac{\partial y}{\partial t}\right)^2 = \psi(y)$ and $\frac{\partial^2 y}{\partial t^2} = \frac{1}{2}\psi'(y)$ do not contain $x$ at all. So the last expression we set down for $\boldsymbol{V}$ really is a polynomial in $x$, and we see that it is of degree $n + \mu - 2$, so that its degree is $= \delta \boldsymbol{V}$. The difference between the general $\boldsymbol{V}$ and that expression is therefore divisible by $\boldsymbol{U}$, by the general principles explained at the beginning, and for every value of $x$ and $y$ we have
\[
\boldsymbol{V} = \left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) - \left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right)\left(\frac{\partial y\Sic{210}}{\partial t}\right)^2 - \left(\frac{\partial \boldsymbol{U}}{\partial y}\right)\frac{\partial^2 y}{\partial t^2} + \boldsymbol{U}\boldsymbol{W},
\]
where $\boldsymbol{W}$ is a polynomial in $x$. The degree of $\boldsymbol{W}$ is easy to find, for $\delta(\boldsymbol{U}\boldsymbol{W}) = \delta \boldsymbol{V} = n + \mu - 2$, $\delta \boldsymbol{U} = n$, and consequently $\delta \boldsymbol{W} = \mu - 2$; the degree of $\boldsymbol{W}$, and this is a very important point, is thus entirely independent of the degree of $\boldsymbol{U}$ and depends only on that of the function $\varphi(x)$.

If we now substitute the general value just found for $\boldsymbol{V}$ in the equation
\[
\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2 = \boldsymbol{U}\boldsymbol{V},
\]
replace $\left(\frac{\partial y}{\partial t}\right)^2$ and $\frac{\partial^2 y}{\partial t^2}$ by their values $\psi(y)$ and $\frac{1}{2}\psi'(y)$, and turn the differentiations with respect to $t$, if we like, into differentiations with respect to $x$, we get a very general theorem, namely a partial differential equation for $\boldsymbol{U}$ that can be split as soon as we specify how $\boldsymbol{U}$ is composed with respect to $y$.

Let $\boldsymbol{U}$ be of the form $\boldsymbol{P} + \boldsymbol{Q}y$, where $\boldsymbol{P}$ and $\boldsymbol{Q}$ are independent of $y$, $\delta \boldsymbol{P} = n$, $\delta \boldsymbol{Q} = n - 1$, and in $\boldsymbol{P}$ the coefficient of the highest term is $= 1$; thus if we arrange $\boldsymbol{U}$ in powers of $x$, the coefficient of the highest term is $= 1$, and the remaining coefficients are of the form $a + by$, with $a$ and $b$ constant. Let $\varphi(x)$ and $\psi(y)$ also be polynomials of the fourth degree. Under these assumptions, which hold in the transformation of elliptic integrals, we have $\left(\frac{\partial \boldsymbol{U}}{\partial y}\right) = \boldsymbol{Q}$, $\left(\frac{\partial^2 \boldsymbol{U}}{\partial y^2}\right) = 0$, $\left(\frac{\partial \boldsymbol{U}}{\partial t}\right) = \left(\frac{\partial \boldsymbol{P}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{Q}}{\partial t}\right)y$, $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) = \left(\frac{\partial^2 \boldsymbol{P}}{\partial t^2}\right) + \left(\frac{\partial^2 \boldsymbol{Q}}{\partial t^2}\right)y$, $\delta \boldsymbol{W} = 2$. On substituting \Pg{35:152} these values, the partial differential equation becomes
\[
\left\{\left(\frac{\partial \boldsymbol{P}}{\partial t}\right) + \left(\frac{\partial \boldsymbol{Q}}{\partial t}\right) y\right\}^2 - \psi(y)\,\boldsymbol{Q}^2 = \boldsymbol{U}\left\{\left(\frac{\partial^2 \boldsymbol{P}}{\partial t^2}\right) + \left(\frac{\partial^2 \boldsymbol{Q}}{\partial t^2}\right) y - \frac{1}{2}\boldsymbol{Q}\psi'(y) + \boldsymbol{U}\boldsymbol{W}\right\}. \tag*{(1.)}
\]
It is easy to see from the form we have specified for $\boldsymbol{U}$ that both $\boldsymbol{V}$ and $\boldsymbol{W}$ will also be polynomials in $y$. As for the degrees of these polynomials in $y$, the degree of the expression
\[
\left(\frac{\partial \boldsymbol{U}}{\partial t}\right)^2 - \psi(y)\left(\frac{\partial \boldsymbol{U}}{\partial y}\right)^2,
\]
which is $= \boldsymbol{U}\boldsymbol{V}$, is obviously equal to that of $\psi(y)$, and so $= 4$, which makes the degree of $\boldsymbol{V}$ equal to 3; the expression found for $\boldsymbol{V} - \boldsymbol{U}\boldsymbol{W}$,
\[
\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right) - \frac{1}{2}\boldsymbol{Q}\psi'(y),
\]
is obviously of the same degree, 3, for its degree in $y$ is equal to that of $\psi'(y)$, because $\left(\frac{\partial^2 \boldsymbol{U}}{\partial t^2}\right)$ is only of the first degree, whereas $\psi'(y)$ is of the third degree; consequently $\boldsymbol{U}\boldsymbol{W}$ is also of the third degree at most, and $\boldsymbol{W}$ is thus of the second degree in $y$. So $\boldsymbol{W}$ is of the second degree in both $x$ and $y$, and we can set
\[
\boldsymbol{W} = p + qy + ry^2,
\]
where $p$, $q$, $r$ are of degree two in $x$ and independent of $y$. Thus all that remains is to substitute this value of $\boldsymbol{W}$ in equation (1.), arrange everything on both sides in powers of $y$, and equate the coefficients of the same powers. Splitting the equation in this way gives six equations, since both sides of equation (1.) are of the fifth degree in $y$; but only three of them are ordinary differential equations for $\boldsymbol{P}$ and $\boldsymbol{Q}$, while the other three can be used to find the three functions of $x$ of the second degree, $p$, $q$, and $r$. I leave the rest of the work, which presents no difficulties, to the reader, since all I wanted was to explain the principles and the method as clearly as possible.

\par\Needspace{26\baselineskip}%
\Paper{E37}{}{Contributions to the theory of elliptic functions. VI.\Sic{211} A close investigation of the infinite double products of which the elliptic functions are quotients, and of the double series connected with them}{}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~153--274, with a plate (\emph{Mathematische Werke}, no.~28f)}{Crelle 35 (1847)}{Contributions to the theory of elliptic functions. VI. A close investigation of the infinite double products of which the elliptic functions are quotients, and of the double series connected with them}%
\par\Needspace{5\baselineskip}%
\Pg{35:153}%
\Keep\Sec{1.}{1.}

Just as the circular functions involve infinite products whose factors are defined by vanishing in turn at all values of the variable that are terms of an arithmetic progression continued in both directions, that is, at all values of the form $\alpha m + \beta$, where $m$ stands for all the integers (positive, negative, and zero) from $-\infty$ to $\infty$ and $\alpha$, $\beta$ stand for constants, so the elliptic functions are made up of infinite double products in which the roots of the individual factors are given by the terms of an arithmetic progression with two indices, that is, by the terms of a double series whose general term has the form $\alpha m + \beta n + \gamma$, where $m$ and $n$ run simultaneously and independently through all integer values from $-\infty$ to $\infty$. The infinite products that occur in the circular functions are thus of the form
\[
\EISprod\left\{1 - \frac{x}{\alpha m + \beta}\right\},
\]
and the infinite double products that occur in the elliptic functions are of the form
\[
\EISprod\left\{1 - \frac{x}{\alpha m + \beta n + \gamma}\right\}.
\]

Before I look closely at these last infinite double products, I want first to spend a moment on the expression $\alpha m + \beta n + \gamma$ itself, in which the three constants $\alpha$, $\beta$, $\gamma$ may in general have any complex values. Let
\[
\alpha m + \beta n + \gamma = u.
\]
We can look at this expression $u$ as a form that can represent certain values. In this respect the nature of the expression plainly depends chiefly on the ratio of the two coefficients $\alpha$ and $\beta$, and $\gamma$ plays only a secondary part. If $\alpha$ and $\beta$ are in a real and rational ratio, that is, if the quotient $\frac{\beta}{\alpha}$ equals a \Pg{35:154} real and rational number, then the expression $u$ represents every value it represents infinitely often; that is, each time there are infinitely many pairs of integer values $m, n$ for which $u$ takes one and the same value. Indeed, if this is the case, let $\frac{\beta}{\alpha}$, expressed as a fraction in lowest terms, be $= \frac{\nu}{\mu}$, where $\mu$ and $\nu$ are integers with no common divisor, and set $\alpha = \mu\delta$, $\beta = \nu\delta$; then
\[ u = \delta(\mu m + \nu n) + \gamma, \]
and since the expression $\mu m + \nu n$ here represents every integer, and represents each infinitely often, the values of the expression $u$ are nothing but the values of $\delta m + \gamma$, if we think of each of them as written infinitely often. In other words, $u$ represents only the terms of a \emph{simple} arithmetic progression, but each of them infinitely often. In this case, then, the infinite double product would be nothing but an infinite simple product in which every factor had been written infinitely often; the value of the product would therefore always be infinitely large, and so this case must be ruled out altogether. For the same reasons, of course, we must rule out the case in which one of the two coefficients $\alpha$, $\beta$ (or even both) is zero. If, second, $\alpha$ and $\beta$ are in a real but irrational ratio, let $\beta = \omega\alpha$, with $\omega$ real but irrational; the expression $u$ then becomes
\[ u = \alpha(m + n\omega) + \gamma. \]
Since $\omega$ is irrational, a familiar theorem tells us that $m + n\omega$ can come as close as we please to any real quantity, and that it does so for infinitely many pairs $m, n$; so $u$ too can come arbitrarily close to every value of the form $\alpha k + \gamma$, where $k$ is any real number, for infinitely many integer values $m, n$. But as far as the infinite double product is concerned, this conclusion is no more acceptable than the one in the first case, so the second case must be rejected just like the first, unless we stipulate that we are not to take \emph{all} integer values for $m$ and $n$, but only those that satisfy a further condition: for example, that an expression $\alpha' m + \beta' n\Sic{212} + \gamma'$ similar to $u$, or rather its analytic modulus, must always lie between quite definite bounds. There remains the third case, in which $\alpha$ and $\beta$ are in a nonreal ratio, so that the coefficient of $i$\Sic{213} in the quotient of the two complex numbers $\alpha$ and $\beta$ is different from zero. This case does not present the difficulties \Pg{35:155} of the other two: whereas in those cases the number of integer values of $m$ and $n$ for which the analytic modulus of $u$ lies between given bounds is always infinitely large as soon as it is different from 0, that is, as soon as any value at all of the modulus of $u$ falls between those bounds, here the number is always finite and bounded. Let the analytic modulus of a complex number be denoted by the letter $\boldsymbol{M}$, so that $\boldsymbol{M}(p + qi) = +\sqrt{(p^2 + q^2)}$ when $p$ and $q$ are real; let $\alpha = a + a'i$, $\beta = b + b'i$, $\gamma = c + c'i$. If we set $am + bn + c = v$, the real part of $u$, and $a'm + b'n + c' = v'$, the coefficient of $i$ in $u$, we get $\boldsymbol{M}(u) = \sqrt{(v^2 + v'^2)}$; now if $\boldsymbol{M}(u)$ is to lie between certain bounds, then all the more must $v$ and $v'$, apart from their signs, lie between the same bounds, so $v - c$ and $v' - c'$ then also lie between quite definite bounds. And since in our case the determinant $ab' - ba'$ of the linear system of equations
\begin{align*}
am + bn &= v - c,\\
a'm + b'n &= v' - c',
\end{align*}
by which we can express $m$ and $n$ in terms of $v - c$ and $v' - c'$, is different from 0, $m$ and $n$ are also confined between definite bounds; and since there are only finitely many \emph{integer} values between those bounds, all the more is there only a finite number of pairs of integer values $m$, $n$ for which $\boldsymbol{M}(u)$ lies between the given bounds. In particular, then, only finitely many combinations $m$, $n$ make the analytic modulus of $u$ smaller than any given positive value. So we always assume here that the ratio of the two coefficients $\alpha$ and $\beta$ is nonreal. These considerations are not new, but it did not seem out of place to bring them out here.

The best way to study the properties of a product is to look at the logarithms of its individual factors. The variable $x$ in our product $\EISprod\left(1 - \frac{x}{u}\right)$ is taken to be an arbitrary complex number. The logarithm of $1 - \frac{x}{u}$ can be expanded in a convergent series in powers of $x$ as soon as $\boldsymbol{M}(u) > \boldsymbol{M}(x)$; it is therefore convenient for now to leave out of the product those factors for which $\boldsymbol{M}(u) \leqq \boldsymbol{M}(x)$. The number of factors to be left out is, by \Pg{35:156} what we have just seen, finite, and we denote the product of the others by
\[ \EISprod'\left(1 - \frac{x}{u}\right), \]
in which $m$ and $n$ therefore run only through the integer values satisfying the condition $\boldsymbol{M}(u) > \boldsymbol{M}(x)$. Under this assumption we have
\[ \log\left(1 - \frac{x}{u}\right) = -\frac{x}{u} - \frac{x^2}{2u^2} - \frac{x^3}{3u^3} - \frac{x^4}{4u^4} - \mathrm{etc.}, \]
and consequently the logarithm of the whole product is
\[ = -x\EISsum'\frac{1}{u} - \frac{x^2}{2}\EISsum'\frac{1}{u^2} - \frac{x^3}{3}\EISsum'\frac{1}{u^3} - \frac{x^4}{4}\EISsum'\frac{1}{u^4} - \mathrm{etc.} \tag*{(1.)} \]
The sums with the primed sign $\EISsum'$ likewise extend only over the integer values of $m$ and $n$ satisfying the condition $\boldsymbol{M}(u) > \boldsymbol{M}(x)$, and the arrangement of the values of $u$ in these double sums, that is, the order in which the terms are added, is the same as the order in which the factors of the product are to be multiplied. This transformation of the logarithm of the product is permissible as soon as we can show that the sums making up the coefficients of series (1.) converge, and that series (1.) itself converges independently of the order of its terms, hence even when we replace all the terms by their analytic moduli. To begin with the coefficients of the series, I will prove that from the third onward, inclusive, that is, for the coefficients of $x^3$, $x^4$, $x^5$, and so on to infinity, they not only converge but are entirely independent of the arrangement of the values $u$, and always take perfectly definite and identical values, no matter in what order the terms of the sums are added; the coefficients of $x$ and $x^2$, on the other hand, namely the sums $\EISsum'\frac{1}{u}$ and $\EISsum'\frac{1}{u^2}$, may indeed converge if their terms are added in a suitable order, but they do not converge in every order, nor do they always keep the same value when we pass from one arrangement of the terms in which they converge to another. What happens is that the sums
\[ \EISsum'\frac{1}{u^{\mu}} \]
converge independently of the arrangement of the terms, and even when we replace all the terms by their analytic moduli, whenever the exponent $\mu > 2$ \Pg{35:157}. Indeed, if we replace all the terms in this series by their analytic moduli, resolving $\alpha, \beta, \gamma$ into their complex values $\alpha = a + a'i$, $\beta = b + b'i$, $\gamma = c + c'i$ and thus putting $u = am + bn + c + i(a'm + b'n + c')$,
\[ \boldsymbol{M}(u) = ((am + bn + c)^2 + (a'm + b'n + c')^2)^{\frac{1}{2}}, \]
we get
\[ \EISsum' \frac{1}{\{(am + bn + c)^2 + (a'm + b'n + c')^2\}^{\frac{\mu}{2}}}. \]
So we need only prove that
\[ \EISsum \frac{1}{\{(am + bn + c)^2 + (a'm + b'n + c')^2\}^{\mu}} \]
converges when $\mu > 1$. This theorem is only a special case of a much more general one, which I will explain here in what follows, since it may be useful in other investigations too.

The $\tau$-fold series
\[ \EISsum \frac{1}{\{m_1^2 + m_2^2 + m_3^2 + \EISdots{4} + m_\tau^2\}^{\mu}}, \]
in which all the indices $m_1$, $m_2$, $m_3$, \EISdots{4} $m_\tau$ run through all integer values from $-\infty$ to $\infty$ with the single combination
\[ m_1 = 0, \;\; m_2 = 0, \;\; \EISdots{4}\;\; m_\tau = 0 \]
excluded, converges if $\mu > \frac{1}{2}\tau$.

We first prove that the series converges when the indices run only through all positive integer values. Under this last assumption, divide the whole series into partial series in such a way that in the partial series I denote by $(k_1, k_2, \EISdots{4}\, k_\tau)$ the indices are subject to the following restrictions:
\[ \left\{\begin{array}{l} 2^{k_1} \leqq m_1 < 2^{k_1+1}, \\ 2^{k_2} \leqq m_2 < 2^{k_2+1}, \\ 2^{k_3} \leqq m_3 < 2^{k_3+1}, \\ \EISdots{11} \\ 2^{k_\tau} \leqq m_\tau < 2^{k_\tau+1}, \end{array}\right. \tag*{(\textit{K}.)} \]
where $k_1$, $k_2$, \EISdots{4} $k_\tau$ can stand in turn, in every combination, for each of the numbers 0, 1, 2, 3, 4, and so on to infinity. The number of values satisfying these restrictions is $2^{k+1} - 2^k = (2-1)2^k = 2^k$ for each individual index, so the number of combinations of the indices
\[ m_1, m_2, m_3, \EISdots{4}\, m_\tau \]
\Pg{35:158} that satisfy those conditions is obviously $2^{k_1}\cdot 2^{k_2}\EISdots{4}2^{k_\tau} = 2^{\EISsum k} = 2^{\tau\varkappa}$, if $\varkappa = \frac{k_1 + k_2 + \EISdots{4} + k_\tau}{\tau}$ denotes the arithmetic mean of all the $k$; this is the number of terms in the partial series. As for the terms themselves, we deduce the following from the inequalities above:
\[ \EISsum 2^{2k} \leqq m_1^2 + m_2^2 + m_3^2 + \EISdots{4} + m_\tau^2 < \EISsum 2^{2k+2}, \]
and so all the more do we have $2^{2\varkappa} \leqq \EISsum m^2$, since $\varkappa$ is no larger than at least one of the numbers $k_1$, $k_2$, \EISdots{4} $k_\tau$, so that $2^{2\varkappa} < \EISsum 2^{2k}$; and from this in turn we get
\[ \frac{1}{(m_1^2 + m_2^2 + m_3^2 + \EISdots{4} + m_\tau^2)^\mu} \leqq \frac{1}{2^{2\varkappa\mu}}. \]
Consequently none of the individual terms of the partial series is greater than $\frac{1}{2^{2\varkappa\mu}}$, and since, as we have already seen, there are $2^{\varkappa\tau}$ of them, the sum of all the terms of the partial series is no greater than
\[ \frac{2^{\varkappa\tau}}{2^{2\varkappa\mu}} = \frac{1}{2^{\varkappa(2\mu-\tau)}} = \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_1}} \cdot \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_2}} \EISdots{4} \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_\tau}}; \]
hence the sum of all the partial series for which $k_1$, $k_2$, \EISdots{4} $k_\tau$ are all no greater than the given number $k$ is no greater than
\begin{gather*}
\EISsum_{k_1=0}^{k_1=k} \EISsum_{k_2=0}^{k_2=k} \EISdots{4} \EISsum_{k_\tau=0}^{k_\tau=k} \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_1}} \cdot \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_2}} \EISdots{4} \frac{1}{2^{\frac{2\mu-\tau}{\tau}k_\tau}} \\
= \left\{1 + \frac{1}{2^{\frac{2\mu-\tau}{\tau}}} + \frac{1}{2^{2\frac{2\mu-\tau}{\tau}}} + \frac{1}{2^{3\frac{2\mu-\tau}{\tau}}} + \EISdots{4} + \frac{1}{2^{k\frac{2\mu-\tau}{\tau}}}\right\}^\tau.
\end{gather*}
This geometric series converges for $k = \infty$ as soon as $2\mu - \tau$ is positive, that is, as soon as $\mu > \frac{1}{2}\tau$, and then has the sum
\[ \frac{1}{1 - \frac{1}{2^{\frac{2\mu-\tau}{\tau}}}} = \frac{2^{\frac{2\mu-\tau}{\tau}}}{2^{\frac{2\mu-\tau}{\tau}} - 1}. \]
So the sum of all these partial sums, that is, the sum of all the terms of the given series for which the indices satisfy the conditions
\[ 0 < m_1 < 2^{k+1}, \quad 0 < m_2 < 2^{k+1}, \quad 0 < m_3 < 2^{k+1}, \quad \EISdots{4} \quad 0 < m_\tau < 2^{k+1}, \]
is less than $\left\{\frac{2^{\frac{2\mu-\tau}{\tau}}}{2^{\frac{2\mu-\tau}{\tau}} - 1}\right\}^\tau = \frac{2^{2\mu-\tau}}{\left(2^{\frac{2\mu-\tau}{\tau}} - 1\right)^\tau}$, no matter how large we take $k$, provided only that the exponent $\mu$ exceeds half the order of the series $\frac{1}{2}\tau$. Now when the summations in the given series extend from $m_1 = 1$ to \Pg{35:159} $m_1 = \boldsymbol{M}_1$, $m_2 = 1$ to $m_2 = \boldsymbol{M}_2$, \EISdots{4} $m_\tau = 1$ to $m_\tau = \boldsymbol{M}_\tau$, we can always take $k$ large enough for $2^{k+1}$ to exceed the largest of the numbers $\boldsymbol{M}_1$, $\boldsymbol{M}_2$, \EISdots{4} $\boldsymbol{M}_\tau$; this proves that the series converges and at the same time that its sum is $\leqq \dfrac{2^{2\mu-\tau}}{\left(2^{\frac{2\mu-\tau}{\tau}} - 1\right)^{\tau}}$. For negative values of the indices the series takes the same value as for positive ones, since only the squares of the indices occur in it. There remains the case in which one or several of the indices, say $\sigma$ of them, where $0 < \sigma < \tau$, take the value zero; that is, we still have to consider those terms of the original series in which $\sigma$ indices take the value zero. We can treat this part of the series as a $(\tau - \sigma)$-fold sum of the same form as the given one, with the $\tau - \sigma$ remaining nonzero indices; by what we have just proved it certainly converges, since all the more is $\mu > \frac{1}{2}(\tau - \sigma)$ if already $\mu > \frac{1}{2}\tau$. As the original series is thus made up of finitely many convergent series, it too converges. We could just as easily show that it necessarily diverges as soon as $\mu \leqq \frac{1}{2}\tau$. In the same way we could prove the still more general theorem that the $\tau$-fold series $\EISsum \dfrac{1}{(m_1^\nu + m_2^\nu + \EISdots{4} + m_\tau^\nu)^\mu}$ converges or diverges according as $\mu > \dfrac{\tau}{\nu}$ or $\leqq \dfrac{\tau}{\nu}$; we need only note that the sum must extend only over positive values of the indices when $\nu$ is odd.

The theorem just proved about the convergence of a class of purely numerical series serves only as a lemma for proving the convergence of a more general class that contains a large number of constant coefficients.

For take any system of $\tau^2$ \emph{real} constants $a$, of the form
\[
\left\{\begin{array}{l}
a_1^{(1)},\ a_1^{(2)},\ a_1^{(3)},\ \EISdots{4}\ a_1^{(\tau)}, \\
a_2^{(1)},\ a_2^{(2)},\ a_2^{(3)},\ \EISdots{4}\ a_2^{(\tau)}, \\
a_3^{(1)},\ a_3^{(2)},\ a_3^{(3)},\ \EISdots{4}\ a_3^{(\tau)}, \\
\EISdotline \\
a_\tau^{(1)},\ a_\tau^{(2)},\ a_\tau^{(3)},\ \EISdots{4}\ a_\tau^{(\tau)},
\end{array}\right.
\tag*{(\textit{A}.)}
\]
subject only to the condition that the determinant formed from the system be different from \emph{zero}, and use these constants as coefficients to form $\tau$ homogeneous linear combinations $w$ of the $\tau$ indices $m_1$, $m_2$, \EISdots{4} $m_\tau$, namely \Pg{35:160}
\begin{align*}
w_1 &= a_1^{(1)} m_1 + a_1^{(2)} m_2 + \EISdots{4} + a_1^{(\tau)} m_\tau,\\
w_2 &= a_2^{(1)} m_1 + a_2^{(2)} m_2 + \EISdots{4} + a_2^{(\tau)} m_\tau,\\
&\EISdotline\\
w_\tau &= a_\tau^{(1)} m_1 + a_\tau^{(2)} m_2 + \EISdots{4} + a_\tau^{(\tau)} m_\tau;
\end{align*}
take another $\tau$ \emph{real} constants $c_1$, $c_2$, \EISdots{4} $c_\tau$ and form the combination
\[
(w_1 + c_1)^2 + (w_2 + c_2)^2 + \EISdots{4} + (w_\tau + c_\tau)^2 = \EISsum_{\sigma=1}^{\sigma=\tau} (w_\sigma + c_\sigma)^2 = \varOmega,
\]
which we can look at as a function of the $\tau$ indices $m_1$, $m_2$, \EISdots{4} $m_\tau$, and which as such represents the most general positive form of the second degree in $\tau$ variables; I then claim that the $\tau$-fold series
\[
\EISsum \frac{1}{\varOmega^\mu},
\]
in which all the indices $m$ run independently through all integer values from $-\infty$ to $\infty$,\footnote{There can be at most a single combination of the indices for which $\varOmega = 0$, namely the one for which all $\tau$ quantities of the form $w + c$ vanish; if this combination exists, it must be excluded from the series.} likewise converges as soon as the exponent $\mu > \frac{1}{2}\tau$.

Choose any system of $\tau$ nonnegative integers $k_1$, $k_2$, \EISdots{4} $k_\tau$ and consider all the integer values of the indices $m_1$, $m_2$, \EISdots{4} $m_\tau$ that satisfy the following $\tau$ conditions:
\[
\left\{\begin{array}{l}
k_1 \leqq \boldsymbol{M}(w_1 + c_1) < k_1 + 1,\\
k_2 \leqq \boldsymbol{M}(w_2 + c_2) < k_2 + 1,\\
\EISdotline\\
k_\tau \leqq \boldsymbol{M}(w_\tau + c_\tau) < k_\tau + 1,
\end{array}\right. \tag*{(\textit{K}.)}
\]
whose general form is $k \leqq \boldsymbol{M}(w + c) < k + 1$. The number of these values is always finite and can be kept within quite definite bounds that are \emph{independent} of the integers $k_1$, $k_2$, \EISdots{4} $k_\tau$. Indeed, if we solve the linear equations that express the $w$ in terms of the $m$ algebraically for the $m$, we get a quite definite system of $\tau^2$ new coefficients:
\[
\left\{\begin{array}{lllll}
b_1^{(1)}, & b_1^{(2)}, & b_1^{(3)}, & \EISdots{4} & b_1^{(\tau)},\\
b_2^{(1)}, & b_2^{(2)}, & b_2^{(3)}, & \EISdots{4} & b_2^{(\tau)},\\
b_3^{(1)}, & b_3^{(2)}, & b_3^{(3)}, & \EISdots{4} & b_3^{(\tau)},\\
\multicolumn{5}{l}{\EISdotline}\\
b_\tau^{(1)}, & b_\tau^{(2)}, & b_\tau^{(3)}, & \EISdots{4} & b_\tau^{(\tau)},
\end{array}\right. \tag*{(\textit{B}.)}
\]
\Pg{35:161} with which we can express the $m$ linearly in terms of the $w$, as follows:
\begin{align*}
m_1 &= b_1^{(1)} w_1 + b_1^{(2)} w_2 + b_1^{(3)} w_3 + \EISdots{4} + b_1^{(\tau)} w_\tau, \\
m_2 &= b_2^{(1)} w_1 + b_2^{(2)} w_2 + b_2^{(3)} w_3 + \EISdots{4} + b_2^{(\tau)} w_\tau, \\
& \EISdotline \\
m_\tau &= b_\tau^{(1)} w_1 + b_\tau^{(2)} w_2 + b_\tau^{(3)} w_3 + \EISdots{4} + b_\tau^{(\tau)} w_\tau.
\end{align*}
But for this it is essential that the determinant of system (\emph{A}.) and hence that of system (\emph{B}.) be different from zero, as we assumed. Now since the inequalities (\emph{K}.) contain the moduli of the quantities of the form $w + c$, it is convenient to express $w + c$ in terms of $\boldsymbol{M}(w + c)$ and put $w + c = \varepsilon \boldsymbol{M}(w + c)$, where $\varepsilon$ can be $= +1$ as well as $= -1$, since $w + c$ can be taken positive or negative. Set, then,
\[ w_1 + c_1 = \varepsilon_1 \boldsymbol{M}(w_1 + c_1), \quad w_2 + c_2 = \varepsilon_2 \boldsymbol{M}(w_2 + c_2), \quad \mathrm{etc.}, \]
where each of the letters $\varepsilon_1$, $\varepsilon_2$, and so on, can have either of the two values $\pm 1$; the number of these combinations of signs is $2^\tau$. Each equation of the form
\[ m = b^{(1)} w_1 + b^{(2)} w_2 + \EISdots{4} + b^{(\tau)} w_\tau, \]
where the subscript of $m$ and of $b$ can be any one of the numbers 1, 2, 3 through $\tau$, can be put first in the form
\[ m = b^{(1)}(w_1 + c_1) + b^{(2)}(w_2 + c_2) + \EISdots{4} + b^{(\tau)}(w_\tau + c_\tau) - (b^{(1)} c_1 + b^{(2)} c_2 + \EISdots{4} + b^{(\tau)} c_\tau) \]
and then in the form
\begin{align*}
m &= \varepsilon_1 b^{(1)} \boldsymbol{M}(w_1 + c_1) + \varepsilon_2 b^{(2)} \boldsymbol{M}(w_2 + c_2) + \EISdots{4} + \varepsilon_\tau b^{(\tau)} \boldsymbol{M}(w_\tau + c_\tau) \\
&\quad - (b^{(1)} c_1 + b^{(2)} c_2 + \EISdots{4} + b^{(\tau)} c_\tau) \\
&= \EISsum \varepsilon_\sigma b^{(\sigma)} \boldsymbol{M}(w_\sigma + c_\sigma) - \EISsum b^{(\sigma)} c_\sigma,
\end{align*}
where in the sums $\sigma$ takes the values 1, 2, 3, \EISdots{4} $\tau$ (\emph{t}.). Now each inequality of the form
\[ k \leqq \boldsymbol{M}(w + c) < k + 1, \]
in which the subscript of $k$, $w$, and $c$ can be any number $\sigma$ from the list (\emph{t}.), gives another when we multiply it by $\varepsilon b$, where the subscript of $\varepsilon$ and the superscript of $b$ are likewise $\sigma$. It is either of the form
\[ \varepsilon b k \leqq \varepsilon b \boldsymbol{M}(w + c) < \varepsilon b k + \varepsilon b \]
or of the form
\[ \varepsilon b k + \varepsilon b < \varepsilon b \boldsymbol{M}(w + c) \leqq \varepsilon b k, \]
according as $\varepsilon b$ is positive or negative; if we add all these inequalities corresponding to the different values of $\sigma$, taking into account \Pg{35:162} the difference in form just mentioned, we get
\[ \EISsum \varepsilon_\sigma b^{(\sigma)} k_\sigma + p \leqq \EISsum \varepsilon_\sigma b^{(\sigma)} \boldsymbol{M}(w_\sigma + c_\sigma) \leqq \EISsum \varepsilon_\sigma b^{(\sigma)} k_\sigma + q, \]
where $p$ denotes the sum of all the negative terms and $q$ the sum of all the positive terms in the list
\[ \varepsilon_1 b^{(1)},\ \ \varepsilon_2 b^{(2)},\ \ \varepsilon_3 b^{(3)},\ \ \EISdots{4}\ \varepsilon_\tau b^{(\tau)}. \]
If, in this last inequality, we subtract the quantity $\EISsum b^{(\sigma)} c_\sigma$ from every member, then what stands between the signs $\leqq$ is, by what we saw above, the value of $m$, and we get
\[ \EISsum b^{(\sigma)}(\varepsilon_\sigma k_\sigma - c_\sigma) + p \leqq m \leqq \EISsum b^{(\sigma)}(\varepsilon_\sigma k_\sigma - c_\sigma) + q. \]
When an \emph{integer $m$}, as here, is confined between two real bounds or can coincide with either of them, the number of its values can never exceed the difference of the bounds plus one. Here the difference of the bounds is plainly $= q - p$, that is, it equals the sum of the absolute values of the quantities $\varepsilon_1 b^{(1)}$, $\varepsilon_2 b^{(2)}$, $\varepsilon_3 b^{(3)}$, \EISdots{4} $\varepsilon_\tau b^{(\tau)}$, and consequently is $= \EISsum \boldsymbol{M}(b^{(\sigma)})$, so the number of values of $m$ between these bounds or coinciding with them is at most $= 1 + \EISsum \boldsymbol{M}(b^{(\sigma)})$. The inequality that confines $m$ between definite bounds stands for $\tau$ inequalities, which we get from it by giving $m$ and the $b$ each of the numbers in the list (\emph{t}.) in turn as a subscript. Thus the numbers of values of $m_1$, of $m_2$, of $m_3$, and so on that satisfy these conditions in turn are at most, in that order,
\[ = 1 + \EISsum \boldsymbol{M}(b_1^{(\sigma)}), \quad = 1 + \EISsum \boldsymbol{M}(b_2^{(\sigma)}), \quad = 1 + \EISsum \boldsymbol{M}(b_3^{(\sigma)}), \quad \mathrm{etc.}; \]
the number of combinations of integer values $m_1$, $m_2$, $m_3$, \EISdots{4} $m_\tau$ that satisfy all these $\tau$ conditions at once is therefore at most equal to the product
\[ [1 + \EISsum \boldsymbol{M}(b_1^{(\sigma)})][1 + \EISsum \boldsymbol{M}(b_2^{(\sigma)})][1 + \EISsum \boldsymbol{M}(b_3^{(\sigma)})]\EISdots{4}[1 + \EISsum \boldsymbol{M}(b_\tau^{(\sigma)})]. \]
And since these conclusions hold for each of the $2^\tau$ combinations of signs that determine the values of $\varepsilon_1$, $\varepsilon_2$, \EISdots{4} $\varepsilon_\tau$, and to each of these combinations there corresponds such a system of inequalities for $m_1$, $m_2$, \EISdots{4} $m_\tau$, the total number of combinations of integer values $m_1$, $m_2$, $m_3$, \EISdots{4} that satisfy conditions (\emph{K}.) can certainly never exceed
\[ 2^\tau \EISprod_{\sigma'=1}^{\sigma'=\tau} \{1 + \EISsum_{\sigma=1}^{\sigma=\tau} \boldsymbol{M}(b_{\sigma'}^{(\sigma)})\}. \]
If we denote this last product by $\boldsymbol{C}$, that number can therefore never exceed \Pg{35:163} the constant $\boldsymbol{C}$, which, as claimed, is entirely independent of the integers $k_1$, $k_2$, $k_3$, \EISdots{4} and always stays the same whatever values we give them. In general, if $k_1$, $k_2$, \EISdots{4} $k_\tau$; $\delta_1$, $\delta_2$, \EISdots{4} $\delta_\tau$ have any $2\tau$ positive values, then the number of combinations of integers $m$ that satisfy the conditions
\begin{gather*}
k_1 \leqq \boldsymbol{M}(w_1 + c_1) < k_1 + \delta_1,\\
k_2 \leqq \boldsymbol{M}(w_2 + c_2) < k_2 + \delta_2,\\
\EISdotline\\
k_\tau \leqq \boldsymbol{M}(w_\tau + c_\tau) < k_\tau + \delta_\tau
\end{gather*}
is always $\leqq 2^\tau(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_1^{(\sigma)}))(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_2^{(\sigma)}))\EISdots{4}(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_\tau^{(\sigma)}))$; and if $k_1$, $k_2$, \EISdots{4} have any real values and $\delta_1$, $\delta_2$, \EISdots{4} any positive values, the number of combinations of integers $m$ that satisfy the conditions
\begin{gather*}
k_1 \leqq w_1 + c_1 < k_1 + \delta_1,\\
k_2 \leqq w_2 + c_2 < k_2 + \delta_2,\\
\EISdotline\\
k_\tau \leqq w_\tau + c_\tau < k_\tau + \delta_\tau
\end{gather*}
is always $\leqq (1 + \EISsum\delta_\sigma \boldsymbol{M}(b_1^{(\sigma)}))(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_2^{(\sigma)}))\EISdots{4}(1 + \EISsum\delta_\sigma \boldsymbol{M}(b_\tau^{(\sigma)}))$; so the upper bound for these numbers is always independent of the numbers $k_1$, $k_2$, \EISdots{4} and depends only on the differences $\delta_1$, $\delta_2$, \EISdots{4}. This is a theorem of the greatest importance, indispensable in many applications that involve generalizing special theorems, yet as far as I have seen its proof is nowhere to be found. If it has been given somewhere after all, I am happy to give up priority; I would happily give it up on many other things too, if only that would spare me the often very tiresome and time-consuming business of combing through every book imaginable in which there might already be some hint about this subject or that, all the more since my circumstances do not allow me always to have an ample supply of books at hand.

If, in the series $\EISsum\frac{1}{\varOmega^\mu}$, we consider the group of terms for which the indices $m_1$, $m_2$, \EISdots{4} $m_\tau$ satisfy the inequalities (\emph{K}.); if we denote this group, which we can treat as a partial series, by $(k_1, k_2, \EISdots{4} k_\tau)$; and if we then let the different $k$ in this expression $(k_1, k_2, \EISdots{4} k_\tau)$ independently run through all nonnegative \Pg{35:164} integer values, then the infinitely many partial series thus formed plainly exhaust all the terms of the series $\EISsum\frac{1}{\varOmega^{\mu}}$, so we have
\[
\EISsum\frac{1}{\varOmega^{\mu}} = \EISsum(k_1, k_2, \EISdots{4}\, k_\tau),
\]
when in the second sum $k_1$, $k_2$, \EISdots{4} $k_\tau$ run through all integer values from 0 to $\infty$. On the other hand, from the inequalities (\emph{K}.) we get the following:
\begin{align*}
&k_1^2 \leqq (w_1 + c_1)^2 < (k_1 + 1)^2, \quad k_2^2 \leqq (w_2 + c_2)^2 < (k_2 + 1)^2, \quad \text{etc.,} \quad \text{hence}\\
&k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2 \leqq (w_1 + c_1)^2 + (w_2 + c_2)^2 + \EISdots{4} + (w_\tau + c_\tau)^2\\
&\qquad\qquad\qquad\qquad < (k_1 + 1)^2 + (k_2 + 1)^2 + \EISdots{4} + (k_\tau + 1)^2,
\end{align*}
and if the $k$ are not all zero, it follows that
\[
\frac{1}{(w_1 + c_1)^2 + (w_2 + c_2)^2 + \mathrm{etc.}} \leqq \frac{1}{k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2}, \quad \frac{1}{\varOmega^{\mu}} \leqq \frac{1}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}}.
\]
Thus, apart from the partial series $(0, 0, \EISdots{4}\, 0)$, none of the terms of the partial series $(k_1, k_2, \EISdots{4}\, k_\tau)$ is greater than $\frac{1}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}}$, and since the number of terms in this partial series is no greater than the constant $\boldsymbol{C}$, which is the same for every partial series, the sum of all the terms of the partial series is no greater than $\frac{\boldsymbol{C}}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}}$. This result holds for all the partial series except the single one $(0, 0, \EISdots{4}\, 0)$; if we therefore split the series $\EISsum\frac{1}{\varOmega^{\mu}}$ into the partial series $(0, 0, \EISdots{4}\, 0)$ and the sum of all the other partial series, and apply the result just found to each of these others, noting in particular that $\boldsymbol{C}$ has the same value for every partial series, we get
\begin{align*}
\EISsum\frac{1}{\varOmega^{\mu}} = \EISsum(k_1, k_2, \EISdots{4}\, k_\tau) &= (0, 0, \EISdots{4}\, 0) + \EISsum(k_1, k_2, \EISdots{4}\, k_\tau) \dagger (0, 0, \EISdots{4}\, 0)\\
&\leqq (0, 0, \EISdots{3}\, 0) + \boldsymbol{C}\EISsum\frac{1}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}},
\end{align*}
where $\dagger$ is a sign of exclusion. Now since the series $(0, 0, \EISdots{4}\, 0)$ contains only a finite number of terms, namely no more than $\boldsymbol{C}$, and the series $\EISsum\frac{1}{(k_1^2 + k_2^2 + \EISdots{4} + k_\tau^2)^{\mu}}$, in which the indices $k_1$, $k_2$, \EISdots{4} $k_\tau$ run through all nonnegative integer values with the single combination $0, 0, \EISdots{4}\, 0$ excluded, \Pg{35:165} converges, by the investigation above, if $\mu > \frac{1}{2}\tau$, we have now also proved the convergence of the series $\EISsum\frac{1}{\varOmega^{\mu}}$ in the case $\mu > \frac{1}{2}\tau$.

The double series $\EISsum\frac{1}{\{(am+bn+c)^2+(a'm+b'n+c')^2\}^{\mu}}$, which differs from the other one, where $\EISsum'$ stands before the same general term, only by the addition of a finite number of initial terms, is obviously included among the series just considered if we set $\tau = 2$ and add the condition that the determinant $ab' - ba'$ be different from 0; but this last condition holds as soon as we assume, as we have already done for other reasons, that the quotient
\[ \frac{\alpha}{\beta} = \frac{a+a'i}{b+b'i} = \frac{(a+a'i)(b-b'i)}{b^2+b'^2} = \frac{ab+a'b'}{b^2+b'^2} - i\cdot\frac{ab'-a'b}{b^2+b'^2} \]
does not equal any \emph{real} number. Thus we have convergence for the series
\[ \EISsum'\frac{1}{\{(am+bn+c)^2+(a'm+b'n+c')^2\}^{\mu}} = \EISsum'\frac{1}{\boldsymbol{M}(u)^{2\mu}},\quad \text{whenever } \mu > 1 \text{,} \]
and consequently the original series $\EISsum'\frac{1}{u^{\mu}}$, as well as the series $\EISsum\frac{1}{u^{\mu}}$, in which $m$ and $n$ can run through all integer values without restriction, converges \emph{independently of the arrangement of the terms} as soon as $\mu > 2$. But if $\mu \leqq 2$, then even if these last two series converge at all, they certainly never converge independently of the arrangement of the terms; for with the aid of the principles above it is not hard to prove that the series of the form $\EISsum\frac{1}{\varOmega^{\mu}}$ diverge in all cases in which $\mu \leqq \frac{1}{2}\tau$. There is still a gap, though: the question is whether the converse of a familiar theorem is true, namely whether a series that converges independently of the arrangement of the terms always remains convergent if we replace all its terms by their analytic moduli. Can we therefore necessarily conclude, from the fact that a series becomes divergent if we write the analytic moduli in place of the terms, that the series in its original form cannot converge independently of the arrangement of its terms? If all the terms of the series are real, then the sum of all the positive terms and the sum of all the negative terms must each form a convergent series on its own, \Pg{35:166} and so the sum of the absolute values of all the terms also converges. But if the terms are complex (imaginary), put the general term in the form $r(\cos\varphi + i\sin\varphi)$, where $r$ is the modulus of the term. Then the two series with general terms $r\cos\varphi$ and $r\sin\varphi$ must also converge independently of the arrangement of their terms, and since their terms are real, they must keep this property if we always take only the absolute value of $\cos\varphi$ and $\sin\varphi$. Now since, apart from the signs, $\cos\varphi < 1$, $\sin\varphi < 1$ and hence $\cos\varphi^2 < \cos\varphi$, $\sin\varphi^2 < \sin\varphi$, the series with general terms $r\cos\varphi^2$ and $r\sin\varphi^2$ must all the more converge in the same sense, for they come from the two preceding series by decreasing the numerical value of every term. Those series, now made up entirely of positive terms $r\cos\varphi^2$, $r\sin\varphi^2$, give on addition a series that also converges, whose general term is $= r(\cos\varphi^2 + \sin\varphi^2) = r$, namely the analytic modulus of the general term of the original series; this puts the theorem in question beyond doubt. The sharp distinction between series that owe their convergence to a particular arrangement and may either diverge or change their sum when that arrangement is changed, and series that converge altogether independently of the arrangement of their terms and always keep the same sum no matter in what order the terms are taken, is probably due chiefly to \emph{Dirichlet}, who goes into some very interesting details on the subject in his excellent paper on arithmetic progressions.

\Sec{2.}{2.}

Now that one of the three problems posed by series (1.) is settled, namely proving that series of the form $\EISsum'\frac{1}{u^{\mu}}$ and $\EISsum\frac{1}{u^{\mu}}$ converge independently of the order of their terms when the exponent $\mu > 2$, I turn to proving that series (1.) itself converges, even when we replace all its terms by their analytic moduli. First, we can leave out as many initial terms of the series as we please, since they can contribute nothing to convergence or divergence; for what follows we need only leave out the first two terms. We can also leave out the numerical multipliers $\frac{1}{3}$, $\frac{1}{4}$, $\frac{1}{5}$, \EISdots{4} of the individual terms, since these \Pg{35:167} multipliers do not impair convergence if it holds. What we have to prove, then, is that the following series converges:
\[ (\boldsymbol{M}x)^3\boldsymbol{M}\left(\EISsum'\frac{1}{u^3}\right)+(\boldsymbol{M}x)^4\boldsymbol{M}\left(\EISsum'\frac{1}{u^4}\right)+(\boldsymbol{M}x)^5\boldsymbol{M}\left(\EISsum'\frac{1}{u^5}\right)+\mathrm{in\ inf.}, \]
with general term
\[ \boldsymbol{M}(x)^{\mu}\boldsymbol{M}\left(\EISsum'\frac{1}{u^{\mu}}\right), \]
where $\mu$ runs through all the positive integers from 3 to $\infty$. By a familiar theorem, which in the geometric representation of complex numbers (imaginary quantities) says no more than that one side of a polygon is shorter than the sum of all the others, or that the straight line is the shortest path between two points, we know that the analytic modulus of a sum is less than (or at least no greater than) the sum of the analytic moduli of its individual summands. We therefore have
\[ \boldsymbol{M}\left(\EISsum'\frac{1}{u^{\mu}}\right) < \EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}}, \]
and if the series with general term
\[ \boldsymbol{M}(x)^{\mu}\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}} \]
converges, then the given series will converge \emph{a fortiori}; for since we increase\Sic{214} every term of the given series when we substitute $\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}}$ for $\boldsymbol{M}\left(\EISsum'\frac{1}{u^{\mu}}\right)$, the given series will certainly converge as soon as the new series has this property. We can prove that the latter series converges in two ways by the familiar methods: either by showing that the ratio of the $(\mu+1)$th term to the $\mu$th term converges to a limit below unity as $\mu$ increases, or by showing that the $\mu$th root of the $\mu$th term likewise converges to a limit $<1$ as $\mu$ increases. By the meaning we assigned above to the sign $\EISsum'$, in the sum $\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}}$ the indices $m$ and $n$ take only values that make $\boldsymbol{M}(u)>\boldsymbol{M}(x)$; let $\boldsymbol{M}_0$ be the least of the values that the always positive expression $\boldsymbol{M}(u)$ can take under this restriction as the indices run through their integer values, and let $\boldsymbol{C}$ be the number of combinations $m$, $n$ for which $\boldsymbol{M}(u)=\boldsymbol{M}_0$; by what we saw above, this number is finite. Further, let $\boldsymbol{M}_1$ be the value of $\boldsymbol{M}(u)$ next in size after this $\boldsymbol{M}_0$, that is, let $\boldsymbol{M}_1$ be the least value \Pg{35:168} that $\boldsymbol{M}(u)$ can take as the indices run through all their integer values subject to the restriction $\boldsymbol{M}(u) > \boldsymbol{M}_0$; the three quantities $\boldsymbol{M}(x)$, $\boldsymbol{M}_0$, and $\boldsymbol{M}_1$ then satisfy the inequality
\[ \boldsymbol{M}(x) < \boldsymbol{M}_0 < \boldsymbol{M}_1, \]
and by taking out the $\boldsymbol{C}$ initial terms for which $\boldsymbol{M}(u) = \boldsymbol{M}_0$ we can put the series $\EISsum'\frac{1}{\boldsymbol{M}(u)^\mu}$ in the form
\[ \EISsum'\frac{1}{\boldsymbol{M}(u)^\mu} = \frac{\boldsymbol{C}}{\boldsymbol{M}_0^\mu} + \EISsum''\frac{1}{\boldsymbol{M}(u)^\mu}, \]
where the second sum extends over all those integer values of $m$ and $n$ for which $\boldsymbol{M}(u) \geqq \boldsymbol{M}_1$, and hence for which we also have
\[ \frac{1}{\boldsymbol{M}(u)} \leqq \frac{1}{\boldsymbol{M}_1}. \]
If we choose a definite number $\nu$ that is $> 2$, say $\nu = 3$, raise both sides of the inequality just written, which applies to all the terms of the series $\EISsum''$, to the power $\mu - \nu$, which is always positive for sufficiently large $\mu$ (for example, $\mu > 3$), and then multiply both sides by $\frac{1}{\boldsymbol{M}(u)^\nu}$, we derive the following from that inequality:
\[ \frac{1}{\boldsymbol{M}(u)^\mu} \leqq \frac{1}{\boldsymbol{M}_1^{\mu-\nu}}\cdot\frac{1}{\boldsymbol{M}(u)^\nu}, \]
and summing over all combinations of the indices that satisfy the condition gives
\[ \EISsum''\frac{1}{\boldsymbol{M}(u)^\mu} < \frac{1}{\boldsymbol{M}_1^{\mu-\nu}}\EISsum''\frac{1}{\boldsymbol{M}(u)^\nu}. \]
The latter sum $\EISsum''\frac{1}{\boldsymbol{M}(u)^\nu}$ is a perfectly definite constant that does not depend on $\mu$; we have thus found the following upper bound for $\EISsum'\Sic{215}\frac{1}{\boldsymbol{M}(u)^\mu}$: if we denote the constant
\begin{align*}
&\boldsymbol{M}_1^\nu\EISsum''\frac{1}{\boldsymbol{M}(u)^\nu},\ \text{for which we may choose, for example,}\\
&\boldsymbol{M}_1^3\EISsum''\frac{1}{\boldsymbol{M}(u)^3}\ \text{by $\delta$, then}
\end{align*}

\[ \EISsum'\frac{1}{\boldsymbol{M}(u)^\mu} < \frac{\boldsymbol{C}}{\boldsymbol{M}_0^\mu} + \frac{\delta}{\boldsymbol{M}_1^\mu}. \]
A lower bound for the same sum is immediately given by the expression $\frac{\boldsymbol{C}}{\boldsymbol{M}_0^\mu}$, so we have: \Pg{35:169}
\[ \frac{\boldsymbol{C}}{\boldsymbol{M}_0^{\mu}} < \EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}} < \frac{\boldsymbol{C}}{\boldsymbol{M}_0^{\mu}} + \frac{\delta}{\boldsymbol{M}_1^{\mu}}; \]
if we put $\mu + 1$ in place of $\mu$ here, we get
\[ \frac{\boldsymbol{C}}{\boldsymbol{M}_0^{\mu+1}} < \EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu+1}} < \frac{\boldsymbol{C}}{\boldsymbol{M}_0^{\mu+1}} + \frac{\delta}{\boldsymbol{M}_1^{\mu+1}}. \]
For the quotient of the sums that stand between the signs $<$ in these two inequalities,
\[ \frac{\EISsum'\dfrac{1}{\boldsymbol{M}(u)^{\mu+1}}}{\EISsum'\dfrac{1}{\boldsymbol{M}(u)^{\mu}}}, \]
we get a lower bound by dividing the lower bound in the second inequality by the upper bound in the first, and we get an upper bound for the same quotient by dividing the upper bound in the second by the lower bound in the first. A simple reduction gives the two bounds for the quotient of the two sums, in that order:
\[ \frac{\boldsymbol{C}}{\boldsymbol{C}\boldsymbol{M}_0 + \delta \boldsymbol{M}_0\left(\frac{\boldsymbol{M}_0}{\boldsymbol{M}_1}\right)^{\mu}} \quad \mathrm{and} \quad \frac{\boldsymbol{C} + \delta\left(\frac{\boldsymbol{M}_0}{\boldsymbol{M}_1}\right)^{\mu+1}}{\boldsymbol{C}\boldsymbol{M}_0}. \]
Now since $\boldsymbol{M}_0 < \boldsymbol{M}_1$, the power $\left(\frac{\boldsymbol{M}_0}{\boldsymbol{M}_1}\right)^{\mu}$ vanishes for $\mu = \infty$, so for $\mu = \infty$ both bounds converge to the same quantity $\frac{\boldsymbol{C}}{\boldsymbol{C}\boldsymbol{M}_0} = \frac{1}{\boldsymbol{M}_0}$, and the quotient above therefore also converges to that same limit $\frac{1}{\boldsymbol{M}_0}$. In the series whose convergence we are investigating, and whose general term is
\[ \boldsymbol{M}(x)^{\mu}\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}}, \]
the ratio of the $(\mu + 1)$th term to the $\mu$th is the quotient just considered multiplied by $\boldsymbol{M}(x)$, so the limit of that ratio for $\mu = \infty$ is
\[ = \frac{\boldsymbol{M}(x)}{\boldsymbol{M}_0}, \]
and thus plainly $< 1$, since $\boldsymbol{M}_0 > \boldsymbol{M}(x)$, which proves the convergence. In the same way we could show that the $\mu$th root of $\EISsum'\frac{1}{\boldsymbol{M}(u)^{\mu}}$ always lies between two bounds that both converge to $\frac{1}{\boldsymbol{M}_0}$ for $\mu = \infty$, and this \Pg{35:170} would likewise prove the convergence of the series in question. But I will not stop over this and turn instead to the third problem, namely the sums $\EISsum'\frac{1}{u}$ and $\EISsum'\frac{1}{u^2}$; I will look at the order in which their terms must be taken for them to converge, and at the changes they undergo when we pass from one arrangement to another.

\Sec{3.}{3.}

It is clear from what precedes that the infinite product $\EISprod'\left(1 - \frac{x}{u}\right)$ will converge, and that series (1.) will express its logarithm, as soon as we bring in the factors one by one to form the product in the very order of the values of $u$ that the two sums $\EISsum'\frac{1}{u}$ and $\EISsum'\frac{1}{u^2}$ require if both are to converge. Further, since the coefficients of $x^3$, $x^4$, and so on in the series for the logarithm are sums \emph{independent} of the arrangement of their terms, any change that might arise from a different arrangement of the factors of the product can affect only the first two terms in the expansion of the logarithm, namely the coefficients of $x$ and $x^2$. So if we denote by $p$ and $q$ the increments that $\EISsum'\frac{1}{u}$ and $\EISsum'\frac{1}{u^2}$ can acquire, in that order, when we go from one arrangement of the terms to another, the logarithm of the product acquires an increment of the form $-px - \frac{1}{2}qx^2$ under this change, where $p$ and $q$ are independent of $x$ and depend only on $\alpha$, $\beta$, $\gamma$; the product itself thus acquires a factor of the form
\[ e^{-px - \frac{1}{2}qx^2}. \]
We can give the form of $p$ and $q$ as functions of $\gamma$ in advance. Let the sign $\nabla$ denote the change or increment that a series undergoes when the arrangement of its terms is changed, if the convergence of this series depends essentially on the order of its terms; if the series is independent of the arrangement of its terms, then $\nabla$ is always $= 0$. As for the simplest operations with the sign $\nabla$, first we can obviously add or leave out any finite number of initial terms of a sum preceded by this sign; for \Pg{35:171} the sum of these finitely many terms cannot be changed by permuting them. For the same reason we can also leave out or add a group of infinitely many terms if that group makes up a series that converges independently of the arrangement of the terms. In calculating $\nabla\EISsum'\frac{1}{u}$ and $\nabla\EISsum'\frac{1}{u^2}$, we can therefore drop the condition $\boldsymbol{M}(u) > \boldsymbol{M}(x)$, which excludes a number of initial terms, and impose instead the other condition $\boldsymbol{M}(\alpha m + \beta n) > \boldsymbol{M}(\gamma)$, so that we first add a certain number of initial terms and then exclude another, likewise finite, number of initial terms. Under the condition $\boldsymbol{M}(\alpha m + \beta n) > \boldsymbol{M}(\gamma)$, we can expand the general terms of the two series whose changes we seek in convergent series in powers of $\gamma$; we get
\begin{gather*}
\frac{1}{\alpha m + \beta n + \gamma} = \frac{1}{\alpha m + \beta n} - \frac{\gamma}{(\alpha m + \beta n)^2} + \frac{\gamma^2}{(\alpha m + \beta n)^3} - \mathrm{in\;inf.}, \\
\frac{1}{(\alpha m + \beta n + \gamma)^2} = \frac{1}{(\alpha m + \beta n)^2} - \frac{2\gamma}{(\alpha m + \beta n)^3} + \frac{3\gamma^2}{(\alpha m + \beta n)^4} - \mathrm{in\;inf.}
\end{gather*}
With the aid of these transformations, the series above whose general terms we have just expanded can themselves be expanded in series in powers of $\gamma$; the convergence of these latter series follows immediately from the same principles by which I proved above, in §~2, that series (1.) converges. Indeed, in this respect they have exactly the same form as series (1.) and come from it if we set $\gamma = 0$ there and replace the numerical multipliers $\frac{1}{2}$, $\frac{1}{3}$, $\frac{1}{4}$, etc., which have no effect on convergence, by other multipliers that likewise neither increase nor diminish convergence. The coefficients in these series in powers of $\gamma$ are series of the form $\EISsum\frac{1}{(\alpha m + \beta n)^{\mu}}$, which converge independently of the arrangement of their terms as soon as $\mu > 2$, as was proved in §~1. So in finding $\nabla$ in the series in powers of $\gamma$ we can leave out those powers of $\gamma$ that have coefficients of that form with $\mu > 2$; this allows us to drop all but the first two terms of the series for $\EISsum'\frac{1}{u}$, and all but the first term alone of the series for $\EISsum'\frac{1}{u^2}$. \Pg{35:172} We therefore get\NoteText{It is of very little consequence to note here that $\EISsum\frac{1}{\alpha m+\beta n}$ has the value \emph{zero} for a certain arrangement of the terms. We must not infer from this, however, that this series always has the value zero.}
\begin{gather*}
\nabla\EISsum'\frac{1}{u} = \nabla\EISsum\frac{1}{\alpha m+\beta n}\;\NoteMark - \gamma\nabla\EISsum\frac{1}{(\alpha m+\beta n)^2}, \quad \mathrm{and} \\
\nabla\EISsum'\frac{1}{u^2} = \nabla\EISsum\frac{1}{(\alpha m+\beta n)^2}.
\end{gather*}
Although the indices in the sums on the right that are preceded by the sign $\nabla$ are still subject to the restriction $\boldsymbol{M}(\alpha m+\beta n) > \boldsymbol{M}(\gamma)$, we can drop this restriction again and need exclude only the single combination $m = 0$, $n = 0$. If we do this and, for the moment, put for brevity the constants independent of both $x$ and $\gamma$ as
\[
\nabla\EISsum\frac{1}{\alpha m+\beta n} = a \quad \mathrm{and} \quad \nabla\EISsum\frac{1}{(\alpha m+\beta n)^2} = b,
\]
then $p = a - b\gamma$, $q = b$, and the whole increment of the logarithm of $\EISprod\left(1-\frac{x}{u}\right)$ is of the form $-(a-b\gamma)x - \frac{1}{2}bx^2 = -ax - \frac{1}{2}bx^2 + b\gamma x$. The factor that the product itself can acquire when we pass from one convergent arrangement of the factors to another that also converges is therefore always of the form
\[
e^{-(a-b\gamma)x-\frac{1}{2}bx^2},
\]
where the two constants $a$, $b$ depend only on $\alpha$ and $\beta$.

In the next section I will show that the series $\EISsum\frac{1}{(\alpha m+\beta n)^{\varrho}}$, in which $\varrho = 1$ or $= 2$, converge if we take the terms in the following order: first sum over one index $m$, grouping opposite values $\pm m$ in pairs, and then sum the result of summing over $m$ in turn over the other index $n$, again taking pairs of opposite values $\pm n$ immediately one after the other. Here, on the other hand, I want to find the values of the changes $\nabla\EISsum\frac{1}{(\alpha m+\beta n)^{\varrho}}$ for some of the simplest and most important changes to this arrangement of the terms.

\leavevmode \Pg{35:173} If in any double sum or infinite double product we want to make a \emph{thoroughgoing} permutation of the terms, that is, one that affects more than a \emph{finite} part of the sum or product, the simplest way to do it is to introduce in place of the indices $m$ and $n$ new indices $m'$ and $n'$, linked to the old ones by relations of such a form that each combination of integers $m, n$ corresponds to one and only one combination of integers $m', n'$ and conversely. That is, we choose two equations between $m, n$ and $m', n'$ such that the values of $m'$ and $n'$ that we get in terms of $m$ and $n$ from the equations are always uniquely determined integers when we take integer values for $m$ and $n$; and such that conversely, when we use those same equations, or solve them, to express $m$ and $n$ in terms of $m'$ and $n'$, we likewise get perfectly definite integer values of $m$ and $n$ for integer values of $m'$ and $n'$. In general we can then take the values of the new indices for addition or multiplication in the same order that was prescribed or chosen arbitrarily before for the old indices.

Two kinds of transformation of the indices deserve particular attention. The first kind consists in choosing any two fixed integers $\lambda$ and $\nu$ and setting
\[ m = m' + \lambda, \qquad n = n' + \nu, \]
from which it follows that
\[ m' = m - \lambda, \qquad n' = n - \nu. \]
Here when $m$ and $n$ run through all integer values from $-\infty$ to $\infty$, $m'$ and $n'$ run through the same values; each combination $m, n$ corresponds to one and only one combination $m', n'$, and conversely; the only difference is that each value of $m'$ falls short of that of $m$ by $\lambda$ units, and that of $n'$ falls short of that of $n$ by $\nu$ units. In the second kind of transformation of the indices we take a system of homogeneous linear equations between the old and new indices,
\begin{align*}
m &= \lambda m' + \mu n', \\
n &= \nu m' + \varrho n',
\end{align*}
where the coefficients $\lambda, \mu, \nu, \varrho$ are integers and form a transformation system
\[ \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}, \]
\Pg{35:174} whose determinant is $\lambda\varrho - \mu\nu = \varepsilon = \pm 1$. These equations plainly satisfy the conditions above; first, $m$ and $n$ are indeed expressed in terms of $m'$, $n'$ with integer coefficients, and since the determinant of the system equals positive or negative unity, solving the equations above gives
\begin{align*}
m' &= \frac{\varrho m - \mu n}{\lambda\varrho - \mu\nu} = \phantom{-}\varepsilon\varrho\cdot m - \varepsilon\mu\cdot n,\\
n' &= \frac{-\nu m + \lambda n}{\lambda\varrho - \mu\nu} = -\varepsilon\nu\cdot m + \varepsilon\lambda\cdot n,
\end{align*}
a system that in turn expresses $m'$ and $n'$ in terms of $m$ and $n$ with integer coefficients. What is usually called the \emph{interchange} of the two indices in a progression in two dimensions is a special case of this second kind of transformation. For this interchange comes down to setting $m = n'$ and $n = m'$, that is, taking $\lambda = 0$, $\mu = 1$, $\nu = 1$, $\varrho = 0$ in the system above; this gives an improper transformation, if we choose to divide transformations of this kind into proper and improper according as $\lambda\varrho - \mu\nu = +1$ or $\lambda\varrho - \mu\nu = -1$.

The sums to which the expansion of the logarithm of the product studied in this paper leads are all of the form
\[ \EISsum f(\alpha m + \beta n + \gamma) = \EISsum f(u), \]
while the product itself is of the form $\EISprod f(\alpha m + \beta n + \gamma) = \EISprod f(u)$. On introducing the first kind of transformation, $\alpha m + \beta n + \gamma$ goes over into $\alpha m' + \beta n' + \gamma + \lambda\alpha + \nu\beta$, which has exactly the same form in the new indices as the preceding expression if we simply think of
\[ \gamma' = \gamma + \lambda\alpha + \nu\beta \]
as replacing $\gamma$. So in the case in which the above sums converge independently of the arrangement of the terms (as they do indeed for all the coefficients of series (1.) after the second), we always have the equation
\[ \EISsum f(\alpha m + \beta n + \gamma) = \EISsum f(\alpha m' + \beta n' + \gamma'). \]
These two sums represent one and the same function, one as a function of $\gamma$, the other as a function of $\gamma'$; so this function has the property of remaining unchanged when we put $\gamma'$ in place of $\gamma$, that is, when we increase $\gamma$ by $\lambda\alpha + \nu\beta$, namely by any (positive or negative) multiple of $\alpha$ and by any multiple of $\beta$. Thus all series of the \Pg{35:175} form above that converge independently of the arrangement of their terms are, as functions of $\gamma$, \emph{doubly periodic functions,} with the two \emph{moduli} of periodicity $\alpha$ and $\beta$. I call any quantity, such as $\alpha$ and $\beta$ here, by which the argument of a function can be changed without changing the function a \emph{modulus of periodicity}: the same thing that \emph{Jacobi} calls the \emph{index of periodicity}. The word \emph{modulus,} which has already acquired a very similar meaning in arithmetic in the theory of congruences, seems to me to express this idea far better than the word \emph{index,} which denotes the summation letter or the mark of position in a series. Indeed, a congruence remains unchanged when we change the variables or indeterminate numbers by multiples of the modulus; the same thing happens with a periodic function. The introduction of the word modulus in the sense just given is due to \emph{Gauss}, who used it in this sense, if not explicitly in his printed works, then in a letter to me on the lemniscate functions.

The conclusions just drawn from transforming the indices do not apply to the two series
\[ \EISsum\frac{1}{\alpha m + \beta n + \gamma} \qquad \mathrm{and} \qquad \EISsum\frac{1}{(\alpha m + \beta n + \gamma)^2}, \]
whose sums depend on the arrangement of the terms. What we can investigate, though, is the change or increment these series undergo when the indices are transformed. If this increment $\nabla$ takes a simple form, as it will in fact turn out to do, we have functions of $\gamma$ that do not remain unchanged when we increase the argument by $\lambda\alpha + \nu\beta$, but undergo only a slight change that can be stated in advance; we can call such functions \emph{improperly periodic.} For every transformation of the indices, as we saw above, the increment in the first of these two series is of the form $a - b\gamma$, where $a$ and $b$ are independent of $\gamma$, and the increment in the second series is then $= b$; so we need only find the increment in the first, since that in the second follows at once if we take the coefficient of $\gamma$ in the former increment with the opposite sign. The sum of the series $\EISsum\frac{1}{\alpha m + \beta n + \gamma}$, whose general term $\frac{1}{\alpha m + \beta n + \gamma}$ we may denote for brevity by $\varphi(m, n)$, is taken as the limit of the finite double series \Pg{35:176}
\[ \EISsum_{m=-k}^{m=k} \EISsum_{n=-l}^{n=l} \varphi(m, n), \]
when we let first $k$ and then $l$ grow to infinity, and as such it represents a quite definite function of $\gamma$. Now for the new series arising from the transformation of the indices to give the same function of $\gamma'$, we must take it as the limit of the following:
\[ \EISsum_{m'=-k}^{m'=k} \EISsum_{n'=-l}^{n'=l} \varphi(m' + \lambda, n' + \nu) = \EISsum_{m=-k}^{m=k} \EISsum_{n=-l}^{n=l} \varphi(m + \lambda, n + \nu), \]
which can also be written
\[ \EISsum_{m=-k+\lambda}^{m=k+\lambda} \EISsum_{n=-l+\nu}^{n=l+\nu} \varphi(m, n), \]
and in which, again, first $k$, then $l$ must converge to the limit $\infty$. The difference between this sum and the preceding one is $= \nabla$; this difference is much simpler because the two sums have a large part of their terms in common, namely all those for which both inequalities
\[ -k + \lambda \leqq m \leqq k, \qquad -l + \nu \leqq n \leqq l \]
hold if, for example, $\lambda$ and $\nu$ are both positive, and similar systems with the same number of terms when $\lambda$ and $\nu$ have any of the four combinations of signs. So we need only take the difference between the parts left in the first and second sums, respectively, after the common part is removed. If we represent the corresponding values of the two indices geometrically by the intersections of two perpendicular systems of parallel lines at equal distances from one another, taking that distance as the unit and two of the parallels as perpendicular zero axes, then the passage from one sum to the other under the transformation of the indices used here is represented by a shift of a rectangle. Two opposite corners of the rectangle correspond in order to the combinations $(-k, -l)$ and $(k, l)$, and it moves along the $m$-axis by $\lambda$ units and at the same time along the $n$-axis by $\nu$ units. These two positions $\boldsymbol{A}\boldsymbol{B}\boldsymbol{C}\boldsymbol{D}$ and $\boldsymbol{A}'\boldsymbol{B}'\boldsymbol{C}'\boldsymbol{D}'$ of the rectangle\footnote{See Fig. 1, where $\boldsymbol{A}\boldsymbol{D}$ runs parallel to the $m$-axis and $\boldsymbol{A}\boldsymbol{B}$ to the $n$-axis, and the points $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$, $\boldsymbol{D}$ correspond, in that order, to the combinations $(-k, -l)$, $(-k, l)$, $(k, l)$, $(k, -l)$, and the points $\boldsymbol{A}'$, $\boldsymbol{B}'$, $\boldsymbol{C}'$, $\boldsymbol{D}'$ to the combinations $(-k + \lambda, -l + \nu)$, $(-k + \lambda, l + \nu)$, $(k + \lambda, l + \nu)$, $(k + \lambda, -l + \nu)$.} have the part $\boldsymbol{E}\boldsymbol{B}\boldsymbol{F}\boldsymbol{D}'$ (Fig. 2) in common; so from the sum \Pg{35:177} of the series corresponding to the parts $\boldsymbol{A'B'GE}$ and $\boldsymbol{BGC'F}\Sic{218}$ we must subtract the sum of the series corresponding to the parts $\boldsymbol{HFCD}$ and $\boldsymbol{AED'H}$ to find $\nabla$. If we now let the regions themselves stand for the series whose indices run through the combinations contained in those regions, we can write, very conveniently:
\[ \nabla = \boldsymbol{A'B'GE} + \boldsymbol{BGC'F} - \boldsymbol{HFCD} - \boldsymbol{AED'H}. \]
Now when $k$ grows to infinity, the two rectangles stretch farther and farther on both sides across their widths $\boldsymbol{AD}$, $\boldsymbol{A'D'}$, while their heights $\boldsymbol{AB}$, $\boldsymbol{A'B'}$ stay the same; the parts of $\nabla$ represented by the pieces $\boldsymbol{A'B'GE}$ and $\boldsymbol{HFCD}$ on the left and right then get arbitrarily close to zero, because the given series converges with respect to $m$. The parts represented by the pieces $\boldsymbol{BGC'F}$ and $\boldsymbol{AED'H}$ at the top and bottom, on the other hand, turn into infinite series as the pieces stretch farther and farther to the right and left, with the index $m$ running from $m = -\infty$ to $m = \infty$;\footnote{See the remark at the end of this paper.} the first part obviously goes over into the sum of $\nu$ series ($\nu$ is positive in the figure), each of the form
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{\alpha m + \beta l + \xi}, \]
where $\xi$ takes $\nu$ constant values spaced by $\beta$; the second part turns into $\nu$ similar series of the form
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{\alpha m - \beta l + \xi}. \]
To find the limits of these series for $l = \infty$, we can sum them by means of exponential functions for a finite $l$ and then set $l = \infty$ in these functions; we can also express these limits directly by definite integrals whose value is easy to find. By a familiar formula, which will in fact be derived in the next section, we have
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{\alpha m \pm \beta l + \xi} = \frac{\pi}{\alpha}\,\mathrm{cotang}\,\frac{\pm\beta l + \xi}{\alpha}\cdot\pi = \frac{\pi i}{\alpha}\cdot\frac{e^{\frac{\pm\beta l+\xi}{\alpha}\pdot\pi i} + e^{-\frac{\pm\beta l+\xi}{\alpha}\pdot\pi i}}{e^{\frac{\pm\beta l+\xi}{\alpha}\pdot\pi i} - e^{-\frac{\pm\beta l+\xi}{\alpha}\pdot\pi i}}. \]
Now an exponential function such as $e^{u+vi}$ converges either to 0 or to $\infty$, according as $u$ converges to $-\infty$ or to $\infty$, while $v$ has no influence on this at all. Of the four exponential functions
\[ e^{\frac{\beta l+\xi}{\alpha}\pdot\pi i}, \quad e^{\frac{-\beta l+\xi}{\alpha}\pdot\pi i}, \quad e^{\frac{-\beta l-\xi}{\alpha}\pdot\pi i}, \quad e^{\frac{\beta l-\xi}{\alpha}\pdot\pi i}\Sic{219}, \]
\Pg{35:178} in which, as $l$ increases, the sign of the real part of the exponent is obviously determined by the sign of the coefficient of $i$ in the quotient $\frac{\beta}{\alpha}$, either the first and fourth or the second and third therefore converge to zero, according as the coefficient of $i$ in $\frac{\beta}{\alpha}$ is positive or negative. Thus of the two exponential functions whose sum stands in the numerator of the expression for the cotangent above and whose difference stands in the denominator, sometimes only the first remains and sometimes only the second, the other vanishing for $l = \infty$; so for the limit we get sometimes $\frac{\pi i}{\alpha}$, sometimes $-\frac{\pi i}{\alpha}$, specifically
\begin{align*}
\underset{l=\infty}{\mathrm{Lim}} \EISsum \frac{1}{\alpha m + \beta l + \xi} &= \frac{-\pi i}{\alpha} \quad \mathrm{or} \quad = \frac{\pi i}{\alpha} \quad \mathrm{and} \\
\underset{l=\infty}{\mathrm{Lim}} \EISsum \frac{1}{\alpha m - \beta l + \xi} &= \frac{\pi i}{\alpha} \quad \mathrm{or} \quad = \frac{-\pi i}{\alpha},
\end{align*}
according as the coefficient of $i$ in $\frac{\beta}{\alpha}$ is positive or negative. If in these two cases we set $\delta = -1$ or $= +1$, we have in all cases
\[ \underset{l=\infty}{\mathrm{Lim}} \EISsum \frac{1}{\alpha m \pm \beta l + \xi} = \pm \frac{\delta \pi i}{\alpha}, \]
and then $\delta = +1$ or $= -1$ according as the coefficient of $i$ in $\frac{\alpha}{\beta}$ is positive or negative, since the coefficient of $i$ in $\frac{\alpha}{\beta}$ always has the opposite sign to that in $\frac{\beta}{\alpha}$. We get the same result by using definite integrals if we write the general term of the series in the form
\[ \frac{1}{l} \cdot \frac{1}{\alpha \frac{m}{l} \pm \beta + \frac{\xi}{l}}; \]
it is then easy to see that the series
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{l} \cdot \frac{1}{\alpha \frac{m}{l} \pm \beta + \frac{\xi}{l}} \]
converges, as $l$ increases, to the definite integral
\[ \int_{-\infty}^{\infty} \frac{\partial x}{\alpha x \pm \beta}, \]
which, evaluated by the familiar methods, gives $\pm \frac{\pi i}{\alpha}$ or \Pg{35:179} $\mp\frac{\pi i}{\alpha}$, according as the coefficient of $i$ in $\frac{\alpha}{\beta}$ is positive or negative. Now since the $\nu$ series to be added all have the same limit $\frac{\delta\pi i}{\alpha}$, and since the other $\nu$ series to be subtracted also all have the same limit, the opposite of the preceding one, $-\frac{\delta\pi i}{\alpha}$, the sum of the $\nu$ series minus the sum of the other $\nu$ series, for $l = \infty$, is $= \delta\frac{2\nu\pi i}{\alpha}$. This, then, is the value of $\nabla$, namely
\[ \nabla\EISsum\frac{1}{\alpha m+\beta n+\gamma} = \delta\frac{2\nu\pi i}{\alpha} = \pm\frac{2\nu\pi i}{\alpha} = a - b\gamma, \]
and although this result appears to have been proved only for a positive $\nu$, it is easy to see that every position of the two rectangles $\boldsymbol{ABCD}$ and $\boldsymbol{A'B'C'D'}$ relative to one another must lead to the same result, and that the equation above holds for every integer value of $\nu$ as well as for every integer value of $\lambda$. Since the expression we have found, $\pm\frac{2\nu\pi i}{\alpha}$, is independent of $\gamma$, it follows that $a = \pm\frac{2\nu\pi i}{\alpha}$ and $b = 0$, and from $b = 0$ it follows that
\[ \nabla\EISsum\frac{1}{(\alpha m+\beta n+\gamma)^2} = 0. \]
The latter series, considered as a function of $\gamma$, is therefore likewise a \emph{doubly periodic function,} just like the series considered earlier that were independent of the arrangement of their terms. But this result tells us only that this particular kind of transformation, which corresponds to passing from $\gamma$ to $\gamma' = \gamma+\lambda\alpha+\nu\beta$, does not change the sum of the series, while a different kind of transformation can still change the sum, and must. The function $\EISsum\frac{1}{\alpha m+\beta n+\gamma}$ does not change if $\gamma$ increases only by $\lambda\alpha$, so that $\nu = 0$; it is therefore still singly periodic and has the modulus $\alpha$. This function does increase, though, by $\delta\frac{2\nu\pi i}{\alpha}$ when $\gamma$ increases by $\nu\beta$; so for this function we can take $\beta$, and more generally $\lambda\alpha+\nu\beta$ when $\nu$ is different from zero, as a modulus of \emph{improper periodicity}, or more briefly as an \emph{improper modulus of periodicity}. Finally, since the whole of series (1.) in §~1 acquires under this transformation the increment
\[ -(a-b\gamma)x-\tfrac{1}{2}bx^2 = -\delta\frac{2\nu\pi i}{\alpha}x, \]
\Pg{35:180} the product $\EISprod\left(1-\frac{x}{u}\right)$, when taken as the limit of the following product,
\[ \EISprod_{n=-l}^{n=l}\;\EISprod_{m=-k}^{m=k}\left(1-\frac{x}{\alpha m+\beta n+\gamma}\right), \quad k=\infty, \quad l=\infty, \]
acquires the exponential $e^{-\delta\frac{2\nu\pi i}{\alpha}x}$ as a factor under the transformation;\footnote{The factors set aside in §~1 by the condition $\boldsymbol{M}(u) > \boldsymbol{M}(x)$ of course have no influence on the change produced by transforming the indices; and since in any event they are the same in both arrangements, we can put them back in both afterward at will. The infinite products denoted in §~1 by $\varPi$ and $\varPi'$ therefore undergo exactly the same change.} and if we consider the infinite double product as a function $\psi(\gamma)$ of $\gamma$, we have
\[ \psi(\gamma+\lambda\alpha+\nu\beta) = e^{-\delta\frac{2\nu\pi i}{\alpha}x}\,\psi(\gamma) = e^{\pm\frac{2\nu\pi i}{\alpha}x}\,\psi(\gamma), \]
where the upper or lower sign in the exponent applies according as the coefficient of $i$ in $\frac{\beta}{\alpha}$ $\left(\text{resp. }\frac{\alpha}{\beta}\right)$ is positive (negative) or negative (positive). Thus the infinite double product, understood in the sense above, is a properly periodic function of $\gamma$ for the modulus $\alpha$ and an improperly periodic one for the modulus $\beta$.

I now turn to applying the second of the two ways of transforming the indices singled out above.

In this second kind of transformation too, in which we take four integers $\lambda$, $\mu$, $\nu$, $\varrho$ satisfying the condition $\lambda\varrho-\mu\nu=\varepsilon=\pm1$ and set
\[ m=\lambda m'+\mu n', \qquad n=\nu m'+\varrho n', \]
$u=\alpha m+\beta n+\gamma$ goes over into an analogous expression in the new indices; only now $\gamma$ stays unchanged while other values take the place of $\alpha$ and $\beta$, whereas in the preceding kind of transformation it was the other way around: $\alpha$ and $\beta$ stayed unchanged and $\gamma$ went over into $\gamma'$. We get
\begin{align*}
\alpha m+\beta n+\gamma &= \alpha(\lambda m'+\mu n')+\beta(\nu m'+\varrho n')+\gamma \\
&= (\lambda\alpha+\nu\beta)m'+(\mu\alpha+\varrho\beta)n'+\gamma.
\end{align*}
Thus if we set
\[ \alpha'=\lambda\alpha+\nu\beta, \qquad \beta'=\mu\alpha+\varrho\beta, \]
then
\[ \alpha m+\beta n+\gamma \quad \text{becomes} \quad \alpha'm'+\beta'n'+\gamma \quad \text{.} \]
\Pg{35:181} We can conclude at once that those sums of the form
\[ \EISsum f(\alpha m + \beta n + \gamma) \]
that are independent of the order of their terms remain unchanged when we replace $\alpha$ and $\beta$ by $\alpha'$ and $\beta'$ as given by the formulas above: a very important and interesting property that these functions have in addition to their double periodicity in $\gamma$, which we have already proved. To find how the two sums that depend on the order of their terms change under this transformation, we could proceed much as we did for the first kind of transformation; but that would lead us into very laborious and complicated considerations. There is a shorter way to derive these changes from the results already found. Set
\[ \EISsum \frac{1}{\alpha m + \beta n + \gamma} = \varphi(\gamma) \quad \mathrm{and} \quad \EISsum \frac{1}{\alpha' m + \beta' n + \gamma} = \varphi'(\gamma), \]
where we let first $m$ and then $n$ run through the values $0, \pm 1, \pm 2, \EISdots{4}$ in the sums. By what we found above, the function $\varphi(\gamma)$ satisfies the relation
\[ \varphi(\gamma + g\alpha + h\beta) = \varphi(\gamma) + \delta \frac{2h\pi i}{\alpha} \]
when $g$ and $h$ are any two integers; so $\varphi'(\gamma)$ must satisfy the analogous relation
\[ \varphi'(\gamma + g\alpha' + h\beta') = \varphi'(\gamma) + \delta' \frac{2h\pi i}{\alpha'}, \]
where $\delta'$ is determined by the sign of the coefficient of $i$ in $\frac{\alpha'}{\beta'}$; for the two functions $\varphi'(\gamma)$ and $\varphi(\gamma)$ are of the same kind and differ only in the values of their moduli of periodicity. From the equations $\alpha' = \lambda\alpha + \nu\beta$, $\beta' = \mu\alpha + \varrho\beta$, which, since $\lambda\varrho - \mu\nu = \pm 1$, can be solved to give the following equations for going back from $\alpha'$, $\beta'$ to $\alpha$, $\beta$: $\alpha = \varepsilon\varrho\alpha' - \varepsilon\nu\beta'$, $\beta = -\varepsilon\mu\alpha' + \varepsilon\lambda\beta'$, we see that every expression of the form $g\alpha' + h\beta'$, where $g$ and $h$ are integers, is also of the form $g\alpha + h\beta$, and conversely; in fact those equations give
\begin{align*}
g\alpha' + h\beta' &= (\lambda g + \mu h)\alpha + (\nu g + \varrho h)\beta, \\
g\alpha + h\beta &= (\varepsilon\varrho g - \varepsilon\mu h)\alpha' + (-\varepsilon\nu g + \varepsilon\lambda h)\beta'.
\end{align*}
Using this conversion, we can recast either of the relations above for the functions $\varphi$ and $\varphi'$ so that the increment of $\gamma$ on its left-hand side is the same as the increment of $\gamma$ in the other \Pg{35:182}relation. We do this either by writing the new integers $\lambda g + \mu h$ and $\nu g + \varrho h$ in place of $g$ and $h$ in the first relation (for $\varphi$), or by taking the new integers $\varepsilon\varrho g - \varepsilon\mu h$ and $-\varepsilon\nu g + \varepsilon\lambda h$ in place of $g$ and $h$ in the second (for $\varphi'$). In the first case we get the two relations
\begin{gather*}
\varphi(\gamma + g\alpha' + h\beta') = \varphi(\gamma) + \delta\frac{2(\nu g + \varrho h)\pi i}{\alpha}, \\
\varphi'(\gamma + g\alpha' + h\beta') = \varphi'(\gamma) + \delta'\frac{2h\pi i}{\alpha'},
\end{gather*}
and in the second the following two:
\begin{gather*}
\varphi(\gamma + g\alpha + h\beta) = \varphi(\gamma) + \delta\frac{2h\pi i}{\alpha}, \\
\varphi'(\gamma + g\alpha + h\beta) = \varphi'(\gamma) + \delta'\frac{2(-\varepsilon\nu g + \varepsilon\lambda h)\pi i}{\alpha'}.
\end{gather*}
Now if we recall that the difference $\varphi'(\gamma) - \varphi(\gamma)$, which is the value of $\nabla\EISsum\frac{1}{\alpha m + \beta n + \gamma}$, must, by what we proved earlier, be of the form $a - b\gamma$, then subtracting the two relations in each of the two systems just written gives
\begin{align*}
a - b(\gamma + g\alpha' + h\beta') &= a - b\gamma + \delta'\frac{2h\pi i}{\alpha'} - \delta\frac{2(\nu g + \varrho h)\pi i}{\alpha} \quad \mathrm{and} \\
a - b(\gamma + g\alpha + h\beta) &= a - b\gamma + \delta'\frac{2(-\varepsilon\nu g + \varepsilon\lambda h)\pi i}{\alpha'} - \delta\frac{2h\pi i}{\alpha},
\end{align*}
and hence two equations for determining $b$, namely:
\begin{align*}
b(g\alpha' + h\beta') &= \delta\frac{2(\nu g + \varrho h)\pi i}{\alpha} - \delta'\frac{2h\pi i}{\alpha'}, \\
b(g\alpha + h\beta) &= \delta\frac{2h\pi i}{\alpha} - \delta'\frac{2(-\varepsilon\nu g + \varepsilon\lambda h)\pi i}{\alpha'}.
\end{align*}
Since the integers $g$ and $h$ are arbitrary and either can be set equal to zero, these equations split into the following four:
\begin{align*}
b\alpha' &= \delta\frac{2\nu\pi i}{\alpha}, & b\beta' &= \delta\frac{2\varrho\pi i}{\alpha} - \delta'\frac{2\pi i}{\alpha'}, \\
b\alpha &= \varepsilon\delta'\frac{2\nu\pi i}{\alpha'}, & b\beta &= \delta\frac{2\pi i}{\alpha} - \varepsilon\delta'\frac{2\lambda\pi i}{\alpha'}.
\end{align*}
These four equations give the constant $b$ in four different forms, which, incidentally, are easily reduced to one another. The first and third\Sic{221} equations also show that we always have
\[
\delta' = \varepsilon\delta,
\]
\Pg{35:183} that is, that the coefficient of $i$ in $\frac{\alpha'}{\beta'}$ has the same sign as, or the opposite sign to, the coefficient of $i$ in $\frac{\alpha}{\beta}$, according as $\varepsilon = +1$ or $\varepsilon = -1$. And indeed, if we denote the complex values conjugate to $\alpha, \beta, \alpha', \beta'$ by $\alpha_1$, $\beta_1$, $\alpha'_1$, $\beta'_1$, then the coefficient of $i$ in $\frac{\alpha}{\beta}$, namely $\frac{1}{2i}\left(\frac{\alpha}{\beta} - \frac{\alpha_1}{\beta_1}\right)$, has the same sign as the determinant $\frac{\alpha\beta_1 - \beta\alpha_1}{2i}$, and the coefficient in $\frac{\alpha'}{\beta'}$, namely $\frac{1}{2i}\left(\frac{\alpha'}{\beta'} - \frac{\alpha'_1}{\beta'_1}\right)$, has the same sign as the determinant $\frac{\alpha'\beta'_1 - \beta'\alpha'_1}{2i}$. Now since $\lambda, \mu, \nu, \varrho$ are real, the same equations hold between the conjugate values as between $\alpha', \beta'$ and $\alpha, \beta$; hence the system $\begin{pmatrix} \alpha', & \beta' \\ \alpha'_1, & \beta'_1 \end{pmatrix}$ is composed of the following two:
\[ \begin{pmatrix} \alpha', & \beta' \\ \alpha'_1, & \beta'_1 \end{pmatrix} = \begin{pmatrix} \alpha, & \beta \\ \alpha_1, & \beta_1 \end{pmatrix} \begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}, \]
and so the determinants of these systems satisfy the relation $\alpha'\beta'_1 - \beta'\alpha'_1 = (\alpha\beta_1 - \beta\alpha_1)(\lambda\varrho - \mu\nu)$, and the claim follows. The simplest expression for $b$ is plainly the one that follows from the first of the four equations,
\[ b = \delta\frac{2\nu\pi i}{\alpha\alpha'}. \]
The constant $a$ escapes these calculations, but it is easy to see that its value is zero; for we have
\[ a = \nabla\EISsum\frac{1}{\alpha m + \beta n} = \EISsum\frac{1}{\alpha' m + \beta' n} - \EISsum\frac{1}{\alpha m + \beta n}, \]
and the sums whose difference gives the value of $a$ plainly both vanish in the order in which we take their terms. We thus find
\[ \nabla\EISsum\frac{1}{\alpha m + \beta n + \gamma} = -\delta\frac{2\nu\pi i}{\alpha\alpha'}\gamma, \qquad \nabla\EISsum\frac{1}{(\alpha m + \beta n + \gamma)^2} = \delta\frac{2\nu\pi i}{\alpha\alpha'}. \]
The increment of series (1.) is
\[ -(a - b\gamma)x - \frac{1}{2}bx^2 = \delta\frac{2\nu\pi i}{\alpha\alpha'}(\gamma x - \frac{1}{2}x^2), \]
\Pg{35:184} and the infinite double product gains the exponential factor
\[ e^{\delta\frac{2\nu\pi i}{\alpha\alpha'}(\gamma x - \frac{1}{2}x^2)}. \]
When we simply interchange the indices, so that $\lambda = \varrho = 0$, $\mu = \nu = 1$, the exponential factor thus introduced becomes
\[ = e^{\delta\frac{2\pi i}{\alpha\beta}(\gamma x - \frac{1}{2}x^2)}. \]
We can now say how the single infinite products are related that were derived from the infinite double product in the note on p.~285 of vol.~27 of this journal by carrying out the multiplication with respect to the two indices in turn, taking each of them first. In that note of February 1844, which is to be taken only as a passing hint,\footnote{In fact, that note was added to the manuscript while other papers were being printed.} I considered only the special cases of the infinite double product
\[ \EISprod\left(1 - \frac{x}{\alpha m + \beta n + \gamma}\right) \]
that correspond to the values $\gamma = 0$, $\gamma = \frac{\alpha}{2}$, $\frac{\beta}{2}$ and $\frac{\alpha + \beta}{2}$ (using our present letters for the ones used there). Nor did I take account there of the changes that arise when the multiplications are interchanged, changes that have been discussed here in detail and from a much more general point of view. The present paper can therefore be taken in part as a supplement to, and a fuller treatment of, the earlier one just mentioned. And in fact, in the next section we will consider in general the relations between the single infinite products that come from the infinite double product, not only by reversing the order of the two multiplications but, more generally, by applying to the indices any transformation of the form
\[ \begin{array}{l} m = \lambda m' + \mu n' \\ n = \nu m'\Sic{222} + \varrho n', \end{array} \qquad \lambda\varrho - \mu\nu = \pm 1, \]
of which reversing the order of the multiplications is, as we have already seen, only a special case.

\begin{center}
(To be continued in the next issue.)
\end{center}

\EISrule

\par\Needspace{5\baselineskip}%
\Pg{35:185}%
\Keep\Sec{11. Contributions to the theory of elliptic functions. (By Dr. phil. G. \emph{Eisenstein}, Privatdozent in Berlin.)}{11. Contributions to the theory of elliptic functions. (By Dr. phil. G. Eisenstein, Privatdozent in Berlin.)}

\EISrule

\Sec{VI. Exact investigation of the infinite double products of which the elliptic functions are composed as quotients, and of the double series connected with them. (Continuation of the last memoir in the previous issue.)}{VI. Exact investigation of the infinite double products of which the elliptic functions are composed as quotients, and of the double series connected with them. (Continuation of the last memoir in the previous issue.)}

\EISrule

In transforming the indices in this way we come across a case of quite special interest in its own right: the one in which the original moduli of periodicity $\alpha$ and $\beta$ are in the same ratio as the transformed moduli $\alpha'$ and $\beta'$,
\[ \alpha:\beta = \alpha':\beta'. \]
In this case we can say that the quotient of the two moduli $\frac{\alpha}{\beta}$, which plays a leading part in the functions we are dealing with here, is left unchanged by the transformation. In this case we have
\begin{align*}
\alpha' m' + \beta' n' &= \frac{\alpha'}{\alpha}\left(\alpha m' + \frac{\beta'\alpha}{\alpha'}n'\right) = \frac{\alpha'}{\alpha}(\alpha m' + \beta n'),\\
\alpha' m' + \beta' n' + \gamma &= \frac{\alpha'}{\alpha}\left(\alpha m' + \beta n' + \frac{\alpha}{\alpha'}\gamma\right),\\
\EISsum\frac{1}{(\alpha' m' + \beta' n' + \gamma)^g} &= \left(\frac{\alpha}{\alpha'}\right)^g \EISsum\frac{1}{\Big(\alpha m' + \beta n' + \frac{\alpha}{\alpha'}\gamma\Big)^g};
\end{align*}
thus the transformed sums go back to the original ones, except that $\frac{\alpha}{\alpha'}\gamma$ takes the place of $\gamma$. So if for the moment we write
\[ \EISsum\frac{1}{(\alpha m + \beta n + \gamma)^g} = \varphi(\gamma), \]
then either the equation
\[ \varphi(\gamma) = \left(\frac{\alpha}{\alpha'}\right)^g \varphi\left(\frac{\alpha}{\alpha'}\gamma\right), \qquad \varphi\left(\frac{\alpha}{\alpha'}\gamma\right) = \left(\frac{\alpha'}{\alpha}\right)^g \varphi(\gamma) \]
holds as it stands, if the exponent $g > 2$, or the equation is made correct by adding a certain polynomial of the first degree in $\gamma$ to one side. So $\varphi\left(\frac{\alpha}{\alpha'}\gamma\right)$ can always be expressed very simply in terms of $\varphi(\gamma)$. \Pg{35:186} In the language of this theory, that means: ``\emph{The functions of $\gamma$ that occur here have a multiplication theorem for the multiplier $\frac{\alpha}{\alpha'}$, or can be multiplied by $\frac{\alpha}{\alpha'}$.}'' The conditions for this case are expressed by the equations
\begin{align*}
\beta &= \omega\alpha, & \beta' &= \omega\alpha',\\
\alpha' &= \varpi\alpha, & \beta' &= \varpi\beta.
\end{align*}
If we use these equations to bring the letters $\omega$ and $\varpi$, which denote the equal ratios of the moduli, into the formulas
\begin{align*}
\alpha' &= \lambda\alpha + \nu\beta,\\
\beta' &= \mu\alpha + \varrho\beta
\end{align*}
by dividing the first of these formulas by $\alpha$ and the second by $\beta$, we get the equations
\begin{align*}
\varpi &= \lambda + \nu\omega,\\
\varpi &= \mu\cdot\frac{1}{\omega} + \varrho
\end{align*}
for determining $\omega$ and $\varpi$. We can eliminate $\varpi$ at once, getting $\lambda + \nu\omega = \frac{\mu}{\omega} + \varrho$ and hence the quadratic equation
\[\nu\omega^2 + (\lambda - \varrho)\omega - \mu = 0\]
for $\omega$. To eliminate $\omega$ from the equations above, write them as follows: $\varpi - \lambda = \nu\omega$, $\varpi - \varrho = \frac{\mu}{\omega}$, and multiply them together. This gives $(\varpi - \lambda)(\varpi - \varrho) = \mu\nu$, and hence for $\varpi$ the quadratic equation
\[\varpi^2 - (\lambda + \varrho)\varpi + \lambda\varrho - \mu\nu = 0.\]
Incidentally, the original equations for $\omega$ and $\varpi$ take a form very like that of the equations that occur in the theory of planetary perturbations. Now the basic principles require $\omega = \frac{\beta}{\alpha}$ to be imaginary, that is, essentially \emph{nonreal}, so the determinant of the quadratic equation for $\omega$, namely the expression
\[(\lambda - \varrho)^2 + 4\mu\nu = \varDelta,\]
can only be negative. Put this expression in the form
\[\varDelta = (\lambda + \varrho)^2 - 4\lambda\varrho + 4\mu\nu = (\lambda + \varrho)^2 - 4\varepsilon,\]
and we see at once that it is also the determinant of the other quadratic equation
\[\varpi^2 - (\lambda + \varrho)\varpi + \varepsilon = 0.\]
Thus $\omega$ and $\varpi$ contain one and the same irrationality $\sqrt{\varDelta}$, and we have
\[\omega = \frac{\varrho - \lambda \pm \sqrt{\varDelta}}{2\nu}, \qquad \varpi = \frac{\varrho + \lambda \pm \sqrt{\varDelta}}{2},\]
\Pg{35:187} where the signs $\pm$ correspond because of the equation $\varpi = \lambda + \nu\omega$. Now since $\varDelta$ must be negative, the case $\varepsilon = -1$ is ruled out to begin with, since in that case $\varDelta$ is a sum of two squares $(\lambda + \varrho)^2 + 4$; and for $\varepsilon = +1$ we must have
\[ (\lambda + \varrho)^2 < 4, \]
so the only possibilities are $\lambda + \varrho = 0$ or $= \pm 1$, and then $\varDelta = -4$ or $= -3$. Thus only the following three combinations can satisfy the conditions of this case:
\begin{align*}
\lambda + \varrho &= 0, & \varDelta &= -4, & \varpi &= \frac{\pm\sqrt{-4}}{2} = \pm i,\\
\lambda + \varrho &= 1, & \varDelta &= -3, & \varpi &= \frac{1 \pm \sqrt{-3}}{2},\\
\lambda + \varrho &= -1, & \varDelta &= -3, & \varpi &= \frac{-1 \pm \sqrt{-3}}{2}.
\end{align*}
So $\varpi$ can take only six values, and all of them are also roots of unity. Namely, if $r$ denotes an imaginary cube root of unity, the six values of $\varpi$ are
\[ \pm i, \quad \pm r \quad \mathrm{and} \quad \pm r^2, \]
that is, all the \emph{imaginary fourth and sixth roots of unity}, that is, all imaginary $n$th roots of unity when $n$ is an integer such that the number of numbers less than $n$ and relatively prime to $n$ is \emph{two}. Further, in every case $\omega$ is determined in terms of $\varpi$ by the equation
\[ \omega = \frac{-\lambda + \varpi}{\nu}, \]
where for $\lambda$ and $\nu$ we can take any two integers with no common divisor for which two other integers $\mu$ and $\varrho$ can be found satisfying the conditions $\lambda\varrho - \mu\nu = 1$ and $\lambda + \varrho = 0, \pm 1$. For $\varpi = \pm i$ we have $\varrho = -\lambda$, so $-\lambda^2 - \mu\nu = 1$, $-\mu = \frac{\lambda^2 + 1}{\nu}$, and hence $\lambda^2 \equiv -1 \;(\mathrm{mod.}\,\nu)$; thus $-1$ must be a quadratic residue modulo $\nu$, so that $\nu$ or $\frac{1}{2}\nu$ may contain only prime factors of the form $4n + 1$, but $\nu$ must not be divisible by 4 or by primes of the form $4n + 3$. To find all the values of $\lambda, \mu, \nu, \varrho$, the best way is to take $\lambda$ quite arbitrarily, split the form $\lambda^2 + 1$ in any way into a product of two real integers, call one of them $-\mu$ and the other $\nu$, and then set $\varrho = -\lambda$. Thus there are infinitely many distinct values of $\omega$ of the form $\frac{-\lambda \pm i}{\nu}$ for each of the two values \Pg{35:188} $\varpi = \pm i$, with corresponding signs. Now if $\frac{-\lambda \pm i}{\nu}$ occurs in the series of values of $\omega$, then $\frac{\lambda \pm i}{-\nu} = \frac{-\lambda \mp i}{\nu}$ occurs too; for if the system $\lambda$, $\mu$, $\nu$, $\varrho$ satisfies the conditions $\lambda^2 + 1 = -\mu\nu$, $\lambda + \varrho = 0$, then the system $-\lambda$, $-\mu$, $-\nu$, $-\varrho$ plainly satisfies the same conditions. Thus the two series of values of $\omega$, one corresponding to $\varpi = +i$, the other to $\varpi = -i$, agree completely; only the values of $\omega$ that agree in the two series belong to different and indeed opposite systems of the four integers $\lambda$, $\mu$, $\nu$, $\varrho$. A remarkable property of the series of values of $\omega$ common to the two values $\varpi = \pm i$ is that its terms always come in pairs with product $= +1$; for if $\frac{-\lambda + i}{\nu}$ occurs, then so does $\frac{-\lambda - i}{-\mu}$, and the two have product $= \frac{\lambda^2 + 1}{-\mu\nu} = 1$; for the conditions above remain satisfied if we put $-\mu$ in place of $\nu$ and at the same time $-\nu$ in place of $\mu$. The simplest values of $\omega$, by the way, are $\omega = \pm i$.

For $\varpi = \pm r$, $\pm r^2$ the equation $\lambda\varrho - \mu\nu = 1$ always leads us to solve an equation of the form
\[ t^2 + t + 1 = uv \]
in integers, that is, to split a quadratic expression with determinant $-3$, or a product of two conjugate complex integers composed of cube roots of unity, such as $(t - r)(t - r^2)$, into a product of two real integer factors. For when $\varpi = r$ and $\varpi = r^2$, we have $\varrho = -\lambda - 1$, hence $\lambda(-\lambda - 1) - \mu\nu = 1 = -\lambda^2 - \lambda - \mu\nu$, that is,
\[ \lambda^2 + \lambda + 1 = -\mu\nu; \]
and when $\varpi = -r$ and $\varpi = -r^2$, we have $\varrho = -\lambda + 1$, hence $\lambda(-\lambda + 1) - \mu\nu = 1 = -\lambda^2 + \lambda - \mu\nu$, that is,
\[ \lambda^2 - \lambda + 1 = -\mu\nu. \]
If we take account of the equation $1 + r + r^2 = 0$, we see that in all four cases the values of $\omega$ can be put in the form
\[ \omega = \frac{t - r}{u}. \]
For when $\varpi = r$, we have $\omega = \frac{-\lambda + r}{\nu} = \frac{\lambda - r}{-\nu}$; when $\varpi = r^2$, we have $\omega = \frac{-\lambda + r^2}{\nu} = \frac{-\lambda - 1 - r}{\nu}$; when $\varpi = -r$, we have $\omega = \frac{-\lambda - r}{\nu}$; \Pg{35:189} finally, when $\varpi = -r^2$, we have $\omega = \frac{-\lambda - r^2}{\nu} = \frac{\lambda - 1 - r}{-\nu}$. Conversely, if we choose in any way integers $t$ and $u$ satisfying the equation $t^2 + t + 1 = uv$ and start from the expression $\omega = \frac{t - r}{u}$, then, while this value of $\omega$ stays unchanged, we can find for each of the four values of $\varpi$ a corresponding system $\lambda$, $\mu$, $\nu$, $\varrho$ in terms of $t$, $u$ and $v$. In fact, we have only to draw up the following table for the four values of $\varpi$:
\begin{align*}
\varpi &= r, & t &= \lambda, & u &= -\nu, & v &= \mu, & \varrho &= -\lambda - 1,\\
\varpi &= r^2, & t &= -\lambda - 1, & u &= \nu, & v &= -\mu, & \varrho &= -\lambda - 1,\\
\varpi &= -r, & t &= -\lambda, & u &= \nu, & v &= -\mu, & \varrho &= -\lambda + 1,\\
\varpi &= -r^2, & t &= \lambda - 1, & u &= -\nu, & v &= \mu, & \varrho &= -\lambda + 1,
\end{align*}
from which we get this one:
\begin{align*}
\varpi &= r, & \lambda &= t, & \mu &= v, & \nu &= -u, & \varrho &= -t - 1,\\
\varpi &= r^2, & \lambda &= -t - 1, & \mu &= -v, & \nu &= u, & \varrho &= t,\\
\varpi &= -r, & \lambda &= -t, & \mu &= -v, & \nu &= u, & \varrho &= t + 1,\\
\varpi &= -r^2, & \lambda &= t + 1, & \mu &= v, & \nu &= -u, & \varrho &= -t,
\end{align*}
and notice that for all four systems $\lambda\varrho - \mu\nu = -t(t + 1) + uv = 1$, to see that these four systems, corresponding to four different values of $\varpi$ but to one and the same value of $\omega$, satisfy every condition. It follows that the four values $\varpi = \pm r$, $\pm r^2$ have a common series of values of $\omega$, and that we get this common series by taking all combinations of integers $t$, $u$ that satisfy the equation $t^2 + t + 1 = uv$ and putting them into
\[ \omega = \frac{t - r}{u}. \]
Here too the series contains pairs of corresponding terms with product $= +1$, namely
\[ \frac{t - r}{u} \quad \mathrm{and} \quad \frac{t - r^2}{v} = \frac{-t - 1 - r}{-v}. \]
As divisors of the form $t^2 + t + 1$, $u$ and $v$ are, incidentally, always odd and are divisible only by 3 or by primes $3n + 1$. The simplest values of $\omega$ are $\omega = \pm r$ and $\omega = \pm r^2$. The functions whose arguments can be multiplied by $\varpi$ (which here is always a fourth or sixth root of unity), and which prompted the investigation we have just made, play an important part in number theory. \Pg{35:190} In fact, part of this work will be to establish the fundamental theorems on the residues of fourth and sixth powers directly from the properties of the infinite double products corresponding to this case, without the aid of any other theory. So I could not leave out the preceding discussion, which may have seemed to spend too long on a special case. The functions corresponding to the case $\varpi = \pm i$, incidentally, were studied under the name of lemniscate functions, especially by \emph{Abel}, after \emph{Gauss} had already drawn attention to them in passing in the ``Disquisitiones Arithmeticae''. By contrast, the other functions that occur here, for which $\varpi$ is a sixth root of unity, and to which I have repeatedly drawn attention in earlier papers, seem so far to have been strikingly neglected. This is all the less justifiable since these functions in fact take over the role of the lemniscate functions throughout the theory of complex integers composed of cube roots of unity, and are indeed the only functions known so far that can stand beside the lemniscate functions in those rare and fruitful properties that seem to raise the latter above all other elliptic functions.

\EISrule

In connection with the transformations of the indices studied here, the question arises of those transformations for which we still set
\[ m = \lambda m' + \mu n', \qquad n = \nu m' + \varrho n', \]
but instead of having $\lambda\varrho - \mu\nu = \pm 1$ as before, we have a determinant equal to some other positive or negative integer $\varepsilon$. These transformations, which take not one but several systems of substitutions to exhaust all the values of the indices, belong to a different category, since they bring in four new indices in place of the original two, and will therefore be considered separately in a later section. It will then turn out that everything that has so far gone by the name of transformation of elliptic functions is included in this more general kind of index transformation.

\par\Needspace{5\baselineskip}%
\Pg{35:191}%
\Keep\Sec{4.}{4.}

To prove that the infinite double product that is the subject of this paper converges, and that the double sums connected with it converge, when we take the multiplication in the product and the addition in the sums to be carried out first with respect to one index ($m$) and then with respect to the other ($n$), we actually carry out the first multiplication or addition (with respect to $m$) using circular and exponential functions. We then examine the convergence of the single products or single sums in the one index $n$ that we get this way. For this we use the following system of formulas for circular and exponential functions.

First consider the following single series:
\[
\EISsum_{m=-\infty}^{m=\infty}\frac{1}{x+m}, \qquad \EISsum_{m=-\infty}^{m=\infty}\frac{1}{(x+m)^2}, \qquad \EISsum_{m=-\infty}^{m=\infty}\frac{1}{(x+m)^3}, \quad \mathrm{etc.}
\]
I will denote them in order by
\[
(1, x), \quad (2, x), \quad (3, x), \quad (4, x), \quad \mathrm{etc.},
\]
introducing them as functions of $x$. From the principles of the first section it follows that $(2, x)$, $(3, x)$, and so on to infinity form sums that converge independently of the order of their terms and therefore represent perfectly definite functions of $x$, which are indeed to be taken as the totalities of all the infinitely many terms that make them up. On the other hand, $(1, x)$ does not become a definite function of $x$ until we decide on the order of the terms in the sum. We take $(1, x)$ to be the limit of the sum
\[
\EISsum_{m=-k}^{m=k}\frac{1}{x+m}
\]
for $k = \infty$, that is, we set
\begin{align*}
(1, x) &= \frac{1}{x} + \frac{1}{x+1} + \frac{1}{x-1} + \frac{1}{x+2} + \frac{1}{x-2} + \mathrm{in\ inf.} \\
&= \frac{1}{x} + \frac{2x}{x^2-1} + \frac{2x}{x^2-4} + \frac{2x}{x^2-9} + \mathrm{in\ inf.},
\end{align*}
making it equal to a series whose well-known convergence follows from the principles in §~1. All the functions that occur here are singly periodic and have modulus of periodicity $= 1$; for if we transform the index $m$ in the sums by putting $m + 1$ in place of $m$, then $x$ goes over into $x + 1$, \Pg{35:192} while the series $(2, x)$, $(3, x)$ and so on, which are independent of the order of their terms, are left entirely unchanged, and $(1, x)$ receives the increment
\begin{align*}
\nabla \EISsum \frac{1}{x+m} &= \mathrm{Lim}\left\{ \EISsum_{m=-k}^{m=k} \frac{1}{x+m+1} - \EISsum_{m=-k}^{m=k} \frac{1}{x+m} \right\} = \mathrm{Lim}\left\{ \EISsum_{m=-k+1}^{m=k+1} \frac{1}{x+m} - \EISsum_{m=-k}^{m=k} \frac{1}{x+m} \right\} \\
&= \mathrm{Lim}\left\{ \frac{1}{x+k+1} - \frac{1}{x-k} \right\} = 0,
\end{align*}
so it too remains unchanged.

The fundamental properties of these singly periodic functions follow from looking at a single identity, namely the following:
\[
\frac{1}{p^2 q^2} = \frac{1}{(p+q)^2}\left(\frac{1}{p^2} + \frac{1}{q^2}\right) + \frac{2}{(p+q)^3}\left(\frac{1}{p} + \frac{1}{q}\right), \tag*{(\textit{a}.)}
\]
in which $p$ and $q$ can be any quantities different from zero whose sum is also different from zero. Set
\[
p = x + m, \qquad q = -x - n, \qquad p + q = m - n,
\]
and suppose that $m$ and $n$ are any two \emph{distinct} real integers and that $x$ is not an integer but is otherwise an arbitrary complex value. We get
\[
\frac{1}{(x+m)^2} \cdot \frac{1}{(x+n)^2} = \frac{1}{(m-n)^2}\left(\frac{1}{(x+m)^2} + \frac{1}{(x+n)^2}\right) + \frac{2}{(m-n)^3}\left(\frac{1}{x+m} - \frac{1}{x+n}\right). \tag*{(\textit{b}.)}
\]
If we put in all integer values from $-\infty$ to $\infty$ for $m$ and $n$ independently of one another, except those for which $m = n$, and sum over these values with $m$ and $n$ as indices, then on the left we get a double sum that is independent of the order of its terms and can be expressed in terms of the functions above in the form
\[
(2, x)^2 - (4, x).
\]
For if we include all the combinations $m, n$ when we sum, without excluding those for which $m = n$, the left-hand side is the product of the two single sums
\[
\EISsum \frac{1}{(x+m)^2} \quad \mathrm{and} \quad \EISsum \frac{1}{(x+n)^2},
\]
each with value $= (2, x)$, while the terms of the double sum for which $m = n$, which are excluded and whose sum must therefore be subtracted from $(2, x)^2$, form the single series
\[
\EISsum \frac{1}{(x+m)^4} = (4, x)
\]
on their own. On the right, since the double sum is independent of the order \Pg{35:193}of its terms, we can introduce $m - n$ as a new index $m'$, keeping $n$ and putting $m' + n$ in place of $m$. For at each fixed value of $n$, $m - n$ runs through all integer values from $-\infty$ to $\infty$ except zero. After the transformation of the indices, then, $n$ runs through all the values from $-\infty$ to $\infty$ without exception, and $m'$ through all these values except $m' = 0$. So on the right we get
\[
\EISsum\EISsum\left\{\frac{1}{m'^2}\left(\frac{1}{(x + m' + n)^2} + \frac{1}{(x + n)^2}\right) + \frac{2}{m'^3}\left(\frac{1}{x + m' + n} - \frac{1}{x + n}\right)\right\}.
\]
The general term of these double sums is an expression in four terms, and if we sum first with respect to $n$, we can separate the four terms and take each as the general term of a sum over $n$. For these four sums converge, each on its own, provided we take summation with respect to $n$---as we must at least for the third and fourth---to mean first summing from $-k$ to $k$ and then setting $k = \infty$. After summing with respect to $n$ we get
\[
\frac{1}{m'^2}(2, x + m') + \frac{1}{m'^2}(2, x) + \frac{2}{m'^3}(1, x + m') - \frac{2}{m'^3}(1, x),
\]
which, by the periodicity of the functions, reduces to
\[
\frac{1}{m'^2}(2, x) + \frac{1}{m'^2}(2, x) + \frac{2}{m'^3}(1, x) - \frac{2}{m'^3}(1, x) = \frac{2}{m'^2}(2, x).
\]
Now we have to sum with respect to $m'$. As $m'$ occurs only in the factor $\frac{1}{m'^2}$, we have to take $2(2, x)$ outside the sum as a common factor of all the terms, and we get
\[
2(2^*, 0)(2, x)
\]
as the result of the double summation, if we denote by $(2^*, 0)$ the sum $\overset{*}{\EISsum}\frac{1}{m'^2}$ over all integer values of $m'$ except $m' = 0$. Comparing this with what the double summation on the left of equation (\emph{b}.) gave us, we find the formula
\[
\tag*{(1.)} (4, x) = (2, x)^2 - 2(2^*, 0)(2, x).
\]
If we go back to the identity (\emph{a}.) and this time set $p = x + m$, $q = n$, $p + q = x + m + n$, $m + n = m'$, $m = m' - n$, we get
\[
\tag*{(\textit{c}.)} \frac{1}{(x + m)^2}\cdot\frac{1}{n^2} = \frac{1}{(x + m')^2}\left(\frac{1}{(x + m' - n)^2} + \frac{1}{n^2}\right) + \frac{2}{(x + m')^3}\left(\frac{1}{x + m' - n} + \frac{1}{n}\right)
\]
\Pg{35:194} as the general term of a double sum over $m$ and $n$, in which the value $n = 0$, and thus the combinations $m = m'$, must be excluded. Summing with respect to $m$ and $n$ on the left gives the product of the two single sums $(2, x)$ and $(2^*, 0)$. Since these last two sums, and thus their product taken as a double sum, converge independently of the order of their terms, on the right we may sum with respect to $m'$ and $n$ instead of $m$ and $n$. If we sum with respect to $n$ first, we may also separate the four terms of the general term on the right in (\emph{c}.), and then in the first and third we can go back to using $m = m' - n$ as the index in place of $n$, so that in the second and fourth terms $m'$ and $n$ are the indices, and in the first and third $m'$ and $m$. In summing, we have to exclude the value $n = 0$ in the former and the combination $m' = m$ in the latter; the sums over $n$ that come from the second and fourth terms are
\[ \EISsum^{*}\frac{1}{n^2} = (2^*, 0) \quad \mathrm{and} \quad \EISsum^{*}\frac{1}{n} = 0; \]
the sums over $m$ that come from the first and third terms are
\[ \EISsum_{m \gtrless m'} \frac{1}{(x+m)^2} = (2, x) - \frac{1}{(x+m')^2} \quad \mathrm{and} \quad \EISsum_{m \gtrless m'} \frac{1}{x+m} = (1, x) - \frac{1}{x+m'}. \]
Substituting these values and then summing with respect to $m'$, we find at last on the right:
\begin{gather*}
\EISsum_{m'}\left\{\frac{1}{(x+m')^2}\left((2, x) - \frac{1}{(x+m')^2} + (2^*, 0)\right) + \frac{2}{(x+m')^3}\left((1, x) - \frac{1}{x+m'}\right)\right\} \\
= (2, x)(2, x) - (4, x) + (2, x)(2^*, 0) + 2(3, x)(1, x) - 2(4, x).
\end{gather*}
And since we had already found $(2^*, 0)(2, x)$ on the left, a little simplification gives us the second formula:
\[ 3(4, x) = (2, x)^2 + 2(1, x)(3, x). \tag*{(2.)} \]

These two formulas (1.) and (2.) are nothing but differential equations for the function $(1, x)$; for the very definitions of the functions $(1, x)$, $(2, x)$, $(3, x)$, etc. show at once that by differentiating repeatedly with respect to $x$ we can derive each in turn from the one before it, since
\[ \partial(1, x) = -(2, x), \quad \partial(2, x) = -2(3, x), \quad \partial(3, x) = -3(4, x), \quad \text{etc.} \]
if $\partial$ denotes differentiation with respect to $x$. Now that we have \emph{two} differential equations, and two independent ones at that, both, by the way, of the third order, to determine \Pg{35:195}one and the same function $(1, x)$, we can differentiate repeatedly and eliminate as many higher derivatives of the function as possible, to get to a differential equation of as low an order as possible, without carrying out any integration or introducing any new (arbitrary) constant. Only we must not carry the elimination too far, or we will be led to identities; that is how analysis gets out of it when we try to force the function to satisfy a simpler relation than its nature allows. If, for instance, we tried to eliminate from (1.) and (2.) all the derivatives of $(1, x)$ and keep only $(1, x)$ itself, we would necessarily arrive at an identity, because $(1, x)$, being a transcendental function, cannot satisfy a purely algebraic equation---a differential equation, so to speak, of order zero. But we can eliminate from (1.) and (2.) all the derivatives of $(1, x)$ after the first and set up a differential equation of the \emph{first} order for $(1, x)$. On the other hand, we can also keep, for example, $(2, x)$ and $(3, x)$ and eliminate all the others, $(1, x)$, $(4, x)$ and so on. Then we have a differential equation of the first order for $(2, x)$; and similarly in infinitely many ways. The simplest way to carry out this elimination is probably the following. If we set $(1, x) = y$, then $-(2, x) = y'$, $2(3, x) = y''$, $-6\,(4, x) = y'''$, and if for short we also set $(2^*, 0) = c$, then (1.) and (2.) give
\begin{align*}
-y''' &= 6y'^2 + 12cy', \tag*{($\alpha$.)}\\
-y''' &= 2y'^2 + 2yy''. \tag*{($\beta$.)}
\end{align*}
If we eliminate $y'''$ from these, we find
\[ yy'' = 2y'^2 + 6cy'. \tag*{($\gamma$.)} \]
Differentiating this and substituting for $y'''$ its value from ($\alpha$.) gives
\[ y'y'' + yy''' = 4y'y'' + 6cy'' = y'y'' - 6yy'^2 - 12cyy', \]
or $3y'y'' + 6cy'' = -6yy'^2 - 12cyy'$, or, if we divide both sides by the common factor $3y' + 6c$, which cannot vanish,
\[ y'' = -2yy'. \tag*{($\delta$.)} \]
If now we also eliminate $y''$ from ($\gamma$.) and ($\delta$.), by substituting the value $y'' = -2yy'$ from ($\delta$.) into ($\gamma$.), we have $-2y^2y' = 2y'^2 + 6cy'$, or, if we divide by $2y'$,
\[ -y^2 = y' + 3c, \tag*{($\varepsilon$.)} \]
\Pg{35:196} that is, $(1, x)$ satisfies the first-order differential equation
\begin{gather*}
\frac{\partial(1, x)}{\partial x} = -(1, x)^2 - 3c, \quad \mathrm{or} \tag*{(3.)} \\
(2, x) = (1, x)^2 + 3(2^*, 0), \tag*{(3.)}
\end{gather*}
where the constant is
\[
3(2^*, 0) = 3c = 6\left(1 + \frac{1}{4} + \frac{1}{9} + \frac{1}{16} + \EISdots{4}\right) = \pi^2.
\]
Finally, if we eliminate $y$ instead of $y''$ from ($\gamma$.) and ($\delta$.), we get the first-order differential equation for $y'$:
\[
y'' = 2y'\sqrt{(-y' - 3c)}. \tag*{($\zeta$.)}
\]
We can also write ($\delta$.) as follows:
\[
(3, x) = (1, x)(2, x). \tag*{(4.)}
\]

Incidentally, we can see from these formulas that all the series can be expressed rationally, and without denominators, in terms of the first one, $(1, x)$; that is, $(2, x)$, $(3, x)$, and so on to infinity are equal to polynomials in $(1, x)$. If in the first-order differential equation for $y$ we make the substitutions
\[
\frac{\partial y}{\partial x} = -y^2 - \pi^2; \quad y = \pi\eta \quad \mathrm{and} \quad x = \frac{1}{\pi}\xi,
\]
the equation gives $\frac{\partial\eta}{\partial\xi} = -(1 + \eta^2)$. Now $y$ vanishes when $x = \frac{1}{2}$, for as an odd function of $x$, $(1, x)$ satisfies the equation $(1, -x) = -(1, x)$, so that $(1, -\frac{1}{2}) = -(1, \frac{1}{2})$, and by periodicity $(1, -\frac{1}{2}) = (1, -\frac{1}{2} + 1) = (1, \frac{1}{2})$, so $(1, \frac{1}{2}) = -(1, \frac{1}{2}) = 0$; hence $\eta$ vanishes when $\xi = \frac{\pi}{2}$. The function $\eta$ of $\xi$ that satisfies the differential equation $\frac{\partial\eta}{\partial\xi} = -(1 + \eta^2)$ above and vanishes when $\xi = \frac{\pi}{2}$ is just what we call the cotangent of $\xi$, so we have $y = \pi\eta = \pi\,\mathrm{cotang}\,\xi = \pi\,\mathrm{cotang}\,\pi x$, that is,
\[
(1, x) = \EISsum\frac{1}{x + m} = \pi\,\mathrm{cotang}\,\pi x = y.
\]
If we integrate the series $\EISsum\frac{1}{x + m} = y$ with respect to $x$ in the usual way, we find
\begin{align*}
\EISsum\int\frac{\partial x}{x + m} = \EISsum\log(x + m) &= \int y\,\partial x = \int\eta\,\partial\xi \\
&= -\int\frac{\eta\,\partial\eta}{1 + \eta^2} = -\frac{1}{2}\log(1 + \eta^2) + \mathrm{Const.} \\
&= \log\frac{1}{\sqrt{(1 + \eta^2)}} + \mathrm{Const.} = \log\sin\pi x + \mathrm{Const.},
\end{align*}
\Pg{35:197} and if we omit the term whose index is 0 from the sum,
\[ \EISsum^{*}\log(x+m) = \log\frac{\sin\pi x}{x} + \mathrm{Const.} \]
Here we can start the integration at zero, and since $\frac{\sin\pi x}{x} = \pi$ for $x = 0$, so that $\log\frac{\sin\pi x}{x} = \log\pi$, we get
\[ \EISsum^{*}\{\log(x+m) - \log m\} = \EISsum^{*}\log\left(1+\frac{x}{m}\right) = \log\frac{\sin\pi x}{x} - \log\pi, \]
hence, on passing from the logarithms to the quantities themselves,
\[ x(1+x)(1-x)\left(1+\frac{x}{2}\right)\left(1-\frac{x}{2}\right)\left(1+\frac{x}{3}\right)\left(1-\frac{x}{3}\right)\mathrm{in\ inf.} = \frac{1}{\pi}\sin\pi x. \]
The infinite product, with value $= \frac{1}{\pi}\sin\pi x$, can be written very conveniently as
\[ \EISprod\left(1-\frac{x}{m}\right), \]
provided we agree to replace the meaningless factor $1-\frac{x}{0}$ by the factor $x$. In the school program of the Friedrich-Wilhelms-Gymnasium of September 29, 1845, my esteemed teacher Professor \emph{Schellbach} published a paper on these products that is quite fitting to mention here, since its subject is how to derive the fundamental properties of the trigonometric functions starting from the infinite products. In that paper the exclusion of a value of the index is indicated by the sign !; so, for example, $m!0$ means that the value 0 is excluded for $m$, and the product above, in which the factor $1-\frac{x}{0}$ is to be excluded and $x$ put in its place, is denoted by
\[ x\EISprod\left(1+\frac{x}{m!0}\right) = \frac{1}{\pi}\sin\pi x. \]
Now that this special infinite product has been determined, it is easy to find the value of the more general product $\EISprod\left(1-\frac{x}{\alpha m+\beta}\right)$, which is always taken to be the limit of the following:
\[ \EISprod_{m=-k}^{m=k}\left(1-\frac{x}{\alpha m+\beta}\right), \quad k = \infty. \]
The general term of this product can be written as
\[ \frac{\alpha m+\beta-x}{\alpha m+\beta}. \]
Here we must not separate numerator and denominator and set up each as the general term of a product on its own, because those two \Pg{35:198}products would not converge to a finite limit; but we can separate them if we first divide the numerator and denominator by $\alpha m$ and write the general term of the product in the form
\[ \frac{1+\frac{\beta-x}{\alpha m}}{1+\frac{\beta}{\alpha m}}. \]
This can be done whenever $m$ is different from zero, but for $m = 0$ we must keep the original form of the general term,
\[ \frac{\beta-x}{\beta} = \frac{\beta-x}{\alpha} : \frac{\beta}{\alpha}. \]
This gives us
\[ \EISprod\left(1-\frac{x}{\alpha m+\beta}\right) = \frac{\frac{\beta-x}{\alpha}\EISprod\left(1+\frac{\beta-x}{\alpha m!0}\right)}{\frac{\beta}{\alpha}\EISprod\left(1+\frac{\beta}{\alpha m!0}\right)}, \]
and since by the formula above the numerator has the value $\frac{1}{\pi}\sin\frac{\pi(\beta-x)}{\alpha}$ and the denominator the value $\frac{1}{\pi}\sin\frac{\pi\beta}{\alpha}$, setting for short $\frac{\beta}{\alpha} = \omega$, $\frac{x}{\alpha} = \xi$ gives the formula
\[ \EISprod\left(1-\frac{x}{\alpha m+\beta}\right) = \frac{\sin\pi(\omega-\xi)}{\sin\pi\omega} = \frac{e^{\pi(\omega-\xi)i}-e^{-\pi(\omega-\xi)i}}{e^{\pi\omega i}-e^{-\pi\omega i}}, \tag*{(I.)} \]
which we use as the fundamental formula for carrying out the first multiplication, with respect to $m$, in the infinite double product.

To set up the fundamental formulas for carrying out the first summation in the double series that arise from expanding the logarithm of the double product, we start from the sum we found,
\[ (1, x) = \EISsum\frac{1}{x+m} = \pi\,\mathrm{cotang}\,\pi x = \pi\frac{\cos\pi x}{\sin\pi x}, \]
and differentiate it repeatedly with respect to $x$. This gives
\begin{align*}
(2, x) &= \EISsum\frac{1}{(x+m)^2} = \frac{-\partial(\pi\,\mathrm{cotang}\,\pi x)}{\partial x} = \pi^2(1+\mathrm{cotang}^2\,\pi x) = \frac{\pi^2}{\sin^2\pi x},\\
(3, x) &= \EISsum\frac{1\Sic{227}}{(x+m)^3} = \frac{1}{2}\cdot\frac{\partial^2(\pi\,\mathrm{cotang}\,\pi x)}{\partial x^2} = \frac{-1}{2}\pi^2\partial_x\left(\frac{1}{\sin^2\pi x}\right) = \pi^3\frac{\cos\pi x}{\sin^3\pi x}\\
(4, x) &= \EISsum\frac{1}{(x+m)^4} = -\frac{1}{3}\partial_x\left(\pi^3\frac{\cos\pi x}{\sin^3\pi x}\right) = \frac{\pi^4}{3}\left(\frac{1}{\sin^2\pi x}+\frac{3\cos^2\pi x}{\sin^4\pi x}\right)\\
&= \pi^4\left(-\frac{2}{3}\cdot\frac{1}{\sin^2\pi x}+\frac{1}{\sin^4\pi x}\right),
\end{align*}
\Pg{35:199} and so on. In general we must distinguish the series with even exponents from those with odd exponents; for the former we get a formula of the following form:
\[
(2g, x) = \EISsum \frac{1}{(x+m)^{2g}} = \pi^{2g}\left(\frac{a}{\sin^2 \pi x} + \frac{a'}{\sin^4 \pi x} + \frac{a''}{\sin^6 \pi x} + \mathrm{etc.}\right), \tag*{(II.)}
\]
a series that ends at the term $\frac{1}{\sin^{2g} \pi x}$. For odd exponents we get
\[
(2g+1, x) = \EISsum \frac{1}{(x+m)^{2g+1}} = \pi^{2g+1}\left\{\frac{b \cos \pi x}{\sin^3 \pi x} + \frac{b' \cos \pi x}{\sin^5 \pi x} + \frac{b'' \cos \pi x}{\sin^7 \pi x} + \mathrm{etc.}\right\}; \tag*{(III.)}
\]
this series ends at the term $\frac{\cos \pi x}{\sin^{2g+1} \pi x}$. The coefficients $a, a', a''$, etc. and $b, b', b''$, etc. are related in a simple way to the \emph{Bernoulli} numbers, and the recurrence law by which each is formed in turn is easy to see from the repeated differentiations. The expressions on the right in (II.) and (III.) can also be given many other forms, for example the one already mentioned above, in integer powers of $\mathrm{cotang}\,\pi x$. The expansions contain only even or only odd powers of $\mathrm{cotang}\,\pi x$, according as the exponent of the series whose expression is given is even or odd. The degree of these polynomials in $\mathrm{cotang}\,\pi x$ is equal to the exponent of the series $(2g, x)$ or $(2g+1, x)$, as the case may be.

The system of formulas just derived was probably first brought together under a single point of view in \emph{Euler's} ``Introductio in Analysin Infinitorum'' [Introduction to the analysis of the infinite]: in this famous work, Euler took the scattered results that had appeared in the wake of the invention of differential and integral calculus, treated them as a whole, and raised them to a scientific theory. I have gone back over these long-familiar and now quite elementary formulas in detail instead of merely citing them historically, not so much to show the circular functions themselves in a new light as to lay down principles and make them clear in a simple case, principles that not only give the fundamental properties of circular functions and of elliptic functions with equal ease but also let us follow step by step the analogy linking both kinds of functions to each other and to algebraic functions. The identity (\emph{a}.), on which the whole investigation rests, \Pg{35:200} itself expresses a very simple relation between algebraic functions; it has a counterpart in a fundamental formula for circular functions. Equation (\emph{a}.) was enough to set up all the formulas needed here; but it is itself only a special case of a more general one taken from the theory of decomposition into partial fractions, namely the identity
\begin{align*}
\tag*{(\textit{d}.)} \frac{1}{p^{\mu}}\cdot\frac{1}{q^{\nu}} &= \EISsum_{\sigma=0}^{\sigma=\mu-1}\frac{\nu(\nu+1)\EISdots{4}(\nu+\sigma-1)}{1\pdot 2\EISdots{4}\sigma}\cdot\frac{1}{(p+q)^{\nu+\sigma}}\cdot\frac{1}{p^{\mu-\sigma}}\\
&\quad + \EISsum_{\tau=0}^{\tau=\nu-1}\frac{\mu(\mu+1)\EISdots{4}(\mu+\tau-1)}{1\pdot 2\EISdots{4}\tau}\cdot\frac{1}{(p+q)^{\mu+\tau}}\cdot\frac{1}{q^{\nu-\tau}}.
\end{align*}

In this identity set $p = x + m$, $q = -x - n$, so that $p + q = m - n$, and then sum over all values of $m$ and $n$ from $m = -\infty$ to $m = \infty$ and from $n = -\infty$ to $n = \infty$, excluding the combinations $m = n$. On the left side of the formula we then get
\[
(-1)^{\nu}\{(\mu, x)(\nu, x) - (\mu + \nu, x)\}.
\]
On the right we can likewise express the infinite sums that occur in terms of the series of reciprocals we are considering here, if we introduce $m - n$ as a new index. What gives us the right to introduce this new index is, essentially, the assumption that we are to have $\mu$ and $\nu > 1$. We have to make this assumption if the total sums whose general terms are the left and right sides of formula (\emph{d}.) are to converge independently of the order of their terms. We could of course consider other cases that do not come under the restriction $\mu > 1$, $\nu > 1$, but then before using the procedure we would have to look closely into the changes that introducing new indices can make in the series involved. After introducing the new index $m - n$, we can separate the $\mu + \nu$ terms in the general term on the right and sum each separately. We are entitled to separate them because the individual double sums that have these individual terms as their general terms each converge on their own; for these double sums split into products of convergent single sums. Indeed, for the series whose exponents exceed one, this splitting follows from their independence of the order of their terms, while for those with exponent $= 1$, it follows from their periodicity. In this way we find on the right \Pg{35:201}
\begin{gather*}
\EISsum_{\sigma=0}^{\sigma=\mu-1}\frac{\nu(\nu+1)\EISdots{4}(\nu+\sigma-1)}{1\pdot 2\EISdots{4}\sigma}(\nu+{}^{*}\sigma, 0)(\mu-\sigma, x)\\
+\EISsum_{\tau=0}^{\tau=\nu-1}\frac{\mu(\mu+1)\EISdots{4}(\mu+\tau-1)}{1\pdot 2\EISdots{4}\tau}(-1)^{\nu-\tau}(\mu+{}^{*}\tau, 0)(\nu-\tau, x),
\end{gather*}
where the star $^{*}$ always means that the value zero is to be left out for the index. This expression simplifies considerably when we remember that $(g^{*}, 0)$ always has value $= 0$ when $g$ is odd, and combine in each case the two corresponding terms in the two sums that are linked by the relation $\mu - \sigma = \nu - \tau$, by adding their constant coefficients. This simplification, which reduces the number of terms to almost a quarter, can, however, be expressed in letters in the general case only in a very complicated way, since it depends both on whether $\mu$ and $\nu$ are even or odd and on the relative size of the two numbers $\mu$ and $\nu$. If we now set the expression in question, after simplifying it as far as possible,
\[
=(-1)^{\nu}\bigl((\mu, x)(\nu, x)-(\mu+\nu, x)\bigr),
\]
we have a very general result for circular functions, corresponding to formula (\emph{d}.) for algebraic functions. If we were to set $\mu = \nu = 1$ in the formula we have found, which was proved only under the conditions $\mu > 1$, $\nu > 1$, we would get the obviously false result
\[
(1, x)^{2}-(2, x) = 0;
\]
but if we go about it with the caution mentioned above that this case requires, we get
\[
(1, x)^{2}-(2, x) = c,
\]
where $c$ is a nonzero constant. For from the double sum
\[
\EISsum_{m=-\infty}^{m=\infty}\ \EISsum_{n=-\infty}^{n=\infty}\frac{1}{x+m}\cdot\frac{1}{x+n},
\]
with value $= (1, x)^{2}$, we can, to be sure, first take out the part containing the combinations $m = n$, which forms the single sum
\[
\EISsum_{m=-\infty}^{m=\infty}\frac{1}{(x+m)^{2}} = (2, x)
\]
independent of the order of its terms. But the rest of the double sum, which by using the identity (\emph{d}.) for the case $\mu = \nu = 1$, that is, by using the identity
\[
\frac{1}{pq} = \frac{1}{p+q}\left(\frac{1}{p}+\frac{1}{q}\right),
\]
\Pg{35:202} can be put in the form
\[ \EISsum\EISsum\frac{1}{m-n}\left\{-\frac{1}{x+m}+\frac{1}{x+n}\right\}, \]
where the combinations $m = n$ must be excluded, by no means has the value zero. We would get zero if we separated the two terms of the general term and simply introduced $m - n$ as a new index, but we would have no right at all to do that. If, on the other hand, as we may, we take the expression just written to be the limit of the following:
\[ \EISsum_{m=-k}^{m=k}\EISsum_{n=-k}^{n=k}\frac{1}{m-n}\left\{-\frac{1}{x+m}+\frac{1}{x+n}\right\}, \]
for $k = \infty$, it is easy to show that as $k$ grows it comes arbitrarily close to a constant independent of $x$. To do this, we start by giving a simpler form in each case to the sum of the terms for which $m - n$ has a given value between $-2k$ and $2k$. But to go on with the calculation and give the finer details would take me too far afield here. Meanwhile, we can see from this example that when we put the algebraic formulas alongside the transcendental ones, gaps arise, so to speak, in the latter; that is, there are a number of algebraic formulas with no corresponding transcendental formulas that follow the analogy strictly. These gaps are filled, in a manner of speaking, only by \emph{modified} formulas that depart from the analogy to a greater or lesser extent. The existence of these gaps and their particular nature, which arise because some of the series involved depend on the order of their terms, constitute one of the characteristic differences of transcendental functions, both among themselves and in relation to algebraic functions.

We get a transcendental formula different from the preceding one, but likewise corresponding to the algebraic formula (\emph{d}.), by setting $p = x + m$, $q = n$, hence $p + q = x + m + n$, summing over $m$ and $n$ except for the value $n = 0$, and introducing $m + n$ as a new index on the right. But the analogy between the formulas stands out much more sharply if, in (\emph{d}.), we write $p + m$ in place of $p$, $q + n$ in place of $q$, and hence $p + q + m + n$ in place of $p + q$, and sum over $m$ and $n$ from $-\infty$ to $\infty$ without excluding any value or any combination, introducing $m + n$ as a new index on the right. We then get a general formula that covers a whole \Pg{35:203} range of special formulas and is satisfied, just as it stands and without any alteration, by algebraic as well as circular functions; that is, it holds whether we take the functions appearing in it in one sense or the other.

In fact, by proceeding as described from the algebraic formula (\emph{d}.) and by breaking the general term on the right into its individual terms and resolving the double sums into products of single sums, we get the following transcendental formula:
\begin{align*}
(\mu, p)(\nu, q) &= \EISsum_{\sigma=0}^{\sigma=\mu-1} \frac{\nu(\nu+1)\EISdots{4}(\nu+\sigma-1)}{1\pdot 2\EISdots{4}\sigma}(\nu+\sigma, p+q)(\mu-\sigma, p) \tag*{(\textit{e}.)}\\
&\quad + \EISsum_{\tau=0}^{\tau=\nu-1} \frac{\mu(\mu+1)\EISdots{4}(\mu+\tau-1)}{1\pdot 2\EISdots{4}\tau}(\mu+\tau, p+q)(\nu-\tau, q).
\end{align*}
If we now take into account that in general $(g, x) = \frac{(-1)^{g-1}}{1\pdot 2\pdot 3\EISdots{4}(g-1)} \cdot \frac{\partial^{g-1}(1, x)}{\partial x^{g-1}}$, and that likewise in general $\frac{1}{x^g} = \frac{(-1)^{g-1}}{1\pdot 2\pdot 3\EISdots{4}(g-1)} \cdot \frac{\partial^{g-1}\left(\frac{1}{x}\right)}{\partial x^{g-1}}$, and put in these formulas first $g = \mu$ and $x = p$, then $g = \nu$ and $x = q$, then $g = \nu + \sigma$, $x = p + q$; $g = \mu - \sigma$, $x = p$; $g = \mu + \tau$, $x = p + q$, and finally $g = \nu - \tau$, $x = q$, it is clear that the algebraic equation (\emph{d}.) and the transcendental equation (\emph{e}.) can both be combined in the following one:
\begin{gather*}
f^{(\mu-1)}(p) f^{(\nu-1)}(q) \tag*{(\textit{f}.)}\\
= \EISsum_{\sigma=0}^{\sigma=\mu-1} \frac{(\mu-\sigma)(\mu-\sigma+1)\EISdots{4}(\mu-1)}{1\pdot 2\EISdots{4}\sigma} f^{(\nu+\sigma-1)}(p+q) f^{(\mu-\sigma-1)}(p)\\
+ \EISsum_{\tau=0}^{\tau=\nu-1} \frac{(\nu-\tau)(\nu-\tau+1)\EISdots{4}(\nu-1)}{1\pdot 2\EISdots{4}\tau} f^{(\mu+\tau-1)}(p+q) f^{(\nu-\tau-1)}(q),
\end{gather*}
which holds whether we set $f(x) = \frac{1}{x}$ or $f(x) = (1, x) = \pi\,\mathrm{cotang}\,\pi x$. Among the things that follow easily from formula (\emph{e}.), which is most fruitful, are the addition theorems for all kinds of circular functions. But I will not dwell on these applications, nor on the transcendental equations corresponding to the algebraic formulas for decomposing the more general fraction
\[ \frac{1}{p^{\mu}} \cdot \frac{1}{q^{\nu}} \cdot \frac{1}{r^{\varrho}} \EISdots{4}; \]
for these investigations are only to be taken as preparation for those I will undertake in the same spirit in the following section \Pg{35:204} for elliptic functions. If, by the way, we want to get the addition theorem for the cotangent easily and without further elimination, we can proceed as follows. Although the sum $\EISsum\frac{1}{x+m}$ does not converge independently of the order of its terms, the sum
\[\EISsum\left\{\frac{1}{x+m} - \frac{1}{y+m}\right\} = (1, x) - (1, y)\]
does. We can infer this property from the fact that whatever changes we make to the former sum $\EISsum\frac{1}{x+m}$, it can only receive a constant increment, independent of $x$,\footnote{For $\nabla\EISsum\frac{1}{x+m} = \nabla\EISsum'\frac{1}{x+m}$, where $\EISsum'$ includes only those values of $m$ whose analytic modulus is $> \boldsymbol{M}(x)$, and $\EISsum'\frac{1}{x+m} = \EISsum'\frac{1}{m} - x\EISsum'\frac{1}{m^2} + x^2\EISsum'\frac{1}{m^3} - \mathrm{etc.}$, while $\nabla\EISsum'\frac{1}{m^2} = 0$, $\nabla\EISsum'\frac{1}{m^3} = 0$, and so on, hence $\nabla\EISsum\frac{1}{x+m} = \nabla\EISsum'\frac{1}{m} = \nabla\EISsum^{*}\frac{1}{m}$.} which must therefore cancel out again if we subtract two such series from one another term by term. We can also prove this property from the form of the general term
\[\frac{1}{x+m} - \frac{1}{y+m} = \frac{y-x}{(x+m)(y+m)}.\]
So if we form the product
\[\left\{\frac{1}{x+m} - \frac{1}{y+m}\right\}\left\{\frac{1}{x+n} - \frac{1}{y+n}\right\}\]
and sum with respect to $m$ and $n$, the resulting double sum, with value
\[= ((1, x) - (1, y))^2,\]
will also converge independently of the order of its terms, and we may introduce new indices in place of $m$ and $n$. If we expand that product and decompose it into partial fractions, we get, when $m$ and $n$ are different,
\begin{gather*}
\frac{1}{m-n}\left\{-\frac{1}{x+m} + \frac{1}{x+n} - \frac{1}{y+m} + \frac{1}{y+n}\right\} + \frac{1}{x-y+m-n}\left\{\frac{1}{x+m} - \frac{1}{y+n}\right\} \\
+ \frac{1}{y-x+m-n}\left\{\frac{1}{y+m} - \frac{1}{x+n}\right\}.
\end{gather*}
If $m = n$, the last two parts of this formula still hold, but the first is replaced by
\[\frac{1}{(x+m)^2} + \frac{1}{(y+m)^2},\]
\Pg{35:205} which gives a single sum over $m$. Now introduce $m - n$ as a new index, sum first with respect to $m$, writing $n$ in the form $m - (m - n)$, take account of the periodicity of the functions, which makes all the double sums that occur split into products of single sums, and finally sum with respect to $m - n$ as the second index. We get
\begin{gather*}
(1, x - y)\{(1, x) - (1, y)\} + (1, y - x)\{(1, y) - (1, x)\} + (2, x) + (2, y), \;\; \mathrm{i.e.} \\
(2, x) + (2, y) + 2(1, x - y)\{(1, x) - (1, y)\}.
\end{gather*}
If we now put $-y$ in place of $y$, we have the formula
\[
2(1, x + y)\{(1, x) + (1, y)\} = \{(1, x) + (1, y)\}^2 - (2, x) - (2, y).
\]
Now since we found above that $(2, x) = (1, x)^2 + 3(2^*, 0) = (1, x)^2 + \pi^2$, $(2, y) = (1, y)^2 + \pi^2$, we get at last, after all the simplifications:
\[
(1, x + y) = \frac{(1, x)(1, y) - 3(2^*, 0)}{(1, x) + (1, y)} = \frac{(1, x)(1, y) - \pi^2}{(1, x) + (1, y)},
\]
and, since $(1, x) = \pi\,\mathrm{cotang}\,\pi x$,
\[
\mathrm{cotang}(u + v) = \frac{\mathrm{cotang}\,u\;\mathrm{cotang}\,v - 1}{\mathrm{cotang}\,u + \mathrm{cotang}\,v}.
\]
From this addition formula it is easy to derive the expression for the series $(1, x)$ in exponentials and then also the expressions for the remaining series $(2, x)$, $(3, x)$, and so on, as well as the formulas
\[
\mathrm{tang}\,u = \frac{1}{\mathrm{cotang}\,u} = -\mathrm{cotang}\left(u + \frac{\pi}{2}\right) \quad \mathrm{and} \quad \frac{1}{\mathrm{sin}\,u} = \frac{1}{2}\left(\mathrm{cotang}\,\frac{u}{2} - \mathrm{cotang}\,\frac{u + \pi}{2}\right).
\]
These last formulas are especially important from the starting point we have taken here, because they give, to begin with, a rational expression for the sine in terms of \emph{single-valued} functions.

I return to the main subject of this section: multiplying the infinite double products and summing the double sums we considered earlier, in each case with respect to the one index $m$. I begin with the double sums of the form
\[
\EISsum_{m,n} \frac{1}{(\alpha m + \beta n + \gamma)^{2g}}, \qquad \EISsum_{m,n} \frac{1}{(\alpha m + \beta n + \gamma)^{2g+1}}.
\]

If in formulas (II.) and (III.) we write $\frac{\beta n + \gamma}{\alpha}$ in place of $x$ and multiply the general terms of the sum over $m$ on the left by $\frac{1}{\alpha^{2g}}$ in (II.) and by $\frac{1}{\alpha^{2g+1}}$ in (III.), then, apart from the constant multipliers in which the index $n$ does not occur, \Pg{35:206} we get $\EISsum_{m=-\infty}^{m=\infty} \dfrac{1}{(\alpha m + \beta n + \gamma)^{2g}}$ as a sum of functions of the form
\[ \frac{1}{\sin^2 \pi \dfrac{\beta n + \gamma}{\alpha}}, \qquad \frac{1}{\sin^4 \pi \dfrac{\beta n + \gamma}{\alpha}}, \qquad \frac{1}{\sin^6 \pi \dfrac{\beta n + \gamma}{\alpha}}, \quad \text{etc.,} \]
and $\EISsum_{m=-\infty}^{m=\infty} \dfrac{1}{(\alpha m + \beta n + \gamma)^{2g+1}}$, when $g > 0$, as a sum of functions of the form
\[ \frac{\cos \pi \dfrac{\beta n + \gamma}{\alpha}}{\sin^3 \pi \dfrac{\beta n + \gamma}{\alpha}}, \qquad \frac{\cos \pi \dfrac{\beta n + \gamma}{\alpha}}{\sin^5 \pi \dfrac{\beta n + \gamma}{\alpha}}, \qquad \frac{\cos \pi \dfrac{\beta n + \gamma}{\alpha}}{\sin^7 \pi \dfrac{\beta n + \gamma}{\alpha}}, \quad \text{etc.}, \]
whereas for $g = 0$ we have
\[ \EISsum_{m=-\infty}^{m=\infty} \frac{1}{\alpha m + \beta n + \gamma} = \frac{\pi}{\alpha} \,\mathrm{cotang}\, \pi \frac{\beta n + \gamma}{\alpha}. \]
If for short we put $\dfrac{\pi \beta}{\alpha} = \eta$ and $\dfrac{\pi \gamma}{\alpha} = \xi$, we see that all the summations to be carried out with respect to $n$ break up into summations whose general terms have the forms
\[ \frac{1}{\sin^{2g} (n \eta + \xi)}, \quad \mathrm{or} \quad \frac{\cos (n \eta + \xi)}{\sin^{2g+1} (n \eta + \xi)} \quad \mathrm{or} \quad \mathrm{cotang}\, (n \eta + \xi). \]
I will now prove in general that every sum of the form
\[ \EISsum_{n=-\infty}^{n=\infty} \frac{\cos^h (n \eta + \xi)}{\sin^g (n \eta + \xi)} \quad \mathrm{or} \quad \EISsum_{n=-\infty}^{n=\infty} \frac{\sin^h (n \eta + \xi)}{\cos^g (n \eta + \xi)}, \]
where $g$ and $h$ are nonnegative integers, always converges independently of the order of its terms as long as $g > h$. The sum $\EISsum \mathrm{cotang} (n \eta + \xi)$, and the case $g = h$ in general, calls for a separate investigation. Although the double series lead directly only to single series of the above form that have the sine in the denominator and either $h = 0$ with $g$ even or $h = 1$ with $g$ odd, indirectly all those single series, for arbitrary nonnegative integer values of $g$ and $h$ satisfying the condition $g \geqq h$, are nevertheless connected with double series of the form considered here. First of all, the single series that have the sine in the numerator and the cosine in the denominator follow at once from the others, which instead have the cosine in the numerator and the sine in the denominator, by putting $\xi + \dfrac{\pi}{2}$ in place of $\xi$; \Pg{35:207} that is, by putting $\gamma + \frac{\alpha}{2}$ in place of $\gamma$ in the double sums, since $\gamma = \frac{\alpha\xi}{\pi}$, so that increasing $\xi$ by $\frac{\pi}{2}$ entails increasing $\gamma$ by $\frac{\alpha}{\pi} \cdot \frac{\pi}{2} = \frac{\alpha}{2}$. Now if the $h$th power of the cosine of $n\eta + \xi$ is in the numerator of the general term of the single sum, then, if $h$ is even, we can split it into a sum of even powers of the sine, and if $h$ is odd, into the product of $\cos(n\eta + \xi)$ and such a sum. If we then divide numerator and denominator, in each case, by the power of the sine in the numerator, the general term splits into a sum of terms that either all have one in the numerator or all have the first power of the cosine there, and have various powers of the sine in the denominator. The terms with one in the numerator and an even power of the sine in the denominator, or with the cosine in the numerator and an odd power of the sine in the denominator, give, when summed with respect to $n$, series that, as we have seen, arise directly from the double series considered here when we carry out the summation with respect to $m$. That leaves the series whose general terms contain one in the numerator and an odd power of the sine in the denominator, or the cosine in the numerator and an even power of the sine in the denominator. The general terms of either of these last two forms are decomposed, using the formula
\[ \frac{1}{\sin x} = \frac{1}{2}\left(\mathrm{cotang}\,\frac{x}{2} - \mathrm{cotang}\,\frac{x + \pi}{2}\right) \]
and the formulas that follow from it by repeated differentiation with respect to $x$, into general terms that have $\cos\frac{n\eta + \xi}{2}$ or $\cos\frac{n\eta + \xi + \pi}{2}$, or else one, in the numerator, and in the denominator an odd or even power of $\sin\frac{n\eta + \xi}{2}$ or $\sin\frac{n\eta + \xi + \pi}{2}$, according as the numerator is a cosine or one. Thus the corresponding single sums over $n$ arise from double sums in which $2\alpha$ has taken the place of $\alpha$ (or, what amounts to the same thing, $\frac{\beta}{2}$ has taken the place of $\beta$) and which have as their third element sometimes $\gamma$ unchanged and sometimes $\gamma + \alpha$ in its place. We see this at once if we take into account the connection between $\eta$ and $\xi$ on the one hand and $\alpha$, $\beta$, $\gamma$ on the other and use it to find how \Pg{35:208} the latter change when $\eta$ and $\xi$ go over either into $\frac{\eta}{2}$ and $\frac{\xi}{2}$ or into $\frac{\eta}{2}$ and $\frac{\xi+\pi}{2}$.

To prove convergence of the series in $n$ when $g > h$, we exhibit a geometric series whose so-called exponent, that is, the quotient of any term by the preceding one, is less than one, and that converges no faster than the sum of the moduli of the terms of the given series. If we write the general term in exponentials and leave out the quite immaterial power of $i$, we get
\[ \frac{(e^{(n\eta+\xi)i} + e^{-(n\eta+\xi)i})^h}{(e^{(n\eta+\xi)i} - e^{-(n\eta+\xi)i})^g}. \]
First notice that this expression goes over into one just like it if we put $-n$ in place of $n$; only $-\xi$ takes the place of $\xi$, while the two summands in the numerator and the minuend and subtrahend in the denominator exchange roles. We therefore make the investigation easier by letting $n$ take only positive values. Afterward we need consider only a very similar second series that differs from the first solely in the value of $\xi$. When $n$ is positive, the exponential function
\[ e^{(n\eta+\xi)i} \pm e^{-(n\eta+\xi)i}, \]
for $n = \infty$, tends either to $e^{(n\eta+\xi)i}$ or to $\pm e^{-(n\eta+\xi)i}$, according as the real part of $\eta i$ is positive or negative. In both cases, then, this exponential function tends to
\[ \pm e^{\pm(n\eta+\xi)i}, \]
provided we always choose the double sign in the exponent so that the real part of $\pm\eta i$ is positive, or equivalently so that the coefficient of $i$ in $\pm\eta$, which, because $\eta = \frac{\pi\beta}{\alpha}$, is necessarily different from zero, is negative. So for $n = \infty$ the general term of the given sum tends to
\[ \pm\frac{e^{\pm h(n\eta+\xi)i}}{e^{\pm g(n\eta+\xi)i}} = \pm e^{\pm(h-g)(n\eta+\xi)i}, \]
and its modulus tends to
\[ \boldsymbol{M}(e^{\pm(h-g)(n\eta+\xi)i}); \]
that is, the ratio of the modulus of the general term to the expression just written \Pg{35:209} can be brought as close to one as we like by taking $n$ large enough. Thus the ratio of the two values taken by the modulus of the general term of the given series when we put $n+1$ and $n$ for the index tends to the ratio of the two moduli
\[ \boldsymbol{M}\left(e^{\pm(h-g)[(n+1)\eta+\xi]i}\right) : \boldsymbol{M}\left(e^{\pm(h-g)(n\eta+\xi)i}\right), \]
and hence to $\boldsymbol{M}(e^{\pm(h-g)\eta i})$. From a certain point on, then, the convergence of the series that comes from the given series by replacing all its terms by their analytic moduli can be compared with the convergence of the geometric series in which the quotient of any term by the preceding one exceeds $\boldsymbol{M}(e^{\pm(h-g)\eta i})$ by as little as we like. The real part of $\pm\eta i$ is positive, $h-g$ is negative by hypothesis, so the real part of the exponent $\pm(h-g)\eta i$ is negative, and since in general $\boldsymbol{M}(e^{u+vi}) = \boldsymbol{M}(e^{u}) = e^{u} < 1$ whenever $u$ is negative, we have $\boldsymbol{M}(e^{\pm(h-g)\eta i}) < 1$. This puts the convergence of the given series beyond doubt, as well as its independence of the order of its terms. We can see at the same time from this argument that the given series would necessarily diverge if $g < h$; for $g = h$, the series of moduli has in the end, that is, at infinity, the same convergence behavior as a geometric series with exponent $= 1$, and the convergence of the given series, if it converges, depends on the order of its terms.

When $g = h$, split the $h$th power of the cosine in the numerator, by the rule given above, either into powers of the sine or into the product of $\cos(n\eta+\xi)$ and powers of the sine, according as $h$ is even or odd. Then break up the general term into its individual terms by dividing each term in the numerator separately by the denominator $\sin^{h}(n\eta+\xi)$. We see that the only addition to the terms whose summation we have already dealt with is, in the two cases just distinguished of an even or an odd value of $h$, either a \emph{constant} or a term like $\frac{\cos(n\eta+\xi)}{\sin(n\eta+\xi)} = \mathrm{cotang}(n\eta+\xi)$. Now since a constant cannot occur as the general term of a convergent (infinite) sum, we have to rule out the case of an even value of $h$, which always involves a divergent series. All that remains, then, is to consider the one sum whose general \Pg{35:210}term is $\mathrm{cotang}(n\eta+\xi)$. The series $\EISsum\mathrm{cotang}(n\eta+\xi)$ is one of the convergent series that must be treated with the greatest caution; for at infinity its terms tend not to zero but, for $n=\infty$ and $n=-\infty$, to two opposite nonzero limits, so the slightest shift of the terms changes the value of the series. It is easy, however, to prove convergence if we group in pairs the terms that correspond to opposite values of $n$, for with this arrangement the series can be brought back to what came before and again compared with a geometric series. We have
\[
\mathrm{cotang}(\xi+n\eta)+\mathrm{cotang}(\xi-n\eta) = \frac{\sin 2\xi}{\sin(\xi+n\eta)\sin(\xi-n\eta)},
\]
so we need only investigate the convergence of the following series:
\[
\EISsum_{n=1}^{n=\infty}\frac{1}{\sin(\xi+n\eta)\sin(\xi-n\eta)}.
\]
This series does indeed converge independently of the order of its terms, and does so even if we replace all its terms by their analytic moduli. For we have already established the convergence of the two series
\[
\EISsum_{n=1}^{n=\infty}\frac{1}{\boldsymbol{M}\sin(\xi+n\eta)} \quad \mathrm{and} \quad \EISsum_{n=1}^{n=\infty}\frac{1}{\boldsymbol{M}\sin(\xi-n\eta)},
\]
so the convergence a fortiori of the series in question,
\[
\EISsum_{n=1}^{n=\infty}\frac{1}{\boldsymbol{M}\sin(\xi+n\eta)\,\boldsymbol{M}\sin(\xi-n\eta)},
\]
is plain; the latter, in fact, will be comparable to a geometric series whose exponent is the product of the exponents of the geometric series with which the two series above agree at infinity.

One more word about the values of $\xi$ for which the functions represented by these series become discontinuous. We cannot really say that the series diverge at such values; there is just a single term in them that becomes infinite, and that term alone causes the discontinuity of the function. Once it is removed, the rest still forms a convergent sum.

\leavevmode \Pg{35:211} After these considerations on convergence, I turn to what follows for the single series found by summing the double series with respect to one index, when we bring the results of this section together with the investigations of the preceding one. In the preceding section we explained in detail how $\alpha$, $\beta$, $\gamma$ and the double sums themselves change when the indices are transformed, and the single sums we found here depend only on the two elements $\eta$ and $\xi$, whose connection with $\alpha$, $\beta$, $\gamma$ is fixed by the very simple relations
\[ \eta = \frac{\pi\beta}{\alpha} = \pi\omega, \qquad \xi = \frac{\pi\gamma}{\alpha}. \tag*{($\eta$.)} \]
So the theorems to which this comparison leads can be stated very easily and directly once we use the relations ($\eta$.) to calculate the changes in $\eta$ and $\xi$ corresponding to the changes in $\alpha$, $\beta$, $\gamma$.

To be briefer here, I will represent the notion of \emph{substitution} by a special sign, for example the sign $\backsim$. There is a pressing need for such a sign in many investigations as soon as we have to consider the values that expressions go over into when other expressions, of which the former are functions, change their form or their value. This sign $\backsim$, which saves a great many words, means in the antecedent (hypothesis): ``If the expression on the right of the sign is put in place of the one on the left,'' and in the consequent, in the conclusion (thesis): ``Then the left-hand side goes over into the right-hand side.'' For example, the statement that if $\boldsymbol{A} \backsim \boldsymbol{B}$, then $\boldsymbol{C} \backsim \boldsymbol{D}$, means: if we put $\boldsymbol{B}$ in place of $\boldsymbol{A}$, that is, if we let $\boldsymbol{A}$ go over into $\boldsymbol{B}$, then $\boldsymbol{C}$ goes over into $\boldsymbol{D}$, or $\boldsymbol{D}$ takes the place of $\boldsymbol{C}$. The equality sign will not do for this purpose, since putting one expression in place of another in a formula, in order to study the change in the formula, by no means implies that the quantities put in place of one another are equal. In particular, we often put quantities in place of one another that by their very form can never be equal; for example, if we had to put $m + 1$ in place of $m$, it would certainly be inappropriate to write $m = m + 1$ for that reason, whereas the formula $m \backsim m + 1$ expresses the notion, or the instruction in this case, very well. Apart from that, as follows directly from what they mean \Pg{35:212}, these substitution formulas can be treated just like equations: we may perform the same operations on both sides of the sign, combine several formulas by arbitrary operations, and so on. The only thing we must never do, though it is allowed with equations, is to interchange the two sides of a formula; we must always distinguish carefully between the left- and right-hand sides.\footnote{We could show this behavior quite neatly in the sign itself, for example by choosing a horizontal arrow that, according as its point faced right or left, would show whether the right-hand side is to be substituted for the left or the left for the right. But since characters like that are difficult to set in type when they occur often, we may as well leave it at the sign above. Besides, one seldom gets a hearing when one sets out to demonstrate a priori the importance of having a sign for such a notion, and we must leave it to practical use to show how useful the sign is.}

In the first transformation of the indices applied in the preceding section, $m \backsim m + \lambda$, $n \backsim n + \nu$, $\alpha$ and $\beta$ stayed unchanged, whereas $\gamma \backsim \gamma + \lambda\alpha + \nu\beta$. The double sums themselves stayed unchanged except for the one with exponent $= 1$, which receives the increment $\nabla = \delta\frac{2\nu\pi i}{\alpha}$. Since $\alpha$ and $\beta$ do not change, $\omega = \frac{\beta}{\alpha}$ and $\eta = \frac{\pi\beta}{\alpha}$ also remain unchanged, whereas $\xi = \frac{\pi\gamma}{\alpha} \backsim \frac{\pi(\gamma + \lambda\alpha + \nu\beta)}{\alpha} = \xi + \lambda\pi + \nu\eta$. All the formulas found by summation in this section can be brought together in the following one:
\[
\EISsum\EISsum\frac{1}{(\alpha m + \beta n + \gamma)^g} = \frac{(-1)^{g-1}\pi^g}{1\pdot 2\EISdots{4}(g-1)\alpha^g}\EISsum\frac{\partial^{g-1}\mathrm{cotang}\,(n\eta + \xi)}{\partial\xi^{g-1}}. \tag*{(IV.)}
\]
Consequently, if $g > 1$, we get
\[
\EISsum_{n}\frac{\partial^{g-1}\mathrm{cotang}\,(n\eta + \xi')}{\partial\xi^{g-1}} = \EISsum_{n}\frac{\partial^{g-1}\mathrm{cotang}\,(n\eta + \xi)}{\partial\xi^{g-1}},
\]
and for $g = 1$,
\[
\frac{\pi}{\alpha}\EISsum\mathrm{cotang}\,(n\eta + \xi') = \frac{\pi}{\alpha}\EISsum\mathrm{cotang}\,(n\eta + \xi) + \delta\frac{2\nu\pi i}{\alpha},
\]
hence
\[
\EISsum\mathrm{cotang}\,(n\eta + \xi') = \EISsum\mathrm{cotang}\,(n\eta + \xi) + 2\delta\nu i,
\]
where $\xi' = \xi + \lambda\pi + \nu\eta$ and $\delta = -1$ or $= +1$ according as the coefficient of $i$ in $\omega = \frac{\beta}{\alpha}$ is positive or negative. These results can be brought together in the following theorem:

\leavevmode \Pg{35:213} \emph{A}. ``The sums of the form $\EISsum \frac{\partial^{g-1}\mathrm{cotang}(n\eta + \xi)}{\partial \xi^{g-1}}$, taken as functions of $\xi$, are doubly periodic when $g > 1$ and have the two moduli of periodicity $\pi$ and $\eta$; that is, they remain unchanged if $\xi$ is increased by $\lambda\pi + \nu\eta$. For $g = 1$ they are still singly periodic with respect to the modulus $\pi$, but in general they receive the increment $2\delta\nu i = \pm 2\nu i$ when $\xi$ is increased by $\lambda\pi + \nu\eta$.''

These properties lie fairly close to the surface. Periodicity with modulus $\pi$ follows at once, since every term of the series is already a periodic function with modulus $\pi$, and periodicity with modulus $\eta$ follows because for $g > 1$ the series are independent of the order of their terms, so that we can set $n \backsim n + 1$, which makes $\xi \backsim \xi + \eta$. For the increment $\pm 2i$ when $g = 1$ I refer to the remark at the end. The properties I am about to turn to, which correspond to the second of the two ways of transforming the indices used in the preceding section, are more hidden, and if we do not follow the path taken here, finding them calls for very deep investigations that still do not let us see their true metaphysics. Notice, by the way, the two ways of representing doubly periodic functions that come to light here. In the first representation, by double sums, we put in place of the variable $\gamma$, in an algebraic function that has no periodicity at all, all the doubly infinite expressions of the form $\gamma + m\alpha + n\beta$. If the double series that takes in all the values we get this way converges independently of the order of the terms, or at least if its sum does not change when we increase the two indices by fixed integers, the double sum goes back into itself whenever $\gamma$ is increased by any multiple of $\alpha$ and any multiple of $\beta$. In the second representation, by single series, the generating function, such as the cotangent here, together with its derivative, is already a singly periodic function, and we put all the terms $\xi + n\eta$ of a single arithmetic progression in place of the variable in this function. If the resulting sum converges independently of the order of the terms, or at least does not change when all its terms move one place forward, the second period comes in because the change $n \backsim n\Sic{232} + 1$ \Pg{35:214} has its counterpart in the change $\xi \backsim \xi + \eta$. These two characteristic ways of representing doubly periodic functions are joined by a third, just as characteristic, that \emph{Jacobi} particularly emphasized, namely as the quotient of two functions that have at the same time a proper and an improper modulus of periodicity. Numerator and denominator are series whose general term is singly periodic and in which, when we change the argument by a second variable, one and the same factor comes out of the numerator and denominator and then cancels in the division. The second period comes in through the cancellation of the factor that comes out of the numerator and denominator at the same time, while the first period comes already from the periodicity of the general terms of the series in the numerator and denominator. It seems hard to decide which of the three ways of representing double periodicity just mentioned is to be preferred; each can claim an interest of its own. In any event, special importance seems to attach to the first, by double sums, because of its \emph{symmetrical behavior with respect to the two periods,} which is missing in the other two.

In the second kind of index transformation, $m \backsim \lambda m + \mu n$, $n \backsim \nu m + \varrho n$, we have $\alpha \backsim \lambda\alpha + \nu\beta = \alpha'$, $\beta \backsim \mu\alpha + \varrho\beta = \beta'$; $\gamma$ remains unchanged. It follows that $\omega \backsim \frac{\mu\alpha + \varrho\beta}{\lambda\alpha + \nu\beta} = \frac{\mu + \varrho\omega}{\lambda + \nu\omega} = \omega'$ and $\xi \backsim \frac{\pi\gamma}{\lambda\alpha + \nu\beta} = \frac{\xi}{\lambda + \nu\omega} = \xi'$. Thus from (IV.) we get
\[ \frac{1}{\alpha'^{g}}\EISsum\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega' + \xi')}{\partial\xi'^{g-1}} = \frac{1}{\alpha^{g}}\EISsum\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega + \xi)}{\partial\xi^{g-1}} + \frac{(-1)^{g-1}1\pdot 2\EISdots{4}g - 1}{\pi^{g}}\pdot\nabla, \]
where $\nabla = -\delta\frac{2\nu\pi i}{\alpha\alpha'}\gamma$ when $g = 1$, $\nabla = \delta\frac{2\nu\pi i}{\alpha\alpha'}$ when $g = 2$, and $\nabla = 0$ when $g > 2$. So if we write
\[ \EISsum\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega' + \xi')}{\partial\xi'^{g-1}} = \left(\frac{\alpha'}{\alpha}\right)^{g}\EISsum\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega + \xi)}{\partial\xi^{g-1}} + \varDelta, \]
we have
\begin{align*}
\varDelta &= -\delta\frac{2\nu\gamma i}{\alpha} = \frac{-\delta}{\pi}2\nu\xi i, \quad \mathrm{when}\; g = 1,\\
\varDelta &= \frac{-\delta}{\pi}\cdot\frac{2\nu\alpha' i}{\alpha} = \frac{-2\delta\nu i}{\pi}(\lambda + \nu\omega), \quad \mathrm{when}\; g = 2,
\end{align*}
and $\varDelta = 0$ when $g > 2$. Now if we put $\left(\frac{\alpha'}{\alpha}\right)^{g} = (\lambda + \nu\omega)^{g}$ in the formula, then $\alpha$, $\beta$, $\gamma$ no longer occur anywhere in it, but only $\omega$ and $\xi$, and we have the following theorem:

\leavevmode \Pg{35:215} \emph{B}. ``The series comprised in the form $\Sigma\frac{\partial^{g-1}\mathrm{cotang}(n\pi\omega+\xi)}{\partial\xi^{g-1}}$, in which $\omega$ has any nonreal value and $\xi$ any complex value whatever, do not change essentially if we choose any four integers $\lambda, \mu, \nu, \varrho$ satisfying the condition $\lambda\varrho-\mu\nu=\pm1$ and put $\omega'=\frac{\mu+\varrho\omega}{\lambda+\nu\omega}$ in place of $\omega$ and at the same time $\xi'=\frac{\xi}{\lambda+\nu\omega}$ in place of $\xi$: they merely acquire the factor $(\lambda+\nu\omega)^g$ and the increment $\varDelta$, the latter with value $=\frac{-2\delta\nu i}{\pi}\xi$, $=\frac{-2\delta\nu i}{\pi}(\lambda+\nu\omega)$, or $=0$, according as $g=1$, $g=2$, or $g>2$, while $-\delta$ denotes the sign of the coefficient of $i$ in $\omega$.''

To carry out the multiplication with respect to $m$ in the infinite double products, set $\beta\Sic{234} \backsim \beta n+\gamma$ in (I.). To the notation we introduced for the sums
\[ \eta=\frac{\pi\beta}{\alpha}=\pi\omega \quad \mathrm{and} \quad \xi=\frac{\pi\gamma}{\alpha} \quad \mathrm{we~add} \quad y=\frac{\pi x}{\alpha} \quad \mathrm{as~well}. \]
This gives
\[ \EISprod_{m=-\infty}^{m=\infty}\left\{1-\frac{x}{\alpha m+\beta n+\gamma}\right\}=\frac{\sin(n\eta+\xi-y)}{\sin(n\eta+\xi)}=\frac{e^{(n\eta+\xi-y)i}-e^{-(n\eta+\xi-y)i}}{e^{(n\eta+\xi)i}-e^{-(n\eta+\xi)i}}, \]
and hence
\begin{align*}
\EISprod_{n=-\infty}^{n=\infty}\EISprod_{m=-\infty}^{m=\infty}\left\{1-\frac{x}{\alpha m+\beta n+\gamma}\right\} &= \EISprod_{n=-\infty}^{n=\infty}\frac{\sin(n\eta+\xi-y)}{\sin(n\eta+\xi)} \\
&= \EISprod_{n=-\infty}^{n=\infty}\frac{e^{(n\eta+\xi-y)i}-e^{-(n\eta+\xi-y)i}}{e^{(n\eta+\xi)i}-e^{-(n\eta+\xi)i}}.
\end{align*}
If we set $e^{\eta i}=p$, $e^{\xi i}=\zeta$, $e^{yi}=z$, the general term of the single product over $n$ becomes
\[ \frac{p^n\zeta z^{-1}-p^{-n}\zeta^{-1}z}{p^n\zeta-p^{-n}\zeta^{-1}}, \]
which we must give either the form $z^{-1}\frac{1-p^{-2n}\zeta^{-2}z^2}{1-p^{-2n}\zeta^{-2}}$ or the form
\[ z\cdot\frac{1-p^{2n}\zeta^2z^{-2}}{1-p^{2n}\zeta^2}, \]
according as the analytic modulus of $p$ is greater or less than one. $\boldsymbol{M}(p)=\boldsymbol{M}(e^{\eta i})$ can never equal one, because $\eta$ is not real and hence the real part of $\eta i$ is different from zero. In fact $\boldsymbol{M}(p)>1$ or $\boldsymbol{M}(p)<1$ according as the real part of $\eta i$ is positive or negative, \Pg{35:216} that is, according as the coefficient of $i$ in $\omega$ is negative or positive, and according as $\delta = +1$ or $\delta = -1$. Hence $\boldsymbol{M}(p)^{-\delta}$ is always $< 1$, and if we put $p^{-\delta} = e^{-\delta\eta i} = q = e^{-\delta\frac{\pi\beta i}{\alpha}}$, in agreement with the notation introduced by \emph{Jacobi}, then $\boldsymbol{M}(q)$ is always $< 1$, and we can write the general term in the two forms
\[ z^{\mp\delta}\,\frac{1 - q^{\pm 2n}\zeta^{\mp 2\delta}z^{\pm 2\delta}}{1 - q^{\pm 2n}\zeta^{\mp 2\delta}}, \]
where either all the upper signs or all the lower ones are taken together; we take the upper or the lower signs according as the index $n$ is positive or negative. If we do this and then take together each pair of factors whose indices have opposite values, we get
\begin{gather*}
\frac{(1 - q^{2n}\zeta^{-2\delta}z^{2\delta})(1 - q^{2n}\zeta^{2\delta}z^{-2\delta})}{(1 - q^{2n}\zeta^{-2\delta})(1 - q^{2n}\zeta^{2\delta})} \\
= (1 - q^{2n}\zeta^{2}z^{-2})(1 - q^{2n}\zeta^{-2}z^{2}) : (1 - q^{2n}\zeta^{2})(1 - q^{2n}\zeta^{-2}),
\end{gather*}
where $n$ takes only positive values. For $n = 0$ we get
\[ \frac{\zeta z^{-1} - \zeta^{-1}z}{\zeta - \zeta^{-1}}. \]
We see, then, that the result of multiplying with respect to $m$ becomes the quotient of two single products, each of the form
\begin{gather*}
(\zeta - \zeta^{-1})\EISprod_{n=1}^{n=\infty}(1 - q^{2n}\zeta^{2})\EISprod_{n=1}^{n=\infty}(1 - q^{2n}\zeta^{-2}) \\
= (\zeta - \zeta^{-1})(1 - q^{2}\zeta^{2})\left(1 - \frac{q^{2}}{\zeta^{2}}\right)(1 - q^{4}\zeta^{2})\left(1 - \frac{q^{4}}{\zeta^{2}}\right)\EISdots{4} = \chi(\zeta),
\end{gather*}
and that they converge for every value of $\zeta$, as follows easily from the fact that $\boldsymbol{M}(q) < 1$. In fact, on introducing the function $\chi(\zeta)$ we get
\begin{align*}
\EISprod_{m,n}\left(1 - \frac{x}{\alpha m + \beta n + \gamma}\right) &= \frac{\chi\left(\frac{\zeta}{z}\right)}{\chi(\zeta)} = \frac{\chi\left(\frac{z}{\zeta}\right)}{\chi\left(\frac{1}{\zeta}\right)} = -\frac{\chi\left(\frac{z}{\zeta}\right)}{\chi(\zeta)} \tag*{(V.)} \\
&= \frac{\chi(e^{(y-\xi)i})}{\chi(e^{-\xi i})} = \frac{\chi\left(e^{\frac{x-\gamma}{\alpha}\pi i}\right)}{\chi\left(e^{-\frac{\gamma}{\alpha}\pi i}\right)}.
\end{align*}

The expansion of single products of the form $\chi(\zeta)$ in series that run in positive as well as negative powers of $\zeta$ and form what \emph{Jacobi} calls the $\varTheta$ functions is worked out in detail in \emph{Jacobi's} ``Fundamenta nova etc.'' For lack of \Pg{35:217} room I cannot dwell on it here; I will say only that the properties derived below for the functions $\chi(\zeta)$ carry over at once to the $\varTheta$ functions, which are their expansions.

Let $f(x, \gamma)$ denote the infinite double product considered as a function of $x$ and $\gamma$. Since $m \backsim m + g$, $n \backsim n + h$, where $g$ and $h$ are any two integers, yields $\gamma \backsim \gamma + g\alpha + h\beta$, the investigations of the preceding section give us the fundamental formula
\[ f(x, \gamma + g\alpha + h\beta) = e^{-\delta\frac{2h\pi i}{\alpha}x} f(x, \gamma). \tag*{(VI.)} \]
Under this substitution $\eta = \frac{\pi\beta}{\alpha}$ and $y = \frac{\pi x}{\alpha}$, and hence $q$ and $z$, stay unchanged, while
\[ \xi = \frac{\pi\gamma}{\alpha} \backsim \frac{\pi\gamma}{\alpha} + g\pi + h\frac{\beta\pi}{\alpha}, \qquad \zeta \backsim (-1)^g e^{h\eta i}\zeta = (-1)^g q^{-\delta h}\zeta; \]
combining (V.) and (VI.), and then putting $h \backsim \delta h$, therefore gives
\[ \frac{\chi\left(q^h \cdot \frac{z}{\zeta}\right)}{\chi\left(\frac{q^h}{\zeta}\right)} = z^{-2h} \cdot \frac{\chi\left(\frac{z}{\zeta}\right)}{\chi\left(\frac{1}{\zeta}\right)}. \]
So if we put $z \backsim \zeta z$ and write
\[ \chi(q^h z) = \boldsymbol{C} \cdot z^{-2h}\chi(z), \]
then $\boldsymbol{C}$ does not depend on $z$ and can be determined from a particular value of $z$. First let $h = 1$ and set $z = q^{-\frac{1}{2}}$; this gives $\chi(q^{\frac{1}{2}}) = \boldsymbol{C}q\chi(q^{-\frac{1}{2}})$. Now in general $\chi(\zeta^{-1}) = -\chi(\zeta)$, because all the factors of $\chi(\zeta)$ except the first come in pairs that are interchanged when we write $\zeta^{-1}$ in place of $\zeta$, and only the first, $\zeta - \zeta^{-1}$, changes sign under this substitution; so we get $\boldsymbol{C}q = \chi(q^{\frac{1}{2}}) : \chi(q^{-\frac{1}{2}}) = -1$, $\boldsymbol{C} = -q^{-1}$, $\chi(qz) = -q^{-1}z^{-2}\chi(z)$. In general, when $h$ is odd, we can determine $\boldsymbol{C}$ in the formula $\chi(q^h z) = \boldsymbol{C}z^{-2h}\chi(z)$ by setting $z = q^{-\frac{1}{2}h}$, which gives $\chi(q^{\frac{1}{2}h}) = \boldsymbol{C}q^{h^2}\chi(q^{-\frac{1}{2}h})$, $\boldsymbol{C} = -q^{-h^2}$. But this method will not do when $h$ is even, because then $\chi(q^{-\frac{1}{2}h}) = \chi(q^{\frac{1}{2}h}) = 0$, since we always have $\chi(q^g) = 0$ when $g$ is an integer. So for an odd value of $h$ we have $\chi(q^h z) = -q^{-h^2}z^{-2h}\chi(z)$, and if we now put $z \backsim qz$, we get $\chi(q^{h+1}z) = -q^{-h^2}q^{-2h}z^{-2h}\chi(qz) = q^{-h^2-2h-1}z^{-2h-2}\chi(z)$, hence, in general, for every integer value of $h$:
\[ \chi(q^h z) = (-1)^h q^{-h^2} z^{-2h}\chi(z), \tag*{(VII.)} \]
\Pg{35:218} a formula that can also be derived directly from the definition of the product $\chi(z)$, as was already done in ``Fundamenta nova etc.'' We can also try to determine the constant $\boldsymbol{C}$ by the following method. Put $z \backsim q^{-h}z^{-1}$ and multiply the resulting formula $\chi(z^{-1}) = \boldsymbol{C}q^{2h^2}z^{2h}\chi(q^{-h}z^{-1})$ by the original one. This gives
\[\chi(q^{h}z)\chi(z^{-1}) = \boldsymbol{C}^2 q^{2h^2}\chi(z)\chi(q^{-h}z^{-1});\]
and if we remember that $\chi(z^{-1}) = -\chi(z)$ and $\chi(q^{-h}z^{-1}) = -\chi(q^{h}z)$, we get $\boldsymbol{C}^2 q^{2h^2} = 1$, $\boldsymbol{C} = \pm q^{-h^2}$; but this method leaves the sign $\pm$ undetermined, so the first is preferable.

For the substitution $m \backsim \lambda m + \mu n$, $n \backsim \nu m + \varrho n$, we had $\alpha \backsim \lambda\alpha + \nu\beta = \alpha'$, $\beta \backsim \mu\alpha + \varrho\beta = \beta'$. So if $f'(x, \gamma)$ denotes the infinite double product that comes from $f(x, \gamma)$ when we put $\alpha \backsim \alpha'$, $\beta \backsim \beta'$, we have from §~3 the second fundamental formula
\[\tag*{(VIII.)} f'(x, \gamma) = e^{\delta\frac{2\nu\pi i}{\alpha\alpha'}(\gamma x - \frac{1}{2}x^2)}f(x, \gamma).\]
Write the exponent of the exponential function in the form
\[-\delta\frac{\nu\pi i}{\alpha\alpha'}\{(x - \gamma)^2 - \gamma^2\} = -\delta\frac{\nu\alpha i}{\pi\alpha'}\{(y - \xi)^2 - \xi^2\} = -\frac{\delta\nu i}{\lambda\pi + \nu\eta}\{(y - \xi)^2 - \xi^2\},\]
and note that under this substitution $\xi \backsim \frac{\pi\gamma}{\alpha'} = \frac{\alpha}{\alpha'}\xi = \frac{\xi}{\lambda + \nu\omega} = \xi'$, $y \backsim \frac{y}{\lambda + \nu\omega} = y'$, $y - \xi \backsim y' - \xi'$, $\omega \backsim \frac{\beta'}{\alpha'} = \frac{\mu + \varrho\omega}{\lambda + \nu\omega} = \omega'$, $\delta \backsim \varepsilon\delta = (\lambda\varrho - \mu\nu)\delta = \delta'$. Then (VIII.) together with (V.) gives the following formula for the function $\chi$:
\[\frac{\chi(e^{(y' - \xi')i}, q')}{\chi(e^{-\xi' i}, q')} = \frac{e^{-\frac{\delta\nu i}{\lambda\pi + \nu\eta}(y - \xi)^2}}{e^{-\frac{\delta\nu i}{\lambda\pi + \nu\eta}\xi^2}}\cdot\frac{\chi(e^{(y - \xi)i}, q)}{\chi(e^{-\xi i}, q)},\]
where $q = e^{-\delta\pi i\pdot\omega}$, $q' = e^{-\varepsilon\delta\pi i\frac{\mu + \varrho\omega}{\lambda + \nu\omega}}$, while $(y' - \xi') = \frac{y - \xi}{\lambda + \nu\omega}$, $\xi' = \frac{\xi}{\lambda + \nu\omega}$. Put $y - \xi \backsim y$, so that $y' - \xi' \backsim y'$, and bear in mind that $y$ and $\xi$, and likewise $y'$ and $\xi'$, are entirely independent of each other. We can then give the formula above the form
\[\tag*{(IX.)} \chi(e^{y'i}, q') = \boldsymbol{C}\pdot e^{-\frac{\delta\nu i}{\lambda\pi + \nu\eta}y^2}\chi(e^{yi}, q),\]
where the constant $\boldsymbol{C}$ is entirely independent of $y$ and therefore depends only on $\omega$. This is the general formula I already pointed to in the preceding section. The formula that corresponds to merely \Pg{35:219} interchanging the indices in the infinite double product follows from it as a very special case if we put $\lambda = \varrho = 0$, $\mu = \nu = 1$, $\varepsilon = -1$, and hence $q' = e^{\frac{\delta\pi i}{\omega}}$, $y' = \frac{y}{\omega}$. The constant $\boldsymbol{C}$ can be determined from a particular value of $y$; but to express its value in the simplest form we must use other methods, which I cannot go into here, since the length this paper has already reached forces me to be very brief.

The function $f(x, \gamma)$, which depends on two arguments, or on four if we count $\alpha$ and $\beta$, can at once be reduced to a function with one argument fewer. We have
\[ 1 - \frac{x}{\alpha m + \beta n + \gamma} = \frac{\alpha m + \beta n + \gamma - x}{\alpha m + \beta n + \gamma} = \frac{1 - \frac{x - \gamma}{\alpha m + \beta n}}{1 - \frac{-\gamma}{\alpha m + \beta n}} \]
unless $m = 0$, $n = 0$ at the same time; and for $m = n = 0$ the general term becomes $1 - \frac{x}{\gamma} = \frac{x - \gamma}{-\gamma}$. So if in general we put
\[ x \EISprod\left(1 - \frac{x}{\alpha m + \beta n}\right) = \varphi(x), \]
where the combination $m = n = 0$ is to be excluded from the product, we get
\[ f(x, \gamma) = \frac{\varphi(x - \gamma)}{\varphi(-\gamma)} = \frac{\varphi(\gamma - x)}{\varphi(\gamma)}. \tag*{(X.)} \]
The function $\varphi(x)$ is the value of $\frac{x}{1 - \frac{x}{\gamma}} f(x, \gamma)$ or of $-\gamma f(x, \gamma)$ at $\gamma = 0$, and we can simply put $\varphi(x) = f(x, 0)$ if we agree to use $x$ in place of the meaningless factor $1 - \frac{x}{0}$ that occurs in $f(x, 0)$. The fundamental properties of the function $\varphi(x)$, which we will now develop, also give us the changes in $f(x, \gamma)$ when $x$ changes, while formula (VI.) gives the changes in $f(x, \gamma)$ when $\gamma$ changes. Substitute the value of $f(x, \gamma)$ from (X.) in (VI.), and at the same time write $\gamma - x \backsim x$, hence $x \backsim \gamma - x$. This gives
\[ \frac{\varphi(x + g\alpha + h\beta)}{\varphi(\gamma + g\alpha + h\beta)} = e^{\delta\frac{2h\pi i}{\alpha}(x - \gamma)} \frac{\varphi(x)}{\varphi(\gamma)}, \]
\Pg{35:220} and consequently, since $x$ and $\gamma$ are entirely independent of each other,
\[
\varphi(x + g\alpha + h\beta) = \boldsymbol{C}\pdot e^{\delta\frac{2h\pi i}{\alpha}x}\varphi(x),
\]
where $\boldsymbol{C}$ depends not on $x$ but only on $\alpha$ and $\beta$. To determine $\boldsymbol{C}$, we can, when $g$ and $h$ are not both even, set $x = -\frac{g\alpha + h\beta}{2}$, so that $x + g\alpha + h\beta = -x$. Taking into account that in general $\varphi(-x) = -\varphi(x)$,\footnote{This is clear at once if we put $m \backsim -m$, $n \backsim -n$ in the infinite double product and remember that for this transformation of the indices $\nu = 0$, so the exponential factor that enters in formula (VIII.) reduces to unity.} we get
\[
\boldsymbol{C} = -e^{\frac{\delta h\pi i}{\alpha}(g\alpha + h\beta)} = -e^{\delta gh\pi i}\pdot e^{\delta h^2\frac{\beta\pi i}{\alpha}} = (-1)^{gh+1}e^{\delta h^2\frac{\beta\pi i}{\alpha}}.
\]
For example, for $g = 1$, $h = 0$ we have $\varphi(x + \alpha) = -\varphi(x)$, and from this, when $g$ is odd,
\begin{align*}
\varphi(x + (g+1)\alpha + h\beta) &= (-1)^{gh+1}e^{\delta h^2\frac{\beta\pi i}{\alpha}}e^{\delta\frac{2h\pi i}{\alpha}(x+\alpha)}\varphi(x + \alpha) \\
&= (-1)^{h+g+1}e^{\delta h^2\frac{\beta\pi i}{\alpha}}e^{\delta\frac{2h\pi i}{\alpha}x}\varphi(x),
\end{align*}
because $g \equiv 1$, $gh \equiv h \;(\mathrm{mod.}\,2)$; so in all cases we have
\[
\tag*{(XI.)}
\varphi(x + g\alpha + h\beta) = (-1)^{h+g}e^{\delta\frac{h^2\beta + 2hx}{\alpha}\pi i}\varphi(x),
\]
since $(-1)^{gh+1} = (-1)^{h+g}$ when $g$ is odd.

Let $\varphi(x) \backsim \varphi'(x)$ when $\alpha \backsim \alpha'$, $\beta \backsim \beta'$; since we have
\[
\varphi(x) = \{-\gamma f(x, \gamma)\}_{\gamma=0} \quad \mathrm{and} \quad \varphi'(x) = \{-\gamma f'(x, \gamma)\}_{\gamma=0},
\]
we get directly from (VIII.), by setting $\gamma = 0$ after multiplying both sides of the formula by $-\gamma$,
\[
\tag*{(XII.)}
\varphi'(x) = e^{-\delta\frac{\nu\pi i}{\alpha\alpha'}x^2}\varphi(x).
\]

If we consider the quotient $\frac{\varphi(\gamma - x)}{\varphi(\gamma)} = f(x, \gamma)$ as a function of $\gamma$, we can ask for which particular values of $x$ that quotient becomes a doubly periodic function. For this it is enough to choose $x$ so that the exponential factor on the right of (VI.) becomes $= +1$; if, for example, we set $x = \frac{1}{2}\alpha$, then $\frac{\varphi(\gamma - \frac{1}{2}\alpha)}{\varphi(\gamma)}$ is a doubly periodic function of $\gamma$ with the two moduli $\alpha$ and $2\beta$, and in general \Pg{35:221} $\frac{\varphi\left(\gamma - \frac{\alpha}{h}\right)}{\varphi(\gamma)}$ is a doubly periodic function of $\gamma$ with the two moduli $\alpha$ and $h\beta$; only we must not take $h = 1$, because then the function reduces to a constant. By transforming $\alpha$, $\beta$ into $\alpha'$, $\beta'$ and using formula (XII.), we can find a series of infinitely many doubly periodic quotients; but with the principles used here it is too easy to work this out for me to spend any more time on it.

\Sec{5.}{5.}

The circular functions arise from functions of the form $\frac{1}{x^g}$ as generating functions: put for $x$ all the values of the form $x + m$, in which $m$ runs through all the integers from $-\infty$ to $\infty$, and add all the resulting values of the generating function. More generally, the circular functions arise by single summation when we put $x \backsim x + \alpha m$ in the generating function $\frac{1}{x^g}$; I will call this formation by \emph{single generation} with modulus $\alpha$. From the same generating functions $\frac{1}{x^g}$ the elliptic functions arise by \emph{double generation} with the two moduli $\alpha$ and $\beta$, that is, by double summation from $-\infty$ to $\infty$ over the two indices $m$ and $n$ when we put $x \backsim x + \alpha m + \beta n$. Every rational function of $x$ in which the degree of the numerator is less than that of the denominator gives rise, in general, to circular functions by single generation and to elliptic functions by double generation. For every such rational function can be decomposed into partial fractions of the form $\frac{\boldsymbol{C}}{(x - c)^g}$, where $\boldsymbol{C}$ and $c$ are independent of $x$ and $g$ takes positive integer values, so the generated function splits into a sum of functions whose generating functions have the simple form $\frac{1}{(x - c\Sic{235})^g}$. With single generation the functions are always singly periodic, and the sums are independent of the arrangement of the terms if all the values of $g$ that occur in the partial fractions are $> 1$; this happens when the generating rational function is the exact derivative of another rational function. In every other case, however, with \Pg{35:222} every change in the arrangement of the terms in the single sums, the functions represented by those sums can gain only a constant increment independent of $x$, and that increment comes solely from the terms of the generating rational function in which $g = 1$. The functions that arise by double generation are doubly periodic with the two moduli $\alpha$ and $\beta$ if all $g > 1$, and independent of the arrangement of the terms in the double sums if all $g > 2$, in which case the generating function is the second derivative of a rational function. In general, the increment that comes from the terms corresponding to $g = 1$ and $g = 2$ when the arrangement changes can only be a polynomial of the first degree in $x$, which reduces to a constant if all $g > 1$. The truth of these last assertions follows directly from the principles set out above.

The main purpose of this section is to show that the functions arising from rational functions by double generation, which also arise from circular functions by single generation, really are elliptic functions, that is, that they satisfy the differential equations that define elliptic functions; and further to show how the same considerations that lead to this result also give the fundamental properties of elliptic functions. The path is exactly the same as the one I took in the preceding section for the circular functions, as the functions that arise from rational functions by single generation: starting from the properties of the generating functions, we reach those of the generated functions. I originally planned to treat the subject in full detail in this paper, but lack of room forces me to stick to the main points and the most general principles. Besides, I do not think there can easily be another way through this theory that makes the analogy between rational, circular, and elliptic functions stand out with the same clarity and vividness, and in which the properties of these three kinds of functions flow, so to speak, from the same source and are met with along the same path.

For brevity put $\alpha m + \beta n = w$, where $m$ and $n$ independently run through all integer values from $-\infty$ to $\infty$ \Pg{35:223}; when several expressions of this form occur, we will denote them by $w_1$, $w_2$, and so on. The main property these expressions share with the integers, and on which everything that follows essentially rests, is that the sum of any two is again an expression of the same form, and that, when $w_1$ takes all its values while $w_2$ has a fixed value, the sum $w_1 + w_2$ runs through exactly the same values as $w_1$. But the property by which the integers reproduce themselves under multiplication is shared by the expressions $w$ only for particular values of $\alpha$ and $\beta$, for example when $\alpha = 1$, $\beta = i$, or when $\alpha = 1$ and $\beta$ is a cube root of unity.

To bring out the analogy with circular functions in the notation as well, let us put the double sum
\[ \EISsum \frac{1}{(x + w)^g} = (g, x). \]
First, the functions $(1, x)$, $(2, x)$, $(3, x)$, etc., can be derived from one another by differentiation with respect to $x$, using the formulas
\[ \partial(1, x) = -(2, x), \quad \partial(2, x) = -2(3, x), \quad \EISdots{4} \quad \partial(g, x) = -g(g + 1, x), \]
in which the denominators $\partial x$ are left out to make printing easier. Now put in the formula
\[ \frac{1}{p^3}\cdot\frac{1}{q^3} = \frac{1}{(p + q)^3}\left\{\frac{1}{p^3} + \frac{1}{q^3}\right\} + \frac{3}{(p + q)^4}\left\{\frac{1}{p^2} + \frac{1}{q^2}\right\} + \frac{6}{(p + q)^5}\left\{\frac{1}{p} + \frac{1}{q}\right\} \]
$p = x + w_1$, $q = -x - w_2$, $p + q = w_1 - w_2$, and sum over all values of $w_1$ and $w_2$ except the combinations $w_1 = w_2$. On the left we get a quadruple sum independent of the arrangement of its terms, which is
\[ = -\{(3, x)^2 - (6, x)\} \text{;} \]
on the right, consider $w_1 - w_2$ as an expression that, for every fixed value of $w_2$, again runs through all values of $w$ except $w = 0$, that is, except the combination $m = 0$, $n = 0$. If we put $w_1 - w_2 = w$, $w_1 = w_2 + w$ and sum first over all values of $w_2$, we get
\[ -\frac{1}{w^3}\{(3, x + w) - (3, x)\} + \frac{3}{w^4}\{(2, x + w) + (2, x)\} - \frac{6}{w^5}\{(1, x + w) - (1, x)\}. \]
By the proper periodicity of $(3, x)$ and $(2, x)$ we now have $(3, x + w) = (3, x)$, $(2, x + w) = (2, x)$, and by the improper periodicity of $(1, x)$ we have $(1, x + w) = (1, x) + \delta\frac{2n\pi i}{\alpha}$ if we put $w = \alpha m + \beta n$. \Pg{35:224} This reduces the result just found to
\[ \frac{6(2,\, x)}{w^4} - \frac{12\delta\pi i}{\alpha}\cdot\frac{n}{w^5}. \]
The summation over the values of $w$, which remains to be done, concerns only the general terms $\frac{1}{w^4}$ and $\frac{n}{w^5}$. If we set $\EISsum^{*}\frac{1}{(\alpha m + \beta n)^4} = (4^*,\, 0)$ and $\delta\frac{2\pi i}{\alpha}\EISsum^{*}\frac{n}{(\alpha m + \beta n)^5} = c$, where the star over the summation sign indicates that the combination $m = 0$, $n = 0$ is excluded, we finally get on the right
\[ 6(4^*,\, 0)(2,\, x) - 6c; \]
so we have found the equation
\[ (6,\, x) = (3,\, x)^2 + 6(4^*,\, 0)(2,\, x) - 6c. \tag*{(1.)} \]
The appearance of the peculiar constant $c$ points to the functions that are the derivatives of $(g,\, x)$ with respect to $\beta$. Put $p = w_1$, $q = x + w_2$, $p + q = x + w_1 + w_2$ and sum over $w_1$ and $w_2$, excluding $w_1 = 0$. On the left we get $(3^*,\, 0)(3,\, x)$; on the right put $w_1 + w_2 = w$, $w_1 = w - w_2$ and sum over $w_2$, with $w_2 = w$ excluded, to get
\begin{gather*}
\frac{1}{(x+w)^3}\left\{-(3^*,\, -w) + (3,\, x) - \frac{1}{(x+w)^3}\right\} + \frac{3}{(x+w)^4}\left\{(2^*,\, -w) + (2,\, x) - \frac{1}{(x+w)^2}\right\} \\
+ \frac{6}{(x+w)^5}\left\{-(1^*,\, -w) + (1,\, x) - \frac{1}{x+w}\right\}.
\end{gather*}
If we take account of the periodicity of the functions and of the fact that $(3^*,\, 0) = 0$, $(1^*,\, 0) = 0$, this gives
\[ \frac{(3,\, x)}{(x+w)^3} + \frac{3(2^*,\, 0) + 3(2,\, x)}{(x+w)^4} + \frac{12\delta\pi i}{\alpha}\cdot\frac{n}{(x+w)^5} + \frac{6(1,\, x)}{(x+w)^5} - \frac{10}{(x+w)^6}; \]
now sum over $w$, bear in mind that
\[ \frac{\partial(4,\, x)}{\partial\beta} = -4\EISsum\frac{\partial w}{\partial\beta}\cdot\frac{1}{(x+w)^5} = -4\EISsum\frac{n}{(x+w)^5}, \]
and compare with the result on the left, $(3^*,\, 0)(3,\, x)$, which reduces to 0. This gives the second equation
\begin{gather*}
10(6,\, x) + \frac{3\delta\pi i}{\alpha}\cdot\frac{\partial(4,\, x)}{\partial\beta} \tag*{(2.)} \\
= (3,\, x)^2 + 3(2^*,\, 0)(4,\, x) + 3(2,\, x)(4,\, x) + 6(1,\, x)(5,\, x).
\end{gather*}

Treating the formula
\[ \frac{1}{p^4 q^3} - \frac{1}{p^3 q^4} = \frac{1}{r^3}\left(\frac{1}{p^4} - \frac{1}{q^4}\right) + \frac{2}{r^4}\left(\frac{1}{p^3} - \frac{1}{q^3}\right) + \frac{2}{r^5}\left(\frac{1}{p^2} - \frac{1}{q^2}\right), \]
\Pg{35:225} in which $r = p + q$, in the same way gives the two equations
\begin{align*}
\tag*{(3.)} (7, x) &= (3, x)\{(4, x) + 2(4^*, 0)\},\\
\tag*{(4.)} 5(7, x) &= 2(5, x)\{(2, x) - (2^*, 0)\} + 3(3, x)(4, x);
\end{align*}
(3.) also follows by differentiating (1.) with respect to $x$. We can treat equations (1., 3. and 4.) as ordinary differential equations for determining $(2, x)$; (2.), by contrast, is a partial differential equation. In general, identities of the form of the two used here always lead to ordinary differential equations if they lack the terms $\frac{1}{p}$ and $\frac{1}{q}$; but if these terms occur, the identities may in some cases lead to partial differential equations. In this way we can soon get as many equations as there are unknown functions, or more; some equations follow from others by differentiation. Apart from this, exactly the same remarks apply here as were made on the analogous subject in the preceding section.

If we differentiate each of equations (3. and 4.) twice more with respect to $x$, then, counting (1.), we have 7 equations from which we can eliminate the 6 functions $(4, x)$ through $(9, x)$. The elimination is no trouble at all if we go about it neatly. First get the equation\NoteText{See the end.}
\[
\{(2, x) - (2^*, 0)\}^2 = (4, x) + 5(4^*, 0)\;\NoteMark 
\]
from (3.) and (4.), and then combine it with (1.). The result of eliminating is
\begin{align*}
\tag*{(5.)} (3, x)^2 = \{(2, x) - (2^*, 0)\}^3 &- 15(4^*, 0)\{(2, x) - (2^*, 0)\}\\
&+ 10\{c - (2^*, 0)(4^*, 0)\}.
\end{align*}
So we see that the square of $(3, x)$ equals a polynomial of the third degree in $(2, x)$ whose leading term has coefficient 1. To give this third-degree polynomial a more elegant form, let us find its roots. For this we need only find three independent values of $x$ that make $(3, x) = 0$; such values are $x = \frac{\alpha}{2}$, $x = \frac{\beta}{2}$ and $x = \frac{\alpha + \beta}{2}$, as we see at once by combining periodicity with the relation $(3, -x) = -(3, x)$. Substituting these values of $x$ in $(2, x)$ gives the roots of the third-degree polynomial in $(2, x)$, and consequently we get
\[
\tag*{(6.)} (3, x)^2 = \left\{(2, x) - \left(2, \frac{\alpha}{2}\right)\right\} \left\{(2, x) - \left(2, \frac{\beta}{2}\right)\right\} \left\{(2, x) - \left(2, \frac{\alpha + \beta}{2}\right)\right\}.
\]
\Pg{35:226} If we now put $(2, x) = y$, $\left(2, \frac{\alpha}{2}\right) = a$, $\left(2, \frac{\beta}{2}\right) = a'$, $\left(2, \frac{\alpha + \beta}{2}\right) = a''$, we have $(3, x)^2 = \frac{1}{4}\left(\frac{\partial y}{\partial x}\right)^2$ and
\begin{align*}
\frac{\partial y}{\partial x} &= 2\sqrt{((y - a)(y - a')(y - a''))},\\
2x &= \int\frac{\partial y}{\sqrt{((y - a)(y - a')(y - a''))}} + \mathrm{Const.}
\end{align*}
The function $(2, x)$ is therefore indeed an \emph{elliptic function of the first kind} of $x$, and since
\[
(1, x) = -\int(2, x)\partial x = -\int y\partial x = -\int\frac{y\partial y}{2\sqrt{((y - a)(y - a')(y - a''))}},
\]
$(1, x)$ is an \emph{elliptic function of the second kind}. By integrating once more and passing from logarithms to numbers, which we can call exponential integration, we reach on the one hand the infinite double products and on the other the functions that \emph{Jacobi} introduced in place of the third kind and denoted by $\varOmega$. The connection between the doubly periodic quotients of infinite double products and the double sums considered here follows by decomposing those quotients into partial fractions.

We can reach the fundamental equation (5.), which shows how our double sums are connected with elliptic functions, by a shorter route if we combine \emph{elimination} with \emph{integration} of the differential equations; but since the discontinuity of the functions makes it somewhat difficult to determine the arbitrary constants, I try to avoid any integration whenever I can.

Putting (5.) and (6.) together leads to relations between the constants, for example
\[
a + a' + a'' = 3(2^*, 0), \ \ \mathrm{etc.};
\]
we can find infinitely many relations between such constants by putting particular values for $x$ both in the equations already developed and in all the others the same method gives.

Equation (2.), and a series of others of a similar kind, serve to determine the derivatives of the elliptic functions with respect to $\beta$ and, if we interchange $\alpha$ and $\beta$ (§~3), those with respect to $\alpha$ as well.

Out of the great mass of formulas that arise for elliptic functions \Pg{35:227} from algebraic relations through the process of double generation, I can single out only a few of very general form, and must leave it to a later occasion to bring some order into this mass; for the subject is so fertile that the real difficulty is in setting sensible limits.

Since the double series generated from $\frac{1}{x}$ by double generation can increase only by a polynomial of the first degree in $x$ whenever the arrangement of the terms changes, the double series arising from the sum\NoteText{That is, we put $x \backsim x + w$, $x' \backsim x' + w$, $x'' \backsim x'' + w$, etc., and carry out the double summation over all values of $w$.}
\[ \frac{a}{x} + \frac{a'}{x'} + \frac{a''}{x''} + \mathrm{etc.}\;\NoteMark \]
 will be entirely independent of the arrangement of the terms if we require the constants and variables to satisfy the conditions\NoteText{This also follows rigorously from the form of the general term, by the principles of §~1 and §~3; for if we expand the general term in descending powers of $w$, the terms $\frac{1}{w}$ and $\frac{1}{w^2}$ are missing.}
\[ a + a' + a'' + \EISdots{4} = 0 \quad \mathrm{and} \quad ax + a'x' + a''x'' + \EISdots{4} = 0.\NoteMark \]
 So if we multiply the two expressions
\[ \left\{\frac{a}{x} + \frac{a'}{x'} + \frac{a''}{x''} + \EISdots{4}\right\}\left\{\frac{b}{y} + \frac{b'}{y'} + \frac{b''}{y''} + \EISdots{4}\right\} \]
and decompose each term of the product by the formula
\[ \frac{1}{xy} = \frac{1}{x+y}\left(\frac{1}{x} + \frac{1}{y}\right), \]
we may apply the principle of double generation to the resulting algebraic relation as soon as the two analogous conditions
\[ b + b' + b'' + \EISdots{4} = 0, \quad by + b'y' + b''y'' + \EISdots{4} = 0 \]
are satisfied in addition to the two conditions above. The algorithm this principle leads to has, I think, become sufficiently clear from what precedes, so I probably need only write down the result. It is
\begin{align*}
&\{a(1, x) + a'(1, x') + a''(1, x'') + \EISdots{4}\}\{b(1, y) + b'(1, y') + b''(1, y'') + \EISdots{4}\} \\
&\qquad = \underset{\mu,\nu}{\boldsymbol{S}}\{a^{(\mu)} b^{(\nu)} (1, x^{(\mu)} + y^{(\nu)})[(1, x^{(\mu)}) + (1, y^{(\nu)})]\} \\
&\qquad\qquad + \EISsum \underset{\mu,\nu}{\boldsymbol{S}}\left\{\frac{2\delta\pi i}{\alpha} a^{(\mu)} b^{(\nu)} \cdot \frac{n}{x^{(\mu)} + y^{(\nu)} + \alpha m + \beta n}\right\},
\end{align*}
\Pg{35:228} where the summation sign $\boldsymbol{S}$ refers to all combinations of $\mu$ and $\nu$. If $\varphi$ denotes the same function as in the preceding section, we can also write the second part on the right as follows:
\[ \underset{\mu,\,\nu}{\boldsymbol{S}}\left\{\frac{2\delta\pi i}{\alpha}\,a^{(\mu)}b^{(\nu)}\cdot\frac{\partial\log\varphi(x^{(\mu)}+y^{(\nu)})}{\partial\beta}\right\}. \]
We can likewise start from sums of the form
\[ \frac{a}{x^2}+\frac{a'}{x'^2}+\frac{a''}{x''^2}+\mathrm{etc.}, \]
for which the one condition $a+a'+a''+\EISdots{4}=0$ must be satisfied if the double sums arising from them are to be independent of the arrangement of the terms. The identity
\[ \frac{1}{x^2y^2}=\frac{1}{(x+y)^2}\left(\frac{1}{x^2}+\frac{1}{y^2}\right)+\frac{2}{(x+y)^3}\left(\frac{1}{x}+\frac{1}{y}\right) \]
and the process of double generation then give the new formula:
\begin{align*}
\boldsymbol{S}\{a^{(\mu)}b^{(\nu)}(2, x^{(\mu)})(2, y^{(\nu)})\} = {} & \boldsymbol{S}\{a^{(\mu)}b^{(\nu)}(2, x^{(\mu)}+y^{(\nu)})[(2, x^{(\mu)})+(2, y^{(\nu)})]\}\\
& +2\boldsymbol{S}\{a^{(\mu)}b^{(\nu)}(3, x^{(\mu)}+y^{(\nu)})[(1, x^{(\mu)})+(1, y^{(\nu)})]\}\\
& -\frac{2\delta\pi i}{\alpha}\boldsymbol{S}\left\{a^{(\mu)}b^{(\nu)}\frac{\partial(2, x^{(\mu)}+y^{(\nu)})}{\partial\beta}\right\}.
\end{align*}

We get much more general transcendental formulas, which include those just derived as special cases, by starting from any rational function $\boldsymbol{F}(w)$ of $w$ (which may contain any number of other quantities besides $w$) in which the degree of the denominator exceeds that of the numerator by at least 3, and which therefore, when expanded in descending powers of $w$, starts no earlier than the term $\frac{1}{w^3}$. Under this last assumption, $\EISsum\boldsymbol{F}(w)$, which extends over all values of $w$, is independent of the arrangement of the terms, and if we decompose $\boldsymbol{F}(w)$ into partial fractions, the sum can be expressed entirely through functions of the form $(g, x)$ in which both $g$ and $x$ take different values. Now let $\boldsymbol{F}_1$ and $\boldsymbol{F}_2$ be two such rational functions satisfying the condition just laid down, put $w\backsim w_1$ in one and $w\backsim w_2$ in the other, and form the product $\boldsymbol{F}_1(w_1)\boldsymbol{F}_2(w_2)$. The quadruple sum $\EISsum\boldsymbol{F}_1(w_1)\boldsymbol{F}_2(w_2)$, which splits into the product of the two double sums $\EISsum\boldsymbol{F}_1(w_1)$ and $\EISsum\boldsymbol{F}_2(w_2)$ and can therefore be expressed entirely through elliptic functions, is independent of the arrangement of the terms, so we may introduce new indices in it in place of the original \Pg{35:229} ones. If we decompose $\boldsymbol{F}_1$ and $\boldsymbol{F}_2$ into partial fractions and multiply the two decompositions together, every term of the product will have the form
\[ \frac{1}{(x_1 + w_1)^{g_1}} \cdot \frac{1}{(x_2 + w_2)^{g_2}}; \]
decomposing this last product into partial fractions in turn gives only terms of the forms
\[ \frac{1}{(y + w_1 + w_2)^h} \cdot \frac{1}{(z + w_1)^k} \quad \mathrm{or} \quad \text{(\textit{b}.)} \quad \frac{1}{(y + w_1 + w_2)^h} \cdot \frac{1}{(z - w_2)^k}. \tag*{(\textit{a}.)} \]
Now put $w_1 + w_2 = w$, writing $w_2$ in the form $w - w_1$. Summing the form (\emph{a}.) over $w_1$ at once gives $\frac{(k, z)}{(y + w)^h}$, and summing the form (\emph{b}.) over $w_1$ gives $\frac{(k, z - w)}{(y + w)^h}$. Now, by periodicity, $(k, z - w) = (k, z)$ when $k > 1$, and when $k = 1$ the term $-\delta\frac{2n\pi i}{\alpha} = -\frac{2\delta\pi i}{\alpha} \cdot \frac{\partial w}{\partial \beta}$ is added. The summation over $w$ that remains to be done therefore gives $(k, z)(h, y)$ for the form (\emph{a}.), and for the form (\emph{b}.) either $(k, z)(h, y)$ or $(k, z)(h, y) + \frac{2\delta\pi i}{(h - 1)\alpha} \cdot \frac{\partial(h - 1, y)}{\partial \beta}$, according as $k > 1$ or $k = 1$. If, besides $k = 1$, we also have $h = 1$, the general term of the series still to be added to $(k, z)(h, y)$ for the form (\emph{b}.) is $-\frac{2\delta\pi i}{\alpha} \cdot \frac{\partial \log(y + w)}{\partial \beta}$, and we must bring together all terms of this form to get a convergent series. In this way we find two expressions in elliptic functions for the same quadruple sum of very general form. If, on the other hand, we want to avoid derivatives of elliptic functions with respect to $\beta$, we must start from algebraic relations in which $k > 1$ in every term. We get still more general formulas by multiplying together more than two rational functions of the form $\boldsymbol{F}$, referring in turn to $w_1$, $w_2$, $w_3$, and so on, and proceeding much as with the product of two. From what has been said here and in the preceding section, it is not hard to set down formulas that hold whether the functions in them are taken to be elliptic, circular, or algebraic.

I can assure the reader that by applying the principles set out here, combining the formulas in a purely algebraic way, and substituting particular values for the quantities that occur, we can derive the \Pg{35:230} addition theorems of the three kinds, as well as a host of the most important fundamental equations for elliptic functions; but since I must go on to other investigations, I am forced to leave the working out of this rich subject to a later occasion. I will only add that an important aid in deriving new formulas from those already found is to take one of the variables that occur to be infinitely small and expand both sides in ascending powers of it, so as to equate the coefficients of the same powers. I also call attention to the important point that the series for $(1, x)$ gains only a constant increment, and the one for $(2, x)$ does not change at all, if in $w = \alpha m + \beta n$ we merely permute the values of $m$ among themselves and the values of $n$ among themselves, without in any way interchanging the values of $m$ with those of $n$. This lets us bring into the considerations above even rational functions whose denominators exceed their numerators in degree by only 2.

\Sec{6.}{6.}

This seems the right place to deal with the problem raised at the end of §~3. Although the two forms $\lambda m' + \mu n'$ and $\nu m' + \varrho n'$ cannot represent all combinations of two integers $m$, $n$ once the determinant $\lambda\varrho - \mu\nu = \varepsilon$ differs from $\pm 1$, we can still do it with the collection of $\varepsilon$ ($\pm\varepsilon$ according as $\varepsilon$ is positive or negative) systems of the form $\lambda m' + \mu n' + \sigma$, $\nu m' + \varrho n' + \tau$, which differ from one another in their combinations $\sigma$, $\tau$, and in each of which $m'$ and $n'$ run through all integer values from $-\infty$ to $\infty$. For $\sigma$ we must take in turn all the terms of a complete system of residues $\mathrm{mod.}\,\vartheta$, where $\vartheta$ is the greatest positive common divisor of the two integer coefficients $\lambda$ and $\mu$, and for $\tau$ all the terms of a complete system of residues $\mathrm{mod.}\,\frac{\pm\varepsilon}{\vartheta} = \vartheta'$, where $\vartheta'$ is positive, like $\vartheta$. In fact, $\lambda m' + \mu n'$ represents all integers divisible by $\vartheta$, but only those, and since every integer is congruent to one and only one term of a complete system of residues $\mathrm{mod.}\,\vartheta$, the expressions $\lambda m' + \mu n' + \sigma$ taken together, as $\sigma$ runs in turn through all the terms of such a system of residues \Pg{35:231}, do represent all integers without exception; moreover, each integer can be represented by only one of these $\vartheta$ expressions. Let $m$ be a \emph{given} number and put $m = \lambda m' + \mu n'\Sic{237} + \sigma$; further, let $m'_0$ and $n'_0$ be any pair of integer values of $m'$ and $n'$ that satisfies this equation. Then all pairs that satisfy it are given by the formulas
\[ m' = m'_0 - k\frac{\mu}{\vartheta}, \qquad n' = n'_0 + k\frac{\lambda}{\vartheta}, \]
where $k$ can take all integer values. Substituting these values makes the \emph{expression} $\nu m' + \varrho n' + \tau$ into
\[ \nu m'_0 + \varrho n'_0 + k\frac{\lambda\varrho - \mu\nu}{\vartheta} + \tau = \nu m'_0 + \varrho n'_0 + k\vartheta' + \tau, \]
and it is clear that there is always one and only one value of $\tau$ from a complete system of residues mod. $\vartheta'$, and then always one and only one corresponding integer value of $k$, for which this expression equals any given integer $n$ while $m$ stays unchanged. At the same time we see that, to exhaust all integer values of $n$ for each $m$, $\tau$ really must run through \emph{all} the terms of the complete system of residues mod. $\vartheta' = \frac{\pm\varepsilon}{\vartheta}$. Thus we have proved that the two expressions
\[ m = \lambda m' + \mu n' + \sigma \quad \mathrm{and} \quad n = \nu m' + \varrho n' + \tau \]
really do represent all combinations of two integers $m$, $n$, and each combination only once, if we let $\sigma$ and $\tau$ run independently through a complete system of residues mod. $\vartheta$ for the former and a complete system of residues mod. $\vartheta'$ for the latter, and let $m'$ and $n'$, independently of each other and of $\sigma$ and $\tau$, run through all integer values from $-\infty$ to $\infty$. We can regard this substitution for $m$ and $n$ as partitioning all combinations $m, n$ into $\vartheta\vartheta' = \pm\varepsilon$ groups distinguished by the values of $\sigma$ and $\tau$, but in each of which $\sigma$ and $\tau$ have a fixed value while $m'$ and $n'$ run through all integer values.

So we may use the transformation of the indices
\[ m \backsim \lambda m + \mu n + \sigma, \qquad n \backsim \nu m + \varrho n + \tau. \]
If we carry it out in the series $(g, \gamma)$ and in the infinite double product $f(x, \gamma)$, we get
\begin{gather*}
\alpha m + \beta n + \gamma \backsim \alpha' m + \beta' n + \gamma', \quad \mathrm{where} \\
\alpha' = \lambda\alpha + \nu\beta, \quad \beta' = \mu\alpha + \varrho\beta \quad \mathrm{and} \quad \gamma' = \gamma + \sigma\alpha + \tau\beta;
\end{gather*}
\Pg{35:232} so if we gather all the terms for which $\sigma$ and $\tau$ keep the same value into a partial series or a partial product each time, the principles of §~3 give us the following transformation formulas:
\begin{align*}
\boldsymbol{S}(g, \gamma + \sigma\alpha + \tau\beta)' &= (g, \gamma) + \nabla(g, \gamma), \tag*{(\textit{A}.)} \\
\boldsymbol{P}f'(x, \gamma + \sigma\alpha + \tau\beta) &= e^{-\nabla(1, \gamma)x - \frac{1}{2}\nabla(2, \gamma)x^2} f(x, \gamma), \tag*{(\textit{B}.)}
\end{align*}
where the summation and product signs $\boldsymbol{S}$ and $\boldsymbol{P}$, written in Latin letters, denote a finite sum and a finite product, respectively, of $\varepsilon$\,\footnote{Let me say here once and for all that when, for brevity, a negative number is given as a count, its absolute value is always meant.} terms and range over all $\varepsilon$ combinations $\sigma, \tau$. Further, $(g, \gamma)'$ and $f'$ indicate what $(g, \gamma)$ and $f$ become when we put $\alpha \backsim \alpha'$, $\beta \backsim \beta'$ and leave everything else unchanged. I will say that these transformation formulas correspond to the linear system $\begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}$ and to the determinant $\varepsilon$.

Since $\sigma$ can run through any system of residues $\mathrm{mod.}\,\vartheta$ and $\tau$ through any system of residues $\mathrm{mod.}\,\vartheta'$, before I determine $\nabla$ I will first look at the changes in the finite sum on the left of (\emph{A}.) when we pass to other systems of residues, both $\mathrm{mod.}\,\vartheta$ and $\mathrm{mod.}\,\vartheta'$. When $g = 1$, the sum gains a constant increment independent of $\gamma$ in this passage, and consequently it stays unchanged for larger values of $g$. Indeed, let $\sigma_1$ and $\sigma_2$ be the general terms of two different systems of residues $(\mathrm{mod.}\,\vartheta)$, and $\tau_1$, $\tau_2$ the general terms of two different systems of residues $(\mathrm{mod.}\,\vartheta')$. We can then pair the numbers $\sigma_1$ with the numbers $\sigma_2$ and the numbers $\tau_1$ with the numbers $\tau_2$ so that the difference in each pair is divisible by $\vartheta$ or $\vartheta'$, as the case may be. Consider on the one hand the list of $\varepsilon$ quantities $\sigma_1\alpha + \tau_1\beta$, and on the other the list of $\varepsilon$ quantities $\sigma_2\alpha + \tau_2\beta$. I claim that each term in one list finds one and only one in the other that differs from it by an expression of the form $k\alpha' + l\beta'$, where $k$ and $l$ are integers. For if we are really to have
\[
\sigma_2\alpha + \tau_2\beta - (\sigma_1\alpha + \tau_1\beta) = k\alpha' + l\beta' = (\lambda k + \mu l)\alpha + (\nu k + \varrho l)\beta, \tag*{(\textit{c}.)}
\]
we need only put $\sigma_2 - \sigma_1 = \lambda k + \mu l$, $\tau_2 - \tau_1 = \nu k + \varrho l$. We have already looked at when these two equations can be satisfied. First \Pg{35:233} we must have $\sigma_2 \equiv \sigma_1 \;(\mathrm{mod.}\,\vartheta)$, and among the infinitely many pairs $k$, $l$ that satisfy the first equation under this assumption, there is one that also satisfies the second, provided we fix $\tau_2 - \tau_1$ by a suitable congruence $\mathrm{mod.}\,\vartheta'$. Now by §~3, every time equation (\emph{c}.) holds, we also have
\[
(1, \gamma + \sigma_2\alpha + \tau_2\beta)' - (1, \gamma + \sigma_1\alpha + \tau_1\beta)' = \delta'\frac{2l\pi i}{\alpha'}; \tag*{(\textit{d}.)}
\]
that is, we find this difference by putting the difference between $\sigma_2\alpha + \tau_2\beta$ and $\sigma_1\alpha + \tau_1\beta$ in the form $k\alpha' + l\beta'$ and multiplying $\frac{2\delta'\pi i}{\alpha'}$ by the coefficient of $\beta'$ in that form. So we find the difference between the two sums
\[
\boldsymbol{S}(1, \gamma + \sigma_2\alpha + \tau_2\beta)' - \boldsymbol{S}(1, \gamma + \sigma_1\alpha + \tau_1\beta)' = \boldsymbol{D} \tag*{(\textit{e}.)}
\]
by subtracting the sum of all $\varepsilon$ expressions of the form $\sigma_1\alpha + \tau_1\beta$ from the sum of all $\varepsilon$ expressions of the form $\sigma_2\alpha + \tau_2\beta$, putting the difference in the form $\boldsymbol{K}\alpha' + \boldsymbol{L}\beta'$, where $\boldsymbol{K}$ is the sum of all the $k$ and $\boldsymbol{L}$ the sum of all the $l$ in (\emph{c}.), and then putting $\boldsymbol{D} = \delta'\frac{2\boldsymbol{L}\pi i}{\alpha'}$. Now $\boldsymbol{S}\{(\sigma_2 - \sigma_1)\alpha + (\tau_2 - \tau_1)\beta\} = \vartheta'\EISsum(\sigma_2 - \sigma_1)\cdot\alpha + \vartheta\EISsum(\tau_2 - \tau_1)\cdot\beta$; for when in an expression such as $\sigma\alpha + \tau\beta$ we combine each value of $\sigma$ with each value of $\tau$, first, for every fixed value of $\tau$, summing over all values of $\sigma$, of which there are $= \vartheta$, gives $\EISsum\sigma\cdot\alpha + \vartheta\tau\cdot\beta$, and then summing this over all $\tau$, of which there are $\vartheta'$, gives $\vartheta'\EISsum\sigma\cdot\alpha + \vartheta\EISsum\tau\cdot\beta$. Since we also have $\varepsilon\alpha = \varrho\alpha' - \nu\beta'$, $\varepsilon\beta = -\mu\alpha' + \lambda\beta'$, the expression just found can, by these equations and because $\vartheta\vartheta' = \pm\varepsilon$, be put in the form
\[
\pm\left\{\frac{\EISsum\sigma}{\vartheta}\cdot\varepsilon\alpha + \frac{\EISsum\tau}{\vartheta'}\cdot\varepsilon\beta\right\} = \pm\left\{\left(\varrho\frac{\EISsum\sigma}{\vartheta} - \mu\frac{\EISsum\tau}{\vartheta'}\right)\alpha' + \left(-\nu\frac{\EISsum\sigma}{\vartheta} + \lambda\frac{\EISsum\tau}{\vartheta'}\right)\beta'\right\}.
\]
We finally get
\begin{align*}
\boldsymbol{K} &= \pm\left(\phantom{-}\varrho\frac{\EISsum(\sigma_2 - \sigma_1)}{\vartheta} - \mu\frac{\EISsum(\tau_2 - \tau_1)}{\vartheta'}\right),\\
\boldsymbol{L} &= \pm\left(-\nu\frac{\EISsum(\sigma_2 - \sigma_1)}{\vartheta} + \lambda\frac{\EISsum(\tau_2 - \tau_1)}{\vartheta'}\right),
\end{align*}
where $\pm$ is the sign of $\varepsilon$; and since $\delta' = +\delta$ or $= -\delta$ according as $\varepsilon$ is positive or negative, we get
\[
\boldsymbol{D} = \delta\left(-\nu\frac{\EISsum(\sigma_2 - \sigma_1)}{\vartheta} + \lambda\frac{\EISsum(\tau_2 - \tau_1)}{\vartheta'}\right)\cdot\frac{2\pi i}{\alpha'}. \tag*{(\textit{f}.)}
\]

This makes it very easy to determine $\nabla$ in (\emph{A}.), since we already know that $\nabla(1, \gamma)$ has the linear form $a - b\gamma$, that $\nabla(2, \gamma) = b$ then holds, \Pg{35:234} and that all the following $\nabla(3, \gamma)$ and so on are $= 0$. Put $g = 1$ in (\emph{A}.) and everywhere put $\gamma \backsim \gamma + \alpha'$. On the left everything stays unchanged, because $\alpha'$ is a \emph{proper} modulus of periodicity for the function $(1, \gamma)'$; on the right $(1, \gamma)$ gains the increment $\delta\frac{2\nu\pi i}{\alpha}$, as we see by writing $\alpha'$ in the form $\lambda\alpha + \nu\beta$. Subtracting the original formula from the new one therefore gives
\[
0 = \delta\frac{2\nu\pi i}{\alpha} + \{a - b(\gamma + \alpha')\} - \{a - b\gamma\},
\]
and hence
\[
b = \delta\frac{2\nu\pi i}{\alpha\alpha'}. \tag*{(\textit{g}.)}
\]
Next put $\gamma \backsim -\gamma$ in (\emph{A}.) for $g = 1$ and add the resulting formula to (\emph{A}.), bearing in mind that
\[
(1, -\gamma + \sigma\alpha + \tau\beta)' = -(1, \gamma - \sigma\alpha - \tau\beta)'\Sic{240} \quad \mathrm{and} \quad (1, -\gamma) = -(1, \gamma).
\]
This gives
\[
\boldsymbol{S}(1, \gamma + \sigma\alpha + \tau\beta)' - \boldsymbol{S}(1, \gamma - \sigma\alpha - \tau\beta)' = a - b\gamma + a + b\gamma = 2a.
\]
Now $-\sigma$ represents a complete system of residues $(\mathrm{mod.}\,\vartheta)$ just as well as $\sigma$, and $-\tau$ a complete system of residues $(\mathrm{mod.}\,\vartheta')$ just as well as $\tau$. So the difference $\boldsymbol{S} - \boldsymbol{S}$ just written down has the form $\boldsymbol{D}$, and by (\emph{f}.) we therefore get
\[
a = \delta\left(-\nu\frac{\EISsum\sigma}{\vartheta} + \lambda\frac{\EISsum\tau}{\vartheta'}\right)\cdot\frac{2\pi i}{\alpha'}. \tag*{(\textit{h}.)}
\]
When $\varepsilon$ is odd, we can always choose the $\sigma$ and the $\tau$ in infinitely many ways so that $\EISsum\sigma = 0$, $\EISsum\tau = 0$, hence also $a = 0$. It is also clear that $2\frac{\EISsum\sigma}{\vartheta}$ and $2\frac{\EISsum\tau}{\vartheta'}$ will always be integers.

I can add only the following very brief remarks on this theory of transformation. The composition of linear systems is matched by the composition of their corresponding transformations. All the infinitely many linear systems belonging to the determinant $\varepsilon$ can be derived from a finite number of reduced systems of the form
\[
\begin{pmatrix} \vartheta, & 0 \\ \xi, & \pm\vartheta' \end{pmatrix},
\]
where $\xi$ can be any integer $\geqq 0$ and $< \vartheta'$, by composing these with systems whose determinant is $= 1$. The number of reduced systems equals the sum of the divisors of $\varepsilon$; this is also the number of essentially different transformations for the determinant \Pg{35:235}$\varepsilon$, that is, those that cannot be derived from one another by transformations belonging to determinant 1. If the determinant $\varepsilon$ is a square, the system
\[ \begin{pmatrix} \sqrt{\varepsilon}, & 0 \\ 0, & \sqrt{\varepsilon} \end{pmatrix} \]
stands out from the others as the simplest and gives multiplication. Invert any linear system $\begin{pmatrix} \lambda, & \mu \\ \nu, & \varrho \end{pmatrix}$ and multiply all the coefficients of the inverse system by $\varepsilon$; we get $\begin{pmatrix} \varrho, & -\mu \\ -\nu\Sic{241}, & \lambda \end{pmatrix}$, and composing this with the original gives the system $\begin{pmatrix} \varepsilon, & 0 \\ 0, & \varepsilon \end{pmatrix}$. This explains how multiplication is composed of two reciprocal transformations, a point that \emph{Jacobi} particularly emphasized. We can call systems equivalent if they can be derived from one another by composition with systems of determinant 1 (units among the systems). If we compose the \emph{same} systems in a \emph{different} order and allow ourselves to replace each system by any equivalent one, the systems that arise are different, but they can always be made equivalent to one another; the transformations corresponding to them are not essentially different.

Here too, in the general transformation, the case I already considered in §~3 for $\varepsilon = \pm 1$ is of special interest: the case in which the proportion $\alpha : \beta = \alpha' : \beta'$ holds. This case gives the transformations we can call the scale of \emph{complex} multiplications. Here we find the same quadratic equations for $\omega$ and $\varpi$ as in §~3, except that now the larger $\varepsilon$ is, the more values $\varpi$ can take. Keeping the notation used there, since
\[ \varDelta = (\lambda + \varrho)^2 - 4\varepsilon \]
must be negative, $\varepsilon$ must necessarily be positive, and $\lambda + \varrho$ can then take all positive and negative values that, apart from the sign, are $< 2\sqrt{\varepsilon}$. To every positive value of $\varepsilon$ there thus belong a finite number of values of $\varDelta$ and a finite number of corresponding values of $\varpi = \frac{\lambda + \varrho \pm \sqrt{\varDelta}}{2}$, where, in addition, $\lambda + \varrho \equiv \varDelta \;(\mathrm{mod.}\,2)$. But we can also order the transformations by the values of $\varDelta$, and to every $\varDelta$ of the form $4n$ or $4n + 1$ there then belong infinitely many values of $\varpi$ contained in the form just \Pg{35:236} written down, and infinitely many values of
\[ \varepsilon = \frac{\lambda+\varrho+\sqrt{\varDelta}}{2}\cdot\frac{\lambda+\varrho-\sqrt{\varDelta}}{2} = \varpi\varpi'. \]
As an example, though seen from a somewhat different angle, I will take the values $\varDelta = -3$ and $\varDelta = -4$.

If we put $\alpha = 1$ and take $\beta$ to be a nonreal cube or fourth root of unity, so that $\beta = i$ or $\beta = \frac{-1+\sqrt{-3}}{2} = r = \frac{-1+i\sqrt{3}}{2}$, then $w = \alpha m + \beta n$ runs through all the \emph{complex integers} composed of cube or fourth roots of unity, as the case may be, and we have the functions singled out at the end of §~3. Indeed, let $w$ stand for all the complex integers (composed of cube or fourth roots of unity) and $k$ for a particular complex integer, and let $\varkappa$ stand for a complete \emph{complex} system of residues (mod. $k$), that is, a list of $\boldsymbol{N}(k) = \boldsymbol{M}(k)^2$ complex integers, no two of them congruent, to one and only one of which every complex number is congruent (mod. $k$). Then the expression
\[ kw + \varkappa \]
represents all the complex integers just as well as $w$ itself, so we can put $w \backsim kw + \varkappa$ in the double sums as well as in the infinite double product. The different values of $\varkappa$ then split the sums into $\boldsymbol{N}(k)$ partial sums and the product into $\boldsymbol{N}(k)$ partial products. The substitution $w \backsim kw + \varkappa$ gives
\begin{gather*}
w + k\gamma \backsim kw + k\gamma + \varkappa = k\left(w+\gamma+\frac{\varkappa}{k}\right), \qquad (w+k\gamma)^g \backsim k^g\left(w+\gamma+\frac{\varkappa}{k}\right)^g, \\
1 - \frac{kx}{w+k\gamma} \backsim 1 - \frac{x}{w+\gamma+\frac{\varkappa}{k}}, \quad \mathrm{hence} \\
(g, k\gamma) \backsim \frac{1}{k^g}\underset{\varkappa}{\mathrm{S}}\left(g, \gamma+\frac{\varkappa}{k}\right), \qquad f(kx, k\gamma) \backsim \boldsymbol{P}_{\varkappa} f\left(x, \gamma+\frac{\varkappa}{k}\right).
\end{gather*}
Accordingly, let
\[ \frac{1}{k}\underset{\varkappa}{\mathrm{S}}\left(1, \gamma+\frac{\varkappa}{k}\right) = (1, k\gamma) + a - bk\gamma \]
and put $\gamma \backsim \gamma + 1$ in this equation. The left side stays unchanged, while the right side, since $\delta = -1$,\footnote{The sign of $\delta$ is opposite to that of the coefficient of $i$ in $\frac{\beta}{\alpha}$, and this coefficient here is $= 1$ for the lemniscate functions and $= \frac{1}{2}\sqrt{3}$ for the functions connected with the cube roots of unity, so it is positive in both cases. Had we put $w = m - ni$ or $w = m - nr$, $w = m + nr^2$, we would have $\delta = +1$.} gains the increment $-2h\pi i - bk$, \Pg{35:237} where $h$ is the coefficient of $i$ or of $r$ in $k$, as the case may be. So we get $kb = -2h\pi i$. Next put $\gamma \backsim -\gamma$ in the equation above, and bear in mind that in general $\left(1, -\gamma + \frac{\varkappa}{k}\right) = -\left(1, \gamma - \frac{\varkappa}{k}\right)$, $(1, -k\gamma) = -(1, k\gamma)$, and that every number in the list $-\varkappa$ finds one and only one number congruent to it $(\mathrm{mod.}\,k)$ in the list $\varkappa$. Adding the equation that comes from the substitution $\gamma \backsim -\gamma$ to the original one gives $ka = -2\boldsymbol{H}\pi i$, where $\boldsymbol{H}$ is the coefficient of $i$ or of $r$ in $\frac{\mathrm{S}\varkappa}{k}$. If $k$ is not divisible by $1 + i$, or in the other case by either $1 - r$ or 2, we can choose the system of residues so that the four terms $\pm\varkappa$, $\pm i\varkappa$, or the six terms $\pm\varkappa$, $\pm r\varkappa$, $\pm r^2\varkappa$, always occur together. Then not only do we have $\boldsymbol{H} = 0$ and $a = 0$, but we also have the representation of the system of residues that is of particular importance in the theory of residues of fourth and sixth powers. When $k = 1 + i$ or $= 1 - r$, we can represent the system of residues by the two values $\varkappa = 0, 1$ or the three values $\varkappa = 0, \pm 1$, as the case may be.

Having determined $\nabla$ in this way for the substitution used here, we get by the principles of §~3:
\begin{align*}
(1, k\gamma) &= \frac{1}{k}\mathrm{S}\left(1, \gamma + \frac{\varkappa}{k}\right) + \frac{2\pi i}{k}\mathfrak{C}\left(\frac{\mathrm{S}\varkappa}{k}\right) - 2\pi i\mathfrak{C}(k)\cdot\gamma, \tag*{(\textit{C}.)}\\
(2, k\gamma) &= \frac{1}{k^2}\mathrm{S}\left(2, \gamma + \frac{\varkappa}{k}\right) + \frac{2\pi i}{k}\mathfrak{C}(k),\\
(g, k\gamma) &= \frac{1}{k^g}\mathrm{S}\left(g, \gamma + \frac{\varkappa}{k}\right),\ \text{if } g > 2 \text{,}
\end{align*}
and
\begin{gather*}
\log f(kx, k\gamma) \tag*{(\textit{D}.)}\\
= \mathrm{S}\log f\left(x, \gamma + \frac{\varkappa}{k}\right) - \left\{2\pi i\mathfrak{C}\left(\frac{\mathrm{S}\varkappa}{k}\right) - 2\pi i\mathfrak{C}(k)k\gamma\right\}x - \pi i\mathfrak{C}(k)kx^2,
\end{gather*}
where the sign $\mathrm{S}$ ranges over all values of $\varkappa$ that make up a complete system of residues $\mathrm{mod.}\,k$, and where for brevity $\mathfrak{C}$ denotes the coefficient of $i$ or of $r$ in a complex integer composed of fourth or cube roots of unity, as the case may be, so that, for example,
\begin{gather*}
\mathfrak{C}(2 + 3i) = 3,\quad \mathfrak{C}(4 + 5r) = 5,\quad \mathfrak{C}(i) = 1,\quad \mathfrak{C}(-i) = -1,\quad \mathfrak{C}(r) = 1,\\
\mathfrak{C}(r^2) = \mathfrak{C}(-1 - r) = -1 \text{.}
\end{gather*}

\leavevmode \Pg{35:238} I still want to set down the multiplication formulas with the complex multiplier $k$ for the function $\varphi(x) = \{-\gamma f(x, \gamma)\}_{\gamma=0}$ introduced at the end of §~4. In this function too we must put either $\alpha = 1$, $\beta = i$, or $\alpha = 1$, $\beta = r = \frac{-1 + i\sqrt{3}}{2}$. I will go into this in some detail, since the arithmetical applications to be made in the next section rest on it. By (\emph{D}.) we have
\begin{gather*}
f(kx, k\gamma) = e^{\boldsymbol{T}}\boldsymbol{P}f\left(x, \gamma + \frac{\varkappa}{k}\right), \tag*{($\alpha$.)}\\
\mathrm{where}\quad \boldsymbol{T} = -2\pi i\left\{\mathfrak{C}\left(\frac{\mathrm{S}\varkappa}{k}\right) - \mathfrak{C}(k)\cdot k\gamma\right\}x - \pi i\,\mathfrak{C}(k)\cdot kx^2.
\end{gather*}
In this formula ($\alpha$.) let $\varkappa$ take the value zero as well as its other $\boldsymbol{N}(k) - 1$ values, which are collectively denoted by $\varkappa'$. Take out the factor $f(x, \gamma)$ from the product on the right, multiply both sides of the formula by $-k\gamma$ and then put $\gamma = 0$ (noting that $-k\gamma f(kx, k\gamma)$ goes over into $\varphi(kx)$ and $-\gamma f(x, \gamma)$ into $\varphi(x)$). This gives
\[
\varphi(kx) = e^{\boldsymbol{T}_0}\cdot k\varphi(x)\boldsymbol{P}f\left(x, \frac{\varkappa'}{k}\right). \tag*{($\beta$.)}
\]
Now $f\left(x, \frac{\varkappa'}{k}\right) = \frac{\varphi\left(x - \frac{\varkappa'}{k}\right)}{\varphi\left(\frac{-\varkappa'}{k}\right)}$, and if we also put $\varkappa' \backsim -\varkappa'$, as we may, we get
\[
\varphi(kx) = e^{\boldsymbol{U}}\cdot k\boldsymbol{P}\varphi\left(x + \frac{\varkappa}{k}\right) : \boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right), \tag*{($\gamma$.)}
\]
where $\boldsymbol{U} = 2\pi i\,\mathfrak{C}\left(\frac{\mathrm{S}\varkappa'}{k}\right)x - \pi i\,\mathfrak{C}(k)\cdot kx^2$.

Take any real integer $t$, of which for the moment we require only that it not be divisible by $k$, or rather by $\boldsymbol{N}(k)$; later this real integer $t$ will be subject to other restrictions. If in ($\gamma$.) we put $x \backsim tx$ and $\varkappa \backsim t\varkappa$, $\varkappa' \backsim t\varkappa'$, we have $\boldsymbol{U} \backsim t^2\boldsymbol{U}$, for since $t$ is real, $\mathfrak{C}\left(\frac{t\mathrm{S}\varkappa'}{k}\right) = t\,\mathfrak{C}\left(\frac{\mathrm{S}\varkappa'}{k}\right)$. If we introduce the new function $\boldsymbol{F}(x) = \varphi(tx)$, then $\varphi(kx) \backsim \varphi(ktx) = \boldsymbol{F}(kx)$, $\varphi\left(x + \frac{\varkappa}{k}\right) \backsim \varphi\left(tx + \frac{t\varkappa}{k}\right) = \boldsymbol{F}\left(x + \frac{\varkappa}{k}\right)$, $\varphi\left(\frac{\varkappa'}{k}\right) \backsim \varphi\left(\frac{t\varkappa'}{k}\right) = \boldsymbol{F}\left(\frac{\varkappa'}{k}\right)$, so we get
\[
\boldsymbol{F}(kx) = e^{t^2\pdot\boldsymbol{U}}k\cdot\boldsymbol{P}\boldsymbol{F}\left(x + \frac{\varkappa}{k}\right) : \boldsymbol{P}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right). \tag*{($\delta$.)}
\]
\Pg{35:239} We will soon see what we gain by introducing the arbitrary real integer $t$.

Let $l$ be another complex integer relatively prime to $k$; let $\lambda$ be the general term of a complete system of residues (mod. $l$) that contains zero, and $\lambda'$ the general term of a reduced system of residues (mod. $l$), that is, let $\lambda'$ represent the list of $\boldsymbol{N}(l) - 1$ numbers left when we exclude zero from the $\boldsymbol{N}(l)$ numbers $\lambda$. Put $x \backsim x + \frac{\lambda}{l}$ in ($\gamma$.) and multiply over the $\boldsymbol{N}(l)$ values of $\lambda$. We get
\[ \boldsymbol{P}_\lambda \varphi\left(kx + \frac{k\lambda}{l}\right) = e^{\mathrm{S}\boldsymbol{U}} k^{\boldsymbol{N}(l)} \boldsymbol{P}_\lambda \boldsymbol{P}_\varkappa \varphi\left(x + \frac{\lambda}{l} + \frac{\varkappa}{k}\right) : \left\{\boldsymbol{P}_{\varkappa'} \varphi\left(\frac{\varkappa'}{k}\right)\right\}^{\boldsymbol{N}(l)}, \]
where $\mathrm{S}\boldsymbol{U} = 2\pi i \mathfrak{C}\left(\frac{\mathrm{S}\varkappa'}{k}\right) \mathrm{S}\left(x + \frac{\lambda}{l}\right) - \pi i \mathfrak{C}(k) \cdot k \mathrm{S}\left(x + \frac{\lambda}{l}\right)^2$. Now if we apply formula ($\gamma$.) to the complex number $l$, at the same time putting $x \backsim kx$ and using $k\lambda$ to represent the system of residues (mod. $l$), we have
\begin{gather*}
\varphi(klx) = e^{\boldsymbol{V}'} l \boldsymbol{P}_\lambda \varphi\left(kx + \frac{k\lambda}{l}\right) : \boldsymbol{P}_{\lambda'} \varphi\left(\frac{k\lambda'}{l}\right), \\
\mathrm{where}\quad \boldsymbol{V}' = 2\pi i \mathfrak{C}\left(\frac{k\mathrm{S}\lambda'}{l}\right) kx - \pi i \mathfrak{C}(l) \cdot lk^2 x^2,
\end{gather*}
so by substitution we get
\[ \varphi(klx) = e^{\boldsymbol{V}' + \mathrm{S}\boldsymbol{U}} \cdot lk^{\boldsymbol{N}(l)} \frac{\boldsymbol{P}_\lambda \boldsymbol{P}_\varkappa \varphi\left(x + \frac{\lambda}{l} + \frac{\varkappa}{k}\right)}{\boldsymbol{P}_{\varkappa'} \varphi\left(\frac{\varkappa'}{k}\right)^{\boldsymbol{N}(l)} \cdot \boldsymbol{P}_{\lambda'} \varphi\left(\frac{k\lambda'}{l}\right)}. \]
Now interchange $k$ and $l$, and hence $\varkappa$ and $\lambda$, divide the resulting formula by the original, and after dividing set $x$, which then occurs only in the exponential, $= 0$. This gives
\[ e^{\mathrm{S}\boldsymbol{U}_0} k^{\boldsymbol{N}(l)-1} \boldsymbol{P}_{\lambda'} \varphi\left(\frac{\lambda'}{l}\right)^{\boldsymbol{N}(k)} \boldsymbol{P}_{\varkappa'} \varphi\left(\frac{l\varkappa'}{k}\right) = e^{\mathrm{S}\boldsymbol{V}_0} l^{\boldsymbol{N}(k)-1} \boldsymbol{P}_{\varkappa'} \varphi\left(\frac{\varkappa'}{k}\right)^{\boldsymbol{N}(l)} \boldsymbol{P}_{\lambda'} \varphi\left(\frac{k\lambda'}{l}\right), \tag*{($\varepsilon$.)} \]
where
\begin{gather*}
\mathrm{S}\boldsymbol{U}_0 = 2\pi i \mathfrak{C}\left(\frac{\mathrm{S}\varkappa}{k}\right) \mathrm{S}\left(\frac{\lambda}{l}\right) - \pi i \mathfrak{C}(k) k \mathrm{S}\left(\frac{\lambda^2}{l^2}\right), \\
\mathrm{S}\boldsymbol{V}_0 = 2\pi i \mathfrak{C}\left(\frac{\mathrm{S}\lambda}{l}\right) \mathrm{S}\left(\frac{\varkappa}{k}\right) - \pi i \mathfrak{C}(l) l \mathrm{S}\left(\frac{\varkappa^2}{k^2}\right) \text{.}
\end{gather*}
For the applications I have in mind, it is enough to take, in the theory of complex numbers composed of fourth roots of unity, a $k$ not divisible by $1 + i$, and in the theory of complex numbers composed of cube roots of unity \Pg{35:240}, a number divisible by neither $1 - r$ nor 2. In this case, as already noted, we can choose the system of residues $\varkappa'$ so that it splits into four or six parts, as the case may be, that arise from one another by multiplication by complex units; that is, the lists with general terms $\pm\varkappa$, $\pm i\varkappa$, or $\pm\varkappa$, $\pm r\varkappa$, $\pm r^2\varkappa$, coincide with the list whose general term is $\varkappa$. Under this assumption $\mathrm{S}\varkappa = 0$ and $\mathrm{S}\varkappa^2 = 0$, which simplifies the expressions $\mathrm{S}\boldsymbol{U}_0$ and $\mathrm{S}\boldsymbol{V}_0$: we have $\mathrm{S}\boldsymbol{U}_0 = -\pi i\mathfrak{C}(k)k\mathrm{S}\left(\frac{\lambda^2}{l^2}\right)$ and $\mathrm{S}\boldsymbol{V}_0 = 0$. Now put $\varkappa \backsim t\varkappa$ to introduce the function $\boldsymbol{F}$ into ($\varepsilon$.). We then have $\varphi\left(\frac{\varkappa'}{k}\right) \backsim \boldsymbol{F}\left(\frac{\varkappa'}{k}\right)$, $\varphi\left(\frac{l\varkappa'}{k}\right) \backsim \boldsymbol{F}\left(\frac{l\varkappa'}{k}\right)$, and thus we get
\[
\tag*{($\varepsilon'$.)}
e^{\mathrm{S}\boldsymbol{U}_0} k^{\boldsymbol{N}(l)-1}\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right)^{\boldsymbol{N}(k)}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{l\varkappa'}{k}\right) = l^{\boldsymbol{N}(k)-1}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)^{\boldsymbol{N}(l)}\boldsymbol{P}_{\lambda'}\varphi\left(\frac{k\lambda'}{l}\right).
\]

We must give the product $\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{l\varkappa'}{k}\right)$ a simpler form. Let $t$ be \emph{even}. Given what we have stipulated about the complex number $k$, this assumption does not prevent $t$ from being relatively prime to $k$. Like $\varkappa'$, $l\varkappa'$ runs through a reduced system of residues (mod. $k$), and every number in the list whose general term is $l\varkappa'$ finds a number congruent to it in the list whose general term is $\varkappa'$. That product can therefore be reduced very simply to the product $\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)$. By (XI.) in §~4 we have in general
\[
\varphi(x + g\alpha + h\beta) = (-1)^{g+h}e^{\delta\frac{h^2\beta + 2hx}{\alpha}\pi i}\varphi(x)\Sic{244}.
\]
So if $\alpha = 1$, $\beta = i$ or $= r$, and $t$ is \emph{even}, we have
\[
\varphi(tx + tg + th\beta) = e^{-t^2(h^2\beta + 2hx)\pi i}\varphi(tx),
\]
hence
\[
\tag*{($\zeta$.)}
\boldsymbol{F}(x + g + h\beta) = e^{\mathfrak{w}t^2}\boldsymbol{F}(x),
\]
where $\mathfrak{w}$ is \emph{independent of $t$}. This gives
\[
\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{l\varkappa'}{k}\right) = e^{\mathfrak{w}t^2}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right),
\]
where $\mathfrak{w}$ is again independent of $t$; that is all we need to know for the applications that follow. The value itself is easy to give. Subtract from every term in the list $\frac{l\varkappa'}{k}$ the corresponding term in the list $\frac{\varkappa'}{k}$, which gives a difference of the form $g + h\beta$, where $g$ and $h$ are real integers. If we denote by $h$ the general term of the coefficients \Pg{35:241}of $\beta$ ($=i$ or $=r$, as the case may be) in these differences, we have
\[
\mathfrak{w} = -(\mathrm{S}h^2\cdot\beta + 2\mathrm{S}h\cdot x)\pi i.
\]
Here I will always use $\mathfrak{w}$ for an expression whose value we need not go into beyond making sure that it is independent of $t$. With this, ($\varepsilon'$.) gives
\[
\tag*{($\varepsilon''$.)}
e^{\mathrm{S}\boldsymbol{U}_0} e^{\mathfrak{w}t^2} k^{\boldsymbol{N}(l)-1} \boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right)^{\boldsymbol{N}(k)} = l^{\boldsymbol{N}(k)-1}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)^{\boldsymbol{N}(l)-1}\boldsymbol{P}_{\lambda'}\varphi\left(\frac{k\lambda'}{l}\right).
\]
Finally, we can simplify this formula further by reducing $\boldsymbol{P}_{\lambda'}\varphi\left(\frac{k\lambda'}{l}\right)$ to $\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right)$. Denote by $l(g+h\beta)$ the general term of the differences we get by subtracting from each term of the list $k\lambda'$ the term of the list $\lambda'$ congruent to it. Then (XI.) in §~4 gives
\[
\boldsymbol{P}_{\lambda'}\varphi\left(\frac{k\lambda'}{l}\right) = (-1)^{\mathrm{S}g+\mathrm{S}h}\, e^{-\left\{\mathrm{S}h^2\beta+2\mathrm{S}\left(\frac{h\lambda'}{l}\right)\right\}\pi i}\,\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right) = \boldsymbol{G}\cdot\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right),
\]
and consequently
\[
\tag*{($\eta$.)}
e^{\mathrm{S}\boldsymbol{U}_0} e^{\mathfrak{w}t^2} k^{\boldsymbol{N}(l)-1}\boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right)^{\boldsymbol{N}(k)-1} = \boldsymbol{G}\cdot l^{\boldsymbol{N}(k)-1}\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)^{\mathrm{N}(l)-1}.
\]
To find from this the value of the product $\boldsymbol{P}_{\varkappa'}\boldsymbol{F}\left(\frac{\varkappa'}{k}\right)$, on which everything depends, put for $l$ the particular values $1+i$, $1-r$, and $2$, taking the last number 2 as a complex prime composed of cube roots of unity. If $l=1+i$, then $\lambda'$ takes only the one value $\lambda'=1$, and since $k\equiv 1\;(\mathrm{mod.}\,1+i)$, on putting $k=a+bi$ we get $g+hi=\frac{a+bi-1}{1+i}$, $g=\frac{a+b-1}{2}$, $h=\frac{b-a+1}{2}$, hence $(-1)^{g+h}=(-1)^{b}$. The exponent of the exponential in $\boldsymbol{G}$ becomes $-\left\{h^2 i+2\,\frac{h}{1+i}\right\}\pi i = -\{h^2 i+(1-i)h\}\pi i$; the imaginary component of this exponent is $-h\pi i$, and when we leave out its real part we are leaving out a \emph{real and positive} factor of $\boldsymbol{G}$, which I denote by $\mathfrak{p}$. So we get
\[
\boldsymbol{G} = \mathfrak{p}(-1)^{g+h}e^{-h\pi i} = \mathfrak{p}(-1)^{g+2h} = \mathfrak{p}(-1)^{\frac{a+b-1}{2}}.
\]
Further,
\[
\mathrm{S}\boldsymbol{U}_0 = -\pi i\,\mathfrak{C}(k)k\cdot\frac{1}{2i} = -\frac{\pi}{2}\cdot b(a+bi),
\]
whose imaginary component is $-\frac{b^2\pi i}{2}$, so
\[
e^{\mathrm{S}\boldsymbol{U}_0} = \mathfrak{p}e^{-\frac{b^2\pi i}{2}} = \mathfrak{p}\cdot(-i)^{b^2}.
\]
\Pg{35:242} If we take $b$ even, then $b^2 \equiv 0 \;(\mathrm{mod.}\,4)$, $e^{\mathrm{S}\boldsymbol{U}_0} = \mathfrak{p}$, and if we also put $a + b \equiv 1 \;(\mathrm{mod.}\,4)$, so that $k$ is primary in the sense of \emph{Gauss}, then we also have $\boldsymbol{G} = \mathfrak{p}$. So by $(\eta.)$, since $\boldsymbol{N}(l) = 2$, we have for a primary value of $k$:
\[ \boldsymbol{P}_{\varkappa'} \boldsymbol{F}\left(\frac{\varkappa'}{k}\right) = \mathfrak{p}\cdot e^{\mathfrak{w} t^2} k\, \varphi\left(\frac{1}{1+i}\right)^{\boldsymbol{N}(k)-1} : (1+i)^{\boldsymbol{N}(k)-1}. \tag*{$(\vartheta_1.)$} \]

For $l = 1 - r$, $\boldsymbol{N}(l) = 3$, $\lambda'$ takes the two values $\pm 1$. We can always take $k \equiv +1 \;(\mathrm{mod.}\,1 - r)$, for one of the two numbers $\pm k$ is sure to satisfy this condition. Then $k\lambda' \equiv \lambda' \;(\mathrm{mod.}\,1 - r)$, namely $\pm k \equiv \pm 1 \;(\mathrm{mod.}\,1 - r)$; $g$ and $h$ each take two opposite values, so that $\mathrm{S}g = 0$, $\mathrm{S}h = 0$. The exponent of the exponential that occurs in $\boldsymbol{G}$, which I will denote by $\boldsymbol{W}$, is
\[ \boldsymbol{W} = -\pi i \left\{ \mathrm{S}h^2 r + 2\,\mathrm{S}\left(\frac{h\lambda'}{1 - r}\right) \right\}. \]

Put $k - 1 = (1 - r)(g + hr)$. Then in the sum $h^2$ takes the two values $h^2$, $h^2$, and $h\lambda'$ the two values $h$, $h$, because $\lambda' = +1$ corresponds to $+h$ and $\lambda' = -1$ to $-h$. Now if we allow ourselves to drop all real components in the exponent, we get $\boldsymbol{W} = -\pi i \{-h^2 + 2h\}$, because the real part of $r$ is $= -\frac{1}{2}$, that of $\frac{2}{1 - r}$ is $= 1$, and the imaginary parts in the parentheses can be dropped. If we also leave out the integer multiples of $2\pi i$, we get $\boldsymbol{W} = h^2 \pi i = h\pi i$, hence $\boldsymbol{G} = \mathfrak{p}(-1)^h$; and if we put $k = a + br$, then $g + hr = \frac{1}{3}(a - 1 + br)(1 - r^2)$, so $3g = 2a - b - 2$, $3h = a + b - 1$ and $\boldsymbol{G} = \mathfrak{p}(-1)^{a+b-1}$. We find the same thing when $k \equiv -1 \;(\mathrm{mod.}\,1 - r)$. Further, $\mathrm{S}\boldsymbol{U}_0 = \frac{2\pi i}{3} b(ar^2 + b)$, and its imaginary component is $\frac{\pi i}{3} b(2b - a)$, so $e^{\mathrm{S}\boldsymbol{U}_0} = \mathfrak{p}(-1)^{ab} r^{b(a+b)}$. Combining $ab$ with $a + b - 1$ in $\boldsymbol{G}$ gives $(a - 1)(b - 1)$, which is \emph{even}, since $a$ and $b$ are not to be both even. So we get
\[ \boldsymbol{P}_{\varkappa'} \boldsymbol{F}\left(\frac{\varkappa'}{k}\right)^2 = \mathfrak{p}\, e^{\mathfrak{w} t^2} r^{b(a+b)} k^2 \boldsymbol{P}_{\lambda'} \varphi\left(\frac{\lambda'}{1 - r}\right)^{\boldsymbol{N}(k)-1} : (1 - r)^{\boldsymbol{N}(k)-1}. \tag*{$(\vartheta_2.)$} \]

Finally, if we put $l = 2$ and make similar calculations, we get a formula for determining the third power of the product on the left in $(\vartheta_2.)$. Dividing this by $(\vartheta_2.)$ gives the first power of that product for the case of complex numbers composed of cube roots of unity.

\EISrule

\leavevmode \Pg{35:243} These investigations can be made still easier to follow in the way that follows, and we see at the same time how few considerations are needed to set out in full the proofs of the reciprocity laws for residues of fourth and sixth powers given in the following sections.

If $\alpha = 1$, $\beta = i$ or $= r$, so that $\delta = -1$, and $w$ represents all complex integers of the form $m + n\beta$, and if, further, $k$ is a complex integer $a + b\beta$, $\varkappa$ a complete, and $\varkappa'$ a reduced complex system of residues mod. $k$, then $kw + \varkappa$ also represents all the complex integers and can be substituted for $w$ in the infinite double product $f(x, \gamma)$, which then splits into a product of $\boldsymbol{N}(k)$ double products $f\left(\frac{x}{k}, \frac{\gamma + \varkappa}{k}\right)$. The change in $\log f(x, \gamma)$ is $= -\nabla(1, \gamma)x - \frac{1}{2}\nabla(2, \gamma)x^2$; $\nabla(2, \gamma)$ equals the coefficient of $\gamma$ in $\nabla(1, \gamma)$ with the opposite sign. We already know that $\nabla(1, \gamma)$ is linear in $\gamma$; to find it, put first $\gamma \backsim \gamma + k$ and then $\gamma \backsim -\gamma$ in the formula $\frac{1}{k}\mathrm{S}\left(1, \frac{\gamma + \varkappa}{k}\right) = (1, \gamma) + \nabla(1, \gamma)$ and take into account the improper periodicity of $(1, \gamma)$, by which $(1, \gamma + g + h\beta) = (1, \gamma) - 2h\pi i$. In this way we find
\begin{gather*}
\nabla(1, \gamma) = \frac{-2\pi i}{k}\left(\mathfrak{C}\,\mathrm{S}\left(\frac{\varkappa}{k}\right) - \mathfrak{C}(k)\gamma\right), \qquad \nabla(2, \gamma) = \frac{-2\pi i}{k}\mathfrak{C}(k), \\
\nabla \log f(x, \gamma) = \frac{2\pi i}{k}\left(\left(\mathfrak{C}\,\mathrm{S}\,\frac{\varkappa}{k} - \mathfrak{C}k \cdot \gamma\right)x + \frac{1}{2}\mathfrak{C}k \cdot x^2\right), \\
\boldsymbol{P}_{\varkappa} f\left(\frac{x}{k}, \frac{\gamma + \varkappa}{k}\right) = e^{\nabla \log f(x, \gamma)} f(x, \gamma), \qquad \boldsymbol{P}_{\varkappa} f\left(x, \gamma + \frac{\varkappa}{k}\right) = e^{\nabla \log f(kx, k\gamma)} f(kx, k\gamma).
\end{gather*}
Multiply this last equation on both sides by $-k\gamma$, take the $\boldsymbol{N}(k)$ numbers $\varkappa$ to consist of zero and the $\boldsymbol{N}(k) - 1$ numbers $\varkappa'$, and finally put $\gamma = 0$ and $x \backsim -x$, taking into account the relations $-\gamma f(x, \gamma) = \varphi(x)$, $f\left(x, \frac{\varkappa'}{k}\right) = \dfrac{\varphi\left(\frac{\varkappa'}{k} - x\right)}{\varphi\left(\frac{\varkappa'}{k}\right)}$, $-k\gamma f(kx, k\gamma) = \varphi(kx)$, $\varphi(-x) = -\varphi(x)$, which follow directly from the definition of the infinite double products. This gives
\[
e^{\nabla \log f(-kx, 0)} \varphi(kx) = \frac{k\boldsymbol{P}\varphi\left(x + \frac{\varkappa}{k}\right)}{\boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right)}, \tag*{(1.)}
\]
where $\nabla \log f(-kx, 0) = 2\pi i\left(-\mathfrak{C}\,\mathrm{S}\left(\frac{\varkappa}{k}\right)x + \frac{1}{2}\mathfrak{C}(k) \cdot kx^2\right)$.

\leavevmode \Pg{35:244} Let $l$ be a second complex integer that has no common divisor with $k$; let $\lambda$ be a complete, and $\lambda'$ a reduced system of residues (mod. $l$). Further, let $\boldsymbol{N}(k) = p$, $\boldsymbol{N}(l) = q$, and for brevity write the products as follows:
\begin{gather*}
\boldsymbol{P}_{\varkappa'}\varphi\left(\frac{\varkappa'}{k}\right) = \psi(k), \qquad \boldsymbol{P}_{\lambda'}\varphi\left(\frac{\lambda'}{l}\right) = \psi(l), \\
\boldsymbol{P}_{\lambda}\varphi\left(kx + \frac{k\lambda}{l}\right) = \boldsymbol{A}, \quad \boldsymbol{P}_{\lambda}\varphi\left(kx + \frac{\lambda}{l}\right) = \boldsymbol{B}, \quad \boldsymbol{P}_{\varkappa}\boldsymbol{P}_{\lambda}\varphi\left(x + \frac{\varkappa}{k} + \frac{\lambda}{l}\right) = \boldsymbol{C}.
\end{gather*}

Since the multiples $k\lambda'$, when divided by the modulus $l$, have their residues, all distinct, in the list $\lambda'$, let
\[ k\lambda' \equiv \lambda_1 \;(\mathrm{mod.}\,l) \quad \mathrm{and} \quad k\lambda' = \lambda_1 + (\nu_0 + \nu\beta)l, \]
where $\lambda_1$ is among the $\lambda'$, and the $\lambda_1$ together are exactly the $\lambda'$, though in a different order. Likewise, since the multiples $l\varkappa'$ have their residues (mod. $k$) among the $\varkappa'$, and these residues exhaust the $\varkappa'$, let
\[ l\varkappa' \equiv \varkappa_1 \;(\mathrm{mod.}\,k) \quad \mathrm{and} \quad l\varkappa' = \varkappa_1 + (\mu_0 + \mu\beta)k, \]
where the $\varkappa_1$ together are exactly the $\varkappa'$, though in a different order. Since we now have $\frac{k\lambda'}{l} = \frac{\lambda_1}{l} + \nu_0 + \nu\beta$, the improper periodicity of $\varphi$ gives
\[ \varphi\left(kx + \frac{k\lambda'}{l}\right) = (-1)^{\nu_0 + \nu} e^{-2\pi i\left(\frac{1}{2}\nu^2\beta + \frac{\nu\lambda_1}{l} + \nu kx\right)}\varphi\left(kx + \frac{\lambda_1}{l}\right). \]
Give $\lambda$ all its $q$ values, and take the corresponding values of $\lambda_1$, $\nu_0$ and $\nu$ each time. Since the $\lambda_1$ together are exactly the $\lambda'$, we get
\[ \boldsymbol{A} = e^{2\pi i\pdot \boldsymbol{V}}\boldsymbol{B}, \quad \mathrm{where} \quad \boldsymbol{V} = \frac{1}{2}\mathrm{S}\nu_0 + \frac{1}{2}\mathrm{S}\nu - \frac{1}{2}\mathrm{S}\nu^2\beta - \frac{\mathrm{S}(\nu\lambda_1)}{l} - \mathrm{S}\nu\cdot kx. \]
From (1.), if we put $x \backsim x + \frac{\lambda}{l}$ and multiply over all values of $\lambda$, we get
\[ e^{2\pi i\pdot \boldsymbol{W}}\cdot \boldsymbol{A} = \frac{k^q}{\psi(k)^q}\boldsymbol{C}, \]
where $\boldsymbol{W} = -\mathfrak{C}\mathrm{S}\left(\frac{\varkappa}{k}\right)\cdot\mathrm{S}\left(x + \frac{\lambda}{l}\right) + \frac{1}{2}\mathfrak{C}(k)k\mathrm{S}\left(x + \frac{\lambda}{l}\right)^2$. Finally, from (1.), if we put $k \backsim l$, hence also $\varkappa \backsim \lambda$, $\varkappa' \backsim \lambda'$, and in addition $x \backsim kx$, we get
\[ e^{2\pi i\pdot \boldsymbol{Z}}\varphi(klx) = \frac{l}{\psi(l)}\boldsymbol{B}, \quad \mathrm{where} \quad \boldsymbol{Z} = -\mathfrak{C}\mathrm{S}\left(\frac{\lambda}{l}\right)kx + \frac{1}{2}\mathfrak{C}(l)lk^2x^2; \]
\Pg{35:245} and combining these three formulas, $\boldsymbol{A} = e^{2\pi i\pdot \boldsymbol{V}}\boldsymbol{B}$, $e^{2\pi i\pdot \boldsymbol{W}}\boldsymbol{A} = \frac{k^q}{\psi(k)^q}\boldsymbol{C}$ and $e^{2\pi i\pdot \boldsymbol{Z}}\varphi(klx) = \frac{l}{\psi(l)}\boldsymbol{B}$, gives
\[ \frac{\varphi(klx)}{\boldsymbol{C}} = \frac{l}{\psi(l)}\cdot\frac{k^q}{\psi(k)^q}e^{2\pi i(-\boldsymbol{V}-\boldsymbol{W}-\boldsymbol{Z})}. \]
The left side of this equation stays unchanged when we interchange $k$ and $l$; so the right side must too. To begin with, then, the coefficients of $x$ and $x^2$ in $-\boldsymbol{V}-\boldsymbol{W}-\boldsymbol{Z}$ must stay unchanged under the interchange of $k$ and $l$, as is also easy to check a posteriori. Next set the constant term in $-\boldsymbol{V}-\boldsymbol{W}-\boldsymbol{Z}$, which is of a purely arithmetical form, $= [l; k]$, namely
\[ [l; k] = \mathfrak{C}\mathrm{S}\left(\frac{\varkappa}{k}\right)\cdot\mathrm{S}\left(\frac{\lambda}{l}\right) - \frac{1}{2}\mathfrak{C}(k)k\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) - \frac{1}{2}\mathrm{S}\nu_0 - \frac{1}{2}\mathrm{S}\nu + \frac{1}{2}\mathrm{S}\nu^2\beta + \frac{\mathrm{S}(\nu\lambda_1)}{l}, \]
and similarly
\[ [k; l] = \mathfrak{C}\mathrm{S}\left(\frac{\lambda}{l}\right)\cdot\mathrm{S}\left(\frac{\varkappa}{k}\right) - \frac{1}{2}\mathfrak{C}(l)l\mathrm{S}\left(\frac{\varkappa^2}{k^2}\right) - \frac{1}{2}\mathrm{S}\mu_0 - \frac{1}{2}\mathrm{S}\mu + \frac{1}{2}\mathrm{S}\mu^2\beta + \frac{\mathrm{S}(\mu\varkappa_1)}{k}. \]
We then get from the equation above, by interchanging $k$ and $l$:
\begin{gather*}
\frac{l}{\psi(l)}\cdot\frac{k^q}{\psi(k)^q}e^{2\pi i\pdot [l;\, k]} = \frac{k}{\psi(k)}\cdot\frac{l^p}{\psi(l)^p}e^{2\pi i\pdot [k;\, l]}, \quad \text{hence} \\
\frac{k^{q-1}}{\psi(k)^{q-1}} = e^{2\pi i[k;\, l]}e^{-2\pi i[l;\, k]}\frac{l^{p-1}}{\psi(l)^{p-1}}. \tag*{(2.)}
\end{gather*}
This equation lets us find the $(q - 1)$th power of $\frac{k}{\psi(k)}$ for infinitely many values of $q - 1$ by giving $l$ particular values. But since an expression for $\frac{k}{\psi(k)}$ in radicals, especially in radicals whose indices are divisible by 2 or 3, is quite useless for the application that follows, we must find a value of $l$, or combine values of $l$, that allow us to express $\frac{k}{\psi(k)}$ in rational and unambiguous form. When $\beta = i$, $l = 1 + i$ is a value for which we get $q - 1 = 1$ at once. When $\beta = r$, we have the two values $l = 1 - r$ and $l = 2$, for which $q - 1 = 2$ and $q - 1 = 3$, respectively, and we get the second and third powers of this often-mentioned quotient, and by combining them (by division), its first power.

\leavevmode \Pg{35:246} The expressions $[l; k]$ and $[k; l]$ simplify for particular forms we can give the systems of residues. First, if along with every $\varkappa$ its opposite value $-\varkappa$ occurs in the system of residues $(\mathrm{mod.}\,k)$, then $\mathrm{S}\varkappa = 0$, and since $\varkappa \backsim -\varkappa$ yields $\mu_0 \backsim -\mu_0$, $\mu \backsim -\mu$, we also have $\mathrm{S}\mu_0 = 0$, $\mathrm{S}\mu = 0$. Further, if for $\beta = r$ the terms $\varkappa$, $r\varkappa$, $r^2\varkappa$ always occur together, we again have $\mathrm{S}\varkappa = 0$, and also $\mathrm{S}\varkappa^2 = 0$. Under this assumption, three values of $\mu_0 + \mu r$ always go together, such as $\mu_0 + \mu r$, $-\mu + (\mu_0 - \mu) r$, $(\mu - \mu_0) - \mu_0 r$, whose sum vanishes, so we have $\mathrm{S}\mu_0 = 0$, $\mathrm{S}\mu = 0$. Finally, if for $\beta = i$ the four values $\pm\varkappa$, $\pm i\varkappa$ of $\varkappa$ always occur together, then $\mathrm{S}\varkappa = 0$, $\mathrm{S}\varkappa^2 = 0$, $\mathrm{S}\mu_0 = 0$, $\mathrm{S}\mu = 0$. So suppose that the system of residues $\mathrm{mod.}\,k$ is constructed so that for $\beta = i$ the four associated residues $\pm\varkappa$, $\pm i\varkappa$, and for $\beta = r$ the six associated residues $\pm\varkappa$, $\pm r\varkappa$, $\pm r^2\varkappa$, always occur together whenever $\varkappa$ occurs. We might call this construction, by the way, partitioning the system of residues into its four or six \emph{associated} parts. Then $[l; k]$ and $[k; l]$ take the following simpler form:
\begin{align*}
[l; k] &= -\tfrac{1}{2}\mathfrak{C}(k)k\,\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) - \tfrac{1}{2}\mathrm{S}\nu_0 - \tfrac{1}{2}\mathrm{S}\nu + \tfrac{1}{2}\mathrm{S}\nu^2\cdot\beta + \frac{\mathrm{S}(\nu\lambda_1)}{l},\\
[k; l] &= \tfrac{1}{2}\mathrm{S}\mu^2\cdot\beta + \frac{\mathrm{S}(\mu\varkappa_1)}{k}.
\end{align*}
This assumption rules out the cases in which $k$ is divisible by $1 + i$ for $\beta = i$, or by $1 - r$ or 2 for $\beta = r$. Notice (this is especially important for what follows) that in this form $[k; l] \backsim t^2[k; l]$ when we put $\varkappa \backsim t\varkappa$, where $t$ is real and integral and is not divisible by $p$: for $\varkappa \backsim t\varkappa$ gives $\varkappa_1 \backsim t\varkappa_1$, and since $t$ is taken to be real, $\mu \backsim t\mu$, $\mu^2 \backsim t^2\mu^2$, $\mu\varkappa_1 \backsim t^2\mu\varkappa_1$, hence $\mathrm{S}\mu^2 \backsim t^2\mathrm{S}\mu^2$ and $\mathrm{S}(\mu\varkappa_1) \backsim t^2\mathrm{S}(\mu\varkappa_1)$.

I now come to the calculation of $[1 + i; k]$, $[1 - r; k]$ and $[2; k]$, which I will lay out so it is easy to follow.

\emph{First}, for $\beta = i$, $l = 1 + i$ we have $\lambda' = 1$, $\nu_0 + \nu i = \frac{k - 1}{1 + i}$, so if we put $k = a + bi$, we get $\nu_0 = \frac{a + b - 1}{2}$, $\nu = \frac{b - a + 1}{2}$; $-\frac{1}{2}\mathfrak{C}(k)k\,\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) = -\frac{1}{2}b(a + bi)\cdot\frac{1}{2i} = \frac{1}{4}(-b^2 + abi)$, $-\frac{1}{2}\mathrm{S}\nu_0 - \frac{1}{2}\mathrm{S}\nu = -\frac{1}{2}b$, $\frac{1}{2}\mathrm{S}\nu^2\beta = \frac{1}{8}(b - a + 1)^2\cdot i$, $\frac{\mathrm{S}(\nu\lambda_1)}{l} = \frac{b - a + 1}{2(1 + i)} = \frac{1}{4}(b - a + 1) - \frac{1}{4}(b - a + 1)i$, and therefore
\[ [1 + i; k] = -\tfrac{1}{4}(b^2 + b + a - 1) + \tfrac{1}{8}i(2ab + (b - a + 1)^2 - 2(b - a + 1)). \]
\Pg{35:247} Now $(b - a + 1)^2 - 2(b - a + 1) = (b - a)^2 - 1$, so the coefficient of $\frac{1}{8}i$ is $= 2ab + (b - a)^2 - 1 = a^2 + b^2 - 1 = p - 1$, and consequently
\[ [1 + i; k] = -\tfrac{1}{4}(b^2 + b + a - 1) + \tfrac{1}{8}(p - 1)i. \]

\emph{Second}, for $\beta = r$, $l = 1 - r$ we have $\lambda' = \pm 1$, so to begin with $\mathrm{S}\nu_0 = 0$, $\mathrm{S}\nu = 0$, $[1 - r; k] = -\frac{1}{2}\mathfrak{C}(k)k\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) + \frac{1}{2}\mathrm{S}\nu^2 \cdot r + \frac{\mathrm{S}\nu\lambda_1}{l}$. If we take $k \equiv 1 \;(\mathrm{mod.}\,1 - r)$ and put
\[ k = a + br,\ \frac{k - 1}{1 - r} = g + hr = \tfrac{1}{3}(a - 1 + br)(1 - r^2) = \tfrac{1}{3}(2a - b - 2) + \tfrac{1}{3}(a + b - 1)r, \]
then $\nu = \pm h$ are the two values of $\nu$, and $\lambda_1 = \lambda' = \pm 1$ are the corresponding values of $\lambda_1$. This gives $\mathrm{S}\lambda^2 = 2$, $\mathrm{S}\nu^2 = 2h^2$, $\mathrm{S}(\nu\lambda_1) = 2h$, $-\frac{1}{2}\mathrm{S}\left(\frac{\lambda^2}{l^2}\right) = \frac{-1}{(1 - r)^2} = \frac{1}{3}r^2$, $\frac{1}{2}\mathrm{S}\nu^2 \cdot r = h^2 r$, $\frac{\mathrm{S}\nu\lambda_1}{l} = \frac{2h}{1 - r} = \frac{2}{3}h(1 - r^2)$, so $[1 - r; k]$ $= \frac{1}{3}b(a + br)r^2 + h^2 r + \frac{2}{3}h(1 - r^2) = \frac{1}{3}b^2 + \frac{2}{3}h + h^2 r + \frac{1}{3}(ab - 2h)r^2 =$ $\frac{1}{3}(b^2 - ab + 4h) + (h^2 + \frac{2}{3}h - \frac{1}{3}ab)r = \frac{1}{3}(b^2 - ab + 4h) - \frac{1}{2}(h^2 + \frac{2}{3}h - \frac{1}{3}ab)$ $+ \frac{1}{2}(h^2 + \frac{2}{3}h - \frac{1}{3}ab)\sqrt{-3}$. Now $h^2 + \frac{2}{3}h = \frac{1}{9}\{(3h + 1)^2 - 1\} = \frac{1}{9}\{(a + b)^2 - 1\}$, so the coefficient of $\sqrt{-3}$ is $\frac{1}{18}\{(a + b)^2 - 3ab - 1\} = \frac{1}{18}\{a^2 - ab + b^2 - 1\}$ $= \frac{1}{18}(p - 1)$. The real part becomes
\[ \tfrac{1}{3}(b^2 + ab) - \tfrac{1}{2}\{(a + b - 1)^2 - 3ab\} - 2ab + h + 4h^2, \]
because $(a + b - 1)^2 = 9h^2$. But $(a + b - 1)^2 - 3ab = p - 2a - 2b + 1$ $= p - 1 - 6h$, and $b^2 + ab = b(a + b) = b(3h + 1)$, so the real part is $= \frac{1}{3}b - \frac{1}{2}(p - 1) + bh - 2ab + 4h + 4h^2$. Leaving out the integer $bh - 2ab + 4h + 4h^2$ does not change $e^{2\pi i[1 - r; k]}$; we may therefore simply put $[1 - r; k] = \frac{1}{3}b - \frac{1}{2}(p - 1) + \frac{1}{18}(p - 1)\sqrt{-3}$. If $k$ is not divisible by 2, the term $-\frac{1}{2}(p - 1)$ is also an integer and can be left out as well, so that we have just $[1 - r; k] = \frac{1}{3}b + \frac{1}{18}(p - 1)\sqrt{-3}$. But the more complete formula also holds for an even value of $k$.

Finally, \emph{third}, if we put $\beta = r$, $l = 2$ and give $\lambda'$ the three values $1, r, r^2$, we get $\mathrm{S}\lambda^2 = 0$, $\mathrm{S}\nu_0 = 0$, $\mathrm{S}\nu = 0$; so we have just $[2; k] = \frac{1}{2}\mathrm{S}\nu^2 \cdot r + \frac{1}{2}\mathrm{S}(\nu\lambda_1)$. Let $k \equiv 1 \;(\mathrm{mod.}\,2)$ and $\frac{k - 1}{2} = g + hr$, $g = \frac{a - 1}{2}$, $h = \frac{1}{2}b$. We then also get $\lambda_1 = \lambda' = 1, r, r^2$ and, corresponding to these values, $\nu = h, g - h, -g$, hence $\frac{1}{2}\mathrm{S}\nu^2 = g^2 - gh + h^2$, $\mathrm{S}(\nu\lambda_1) =$ $h + (g - h)r - gr^2 = g + h + (2g - h)r$, and consequently
\[ [2; k] = \tfrac{1}{2}(g + h) + \tfrac{1}{2}(2g^2 - 2gh + 2h^2 + 2g - h)r. \]
\Pg{35:248} Now $g + h = \frac{a + b - 1}{2}$, $2g^2 + 2g = 2(g + \frac{1}{2})^2 - \frac{1}{2} = \frac{1}{2}a^2 - \frac{1}{2}$, $-2gh - h = -(2g + 1)h = -\frac{1}{2}ab$, $2h^2 = \frac{1}{2}b^2$, so
\[ [2;\, k] = \tfrac{1}{2} \cdot \frac{a + b - 1}{2} + \tfrac{1}{4}(a^2 - ab + b^2 - 1)r = \tfrac{1}{2} \cdot \frac{a + b - 1}{2} + \tfrac{1}{4}(p - 1)r. \]

The three values just found,
\begin{align*}
[1 + i;\, k] &= -\tfrac{1}{4}(b^2 + b + a - 1) + \tfrac{1}{8}(p - 1)i,\\
[1 - r;\, k] &= \qquad \tfrac{1}{3}b + \tfrac{1}{18}(p - 1)\sqrt{-3},\\
[2;\, k] &= \tfrac{1}{2} \cdot \frac{a + b - 1}{2} + \tfrac{1}{4}(p - 1)r,
\end{align*}
give
\begin{gather*}
e^{2\pi i[1 + i;\, k]} = i^{-(b^2 + b + a - 1)} e^{-\frac{1}{4}\pi(p - 1)},\\
e^{2\pi i[1 - r;\, k]} = r^b e^{-\frac{1}{9}\pi(p - 1)\sqrt{3}}, \qquad e^{2\pi i[2;\, k]} = (-1)^{\frac{1}{2}(a + b - 1)} e^{\frac{1}{2}\pi(p - 1)ri}.
\end{gather*}
If we now substitute the three values of $l$ just considered, one after the other, in equation (2.), we get
\begin{gather*}
\frac{k}{\psi(k)} = i^{b^2 + b + a - 1} e^{\frac{1}{4}\pi(p - 1)} \left\{\frac{1 + i}{\psi(1 + i)}\right\}^{p - 1} \cdot e^{2\pi i[k;\, 1 + i]}, \;\; \text{if } \beta = i, \;\text{and} \tag*{(3.)}\\
\frac{k}{\psi(k)} = (-1)^{\frac{a + b - 1}{2}} r^{-b} e^{(-\frac{1}{2}\pi ri - \frac{1}{9}\pi\sqrt{3})(p - 1)} \left\{\frac{2\psi(1 - r)}{(1 - r)\psi(2)}\right\}^{p - 1} e^{2\pi i\{[k;\, 2] - [k;\, 1 - r]\}} \tag*{(4.)}
\end{gather*}
when $\beta = r$. Substitute this value of $\frac{k}{\psi(k)} = \frac{k}{\boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right)}$ in (1.), and, to combine the formulas, put $\varrho = i^{b^2 + b + a - 1}$ when $\beta = i$, $k = a + bi$, and $\varrho = (-1)^{\frac{a + b - 1}{2}} r^{-b}$ when $\beta = r$, $k = a + br$. Finally, write $tx$ for $x$ and $t\varkappa$ for $\varkappa$ in (1.). We get a formula of the following form:
\[ \boldsymbol{F}(kx) = \varrho c^{p - 1} e^{\mathfrak{w}t^2} \cdot \boldsymbol{P}_{\varkappa} \boldsymbol{F}\left(x + \frac{\varkappa}{k}\right) = \varrho c^{p - 1} e^{\mathfrak{w}t^2} \boldsymbol{F}(x) \boldsymbol{P}_{\varkappa'} \boldsymbol{F}\left(x + \frac{\varkappa'}{k}\right), \tag*{(\textit{E}.)} \]
where $\boldsymbol{F}(x) = \varphi(tx)$, $c$ is a purely numerical constant determined by (3.) and (4.), and $\mathfrak{w}$ is a value independent of $t$ and completely determined by (3.), (4.) and (1.), while the values of the complex unit $\varrho$ corresponding to the two values $\beta = i$ and $\beta = r$ have just been written down.

The following two formulas, which are included as special cases in what precedes, still need to be singled out because of their particular importance for the application in the next section. If in formula (1.) we take $k$ to be a complex unit, \Pg{35:249} which I denote by $\mathfrak{e}$, so that $\mathfrak{e} = \pm 1, \pm i$ when $\beta = i$, and $\mathfrak{e} = \pm 1, \pm r, \pm r^2$ when $\beta = r$, then $\varkappa$ has only the one value zero, there are no $\varkappa'$ at all, and if we also put $x \backsim tx$, we get
\[
\boldsymbol{F}(\mathfrak{e}x) = \mathfrak{e}\cdot e^{\mathfrak{w}t^2} \boldsymbol{F}(x), \tag*{(\textit{F}.)}
\]
where $\mathfrak{w}$ is again independent of $t$, namely $\mathfrak{w} = -\pi i \mathfrak{C}(\mathfrak{e})\cdot \mathfrak{e} x^2$, which, according to the different values of $\mathfrak{e}$, reduces either to 0 or to $\pm \pi i\cdot \mathfrak{e} x^2$. The last formula we have to state is the one used above, which coincides with formula (XI.) in §~4 and expresses the improper periodicity of the function $\varphi$. If we take $t$ to be \emph{even}, it becomes, for the function $\boldsymbol{F}$:
\[
\boldsymbol{F}(x + k) = e^{\mathfrak{w}t^2} \boldsymbol{F}(x), \tag*{(\textit{G}.)}
\]
where $k$ stands for any complex integer; $\mathfrak{w}$ depends on $x$ and on $k$, but not on $t$. So if $x$ and $y$ are any two values that differ by a complex integer, we have
\[
\boldsymbol{F}(x) = e^{\mathfrak{w}t^2} \boldsymbol{F}(y). \tag*{(\textit{G}$'$.)}
\]
But the formulas (\emph{G}.) and (\emph{G}$'$.) hold in this simple form only when $t$ is an \emph{even} number.

\Sec{7. Arithmetical applications.}{7. Arithmetical applications.}

Besides the considerations of the preceding section, these applications rest on the following very simple lemma.

``If an equation of the form $\boldsymbol{A} = \boldsymbol{B}e^{\mathfrak{w}t^2}$, in which $\boldsymbol{A}$, $\boldsymbol{B}$ and $\mathfrak{w}$ are independent of $t$, holds for all \emph{real integer} values of $t$ that are divisible by every number in a certain list of integers and are not divisible by any number in a certain other list of numbers relatively prime to 2 and to 3, then necessarily $\boldsymbol{A} = \boldsymbol{B}$ and $\mathfrak{w}t^2 = 0$ or at least a multiple of $2\pi i$; and if 3 is also in the second list of numbers, the quotient of $\boldsymbol{A}$ by $\boldsymbol{B}$ can still only be a cube root of unity.''

For since, by $e^{\mathfrak{w}t^2} = \dfrac{\boldsymbol{A}}{\boldsymbol{B}} = \boldsymbol{C}$, $e^{\mathfrak{w}t^2}$ is independent of $t$, and since the restrictions on the values of $t$ do not prevent us from taking $t$ larger than any given quantity, first of all the real part of $\mathfrak{w}$ must vanish. Otherwise $e^{\mathfrak{w}t^2}$ could be made larger or smaller than any quantity, for example $\dfrac{\boldsymbol{A}}{\boldsymbol{B}}$. The conditions to which $t$ is subject \Pg{35:250} come down to this: $t$ must be divisible by a given integer $g$ and must not be divisible by any in a list of odd primes $p, p', \EISdots{4}$. The first condition reduces the proposed equation to another of similar form, in which $\mathfrak{w} \backsim g^2\mathfrak{w}$ and $t$ can take all integer values that are divisible by neither $p$ nor $p'$ and so on. Since by assumption these primes are all odd, we may put $t = 1$ and $t = 2$, giving $e^{\mathfrak{w}} = \boldsymbol{C}$, $e^{4\mathfrak{w}} = \boldsymbol{C}$, hence $e^{3\mathfrak{w}} = 1$. So $\mathfrak{w}$ has the form $\frac{2n\pi i}{3}$, where $n$ is an integer. Now if 3 occurs in the list of primes $p, p', \EISdots{4}$, $\boldsymbol{C}$ is still always equal to a cube root of unity, namely $\boldsymbol{C} = e^{\mathfrak{w}} = e^{\frac{2n\pi i}{3}}$, $\boldsymbol{A} = e^{\frac{2n\pi i}{3}} \boldsymbol{B}$. If 3 does \emph{not} occur in that list, we can give the integer $t$ a value divisible by 3, and if we put $t = 3$, for example, we get $\boldsymbol{C} = e^{9\mathfrak{w}} = e^{6n\pi i} = 1$, hence $\boldsymbol{A} = \boldsymbol{B}$.

To bring the theory of residues of fourth and sixth powers into a single treatment, let $\vartheta = 4$ or $\vartheta = 6$, according as $\beta = i$ or $\beta = r = \frac{-1 + \sqrt{-3}}{2}$; and let $\mathfrak{e}$ in the two cases be a fourth or a sixth root of unity, so that $\mathfrak{e}^{\vartheta} = 1$. Further, let $t$ be an \emph{even} integer and put
\[ \boldsymbol{F}(x) = \EISprod_{n=-\infty}^{n=\infty} \left\{ \EISprod_{m=-\infty}^{m=\infty} \left(1 - \frac{tx}{m + n\beta}\right) \right\}, \]
where in the infinite double product we must use $tx$ in place of the meaningless factor $1 - \frac{tx}{0}$. For the rest, we will keep the notation introduced in the latter half of the preceding section.

Let $k$ and $l$ be two different complex primes, $p$ and $q$ their norms, $\varkappa$ a complete, and $\varkappa'$ a reduced system of residues $(\mathrm{mod.}\,k)$, $\lambda$ a complete, and $\lambda'$ a reduced system of residues $(\mathrm{mod.}\,l)$. Choose $k$ and $l$ so that $p - 1$ and $q - 1$ are divisible by $\vartheta$, that is, for $\beta = i$ exclude the complex prime $1 + i$, and for $\beta = r$ exclude the two complex primes $1 - r$ and 2. Put $p - 1 = \vartheta p'$, $q - 1 = \vartheta q'$. Let the two reduced systems of residues $\varkappa'$, $\lambda'$ be partitioned into their $\vartheta$ associated parts, and put $\varkappa' = \mathfrak{e}\sigma$, $\lambda' = \mathfrak{e}\tau$, where $\mathfrak{e}$ runs through its $\vartheta$\Sic{246} values while, independently of it, $\sigma$ takes its $p'$ values and $\tau$ its $q'$ values. Thus $\sigma$ is the general term of a list of $p' = \frac{p - 1}{\vartheta}$ numbers that are not only all incongruent to one another \Pg{35:251} $\mathrm{mod.}\,k$, but remain so even if we replace each by any one of its associates. The same holds for the $q'$ numbers $\tau$ with respect to $\mathrm{mod.}\,l$. The multiples $l\sigma$ find their residues $(\mathrm{mod.}\,k)$ among the $\varkappa'$; so although these residues do not always occur among the $\sigma$, they are sure to occur in one of the $\vartheta$ lists collectively denoted by $\mathfrak{e}\sigma$, and we can therefore always put
\[ l\sigma \equiv \mathfrak{e}\sigma_1 \;(\mathrm{mod.}\,k), \tag*{(1.)} \]
where each $\sigma$ is matched with one definite $\sigma_1$ from the list $\sigma$ and with one equally definite complex unit $\mathfrak{e}$. Since by congruence (1.) the two quotients $\frac{l\sigma}{k}$ and $\frac{\mathfrak{e}\sigma_1}{k}$ differ only by a complex integer, we have by $(\boldsymbol{G}'.)$ of the preceding section $\boldsymbol{F}(l\sigma:k)$\,\footnote{To make printing easier, I sometimes use the division sign : in place of the fraction bar.} $= e^{\mathfrak{w}t^2}\boldsymbol{F}(\mathfrak{e}\sigma_1:k)$, and further by $(\boldsymbol{F}.)$ we have $\boldsymbol{F}(\mathfrak{e}\sigma_1:k) = \mathfrak{e}e^{\mathfrak{w}t^2}\boldsymbol{F}(\sigma_1:k)$, hence
\[ \boldsymbol{F}(l\sigma:k) = \mathfrak{e}\cdot e^{\mathfrak{w}t^2}\cdot\boldsymbol{F}(\sigma_1:k). \tag*{(2.)} \]
Form all $p'$ congruences of the form (1.) by letting $\sigma$ take all its values and giving $\sigma_1$ and $\mathfrak{e}$ the corresponding values each time. If we multiply all these congruences, taking into account that the $\sigma_1$ together are exactly the $\sigma$, though in another order, we get
\[ l^{p'}\boldsymbol{P}(\sigma) \equiv \boldsymbol{P}(\mathfrak{e})\boldsymbol{P}(\sigma) \;(\mathrm{mod.}\,k), \]
and since $\boldsymbol{P}(\sigma)$ is not divisible by the prime $k$,
\[ l^{p'} \equiv \boldsymbol{P}(\mathfrak{e}) \;(\mathrm{mod.}\,k). \tag*{(3.)} \]
Likewise, by multiplying all equations of the form (2.), again bearing in mind that the $\sigma_1$ together are exactly the $\sigma$, we get
\begin{gather*}
\boldsymbol{P}_{\sigma}\boldsymbol{F}(l\sigma:k) = \boldsymbol{P}(\mathfrak{e})e^{\mathfrak{w}t^2}\boldsymbol{P}_{\sigma}\boldsymbol{F}(\sigma:k), \quad \text{hence} \\
\boldsymbol{P}(\mathfrak{e}) = e^{\mathfrak{w}t^2}\boldsymbol{P}_{\sigma}\left\{\frac{\boldsymbol{F}(l\sigma:k)}{\boldsymbol{F}(\sigma:k)}\right\}. \tag*{(4.)}
\end{gather*}
In each of these equations $\mathfrak{w}$ has a different value, but always one independent of $t$. By $(\boldsymbol{E}.)$ in the preceding section we now have in general $\frac{\boldsymbol{F}(lx)}{\boldsymbol{F}(x)} = \varrho'c^{q-1}e^{\mathfrak{w}t^2}\boldsymbol{P}_{\lambda'}\boldsymbol{F}\left(x + \frac{\lambda'}{l}\right)$, where $\varrho'$ depends on $l$ just as $\varrho$ there depends on $k$. So from (4.), if we give $x$ in turn all values of the form $\frac{\sigma}{k}$, we get
\[ \boldsymbol{P}(\mathfrak{e}) = e^{\mathfrak{w}t^2}\cdot\varrho'^{p'}c^{\vartheta p'q'}\boldsymbol{P}_{\sigma}\boldsymbol{P}_{\lambda'}\boldsymbol{F}\left(\frac{\sigma}{k} + \frac{\lambda'}{l}\right). \]
\Pg{35:252} The double product on the right splits into the product of $\vartheta$ partial products over $\sigma$ and $\tau$ when we divide the values of $\lambda'$ into the $\vartheta$ associated groups whose general terms are expressed either by $\tau$, $i\tau$, $-\tau$, $-i\tau$, or by $\tau$, $-r\tau$, $r^2\tau$, $-\tau$, $r\tau$, $-r^2\tau$, hence by $\mathfrak{e}\tau$. Thus the complex unit to which the power $l^{p'}\;(\mathrm{mod.}\,k)$ is congruent is determined by the formula
\[
\tag*{(5.)} e^{\mathfrak{w}t^2}\varrho'^{p'}c^{\vartheta p'q'}\boldsymbol{P}\left\{\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\boldsymbol{F}\left(\frac{\sigma}{k}+\frac{\mathfrak{e}\tau}{l}\right)\right\},
\]
in which one multiplication ranges over all $\sigma$, the second over all $\tau$, and the third over all $\vartheta$ values of the complex unit $\mathfrak{e}$. No special name has yet been introduced for the complex unit to which the power $l^{p'}\;(\mathrm{mod.}\,k)$ is congruent. \emph{Gauss} calls the exponent of this unit the \emph{character} of $l$ with respect to the modulus $k$; for brevity I will call the unit itself, as expressed by (5.), the \emph{character of $l$ relative to $k$}.

Applying exactly the same considerations to the modulus $l$ gives the character of $k$ relative to $l$ in the analogous form
\[
e^{\mathfrak{w}t^2}\varrho^{q'}c^{\vartheta p'q'}\boldsymbol{P}\left\{\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\boldsymbol{F}\left(\frac{\mathfrak{e}\sigma}{k}+\frac{\tau}{l}\right)\right\},
\]
which follows from (5.) when we interchange $k$ and $l$, and hence $\varrho'$ and $\varrho$, $p$ and $q$, $p'$ and $q'$, $\sigma$ and $\tau$; the purely numerical constant $c$ naturally stays the same. We can give this expression a slightly different form that makes it easier to compare with (5.). For $\frac{1}{\mathfrak{e}}$ runs through exactly the same values as $\mathfrak{e}$, only in another order, so we can also write
\[
\tag*{(6.)} e^{\mathfrak{w}t^2}\varrho^{q'}c^{\vartheta p'q'}\boldsymbol{P}\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\boldsymbol{F}\left(\frac{\sigma}{\mathfrak{e}k}+\frac{\tau}{l}\right)
\]
as the expression for the character of $k$ relative to $l$. It is now very easy to compare the two expressions (5.) and (6.). First, both have the factor $c^{\vartheta p'q'}$ in common. Further, the general terms of the triple products can be reduced to one another by the formula
\[
\boldsymbol{F}\left(\frac{\sigma}{k}+\frac{\mathfrak{e}\tau}{l}\right) = \mathfrak{e}\,e^{\mathfrak{w}t^2}\boldsymbol{F}\left(\frac{\sigma}{\mathfrak{e}k}+\frac{\tau}{l}\right),
\]
a new application of (\emph{F}.) in §~6. For every fixed value of $\mathfrak{e}$ the triple products contain $p'q'$ factors, exactly as many as there are combinations $\sigma$, $\tau$. And since the \Pg{35:253} product of all $\vartheta$ values of $\mathfrak{e}$ is $-1$, the product of the four units $\pm 1$, $\pm i$, as well as that of the six units $\pm 1$, $\pm r$, $\pm r^2$, actually being $-1$, the two triple products in (5.) and (6.) are in the ratio $1:(-1)^{p'q'}e^{\mathfrak{w}t^2}$, and the expressions (5.) and (6.) themselves stand in the ratio
\[ (5.):(6.) = \varrho'^{p'}:\varrho^{q'}(-1)^{p'q'}e^{\mathfrak{w}t^2}. \]

These conclusions depend essentially on the assumption that $t$ is relatively prime to $p$ and to $q$, for that is what lets us apply formula (\emph{E}.) in §~6, which was used both for the multiplier $l$ and for the multiplier $k$. Also, as already noted, $t$ must be even, because only under this condition does formula (\emph{G}.) hold. There are no other restrictions on the integer $t$.

So if we apply the lemma proved at the beginning of this section, denoting the character of $l$ relative to $k$ (5.) by $\EISleg{l}{k}$ and the character of $k$ relative to $l$ (6.) by $\EISleg{k}{l}$, we get from the equation just found,
\[ \EISleg{l}{k}:\EISleg{k}{l} = \varrho'^{p'}:\varrho^{q'}(-1)^{p'q'}e^{\mathfrak{w}t^2}, \quad \mathrm{or} \quad \varrho'^{p'}\EISleg{k}{l} = \varrho^{q'}(-1)^{p'q'}\EISleg{l}{k}e^{\mathfrak{w}t^2}, \]
by the lemma, the following equation:
\[ \varrho'^{p'}\EISleg{k}{l} = \varrho^{q'}(-1)^{p'q'}\EISleg{l}{k}, \tag*{($\odot$.)} \]
provided only that neither $p$ nor $q$ is divisible by 3. The case in which one of the two norms $p$, $q$ is divisible by 3 can arise only for complex numbers composed of fourth roots of unity, namely when one of the two primes $k$ and $l$ is 3 and its norm therefore 9. In that case the lemma does not require the two sides of ($\odot$.) to stand in the ratio $1:1$, but they still must stand in the ratio of 1 to a cube root of unity. In this particular case, however, the right and left sides of ($\odot$.) contain only fourth roots of unity and no cube roots, because $\vartheta = 4$; and since a fourth root of unity can never equal a cube root of unity unless both are $= 1$, equation ($\odot$.) holds in this case too. This equation contains the reciprocity laws for residues of fourth and sixth powers. By introducing the undetermined integer $t$, we were able to use functions that have a proper and an improper period in the proof just as if they were doubly periodic. But the proof still rests throughout on \Pg{35:254} the partition of the systems of residues into their associated parts, which we owe to \emph{Gauss}. --- A number of further considerations might be added here, especially about the particular behavior of the expressions $\mathfrak{w}$, to which I may return on another occasion.

In the formula for the reciprocity law, the value of $\varrho$, which depends on $k$ alone, and the corresponding value of $\varrho'$, which depends in just the same way on $l$, were determined in the preceding section for every $k$ not divisible by $1 + i$ when the complex numbers are composed of fourth roots of unity;\footnote{Specifically, $\varrho = i^{b^2+a+b-1}$ if $k = a + bi$.} but for $k$ composed of cube roots of unity and divisible by neither $1 - r$ nor 2, they were determined only when $k \equiv 1 \;(\mathrm{mod.}\,2 - 2r)$.\footnote{Specifically, $\varrho = (-1)^{\frac{1}{2}(a+b-1)} r^{-b}$ if $k = a + br$.} But for any $k$ and $l$ relatively prime to $2 - 2r$ we can always find complex units $\mathfrak{e}$, $\mathfrak{e}'$ such that $\mathfrak{e}k \equiv 1$, $\mathfrak{e}'l \equiv 1 \;(\mathrm{mod.}\,2 - 2r)$, so formula ($\odot$.) applies in the first instance to $\EISleg{\mathfrak{e}k}{\mathfrak{e}'l}$ and $\EISleg{\mathfrak{e}'l}{\mathfrak{e}k}$. And since $\EISleg{\mathfrak{e}k}{\mathfrak{e}'l} = \EISleg{\mathfrak{e}}{l}\EISleg{k}{l} = \mathfrak{e}^{q'}\EISleg{k}{l}$ and $\EISleg{\mathfrak{e}'l}{\mathfrak{e}k} = \EISleg{\mathfrak{e}'}{k}\EISleg{l}{k} = \mathfrak{e}'^{p'}\EISleg{l}{k}$, we also get directly the reciprocity law relating $\EISleg{k}{l}$ and $\EISleg{l}{k}$, where $k$ and $l$ are any two complex primes composed of cube roots of unity and divisible by neither $1 - r$ nor 2. For numbers composed of fourth roots of unity, \emph{Gauss}, in his ``Theorie der biquadratischen Reste'' [Theory of biquadratic residues], has already singled out one of each four associated primes as \emph{primary} in such a way that between \emph{primary} primes the reciprocity law takes its simplest form:
\[ \EISleg{l}{k} = (-1)^{p'q'}\EISleg{k}{l}. \]
For then we must have $\varrho = 1$, and hence $b^2 + a + b - 1 \equiv 0 \;(\mathrm{mod.}\,4)$; and this happens if, first, $b$ is even, which makes $b^2 \equiv 0 \;(\mathrm{mod.}\,4)$, and, second, $a + b \equiv 1 \;(\mathrm{mod.}\,4)$. No other choice is possible, since $a$ and $b$ cannot be both even or both odd. To achieve the same end, namely to simplify the reciprocity law as far as possible to the form just written down, for primes composed of cube roots of unity and for residues of sixth powers \Pg{35:255} as well, we must designate as \emph{primary}, in each group of six associated complex primes, the one prime, which always exists and occurs only once, that meets the following conditions: for $a+br$ to be \emph{primary}, we must have, first, $b\equiv 0\;(\mathrm{mod.}\,3)$ and, second,
\begin{align*}
&\text{either} & a+b &\equiv 1\;(\mathrm{mod.}\,4),\ \text{if } a \text{ is odd, } b \text{ even,}\\
&\text{or} & b &\equiv 1\;(\mathrm{mod.}\,4),\ \text{if } a \text{ is even, } b \text{ odd,}\\
&\text{or} & a &\equiv 3\;(\mathrm{mod.}\,4),\ \text{if } a \text{ and } b \text{ are both odd.}
\end{align*}
If $k$ and $l$ are primary primes in this sense, the reciprocity law for residues of sixth powers between $\EISleg{k}{l}$ and $\EISleg{l}{k}$ does indeed hold in the simple form given above. I will not dwell on the reasoning that leads to this result, since it presents not the slightest difficulty once, using the observation made above, we set out the various forms the reciprocity law can take according to the different residues of $k$ and $l$ $(\mathrm{mod.}\,2-2r)$. Since nothing prevents us from applying the criteria just laid down for primary primes to composite numbers as well, the only question left is whether the product of two primary numbers is again a primary number. The answer is yes, as one sees by doing the little calculation involved and checking separately each of the nine cases that can arise in the product of two primary numbers. We can now extend the reciprocity law to primary composite numbers at once if we take $\EISleg{k}{l}$ (when $l$ is the product of the primes $l_1\pdot l_2\pdot l_3\EISdots{3}$) to mean the product
\[
\EISleg{k}{l_1}\EISleg{k}{l_2}\EISleg{k}{l_3}\EISdots{3} = \EISleg{k}{l},
\]
whether we are dealing with biquadratic residues or with residues of sixth powers. In the former case $k$ and $l$ must be relatively prime to $1+i$, and in the latter to $2-2r$; but this last condition is already implicit when we take $k$ and $l$ to be primary. Now clearly $\frac{\boldsymbol{N}(l_1)-1}{\vartheta}+\frac{\boldsymbol{N}(l_2)-1}{\vartheta}\equiv\frac{\boldsymbol{N}(l_1 l_2)-1}{\vartheta}$\,\footnote{Let $p = \boldsymbol{N}(k) = \vartheta p'+1$, $q = \boldsymbol{N}(l) = \vartheta q'+1$. Then $pq = \boldsymbol{N}(kl) = \vartheta^2 p'q'+\vartheta(p'+q')+1$, so $\frac{\boldsymbol{N}(kl)-1}{\vartheta} = \vartheta p'q'+p'+q'\equiv p'+q'\;(\mathrm{mod.}\,\vartheta)$.} $(\mathrm{mod.}\,\vartheta)$, and hence also $(\mathrm{mod.}\,2)$, so the formula
\[
\EISleg{l}{k} = (-1)^{p'q'}\EISleg{k}{l}
\]
holds \Pg{35:256} when $k$ and $l$ are any two primary numbers, $p$ and $q$ are their norms, and $p = \vartheta p' + 1$, $q = \vartheta q' + 1$. And since the nonprimary numbers relatively prime to $1 + i$ or $2 - 2r$, as the case may be, arise from primary numbers by multiplication by complex units, the reciprocity law for nonprimary numbers follows from that for primary numbers too, although it does not have the same simplicity.

To complete the theory of residues of fourth and sixth powers, all that is missing are the theorems giving the criteria for the biquadratic character of the number $1 + i$ and for the character of the two numbers $1 - r$ and 2 for residues of sixth powers. These theorems follow very simply from the generalized reciprocity law, which shows how to express $\EISleg{l}{k}$ in terms of $\EISleg{k}{l}$ when $k$ and $l$ are any two numbers not divisible by $1 + i$ in the first case, and divisible by neither $1 - r$ nor 2 in the second. To treat the three theorems in question together, I will let $\eta$ stand for any one of the three numbers $1 + i$, $1 - r$, $2$, and $\zeta$ for one of the two numbers $1 + i$, $2 - 2r$, with $\eta = 1 + i$, $\zeta = 1 + i$ when all the numbers in question are composed of fourth roots of unity and $\vartheta = 4$, and with $\eta = 1 - r$ or $\eta = 2$ and $\zeta = 2 - 2r$ when all the numbers in question are composed of cube roots of unity and $\vartheta = 6$. Let $k$ be any complex number relatively prime to $\zeta$, and hence congruent to a complex unit $(\mathrm{mod.}\,\zeta)$. Then in every case we can find a complex unit $\mathfrak{e}$ such that $k + \mathfrak{e}$ is divisible by $\eta$ but the quotient $\frac{k + \mathfrak{e}}{\eta}$ is relatively prime to $\zeta$. Put $k + \mathfrak{e} = l\eta$, $\boldsymbol{N}(k) = p$, $\boldsymbol{N}(l) = q$. Then $k \equiv -\mathfrak{e}\;(\mathrm{mod.}\,l)$, so $\EISleg{k}{l} = \EISleg{-\mathfrak{e}}{l} = (-\mathfrak{e})^{q'}$; and $l\eta \equiv \mathfrak{e}\;(\mathrm{mod.}\,k)$, so $\EISleg{l}{k}\EISleg{\eta}{k} = \EISleg{\mathfrak{e}}{k} = \mathfrak{e}^{p'}$. Now since $l$ is relatively prime to $\zeta$, we can use the generalized reciprocity law to express $\EISleg{l}{k}$ in terms of $\EISleg{k}{l}$. Write $\EISleg{l}{k} = \varepsilon\EISleg{k}{l}$, where $\varepsilon$ is a complex unit whose exponent depends in a very simple way on the elements of $k$ and $l$; and since, by $l = \frac{k + \mathfrak{e}}{\eta}$, the elements of $l$ can be expressed directly in terms of those of $k$, that exponent is a very simple function of the elements of $k$. Since we have already found $\EISleg{k}{l} = (-\mathfrak{e})^{q'}$, we have $\EISleg{l}{k} = \varepsilon(-\mathfrak{e})^{q'}$ and $\varepsilon\cdot(-\mathfrak{e})^{q'}\EISleg{\eta}{k} = \mathfrak{e}^{p'}$, a \Pg{35:257} formula that determines $\EISleg{\eta}{k}$ completely from the elements of $k$. If we separate the various cases and carry out the little calculations they call for, there is no difficulty in stating in full the theorems that follow from this argument as supplements to the reciprocity law; I can leave that to the reader. Incidentally, the quadratic character of the number $1 - r$ and the cubic character of the number 2 can also be derived from the principles used at the beginning of this section.

\EISrule

So, as a corollary to the theory of the infinite double products considered in this paper, we have developed a detailed theory of residues of fourth and sixth powers, a theory that leaves nothing to be desired for completeness except for a few easy, purely mechanical operations still to be carried out, which present no difficulty of principle. No attentive reader can fail to see that the theory of quadratic residues for real numbers can be derived in exactly the same way, only with far less reasoning, from the theory of single products of the form
\[ \EISprod_{m=-\infty}^{m=\infty}\left(1 - \frac{x}{m + \gamma}\right); \]
and since this approach is very instructive, sheds new light on what came before, and takes up little space, I will include it here for completeness.

Take the product\Sic{249} just written as the limit (for $n = \infty$) of the product in which $m$ runs from $-n$ to $+n$, and denote it by $f(x, \gamma)$. Under the substitution $m \backsim m + 1$, one factor at infinity is added and another is dropped, and both these factors are $= 1$, so $f(x, \gamma + 1) = f(x, \gamma)$; more generally, for any integer $h$, we have
\[ f(x, \gamma + h) = f(x, \gamma). \tag*{(1.)} \]
Further, if $k$ is any integer and $\varkappa$ represents a complete system of residues $\mathrm{mod.}\,k$, the factors added at infinity under the substitution $m \backsim km + \varkappa$, like those dropped, all become $= 1$; and \Pg{35:258} since this substitution gives $x \backsim \frac{x}{k}$, $\gamma \backsim \frac{\gamma+\varkappa}{k}$, we have
\[
\tag*{(2.)} f(x, \gamma) = \boldsymbol{P}\Sic{250}_{\varkappa} f\left(\frac{x}{k}, \frac{\gamma+\varkappa}{k}\right).
\]
Finally, it is clear that
\[
\tag*{(3.)} f(x, \gamma) = f(-x, -\gamma),
\]
as we see by setting $m \backsim -m$. If $m$ is not 0, the general term of the infinite product can be written
\[
\frac{m+\gamma-x}{m+\gamma} = \left(1-\frac{x-\gamma}{m}\right):\left(1-\frac{-\gamma}{m}\right),
\]
and for $m=0$ it can be written $(x-\gamma):(-\gamma)$. Thus, if we put $\EISprod_{m=-\infty}^{m=\infty}\left(1-\frac{x}{m}\right)$, with $x$ written in place of the meaningless factor $1-\frac{x}{0}$, $=\varphi(x)$, we get
\[
\tag*{(4.)} f(x, \gamma) = \frac{\varphi(x-\gamma)}{\varphi(-\gamma)} = \frac{\varphi(\gamma-x)}{\varphi(\gamma)}.
\]
By the definition of $\varphi(x)$,
\[
\tag*{(5.)} \varphi(x) = [-\gamma f(x, \gamma)]_{\gamma=0}.
\]
If we make up the $\boldsymbol{M}(k)$ numbers $\varkappa$ from zero and $\boldsymbol{M}(k)-1$ other numbers $\varkappa'$, then from (2.), on multiplying both sides by $-\gamma = k\cdot\frac{-\gamma}{k}$ and setting $\gamma=0$, we get
\[
\tag*{(6.)} \varphi(x) = k\boldsymbol{P}\varphi\left(\frac{x+\varkappa}{k}\right):\boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right).
\]
From (1. and 4.) it follows that $\frac{\varphi(\gamma-x+h)}{\varphi(\gamma+h)} = \frac{\varphi(\gamma-x)}{\varphi(\gamma)}$, and on setting $\gamma-x \backsim x$ we get $\varphi(x+h) = \boldsymbol{C}\varphi(x)$, where $\boldsymbol{C}$ is independent of $x$. From (3.), if we multiply both sides by $-\gamma$ and then set $\gamma=0$, using (5.), we get
\[
\tag*{(7.)} \varphi(-x) = -\varphi(x);
\]
and if we now put $x = -\frac{1}{2}$ in $\varphi(x+1) = \boldsymbol{C}\varphi(x)$, we find $\varphi(\frac{1}{2}) = \boldsymbol{C}\varphi(-\frac{1}{2}) = -\boldsymbol{C}\varphi(\frac{1}{2})$, $\boldsymbol{C} = -1$, so $\varphi(x+1) = -\varphi(x)$, and therefore, in general,
\[
\tag*{(8.)} \varphi(x+h) = (-1)^h\varphi(x).
\]
For the special case $k=2$, (6.) gives
\[
\tag*{(9.)} \varphi(x) = 2\varphi\left(\frac{x}{2}\right)\varphi\left(\frac{x+1}{2}\right):\varphi(\tfrac{1}{2}).
\]
\Pg{35:259} We can put equation (6.) into a more convenient form by setting $x \backsim kx$ and denoting the constant $k:\boldsymbol{P}\varphi\left(\frac{\varkappa'}{k}\right)$ by $c$, namely
\[ \tag*{(6.)} \varphi(kx) = c\boldsymbol{P}\varphi\left(x+\frac{\varkappa}{k}\right); \]
for $k=2$, (9.) thus becomes
\[ \varphi(2x) = 2\varphi(x)\varphi(x+\tfrac{1}{2}):\varphi(\tfrac{1}{2}). \]
To find the constant $c$, proceed as follows. Make the three substitutions $x \backsim x$, $x \backsim x+\frac{1}{2}$, and $x \backsim 2x$ in (6.) in turn. This gives
\begin{gather*}
\varphi(kx) = c\boldsymbol{P}\varphi\left(x+\frac{\varkappa}{k}\right), \qquad \varphi(kx+\tfrac{1}{2}k) = c\boldsymbol{P}\varphi\left(x+\frac{\varkappa}{k}+\tfrac{1}{2}\right), \\
\varphi(2kx) = c\boldsymbol{P}\varphi\left(2x+\frac{\varkappa}{k}\right).
\end{gather*}
If we multiply the first of these three equations by the second and note that by (9.)
\[ \varphi\left(x+\frac{\varkappa}{k}\right)\varphi\left(x+\frac{\varkappa}{k}+\tfrac{1}{2}\right) = \tfrac{1}{2}\varphi(\tfrac{1}{2})\varphi\left(2x+\frac{2\varkappa}{k}\right), \]
we get
\[ \varphi(kx)\varphi(kx+\tfrac{1}{2}k) = c^2\varphi(\tfrac{1}{2})^{\boldsymbol{M}(k)}\boldsymbol{P}\varphi\left(2x+\frac{2\varkappa}{k}\right):2^{\boldsymbol{M}(k)}. \]
Let $k$ be odd and positive. Then
\[ \boldsymbol{M}(k) = k, \qquad \varphi(kx+\tfrac{1}{2}k) = (-1)^{\frac{k-1}{2}}\varphi(kx+\tfrac{1}{2}) \]
by (8.), while
\[ \varphi(kx)\varphi(kx+\tfrac{1}{2}) = \tfrac{1}{2}\varphi(\tfrac{1}{2})\varphi(2kx) \]
by (9.), so we get
\[ 2^{k-1}(-1)^{\frac{k-1}{2}}\varphi(2kx) = c^2\varphi(\tfrac{1}{2})^{k-1}\boldsymbol{P}\varphi\left(2x+\frac{2\varkappa}{k}\right). \]

Since $k$ is odd, nothing prevents us from taking all the $\varkappa'$ to be even. The advantage is that the numbers $2\varkappa$ not only give the same residues as the $\varkappa \;(\mathrm{mod.}\,k)$, but also differ from the numbers $\varkappa$ by multiples of $k$ that are all \emph{even}. So by (8.) the product $\boldsymbol{P}\varphi\left(2x+\frac{2\varkappa}{k}\right)$ is exactly equal to the product $\boldsymbol{P}\varphi\left(2x+\frac{\varkappa}{k}\right)$, whereas otherwise, in general, it would only be $=\pm\boldsymbol{P}\varphi\left(2x+\frac{\varkappa}{k}\right)$. So if all the $\varkappa'$ are even,
\[ 2^{k-1}(-1)^{\frac{k-1}{2}}\varphi(2kx) = c^2\varphi(\tfrac{1}{2})^{k-1}\boldsymbol{P}\varphi\left(2x+\frac{\varkappa}{k}\right); \]
\Pg{35:260} and comparing this formula with $\varphi(2kx) = c\boldsymbol{P}\varphi\left(2x + \frac{\varkappa}{k}\right)$ above, which came from (6.) by the substitution $x \backsim 2x$, we get
\[ c = 2^{k-1}\Sic{251}(-1)^{\frac{k-1}{2}} : \varphi(\tfrac{1}{2})^{k-1} = \left\{\frac{2i}{\varphi(\frac{1}{2})}\right\}^{k-1}, \]
and hence, on substituting this value of $c$ in (6.),
\[ \varphi(kx) = \left\{\frac{2i}{\varphi(\frac{1}{2})}\right\}^{k-1} \boldsymbol{P}\varphi\left(x + \frac{\varkappa}{k}\right), \tag*{(10.)} \]
where $k$ is positive and odd and the residues $\varkappa$ are all taken to be even. The formulas we will use below are (7., 8., and 10.). Putting them together, we have
\begin{align*}
\varphi(x + 2h) &= \varphi(x), \tag*{(I.)} \\
\varphi((-1)^h x) &= (-1)^h \varphi(x) \tag*{(II.)}
\end{align*}
if $h$ is any real integer, and
\[ \varphi(kx) = a^{k-1} \boldsymbol{P}_{\varkappa} \varphi\left(x + \frac{\varkappa}{k}\right), \qquad \frac{\varphi(kx)}{\varphi(x)} = a^{k-1} \boldsymbol{P}_{\varkappa'} \varphi\left(x + \frac{\varkappa'}{k}\right) \tag*{(III.)} \]
if $k$ is positive and odd and all the $\varkappa$, which form a complete system of residues $\mathrm{mod.}\,k$, are even; here $a$ stands for a purely numerical constant, namely $a = \frac{2i}{\varphi(\frac{1}{2})}$.

Now let $k$ and $l$ be any two positive odd primes, let $\sigma$ be the general term of a \emph{half}-system of residues $\mathrm{mod.}\,k$, so that the numbers $\sigma$, taken together with the numbers $-\sigma$ and zero, form a complete system of residues $(\mathrm{mod.}\,k)$, and let $\tau$ be the general term of a half-system of residues $\mathrm{mod.}\,l$; take all the $\sigma$ and all the $\tau$ to be even. For each $\sigma$ the residue of $l\sigma$ $(\mathrm{mod.}\,k)$ is found either among the $\sigma$ or among the $-\sigma$. So let $l\sigma \equiv (-1)^h \sigma_1 \;(\mathrm{mod.}\,k)$, where the $\sigma_1$ run through all the $\sigma$. By this congruence the difference $\frac{l\sigma}{k} - \frac{(-1)^h \sigma_1}{k}$ is an integer, and indeed an even integer, since all the $\sigma$ were taken to be even. So by (I.) we have $\varphi\left(\frac{l\sigma}{k}\right) = \varphi\left(\frac{(-1)^h \sigma_1}{k}\right)$, which by (II.) is $= (-1)^h \varphi\left(\frac{\sigma_1}{k}\right)$. It follows, on multiplying over all the $\sigma$, that
\[ \boldsymbol{P}_{\sigma} \varphi\left(\frac{l\sigma}{k}\right) = (-1)^{\boldsymbol{S}h} \boldsymbol{P}\varphi\left(\frac{\sigma_1}{k}\right), \quad (-1)^{\boldsymbol{S}h} = \boldsymbol{P}\varphi\left(\frac{l\sigma}{k}\right) : \boldsymbol{P}\varphi\left(\frac{\sigma}{k}\right) = \boldsymbol{P}\left\{\varphi\left(\frac{l\sigma}{k}\right) : \varphi\left(\frac{\sigma}{k}\right)\right\}. \]
If we now apply (III.) with multiplier $l$ and set $x = \frac{\sigma}{k}$, \Pg{35:261} we have
\[ \varphi\left(\frac{l\sigma}{k}\right):\varphi\left(\frac{\sigma}{k}\right) = a^{l-1}\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}+\frac{\tau}{l}\right)\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}-\frac{\tau}{l}\right), \]
and so
\[ (-1)^{\boldsymbol{S}h} = a^{\frac{1}{2}(k-1)(l-1)}\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}+\frac{\tau}{l}\right)\cdot\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}-\frac{\tau}{l}\right). \]
On the other hand, the congruence $l\sigma\equiv(-1)^h\sigma_1$ gives
\[ l^{\frac{k-1}{2}}\boldsymbol{P}(\sigma)\equiv(-1)^{\boldsymbol{S}h}\boldsymbol{P}(\sigma)\;(\mathrm{mod.}\,k), \qquad l^{\frac{k-1}{2}}\equiv(-1)^{\boldsymbol{S}h}, \quad \mathrm{hence}\quad (-1)^{\boldsymbol{S}h}=\EISleg{l}{k}; \]
so if we set $\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}+\frac{\tau}{l}\right)=\boldsymbol{K}_1$, $\boldsymbol{P}_\sigma\boldsymbol{P}_\tau\varphi\left(\frac{\sigma}{k}-\frac{\tau}{l}\right)=\boldsymbol{K}_2$, we have
\[ \EISleg{l}{k} = a^{\frac{1}{2}(k-1)(l-1)}\boldsymbol{K}_1\boldsymbol{K}_2; \]
and on interchanging $k$ and $l$ here, we get in just the same way
\[ \EISleg{k}{l}=a^{\frac{1}{2}(k-1)(l-1)}\boldsymbol{L}_1\boldsymbol{L}_2, \quad \mathrm{where}\quad \boldsymbol{L}_1=\boldsymbol{P}\boldsymbol{P}\varphi\left(\frac{\tau}{l}+\frac{\sigma}{k}\right), \quad \boldsymbol{L}_2=\boldsymbol{P}\boldsymbol{P}\varphi\left(\frac{\tau}{l}-\frac{\sigma}{k}\right). \]
Now clearly $\boldsymbol{K}_1=\boldsymbol{L}_1$, and if we apply the formula $\varphi(-x)=-\varphi(x)$ to each of the $\frac{1}{2}(k-1)\frac{1}{2}(l-1)$ factors of $\boldsymbol{L}_2$, we get $\boldsymbol{K}_2=(-1)^{\frac{1}{2}(k-1)\cdot\frac{1}{2}(l-1)}\boldsymbol{L}_2$. So at last we have $\EISleg{k}{l}=(-1)^{\frac{1}{2}(k-1)\cdot\frac{1}{2}(l-1)}\EISleg{l}{k}$. This is \emph{Legendre}'s reciprocity law, first proved by \emph{Gauss}. If we generalize it to any two positive odd numbers $k$ and $l$ with no common divisor, we can also determine the value of $\EISleg{2}{k}$ directly from it. If $k\equiv 1\;(\mathrm{mod.}\,4)$, set $k+1=2l$, and if $k\equiv -1\;(\mathrm{mod.}\,4)$, set $k-1=2l$; in both cases set $k+\varepsilon=2l$, where $\varepsilon=(-1)^{\frac{1}{2}(k-1)}$. With this choice $l$ is always positive, odd, and relatively prime to $k$. The given equation yields $2l\equiv\varepsilon\;(\mathrm{mod.}\,k)$, $k\equiv-\varepsilon\;(\mathrm{mod.}\,l)$, so
\[ \EISleg{2l}{k}=\EISleg{2}{k}\EISleg{l}{k}=\EISleg{\varepsilon}{k}=\varepsilon^{\frac{1}{2}(k-1)}, \qquad \EISleg{k}{l}=\EISleg{-\varepsilon}{l}=(-\varepsilon)^{\frac{1}{2}(l-1)}. \]
Combining these two formulas with the third, $\EISleg{l}{k}=(-1)^{\frac{k-1}{2}\cdot\frac{l-1}{2}}\EISleg{k}{l}$, we get $\EISleg{2}{k}=(-1)^{\frac{k-1}{2}\cdot\frac{l-1}{2}}\varepsilon^{\frac{1}{2}(k-1)}\cdot(-\varepsilon)^{\frac{1}{2}(l-1)}$. Thus if $k\equiv1\;(\mathrm{mod.}\,4)$, $\varepsilon=1$, then $\EISleg{2}{k}=(-1)^{\frac{1}{2}(l-1)}=(-1)^{\frac{1}{4}(k-1)}$; and if $k\equiv-1\;(\mathrm{mod.}\,4)$, $\varepsilon=-1$, then $\EISleg{2}{k}=(-1)^{\frac{1}{2}(l-1)}(-1)^{\frac{1}{2}(k-1)}=(-1)^{\frac{3k-5}{4}}=(-1)^{\frac{1}{4}(k+1)}$.

\par\Needspace{5\baselineskip}%
\Pg{35:262}%
\Keep\Sec{8. Remarks and additions to this memoir.}{8. Remarks and additions to this memoir.}

I thought it might not be out of place to add the following remarks to clarify this work and supplement it in part.

I. \emph{On §~1 and §~2.} It should have been said explicitly there that it is not enough to prove that the series (1.) in §~1, from its third term on, converges when viewed as a single series with the coefficients $\frac{1}{3}\EISsum'\frac{1}{u^3}$, $\frac{1}{4}\EISsum'\frac{1}{u^4}$, \EISdots{3}; one must show that, viewed as a triple series, it converges regardless of the order of its terms. In fact this is what was done in §~2, for it was not merely the coefficients themselves, which are double series, but rather all the individual terms in those double series that were replaced by their analytic moduli. This remark, then, changes nothing in the conclusions reached there; it is meant only to make them easier to understand.

II. \emph{On §~3.} Let
\[ \EISdots{4}\; a_{-3},\; a_{-2},\; a_{-1},\; a_0,\; a_1,\; a_2,\; a_3,\; \EISdots{4} \]
be a series that converges, but not independently of the order of its terms, and whose sum is taken to be the limit of $\EISsum_{n=-k}^{n=k} a_n$ for $k = \infty$. Setting $n \backsim n + 1$ turns the sum $\EISsum_{n=-k}^{n=k} a_n$ into $\EISsum_{n=-k}^{n=k} a_{n+1} = \EISsum_{n=-k+1}^{n=k+1} a_n$ and increases it by $(a_{k+1} - a_{-k})$. If $a_k$ and $a_{-k}$ both tend to zero for $k = \infty$, this increment is $= 0$, and the series is unchanged by the substitution $n \backsim n + 1$, and thus also by the substitution $n \backsim n + \nu$, where $\nu$ is any constant \emph{integer}. But this assumption is by no means necessary for the convergence of the series; it is only necessary that $a_k + a_{-k}$ tend to zero. It can happen, then, that $a_k$ tends to a nonzero constant $c$ and $a_{-k}$ to the opposite constant $-c$. In this case the series acquires the increment $(a_{k+1} - a_{-k})_{k=\infty} = c - (-c) = 2c$ when we set $n \backsim n + 1$, and it follows easily that the increment is $2\nu c$ under the substitution $n \backsim n + \nu$; that is,
\[ \nabla \EISsum a_n = 2\nu c = 2\nu a_{+\infty} = -2\nu a_{-\infty}, \quad \mathrm{if} \quad n \backsim n + \nu. \]

\leavevmode \Pg{35:263} Suppose $a_n$ has the form
\[ f(x+\beta n) \quad \mathrm{and} \quad \EISsum_{n=-\infty}^{n=\infty} f(x+\beta n) = \mathrm{Lim}_{k=\infty} \EISsum_{n=-k}^{n=k} f(x+\beta n) = \varLambda(x). \]
Then $x \backsim x+\nu\beta$ when $n \backsim n+\nu$, so $\varLambda(x+\nu\beta) = \varLambda(x)$ and $\varLambda$ is properly periodic with period $\beta$ if $f(x\pm k\beta)$ tends to zero for $k = \infty$; on the other hand, $\varLambda(x+\nu\beta) = \varLambda(x)+2\nu c$, and so $\varLambda$ is merely improperly periodic if $f(x+k\beta)$ tends to $+c$ and $f(x-k\beta)$ to $-c$. In §~3 we have the case where $a_n$ is itself a single sum over $m$, $a_n = \EISsum_{m=-\infty}^{m=\infty} \varphi(m, n)$, and $\varphi(\pm\infty, n) = 0$ for every value of $n$. So $a_n$ is unchanged by the substitution $m \backsim m+\mu$, and hence the double sum $\EISsum_{n=-\infty}^{n=\infty} \left\{\EISsum_{m=-\infty}^{m=\infty} \varphi(m, n)\right\}$ is also unchanged by this substitution. And if $a_{\pm k}$, that is, $\EISsum_{m=-\infty}^{m=\infty} \varphi(m, \pm k)$, tends to $\pm c$ for $k = \infty$, the double sum acquires the increment $2\nu c$ under the substitution $m \backsim m+\mu$, $n \backsim n+\nu$.

III. \emph{On §~5 and §~6.} If in the identity
\[ \tag*{(\textit{a}.)} \frac{1}{p^2q^2} = \frac{1}{(p+q)^2}\left(\frac{1}{p^2}+\frac{1}{q^2}\right)+\frac{2}{(p+q)^3}\left(\frac{1}{p}+\frac{1}{q}\right) \]
we set $p = x+w_1$, $q = -x-w_2$, $p+q = w_1-w_2 = w$, and sum over all values of $w_1$ and $w_2$ except $w_1 = w_2$, the left side gives $(2, x)^2-(4, x)$, just as in §~4 for the circular functions; on the right, summing over $w_1$, with $w_2 = w_1-w$ as the closing remark in §~5 permits, gives
\[ \frac{1}{w^2}((2, x)+(2, x-w))+\frac{2}{w^3}((1, x)-(1, x-w)). \]
By periodicity this reduces to $\frac{2}{w^2}(2, x)+\frac{4\delta\pi i}{\alpha}\cdot\frac{n}{w^3}$; summing over $w$ gives $2(2^*, 0)(2, x)-\frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(2^*, 0)}{\partial\beta}$, so we get
\[ \tag*{(1.)} (4, x) = (2, x)^2-2(2^*, 0)(2, x)+\frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(2^*, 0)}{\partial\beta}, \]
a formula that agrees with (1.) in §~4 for the circular functions, apart from the added constant. If in (\emph{a}.) we set
\[ p = x+w_1, \quad q = -w_2, \quad p+q = x+w_1-w_2 = x+w \]
and exclude the combinations $w_1 = w$, that is, $w_2 = 0$, we get \Pg{35:264} by a similar procedure, and by analogy with equation (2.) in §~4,
\[
3(4, x) + \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial\Sic{252}(2, x)}{\partial\beta} = (2, x)^2 + 2(1, x)(3, x). \tag*{(2.)}
\]

The identity
\[
\frac{1}{p^3 q^2} - \frac{1}{p^2 q^3} = \frac{1}{(p+q)^2}\left(\frac{1}{p^3} - \frac{1}{q^3}\right) + \frac{1}{(p+q)^3}\left(\frac{1}{p^2} - \frac{1}{q^2}\right) \tag*{(\textit{b}.)}
\]
gives only the one equation
\[
(5, x) = (3, x)\{(2, x) - (2^*, 0)\} \tag*{(3.)}
\]
under the same substitutions and the process of double generation. It also follows from (1.) by differentiation with respect to $x$. We can combine these equations with those in §~5 to make it easier to carry out the elimination that leads to the first-order differential equation for $(2, x)$. Equation (2.) is useful in particular for expressing the derivative with respect to $\beta$ of the elliptic function of the first kind and the elliptic function of the second kind in terms of each other.

If in (\emph{a}.) and (\emph{b}.) we set $p \backsim p + w_1$, $q \backsim q + w_2$, and, in summing over all values of $w_1$ and $w_2$, introduce $w_1 + w_2$ as a new index on the right (taking the word index in a more general sense), we get
\begin{gather*}
(2, p)(2, q) \tag*{(4.)} \\
= (2, p+q)\{(2, p) + (2, q)\} + 2(3, p+q)\{(1, p) + (1, q)\} - \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(2, p+q)}{\partial\beta},
\end{gather*}

\begin{gather*}
(3, p)(2, q) - (2, p)(3, q) \tag*{(5.)} \\
= (2, p+q)\{(3, p) - (3, q)\} + (3, p+q)\{(2, p) - (2, q)\Sic{253}\}.
\end{gather*}
We can also get (5.) from (4.) by differentiating with respect to $p$ and $q$, treating $p + q$ as constant. Differentiating once more in (5.), again treating $p + q$ as constant, we get
\begin{gather*}
3(4, p)(2, q) - 4(3, p)(3, q) + 3(2, p)(4, q) \tag*{(6.)} \\
= 3(2, p+q)\{(4, p) + (4, q)\} + 2(3, p+q)\{(3, p) + (3, q)\}.
\end{gather*}
Formulas (5. and 6.), which apply unchanged to circular functions too, are two linear equations for determining $(2, p+q)$ and $(3, p+q)$. They express these quantities rationally in terms of $(2, p)$, $(3, p)$, $(4, p)$ and $(2, q)$, $(3, q)$, $(4, q)$, and so, by (1.), rationally in terms of $(2, p)$, $(3, p)$ and $(2, q)$, $(3, q)$. Formula (4.) together with (2.) gives the addition theorem for the second kind. For if we put $p + q = r$ for short, then by (2.)
\[
-\frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(2, r)}{\partial\beta} = 3(4, r) - (2, r)^2 - 2(1, r)(3, r);
\]
\Pg{35:265} hence (4.) becomes
\begin{gather*}
(2, p)(2, q) \\
= (2, r)((2, p) + (2, q)) + 2(3, r)\{(1, p) + (1, q) - (1, r)\} + 3(4, r) - (2, r)^2, \\
(1, p) + (1, q) - (1, r) \\
= \frac{1}{2(3, r)}\{(2, p)(2, q) - 3(4, r) - (2, r)((2, p) + (2, q) - (2, r))\},
\end{gather*}
that is, $(1, p) + (1, q) - (1, p + q)$ equals an expression made up only of elliptic functions of the first kind.

The procedure that gave us these equations rests on quite different grounds from the one used to derive the relations in §~5. Here we cannot rely, as we could there, on the sums being independent of the order of their terms, since they are not; we rely only on the remark at the end of §~5. Strictly speaking, then, we must carry out all the summations over the various $m$ in the various $w = \alpha m + \beta n$ first, and only then all the summations over the various $n$; but the procedure follows the same algorithm as in §~5.

Since the term $\frac{1}{w}$ does not occur when the difference $\frac{1}{x + w} - \frac{1}{y + w}$ is expanded in descending powers of $w$, in summing the formula
\begin{gather*}
\left(\frac{1}{x + w_1} - \frac{1}{y + w_1}\right)\left(\frac{1}{x + w_2} - \frac{1}{y + w_2}\right) \\
= \frac{1}{w_1 - w_2}\left\{- \frac{1}{x + w_1} + \frac{1}{x + w_2} - \frac{1}{y + w_1} + \frac{1}{y + w_2}\right\} \\
+ \frac{1}{x - y + w_1 - w_2}\left\{\frac{1}{x + w_1} - \frac{1}{y + w_2}\right\} + \frac{1}{y - x + w_1 - w_2}\left\{\frac{1}{y + w_1} - \frac{1}{x + w_2}\right\}
\end{gather*}
over $w_1$ and $w_2$ we may introduce the difference $w_1 - w_2 = w$ as a new index. The process of double generation then gives the following result, once we also note that when $w_1 = w_2$, the first part on the right of the formula must be replaced by
\[
\frac{1}{(x + w_1)^2} + \frac{1}{(y + w_1)^2}.
\]
The left side gives $\{(1, x) - (1, y)\}^2$ at once. On the right, if we set $w_2 = w_1 - w$, summing over $w_1$ gives $\frac{1}{w}\{-(1, x) + (1, x - w) - (1, y) + (1, y - w)\} + \frac{1}{x - y + w}\{(1, x) - (1, y - w)\} + \frac{1}{y - x + w}\{(1, y) - (1, x - w)\}$. Now \Pg{35:266} $(1, x - w) = (1, x) - \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}$, $(1, y - w) = (1, y) - \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}$, so this expression reduces to $-\frac{4\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}\cdot\frac{1}{w} + \frac{1}{x - y + w}\left\{(1, x) - (1, y) + \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}\right\} + \frac{1}{y - x + w}\left\{(1, y) - (1, x) + \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial w}{\partial\beta}\right\}$. The value $w = 0$ must be excluded in the first term, and summing over $w$ gives
\begin{align*}
&\{(1, x) - (1, y)\}\{(1, x - y) - (1, y - x)\} + \frac{2\delta\pi i}{\alpha}\EISsum^{*}\left\{\frac{1}{x - y + w} + \frac{1}{y - x + w} - \frac{2}{w}\right\}\frac{\partial w}{\partial\beta}\\
&\qquad = 2(1, x - y)\{(1, x) - (1, y)\} + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(x - y)}{\partial\beta}.
\end{align*}
To this we still have to add $(2, x) + (2, y)$, so finally we get
\[
\{(1, x) - (1, y)\}^2 = 2(1, x - y)\{(1, x) - (1, y)\} + (2, x) + (2, y) + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(x - y)}{\partial\beta},
\]
or, on setting $x = p$, $y = -q$, $-y = q$, $p + q = x - y = r$,
\begin{gather*}
\{(1, p) + (1, q)\}^2 \tag*{(7.)}\\
= 2(1, r)\{(1, p) + (1, q)\} + (2, p) + (2, q) + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(r)}{\partial\beta}.
\end{gather*}
The analogy of this formula with the addition theorem for the cotangent (§~4) is unmistakable. If we take $q$ to be infinitely small in this formula and expand in ascending powers of $q$, we get a series of equations. The first that is \emph{not an identity} is the following (we also set $p \backsim x$):\NoteText{Since $(1, x) = \frac{\partial\log\varphi(x)}{\partial x}$, $(2, x) = -\frac{\partial^2\log\varphi(x)}{\partial x^2}$, equation (8.) can also be written, on setting $\varphi(x) = y$, as $\frac{\partial^2 y}{\partial x^2} + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial y}{\partial\beta} + 3(2^*, 0)y = 0$. Thus the infinite double product $\varphi(x)$ satisfies this partial differential equation, while the corresponding single infinite product in the theory of circular functions, which represents the sine, satisfies the equation $\frac{\partial^2 y}{\partial x^2} + 3(2^*, 0)y = 0$. If we set $cy = z$, where $c$, as a function of $\beta$, is determined by $\frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log c}{\partial\beta} = 3(2^*, 0)$, we obtain $\frac{\partial^2 z}{\partial x^2} + \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial z}{\partial\beta} = 0$.}
\[
(2, x) - \frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(x)}{\partial\beta} = (1, x)^2 + 3(2^*, 0);\NoteMark
\tag*{(8.)}
\]
the second is
\[
(3, x) + \frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(1, x)}{\partial\beta} = (1, x)(2, x).
\tag*{(8'.)}
\]
\Pg{35:267} The third is equation (2.) again, which we found above by another route, and so on. As we see, these equations differ from the simplest differential equations derived for the cotangent in §~4 only in the terms $-\frac{4\delta\pi i}{\alpha}\cdot\frac{\partial\log\varphi(x)}{\partial\beta}$ and $\frac{2\delta\pi i}{\alpha}\cdot\frac{\partial(1, x)}{\partial\beta}$, respectively, added on the left. If we use (8.) to express either $(2, p)$ and $(2, q)$ or $\frac{\partial\log\varphi(r)}{\partial\beta}$ in equation (7.), we get two new forms of equation (7.), namely
\begin{gather*}
(1, p)(1, q) - 3(2^*, 0) \tag*{(9.)} \\
= (1, r)\{(1, p) + (1, q)\} + \frac{2\delta\pi i}{\alpha}\partial_\beta\{\log\varphi(p) + \log\varphi(q) + \log\varphi(r)\}, \\
\{(1, p) + (1, q) - (1, r)\}^2 = (2, p) + (2, q) + (2, r) - 3(2^*, 0). \tag*{(10.)}
\end{gather*}

Equation (10.) is perhaps one of the most elegant ways to state the addition theorem for the second kind. If we differentiate equation (10.), letting $p$ and $q$ vary and keeping $r$ constant, and denote the right side by $\boldsymbol{T}$, we get $-(2, p) + (2, q) = \frac{1}{\sqrt{\boldsymbol{T}}}\{-(3, p) + (3, q)\}$, and hence
\[
(2, p) + (2, q) + (2, r) - 3(2^*, 0) = \left\{\frac{(3, p) - (3, q)}{(2, p) - (2, q)}\right\}^2, \tag*{(11.)}
\]
one of the simplest forms of the addition theorem for the first kind. Comparing (11.) with (10.) gives\NoteText{Strictly speaking, $\pm$ should be placed before the right-hand side, but expansion in ascending powers of $q$ shows that the upper sign is the correct one.}
\[
(1, p) + (1, q) - (1, r) = \frac{(3, p) - (3, q)}{(2, p) - (2, q)},\NoteMark \tag*{(12.)}
\]
a new form of the addition theorem for the second kind, whose distinctive feature is that on the right there is no function of $r = p + q$, only functions of $p$ and $q$. Write equation (12.) in the two forms
\begin{gather*}
(1, p + q) + (1, p - q) = (1, 2p) + \frac{(3, p + q) - (3, p - q)}{(2, p + q) - (2, p - q)}, \tag*{(13.)} \\
(1, p \pm q) = (1, p) \pm (1, q) - \frac{(3, p) \mp (3, q)}{(2, p) - (2, q)}. \tag*{(14.)}
\end{gather*}
Adding the two equations (14.) also gives
\[
(1, p + q) + (1, p - q) = 2(1, p) + \partial_p \log((2, p) - (2, q)), \tag*{(15.)}
\]
\Pg{35:268} since $-2(3, p) = \partial_p(2, p)$. If we give $q$ a value for which $(3, q) = 0$, the right side of (12.) becomes $-\frac{1}{2}\partial_p\log\{(2, p) - (2, q)\}$, so
\begin{gather*}
\partial_p\log\varphi(p + q) - \partial_p\log\varphi(p) - (1, q) = \frac{1}{2}\partial_p\log\{(2, p) - (2, q)\},\\
\log\varphi(p + q) - \log\varphi(p) = \frac{1}{2}\log\{(2, p) - (2, q)\} + (1, q)p + \mathrm{Const.},\\
\frac{\varphi(p + q)^2}{\varphi(p)^2} = \boldsymbol{C}\cdot e^{2(1, q)\cdot p}\{(2, p) - (2, q)\}.
\end{gather*}
If we take $p$ infinitely small here and expand in ascending powers of $p$, the first term of the expansion gives $\boldsymbol{C} = \varphi(q)^2$. The function $\varphi$ always has the same meaning as in the second half of §~4, and $q$ is, for example, $= \frac{\alpha}{2}$ or $= \frac{\beta}{2}$ or $= \frac{\alpha + \beta}{2}$.

By transformation formula (\emph{A}.) in §~6, keeping the notation used there, we have
\begin{align*}
\tag*{(16.)} \mathrm{S}(1, \gamma + \sigma\alpha + \tau\beta)' &= (1, \gamma) + a - b\gamma,\\
\tag*{(17.)} \mathrm{S}(1, \gamma - \sigma\alpha - \tau\beta)' &= (1, \gamma) - a - b\gamma.
\end{align*}
The number of terms on the left is $\pm\varepsilon = \boldsymbol{M}(\varepsilon)$. If we add (16.) and (17.) term by term and use (13.), setting $p = \gamma$, $q = \sigma\alpha + \tau\beta$ on the left, and $p = \gamma$, $q = 0$ on the right (or better, taking $q$ infinitely small), we get
\begin{gather*}
\tag*{(18.)} \boldsymbol{M}(\varepsilon)\cdot(1, 2\gamma)' + \mathrm{S}\frac{(3, \gamma + \sigma\alpha + \tau\beta)' - (3, \gamma - \sigma\alpha - \tau\beta)'}{(2, \gamma + \sigma\alpha + \tau\beta)' - (2, \gamma - \sigma\alpha - \tau\beta)'}\\
= (1, 2\gamma) + \frac{(3, \gamma + 0) - (3, \gamma - 0)}{(2, \gamma + 0) - (2, \gamma - 0)} - 2b\gamma.
\end{gather*}
If, on the other hand, in adding (16.) and (17.) we use (15.), but only on the left, we get
\[
\tag*{(19.)} 2\boldsymbol{M}(\varepsilon)(1, \gamma)' + \partial_\gamma\log \boldsymbol{P}\{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = 2(1, \gamma) - 2b\gamma,
\]
where $b = \delta\frac{2\nu\pi i}{\alpha\alpha'}$ and the product sign $\boldsymbol{P}$ covers the $\boldsymbol{M}(\varepsilon) - 1$ combinations $\sigma$, $\tau$, with 0, 0 excluded. These are the transformation formulas for the second kind, in a form very close to the one first given by \emph{Jacobi}. Differentiating with respect to $\gamma$ gives the transformation formulas for the first kind.

With the help of (\emph{A}.) in §~6, we can derive the transformation formulas in product form very easily from the following general relation, which also follows by the process of double generation. If $\varkappa_1$, $\varkappa_2$, $\varkappa_3$, \EISdots{4} are any distinct quantities, \Pg{35:269} then on decomposition into partial fractions the product $\frac{1}{(x+\varkappa_1)^2}\cdot\frac{1}{(x+\varkappa_2)^2}\cdot\frac{1}{(x+\varkappa_3)^2}$ \EISdots{4} gives a sum of the form $\mathrm{S}_{\varkappa}\frac{\mathfrak{A}}{(x+\varkappa)^2}+\mathrm{S}\frac{\mathfrak{B}}{x+\varkappa}$, where the various $\mathfrak{A}$ and $\mathfrak{B}$ depend only on the differences between the various $\varkappa$. So if we set $\varkappa_1 \backsim \varkappa_1+w_1$, $\varkappa_2 \backsim \varkappa_2+w_2$, etc., or in general $\varkappa \backsim \varkappa+w$, and introduce the differences between the various $w$ as new indices, the method we have so often used gives
\[ \tag*{(20.)} \boldsymbol{P}_{\varkappa}(2, x+\varkappa) = \mathrm{S}\{\boldsymbol{A}(2, x+\varkappa)\}+\mathrm{S}\{\boldsymbol{B}(1, x+\varkappa)\}+\boldsymbol{C}, \]
where the various $\boldsymbol{A}$ and $\boldsymbol{B}$, and $\boldsymbol{C}$ as well, are independent of $x$ and depend only on the differences between the various $\varkappa$. They can also easily be expressed in full in terms of elliptic functions by taking into account the particular form of the coefficients $\mathfrak{A}$ and $\mathfrak{B}$. This relation (20.), which expresses a product of arbitrarily many elliptic functions linearly in terms of the elliptic functions (of the first and second kinds) of the individual arguments, requires not only that the $\varkappa$ all be distinct, but also that none of their differences can be put in the form $m\alpha+n\beta$, where $m$ and $n$ are integers. The transformation formulas in product form follow if in (20.) we replace the original elliptic functions by the transformed ones with moduli $\alpha'$, $\beta'$, choose the $\boldsymbol{M}(\varepsilon)$ expressions $\sigma\alpha+\tau\beta$ in place of the various $\varkappa$, note that in this case all the $\boldsymbol{A}$ become equal and all the $\boldsymbol{B}$ vanish, and finally use equation (\emph{A}.) in §~6 for $g=2$.

The following consequences of what precedes are also of particular importance. The addition formula above for the second kind
\[ (1, x+y) = (1, x)+(1, y)-\frac{(3, x)-(3, y)}{(2, x)-(2, y)} \]
can be written as
\begin{gather*} \partial_x \log\varphi(x+y) \\ = \partial_x \log\varphi(x)+(1, y)+\frac{1}{2}\partial_x \log\{(2, x)-(2, y)\}+\frac{(3, y)}{(2, x)-(2, y)}, \end{gather*}
so integrating with respect to $x$ gives
\begin{gather*} \log\varphi(x+y) \\ = \log\varphi(x)+(1, y)x+\frac{1}{2}\log\{(2, x)-(2, y)\}+(3, y)\cdot\int_0^x \frac{\partial x}{(2, x)-(2, y)}+\mathrm{Const.} \end{gather*}
\Pg{35:270} We find the constant by expanding all the terms in powers of $x$. We get
\begin{gather*}
\log\varphi(x+y) = \log\varphi(y) + \mathrm{etc.}, \qquad \log\varphi(x) = \log x + \mathrm{etc.},\\
(2, x) - (2, y) = \frac{1}{x^2} + \{(2^*, 0) - (2, y)\} + \mathrm{etc.} = \frac{1}{x^2}\{1 + \mathrm{etc.}\},\\
\tfrac{1}{2}\log\{(2, x) - (2, y)\} = -\log x + \mathrm{etc.},
\end{gather*}
and the integral begins at once with $\frac{x^3}{3}$. The only constant term in these expansions is $\log\varphi(y)$ on the left, so $\mathrm{Const.} = \log\varphi(y)$, and hence we have
\[
\log\frac{\varphi(x+y)}{\varphi(x)\varphi(y)} = (1, y)x + \tfrac{1}{2}\log\{(2, x) - (2, y)\} + (3, y)\int_0^x \frac{\partial x}{(2, x) - (2, y)}, \tag*{(21.)}
\]
which expresses the third kind in terms of the function $\varphi$, as in \emph{Jacobi}; $(2, y)$ is the parameter here. A special case, already considered above, comes from giving $y$ a value for which $(3, y) = 0$. Let $(3, q) = 0$ and $y = q$. Then we get
\[
\frac{\varphi(x+q)^2}{\varphi(x)^2\varphi(q)^2} = e^{2(1, q)x}\{(2, x) - (2, q)\}. \tag*{(22.)}
\]
This formula shows the connection between the double series and the quotients of the double products. Formula (15.) for the addition theorem can be written as
\[
\partial_x\log\varphi(x+y) + \partial_x\log\varphi(x-y) = 2\,\partial_x\log\varphi(x) + \partial_x\log\{(2, x) - (2, y)\},
\]
and integrating and exponentiating gives
\[
\varphi(x+y)\varphi(x-y) = \boldsymbol{C}\cdot\varphi(x)^2\{(2, x) - (2, y)\}.
\]
Since the expansions of $\varphi(x \pm y)$ start with $\varphi(\pm y)$, that of $\varphi(x)^2$ with $x^2$, and that of $(2, x) - (2, y)$ with $\frac{1}{x^2}$, we get $\varphi(y)\varphi(-y) = \boldsymbol{C}$, or $\boldsymbol{C} = -\varphi(y)^2$, and so we have the formula
\[
\frac{\varphi(y+x)\varphi(y-x)}{\varphi(y)^2\varphi(x)^2} = (2, x) - (2, y). \tag*{(23.)}
\]
Writing the right side of this last formula as
\[
\{(2, x) - (2, q)\} - \{(2, y) - (2, q)\}
\]
and comparing it with the formula derived just before, we find
\begin{gather*}
\varphi(q)^2\varphi(x+y)\varphi(x-y) \tag*{(24.)}\\
= \varphi(x)^2\{e^{-(1, q)y}\varphi(y+q)\}^2 - \varphi(y)^2\{e^{-(1, q)x}\varphi(x+q)\}^2,
\end{gather*}
where $q$ satisfies the equation $(3, q) = 0$; and so on.

\leavevmode \Pg{35:271} Note that when $\varepsilon$ is odd, the transformation formula for the second kind can also be written, since $(2, -\sigma\alpha - \tau\beta) = (2, \sigma\alpha + \tau\beta)$, as
\[ \boldsymbol{M}(\varepsilon)(1, \gamma)' = (1, \gamma) - b\gamma - \partial_\gamma \log \boldsymbol{P}_1 \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\}, \]
where $\boldsymbol{P}_1$ includes only $\frac{1}{2}\{\boldsymbol{M}(\varepsilon) - 1\}$ combinations $\sigma$, $\tau$, since one of each pair, such as $\sigma, \tau$ and $-\sigma, -\tau$, is excluded. Integrating this equation and exponentiating gives
\[ \varphi'(\gamma)^{\boldsymbol{M}(\varepsilon)} e^{\frac{1}{2}b\gamma^2} \boldsymbol{P}_1 \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = \boldsymbol{C} \cdot \varphi(\gamma). \]
Since the expansion of $\varphi'(\gamma)$ starts with $\gamma$, its $\boldsymbol{M}(\varepsilon)$th power starts with $\gamma^{\boldsymbol{M}(\varepsilon)}$; $e^{\frac{1}{2}b\gamma^2}$ starts with 1 and $(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'$ with $\frac{1}{\gamma^2}$, so the product in the formula starts with $\frac{1}{\gamma^{\boldsymbol{M}(\varepsilon) - 1}}$, and the whole left side of the formula therefore starts with $\gamma$. Since the expansion of the right side, $\boldsymbol{C}\varphi(\gamma)$, starts with $\boldsymbol{C}\gamma$, we must have $\boldsymbol{C} = 1$, so
\[ \boldsymbol{P}_1 \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = e^{-\frac{1}{2}b\gamma^2} \frac{\varphi(\gamma)}{\varphi'(\gamma)^{\boldsymbol{M}(\varepsilon)}}, \tag*{(25.)} \]
where, as always, $b = \frac{2\delta\nu\pi i}{\alpha\alpha'}$. The product $\boldsymbol{P}_1$ runs over only $\frac{1}{2}\{\boldsymbol{M}(\varepsilon) - 1\}$ combinations $\sigma$, $\tau$, and this formula applies only to odd values of $\varepsilon$. In general, though, for any value of $\varepsilon$ (also when $\varepsilon$ is even), we have
\[ \boldsymbol{P} \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = e^{-b\gamma^2} \frac{\varphi(\gamma)^2}{\varphi'(\gamma)^{2\boldsymbol{M}(\varepsilon)}}, \tag*{(26.)} \]
where the product includes $\boldsymbol{M}(\varepsilon) - 1$ combinations $\sigma$, $\tau$. These important fundamental formulas were already given by \emph{Jacobi} in a slightly different, though not essentially different, form (\emph{Crelle's} Journal vol.~4.).

If we set
\[ \boldsymbol{P} \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = \boldsymbol{V} \quad \mathrm{and} \quad \boldsymbol{P}_1 \{(2, \gamma)' - (2, \sigma\alpha + \tau\beta)'\} = \boldsymbol{W}, \]
then
\[ \boldsymbol{M}(\varepsilon)(1, \gamma)' = (1, \gamma) - b\gamma - \frac{1}{2} \frac{\partial \log \boldsymbol{V}}{\partial \gamma} \]
for any value of $\varepsilon$, and
\[ \boldsymbol{M}(\varepsilon)(1, \gamma)' = (1, \gamma) - b\gamma - \frac{\partial \log \boldsymbol{W}}{\partial \gamma} \]
for an odd value of $\varepsilon$. Differentiating these equations with respect to $\gamma$, \Pg{35:272} we get
\begin{gather*}
(2, \gamma) = \boldsymbol{M}(\varepsilon)(2, \gamma)' - b - \tfrac{1}{2}\,\frac{\partial^2 \log \boldsymbol{V}}{\partial \gamma^2}, \tag*{(27.)}\\
(2, \gamma) = \boldsymbol{M}(\varepsilon)(2, \gamma)' - b - \frac{\partial^2 \log \boldsymbol{W}}{\partial \gamma^2}; \tag*{(28.)}
\end{gather*}
and if we denote the derivatives of the polynomials $\boldsymbol{V}$ and $\boldsymbol{W}$ in $(2, \gamma)'$, taken with respect to $(2, \gamma)'$, by $\boldsymbol{V}'$, $\boldsymbol{V}''$, etc., $\boldsymbol{W}'$, $\boldsymbol{W}''$, etc., we get
\begin{gather*}
\frac{\partial \boldsymbol{V}}{\partial \gamma} = \boldsymbol{V}'\,\frac{\partial (2, \gamma)'}{\partial \gamma} = -2\,(3, \gamma)'\,\boldsymbol{V}',\\
\frac{\partial^2 \boldsymbol{V}}{\partial \gamma^2} = \boldsymbol{V}''\left(\frac{\partial (2, \gamma)'}{\partial \gamma}\right)^2 + \boldsymbol{V}'\,\frac{\partial^2 (2, \gamma)'}{\partial \gamma^2} = 4\,(3, \gamma)'^2\,\boldsymbol{V}'' + 6\,(4, \gamma)'\,\boldsymbol{V}',\\
\frac{\partial \log \boldsymbol{V}}{\partial \gamma} = -\frac{2\,\boldsymbol{V}'}{\boldsymbol{V}}(3, \gamma)', \qquad \frac{\partial^2 \log \boldsymbol{V}}{\partial \gamma^2} = \frac{\boldsymbol{V}\{4\,(3, \gamma)'^2\,\boldsymbol{V}'' + 6\,(4, \gamma)'\,\boldsymbol{V}'\} - 4\,(3, \gamma)'^2\,\boldsymbol{V}'^2}{\boldsymbol{V}^2}.
\end{gather*}
The same formulas apply to $\boldsymbol{W}$, and since $(3, \gamma)'^2$ and $(4, \gamma)'$ are equal to polynomials in $(2, \gamma)'$, we thus get an expression for $(2, \gamma)$ in terms of rational functions of $(2, \gamma)'$. Incidentally, $\boldsymbol{V} = \boldsymbol{W}^2$ if $\varepsilon$ is odd.

To forestall any attack, let me say explicitly here that I do not claim any of the \emph{formulas} given here as new, but I do claim the \emph{method} of reducing the relations among elliptic functions, as well as those among circular functions, to \emph{algebraic} relations. What I have given here is to be taken as an application of this method to the simplest and easiest problems. Perhaps I will soon have a chance, in a separate paper, both to carry the investigations made here further and to apply the same method to harder and more elusive problems.

In what precedes we often needed to expand functions such as $(g, x)$, $(g, x + y)$ in ascending powers of $x$ for an infinitely small value of $x$. These expansions are given by the formulas
\begin{gather*}
(g, x) = \frac{1}{x^g} + (g^*, 0) - g\,(g + 1^*, 0)\,x + \frac{g\,(g + 1)}{2}(g + 2^*, 0)\,x^2 - \mathrm{etc.},\\
(g, x + y) = (g, y) - g\,(g + 1, y)\,x + \frac{g\,(g + 1)}{2}(g + 2, y)\,x^2 - \mathrm{etc.},
\end{gather*}
which hold as long as $\boldsymbol{M}(x)$ stays smaller than the smallest (nonzero) value of $\boldsymbol{M}(w)$ for the first formula, or of $\boldsymbol{M}(w + y)$ for the second. For an arbitrary value of $x$, in general the terms of $(g, x + y)$ for which \Pg{35:273} $\boldsymbol{M}(w + y) < \boldsymbol{M}(x)$, of which there are only finitely many, must be expanded in \emph{descending} powers of $x$, and all the remaining terms, for which $\boldsymbol{M}(w + y) > \boldsymbol{M}(x)$, in \emph{ascending} powers of $x$. In this way we get infinitely many different expansions of $(g, x + y)$, according to the different intervals in which $\boldsymbol{M}(x)$ may lie, with the values of $\boldsymbol{M}(w + y) = \boldsymbol{M}(\alpha m + \beta n + y)$ as the boundaries between them. For brevity I leave aside the special case in which $\boldsymbol{M}(x)$ coincides with one of the values of $\boldsymbol{M}(w + y)$; $w$ is always $= \alpha m + \beta n$ and $(g, x + y) = \EISsum_{m, n} \frac{1}{(w + x + y)^g}$.

IV. \emph{On §~7.} In connection with the new proofs of the reciprocity laws for residues of fourth and sixth powers that I gave in §~7, I will return for a moment to my first proofs of the cubic and biquadratic fundamental theorems, drawn from the theory of cyclotomy and published in vols.~27 and 28 of this journal. Professor \emph{Jacobi}'s note on p.~172 of vol.~30 of this journal concerns those first proofs and reads as follows: \begin{quote} ``These proofs, which Professors \emph{Dirichlet} and \emph{Kummer} too have known for several years from the widely circulated notes taken at the lectures mentioned above (at the University of Königsberg), were recently published by Dr.~\emph{Eisenstein} on p.~289 of vol.~27 of this journal and p.~53 of vol.~28. The proof of the quadratic reciprocity law given by Dr.~\emph{Eisenstein} on p.~41 of vol.~28 is the very one I communicated to \emph{Legendre} in 1827 and which he included in the 3rd edition of his number theory'' \end{quote} This might cast suspicion on me, as if my proofs were nothing more than copies, perhaps, or elaborations of the lecture notes mentioned. I must contradict this: at the time when I found and published those proofs, with only a few resources at hand (such as the works of \emph{Gauss} and a few volumes of this journal) and cut off from all oral or written mathematical instruction or correspondence, I knew nothing at all of the investigations by Professor \emph{Jacobi} in question, and to this day I have had no opportunity to go through any of the lecture notes mentioned at my leisure. I see all the less need \Pg{35:274} to go into further detail on this point, since my later work on the same subject should show well enough that my investigations were independent, and since, when I published my first proofs, I already explained how they grew out of studying the works of the man who created and founded the whole theory of which these proofs form a part. Anyone who knew the full state of mathematics here in Berlin at the time will do me justice; I am convinced that not a single copy of the lecture notes so often cited could have been found here then. Professor \emph{Jacobi}'s remark was all the more painful to me because it took me completely by surprise, and because I feel I owe him a debt of gratitude, both for the kindness with which the great scholar himself honored and delighted me for a long time even after the publication of those first papers of mine, and out of admiration for the great man's invaluable contributions to science. Finally, apart from a purely outward difference, the proof of the quadratic reciprocity law from 1827 mentioned in the note above is none other than \emph{Gauss}'s sixth proof, which \emph{Gauss} presented in 1818 in the Göttingen \emph{Commentationes (recentiores)}. The difference is that \emph{Gauss} shows that the difference between two polynomials $\varphi(x)$ and $\psi(x)$ in $x$ is divisible by $\frac{1-x^p}{1-x} = \boldsymbol{X}$, while the other presentation of the same proof, to which Professor \emph{Jacobi} refers, shows that the polynomial $\varphi(x) - \psi(x)$ vanishes for all values of $x$ that make $\boldsymbol{X} = 0$; which is obviously the same thing.

\Closing{Berlin, September 1847.}
\par

\clearpage
\Pg{35:plate}\hfill\makebox[140.25mm][s]{\emph{Crelle, Journal d. Math. vol.~35, issue 2.}\hfill\emph{PLATE I.}}\hfill\null\par\nobreak\vspace{-9pt}

\begin{center}
\begin{tikzpicture}[x=0.165mm,y=-0.165mm,every node/.style={inner sep=1.5pt}]
\draw[line width=1.05pt] (32,52) rectangle (882,1047);
\draw[line width=0.25pt] (36,56) rectangle (878,1043);

\begin{scope}
\node at (398,145) {\large\itshape 1.};
\draw (231,379) -- (556,379) -- (556,199) -- (231,199) -- cycle;
\draw (309,430) -- (634,430) -- (634,249) -- (309,249) -- cycle;
\node[left] at (231,379) {\textbf{A$'$}};
\node[left] at (231,199) {\textbf{B$'$}};
\node[right] at (556,199) {\textbf{C$'$}};
\node[right] at (556,379) {\textbf{D$'$}};
\node[left] at (309,430) {\textbf{A}};
\node[left] at (309,249) {\textbf{B}};
\node[right] at (634,249) {\textbf{C}};
\node[right] at (634,430) {\textbf{D}};
\end{scope}

\begin{scope}
\node at (423,584) {\large\itshape 2.};
\draw (227,841) -- (550,841) -- (550,630) -- (227,630) -- cycle;
\draw (307,890) -- (629,890) -- (629,679) -- (307,679) -- cycle;
\draw[dash pattern=on 1.4pt off 0.9pt] (307,630) -- (307,679);
\draw[dash pattern=on 1.4pt off 0.9pt] (550,841) -- (550,890);
\node[left] at (227,841) {\textbf{A$'$}};
\node[left] at (227,630) {\textbf{B$'$}};
\node[right] at (550,630) {\textbf{C$'$}};
\node[right] at (550,841) {\textbf{D$'$}};
\node[left] at (307,890) {\textbf{A}};
\node[left] at (307,679) {\textbf{B}};
\node[right] at (629,679) {\textbf{C}};
\node[right] at (629,890) {\textbf{D}};
\node[above right] at (307,841) {\textbf{E}};
\node[below left] at (550,679) {\textbf{F}};
\node[above] at (307,630) {\textbf{G}};
\node[below] at (550,890) {\textbf{H}};
\end{scope}
\end{tikzpicture}
\end{center}

\Paper{E38}{12}{Problems and theorems}{By Dr. phil. G. Eisenstein, Privatdozent in Berlin.}{}{Journal für die reine und angewandte Mathematik 35 (1847), pp.~275--276 (\emph{Mathematische Werke}, no.~31)}{Crelle 35 (1847)}{Problems and theorems}%
\leavevmode \Pg{35:275} 1. Let $\boldsymbol{F}$ be a homogeneous polynomial of the $n$th degree in 2 variables; let its coefficients be $a, b, c, \EISdots{4}$ and its two variables $x, y$. If we put $x = \alpha\xi + \beta\eta$ and $y = \gamma\xi + \delta\eta$, where $\alpha\delta - \beta\gamma = 1$, $\boldsymbol{F}$ goes over into a transformed function $\boldsymbol{F}'$ in the variables $\xi$, $\eta$, whose coefficients I denote by $a', b', c', \EISdots{4}$; $a', b', c', \EISdots{4}$ are homogeneous expressions of the first degree in $a, b, c, \EISdots{4}$, and at the same time homogeneous of the $n$th degree in $\alpha, \beta, \gamma, \delta$. Call any homogeneous polynomial $\varphi(a, b, c, \EISdots{4})$ in the coefficients that satisfies the relation
\[ \varphi(a', b', c', \EISdots{4}) = \varphi(a, b, c, \EISdots{4}) \]
\emph{a determinant} of the form $\boldsymbol{F}$. One can always find a number of \emph{fundamental determinants} from which all the other determinants can be formed algebraically, which at the same time are the simplest of their kind and cannot themselves be formed from one another. How many of these fundamental determinants are there for a given $n$, and how are they formed? Mr.~\emph{Cayley} of Cambridge, the first person, as far as I know, to raise this problem, conjectures that their number is either $\frac{1}{2}n$ or $\frac{1}{2}(n - 1)$ according as $n$ is even or odd, but has found no rigorous proof of this theorem. --- If, further, we take all the coefficients of the forms, as well as the transformation coefficients $\alpha, \beta, \gamma, \delta$, to be integers, the fundamental determinants keep exactly the same values for all forms equivalent to one another, hence for a whole class of forms. The problem is now to prove that there are only finitely many classes of homogeneous forms of the $n$th degree in 2 variables with the same system of given values for all the fundamental determinants, and to find how the number of classes depends on the values of the fundamental determinants. --- Finally, the problem is to find all the expressions $f(a, b, c, \EISdots{4}, x, y)$ that are homogeneous in $x, y$, whose coefficients depend on $a, b, c, \EISdots{4}$, and that go over into their corresponding $f(a', b', c', \EISdots{4}, \xi, \eta)$ under the transformation \Pg{35:276}; these are what I call determining expressions of the form $\boldsymbol{F}$. I have shown that for $n = 3$ there is a determining expression of the second degree; \emph{Cayley}'s fruitful principles give a wealth of determining expressions.

2. The same investigations for homogeneous functions of more than 2 variables.

3. If $m = a + bi$ is an odd complex integer and $x_1$, $x_2$ are any two of the $a^2 + b^2 - 1$ nonzero roots of the equation
\[ m\int_0^x \frac{\partial x}{\sqrt{(1 - x^4)}} = 4\int_0^1 \frac{\partial y}{\sqrt{(1 - y^4)}}, \]
then, as is well known, $x_1$ can be expressed as a rational fraction in $x_2$ with complex integer coefficients. But, as does not yet seem to be known, $x_1$ can also be expressed as a \emph{polynomial} in $x_2$ whose coefficients, even when they are not integers, have only powers of 2 as denominators; that is, we can always find an integer exponent $\mu$ \emph{such that $2^{\mu}\pdot x_1$ is equal to a \textit{polynomial} in $x_2$ with complex \textit{integer} coefficients;} the degree of this polynomial can always be made $\leqq a^2 + b^2 - 2$. So any polynomial with complex integer coefficients in all the $a^2 + b^2 - 1$ roots of the equation above, if first multiplied by a suitable power of 2, can be expressed as a polynomial in a single one of these roots with complex \emph{integer} coefficients; and this can be done in only one way if the degree of the latter polynomial is taken to be $\leqq a^2 + b^2 - 2$.

4. If one and the same function satisfies two different differential equations: find the simplest differential equation for that function.

\par\Needspace{18\baselineskip}%
\Paper{E39}{17}{Note on the representation of a number as a sum of five squares}{By Mr.~G. Eisenstein.}{}{Journal für die reine und angewandte Mathematik 35 (1847), p.~368 (\emph{Mathematische Werke}, no.~32)}{Crelle 35 (1847)}{Note on the representation of a number as a sum of five squares}%
\leavevmode \Pg{35:368} Mr.~\emph{Dirichlet,} at the end of his fine paper on quadratic forms,\footnote{Recherches sur diverses applications de l'Analyse inf. à la Théorie des Nombres.} noted that by combining two theories, one due to him and the other to Mr.~\emph{Gauss,} we can find very simple and very remarkable expressions for the number of representations of a given integer as a sum of \emph{three} squares. I have found that there are entirely similar formulas for the number of representations of a given integer as a sum of \emph{five} squares.

We will give these formulas here for the simplest cases. Let $\varphi(m)$ denote the number of solutions of the equation $x^2 + y^2 + z^2 = m$, and $\psi(m)$ the number of solutions of the equation $x^2 + y^2 + z^2 + t^2 + u^2 = m$, where $m$ is any given integer and the variables may take all integer values from $-\infty$ to $\infty$. For brevity I assume that the integer $m$ we are to decompose is odd and has no square divisor, that is, I assume that $m$ is the product of any number of distinct odd prime factors.

With that understood, we find from Mr.~\emph{Dirichlet}'s work
\[
m \equiv 1 \;(\mathrm{mod.}\,4),\quad \varphi(m) = 24\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{4}(m-1)} \EISleg{\mu}{m};\quad m \equiv 3 \;(\mathrm{mod.}\,8),\quad \varphi(m) = 8\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} \EISleg{\mu}{m},
\]
where $\EISleg{\mu}{m}$ is the generalized \emph{Legendre} symbol; we must set $\EISleg{\mu}{m} = 0$ for all values of $\mu$ that are not relatively prime to $m$.

My own investigations gave me
\begin{align*}
m \equiv 1 \;(\mathrm{mod.}\,8),\quad \psi(m) &= -\ 80\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} \EISleg{\mu}{m}\mu,\quad (\text{except } m = 1);\\
m \equiv 3 \;(\mathrm{mod.}\,8),\quad \psi(m) &= -\ 80\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} (-1)^{\mu}\EISleg{\mu}{m}\mu\\
&= +320\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{4}(m-3)} \EISleg{\mu}{m}\mu + \tfrac{10}{3}m\varphi(m);\\
m \equiv 5 \;(\mathrm{mod.}\,8),\quad \psi(m) &= -112\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} \EISleg{\mu}{m}\mu;\\
m \equiv 7 \;(\mathrm{mod.}\,8),\quad \psi(m) &= +\ 80\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{2}(m-1)} (-1)^{\mu}\EISleg{\mu}{m}\mu = 320\cdot \EISsum_{\mu=1}^{\mu=\frac{1}{4}(m-3)} \EISleg{\mu}{m}\mu.
\end{align*}

Now let $\alpha;\ \beta$ be the odd integers below $m$ that are $\equiv 1 \;(\mathrm{mod.}\,4)$ and $\equiv 3 \;(\mathrm{mod.}\,4)$, respectively. We have
\[
\tfrac{1}{80}\psi(2m) = m\left\{\EISsum \EISleg{2}{\alpha}\EISleg{\alpha}{m} + (-1)^{\frac{1}{2}(m-1)}\EISsum \EISleg{2}{\beta}\EISleg{\beta}{m}\right\} - (-1)^{\frac{1}{2}(m-1)}\EISsum \EISleg{2}{\beta}\EISleg{\beta}{m}\beta.
\]

Oct. 1847.

\par\Needspace{18\baselineskip}%
\Paper{E40}{7}{On the theory of the quadratic decomposition of the primes $8n+3$, $7n+2$, and $7n+4$}{By Dr.~G. Eisenstein, lecturer at the University of Berlin.}{}{Journal für die reine und angewandte Mathematik 37 (1848), pp.~97--126 (\emph{Mathematische Werke}, no.~33)}{Crelle 37 (1848)}{On the theory of the quadratic decomposition of the primes 8n+3, 7n+2, and 7n+4}%
\leavevmode \Pg{37:97} The first impetus to write and publish the following paper came from a remark by my esteemed friend Dr.~\emph{Stern} in Göttingen, which can be read on p.~90 of vol.~32 of this journal. \emph{Stern} finds there by induction that for the decomposition of every prime $8n+3$ into the quadratic form $c^2+2d^2\Sic{254}$, the value of $c$ can be determined by a very simple congruence with the prime to be decomposed as modulus. Though this still unproved theorem is of a familiar kind, it is the beginning of a \emph{new series} of theorems of that kind in higher arithmetic.

We owe the first example of determining the elements of the quadratic decomposition of given primes directly by congruences to \emph{Gauss},\footnote{At the end of the first part of his ``Theoria residuorum biquadraticorum'' [Theory of biquadratic residues].} who surely planted the seed for most of the new and fruitful lines of thought in number theory this century; and the few people who know at all how to value speculations of this kind were astonished by this remarkable discovery. Studying \emph{Gauss}'s papers prompted me to make investigations of my own into this and related matters, and I took the liberty of laying the first samples of these investigations before the mathematical public in my contributions to cyclotomy and in my earlier proofs of the quadratic, cubic, and biquadratic reciprocity laws. Later I learned that most of the results of my researches had been found long before by \emph{Jacobi} and a few French mathematicians, notably \emph{Cauchy}. Now to look more closely at the decomposition of the primes $p$ or their powers into quadratic and higher forms: where these decompositions are drawn from the principles of cyclotomy, what is peculiar to them \Pg{37:98} is that the determinant belonging to the decomposition (taking the word in a more general sense) must always be a divisor of $p-1$. For example, in \emph{Gauss}'s decomposition $c^2+d^2$ the prime $p$ is of the form $4n+1$. For the decompositions into the forms $c^2+2d^2$, $c^2+7d^2$, so far as they are found by cyclotomy, $p-1$ must be divisible by 8 or 7, so $p$ must be of the form $8n+1$ or $7n+1$, respectively. Thus, among other things, my own investigations showed me that in general, for any prime $\lambda$ of the form $4n+3$, the decomposition of four times a certain power of any prime $p=\lambda n+1$ into the form $c^2+\lambda d^2$ can be determined by the congruence $c\equiv(\beta n)!(\beta' n)!(\beta'' n)!\EISdots{3}\;(\mathrm{mod.}\,p)$, where $\beta$, $\beta'$, $\beta''$, \EISdots{3} are the quadratic nonresidues $(\mathrm{mod.}\,\lambda)$ $<\lambda$, and so on. These are theorems to whose novelty, incidentally, I lay no claim, since they were presumably discovered by others long ago. A very general remark on this point can be found in \emph{Jacobi}, ``Über die Kreistheilung'' [On cyclotomy], in vol.~30 of this journal, p.~171. --- But the primes representable by quadratic forms of determinant $-\lambda$ are not just those of the form $\lambda n+1$; they include all primes that are quadratic residues to $\lambda$, that is, that lie in the linear forms of the quadratic residues $(\mathrm{mod.}\,\lambda)$, hence half of all primes. For example, not only the primes $7n+1$ but also the primes $7n+2$ and $7n+4$ are representable by the fundamental quadratic form $c^2+7d^2$, the only one for determinant $-7$. But it seems that there is no way to derive the quadratic decompositions of primes not of the form $\lambda n+1$ from the principles of cyclotomy \emph{alone} (those known so far); nor can we get the decomposition of a prime $8n+3$ into the form $c^2+2d^2$ from cyclotomy. Something similar holds for the higher forms given by cyclotomy. This explains why I said above that the theorem \emph{Stern} found by induction stands at the beginning of a quite new series of theorems of this kind. Now I had managed to discover more general principles, which do bear some resemblance to the principles of cyclotomy but which, it seemed to me, might also open a way to the theorems of the new series, such as the one \emph{Stern} has just stated. But the remark by \emph{Jacobi} that I spoke about at the end of my last paper on elliptic functions, in connection with new proofs of the reciprocity laws, so discouraged me from investigations \Pg{37:99} of this kind that I let them lie until quite recently. Besides, I did not know how far others had carried their researches, since I could find no further details in the books and journals available to me, and, with my health already very poor, I did not want to waste my time and mental energies on investigations that might afterward turn out to belong to others. But my friend \emph{Stern}'s remark spurred me on again, and with assurances from several quarters that no one had yet investigated the new kind of theorems and lines of thought that the remark points to, I was at last prompted to take up my earlier reflections again. So there arose a new series of investigations, which I now have the honor to lay before the friends of number theory. But lectures and other commitments take up so much of my time just now that for the present I can give in the following paper only the proof of \emph{Stern}'s theorem and my investigations into the representation of the primes $7n+2$ and $7n+4$ by the form $c^2+7d^2$, together with a few closely related results, saving the further results of my researches for another occasion. Those familiar with considerations of this sort will see at once how widely the underlying principles can be applied.

On another occasion I will draw attention to the principles the theory of elliptic functions offers for dealing with these questions.

\Closing{Berlin, January 1848.}

\EISrule

\par\Needspace{10\baselineskip}%
\Sec{On the primes $8n+3$.}{On the primes 8n+3.}

\Keep\Sec{§~1.}{§ 1}

Let $q$ be a real positive prime of the form $8n+3$. We will take it as modulus in the theory of complex numbers composed of fourth roots of unity. Since $q$ is not $\equiv 1 \;(\mathrm{mod.}\,4)$, $x^2+y^2$, where $x$ and $y$ are real integers, can be divisible by $q$ only if $x$ and $y$ are both multiples of $q$. If in $x+yi$ \Pg{37:100} we let $x$ and $y$ each run through all the numbers in the sequence 0, 1, 2, 3, \EISdots{4} $q-1$, the resulting $q^2$ complex numbers will all be incongruent to one another. Every other complex integer will be congruent to one and only one of them, and they will form a complete system of residues $(\mathrm{mod.}\,q)$. Clearly $(x+yi)^q \equiv x^q + y^q i^q \equiv x - yi \;(\mathrm{mod.}\,q)$ and $(x+yi)^{q^2} \equiv (x-yi)^q \equiv x+yi$, so if $x+yi$ is not divisible by $q$, then $(x+yi)^{q^2-1} \equiv 1$. Since $q^2-1$ is divisible by 8, put $q^2-1 = 8e$, that is, $e = \frac{1}{8}(q^2-1) = \frac{1}{2}(q-1)\cdot\frac{1}{4}(q+1) = (4n+1)(2n+1)$ when $q = 8n+3$; $e$ is odd, being $e \equiv 1$, or $\equiv 3 \;(\mathrm{mod.}\,4)$, according as $n$ is even or odd. So we have $(x+yi)^{8e} \equiv 1$ if $x+yi$ is not divisible by $q$. Thus $(x+yi)^{2e}$ is either $\equiv 1$, or $\equiv i$, or $\equiv -1$, or $\equiv -i \;(\mathrm{mod.}\,q)$, and accordingly the $q^2-1$ numbers of a system of residues $(\mathrm{mod.}\,q)$, leaving out zero or the term divisible by $q$, can first be put into four classes; each of these four classes in turn divides into two halves. Let $f$ be one of the two roots of the congruence $f^2 \equiv i \;(\mathrm{mod.}\,q)$, which can always be solved here because $(1-i)^2 = -2i$; and since $-2$ is a quadratic residue to $q$, if we put $-2 \equiv v^2 \;(\mathrm{mod.}\,q)$, we find $f$ from the first-degree congruence $-vf \equiv 1-i \;(\mathrm{mod.}\,q)$ or $2f \equiv v(1-i) \;(\mathrm{mod.}\,q)$, for example, $f = -(1-i)v\pdot\frac{1}{2}(q-1)$. Now since $(x+yi)^{2e}$ is congruent to one of the four powers $f^2$, $f^4$, $f^6$, or $f^8$, the $e$th power of any number not divisible by $q$ must be congruent to one of the eight powers $f$, $f^2$, $f^3$, $f^4$, $f^5$, $f^6$, $f^7$, $f^8$. The way we have made this classification shows at once that all eight classes contain the same number of incongruent numbers, namely $e$, that all the numbers in one class come from those in any other by multiplication by a certain power of $f$, that if the $e$th power of a complex number is $\equiv f^{\mu}$, the $e$th power of its conjugate will be $\equiv f^{q\mu}$, and so on (cf.~\emph{Gauss} Theor. res. biq. II.).

Let $\omega$ be a primitive eighth root of unity with $\omega^2 = i$, $\omega = \dfrac{1+i}{\sqrt{2}}$. For any complex integer $k$ not divisible by $q$, let the symbol $[k]$ denote the $\mu$th power of $\omega$ if $k^e \equiv f^{\mu} \;(\mathrm{mod.}\,q)$, so that $[k] = 1$ if $k^{\frac{1}{8}(q^2-1)} \equiv 1$, $[k] = \omega$ if $k^{\frac{1}{8}(q^2-1)} \equiv f$, $[k] = i$ if $k^{\frac{1}{8}(q^2-1)} \equiv i \equiv f^2$, and so on. The following relations for these symbols follow directly from the definition: $[k][l] = [kl]$, $[k]^{\nu} = [k^{\nu}]$, $[k] = [k']$ if $k \equiv k' \;(\mathrm{mod.}\,q)$, just as for \emph{Legendre} symbols; $[k]^8 = 1$, $[k]^{\nu} = [k]^{\nu'}$ if $\nu \equiv \nu' \;(\mathrm{mod.}\,8)$; \Pg{37:101} also $[x - yi] = [x + yi]^q = [x + yi]^3$, $[x - yi]^q = [x + yi] = [x - yi]^3$, and the like.

If $[k] = \omega^\mu$ and $\mu$ is an even number, then $\omega^\mu = i^{\frac{1}{2}\mu}$, so $[k] \equiv f^\mu \;(\mathrm{mod.}\,q) \equiv k^{\frac{1}{8}(q^2-1)}$. This congruence, however, has no meaning, at least in the theory of complex numbers composed of \emph{fourth} roots of unity, whenever $\mu$ is odd, since in that case $[k]$ is not equal to any power of $i$, as it is for an even value of $\mu$. But for an odd value of $\mu$ we have $[k]^5 = \omega^{5\mu} = (-\omega)^\mu = (-1)^\mu \omega^\mu = -[k]$, so $[k]^5 + [k] = 0$; further, $f^{5\mu} = (f^5)^\mu \equiv (-f)^\mu$, since $f^2 \equiv i$, $f^4 \equiv -1$, so $f^{5\mu} \equiv (-1)^\mu f^\mu \equiv -f^\mu$, $f^{5\mu} + f^\mu \equiv 0$, and hence $[k]^5 + [k] \equiv f^{5\mu} + f^\mu \equiv k^{5e} + k^e \;(\mathrm{mod.}\,q)$. This last congruence holds for even as well as odd values of $\mu$, since for even $\mu$ we already have $[k]^5 \equiv k^{5e}$, $[k] \equiv k^e$ separately.

A \emph{real} number coincides with its conjugate, so when $x$ is real we have $[x]^3 = [x]$, hence $[x]^2 = 1$, $[x] = \pm 1$, and in fact $[x] = \left(\frac{x}{q}\right)$; for here $[x] \equiv x^e \equiv x^{\frac{1}{2}(q-1)\pdot\frac{1}{4}(q+1)} \equiv \left(\frac{x}{q}\right)^{\frac{1}{4}(q+1)} = \left(\frac{x}{q}\right)^{2n+1} = \left(\frac{x}{q}\right)$. Finally, we also have $[i] = [f\Sic{255}]^2 \equiv i^e = i^{(4n+1)(2n+1)} = i^{2n+1} = (-1)^n i$, $[-1] = -1$, $[ix] = (-1)^n i \cdot \left(\frac{x}{q}\right)$, $[-x] = -\left(\frac{x}{q}\right)$.

It will be useful in what follows to note that when $k$ in the symbol $[k]$ varies over the $q^2 - 1$ terms of a complete system of residues $(\mathrm{mod.}\,q)$ left after excluding zero, we can substitute the terms of any other system of residues for those of the given system, since corresponding terms are congruent and $[k] = [k']$ if $k \equiv k' \;(\mathrm{mod.}\,q)$. For brevity, we will call the collection of the $q^2 - 1$ numbers left after removing the term divisible by the modulus from a complete system of residues $(\mathrm{mod.}\,q)$ a \emph{reduced} system of residues.

\Sec{§~2.}{§ 2}

We start our investigation with sums of the form $\EISsum [k]^\nu [k']^{-\nu}$, subject to the congruence $k + k' \equiv 1 + \alpha i \;(\mathrm{mod.}\,q)$. The sum is over $k$ and $k'$. These run independently through all the terms of a reduced system of residues, except that the condition $k + k' \equiv 1 + \alpha i \;(\mathrm{mod.}\,q)$ must \Pg{37:102} be satisfied. In this congruence $\alpha$ denotes a given \emph{real} integer, which we can of course increase by any real multiple\Sic{256} of $q$ without changing the value of the sum; $\nu$ denotes one of the four odd numbers 1, 3, 5, or 7. Denote the value of the sum in question for a given $\alpha$ by $\boldsymbol{S}_\alpha$.

For each fixed value of $k'$, set $k \equiv k'l$. Then $l$, like $k$, runs through a reduced system of residues. Under this substitution the general term of the sum becomes $[k'l]^\nu [k']^{-\nu} = [k']^\nu [l]^\nu [k']^{-\nu} = [l]^\nu$; the condition becomes $k'(1+l) \equiv 1+\alpha i$. Thus $k'(1+l)$, and hence $1+l$, can never be $\equiv 0$, so we must exclude the value $l \equiv -1$. For every other value of $l$, $k'$ can always be determined in one and only one way so as to satisfy the congruence $k'(1+l) \equiv 1+\alpha i$. Thus each value of $l$ in the sum $\EISsum[l]$ has one and only one corresponding value of $k'$, with the sole exception of $l \equiv -1$. So we find the value of $\boldsymbol{S}_\alpha$ simply by letting $l$ take all its values in $\EISsum[l]$ except $-1$ and dropping the condition altogether. We therefore have $\boldsymbol{S}_\alpha = \EISsum[l] - [-1]$. Now obviously $\EISsum[l] = 0$ when $l$ runs through all the terms of a reduced system of residues, and $[-1] = -1$; so we find $\boldsymbol{S}_\alpha = +1$ for every given value of $\alpha$.

Now let $\alpha$ itself take all the values $0, 1, 2, 3, \EISdots{4}\, q-1$ and consider the sum
\[ \boldsymbol{S}_0 + \boldsymbol{S}_1 + \boldsymbol{S}_2 + \boldsymbol{S}_3 + \EISdots{4} + \boldsymbol{S}_{q-1}, \]
whose value, by what we have proved so far, is $= 1+1+1+1+\EISdots{4}+1 = q$. If we put $k = x+yi$, $k' = x'+y'i$, this sum can be written as
\[ \EISsum[x+yi]^\nu [x'+y'i]^{-\nu}, \]
with the condition $x+x' \equiv 1$. Indeed, the original condition for $\boldsymbol{S}_\alpha$, namely $x+yi+x'+y'i \equiv 1+\alpha i$, splits into the following two: $x+x' \equiv 1$ and $y+y' \equiv \alpha$. Since we now put all the mutually incongruent numbers in place of $\alpha$, the second congruence says only that $y+y'$ is to be congruent to \emph{some} real number. So this congruence drops out altogether, and only the first, $x+x' \equiv 1$, remains. Let $\EISsum_{\{x+x' \equiv 1\}}[x+yi]^\nu [x'+y'i]^{-\nu} = \boldsymbol{T}$; then $\boldsymbol{T} = q$.

\leavevmode \Pg{37:103} In $\boldsymbol{T}$, $x$ and $x'$ cannot both be $\equiv 0$ at once, since that would contradict the condition. For $x \equiv 0$ we have $x' \equiv 1$, and for $x \equiv 1$, $x' \equiv 0$. The part of $\boldsymbol{T}$ corresponding to these two combinations 0, 1 and 1, 0 is $= \EISsum[yi]^{\nu} \times \EISsum[1 + y'i]^{-\nu} + \EISsum[1 + yi]^{\nu} \times \EISsum[y'i]^{-\nu}$ and vanishes because $\nu$ is odd, so $\EISsum[y]^{\nu} = \EISsum[y']^{\nu} = \EISleg{1}{q} + \EISleg{2}{q} + \EISdots{3} + \EISleg{q-1}{q} = 0$. As we can also see, for $x \equiv 0$ we cannot have $y \equiv 0$, and for $x' \equiv 0$ we cannot have $y' \equiv 0$, since the case of either $k$ or $k' \equiv 0$ was ruled out from the start. As the part of $\boldsymbol{T}$ just considered vanishes, we can assume, without changing the value of $\boldsymbol{T}$, that neither $x$ nor $x'$ is divisible by $q$. With that assumption, for each fixed pair $x$, $x'$ we are free to make the substitutions $y \equiv xz$, $y' \equiv x'z'$, since in each case $z$ and $z'$, just like $y$ and $y'$, run through all the numbers $0, 1, 2, \EISdots{3}\, q - 1$ or through real numbers congruent to them $(\mathrm{mod.}\,q)$; the general term becomes
\begin{align*}
[x + xzi]^{\nu}[x' + x'z'i]^{-\nu} &= [x]^{\nu}[x']^{-\nu}[1 + zi]^{\nu}[1 + z'i]^{-\nu} \\
&= \EISleg{x}{q}\EISleg{x'}{q}[1 + zi]^{\nu}\Sic{257}[1 + z'i]^{-\nu}.
\end{align*}
Looking at the four factors on the right, we see that $x$ and $x'$ occur only in the first two; the third contains only $z$, the fourth only $z'$. And since the condition contains only $x$ and $x'$ and neither $z$ nor $z'$, $\boldsymbol{T}$ now breaks up into a product of three sums. The first of these sums is $\EISsum\EISleg{x}{q}\EISleg{x'}{q}$, with the condition $x + x' \equiv 1\;(\mathrm{mod.}\,q)$, where $x$ and $x'$ run from 1 to $q - 1$; the other two are $\EISsum[1 + zi]^{\pm\nu}$, where $z$ runs through the values $0, 1, 2, \EISdots{3}\, q - 1$ and there is no further condition.

To determine the first of these three sums, we can, as is allowed, put $xx'$ in place of $x$ for each fixed value of $x'$. We thus get $\EISsum\EISleg{xx'}{q}\EISleg{x'}{q} = \EISsum\EISleg{x}{q}\EISleg{x'}{q}^{2} = \EISsum\EISleg{x}{q}$, with the condition $xx' + x' \equiv 1$, so $x'(x + 1) \equiv 1$. By this condition the value $x \equiv -1$, which makes $x + 1 \equiv 0$, must be excluded. For every other value of $x$ the congruence can be satisfied, and $x'$ can be determined in only one way for a given $x$. So we get $\EISsum\EISleg{x}{q}$ with the value $x = -1$ excluded, that is, \Pg{37:104}
\[ \EISleg{1}{q}+\EISleg{2}{q}+\EISdots{3}+\EISleg{q-1}{q}-\EISleg{-1}{q} = -\EISleg{-1}{q} = +1, \]
since $\EISleg{-1}{q} = -1$. Thus the first sum has value $= +1$, and so the product of the other two is $= \boldsymbol{T} = q$. The result of all this is
\[ \EISsum[1+zi]^{\nu}\cdot\EISsum[1+zi]^{-\nu} = q, \tag*{(1.)} \]
where $\nu$ denotes any odd number, and in the two sums whose product is $= q$, $z$ runs through the $q$ values $0$, $1$, $2$, \EISdots{3} $q-1$.

\Sec{§~3.}{§ 3}

The series
\[ \EISsum[1+zi]^{\nu} = [1]^{\nu}+[1+i]^{\nu}+[1+2i]^{\nu}+[1+3i]^{\nu}+\EISdots{3}+[1+(q-1)i]^{\nu} \]
is a sum of $q$ powers of $\omega$, so it equals a complex integer composed of eighth roots of unity. To make its meaning clearer, let $\sigma_0$ be the number of values of $z$ for which $[1+zi] = 1$, $\sigma_1$ the number for which $[1+zi] = \omega$, $\sigma_2$ the number for which $[1+zi] = \omega^2 = i$, and so on up to $\sigma_7$, the number of values of $z$ that make $[1+zi] = \omega^7 = -i\omega$. If we further define the polynomial for an arbitrary value of $u$ by
\[ \sigma_0+\sigma_1 u+\sigma_2 u^2+\EISdots{3}+\sigma_7 u^7 = \varphi(u), \]
then $\EISsum[1+zi] = \varphi(\omega)$, $\EISsum[1+zi]^3 = \varphi(\omega^3)$, $\EISsum[1+zi]^5 = \varphi(\omega^5)$, $\EISsum[1+zi]^7 = \varphi(\omega^7)$, and equation (1.) contains the two formulas
\[ \varphi(\omega)\varphi(\omega^7) = q, \qquad \varphi(\omega^3)\varphi(\omega^5) = q. \]

There are remarkable relations among the eight real integers $\sigma_0$, $\sigma_1$, \EISdots{3} $\sigma_7$. First, $\varphi(\omega) = \varphi(\omega^3)$, $\varphi(\omega^5) = \varphi(\omega^7)$, and in general $\varphi(\omega^{\nu}) = \varphi(\omega^{3\nu})$. For every value of $z$ we have $[1+zi]^3 = [1+zi]^q = [1-zi]$, so $\EISsum[1+zi]^{3\nu} = \EISsum[1-zi]^{\nu}$; and since $-z$ runs through a complete real system of residues $(\mathrm{mod.}\,q)$ just as $z$ does, the latter sum is again $= \EISsum[1+zi]^{\nu}$. Thus $\EISsum[1+zi]^{3\nu} = \EISsum[1+zi]^{\nu}$, $\varphi(\omega^{3\nu}) = \varphi(\omega^{\nu})$ for every even or odd value of $\nu$. If we put $\sigma_0-\sigma_4 = \boldsymbol{A}$, $\sigma_1-\sigma_5 = \boldsymbol{B}$, $\sigma_2-\sigma_6 = \boldsymbol{C}$, $\sigma_3-\sigma_7 = \boldsymbol{D}$, then, as we see directly from the form of $\varphi(u)$,
\begin{align*}
\varphi(\omega) &= \boldsymbol{A}+\boldsymbol{C}i+\omega(\boldsymbol{B}+\boldsymbol{D}i),\\
\varphi(\omega^3) &= \boldsymbol{A}-\boldsymbol{C}i+\omega(\boldsymbol{D}+\boldsymbol{B}i),\\
\varphi(\omega^5) &= \boldsymbol{A}+\boldsymbol{C}i-\omega(\boldsymbol{B}+\boldsymbol{D}i),\\
\varphi(\omega^7) &= \boldsymbol{A}-\boldsymbol{C}i-\omega(\boldsymbol{D}+\boldsymbol{B}i);
\end{align*}
\Pg{37:105} and since $\varphi(\omega) = \varphi(\omega^3)$, $\varphi(\omega^5) = \varphi(\omega^7)$, we must have $\boldsymbol{A} + \boldsymbol{C}i = \boldsymbol{A} - \boldsymbol{C}i$, $\boldsymbol{B} + \boldsymbol{D}i = \boldsymbol{D} + \boldsymbol{B}i$, so $\boldsymbol{C} = 0$ and $\boldsymbol{B} = \boldsymbol{D}$. Hence those four complex numbers take the simpler form
\begin{align*}
\varphi(\omega) &= \varphi(\omega^3) &&= \boldsymbol{A} + \omega(1+i)\boldsymbol{B},\\
\varphi(\omega^5) &= \varphi(\omega^7) &&= \boldsymbol{A} - \omega(1+i)\boldsymbol{B}.
\end{align*}
Now $\omega = \frac{1+i}{\sqrt{2}}$, $\omega(1+i) = \frac{2i}{\sqrt{2}} = i\sqrt{2} = \sqrt{-2}$, so
\[ \varphi(\omega) = \varphi(\omega^3) = \boldsymbol{A} + \boldsymbol{B}\sqrt{-2}, \qquad \varphi(\omega^5) = \varphi(\omega^7) = \boldsymbol{A} - \boldsymbol{B}\sqrt{-2}, \]
and equation (1.) becomes
\[ q = (\boldsymbol{A} + \boldsymbol{B}\sqrt{-2})(\boldsymbol{A} - \boldsymbol{B}\sqrt{-2}) = \boldsymbol{A}^2 + 2\boldsymbol{B}^2, \tag*{(2.)} \]
which proves \emph{a priori} that $q$ can be decomposed into the fundamental quadratic form with determinant $-2$.

The relations $\boldsymbol{C} = 0$ and $\boldsymbol{B} = \boldsymbol{D}$ give $\sigma_2 = \sigma_6$ ($\alpha$.) and $\sigma_1 + \sigma_7 = \sigma_3 + \sigma_5$ ($\beta$.). Further relations come from considering $\varphi(\pm i)$, $\varphi(-1)$, and $\varphi(1)$. The sum $\EISsum[k]^\nu = \EISsum[x + yi]^\nu$ extends over all terms $k$ of a complex reduced system of residues (mod. $q$), so that $x$ and $y$ independently run through all the numbers in the sequence $0, 1, 2, \EISdots{3}\, q - 1$ except the combination 0, 0. Clearly it vanishes for any value of $\nu$ not divisible by 8; if $\nu$ is divisible by 8 the sum is $= q^2 - 1$. The part of the sum corresponding to the special value $x = 0$ is $\EISsum[yi]^\nu = [i]^\nu \EISsum\EISleg{y}{q}^\nu$, where $y$ runs from 1 to $q - 1$. It vanishes when $\nu$ is odd, but for an even $\nu$ it becomes $= [i]^\nu(q-1) = (-1)^{\frac{1}{2}\nu}(q-1)$. For each other fixed, nonzero value of $x$, put $y \equiv xz \;(\mathrm{mod.}\,q)$. Then $z$ runs through the values $0, 1, 2, \EISdots{4}\, q - 1$ along with $y$, and the rest of the sum becomes $\EISsum[x + xzi]^\nu = \EISsum[x]^\nu \cdot \EISsum[1 + zi]^\nu$; but $\EISsum[x]^\nu = \EISsum\EISleg{x}{q}^\nu = q - 1$ when $\nu$ is even. Thus for an even value of $\nu$ not divisible by 8, we get $0 = (-1)^{\frac{1}{2}\nu}(q-1) + (q-1)\EISsum[1 + zi]^\nu$, so $\EISsum[1 + zi]^\nu = -(-1)^{\frac{1}{2}\nu}$, that is, $\EISsum[1 + zi]^{\pm 2} = +1$, $\EISsum[1 + zi]^4 = -1$, $\varphi(\pm i) = 1$, $\varphi(-1) = -1$. Since $\varphi(\pm i)$ is $= (\sigma_0 - \sigma_2 + \sigma_4 - \sigma_6) \pm i(\sigma_1 - \sigma_3 + \sigma_5 - \sigma_7)$, we have $\sigma_0 - \sigma_2 + \sigma_4 - \sigma_6 = 1$ ($\gamma$.), $\sigma_1 - \sigma_3 + \sigma_5 - \sigma_7 = 0$ ($\delta$.); $\varphi(-1)$ equals the sum of all the $\sigma$ with even index, minus the sum of all the $\sigma$ with odd index, so this difference is $= -1$ ($\varepsilon$.). Finally, the sum of all eight $\sigma$, or $\varphi(1)$, equals the total number of $z$, so it is $= q$ ($\zeta$.). From the \Pg{37:106} six equations that thus hold among the eight counts $\sigma$, six of these counts can either be determined completely or expressed in terms of the other two; we choose $\sigma_0$ and $\sigma_1$ to express the other six. Since $\sigma_1 + \sigma_7 = \sigma_3 + \sigma_5$ $(\beta.)$ and $\sigma_1 - \sigma_7 = \sigma_3 - \sigma_5$ $(\delta.)$, addition and subtraction give $\sigma_1 = \sigma_3$, $\sigma_7 = \sigma_5$. Now substituting in the remaining equations $\sigma_1$ for $\sigma_3$, $\sigma_5$ for $\sigma_7$, and $\sigma_2$ for $\sigma_6$ $(\alpha.)$, we get
\begin{gather*}
\sigma_0 - 2\sigma_2 + \sigma_4 = 1\;\;(\gamma.), \qquad \sigma_0 + 2\sigma_2 + \sigma_4 - 2(\sigma_1 + \sigma_5) = -1\;\;(\varepsilon.), \\
\sigma_0 + 2\sigma_2 + \sigma_4 + 2(\sigma_1 + \sigma_5) = q\;\;(\zeta.).
\end{gather*}
Adding and subtracting the last two equations gives $\sigma_0 + 2\sigma_2 + \sigma_4 = \frac{1}{2}(q - 1) = 4n + 1$, $\sigma_1 + \sigma_5 = \frac{1}{4}(q + 1) = 2n + 1$. The first of these, combined with $(\gamma.)$, gives $\sigma_0 + \sigma_4 = 2n + 1$, $\sigma_2 = n$. So altogether we have the following system of relations: $\sigma_0 + \sigma_4 = \sigma_1 + \sigma_5 = \sigma_3 + \sigma_7 = 2n + 1 = \frac{1}{4}(q + 1)$, $\sigma_2 = \sigma_6 = n = \frac{1}{8}(q - 3)$, $\sigma_1 = \sigma_3$, $\sigma_5 = \sigma_7$, $\boldsymbol{A} = \sigma_0 - \sigma_4 = 2\sigma_0 - \frac{1}{4}(q + 1)$, $\boldsymbol{B} = \sigma_1 - \sigma_5 = 2\sigma_1 - \frac{1}{4}(q + 1)$ (3.).

\Sec{§~4.}{§ 4}

It is especially important to express the value of $\boldsymbol{A}$ in terms of $\sigma_0$ alone in the form $\boldsymbol{A} = 2\sigma_0 - \frac{1}{4}(q + 1) = 2\sigma_0 - (2n + 1)$. It lets us tell what remainder $\boldsymbol{A}$ leaves on division by 4, and so determines the sign of $\boldsymbol{A}$ in the decomposition $q = \boldsymbol{A}^2 + 2\boldsymbol{B}^2$. It is easy to show, in fact, that $\sigma_0$ is always odd. Indeed, $\sigma_0$ denotes the number of incongruent real values of $z$ that make $(1 + zi)^e \equiv 1 \;(\mathrm{mod.}\,q)$. Now $1 - zi \equiv (1 + zi)^q$, and hence $(1 + zi)^{qe} \equiv (1 - zi)^e \equiv 1$, so $1 - zi$ always has the same property as $1 + zi$. Thus among the values of $z$ counted by $\sigma_0$, $+z$ and $-z$ always occur together. And since 0 is among them and $z \equiv 0$ is the only value of $z$ that makes $+z \equiv -z$, 0 stands alone and all the remaining values of $z$ come in pairs. The total count, namely $\sigma_0$, is therefore odd. It follows that $2\sigma_0 \equiv 2 \;(\mathrm{mod.}\,4)$, $2\sigma_0 - (2n + 1) \equiv 1 - 2n \equiv 2n + 1 \;(\mathrm{mod.}\,4)$, so
\[
\boldsymbol{A} \equiv 2n + 1 \equiv \frac{1}{4}(q + 1) \;(\mathrm{mod.}\,4); \tag*{(4.)}
\]
that is, for the primes $q \equiv 3 \;(\mathrm{mod.}\,16)$, $\boldsymbol{A}$ is positive or negative according as its value apart from the sign is $\equiv 1$ or $\equiv 3$ $(\mathrm{mod.}\,4)$, while for the primes $q \equiv 11 \;(\mathrm{mod.}\,16)$ the reverse holds. As for the sign of $\boldsymbol{B}$, it depends on the choice of the root $f$ of the congruence $f^2 \equiv i \;(\mathrm{mod.}\,q)$ (§~1), as we can easily see from the equation $\boldsymbol{B} = \sigma_1 - \sigma_5$ \Pg{37:107}. The method just used shows that $\boldsymbol{B}$ changes sign along with $f$. The closer connection between these two elements, each of which determines the other, is given, as we will see later, by the congruence $\boldsymbol{A}+(1+i)f\pdot\boldsymbol{B}\equiv 0\;(\mathrm{mod.}\,q)$, or better still by the congruence $\boldsymbol{A}+\boldsymbol{B}v\equiv 0\;(\mathrm{mod.}\,q)$, which contains only real terms, where, as in §~1, $v^2\equiv -2\;(\mathrm{mod.}\,q)$ and $(1+i)f\equiv v$.

Let me put here some consequences of what precedes, which show the results so far from a few new points of view. The numbers counted by $\sigma_0$ satisfy two conditions: first, they satisfy the congruence $k^e\equiv 1\;(\mathrm{mod.}\,q)$, and second, their real part is $\equiv 1\;(\mathrm{mod.}\,q)$. The second condition can also be expressed as a congruence. For if we put $1+zi=k$, we get $k^q\equiv 1-zi$, $k^q+k\equiv 2$, hence $k^q+k-2\equiv 0$. This last congruence is satisfied by all the $q$ numbers of the form $1+zi$, where $z$ can take all the values $0, 1, 2, \EISdots{3}\, q-1$; so the congruence has as many roots as its degree. The same holds for the first congruence $k^e-1\equiv 0$. The $\sigma_0$ numbers in question satisfy both congruences at once: they are thus the roots of the greatest common divisor of the two congruences. So the degree of this greatest common divisor is $=\sigma_0$. If, then, we find the greatest common divisor of the two functions $k^e-1$ and $k^q+k-2$ as in algebra, except that all multiples of $q$ are to be dropped, we get a function whose degree gives the value of $\sigma_0$. This, by the formula $\boldsymbol{A}=2\sigma_0-\frac{1}{4}(q+1)$, also gives the value of $\boldsymbol{A}$ in the decomposition $q=\boldsymbol{A}^2+2\boldsymbol{B}^2$. I have found that for primes $q$ of the form $8n+5$, the degree of the greatest common divisor of the same two congruences determines, in much the same way, the decomposition into the sum of two squares.

It is easy to see that all the numbers $x+yi$ whose $e$th power is $\equiv 1\;(\mathrm{mod.}\,q)$ are the residues of eighth powers $(\mathrm{mod.}\,q)$ and that under this assumption we can put $x+yi\equiv(\xi+\eta i)^8$. It is also clear that $\sqrt[8]{(x+yi)}$ $(\mathrm{mod.}\,q)$ has eight distinct values, all found from any one of them by multiplication by powers of $f$. If we consider only the residues of eighth powers of the form $1+zi$, we must add the condition that the real part of $(\xi+\eta i)^8$ be congruent \Pg{37:108} to unity. So the congruence
\[ \xi^8 - 28\xi^6\eta^2 + 70\xi^4\eta^4 - 28\xi^2\eta^6 + \eta^8 \equiv 1 \;(\mathrm{mod.}\,q) \]
must be satisfied, and $\sigma_0$ therefore gives one eighth of the number of real pairs $\xi$, $\eta$ that solve this congruence in two variables. The problem of solving this congruence can be reduced very easily to the question of how many real, mutually incongruent values of $x$ make the expression $x^8 - 28x^6 + 70x^4 - 28x^2 + 1$ congruent to a quadratic residue (mod. $q$), and how many make it congruent to a quadratic nonresidue. But I cannot spend any more time on these remarks in passing, and I return to the main subject of the investigation.

\Sec{§~5.}{§ 5}

In the polynomial $\varphi(u) = \sigma_0 + \sigma_1 u + \sigma_2 u^2 + \EISdots{4} + \sigma_7 u^7$ we are to substitute powers of $f$ for $u$ and see what residue $\varphi(f^\nu)$ gives (mod. $q$). For even values of $\nu$, $\varphi(f^\nu) \equiv \varphi(\omega^\nu)$, and $\varphi(\omega^\nu)$ was completely determined above for this case, namely $\varphi(i) = \varphi(-i) = 1$, $\varphi(-1) = -1$, $\varphi(1) = q \equiv 0$. So only odd values of $\nu$ remain. For these we have, to begin with, $\varphi(f) \equiv \varphi(f^3)$ and $\varphi(f^5) \equiv \varphi(f^7)$, for the same reasons that gave $\varphi(\omega) = \varphi(\omega^3)$, $\varphi(\omega^5) = \varphi(\omega^7)$ above.

In general, for every value of $\nu$, $\varphi(f^\nu) \equiv \EISsum(1+zi)^{\nu e} \;(\mathrm{mod.}\,q)$. For the $\sigma_0$ values of $z$ that make $[1+zi] = 1$, we have $(1+zi)^{\nu e} \equiv 1$, for the $\sigma_1$ values of $z$ that make $[1+zi] = \omega$, we have $(1+zi)^{\nu e} \equiv f^\nu$, and so on, and finally for the $\sigma_7$ values of $z$ that make $[1+zi] = \omega^7$, we have $(1+zi)^{\nu e}\Sic{259} \equiv f^{7\nu}$. This follows directly from the definition of the symbols [ ] in §~1. The question, then, is to determine the sums $\EISsum(1+zi)^{\nu e} \;(\mathrm{mod.}\,q)$.

If we expand the power $(1+zi)^{\nu e}$ by the binomial theorem, then, since $e > q$, we get \emph{very many} powers of $z$ whose exponent is divisible by $q-1$. This makes the sums in question much harder to deal with than the analogous sums already considered by \emph{Gauss} in the first part of his theory of biquadratic residues. After all, as is well known, to find the residue of a sum of the form $\EISsum \boldsymbol{F}(z)$, where $z$ runs through the values $0, 1, 2, \EISdots{4}\, q-1$ and $\boldsymbol{F}(z)$ denotes any polynomial in $z$, we need only consider the terms of $\boldsymbol{F}(z)$ whose exponents are divisible by $q-1$, since $\EISsum z^\mu \equiv 0$ if $\mu$ is not divisible by $q-1$, \Pg{37:109} or if $\mu = 0$, whereas $\EISsum z^{\mu} \equiv q - 1 \equiv -1\;(\mathrm{mod.}\,q)$ if $\mu$ is a nonzero multiple of $q - 1$.

If we take $\nu < 8$, as we may, and set $\nu e = \alpha + \beta q$, with $\alpha$ and $\beta$ both nonnegative and $< q$, then
\[ (1+zi)^{\nu e} = (1+zi)^{\alpha}(1+zi)^{q\beta} \equiv (1+zi)^{\alpha}(1-zi)^{\beta}; \]
so $\EISsum(1+zi)^{\nu e} \equiv \EISsum(1+zi)^{\alpha}(1-zi)^{\beta}$. The general term now has degree $\alpha + \beta$ in $z$, and since $\alpha + \beta < 2(q-1)$, it can contain at most \emph{one} power of $z$ whose exponent is divisible by $q - 1$, namely $z^{q-1}$ itself. If $\alpha + \beta$ is smaller still, $< q - 1$, the expansion of the general term contains only powers of $z$ whose exponents are $< q - 1$, and in this case the whole sum is $\equiv 0\;(\mathrm{mod.}\,q)$, and hence also $\varphi(f^{\nu}) \equiv 0\;(\mathrm{mod.}\,q)$. In the opposite case, when $\alpha + \beta > q - 1$, it is congruent to the negative of the coefficient of $z^{q-1}$ in $(1+zi)^{\alpha}(1-zi)^{\beta}$. The values of $\alpha$ and $\beta$ for $\nu = 1, 3, 5, 7$ are calculated in the following table:
\begin{align*}
\nu = 1, \quad \tfrac{1}{8}(q^2-1) = {} & \phantom{3}e = 3n+1+nq, && \alpha = 3n+1, && \beta = n;\\
\nu = 3, \quad \tfrac{3}{8}(q^2-1) = {} & 3e = n+(3n+1)q, && \alpha = n, && \beta = 3n+1;\\
\nu = 5, \quad \tfrac{5}{8}(q^2-1) = {} & 5e = 7n+2+(5n+1)q, && \alpha = 7n+2, && \beta = 5n+1;\\
\nu = 7, \quad \tfrac{7}{8}(q^2-1) = {} & 7e = 5n+1+(7n+2)q, && \alpha = 5n+1, && \beta = 7n+2,
\end{align*}
where, as always, we put $q = 8n+3$. This shows that for $\nu = 1$ and $\nu = 3$, $\alpha + \beta = 4n+1 < q - 1$, so $\varphi(f)$ and $\varphi(f^3)$ are $\equiv 0\;(\mathrm{mod.}\,q)$; for $\nu = 5$ and $\nu = 7$, on the other hand, $\alpha + \beta = 12n+3$, so it is $> q - 1$, and hence we have $\varphi(f^5) \equiv \varphi(f^7) \equiv \EISsum(1+zi)^{7n+2}(1-zi)^{5n+1} \equiv \EISsum(1+zi)^{5n+1}(1-zi)^{7n+2} \equiv$ the negative of the coefficient of $z^{q-1}$ in the general term of either sum. Let this coefficient be $= \varDelta$, and set
\begin{align*}
(1+zi)^{7n+2} &= 1 + \boldsymbol{K}_1 z + \boldsymbol{K}_2 z^2 + \EISdots{4} + \boldsymbol{K}_{7n+2} z^{7n+2},\\
(1-zi)^{5n+1} &= 1 + \boldsymbol{L}_1 z + \boldsymbol{L}_2 z^2 + \EISdots{4} + \boldsymbol{L}_{5n+1} z^{5n+1}.
\end{align*}
Then, since $q - 1 = 8n+2 = (5n+1)+(3n+1) = (7n+2)+n$, the coefficient we want is $\varDelta = \boldsymbol{K}_{3n+1}\boldsymbol{L}_{5n+1} + \boldsymbol{K}_{3n+2}\boldsymbol{L}_{5n} + \boldsymbol{K}_{3n+3}\boldsymbol{L}_{5n-1} + \EISdots{4} + \boldsymbol{K}_{7n+2}\boldsymbol{L}_{n}$. Now in general $\boldsymbol{K}_{\mu} = i^{\mu}\frac{(7n+2)!}{\mu!(7n+2-\mu)!}$ and $\boldsymbol{L}_{\mu} = (-i)^{\mu}\frac{(5n+1)!}{\mu!(5n+1-\mu)!}$, where $x!$ always denotes the product of the natural numbers $1\pdot 2\pdot 3\EISdots{4}x$. Thus $\varDelta$ is a sum of terms of the form
\[ i^{\mu}(-i)^{\mu'}\frac{(7n+2)!(5n+1)!}{\mu!(7n+2-\mu)!\mu'!(5n+1-\mu')!}; \]
$\mu$ runs from $3n+1$ to $7n+2$, $\mu'$ runs from $5n+1$ down \Pg{37:110} to $n$, and we always have $\mu+\mu' = 8n+2 = q-1$. If we put $5n+1-\mu' = \nu$, we get $\mu' = 5n+1-\nu$, $\nu$ runs upward from 0 to $4n+1$, and we have $\mu+\mu' = 5n+1+\mu-\nu = 8n+2$, so $\mu = \nu+3n+1$. Thus the general term of $\varDelta$ goes over into
\[ i^{\nu+3n+1}(-i)^{5n+1-\nu}\frac{(7n+2)!(5n+1)!}{(\nu+3n+1)!(4n+1-\nu)!(5n+1-\nu)!\nu!}. \]
To simplify this expression further, note that in its denominator $(\nu+3n+1)+(5n+1-\nu) = 8n+2 = q-1$ for every value of $\nu$. Now in general, if $a$ and $b$ are two positive integers whose sum is $a+b = q-1$, then $a!b! \equiv -(-1)^a \equiv -(-1)^b \;(\mathrm{mod.}\,q)$. For by \emph{Wilson}'s theorem $1\pdot 2\EISdots{4}a\times(a+1)(a+2)\EISdots{4}(q-1) \equiv -1$, and since by assumption $a+1 \equiv -b$, $a+2 \equiv -b+1 \equiv -(b-1)$, $a+3 \equiv -(b-2)$, and so on, we get $1\pdot 2\EISdots{4}a \times (-1)^b\pdot b(b-1)(b-2)\EISdots{4}1 \equiv -1$, and the claim follows. We may therefore replace the product of the two factorials in the denominator, $(\nu+3n+1)!(5n+1-\nu)!$, by $-(-1)^{5n+1-\nu}$, dropping multiples of $q$, which we are free to do in this calculation since neither the numerator nor the denominator of the expression above is divisible by $q$. If we also divide $(-i)^{5n+1-\nu}$ by $(-1)^{5n+1-\nu}$ and combine $i^{\nu+3n+1}$ with $i^{5n+1-\nu}$ into $i^{8n+2} = -1$, all that remains is
\[ \frac{(7n+2)!(5n+1)!}{\nu!(4n+1-\nu)!}. \]
The sum over $\nu$, which gives $\varDelta$, can now be taken on this simpler expression by the binomial theorem. We have
\[ \EISsum_{\nu=0}^{\nu=4n+1}\frac{(4n+1)!}{\nu!(4n+1-\nu)!} = (1+1)^{4n+1} = 2^{4n+1}, \]
so since the numerators that do not contain $\nu$ can be taken out of the sum as constant factors,
\[ \varDelta \equiv 2^{4n+1}\frac{(7n+2)!(5n+1)!}{(4n+1)!}. \]
Now that $\varDelta$ has first been expressed \emph{as a single term}, we can put this expression in various simpler forms. To get rid of the power of 2, note that $2^{4n+1} = 2^{\frac{1}{2}(q-1)} \equiv -1$, since 2 is a quadratic nonresidue to $q = 8n+3$. Also, by the observation above that $a!b! \equiv -(-1)^a \equiv -(-1)^b$ whenever $a+b = q-1$, we can replace $(7n+2)!$ and $(5n+1)!$ in the numerator by $n!$ and $(3n+1)!$ in the denominator, and $(4n+1)!$ in the denominator by $(4n+1)!$ in the numerator. We must, however, \Pg{37:111} multiply by $-(-1)^n$, $-(-1)^{3n+1}$ and divide by $-(-1)^{4n+1}$, so that altogether we multiply by $-1$, and since this $-$ cancels the one from $2^{4n+1}$, we get
\[ \varDelta \equiv \frac{(4n+1)!}{n!(3n+1)!}\;(\mathrm{mod.}\,q); \]
hence $\varphi(f^5) \equiv \varphi(f^7) \equiv -\varDelta \equiv -\frac{(4n+1)!}{n!(3n+1)!}$.

\Sec{§~6.}{§ 6}

Since $f^2 \equiv i$, the even powers of $f$ are congruent to the corresponding powers of $\omega$, so if we set, as in §~3, $\sigma_0 - \sigma_4 = \boldsymbol{A}$, $\sigma_1 - \sigma_5 = \boldsymbol{B}$, $\sigma_2 - \sigma_6 = \boldsymbol{C}$, $\sigma_3 - \sigma_7 = \boldsymbol{D}$, we have
\begin{align*}
\varphi(f) &\equiv \boldsymbol{A} + \boldsymbol{C}i + f(\boldsymbol{B} + \boldsymbol{D}i), \\
\varphi(f^3) &\equiv \boldsymbol{A} - \boldsymbol{C}i + f(\boldsymbol{D} + \boldsymbol{B}i), \\
\varphi(f^5) &\equiv \boldsymbol{A} + \boldsymbol{C}i - f(\boldsymbol{B} + \boldsymbol{D}i), \\
\varphi(f^7) &\equiv \boldsymbol{A} - \boldsymbol{C}i - f(\boldsymbol{D} + \boldsymbol{B}i);
\end{align*}
and since §~3 already gave $\boldsymbol{C} = 0$, $\boldsymbol{B} = \boldsymbol{D}$, we have
\begin{align*}
\varphi(f) &\equiv \varphi(f^3) \equiv \boldsymbol{A} + f(1+i)\boldsymbol{B}, \\
\varphi(f^5) &\equiv \varphi(f^7) \equiv \boldsymbol{A} - f(1+i)\boldsymbol{B}.
\end{align*}
Combining this way of writing the expressions with the results of the preceding section, we get $\boldsymbol{A} + f(1+i)\boldsymbol{B} \equiv \boldsymbol{A} + \boldsymbol{B}v \equiv 0$ and $\boldsymbol{A} - f(1+i)\boldsymbol{B} \equiv \boldsymbol{A} - \boldsymbol{B}v \equiv -\varDelta$. The first congruence shows the relation between $\boldsymbol{B}$ and $f$ or $v$, as already noted in §~4; combined with the second congruence by addition and subtraction, it gives
\[ 2\boldsymbol{A} \equiv -\varDelta \quad \mathrm{and} \quad 2\boldsymbol{B}v \equiv \varDelta\;(\mathrm{mod.}\,q). \]
Thus $\boldsymbol{A}$ in the decomposition $q = \boldsymbol{A}^2 + 2\boldsymbol{B}^2$ satisfies the congruence $2\boldsymbol{A} \equiv -\varDelta\;(\mathrm{mod.}\,q)$. Since $\pm\boldsymbol{A} < \sqrt{q} < \frac{1}{2}q$, $\boldsymbol{A}$ is the least absolute residue of $-\frac{1}{2}\varDelta\;(\mathrm{mod.}\,q)$, and since we also found $\boldsymbol{A} \equiv \frac{1}{4}(q+1)\;(\mathrm{mod.}\,4)$ in §~4 above, this least absolute residue must have the sign that makes it $\equiv \frac{1}{4}(q+1)\;(\mathrm{mod.}\,4) \equiv 2n+1$, or, what is the same thing, $\equiv (-1)^n\;(\mathrm{mod.}\,4)$. All that precedes, then, contains the proof of the following theorem:

``If any prime $q = 8n+3$ is decomposed in the form $\boldsymbol{A}^2 + 2\boldsymbol{B}^2$, then $\boldsymbol{A}$ is the least absolute residue of $-\frac{1}{2}\frac{(4n+1)!}{n!(3n+1)!}\;(\mathrm{mod.}\,q)$, and this least absolute residue, with its sign, is $\equiv (-1)^n\;(\mathrm{mod.}\,4)$; also, $\boldsymbol{A} = 4\tau + 1 - 2n$, where $\tau$ denotes the number of values of $z$ in the \Pg{37:112} sequence $1, 2, \EISdots{4}\, \frac{1}{2}(q-1)$ for which $1+zi$ is a residue of eighth powers modulo $q$, or $(1+zi)^{\frac{1}{8}(q^2-1)} \equiv 1 \;(\mathrm{mod.}\,q)$ holds.''

The second part of the theorem is my own; the first was stated by \emph{Stern} in a somewhat different way. The formulation given here, which makes the sign of $\boldsymbol{A}$ clear from the linear form of $q$ itself $(\mathrm{mod.}\,16)$, seems to me to be the primitive form of the theorem. In any case, it is easy to pass to \emph{Stern's} formulation. Let us first note that $\boldsymbol{B}$ \emph{cannot be even}: for if $\boldsymbol{B}$ were even, we would have $\boldsymbol{B}^2 \equiv 0 \;(\mathrm{mod.}\,4)$, $2\boldsymbol{B}^2 \equiv 0 \;(\mathrm{mod.}\,8)$, $q = \boldsymbol{A}^2 + 2\boldsymbol{B}^2 \equiv \boldsymbol{A}^2 \equiv 1 \;(\mathrm{mod.}\,8)$, contrary to the hypothesis. So $\boldsymbol{B}$ is \emph{odd,} as is already clear from $\boldsymbol{B} = 2\sigma_1 - \frac{1}{4}(q+1)$ (§~3); consequently, $\boldsymbol{B}^2 \equiv 1 \;(\mathrm{mod.}\,8)$, $2\boldsymbol{B}^2 \equiv 2 \;(\mathrm{mod.}\,16)$, $q \equiv \boldsymbol{A}^2 + 2$, $8n + 1 \equiv \boldsymbol{A}^2 \;(\mathrm{mod.}\,16)$, $\frac{1}{8}(\boldsymbol{A}^2 - 1) \equiv n \;(\mathrm{mod.}\,2)$, that is, $n$ is \emph{even} if $\boldsymbol{A} \equiv \pm 1 \;(\mathrm{mod.}\,8)$ and \emph{odd} if $\boldsymbol{A} \equiv \pm 3 \;(\mathrm{mod.}\,8)$. In the power $(-1)^n$ we may therefore replace the exponent $n$ by $\frac{1}{8}(\boldsymbol{A}^2 - 1)$, and the least absolute residue of $-\frac{1}{2}\cdot\frac{(4n+1)!}{n!(3n+1)!} \;(\mathrm{mod.}\,q)$ is $\equiv 1 \;(\mathrm{mod.}\,4)$ if $\boldsymbol{A} \equiv \pm 1 \;(\mathrm{mod.}\,8)$; on the other hand, it is $\equiv -1 \;(\mathrm{mod.}\,4)$ if $\boldsymbol{A} \equiv \pm 3 \;(\mathrm{mod.}\,8)$. It is therefore $\equiv 1 \;(\mathrm{mod.}\,4)$ if, apart from its sign, it is $\equiv 1$ or $\equiv 7 \;(\mathrm{mod.}\,8)$; on the other hand, it is $\equiv 3 \;(\mathrm{mod.}\,4)$ if, apart from its sign, it is $\equiv 3$ or $\equiv 5 \;(\mathrm{mod.}\,8)$. That is, the least absolute residue in question comes out of the formula with a positive sign if it is $\equiv 1$ or $\equiv 3 \;(\mathrm{mod.}\,8)$, and with a negative sign if, apart from its sign, it is $\equiv 5$ or $\equiv 7 \;(\mathrm{mod.}\,8)$. If we determine the root of the first square in the decomposition of $q$ by taking the least absolute residue of $+\frac{1}{2}\cdot\frac{(4n+1)!}{n!(3n+1)!}$, the reverse of course applies. Except for the prime 3, we can always write $\frac{(3n+2)(3n+3)\EISdots{4}(4n+1)}{1\pdot 2\EISdots{4}n}$ in place of $\frac{(4n+1)!}{n!(3n+1)!}$. We can also determine $f$ or $v$, and hence $\boldsymbol{B}$, on its own by a congruence $(\mathrm{mod.}\,q)$, starting from the easily proved congruence $f \equiv \EISprod(x - yi) \;(\mathrm{mod.}\,q)$, in which the product is taken over the values $x = 1, 2, \EISdots{4}\, \frac{1}{2}(q-1)$ and over the same values of $y$; but I have not found a result of any great elegance along these lines.

\emph{Stern} gives his theorem several other forms. But since he himself has already derived these various forms from one another, as can be seen in the place cited, there is no need \Pg{37:113} to dwell on them any longer. I therefore leave the primes $8n+3$ and turn to those of the form $7n+2$ and $7n+4$.

\par\Needspace{10\baselineskip}%
\Sec{On the primes $7n+2$ and $7n+4$.}{On the primes 7n+2 and 7n+4.}

\Keep\Sec{§~7.}{§ 7}

Just as the ordinary complex numbers were the basis for the primes $8n+3$, complex numbers of another kind must be the basis for the primes $7n+2, 4$, to which we now turn. For the former primes, the form $a^2+b^2$ is divisible by $q$ only when both $a$ and $b$ are divisible by $q$; in the same way, the new complex numbers must have a corresponding norm form that has the primes $q=7n+2$ and $q=7n+4$ among its \emph{nondivisors}. There are many kinds of such complex numbers. What matters is that they have \emph{three terms}, and so are of the form $x+y\eta_1+z\eta_2$, for then the number of terms in a complete system of residues of such complex numbers $(\mathrm{mod.}\,q)$ is $\equiv 1\;(\mathrm{mod.}\,7)$. We must also be able to express $\eta_1^2$, $\eta_2^2$, and $\eta_1\eta_2$ linearly in $\eta_1$ and $\eta_2$, and to infer from the \emph{divisibility} of the product of two such complex numbers by the modulus $q$ that a factor is divisible by it. The most convenient complex numbers, however, and the ones best suited to the investigations that follow, are those to which I was led in my paper on cubic forms in three variables.

Let $\zeta$ be a primitive seventh root of unity and $\varrho$ a primitive cube root of unity, so that $\frac{\zeta^7-1}{\zeta-1}=0$, $\varrho^2+\varrho+1=0$. Form the three two-term periods from seventh roots of unity, $\zeta+\zeta^6=\boldsymbol{P}_1$, $\zeta^2+\zeta^5=\boldsymbol{P}_2$, $\zeta^3+\zeta^4=\boldsymbol{P}_3$; we can also introduce $\boldsymbol{P}_4=\boldsymbol{P}_3\Sic{261}$, $\boldsymbol{P}_5=\boldsymbol{P}_2$, $\boldsymbol{P}_6=\boldsymbol{P}_1$, $\boldsymbol{P}_8=\boldsymbol{P}_1$, and so on. We now take the complex numbers to be studied in the following form: $x+(y+z\varrho^2)(\boldsymbol{P}_1+\varrho\boldsymbol{P}_2+\varrho^2\boldsymbol{P}_3)+(y+z\varrho)(\boldsymbol{P}_1+\varrho^2\boldsymbol{P}_2+\varrho\boldsymbol{P}_3)=x+y\eta_1+z\eta_2$, where $x$, $y$, $z$ are any three ordinary real integers. Here, since $\varrho+\varrho^2=\varrho^2+\varrho^4=-1$, we have $\eta_1=2\boldsymbol{P}_1-\boldsymbol{P}_2-\boldsymbol{P}_3=3\boldsymbol{P}_1+1$, $\eta_2=-\boldsymbol{P}_1+2\boldsymbol{P}_2-\boldsymbol{P}_3=3\boldsymbol{P}_2+1$. Thus the complex numbers contain the cube roots of unity only in appearance and are in fact composed solely of the two-term periods $\boldsymbol{P}_1$, $\boldsymbol{P}_2$, $\boldsymbol{P}_3$; they are not, however, to be confused with the complex numbers composed directly from these periods in the form $x+y\boldsymbol{P}_1+z\boldsymbol{P}_2$. Furthermore, $\boldsymbol{P}_1+\varrho\boldsymbol{P}_2+\varrho^2\boldsymbol{P}_3=\sqrt[3]{(7(2+3\varrho))}$, \Pg{37:114} $\boldsymbol{P}_1 + \varrho^2 \boldsymbol{P}_2 + \varrho \boldsymbol{P}_3 = \sqrt[3]{(7(2+3\varrho^2))}$, and the product of the two cube roots is $= 7$. We denote by $\eta_2$, $\eta_3$, $\eta_4$, \EISdots{4} the values into which $\eta_1$ goes over when we replace $\zeta$ in $\eta_1$ successively by $\zeta^2$, $\zeta^3$, $\zeta^4$, and so on. We then have $\eta_4 = \eta_3$, $\eta_5 = \eta_2$, $\eta_6 = \eta_1$, $\eta_8 = \eta_1$, and so on, $\eta_1 + \eta_2 + \eta_3 = 3(\boldsymbol{P}_1 + \boldsymbol{P}_2 + \boldsymbol{P}_3) + 3 = 0$, $\eta_\mu^q = \eta_{q\mu} + q\boldsymbol{E}$, $\eta_\mu^{q^2} = \eta_{q^2\mu} + q\boldsymbol{E}'$, where $\boldsymbol{E}$ and $\boldsymbol{E}'$ are complex integers composed of $\eta_1$ and $\eta_2$. We denote the complex number $x + y\eta_1 + z\eta_2$, as a function of $\zeta$, by $\boldsymbol{F}(\zeta)$, so that in general
\[ \boldsymbol{F}(u) = x + y(1 + 3u + 3u^6) + z(1 + 3u^2 + 3u^5) \quad \mathrm{holds.} \]
If we set $2 + 3\varrho = p_1$, $2 + 3\varrho^2 = p_2$, $p = 7$, then
\begin{align*}
\boldsymbol{F}(\zeta) = \boldsymbol{F}(\zeta^6) &= x + (y + z\varrho^2)\sqrt[3]{(pp_1)} + (y + z\varrho)\sqrt[3]{(pp_2)},\\
\boldsymbol{F}(\zeta^2) = \boldsymbol{F}(\zeta^5) &= x + (y + z\varrho^2)\varrho^2\sqrt[3]{(pp_1)} + (y + z\varrho)\varrho\sqrt[3]{(pp_2)},\\
\boldsymbol{F}(\zeta^3) = \boldsymbol{F}(\zeta^4) &= x + (y + z\varrho^2)\varrho\sqrt[3]{(pp_1)} + (y + z\varrho)\varrho^2\sqrt[3]{(pp_2)}.
\end{align*}
The product $\boldsymbol{F}(\zeta)\boldsymbol{F}(\zeta^2)\boldsymbol{F}(\zeta^3)$ is equal to a homogeneous form of the third degree in $x$, $y$, $z$ with real integer coefficients, namely $= x^3 + pp_1(y + z\varrho^2)^3 + pp_2(y + z\varrho)^3 - 3px(y + z\varrho^2)(y + z\varrho)$, and this form can be divisible by a prime $q = 7n + 2$ or $q = 7n + 4$ only if $x$, $y$, $z$ are all three divisible by it, that is, if $\boldsymbol{F}(\zeta)$ is divisible by $q$. For the divisors of that form, as can be seen, for example, from my paper on cubic forms in three variables, are the cubic residues modulo 7, that is, the primes $7n \pm 1$. If two complex numbers of the kind we are considering here, $\boldsymbol{F}(\zeta)$ and $\boldsymbol{F}'(\zeta)$, are both not divisible by $q$, then their product cannot be divisible by $q$ either. For if it were, and we had $\boldsymbol{F}(\zeta)\boldsymbol{F}'(\zeta) \equiv 0 \;(\mathrm{mod.}\,q)$, then on multiplying by $\boldsymbol{F}(\zeta^2)\boldsymbol{F}(\zeta^3)$ and setting $\boldsymbol{F}(\zeta)\boldsymbol{F}(\zeta^2)\boldsymbol{F}(\zeta^3) = \varphi$, we would also have $\varphi \pdot \boldsymbol{F}'(\zeta) \equiv 0$. Thus the coefficients of $\boldsymbol{F}'(\zeta)$, after multiplication by $\varphi$, would be divisible by $q$; but since $\varphi$ is a real integer not divisible by $q$, and $q$ is prime, the three coefficients of $\boldsymbol{F}'(\zeta)$, and hence $\boldsymbol{F}'(\zeta)$ itself, would have to be $\equiv 0 \;(\mathrm{mod.}\,q)$, contrary to the assumption. Since the analogous theorem for real numbers is the basis of all investigations into congruences, we can make the same assertions about the complex numbers $\boldsymbol{F}(\zeta)$ that arise here, with respect to the modulus $q$, as we can for real numbers. A complete system of residues $(\mathrm{mod.}\,q)$ comprises $q^3$ complex numbers, which we get by letting each of the three coefficients $x$, $y$, $z$ run through all the mutually incongruent values $(\mathrm{mod.}\,q)$; in a reduced system of residues, which contains $q^3 - 1$ terms, the combination $x \equiv 0$, $y \equiv 0$, $z \equiv 0$ is excluded. If we multiply all the terms of \Pg{37:115} such a reduced system of residues by a \emph{fixed} complex number $\boldsymbol{F}(\zeta)$ not divisible by $q$, the multiples again form a reduced system of residues. The product of all the multiples is $\equiv$ the product of all the residues, and dividing both sides by the product of all the residues gives $\boldsymbol{F}(\zeta)^{q^3-1} \equiv 1 \;(\mathrm{mod.}\,q)$. We also have, by a principle now generally known, $\boldsymbol{F}(\zeta)^q \equiv \boldsymbol{F}(\zeta^q)$, $\boldsymbol{F}(\zeta)^{q^2} \equiv \boldsymbol{F}(\zeta^q)^q \equiv \boldsymbol{F}(\zeta^{q^2})$, $\boldsymbol{F}(\zeta)^{q^3} \equiv \boldsymbol{F}(\zeta^{q^2})^q \equiv \boldsymbol{F}(\zeta^{q^3}) \equiv \boldsymbol{F}(\zeta) \;(\mathrm{mod.}\,q)$, and from this we again find $\boldsymbol{F}(\zeta)^{q^3-1} \equiv 1$ if $\boldsymbol{F}(\zeta)$ is not divisible by $q$. The three numbers $\boldsymbol{F}(\zeta)$, $\boldsymbol{F}(\zeta^q)$, $\boldsymbol{F}(\zeta^{q^2})$ coincide, in order, with $\boldsymbol{F}(\zeta)$, $\boldsymbol{F}(\zeta^2)$, $\boldsymbol{F}(\zeta^3)$ or with $\boldsymbol{F}(\zeta)$, $\boldsymbol{F}(\zeta^3)$, $\boldsymbol{F}(\zeta^2)$, according as $q \equiv 2$ or $q \equiv 4 \;(\mathrm{mod.}\,7)$. Whenever we speak of complex numbers in what follows without further qualification, we mean numbers of the form $x + y\eta_1 + z\eta_2$; $q$ is always a real odd prime of the form $7n + 2$ or $7n + 4$.

Since $q^3 \equiv 1 \;(\mathrm{mod.}\,7)$, so that 7 is a divisor of $q^3 - 1$, it is easy to prove (as for real numbers) that besides the root $f \equiv 1$ the congruence $f^7 \equiv 1 \;(\mathrm{mod.}\,q)$ has six other complex numbers as roots; let $f$ be one of these six.\footnote{It hardly needs saying that we cannot take $\zeta$ for $f$, any more than we could take $\omega$ for $f$ in §~1, since we are speaking here only of complex numbers composed of two-term periods, not of numbers composed of seventh roots of unity in general.} If we set $q^3 - 1 = 7e$, then $k^{7e} \equiv 1 \;(\mathrm{mod.}\,q)$ for every complex number $k$ not divisible by $q$. Thus $k^e$ is congruent to a power of $f$, and since there are only 7 incongruent powers of $f$, all the $q^3 - 1$ terms $k$ of a reduced system of residues fall into 7 classes on this basis. The first class contains those $k$ for which $k^e \equiv 1$; the second class those for which $k^e \equiv f$, and so on; finally, the seventh class contains those $k$ for which $k^e \equiv f^6 \;(\mathrm{mod.}\,q)$. Let the symbol $[k]$ denote a power of $\zeta$, with the exponent of the power of $f$ to which $k^e$ is congruent, so that $[k] = 1$ if $k^e \equiv 1$, $[k] = \zeta$ if $k^e \equiv f$, and so on, $[k] = \zeta^6$ if $k^e \equiv f^6 \;(\mathrm{mod.}\,q)$. Note in passing that the $k$ for which $[k] = 1$ are the residues of seventh powers $(\mathrm{mod.}\,q)$ among the complex numbers. The same or analogous relations hold for these symbols as for those in the preceding sections, namely $[k][l] = [kl]$, $[k]^\nu = [k^\nu]$, $[k] = [k']$ if $k \equiv k' \;(\mathrm{mod.}\,q)$, $[k^7] = [k]^7 = 1$, $[k]^\nu = [k]^{\nu'}$, $[k^\nu] = [k^{\nu'}]$ if $\nu \equiv \nu' \;(\mathrm{mod.}\,7)$; furthermore, $[\boldsymbol{F}(\zeta)]^q = [\boldsymbol{F}(\zeta^q)]$, \Pg{37:116} $[\boldsymbol{F}(\zeta)]^{q^2} = [\boldsymbol{F}(\zeta^{q^2})]$, $[\boldsymbol{F}(\zeta)]^{q^3} = [\boldsymbol{F}(\zeta)]$. If $\boldsymbol{F}(\zeta)$ is equal to a real integer $a$, then $\boldsymbol{F}(\zeta^q) = \boldsymbol{F}(\zeta)$, so $[a]^q = [a]$, $[a]^{q-1} = 1$, and hence $[a] = 1$ if $q = 7n + 2$, and $[a]^3 = 1$ if $q = 7n + 4$. But from $[a]^3 = 1$, on raising both sides to the fifth power, we get $[a]^{15} = [a] = 1$. Thus in both cases $[a] = 1$ if $a$ is a real integer; we will make particular use of this last observation in the next section.

Three complex numbers such as $\boldsymbol{F}(\zeta)$, $\boldsymbol{F}(\zeta^2)$, and $\boldsymbol{F}(\zeta^3)$, which coincide in order with $\boldsymbol{F}(\zeta^6)$, $\boldsymbol{F}(\zeta^5)$, and $\boldsymbol{F}(\zeta^4)$, are called conjugate. Since the congruence of two complex numbers implies the congruence of their conjugates, we may replace all the terms of a reduced system of residues by their conjugate values. That is, if $\boldsymbol{F}(\zeta)$ runs through a reduced system of residues, then $\boldsymbol{F}(\zeta^2)$ and $\boldsymbol{F}(\zeta^3)$, and hence $\boldsymbol{F}(\zeta^q)$ and $\boldsymbol{F}(\zeta^{q^2})$, each run through such a system as well. A few other theorems used below are so obvious that there is no need to stop over them.

\Sec{§~8.}{§ 8}

By analogy with the sums in §~2, we consider here the sums $\boldsymbol{S}_{\alpha,\beta} = \EISsum[k]^{\nu}[k']^{-\nu}$, in which $\nu$ is any real integer not divisible by 7, for example one of the six numbers 1, 2, 3, 4, 5, 6. The sum is taken over $k$ and $k'$, both running through a reduced system of complex residues $(\mathrm{mod.}\,q)$ subject to the condition $k + k' \equiv 1 + \alpha\eta_1 + \beta\eta_2 \;(\mathrm{mod.}\,q)$, where $\alpha$ and $\beta$ are any two given real integers. If, as in §~2, we set $k \equiv k'l$, we get $\boldsymbol{S} = \EISsum[k'l]^{\nu}[k']^{-\nu} = \EISsum[l]^{\nu}$ with the condition $k'(l + 1) \equiv 1 + \alpha\eta_1 + \beta\eta_2$, where $k'$ and $l$ run through reduced systems of residues. Under this last condition, $k'(l + 1) \equiv 1 + \alpha\eta_1 + \beta\eta_2$, there is one and only one value of $k'$ for each value of $l$, except for $l \equiv -1$, for which the condition cannot be met at all. Now $k'$ no longer occurs in the general term of the sum, so we get $\boldsymbol{S} = \EISsum[l]^{\nu} - [-1]^{\nu}$, where the sum is over all the terms $l$ of a reduced system of residues, without any further restriction. Since by hypothesis $\nu$ is not divisible by 7, we have $\EISsum[l]^{\nu} = e(1 + \zeta + \EISdots{4} + \zeta^6) = 0$, and since $-1$ is a real integer, $[-1] = 1$. Consequently, $\boldsymbol{S}_{\alpha,\beta} = -1$ for every value of $\alpha$ and $\beta$.

The number of combinations of all the incongruent values of $\alpha$ and $\beta$ is $q^2$. Thus the sum of all the $\boldsymbol{S}_{\alpha,\beta}$, when all these combinations \Pg{37:117} are substituted for $\alpha$, $\beta$, is $= -q^2$; for example, we can let $\alpha$ run through all the numbers 0, 1, 2, \EISdots{4} $q-1$ and, independently of it, let $\beta$ run through those same numbers.

On the other hand, when $\alpha$ and $\beta$ go from given or fixed values to varying ones, the condition $k + k' \equiv 1 + \alpha\eta_1 + \beta\eta_2$ becomes the simpler condition that the sum of the first components of $k$ and $k'$ must be congruent to one. In other words, if we set $k = x + y\eta_1 + z\eta_2$, $k' = x' + y'\eta_1 + z'\eta_2$, the condition becomes $x + x' \equiv 1 \;(\mathrm{mod.}\,q)$. Thus $-q^2 = \EISsum[k]^{\nu}[k']^{-\nu}$ under the condition $x + x' \equiv 1$. Let this new sum, which comprises all the $q^2$ different $\boldsymbol{S}_{\alpha,\beta}$, be $= \boldsymbol{T}$.

Since $y$, $z$, $y'$, and $z'$ do not occur in the congruence imposed on $\boldsymbol{T}$, each part of $\boldsymbol{T}$ corresponding to a fixed value of $x$ and the matching value of $x'$ splits into the product of two sums $\EISsum[k]^{\nu} \times \EISsum[k']^{-\nu}$, one over $y$ and $z$, the other over $y'$ and $z'$. If the fixed values of $x$ and $x'$ are both different from 0, we may put $xy$, $xz$ in place of $y$, $z$, respectively, and $x'y'$, $x'z'$ in place of $y'$, $z'$. This turns $[k]$ into $[x][1 + y\eta_1 + z\eta_2]$, and likewise $[k']$ into $[x'][1 + y'\eta_1 + z'\eta_2]$. Since $[x] = [x'] = 1$, this part of $\boldsymbol{T}$, corresponding to the pair of fixed values $x$, $x'$, is $= \EISsum[1 + y\eta_1 + z\eta_2]^{\nu} \times \EISsum[1 + y'\eta_1 + z'\eta_2]^{-\nu}$, and so is independent of $x$ and $x'$. In the second sum we can also drop the primes on $y$ and $z$, since the primed and unprimed letters no longer occur together in the same sum and run through the same values. The pairs of values of $x$ and $x'$ whose sum is $\equiv 1 \;(\mathrm{mod.}\,q)$, if neither is to be $\equiv 0 \;(\mathrm{mod.}\,q)$, are the following: 2, $q-1$; 3, $q-2$; 4, $q-3$; and so on up to $q-1$, 2. There are $q-2$ of them, and since the parts of $\boldsymbol{T}$ corresponding to them were all found to be equal, the part of $\boldsymbol{T}$ for which neither $x$ nor $x' \equiv 0$, which we may denote by $\boldsymbol{U}$, is
\[ \boldsymbol{U} = (q-2)\EISsum[1 + y\eta_1 + z\eta_2]^{\nu} \cdot \EISsum[1 + y\eta_1 + z\eta_2]^{-\nu}. \]

There remain the parts of $\boldsymbol{T}$ corresponding to the combinations $x \equiv 0$, $x' \equiv 1$ and $x \equiv 1$, $x' \equiv 0$. Let these two parts of $\boldsymbol{T}$ be denoted by $\boldsymbol{V}$ and $\boldsymbol{W}$, so that $\boldsymbol{T} = \boldsymbol{U} + \boldsymbol{V} + \boldsymbol{W}$. Then we find
\begin{align*}
\boldsymbol{V} &= \EISsum[y\eta_1 + z\eta_2]^{\nu} \cdot \EISsum[1 + y'\eta_1 + z'\eta_2]^{-\nu},\\
\boldsymbol{W} &= \EISsum[1 + y\eta_1 + z\eta_2]^{\nu} \cdot \EISsum[y'\eta_1 + z'\eta_2]^{-\nu}.
\end{align*}
\Pg{37:118} In $\boldsymbol{V}$ we must exclude the combination 0, 0 from the values of $y$ and $z$, and in $\boldsymbol{W}$ from those of $y'$ and $z'$. To combine $\boldsymbol{V}$ and $\boldsymbol{W}$ with $\boldsymbol{U}$ as conveniently as possible, consider the sum $\EISsum[k]^{\nu} = \EISsum[x+y\eta_1+z\eta_2]^{\nu}$, in which $k$ runs without restriction through all the $q^3-1$ terms of a reduced system of complex residues $(\mathrm{mod.}\,q)$. That is, $x$, $y$, $z$ run through the numbers 0, 1, 2, \EISdots{4} $q-1$, or numbers congruent to them, with the combination $x\equiv 0$, $y\equiv 0$, $z\equiv 0$ excluded. This sum, which vanishes because it is $= e(1+\zeta+\EISdots{4}+\zeta^6)$, splits into the two parts
\[ \EISsum[y\eta_1+z\eta_2]^{\nu}+\EISsum[x+y\eta_1+z\eta_2]^{\nu} = 0, \]
where in the first part the combination $y\equiv 0$, $z\equiv 0$ must be excluded, and in the second the value $x\equiv 0$. If we put $xy$, $xz$ in place of $y$, $z$, respectively, as we may in the second part, then $[x+y\eta_1+z\eta_2]$ becomes $[x][1+y\eta_1+z\eta_2]$. Since $[x]=1$ and $q-1$ is the number of values of $x$, the second part is $=(q-1)\EISsum[1+y\eta_1+z\eta_2]^{\nu}$. The first part, which is therefore $=-(q-1)\EISsum[1+y\eta_1+z\eta_2]^{\nu}$, agrees with the first factor of $\boldsymbol{V}$ and becomes the second factor of $\boldsymbol{W}$ if we replace $\nu$ by $-\nu$. Thus $\boldsymbol{V}$ and $\boldsymbol{W}$ reduce to the common value $\boldsymbol{V}=\boldsymbol{W}=-(q-1)\EISsum[1+y\eta_1+z\eta_2]^{\nu}\cdot\EISsum[1+y\eta_1+z\eta_2]^{-\nu}$, namely $-(q-1)$ times the same product that, multiplied by $q-2$, gives the value of $\boldsymbol{U}$. If we now put together the values of $\boldsymbol{U}$, $\boldsymbol{V}$, and $\boldsymbol{W}$, bearing in mind that $q-2-(q-1)-(q-1)=-q$, we get $\boldsymbol{T}=$ that product multiplied by $-q$; and since on the other hand we found $\boldsymbol{T}=-q^2$, we get
\[ q = \EISsum[1+y\eta_1+z\eta_2]^{\nu}\cdot\EISsum[1+y\eta_1+z\eta_2]^{-\nu} \tag*{(1.)} \]
as the final result of the reasoning in this section.

\Sec{§~9.}{§ 9}

If we set $1+y\eta_1+z\eta_2\equiv\boldsymbol{F}(\zeta)$, then $\boldsymbol{F}(\zeta)$ denotes all the terms of a system of residues $(\mathrm{mod.}\,q)$ of complex numbers whose first component is $\equiv 1\;(\mathrm{mod.}\,q)$. The same terms, or terms congruent to them, are also denoted by $\boldsymbol{F}(\zeta^{\mu})$ if $\mu$ is any real integer not divisible by 7. For incongruent values of $\boldsymbol{F}(\zeta)$ give incongruent values of $\boldsymbol{F}(\zeta^{\mu})$, and the first component of $\boldsymbol{F}(\zeta^{\mu})$ agrees with the first component of $\boldsymbol{F}(\zeta)$. Indeed, $1+y\eta_2+z\eta_4 = 1-z\eta_1+(y-z)\eta_2$, $1+y\eta_3+z\eta_6=1+(z-y)\eta_1-y\eta_2$, and so on, if we use $\eta_1+\eta_2+\eta_3=0$ and the other relations between the various $\eta$ to put all the functions of $\zeta$ that occur here, whenever possible, \Pg{37:119} into the form $a+b\eta_1+c\eta_2$; the value of $a$ is called their first component. It follows that $\EISsum[\boldsymbol{F}(\zeta^{\mu})]^{\nu} = \EISsum[\boldsymbol{F}(\zeta)]^{\nu}$ for every value of $\mu$ not divisible by 7. We apply this observation in particular when $\mu = q$ or $q^2$. Since $\boldsymbol{F}(\zeta)^q \equiv \boldsymbol{F}(\zeta^q)$, we have $[\boldsymbol{F}(\zeta)]^q = [\boldsymbol{F}(\zeta^q)]$, so $\EISsum[\boldsymbol{F}(\zeta)]^{\nu q} = \EISsum[\boldsymbol{F}(\zeta^q)]^{\nu}$, which by the preceding observation reduces to $\EISsum[\boldsymbol{F}(\zeta)]^{\nu}$. Similarly we find $\EISsum[\boldsymbol{F}(\zeta)]^{\nu q^2} = \EISsum[\boldsymbol{F}(\zeta^{q^2})]^{\nu} = \EISsum[\boldsymbol{F}(\zeta)]^{\nu}$. The value of the sums of the form $\EISsum[\boldsymbol{F}(\zeta)]^{\nu} = \EISsum[1+y\eta_1+z\eta_2]^{\nu}$ is therefore unchanged when we replace the exponent $\nu$ by $q\nu$ or $q^2\nu$. Now whether $q \equiv 2$ or $\equiv 4 \;(\mathrm{mod.}\,7)$, the three numbers $\nu$, $q\nu$, and $q^2\nu$ are always congruent in some order $(\mathrm{mod.}\,7)$ either to the three numbers 1, 2, 4 or to the three numbers 3, 5, 6: the former are the quadratic residues, the latter the nonresidues $(\mathrm{mod.}\,7)$. Thus for all six values of $\nu$ the sums above, $\EISsum[\boldsymbol{F}(\zeta)]^{\nu} = \EISsum[1+y\eta_1+z\eta_2]^{\nu}$, have only two different values, one common value for $\nu = 1$, 2, 4, and another common value for $\nu = 3$, 5, 6. Finally, if $\nu$ is divisible by 7, we get a sum of $q^2$ ones; so for such values of $\nu$ the value of the sums above is $= q^2$.

Let $\sigma_0$ be the number of choices of $y$ and $z$ for which $[\boldsymbol{F}(\zeta)] = 1$, that is, $\boldsymbol{F}(\zeta)^e \equiv 1$; let $\sigma_1$ be the number of choices of $y$ and $z$ for which $[\boldsymbol{F}(\zeta)] = \zeta$, that is, $\boldsymbol{F}(\zeta)^e \equiv f$; and so on, with $\sigma_6$ finally the number of choices of $y$ and $z$ for which $[\boldsymbol{F}(\zeta)] = \zeta^6$, that is, $\boldsymbol{F}(\zeta)^e \equiv f^6 \;(\mathrm{mod.}\,q)$. If in general, for arbitrary $u$, we set
\[ \sigma_0 + \sigma_1u + \sigma_2u^2 + \EISdots{4} + \sigma_6u^6 = \varphi(u), \]
then $\EISsum[\boldsymbol{F}(\zeta)]^{\nu} = \varphi(\zeta^{\nu})$ for every value of $\nu$. The result of the preceding section may then be written as follows:
\[ q = \varphi(\zeta^{\nu})\varphi(\zeta^{-\nu}), \tag*{(2.)} \]
for every value of $\nu$ not divisible by 7. From what we found above, $\varphi(\zeta) = \varphi(\zeta^2) = \varphi(\zeta^4)$, $\varphi(\zeta^3) = \varphi(\zeta^5) = \varphi(\zeta^6)$, and $\varphi(1) = q^2$. It follows immediately that $\sigma_1 = \sigma_2 = \sigma_4$, $\sigma_3 = \sigma_5 = \sigma_6$, and that the sum of all seven $\sigma$ is $q^2$. Accordingly, if for brevity we set the three-term periods $\zeta+\zeta^2+\zeta^4 = \vartheta$, $\zeta^3+\zeta^5+\zeta^6 = \vartheta'$, then the complex numbers $\varphi$, which are composed of seventh roots of unity, take the simpler form
\begin{align*}
\varphi(\zeta) &= \varphi(\zeta^2) = \varphi(\zeta^4) = \sigma_0+\sigma_1\vartheta+\sigma_3\vartheta', \\
\varphi(\zeta^3) &= \varphi(\zeta^5) = \varphi(\zeta^6) = \sigma_0+\sigma_1\vartheta'+\sigma_3\vartheta,
\end{align*}
\Pg{37:120} while in general $\varphi(u) = \sigma_0 + \sigma_1(u + u^2 + u^4) + \sigma_3(u^3 + u^5 + u^6)$; furthermore, $\sigma_0 + 3\sigma_1 + 3\sigma_3\Sic{262} = q^2$.

As is well known, $\vartheta + \vartheta' = -1$, $\vartheta - \vartheta' = \sqrt{-7}$, with $\vartheta - \vartheta' = +i\sqrt{7}$ if we take $\zeta = \cos\frac{2}{7}\pi + i\sin\frac{2}{7}\pi$. With these two equations we can eliminate $\vartheta$ and $\vartheta'$ from the values of $\varphi(\zeta)$ and $\varphi(\zeta^3)$. If we set $\sigma_0 - \frac{1}{2}(\sigma_1 + \sigma_3) = \boldsymbol{A}$ and $\frac{1}{2}(\sigma_1 - \sigma_3) = \boldsymbol{B}$, we get
\begin{align*}
\varphi(\zeta) &= \varphi(\zeta^2) = \varphi(\zeta^4) = \boldsymbol{A} + \boldsymbol{B}\sqrt{-7}, \\
\varphi(\zeta^3) &= \varphi(\zeta^5) = \varphi(\zeta^6) = \boldsymbol{A} - \boldsymbol{B}\sqrt{-7}.
\end{align*}
Thus (2.) becomes
\[ q = (\boldsymbol{A} + \boldsymbol{B}\sqrt{-7})(\boldsymbol{A} - \boldsymbol{B}\sqrt{-7}) = \boldsymbol{A}^2 + 7\boldsymbol{B}^2, \tag*{(2'.)} \]
which shows \emph{a priori} that $q$ can be decomposed in the form $\boldsymbol{A}^2 + 7\boldsymbol{B}^2$ and determines the components of the decomposition themselves.

It remains to show that $\boldsymbol{A}$ and $\boldsymbol{B}$ are integers. Certainly $2\boldsymbol{A} = 2\sigma_0 - \sigma_1 - \sigma_3$ and $2\boldsymbol{B} = \sigma_1 - \sigma_3$ are integers. If we set $2\boldsymbol{A} = \boldsymbol{A}'$, $2\boldsymbol{B} = \boldsymbol{B}'$, then $4q = \boldsymbol{A}'^2 + 7\boldsymbol{B}'^2$, and since $q$ is odd, we have $(\mathrm{mod.}\,8)$ the congruences $4q \equiv 4$, $4 \equiv \boldsymbol{A}'^2 + 7\boldsymbol{B}'^2 \equiv \boldsymbol{A}'^2 - \boldsymbol{B}'^2$. First, then, $\boldsymbol{A}'$ and $\boldsymbol{B}'$ must either both be even or both be odd, since otherwise the difference of their squares would be odd. But $\boldsymbol{A}'$ and $\boldsymbol{B}'$ cannot both be odd either, for then we would have $\boldsymbol{A}'^2 \equiv 1$, $\boldsymbol{B}'^2 \equiv 1$, and hence $\boldsymbol{A}'^2 - \boldsymbol{B}'^2 \equiv 0\;(\mathrm{mod.}\,8)$, whereas $\boldsymbol{A}'^2 - \boldsymbol{B}'^2 \equiv 4\;(\mathrm{mod.}\,8)$ is supposed to hold. So $\boldsymbol{A}'$ and $\boldsymbol{B}'$ are necessarily both even, and therefore $\boldsymbol{A}$ and $\boldsymbol{B}$ are integers.

The equation $\sigma_0 + 3\sigma_1 + 3\sigma_3 = q^2$, which says that the sum of all the $\sigma$ is $q^2$, takes on particular importance when we want to determine the sign with which the value of $\boldsymbol{A}$ in the decomposition $\boldsymbol{A}^2 + 7\boldsymbol{B}^2$ comes out of the reasoning here. If we treat that equation as a congruence $(\mathrm{mod.}\,7)$, then by multiplying by 2 and writing $-1$ in place of 6 we have $2\sigma_0 - \sigma_1 - \sigma_3 \equiv 2q^2\;(\mathrm{mod.}\,7)$, that is, taking account of the value of $\boldsymbol{A}$ above, $2\boldsymbol{A} \equiv 2q^2$, $\boldsymbol{A} \equiv q^2\;(\mathrm{mod.}\,7)$. Thus if $q = 7n + 2$, then $\boldsymbol{A} \equiv 4$, and if $q = 7n + 4$, then $\boldsymbol{A} \equiv 16 \equiv 2\;(\mathrm{mod.}\,7)$. It might seem surprising at first sight that only one of the six residues that a number not divisible by 7 can leave $(\mathrm{mod.}\,7)$ comes into play in each case in determining $\boldsymbol{A}$. But bear in mind that the square of $\boldsymbol{A}$ is already determined \emph{a priori} modulo 7, since the equation $q = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$ implies the congruence $\boldsymbol{A}^2 \equiv q\;(\mathrm{mod.}\,7)$. Thus for $q = 7n + 2$ we can only have \Pg{37:121} $\boldsymbol{A} \equiv \pm 4$, and for $q = 7n + 4$ we can only have $\boldsymbol{A} \equiv \pm 2 \;(\mathrm{mod.}\,7)$. Now the result we just found tells us that when we determine $\boldsymbol{A}$ by the method of this section, it is not the lower but always the upper sign that must be taken in the congruences just written. Thus for $q = 7n + 2$, $\boldsymbol{A}$ comes out positive or negative according as, apart from its sign, it is $\equiv 4$ or $\equiv 3 \;(\mathrm{mod.}\,7)$, and for $q = 7n + 4$, $\boldsymbol{A}$ comes out with a positive or negative sign according as, apart from its sign, it is $\equiv 2$ or $\equiv 5 \;(\mathrm{mod.}\,7)$.

I will not linger over remarks like those in the second half of §~4, but go on to determine $\boldsymbol{A}$ by a simple congruence $(\mathrm{mod.}\,q)$.

\Sec{§~10.}{§ 10}

Since the relations found among the seven counts $\sigma$ reduce $\varphi(u)$, for every value of $u$, to $\sigma_0 + \sigma_1(u + u^2 + u^4) + \sigma_3(u^3 + u^5 + u^6)$, we have, taking account of the congruence $f^7 \equiv 1 \;(\mathrm{mod.}\,q)$,
\begin{align*}
\varphi(f) &\equiv \varphi(f^2) \equiv \varphi(f^4) \equiv \sigma_0 + \sigma_1 \varTheta + \sigma_3 \varTheta', \\
\varphi(f^3) &\equiv \varphi(f^5) \equiv \varphi(f^6) \equiv \sigma_0 + \sigma_1 \varTheta' + \sigma_3 \varTheta \;(\mathrm{mod.}\,q),
\end{align*}
if for brevity we set
\[ f + f^2 + f^4 \equiv \varTheta, \qquad f^3 + f^5 + f^6 \equiv \varTheta'. \]
It is easy to show that $\varTheta + \varTheta' \equiv -1$ and $(\varTheta - \varTheta')^2 \equiv -7 \;(\mathrm{mod.}\,q)$; thus $\varTheta - \varTheta'$ is a root of the congruence $v^2 \equiv -7 \;(\mathrm{mod.}\,q)$. Using the values of $\boldsymbol{A}$ and $\boldsymbol{B}$ found in the preceding section, we therefore get
\begin{gather*}
\varphi(f) \equiv \boldsymbol{A} + \boldsymbol{B}v, \qquad \varphi(f^3) \equiv \boldsymbol{A} - \boldsymbol{B}v, \quad \mathrm{hence} \\
2\boldsymbol{A} \equiv \varphi(f) + \varphi(f^3), \qquad 2\boldsymbol{B}v \equiv \varphi(f) - \varphi(f^3).
\end{gather*}
For the result of particular importance here, $2\boldsymbol{A} \equiv \varphi(f) + \varphi(f^3)$, we do not, incidentally, need to know the congruence $(\varTheta - \varTheta')^2 \equiv -7$; $\varTheta + \varTheta' \equiv -1$ is enough, for adding the congruences above gives $\varphi(f) + \varphi(f^3) \equiv 2\sigma_0 + \sigma_1(\varTheta + \varTheta') + \sigma_3(\varTheta' + \varTheta) \equiv 2\sigma_0 - \sigma_1 - \sigma_3 = 2\boldsymbol{A}$. What we need now is to determine $\varphi(f)$ and $\varphi(f^3)$ $(\mathrm{mod.}\,q)$.

If we again set $1 + y\eta_1 + z\eta_2 \equiv \boldsymbol{F}(\zeta)$, we have
\[ \EISsum \boldsymbol{F}(\zeta)^{\nu e} \equiv \sigma_0 + \sigma_1 f^{\nu} + \sigma_2 f^{2\nu} + \EISdots{4} + \sigma_6 f^{6\nu} \equiv \varphi(f^{\nu}), \]
as is clear from the meaning of $\sigma_0$, $\sigma_1$, and so on. Thus we can replace $\varphi(f^{\nu})$ by the sum $\EISsum \boldsymbol{F}(\zeta)^{\nu e}$.

\leavevmode \Pg{37:122} The degree of the general term of this sum in $y$ and $z$ is $\nu e = \frac{1}{7}(q^3 - 1)\nu$. To reduce this degree as far as possible, arrange $\nu e$ in powers of $q$ whose coefficients are nonnegative integers $< q$, $\nu e = \alpha + \beta q + \gamma q^2$, so that $\gamma\beta\alpha$ are, so to speak, the digits of $\nu e$ in a system of numeration with base $q$. If we now substitute $\boldsymbol{F}(\zeta^q)$ for $\boldsymbol{F}(\zeta)^q$ and $\boldsymbol{F}(\zeta^{q^2})$ for $\boldsymbol{F}(\zeta)^{q^2}$ and set, for brevity, $\boldsymbol{F}(\zeta) = 1 + y\eta_1 + z\eta_2 = k$, $\boldsymbol{F}(\zeta^q) \equiv 1 + y\eta_q + z\eta_{2q} = k'$, $\boldsymbol{F}(\zeta^{q^2}) \equiv 1 + y\eta_{q^2} + z\eta_{2q^2} = k''$, we get
\begin{align*}
\boldsymbol{F}(\zeta)^{\nu e} &= \boldsymbol{F}(\zeta)^{\alpha+\beta q+\gamma q^2} \equiv k^{\alpha}k'^{\beta}k''^{\gamma}, \ \text{hence} \\
\EISsum \boldsymbol{F}(\zeta)^{\nu e} &\equiv \varphi(f^{\nu}) \equiv \EISsum k^{\alpha}k'^{\beta}k''^{\gamma} \;(\mathrm{mod.}\,q).
\end{align*}

If we are to take a polynomial $\psi(y, z)$ in two variables $y$ and $z$ as the general term of a double sum over all values of $y$ and $z$ from the sequence 0, 1, 2, 3, \EISdots{4} $q - 1$, and want the residue of the double sum $(\mathrm{mod.}\,q)$, we need keep only those terms of the polynomial $\psi(y, z)$ in which the exponent of $y$ and the exponent of $z$ are both divisible by $q - 1$ without being zero. For $\EISsum\EISsum y^{\mu} z^{\mu'} = \EISsum y^{\mu} \pdot \EISsum z^{\mu'}$ is divisible by $q$ whenever one of the two exponents $\mu$ or $\mu'$ (or both) is \emph{not} divisible by $q - 1$; it is also divisible when either exponent is $= 0$. But when $\mu$ and $\mu'$ are both positive and divisible by $q - 1$, we have $\EISsum\EISsum y^{\mu} z^{\mu'} \equiv (q - 1)(q - 1) \equiv + 1 \;(\mathrm{mod.}\,q)$. And so in general $\EISsum \psi(y, z) \equiv$ the sum of all those coefficients in $\psi(y, z)$ for which the exponents of the corresponding powers of $y$ and of $z$ are both $> 0$ and $\equiv 0$ $(\mathrm{mod.}\,q - 1)$, that is, $\EISsum \psi(y, z) \equiv$ the sum of the coefficients of
\[ y^{q-1} z^{q-1}, \quad y^{2(q-1)} z^{q-1}, \quad y^{(q-1)} z^{2(q-1)}, \quad y^{2(q-1)} z^{2(q-1)}, \quad \text{etc.} \]
in $\psi(y, z)$.\footnote{Something similar holds for polynomials in $n$ variables under $n$-fold summation.} These terms are of order $2(q - 1)$ or higher; if the degree of $\psi(y, z)$ falls short of $2(q - 1)$, then $\EISsum \psi(y, z) \equiv 0 \;(\mathrm{mod.}\,q)$. This last case occurs for our sums above when $\alpha + \beta + \gamma < 2(q - 1)$.

The values of $\alpha$, $\beta$, $\gamma$ are found as follows. If we set $\nu \equiv \nu' q$, $\nu' \equiv \nu'' q \;(\mathrm{mod.}\,7)$, from which it follows in turn that $\nu'' \equiv \nu q \;(\mathrm{mod.}\,7)$, and take $\nu$, $\nu'$, $\nu''$ all three $< 7$, then we have
\begin{align*}
\tfrac{1}{7}(\nu q^3 - \nu\Sic{263}) &= \tfrac{1}{7}(\nu q^3 - \nu' q) + \tfrac{1}{7}(\nu' q - \nu) &&= q \cdot \tfrac{1}{7}(\nu q^2 - \nu') + \tfrac{1}{7}(\nu' q - \nu), \\
\tfrac{1}{7}(\nu q^2 - \nu') &= \tfrac{1}{7}(\nu q^2 - \nu'' q) + \tfrac{1}{7}(\nu'' q - \nu') &&= q \cdot \tfrac{1}{7}(\nu q - \nu'') + \tfrac{1}{7}(\nu'' q - \nu').
\end{align*}
\Pg{37:123} Thus $\alpha = \frac{1}{7}(\nu' q - \nu)$, $\beta = \frac{1}{7}(\nu'' q - \nu')$, $\gamma = \frac{1}{7}(\nu q - \nu'')$. If we now form the sum $\alpha + \beta + \gamma$, which is what chiefly matters here, we get $\alpha + \beta + \gamma = \frac{1}{7}\{(\nu' + \nu'' + \nu)q - (\nu + \nu' + \nu'')\} = \frac{1}{7}(\nu + \nu' + \nu'')(q - 1)$. As we can see, $\nu$, $\nu'$, $\nu''$ are either the three quadratic residues (mod. 7) or the three quadratic nonresidues $< 7$, in some order. The sum of the residues $1 + 2 + 4$ is 7, and the sum of the nonresidues $3 + 5 + 6 = 14$, so $\alpha + \beta + \gamma = q - 1$ or $= 2(q - 1)$, according as $\nu$ is a quadratic residue or nonresidue (mod. 7). Together with the reasoning above, this shows that $\varphi(f)$, $\varphi(f^2)$, and $\varphi(f^4)$ are all three divisible by $q$; for the three remaining values of $\nu$, we have $\varphi(f^\nu) \equiv$ the coefficient of $y^{q-1} z^{q-1}$ in $k^\alpha k'^\beta k''^\gamma$. We could now try to find this coefficient, but we run into difficulties, since the mass of terms of which it is made up admits, as far as I can see, no simple summation. Nor do I want to tire the reader by listing the fruitless attempts I have made to find a simple expression for the coefficient in question. Instead I turn to another method, by which the difficulty is, if not overcome, at least bypassed. After all, it is no surprise if an expression that has no simple form of its own leaves a residue $(\mathrm{mod.}\,q)$ that can indeed be expressed simply, by another route.

\Sec{§~11.}{§ 11}

If we eliminate the two variables $y$ and $z$ from the three congruences
\[ k \equiv 1 + y\eta_1 + z\eta_2, \qquad k' \equiv 1 + y\eta_q + z\eta_{2q}, \qquad k'' \equiv 1 + y\eta_{q^2} + z\eta_{2q^2}, \]
we get a linear relation between $k$, $k'$, and $k''$, namely $k + k' + k'' \equiv 3$. This allows us to set $k'' \equiv 3 - k - k' \;(\mathrm{mod.}\,q)$, since $\eta_1 + \eta_q + \eta_{q^2} = \eta_2 + \eta_{2q} + \eta_{2q^2} = \eta_1 + \eta_2 + \eta_4 = 0$. Accordingly, $\EISsum k^\alpha k'^\beta k''^\gamma \equiv \EISsum k^\alpha k'^\beta (3 - k - k')^\gamma = \boldsymbol{S}$. If we expand $(3 - k - k')^\gamma$ in powers of $k$ and $k'$ and write any term of the expansion as $= \varDelta \cdot k^\delta k'^\varepsilon$, so that $\delta$ and $\varepsilon$ are both nonnegative and their sum $\delta + \varepsilon \leqq \gamma$, then the sum $\boldsymbol{S}$ consists entirely of terms of the form $\varDelta \cdot \EISsum k^{\alpha+\delta} k'^{\beta+\varepsilon}$. I claim that of all these terms, which we may write collectively as $\varDelta \cdot \boldsymbol{T}$, with $\boldsymbol{T} = \EISsum k^{\alpha+\delta} k'^{\beta+\varepsilon}$, we need keep only the one for which $\alpha + \delta = q - 1$ and at the same time $\beta + \varepsilon = q - 1$, since for all the others $\boldsymbol{T} \equiv 0 \;(\mathrm{mod.}\,q)$. First, if $(\alpha + \delta) + (\beta + \varepsilon) < 2(q - 1)$, then by what we saw above we have at once $\boldsymbol{T} \equiv 0 \;(\mathrm{mod.}\,q)$. The sum of the two \Pg{37:124} exponents $\alpha+\delta$ and $\beta+\varepsilon$ can never exceed $2(q-1)$, for $\delta+\varepsilon \leqq \gamma$ gives $\alpha+\delta+\beta+\varepsilon \leqq \alpha+\beta+\gamma$, and this last sum, as we have seen, is only $=q-1$ or $=2(q-1)$. So there remains only the case in which the sum of the two exponents is $=2(q-1)$; this can occur when $\alpha+\beta+\gamma=2(q-1)$, hence for $\nu=3, 5, 6$. In this case the following three possibilities arise: 1) $\alpha+\delta>q-1$, $\beta+\varepsilon<q-1$; 2) $\alpha+\delta<q-1$, $\beta+\varepsilon>q-1$; 3) $\alpha+\delta=q-1$, $\beta+\varepsilon=q-1$. In the first case set $\alpha+\delta=q+\varkappa$, in the second $\beta+\varepsilon=q+\varkappa$, where $0\leqq\varkappa<q$. In the first case we have $k^{\alpha+\delta}=k^{\varkappa+q}\equiv k^{\varkappa}k'$, so $\boldsymbol{T}\equiv\EISsum k^{\varkappa}k'^{\beta+\varepsilon+1}$. Here the sum of the exponents $\varkappa$ and $\beta+\varepsilon+1$ is again $<2(q-1)$, so $\boldsymbol{T}\equiv 0$, for plainly $\alpha+\delta<2(q-1)$, hence $\varkappa<q-2$, and moreover $\beta+\varepsilon+1<q$, so $\varkappa+\beta+\varepsilon+1<2q-2$. In the second case, when $\beta+\varepsilon=q+\varkappa>q-1$, we have $k'^{\beta+\varepsilon}\equiv k'^{\varkappa}k''$, $\boldsymbol{T}\equiv\EISsum k^{\alpha+\delta}k'^{\varkappa}k''$, and here too the sum of the three exponents $\alpha+\delta$, $\varkappa$, and $1$ is less than $2(q-1)$, so $\boldsymbol{T}\equiv 0$. Finally, then, as claimed above, the value of $\boldsymbol{T}$ remains to be considered only for the combination $\alpha+\delta=q-1$, $\beta+\varepsilon=q-1$, and we have
\[ \boldsymbol{S} \equiv \varDelta\cdot\EISsum k^{q-1}k'^{q-1}, \]
where $\varDelta$ denotes the coefficient of $k^{\delta}k'^{\varepsilon}=k^{q-1-\alpha}k'^{q-1-\beta}$ in the expansion of $(3-k-k')^{\gamma}$, while $\alpha+\beta+\gamma=2(q-1)$, so that
\[ \gamma = (q-1-\alpha)+(q-1-\beta). \]
Since the term whose coefficient is $\varDelta$ is of order $\gamma$, the same order as the expression we are expanding, we need only expand $(-k-k')^{\gamma}$ and may leave out the constant 3, which appears only in terms of lower order. The binomial theorem then gives $\varDelta=(-1)^{\gamma}\dfrac{\gamma!}{(q-1-\alpha)!(q-1-\beta)!}$, for which we can also put $\alpha!\beta!\gamma!$.

It remains to examine the sum $\EISsum k^{q-1}k'^{q-1}\;(\mathrm{mod.}\,q)$. The coefficient of $y^{q-1}z^{q-1}$ in $k^{q-1}k'^{q-1}$ is the same as the coefficient of that product of powers in $(y\eta_1+z\eta_2)^{q-1}\cdot(y\eta_q+z\eta_{2q})^{q-1}$. Now, for the coefficients, we have
\begin{gather*}
(y\eta_1+z\eta_2)^{q-1} \equiv \frac{y^{q}\eta_1^{q}+z^{q}\eta_2^{q}}{y\eta_1+z\eta_2} \equiv y^{q-1}\eta_1^{q-1}-y^{q-2}z\eta_1^{q-2}\eta_2+y^{q-3}z^{2}\eta_1^{q-3}\eta_2^{2}-\mathrm{etc.}\\
\qquad\qquad\qquad\qquad\qquad\qquad\qquad\qquad \EISdots{4}+z^{q-1}\eta_2^{q-1}\;(\mathrm{mod.}\,q),\ \ \mathrm{likewise}\\
(y\eta_q+z\eta_{2q})^{q-1} \equiv y^{q-1}\eta_q^{q-1}-y^{q-2}z\eta_q^{q-2}\eta_{2q}+y^{q-3}z^{2}\eta_q^{q-3}\eta_{2q}^{2}-\EISdots{4}+z^{q-1}\eta_{2q}^{q-1}.
\end{gather*}
Consequently, $\EISsum k^{q-1}k'^{q-1}\equiv$ the coefficient of $y^{q-1}z^{q-1}$ in the product of the two series just written, so \Pg{37:125}
\begin{gather*}
\EISsum k^{q-1}k'^{q-1} \\
\equiv \eta_1^{q-1}\cdot\eta_{2q}^{q-1} + \eta_1^{q-2}\eta_2\cdot\eta_q\eta_{2q}^{q-2} + \eta_1^{q-3}\eta_2^2\cdot\eta_q^2\eta_{2q}^{q-3} + \EISdots{4} + \eta_2^{q-1}\cdot\eta_q^{q-1} \equiv \frac{\eta_1^q\eta_{2q}^q - \eta_2^q\eta_q^q}{\eta_1\eta_{2q} - \eta_2\eta_q}, \\
(\eta_1\eta_{2q} - \eta_2\eta_q)\EISsum k^{q-1}k'^{q-1} \equiv \eta_1^q\eta_{2q}^q - \eta_2^q\eta_q^q \equiv \eta_q\eta_{2q^2} - \eta_{2q}\eta_{q^2}.
\end{gather*}
That is, $\EISsum k^{q-1}k'^{q-1} \equiv \frac{\eta_1\eta_2 - \eta_4^2}{\eta_1\eta_4 - \eta_2^2}$ for $q = 7n+2$, and $\equiv \frac{\eta_4^2 - \eta_1\eta_2}{\eta_1^2 - \eta_2\eta_4}$ for $q = 7n+4$, if we are willing to extend the notion of congruence to quotients as well, so that $\boldsymbol{P} \equiv \frac{\boldsymbol{Q}}{\boldsymbol{R}}$ means nothing more than $\boldsymbol{R}\boldsymbol{P} \equiv \boldsymbol{Q}$; only $\boldsymbol{R} \equiv 0$ must not hold. The expressions just found simplify if we notice that for any two quantities $a$ and $b$ we always have $(a+b)^2 - (\varrho a + \varrho^2 b)(\varrho^2 a + \varrho b) = 2ab - (\varrho^2 + \varrho^4)ab = 3ab$. Now if we put any one of the three combinations $\eta_1$, $\eta_2$, $\eta_4$ in the form $= a+b$, the other two are of the form $\varrho a + \varrho^2 b$ and $\varrho^2 a + \varrho b$, with $ab = 7$. From this we find $\eta_1^2 - \eta_2\eta_4 = \eta_2^2 - \eta_1\eta_4 = \eta_4^2 - \eta_1\eta_2 = 3ab = 21$, so $\EISsum k^{q-1}k'^{q-1} \equiv 1 \;(\mathrm{mod.}\,q)$.

Finally, all this reasoning gives $\varphi(f^\nu) \equiv \boldsymbol{S} \equiv \varDelta \equiv \frac{(-1)^\gamma\gamma!}{(q-1-\alpha)!(q-1-\beta)!} \equiv \alpha!\beta!\gamma! \;(\mathrm{mod.}\,q)$ for $\nu = 3$, 5 or 6. Since above we found for $\boldsymbol{A}$ in the representation $q = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$ the congruence $2\boldsymbol{A} \equiv \varphi(f) + \varphi(f^3)$, but $\varphi(f)$ is $\equiv 0$, we now have $2\boldsymbol{A} \equiv \frac{(-1)^\gamma\gamma!}{(q-1-\alpha)!(q-1-\beta)!} \;(\mathrm{mod.}\,q)$. To put the theorem contained in this congruence into its final form, we must compute the values of $\alpha$, $\beta$, $\gamma$ in the expansion $\nu e = \alpha + \beta q + \gamma q^2$ for any one of the three values $\nu = 3$, 5 or 6. We do this by the method given above. For example, for $\nu = 3$ we get: 1) If $q = 7n+2$, then $2\nu' \equiv 3$, $2\nu'' \equiv \nu' \;(\mathrm{mod.}\,7)$, $\nu' = 5$, $\nu'' = 6$, $\nu'q - \nu = 5q - 3 = 7(5n+1)$, $\nu''q - \nu' = 6q - 5 = 7(6n+1)$, $\nu q - \nu'' = 3q - 6 = 7\pdot 3n$, so $\alpha = 5n+1$, $\beta = 6n+1$, $\gamma = 3n$, $q-1-\alpha = 2n$, $q-1-\beta = n$. Since $q$ is odd, so is $7n = q-2$, and hence $3n$ is odd as well; thus $(-1)^\gamma = (-1)^{3n} = -1$, and consequently $2\boldsymbol{A} \equiv \frac{-(3n)!}{(2n)!n!} \equiv -\frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n} \;(\mathrm{mod.}\,q)$. 2) If $q = 7n+4$, we must set $4\nu' \equiv 3$, $4\nu'' \equiv \nu' \;(\mathrm{mod.}\,7)$, from which $\nu' = 6$, $\nu'' = 5$, $7\alpha = \nu'q - \nu = 6q - 3 = 7(6n+3)$, $7\beta = \nu''q - \nu' = 5q - 6 = 7(5n+2)$, $7\gamma = \nu q - \nu'' = 3q - 5 = 7(3n+1)$. Here $n$ is odd as well, so $\gamma = 3n+1$ is even; furthermore, $q-1-\alpha = 7n+3-(6n+3) = n$, $q-1-\beta = 7n+3-(5n+2) = 2n+1$, and consequently we get $2\boldsymbol{A} \equiv \frac{(3n+1)!}{n!(2n+1)!} \equiv \frac{(3n+1)3n(3n-1)\EISdots{4}(2n+2)}{1\pdot 2\pdot 3\EISdots{4}n} \;(\mathrm{mod.}\,q)$. We can now combine these results with \Pg{37:126} the remarks in §~9 on the sign of $\boldsymbol{A}$ in the following two theorems, which I believe are quite new.

``If for an odd prime $q = 7n + 2$ we set $q = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$, then $\boldsymbol{A}$ is determined by the congruence $2\boldsymbol{A} \equiv -\frac{3n(3n-1)(3n-2)\EISdots{4}(2n+1)}{1\pdot 2\pdot 3\EISdots{4}n}\;(\mathrm{mod.}\,q)$, and this congruence gives the value of $\boldsymbol{A}$ with a positive or negative sign according as $\boldsymbol{A}$ itself, apart from its sign, is of the form $7m + 4$ or $7m + 3$; the reverse rule applies to $2\boldsymbol{A} \equiv +\frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n}$.''

``If $q$ is a prime $7n + 4$, and we again set $q = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$, then we have $2\boldsymbol{A} \equiv \frac{(3n+1)3n(3n-1)\EISdots{4}(2n+2)}{1\pdot 2\pdot 3\EISdots{4}n}\;(\mathrm{mod.}\,q)$, and from this $\boldsymbol{A}$ comes out positive or negative according as, apart from its sign, it is of the form $7m + 2$ or $7m + 5$.''

Rounding out these two theorems is the one that \emph{Jacobi} published without proof many years ago, in the second volume of this journal. It concerns primes $7n + 1$ and reads as follows:

``If the prime $q = 7n + 1 = \boldsymbol{A}^2 + 7\boldsymbol{B}^2$, then
\[ 2\boldsymbol{A} \equiv \frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n}\;(\mathrm{mod.}\,q), \]
and from this we get $\boldsymbol{A} \equiv 1\;(\mathrm{mod.}\,7)$, so that $\boldsymbol{A}$ will be positive or negative according as its absolute value is $\equiv 1$ or $\equiv 6\;(\mathrm{mod.}\,7)$.''

I feel obliged to withhold my own proof of this last theorem, because its discoverer has proved it too but has not yet published his proof.

Thus for all primes $q$, without exception, that can be represented at all by the form $\boldsymbol{A}^2 + 7\boldsymbol{B}^2$, we can determine the value of $\boldsymbol{A}$ by direct operations. Specifically, the theorems we have found can be set out briefly as follows:
\begin{align*}
q &= 7n+1, & 2\boldsymbol{A} &\equiv \frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n}\;(\mathrm{mod.}\,q), & \boldsymbol{A} &\equiv 1\;(\mathrm{mod.}\,7);\\
q &= 7n+2, & 2\boldsymbol{A} &\equiv \frac{3n(3n-1)\EISdots{4}(2n+1)}{1\pdot 2\EISdots{4}n}\;(\mathrm{mod.}\,q), & \boldsymbol{A} &\equiv 3\;(\mathrm{mod.}\,7);\\
q &= 7n+4, & 2\boldsymbol{A} &\equiv \frac{(3n+1)3n\EISdots{4}(2n+2)}{1\pdot 2\EISdots{4}n}\;(\mathrm{mod.}\,q), & \boldsymbol{A} &\equiv 2\;(\mathrm{mod.}\,7).
\end{align*}

\par\Needspace{24\baselineskip}%
\Paper{E41}{19}{On the irreducibility and some other properties of the equation on which the division of the whole lemniscate depends}{By Dr.~G. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~160--179 (\emph{Mathematische Werke}, no.~34)}{Crelle 39 (1850)}{On the irreducibility and some other properties of the equation on which the division of the whole lemniscate depends}%
\par\Needspace{5\baselineskip}%
\Pg{39:160}%
\Keep\Sec{§~1.}{§ 1}

Among the elliptic functions, which, because the elliptic modulus is arbitrary, embrace an infinite domain of transcendental functions, there is a certain class that, alongside the general properties of all elliptic functions established by \emph{Jacobi} and \emph{Abel}, has special characteristics of its own. These bring it into very close relation with number theory, particularly with the theory of two-term complex integers arising from binary quadratic forms with negative determinant. What I mean are the elliptic functions of which \emph{Jacobi}, in keeping with his notation, says:

``That for them the modulus, on transformation, returns to its complement or even to itself,''

and which we may also describe as those

``which have complex periodicity and complex multiplication.''

By a complex-periodic function I mean here one that remains unchanged when its argument is increased by an arbitrary \emph{complex} integer multiple of a certain quantity, the modulus of periodicity. The character of complex multiplication, to which \emph{Abel} and \emph{Jacobi} have already called attention (this journal, vol.~3, pp.~181, 195), is that the function of a \emph{complex} integer multiple of the argument can be expressed algebraically in terms of the function of the argument itself, whereas for elliptic functions \emph{in general} this holds only for a \emph{real} integer value of the multiplier of the argument. Each of the elliptic functions in this class corresponds to a different kind of complex number. The lemniscate \Pg{39:161} functions, which come before all the others, correspond to the complex integers of the form $a + b\sqrt{-1}$ introduced by \emph{Gauss}.

Moreover, \emph{Gauss's} principles of cyclotomy can be applied with greater or less ease to the division of all the functions singled out here.\footnote{The division meant here is not to be confused with general division for an indeterminate argument, for which \emph{Jacobi} established the fundamental formulas.} \emph{Gauss} already indicated in his ``Disquisitiones Arithm.'' that this is possible for the lemniscate functions (and for now they are the only ones we have to deal with). In laying out the elements\footnote{This Journal, vol.~3, p.~162. Cf. also \emph{Dirichlet}, vol.~24 of this journal, p.~366.} of the division of the lemniscate, \emph{Abel} was content to show that the equations on which the division depends can be solved algebraically, without going further into the particular character of the results and their connection with other branches of mathematics. At bottom, for \emph{Abel} the case at hand is only an example of his general theory of algebraically solvable equations (vol.~4 of this journal, p.~131), so he carries the investigation no further than it can be carried for all algebraic equations in which every root can be represented as a rational function of one root.

I was first led to this subject by biquadratic residues, and I have tried to go further into the theory that \emph{Abel} gave in outline and, in particular, to make it fruitful for applications to number theory. The first thing these investigations yielded was my more recent proofs of the biquadratic fundamental theorem. I take the liberty of laying the further results of my research before the friends of science here and in a few papers to follow.

Before I turn to the subject itself, it will be good to call attention to a general difficulty one is always up against in these fields. In elliptic functions there are very many theorems that assert a mere \emph{possibility}, mere existence theorems, so to speak, and that give us no idea of the particular character of the result. We know, for example, that elliptic functions of a multiple of the argument can be expressed in terms of those of the argument itself, and can be so expressed \Pg{39:162} algebraically; we know that the equation \emph{Jacobi} established between the two moduli under transformation is algebraic; we know that every root of the equation for the division of the lemniscate is equal to a rational function of any other root, and so on. But ask exactly how these and similar algebraic or rational expressions are put together, and in particular ask for them in a form ready to use for further deductions, and most of the time the theory has no answer. This happens to an even greater degree when one goes beyond elliptic functions to other transcendental functions. More than that, in our subject in particular, we do not even know the equation itself on which the division of the lemniscate depends, the very equation we are supposed to solve. We know only that it exists at all; we know its degree and a certain algorithm for forming it when the divisor is given \emph{numerically}. It is quite different in cyclotomy, where the equation to be solved, $\frac{x^p - 1}{x - 1} = 0$, is given in full right from the start, and where the relations between its roots are also completely known, since every root can be expressed as a power of one of them. In many investigations, of course, it is enough simply to know that one quantity can be expressed algebraically and so on in terms of a certain other quantity, without knowing just \emph{How?} Where this is not enough, however, there are two paths one might take. One might try to make good the deficiency just mentioned, if it is a deficiency at all; but I soon left this path, because I could make no headway on it. But one can also look for principles that are as fruitful as possible and yet require as little insight as possible, an insight that stays, so to speak, on the surface, into the relations that at the present state of science we can use only by virtue of knowing that they exist. This last is what I have tried to do, as far as my powers allowed.

\Sec{§~2.}{§ 2}

\emph{Gauss} opens his investigations into cyclotomy by proving the irreducibility of the equation $\frac{x^p - 1}{x - 1} = 0$ in the simplest case, when $p$, the divisor, the number of parts, is a (real positive) prime. \Pg{39:163} So it seems fitting to put the analogous question first in the division of the whole lemniscate too. This will be the main subject of this paper.

First I want to recall what is meant by the division of the whole lemniscate.

We know that in such a division we may take as the divisor, or as what plays the same part, a \emph{complex} integer and, in the simplest case, a \emph{complex} prime,\footnote{That is, either a prime of the form $a + b\sqrt{-1}$, arising from the decomposition of a real positive prime $p \equiv 1 \;(\mathrm{mod.}\,4)$ into the form $p = (a + b\sqrt{-1})(a - b\sqrt{-1})$, or a real prime $\pm q$ whose absolute value is $\equiv 3 \;(\mathrm{mod.}\,4)$. The two cases are treated together here; in the first the norm is $p$, and in the second it is $q^2$.} which takes the place of the real positive prime that serves as the number of parts in cyclotomy. I will set aside here the geometric difficulties that come with the notion of such a complex division (cf.~\emph{Jacobi}, vol.~19 of this journal, p.~314). In the algebraic sense, the whole lemniscate or its circumference is to be understood as the simplest modulus of periodicity that can itself be added to the argument of the lemniscate function, or have any of its \emph{complex} integer multiples added, without changing the value of the function. If we set $\int_{0}^{1} \frac{dx}{\sqrt{(1 - x^4)}} = \varpi$, this modulus of complex periodicity is not $4\varpi$, the circumference of the real geometric lemniscate, but already $(2 + 2i)\varpi$. If we denote it by $\boldsymbol{C} = (2 + 2i)\varpi$, then the division of the whole lemniscate with complex divisor $m$, or its division into $m$ equal parts, means nothing more than finding the values of the lemniscate function that correspond first to the argument $\frac{\boldsymbol{C}}{m}$ and then also to the complex multiples $\frac{r\boldsymbol{C}}{m}$ of that argument. Because of complex periodicity, congruent values of $r \;(\mathrm{mod.}\,m)$ give equal values of the lemniscate function. We therefore need consider only the incongruent values forming a complete system of residues $(\mathrm{mod.}\,m)$; their number is equal to the norm of $m$, $= \boldsymbol{N}(m) = p$. If we also exclude the term divisible by the modulus $m$, which gives a multiple of $\boldsymbol{C}$ and gives the value zero for the lemniscate function, all the values of $r$ reduce to the $p - 1$ terms of a reduced system of residues $(\mathrm{mod.}\,m)$. For these essentially \Pg{39:164} distinct values of $r$, the values of the lemniscate function at $\frac{r\boldsymbol{C}}{m}$ are the roots of an algebraic equation $\boldsymbol{W} = 0$ of degree $p - 1$ with complex integer coefficients. If we call $x = \varphi(t)$ the lemniscate function of $t$ for an indeterminate variable $t$, and $y = \varphi(mt)$ the lemniscate function of $mt$, so that
\[ t = \int_{0}^{x} \frac{dx}{\sqrt{(1 - x^4)}}, \qquad mt = \int_{0}^{y} \frac{dy}{\sqrt{(1 - y^4)}}, \]
and denote by $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ the rational function that expresses $y$ in terms of $x$, then $\boldsymbol{U}$ is of degree $p$ in $x$ and divisible by $x$, and we find the left-hand side $\boldsymbol{W}$ of the equation $\boldsymbol{W} = 0$ just mentioned by dividing $\boldsymbol{U}$ by $x$, so that $\boldsymbol{W} = \frac{1}{x} \boldsymbol{U}$. All of this is well known from \emph{Abel} and \emph{Jacobi}. The equation $\boldsymbol{W} = 0$ found in this way from the numerator of $y$ is the analogue of the equation $\frac{x^p - 1}{x - 1} = 0$ or of the similar equations for the various trigonometric functions, which \emph{Gauss} gives in passing at the beginning of the seventh section of his work, and the so-called problem of dividing the whole lemniscate is the same as solving this equation algebraically.

Since I intend to investigate the irreducibility of the fundamental equation $\boldsymbol{W} = 0$, I must first explain in what sense the question is to be understood here. In studying the lemniscate functions we find ourselves entirely in the domain of the \emph{complex} integers of the form $a + b\sqrt{-1}$, which here take the place of ordinary real integers in every respect. If in general we understand an irreducible equation with integer coefficients to be one of which no root can also be a root of an equation of lower degree that likewise has integer coefficients, then in our equation the word ``integer'' must be taken in the complex sense both times. That is, if any root of the equation $\boldsymbol{W} = 0$ is also a root of an equation $\boldsymbol{Z} = 0$ of lower degree, we must show that $\boldsymbol{Z}$ can have \emph{neither real integer coefficients nor} (which says more and includes the first as a special case) \emph{complex integer} coefficients.

The first step in the proof is as follows. If \Pg{39:165} $\boldsymbol{Z}$ had complex integer coefficients, then by finding the greatest common divisor of $\boldsymbol{W}$ and $\boldsymbol{Z}$ we could find a polynomial with coefficients that were likewise complex integers, or at any rate rational complex numbers, that divides $\boldsymbol{W}$ as a polynomial. Thus $\boldsymbol{W}$, which has the form
\[ \boldsymbol{W} = x^{p-1} + \boldsymbol{A}_1 x^{p-5} + \boldsymbol{A}_2 x^{p-9} + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)}, \]
where $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, \EISdots{3} are all complex integers, would split into the product of two polynomials with rational complex coefficients. By a theorem that \emph{Gauss} first stated for real numbers in the ``Disq. Arithm. Art. 42.'', but whose proof carries over word for word to complex numbers, we could put the factors in a form in which their leading term has coefficient one and all the other coefficients are complex integers. It would then only remain to show that a splitting of the following form is impossible:
\[ \boldsymbol{W} = (x^{\mu} + a_1 x^{\mu-1} + a_2 x^{\mu-2} + \EISdots{4})(x^{\nu} + b_1 x^{\nu-1} + b_2 x^{\nu-2} + \EISdots{4}), \]
where $\mu + \nu = p - 1$, $0 < \mu < p - 1$, $0 < \nu < p - 1$, and all the $a$ and all the $b$ are complex integers.

Up to this point the reasoning is quite analogous to that of cyclotomy and can be applied to any equation. But if we try to go on as \emph{Gauss} does, we run into difficulties of the kind already pointed out in §~1. These difficulties, which run through the whole theory of the division of the lemniscate, come from the fact that the \emph{relations} between the roots of the equation $\boldsymbol{W} = 0$, however far-reaching it may be just to know that they exist and are algebraic in character, are still much too complicated, and far too little known in their particulars, for us to subject those roots to simple operations (multiplication, for example) as easily as we can with roots of unity. In a word, we cannot take advantage of the relations \emph{themselves}, because we do not know them, but only of their general properties, and we must therefore try to find more of the latter.

We can prove our theorem by using a property of the coefficients $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, \EISdots{4} that I have already stated and proved on an earlier occasion, at least for a two-term (nonreal) complex prime $m$. This is the theorem that all the \Pg{39:166} coefficients $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, \EISdots{4} $\boldsymbol{A}_{\frac{1}{4}(p-1)}$ are divisible by $m$, and that the last is equal to $m$ itself apart from a complex unit that may enter as a factor. We can also state the theorem as follows: if we call two polynomials in $x$, such as $a + a'x + a''x^2 + \EISdots{4}$ and $b + b'x + b''x^2 + \EISdots{4}$, congruent $(\mathrm{mod.}\,m)$ when their coefficients satisfy $a \equiv b$, $a' \equiv b'$, $a'' \equiv b''$, \EISdots{4} $(\mathrm{mod.}\,m)$ individually and throughout, then we have $\boldsymbol{W} \equiv x^{p-1}\;(\mathrm{mod.}\,m)$ and $\boldsymbol{A}_{\frac{1}{4}(p-1)} = \varepsilon m$, where $\varepsilon$ is a complex unit. The very simple method by which I infer the irreducibility of the equation $\boldsymbol{W} = 0$ from this property of the coefficients of $\boldsymbol{W}$ also proves the following more general theorem, which asserts the irreducibility of a very extensive class of algebraic equations:

``If in a polynomial $\boldsymbol{F}(x)$ in $x$ of any degree the leading coefficient is $= 1$, and all the coefficients that follow are integers (real or complex) divisible by a certain prime $m$ (real or complex, as the case may be), and if furthermore the last coefficient is $= \varepsilon m$, where $\varepsilon$ denotes a number not divisible by $m$, then it is impossible to put $\boldsymbol{F}(x)$ in the form
\[ (x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + a_{\mu})(x^{\nu} + b_1 x^{\nu-1} + \EISdots{4} + b_{\nu}), \]
where $\mu$ and $\nu \geqq 1$, $\mu + \nu =$ the degree of $\boldsymbol{F}(x)$, and all the $a$ and $b$ are (real or complex) \emph{integers}; the equation $\boldsymbol{F}(x) = 0$ is therefore irreducible.''

If the splitting of $\boldsymbol{F}(x)$ above were possible, we would first have $a_{\mu} b_{\nu} =$ the last coefficient of $\boldsymbol{F}(x)$, hence $= \varepsilon m$. Since $m$ is assumed to be prime, one of the two numbers $a_{\mu}$, $b_{\nu}$ would have to be $= \varepsilon'$ and the other $= \varepsilon'' m$, where $\varepsilon'$, $\varepsilon''$ are two factors whose product is $= \varepsilon$, and so neither is divisible by $m$. Since the choice is arbitrary, let $a_{\mu} = \varepsilon'$, $b_{\nu} = \varepsilon'' m$. By our assumptions we also have $\boldsymbol{F}(x) \equiv x^{\mu+\nu}\;(\mathrm{mod.}\,m)$, so we would have
\[ (x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + \varepsilon')(x^{\nu} + b_1 x^{\nu-1} + \EISdots{4} + \varepsilon'' m) \equiv x^{\mu+\nu}\;(\mathrm{mod.}\,m), \]
and hence also, on dropping the term $\varepsilon'' m$ divisible by $m$ from the second factor on the left,
\[ (x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + \varepsilon')(x^{\nu} + b_1 x^{\nu-1} + \EISdots{4} + b_{\nu-1} x) \equiv x^{\mu+\nu}. \]
The coefficient of $x$ here is $\varepsilon' b_{\nu-1}$, and since no term in the first power of $x$ occurs on the right, $\varepsilon' b_{\nu-1}$, and so $b_{\nu-1}$ too, is divisible by $m$. If we in turn drop the term $b_{\nu-1} x$ from the second factor on the left, we \Pg{39:167} get a third congruence which shows that $b_{\nu-2}$ must be divisible by $m$. We can therefore remove another term, $b_{\nu-2}x^2$, from the second factor on the left. Continuing in this way, we find one after another that all the $b \equiv 0\;(\mathrm{mod.}\,m)$, and we are finally led to the congruence
\[ (x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + \varepsilon')\pdot x^{\nu} \equiv x^{\mu+\nu}\;(\mathrm{mod.}\,m). \]
But this is plainly impossible, since multiplying on the left gives the term $\varepsilon' x^{\nu}$, which is \emph{not} divisible by $m$ and has no corresponding term on the right. Thus the original splitting of $\boldsymbol{F}(x)$ cannot be assumed without contradiction, and the theorem above is proved.

The equation $\boldsymbol{W} = 0$ comes directly under the general theorem,\footnote{See §~3} and its irreducibility is thus proved. The equation $\frac{x^p - 1}{x - 1} = 0$, where $p$ is a positive odd prime, can likewise be put into the form the theorem requires by a simple substitution. Set $x - 1 = z$; then $x = z + 1$, and we get the equation
\[ z^{p-1} + pz^{p-2} + \frac{1}{2}p(p-1)z^{p-3} + \EISdots{4} + p = 0, \]
in which all the coefficients are divisible by $p$ and the last is $= p$ itself. This gives, if one likes, a new and very simple proof of the irreducibility of the equation $x^{p-1} + x^{p-2} + \EISdots{4} + x + 1 = 0$; unlike earlier proofs,\footnote{Apart from \emph{Gauss's} proof I know only \emph{Kronecker's}, in vol.~29 of this journal, p.~280.} this one does not require us to know the roots or how they depend on one another. --- The analogous equations for the trigonometric functions are also all covered by the general theorem.

The theorem above can easily be extended a little further: the equation $\boldsymbol{F}(x) = 0$ is still irreducible if only a single one of the coefficients in $\boldsymbol{F}(x)$ that are divisible by $m$ is not divisible by $m^2$, and it need not be the last. Thus every equation with integer coefficients in which, except for the first, all the coefficients are divisible by $m$ but not all are divisible by $m^2$ is irreducible.

Let me take this occasion to prove the theorem, which comes up often, that if a product of two polynomials with integer coefficients $\boldsymbol{S}(x)\boldsymbol{T}(x)$ is $\equiv 0\;(\mathrm{mod.}\,m\ \mathrm{prime})$, then one of the factors must be \Pg{39:168} divisible by $m$. If this were not so, that is, if in \emph{neither} of the two factors were \emph{all} the coefficients divisible by $m$, then in \emph{each} there would have to be a \emph{lowest} power of $x$ (which could also be $x^0$) whose coefficient is not divisible by $m$. Let this be $x^{\sigma}$ in $\boldsymbol{S}(x)$ and $x^{\tau}$ in $\boldsymbol{T}(x)$, without excluding the case $\sigma$ or $\tau = 0$, so that the coefficients of $x^{\sigma-1}$, $x^{\sigma-2}$, and so on in $\boldsymbol{S}(x)$ and those of $x^{\tau-1}$, $x^{\tau-2}$, and so on in $\boldsymbol{T}(x)$ really are divisible by $m$. Then in the product $\boldsymbol{S}(x)\,\boldsymbol{T}(x)$ the coefficient of $x^{\sigma+\tau}$ would be $\equiv$ the product of the two coefficients of $x^{\sigma}$ and $x^{\tau}$ in $\boldsymbol{S}(x)$ and $\boldsymbol{T}(x)$, respectively. So this coefficient would not be divisible by $m$, contrary to the hypothesis, under which all the coefficients of the expanded product are supposed to be $\equiv 0 \;(\mathrm{mod.}\,m)$. --- By applying this theorem repeatedly we get the one used above, which, at least for real numbers, is to be found, as noted, in ``Disq. Arithm. 42.''. We plainly need show only that in an equation of the form
\begin{gather*}
k\pdot(x^{\mu+\nu} + c_1 x^{\mu+\nu-1} + \EISdots{4} + c_{\mu+\nu})\\
= (a_0 x^{\mu} + a_1 x^{\mu-1} + \EISdots{4} + a_{\mu})\pdot(b_0 x^{\nu} + b_1 x^{\nu-1} + \EISdots{4} + b_{\nu}) = \boldsymbol{S}(x)\,\boldsymbol{T}(x),
\end{gather*}
where $k$ and all the $a$, $b$, $c$ are integers (real or complex), we can always distribute the multiplier $k$ between the two polynomials $\boldsymbol{S}$ and $\boldsymbol{T}$ so that $k$ is equal to the product of two integer factors $k_1 k_2$, one of which, $k_1$, divides $\boldsymbol{S}(x)$, while the other, $k_2$, divides $\boldsymbol{T}(x)$. This follows because for each prime factor $m$ of $k$ we have $\boldsymbol{S}(x)\,\boldsymbol{T}(x) \equiv 0 \;(\mathrm{mod.}\,m)$, so by the preceding argument either $\boldsymbol{S}(x)$ or $\boldsymbol{T}(x)$ is divisible by $m$. If we actually divide $m$ out, we get a new equation of the same form, with $\frac{k}{m}$ in place of $k$, namely either
\[
\frac{k}{m}\cdot(x^{\mu+\nu} + \mathrm{etc.}) = \frac{1}{m}\boldsymbol{S}(x)\pdot\boldsymbol{T}(x) \quad \mathrm{or} \quad \frac{k}{m}(x^{\mu+\nu} + \mathrm{etc.}) = \boldsymbol{S}(x)\pdot\frac{1}{m}\boldsymbol{T}(x),
\]
according as $\boldsymbol{S}$ or $\boldsymbol{T}$ is divisible by $m$. In this equation we can once more cancel a new prime factor of $\frac{k}{m}$ or the same one, according as $m$ divides $k$ to the first power only, or to the second power, and so on. By repeating this procedure we finally exhaust and remove all the equal and unequal prime factors of $k$, and so the whole of $k$ itself; at the same time $k$ has been distributed between the two factors $\boldsymbol{S}$ and $\boldsymbol{T}$ in the stated way. At last we get an equation of the form
\[
x^{\mu+\nu} + \mathrm{etc.} = (a_0' x^{\mu} + a_1' x^{\mu-1} + \mathrm{etc.})(b_0' x^{\nu} + b_1' x^{\nu-1} + \mathrm{etc.}),
\]
\Pg{39:169} where all the coefficients are integers and where, since $a_0'b_0' = 1$, we may assume $a_0' = b_0' = 1$. In essence this procedure is no different from \emph{Gauss's}. The basic ideas about congruences of this kind, whose elements are \emph{polynomials}, can also be found in \emph{Schönemann's} paper in this journal, vol.~31, pp.~269 ff.

From the irreducibility of the equation $\boldsymbol{W} = 0$ that we have proved we can draw the usual conclusions about its roots. If a polynomial with rational complex coefficients and of degree lower than $p - 1$ vanishes at a root of the equation $\boldsymbol{W} = 0$, then all its coefficients vanish; and if two such polynomials are equal at a root of that equation, their corresponding coefficients must agree. If any polynomial with rational complex coefficients vanishes at such a root, then it is divisible by $\boldsymbol{W}$ as a polynomial, and so vanishes at all the roots of the equation $\boldsymbol{W} = 0$. If two such polynomials are equal at one root, this holds for all the roots as well, since their difference is divisible by $\boldsymbol{W}$, and so on. For the equation $\boldsymbol{W} = 0$ in particular, the special properties of its roots give us the following further conclusion. These roots are given by $\varphi\left(\frac{r\boldsymbol{C}}{m}\right)$, where $r$ runs through the $p - 1$ terms of a reduced system of residues $(\mathrm{mod.}\,m)$, which we may all take to be \emph{odd} numbers. These roots are also $\varphi\left(\frac{rk\boldsymbol{C}}{m}\right)$, where $k$ is an arbitrary complex integer not divisible by $m$. If we have a relation such as $\boldsymbol{F}(k) = 0$ between these roots in the latter form, where $\boldsymbol{F}(k)$ denotes a polynomial in the roots with rational complex coefficients, and if this relation holds for one value of $k$, then it must still hold for every value of $k$. For since $\varphi\left(\frac{rk\boldsymbol{C}}{m}\right)$ can be expressed for every odd value of $r$ as a rational function of $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$, and hence, after removing the denominator with the help of the equation $\boldsymbol{W} = 0$, also as a polynomial in that quantity with rational (not integer) coefficients, the whole expression $\boldsymbol{F}(k)$ becomes a polynomial in the \emph{single} quantity $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$, with coefficients that are rational and \emph{independent} of $k$. But if such a function vanishes for \emph{one} \Pg{39:170} value of $k$, then by irreducibility it must vanish for every value of $k$. As is easy to see, introducing the factor $k$ under the symbol $\varphi$ amounts to what is called a cyclic permutation of the roots. Thus in any relation of the kind stated we can permute the roots \emph{cyclically}; of course it does \emph{not} follow that \emph{every} permutation of the roots is allowed.

\Sec{§~3.}{§ 3}

The proof of the irreducibility of the equation $\boldsymbol{W} = 0$ rests on the property of the coefficients of the function $\boldsymbol{W}$ mentioned above. I have, as I noted, proved this property in one case, when $m$ is a two-term complex prime $a + bi$, so that $a^2 + b^2 = p$ is a real prime $\equiv 1 \;(\mathrm{mod.}\,4)$; the case $m = \pm q$ remains, where $q$ is a real positive prime $\equiv 3 \;(\mathrm{mod.}\,4)$. I have also pointed out the difficulty\footnote{This Journal, vol.~30, p.~188.} that the earlier method runs into in this second case, although the theorem itself still holds.\footnote{But it no longer holds if we take $m$ to be a real positive prime $\equiv 1 \;(\mathrm{mod.}\,4)$.} So I need to give a new proof below that covers both cases at once, all the more so because this theorem is the starting point for almost all further investigations in this field too, and because it is important that from now on we need pay no special attention to the distinction between the two cases just mentioned for the prime $m$.

1) If, for an arbitrary odd value of $m$, we expand the rational function of $x$ that expresses $y = \varphi(mt)$ in terms of $x = \varphi(t)$, namely $y = \frac{\boldsymbol{A}_{\frac{1}{4}(p-1)}\, x + \mathrm{etc.}}{1 + \boldsymbol{B}_1\, x^4 + \mathrm{etc.}} = \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{x\,\boldsymbol{W}}{\boldsymbol{V}}$, into an infinite series in ascending powers of $x$, all its coefficients turn out to be complex integers. For the lowest term of the divisor is $= 1$, so when we actually divide $\boldsymbol{U}$ by $\boldsymbol{V}$, no numerical denominator can enter the coefficients. If, accordingly, we set
\[ y = \boldsymbol{R} = c_1 x + c_5 x^5 + c_9 x^9 + \EISdots{4} + c_{4\mu+1} x^{4\mu+1} + \mathrm{in\ inf.}, \]
then $c_1 = \boldsymbol{A}_{\frac{1}{4}(p-1)}$, $c_5 = \boldsymbol{A}_{\frac{1}{4}(p-5)} - \boldsymbol{B}_1 \boldsymbol{A}_{\frac{1}{4}(p-1)}$, and so on, all of them integers, as noted. It matters little here whether this series converges or not, since it is not its sum but only its coefficients that I am \Pg{39:171} considering. Of course the series is known to converge whenever the analytic modulus of $x$ is $<$ the smallest of the moduli of the roots of the equation $\boldsymbol{V} = 0$, but that is immaterial to the investigation at hand.

2) We can get the same series $\boldsymbol{R}$ by quite a different route from division, by expanding $y$ directly in powers of $x$ by the method of undetermined coefficients, with the help of the equation
\[ \int_0^y \frac{\partial y}{\sqrt{(1 - y^4)}} = m \int_0^x \frac{\partial x}{\sqrt{(1 - x^4)}}. \]
In this way we find that $c_1 = m$, $c_5 = \frac{1}{10}(m - m^5)$, and so on, and that the general coefficient has the form
\[ c_{4\mu+1} = \frac{1}{\varrho}(\alpha_1 m + \alpha_5 m^5 + \alpha_9 m^9 + \EISdots{5} + \alpha_{4\mu+1} m^{4\mu+1}) = \frac{1}{\varrho} f(m), \]
where all the $\alpha$ and the denominator $\varrho$ are integers depending only on $\mu$ and independent of $m$, and where of course we can always assume that $\varrho$ contains no factor that divides all the $\alpha$ at once. To see this result without much calculation, expand $\varphi(mt)$ in powers of $mt$ and, in this expansion, replace the powers of $t$ by the series in $x = \varphi(t)$ to which they are equal. Let
\begin{align*}
\int_0^x \frac{\partial x}{\sqrt{(1 - x^4)}} = t &= x + \beta_5 x^5 + \beta_9 x^9 + \mathrm{etc.}, \\
t^\nu &= x^\nu + \beta^{(\nu)}_{\nu+4} x^{\nu+4} + \beta^{(\nu)}_{\nu+8} x^{\nu+8} + \mathrm{etc.},
\end{align*}
and finally
\[ x = \varphi(t) = t + \gamma_5 t^5 + \gamma_9 t^9 + \mathrm{etc.}, \]
where all the $\beta$ and $\gamma$ have purely numerical, rational values and the $\beta^{(\nu)}$ depend only on $\nu$ and are likewise rational. Since $y = \varphi(mt)$, we get
\begin{align*}
y &= mt + \gamma_5 m^5 t^5 + \gamma_9 m^9 t^9 + \EISdots{4} + \gamma_{4\mu+1} m^{4\mu+1} t^{4\mu+1} + \mathrm{etc.} \\
&= m(x + \beta_5 x^5 + \beta_9 x^9 + \EISdots{4} + \beta_{4\mu+1} x^{4\mu+1} + \mathrm{etc.}) \\
&\quad + \gamma_5 m^5 (x^5 + \beta^{(5)}_9 x^9 + \EISdots{4} + \beta^{(5)}_{4\mu+1} x^{4\mu+1} + \mathrm{etc.}) \\
&\quad + \gamma_9 m^9 (x^9 + \EISdots{4} + \beta^{(9)}_{4\mu+1} x^{4\mu+1} + \mathrm{etc.}) \\
&\quad + \mathrm{etc.},
\end{align*}
and here the coefficient of $x^{4\mu+1}$ is
\[ c_{4\mu+1} = \beta_{4\mu+1} \pdot m + \gamma_5 \beta^{(5)}_{4\mu+1} \pdot m^5 + \gamma_9 \beta^{(9)}_{4\mu+1} \pdot m^9 + \EISdots{4} + \gamma_{4\mu+1} \pdot m^{4\mu+1}, \]
which is indeed of the form stated above. The \Pg{39:172} series thus found for $y$ of course holds for any arbitrary indeterminate value of $m$, but it can be summed by a rational function $\frac{\boldsymbol{U}}{\boldsymbol{V}}$, or rather be taken to arise from the expansion of such a function, only when $m$ is a complex number that is both an \emph{integer} and \emph{odd}.

3) $f(m)$ is a polynomial with integer coefficients in $m$ that contains the factor $m$. Now since we already know, from expanding $y = \frac{\boldsymbol{U}}{\boldsymbol{V}}$ by division, that $c_{4\mu+1}$ is an integer for odd integer values of $m$, it follows that $c_{4\mu+1}$ is divisible by $m$ in every case in which $m$ is prime and the denominator $\varrho$ does \emph{not} contain the factor $m$. I claim that the only odd complex prime factors $\varrho$ can contain are those whose norm is $\leqq 4\mu + 1$. Indeed, let $n$ be an arbitrary odd complex prime divisor of $\varrho$, that is, any prime divisor except $1 + i$. Since $\frac{1}{\varrho} f(m)$ is an integer for all odd values of $m$ (including composite ones), we have $f(m) \equiv 0 \;(\mathrm{mod.}\,\varrho)$, and hence also $(\mathrm{mod.}\,n)$, for these same values of $m$. But since $n$ is odd, for any integer we can find an odd number congruent to it $(\mathrm{mod.}\,n)$, and thus the congruence $f(m) \equiv 0 \;(\mathrm{mod.}\,n)$ holds for all complex integer values of $m$ without exception. If, as usual, we consider only incongruent roots, the congruence $f(z) \equiv 0 \;(\mathrm{mod.}\,n)$ has exactly $\boldsymbol{N}(n)$ roots, namely all the terms of a complete system of residues $(\mathrm{mod.}\,n)$. Now since no congruence can have more roots than its degree, which here is $4\mu + 1$, we have, as claimed, $\boldsymbol{N}(n) \leqq 4\mu + 1$. It follows \emph{a fortiori} that all the denominators $\varrho$ of the first coefficients $c_1$, $c_5$ through $c_{4\mu+1}$ have only complex prime factors whose norm is $\leqq 4\mu + 1$, and that those of the coefficients $c_1$, $c_5$ through $c_{4\mu-3}$ have only such factors whose norm is $< 4\mu + 1$. This theorem, important in its own right, serves here only as a lemma; it will have many other applications in what follows.

4) Let us now take up again the assumption we set aside for a moment, that $m$ is to be prime, and set $\boldsymbol{N}(m) = p$ as always. Then $m$ cannot divide any of the denominators $\varrho$ of the first coefficients $c_1$, $c_5$ through $c_{p-4}$, and $c_p$ is the first that might contain $m$ in its denominator. By the observation at the beginning of 3), the coefficients of all powers of $x$ below $x^p$ are therefore \Pg{39:173} integers divisible by $m$, and the series itself has the form $y = \boldsymbol{R} = m\pdot \boldsymbol{S} + x^p\pdot \boldsymbol{T}$, where $\boldsymbol{S}$ and $\boldsymbol{T}$ are series in $x$ with integer coefficients; it remains to note that the coefficient of the first power of $x$ in $\boldsymbol{S}$ is $= 1$.

If we now multiply through by $\boldsymbol{V}$ in the equation we found,
\[ \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{x\boldsymbol{W}}{\boldsymbol{V}} = m\pdot \boldsymbol{S} + x^p\pdot \boldsymbol{T}, \]
we get
\[ \boldsymbol{U} = x\boldsymbol{W} = m\pdot \boldsymbol{V}\boldsymbol{S} + x^p\pdot \boldsymbol{V}\boldsymbol{T}, \]
and we see that all the coefficients in $\boldsymbol{U}$, except only that of $x^p$, must be divisible by $m$, because on expanding the right-hand side, all the terms with powers below $x^p$ really do contain the factor $m$. Thus
\[ \boldsymbol{A}_{\frac{1}{4}(p-1)} \equiv \boldsymbol{A}_{\frac{1}{4}(p-5)} \equiv \EISdots{4} \equiv \boldsymbol{A}_2 \equiv \boldsymbol{A}_1 \equiv 0 \;(\mathrm{mod.}\,m). \]
These congruences, together with the observation that $\boldsymbol{A}_{\frac{1}{4}(p-1)} = c_1 = m$, give the property we had to prove.

5) We can combine this with the relation between the coefficients of the numerator $\boldsymbol{U}$ and those of the denominator $\boldsymbol{V}$. For if in general we take $\boldsymbol{U}$ to be of the form $\varepsilon(\boldsymbol{A}_{\frac{1}{4}(p-1)} x \Sic{268}+ \EISdots{4} + x^p)$, then $\boldsymbol{V} = 1 + \boldsymbol{A}_1 x^4 + \EISdots{4} + \boldsymbol{A}_{\frac{1}{4}(p-1)} x^{p-1}\Sic{269}$. This relation is already found in \emph{Jacobi}, except that he does not determine the complex unit $\varepsilon$, which is of great importance to my investigations. For a primary value of $m$, that is, for $m \equiv 1 \;(\mathrm{mod.}\,2 + 2i)$, we have $\varepsilon = 1$, and so we have the theorem:

``That for every primary complex prime $m$, whether it has one term or two, the lemniscate function $\varphi(mt)$ of $mt$ is expressed in terms of $\varphi(t)$ by the fraction
\[ \varphi(mt) = \frac{\varphi(t)^{\boldsymbol{N}(m)} + m\pdot \boldsymbol{P}}{1 + m\pdot \boldsymbol{Q}}, \]
where $\boldsymbol{P}$ and $\boldsymbol{Q}$ are polynomials in $\varphi(t)$ with complex integer coefficients.''

Let me add the following to clarify this proof.

6) Since for a primary prime $m$ of norm $p$ we found $\boldsymbol{U} \equiv x^p$ and $\boldsymbol{V} \equiv 1 \;(\mathrm{mod.}\,m)$, substituting these in the equation $\boldsymbol{U} = \boldsymbol{V}\boldsymbol{R}$ gives $x^p \equiv \boldsymbol{R} \;(\mathrm{mod.}\,m)$. That is, all the coefficients of the series \Pg{39:174} $\boldsymbol{R} = c_1 x + c_5 x^5 + \mathrm{etc.}$, all the way to infinity, are divisible by $m$ with the sole exception of $c_p$, which is $\equiv 1 \;(\mathrm{mod.}\,m)$. The former, namely the divisibility of the coefficients by $m$, also holds for a \emph{nonprimary} prime $m$; but then the congruence $c_p \equiv 1$ no longer holds, and the coefficient is in general congruent to a certain complex unit.

7) If we take it as proved that in the series $\boldsymbol{R}$ all the coefficients except $c_p$ are divisible by $m$, we can deduce the congruence $c_p \equiv 1 \;(\mathrm{mod.}\,m)$ for a \emph{primary} value of $m$, without making any assumption about $\boldsymbol{U}$ and $\boldsymbol{V}$ peculiar to this case, in the following way, which is useful in more general investigations because of the principle involved. We have $\boldsymbol{R} \equiv c_p x^p \;(\mathrm{mod.}\,m)$, and since $\boldsymbol{U} = \boldsymbol{V}\boldsymbol{R}$, it follows that $\boldsymbol{U} \equiv c_p x^p \pdot \boldsymbol{V}$. The latter congruence contains only finite expressions in closed form (polynomials), so we may substitute a particular value for $x$, for example $x = 1$. We would by no means be allowed to do that in a congruence with infinite series: quite apart from the question of convergence, an infinite series in general has no determinate arithmetical character, since it can consist of nothing but rational terms and yet quite well express an irrational number as easily as a rational one.\footnote{The study of congruences in which infinite series occur seems likely to become very fruitful for number theory if it is grounded in sound principles. Perhaps Section VIII of the \emph{Disq.} was meant to contain something of this kind too.} If, then, we set $x = 1$ in the congruence just found, $\boldsymbol{U} \equiv c_p x^p \pdot \boldsymbol{V}$, we get $u \equiv c_p v$, where $\frac{u}{v}$ denotes the value of $y$ that corresponds to $x = 1$. Thus $c_p$ is the value of the expression $\frac{u}{v} \;(\mathrm{mod.}\,m)$. Since $x = 1$ corresponds to the value $t = \int_0^1 \frac{\partial x}{\sqrt{(1 - x^4)}} = \varpi$, and since the lemniscate function does not change when $t$ is increased by complex integer multiples of $(2 + 2i)\varpi = \boldsymbol{C}$, we have $\frac{u}{v} = \varphi(m\varpi) = \varphi(\varpi)$, hence also $= 1$, if $m \equiv 1 \;(\mathrm{mod.}\,2 + 2i)$; thus in this case $c_p \equiv 1 \;(\mathrm{mod.}\,m)$. In general, $\frac{u}{v} = \varphi(m\varpi) = \varphi(i^\mu \varpi) = i^\mu \varphi(\varpi) = i^\mu$, so $c_p \equiv i^\mu \;(\mathrm{mod.}\,m)$ if $m \equiv i^\mu \;(\mathrm{mod.}\,2 + 2i)$, and as we know, every odd number is congruent to some power of $i$ $(\mathrm{mod.}\,2 + 2i)$, so this assumption covers every case.

\leavevmode \Pg{39:175} 8) In the expansion of $\frac{\partial y}{\partial x} = \frac{\partial \boldsymbol{R}}{\partial x}$, all the coefficients without exception are divisible by $m$. For on differentiating with respect to $x$, $(4\mu + 1)\pdot c_{4\mu+1}$ takes the place of $c_{4\mu+1}$, and in this product, for every value of the index $4\mu + 1$ other than $p$ it is the second factor that is divisible by $m$, while for $4\mu + 1 = p$ it is the first. The expansion of $\frac{1}{m}\frac{\partial y}{\partial x}$ therefore contains nothing but integer coefficients, and so does the expansion of the equivalent expression $\frac{\sqrt{(1 - y^4)}}{\sqrt{(1 - x^4)}}$. The latter is found by expanding the two square roots, both of which start with $+1$, and putting the corresponding powers of the series $\boldsymbol{R}$ in place of the powers of $y$. Since $\boldsymbol{R} \equiv x^p \;(\mathrm{mod.}\,m)$, we are only neglecting multiples of $m$ if we put $x^p$ in place of $y$ here; we get
\[ \frac{1}{m}\frac{\partial y}{\partial x} \equiv \sqrt{\left(\frac{1 - x^{4p}\Sic{270}}{1 - x^4}\right)} \equiv \sqrt{\left(\frac{(1 - x^4)^p}{1 - x^4}\right)} \equiv (1 - x^4)^{\frac{1}{2}(p-1)} \;(\mathrm{mod.}\,m). \]
To save space I will leave for another occasion a fuller explanation of why the denominators that occur in expanding the square roots, which can only be powers of 2, may be disregarded without detracting from the rigor of the argument. On that occasion I will study algebraic functions in general in this respect. In congruences we can always disregard denominators that do not contain the modulus as a factor. All we need do is extend the notion of congruence so that $\frac{a}{b} \equiv \frac{c}{d} \;(\mathrm{mod.}\,m)$, where neither $b$ nor $d$ is divisible by $m$, means nothing more than $ad - bc \equiv 0 \;(\mathrm{mod.}\,m)$.\footnote{Two algebraic expressions are in general congruent $(\mathrm{mod.}\,m)$ if the result of elimination from the two irreducible equations with integer coefficients that they satisfy is, in homogeneous form, $\equiv 0 \;(\mathrm{mod.}\,m)$.} --- If we set $p = mm' = (a + bi)(a - bi)$, then in the congruence we found, $\frac{1}{m}\frac{\partial y}{\partial x} \equiv (1 - x^4)^{\frac{1}{2}(p-1)} \;(\mathrm{mod.}\,m)$, the coefficient of $x^{p-1}$ on the left is $= m'c_p$, which is $\equiv m' \;(\mathrm{mod.}\,m)$ for a primary value of $m$. If we denote by
\[ \varGamma = \frac{(-1)^{\frac{1}{4}(p-1)}\left(\frac{1}{2}(p - 1)\right)!}{\left(\frac{1}{4}(p - 1)\right)!\left(\frac{1}{4}(p - 1)\right)!} = (-1)^{\frac{1}{4}(p-1)} \cdot \frac{\frac{1}{2}(p - 1)\pdot \frac{1}{2}(p - 3)\EISdots{4}\frac{1}{4}(p + 3)}{1\pdot 2\EISdots{4}\frac{1}{4}(p - 1)} \]
the corresponding coefficient on the right in $(1 - x^4)^{\frac{1}{2}(p-1)}$, then we have $m' \equiv \varGamma \;(\mathrm{mod.}\,m)$. This is the remarkable theorem that \emph{Gauss} found and proved at the end of the \Pg{39:176} first part of his work on biquadratic residues. The form in which it appears here is noteworthy, since a primary prime is determined with respect to its conjugate prime as modulus. We can easily give it its usual form by multiplying both sides by $m'$. This gives $m'^2$, that is, $(a - bi)^2 \equiv \varGamma\pdot(a - bi) \;(\mathrm{mod.}\,p)$, and so $a^2 - b^2 \equiv a\varGamma$ and $2ab \equiv b\varGamma \;(\mathrm{mod.}\,p)$, hence, if $b$ is different from zero, $2a \equiv \varGamma \;(\mathrm{mod.}\,p)$, as in \emph{Gauss}. Since $m$ is primary, we have $a \equiv 1$ or $\equiv -1 \;(\mathrm{mod.}\,4)$, according as $p \equiv 1$ or $\equiv 5 \;(\mathrm{mod.}\,8)$. I mean here only to point out a quite new principle for proving such theorems, and leave its further development to another occasion, when it will follow on from a more general study of the class of elliptic functions mentioned at the beginning. Let me add that if we want to consider the other coefficients of $\frac{1}{m}\frac{\partial y}{\partial x}$ as well, we find in general that $\frac{4\mu+1}{m}c_{4\mu+1} \equiv$ the coefficient of $x^{4\mu}$ in $(1 - x^4)^{\frac{1}{2}(p-1)} \;(\mathrm{mod.}\,m)$. This determines $c_{4\mu+1}$ with respect to the modulus $m^2$. One could go further still and determine the general coefficient of the series $\boldsymbol{R}$ with respect to $m^3$ and higher powers of $m$ as moduli.

9) That the denominator $\varrho$ of the general coefficient $c_{4\mu+1}$ in the form $\frac{1}{\varrho}f(m)$ contains no complex prime factors other than those whose norm is $\leqq 4\mu + 1$ can also be seen in the following, more elementary way, without calling on the theorem on the greatest possible number of roots of a congruence or on the assumption that the coefficients of $\boldsymbol{U}$ and $\boldsymbol{V}$ are integers and that $\boldsymbol{V}$ begins with 1. From the way the powers of a given series and the series obtained by inversion are formed, it follows, with the notation of (2.) unchanged, that the coefficients $\beta^{(\nu)}_{\nu+4}$, $\beta^{(\nu)}_{\nu+8}$, \EISdots{4} through $\beta^{(\nu)}_{\nu+4\mu}$ for every positive integer value of $\nu$, and the coefficients $\gamma_5$, $\gamma_9$, \EISdots{4} through $\gamma_{4\mu+1}$, can have no prime factors in their denominators other than those already found in $\beta_5$, $\beta_9$, \EISdots{4} $\beta_{4\mu+1}$. This follows by repeatedly using the theorem that the sum and product of two fractions can have in their denominators only prime factors already present in the denominators of the two given fractions; for with any series of the form\NoteText{If the first power of $x$ has a coefficient different from 1, then this coefficient, or at least its numerator, also enters as a denominator when the series is inverted.}
\[ t = x + \alpha x^2 + \beta x^3 + \EISdots{4} + \lambda x^{h+1} + \mathrm{in\ inf.},\NoteMark \]
\Pg{39:177} all the coefficients in the expansion of $t^{\nu}$ through the term in $x^{h+\nu}$, and all those in the inverse series for $x$ in powers of $t$ through the term in $t^{h+1}$, are \emph{polynomials with integer coefficients} in the $h$ quantities $\alpha$, $\beta$, \EISdots{4} $\lambda$ that occur as coefficients in the original series through the term in $x^{h+1}$. If these quantities are assumed to be rational, then any prime factor in the denominator of the value of such a polynomial can come only from the denominators of the original elements $\alpha$, $\beta$, \EISdots{4} $\lambda$, which we may take to be in lowest terms. For the case at hand, then, given the way $c_{4\mu+1}$ is formed in 2), we need only show that the coefficients of the series for $t = \int_{0} \frac{\partial x}{\sqrt{(1-x^4)}}$ up to and including the term in $x^{4\mu+1}$ cannot contain, in a \emph{necessary} denominator, that is, one that cannot be canceled, any complex prime factor whose norm is $> 4\mu + 1$, that is, any positive real prime $\equiv 1 \;(\mathrm{mod.}\,4)$ that is $> 4\mu + 1$ or any positive real prime $\equiv 3 \;(\mathrm{mod.}\,4)$ whose square is $> 4\mu + 1$. One can see at a glance from the form of the general coefficient
\begin{align*}
\beta_{4\mu+1} &= \frac{1\pdot 3\pdot 5\EISdots{4}(2\mu - 1)}{2\pdot 4\pdot 6\EISdots{4}2\mu}\,\frac{1}{4\mu + 1} = \frac{1\pdot 2\pdot 3\pdot 4\EISdots{4}(2\mu)}{(2\pdot 4\Sic{271}\EISdots{4}2\mu)^2}\,\frac{1}{4\mu + 1} \\
&= \frac{(2\mu)!}{2^{2\mu}(\mu!)^2}\,\frac{1}{4\mu + 1} = \varDelta
\end{align*}
that its denominator contains no divisor $> 4\mu + 1$ at all. It remains only to show that the expression $\varDelta$ does not contain in its necessary denominator a prime $\equiv 3 \;(\mathrm{mod.}\,4)$ whose square is $> 4\mu + 1$. It is now easy to find how often \emph{any} prime $q$ occurs, that is, how high a power of it occurs in the numerator and denominator of $\varDelta$. By a principle already used by \emph{Legendre}, the product $1\pdot 2\pdot 3\EISdots{4}z$ contains $\boldsymbol{E}\left(\frac{z}{q}\right)$, $\boldsymbol{E}\left(\frac{z}{q^2}\right)$, $\boldsymbol{E}\left(\frac{z}{q^3}\right)$, etc., numbers divisible by $q$, $q^2$, $q^3$, etc., in that order, where in general $\boldsymbol{E}(u)$ denotes the greatest integer contained in $u$. The exponent of the highest power of $q$ dividing that product is therefore $= \boldsymbol{E}\left(\frac{z}{q}\right) + \boldsymbol{E}\left(\frac{z}{q^2}\right) + \boldsymbol{E}\left(\frac{z}{q^3}\right) + \mathrm{etc.}$ If we put first $z = 2\mu$, then $z = \mu$, to examine the factor $\frac{(2\mu)!}{(\mu!)^2}$ of $\varDelta$, we see that the difference \Pg{39:178}
\begin{gather*}
\boldsymbol{E}\left(\frac{2\mu}{q}\right) + \boldsymbol{E}\left(\frac{2\mu}{q^2}\right) + \boldsymbol{E}\left(\frac{2\mu}{q^3}\right) + \EISdots{4} \\
- 2\boldsymbol{E}\left(\frac{\mu}{q}\right) - 2\boldsymbol{E}\left(\frac{\mu}{q^2}\right) - 2\boldsymbol{E}\left(\frac{\mu}{q^3}\right) - \EISdots{4},
\end{gather*}
shows, according as it is positive or negative, how often $q$ remains in the numerator or denominator of $\frac{(2\mu)!}{(\mu!)^2}$ after all cancellations. But that difference, which we may denote by $\delta$, is never negative, because in general $\boldsymbol{E}(2u) \geqq 2\boldsymbol{E}(u)$; indeed, the difference $\boldsymbol{E}(2u) - 2\boldsymbol{E}(u)$ can take only the two values 0 or 1. For if we put $u = \boldsymbol{E}(u) + r$, where $0 \leqq r < 1$, then $2u = 2\boldsymbol{E}(u) + 2r$; now either $2r$ is still $< 1$, when $r < \frac{1}{2}$, and then we have $\boldsymbol{E}(2u) = 2\boldsymbol{E}(u)$, or else $2r \geqq 1$ but still $< 2$, when $\frac{1}{2} \leqq r < 1$, and then we have $\boldsymbol{E}(2u) = 2\boldsymbol{E}(u) + 1$.\footnote{\emph{Gauss} used this in his third proof of the quadratic fundamental theorem.} Since $\delta$ can only be positive or zero, and this holds for \emph{any} prime $q$, it follows, as is known anyway, that $\frac{(2\mu)!}{(\mu!)^2}$ is an integer $\boldsymbol{M}$. This is divisible by $q^\delta$ and no higher power of $q$, and $\varDelta = \frac{\boldsymbol{M}}{2^{2\mu}} \cdot \frac{1}{4\mu + 1}$ can have as necessary prime factors of the denominator only 2 and divisors of $4\mu + 1$. Now that the primes that do not divide $4\mu + 1$ have been ruled out, let $q$ be a divisor of $4\mu + 1$ and let $4\mu + 1 = q\pdot k$. If we assume in addition that $q^2 > 4\mu + 1$, then $k < q$, so $q$ divides $4\mu + 1$ to the first power only and no higher, and $q$ can therefore certainly be canceled as long as we have at least $\delta = 1$ and not $= 0$. Under the assumption $q^2 > 4\mu + 1$, moreover, $\delta$ consists only of the two terms $\boldsymbol{E}\left(\frac{2\mu}{q}\right) - 2\boldsymbol{E}\left(\frac{\mu}{q}\right)$, since then \emph{a fortiori} $2\mu < q^2$ and so all the later terms vanish. Here, then, $\delta$ can take only the two values 0 or 1, and specifically $\delta = 0$ or $= 1$ according as the residue of $\mu \;(\mathrm{mod.}\,q)$ lies below or above $\frac{1}{2}q$; in these two cases, then, $q$ will remain or \emph{not} remain in the denominator of $\varDelta$. Now it is precisely the first or the second case that holds according as $q \equiv 1$ or $\equiv 3 \;(\mathrm{mod.}\,4)$. For first, if $q \equiv 1 \;(\mathrm{mod.}\,4)$, it follows from $4\mu + 1 = qk$ that $k \equiv 1 \;(\mathrm{mod.}\,4)$ as well; so if we put $q = 4h + 1$, $k = 4l + 1$, we get $\mu = \frac{1}{4}(qk - 1) = ql + h$, where the remainder $h$ is even $< \frac{1}{4}q$. Second, for $q \equiv 3 \;(\mathrm{mod.}\,4)$ we also have \Pg{39:179} $k \equiv 3 \;(\mathrm{mod.}\,4)$, so if we put $q = 4h + 3$, $k = 4l + 3$, it follows that $\mu = \frac{1}{4}(qk - 1) = ql + 3h + 2$, where the remainder is $3h + 2 > \frac{1}{2}q$. All this shows that of all the primes whose square is $> 4\mu + 1$, the only ones that necessarily remain in the denominator of $\varDelta$ are those that divide $4\mu + 1$ and are also of the form $4h + 1$. These really do remain after all cancellations, and apart from them only primes that do not exceed the square root of $4\mu + 1$ remain. Since at most \emph{one} prime exceeding the square root of a number can divide it, it is better to state the result this way: if $4\mu + 1$ has a prime factor exceeding its square root, that factor remains in the denominator of $\varDelta$ or cancels out according as it is of the form $4h + 1$ or $4h + 3$.

\begin{center}
\small (To be continued in the next issue.)
\end{center}

\par\Needspace{20\baselineskip}%
\Paper{E42}{20}{Theorems}{By Dr.~G. Eisenstein of Berlin.}{}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~180--182 (\emph{Mathematische Werke}, no.~35)}{Crelle 39 (1850)}{Theorems}%
\par\Needspace{5\baselineskip}%
\Pg{39:180}%
\Keep\Sec{1. On the representation of a number by an odd number of squares.}{1. On the representation of a number by an odd number of squares.}

The number of representations of a number by an \emph{even} number of squares is, as we know, remarkably connected, at least for 2, 4, 6, 8, and in part even for 10 squares, with the power sums of the factors of the number being decomposed. A quite different series of theorems goes with decompositions into an \emph{odd} number of squares; these theorems, too, have a distinctive analogy with one another. For 3 and 5 squares I have already put them together; for 7 squares, if $\chi(m)$ denotes the number of solutions of the equation $x_1^2 + x_2^2 + \EISdots{4} + x_7^2 = m$, I find:
\begin{gather*}
m \equiv 7\;(\mathrm{mod.}\,8),\quad \chi(m) = -16\pdot 37\pdot\EISsum\EISleg{\mu}{m}\mu^2,\quad \mu < \frac{1}{2}m,\\
m \equiv 3\;(\mathrm{mod.}\,8),\quad \chi(m) = \qquad 8\pdot 35\pdot\left\{\frac{1}{3}m^2\EISsum\EISleg{\mu}{m} - 2\EISsum\EISleg{\mu}{m}\mu^2\right\},\quad \mu < \frac{1}{2}m,\\
\EISsum\EISleg{\mu}{m}\ \text{is what \textit{Dirichlet} denotes by}\ \boldsymbol{A} - \boldsymbol{B}\ \text{in this context,}\\
m \equiv 5\;(\mathrm{mod.}\,8),\quad \chi(m) = 28\pdot\EISsum(-1)^{\frac{1}{2}(\mu-1)}\EISleg{\mu}{m}\mu(2m - \mu),\\
\mu\ \text{odd and}\ < m,\\
\chi(m) = -28\pdot\EISsum(-1)^{\mu}\EISleg{\mu}{m}(m^2 - 4\mu^2),\\
\mu\ \text{even or odd, but}\ < \frac{1}{2}m.
\end{gather*}
For $m \equiv 1\;(\mathrm{mod.}\,8)$ the result is the same as for $m \equiv 5\;(\mathrm{mod.}\,8)$, except that in the second representation of $\chi(m)$ the factor of $\EISsum$ is not $-28$ but $+28$. The number $m$ is assumed to have no square divisor.

The analogy of the theorems for 3, 5, and 7 squares comes out quite clearly, for example, in the following special cases: for a prime $p$ of the form $8n + 3$, the number of representations by 3 squares is 8 times the difference between the number of quadratic residues $(\mathrm{mod.}\,p)$ and \Pg{39:181} the number of nonresidues, both counted below $\frac{1}{2}p$; for a prime $p$ of the form $8n + 1$ or $8n + 5$, the number of representations by 5 squares is $-80$ or $-112$ times, respectively, the difference between the sum of the residues and the sum of the nonresidues below $\frac{1}{2}p$; for a prime $p = 8n + 7$, the number of representations by 7 squares is $-592$ times the difference between the sum of the squares of the residues and the sum of the squares of the nonresidues below $\frac{1}{2}p$; so that if $\boldsymbol{R}$ represents the quadratic residues and $\boldsymbol{N}$ the nonresidues below $\frac{1}{2}p$, the single formula $\EISsum \boldsymbol{R}^s - \EISsum \boldsymbol{N}^s$ corresponds to representations by 3, 5, or 7 squares according as $s = 0$, 1, or 2.

For representations by 9 squares, there seem to be no similar theorems of equal simplicity.

\Sec{2. On the coefficients in the expansions of powers of infinite series.}{2. On the coefficients in the expansions of powers of infinite series.}

The coefficients of negative powers of a series in powers of a variable can always be expressed \emph{linearly} in terms of the coefficients of its positive powers. For example, let
\[ \boldsymbol{R} = 1 + c_1 x + c_2 x^2 + c_3 x^3 + \mathrm{in\ inf.} \]
be the given series, and in general, for any power of $\boldsymbol{R}$, put
\[ \boldsymbol{R}^{\mu} = 1 + c_1^{(\mu)} x + c_2^{(\mu)} x^2 + c_3^{(\mu)} x^3 + \EISdots{4}. \]
The coefficients of $\frac{1}{\boldsymbol{R}}$ are then as follows:
\[ 1,\ \ -c_1,\ \ c_2^{(2)} - 3c_2,\ \ -c_3^{(3)} + 4c_3^{(2)} - 6c_3,\ \ c_4^{(4)} - 5c_4^{(3)} + 10c_4^{(2)} - 10c_4,\ \ \mathrm{etc.} \]
The coefficients of $\frac{1}{\boldsymbol{R}^2}$, $\frac{1}{\boldsymbol{R}^3}$, and so on are found in much the same way. If we put $x\boldsymbol{R} = y$, then the coefficients of the series in which $x$ and powers of $x$ are expanded in powers of $y$ can likewise be expressed linearly in terms of the coefficients of positive powers of $\boldsymbol{R}$. If $\alpha$, $\beta$, $\gamma$, \EISdots{4} $\lambda$ are arbitrary quantities, numbering $> n$, then we have
\begin{align*}
& \frac{c_n^{(\alpha)}}{(\alpha - \beta)(\alpha - \gamma)\EISdots{4}(\alpha - \lambda)} + \frac{c_n^{(\beta)}}{(\beta - \alpha)(\beta - \gamma)\EISdots{4}(\beta - \lambda)} + \EISdots{4} \\
& \qquad\qquad \EISdots{4} + \frac{c_n^{(\lambda)}}{(\lambda - \alpha)(\lambda - \beta)\EISdots{4}(\lambda - \varkappa)} = 0.
\end{align*}

\leavevmode \Pg{39:182} Among other things, these theorems give us a way to represent quantities given as coefficients in the expansions of negative powers of certain series when the positive powers of those series follow a simple law. In this way, for example, we can state, in a very general form, an independent law for the \emph{Bernoulli} numbers and the so-called secant coefficients.

\Sec{3.\quad On irreducible congruences.}{3. On irreducible congruences.}

If in \emph{Schönemann}'s notation $f(x) \equiv 0 \;(\mathrm{mod.}\,p)$ denotes an irreducible congruence of degree $n$, and $\alpha$ a root of the equation $f(x) = 0$, then we can always find a \emph{suitable} expression $\beta$ in $\alpha$ such that every expression of the form
\[ a_0 + a_1\alpha + a_2\alpha^2 + \EISdots{4} + a_{n-1}\alpha^{n-1} \;(\mathrm{mod.}\,p, \alpha), \tag*{(1.)} \]
whose coefficients $a_0$, $a_1$, \EISdots{4} are integers, can be put in one and only one way into the form
\[ b_0\beta + b_1\beta^{p} + b_2\beta^{p^2} + \EISdots{4} + b_{n-1}\beta^{p^{n-1}} \;(\mathrm{mod.}\,p, \alpha), \tag*{(2.)} \]
where the coefficients $b_0$, $b_1$, \EISdots{4} are integers as well. If in (2.) we now let all the coefficients run through the values 0, 1, 2, \EISdots{4} $p - 1$, the resulting $p^n$ numbers of the form (2.) make up a complete system of residues $(\mathrm{mod.}\,p, \alpha)$. --- If $\omega$ is a primitive $n$th root of unity and we put $\alpha + \omega^{\lambda}\alpha^{p} + \omega^{2\lambda}\alpha^{p^2} + \EISdots{4} + \omega^{(n-1)\lambda}\alpha^{p^{n-1}} = \varphi(\lambda)$, then the product $\varphi(\lambda)\varphi(\lambda')\varphi(\lambda'')\EISdots{4} \equiv$ an expression \emph{independent} of $\alpha$ whenever the sum of the exponents $\lambda + \lambda' + \lambda'' + \EISdots{4}$ is divisible by $n$.

\par\Needspace{24\baselineskip}%
\Paper{E43}{22}{On some general properties of the equation on which the division of the whole lemniscate depends, with applications of them to number theory}{By Dr.~G. Eisenstein of Berlin.}{A continuation of the paper No.~19 in the previous issue.}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~224--274 (\emph{Mathematische Werke}, no.~34)}{Crelle 39 (1850)}{On some general properties of the equation on which the division of the whole lemniscate depends, with applications of them to number theory}%
\par\Needspace{5\baselineskip}%
\Pg{39:224}%
\Keep\Sec{§~4.}{§ 4}

By generalizing and repeatedly applying the theorem proved in the preceding section on the form $y = \frac{x^{\boldsymbol{N}(m)} + m\boldsymbol{P}}{1 + m\boldsymbol{Q}}$ of the rational function $y$ of $x$, we arrive at fruitful principles for solving all sorts of important problems about the division of the lemniscate and its application to number theory; on other paths, as far as I can see, these problems present insurmountable difficulties.

First we can extend the theorem itself to the case where any power of $m$ is substituted for the primary complex prime $m$; for $\varphi(m^2 t)$ can be expressed in terms of $\varphi(mt)$, $\varphi(m^3 t)$ in terms of $\varphi(m^2 t)$, and so on, and in general $\varphi(m^\mu t)$ in terms of $\varphi(m^{\mu-1} t)$, in just the same way as $\varphi(mt)$ in terms of $\varphi(t)$, that is, $y$ in terms of $x$. So by successive substitution we see that $\varphi(m^\mu t)$ will have the form $\frac{\varphi(t)^{p^\mu} + m\boldsymbol{P}}{1 + m\boldsymbol{Q}}$, where $\boldsymbol{P}$ and $\boldsymbol{Q}$ are polynomials with integer coefficients in $\varphi(t) = x$; for it is easy to see that, in general, if $f_1(x)$ and $f_2(x)$ are any two polynomials with integer coefficients in $x$, the quotient $\frac{f_1(y)}{f_2(y)}$ takes the form $\frac{f_1(x^p) + m\boldsymbol{P}}{f_2(x^p) + m\boldsymbol{Q}}$.

Multiplying by the denominator gives $y$ in the form $x^p + m(\boldsymbol{P} - \boldsymbol{Q}y)$, that is, $\varphi(mt) = \varphi(t)^p + m\boldsymbol{T}$, and more generally $\varphi(m^\mu t) = \varphi(t)^{p^\mu} + m\boldsymbol{T}$, where $\boldsymbol{T}$ is a polynomial with integer coefficients in the quantities $\varphi(t)$, $\varphi(mt)$, $\varphi(m^2 t)$, and so on through $\varphi(m^\mu t)$.

\leavevmode \Pg{39:225} In dividing the lemniscate for the divisor $m$, we are naturally led to extend the theorem in question to a multiplier $n$ \emph{different} from $m$; for if $t$ is of the form $\frac{r\boldsymbol{C}}{m}$, then $\varphi(nt)$, like $\varphi(t)$, is a root of the equation $\boldsymbol{W} = 0$ for every value of $n$ not divisible by $m$, and if $n$ is a primary prime, then $\varphi(nt)$ can be expressed in terms of $\varphi(t)$ in the form $\varphi(t)^q + n\boldsymbol{T}$, where $\boldsymbol{T}$ is a polynomial with integer coefficients in the roots of the equation $\boldsymbol{W} = 0$ (here in \emph{two} roots). This form can also be used the other way around, to express $\varphi(t)^q$ in terms of $\varphi(nt)$ in the form $\varphi(nt) + n\boldsymbol{T}$; here $q$ is the norm of $n$. We must not forget that we can indeed express $\boldsymbol{T}$ in terms of a single root of the equation $\boldsymbol{W} = 0$, but its coefficients then in general cease to be integers; in many investigations, however, it is better to work with a function of several roots with integer coefficients than with a function of just one with fractional coefficients.

Let $\varOmega_k$ denote the collection of the $p - 1$ roots of the equation $\boldsymbol{W} = 0$ in the form already cited, $\varphi\left(\frac{rk\boldsymbol{C}}{m}\right)$, and let $\boldsymbol{F}(k)$ now be any polynomial with integer coefficients in all or some of the $p - 1$ roots $\varOmega_k$, which we can perfectly well regard as a function of $k$ alone, hence a sum of terms of the form
\[ h \pdot \varphi\left(\frac{r_1k\boldsymbol{C}}{m}\right)^{\alpha_1} \varphi\left(\frac{r_2k\boldsymbol{C}}{m}\right)^{\alpha_2} \EISdots{4} \varphi\left(\frac{r_{p-1}k\boldsymbol{C}}{m}\right)^{\alpha_{p-1}} = \boldsymbol{Z}, \]
where $h$ is a complex integer and $\alpha_1$, $\alpha_2$, \EISdots{4} $\alpha_{p-1}$ stand for nonnegative integer exponents. If we raise such a polynomial $\boldsymbol{F}(k)$ to the $q$th power, the multinomial expansion contains, first of all, every term of the form
\[ h^q \pdot \varphi\left(\frac{r_1k\boldsymbol{C}}{m}\right)^{q\alpha_1} \pdot \varphi\left(\frac{r_2k\boldsymbol{C}}{m}\right)^{q\alpha_2} \EISdots{4} \varphi\left(\frac{r_{p-1}k\boldsymbol{C}}{m}\right)^{q\alpha_{p-1}} = \boldsymbol{Z}^q. \]
As for the remaining terms, their coefficients are all divisible by $q$ or $\sqrt{q}$ according as $q$ is itself a prime or the square of a prime, that is, according as $n$, whose norm is $q$, is a two-term or a one-term complex prime; in either case the coefficients of the remaining terms are therefore divisible by $n$. If we drop the terms divisible by $n$, only those of the form $\boldsymbol{Z}^q$ remain. To put this power in a simpler form, notice \Pg{39:226}that, if we leave out terms containing the factor $n$, we may put $h$ in place of $h^q$, and by the principle above $\varphi\left(\frac{r_1nk\boldsymbol{C}}{m}\right)$ in place of $\varphi\left(\frac{r_1k\boldsymbol{C}}{m}\right)^q$, $\varphi\left(\frac{r_2nk\boldsymbol{C}}{m}\right)$ in place of $\varphi\left(\frac{r_2k\boldsymbol{C}}{m}\right)^q$, and so on. This gives
\[ h\cdot\varphi\left(\frac{r_1nk\boldsymbol{C}}{m}\right)^{\alpha_1}\cdot\varphi\left(\frac{r_2nk\boldsymbol{C}}{m}\right)^{\alpha_2}\EISdots{4}\,\varphi\left(\frac{r_{p-1}nk\boldsymbol{C}}{m}\right)^{\alpha_{p-1}} = \boldsymbol{Z}_n. \]
But the sum of all terms of this form is exactly what we get from $\boldsymbol{F}(k)$ if we put $nk$ everywhere in place of $k$, that is, $\boldsymbol{F}(nk)$.

``Thus if $\boldsymbol{F}(k)$ is any polynomial with integer coefficients in the roots $\varOmega_k$, we always have $\boldsymbol{F}(k)^q = \boldsymbol{F}(nk) + n\boldsymbol{T}$, where $\boldsymbol{T}$ is a polynomial of the same kind, $n$ is any primary complex prime different from $m$, and $q$ is its norm.''

This theorem is particularly important for applications to number theory. Notice also that the coefficients in $\boldsymbol{T}$ are independent of $k$. We may, by the way, also take $n = m$, and thus $q = p$; then $\boldsymbol{F}(nk) = \boldsymbol{F}(mk) = \boldsymbol{F}(0)$ reduces to a complex integer and equals the coefficient $h$ of the term in which all the exponents $\alpha_1$, $\alpha_2$, \EISdots{4}\,$\alpha_{p-1}$ are zero; so it is itself $= 0$ if there is no such term. This follows because $\varphi(0) = 0$.

If we repeatedly raise both sides of the equation $\boldsymbol{F}(k)^q = \boldsymbol{F}(nk) + n\boldsymbol{T}$ to the $q$th power and put $\boldsymbol{F}(n^2k)$ in place of $\boldsymbol{F}(nk)^q$, $\boldsymbol{F}(n^3k)$ in place of $\boldsymbol{F}(n^2k)^q$, and so on, as the same equation allows us to do, we get the more general result
\[ \boldsymbol{F}(k)^{q^\mu} = \boldsymbol{F}(n^\mu k) + n\boldsymbol{T}, \]
where $\boldsymbol{T}$ is not the same polynomial as above, but one of the same kind. In place of $n^\mu$ in $\boldsymbol{F}(n^\mu k)$ we can of course put its residue $(\mathrm{mod.}\,m)$; if, for example, $n^\mu \equiv 1\;(\mathrm{mod.}\,m)$, then we have $\boldsymbol{F}(k)^{q^\mu} = \boldsymbol{F}(k) + n\boldsymbol{T}$.

The general coefficient $h$ of the polynomial $\boldsymbol{F}$, which until now we took to be an integer, might itself involve one or more other quantities $z_1, z_2, \EISdots{4}$ in polynomial combinations. To make these quantities visible, write $\boldsymbol{F}(k; z_1, z_2, \EISdots{4})$ instead of $\boldsymbol{F}(k)$; in that case we have:
\begin{align*}
\boldsymbol{F}(k; z_1, z_2, \EISdots{4})^q &= \boldsymbol{F}(nk; z_1^q, z_2^q, \EISdots{4}) + n\boldsymbol{T}(z_1, z_2, \EISdots{4}),\\
\boldsymbol{F}(k; z_1, z_2, \EISdots{4})^{q^2} &= \boldsymbol{F}(n^2k; z_1^{q^2}, z_2^{q^2}\;\EISdots{4}) + n\boldsymbol{T}(z_1, z_2, \EISdots{4}),
\end{align*}
and so on. There are further reductions if for the quantities \Pg{39:227} $z$ we take roots of unity, or lemniscate functions of aliquot parts of the circumference $\boldsymbol{C}$ corresponding to other divisors $m'$, $m''$, and so on. In particular, if $z$ is any $(p-1)$th root of unity, $g$ is a primitive root $\mathrm{mod.}\,m$, $n \equiv g^{\nu} \;(\mathrm{mod.}\,m)$, and $\boldsymbol{F}(k; z)$ is taken to be of the form
\[ \boldsymbol{F}(k; z) = \boldsymbol{F}(k) + z\boldsymbol{F}(gk) + z^{2}\boldsymbol{F}(g^{2}k) + \mathrm{etc.} + z^{p-2}\boldsymbol{F}(g^{p-2}k), \]
we find:
\[ \boldsymbol{F}(k; z)^{q} = \boldsymbol{F}(nk; z^{q}) + n\boldsymbol{T}(z) = z^{-q\nu}\Sic{273}\boldsymbol{F}(k; z^{q}) + n\boldsymbol{T}(z). \]

This should suffice to show how the principle can be generalized whose simplest form is the equation $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)^{\boldsymbol{N}(n)} = \varphi\left(\frac{nk\boldsymbol{C}}{m}\right) + n\boldsymbol{T}$. Of its many applications, I will single out just this one: with its help we can completely determine the divisors (that is, the complex divisors in the usual \emph{Gaussian} sense) of the equations satisfied by the periods formed from the roots of the equation $\boldsymbol{W} = 0$ or from polynomials in these roots. This gives theorems in number theory of great generality, in complete analogy with those \emph{Kummer} established for cyclotomy. For example, the function $\boldsymbol{W}$ itself, apart from the divisors $1 + i$ and $m$, has only prime divisors $\equiv 1 \;(\mathrm{mod.}\,m)$, and conversely, if $n$ is a complex prime $\equiv 1 \;(\mathrm{mod.}\,m)$, then the congruence $\boldsymbol{W} \equiv 0 \;(\mathrm{mod.}\,n)$ has $p - 1$ roots, just as many as its degree. Further, if for \emph{any} primary complex prime $n$, $\mu$ is the least exponent that makes $n^{\mu} \equiv 1 \;(\mathrm{mod.}\,m)$, then $\boldsymbol{W} \equiv$ the product of $\frac{p-1}{\mu}$ polynomials with integer coefficients, of degree $\mu$ and \emph{irreducible} $(\mathrm{mod.}\,n)$ (in \emph{Schönemann}'s sense). This last theorem is the analogue of one that \emph{Schönemann} proved for the expression $\frac{x^{p}-1}{x-1}$ in his paper in vol.~31 of this journal.\footnote{It is to \emph{Schönemann}'s credit that he prompted a broader and more exhaustive way of looking at problems about congruences by pointing out that besides the usual question of the roots of a congruence, that is, whether or not it can be solved, which concerns only the linear factors, we must also consider the factors of higher degree of an expression being examined for a given modulus. Having shown that any given expression can be set congruent to a product of irreducible factors in one and only one way, he went on to establish the existence, the number, and the most important general properties of irreducible congruences of all degrees. --- The theorems \emph{Kummer} gives on p.~107 ff. of vol.~30 of this journal need to be supplemented in keeping with \emph{Schönemann}'s point of view; this presents no great difficulty. Put $p - 1 = ef$, and let $\mu$ denote the least exponent that makes $q^\mu \equiv 1 \;(\mathrm{mod.}\,p)$; further, let $\vartheta$ be the greatest common divisor of $\frac{p-1}{\mu}$ and $\frac{p-1}{f} = e$. The equation of degree $e$ for the periods of $f$ terms, when regarded as a congruence $(\mathrm{mod.}\,q)$, then splits into exactly $\vartheta$ irreducible expressions of degree $\frac{e}{\vartheta}$; a few particular values of the prime $q$ give exceptions. The exact analogue holds for the roots of the equation $\boldsymbol{W} = 0$ if in place of the real prime $q$ we take a complex prime $n$, and if $\mu$ denotes the least exponent that makes $n^\mu \equiv 1 \;(\mathrm{mod.}\,m)$, as I will prove in a separate paper. $n$ is always assumed to be \emph{primary}.}

\par\Needspace{5\baselineskip}%
\Pg{39:228}%
\Keep\Sec{§~5.}{§ 5}

The discussion just given concerned $\mathrm{mod.}\,n$, a complex prime different from $m$, and followed from the theorem that if we neglect $n$ times a polynomial in $\varphi(t)$ and $\varphi(nt)$, we can reduce $\varphi(nt)$ to $\varphi(t)^q$ and conversely $\varphi(t)^q$ to $\varphi(nt)$. I now return to the modulus $m$ and to the immediate consequences of the fact that in the equation $\boldsymbol{W} = x^{p-1} + \boldsymbol{A}_1 x^{p-5} + \boldsymbol{A}_2 x^{p-9} + \mathrm{etc.} = 0$ the coefficients $\boldsymbol{A}_1$, $\boldsymbol{A}_2$, etc., are integers divisible by $m$. Since every symmetric polynomial with integer coefficients in the roots can be expressed as a polynomial with integer coefficients in these coefficients, every such symmetric function equals an integer that is $\equiv 0 \;(\mathrm{mod.}\,m)$. The exception is when the symmetric function has a term that does not contain the roots at all: the function is then congruent to the constant term $(\mathrm{mod.}\,m)$. For example, if $w$, $w'$, $w''$, etc., denote all the $p-1$ roots of the equation $\boldsymbol{W} = 0$, then a product of $p-1$ factors like
\[
(a_0 + a_1 w + a_2 w^2 + \EISdots{4})(a_0 + a_1 w' + a_2\Sic{275} w'^2 + \mathrm{etc.})\EISdots{4},
\]
where $a_0$, $a_1$, etc., are integers, is $\equiv$ the constant term $a_0^{p-1} \;(\mathrm{mod.}\,m)$; so such a product is always $\equiv 1 \;(\mathrm{mod.}\,m)$ and never divisible by $m$, except when $a_0$ is divisible by $m$. Among the symmetric functions, the power sums of the roots deserve particular attention. If we denote by $\EISsum f(x)$ the sum of the $p-1$ quantities written as $f(w) + f(w') + f(w'') + \mathrm{etc.}$, then $\EISsum x^\mu \equiv 0 \;(\mathrm{mod.}\,m)$ except for $\mu = 0$; then $\EISsum x^0 = p-1 \equiv -1$ $(\mathrm{mod.}\,m)$. So if $f(x)$ is any polynomial with integer coefficients in $x$ whose constant term is $= a$, then $\EISsum f(x) \equiv (p-1)a \equiv -a \;(\mathrm{mod.}\,m)$. \Pg{39:229} The higher power sums, from the $(p - 1)$th onward, can also be found modulo $m^2$, those from the $(2(p - 1))$th onward modulo $m^3$, and so on; for $\EISsum \boldsymbol{W} = 0$, so $\EISsum x^{p-1} = -\boldsymbol{A}_1 \EISsum x^{p-5} - \EISdots{4} - m \EISsum x^0$, and since every term on the right except the last is divisible by $m^2$, we get $\EISsum x^{p-1} \equiv -m(p - 1) \equiv m \;(\mathrm{mod.}\,m^2)$. We also have $\EISsum x^{\mu} \boldsymbol{W} = 0$, and so $\EISsum x^{p-1+\mu} = -\boldsymbol{A}_1 \EISsum x^{p-5+\mu} - \mathrm{etc.} \equiv 0 \;(\mathrm{mod.}\,m^2)$ if $\mu > 0$. Once we have proved that all power sums with exponents between $p - 1$ and $2(p - 1)$ are divisible by $m^2$, it follows again from the equation $\EISsum x^{p-1+\mu} = -\boldsymbol{A}_1 \EISsum x^{p-5+\mu} - \mathrm{etc.}$ that $\EISsum x^{2(p-1)} \equiv -m^2 \;(\mathrm{mod.}\,m^3)$ and $\EISsum x^{2(p-1)+\mu} \equiv 0 \;(\mathrm{mod.}\,m^3)$. Continuing in this way, we find by induction that in general
\[ \EISsum x^{\nu(p-1)} \equiv (-1)^{\nu+1} m^{\nu} \;(\mathrm{mod.}\,m^{\nu+1}), \qquad \EISsum x^{\nu(p-1)+\mu} \equiv 0 \;(\mathrm{mod.}\,m^{\nu+1}) \]
for $\mu > 0$. From the form
\[ x^{p-1+\mu} = -\boldsymbol{A}_1 x^{p-5+\mu} - \boldsymbol{A}_2\Sic{276} x^{p-9+\mu} - \mathrm{etc.} \]
of the equation $\boldsymbol{W} = 0$ just used, it also follows that each power of a root whose exponent is $\geqq p - 1$ can be written as $m$ times a polynomial with integer coefficients in that root. This gives the following principle: ``If $x$ is a root of the equation $\boldsymbol{W} = 0$ and we are free to drop multiples of $m$ in a polynomial in $x$, then we may also drop or add powers of $x$ whose exponents are $\geqq p - 1$, keeping, for example, only those with exponent $< p - 1$.''

It has already been pointed out that, if $w$ denotes a root of the equation $\boldsymbol{W} = 0$, every other root of that equation, though it first appears as a rational function of $w$, can also be expressed as a polynomial in $w$; a numerical denominator, however, cannot be avoided. \emph{Such a numerical denominator can never be divisible by $m$}.\footnote{I leave it for another occasion to prove that, when polynomials in several roots of the equation $\boldsymbol{W} = 0$ are reduced to polynomials in one root, no denominator other than a power of $1 + i$ can occur.} Let $\varphi(nt) = \frac{x f_1(x)}{f(x)}$ when $\varphi(t) = x$; then $\frac{w f_1(w)}{f(w)}$ gives another root of the equation $\boldsymbol{W} = 0$ if $n$ is a complex integer that is neither $\equiv 0$ nor $\equiv 1 \;(\mathrm{mod.}\,m)$. We turn the rational function into a polynomial in the familiar way, by writing it in the form $\frac{w f_1(w) f(w') f(w'') \EISdots{4}}{f(w) f(w') f(w'') \EISdots{4}}$; the denominator is then a symmetric function of all the roots, hence an \Pg{39:230} integer, which we may denote by $\vartheta$. The product $f(w')f(w'')\EISdots{4}$ equals a polynomial with integer coefficients in $w$, and the numerator takes the form $a_1 w + a_5 w^5 + \EISdots{4}$, so the whole expression takes the form $\frac{1}{\vartheta}(a_1 w + a_5 w^5 + \EISdots{4})$, where $a_1$, $a_5$, etc., are integers; we may always assume that, by using the equation $\boldsymbol{W} = 0$, the polynomial in $w$ in parentheses has been brought down to a degree $< p - 1$. The constant term in $f(x)$ is $= 1$, so by a remark above $\vartheta = f(w)f(w')f(w'')\EISdots{4}$ is $\equiv 1 \;(\mathrm{mod.}\,m)$ and certainly not divisible by $m$. Thus we can put $\frac{w f_1(w)}{f(w)} = w' = w\boldsymbol{F}(w)$, where $\boldsymbol{F}(w)$ is a polynomial in $w$ of degree $p - 5$, whose coefficients may be fractions but certainly do \emph{not} have $m$ as a divisor in their denominators. --- Although it may not be possible to give the coefficients of $\boldsymbol{F}(w)$ \emph{a priori}, their residues for $\mathrm{mod.}\,m$ can be found in an elementary way. From the equation $\frac{f_1(w)}{f(w)} = \boldsymbol{F}(w)$ or $f_1(w) = f(w)\boldsymbol{F}(w)$ it follows that, for an indeterminate value of $x$, $f_1(x) = f(x)\boldsymbol{F}(x) + \boldsymbol{W}\pdot\boldsymbol{H}$, where $\boldsymbol{H}$ is a polynomial in $x$ with rational coefficients whose denominators likewise do not contain the divisor $m$. Expand the quotient $\frac{f_1(x)}{f(x)}$ into an infinite series in powers of $x$ and put this series in the form $\boldsymbol{R}(x) + x^{p-1}\boldsymbol{S}(x)$. Here $\boldsymbol{R}(x)$ is the beginning of the series up to and including the power $x^{p-5}$, thus a (closed) polynomial in $x$ of degree $p - 5$, and $\boldsymbol{S}(x)$ is an infinite series; we then have
\[ f_1(x) = f(x)\boldsymbol{R}(x) + x^{p-1}\boldsymbol{S}(x)f(x). \]
The product $\boldsymbol{S}(x)f(x)$ must reduce to a closed expression, since $f_1(x) - f(x)\boldsymbol{R}(x)$ is one. We can also look at the whole problem of expanding the beginning $\boldsymbol{R}(x)$ of the infinite series as that of finding a polynomial $\boldsymbol{R}(x)$ such that the difference $f_1(x) - f(x)\boldsymbol{R}(x)$ is algebraically divisible by $x^{p-1}$. Let $f_1(x) = f(x)\boldsymbol{R}(x) + x^{p-1}\boldsymbol{T}(x)$, then. Substituting this value of $f_1(x)$ in the equation above gives
\[ f(x)\boldsymbol{R}(x) + x^{p-1}\boldsymbol{T}(x) = f(x)\boldsymbol{F}(x) + \boldsymbol{W}\pdot\boldsymbol{H}. \]
If we put for $x$ a root $w$ of the equation $\boldsymbol{W} = 0$, this gives $f(w)(\boldsymbol{F}(w) - \boldsymbol{R}(w)) = w^{p-1}\boldsymbol{T}(w)$. $\boldsymbol{R}(x)$ is nothing but the beginning \Pg{39:231} of the expansion of $\frac{\varphi(nt)}{\varphi(t)}$ in powers of $\varphi(t) = x$. Since the expansion is to be carried only through $x^{p-5}$, by (§~3) there can be no prime divisor whose norm is $> p - 4$ in the denominators of the coefficients of $\boldsymbol{R}(x)$, in particular not the divisor $m$, whose norm is $p$; from the way $\boldsymbol{T}(x)$ is formed, this divisor can no more occur in the denominators of the coefficients of $\boldsymbol{T}(x)$. Now multiply both sides of the last equation by $f(w')f(w'')\EISdots{4}$, again set the product $f(w)f(w')f(w'')\EISdots{4}$ equal to the integer $\vartheta$ not divisible by $m$, turn $f(w')f(w'')\EISdots{4}$ into a polynomial in $w$, and finally divide by $\vartheta$. We then have $\boldsymbol{F}(w) - \boldsymbol{R}(w)$ expressed as the product of $w^{p-1}$ and a polynomial in $w$ whose coefficients are rational and do \emph{not} have the divisor $m$ in their denominators. Now $w^{p-1}$ is $m$ times a polynomial in $w$, namely $= -\boldsymbol{A}_1 w^{p-5} - \mathrm{etc.} - m$, so $\boldsymbol{F}(w) - \boldsymbol{R}(w)$ is also $m$ times such a polynomial. Since the equation $\boldsymbol{W} = 0$ is irreducible and $\boldsymbol{F}(w) - \boldsymbol{R}(w)$ has lower degree than $\boldsymbol{W}$, it follows that $\boldsymbol{F}(x) \equiv \boldsymbol{R}(x) \;(\mathrm{mod.}\,m)$ must hold coefficient by coefficient. So far we have assumed that $\boldsymbol{F}(x)$ was first reduced to the lowest degree using the equation $\boldsymbol{W} = 0$; even without this reduction, however, the part of $\boldsymbol{F}(x)$ containing powers lower than $x^{p-1}$ would still be $\equiv \boldsymbol{R}(x) \;(\mathrm{mod.}\,m)$, since, as we saw above, in that reduction $w^{p-1}$ and higher powers of $w$ yield only terms containing the factor $m$. ``So if, in any way at all, we express $\frac{\varphi(nt)}{\varphi(t)}$ as a polynomial in $\varphi(t)$ in the case where $\varphi(t) = x$ is a root of the equation $\boldsymbol{W} = 0$, then the coefficients of the powers of $x$ in this polynomial that come before $x^{p-1}$ are $\equiv$ the coefficients of the corresponding powers in the infinite series expansion of $\frac{\varphi(nt)}{\varphi(t)}$ in powers of $x$; or again, $\varphi(nt) =$ the beginning of the expansion of $\varphi(nt)$, if we cut the series off before $x^p$, $+$ the product of $m$ and a polynomial in $x$ containing the factor $x$.'' Fractions do not prevent us from using the usual theorems about congruences, as long as we make sure that none of the denominators that occur has the modulus as a divisor. Instead of the beginning of the expansion of $\varphi(nt)$ we can also use any other polynomial \Pg{39:232} in $x$ that agrees with it in the powers before $x^p$; for $x^p$ and higher powers of $x$ can at once be turned into $m$ times a polynomial divisible by $x$. We must only be careful to avoid terms that have $m$ in the denominator. For example, we can expand $\varphi(nt)$ in powers of $t$, cut off the series before $t^p$, and everywhere replace $t$ with the beginning of its expansion up to but not including $x^p$, instead of cutting off before $x^p$ in the expansion in powers of $x$ of each individual power of $t$, as we would strictly have to do. So if we put, as in (§~3),
\[ t = x + \beta_5 x^5 + \beta_9 x^9 + \mathrm{in\ inf.}, \quad x = t + \gamma_5 t^5 + \gamma_9 t^9 + \mathrm{in\ inf.} \]
and in addition set the polynomial $x + \beta_5 x^5 + \EISdots{4} + \beta_{p-4} x^{p-4} = \xi$, then $\varphi(nt) = n\xi + \gamma_5 n^5 \xi^5 + \gamma_9 n^9 \xi^9 + \EISdots{4} + \gamma_{p-4} n^{p-4} \xi^{p-4} +$ the product of $m$ and a polynomial in $x$ divisible by $x$, if we substitute a root of the equation $\boldsymbol{W} = 0$ for $x$. If we denote by $\boldsymbol{E}$ any polynomial in $x$ whose coefficients are rational and do not contain $m$ in their denominators, and put
\[ t + \gamma_5 t^5 + \EISdots{4} + \gamma_{p-4} t^{p-4} = \chi(t), \]
we get
\[ \varphi(nt) = \chi(n\xi) + m\pdot x\pdot \boldsymbol{E}. \]

Now let $r_1$, $r_2$, $r_3$, \EISdots{4} be arbitrary complex integers not divisible by $m$, let $\alpha_1$, $\alpha_2$, $\alpha_3$, \EISdots{4} be arbitrary nonnegative integer exponents whose sum is $\alpha_1 + \alpha_2 + \alpha_3 + \EISdots{4} = \sigma$, and let the expression be
\[ \varphi(r_1t)^{\alpha_1} \varphi(r_2t)^{\alpha_2} \varphi(r_3t)^{\alpha_3} \EISdots{4} = \boldsymbol{Z}. \]
It follows easily from the result just proved that
\[ \boldsymbol{Z} = \chi(r_1\xi)^{\alpha_1} \chi(r_2\xi)^{\alpha_2} \chi(r_3\xi)^{\alpha_3} \EISdots{4} + m\pdot x^\sigma\pdot \boldsymbol{E} \ \mathrm{holds} \]
if we put any root of the equation $\boldsymbol{W} = 0$ in place of $x$; or again, that $\boldsymbol{Z} =$ the beginning of the expansion of $\boldsymbol{Z}$ in powers of $x$ if we cut it off before the power $x^{p-1+\sigma}$, $+ mx^\sigma\pdot \boldsymbol{E}$. We also have $\boldsymbol{Z} = \boldsymbol{Z}' + mx^\sigma\pdot \boldsymbol{E}$ if we find $\boldsymbol{Z}'$ by expanding $\boldsymbol{Z}$ in powers of $t$ up to but not including $t^{p-1+\sigma}$, which gives the part of the expansion containing the powers $t^\sigma$, $t^{\sigma+4}$, etc., through $t^{p-5+\sigma}$, and then replacing the powers of $t$ with their equivalent series in $x$. We can break off all these series before $x^{p-1+\sigma}$, or just the one series for $t$ itself.

If we put $kr_1$, $kr_2$, etc., in place of $r_1$, $r_2$, etc., in order, and denote $\varphi(kr_1t)^{\alpha_1} \varphi(kr_2t)^{\alpha_2} \EISdots{4}$ by $\boldsymbol{Z}_k$, we get in general $\boldsymbol{Z}_k = \boldsymbol{Z}'_k + mx^\sigma\pdot \boldsymbol{E}_k$, where the coefficients of $\boldsymbol{E}_k$ depend, no matter how, on $k$, \Pg{39:233} and where $\boldsymbol{Z}'_k$ is found by putting $kt$ in place of $t$ everywhere in the expansion of $\boldsymbol{Z}$ in powers of $t$ and then proceeding as above. We will now let $k$ run through its $p-1$ incongruent values $(\mathrm{mod.}\,m)$ and, writing $\EISsum\boldsymbol{Z}_k$ for the sum over these $p-1$ values of $k$, try to find the number that results from this summation modulo as high a power of $m$ as possible. To begin, we have $\EISsum\boldsymbol{Z}_k = \EISsum\boldsymbol{Z}'_k + m x^{\sigma} \EISsum\boldsymbol{E}_k$; $\EISsum\boldsymbol{E}_k$ is again of the form $\boldsymbol{E}$, since $k$ occurs only in the coefficients, so we can simply write:
\[ \EISsum\boldsymbol{Z}_k = \EISsum\boldsymbol{Z}'_k + m x^{\sigma} \pdot \boldsymbol{E}. \]
The beginning of the expansion of $\boldsymbol{Z}_k$ is of the form
\[ \delta_{\sigma} t^{\sigma} \pdot k^{\sigma} + \delta_{\sigma+4} t^{\sigma+4} \pdot k^{\sigma+4} + \EISdots{4} + \delta_{\sigma+p-5} t^{\sigma+p-5} \pdot k^{\sigma+p-5}, \]
where the coefficients do not depend on $k$. Hence
\[ \EISsum\boldsymbol{Z}'_k = \delta_{\sigma} t^{\sigma} \pdot \EISsum k^{\sigma} + \delta_{\sigma+4} t^{\sigma+4} \EISsum k^{\sigma+4} + \EISdots{4} + \delta_{\sigma+p-5} \pdot t^{\sigma+p-5} \pdot \EISsum k^{\sigma+p-5}, \]
if we replace the powers of $t$ by the beginnings of their expansions in powers of $x$, that is, by polynomials in $x$ that, incidentally, are all divisible by $x^{\sigma}$. Now, as we know, we always have $\EISsum k^{\mu} \equiv 0 \;(\mathrm{mod.}\,m)$ unless the exponent $\mu$ is divisible by $p-1$; in the latter case $\EISsum k^{\mu} \equiv 1 + 1 + \EISdots{4} + 1 \equiv p - 1\;(\mathrm{mod.}\,m)$. Applying this to the sums of this kind in the series above, we get a result of the form
\[ \EISsum\boldsymbol{Z}'_k = -\delta_{\nu(p-1)} t^{\nu(p-1)} + m x^{\sigma} \pdot \boldsymbol{E}, \]
where $\nu(p-1)$ denotes the only multiple of $p-1$ that can occur among the exponents $\sigma$, $\sigma + 4$, $\sigma + 8$, \EISdots{4} through $\sigma + p - 5$. If $\sigma \equiv 0 \;(\mathrm{mod.}\,4)$, there is always a multiple of $p-1$ among these numbers; otherwise $\EISsum\boldsymbol{Z}_k$ vanishes, since the sum must remain unchanged if we put $ik$ in place of $k$, because $ik$ runs through a reduced system of residues $(\mathrm{mod.}\,m)$ just as $k$ does. Now, as follows from $\varphi(it) = i\varphi(t)$, we have $\boldsymbol{Z}_{ik} = i^{\sigma}\boldsymbol{Z}_k$, so $i^{\sigma}\EISsum\boldsymbol{Z}_k = \EISsum\boldsymbol{Z}_k$ and hence $\EISsum\boldsymbol{Z}_k = 0$, except when $i^{\sigma} = 1$, that is, $\sigma \equiv 0 \;(\mathrm{mod.}\,4)$. So take $\sigma$ to be a multiple of 4 and substitute $\EISsum\boldsymbol{Z}'_k = -\delta_{\nu(p-1)} t^{\nu(p-1)} + m x^{\sigma} \boldsymbol{E}$ in $\EISsum\boldsymbol{Z}_k = \EISsum\boldsymbol{Z}'_k + m x^{\sigma} \boldsymbol{E}$. This gives $\EISsum\boldsymbol{Z}_k = -\delta_{\nu(p-1)} t^{\nu(p-1)} + m x^{\sigma} \boldsymbol{E}$, with the two polynomials $\boldsymbol{E}$ combined into one. The power $t^{\nu(p-1)}$ still has to be converted into powers of $x$, the lowest of which is $x^{\nu(p-1)}$ and the highest $x^{\sigma+p-5}$. Now, to find $\EISsum\boldsymbol{Z}_k$ modulo as high a power of $m$ as possible, we must examine the quantities \Pg{39:234} on the right, $-\delta_{\nu(p-1)}t^{\nu(p-1)}$ and $mx^{\sigma}\boldsymbol{E}$, of which the first has only a symbolic meaning. As we saw above, the equation $x^{p-1+\mu} = -\boldsymbol{A}_1x^{p-5+\mu} - \mathrm{etc.} - mx^{\mu}$ shows that $x^{p-1+\mu}$ is $m$ times a polynomial in $x$. We can add that this polynomial is divisible by $x^{\mu}$, so that $x^{p-1+\mu} = mx^{\mu}\boldsymbol{E}$; for $\mu = 0$ we have $x^{p-1} = mx\boldsymbol{E} - m$. From this and the equation above, on taking $\mu \geqq p - 1$ in it, we find in turn that $x^{2(p-1)} = m^2x\boldsymbol{E} + m^2$ and $x^{2(p-1)+\mu} = m^2x^{\mu}\boldsymbol{E}$. Using this and taking $\mu \geqq 2(p-1)$ in the equation $x^{p-1+\mu} = -\boldsymbol{A}_1x^{p-5+\mu}$, etc., we get $x^{3(p-1)} = m^3x\boldsymbol{E} - m^3$, $x^{3(p-1)+\mu} = m^3x^{\mu}\boldsymbol{E}$. Continuing in this way, we get in general $x^{\lambda(p-1)} = m^{\lambda}x\boldsymbol{E} + (-1)^{\lambda}m^{\lambda}$ and $x^{\lambda(p-1)+\mu} = m^{\lambda}x^{\mu}\boldsymbol{E}$. Thus any power of $x$ whose exponent is $> \lambda(p-1)$ is $=$ the product of $m^{\lambda}$ and a polynomial in $x$ divisible by a certain power of $x$, at least by $x$ itself; when the exponent is $= \lambda(p-1)$, we must add $(-m)^{\lambda}$ to such a product. Now the integer $\nu$ above was chosen so that we certainly have $\sigma > (\nu-1)(p-1)$, so $x^{\sigma}$ and all powers of $x$ higher than $x^{\sigma}$ are of the form $m^{(\nu-1)}x\boldsymbol{E}$. So is $x^{\sigma}\boldsymbol{E}$, and therefore $mx^{\sigma}\boldsymbol{E}$ is of the form $m^{\nu}x\boldsymbol{E}$. As for the terms in $t^{\nu(p-1)}$, the first term is $x^{\nu(p-1)} = m^{\nu}x\boldsymbol{E} + (-m)^{\nu}$; those that follow, which contain higher powers of $x$, have the forms $m^{\nu}x\boldsymbol{E}$, $m^{\nu}x^2\boldsymbol{E}$, $m^{\nu}x^3\boldsymbol{E}$, and so on, in order, so taken together they are all of the form $m^{\nu}x\boldsymbol{E}$. Altogether, then, we must put an expression of the form $m^{\nu}x\boldsymbol{E} + (-m)^{\nu}$ in place of $t^{\nu(p-1)}$; and since we have also found $mx^{\sigma}\boldsymbol{E} = m^{\nu}x\boldsymbol{E}$, we get
\[ \EISsum \boldsymbol{Z}_k = -\delta_{\nu(p-1)}t^{\nu(p-1)} + mx^{\sigma}\boldsymbol{E} = m^{\nu}x\boldsymbol{E} + (-1)^{\nu+1}\delta_{\nu(p-1)}\pdot m^{\nu}. \]
We may assume that the polynomial $\boldsymbol{E}$ in the last expression has been brought down to degree $p - 2$ using the equation $\boldsymbol{W} = 0$; then $x\boldsymbol{E}$ is of degree $p - 1$. The highest term in $x\boldsymbol{E}$, which contains the power $x^{p-1}$, can in turn be put in the form $m\boldsymbol{E}'$, and so the equation finally becomes
\[ \EISsum \boldsymbol{Z}_k = m^{\nu}x\boldsymbol{E} + m^{\nu+1}\boldsymbol{E}' + (-1)^{\nu+1}\delta_{\nu(p-1)}m^{\nu}, \]
where $\boldsymbol{E}$ is of degree $p - 3$, hence $x\boldsymbol{E}$ of degree $p - 2$, and $\boldsymbol{E}'$ is of degree $p - 2$ as well. $\EISsum \boldsymbol{Z}_k$ is, as is easy to prove, an integer, or at least a rational number. On the right side of the equation there is a polynomial of lower degree than $\boldsymbol{W}$, and since the equation holds for all roots $x$ of the equation $\boldsymbol{W} = 0$, it must hold identically. So \Pg{39:235} $\EISsum\boldsymbol{Z}_k$ must equal the constant term on the right, the one free of $x$. In the part $m^\nu x\boldsymbol{E}$ there is no such constant term, so $\EISsum\boldsymbol{Z}_k =$ the constant term in $m^{\nu+1}\boldsymbol{E}' + (-1)^{\nu+1}\delta_{\nu(p-1)}m^\nu$, and hence
\[ \EISsum\boldsymbol{Z}_k \equiv (-1)^{\nu+1}\delta_{\nu(p-1)}m^\nu \;(\mathrm{mod.}\,m^{\nu+1}). \]
The remarkable results just found can be stated a little more generally as follows:

``If $\boldsymbol{F}(k)$ denotes a \emph{homogeneous} polynomial with integer coefficients, of degree $\sigma$ in the roots $\varphi\left(\frac{r_1k\boldsymbol{C}}{m}\right)$, $\varphi\left(\frac{r_2k\boldsymbol{C}}{m}\right)$, \EISdots{4} and if we denote by $\nu(p-1)$ the least multiple of $p-1$ that satisfies the condition $\sigma \leqq \nu(p-1)$, then the sum $\EISsum \boldsymbol{F}(k)$, in which the sign $\EISsum$ runs over the $p - 1$ incongruent values of $k$ not divisible by $m$, is an integer divisible by $m^\nu$. Further, if we put $t$ in place of $\frac{k\boldsymbol{C}}{m}$ in $\boldsymbol{F}(k)$ and treat $t$ as an indeterminate variable in whose powers we expand $\boldsymbol{F}(k)$ into an infinite series, then the quotient $\frac{(-1)^{\nu+1}}{m^\nu}\EISsum \boldsymbol{F}(k)$ is $\equiv$ the coefficient of $t^{\nu(p-1)}$ in this series, which can be found by elementary methods. Finally, $\boldsymbol{F}(k)$ itself equals a polynomial in $x = \varphi(t) = \varphi\left(\frac{k\boldsymbol{C}}{m}\right)$ that, apart from multiples of $m$, agrees with the part of that series which contains the powers of $x$ from $x^\sigma$ through $x^{\sigma+p-5}$ inclusive.''

From this theorem it is easy to deduce the following one.

``Under the same assumptions, if $\boldsymbol{F}(k)$ itself has a rational (integer) value, then that value is divisible by $m^\nu$ and the quotient $\frac{1}{m^\nu}\boldsymbol{F}(k) \equiv (-1)^\nu\delta \;(\mathrm{mod.}\,m)$, where $\delta$ denotes the coefficient of $t^{\nu(p-1)}$ in the series above.''

For if $\boldsymbol{F}(k)$ has a rational value, then (as shown at the end of §~2) that value must stay the same for all $p-1$ values of $k$; so $\EISsum \boldsymbol{F}(k) = (p-1)\boldsymbol{F}(k)$ and $\frac{1}{m^\nu}\EISsum \boldsymbol{F}(k) = (p-1)\pdot\frac{1}{m^\nu}\boldsymbol{F}(k)$, and thus, since $p \equiv 0 \;(\mathrm{mod.}\,m)$, $\frac{1}{m^\nu}\boldsymbol{F}(k) \equiv -\frac{1}{m^\nu}\EISsum \boldsymbol{F}(k) \equiv (-1)^\nu\delta$.

\par\Needspace{5\baselineskip}%
\Pg{39:236}%
\Keep\Sec{§~6.}{§ 6}

The great usefulness of these theorems can become clear only through many applications to particular problems, which I intend to give later. In these applications one will usually have to combine the preceding principles with the following lemma, the need for which has already made itself felt above: ``If a polynomial with integer coefficients in the roots of the equation $\boldsymbol{W} = 0$ is equal to a \emph{rational} number, then that number must be an \emph{integer}.'' This lemma, which is easy to prove and holds for every equation whose leading term has coefficient one and whose other coefficients are integers, seems, remarkably enough, to have escaped \emph{Abel}: he gives several such combinations of the roots that have rational values without noticing that for this reason alone they must also have \emph{integer} values. But no one will doubt that we are much closer to knowing a quantity completely when we know it to be an \emph{integer} than when we know only that it is \emph{rational}; if for no other reason, apart from other advantages that will appear later, than the simple fact that an integer can be pinned down by putting it between bounds, whereas a merely rational number cannot, since there are infinitely many of them between given bounds. --- To prove the lemma, let $x^{\mu} + a_1 x^{\mu-1} + a_2 x^{\mu-2} + \EISdots{4} + a_{\mu} = \boldsymbol{X} = 0$ be any equation in which $a_1, a_2, \EISdots{4}$ are integers (real or complex); let $\alpha, \beta, \gamma, \EISdots{4}\omega$ be its $\mu$ roots, and let $f(\alpha, \beta, \gamma, \EISdots{4}\, \omega) = z$ be any given polynomial with integer coefficients in these roots, hence a sum of terms of the form $h\alpha^{n}\beta^{n'}\gamma^{n''}\EISdots{4}$, where $h$ is an integer and the exponents are positive integers. Permute the roots $\alpha, \beta, \gamma, \EISdots{4}\omega$ in the function $f(\alpha, \beta, \gamma, \EISdots{4}\omega)$ in all possible ways and denote the expressions that come from such permutations by $z', z'', z'''$, etc.; we pay no attention to whether some of these expressions, including $z$ itself, are equal, either in form or in numerical value. Form all the permutations purely formally, and the number of quantities $z, z', z'', z'''$, etc., will be $1\pdot 2\pdot 3\EISdots{4}\mu$; let this number be denoted for a moment by $\varPi$. Now form the product $(x - z)(x - z')(x - z'')\EISdots{4} = x^{\varPi} + b_1 x^{\varPi-1} + b_2 x^{\varPi-2} + \mathrm{etc.} = \boldsymbol{Y}$. Then $z$ is a root of the equation $\boldsymbol{Y} = 0$ of degree $\varPi$. I claim \Pg{39:237} that the coefficients $b_1$, $b_2$, etc., will be integers; for first of all they are clearly symmetric polynomials with integer coefficients in $z$, $z'$, $z''$, etc., and so they are also such polynomials in the roots $\alpha$, $\beta$, $\gamma$, \EISdots{4} $\omega$; ultimately, then, they are polynomials with integer coefficients in the coefficients $a_1$, $a_2$, \EISdots{4}, and are thus integers. One can also\footnote{For numerical calculation, not to prove the theorem.} express $b_1$, $b_2$, \EISdots{4} in terms of the power sums of the quantities $z$, $z'$, $z''$, \EISdots{4}, and these power sums are made up of sums of the form $h\boldsymbol{S}\alpha^{\nu}\beta^{\nu'}\gamma^{\nu''}\EISdots{4}$, where the sign $\boldsymbol{S}$ extends over all the permutations of the roots $\alpha$, $\beta$, $\gamma$, \EISdots{4}. Now, as is well known, every rational root of an equation of the form $\boldsymbol{Y} = 0$ is an integer. For if $z = \frac{c}{d}$, where $c$ and $d$ are integers with no common divisor, we would get from $z^{\varPi} + b_1 z^{\varPi-1} + b_2 z^{\varPi-2} + \EISdots{4} = 0$ the impossible equation
\[ \frac{c^{\varPi}}{d} = -b_1 c^{\varPi-1} - b_2 c^{\varPi-2}\pdot d - b_3 c^{\varPi-3}\pdot d^2 - \mathrm{etc.}, \]
with a fraction on the left and nothing but integers on the right. Thus $z$ really cannot have a rational value without being an integer. The theorem just proved may already have been stated by others; I value it only for the many uses it has had in my investigations. To show how to use it, I will go back once more, with the same notation, to the sums of the form $\EISsum \boldsymbol{F}(k)$. From the original form of $\EISsum \boldsymbol{F}(k)$ one does \emph{not} see that it is a symmetric function of all the roots of the equation $\boldsymbol{W} = 0$; all one sees is that it is a function one might call \emph{cyclic}, namely, one that remains unchanged under a cyclic permutation of the roots. It does not yet follow that it shares the properties of symmetric functions of the roots, and for an equation in general the inference would be entirely unwarranted. If nonetheless $\EISsum \boldsymbol{F}(k)$ can be turned into a symmetric function of the roots and thus into a rational number, it is because every root can be expressed as a rational function of \emph{one} root, that is, because of a special feature of the equation $\boldsymbol{W} = 0$. And this is precisely the point in these investigations that \emph{Abel} brought out with great clarity. For since $\varphi\left(\frac{r_1 k\boldsymbol{C}}{m}\right)$, \Pg{39:238} $\varphi\left(\frac{r_2 k\boldsymbol{C}}{m}\right)$, and so on can be expressed as rational functions, indeed as polynomials with rational coefficients, in $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$, we have $\boldsymbol{F}(k) =$ such a function of $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$ alone, namely
\[ \boldsymbol{F}(k) = \varPsi\left(\varphi\left(\frac{k\boldsymbol{C}}{m}\right)\right) = a_0 + a_1\varphi\left(\frac{k\boldsymbol{C}}{m}\right) + a_2\varphi\left(\frac{k\boldsymbol{C}}{m}\right)^2 + \mathrm{etc.}, \]
where $a_0$, $a_1$, etc., are rational numbers, \emph{not} necessarily integers; and then $\EISsum \boldsymbol{F}(k) = a_0(p-1) + a_1\EISsum\varphi\left(\frac{k\boldsymbol{C}}{m}\right) + a_2\EISsum\varphi\left(\frac{k\boldsymbol{C}}{m}\right)^2 + \mathrm{etc.} =$ a symmetric function of all the roots with rational coefficients $=$ a \emph{rational} number. This transformation of $\EISsum \boldsymbol{F}(k)$ was needed to show that it has a rational value, but to apply the lemma above we must go back to the \emph{original} form of $\EISsum \boldsymbol{F}(k)$. In that form it is a polynomial with \emph{integer} coefficients in the roots (not in \emph{one} root), so it must be an integer if it has any rational value at all, and that is just what we have shown. The rational number found by turning $\EISsum \boldsymbol{F}(k)$ into a symmetric function as we did before must therefore reduce, one way or another, to an integer. In general: ``If a polynomial with integer coefficients in the roots of the equation $\boldsymbol{W} = 0$ can in any way be transformed into a symmetric function of the roots, even with only rational coefficients, it equals an \emph{integer}''; for as a symmetric function it equals a rational number, and hence, by the lemma, an integer. This remark holds for every equation of the form $x^{\mu} + a_1 x^{\mu-1} + a_2 x^{\mu-2} + \EISdots{4}$, in which $a_1$, $a_2$, \EISdots{4} are integers. The same is not true of the following remark, which requires that every root can be expressed as a rational function with integer coefficients in one root: ``If $\boldsymbol{F}(k)$, a polynomial with integer coefficients in the roots $\varphi\left(\frac{r_1 k\boldsymbol{C}}{m}\right)$, $\varphi\left(\frac{r_2 k\boldsymbol{C}}{m}\right)$, etc., retains the same value for all $p - 1$ values of $k$, then $\boldsymbol{F}(k)$, that is, this common value, is itself an integer''; for in this case $(p-1)\boldsymbol{F}(k) = \EISsum \boldsymbol{F}(k)$, and, as above, the latter sum can again be transformed into a symmetric function of the $p - 1$ roots $\varphi\left(\frac{k\boldsymbol{C}}{m}\right)$, and thus into a rational number. So $(p-1)\boldsymbol{F}(k)$, and hence $\boldsymbol{F}(k)$ as well, equals a rational number in this case, and by the lemma the latter must be an integer, since $\boldsymbol{F}(k)$ was assumed to have integer \Pg{39:239} coefficients. What we have just proved can be stated more briefly as follows:

``Every \emph{cyclic} polynomial with integer coefficients in the roots of the equation $\boldsymbol{W} = 0$ equals an \emph{integer}.'' The last theorem is all the more important in this form since, as \emph{Abel} has already shown, the algebraic solution of the equation $\boldsymbol{W} = 0$ depends essentially on the properties of the \emph{cyclic} functions of its roots and on finding them; that is, the functions that remain unchanged under a \emph{cyclic} permutation of the roots. If the coefficients of the cyclic function, instead of being integers, are polynomials with integer coefficients in a new quantity $z$, then we can assert that the cyclic function, which in this case we may call $\boldsymbol{F}(k; z)$ to make $z$ visible, reduces to a polynomial with integer coefficients in $z$. The only assumption we need is that $\boldsymbol{F}(k; z)$ is a cyclic expression for \emph{more} values of $z$ than its degree in $z$. For if we put, as we may,
\[ \boldsymbol{F}(k; z) = \boldsymbol{F}_0(k) + \boldsymbol{F}_1(k)z + \boldsymbol{F}_2(k)z^2 + \EISdots{4} + \boldsymbol{F}_\mu(k)z^\mu, \]
where the coefficients are polynomials with integer coefficients in the roots of the equation $\boldsymbol{W} = 0$, we have for any second value $k'$ of $k$:
\[ \boldsymbol{F}_0(k') + \boldsymbol{F}_1(k')z + \EISdots{4} + \boldsymbol{F}_\mu(k')z^\mu = \boldsymbol{F}_0(k) + \boldsymbol{F}_1(k)z + \EISdots{4} + \boldsymbol{F}_\mu(k)z^\mu. \]
And if this equation holds for \emph{more} than $\mu$ values of $z$, then we must have $\boldsymbol{F}_0(k') = \boldsymbol{F}_0(k)$, $\boldsymbol{F}_1(k') = \boldsymbol{F}_1(k)$, and so on, term by term. The coefficients of the individual powers of $z$ are thus themselves cyclic functions, hence by the above integers, and $\boldsymbol{F}(k; z)$ takes the form
\[ a_0 + a_1z + a_2z^2 + \EISdots{4} + a_\mu z^\mu, \]
where $a_0$, $a_1$, etc., are (complex) integers. The assumption that $\boldsymbol{F}(k; z)$ is to be \emph{cyclic} for \emph{more} values of $z$ than its degree in $z$ is met, for example, when $z$ is a root of an equation with integer coefficients and $\boldsymbol{F}(k; z)$ is unchanged under cyclic permutation for every root of this equation, no matter how high a degree $\boldsymbol{F}(k; z)$ is given to begin with. For by using the equation satisfied by $z$ we can bring that degree below the degree of the equation itself, without introducing a denominator,\footnote{The coefficient of the leading term of the equation that $z$ satisfies is assumed to be $= 1$, and the same assumption will be understood from now on for all equations with integer coefficients.} so that after this reduction $\boldsymbol{F}(k; z)$ still has integer coefficients, but comes down to a degree \Pg{39:240} exceeded by at least one by the number of roots of the equation that $z$ satisfies. Thus, for example, if $\lambda$ denotes any divisor of $p-1$, $z$ any root of the equation $z^{\lambda} = 1$, and $g$ a primitive root $(\mathrm{mod.}\,m)$, then the $\lambda$th power of any expression like
\[ \boldsymbol{F}(k) + z\boldsymbol{F}(gk) + z^{2}\boldsymbol{F}(g^{2}k) + \EISdots{4} + z^{p-2}\boldsymbol{F}(g^{p-2}k) = \boldsymbol{L} \]
is a cyclic function and is therefore of the form
\[ \boldsymbol{L}^{\lambda} = a_{0} + a_{1}z + a_{2}z^{2} + \EISdots{4} + a_{\lambda-1}z^{\lambda-1}, \]
where $a_{0}$, $a_{1}$, etc., are \emph{integers}, not merely rational numbers (of the form $a + bi$), whenever $\boldsymbol{F}(k)$ is taken to be any polynomial with integer coefficients in the roots $\varphi\left(\frac{rk\boldsymbol{C}}{m}\right)$. The same holds for a great many similar combinations in which roots of unity occur alongside roots of the equation $\boldsymbol{W} = 0$ and some of which were considered by \emph{Abel}. Once their cyclic behavior has been established, we can conclude in their case too that they can be expressed \emph{with integer coefficients} in terms of \emph{just} the elements they contain in their original form alongside the roots of the equation $\boldsymbol{W} = 0$.

When the cyclic function is homogeneous in the roots and of degree $\sigma$, its value, by what was proved above (§~5), is divisible by $m^{\nu}$, where $\nu$ is the least integer satisfying the condition $\sigma \leqq \nu(p-1)$; and the quotient on dividing it by $m^{\nu}$ is $\equiv (-1)^{\nu}\delta \;(\mathrm{mod.}\,m)$, where again $\delta$ denotes, as above, the coefficient of $t^{\nu(p-1)}$ in the series that comes from the cyclic function after putting the indeterminate variable $t$ in place of $\frac{k\boldsymbol{C}}{m}$. The same holds when the cyclic function still contains $z$ and is thus of the form $\boldsymbol{F}(k; z) = \boldsymbol{F}_{0}(k) + \boldsymbol{F}_{1}(k)\pdot z +$ etc., with $\boldsymbol{F}_{0}(k)$, $\boldsymbol{F}_{1}(k)$, etc., each cyclic; the latter coefficients are themselves divisible by $m^{\nu}$, and $\delta$ becomes a function of $z$. In finding $\delta$ we can drop multiples of $m$ as we please and so put its value in the simplest possible form, since after all $\delta$ occurs only in a \emph{congruence} $(\mathrm{mod.}\,m)$. To make this kind of reduction clear, let us look once more at the power $\boldsymbol{L}^{\lambda}$. It is homogeneous and of degree $\lambda\tau$ if $\boldsymbol{F}(k)$, in $\boldsymbol{L} = \boldsymbol{F}(k) + z\boldsymbol{F}(gk) + z^{2}\boldsymbol{F}(g^{2}k) +$ etc., is homogeneous and of degree $\tau$. If $\nu(p-1)$ denotes the least multiple of $p - 1$ that exceeds the number $\lambda\tau$ \Pg{39:241} or is equal to it, then in $\boldsymbol{L}^{\lambda} = a_0 + a_1 z + a_2 z^2 + \EISdots{4} + a_{\lambda-1} z^{\lambda-1}$ the integers $a_0$, $a_1$, etc., are divisible by $m^{\nu}$, and therefore $\boldsymbol{L}^{\lambda} = m^{\nu} (b_0 + b_1 z + \mathrm{etc.})$, where $b_0$, $b_1$, etc., are integers as well. We can now find their residues (mod. $m$) by looking for the coefficient of $t^{\nu(p-1)}$ in the expansion of $\boldsymbol{L}^{\lambda}$. To get this expansion, first replace $\boldsymbol{F}(k)$ with the same polynomial with integer coefficients in $\varphi(r_1 t)$, $\varphi(r_2 t)$, etc., that $\boldsymbol{F}(k)$ denotes in $\varphi\left(\frac{r_1 k\boldsymbol{C}}{m}\right)$, $\varphi\left(\frac{r_2 k\boldsymbol{C}}{m}\right)$, etc., and expand the resulting function of the indeterminate variable $t$ in powers of $t$. Let the resulting series be $c_0 + c_1 t + c_2 t^2 + \mathrm{etc.}$, or rather:
\[ c_{\tau} t^{\tau} + c_{\tau+1} t^{\tau+1} + \mathrm{in\ inf.} = \boldsymbol{R}(t). \]
For $\boldsymbol{F}(k)$ has been assumed to have degree $\tau$ in the roots, and since each of the quantities $\varphi(r_1 t)$, $\varphi(r_2 t)$, etc., already begins in its expansion with the first power of $t$, and not with a constant term, a polynomial of order $\tau$ in them begins with the power $t^{\tau}$. For $\boldsymbol{F}(gk)$, $\boldsymbol{F}(g^2k)$, etc., we then put the expansions $\boldsymbol{R}(gt)$, $\boldsymbol{R}(g^2 t)$, etc.; all these expansions need only be carried up to but not including $t^{\tau+p-1}$. In this way we put in place of $\boldsymbol{L}$ the expression
\begin{gather*}
c_{\tau}\Sic{278} (1 + zg^{\tau} + z^2 g^{2\tau} + \EISdots{4} + z^{p-2} g^{(p-2)\tau}) t^{\tau} \\
+ c_{\tau+1} (1 + zg^{\tau+1} + z^2 g^{2(\tau+1)} + \EISdots{4} + z^{p-2} g^{(p-2)(\tau+1)}) t^{\tau+1} + \mathrm{etc.} \\
= c_{\tau} t^{\tau} \EISsum z^{\mu} g^{\mu\tau} + c_{\tau+1} t^{\tau+1} \EISsum z^{\mu} g^{\mu(\tau+1)} + \mathrm{etc.} = \boldsymbol{L}(t),
\end{gather*}
and in the $\lambda$th power of this series $\boldsymbol{L}(t)$ we must look for the coefficient of $t^{\nu(p-1)}$. If we denote it by $\delta = \delta_0 + \delta_1 z + \mathrm{etc.} + \delta_{\lambda-1} z^{\lambda-1}$, then $b_0 \equiv \delta_0$, $b_1 \equiv \delta_1$, etc. (mod. $m$). Now, since we may discard multiples of $m$, we can simplify the search for $\delta$ as follows. If we put $p - 1 = \lambda e$, then we may leave out of the series $\boldsymbol{L}(t)$ all powers of $t$ whose exponents are not divisible by $e$, since their coefficients are divisible by $m$. For because $z^{\lambda} = 1$, for every integer $\varrho$ we have
\begin{gather*}
1 + zg^{\varrho} + z^2 g^{2\varrho} + \EISdots{4} + z^{p-2} g^{(p-2)\varrho} = \mathrm{the\ product} \\
(1 + zg^{\varrho} + z^2 g^{2\varrho} + \EISdots{4} + z^{\lambda-1} g^{(\lambda-1)\varrho})(1 + g^{\lambda\varrho} + g^{2\lambda\varrho} + \EISdots{4} + g^{(e-1)\lambda\varrho}),
\end{gather*}
and here the second factor $= \frac{1 - g^{e\lambda\varrho}}{1 - g^{\lambda\varrho}} = \frac{1 - g^{\varrho(p-1)}}{1 - g^{\varrho\lambda}}$ is divisible by $m$, \Pg{39:242} except when $\varrho \equiv 0 \;(\mathrm{mod.}\,e)$, in which case it is $\equiv e \;(\mathrm{mod.}\,m)$. Among the values $\varrho = \tau$, $\tau + 1$, $\tau + 2$, etc., then, since none of the coefficients $c_{\tau}$, $c_{\tau+1}$, through $c_{\tau+p-2}$ can have the divisor $m$ in its denominator, we need keep only those divisible by $e$, and in place of $\boldsymbol{L}(t)$ we can write:
\[ e\pdot\{c_{\nu e}(1 + zg^{\nu e} + z^2 g^{2\nu e} + \EISdots{4} + z^{\lambda-1} g^{(\lambda-1)\nu e})\, t^{\nu e} + \mathrm{etc.}\}. \]
In the $\lambda$th power of this series the coefficient of the lowest power of $t$ whose exponent is divisible by $p - 1$, that is, the coefficient of $t^{\lambda\nu e} = t^{\nu(p-1)}$, is clearly
\[ e^{\lambda} c^{\lambda}_{\nu e}(1 + zg^{\nu e} + z^2 g^{2\nu e} + \EISdots{4} + z^{\lambda-1} g^{(\lambda-1)\nu e})^{\lambda}. \]
To this very simple expression, multiplied by $(-1)^{\nu}$, we thus have the complex integer formed from $\lambda$th roots of unity
\[ \frac{\boldsymbol{L}^{\lambda}}{m^{\nu}} = b_0 + b_1 z + b_2 z^2 + \EISdots{4} + b_{\lambda-1} z^{\lambda-1} \text{ congruent } (\mathrm{mod.}\,m). \]
If we now put in place of $z$ a root of the congruence $z^{\lambda} \equiv 1 \;(\mathrm{mod.}\,m)$, that is, a power of $g^{e}$, then the factor
\[ 1 + zg^{\nu e} + \EISdots{4} + z^{\lambda-1} g^{(\lambda-1)\nu e}, \]
which is $= \frac{1 - g^{\nu(p-1)}}{1 - zg^{\nu e}}$, becomes an integer divisible by $m$, with the sole exception of the case where we put precisely the particular root $g^{-\nu e}$ in place of $z$. In this case the factor just considered becomes $\equiv \lambda \;(\mathrm{mod.}\,m)$. Thus the many-term complex number $b_0 + b_1 z + \EISdots{4}$ becomes an integer divisible by $m$ for every root of the congruence $z^{\lambda} \equiv 1 \;(\mathrm{mod.}\,m)$; only for the one root $g^{-\nu e}$ does it become an integer that is $\equiv (-1)^{\nu} e^{\lambda} c^{\lambda}_{\nu e}\pdot\lambda^{\lambda} \equiv (-1)^{\nu}(p - 1)^{\lambda} c^{\lambda}_{\nu e} \equiv (-1)^{\nu+\lambda} c^{\lambda}_{\nu e} \;(\mathrm{mod.}\,m)$, that is, $\equiv (-1)^{\nu+\lambda}$ times the $\lambda$th power of the coefficient of $t^{\nu e}$ in the infinite series to be substituted for $\boldsymbol{F}(k)$. In passing, this means, in the sense of the ideal prime factors introduced by \emph{Kummer}, that the complex number $b_0 + b_1 z + \EISdots{4}$ contains all the ideal prime factors of $m$ formed from $\lambda$th roots of unity except the one belonging to the root $g^{-\nu e}$ of the congruence; the latter can occur in $b_0 + b_1 z +$ etc. only if the coefficient $c_{\nu e}$ is divisible by $m$. Similar reasoning applies, instead of to the power $\boldsymbol{L}^{\lambda}$, to a product of several factors of the form $\boldsymbol{F}(k) + z^{\alpha} \boldsymbol{F}(gk) + z^{2\alpha} \boldsymbol{F}(g^2 k) +$ etc., which is a \emph{cyclic} function as soon as the sum of all the exponents $\alpha$ in the various factors is a multiple of $\lambda$, whether, incidentally, the function $\boldsymbol{F}$ is taken to be the same or different in the various \Pg{39:243}factors. Without going into further detail for the moment, of the results that follow if we develop the principles above at length, and to which I will return later, I will single out as particularly remarkable just one characteristic property of the \emph{irrationalities} occurring in the formulas for the solution of the equation $\boldsymbol{W} = 0$. Before \emph{Kummer}'s latest work in number theory had appeared and come to my attention, I had found this property in a rather complicated form. It can be stated with the greatest simplicity and brevity if we call on the notion of \emph{ideal} numbers already touched on above; only now the elements of the ideal numbers are to be taken not as real, as in \emph{Kummer}, but as themselves complex and of the form $a + bi$. We then find that, with the help of this kind of ideal number, the formulas for dividing the whole lemniscate by the divisor $m$ can always be put in such a form \emph{that the radical signs that occur refer only to ideal prime factors of the divisor $m$, and that the powers and products of those prime factors of $m$ under the radical signs follow a law completely analogous to the one} \emph{Kummer} proved for cyclotomy and for the ordinary ideal prime factors of the real prime $p$. In the division of the lemniscate, the irrationalities just described are further multiplied by certain rational factors outside the radical sign, which are called for by the complicated nature of the lemniscate functions. These rational factors, which enter alongside the essential radicals, escape the principles I have used. They occur, incidentally, in cyclotomy too, if instead of the roots of unity we consider other trigonometric functions, for example the tangents of aliquot parts of the circumference of the circle. Fortunately, for a whole series of applications to number theory we do not need to find these factors; we need only examine the essential radicals themselves precisely, and that, as I said, can be done completely by the principles above.

\Sec{§~7.}{§ 7}

Now that the preceding three sections have set out the general principles on which I intend to rely in what follows, \Pg{39:244} I will try here to work out in full a particular problem in the division of the lemniscate that is of special interest because of its application to the theory of residues of eighth powers. Besides cyclic expressions of the roots of the equation $\boldsymbol{W} = 0$, \emph{Abel} already recognized as particularly important those that must be raised to a certain power to yield a cyclic function, as in the expression $\boldsymbol{F}(k) + z\boldsymbol{F}(gk) + z^2\boldsymbol{F}(g^2k) + \mathrm{etc.}$ considered above. I intend to examine in detail here the functions whose \emph{eighth} power has the property just mentioned, and which we may call cyclic expressions of the eighth order, whereas the functions defined earlier must then be called ordinary cyclic functions, or cyclic functions of the first order. Before that I will make a few remarks about cyclic functions of the second and fourth orders, whose study can serve as an introduction to the much more difficult theory of cyclic functions of the eighth order.

A very simple expression whose \emph{fourth} power takes a rational value has already been considered in an earlier paper; here I will present it in a slightly different way. For brevity, let $\psi(r)$ denote the roots $\varphi\left(\frac{r\boldsymbol{C}}{m}\right)$, and let $g$, as above, be a primitive root $(\mathrm{mod.}\,m)$. Then
\[ \psi(k), \quad \psi(gk), \quad \psi(g^2k), \EISdots{4}\, \psi(g^{p-2}\Sic{279}k) \tag*{(1.)} \]
are all the roots of the equation $\boldsymbol{W} = 0$. I choose the number $g$ from the half that satisfy the condition $g^{\frac{1}{4}(p-1)} \equiv i \;(\mathrm{mod.}\,m)$ and \emph{not} the opposite condition $g^{\frac{1}{4}(p-1)} \equiv -i\Sic{280} \;(\mathrm{mod.}\,m)$. If we form the expression
\[ \psi(k)\psi(gk)\psi(g^2k) \EISdots{4}\, \psi(g^{p-2}k), \]
then, as the product of all the roots, it is $=$ the last coefficient of the equation $\boldsymbol{W} = 0$, and with a positive sign, since the degree $p - 1$ of the equation is an even number. We have, consequently,
\[ \psi(k)\psi(gk)\psi(g^2k) \EISdots{4} \psi(g^{p-2}k) = m. \tag*{(2.)} \]
I will break up this product, whose value is $m$, into four partial products, by taking the first $\frac{1}{4}(p - 1)$ factors together and then taking the remaining factors in groups of $\frac{1}{4}(p - 1)$ as well. These four partial products can easily be expressed in terms of one another. If we denote the first of them by $\boldsymbol{P}(k)$, thus putting
\[ \boldsymbol{P}(k) = \psi(k)\psi(gk) \EISdots{4} \psi(g^{\frac{1}{4}(p-5)}k), \tag*{(3.)} \]
\Pg{39:245} and remember that in general
\[ \psi(g^{\frac{1}{4}(p-1)}r) = \psi(ir) = i\psi(r), \quad \psi(g^{\frac{1}{2}(p-1)}r) = \psi(-r) = -\psi(r) \]
and finally $\psi(g^{\frac{3}{4}(p-1)}r) = \psi(-ir) = -i\psi(r)$, then we see easily that the three following products can be expressed, in order, by $i^{\frac{1}{4}(p-1)}\pdot\boldsymbol{P}(k)$, $(-1)^{\frac{1}{4}(p-1)}\boldsymbol{P}(k)$, and $(-i)^{\frac{1}{4}(p-1)}\boldsymbol{P}(k)$, and that we may therefore replace the whole product in (2.) with $i^{\frac{1}{4}(p-1)}\pdot(-1)^{\frac{1}{4}(p-1)}\pdot(-i)^{\frac{1}{4}(p-1)}\pdot\boldsymbol{P}(k)^4 = (-1)^{\frac{1}{4}(p-1)}\pdot\boldsymbol{P}(k)^4$. This gives
\[ \boldsymbol{P}(k)^4 = (-1)^{\frac{1}{4}(p-1)}\pdot m = \varepsilon m, \tag*{(4.)} \]
where $\boldsymbol{P}(k)$ is determined by (3.). --- The expression $\boldsymbol{P}(k)$ is a cyclic function of the fourth order and $\boldsymbol{P}(k)^4$ an ordinary cyclic function. In general, to see whether an expression is cyclic, it plainly suffices to see whether it remains unchanged when we substitute $gk$ for $k$. We have
\[ \boldsymbol{P}(gk) = \psi(gk)\psi(g^2k) \EISdots{4} \psi(g^{\frac{1}{4}(p-5)}k)\psi(g^{\frac{1}{4}(p-1)}k), \]
and since $\psi(g^{\frac{1}{4}(p-1)}k) = \psi(ik) = i\psi(k)$, $\boldsymbol{P}(k)$ satisfies the relation $\boldsymbol{P}(gk) = i\boldsymbol{P}(k)$, so that $\boldsymbol{P}(gk)^4 = \boldsymbol{P}(k)^4$. More precisely than before, I will use the name cyclic functions of the fourth order for all polynomials with integer coefficients in the quantities (1.) that satisfy the relation $\boldsymbol{F}(gk) = i\boldsymbol{F}(k)$ or the opposite relation $\boldsymbol{F}(gk) = i^3\boldsymbol{F}(k)$. For cyclic functions of the second order, the condition $\boldsymbol{F}(gk) = -\boldsymbol{F}(k)$ will serve in the same way as the definition. On this understanding, not only the fourth power of each cyclic function of the fourth order, but also the product of any four that satisfy the same relation, or of two that satisfy the opposite relations, is an ordinary cyclic function. The same holds for the product of any two functions of the second order. Since by (§~6) the combinations just mentioned must therefore be \emph{integers}, we can use this observation to reduce the values of all cyclic functions of the second and fourth orders to the value of $\boldsymbol{P}(k)$ already found from (4.). Suppose the three functions $\boldsymbol{F}(k)$, $\boldsymbol{F}'(k)$, $\boldsymbol{F}''(k)$ satisfy the conditions $\boldsymbol{F}(gk) = i\boldsymbol{F}(k)$, $\boldsymbol{F}'(gk) = -i\boldsymbol{F}'(k)$, and $\boldsymbol{F}''(gk) = -\boldsymbol{F}''(k)$, in that order. Then, since $\boldsymbol{P}(gk) = i\boldsymbol{P}(k)$ as well, the following combinations $\boldsymbol{F}(k)\boldsymbol{P}(k)^3$, $\boldsymbol{F}'(k)\boldsymbol{P}(k)$, and $\boldsymbol{F}''(k)\boldsymbol{P}(k)^2$ are integers. If we call these integers $h$, $h'$, $h''$ and raise to the fourth power, we get, \Pg{39:246} on using the value of $\boldsymbol{P}(k)^4$ from (4.):
\[ \boldsymbol{F}(k)^4\pdot(\varepsilon m)^3 = h^4, \quad \boldsymbol{F}'(k)^4\pdot\varepsilon m = h'^4, \quad \boldsymbol{F}''(k)^4\pdot m^2 = h''^4. \]
Now, since $\boldsymbol{F}(k)^4$, $\boldsymbol{F}'(k)^4$, and $\boldsymbol{F}''(k)^4$ are also integers, $h^4$, $h'^4$, and $h''^4$ must be divisible by $m$, and since $m$ is a prime, the same must hold for $h$, $h'$, and $h''$. Accordingly, if we put
\[ h = mh_1, \quad h' = mh_1', \quad h'' = mh_1'', \]
then by canceling common factors we find
\[ \boldsymbol{F}(k) = h_1\sqrt[4]{(\varepsilon m)}, \quad \boldsymbol{F}'(k) = h_1'\sqrt[4]{(\varepsilon m)^3}, \quad \boldsymbol{F}''(k) = h_1''\sqrt{(\varepsilon m)}. \]
These results can be combined in the following theorem:

``If $\varDelta$ denotes the radical $\sqrt[4]{((-1)^{\frac{1}{4}(p-1)}\pdot m)}$, then the value of every cyclic function of the fourth order satisfying the condition $\boldsymbol{F}(gk) = i\boldsymbol{F}(k)$ is of the form $h\varDelta$. If it satisfies the condition $\boldsymbol{F}(gk) = -i\boldsymbol{F}(k)$, then its value is of the form $h\varDelta^3$. Finally, if the function is cyclic of the second order and satisfies the condition $\boldsymbol{F}(gk) = -\boldsymbol{F}(k)$, then its value is of the form $h\varDelta^2$; in each case $h$ is an \emph{integer} depending on the nature of the function.''

Take, for example, the expression
\[ \psi(k)^\mu + i^\alpha\psi(gk)^\mu + i^{2\alpha}\psi(g^2k)^\mu + \EISdots{4} + i^{(p-2)\alpha}\psi(g^{p-2}k)^\mu, \]
which belongs to the category of expressions found in \emph{Abel}. Its fourth power is of the form $h^4(-1)^{\frac{1}{4}(p-1)}m$, or of the form $h^4(-1)^{\frac{1}{4}(p-1)}m^3$, according as $\alpha \equiv 3$ or $\equiv 1 \;(\mathrm{mod.}\,4)$. If $\alpha \equiv 2 \;(\mathrm{mod.}\,4)$, then its square is already an integer of the form $h^2(-1)^{\frac{1}{4}(p-1)}m$.

In certain cases the integer $h$ may reduce to zero. In these cases the cyclic function itself is $= 0$, and the form of the result is illusory, since it goes without saying that zero shares the properties of cyclic functions and can be viewed in all sorts of forms. The foregoing shows, however, that there are always combinations for which \emph{$h$ is different from zero}, if only the single function $\boldsymbol{P}(k)$ itself, which certainly meets this condition, since for it $h = 1$. The particular importance of this last remark will become clearer below.

The biquadratic reciprocity law established by \emph{Gauss} follows with the greatest ease, as I will briefly show here, from the distinctive property of the cyclic functions \Pg{39:247}of the fourth order stated in the theorem above. In fact, every function of this kind serves equally well; only, if we wish to compare $m$ with another primary prime $n$, we must choose $\boldsymbol{F}(k)$ so that $h$ is relatively prime to $n$. $\boldsymbol{P}(k)$ itself meets this condition in all circumstances. So if we have found $\boldsymbol{F}(gk) = i\boldsymbol{F}(k)$ and hence, by the theorem, $\boldsymbol{F}(k)^4 = \varepsilon m h^4$, we get by the principles of (§~4) $(\varepsilon m)^{\frac{1}{4}(q+3)}h^{q+3} = \boldsymbol{F}(k)^{q+3} = \boldsymbol{F}(k)^3(\boldsymbol{F}(nk) + n\boldsymbol{T}(k))$, where we have put $\boldsymbol{N}(n) = q$. If we assume $n \equiv g^{\nu} \;(\mathrm{mod.}\,m)$, then $\boldsymbol{F}(nk) = \boldsymbol{F}(g^{\nu}k) = i^{\nu}\boldsymbol{F}(k)$, and if we now write simply $\boldsymbol{T}(k)$ instead of $\boldsymbol{F}(k)^3 \boldsymbol{T}(k)$ and replace $i^{\nu}\boldsymbol{F}(k)^4$ with $i^{\nu}\pdot\varepsilon m h^4$, we arrive at an equation that can be put in the form
\[ (\varepsilon m)^{\frac{1}{4}(q+3)}h^{q+3} - i^{\nu}\pdot\varepsilon m h^4 = n\pdot \boldsymbol{T}(k). \]
On the left stands an integer. Dividing it by $n$ gives, if not an integer, then at least a rational number. Thus $\boldsymbol{T}(k)$, which denotes a polynomial with integer coefficients in the quantities (1.), has a rational value, and so by the principles of (§~6) it is an integer. The equation above thus becomes an ordinary congruence $(\mathrm{mod.}\,n)$; we can also cancel the factor $\varepsilon m h^4$, since $m$ is different from $n$ and, as assumed, $h$ is relatively prime to $n$. This gives
\[ (\varepsilon m)^{\frac{1}{4}(q-1)}h^{q-1} \equiv i^{\nu} \;(\mathrm{mod.}\,n). \]
From this congruence, in which $\varepsilon = (-1)^{\frac{1}{4}(p-1)}$, the reciprocity law we wanted follows at once, when we remember that $h^{q-1}$, which is $\equiv 1 \;(\mathrm{mod.}\,n)$, can also be canceled, and that $\nu$ denotes the biquadratic character of $n$ relative to $m$ (as defined by \emph{Gauss}). It is easy to see that the whole procedure would be illusory if $h = 0$.

Here too, if we follow the analogies with cyclotomy, we are led to the splittings of the polynomial $\boldsymbol{W}$ that correspond to grouping its roots (1.) into two or four periods. If we put
\begin{align*}
\boldsymbol{W}_1 &= (x - \psi(k))(x - \psi(g^2k))(x - \psi(g^4k)) \EISdots{4} (x - \psi(g^{p-3}k)),\\
\boldsymbol{W}_2 &= (x - \psi(gk))(x - \psi(g^3k))(x - \psi(g^5k)) \EISdots{4} (x - \psi(g^{p-2}k)),
\end{align*}
then substituting $gk$ for $k$ sends $\boldsymbol{W}_1$ into $\boldsymbol{W}_2$ and at the same time $\boldsymbol{W}_2$ into $\boldsymbol{W}_1$. Thus $\boldsymbol{W}_1 + \boldsymbol{W}_2$ is unchanged by this substitution and $\boldsymbol{W}_1 - \boldsymbol{W}_2$ changes sign. This holds for every value of $x$, and so for the coefficients of these polynomials as well. The coefficients \Pg{39:248}of the sum $\boldsymbol{W}_1 + \boldsymbol{W}_2$ are therefore ordinary cyclic functions, hence integers, and those of the difference $\boldsymbol{W}_1 - \boldsymbol{W}_2$ are cyclic functions of the second order, hence of the form $h\sqrt{m}$. Accordingly, we may put
\[ \boldsymbol{W}_1 + \boldsymbol{W}_2 = \boldsymbol{Y}, \quad \boldsymbol{W}_1 - \boldsymbol{W}_2 = \boldsymbol{Z}\sqrt{m}, \]
where $\boldsymbol{Y}$ and $\boldsymbol{Z}$ denote polynomials with integer coefficients in $x$, the first of degree $\frac{1}{2}(p - 1)$, the second of degree $\frac{1}{2}(p - 3)$. Adding and subtracting these equations gives:
\[ 2\boldsymbol{W}_1 = \boldsymbol{Y} + \boldsymbol{Z}\sqrt{m}, \quad 2\boldsymbol{W}_2 = \boldsymbol{Y} - \boldsymbol{Z}\sqrt{m}, \]
and since $\boldsymbol{W} =$ the product $\boldsymbol{W}_1\boldsymbol{W}_2$, ``we can always put $4\boldsymbol{W}$ in the form
\[ 4\boldsymbol{W} = (\boldsymbol{Y} + \boldsymbol{Z}\sqrt{m})(\boldsymbol{Y} - \boldsymbol{Z}\sqrt{m}) = \boldsymbol{Y}^2 - m\boldsymbol{Z}^2 = \boldsymbol{Y}^2 + m(\boldsymbol{Z}i)^2.\text{”} \]
A more detailed investigation even shows ``that $\boldsymbol{W}$ itself can be put in this form $\boldsymbol{Y}^2 - m\boldsymbol{Z}^2$.'' $\boldsymbol{Y}$ and $\boldsymbol{Z}$ are always both different from zero, since otherwise $\boldsymbol{W}$ could be written as a perfect square, which plainly contradicts the irreducibility of the equation $\boldsymbol{W} = 0$ proved in (§~2). To give at least \emph{one} example, let $m = -3$, $p = 9$. Then $\varphi(-3t) = \frac{-3x + 6x^5 + x^9}{1 + 6x^4 - 3x^8}$, so $\boldsymbol{W} = x^8 + 6x^4 - 3 = (x^4 + 3)^2 - 3\pdot 4$, $\boldsymbol{Y} = x^4 + 3$, $\boldsymbol{Z} = 2i$. Here, in fact, we can take $g = 1 + i$, and the even powers of $g$ are $\equiv 1$, $-i$, $-1$, $i$ $(\mathrm{mod.}\,-3)$, and the odd powers of $g$ are $\equiv$ those same numbers each multiplied by $1 + i$. Thus $\boldsymbol{W}_1$ and $\boldsymbol{W}_2$ take the forms $x^4 - w^4$ and $x^4 - w'^4$, respectively, where $w^4$ and $w'^4$ are the two roots of the quadratic equation $\xi^2 + 6\xi - 3 = 0$. --- This kind of splitting is very closely connected to the number of binary quadratic forms in complex number theory, as studied by \emph{Dirichlet} in vol.~24 of this journal. But I do not wish to get in the way of the much esteemed author by anticipating his fuller account of the connection, since the second part of his paper on the subject (cited above, p.~291) has yet to appear, and \emph{Dirichlet's own} further treatment of this subject is surely something all friends of number theory will wish for.

An argument like the one above, applied to the four factors of $\boldsymbol{W}$ that correspond to the decomposition of all the $p - 1$ roots into 4 periods, shows, by the special properties of cyclic functions of the fourth order, that the form
\[ \frac{1}{4}(\boldsymbol{Y} + \boldsymbol{Y}'\varDelta + \boldsymbol{Y}''\varDelta^2 + \boldsymbol{Y}'''\varDelta^3) \]
\Pg{39:249} includes all four factors: it gives them when we assign the radical $\varDelta = \sqrt[4]{((-1)^{\frac{1}{4}(p-1)} m)}$ its four different values. $\boldsymbol{Y}$, $\boldsymbol{Y}'$, $\boldsymbol{Y}''$, $\boldsymbol{Y}'''$ are four polynomials in $x$ with integer coefficients; the first, $\boldsymbol{Y}$, is of degree $\frac{1}{4}(p-1)$, and the other three are at least one degree lower. For if we denote the four factors by $\boldsymbol{W}_0$, $\boldsymbol{W}_1$, $\boldsymbol{W}_2$, $\boldsymbol{W}_3$, we need only notice that the polynomials in $x$
\begin{gather*}
\boldsymbol{W}_0 + \boldsymbol{W}_1 + \boldsymbol{W}_2 + \boldsymbol{W}_3, \quad \boldsymbol{W}_0 + i\boldsymbol{W}_1 - \boldsymbol{W}_2 - i\boldsymbol{W}_3, \quad \boldsymbol{W}_0 - \boldsymbol{W}_1 + \boldsymbol{W}_2 - \boldsymbol{W}_3 \\
\mathrm{and}\quad \boldsymbol{W}_0 - i\boldsymbol{W}_1 - \boldsymbol{W}_2 + i\boldsymbol{W}_3,
\end{gather*}
like their coefficients, are cyclic expressions of the first, fourth, second, and fourth orders, respectively, and that the leading term $x^{\frac{1}{4}(p-1)}$ cancels in the other three, but not in the first. The rest follows easily.

Cyclic expressions of the \emph{eighth} order, to which I now turn, occur only when $p \equiv 1 \;(\mathrm{mod.}\,8)$, so that $\frac{1}{4}(p-1)$ is even. On this assumption, which is to hold throughout what follows, $(-1)^{\frac{1}{4}(p-1)} = +1$, $\boldsymbol{P}(k)^4 = m$, and the radical $\varDelta$ becomes $\sqrt[4]{m}$.

To find the simplest cyclic function of the eighth order, or at least one that is easiest to handle, I split the product $\boldsymbol{P}(k)$ once more into two factors
\[
\left\{\begin{array}{l}
\psi(k)\psi(g^2k)\psi(g^4k)\EISdots{3}\psi(g^{2\lambda-2}k) = \boldsymbol{Q}(k), \\
\psi(gk)\psi(g^3k)\psi(g^5k)\EISdots{3}\psi(g^{2\lambda-1}k) = \boldsymbol{R}(k),
\end{array}\right. \tag*{(5.)}
\]
where for brevity I have set $p - 1 = 8\lambda$. From $\boldsymbol{Q}$ and $\boldsymbol{R}$ I form the expression
\[
\boldsymbol{Q}(k) - \omega i\boldsymbol{R}(k) = \boldsymbol{S}(k) = \boldsymbol{S}(k; \omega), \tag*{(6.)}
\]
in which $\omega$ denotes \emph{either} of the two roots of the equation $\omega^2 = i$. The functions $\boldsymbol{Q}$ and $\boldsymbol{R}$ satisfy the following relations, in which we must not forget that $\psi(g^{2\lambda}k) = \psi(ik) = i\psi(k)$: $\boldsymbol{Q}(gk) = \boldsymbol{R}(k)$, $\boldsymbol{R}(gk) = \boldsymbol{Q}(g^2k) = i\boldsymbol{Q}(k)$, $\boldsymbol{R}(g^2k) = i\boldsymbol{Q}(gk) = i\boldsymbol{R}(k)$, and so on; also $\boldsymbol{Q}\boldsymbol{R} = \boldsymbol{P}$, $\boldsymbol{Q}^4\boldsymbol{R}^4 = \boldsymbol{P}^4 = m$. For the function $\boldsymbol{S}$ this gives $\boldsymbol{S}(gk) = \boldsymbol{Q}(gk) - \omega i\boldsymbol{R}(gk) = \boldsymbol{R}(k) + \omega\boldsymbol{Q}(k) = \omega(\boldsymbol{Q}(k) - \omega i\boldsymbol{R}(k)) = \omega\boldsymbol{S}(k)$; so $\boldsymbol{S}$ is indeed a cyclic expression of the 8th order: for from $\boldsymbol{S}(gk) = \omega\boldsymbol{S}(k)$ it follows that $\boldsymbol{S}(gk)^8 = \boldsymbol{S}(k)^8$, since $\omega^8 = 1$; and this holds for both values of $\omega$ that satisfy the equation $\omega^2 = i$, one being the negative and at the same time the 5th power of the other. But instead of going straight up to the 8th power of $\boldsymbol{S}$, I first consider \Pg{39:250} $\boldsymbol{S}^2$ and other expressions just as simple, which are easy to compare with the cyclic functions of the 4th order already studied. If we keep in view the relations
\begin{gather*}
\tag*{(7.)} \boldsymbol{P}(gk) = i\boldsymbol{P}(k) = \omega^2\boldsymbol{P}(k), \quad \boldsymbol{S}(gk;\omega) = \omega\boldsymbol{S}(k;\omega),\\
\boldsymbol{S}(gk;\omega^5) = \omega^5\boldsymbol{S}(k;\omega^5),
\end{gather*}
which are essential to everything that follows, it is easy to see that the expressions
\[ \boldsymbol{S}(k;\omega)^2\boldsymbol{P}(k)^3, \quad \boldsymbol{S}(k;\omega^5)^2\boldsymbol{P}(k)^3, \quad \boldsymbol{S}(k;\omega)\boldsymbol{S}(k;\omega^5)\boldsymbol{P}(k) \]
are unchanged when $gk$ is substituted for $k$; for the powers of $\omega$ introduced as factors by relations (7.) combine in each case to give $\omega^8 = 1$. Since they are unchanged for both values of $\omega$, by §~6 all these expressions are equal to complex integers of the form $\boldsymbol{A} + \boldsymbol{B}\omega$, where $\boldsymbol{A}$ and $\boldsymbol{B}$ denote ordinary complex integers made up of fourth roots of unity. To make these expressions easier to read, we can set $\boldsymbol{S}(k;\omega^5) = \boldsymbol{S}'(k)$ and drop the number $k$ throughout, writing $\boldsymbol{S} = \boldsymbol{Q} - \omega i\boldsymbol{R}$, $\boldsymbol{S}' = \boldsymbol{Q} + \omega i\boldsymbol{R}$. Thus
\[ \tag*{(8.)} \boldsymbol{S}^2\boldsymbol{P}^3, \quad \boldsymbol{S}'^2\boldsymbol{P}^3, \quad \boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}, \quad = \text{integers of the form } \boldsymbol{A} + \boldsymbol{B}\omega. \]
I now expand the expressions in (8.) by putting the expressions $\boldsymbol{Q} - i\omega\boldsymbol{R}$ and $\boldsymbol{Q} + i\omega\boldsymbol{R}$ back in place of $\boldsymbol{S}$ and $\boldsymbol{S}'$ and using the equations $\boldsymbol{Q}\boldsymbol{R} = \boldsymbol{P}$, $\boldsymbol{P}^4 = m$. This gives
\[ \boldsymbol{S}^2\boldsymbol{P}^3 = (\boldsymbol{Q}^2 - i\boldsymbol{R}^2 - 2\omega i\boldsymbol{Q}\boldsymbol{R})\boldsymbol{P}^3 = (\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3 - 2\omega i\boldsymbol{P}^4. \]
The coefficient of $\omega$ is thus $= -2im$ and can be given \emph{a priori}; the rest, $(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3$, which does not contain $\omega$, must itself also be equal to an integer. This can be shown \emph{a posteriori}: for if we substitute $gk$ for $k$, $\boldsymbol{Q}^2$ goes over into $\boldsymbol{R}^2$, $\boldsymbol{R}^2$ into $-\boldsymbol{Q}^2$, and so $\boldsymbol{Q}^2 - i\boldsymbol{R}^2$ into $\boldsymbol{R}^2 + i\boldsymbol{Q}^2 = i(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)$; further, $\boldsymbol{P}^3$ goes over into $i^3\boldsymbol{P}^3$, so $(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3$ is unchanged by this substitution and is therefore equal to an integer by §~6. Moreover, this integer is divisible by $m$ by §~5, since the expression is homogeneous in the roots (1.) and is of degree $2\lambda + 6\lambda = 8\lambda = p - 1 > 0$. The complex number $\boldsymbol{A} + \boldsymbol{B}\omega$ that is to replace $\boldsymbol{S}^2\boldsymbol{P}^3$ thus has the two properties $\boldsymbol{B} = -2im$ and $\boldsymbol{A} \equiv 0 \;(\mathrm{mod.}\,m)$. The value of $\boldsymbol{S}'^2\boldsymbol{P}^3$ follows either from that of $\boldsymbol{S}^2\boldsymbol{P}^3$ by exchanging $\omega$ with $\omega^5 = -\omega$, or can be found in the same way; \Pg{39:251} we get
\[ \boldsymbol{S}^2\boldsymbol{P}^3 = m(u-2i\omega), \quad \boldsymbol{S}'^2\boldsymbol{P}^3 = m(u+2i\omega). \tag*{(9.)} \]
Multiplying these two equations gives
\[ \boldsymbol{S}^2\boldsymbol{S}'^2\boldsymbol{P}^6 = m^2(u+2i\omega)(u-2i\omega). \]
If we drop $\boldsymbol{P}^4$ on the left and the factor $m$ in its place on the right, we get $(\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P})^2 = m(u+2i\omega)(u-2i\omega)$, and since $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$ is also an integer, and in fact an ordinary complex number, as $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = (\boldsymbol{Q}^2+i\boldsymbol{R}^2)\boldsymbol{P}$ does not contain the root $\omega$, $m(u+2i\omega)(u-2i\omega)$ must be a perfect square. It follows that $(u+2i\omega)(u-2i\omega)$ (which, by the way, reduces to the ordinary complex number $u^2+4i$) is divisible by $m$ and that the quotient must also be a perfect square. If we set $(u+2i\omega)(u-2i\omega) = mv^2$, then $v$ is an ordinary complex integer and we find
\[ \boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = mv, \quad (u+2i\omega)(u-2i\omega) = mv^2. \tag*{(10.)} \]
The value $\pm 2im$ of the coefficient of $\omega$ in $\boldsymbol{S}^2\boldsymbol{P}^3$ and $\boldsymbol{S}'^2\boldsymbol{P}^3$ (9.) shows at once that these quantities, and hence also $\boldsymbol{S}$ and $\boldsymbol{S}'$ themselves, \emph{are nonzero and that there are therefore always cyclic expressions of the eighth order with a nonzero value.}---The integer $u$ remains unknown; we can, however, give its residue $(\mathrm{mod.}\,m)$. For this, by the principles of §~5, we need only expand the expression $(\boldsymbol{Q}^2-i\boldsymbol{R}^2)\boldsymbol{P}^3 = mu$ in an infinite series in powers of $t$, first putting $t$ in place of $\frac{k\boldsymbol{C}}{m}$ in the roots $\psi(k) = \varphi\left(\frac{k\boldsymbol{C}}{m}\right)$, $\psi(gk) = \varphi\left(\frac{gk\boldsymbol{C}}{m}\right)$\Sic{281}, and so on, and then looking for the coefficient of the lowest power of $t$ whose exponent is divisible by $p-1$. In this example the coefficient is particularly easy to find, because the expression to be expanded is of degree $p-1$, so we need keep only the first term of the expansion, which contains the power $t^{p-1}$; in expanding each of the parts, too, we need keep only the first term. Since we are dealing here only with products of the form $\varphi(rt)\varphi(r't)\varphi(r''t)$, note that the expansion of the lemniscate function $\varphi(rt)$ always begins with the term $rt$, so for a product such as $\varphi(rt)\varphi(r't)\varphi(r''t)\EISdots{4}$ the first coefficient of the expansion is the product of the numbers $rr'r''\EISdots{4}$, \Pg{39:252} where the numbers $r$, $r'$, $r''$, \EISdots{4} may be distinct or some of them may be equal. So when we carry out the expansion, $\boldsymbol{Q}^2$ begins with $(g^2 g^4 g^6 \EISdots{4} g^{2\lambda-2})^2 t^{2\lambda} = g^{2\lambda(\lambda-1)} t^{2\lambda}$, $\boldsymbol{R}^2$ with $(g g^3 g^5 \EISdots{4} g^{2\lambda-1})^2 t^{2\lambda} = g^{2\lambda^2} t^{2\lambda}$, and hence $\boldsymbol{Q}^2 - i\boldsymbol{R}^2$ with $g^{2\lambda(\lambda-1)}(1 - ig^{2\lambda}) t^{2\lambda}$; further, $\boldsymbol{P}^3$ begins with $(g g^2 g^3 g^4 \EISdots{4} g^{2\lambda-1})^3 t^{6\lambda} = g^{3\lambda(2\lambda-1)} t^{6\lambda}$, so finally the expression we are investigating, $(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3$, begins with $g^{2\lambda(\lambda-1)+3\lambda(2\lambda-1)}(1 - ig^{2\lambda}) t^{8\lambda}\Sic{282} = g^{8\lambda^2-5\lambda}(1 - ig^{2\lambda}) t^{p-1}$. Since we need only the residue $(\mathrm{mod.}\,m)$ of the coefficient $g^{8\lambda^2-5\lambda}(1 - ig^{2\lambda})$ we have found, we can simplify it using the congruence $g^{2\lambda} \equiv i \;(\mathrm{mod.}\,m)$; $1 - ig^{2\lambda}$ then becomes $1 - i\pdot i = 2$, $g^{8\lambda^2}$ becomes $\equiv 1$, $g^{-5\lambda} \equiv g^{3\lambda} \equiv ig^{\lambda}$, so we can simply write $2ig^{\lambda}$ for the coefficient of $t^{p-1}$. Comparing this with the general theorem $\frac{1}{m^{\nu}}\boldsymbol{F}(k) \equiv (-1)^{\nu}\delta \;(\mathrm{mod.}\,m)$ in §~5, we have here $\nu = 1$, $\delta \equiv 2ig^{\lambda} \;(\mathrm{mod.}\,m)$, and hence $u = \frac{1}{m}(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)\boldsymbol{P}^3 \equiv -2ig^{\lambda}$ $(\mathrm{mod.}\,m)$. Note the congruences that follow from this:
\[ \tag*{(11.)} u - 2i\omega \equiv -2i(g^{\lambda} + \omega), \quad u + 2i\omega \equiv -2i(g^{\lambda} - \omega) \;(\mathrm{mod.}\,m). \]
Multiplying them confirms the result already found above, namely that the product $(u - 2i\omega)(u + 2i\omega)$ is divisible by $m$; for this product becomes $\equiv -4(g^{\lambda} + \omega)(g^{\lambda} - \omega) \equiv -4(g^{2\lambda} - i) \;(\mathrm{mod.}\,m)$, and $g^{2\lambda} - i$ is indeed divisible by $m$. But to see how the divisor $m$ is distributed between the two factors, we need a few theorems from the elementary theory of numbers made up of eighth roots of unity, which I will take up in the next section. In the meantime, as far as our results go, the forms of $\boldsymbol{S}$ and $\boldsymbol{S}'$ are given by
\[ \tag*{(12)} \left\{\begin{array}{ll} \boldsymbol{S} = \sqrt{(u - 2i\omega)}\sqrt[8]{m}, & \boldsymbol{S}' = \sqrt{(u + 2i\omega)}\sqrt[8]{m}, \\ \boldsymbol{S}^8 = m(u - 2i\omega)^4, & \boldsymbol{S}'^8 = m(u + 2i\omega)^4, \end{array}\right. \]
as follows from (9.) when we replace $\boldsymbol{P}$ with its value $\sqrt[4]{m}$; the product of the two radical expressions in (12.) now contains only the single irrationality $\sqrt[4]{m}$, as follows from (10.), and the integer $u$ is $\equiv -2ig^{\lambda}$ $(\mathrm{mod.}\,m)$. But for a thorough investigation of the irrationalities in (12.) we will likewise need first to set out the most important elementary theorems on numbers made up of eighth roots of unity.

\par\Needspace{5\baselineskip}%
\Pg{39:253}%
\Keep\Sec{§~8.}{§ 8}

I always take the complex numbers made up of 8th roots of unity in the form $\boldsymbol{A}+\boldsymbol{B}\omega$, in which $\boldsymbol{A}=a+bi$, $\boldsymbol{B}=c+di$ are ordinary complex numbers and $\omega^2=i$. Written out in full, such a number is
\[
a+bi+(c+di)\omega = a+c\omega+b\omega^2+d\omega^3,
\]
and if we set $a+cx+bx^2+dx^3=a+bx^2+(c+dx^2)x=f(x)$, it is $=f(\omega)$. $\boldsymbol{A}$ and $\boldsymbol{B}$ stay unchanged if $\omega^5=-\omega$ takes the place of $\omega$; then $\boldsymbol{A}+\boldsymbol{B}\omega=f(\omega)$ goes over into $\boldsymbol{A}-\boldsymbol{B}\omega=f(\omega^5)$. It is different if we substitute $\omega^3$ or $\omega^7$ for $\omega$: this changes $i$ into $-i$ and at the same time changes $\boldsymbol{A}$ and $\boldsymbol{B}$ into their conjugate values $a-bi$ and $c-di$, respectively. Since the product of the two values $\boldsymbol{A}+\boldsymbol{B}\omega$ and $\boldsymbol{A}-\boldsymbol{B}\omega$, which I shall call \emph{paired}, plays an important part, and since the word \emph{norm} already has a quite definite meaning of its own as the square of the analytic modulus for imaginary expressions, there really is some difficulty in finding a name for such a product. For want of a better term, I shall for now call the product $(\boldsymbol{A}+\boldsymbol{B}\omega)(\boldsymbol{A}-\boldsymbol{B}\omega)$ $=f(\omega)f(\omega^5)$, which represents the ordinary complex number $\boldsymbol{A}^2-i\boldsymbol{B}^2$, the \emph{norm product} of $\boldsymbol{A}+\boldsymbol{B}\omega$ or $\boldsymbol{A}-\boldsymbol{B}\omega$ and denote it by $\mathfrak{N}(\boldsymbol{A}+\boldsymbol{B}\omega)=\mathfrak{N}(\boldsymbol{A}-\boldsymbol{B}\omega)$. The norm of $f(\omega)$, on the other hand, is the always positive product $f(\omega)f(\omega^7)=\boldsymbol{N}f(\omega)=\boldsymbol{N}f(\omega^7)$, and the norm of $f(\omega^3)$ is the likewise positive product $f(\omega^3)f(\omega^5)=\boldsymbol{N}f(\omega^3)=\boldsymbol{N}f(\omega^5)$. The product of all four values $f(\omega)f(\omega^3)f(\omega^5)f(\omega^7)$ is the norm of the norm product $=\boldsymbol{N}\mathfrak{N}(\boldsymbol{A}+\boldsymbol{B}\omega)=\boldsymbol{N}(\boldsymbol{A}^2-i\boldsymbol{B}^2)$ and always has a positive real value, an \emph{integer} value if $\boldsymbol{A}$ and $\boldsymbol{B}$ are integers. Since we are looking at these complex numbers from the point of view of ordinary complex number theory rather than that of the real numbers, and since $\omega$ is to be taken not so much as an eighth root of unity as a root of the equation $\omega^2=i$, we will not in general split $\boldsymbol{A}$ and $\boldsymbol{B}$ into their further components unnecessarily, and I distinguish only two cases for the complex number $\boldsymbol{A}+\boldsymbol{B}\omega$: when $\boldsymbol{B}=0$ and when $\boldsymbol{B}$ is nonzero. In the first case the number is monomial and we have $f(\omega)=f(\omega^5)$, $\mathfrak{N}f(\omega)=f(\omega)^2=\boldsymbol{A}^2$; in the second it is binomial and $f(\omega^5)$ is distinct from $f(\omega)$. For some purposes it might be of interest to single out and separate from the rest the cases in which the complex number can be put into the form $a+b\sqrt{2}$ or $a+b\sqrt{-2}$, and in which \Pg{39:254} either $f(\omega)$ agrees with $f(\omega^7)$ and $f(\omega^3)$ with $f(\omega^5)$, or $f(\omega)$ agrees with $f(\omega^3)$ and $f(\omega^5)$ with $f(\omega^7)$; for the present purpose, however, this distinction seems superfluous and would only cause needless complications.

Although the elementary theorems on these complex numbers can be derived from the theory \emph{Dirichlet} gave of binary quadratic forms for ordinary complex numbers, by giving the determinant the particular value $i$,\footnote{Cf.~\emph{Jacobi's} remark on this in vol.~19 of this journal, p.~316.} it still seems to me simpler and more fitting to take a route like the one \emph{Dirichlet} himself took at the beginning of his paper mentioned above (loc. cit., §~2), a route already marked out by \emph{Gauss} for real numbers in his ``Disq. Arithm.'' and indeed even by \emph{Euclid}. We start from the following basic observation. If $\alpha + \beta\omega$ is any given complex number in which $\alpha$ and $\beta$ need not be integers but can take arbitrary rational or irrational values, $k + l\omega$ is an indeterminate complex \emph{integer}, and we form the difference
\[ \alpha + \beta\omega - (k + l\omega) = (\alpha - k) + (\beta - l)\omega = f(\omega), \]
the indeterminate integers $k$ and $l$ can always be chosen so that the product satisfies $f(\omega)f(\omega^3)f(\omega^5)f(\omega^7) < 1$, the sign $<$ excluding equality in every case. If we set $f(\omega)f(\omega^3)\allowbreak f(\omega^5)f(\omega^7) = \varPi$ and denote the analytic modulus of any quantity by prefixing a $\boldsymbol{M}$, we get
\[ \varPi = \boldsymbol{N}[(\alpha - k)^2 - i(\beta - l)^2], \qquad \sqrt{\varPi} = \boldsymbol{M}[(\alpha - k)^2 - i(\beta - l)^2]. \]
Viewing the expression $(\alpha - k)^2 - i(\beta - l)^2$ as the sum of $(\alpha - k)^2$ and $-i(\beta - l)^2$, and noting that $\boldsymbol{M}(\alpha - k)^2 = \boldsymbol{N}(\alpha - k)$ and $\boldsymbol{M}(-i(\beta - l)^2) = \boldsymbol{M}(\beta - l)^2 = \boldsymbol{N}(\beta - l)$, we get by a familiar theorem:
\[ \sqrt{\varPi} \leqq \boldsymbol{N}(\alpha - k) + \boldsymbol{N}(\beta - l). \]
In the two norms $\boldsymbol{N}(\alpha - k)$ and $\boldsymbol{N}(\beta - l)$ we can always choose the integers $k$ and $l$ so as to make either both $< \frac{1}{2}$ or at least one $< \frac{1}{2}$ and the other $= \frac{1}{2}$. The only exception is when $\alpha$ and $\beta$ are both of the form $\pm \frac{1}{2} \pm \frac{1}{2}i$; that is, we can always make $\boldsymbol{N}(\alpha - k) \leqq \frac{1}{2}$ and $\boldsymbol{N}(\beta - l) \leqq \frac{1}{2}$ and need allow both lower signs at once only in the one case just mentioned. Apart from this one case, then, with $k$ and $l$ \Pg{39:255} chosen accordingly, we always have $\sqrt{\varPi} \leqq \boldsymbol{N}(\alpha - k) + \boldsymbol{N}(\beta - l) < \frac{1}{2} + \frac{1}{2} = 1\Sic{283}$, and hence also $\varPi < 1$ (not $\leqq 1$), as claimed. As for the exceptional case, in which $\alpha = \pm\frac{1}{2} \pm \frac{1}{2}i$ and at the same time $\beta = \pm\frac{1}{2}\Sic{284} \pm \frac{1}{2}i$, we can give the number $f(\omega)$ the form $(\frac{1}{2} + \frac{1}{2}i) + \omega(\frac{1}{2} + \frac{1}{2}i) = \frac{1}{2}(1 + i)\pdot(1 + \omega)$ and we get $\varPi = \frac{1}{2}$, so that in this case too $\varPi < 1$.

It follows from this principle that for the quotient of any two given complex integers of the kind under consideration $\frac{\boldsymbol{A} + \boldsymbol{B}\omega}{\boldsymbol{A}' + \boldsymbol{B}'\omega}$ we can always choose a complex \emph{integer} $k + l\omega$ so that the norm of the norm product of the difference $\frac{\boldsymbol{A} + \boldsymbol{B}\omega}{\boldsymbol{A}' + \boldsymbol{B}'\omega} - (k + l\omega)$ is less than one, and so that
\[ \boldsymbol{N}\mathfrak{N}(\boldsymbol{A} + \boldsymbol{B}\omega - (k + l\omega)(\boldsymbol{A}' + \boldsymbol{B}'\omega)) < \boldsymbol{N}\mathfrak{N}(\boldsymbol{A}' + \boldsymbol{B}'\omega). \]
This lets us carry out the familiar operation of finding the greatest common divisor of two numbers for these complex numbers too, in such a way that the sequence of quotients and remainders terminates; and with this operation come all those elementary theorems on the divisibility of numbers by one another and on their representation by products of primes that form the foundation of number theory for real numbers and of the ordinary complex number theory introduced by \emph{Gauss}. With few exceptions, then, everything in the new theory turns out to be completely analogous. For brevity it will suffice to refer once again to the first sections of the paper by \emph{Dirichlet}, so often cited, in vol.~24 of this journal, and to point out only what is peculiar to the theory, first and foremost the complex units.

Among the complex units I mean to include all integers whose norm product is an ordinary unit $\pm 1$, or $\pm i$. Besides the powers of $\omega$, then, we still have to find the other solutions of the equations $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = \pm 1$ and $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = \pm i$. I note that from the solutions of the equation $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = +1$ we get at once those of the other three equations covered by the form $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = i^{\mu}$, by multiplying by a power of $\omega$. For if $f(\omega)$ satisfies the first equation, so that $f(\omega)f(\omega^5) = 1$, then, setting $f'(\omega) = \omega^{-\mu}f(\omega)$, we have
\[ f'(\omega)f'(\omega^5) = \omega^{-\mu}\omega^{-5\mu}f(\omega)f(\omega^5) = \omega^{-6\mu} = \omega^{2\mu} = i^{\mu}; \]
\Pg{39:256} thus $\omega^{-\mu}\Sic{285} f(\omega)$ satisfies the equation $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = i^{\mu}$; and conversely, whenever $f'(\omega)$ satisfies the latter equation, $\omega^{\mu} f'(\omega) = f(\omega)$ is a solution of $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = 1$. So if $f(\omega)$ contains \emph{all} the solutions of that equation, $\omega^{-\mu} f(\omega)$ will give \emph{all} the solutions of $\boldsymbol{A}^2 - i\boldsymbol{B}^2 = i^{\mu}$. \emph{Dirichlet} worked out the general theory of the equation $\boldsymbol{A}^2 - \boldsymbol{D}\boldsymbol{B}^2 = 1$ for an arbitrary ordinary complex number $\boldsymbol{D}$ and singled out the case in which $\boldsymbol{D}$ has a real value or, as it does here, is $i$ times a real number. Following his hints, set $\boldsymbol{A} = \alpha + \beta i$, $\boldsymbol{B} = \gamma + \delta i$, which splits the equation
\[ (\alpha + \beta i)^2 - i(\gamma + \delta i)^2 = 1 \]
into the two
\[ (\mathfrak{a}.)\quad \alpha^2 - \beta^2 + 2\gamma\delta = 1 \quad\mathrm{and}\quad (\mathfrak{b}.)\quad 2\alpha\beta - \gamma^2 + \delta^2 = 0. \]
The second can be written as
\[ 2\alpha\beta = (\gamma + \delta)(\gamma - \delta), \tag*{($\mathfrak{c}$.)} \]
which shows that one of the two factors $\gamma + \delta$ and $\gamma - \delta$ is even, and hence, since the sum and difference of two numbers are always both even or both odd, that the other factor must be even too. If we therefore set $\gamma + \delta = 2k$, $\gamma - \delta = 2h$, we get $\gamma = k + h$, $\delta = k - h$, $2\gamma\delta = 2(k^2 - h^2)$, and ($\mathfrak{c}$.) becomes
\[ \alpha\beta = 2kh. \tag*{($\mathfrak{d}$.)} \]
\emph{First case:} $\beta$ is even $= 2\beta'$; $\alpha\beta' = kh = abcd$, $\alpha = ab$, $\beta' = cd$, $k = ac$, $h = bd$; ($\mathfrak{a}$.) becomes $a^2b^2 - 4c^2d^2 + 2a^2c^2 - 2b^2d^2 = (a^2 - 2d^2)(b^2 + 2c^2) = 1$; now since $b^2 + 2c^2$ divides 1 and is certainly positive, the only possibility is $b^2 + 2c^2 = +1$, so $c = 0$ and $b = \pm 1 = \varepsilon$; moreover, $a^2 - 2d^2 = 1$ holds at the same time. Thus $\beta' = cd = 0$, and so also $\beta = 0$, $k = ac = 0$, $h = \varepsilon d$, $\alpha = \varepsilon a$, $\gamma = \varepsilon d$, $\delta = -\varepsilon d$; consequently, in this case $f(\omega) = \varepsilon(a + \omega(1 - i)d) = \varepsilon(a + d\sqrt{2})$, while $a^2 - 2d^2 = 1$. \emph{Second case:} $\alpha$ is even $= 2\alpha'$; $\alpha'\beta = kh = abcd$, $\alpha' = ab$, $\beta = cd$, $k = ac$, $h = bd$; ($\mathfrak{a}$.) becomes $(2a^2 - d^2)(2b^2 + c^2) = 1$, from which we find, as before, $b = 0$, $c = \pm 1 = \varepsilon$, $d^2 - 2a^2\Sic{286} = -1$, $\alpha = h = 0$, $\beta = \varepsilon d$, $\gamma = \delta = k = \varepsilon a$, $f(\omega) = \varepsilon(di + \omega(1 + i)a) = \varepsilon i(d + a\sqrt{2})$, while $d^2 - 2a^2 = -1$. The simplest solution of the equation $x^2 - 2y^2 = -1$ is $x = 1$, $y = 1$, so all the solutions of $x^2 - 2y^2 = -1$ are contained in $\pm(1 + \sqrt{2})^{2\nu+1}$, with $\nu$ from $-\infty$ to $\infty$, and all the solutions of $x^2 - 2y^2 = +1$ in $\pm(1 + \sqrt{2})^{2\nu}$. Thus the two forms for the values of $f(\omega)$,
\[ \pm(1 + \sqrt{2})^{2\nu} \quad\mathrm{and}\quad \pm i(1 + \sqrt{2})^{2\nu+1}, \]
\Pg{39:257} contain them all and can be combined into $\pm[i(1+\sqrt{2})]^{\nu}$, since $i^{\nu} = \pm 1$ or $= \pm i$ according as $\nu$ is even or odd. Since $i\sqrt{2} = \omega\pdot\omega\sqrt{2} = \omega(1+i)$, we have, in the ordinary form, $f(\omega) = \pm(i+\omega(1+i))^{\nu} = \pm e^{\nu}$, if the simplest complex unit $i+\omega(1+i)$ is denoted here and in what follows by $e$. All complex units are therefore included in the formula
\[
\mathfrak{E}(\omega) = \omega^{\mu} e^{\nu} \left\{\begin{array}{lrl} \mu\ \mathrm{from} & 0 & \ \mathrm{to}\ 7 \\ \nu\ \mathrm{from} & -\infty & \ \mathrm{to}\ \infty \end{array}\right\}, \quad e = i+\omega(1+i) = (1+\omega)^{2}:(1-i). \tag*{(13.)}
\]
Apart from the factor $i$, the number $e$ is the positive value $1+\sqrt{2}$, which differs from 1, and so all its powers differ both from one another and from the powers of $\omega$. The powers of the paired number $e' = i-\omega(1+i)$ give no new complex units; for from $ee' = 1$ it follows that $e' = e^{-1}$, so the positive powers of $e'$ coincide with the negative powers of $e$, and conversely.

After the complex units, the simplest complex numbers are $1+\omega$ and the powers of this number. Note the following about them. 1) The norm product of $1+\omega$ is $(1+\omega)(1-\omega) = 1-i$; the norm of this is 2. 2) $1+\omega$ divides $1+\omega^{\mu}$ for every integer value of $\mu$; if $\mu$ is odd, the quotient is a complex unit. Every power of $\omega$ is $\equiv 1 \;(\mathrm{mod.}\,1+\omega)$. 3) Whenever the powers of $1+\omega$ occur as moduli, they can be replaced by simpler numbers: the even powers $(1+\omega)^{2}$, $(1+\omega)^{4}$, $(1+\omega)^{6}$, $(1+\omega)^{8}$, and so on, by $1\pm i$, $2$, $2\pm 2i$, $4$, and so on, in that order; the odd powers by the products of these numbers with $1+\omega$, so that, for example, $(1+\omega)^{13}\Sic{287}$ is equivalent to $8+8\omega$. 4) All complex integers fall into \emph{odd} numbers and those divisible by $1+\omega$ or a higher power of $1+\omega$; every odd number $\boldsymbol{A}+\boldsymbol{B}\omega$ is $\equiv 1 \;(\mathrm{mod.}\,1+\omega)$, and one of its two numbers $\boldsymbol{A}$, $\boldsymbol{B}$ is odd, the other even, that is, divisible by $1+i$. If $\boldsymbol{A}+\boldsymbol{B}\omega$ is divisible by $1+\omega$ but not by $1+i$, then $\boldsymbol{A}$ and $\boldsymbol{B}$ are both odd; in every other case $\boldsymbol{A}$ and $\boldsymbol{B}$ are both divisible by $1+i$. 5) By multiplying odd numbers by powers of $\omega$ and by the simplest unit $e$, we can always make them satisfy certain conditions on the moduli under discussion here, which will be important later. In $f(\omega) = \boldsymbol{A}+\boldsymbol{B}\omega$, either $\boldsymbol{A}$ is odd and $\boldsymbol{B}$ even or the reverse holds; in the latter case $\omega(\boldsymbol{A}+\boldsymbol{B}\omega) = i\boldsymbol{B}+\omega\boldsymbol{A}$ is a number whose first component is odd and whose \Pg{39:258} coefficient of $\omega$ is even. Thus exactly one of the two numbers $f(\omega)$ and $\omega f(\omega)$ satisfies this condition. By multiplying by $i$ we can further arrange that $\boldsymbol{A} \equiv 1 \;(\mathrm{mod.}\,2)$, that is, that in $\boldsymbol{A} = a + bi$ the number $a$ is odd and $b$ even, and not the other way around; if $\boldsymbol{A}$ already meets this condition, we do not multiply. In this way we find exactly one among the four numbers $f(\omega)$, $\omega f(\omega)$, $if(\omega)$, $i\omega f(\omega)$, a number $\boldsymbol{A} + \boldsymbol{B}\omega$ for which both $\boldsymbol{A} \equiv 1 \;(\mathrm{mod.}\,2)$ and $\boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,1 + i)$. Once this is done, we can impose further conditions with the factors $\pm 1$ and $e$. According as $\boldsymbol{B}$ is divisible by 2 or only by $1 + i$, the number put into the form just described becomes $\equiv 1$ or $\equiv 1 + \omega(1 - i) \;(\mathrm{mod.}\,2)$; in the latter case $if(\omega) \equiv e \;(\mathrm{mod.}\,2)$. So among any four numbers like $f(\omega)$, $\omega f(\omega)$, $if(\omega)$, $i\omega f(\omega)$, there is always exactly one that is either $\equiv 1 \;(\mathrm{mod.}\,2)$ or $\equiv e \;(\mathrm{mod.}\,2)$; which of the two it is depends on the residue of the quotient $\frac{\boldsymbol{B}}{1+i} \;(\mathrm{mod.}\,1 + i)$. The product of two numbers both $\equiv e \;(\mathrm{mod.}\,2)$ is $\equiv 1 \;(\mathrm{mod.}\,2)$; for the product is $\equiv e^2 \;(\mathrm{mod.}\,2)$ and we have $e^2 = -1 + 2\omega(1 + i)i + 2i\pdot\omega^2 \equiv -1 \equiv 1 \;(\mathrm{mod.}\,2)$; so if $f(\omega)$ is not already $\equiv 1 \;(\mathrm{mod.}\,2)$ but is $\equiv e \;(\mathrm{mod.}\,2)$, then certainly $ef(\omega) \equiv 1 \;(\mathrm{mod.}\,2)$. Combining this with what went before, we see that, if $f(\omega)$ denotes any odd number, of the eight numbers
\[ f(\omega),\quad \omega f(\omega),\quad \omega^2 f(\omega),\quad \omega^3 f(\omega),\quad ef(\omega),\quad e\omega f(\omega),\quad e\omega^2 f(\omega),\quad e\omega^3 f(\omega) \]
there is exactly one that is $\equiv 1 \;(\mathrm{mod.}\,2)$, that is, for which $\boldsymbol{A} \equiv 1 \;(\mathrm{mod.}\,2)$ and $\boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,2)$, and for which, therefore, on setting $\boldsymbol{A} = a + bi$, $\boldsymbol{B} = c + di$, $a$ is odd and $b$, $c$, and $d$ are even. Finally, if we use the factor $\pm 1$ to make, as seems most convenient for the application to the theory of residues of eighth powers,
\[ \left\{\begin{array}{l} \boldsymbol{A} \equiv \phantom{-}1 \;\;(\mathrm{mod.}\,2 + 2i) \text{ to hold when } \boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,2 + 2i) \;\;(\mathrm{I.}) \text{ and} \\ \boldsymbol{A} \equiv -1 \;(\mathrm{mod.}\,2 + 2i) \text{ to hold when } \boldsymbol{B} \equiv 2 \;(\mathrm{mod.}\,2 + 2i) \;(\mathrm{II.}), \end{array}\right. \tag*{(14.)} \]
and call a complex number so specified a \emph{primary} number (of the first or second kind, according as I. or II. holds), then among the 16 numbers contained in the two formulas $\omega^\mu f(\omega)$ and $\omega^\mu ef(\omega)$ there is again exactly one primary number. Whether it is of the first or second kind, that is, whether it falls into category (I.) or (II.), depends on whether $\boldsymbol{B}$ is divisible by $2 + 2i$, or only by 2 and not by $(1 + i)^3$, and \Pg{39:259} we no longer have any choice in the matter. The primary numbers covered by (I.) are $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$, those covered by (II.) are $\equiv -1 + 2\omega \equiv 3 + 2\omega \;(\mathrm{mod.}\,2 + 2i)$, and those of both kinds are $\equiv 1 \;(\mathrm{mod.}\,2 + 2\omega)$. Two numbers both of the first kind or both of the second give, when multiplied together, a product of the first kind, for $(3 + 2\omega)^2 \equiv 9 \equiv 1 \;(\mathrm{mod.}\,4)$, and hence certainly $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$. Two primary numbers of different kinds give a product in (II.); a \emph{monomial} number $\boldsymbol{A}$, for which $\boldsymbol{B} = 0$, is plainly primary by the definition given here and belongs to the first kind if it is primary in \emph{Gauss}'s sense, namely $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$. It is important to single out from the numbers associated with an odd number $f(\omega)$ and contained in the form $\omega^{\mu} e^{\nu} f(\omega)$ those that are also primary when $f(\omega)$ is assumed primary. These numbers are covered by the form $e^{2\nu} f(\omega)$, and none of the others is primary; the second part of this claim is evident from what went before. To see that the first is right, it plainly suffices to check whether $e^2$, and hence every power of $e^2$, is primary. It is indeed: for $e^2 = -3 + (2 + 2i)i\omega$ is not only primary but also belongs to category (I.), so that the numbers $e^{2\nu} f(\omega)$ are primary and of the same kind as $f(\omega)$. A primary number thus stays primary if multiplied by complex units equal to even powers of $e = i + (1 + i)\omega$. This does not hold for other complex units; moreover, no such multiplication can turn a primary number of one kind into one of the other. 6) If for a moment we let $f(\omega)$ stand for all primary numbers, then by what we have just seen every odd number is included in one of the two forms $\omega^{\mu} f(\omega)$, $\omega^{\mu} e f(\omega)$, which actually make 16 different forms. Several conclusions can be drawn from this. Taking the norm product of these forms, and using $ee' = 1$ and $\omega^{\mu} \omega^{5\mu} = (-i)^{\mu}$, we get $(-i)^{\mu} f(\omega) f(\omega^5) = (-i)^{\mu} (\boldsymbol{A}^2 - i\boldsymbol{B}^2)$. Now $f(\omega)$ is assumed primary, and so in any case $\boldsymbol{A} \equiv 1 \;(\mathrm{mod.}\,2)$, $\boldsymbol{B} \equiv 0 \;(\mathrm{mod.}\,2)$; we thus have $\boldsymbol{A}^2 - i\boldsymbol{B}^2 \equiv 1 \;(\mathrm{mod.}\,4)$, and the expression above becomes $\equiv (-i)^{\mu} \;(\mathrm{mod.}\,4)$. We can see from this that different forms of the number correspond to different forms of the norm product and conversely, that a number can be primary only if its norm product is also primary in the ordinary sense, that there is no number whose norm product \Pg{39:260} is $\equiv 3 + 2i\;(\mathrm{mod.}\,4)$, that a number whose norm product is primary and hence (since the other case has just been ruled out) $\equiv 1\;(\mathrm{mod.}\,4)$ can be of the forms $\pm f(\omega)$ or $\pm ef(\omega)$ only, and so on. The square of any odd number is included in the forms $i^{\mu} + 4\boldsymbol{L}$ or $i^{\mu} e^{2} + 4\boldsymbol{L}$, which, since $e^{2} \equiv 1\;(\mathrm{mod.}\,2 + 2i)$, can be combined into $i^{\mu} + (2 + 2i)\boldsymbol{L}$. The fourth power is included in $(-1)^{\mu} + 8\boldsymbol{L}$ or $(-1)^{\mu} e^{4} + 8\boldsymbol{L}$, together in $(-1)^{\mu} + (4 + 4i)\boldsymbol{L}$, and the eighth power is always of the form $1 + (8 + 8i)\boldsymbol{L}$, and so on.

In turning now to the odd complex \emph{primes}, I take the point of view adopted above and start not from the decomposition of the real primes, but from that of the ordinary complex primes, which makes the argument much simpler. Let $m$ be such a prime, and let $m = (\boldsymbol{A} + \boldsymbol{B}\omega)(\boldsymbol{C} + \boldsymbol{D}\omega)$ if possible, with neither factor a complex unit. We can assume that $m$ is primary, since decomposing units only brings us back to the units we have already dealt with in full. Then $\boldsymbol{A} + \boldsymbol{B}\omega$ and $\boldsymbol{C} + \boldsymbol{D}\omega$ may likewise both be assumed primary. $\boldsymbol{A}$ and $\boldsymbol{B}$ can have no common factor, for since $m$ is prime, such a factor could only be $m$ itself, and $\boldsymbol{C} + \boldsymbol{D}\omega$ would then reduce to a complex unit; neither can $\boldsymbol{C}$ and $\boldsymbol{D}$ have a common factor. The equation before us splits into $\boldsymbol{A}\boldsymbol{C} + \boldsymbol{B}\boldsymbol{D}i = m$ and $\boldsymbol{A}\boldsymbol{D} + \boldsymbol{B}\boldsymbol{C} = 0$; writing the latter as $\boldsymbol{A}\boldsymbol{D} = -\boldsymbol{B}\boldsymbol{C}$, we see, since $\boldsymbol{A}$ is relatively prime to $\boldsymbol{B}$ and $\boldsymbol{D}$ to $\boldsymbol{C}$, that the only possibilities are either $\boldsymbol{C} = \pm\boldsymbol{A}$ and then $\boldsymbol{D} = \mp\boldsymbol{B}$, or $\boldsymbol{C} = \pm i\boldsymbol{A}$ and then $\boldsymbol{D} = \mp i\boldsymbol{B}$. The second assumption is inadmissible because $\boldsymbol{A}$ and $\boldsymbol{C}$ could not then both be $\equiv 1\;(\mathrm{mod.}\,2)$, and in the first only the upper signs can hold, for otherwise $\boldsymbol{A} + \boldsymbol{B}\omega$ and $\boldsymbol{C} + \boldsymbol{D}\omega$ again could not both be primary. The second factor $\boldsymbol{C} + \boldsymbol{D}\omega = \boldsymbol{A} - \boldsymbol{B}\omega$ is therefore the number paired with the first, $\boldsymbol{A} + \boldsymbol{B}\omega$, and $m = \boldsymbol{A}^{2} - i\boldsymbol{B}^{2}$, so that we need only investigate which primes $m$ can be put into this form and thus taken as norm products of other numbers $\boldsymbol{A} + \boldsymbol{B}\omega$. All primary primes $m$ fall from this point of view into two classes, according as they are $\equiv 1$ or $\equiv 3 + 2i\;(\mathrm{mod.}\,4)$, the same division that also plays a part with biquadratic residues and was first laid down by \emph{Gauss}. We have already \Pg{39:261} shown above that the numbers in the second class cannot serve as norm products; it remains only to prove that those in the first class actually have this property. If $m \equiv 1 \;(\mathrm{mod.}\,4)$, then $\boldsymbol{N}(m) = p \equiv 1 \;(\mathrm{mod.}\,8)$. If we set $p - 1 = 8\lambda$, as in the preceding section, and again let $g$ denote a primitive root $(\mathrm{mod.}\,m)$ satisfying the condition $g^{2\lambda} \equiv i \;(\mathrm{mod.}\,m)$, then $g^{2\lambda} - i = (g^{\lambda} + \omega)(g^{\lambda} - \omega)$ is divisible by $m$. The two factors $g^{\lambda} + \omega$ and $g^{\lambda} - \omega$ can have no common divisor other than one that divides their difference $2\omega$ and so is a power of $1 + \omega$. Moreover, $m$ cannot divide either factor, since it would then have to divide $\pm 1$, the coefficient of $\omega$. The only possibility left, then, is that $m$ splits into a product of two complex factors, one dividing $g^{\lambda} + \omega$ and the other $g^{\lambda} - \omega$, neither of them a complex unit. By the foregoing, we can always carry out this decomposition in the form $m = (\boldsymbol{A} + \boldsymbol{B}\omega)(\boldsymbol{A} - \boldsymbol{B}\omega) = m_1 m_5$, and only in this form if $\boldsymbol{A} + \boldsymbol{B}\omega$ is assumed primary. We can further assume that $m_1$ divides $g^{\lambda} - \omega$ and $m_5$ divides $g^{\lambda} + \omega$, so that $g^{\lambda} \equiv \omega \;(\mathrm{mod.}\,m_1)$ and $g^{\lambda} \equiv \omega^5 \;(\mathrm{mod.}\,m_5)$. Once the decomposition $m = m_1 m_5$ has been carried out in any way, all primes with norm product $m$, and indeed all primes dividing $m$, are given by multiplying $m_1$ or $m_5$ by units. If we set $f(\omega) = \varepsilon m_1$, where $\varepsilon$ is a unit, and require $\mathfrak{N} f(\omega) = f(\omega) f(\omega^5) = m$, then, since we already have $\mathfrak{N}(m_1) = m_1 m_5 = m$, we must have $\mathfrak{N}(\varepsilon) = 1$; and as we found above, the only units that satisfy this condition are of the form $\varepsilon = \pm e^{\nu}$, where $e = i + (1 + i)\omega$; so, for example, $i m_1$ is not a value of $f(\omega)$, much less $\omega m_1$. All numbers whose norm product is $= m$ and which are associated with $m_1$ are therefore included in the form $\pm e^{\nu} m_1$; likewise all values associated with $m_5$ that satisfy the condition $\mathfrak{N} f(\omega) = m$ are included in the form $f(\omega) = \pm e^{\nu} m_5$. Among all of these the \emph{primary} ones are $f(\omega) = e^{2\nu} m_1$ on the one side and $f(\omega) = e^{2\nu} m_5$ on the other, provided $m_1$ and $m_5$ themselves are assumed primary.

This already contains the whole elementary theory of primes; for if we add that a composite number also gives a composite norm product, that every number composite in the ordinary sense must count as composite in this theory too, and further that no composite number can serve as the norm product of a binomial prime, it is clear that, apart from complex units that may be attached as factors and do not change the character \Pg{39:262} of a prime, there are no primes other than the following two kinds:

1) The ordinary primes $m \equiv 3 + 2i \;(\mathrm{mod.}\,4)$, whose norm $p \equiv 5 \;(\mathrm{mod.}\,8)$, such as $-1 \pm 2i$ with norm 5, $3 \pm 2i$ with norm 13, and so on, which must also count as primes in this theory. They are also the only ordinary numbers that count as (monomial) primes here; in particular, the ordinary \emph{real} primes must all count as composite, without exception.

2) The primes arising from the decomposition of the ordinary primes $m \equiv 1 \;(\mathrm{mod.}\,4)$, whose norm $p \equiv 1 \;(\mathrm{mod.}\,8)$. These are the binomial primes, and each $m = m_1 m_5$ gives two of them, $m_1$ and $m_5$, which are paired with one another. These also include the primes arising from the decompositions $a^2 + 2b^2 = (a + b(1 + i)\omega)(a - b(1 + i)\omega)$ and $a^2 - 2b^2 = (a + b(1 - i)\omega)(a - b(1 - i)\omega)$ of real primes that, apart from the sign $\pm$, are $\equiv 3$ and $\equiv 7 \;(\mathrm{mod.}\,8)$, respectively, and whose norms are their squares and so are certainly $\equiv 1 \;(\mathrm{mod.}\,8)$. But it would be superfluous to put primes of this kind into a separate group; on the contrary, as I noted above, for simplicity and clarity in all later investigations we had better consider them together with the others included here under 2), and distinguish only the monomial from the binomial primes.

The theory of power residues for numbers made up of eighth roots of unity is entirely analogous to the same theory for the earlier complex numbers. Here, too, if $f(\omega)$ is an odd prime and $p$ denotes the norm of its norm product, in analogy with \emph{Fermat}'s theorem we have $\boldsymbol{F}(\omega)^{p-1} \equiv 1 \;(\mathrm{mod.}\,f(\omega))$ for every integer $\boldsymbol{F}(\omega)$ not divisible by $f(\omega)$. The exponent $p - 1$ is divisible by 8 in every case, and so the difference $\boldsymbol{F}(\omega)^{p-1} - 1 = \boldsymbol{F}(\omega)^{8\lambda} - 1$ splits into 8 factors, each of the form $\boldsymbol{F}(\omega)^{\lambda} - \omega^{\mu}$, where $\mu$ takes the values 0, 1, 2 \EISdots{4} 7. In each case one and only one of these factors is divisible by $f(\omega)$, and according to the value of $\mu$ that satisfies the congruence $\boldsymbol{F}(\omega)^{\lambda} \equiv \omega^{\mu} \;(\mathrm{mod.}\,f(\omega))$, all values of $\boldsymbol{F}(\omega)$ for a given odd prime $f(\omega)$, and all odd primes $f(\omega)$ not dividing a given $\boldsymbol{F}(\omega)$, fall into eight classes. The first of these, for which $\boldsymbol{F}(\omega)^{\lambda} \equiv 1 \;(\mathrm{mod.}\,f(\omega))$, contains on the one hand the residues of eighth powers $(\mathrm{mod.}\,f(\omega))$ and on the other all the odd \Pg{39:263} primes $f(\omega)$ modulo which a given number $\boldsymbol{F}(\omega)$ is a residue of eighth powers. The uniquely determined power of $\omega$ that occurs in the congruence $\boldsymbol{F}(\omega)^{\lambda} \equiv \omega^{\mu}\;(\mathrm{mod.}\,f(\omega))$ for a given $\boldsymbol{F}(\omega)$ and $f(\omega)$ can be denoted by $\EISleg{\boldsymbol{F}(\omega)}{f(\omega)}_{8}$, or, when there is no risk of ambiguity, simply by $\EISleg{\boldsymbol{F}(\omega)}{f(\omega)}$; and the meaning of this symbol can be extended to the case of a composite denominator on the model of the fruitful generalization first introduced by \emph{Jacobi}\footnote{Monatsberichte der Berl. Akademie for Oct. 1837.} for the \emph{Legendre} symbols, by taking $\EISleg{\boldsymbol{F}(\omega)}{f(\omega)f'(\omega)\EISdots{4}}_{8}$ to mean the product $\EISleg{\boldsymbol{F}(\omega)}{f(\omega)}_{8}\EISleg{\boldsymbol{F}(\omega)}{f'(\omega)}_{8}\EISdots{4}$.

This is about all of the elementary theory of the complex numbers under consideration that we shall need in what follows, and it seems needless to go into it in more detail. It goes without saying that at the present stage of the science, and especially in view of the latest number-theoretic work of \emph{Dirichlet} and \emph{Kummer}, the developments so far in this section cannot be claimed as anything new; I have given them only to keep the account connected. I have reason to suppose, by the way, that \emph{Kummer,} starting from the same principle of the algorithm for finding the greatest common divisor, likewise derived the elementary theory not just of numbers made up of 8th roots of unity, but of those made up of 5th roots as well. But the principle used here is unlikely to reach much further, since it depends essentially on being able to make the product of all the values of the complex number $< 1$ while its elements run through arithmetic progressions with common difference 1. A note by another author in the Paris ``Comptes rendus'' must accordingly be corrected: it credits this principle with the widest and wholly unrestricted applicability to complex numbers of every possible kind.

\Sec{§~9.}{§ 9}

Returning to the investigation broken off at the end of §~7, I now look more closely at the \Pg{39:264} complex integers $u - 2i\omega$ and $u + 2i\omega$ that occur there. Decompose $m$ into its two paired prime factors $m = m_1 m_5$, as is always possible by the above (§~8) for an ordinary complex prime $m \equiv 1 \;(\mathrm{mod.}\,2 + 2i)$ whose norm $p \equiv 1 \;(\mathrm{mod.}\,8)$, and take these two paired factors in the order that makes the congruences
\[ g^\lambda \equiv \omega \;(\mathrm{mod.}\,m_1) \quad \mathrm{and} \quad g^\lambda \equiv \omega^5 \equiv -\omega \;(\mathrm{mod.}\,m_5) \tag*{(15.)} \]
hold. Once a particular primitive root $g$ has been chosen, these congruences completely determine the two factors $m_1$ and $m_5$, apart from units of the form $\pm e^\nu$ that may be attached; exchanging $m_1$ with $m_5$ would require choosing a new value of $g$. Further, $m_1$ and $m_5$ are assumed primary and so, if we are to keep this condition, may be multiplied only by $e^{2\nu}$ and $e^{-2\nu}$, respectively. Combining congruences (11.) in §~7 with those in (15.), we see that $u - 2i\omega$ is divisible by $m_5$ but not by $m_1$, and $u + 2i\omega$ by $m_1$ but not by $m_5$. We can therefore set $u - 2i\omega = hm_5^\alpha$ and $u + 2i\omega = h'm_1^\alpha$, where $h$ and $h'$ are paired numbers that have no further common divisor with $m$. The product $(u - 2i\omega)(u + 2i\omega)$ thus takes the form $hh'm_5^\alpha m_1^\alpha = hh'm^\alpha$, and since by equation (10.) in §~7 the same product can be put into the form $mv^2$,\footnote{So, incidentally, $u$ and $v$ give a solution of the indeterminate equation $u^2 - mv^2 = -4i$.} $hh'm^{\alpha-1} = v^2$ must be a perfect square and $\alpha - 1$ must therefore be even, since by assumption $hh'$ is relatively prime to $m$. It follows that $u - 2i\omega$ and $u + 2i\omega$ contain the prime divisors $m_5$ and $m_1$, respectively, to an odd power, so the complex integers we are investigating take the following form: $u - 2i\omega = hm_5^{2\beta+1}$, $u + 2i\omega = h'm_1^{2\beta+1}$, where $h$ and $h'$, as noted, have no factor in common with $m$, neither $m_1$ nor $m_5$.

To see now how these same numbers contain their odd prime divisors \emph{other than} $m_1$ and $m_5$ (at least as far as we need to know here), I use the following reduction method, which rests on the theorems in §~4 and seems worth noting for the whole theory of the division of the lemniscate. Let $\boldsymbol{F}(k;\, \omega)$ be any polynomial with integer coefficients in the quantities (1.) and \Pg{39:265} in $\omega$ that satisfies $\boldsymbol{F}(gk) = \omega\boldsymbol{F}(k)$ for both values of $\omega$ given by $\omega^2 = i$. Every such function is a cyclic expression of the 8th order, and for its 8th power we have $\boldsymbol{F}(k)^8 =$ an integer made up of 8th roots of unity. By §~4, if $n$ is any ordinary primary prime other than $m$ and $\boldsymbol{N}(n) = q$ denotes its norm, we have:
\[
\left\{\begin{array}{lcl}
\boldsymbol{F}(k; \omega)^q & = & \boldsymbol{F}(nk; \omega^q) + n\boldsymbol{T}(k; \omega), \\
\boldsymbol{F}(k; \omega)^{q^2} & = & \boldsymbol{F}(n^2k; \omega^{q^2}) + n\boldsymbol{T}(k; \omega).
\end{array}\right. \tag*{(16.)}
\]

If $q \equiv 1 \;(\mathrm{mod.}\,8)$, then $\omega^q$ becomes $\omega$, so that $\boldsymbol{F}(nk; \omega^q)$ becomes $\boldsymbol{F}(nk; \omega) = \boldsymbol{F}(nk)$; if, on the other hand, $q \equiv 5 \;(\mathrm{mod.}\,8)$, and we have $q^2 \equiv 1 \;(\mathrm{mod.}\,8)$ only after squaring, we can at least write $\boldsymbol{F}(n^2k)$ instead of $\boldsymbol{F}(n^2k; \omega^{q^2})$ in the second equation. Moreover, since $\boldsymbol{F}(n^2k)$ and $\boldsymbol{F}(nk)$ by assumption differ from $\boldsymbol{F}(k)$ only by a factor that is a power of $\omega$, in both cases we can find an equation whose first term on the right contains exactly the same quantity $\boldsymbol{F}(k)$ that on the left is raised to the power $q$ in one case and $q^2$ in the other. To combine the formulas for the two cases $n \equiv 1$ and $n \equiv 3 + 2i \;(\mathrm{mod.}\,4)$ conveniently, let us drop the meaning assigned to $n$ so far and use $n$ instead for the norm product of a primary prime $h$ made up of 8th roots of unity. Then, by the investigation of complex primes in the preceding section, $n$ is either itself an ordinary prime $\equiv 1 \;(\mathrm{mod.}\,4)$ or the square of one $\equiv 3 + 2i \;(\mathrm{mod.}\,4)$, according as $h$ is taken to be binomial or monomial. In the first case $h$ is a divisor of $n$ and $n = hh'$; in the second $h$ itself coincides with what $n$ meant before. Thus we see that, whether $h$ is taken to be binomial or monomial, there is always an equation of the form
\[
\boldsymbol{F}(k; \omega)^{\boldsymbol{N}(n)} = \omega^\nu\boldsymbol{F}(k; \omega) + h\boldsymbol{T}(k; \omega) \quad \textnormal{or\ more briefly} \quad \boldsymbol{F}^q = \omega^\nu\boldsymbol{F} + h\boldsymbol{T}, \tag*{(17.)}
\]
in which $n = \mathfrak{N}(h)$, $q = \boldsymbol{N}(n)$; $\omega^\nu$ comes from $\boldsymbol{F}(nk) = \omega^\nu\boldsymbol{F}(k)$, so $\nu$ denotes the exponent that satisfies the congruence $n \equiv g^\nu \;(\mathrm{mod.}\,m)$ or, equivalently, $n \equiv g^\nu \;(\mathrm{mod.}\,m_1)$, and since from this together with (15.) we have $n^\lambda \equiv g^{\lambda\nu} \equiv \omega^\nu \;(\mathrm{mod.}\,m_1)$, $\omega^\nu$ can be replaced by $\EISleg{n}{m_1}_8$. For a binomial value of $h$, equation (17.) follows from the first in (16.) if we put $hh'$ there in place of $n$ and then write $\boldsymbol{T}(k)$ in place of $h'\boldsymbol{T}(k)$; for a monomial value of $h$ it coincides with the second in (16.). In the latter case, since then $\boldsymbol{N}(h) \equiv 5 \;(\mathrm{mod.}\,8)$, the first in (16.) gives: \Pg{39:266}
\[ \boldsymbol{F}(k;\, \omega)^{\boldsymbol{N}(h)} = \omega^{5\varrho} \boldsymbol{F}(k;\, \omega^5) + h\boldsymbol{T}(k;\, \omega) = \omega^{5\varrho} \boldsymbol{F}' + h\boldsymbol{T}, \tag*{(18.)} \]
which holds only for a monomial primary prime $h$; $\varrho$ satisfies the congruence $h \equiv g^{\varrho} \;(\mathrm{mod.}\,m)$ and hence also the congruence $h \equiv g^{\varrho} \;(\mathrm{mod.}\,m_1)$, and since $h^{\lambda} \equiv g^{\lambda\varrho} \equiv \omega^{\varrho} \;(\mathrm{mod.}\,m_1)$ follows from this, $\omega^{5\varrho}$ can be replaced by $\EISleg{h}{m_1}_8^5$. Equation (17.), which will later play a part in the arithmetical applications in the form
\[ \boldsymbol{F}^q = \EISleg{n}{m_1}\pdot \boldsymbol{F} + h\boldsymbol{T} \tag*{(17'.)} \]
together with (18.) in the form
\[ \boldsymbol{F}^{\boldsymbol{N}(h)} = \EISleg{h}{m_1}^5\pdot \boldsymbol{F}' + h\boldsymbol{T}, \tag*{(18'.)} \]
I use for the present purpose the other way around: not to express the $q$th power $\boldsymbol{F}^q$ in terms of the first power $\boldsymbol{F}$, but the first power $\boldsymbol{F}$ in terms of the rest of the equation. I therefore put it in the following form:
\[ \boldsymbol{F}(k) = \omega^{-\nu} \boldsymbol{F}(k)^q - h\pdot\omega^{-\nu} \boldsymbol{T}(k); \tag*{(19.)} \]
and for the moment I apply it only to the case in which $h$ is a prime divisor of the integer $\boldsymbol{F}(k)^8$. Writing the power $\boldsymbol{F}(k)^q$ as $\boldsymbol{F}(k)^8\pdot \boldsymbol{F}(k)^{q-8}$, we see that in this case, since $q > 8$ and $q - 8$ is thus a positive exponent, the whole right-hand side is \emph{$h$ times} a polynomial with integer coefficients in the roots of the equations $\boldsymbol{W} = 0$ and $\omega^2 = i$; namely, if $\boldsymbol{F}(k)^8 = hl$, then $\boldsymbol{F} = h\pdot\{\omega^{-\nu} l \boldsymbol{F}^{q-8} - \omega^{-\nu} \boldsymbol{T}\}$. This holds for all $p - 1$ values of $k$ and both values of $\omega$. If then we set $\boldsymbol{F}(k) = h\boldsymbol{F}_1(k)$, where $\boldsymbol{F}_1(k)$ denotes the function in the braces $\{\ \}$, we have likewise $\boldsymbol{F}(gk) = h\boldsymbol{F}_1(gk)$, since $h$, like $\boldsymbol{F}(k)^8$, is independent of $k$; and from the assumption $\boldsymbol{F}(gk) = \omega \boldsymbol{F}(k)$ it follows that $\boldsymbol{F}_1(k)$ also satisfies the analogous relation $\boldsymbol{F}_1(gk) = \omega \boldsymbol{F}_1(k)$ and thus, like $\boldsymbol{F}(k)$, is a cyclic function of the 8th order. If $\omega$ is exchanged for $\omega^5$, $h$ goes over into its paired number $h'$, which, by the way, coincides with it if $h$ is monomial, and we get
\[ \boldsymbol{F}(k;\, \omega^5) = h' \boldsymbol{F}_1(k;\, \omega^5), \quad \boldsymbol{F}_1(gk;\, \omega^5) = \omega^5 \boldsymbol{F}_1(k;\, \omega^5). \]

``Thus if $\boldsymbol{F}(k)$ denotes any \emph{polynomial with integer coefficients} in the roots of the equations $\boldsymbol{W} = 0$ and $\omega^2 = i$ that satisfies the relation $\boldsymbol{F}(gk)$ $= \omega \boldsymbol{F}(k)$, and $h$ denotes one of the prime divisors of the integer $\boldsymbol{F}(k)^8$ other than $m_1$, $m_5$, and $1 + \omega$, the first power $\boldsymbol{F}(k)$ can be put into the form $h\boldsymbol{F}_1(k)$, where $\boldsymbol{F}_1(k)$ also has all the properties assumed for \Pg{39:267} $\boldsymbol{F}(k)$. Hence $\boldsymbol{F}_1(k)^8$ is again equal to an integer, and $\boldsymbol{F}(k)^8$ is divisible not just by $h$, but by $h^8$.''

Instead of (19.) we could have based this reduction of $\boldsymbol{F}(k)$ on a more general equation in which $q$ is replaced by an arbitrary power of $q$, and which follows just as easily from the principles of §~4. Repeating the same procedure by which we extracted the prime factor $h$ and reduced $\boldsymbol{F}(k)$ to the new cyclic function $\boldsymbol{F}_1(k)$ lets us remove in succession all the odd prime factors dividing $\boldsymbol{F}(k)^8$ except $m_1$ and $m_5$. In this way we can at last reduce $\boldsymbol{F}(k)$ to a new cyclic function whose eighth power has no prime factors left except $1 + \omega$, $m_1$, and $m_5$. For let $h_1$ be any prime factor of the integer $\boldsymbol{F}_1(k)^8$ (other than $m_1$, $m_5$, and $1 + \omega$, as we always tacitly assume); it makes no difference whether it coincides with $h$ or not. By the above we can again put $\boldsymbol{F}_1(k)$ into the form $h_1\boldsymbol{F}_2(k)$, where $\boldsymbol{F}_2(k)$ in turn meets all the conditions for a cyclic function of the 8th order (a polynomial with integer coefficients), and we already have $\boldsymbol{F}(k) = hh_1\boldsymbol{F}_2(k)$. If further $h_2$ is a prime factor of the integer $\boldsymbol{F}_2(k)^8$, we get by repeating the procedure $\boldsymbol{F}_2(k) = h_2\boldsymbol{F}_3(k)$, which gives $\boldsymbol{F}(k) = hh_1h_2\boldsymbol{F}_3(k)$, and so on. Since every integer, and so also the value of $\boldsymbol{F}(k)^8$, can, apart from complex units, contain only a \emph{finite} number of prime factors, whether equal or unequal, we must eventually reach a function in the sequence of cyclic functions
\[ \boldsymbol{F}(k),\quad \boldsymbol{F}_1(k),\quad \boldsymbol{F}_2(k),\quad \boldsymbol{F}_3(k),\ \EISdots{4} \]
whose 8th power contains no odd prime divisors other than $m_1$ and $m_5$. The procedure ends with this last cyclic function, which I shall denote by $\boldsymbol{G}(k)$. We then have $\boldsymbol{F}(k) = hh_1h_2\EISdots{4}\boldsymbol{G}(k) = f(\omega)\pdot\boldsymbol{G}(k)$, $\boldsymbol{F}(k)^8 = f(\omega)^8\boldsymbol{G}(k)^8$. $\boldsymbol{G}(k)$ is a polynomial with integer coefficients in the quantities so often mentioned, satisfying the condition $\boldsymbol{G}(gk) = \omega\boldsymbol{G}(k)$, and, most important, it is such that $\boldsymbol{G}(k)^8$ is an integer divisible by \emph{no} odd prime factor other than $m_1$ and $m_5$, so that it can contain only powers of $1 + \omega$, $m_1$, and $m_5$, with only complex units besides. The only exception would be the one case in which $\boldsymbol{F}(k)^8 = 0$, and hence also $\boldsymbol{F}(k) = 0$; for since zero is divisible by any integer, and thus, if one may put it this way, by \emph{infinitely many} primes, in this case we would \Pg{39:268} never reach an end in the reduction procedure, which would in any event be altogether illusory, and each succeeding cyclic function would have the value zero, like the first. We see from this how important it is not only to make sure each time before beginning the procedure that this exceptional case does not occur, but also, as noted earlier, to establish in the first place that there is even one nonzero cyclic expression of the eighth order, to use as a starting point and to compare with all other functions of the same kind. If there is \emph{one} such nonzero expression (and the function $\boldsymbol{S}(k)$ (6.) has shown us there is), there is also always one whose eighth power has an integer value relatively prime to any given odd number not divisible by $m_1$ or $m_5$.

As a corollary of this repeated reduction method, the 8th power of any cyclic function of the 8th order (by which I always mean a polynomial with integer coefficients satisfying the condition $\boldsymbol{F}(gk) = \omega\boldsymbol{F}(k)$) can contain any odd prime essentially different from $m_1$ and $m_5$, that is, differing from them by more than a complex unit, only to a power whose exponent is divisible by 8. Thus, if $\boldsymbol{F}(k)$ is written in the form $\boldsymbol{F}(k) = \sqrt[8]{(\boldsymbol{F}(k)^8)}$, all these primes can be taken out from under the radical sign. We shall soon see that the same holds for the prime $1 + \omega$ and for the complex units, and hence that the necessary radical sign in the value of the cyclic function contains only powers of $m_1$ and $m_5$.

Applying this reduction specifically to our function $\boldsymbol{S}(k)$ together with its paired function $\boldsymbol{S}'(k)$, from which the numbers $u \mp 2i\omega$ arose, and putting the results together with the earlier ones, we find the following:

1) $\boldsymbol{S}(k)$ can be put into the form $\boldsymbol{S}(k) = f(\omega)\boldsymbol{G}(k)$ and at the same time $\boldsymbol{S}'(k)$ into the form $\boldsymbol{S}'(k) = f(\omega^5)\boldsymbol{G}'(k)$, where $f(\omega)$ and $f(\omega^5)$ are two paired complex \emph{integers}, and $\boldsymbol{G}(k)$ is a new cyclic function of the 8th order, simpler than $\boldsymbol{S}(k)$ in that its 8th power contains only the three prime factors $1 + \omega$, $m_1$, and $m_5$; $\boldsymbol{G}'(k)$ follows from $\boldsymbol{G}(k)$, just as $\boldsymbol{S}'(k)$ does from $\boldsymbol{S}(k)$, by exchanging $\omega^5$ with $\omega$.

2) The expressions $\boldsymbol{S}^2\boldsymbol{P}^3 = m(u - 2i\omega)$, $\boldsymbol{S}'^2\boldsymbol{P}^3 = m(u + 2i\omega)$, and $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = mv$ become $f(\omega)^2\boldsymbol{G}^2\boldsymbol{P}^3$, $f(\omega^5)^2\boldsymbol{G}'^2\boldsymbol{P}^3$, and $f(\omega)f(\omega^5)\boldsymbol{G}\boldsymbol{G}'\boldsymbol{P}$, respectively; and \Pg{39:269} the new expressions $\boldsymbol{G}^2\boldsymbol{P}^3$, $\boldsymbol{G}'^2\boldsymbol{P}^3$, $\boldsymbol{G}\boldsymbol{G}'\boldsymbol{P}$ are likewise integers that contain no prime factors besides the three above. This last fact follows first for the eighth powers of these numbers from what we assumed about $\boldsymbol{G}^8$ and $\boldsymbol{G}'^8$ in this respect and from the equation $\boldsymbol{P}^4 = m$, and then for the numbers themselves, since they cannot have prime factors other than those dividing their eighth powers.

3) The integers $u \mp 2i\omega$ can be divided by a perfect square in such a way that the quotient remains divisible only by $1 + \omega$, $m_1$, or $m_5$; and since we already saw at the beginning of this section that $u - 2i\omega$ contains only $m_5$, not $m_1$, and $u + 2i\omega$ only $m_1$, not $m_5$, and that both contain the prime factor occurring in them to an \emph{odd} power, we can for the time being put
\[ u - 2i\omega = h^2\pdot\varepsilon\pdot(1 + \omega)^\alpha\pdot m_5, \qquad u + 2i\omega = h'^2\pdot\varepsilon'\pdot(1 - \omega)^\alpha\pdot m_1. \tag*{(20.)} \]
Any further power of $m_5$ or $m_1$ that may occur with an even exponent is to be understood as already included in the squares $h^2$ and $h'^2$, respectively. Since these paired square factors $h^2\Sic{288}$ and $h'^2$ are subject to no restriction, we can further reduce $\alpha$, the exponent of $1 + \omega$ (or $1 - \omega$), to one of the two values 0 or 1; for if we set $\alpha = 2\beta + \alpha'$, where $0 \leqq \alpha' < 2$, we can combine the even power $(1 + \omega)^{2\beta}$ with $h^2$ into a single square factor. We shall see below that $\alpha = 2$, so it can be reduced to 0. For a similar reason we may take the complex unit $\varepsilon$ only from the following four units
\[ 1, \quad \omega, \quad e, \quad \omega e, \]
and then take $\varepsilon'$ from their paired units
\[ 1, \quad \omega^5, \quad e^{-1}, \quad \omega^5e^{-1}, \]
since every other unit differs from these only by a square factor, which can likewise be combined with $h^2$ or $h'^2$, as appropriate. The value of $v$ is now determined by the equation $v^2 = (hh')^2\varepsilon\varepsilon'(1 - i)^\alpha$.

4) With the forms above in (20.) and with $m_1m_5$ in place of $m$, we thus get
\[ \boldsymbol{S}^2\boldsymbol{P}^3 = h^2\pdot\varepsilon\pdot(1 + \omega)^\alpha\pdot m_1m_5^2, \qquad \boldsymbol{S}'^2\boldsymbol{P}^3 = h'^2\pdot\varepsilon'\pdot(1 - \omega)^\alpha\pdot m_1^2m_5. \tag*{(21.)} \]
Raising to the fourth power and dividing by $\boldsymbol{P}^{12} = m^3 = m_1^3m_5^3$ gives
\[ \boldsymbol{S}^8 = h^8\pdot\varepsilon^4\pdot(1 + \omega)^{4\alpha}\pdot m_1m_5^5, \qquad \boldsymbol{S}'^8 = h'^8\pdot\varepsilon'^4\pdot(1 - \omega)^{4\alpha}\pdot m_1^5m_5. \tag*{(22.)} \]

\par\Needspace{5\baselineskip}%
\Pg{39:270}%
\Keep\Sec{§~10.}{§ 10}

The most important thing still to do is to find the exponent $\alpha$ of $1 + \omega$ and the complex units $\varepsilon$, $\varepsilon'$. We have at least narrowed these down enough that only a few cases remain to choose from. There are also a few other uncertainties here to clear up. For example, we have to settle the uncertain value of $v$ in the quantity $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = mv$, whose square, but not whose first power, can be derived unambiguously from the values of $\boldsymbol{S}^2\boldsymbol{P}^3$ and $\boldsymbol{S}'^2\boldsymbol{P}^3$ if these are known.

To determine a complex unit and settle an uncertain sign there is no way here other than by a congruence with a power of $1 + \omega$ as modulus. To settle the outstanding questions, then, we must investigate: 1) What is the highest power of $1 + \omega$ that divides the integers we find for $\boldsymbol{S}^2\boldsymbol{P}^3$, $\boldsymbol{S}'^2\boldsymbol{P}^3$, $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$? 2) When we have divided these integers by that highest power of $1 + \omega$, what residue do the quotients give modulo a new power of $1 + \omega$?

To carry out the investigation just outlined, derive the following multiplication formulas from the addition theorem for lemniscate functions by setting the second argument equal to the first or to $i$ times the first:
\[ \varphi(2t) = \frac{2x\sqrt{(1 - x^4)}}{1 + x^4}, \qquad \varphi((1 + i)t) = \frac{(1 + i)x}{\sqrt{(1 - x^4)}}. \]
They correspond to the multipliers 2 and $1 + i$, and in them, as always, we set $x = \varphi(t)$. Multiplying the two formulas, clearing the denominators, and setting for brevity $1 + i = \eta$, $\varphi(2t) = x_2$, $\varphi(\eta t) = x_\eta$, we get
\[ x_2 x_\eta (1 + x^4) = (2 + 2i)\pdot x^2; \qquad \eta = 1 + i. \tag*{(23.)} \]
If $x$ is now a root of the equation $\boldsymbol{W} = 0$, then $x_2$ and $x_\eta$ are also roots of this equation. Multiplying both sides by the product of the $p - 3$ roots still missing besides $x_2$ and $x_\eta$, we get on the left $1 + x^4$ times the product of all the roots, hence $m(1 + x^4)$, and on the right $(2 + 2i)$ times a product of roots, some equal and some unequal, at any rate $(2 + 2i)$ times a polynomial with integer coefficients in the roots. If we write the number $m$, which is $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$, in the \Pg{39:271} form $1 + (2 + 2i)m'$, and bring the part $(2 + 2i)m'(1 + x^4)$ over to the right, ``we get $1 + x^4$ itself in the form $(2 + 2i)\boldsymbol{T}$.'' Thus if we put the value $\varphi\left(\frac{r\boldsymbol{C}}{m}\right)$ or $\psi(r)$ in place of $x$, ``$\psi(r)^4 + 1 =$ $(2 + 2i)$ times a polynomial with integer coefficients in the quantities $\psi(k)$, $\psi(gk)$, \EISdots{4}, where $r$ can take any of the values $k$, $gk$, \EISdots{4}.'' --- For the arguments that follow it seems convenient (and we might already have done this earlier) to use the sign $\equiv$ in a sense that allows the modulus to be multiplied by a polynomial with integer coefficients in the roots of the equation $\boldsymbol{W} = 0$ in place of an integer, and to write $\boldsymbol{L} \equiv \boldsymbol{L}' \;(\mathrm{mod.}\,\vartheta)$ if the difference $\boldsymbol{L} - \boldsymbol{L}'$ of two \emph{polynomials with integer coefficients} $\boldsymbol{L}$ and $\boldsymbol{L}'$ in these roots equals $\vartheta$ times another \emph{polynomial with integer coefficients} in the same roots. The result just found can then be expressed as
\[ \psi(r)^4 \equiv -1 \;(\mathrm{mod.}\,2 + 2i). \tag*{(24.)} \]
A congruence of this kind is not to be confused with an ordinary one, since the sign $\equiv$ is used here only for brevity and for lack of a notation of its own for the concept. Only in the one case where we can show that $\boldsymbol{L}$ and $\boldsymbol{L}'$ are equal to \emph{integers} are we entitled by §~6 to take and treat such a congruence as an ordinary one, as indeed we shall do below. Otherwise it goes without saying that for addition, subtraction, and multiplication (but \emph{not} division) we can work with congruences of this kind just as we do with ordinary ones.

On the strength of these observations, and of congruence (24.) in particular, the investigation can be summed up in the following points.

1) From $\boldsymbol{S} = \boldsymbol{Q} - i\boldsymbol{R}\omega$ we get, neglecting the double product when squaring, $\boldsymbol{S}^2 \equiv \boldsymbol{Q}^2 - i\boldsymbol{R}^2 \;(\mathrm{mod.}\,2)$, and hence $\boldsymbol{S}^4 \equiv (\boldsymbol{Q}^2 - i\boldsymbol{R}^2)^2 \;(\mathrm{mod.}\,4)$, that is, $\boldsymbol{S}^4 \equiv \boldsymbol{Q}^4 - \boldsymbol{R}^4 - 2i\boldsymbol{Q}^2\boldsymbol{R}^2 \;(\mathrm{mod.}\,4)$, and thus also $(\mathrm{mod.}\,2 + 2i)$. Now $\boldsymbol{Q}^4 - \boldsymbol{R}^4 \equiv 0 \;(\mathrm{mod.}\,2 + 2i)$; for $\boldsymbol{Q}^4$ and $\boldsymbol{R}^4$ are products made up entirely of quantities of the form $\psi(r)^4$, with $\lambda$ of them in each. So if we apply (24.) to each of the roots occurring in $\boldsymbol{Q}$ and $\boldsymbol{R}$, we get, on multiplying, $\boldsymbol{Q}^4 \equiv \boldsymbol{R}^4 \equiv (-1)^{\lambda} \;(\mathrm{mod.}\,2 + 2i)$. The congruence for $\boldsymbol{S}^4$ $(\mathrm{mod.}\,2 + 2i)$, since we can now drop $\boldsymbol{Q}^4 - \boldsymbol{R}^4$ from it and further, \Pg{39:272} for this modulus, write $+2$ in place of $-2i$, becomes $\boldsymbol{S}^4 \equiv 2\boldsymbol{Q}^2\boldsymbol{R}^2 = 2\boldsymbol{P}^2 \;(\mathrm{mod.}\,2 + 2i)$. Finally, squaring once again gives $\boldsymbol{S}^8 \equiv 4\boldsymbol{P}^4 = 4m \;(\mathrm{mod.}\,4 + 4i)$. This last congruence $\boldsymbol{S}^8 \equiv 4m \;(\mathrm{mod.}\,4 + 4i)$ contains only integers and therefore holds in the ordinary sense as well. The first result from it, if for now we take it only for the modulus 4, which can be replaced by $(1 + \omega)^8$, is ``that $\boldsymbol{S}^8$ is divisible by $(1 + \omega)^8$, or 4.'' We see from the same congruence that $\boldsymbol{S}^8$ cannot be divisible by any higher power of $1 + \omega$ than $(1 + \omega)^8$ if we write it as follows (as we are now allowed to do): $\frac{1}{4}\boldsymbol{S}^8 \equiv m \;(\mathrm{mod.}\,1 + i)$. For since $m$ is odd, $\frac{1}{4}\boldsymbol{S}^8$ is odd too and not divisible by any further power of $1 + \omega$. The same argument applies to $\boldsymbol{S}'^8$.

2) The fourth power of $\boldsymbol{S}^2\boldsymbol{P}^3$ is $\boldsymbol{S}^8\boldsymbol{P}^{12} = m^3\boldsymbol{S}^8$, and since $m^3$ is odd, this quantity, like $\boldsymbol{S}^8$, is divisible by $(1 + \omega)^8$ and by no higher power of $1 + \omega$. Thus $\boldsymbol{S}^2\boldsymbol{P}^3$ itself, or $m(u - 2i\omega)$, is divisible by precisely $(1 + \omega)^2$ or $1 + i$, and for a similar reason $\boldsymbol{S}'^2\boldsymbol{P}^3 = m(u + 2i\omega)$ is divisible by precisely $(1 + \omega)^2$ or $1 + i$.

3) The two integers $u \mp 2i\omega$ are therefore divisible by $1 + i$ or $(1 + \omega)^2$, and the quotient is odd. Since the coefficient of $\omega$ in these two numbers is divisible by 2 and hence by $(1 + i)^2$, what we just showed about them also holds for $u$, and we have $u \equiv 1 + i \;(\mathrm{mod.}\,2)$, $u \mp 2i\omega \equiv 1 + i \;(\mathrm{mod.}\,2)$. It then follows from $u^2 + 4i = mv^2$ that $v^2$ is divisible by 2 and hence that $v$ is divisible by $1 + i$ and by no higher power of $1 + i$. If we set $u = (1 + i)u'$, $v = (1 + i)v'$, then $u^2 = 2iu'^2$, $v^2 = 2iv'^2$, $u'^2 - mv'^2 = -2$, where $u'$ and $v'$ are odd. The last point also follows from the equation $u'^2 - mv'^2 = -2$ itself, without the earlier considerations: for if $u'$ were even, $v'$ would be even too, and conversely. If, then, we had $u' = (1 + i)u''$ and $v' = (1 + i)v''$, after division by $(1 + i)^2 = 2i$ we would get $u''^2 - mv''^2 = i$. But since the square of every odd (ordinary) number is $\equiv 1 \;(\mathrm{mod.}\,2)$ and that of every number divisible by $1 + i$ is $\equiv 0 \;(\mathrm{mod.}\,2)$, the left-hand side of the equation could only be $\equiv 0$, $\equiv 1 - m$, $\equiv 1$, or finally $\equiv -m \;(\mathrm{mod.}\,2)$, and none of these cases gives a result that is $\equiv i \;(\mathrm{mod.}\,2)$.

4) If we set $u \mp 2i\omega = (1 - i)(\alpha \mp \beta\omega)$, then $(1 - i)\beta = 2i$, $\beta = i(1 + i)$, and hence also $\beta \equiv 1 + i \;(\mathrm{mod.}\,2)$, or more generally $\beta \equiv i^\mu(1 + i) \;(\mathrm{mod.}\,2)$; $\alpha$ is odd and therefore either $\equiv \pm 1$ or $\equiv \pm i \;(\mathrm{mod.}\,2)$. \Pg{39:273} Thus $\alpha \mp \beta\omega$ is either $\equiv i + (1 + i)\omega \;(\mathrm{mod.}\,2)$ if $\alpha \equiv i \;(\mathrm{mod.}\,2)$, or $\alpha \mp \beta\omega \equiv i(i + (1 + i)\omega)$ if $\alpha \equiv 1 \;(\mathrm{mod.}\,2)$, that is, $\alpha \mp \beta\omega \equiv e$ or $\equiv ie \;(\mathrm{mod.}\,2)$. If, instead of dividing $u \mp 2i\omega\Sic{289}$ by $1 - i$ and setting the quotient $= \alpha \mp \beta\omega$, we divided the same numbers by $(1 + \omega)^2$ and set $u \mp 2i\omega\Sic{290} = (1 + \omega)^2(\gamma \mp \delta\omega)$, we would have to get $\gamma \mp \delta\omega \equiv 1$ or $\equiv i \;(\mathrm{mod.}\,2)$; for on this assumption we have $\alpha \mp \beta\omega = e(\gamma \mp \delta\omega)$, because $e$ itself, as already noted in equation (13.), turns out to be $= \frac{(1 + \omega)^2}{1 - i}$. Writing the equation $\alpha \mp \beta\omega = e(\gamma \mp \delta\omega)$ as a congruence (mod. 2) gives what we claimed, for by the above its left-hand side can only be $\equiv e$ or $\equiv ie \;(\mathrm{mod.}\,2)$. Since $i = \omega^2$ is a perfect square, we can say that $u \mp 2i\omega$ can be reduced by means of a square factor, namely either $(1 + \omega)^2$ or $[\omega(1 + \omega)]^2 = (i + \omega)^2$, to a number that is $\equiv 1 \;(\mathrm{mod.}\,2)$; and since $\pm 1$ is likewise a perfect square, $u \mp 2i\omega$ can differ from \emph{primary} numbers (cf.~§~8) only by a square factor. \emph{This settles the complex unit denoted by $\varepsilon$ at the end of §~9:} for as $m_5$ itself is assumed primary, and only the four units $1$, $\omega$, $e$, $\omega e$ are left to choose from for the value of $\varepsilon$, we must have $\varepsilon = 1$; the same holds for $\varepsilon'$. There is now no doubt that $u \mp 2i\omega$ must take the form
\[
u - 2i\omega = h^2(1 + \omega)^2m_5, \quad u + 2i\omega = h'^2(1 - \omega)^2m_1, \tag*{(20$'$.)}
\]
where $h$ and $h'$ denote two paired \emph{odd} numbers.

5) Substituting these values and proceeding as at the end of the preceding section, we get the following to complete the formulas given there:
\begin{align*}
\boldsymbol{S}^2\boldsymbol{P}^3 &= h^2(1 + \omega)^2m_1m_5^2, & \boldsymbol{S}'^2\boldsymbol{P}^3 &= h'^2(1 - \omega)^2m_1^2m_5\Sic{293}, \tag*{(21$'$.)}\\
\boldsymbol{S}^8 &= h^8(1 + \omega)^8m_1m_5^5, & \boldsymbol{S}'^8 &= h'^8(1 - \omega)^8m_1^5m_5, \tag*{(22$'$.)}\\
\boldsymbol{S} &= h(1 + \omega)\sqrt[8]{(m_1m_5^5)}, & \boldsymbol{S}' &= h'(1 - \omega)\sqrt[8]{(m_1^5m_5)}.
\end{align*}
Recall that $m_1$, $m_5$ denote two primary (14.) primes, paired with one another and satisfying conditions (15.), whose norm product is $m_1m_5 = m$. Recall also that if two different choices are made from among the still infinitely many pairs $m_1$, $m_5$ satisfying all these conditions at once, this can do no more than change the values of $h$ and $h'$ in the formulas above, \Pg{39:274} without affecting the essential irrationalities $\sqrt[8]{(m_1 m_5^5)}$, $\sqrt[8]{(m_1^5 m_5)}$. But if we had not taken $m_1$ and $m_5$ to be primary, one of the complex units $\omega$, $e$, or $\omega e$ would in general also have to be put on the right of the formulas in (21'.), and only under our assumption do the formulas have the (greatest) simplicity shown above. At least the only freedom we could still allow ourselves without disturbing that simplicity would be to multiply $m_1$, $m_5$ by $\pm 1$ or $\pm i$, since these factors could be written as squares and combined with $h^2$, $h'^2$. The advantage of having already removed this uncertainty too in the definition of primary numbers (which would not be absolutely necessary for (21'.) alone) will appear in the next item.

\begin{center}
(The conclusion follows in the next issue.)
\end{center}

\par\Needspace{20\baselineskip}%
\Paper{E44}{23}{On some general properties of the equation on which the division of the whole lemniscate depends, with applications of them to number theory}{By Dr.~G. Eisenstein of Berlin.}{Conclusion of the last paper in the previous issue.}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~275--287 (\emph{Mathematische Werke}, no.~34)}{Crelle 39 (1850)}{On some general properties of the equation on which the division of the whole lemniscate depends, with applications of them to number theory}%
\leavevmode \Pg{39:275} 6) It remains to represent without ambiguity the expression $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$, from which we can see how the two radicals found for $\boldsymbol{S}$ and $\boldsymbol{S}'$ depend on each other. If we multiply $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$ by the quantities $\boldsymbol{S}^2\boldsymbol{P}^3$ and $\boldsymbol{S}'^2\boldsymbol{P}^3$ already examined, we get $\boldsymbol{S}^3\boldsymbol{S}'\boldsymbol{P}^4$ and $\boldsymbol{S}\boldsymbol{S}'^3\boldsymbol{P}^4$; dividing by $\boldsymbol{P}^4 = m$ gives the two new combinations $\boldsymbol{S}^3\boldsymbol{S}'$ and $\boldsymbol{S}\boldsymbol{S}'^3$, which must likewise represent integers. In fact, as follows from what precedes and from the fact that $\boldsymbol{P}^4 = m$ is odd, they are divisible by $(1 + \omega)^4$, or 2, and by no higher power of $1 + \omega$. These new cyclic functions $\boldsymbol{S}^3\boldsymbol{S}'$ and $\boldsymbol{S}\boldsymbol{S}'^3$ can thus be formed \emph{rationally} from the three simplest combinations of this kind, $\boldsymbol{S}^2\boldsymbol{P}^3$, $\boldsymbol{S}'^2\boldsymbol{P}^3$, and $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$, the only ones considered so far. Their form is more convenient for our present purpose than that of the original expression $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$, so we will examine them in its place. Conversely, the original expression can be expressed \emph{rationally} in terms of them and the quantities already examined, either in the form $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = m \times (\boldsymbol{S}^3\boldsymbol{S}') : (\boldsymbol{S}^2\boldsymbol{P}^3)$ or in the form $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = m \times (\boldsymbol{S}\boldsymbol{S}'^3) : (\boldsymbol{S}'^2\boldsymbol{P}^3)$. To expand the new combinations, take the three equations
\[
\boldsymbol{S}\boldsymbol{S}' = \boldsymbol{Q}^2 + i\boldsymbol{R}^2, \quad \boldsymbol{S}^2 = \boldsymbol{Q}^2 - i\boldsymbol{R}^2 - 2i\omega\boldsymbol{Q}\boldsymbol{R}, \quad \boldsymbol{S}'^2 = \boldsymbol{Q}^2 - i\boldsymbol{R}^2 + 2i\omega\boldsymbol{Q}\boldsymbol{R},
\]
multiply the first by the second and by the third, and write $\boldsymbol{P}$ in place of $\boldsymbol{Q}\boldsymbol{R}$ and $\boldsymbol{Q}^4 + \boldsymbol{R}^4\Sic{295}$ in place of $(\boldsymbol{Q}^2 + i\boldsymbol{R}^2)(\boldsymbol{Q}^2 - i\boldsymbol{R}^2)$. This gives
\[
\tag*{(25.)} \left\{\begin{array}{l} \boldsymbol{S}^3\boldsymbol{S}' \\ \boldsymbol{S}\boldsymbol{S}'^3 \end{array}\right\} = \boldsymbol{Q}^4 + \boldsymbol{R}^4 \mp 2i\omega\boldsymbol{P}(\boldsymbol{Q}^2 + i\boldsymbol{R}^2).
\]
We must show how these expressions can be divided by 2 and then examine the quotient further \Pg{39:276}. The coefficient of $\mp\omega$ in (25.) plainly contains the factor $2i$, multiplied by $\boldsymbol{P}(\boldsymbol{Q}^2 + i\boldsymbol{R}^2)$, which is an ordinary integer and is in fact nothing other than the number $mv = \boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$. From 3) we know that dividing this number by $1 + i$ gives an odd quotient without remainder, so it can be set $\equiv 1 + i \;(\mathrm{mod.}\,2)$. As for the first component $\boldsymbol{Q}^4 + \boldsymbol{R}^4$, it too is an ordinary integer. We can not only show that it is divisible by 2 but also, what matters a great deal here, determine it modulo a much higher power of $1 + i$. For this purpose set $-\psi(r)^4 = 1 + (2 + 2i)\chi(r)$ in general, by (24.), and apply this formula to several values $r_1$, $r_2$, \EISdots{4} $r_\mu$ of $r$. Multiplying and dropping the terms that contain the factor $(2 + 2i)^2$, or 8, gives $(-1)^\mu \EISprod\psi(r)^4 \equiv 1 + (2 + 2i)\EISsum\chi(r) \;(\mathrm{mod.}\,8)$. If $r'_1$, $r'_2$, \EISdots{4} $r'_{\mu'}$ are new values of $r$, we have likewise $(-1)^{\mu'}\EISprod\psi(r')^4 \equiv 1 + (2 + 2i)\EISsum\chi(r')$. Adding the two congruences gives $(-1)^\mu \EISprod\psi(r)^4 + (-1)^{\mu'}\EISprod\psi(r')^4 \equiv 2 + (2 + 2i)(\EISsum\chi(r) + \EISsum\chi(r'))$. On the other hand, by the same principle, if we use all $\mu + \mu'\Sic{296}$ values of $r$ at once, we have $(-1)^{\mu + \mu'}\EISprod\psi(r)^4 \pdot \EISprod\psi(r')^4 \equiv 1 + (2 + 2i)(\EISsum\chi(r) + \EISsum\chi(r'))$. Eliminating $\EISsum\chi(r) + \EISsum\chi(r')$ between this congruence and the preceding one gives the general formula
\[ (-1)^\mu \EISprod\psi(r)^4 + (-1)^{\mu'}\EISprod\psi(r')^4 \equiv 1 + (-1)^{\mu + \mu'}\EISprod\psi(r)^4 \EISprod\psi(r')^4 \;(\mathrm{mod.}\,8) \]
for products of roots of the equation $\boldsymbol{W} = 0$. Applying it to the products $\boldsymbol{Q}$ and $\boldsymbol{R}$, we note that each contains $\lambda$ roots, so in this case we must set $\mu = \mu' = \lambda$; further, $\EISprod\psi(r)^4 \EISprod\psi(r')^4 = \boldsymbol{Q}^4\boldsymbol{R}^4 = \boldsymbol{P}^4 = m$. We thus get the very simple result $\boldsymbol{Q}^4 + \boldsymbol{R}^4 \equiv (-1)^\lambda(m + 1) \;(\mathrm{mod.}\,8)$. This shows, first, that $\boldsymbol{Q}^4 + \boldsymbol{R}^4$ really can be divided by 2 without remainder and, second, that the quotient $\frac{1}{2}(\boldsymbol{Q}^4 + \boldsymbol{R}^4)$ must be odd and $\equiv (-1)^\lambda \pdot \frac{1}{2}(m + 1) \;(\mathrm{mod.}\,4)$. If, then, we set
\[ \tag*{(26.)} \boldsymbol{S}^3\boldsymbol{S}' = 2(\boldsymbol{A} + \boldsymbol{B}\omega), \quad \boldsymbol{S}\boldsymbol{S}'^3 = 2(\boldsymbol{A} - \boldsymbol{B}\omega), \]
the integers $\boldsymbol{A}$ and $\boldsymbol{B}$ satisfy the congruences
\[ \tag*{(27.)} \boldsymbol{A} \equiv (-1)^\lambda \pdot \tfrac{1}{2}(m + 1) \;(\mathrm{mod.}\,4), \quad \boldsymbol{B} \equiv 1 + i \;(\mathrm{mod.}\,2). \]
The congruence found for $\boldsymbol{A}$ can be put in a more convenient form if we note that only the following four cases occur, with the corresponding consequences: \Pg{39:277}
\[ \left\{\begin{array}{rcccccl} m & \equiv & 1, & 1 + 4i, & 5, & 5 + 4i & (\mathrm{mod.}\,8), \\ \frac{1}{2}(m + 1) & \equiv & 1, & 1 + 2i, & -1, & -1 + 2i & (\mathrm{mod.}\,4), \\ p & \equiv & 1, & 1, & 9, & 9 & (\mathrm{mod.}\,16), \\ \lambda & \equiv & 0, & 0, & 1, & 1 & (\mathrm{mod.}\,2), \\ (-1)^{\lambda} & = & 1, & 1, & -1, & -1. &. \end{array}\right. \tag*{(28.)} \]

The table shows that in the first and third cases $(-1)^{\lambda} \pdot \frac{1}{2}(m + 1) \equiv 1 \;(\mathrm{mod.}\,4)$, while in the second and fourth the same product is $\equiv 1 + 2i \;(\mathrm{mod.}\,4)$. If we set $m = a + bi$, then
\[ \boldsymbol{A} \equiv 1 \quad \mathrm{or} \quad \equiv 1 + 2i \;(\mathrm{mod.}\,4), \quad \mathrm{according\ as} \quad b \equiv 0 \quad \mathrm{or} \quad \equiv 4 \;(\mathrm{mod.}\,8). \tag*{(27'.)} \]
If we use only $\mathrm{mod.}\,2 + 2i$ instead of $\mathrm{mod.}\,4$, then, since $1 + 2i \equiv 1 - 2 \equiv -1 \;(\mathrm{mod.}\,2 + 2i)$, we get
\[ \boldsymbol{A} \equiv 1 \quad \mathrm{or} \quad \equiv -1 \;(\mathrm{mod.}\,2 + 2i), \quad \mathrm{combined} \quad \boldsymbol{A} \equiv (-1)^{\frac{1}{4}b} \;(\mathrm{mod.}\,2 + 2i). \tag*{(27''.)} \]
Note also that in the first and fourth cases of the table $m \equiv 1 \;(\mathrm{mod.}\,4 + 4i)$ and $m_1$ and $m_5$ belong to category (I.) of the primary numbers in (14.), and that in the second and third cases $m \equiv 1 + 4i \;(\mathrm{mod.}\,4 + 4i)$ and $m_1$ and $m_5$ belong to category (II.). For if we set $m_1 = \alpha + \beta\omega$, $m_5 = \alpha - \beta\omega$ for the moment, then in either case $\alpha \equiv \pm 1 \;(\mathrm{mod.}\,2 + 2i)$, and consequently $\alpha^2 \equiv 1 \;(\mathrm{mod.}\,4 + 4i)$ and $m = \alpha^2 - i\beta^2 \equiv 1 - i\beta^2 \;(\mathrm{mod.}\,4 + 4i)$. According as $\beta \equiv 0$ or $\equiv 2 \;(\mathrm{mod.}\,2 + 2i)$, we get $\beta^2 \equiv 0$ or $\equiv \pm 4 \;(\mathrm{mod.}\,4 + 4i)$ and $m \equiv 1$ or $\equiv 1 + 4i \;(\mathrm{mod.}\,4 + 4i)$. This last observation gives us a fourth way, the most important here, of writing the congruence for $\boldsymbol{A}$:
\[ \boldsymbol{A} \equiv +(-1)^{\lambda} \quad \mathrm{or} \quad -(-1)^{\lambda} \;(\mathrm{mod.}\,2 + 2i), \tag*{(27'''.)} \]
according as $m_1$ belongs to (I.) or (II.), while $\lambda$ as always means $\frac{1}{8}(p - 1)$.

To make comparison with the earlier formulas easier, it seems best to replace the factor 2 in (26.) by $(1 + \omega)^3(1 - \omega)$ in the first equation and by $(1 + \omega)(1 - \omega)^3$ in the second. If, then, we write
\[ \boldsymbol{S}^3\boldsymbol{S}' = (1 + \omega)^3(1 - \omega)(\boldsymbol{C} + \boldsymbol{D}\omega), \quad \boldsymbol{S}\boldsymbol{S}'^3 = (1 + \omega)(1 - \omega)^3(\boldsymbol{C} - \boldsymbol{D}\omega), \tag*{(29.)} \]
it is easy to express $\boldsymbol{C}$ and $\boldsymbol{D}$ in terms of $\boldsymbol{A}$ and $\boldsymbol{B}$ as follows:
\[ \boldsymbol{C} = -\boldsymbol{A} + (1 + i)\boldsymbol{B}, \quad \boldsymbol{D} = (1 - i)\boldsymbol{A} - \boldsymbol{B}. \]
Thus $\boldsymbol{D}$ is $1 + i$ times the sum of two odd numbers, so $\boldsymbol{D} \equiv 0 \;(\mathrm{mod.}\,2)$; $\boldsymbol{C}$ comes out $\equiv -\boldsymbol{A} + (1 + i)^2 \;(\mathrm{mod.}\,2 + 2i) \equiv -\boldsymbol{A} + 2 \;(\mathrm{mod.}\,2 + 2i)$, since $\boldsymbol{B} \equiv 1 + i \;(\mathrm{mod.}\,2)$, so that $\boldsymbol{C} \equiv -1 + 2 \equiv 1$ if \Pg{39:278} $\boldsymbol{A} \equiv 1$, and $\boldsymbol{C} \equiv 1 + 2 \equiv -1$ if $\boldsymbol{A} \equiv -1$. Thus $\boldsymbol{C} \equiv \boldsymbol{A} \;(\mathrm{mod.}\,2 + 2i)$ always, and we have
\begin{gather*}
\boldsymbol{C} \equiv (-1)^{\frac{1}{4}b} \;(\mathrm{mod.}\,2 + 2i), \quad \boldsymbol{D} \equiv 0 \;(\mathrm{mod.}\,2), \quad \mathrm{hence} \tag*{(30.)}\\
\boldsymbol{C} \equiv +(-1)^{\lambda} \;\;\mathrm{or}\;\; \equiv -(-1)^{\lambda} \;(\mathrm{mod.}\,2 + 2i), \tag*{(30$'$.)}
\end{gather*}
according as $m_1$ and $m_5$ are $\equiv 1$ or $\equiv -1 + 2\omega \;(\mathrm{mod.}\,2 + 2i)$, that is, according as the first component of these numbers is $\equiv 1$ or $\equiv -1 \;(\mathrm{mod.}\,2 + 2i)$, while the coefficient of $\omega$ is correspondingly divisible by $2 + 2i$, or by 2 and no higher power of $1 + i$.

We find the \emph{squares} of the quantities $\boldsymbol{S}^3\boldsymbol{S}'$ and $\boldsymbol{S}\boldsymbol{S}'^3$ from equations (21$'$.) in 5) by multiplying the cube of each of these equations by the other and then dividing by $\boldsymbol{P}^{12} = m^3$; namely,
\[
(\boldsymbol{S}^3\boldsymbol{S}')^2 = \boldsymbol{H}^2 m_1^2 m_5^4, \quad (\boldsymbol{S}\boldsymbol{S}'^3)^2 = \boldsymbol{H}'^2 m_1^4 m_5^2, \tag*{(31.)}
\]
where for brevity we have set $h^3h'(1 + \omega)^3(1 - \omega) = \boldsymbol{H}$, $hh'^3(1 + \omega)(1 - \omega)^3 = \boldsymbol{H}'$. But since this does not give the quantities themselves, it remains uncertain whether and in which cases these values of the \emph{squares} let us conclude that the quantities \emph{themselves} are, for example, $\boldsymbol{S}^3\boldsymbol{S}' = +\boldsymbol{H}m_1m_5^2$ or $\boldsymbol{S}^3\boldsymbol{S}' = -\boldsymbol{H}m_1m_5^2$. The congruences above settle this doubt. First set, as we certainly may, $\boldsymbol{S}^3\boldsymbol{S}' = (-1)^{\mu}\boldsymbol{H}m_1m_5^2$; then $(-1)^{\mu}h^3h'm_1m_5^2$ agrees with $\boldsymbol{C} + \boldsymbol{D}\omega$ in (29.). For every odd number $h$, an expression like $h^3h'$ is always $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$. For if we set $h = \alpha + \beta\omega$, $h' = \alpha - \beta\omega$, one of the numbers $\alpha$, $\beta$ is divisible by $1 + i$ and the other is odd; $h^3h'$ is then $= h^2\pdot hh' = (\alpha^2 + i\beta^2 + 2\alpha\beta\omega)(\alpha^2 - i\beta^2) = \alpha^4 + \beta^4 + 2\alpha\beta(\alpha^2 - i\beta^2)\omega$. Here the coefficient of $\omega$ is divisible by $2 + 2i$, since either $2\alpha$ or $2\beta$ contains this factor. Further, the first component $\alpha^4 + \beta^4$ is $\equiv 1 \;(\mathrm{mod.}\,2 + 2i)$, and even $\equiv 1 \;(\mathrm{mod.}\,4)$, since either $\alpha^4 \equiv 1 \;(\mathrm{mod.}\,8)$, $\beta^4 \equiv 0 \;(\mathrm{mod.}\,4)$, or $\alpha^4 \equiv 0 \;(\mathrm{mod.}\,4)$, $\beta^4 \equiv 1 \;(\mathrm{mod.}\,8)$. If, then, we put 1 in place of $h^3h'$ and likewise 1 in place of $m_1m_5 = m$ in the equation $\boldsymbol{C} + \boldsymbol{D}\omega = (-1)^{\mu}h^3h'm_1m_5^2$, we get
\[
\boldsymbol{C} + \boldsymbol{D}\omega \equiv (-1)^{\mu}m_5 \;(\mathrm{mod.}\,2 + 2i).
\]
Now by (30$'$.) $\boldsymbol{C}$ is $\equiv +(-1)^{\lambda}$ or $\equiv -(-1)^{\lambda} \;(\mathrm{mod.}\,2 + 2i)$, according as the first component in $m_5$ is $\equiv +1$ or $\equiv -1 \;(\mathrm{mod.}\,2 + 2i)$. This can happen only if $(-1)^{\mu} = (-1)^{\lambda}$, hence $\mu = \lambda = \frac{1}{8}(p - 1)$. At the same time we see that $\boldsymbol{D}$, for which we had only a congruence $\mathrm{mod.}\,2$ above, can behave no differently for $\mathrm{mod.}\,2 + 2i$ \Pg{39:279} from the coefficient of $\omega$ in $m_5$. Thus, without ambiguity,
\[
\boldsymbol{S}^3\boldsymbol{S}' = (-1)^{\frac{1}{8}(p-1)}\boldsymbol{H}m_1 m_5^2, \quad \boldsymbol{S}\boldsymbol{S}'^3 = (-1)^{\frac{1}{8}(p-1)}\boldsymbol{H}'m_1^2 m_5, \tag*{(32.)}
\]
and finally, from these equations together with (21$'$.),
\[
\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P} = (-1)^{\frac{1}{8}(p-1)}hh'(1-i)m, \quad v = (-1)^{\frac{1}{8}(p-1)}hh'(1-i). \tag*{(33.)}
\]

These last equations are an essential part of these investigations. To understand them correctly, we must be clear that the indeterminacy still present in them, arising from a certain freedom in the numbers $h$ and $h'$, is only \emph{apparent}. In fact, formulas (21$'$.) contain only the squares of $h$ and $h'$, not the quantities themselves, so we could just as well put $-h$ in place of $h$. But we must not forget that we would then have to write $-h'$ in place of $h'$ at the same time, since the two numbers must remain conjugate; this leaves the product $hh'$ unchanged. The same holds if in these formulas we substitute $e^{2\nu}m_1$ for $m_1$ and $e^{-2\nu}m_5$ for $m_5$, since at the same time $h$ must change to $e^{\nu}h$ and $h'$ to $e^{-\nu}h'$. Thus none of the changes we can make to $h$ and $h'$ without altering the nature of formulas (21$'$.) affects the product $hh'$, so $\boldsymbol{S}\boldsymbol{S}'\boldsymbol{P}$ and $v$ really are completely determined by (33.). But if we were to change $m_1$ to $-m_1$, and hence $h$ to $ih$, or $m_1$ to $im_1$, and hence $h$ to $\omega h$, then, since $i\pdot i^5$ and $\omega\pdot\omega^5$ do not have the value one, the product $hh'$ would by no means remain unchanged, and equation (33.) would cease to hold as soon as we stopped assuming that $m_1$ and $m_5$ are primary. Cf. the closing remark in (5). I leave it to the reader to add the analogous remarks about (32.).

7) Finally, I add a few words about all cyclic functions of order 8 other than $\boldsymbol{S}$ and $\boldsymbol{S}'$. Let $\boldsymbol{F}(k)$ be any such (nonzero) function and $\boldsymbol{F}'(k)$ the function paired with it, which is obtained from it by replacing $\omega$ by $\omega^5$, so that $\boldsymbol{F}(gk) = \omega\boldsymbol{F}(k)$, $\boldsymbol{F}'(gk) = \omega^5\boldsymbol{F}'\Sic{297}(k)$. Since $\boldsymbol{F}\boldsymbol{S}^7$ and $\boldsymbol{S}^8$, as well as $\boldsymbol{F}'\boldsymbol{S}'^7$ and $\boldsymbol{S}'^8$, must be equal to integers, it follows that $\boldsymbol{F}:\boldsymbol{S}$ and $\boldsymbol{F}':\boldsymbol{S}'$ are ratios of integers, and hence that $\boldsymbol{F}$ and $\boldsymbol{F}'$ can contain no irrationalities other than those of $\boldsymbol{S}$ and $\boldsymbol{S}'$, respectively. We can therefore write down for $\boldsymbol{F}$ and $\boldsymbol{F}'$ the equations analogous to (22$'$.), (21$'$.) above for $\boldsymbol{S}$ and $\boldsymbol{S}'$: \Pg{39:280}
\[ \tag*{(34.)} \left\{\begin{array}{llll} \boldsymbol{F}(k) & = f(\omega)\sqrt[8]{(m_1m_5^5)}, & \boldsymbol{F}'(k) & = f(\omega^5)\sqrt[8]{(m_1^5m_5)}, \\ \boldsymbol{F}(k)^8 & = f(\omega)^8\pdot m_1m_5^5, & \boldsymbol{F}'(k)^8 & = f(\omega^5)^8\pdot m_1^5m_5, \\ \boldsymbol{F}(k)^2\boldsymbol{P}^3 & = f(\omega)^2\pdot m_1m_5^2, & \boldsymbol{F}'(k)^2\boldsymbol{P}^3 & = f(\omega^5)^2\pdot m_1^2m_5. \end{array}\right. \]
For the reasons why $f(\omega)$ and $f(\omega^5)$ must be \emph{integers} here, I refer to the similar investigations of cyclic functions of order 4 in (§~7). --- To show that the formulas analogous to (32.) and (33.) also hold for the general functions $\boldsymbol{F}$ and $\boldsymbol{F}'$, I proceed as follows. The rational ratio between $\boldsymbol{F}$ and $\boldsymbol{S}$ can certainly be represented as follows:
\[ f_1(\omega)(1+\omega)^{\mu}\boldsymbol{F} = f_2(\omega)(1+\omega)^{\nu}\boldsymbol{S}, \]
where $f_1(\omega)$ and $f_2(\omega)$ denote \emph{odd} integers. One of the two exponents $\mu$ or $\nu$ could still be reduced to 0; but since it is not yet settled which of the two it will be, I have included a power of $1+\omega$ on both sides to cover all cases in a single equation. Multiply the cube of this equation by the equation obtained from it by replacing $\omega$ by $\omega^5$, and substitute at the same time the value from (32.) for $\boldsymbol{S}^3\boldsymbol{S}'$. This gives
\begin{gather*} f_1(\omega)^3f_1(\omega^5)(1+\omega)^{3\mu}(1-\omega)^{\mu}\boldsymbol{F}^3\boldsymbol{F}' \\ = f_2(\omega)^3f_2(\omega^5)(1+\omega)^{3\nu}(1-\omega)^{\nu}\pdot(-1)^{\frac{1}{8}(p-1)}h^3h'(1+\omega)^3(1-\omega)m_1m_5^2. \end{gather*}
The highest power of $1+\omega$ dividing the right-hand side is $(1+\omega)^{4(\nu+1)}$, and since $\boldsymbol{F}^3\boldsymbol{F}'$ is equal to an integer, the equation can hold only if $\mu \leqq \nu+1$. Dividing both sides by $(1+\omega)^{3\mu}(1-\omega)^{\mu}$ and writing simply $\nu$ for the nonnegative exponent $\nu-\mu+1$ gives
\[ f_1(\omega)^3f_1(\omega^5)\boldsymbol{F}^3\boldsymbol{F}' = f_2(\omega)^3f_2(\omega^5)(1+\omega)^{3\nu}(1-\omega)^{\nu}\pdot(-1)^{\frac{1}{8}(p-1)}h^3h'm_1m_5^2. \]
Now, as we noted in the preceding subsection, the three combinations $f_1(\omega)^3f_1(\omega^5)$, $f_2(\omega)^3f_2(\omega^5)$, and $h^3h'$ are all $\equiv 1\;(\mathrm{mod.}\,2+2i)$. Thus $\boldsymbol{F}^3\boldsymbol{F}'$ must equal an integer that, on division by $(1+\omega)^{3\nu}(1-\omega)^{\nu}$ and by $m_1m_5^2$, gives a quotient $\equiv(-1)^{\frac{1}{8}(p-1)}\;(\mathrm{mod.}\,2+2i)$. This settles completely the sign of the number $\boldsymbol{F}^3\boldsymbol{F}'$, whose square is easily found from (34.), and since the analogous reasoning also applies to $\boldsymbol{F}\boldsymbol{F}'^3$, we get without ambiguity:
\[ \tag*{(35.)} \left\{\begin{array}{ll} \boldsymbol{F}(k)^3\boldsymbol{F}'(k) & = (-1)^{\frac{1}{8}(p-1)}f(\omega)^3f(\omega^5)m_1m_5^2, \\ \boldsymbol{F}(k)\boldsymbol{F}'(k)^3 & = (-1)^{\frac{1}{8}(p-1)}f(\omega)f(\omega^5)^3m_1^2m_5 \end{array}\right. \]
\Pg{39:281} and finally, from these equations together with (34.),
\[ \boldsymbol{F}(k)\boldsymbol{F}'(k)\pdot\boldsymbol{P} = (-1)^{\frac{1}{8}(p-1)}m\pdot f(\omega)f(\omega^5). \tag*{(36.)} \]

There seems no need to dwell separately on the functions that satisfy the condition $\boldsymbol{F}(gk) = \omega^\mu\boldsymbol{F}(k)$ for an odd value of $\mu$ other than 1. I will only note that they are in a rational ratio to $\boldsymbol{S}^\mu$; the corresponding formulas are to be formed on that basis. I also pass over the splitting of $\boldsymbol{W}$ into 8 factors that goes with this.

\par\Needspace{10\baselineskip}%
\Sub{Applications to the theory of eighth-power residues.}

\Keep\Sec{§~11.}{§ 11}

The application to residues of eighth powers presents no further difficulty, now that all the elements it needs are already in what precedes and residues of fourth powers supply the analogy. As always, $m$ denotes an ordinary complex prime $\equiv 1(\mathrm{mod.}\,4)$. If it is factored as the product of the two paired prime factors $m_1$, $m_5$, which are taken to be $\equiv 1\;(\mathrm{mod.}\,2 + 2\omega)$, then $m_1$ can agree with any given binomial prime up to a factor like $\omega^\mu$ or $\omega^\mu e$; $p$ is $= \boldsymbol{N}(m) = \boldsymbol{N}\mathfrak{N}(m_1)$ and $\lambda = \frac{1}{8}(p - 1)$. Recall that for a primitive root satisfying the condition $g^\lambda \equiv \omega\;(\mathrm{mod.}\,m_1)$ we have $g^{\nu\lambda} \equiv \omega^\nu\;(\mathrm{mod.}\,m_1)$, so $\omega^\nu$ can be replaced by $\EISleg{g^\nu}{m_1}$, where in place of $g^\nu$ we may also write any other number congruent to that power.

1) Let $n$ be a second ordinary primary prime, different from $m$, and let $q$ be its norm. Let $\boldsymbol{F}(k)$ be a cyclic expression of order 8 that is a polynomial with integer coefficients and satisfies the condition $\boldsymbol{F}(gk) = \omega\boldsymbol{F}(k)$. We impose only one restriction: the integer value of its eighth power must have no common factor with $n$; the method of reduction in (§~9) always lets us find such a function. Let $\boldsymbol{F}'(k)$ be the function obtained from it by replacing $\omega$ with $\omega^5$, which satisfies the condition $\boldsymbol{F}'(gk) = \omega^5\boldsymbol{F}'(k)$. From the last subsection of the preceding section we have the formulas that hold for all cyclic functions of order eight:
\begin{align*}
\boldsymbol{F}(k)^8 &= f(\omega)^8 m_1 m_5^5, \tag*{(1.)} \\
\boldsymbol{F}(k)^3\boldsymbol{F}'(k) &= (-1)^\lambda f(\omega)^3 f(\omega^5) m_1 m_5^2. \tag*{(2.)}
\end{align*}

Here, in particular, $f(\omega)$ will be an integer that has no \Pg{39:282} common divisor with $n$. Further, the defining condition for these functions gives $\boldsymbol{F}(g^\nu k) = \omega^\nu \boldsymbol{F}(k)$ and $\boldsymbol{F}'(g^\nu k) = \omega^{5\nu} \boldsymbol{F}'(k)$ for every integer exponent $\nu$. If we set $n \equiv g^\nu \;(\mathrm{mod.}\,m)$ and introduce the symbol $\EISleg{n}{m_1}$ in place of $\omega^\nu$, we get
\[ \tag*{(3.)} \boldsymbol{F}(nk) = \EISleg{n}{m_1}\boldsymbol{F}(k), \qquad \boldsymbol{F}'(nk) = \EISleg{n}{m_1}^5 \boldsymbol{F}'(k). \]
These three formulas are the basis of all the deductions that follow.

2) The number $n$ gives two cases, according as it is $\equiv 1 \;(\mathrm{mod.}\,4)$ or $\equiv 3 + 2i \;(\mathrm{mod.}\,4)$. In the first case, which is the easier to deal with, $q \equiv 1 \;(\mathrm{mod.}\,8)$, so $\frac{1}{8}(q - 1) = \varrho$ is an integer. Raising both sides of (1.) to the power $\varrho + 1$ gives
\[ \tag*{(4.)} \boldsymbol{F}(k)^{q+7} = f(\omega)^{q+7} m_1^{\varrho+1} m_5^{5(\varrho+1)}. \]
By (§~4) we may put an expression of the form $\boldsymbol{F}(n\Sic{299}k) + n\boldsymbol{T}(k)$ in place of the power $\boldsymbol{F}(k)^q$. Multiply this expression by $\boldsymbol{F}(k)^7$, write simply $\boldsymbol{T}(k)$ in place of $\boldsymbol{F}(k)^7\boldsymbol{T}(k)$, and at the same time replace $\boldsymbol{F}(nk)$ according to (3.) by $\EISleg{n}{m_1}\boldsymbol{F}(k)$. This gives
\[ \tag*{(5.)} \EISleg{n}{m_1}\boldsymbol{F}(k)^8 + n\boldsymbol{T}(k) = f(\omega)^{q+7}(m_1 m_5^5)^{\varrho} \pdot m_1 m_5^5. \]
If we substitute the value from (1.) for $\boldsymbol{F}(k)^8$, the equation contains only integers apart from the term $n\boldsymbol{T}(k)$; thus $\boldsymbol{T}(k)$ in it must be equal to a rational number, and hence by (§~6) to an integer. The equation thus becomes a congruence $(\mathrm{mod.}\,n)$ and, if we also cancel the common factor $f(\omega)^8 m_1 m_5^5$ on the two sides, which is relatively prime to $n$, it gives
\[ \tag*{(6.)} \EISleg{n}{m_1} \equiv f(\omega)^{q-1}(m_1 m_5^5)^{\varrho} \;(\mathrm{mod.}\,n). \]
If we set $n = n_1 n_5$, the congruence also holds for $\mathrm{mod.}\,n_1$; we then have, further, $f(\omega)^{q-1} \equiv 1 \;(\mathrm{mod.}\,n_1)$, and by the definition of the symbols:
\[ m_1^{\varrho} \equiv \EISleg{m_1}{n_1} \;(\mathrm{mod.}\,n_1), \quad m_5^{5\varrho} \equiv \EISleg{m_5}{n_1}^5 \equiv \EISleg{m_1}{n_5} \;(\mathrm{mod.}\,n_1). \]
After we substitute these values, only powers of $\omega$ remain on the left and right in (6.), and the congruence becomes the following equation:
\[ \tag*{(7.)} \EISleg{n}{m_1} = \EISleg{m_1 m_5^5}{n_1} = \EISleg{m_1}{n_1}\EISleg{m_1}{n_5} = \EISleg{m_1}{n}. \]

\leavevmode \Pg{39:283} 3) If $n \equiv 3 + 2i\;(\mathrm{mod.}\,4)$, then $\frac{1}{8}(q - 5)$ and $\frac{1}{8}(q + 3)$ are integers. Raise (1.) to the power $\frac{1}{8}(q + 3)$, setting $\frac{1}{8}(q - 5) = \varrho$, and we get
\[ \boldsymbol{F}(k)^{q+3} = f(\omega)^{q+3}(m_1m_5^5)^{\varrho+1}. \tag*{(8.)} \]
In the more general sense of the sign $\equiv$ (§~10) we have
\[ \boldsymbol{F}(k)^q \equiv \boldsymbol{F}'(nk)\;(\mathrm{mod.}\,n) \equiv \EISleg{n}{m_1}^5 \boldsymbol{F}'(k), \]
hence
\[ \boldsymbol{F}(k)^3 \boldsymbol{F}'(k)\pdot\EISleg{n}{m_1}^5 \equiv f(\omega)^{q+3}(m_1m_5^5)^{\varrho+1}\;(\mathrm{mod.}\,n). \tag*{(9.)} \]

To go further with this congruence we must bring in formula (2.), and this takes a longer series of preparatory steps than in the preceding case. Substituting the value from (2.) for $\boldsymbol{F}(k)^3\boldsymbol{F}'(k)$ and canceling the common factors that are relatively prime to $n$ gives
\[ f(\omega^5)(-1)^{\lambda}\EISleg{n}{m_1}^5 \equiv f(\omega)^q m_1^{\varrho}m_5^{5\varrho+3}. \tag*{(10.)} \]
Since, in addition, $f(\omega)^q \equiv f(\omega^q)\;(\mathrm{mod.}\,n) = f(\omega^5)$, $m_5 \equiv m_1^q\;(\mathrm{mod.}\,n)$, and $(-1)^{\lambda} = (-1)^{5\lambda} = \EISleg{-1}{m_1}^5$, we get
\[ \EISleg{-n}{m_1}^5 \equiv m_1^{\varrho}m_1^{q(5\varrho+3)}\;(\mathrm{mod.}\,n). \tag*{(11.)} \]
If we put back the value $\frac{1}{8}(q - 5)$ in place of $\varrho$, the total exponent of $m_1$ on the right becomes $\frac{5}{8}(q^2 - 1)$, so that
\[ \EISleg{-n}{m_1}^5 \equiv m_1^{\frac{5}{8}(q^2-1)}\;(\mathrm{mod.}\,n). \tag*{(12.)} \]
Now $n$ can be regarded as a monomial prime in the theory of numbers composed of eighth roots of unity, and then $q^2$ is the norm of its norm product $n^2$. Thus we have $m_1^{\frac{1}{8}(q^2-1)} \equiv \EISleg{m_1}{n}\;(\mathrm{mod.}\,n)$, and (12.) can hold only if
\[ \EISleg{-n}{m_1} = \EISleg{m_1}{n} = (-1)^{\lambda}\EISleg{n}{m_1}. \tag*{(13.)} \]

4) The two formulas (7.) and (13.) can be combined into the single formula
\[ \EISleg{n}{m_1} = (-1)^{\frac{1}{8}(q^2-1)\cdot\frac{1}{8}(p-1)}\EISleg{m_1}{n}. \tag*{(14.)} \]
\Pg{39:284} We need only keep in mind that $\frac{1}{8}(q^2-1)$ is even or odd according as $q \equiv 1$ or $\equiv 5 \;(\mathrm{mod.}\,8)$. This formula reduces $\EISleg{n}{h}$ to $\EISleg{h}{n}$ when $n$ is any \emph{ordinary} complex prime and $h$ a \emph{binomial} prime. It can be completed by showing that for a monomial primary prime $h$ the two symbols can also be related by an analogous formula. For $n = n_1 n_5$ this follows from what we have already proved, by multiplying the two formulas
\[ \EISleg{h}{n_1} = (-1)^{\frac{1}{8}(\boldsymbol{N}(h)^2-1)\pdot\frac{1}{8}(q-1)}\EISleg{n_1}{h} \quad \mathrm{and} \quad \EISleg{h}{n_5} = (-1)^{\frac{1}{8}(\boldsymbol{N}(h)^2-1)\pdot\frac{1}{8}(q-1)}\EISleg{n_5}{h}, \]
which follow from (14.) when $h$ is put in place of $n$ and $n_1$ or $n_5$ in place of $m_1$. If $h$ and $n$ are both $\equiv 3 + 2i \;(\mathrm{mod.}\,4)$, however, it follows easily from the definition itself that in this case $\EISleg{h}{n}$ means nothing other than the cube of the analogous symbol for biquadratic residues, and the assertion follows directly from the biquadratic reciprocity law. This completes the reciprocity law between two numbers of which one can be any ordinary prime and the other any prime composed of eighth roots of unity. By multiplying several such formulas and using the familiar reduction of the exponents in the reciprocity factors, we can easily deduce the following more general result for composite numbers:

``Let $\boldsymbol{A} + \boldsymbol{B}\omega$ and $\boldsymbol{C} + \boldsymbol{D}\omega$ be any two integers composed of eighth roots of unity, without a common factor, which are $\equiv 1 \;(\mathrm{mod.}\,2+2\omega)$, and set $\boldsymbol{N}(\boldsymbol{A}^2 - i\boldsymbol{B}^2) = \boldsymbol{K}$, $\boldsymbol{N}(\boldsymbol{C}^2 - i\boldsymbol{D}^2) = \boldsymbol{L}$. Then if the coefficient of $\omega$ vanishes in at least one of the two numbers (or in both), so that either $\boldsymbol{B}$ or $\boldsymbol{D} = 0$, we have:
\[ \EISleg{\boldsymbol{A}+\boldsymbol{B}\omega}{\boldsymbol{C}+\boldsymbol{D}\omega} = (-1)^{\frac{1}{8}(\boldsymbol{K}-1)\pdot\frac{1}{8}(\boldsymbol{L}-1)}\pdot\EISleg{\boldsymbol{C}+\boldsymbol{D}\omega}{\boldsymbol{A}+\boldsymbol{B}\omega}.\text{”} \]

5) In this reciprocity law the only restriction on the two primary numbers being compared is that one of them must be monomial (of the form $a + bi$). From it we can deduce the most general reciprocity law for any two primary numbers $\boldsymbol{A} + \boldsymbol{B}\omega$ and $\boldsymbol{C} + \boldsymbol{D}\omega$. From the identity
\[ \boldsymbol{C}(\boldsymbol{A} + \boldsymbol{B}\omega) - \boldsymbol{B}\omega(\boldsymbol{C} + \boldsymbol{D}\omega) = \boldsymbol{A}\boldsymbol{C} - \boldsymbol{B}\boldsymbol{D}i = \boldsymbol{E} \tag*{(15.)} \]
\Pg{39:285} we form as many congruences as it contains numbers, using each number in turn as the modulus, and then from each congruence we deduce an equation between the symbols with that modulus in the denominator. This procedure is sure to reach its goal, namely, to eliminate the superfluous symbols and leave a simple relation between $\EISleg{\boldsymbol{A}+\boldsymbol{B}\omega}{\boldsymbol{C}+\boldsymbol{D}\omega}$ and $\EISleg{\boldsymbol{C}+\boldsymbol{D}\omega}{\boldsymbol{A}+\boldsymbol{B}\omega}$ alone. For apart from the two given binomial numbers, (15.) contains only \emph{monomial} numbers, so all the symbols other than the two just written can be treated by the reciprocity law above once we have removed certain complex units, powers of $1+\omega$, or any common factors that may occur. In fact, for brevity, let $\EISleg{\alpha}{\beta}$ denote more generally the value of this symbol after any powers of $1+\omega$ or common factors have been removed from numerator and denominator, and let $(\alpha, \beta)$ denote the reciprocity factor that must be supplied to turn $\EISleg{\alpha}{\beta}$ into $\EISleg{\beta}{\alpha}$, so that $(\alpha, \beta) = \EISleg{\alpha}{\beta} : \EISleg{\beta}{\alpha}$. Then, generally speaking, for every equation of the form $\alpha = \beta + \gamma$ we can take the product $(\alpha, \beta)(\beta, \gamma)(\gamma, \alpha)$ to be a known quantity. For the equation gives the three congruences $\alpha \equiv \beta \;(\mathrm{mod.}\,\gamma)$, $\alpha \equiv \gamma \;(\mathrm{mod.}\,\beta)$, and $\beta \equiv -\gamma \;(\mathrm{mod.}\,\alpha)$, which reduce $\EISleg{\alpha}{\gamma}$ to $\EISleg{\beta}{\gamma}$, $\EISleg{\alpha}{\beta}$ to $\EISleg{\gamma}{\beta}$, and $\EISleg{\beta}{\alpha}$ to $\EISleg{\gamma}{\alpha}$, and hence, on multiplying, reduce $\EISleg{\alpha}{\beta}\EISleg{\beta}{\gamma}\EISleg{\gamma}{\alpha}$ to $\EISleg{\beta}{\alpha}\EISleg{\gamma}{\beta}\EISleg{\alpha}{\gamma}$, thus determining the product above. In every equation of the form $\alpha = \beta\delta + \gamma\varepsilon$ we can therefore also take the product
\[ (\alpha, \beta\delta)(\beta\delta, \gamma\varepsilon)(\gamma\varepsilon, \alpha) \quad \mathrm{or} \quad (\alpha, \beta)(\alpha, \delta)(\beta, \gamma)(\beta, \varepsilon)(\delta, \gamma)(\delta, \varepsilon)(\gamma, \alpha)(\varepsilon, \alpha) \]
to be a known quantity. Equation (15.) has the latter form $\alpha = \beta\delta + \gamma\varepsilon$, and only $\delta = \boldsymbol{A} + \boldsymbol{B}\omega$ and $\varepsilon = \boldsymbol{C} + \boldsymbol{D}\omega$ are binomial; the other three numbers are monomial. Of the eight\Sic{301} reciprocity factors in the product written a moment ago, only $(\delta, \varepsilon)$ contains two binomial elements; in the other seven\Sic{302} at least one element is always monomial. These latter reciprocity factors can thus be found from the reciprocity law above, and the eighth\Sic{303}, $(\boldsymbol{A} + \boldsymbol{B}\omega,\ \boldsymbol{C} + \boldsymbol{D}\omega)$, whose value is what concerns us \Pg{39:286} here, can be expressed in terms of them. As you can see, the investigation I have just sketched in outline presents no difficulties of principle. All that remains is to list the different cases that arise and go through them one by one, so that the most general reciprocity law can be stated in full and in its final form. This last step, together with an account of a few other methods that lead to the same goal, will be the subject of a paper devoted expressly to residues of eighth powers, which I hope will appear soon.

6) If we allow ourselves to depart from the usual form in which reciprocity laws are stated, all the cases can be summed up briefly in the following theorem, whose proof follows without difficulty from the principles just outlined: ``If $\mathfrak{A}$ and $\mathfrak{B}$ are any two odd binomial or monomial numbers without a common divisor, then, on setting $\mathfrak{A} \equiv \mathfrak{a}$, $\mathfrak{B} \equiv \mathfrak{b}$ $(\mathrm{mod.}\,(1+\omega)^{\mu})$, where $\mu$ denotes an exponent, independent of the numbers, that may be chosen arbitrarily above a certain bound,\footnote{To be quite safe, we can take 64 or an even higher power of 2 for $\mathrm{mod.}\,(1+\omega)^{\mu}$. It is very helpful here that a complete system of residues for such a modulus can be represented by products of powers of very few numbers.} and provided $\mathfrak{a}$ and $\mathfrak{b}$ are also relatively prime, we have
\[
\EISleg{\mathfrak{A}}{\mathfrak{B}} : \EISleg{\mathfrak{B}}{\mathfrak{A}} = \EISleg{\mathfrak{a}}{\mathfrak{b}} : \EISleg{\mathfrak{b}}{\mathfrak{a}}; \tag*{(\textit{A}.)}
\]
and from the same principles we get, in corresponding form, the supplementary theorems for the character of the numbers $\omega$, $e$, and $1+\omega$:
\[
\EISleg{\omega}{\mathfrak{B}} = \EISleg{\omega}{\mathfrak{b}}, \quad \EISleg{e}{\mathfrak{B}} = \EISleg{e}{\mathfrak{b}}, \quad \EISleg{1+\omega}{\mathfrak{B}} = \EISleg{1+\omega}{\mathfrak{b}}, \tag*{(\textit{B}.)}
\]
the first two of which are already contained in (\emph{A}.) as special cases.''

It might not be out of place to adopt this new form of stating the fundamental theorems in general for the higher power residues that have not yet been investigated. In a purely theoretical inquiry it spares us from distinguishing a long series of cases, which, in the words of the great mathematician, takes \emph{plus laboris quam artis} [more labor than skill]. For example, let $\lambda$ be a real odd prime or a power of one, $\zeta$ a primitive $\lambda$th root of unity, and the numbers in question polynomials in $\zeta$, while the symbols refer to the theory of $\lambda$th power residues. For \Pg{39:287} this theory, too, we will be able to state the most general reciprocity law in the form (\emph{A}.), where the numbers to be compared, $\mathfrak{A}$ and $\mathfrak{B}$, which have neither a common divisor nor the divisor $1 - \zeta$, are reduced to the simplest possible $\mathfrak{a}$ and $\mathfrak{b}$ by means of the congruences $\mathfrak{A} \equiv \mathfrak{a}$, $\mathfrak{B} \equiv \mathfrak{b}$ $\;(\mathrm{mod.}\,(1 - \zeta)^{\mu})$, in which the exponent $\mu$ depends only on $\lambda$. The supplementary theorems for the number $1 - \zeta$ and for complex units will take a form similar to relations (\emph{B}.). By using a single form like this that covers all cases throughout the investigation, we make the investigation easier; at the end, \emph{a posteriori}, we can still analyze the final result case by case if we like. Since the simplest values of $\mathfrak{a}$ and $\mathfrak{b}$ give only a finite number of combinations, which can moreover be expressed by products of powers of a still smaller set of numbers, the only difficulty is the increasing length of the calculation. But even in further applications of the reciprocity laws to other theories, for whose sake such a definitive analysis might be undertaken, the comprehensive form above makes it easier to carry the reasoning further. In the usual form we can secure these advantages only with trouble and, in a sense, only by working back to the comprehensive form; for even if the different cases that arise could be combined into a single formula in the usual way, that formula would hardly be simple enough to spare us from breaking it down again at every single application. Thus even in applying the quadratic\footnote{This, by the way, is an exception here, since the distinction between positive and negative numbers cannot be represented by congruences.} reciprocity law, we tacitly reduce the two numbers to be compared to their least residues $(\mathrm{mod.}\,4)$, and when we have to determine $\EISleg{2}{p}$, we use for $p$ its residue $(\mathrm{mod.}\,8)$. This new form, which simplifies the reasoning without making the applications harder, might give some good hints even for the \emph{proof} of the higher fundamental theorems, especially if we try to base the proof on a generalization of the lemma that \emph{Gauss} gave in the last part of his ``Theoria res. biq. No.~71''. A further development of these ideas is the subject of a paper that will follow here shortly.

\par\Needspace{24\baselineskip}%
\Paper{E45}{27}{On a simple means of finding the higher reciprocity laws and the supplementary theorems that go with them}{By Dr.~G. Eisenstein, lecturer at the University of Berlin.}{}{Journal für die reine und angewandte Mathematik 39 (1850), pp.~351--364 (\emph{Mathematische Werke}, no.~36)}{Crelle 39 (1850)}{On a simple means of finding the higher reciprocity laws and the supplementary theorems that go with them}%
\par\Needspace{5\baselineskip}%
\Pg{39:351}%
\Keep\Sec{§~1.}{§ 1}

With the higher reciprocity laws the real scientific interest no doubt lies in the \emph{proofs}. Still, it may be worth showing here how easily the \emph{theorems themselves} can be found, without any tiring calculation, by a peculiar kind of induction; besides, along the way we find ourselves led to several other interesting considerations.

Rather than take the most general case, let us take one of great generality, enough to show that the method applies without restriction. Let $\lambda$ be a positive odd prime and $\zeta$ a primitive $\lambda$th root of unity. Latin letters will in general denote complex integers composed of such roots of unity, that is, polynomials in $\zeta$ with integer coefficients. We also assume that they do \emph{not} contain the factor $1 - \zeta = \eta$. Finally, the symbols $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}$ and so on\footnote{For the definition of these symbols, see below.} are to refer to the theory of $\lambda$th power residues. Everything comes down to finding the ratio $\EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}}$, which I denote by $(\boldsymbol{A}, \boldsymbol{B})$. Since both symbols represent certain powers of $\zeta$, their ratio too is a power of $\zeta$, so we can set $(\boldsymbol{A}, \boldsymbol{B}) = \EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}} = \zeta^{\varphi(\boldsymbol{A}, \boldsymbol{B})}$. We can regard the exponent $\varphi(\boldsymbol{A}, \boldsymbol{B})$ as a function, \emph{not} directly of $\boldsymbol{A}$ and $\boldsymbol{B}$, but of the integer elements that occur in the two complex numbers. It goes without saying that $\boldsymbol{A}$ and $\boldsymbol{B}$ are assumed to have no common divisor.

The very heart of what follows is to reduce the ratio $\EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}} = (\boldsymbol{A}, \boldsymbol{B})$ to the analogous \Pg{39:352} ratio $\EISleg{\boldsymbol{A}'}{\boldsymbol{B}'}:\EISleg{\boldsymbol{B}'}{\boldsymbol{A}'} = (\boldsymbol{A}', \boldsymbol{B}')$ for two complex numbers $\boldsymbol{A}'$, $\boldsymbol{B}'$ that are as simple as possible and are chosen so that $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{A}', \boldsymbol{B}')$. This relation will hold if we can choose $\boldsymbol{A}'$, $\boldsymbol{B}'$ so that $\varphi(\boldsymbol{A}, \boldsymbol{B}) \equiv \varphi(\boldsymbol{A}', \boldsymbol{B}') \;(\mathrm{mod.}\,\lambda)$. However complicated the function $\varphi(\boldsymbol{A}, \boldsymbol{B})$, the exponent of the reciprocity factor, may be, it is natural to take it to be a polynomial in the elements that occur in $\boldsymbol{A}$ and $\boldsymbol{B}$ (the factors multiplying the powers of $\zeta$), with rational numerical coefficients.\footnote{For the ordinary quadratic reciprocity law, which determines the ratio $\EISleg{p}{q}:\EISleg{q}{p}$, this function is $\frac{1}{4}(p - 1)(q - 1)$.} Now if the numerical coefficients in $\varphi(\boldsymbol{A}, \boldsymbol{B})$ are integers, or at least do not have $\lambda$ as a factor in their denominators, it is enough to set $\boldsymbol{A} \equiv \boldsymbol{A}'$, $\boldsymbol{B} \equiv \boldsymbol{B}' \;(\mathrm{mod.}\,\lambda)$ to infer $\varphi(\boldsymbol{A}, \boldsymbol{B}) \equiv \varphi(\boldsymbol{A}', \boldsymbol{B}') \;(\mathrm{mod.}\,\lambda)$. But if those numerical coefficients do have $\lambda$ as a factor in their denominators, as they might, and if $\lambda^{\mu}$ denotes the highest power of $\lambda$ dividing their common denominator, the congruences $\boldsymbol{A} \equiv \boldsymbol{A}'$, $\boldsymbol{B} \equiv \boldsymbol{B}'$ will have to hold for $\mathrm{mod.}\,\lambda^{\mu+1}$, or for an even higher power of $\lambda$, if we are to infer $\varphi(\boldsymbol{A}, \boldsymbol{B}) \equiv \varphi(\boldsymbol{A}', \boldsymbol{B}') \;(\mathrm{mod.}\,\lambda)$ from them. Since any power of $\lambda$, when used as a modulus, can be replaced by a power of $\eta = 1 - \zeta$ whose exponent is $\lambda - 1$ times as large, we will have $\varphi(\boldsymbol{A}, \boldsymbol{B}) \equiv \varphi(\boldsymbol{A}', \boldsymbol{B}') \;(\mathrm{mod.}\,\lambda)$, hence $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{A}', \boldsymbol{B}')$, if in the congruences $\boldsymbol{A} \equiv \boldsymbol{A}' \;(\mathrm{mod.}\,\eta^{\sigma})$, $\boldsymbol{B} \equiv \boldsymbol{B}' \;(\mathrm{mod.}\,\eta^{\sigma})$ the exponent $\sigma$ exceeds a certain bound. There is no upper bound for this exponent of $\eta$, since the conclusion will hold \emph{a fortiori} if we increase the exponent.

To bring the lower bound for the exponent $\sigma$ down as far as possible, which is what we shall now do, we use the observation, easy to prove, that for every complex number $\boldsymbol{A}$ we can always take a congruence of the following form for $\mathrm{mod.}\,\eta^{\lambda+1}$:
\[ \boldsymbol{A} \equiv \boldsymbol{P} = g^{\alpha}(1 - k_1\eta)^{\alpha_1}(1 - k_2\eta^2)^{\alpha_2} \EISdots{3}\, (1 - k_{\lambda}\eta^{\lambda})^{\alpha_{\lambda}} \;(\mathrm{mod.}\,\eta^{\lambda+1}), \]
where $g$ is a real primitive root $\mathrm{mod.}\,\lambda$, $\alpha$ is a number from the list 0, 1, 2, 3, \EISdots{3} $\lambda - 2$, and $\alpha_1$, $\alpha_2$, \EISdots{3} $\alpha_{\lambda}$ are numbers from the list 0, 1, 2, \EISdots{3} $\lambda - 1$, while $k_1$, $k_2$, \EISdots{3} $k_{\lambda}$ are arbitrary complex integers that $\eta$ \Pg{39:353} does not divide. Further, if we set
\[ \boldsymbol{A} \equiv g^{\alpha}(1 - k_1\eta)^{\alpha_1'}(1 - k_2\eta^2)^{\alpha_2'} \EISdots{3} (1 - k_\lambda\eta^\lambda)^{\alpha_\lambda'}\;(\mathrm{mod.}\,\eta^\sigma), \]
where $\sigma$ is any number $> \lambda + 1$, the exponents $\alpha_1'$, $\alpha_2'$, \EISdots{3} $\alpha_\lambda'$ differ from the corresponding $\alpha_1$, $\alpha_2$, \EISdots{3} $\alpha_\lambda$ only by multiples of $\lambda$. Thus the same number $\boldsymbol{A}$ that is $\equiv \boldsymbol{P}\;(\mathrm{mod.}\,\eta^{\lambda+1})$ can be set $\equiv \boldsymbol{L}^\lambda\boldsymbol{P}$ with an arbitrarily high power of $\eta$ as modulus. If $\boldsymbol{Q}$ is a product like $\boldsymbol{P}$, such that $\boldsymbol{B} \equiv \boldsymbol{Q}\;(\mathrm{mod.}\,\eta^{\lambda+1})$, then in the same way $\boldsymbol{B} \equiv \boldsymbol{M}^\lambda\boldsymbol{Q}\;(\mathrm{mod.}\,\eta^\sigma)$. If, further, $a$ and $b$ are any two complex numbers satisfying the congruences $\boldsymbol{A} \equiv a\;(\mathrm{mod.}\,\eta^{\lambda+1})$, $\boldsymbol{B} \equiv b\;(\mathrm{mod.}\,\eta^{\lambda+1})$, then $a \equiv \boldsymbol{P}\;(\mathrm{mod.}\,\eta^{\lambda+1})$, $b \equiv \boldsymbol{Q}\;(\mathrm{mod.}\,\eta^{\lambda+1})$, and from this in turn $a \equiv l^\lambda\boldsymbol{P}$, $b \equiv m^\lambda\boldsymbol{Q}\;(\mathrm{mod.}\,\eta^\sigma)$. Now take $\sigma$ large enough to justify the inference above, that $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{A}', \boldsymbol{B}')$ follows from $\boldsymbol{A} \equiv \boldsymbol{A}'$, $\boldsymbol{B} \equiv \boldsymbol{B}'\;(\mathrm{mod.}\,\eta^\sigma)$. From $\boldsymbol{A} \equiv \boldsymbol{L}^\lambda\boldsymbol{P}$ and $\boldsymbol{B} \equiv \boldsymbol{M}^\lambda\boldsymbol{Q}\;(\mathrm{mod.}\,\eta^\sigma)$ we then get the equation $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{L}^\lambda\boldsymbol{P}, \boldsymbol{M}^\lambda\boldsymbol{Q})$, and likewise from $a \equiv l^\lambda\boldsymbol{P}$, $b \equiv m^\lambda\boldsymbol{Q}\;(\mathrm{mod.}\,\eta^\sigma)$ we get the equation $(a, b) = (l^\lambda\boldsymbol{P}, m^\lambda\boldsymbol{Q})$. By the nature of the symbols for $\lambda$th power residues, $\lambda$th powers can be dropped whenever they occur as factors, so here we can drop $\boldsymbol{L}^\lambda$, $\boldsymbol{M}^\lambda$, $l^\lambda$, and $m^\lambda$. This finally gives $(\boldsymbol{A}, \boldsymbol{B}) = (\boldsymbol{P}, \boldsymbol{Q}) = (a, b)$ if $\boldsymbol{A} \equiv a \equiv \boldsymbol{P}\;(\mathrm{mod.}\,\eta^{\lambda+1})$ and $\boldsymbol{B} \equiv b \equiv \boldsymbol{Q}\;(\mathrm{mod.}\,\eta^{\lambda+1})$. Hence it is quite enough to take $\lambda$ itself as the lower bound for $\sigma$ above, and we have the following theorem in general:

I. ``\emph{The ratio} $\EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}}$ \emph{does not change if} $\boldsymbol{A}$ \emph{and} $\boldsymbol{B}$ \emph{are replaced by their residues (mod. }$\eta^{\lambda+1}$\emph{) or (mod. }$\lambda\eta^2$\emph{);}'' we need only make sure that these residues too are relatively prime to each other.

Since, as we already noted and used in deriving the theorem just stated, every complex integer can be set congruent to a product of the form $\boldsymbol{P}\;(\mathrm{mod.}\,\eta^{\lambda+1})$, that very theorem reduces the comparison of any two complex numbers to comparing the factors of the product $\boldsymbol{P}$ with one another and with similar factors, perhaps for other values of the quantities $k$. To simplify the product $\boldsymbol{P}$ a little further, write $g^\lambda$, which is also a primitive root, in place of $g$; we can then leave the first factor of $\boldsymbol{P}$ out of the symbols altogether, since it is a $\lambda$th power. Finding $(\boldsymbol{A}, \boldsymbol{B})$ in general then comes down entirely to examining all quantities of the form $(1 - k_\mu\eta^\mu,\ 1 - k_\nu'\eta^\nu)$ for the values 1, 2, 3, \EISdots{3} $\lambda$ of $\mu$ and $\nu$ \Pg{39:354}. Notice that these quantities do not change if $k_\mu$ is changed by a multiple of $\eta^{\lambda+1-\mu}$ or $k'_\nu$ by a multiple of $\eta^{\lambda+1-\nu}$. This too follows from the theorem above, since it changes the numbers $1 - k_\mu\eta^\mu$ and $1 - k'_\nu\eta^\nu$ only by multiples of $\eta^{\lambda+1}$. We use the freedom in $k_\mu$ and $k'_\nu$ to avoid common divisors of the two numbers in the symbol $(1 - k_\mu\eta^\mu, 1 - k'_\nu\eta^\nu)$, as the meaning of that symbol requires. To simplify the results I take $k_\mu \equiv 1 \;(\mathrm{mod.}\,\eta^{\lambda+1-\mu})$, $k'_\nu \equiv 1 \;(\mathrm{mod.}\,\eta^{\lambda+1-\nu})$. Then $1 - k_\mu\eta^\mu \equiv 1 - \eta^\mu \;(\mathrm{mod.}\,\eta^{\lambda+1})$, $1 - k'_\nu\eta^\nu \equiv 1 - \eta^\nu \;(\mathrm{mod.}\,\eta^{\lambda+1})$, and $(1 - k_\mu\eta^\mu, 1 - k'_\nu\eta^\nu)$ becomes a quantity $= \varepsilon_{\mu,\nu}$ depending only on $\mu$ and $\nu$, which we can simply set $= (1 - \eta^\mu, 1 - \eta^\nu) = \varepsilon_{\mu,\nu}$ if $1 - \eta^\mu$ is relatively prime to $1 - \eta^\nu$. By the way, this last condition holds, as is easy to show, when $\mu$ is relatively prime to $\nu$. If we now set, in keeping with the assumptions just made,
\begin{gather*}
\boldsymbol{A} \equiv \mathfrak{a}^\lambda(1 - \eta)^{\alpha_1}(1 - \eta^2)^{\alpha_2}(1 - \eta^3)^{\alpha_3} \EISdots{3}\, (1 - \eta^\lambda)^{\alpha_\lambda} \;(\mathrm{mod.}\,\eta^{\lambda+1}), \tag*{(1.)}\\
\boldsymbol{B} \equiv \mathfrak{b}^\lambda(1 - \eta)^{\beta_1}(1 - \eta^2)^{\beta_2}(1 - \eta^3)^{\beta_3} \EISdots{3}\, (1 - \eta^\lambda)^{\beta_\lambda} \;(\mathrm{mod.}\,\eta^{\lambda+1}) \tag*{(2.)}
\end{gather*}
where, incidentally, the real integers $\mathfrak{a}$ and $\mathfrak{b}$ are congruent to the sums of the elements in $\boldsymbol{A}$ and $\boldsymbol{B}$, respectively, $(\mathrm{mod.}\,\lambda)$, and the exponents of $1 - \eta$, $1 - \eta^2$, and so on are taken from the list $0, 1, 2, \EISdots{3}\, \lambda - 1$, then in general
\[
\EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}} = (\boldsymbol{A}, \boldsymbol{B}) = \EISprod\varepsilon_{\mu,\nu}^{\alpha_\mu\beta_\nu} = \varepsilon_{1,1}^{\alpha_1\beta_1} \pdot \varepsilon_{1,2}^{\alpha_1\beta_2} \pdot \varepsilon_{2,1}^{\alpha_2\beta_1} \EISdots{3}\, \varepsilon_{\lambda,\lambda}^{\alpha_\lambda\beta_\lambda}. \tag*{(3.)}
\]

By entirely analogous reasoning we find the supplementary theorem:

II. ``\emph{That} $\EISleg{\eta}{\boldsymbol{A}}$ \emph{remains unchanged when} $\boldsymbol{A}$ \emph{is changed by multiples of} $\eta^{\lambda+1}$\emph{,}'' and that, assuming congruence (1.), the formula
\[
\EISleg{\eta}{\boldsymbol{A}} = \left(\frac{\eta}{1 - \eta}\right)^{\alpha_1}\left(\frac{\eta}{1 - \eta^2}\right)^{\alpha_2} \EISdots{3}\, \left(\frac{\eta}{1 - \eta^\lambda}\right)^{\alpha_\lambda} \tag*{(4.)}
\]
holds. These last assertions can also be deduced easily and with full rigor from the first theorem. For lack of space I can only sketch the argument: from an equation of the form $\boldsymbol{A} - a = \eta^{\lambda+1}\pdot c$, or of the form $(\boldsymbol{A} + a\eta^{\lambda+1}) - a = \eta^{\lambda+1}\pdot(c + a)$ if $c$ should be divisible by $\eta$, we derive three congruences and from them in turn equations between symbols, which allow us to express $\EISleg{\eta}{\boldsymbol{A}}$ in terms of $\EISleg{\eta}{a}$.

\par\Needspace{5\baselineskip}%
\Pg{39:355}%
\Keep\Sec{§~2.}{§ 2}

The quantities $\varepsilon$ have some remarkable properties that are easy to derive and make them immensely easier to compute. First, in general,
\[
\varepsilon_{\mu,\nu} = \varepsilon_{\mu,\mu+\nu}\pdot\varepsilon_{\mu+\nu,\nu}\pdot\EISleg{\eta}{1-\eta^{\mu+\nu}}^{\nu}. \tag*{(5.)}
\]
For if we set $1-\eta^{\mu} = h_{\mu}$, $1-\eta^{\nu} = h_{\nu}$, $1-\eta^{\mu+\nu} = h_{\mu+\nu}$, we get the identity $h_{\mu+\nu} - h_{\nu} = \eta^{\nu}h_{\mu}$. The congruences $h_{\mu+\nu} \equiv h_{\nu} \;(\mathrm{mod.}\,h_{\mu})$, $h_{\mu+\nu} \equiv \eta^{\nu}h_{\mu} \;(\mathrm{mod.}\,h_{\nu})$, and $(-1)^{\lambda}h_{\nu} \equiv \eta^{\nu}h_{\mu}$ $(\mathrm{mod.}\,h_{\mu+\nu})$ that follow from it give, in that order, the equations between symbols $\EISleg{h_{\mu+\nu}}{h_{\mu}} = \EISleg{h_{\nu}}{h_{\mu}}$, $\EISleg{h_{\mu+\nu}}{h_{\nu}} = \EISleg{\eta^{\nu}}{h_{\nu}}\EISleg{h_{\mu}}{h_{\nu}} = \EISleg{h_{\mu}}{h_{\nu}}$, and $\EISleg{h_{\nu}}{h_{\mu+\nu}} = \EISleg{\eta}{h_{\mu+\nu}}^{\nu}\EISleg{h_{\mu}}{h_{\mu+\nu}}$. Combining these in the right way gives formula (5.) at once if we recall that $\varepsilon_{\mu,\nu} = (h_{\mu}, h_{\nu}) = \EISleg{h_{\mu}}{h_{\nu}} : \EISleg{h_{\nu}}{h_{\mu}}$, and so on. There is nothing to object to in this proof as long as $\mu$ is relatively prime to $\nu$, and hence $1-\eta^{\mu}$ to $1-\eta^{\nu}$.\footnote{The common factor $1-\eta$ does not count, because it is equal to the unit $\zeta$, since from $\eta = 1-\zeta$ we get $\zeta = 1-\eta$.} Otherwise, for full rigor, $h_{\mu}$, $h_{\nu}$, and $h_{\mu+\nu}$ must be replaced by other numbers $\equiv \;(\mathrm{mod.}\,\eta^{\lambda+1})$ to them. If we set $h_{\mu} = 1-\eta^{\mu}-l\eta^{\lambda+1}$, $h_{\nu} = 1-\eta^{\nu}$, we again have $h_{\mu+\nu} - h_{\nu} = \eta^{\nu}h_{\mu}$ if we take $h_{\mu+\nu} = 1-\eta^{\mu+\nu}-l\eta^{\nu}\pdot\eta^{\lambda+1}$. We can be sure here that $h_{\mu}$ has no common divisor with $h_{\nu}$ if we choose $l\eta^{\lambda+1}$ as a power of $\eta$ whose exponent is $> \lambda$ and \emph{divisible} by $\nu$. For then $1-l\eta^{\lambda+1}$ is divisible by $1-\eta^{\nu}$, and so $1-l\eta^{\lambda+1}-\eta^{\mu} = h_{\mu}$ is relatively prime to $1-\eta^{\nu}$. The rest of the reasoning changes only slightly, and here we must also use theorem II. By the way, $\varepsilon_{\mu,\nu} = 1$ always holds when $\mu$ has a common divisor with $\nu$, and also when $\mu = \nu$.

A second property is that
\[
\varepsilon_{\mu,\nu} = 1 \;\;\mathrm{holds} \tag*{(6.)}
\]
whenever either index $\mu$ or $\nu$ exceeds the prime $\lambda$. For if we set $h_{\mu} = 1-\eta^{\mu}-l\eta^{\lambda+1}$, $h_{\nu} = 1-\eta^{\nu}-l'\eta^{\lambda+1}$, we have $\varepsilon_{\mu,\nu} = (h_{\mu}, h_{\nu})$. Now if $\mu > \lambda$, we have $h_{\mu} \equiv 1 \;(\mathrm{mod.}\,\eta^{\lambda+1})$, so by theorem I., $\varepsilon_{\mu,\nu} = (1, h_{\nu}) = 1$; and if $\nu > \lambda$, we have $h_{\nu} \equiv 1 \;(\mathrm{mod.}\,\eta^{\lambda+1})$, so by theorem I., $\varepsilon_{\mu,\nu} = (h_{\mu}, 1) = 1$.

Formula (5.) simplifies when we take a closer look at the symbols of the form $\EISleg{\eta}{1-\eta^{\mu}}$. Such a symbol \Pg{39:356} is always $=1$, with the sole exception of the special case $\mu=\lambda$. For if $\mu>\lambda$, setting $1-\eta^{\mu}=h_{\mu}$ again, we have $h_{\mu}\equiv 1\;(\mathrm{mod.}\,\eta^{\lambda+1})$, hence by theorem II. $\EISleg{\eta}{h_{\mu}}=\EISleg{\eta}{1}=1$. Further, in general $\eta^{\mu}\equiv 1\;(\mathrm{mod.}\,h_{\mu})$, so $\EISleg{\eta^{\mu}}{h_{\mu}}=\EISleg{\eta}{h_{\mu}}^{\mu}=1$, from which it follows easily that $\EISleg{\eta}{h_{\mu}}=1$ as well, except when $\mu\equiv 0\;(\mathrm{mod.}\,\lambda)$. If we set the as yet unknown symbol $\EISleg{\eta}{1-\eta^{\lambda}}=\delta$, (5.) gives $\varepsilon_{\mu,\nu}=\varepsilon_{\mu,\mu+\nu}\pdot\varepsilon_{\mu+\nu,\nu}$ when $\mu+\nu\lessgtr\lambda$, and $\varepsilon_{\mu,\nu}=\varepsilon_{\mu,\mu+\nu}\pdot\varepsilon_{\mu+\nu,\nu}\pdot\delta^{\nu}$ when $\mu+\nu=\lambda$. If we also set $\varepsilon_{\mu,\nu}=\delta^{\varkappa_{\mu,\nu}}$ in general, we get the following formulas for forming the exponents $\varkappa$:
\[ \tag*{(7.)} \left\{\begin{array}{l} 1^{\circ}.\;\; \varkappa_{\mu,\nu}\equiv\varkappa_{\mu,\mu+\nu}+\varkappa_{\mu+\nu,\nu}\;(\mathrm{mod.}\,\lambda),\quad \mathrm{if}\;\; \mu+\nu<\lambda, \\ 2^{\circ}.\;\; \varkappa_{\mu,\nu}\equiv 0,\quad \mathrm{if}\;\; \mu+\nu>\lambda, \\ 3^{\circ}.\;\; \varkappa_{\mu,\nu}\equiv \nu,\quad \mathrm{if}\;\; \mu+\nu=\lambda. \end{array}\right. \]
With these formulas the values of the numbers $\varkappa_{\mu,\nu}$ are very easy to compute, in either of two ways. We can take each \emph{individual} $\varkappa$ to be computed and use 1$^{\circ}$. to replace it by new $\varkappa$ with increasing indices until we reach only ones determined by 2$^{\circ}$. or 3$^{\circ}$; or, what is preferable for making a \emph{table}, we can go the other way, starting with the combinations $\mu$, $\nu$ for which $\mu+\nu$ is largest and working back to those for which the sum $\mu+\nu$ takes smaller and smaller values. For a detailed investigation of these remarkable numbers I must, for lack of space, refer to a communication recently submitted to the Academy; I must also refrain from giving any examples.

The symbol $\delta=\EISleg{\eta}{1-\eta^{\lambda}}$, which still has to be determined, can be found by looking at a particular combination $\mu$, $\nu$ for which $\varepsilon_{\mu,\nu}$ can be found \emph{a priori}, independently of the present investigations, and the corresponding $\varkappa_{\mu,\nu}$ can also be given easily, much as we determine arbitrary constants in the theory of functions. The combination $\mu=1$, $\nu=\lambda-1$ is best for this: since for this combination $\mu+\nu=\lambda$, by 3$^{\circ}$. in (7.) we have $\varkappa_{1,\lambda-1}\equiv\lambda-1\equiv-1$ $(\mathrm{mod.}\,\lambda)$, hence $\varepsilon_{1,\lambda-1}=\delta^{-1}$, $\delta=\varepsilon_{1,\lambda-1}^{-1}$. Further, $\varepsilon_{1,\lambda-1}=(1-\eta,\ 1-\eta^{\lambda-1})$ $=(\zeta,\ 1-\eta^{\lambda-1})=\EISleg{\zeta}{1-\eta^{\lambda-1}}:\EISleg{1-\eta^{\lambda-1}}{\zeta}=\EISleg{\zeta}{1-\eta^{\lambda-1}}$. If, in general, we denote the product of the $\lambda-1$ values of the complex number $\boldsymbol{A}$ by $\mathfrak{N}(\boldsymbol{A})$ \Pg{39:357} $= 1 + \lambda\varLambda(\boldsymbol{A})$, then $\EISleg{\zeta}{\boldsymbol{A}} = \zeta^{\varLambda(\boldsymbol{A})}$, and in particular $\varepsilon_{1,\lambda-1} = \zeta^{\varLambda(1-\eta^{\lambda-1})}$. To find the exponent of this power of $\zeta$, we need only determine $\mathfrak{N}(1-\eta^{\lambda-1}) = (1-(1-\zeta)^{\lambda-1})(1-(1-\zeta^2)^{\lambda-1}) \EISdots{3} (1-(1-\zeta^{\lambda-1})^{\lambda-1})$ for $\mathrm{mod.}\,\lambda^2$. Since in this product $\EISprod_{\mu=1}^{\mu=\lambda-1}\{1-(1-\zeta^{\mu})^{\lambda-1}\}$ the second term $(1-\zeta^{\mu})^{\lambda-1}$ of each factor is divisible by $\lambda$, the product is $\equiv 1 - \EISsum_{\mu=1}^{\mu=\lambda-1}(1-\zeta^{\mu})^{\lambda-1}$ $(\mathrm{mod.}\,\lambda^2)$. If we expand $(1-\zeta^{\mu})^{\lambda-1}$ by the binomial theorem and carry the summation over $\mu$ through to the individual terms of the expansion, we get $\mathfrak{N}(1-\eta^{\lambda-1}) \equiv 1-(\lambda-1)+(\lambda-1)\EISsum\zeta^{\mu} - \frac{1}{2}(\lambda-1)(\lambda-2)\EISsum\zeta^{2\mu} + \EISdots{3} - \EISsum\zeta^{(\lambda-1)\mu}$ $(\mathrm{mod.}\,\lambda^2)$. All the sums occurring here take the value $-1$, so $\mathfrak{N}(1-\eta^{\lambda-1}) \equiv 1-\lambda+\{1-(\lambda-1)+\frac{1}{2}(\lambda-1)(\lambda-2) - \EISdots{3} + 1\}$ $(\mathrm{mod.}\,\lambda^2)$ $= 1-\lambda+(1-1)^{\lambda-1} = 1-\lambda$, and thus finally $\varLambda(1-\eta^{\lambda-1}) \equiv -1$ $(\mathrm{mod.}\,\lambda)$, $\varepsilon_{1,\lambda-1} = \zeta^{-1}$, and $\delta = \varepsilon^{-1}_{1,\lambda-1} = \zeta$. Let us combine this result with the earlier observation about the symbols $\EISleg{\eta}{1-\eta^{\mu}}$ in the formula
\[ \EISleg{\eta}{1-\eta^{\mu}} = 1 \;\mathrm{or}\; = \zeta \tag*{(8.)} \]
according as $\mu \lessgtr \lambda$ or $\mu = \lambda$.

\Sec{§~3.}{§ 3}

Putting in the very simple value $\delta = \zeta$ and using the numbers $\varkappa$, we have $\varepsilon_{\mu,\nu} = \zeta^{\varkappa_{\mu,\nu}}$. Formula (3.) can therefore be written as follows:
\[ \varphi(\boldsymbol{A}, \boldsymbol{B}) = \EISsum\varkappa_{\mu,\nu}\alpha_{\mu}\beta_{\nu} = \varkappa_{1,1}\alpha_1\beta_1 + \varkappa_{1,2}\alpha_1\beta_2 + \varkappa_{2,1}\alpha_2\beta_1 + \EISdots{3}, \tag*{(9.)} \]
and by (8.) formula (4.) becomes simply
\[ \EISleg{\eta}{\boldsymbol{A}} = \zeta^{\alpha_{\lambda}}. \tag*{(10.)} \]

Because the $\varkappa$ vanish as specified in (7.) 2°, all terms on the right in (9.) for which $\mu+\nu > \lambda$ drop out of the sum; in particular, there are no terms containing $\alpha_{\lambda}$ or $\beta_{\lambda}$. We can therefore replace congruences (1.) and (2.), which serve to determine the $\alpha$ and $\beta$, by the following simpler ones that follow from them:
\[ \left\{\begin{array}{l} \boldsymbol{A} \equiv \mathfrak{a}^{\lambda}(1-\eta)^{\alpha_1}(1-\eta^2)^{\alpha_2}(1-\eta^3)^{\alpha_3} \EISdots{3} (1-\eta^{\lambda-1})^{\alpha_{\lambda-1}} \\ \boldsymbol{B} \equiv \mathfrak{b}^{\lambda}(1-\eta)^{\beta_1}(1-\eta^2)^{\beta_2}(1-\eta^3)^{\beta_3} \EISdots{3} (1-\eta^{\lambda-1})^{\beta_{\lambda-1}} \end{array}\right. (\mathrm{mod.}\,\eta^{\lambda}). \tag*{(11.)} \]
We need to know $\alpha_{\lambda}$ only to give the value of \Pg{39:358} $\EISleg{\eta}{\boldsymbol{A}}$ by (10.). We can simplify these congruences still further if we impose a restriction on $\boldsymbol{A}$ and $\boldsymbol{B}$, one that can always be achieved by multiplying by a power of $\zeta$, namely, that the exponents of $1 - \eta = \zeta$, that is, $\alpha_1$ and $\beta_1$, vanish (are divisible by $\lambda$). Under this assumption the terms with $\alpha_{\lambda-1}$ and $\beta_{\lambda-1}$ drop out of (9.) as well. Since these two exponents turn out to be unnecessary, it is enough to take the congruences only for $\mathrm{mod.}\,\eta^{\lambda-1}$ or, what comes to the same thing, for $\mathrm{mod.}\,\lambda$; and since in addition $\mathfrak{a}^{\lambda} \equiv \mathfrak{a}$, $\mathfrak{b}^{\lambda} \equiv \mathfrak{b}$ $\;(\mathrm{mod.}\,\lambda)$, we need write only
\[ \tag*{(12.)} \left\{\begin{array}{l} \boldsymbol{A} \equiv \mathfrak{a}\Sic{305}(1 - \eta^2)^{\alpha_2}(1 - \eta^3)^{\alpha_3} \EISdots{3} (1 - \eta^{\lambda-2})^{\alpha_{\lambda-2}} \\ \boldsymbol{B} \equiv \mathfrak{b}(1 - \eta^2)^{\beta_2}(1 - \eta^3)^{\beta_3} \EISdots{3} (1 - \eta^{\lambda-2})^{\beta_{\lambda-2}} \end{array}\right. \;(\mathrm{mod.}\,\lambda). \]
In this case $\boldsymbol{A}$ and $\boldsymbol{B}$ are congruent to real numbers $\;(\mathrm{mod.}\,\eta^2)$ and are to be called \emph{primary}.

I will now show how we can also find the exponents $\alpha$, $\beta$ that occur in (9.) by a peculiar kind of logarithmic expansion, and so dispense with those congruences altogether. To avoid unnecessary complications, however, I restrict myself to primary values of the numbers $\boldsymbol{A}$ and $\boldsymbol{B}$. In the irreducible equation satisfied by $\eta$, namely $\frac{1 - \zeta^{\lambda}}{1 - \zeta} = \frac{1 - (1 - \eta)^{\lambda}}{\eta} = \lambda - \frac{1}{2}\lambda(\lambda - 1)\eta + \EISdots{3} - \lambda\eta^{\lambda-2} + \eta^{\lambda-1} = 0$, all the coefficients except that of the highest term $\eta^{\lambda-1}$ are divisible by $\lambda$. So if we expand both sides of congruences (12.) in ascending powers of $\eta$ and stop before the terms in $\eta^{\lambda-1}$, the corresponding coefficients will differ only by multiples of $\lambda$. The same holds if we take logarithms of both sides before expanding. First, then, write $\boldsymbol{A}$ and $\boldsymbol{B}$ as functions of $\eta$ in the form
\begin{align*}
\boldsymbol{A} &= \boldsymbol{A}(\zeta) = \boldsymbol{A}(1 - \eta) = \boldsymbol{A}(1) - \boldsymbol{A}'(1)\eta + \frac{1}{2}\boldsymbol{A}''(1)\eta^2 - \mathrm{etc.} \\
\boldsymbol{B} &= \boldsymbol{B}(\zeta) = \boldsymbol{B}(1 - \eta) = \boldsymbol{B}(1) - \boldsymbol{B}'(1)\eta + \frac{1}{2}\boldsymbol{B}''(1)\eta^2 - \mathrm{etc.},
\end{align*}
where the primary condition is expressed by $\boldsymbol{A}'(1) = \boldsymbol{B}'(1) = 0$ or at least $\boldsymbol{A}'(1) \equiv \boldsymbol{B}'(1) \equiv 0 \;(\mathrm{mod.}\,\lambda)$. Then, treating $\eta$ for a moment as an indeterminate, expand $\log\boldsymbol{A}(1 - \eta)$ and $\log\boldsymbol{B}(1 - \eta)$ as follows:
\[ \tag*{(13.)} \left\{\begin{array}{l} \log\boldsymbol{A} = \log\boldsymbol{A}(1) + \alpha_1\log(1 - \eta) + \alpha_2\log(1 - \eta^2) + \alpha_3\log(1 - \eta^3) + \EISdots{3}, \\ \log\boldsymbol{B} = \log\boldsymbol{B}(1) + \beta_1\log(1 - \eta) + \beta_2\log(1 - \eta^2) + \beta_3\log(1 - \eta^3) + \EISdots{3}. \end{array}\right. \]
\Pg{39:359} There is always only one way to do this, and $\alpha_1$ and $\beta_1$ vanish when $\boldsymbol{A}'(1)$ and $\boldsymbol{B}'(1)$ vanish, respectively. If we go only as far as $\alpha_{\lambda-2}$ and $\beta_{\lambda-2}$ in the two expansions, the coefficients will be exactly the numbers denoted by the same letters above, or at least will be congruent to them once we remove any denominators with the aid of the modulus $\lambda$. Hence
\[ \varphi(\boldsymbol{A}, \boldsymbol{B}) = \varkappa_{2,2}\alpha_2\beta_2 + \varkappa_{2,3}\alpha_2\beta_3 + \varkappa_{3,2}\alpha_3\beta_2 + \mathrm{etc.}, \tag*{(14.)} \]
where the series breaks off of itself because the $\varkappa$ vanish, and the quantities $\alpha$, $\beta$ are to be taken from (13.).

The coefficients of the logarithmic expansions in (13.), which must be carried only up to, but not including, the term in $\log(1-\eta^{\lambda-1})$, are linear combinations of the coefficients that occur in the ordinary expansions of $\log\boldsymbol{A}(1-\eta)$ and $\log\boldsymbol{B}(1-\eta)$ in ascending powers of $\eta$. For if, still treating $\eta$ as an indeterminate, we set
\begin{align*}
\log\boldsymbol{A}(1-\eta) &= \log\boldsymbol{A}(1) + a_1\eta + a_2\eta^2 + a_3\eta^3 + \EISdots{3} \\
\log\boldsymbol{B}(1-\eta) &= \log\boldsymbol{B}(1) + b_1\eta + b_2\eta^2 + b_3\eta^3 + \EISdots{3},
\end{align*}
then from the formulas
\[ \log(1-\eta) = -\eta - \frac{1}{2}\eta^2 - \frac{1}{3}\eta^3 - \mathrm{etc.}, \quad \log(1-\eta^2) = -\eta^2 - \frac{1}{2}\eta^4 - \frac{1}{3}\eta^6 - \mathrm{etc.}, \]
or in general
\[ \log(1-\eta^{\mu}) = -\eta^{\mu} - \frac{1}{2}\eta^{2\mu} - \frac{1}{3}\eta^{3\mu} - \mathrm{etc.}, \]
we need only work the other way and express the powers of $\eta$ linearly in terms of $\log(1-\eta)$, $\log(1-\eta^2)$, and so on to get the expansions of the form (13.). Inverting a series in this way is a familiar problem, first treated, if I am not mistaken, by \emph{Möbius} in vol.~9 of this journal, p.~105 ff. In general we find
\begin{align*}
z = -\log(1-z) + \frac{1}{2}\log(1-z^2) + \frac{1}{3}\log(1-z^3) + \frac{1}{5}\log(1-z^5)& \\
- \frac{1}{6}\log(1-z^6) + \mathrm{etc.}&,
\end{align*}
where the only powers of $z$ that occur on the right are those whose exponent has no square divisor, and the sign $+$ or $-$ applies according as the number of distinct prime factors dividing that exponent is odd or even. Thus we get $\alpha_1 = -a_1$, $\alpha_2 = -a_2 + \frac{1}{2}a_1$, $\alpha_3 = -a_3 + \frac{1}{3}a_1$, and so on, $\alpha_6 = -a_6 + \frac{1}{2}a_3 + \frac{1}{3}a_2 - \frac{1}{6}a_1\Sic{306}$, and so on. For the general expression for $\alpha_{\mu}$ in terms of the coefficients $a$, the signs and numerical factors can be read off from the expanded product $-\left(1-\frac{1}{p}\right)\left(1-\frac{1}{q}\right)\EISdots{3}$, where $p$, $q$, \EISdots{3} are the distinct prime factors of $\mu$; the $\beta$ are expressed in terms of the $b$ in the same way.

\leavevmode \Pg{39:360} Thus the exponent $\varphi(\boldsymbol{A}, \boldsymbol{B})$ of the reciprocity factor $(\boldsymbol{A}, \boldsymbol{B}) = \EISleg{\boldsymbol{A}}{\boldsymbol{B}} : \EISleg{\boldsymbol{B}}{\boldsymbol{A}}$ is an expression \emph{linear} both in the coefficients of the expansion of $\log \boldsymbol{A} = \log \boldsymbol{A}(1 - \eta)$ in ascending powers of $\eta$ and in those of the analogous expansion of $\log \boldsymbol{B}$, and quadratic in the two sets of coefficients taken together. We need only carry the expansions up to, but not including, $\eta^{\lambda-1}$. The numerical factors in the expression can either be assembled from what precedes or found directly by some method of interpolation. If we set $\varphi(\boldsymbol{A}, \boldsymbol{B}) = \EISsum k_{\mu,\nu} a_{\mu} b_{\nu}$, then to find $k_{\sigma,\tau}$ we need only look for two complex numbers as particular values of $\boldsymbol{A}$ and $\boldsymbol{B}$ for which $a_{\mu}$ and $b_{\nu}$ always vanish except for the fixed combination $\mu = \sigma$, $\nu = \tau$. Such numbers are
\begin{gather*}
1 + \eta^{\sigma} + \frac{1}{2}\eta^{2\sigma} + \frac{\eta^{3\sigma}}{2\pdot 3} + \EISdots{3} + l\eta^{\lambda-1} = u_{\sigma},\\
1 + \eta^{\tau} + \frac{1}{2}\eta^{2\tau} + \frac{\eta^{3\tau}}{2\pdot 3} + \EISdots{3} + l'\eta^{\lambda-1} = u_{\tau},
\end{gather*}
where the series must be cut off as soon as the exponents exceed $\lambda - 2$, and the arbitrary complex numbers $l$ and $l'$ serve only to avoid common factors between $u_{\sigma}$ and $u_{\tau}$. With these numbers $u$, we find $k_{\mu,\nu}$ from the equation
\[
\EISleg{u_{\mu}}{u_{\nu}} = \zeta^{k_{\mu,\nu}} \EISleg{u_{\nu}}{u_{\mu}} \quad \mathrm{or} \quad k_{\mu,\nu} = \varphi(u_{\mu}, u_{\nu}).
\]

It is not superfluous to recall once more that the last results have this simplicity only on the assumption that the values of $\boldsymbol{A}$ and $\boldsymbol{B}$ are primary. A closer look shows that without this assumption the logarithmic expansions must be carried one term further, and that the expression for $\varphi(\boldsymbol{A}, \boldsymbol{B})$ in (14.) must then be supplemented not only by the terms
\[
\varkappa_{1,1}\alpha_1\beta_1 + \varkappa_{1,2}\alpha_1\beta_2 + \varkappa_{2,1}\alpha_2\beta_1 + \varkappa_{1,3}\alpha_1\beta_3 + \varkappa_{3,1}\alpha_3\beta_1 + \mathrm{etc.}
\]
but also by the following two:
\[
\alpha_1 \varLambda \boldsymbol{B}(1) - \beta_1 \varLambda \boldsymbol{A}(1) = \frac{1}{\lambda}\{\alpha_1(\boldsymbol{B}(1)^{\lambda-1} - 1) - \beta_1(\boldsymbol{A}(1)^{\lambda-1} - 1)\}.
\]

In the special case where $\boldsymbol{B}$ is equal to a real integer $= q = \boldsymbol{B}(1)$, the entire expansion of $\log \boldsymbol{B}$ reduces to its first term \Pg{39:361} and we have simply
\[ \EISleg{\boldsymbol{A}}{q} = \EISleg{q}{\boldsymbol{A}} \]
if $\boldsymbol{A}$ is taken to be primary, that is, with $\boldsymbol{A}'(1) = 0$; without that assumption we have
\[ \EISleg{\boldsymbol{A}}{q} = \zeta^{\alpha_1 \varLambda(q)} \EISleg{q}{\boldsymbol{A}}, \]
where $\alpha_1 = \boldsymbol{A}'(1)$ and $\varLambda(q)$ is the function defined by the congruence $q^{\lambda-1} \equiv 1 + \lambda \varLambda(q) \;(\mathrm{mod.}\,\lambda^2)$. I gave a rigorous proof of this special case long ago by extending the principles of cyclotomy in a certain way.

Direct reciprocity $\EISleg{\boldsymbol{A}}{\boldsymbol{B}} = \EISleg{\boldsymbol{B}}{\boldsymbol{A}}$ holds in general when $\alpha_1, \alpha_2, \alpha_3, \EISdots{3}\, \alpha_{\frac{1}{2}(\lambda-1)}$ and likewise $\beta_1, \beta_2, \beta_3, \EISdots{3}\, \beta_{\frac{1}{2}(\lambda-1)}$ vanish; for since the factors $\varkappa$ themselves vanish when $\mu$ and $\nu$ are both $> \frac{1}{2}(\lambda-1)$, the whole value of $\varphi(\boldsymbol{A}, \boldsymbol{B})$ reduces to zero in this case. This happens when the expansions of $\log \boldsymbol{A}$ and $\log \boldsymbol{B}$ contain no powers of $\eta$ up to and including $\eta^{\frac{1}{2}(\lambda-1)}$; for that it is enough that $\boldsymbol{A}'(1)$, $\boldsymbol{A}''(1)$, \EISdots{3}\, $\boldsymbol{A}^{\frac{1}{2}(\lambda-1)}(1)$, as well as $\boldsymbol{B}'(1)$, $\boldsymbol{B}''(1)$, \EISdots{3}\, $\boldsymbol{B}^{\frac{1}{2}(\lambda-1)}(1)$, vanish. But whether it will always be possible to meet these conditions by multiplying the numbers by complex units must be left for further investigation. If we denote by $e_1, e_2, e_3, \EISdots{3}$ a system of fundamental units, of which there are $\frac{1}{2}(\lambda - 3)$ according to \emph{Dirichlet}, we would have to show that the determinant formed from the coefficients of $\eta$, $\eta^2$, \EISdots{3}\, $\eta^{\frac{1}{2}(\lambda-1)}$ in the expansions of $\log \zeta = \log(1 - \eta)$, $\log e_1$, $\log e_2$, \EISdots{3}\, $\log e_{\frac{1}{2}(\lambda-3)}$ can never be $\equiv 0 \;(\mathrm{mod.}\,\lambda)$. However that may be, to determine the unit that is to be introduced as a factor we will always have to return to the theory given here. We should also consider that if the numbers to be compared are specialized in this way, new supplementary theorems will be needed concerning the character of the complex units themselves.

Notice one more remarkable theorem that follows from these principles: we get $\varLambda(\boldsymbol{A})$ in $\mathfrak{N}(\boldsymbol{A}) \equiv 1 + \lambda \varLambda(\boldsymbol{A}) \;(\mathrm{mod.}\,\lambda^2)$ by expanding $\log \boldsymbol{A}$ in ascending powers of $\eta$, dropping from this expansion the terms whose exponent is $\geqq \lambda$, then setting $\eta = 1$ and replacing the first term $\log \boldsymbol{A}(1)$ by $\varLambda \boldsymbol{A}(1)$.

\par\Needspace{5\baselineskip}%
\Pg{39:362}%
\Keep\Sec{§~4.}{§ 4}

In closing I will add a few words about the definition of the symbols $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}$. There are difficulties that such a definition seems to face at first sight, but they can be overcome in other ways as well as by using the ideal prime factors introduced by \emph{Kummer}. Let $p$ be an ordinary odd prime different from $\lambda$, and $\mu$ the least exponent that makes $p^{\mu} \equiv 1 \;(\mathrm{mod.}\,\lambda)$. Set $p^{\mu} - 1 = \lambda q$, and denote by $\psi(\zeta)$ any polynomial with integer coefficients in a primitive $\lambda$th root of unity $\zeta$. Then $\psi(\zeta)^{p^{\mu}} = \psi(\zeta)^{\lambda q + 1} \equiv \psi(\zeta) \;(\mathrm{mod.}\,p)$, as one easily sees from the multinomial expansion of the power $\psi(\zeta)^{p^{\mu}}$. The difference $\psi(\zeta)^{\lambda q + 1} - \psi(\zeta)$, which is divisible by $p$, can be factored into the product of $\psi(\zeta)$ and $\lambda$ other factors of the form $\psi(\zeta)^{q} - \zeta^{\nu}$, in which $\nu$ takes the values $0, 1, 2, \EISdots{3}\, \lambda - 1$. In general $p$ cannot be distributed among these $\lambda + 1$ factors. But if we introduce the ideal prime factors of $p$, of which there are $\frac{\lambda - 1}{\mu}$ according to \emph{Kummer}, each of these prime divisors will divide one and only one of the $\lambda + 1$ factors above. If $\varpi$ is an ideal prime factor of $p$ that does not divide $\psi(\zeta)$, then the unique integral power of $\zeta$ for which the congruence $\psi(\zeta)^{q} \equiv \zeta^{\nu} \;(\mathrm{mod.}\,\varpi)$ holds is what I denote by $\EISleg{\psi(\zeta)}{\varpi} = \zeta^{\nu}$. Further, if $\varpi$, $\varpi'$, $\varpi''$, \EISdots{3} are all the ideal prime factors of any complex number $\chi(\zeta)$ that has no factor (not even an ideal one) in common with $\psi(\zeta)$, I denote by $\EISleg{\psi(\zeta)}{\chi(\zeta)}$ the product $\EISleg{\psi(\zeta)}{\varpi}\EISleg{\psi(\zeta)}{\varpi'}\EISleg{\psi(\zeta)}{\varpi''}\EISdots{3} = \EISleg{\psi(\zeta)}{\chi(\zeta)}$. The symbol $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}$ then has a perfectly definite meaning, whether $\boldsymbol{B}$ is an actual or an ideal complex number; the numerator $\boldsymbol{A}$, however, must be an actual complex number. In addition, $\boldsymbol{B}$ must be relatively prime to $\lambda$, so it must not be divisible by $1 - \zeta = \eta$. In stating the reciprocity law that compares $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}$ with $\EISleg{\boldsymbol{B}}{\boldsymbol{A}}$, we take $\boldsymbol{A}$ and $\boldsymbol{B}$ both to be \emph{actual} complex numbers, and we need to consider the ideal prime factors of $\boldsymbol{B}$ and $\boldsymbol{A}$ only in the \emph{definition} of these symbols; or at least it is helpful to consider them there. On another occasion I will show how these symbols can also be defined quite simply without introducing ideal prime factors.

\EISrule

\leavevmode \Pg{39:363} The considerations in this paper, which extend easily to arbitrary composite values of $\lambda$, rest on an unproved assumption. Its probability, however, comes very close to certainty, because we always reach the same result, however \emph{large} we take the value of the exponent $\sigma$ above in $\eta^{\sigma}$ (§~1) when making this assumption. But rigorous proofs are what I have always been after, so I set less store by these investigations, until I heard not long ago that other mathematicians too are looking for the higher reciprocity laws by way of induction. This in particular prompted me to publish the present work, so that I too might have a chance to make a few remarks on a subject to which I have long devoted all my energies, almost to the exclusion of everything else. In any case, it is plain how very different the almost wholly theoretical path taken here is from ordinary induction, in which, for particular values of $\lambda$, one might, say, compare the simplest complex numbers with one another up to a certain bound and find the reciprocity laws by checking a number of cases numerically.

To sum up in a few words what the considerations in this paper have accomplished: suppose there is any power at all of $\eta$, however high, by multiples of which $\boldsymbol{A}$ and $\boldsymbol{B}$ may be changed in the ratio $\EISleg{\boldsymbol{A}}{\boldsymbol{B}}:\EISleg{\boldsymbol{B}}{\boldsymbol{A}}$. On that assumption the paper gives a sure method for finding the lowest exponent of $\eta$ that satisfies the condition and then using this reduction to state the reciprocity law in full for all cases.

\EISrule

Now that I have finished writing this paper, there is unexpectedly still a little room. I will use it to add a couple of remarks to what precedes.

1) I remarked in passing above that $1 - \eta^{\mu}$ cannot have a common divisor with $1 - \eta^{\nu}$ if $\mu$ is relatively prime to $\nu$. Here I will prove that these two complex numbers have the \emph{greatest} common divisor $1 - \eta^{\theta}$, where $\theta$ denotes the greatest common \Pg{39:364}divisor of $\mu$ and $\nu$. Set $1 - \eta^n = f(n)$ in general. It follows from the identity $f(\mu + \nu) = \eta^\nu f(\mu) + f(\nu)$, which we have already used as our starting point, that every common divisor of $f(\mu + \nu)$ and $f(\mu)$ also divides $f(\nu)$. If we set $\mu + \nu = \sigma$, then $\nu = \sigma - \mu$; thus every common divisor of $f(\sigma)$ and $f(\mu)$ also divides $f(\sigma - \mu)$ if $\sigma > \mu$. For the same reason, since such a common divisor is contained in $f(\sigma - \mu)$ and $f(\mu)$, it also divides $f(\sigma - 2\mu)$, and in general every term of the series
\[ f(\sigma - \mu),\quad f(\sigma - 2\mu),\quad f(\sigma - 3\mu),\ \EISdots{3}, \]
which we can continue as long as the numbers under the function symbol remain positive. In particular, if we stop only at the last term of such a series of numbers, the greatest common divisor of $f(a)$ and $f(b)$, where $a > b$, divides $f(c)$, where $c$ denotes the least positive residue of $a$ $(\mathrm{mod.}\,b)$. Form the remainders $c$, $d$, $e$, and so on that arise in the operation of finding the greatest common divisor of $a$ and $b$, and call the next-to-last remainder, which is also the last divisor, $h$. It follows from what we have just proved that every common divisor of $f(a)$ and $f(b)$ divides $f(c)$, hence also $f(d)$, hence also $f(e)$, and so on, finally $f(h)$, while $h$ is the greatest common divisor of $a$ and $b$. On the other hand, $f(h)$ really does divide $f(a)$ and $f(b)$, since $h$ divides the exponents $a$ and $b$; so $f(h)$ is the \emph{greatest} common divisor of $f(a)$ and $f(b)$. This proof remains valid whatever kind of complex number $\eta$ may be.

2) The explicit law for the numbers $\varkappa_{\mu,\nu}$ (§~2) was proved in a note in the Monatsberichte der Berliner Akademie (March issue, 1850), whose $f(\mu, \nu)$ agree with them $(\mathrm{mod.}\,\lambda)$. It is as follows. Denote by $\mu^0$, $\nu^0$ the least positive solutions of the indeterminate equation
\[ \nu\mu^0 - \mu\nu^0 = 1 \]
and by $r$ the collection of all the integers lying between the bounds $\frac{\nu^0}{\nu}\lambda$ and $\frac{\mu^0}{\mu}\lambda$. Then $\varkappa_{\mu,\nu} \equiv \EISsum \frac{1}{r} \;(\mathrm{mod.}\,\lambda)$, where the denominators are to be removed with the aid of $\mathrm{mod.}\,\lambda$, and the sum runs over the values of $r$ just defined; for example, $\varkappa_{1,2} \equiv \EISsum_{r=\frac{1}{2}(\lambda+1)}^{r=\lambda-1} \frac{1}{r} \;(\mathrm{mod.}\,\lambda)$.

\par\Needspace{26\baselineskip}%
\Paper{E46}{12}{Table of the reduced positive ternary quadratic forms, with the results of new investigations on these forms, especially with a view to computing them in tables}{By Dr.~G. Eisenstein, lecturer at the University of Berlin.}{}{Journal für die reine und angewandte Mathematik 41 (1851), pp.~141--190 (\emph{Mathematische Werke}, no.~37)}{Crelle 41 (1851)}{Table of the reduced positive ternary quadratic forms, with the results of new investigations on these forms, especially with a view to computing them in tables}%
\par\Needspace{20\baselineskip}%
\Pg{41:141}%
\Keep\Sec{First Part.}{First Part.}

\Keep\Sec{Results of new investigations into reduced positive ternary forms, with particular regard to the calculation and checking of the table of these forms.}{Results of new investigations into reduced positive ternary forms, with particular regard to the calculation and checking of the table of these forms.}

\Keep\Sec{§~1.}{§ 1}

\Keep\Heading{Origin and arrangement of the table.}

After repeated efforts I succeeded in solving two principal problems on positive ternary quadratic forms, and so gained a double series of new theorems about these forms. It seemed to me desirable, both to test these theorems numerically and to help with further investigations, to have a table of reduced ternary forms larger and more varied than the one \emph{Seeber} constructed at the end of his work on the subject. For however extensive that table may look, if one uses the nomenclature introduced by \emph{Gauss}, as I do throughout, and considers only the forms of chief importance, the \emph{properly primitive} forms, it goes only as far as the determinant $-25$. This was not enough even for my immediate purpose, since these theorems take very different forms according as the determinant is divisible by one prime or several, has square divisors or not, is odd or even, and, if even, is divisible by lower or higher powers of 2, and so on. What stood in the way, however, was the length and complexity of the calculation I would have to undertake. Deterred by this, and already busy with other purely theoretical investigations, I would have had to give up \Pg{41:142} my plan to extend \emph{Seeber}'s table at least as far as the determinant $-100$, had the sympathetic and generous support of the Berlin Academy of Sciences not enabled me to secure the help I needed with the calculations. With that help I was able to finish the work without altogether neglecting my other mathematical investigations.

The table that follows in the second part, which I will call the larger table to distinguish it from several tables in the text itself, contains the reduced forms defined by \emph{Seeber}, arranged by their determinants $-\boldsymbol{D}$, from $-1$ to $-100$, and by the size of their upper\Sic{309} coefficients. For each determinant, by \emph{Seeber}'s theorem, whose proof \emph{Dirichlet}\footnote{This Journal, vol.~40, p.~209 ff.} has recently simplified enormously, these forms make up a complete system of inequivalent forms representing the classes belonging to that determinant. The layout is so simple that it hardly needs a separate explanation: in the first column are the values of $\boldsymbol{D}$, next to them the number of forms belonging to each, and then the forms themselves; $\begin{pmatrix} a, & a', & a'' \\ b, & b', & b'' \end{pmatrix}$ always denotes the form $ax^2 + a'y^2 + a''z^2 + 2byz + 2b'xz + 2b''xy$. The table includes only the \emph{primitive} forms, for which $a$, $a'$, $a''$, $b$, $b'$, $b''$ have no common divisor, since the nonprimitive forms, once their greatest common divisor is removed, already appear under earlier determinants and would needlessly swell the table without being of any real use. I have also divided the table into two parts: the first contains the \emph{properly primitive} forms, for which $a$, $a'$, $a''$, $2b$, $2b'$, $2b''$ likewise have no common divisor; the second contains the \emph{improperly primitive} forms, for which $a$, $a'$, $a''$ are all three \emph{even} numbers. Under each form is the value of $\delta$, which gives the number of transformations belonging to the form, a number we will come to shortly.

This larger table was computed twice over, by two quite different methods, partly under my direction and partly by myself, and then checked three times, so I believe I can vouch for it. Besides, as you will see from \Pg{41:143} what follows, any error that might be present can be spotted at once in using the table, just by looking at the forms. In the course of the calculation itself the methods have become so much simpler that I think I can manage, with a little help, to extend the table later in my spare time.

\par\Needspace{10\baselineskip}%
\Sec{§~2.}{§ 2}

\Keep\Heading{First method of calculation.}

The first method is the one that comes to mind at once, the one prescribed by \emph{Seeber}, but considerably simplified in many respects. By this method we found, for each individual determinant from $-1$ to $-100$, the forms that satisfy the characteristic inequalities for reduced forms. There would be no point in going into more detail, especially since this method is too complicated to be of use in extending the table and will retain its value only for the study of individual determinants. I will therefore pass over what \emph{Seeber} has already said and single out just a few substantial improvements. In particular, there turned out to be an unexpected simplification in the very notion of a reduced form: the inequalities that in \emph{Seeber} go up to the second degree can be reduced to linear ones. This has the great advantage of sparing us the labor of forming the \emph{adjoint} forms that \emph{Seeber} needs in many cases, and we can tell at once, just by looking at a form's coefficients, whether or not it is reduced. With this simplification, the definition of reduced forms is as follows, with the understanding, of course, that $a, a', a''$ must always have positive values:

There are two kinds of reduced forms:

I. Forms like $\begin{pmatrix} a, & a', & a'' \\ +b, & +b', & +b'' \end{pmatrix}$, in which $b, b', b''$ are all three \emph{positive}.

\emph{Principal conditions:}
\begin{gather*}
a \leqq a' \leqq a''; \\
2b \leqq a', \quad 2b' \leqq a, \quad 2b'' \leqq a.
\end{gather*}

\emph{Subsidiary conditions:}

If $a = a'$, we must have $b \leqq b'$; if $a' = a''$, we must have $b' \leqq b''$.

\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{llllll}
if & $2b = a'$, & then & the inequality & $b'' \leqq 2b'$ & must hold, \\
- & $2b' = a$, & - & - & $b'' \leqq 2b$ & - \\
- & $2b'' = a$, & - & - & $b' \leqq 2b$ & -
\end{tabular}\end{adjustbox}\EIStabend

\leavevmode \Pg{41:144} II. Forms like $\begin{pmatrix} a, & a', & a'' \\ -b, & -b', & -b'' \end{pmatrix}$, in which $b$, $b'$, $b''$ are zero or positive.

\emph{Principal conditions:}
\begin{gather*}
a \leqq a' \leqq a'';\\
2b \leqq a',\quad 2b' \leqq a,\quad 2b'' \leqq a;\quad 2(b + b' + b'') \leqq a + a'.
\end{gather*}

\emph{Subsidiary conditions:}

If $a = a'$, then $b \leqq b'$ must hold, and if $a' = a''$, then $b' \leqq b''$ must hold.
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{llllll}
if & $2b = a'$, & then the condition & $b'' = 0$ & must hold, & Type $\begin{pmatrix} a, & a', & a'' \\ -\frac{1}{2}a', & -b', & 0 \end{pmatrix}$,\\
- & $2b' = a$, & - \quad - & $b'' = 0$ & - , & Type $\begin{pmatrix} a, & a', & a'' \\ -b, & -\frac{1}{2}a, & 0 \end{pmatrix}$,\\
- & $2b'' = a$, & - \quad - & $b' = 0$ & - , & Type $\begin{pmatrix} a, & a', & a'' \\ -b, & 0, & -\frac{1}{2}a \end{pmatrix}$;
\end{tabular}\end{adjustbox}\EIStabend
Finally, if $2(b + b' + b'') = a + a'$, then $a \leqq 2b' + b''$, that is, $b'' \geqq (a - 2b')$, must hold. These conditions agree completely in scope with \emph{Seeber}'s, as can be shown rigorously.\footnote{\emph{Seeber}'s conditions therefore follow from those given here, and conversely.} They are evidently of such a kind that, for any given form, the question whether they hold can immediately be answered yes or no by careful inspection of the form alone, without any further calculation.

A further simplification is that, for the smallest values of the first coefficient $a$, we can give \emph{a priori} all the reduced forms of a given determinant $-\boldsymbol{D}$ with that first coefficient. Indeed, all the reduced forms for which $a = 1$ are covered by the pattern $\begin{pmatrix} 1, & \mathfrak{A}, & \mathfrak{C} \\ -\mathfrak{B}, & 0, & 0 \end{pmatrix}$, in which we put in turn for $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ all the reduced positive \emph{binary} forms\footnote{That is, those in which $2\mathfrak{B} \leqq \mathfrak{A}$, $\mathfrak{C} \geqq \mathfrak{A}\Sic{310}$, and $\mathfrak{A}$ and $\mathfrak{C}$ are positive.} of determinant $-\boldsymbol{D}$ with nonnegative middle coefficient $\mathfrak{B}$; for example, for $\boldsymbol{D} = 7$ these forms are $(1, 0, 7)$ and $(2, 1, 4)$, from which we can derive the ternary forms $\begin{pmatrix} 1, & 1, & 7 \\ 0, & 0, & 0 \end{pmatrix}$ and $\begin{pmatrix} 1, & 2, & 4 \\ -1, & 0, & 0 \end{pmatrix}$. --- For $a = 2$ we have the four kinds of ternary forms
\begin{gather*}
\begin{pmatrix} 2, & \frac{1}{2}(\mathfrak{A}+1), & \frac{1}{2}\mathfrak{C} \\ -\frac{1}{2}\mathfrak{B}, & 0, & -1 \end{pmatrix}, \qquad \begin{pmatrix} 2, & \frac{1}{2}\mathfrak{A}, & \frac{1}{2}(\mathfrak{C}+1) \\ -\frac{1}{2}\mathfrak{B}, & -1, & 0 \end{pmatrix},\\
\begin{pmatrix} 2, & \frac{1}{2}(\mathfrak{A}+1), & \frac{1}{2}(\mathfrak{C}+1) \\ \frac{1}{2}(\mathfrak{B}+1), & 1, & 1 \end{pmatrix}, \quad \begin{pmatrix} 2, & \frac{1}{2}\mathfrak{A}, & \frac{1}{2}\mathfrak{C} \\ -\frac{1}{2}\mathfrak{B}, & 0, & 0 \end{pmatrix},
\end{gather*}
in which $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ stands for all the reduced positive binary forms of determinant $-2\boldsymbol{D}$ whose first coefficient satisfies $\mathfrak{A} > 2$ (so $\mathfrak{A} = 1, 2$ \Pg{41:145} must be excluded and we must start at $\mathfrak{A} = 3$), and whose middle coefficient $\mathfrak{B}$ is nonnegative. We choose the type that gives integer coefficients, since to each binary form $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ there corresponds a ternary form. It is the first of the four above when $\mathfrak{A}$ is odd, $\mathfrak{B}$ even, and $\mathfrak{C}$ even; the second when $\mathfrak{A}$ is even, $\mathfrak{B}$ even, and $\mathfrak{C}$ odd; the third when $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ are all three odd; and the fourth when $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ are all three even. In the last case, which occurs only when $\boldsymbol{D}$ is even, $(\frac{1}{2}\mathfrak{A}, \frac{1}{2}\mathfrak{B}, \frac{1}{2}\mathfrak{C})$ represents all the reduced forms of determinant $-\frac{1}{2}\boldsymbol{D}$, and here for $\mathfrak{A} = 4$ we must also exclude the value $\mathfrak{B} = 2$ and keep only the value $\mathfrak{B} = 0$, since the binary form $(4, 2, \mathfrak{C})$, in which $\mathfrak{C}$ is even, would give the ternary form $\begin{pmatrix} 2, & 2, & \frac{1}{2}\mathfrak{C} \\ -1, & 0, & 0 \end{pmatrix}$, which is \emph{not} reduced, because $a = a' = 2$ but $b \leqq b'$ does not hold. Apart from the restriction $\mathfrak{A} > 2$, this is the only exception that arises for $a = 2$. Thus, to get all the ternary forms with $a = 2$ for the determinant $-\boldsymbol{D}$, write in the first row all the reduced binary forms $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ of determinant $-2\boldsymbol{D}$ with nonnegative $\mathfrak{B}$; leaving out those in which $\mathfrak{A} = 1$ or $\mathfrak{A} = 2$, and also the one, should it occur, in which $\mathfrak{A} = 4$, $\mathfrak{B} = 2$, and $\mathfrak{C}$ is even at the same time, write beneath the others, in a second row, new binary forms $(a', b, a'')$, found by taking half of each coefficient or, if it is odd, half of the next number, which is 1 greater. The coefficients $b'$ and $b''$ still to be supplied, and the sign of $b$, can be read off from the residues of $\mathfrak{A}$ and $\mathfrak{C}$ $(\mathrm{mod.}\,2)$ according to the four types above.

Example $\boldsymbol{D} = 42$:
\[
\begin{array}{rccccc}
\mathrm{Red.\ bin.\ F.\ det.}\ {-84}: & (1, 0, 84), & (2, 0, 42), & (3, 0, 28), & (4, 0, 21), & (4, 2, 22) \\
(a', b, a'') =: & * & * & (2, 0, 14), & (2, 0, 11), & * \\
b',\ b'' =: & & & 0, -1 & -1, 0 & \\[1ex]
\mathrm{Red.\ bin.\ F.\ det.}\ {-84}: & (5, 1, 17), & (6, 0, 14), & (7, 0, 12), & (8, 2, 11), & (10, 4, 10) \\
(a', b, a'') =: & (3, 1, 9), & (3, 0, 7), & (4, 0, 6), & (4, -1, 6), & (5, -2, 5) \\
b', b'' =: & 1, 1 & 0, 0 & 0, -1 & -1, 0 & 0, 0.
\end{array}
\]
From these we get the following ternary forms of determinant $-42$:
\begin{align*}
& \begin{pmatrix} 2, & 2, & 14 \\ 0, & 0, & -1 \end{pmatrix}, \quad \begin{pmatrix} 2, & 2, & 11 \\ 0, & -1, & 0 \end{pmatrix}, \quad \begin{pmatrix} 2, & 3, & 9 \\ 1, & 1, & 1 \end{pmatrix}, \quad \begin{pmatrix} 2, & 3, & 7 \\ 0, & 0, & 0 \end{pmatrix} \\
& \begin{pmatrix} 2, & 4, & 6 \\ 0, & 0, & -1 \end{pmatrix}, \quad \begin{pmatrix} 2, & 4, & 6 \\ -1, & -1, & 0 \end{pmatrix}, \quad \begin{pmatrix} 2, & 5, & 5 \\ -2, & 0, & 0 \end{pmatrix},
\end{align*}
and these are the only ones whose first coefficient is $a = 2$. --- For $a = 3$ \Pg{41:146} the following five kinds of forms exhaust the possibilities:
\begin{gather*}
\begin{pmatrix} 3, & \frac{1}{3}(\mathfrak{A}+1), & \frac{1}{3}\mathfrak{C} \\ -\frac{1}{3}\mathfrak{B}, & 0, & -1 \end{pmatrix}, \quad
\begin{pmatrix} 3, & \frac{1}{3}\mathfrak{A}, & \frac{1}{3}(\mathfrak{C}+1) \\ -\frac{1}{3}\mathfrak{B}, & -1, & 0 \end{pmatrix}, \quad
\begin{pmatrix} 3, & \frac{1}{3}(\mathfrak{A}+1), & \frac{1}{3}(\mathfrak{C}+1) \\ \frac{1}{3}(\mathfrak{B}+1), & 1, & 1 \end{pmatrix}, \\
\begin{pmatrix} 3, & \frac{1}{3}(\mathfrak{A}+1), & \frac{1}{3}(\mathfrak{C}+1) \\ -\frac{1}{3}(\mathfrak{B}-1), & -1, & -1 \end{pmatrix}
\end{gather*}
and, occurring only for $\boldsymbol{D} \equiv 0 \;(\mathrm{mod.}\,3)$, $\begin{pmatrix} 3, & \frac{1}{3}\mathfrak{A}, & \frac{1}{3}\mathfrak{C} \\ -\frac{1}{3}\mathfrak{B}, & 0, & 0 \end{pmatrix}$. Here $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ stands for all the reduced positive binary forms of determinant $-3\boldsymbol{D}$ in which $\mathfrak{B}$ is nonnegative and $\mathfrak{A} > 7$, that is, at least $= 8$; to each of them corresponds a ternary form whose kind is determined by the behavior of $\mathfrak{A}$, $\mathfrak{B}$, $\mathfrak{C}$ $(\mathrm{mod.}\,3)$. Exceptions: for the first kind discard the combination $\mathfrak{A} = 8$, $\mathfrak{B} = 3$, and for the fifth kind the combination $\mathfrak{A} = 9$, $\mathfrak{B} = 3$; the forms $(\mathfrak{A}, \mathfrak{B}, \mathfrak{C})$ in which $\mathfrak{A}$ or $\mathfrak{C}$ or both are $\equiv 1$ $(\mathrm{mod.}\,3)$ must, as you can see, be discarded altogether. These rules are perfectly rigorous and were derived from the basic conditions for reduced forms, with all the principal and subsidiary cases taken into account. Since the table, as far as \emph{Seeber} computed it, namely as far as the determinant $-25$, contains not a single form whose first coefficient satisfies $a > 3$, this part of it can be constructed very easily from the instructions just given alone. For larger values of $a$ the usual procedure is probably preferable; the value $a = 4$ first occurs among the properly primitive forms at the determinant $-44$, and among the improperly primitive forms at the determinant $-36$.

Finally, to set upper bounds on the coefficients $a, a', a''$, we used the theorem, which \emph{Seeber} found by induction from his table and \emph{Gauss} first proved, that we always have $aa'a'' \leqq 2\boldsymbol{D}$. It follows that $a \leqq \sqrt[3]{(2\boldsymbol{D})}$, $a' \leqq \sqrt{\left(\frac{2\boldsymbol{D}}{a}\right)}$, and $a'' \leqq \frac{2\boldsymbol{D}}{aa'}$. Up to the determinant $-13$ we therefore need only $a = 1$ and $a = 2$; from $\boldsymbol{D} = 14$ to $\boldsymbol{D} = 31$ we must also try $a = 3$; from $\boldsymbol{D} = 32$ to 62 we must add $a = 4$, and from 63 to 107, $a = 5$ as well. So no value greater than $a = 5$ can occur in the table.

\par\Needspace{10\baselineskip}%
\Sec{§~3.}{§ 3}

\Keep\Heading{Second method of calculation.}

In the second method for computing the larger table, we listed, \emph{without regard to particular values of the determinant}, \Pg{41:147} every combination of the six coefficients that satisfies the characteristic inequalities above. For each of these combinations we computed the value of
\[ \boldsymbol{D} = aa'a'' + 2bb'b'' - ab^2 - a'b'^2 - a''b''^2; \]
we discarded those combinations for which we found $\boldsymbol{D} > 100$ and entered the rest in their proper places in the table. One fact made the actual listing much easier: the values of the determinant form an \emph{arithmetic progression} when one of the three upper coefficients $a$, $a'$, or $a''$ runs through the natural numbers with the other five held fixed. Indeed, we can write the quantity $\boldsymbol{D}$ in the following three linear forms:
\begin{align*}
\boldsymbol{D} &= 2bb'b'' - a'b'^2 - a''b''^2 + a(a'a'' - b^2) &&= \boldsymbol{K} + a\boldsymbol{L},\\
\boldsymbol{D} &= 2bb'b'' - ab^2 - a''b''^2 + a'(aa'' - b'^2) &&= \boldsymbol{K}' + a'\boldsymbol{L}',\\
\boldsymbol{D} &= 2bb'b'' - ab^2 - a'b'^2 + a''(aa' - b''^2) &&= \boldsymbol{K}'' + a''\boldsymbol{L}''.
\end{align*}
Here $\boldsymbol{K}$ and $\boldsymbol{L}$ do not depend on $a$; $\boldsymbol{K}'$, $\boldsymbol{L}'$ do not depend on $a'$; and finally $\boldsymbol{K}''$, $\boldsymbol{L}''$ do not depend on $a''$. In particular, $aa' - b''^2$ is the common difference of the arithmetic progression that the determinants form as $a''$ increases. The following arrangement proved the most practical. To the values $a = 1$, 2, 3, 4, 5 we assigned in turn all the values of $a'$ satisfying $a \leqq a' \leqq \sqrt{\left(\frac{200}{a}\right)}$, so that within the limits of the table we had to consider the following 35 combinations of $a$, $a'$:
\begin{gather*}
1, 1;\quad 1, 2;\quad 1, 3;\quad 1, 4;\quad 1, 5;\quad 1, 6;\quad 1, 7;\quad 1, 8;\quad 1, 9;\quad 1, 10;\quad 1, 11;\quad 1, 12;\\
1, 13;\quad 1, 14;\quad 2, 2;\quad 2, 3;\quad 2, 4;\quad 2, 5;\quad 2, 6;\quad 2, 7;\quad 2, 8;\quad 2, 9;\quad 2, 10;\\
3, 3;\quad 3, 4;\quad 3, 5;\quad 3, 6;\quad 3, 7;\quad 3, 8;\quad 4, 4;\quad 4, 5;\quad 4, 6;\quad 4, 7;\quad 5, 5;\quad 5, 6.
\end{gather*}
Each of these 35 combinations gives a separate part of the work, which in turn consists in making several rows, one for each possible choice of $b$, $b'$, $b''$ for the given combination $a$, $a'$. These choices are 1) all positive combinations satisfying the inequalities $b \leqq \frac{1}{2}a'$, $b' \leqq \frac{1}{2}a$, $b'' \leqq \frac{1}{2}a$, and 2) all nonpositive combinations $-b$, $-b'$, $-b''$ satisfying these inequalities and also $b + b' + b'' \leqq \frac{1}{2}(a + a')$, if in both cases we discard combinations incompatible with the subsidiary conditions given above. At the left of the rows that were to hold the arithmetic progressions we wrote the values of $b$, $b'$, $b''$ that went together; above the rows \Pg{41:148}, as headings common to them all, we wrote the successive values $a'' = a'$, $a' + 1$, $a' + 2$, $a' + 3$, \EISdots{4}; then we had to find the determinant for the smallest value of $a''$, namely $a'' = a'$, that is, $2bb'b'' - ab^2 - a'b'^2 + a'(aa' - b''^2)$, which gives the first number in each row, and the common difference of the progressions, $aa' - b''^2$. Once these two quantities had been computed for each row, we formed the various arithmetic progressions in their respective rows by repeatedly adding the common difference as far as the limits of the table required. This was simply a matter of stopping before the first number greater than 100. There was one more point about the determinants at the start of each row (since for these $a'' = a'$): we had to discard those for which the absolute value of $b'$ exceeds that of $b''$. All the other determinants corresponded to forms that really were reduced, which could be read off at once from the position of the determinant. Leaving out the nonprimitive forms, we entered the properly primitive forms in the first table and the improperly primitive forms in the second, under their determinants. This method is in a sense the reverse of the first: instead of finding the forms for the determinants, we found the determinants for the forms. To make this clearer I am including in print the part of the calculation that comes from the combination $a = 4$, $a' = 4$. Here the lower coefficients take the values 1 or 2 if all three are positive, and the values 0, $-1$, or $-2$ if all three are nonpositive, in the latter case with the further restriction that the sum of their absolute values must be $\leqq 4$, so that the absolute value of $\EISsum b = b + b' + b''$ can take only the values 0, 1, 2, 3, or 4. Since $a = a' = 4$, we must also discard the combinations in which the absolute value of $b$ exceeds that of $b'$. Finally, if one of the three lower coefficients has the value $\pm 2$, so that its absolute value is exactly half of $a$ or $a'$, or if we have exactly $-\EISsum b = \frac{1}{2}(a + a') = 4$, the subsidiary conditions above, which are easy to check, also had to be met. For this last reason the combinations $0, -1, -2$; $0, -2, -1$; $0, -2, -2$; $-1, -1, -2$; $-1, -2, -1$ also dropped out, leaving the combinations below. For these we computed the common difference of the arithmetic progressions, $16 - b''^2$, that is, 16, 15, or 12 according as $b'' = 0$, $\pm 1$, or $\pm 2$, and their first terms, $64 + 2bb'b'' - 4(b^2 + b'^2 + b''^2)$: \Pg{41:149}
\[ a = 4, \qquad a' = 4. \]

\[
\begin{array}{rrr|c|llllll}
4 & 4 & (4) & & \multicolumn{6}{l}{a'' =} \\
b & b' & b'' & \mathrm{Diff.} & 4 & 5 & 6 & 7 & 8 & 9 \\
\hline
1 & 1 & 1 & 15 & 54 & 69 & 84 & 99 & & \\
1 & 1 & 2 & 12 & 44 & 56 & 68 & 80 & 92 & \\
1 & 2 & 1 & 15 & 44^{*} & 59 & 74 & 89 & & \\
1 & 2 & 2 & 12 & 36 & 48 & 60 & 72 & 84 & 96 \\
2 & 2 & 1 & 15 & 36^{*} & 51 & 66 & 81 & 96 & \\
2 & 2 & 2 & 12 & 32' & 44 & 56' & 68 & 80' & 92 \\
0 & 0 & 0 & 16 & 64' & 80 & 96' & & & \\
0 & 0 & -1 & 15 & 60 & 75 & 90 & & & \\
0 & 0 & -2 & 12 & 48' & 60 & 72' & 84 & 96' & \\
0 & -1 & 0 & 16 & 60^{*} & 76 & 92 & & & \\
0 & -1 & -1 & 15 & 56 & 71 & 86 & & & \\
0 & -2 & 0 & 16 & 48^{*} & 64 & 80' & 96 & & \\
-1 & -1 & 0 & 16 & 56^{*} & 72 & 88 & & & \\
-1 & -1 & -1 & 15 & 50 & 65 & 80 & 95 & & \\
-1 & -2 & 0 & 16 & 44^{*} & 60 & 76 & 92 & & \\
-2 & -2 & 0 & 16 & 32^{*} & 48 & 64' & 80 & 96' &
\end{array}.
\]

For the determinants marked with a star, the absolute value of $b'$ exceeds that of $b''$, while $a' = a''$; for those marked with an accent the form is not primitive. For all the others the corresponding forms are to be entered. Thus the first row gives the forms $\begin{pmatrix} 4, & 4, & 4 \\ 1, & 1, & 1 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 5 \\ 1, & 1, & 1 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 6 \\ 1, & 1, & 1 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 7 \\ 1, & 1, & 1 \end{pmatrix}$ with determinants $-54$, $-69$, $-84$, $-99$, in that order; the second row gives the forms $\begin{pmatrix} 4, & 4, & 4 \\ 1, & 1, & 2 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 5 \\ 1, & 1, & 2 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 6 \\ 1, & 1, & 2 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 7 \\ 1, & 1, & 2 \end{pmatrix}$, $\begin{pmatrix} 4, & 4, & 8 \\ 1, & 1, & 2 \end{pmatrix}$ with determinants $-44$, $-56$, $-68$, $-80$, $-92$, in that order, and so on. This part of the work already done, and likewise each of the 35 other parts, remains useful if the limits of the table are ever extended. We need only continue the arithmetic progressions already begun. There will, of course, always be new combinations of $a$, $a'$ and hence new parts of the work, but for those combinations we already have, no further calculation is needed beyond continuing the arithmetic progressions, because the values of $b$, $b'$, $b''$ do not depend on the size of the determinant, and in particular do not depend on the size of the coefficient $a''$, but only on $a$ and $a'$.

\leavevmode \Pg{41:150} Various mechanical aids could make the whole job considerably easier still. Printing could help with the tiresome work of writing the same numbers over and over: for each combination $a, a', b, b', b''$ one could have enough slips printed, for example
\[
\boxed{\begin{pmatrix} 4, & 4, & \\ 1, & 1, & 1 \end{pmatrix}},
\]
with a blank space to fill in later with the value of $a''$. One could also divide a box into compartments laid out, say, in a square, numbered 1, 2, 3, \EISdots{3} up to the limit of the table to be made, and then, after filling the blank with the value of $a''$, put each slip into the compartment whose number agrees with the determinant that occurs in the arithmetic progression. To avoid any mix-up later, one could also mark the back of each slip with its determinant as it goes in. Once the work is done, in each compartment one finds the reduced forms belonging to that determinant on separate slips, which can then be pasted down one after another in the proper order. I do not think a device like this on a larger scale, or a similar one for binary forms, would cost much. In any case, even without the help of such mechanical devices, the second method is much to be preferred to the first.

\Sec{§~4. Check by comparing the two methods and examining the measure.}{§ 4. Check by comparing the two methods and examining the measure.}

The \emph{first check} was naturally to compare the forms produced by the second method with those produced by the first. We did this as we sorted the forms from the second method by their determinants; a difference turned up only a couple of times, and then we went back over the arithmetic carefully to find and correct the error. But this did not tell us whether, for all our care, the same form might have escaped both methods at once. The \emph{second} and \emph{third checks} made up for this shortcoming \Pg{41:151}; they are based on the theorems I found and proved by theoretical reasoning.

These theorems concern partly the number and partly the measure of the reduced forms (classes) belonging to a determinant. To use the theorems of the first kind we merely had to count the forms; to apply those concerning the measure we need a few definitions and must also have computed the values of $\delta$ (see §~6). For every positive ternary form there is a certain finite number of linear substitutions with system determinant $+1$ that transform the form into itself. This number, which can be any divisor of 24 except 3, also tells us how often, that is, by how many substitutions, any other form of the same class can be transformed into itself or into any equivalent form. It is therefore a number belonging to the whole class and, like the determinant, has the same value for all equivalent forms. I call the reciprocal $\frac{1}{\delta}$ of this number the measure or density of the form or class, a notion I have explained my reasons for introducing more fully in this journal (vol.~35, p.~120). The sum of all these fractions $\EISsum\frac{1}{\delta}$, taken over the distinct forms (classes) belonging to a determinant, is the measure of all these forms together, or, in short, the measure of the determinant, and follows simple laws that I found. The simplest theorems on this subject are given in the following table; $\mathfrak{M}$ denotes the measure for the properly primitive forms, $\mathfrak{M}'$ that for the improperly primitive forms; the determinant is always written $-\boldsymbol{D}$, and $\boldsymbol{P}$ denotes any positive odd number with no square divisor, thus a product of distinct odd primes, which may also be $=1$, and $q$ denotes an odd prime other than 1 that does not divide $\boldsymbol{P}$. Though this table of theorems cannot claim to be complete, it is quite sufficient for checking the table of ternary forms within the limits set for it here.\footnote{More general theorems can be found in the place cited, in vol.~35 of this journal.} \Pg{41:152}
\[
\begin{array}{r|l|l}
\boldsymbol{D} = & \multicolumn{1}{c|}{\mathfrak{M} =} & \multicolumn{1}{c}{\mathfrak{M}' =} \\
\hline
\boldsymbol{P} & \frac{1}{24}(2\boldsymbol{P}-1) & 0 \\
2\boldsymbol{P} & \frac{1}{8}\boldsymbol{P} & \frac{1}{24}(\boldsymbol{P}-1) \\
4\boldsymbol{P} & \frac{1}{12}(5\boldsymbol{P}-2) & \frac{1}{24}(2\boldsymbol{P}-1) \\
8\boldsymbol{P} & \frac{3}{4}\boldsymbol{P} & \frac{1}{6}(\boldsymbol{P}-1) \\
16\boldsymbol{P} & \frac{1}{6}(11\boldsymbol{P}-4) & \frac{1}{6}(2\boldsymbol{P}-1) \\
32\boldsymbol{P} & \frac{7}{2}\boldsymbol{P} & \frac{2}{3}(\boldsymbol{P}-1) \\
64\boldsymbol{P} & \frac{1}{3}(23\boldsymbol{P}-8) & \frac{2}{3}(2\boldsymbol{P}-1) \\
2^{2\mu} & \frac{1}{24}(2^{2\mu+1}-2^{\mu}) & \frac{1}{24}2^{2\mu-2} \\
2^{2\mu+1} & \frac{1}{8}(2^{2\mu+1}-2^{\mu}) & 0 \\
q^2 & \frac{1}{24}((q+1)^2-2) & 0 \\
q^2\boldsymbol{P} & \frac{1}{24}\left\{\begin{array}{l} 2(q^2+q)\boldsymbol{P} \\ -q^2-1 \end{array}\right\} & 0 \\
2q^2 & \frac{1}{8}q(q+1) & \frac{1}{24}(q-1) \\
2q^2\boldsymbol{P} & \begin{array}{l} \frac{1}{8}q(q+1)\boldsymbol{P} \\ = \frac{1}{8}(q^2+q)\boldsymbol{P} \end{array} & \frac{1}{24}\left\{\begin{array}{l} (q^2+q)\boldsymbol{P} \\ -(q^2+1) \end{array}\right\} \\
4q^2\boldsymbol{P} & \frac{1}{12}\left\{\begin{array}{l} 5(q^2+q)\boldsymbol{P} \\ -2(q^2+1) \end{array}\right\} & \frac{1}{24}\left\{\begin{array}{l} 2(q^2+q)\boldsymbol{P} \\ -(q^2+1) \end{array}\right\} \\
8q^2\boldsymbol{P} & \frac{3}{4}(q^2+q)\boldsymbol{P} & \frac{1}{6}\left\{\begin{array}{l} (q^2+q)\boldsymbol{P} \\ -(q^2+1) \end{array}\right\} \\
q^3 & \frac{1}{24}(2q^3+q^2-2) & 0 \\
2q^3 & \frac{1}{8}(q^3+q^2-1) & \frac{1}{24}(q^3-1) \\
q^4 & \frac{1}{24}(q^4+2q^3+q^2-2q) & 0
\end{array}.
\]

Here are the values of $\mathfrak{M}$ and $\mathfrak{M}'$ as found from the larger table, all multiplied by 24 to avoid denominators; the tens of the determinant are at the left, and the units at the top in the first row:

\Heading{Table of values of $24\mathfrak{M}$ for the properly primitive forms.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|r|r|r|r|r|r|r|r|r}
$\boldsymbol{D}$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 \\
\hline
0 &---& 1 & 3 & 5 & 6 & 9 & 9 & 13 & 18 & 14 \\
1 & 15 & 21 & 26 & 25 & 21 & 29 & 28 & 33 & 36 & 37 \\
2 & 46 & 41 & 33 & 45 & 54 & 34 & 39 & 61 & 66 & 57 \\
3 & 45 & 61 & 84 & 65 & 51 & 69 & 80 & 73 & 57 & 77 \\
4 & 90 & 81 & 63 & 85 & 106 & 110 & 69 & 93 & 116 & 62 \\
5 & 90 & 101 & 126 & 105 & 105 & 109 & 126 & 113 & 87 & 117 \\
6 & 146 & 121 & 93 & 158 & 120 & 129 & 99 & 133 & 166 & 137 \\
7 & 105 & 141 & 216 & 145 & 111 & 154 & 186 & 153 & 117 & 157 \\
8 & 204 & 138 & 123 & 165 & 206 & 169 & 129 & 173 & 198 & 177 \\
9 & 180 & 181 & 226 & 185 & 141 & 189 & 252 & 193 & 168 & 254 \\
10 & 196 & & & & & & & & &
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:153} These numbers were found by dividing 24 by each value of $\delta$ and adding the quotients for each determinant. For example, under the determinant $-13$ in the first part of the larger table we find the following forms with their numbers of transformations:
\[
\EISform{8}{1,&1,&13\\0,&0,&0},\quad
\EISform{4}{1,&2,&7\\-1,&0,&0},\quad
\EISform{6}{2,&2,&5\\1,&1,&1},\quad
\EISform{2}{2,&3,&3\\-1,&0,&-1}.
\]
If we divide 24 in turn by the values of $\delta$, namely by 8, 4, 6, 2, we get the quotients 3, 6, 4, 12 in that order. They add up to 25, and this number 25 stands above under determinant 13, where column 3 crosses row 1. The following numbers were found in the same way from the second part of the large table.

\begin{EIStable}
Table of values of $24\mathfrak{M}'$ for the improperly primitive forms.

\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|r|r|r|r}
$\boldsymbol{D}$ & 0 & 2 & 4 & 6 & 8 \\
\hline
0 &---&---& 1 & 2 &---\\
1 & 4 & 5 & 6 & 4 & 2 \\
2 & 9 & 10 & 8 & 12 & 13 \\
3 & 14 &---& 16 & 14 & 18 \\
4 & 16 & 20 & 21 & 22 & 20 \\
5 & 4 & 25 & 26 & 24 & 28 \\
6 & 29 & 30 & 16 & 32 & 33 \\
7 & 34 & 8 & 36 & 37 & 38 \\
8 & 36 & 40 & 41 & 42 & 40 \\
9 & 50 & 45 & 46 & 32 & 6 \\
10 & 34 & & & &
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

For how to find the individual numbers of transformations $\delta$ themselves, on which this calculation rests, see §~6.

Let us first pick out from the first table the values of $\boldsymbol{D}$ that are odd and have no square divisor, along with the corresponding values of $24\mathfrak{M}$:
\[\adjustbox{max width=\linewidth}{$\displaystyle 
\begin{array}{r@{\;=\;}*{20}{c}}
\boldsymbol{D} & 1 & 3 & 5 & 7 & 11 & 13 & 15 & 17 & 19 & 21 & 23 & 29 & 31 & 33 & 35 & 37 & 39 & 41 & 43 & 47 \\
24\mathfrak{M} & 1 & 5 & 9 & 13 & 21 & 25 & 29 & 33 & 37 & 41 & 45 & 57 & 61 & 65 & 69 & 73 & 77 & 81 & 85 & 93 \\[1ex]
\boldsymbol{D} & 51 & 53 & 55 & 57 & 59 & 61 & 65 & 67 & 69 & 71 & 73 & 77 & 79 & 83 \\
24\mathfrak{M} & 101 & 105 & 109 & 113 & 117 & 121 & 129 & 133 & 137 & 141 & 145 & 153 & 157 & 165 \\[1ex]
\boldsymbol{D} & 85 & 87 & 89 & 91 & 93 & 95 & 97 \\
24\mathfrak{M} & 169 & 173 & 177 & 181 & 185 & 189 & 193
\end{array}
$}.\]
\Pg{41:154} We see that each number in the second row comes from doubling the number above it in the first and subtracting $1$; this confirms the formula $\mathfrak{M} = \frac{1}{24}(2\boldsymbol{P} - 1)$ for $\boldsymbol{D} = \boldsymbol{P}$. If next, for all determinants of the form $2\boldsymbol{P}$, we put together the values of $\mathfrak{M}$ from the first table and of $\mathfrak{M}'$ from the second, giving the former the denominator $8$ and the latter the denominator $24$, we get the following numerators:
\[
\begin{array}{rc*{10}{r}}
\boldsymbol{D} & = & 2 & 6 & 10 & 14 & 22 & 26 & 30 & 34 & 38 & 42 \\
8\mathfrak{M} & = & 1 & 3 & 5 & 7 & 11 & 13 & 15 & 17 & 19 & 21 \\
24\mathfrak{M}' & = & 0 & 2 & 4 & 6 & 10 & 12 & 14 & 16 & 18 & 20 \\[1ex]
\boldsymbol{D} & = & 46 & 58 & 62 & 66 & 70 & 74 & 78 & 82 & 86 & 94 \\
8\mathfrak{M} & = & 23 & 29 & 31 & 33 & 35 & 37 & 39 & 41 & 43 & 47 \\
24\mathfrak{M}' & = & 22 & 28 & 30 & 32 & 34 & 36 & 38 & 40 & 42 & 46.
\end{array}
\]
Here, indeed, as the formulas $\mathfrak{M} = \frac{1}{8}\boldsymbol{P}$, $\mathfrak{M}' = \frac{1}{24}(\boldsymbol{P} - 1)$ for $\boldsymbol{D} = 2\boldsymbol{P}$ require, each number in the second row is half the corresponding one in the first, and each in the third row is one less than the one above it. For determinants of the form $\boldsymbol{D} = 4\boldsymbol{P}$ the corresponding list is
\[
\begin{array}{rc*{11}{r}}
\boldsymbol{D} & = & 4 & 12 & 20 & 28 & 44 & 52 & 60 & 68 & 76 & 84 & 92 \\
12\mathfrak{M} & = & 3 & 13 & 23 & 33 & 53 & 63 & 73 & 83 & 93 & 103 & 113 \\
24\mathfrak{M}' & = & 1 & 5 & 9 & 13 & 21 & 25 & 29 & 33 & 37 & 41 & 45;
\end{array}
\]
these values do satisfy the formulas $\mathfrak{M} = \frac{1}{12}(5\boldsymbol{P} - 2)$, $\mathfrak{M}' = \frac{1}{24}(2\boldsymbol{P} - 1)$. For the odd squares $\boldsymbol{D} = 9, 25, 49$ we get the values $24\mathfrak{M} = 14, 34, 62$ in that order, and for their doubles $\boldsymbol{D} = 18, 50, 98$ we get the values $8\mathfrak{M} = 12, 30, 56$, $24\mathfrak{M}' = 2, 4, 6$, again in that order; these too agree with the corresponding formulas. --- I leave it to the reader to check the few remaining determinants against the formulas above. Within the limits of the table they will find no determinant that does not come under one of the cases for which the general expression for the measure was given above.

This way of checking, like the one in the next section, was very interesting to me, since it kept confirming my theorems. It was also of special practical importance, because at first it was the only means of drawing attention to any forms that might be missing from the table. For the forms already listed \Pg{41:155}, it was easy to make sure 1) just by looking at their coefficients that they really were \emph{reduced}, and 2) by actually computing their determinant again that they had been entered in the right place in the table. But it was only when the measure of all these forms agreed with the value given by theory that there was no longer any doubt that the list was \emph{complete}. From what I have just said, the measure could not be too large; the question was whether it might be too small, which would have pointed to the absence of one or more reduced forms. As a further check, the forms listed were shown to be complete if their number was also found to agree with the theorems giving that number.

\Sec{§~5. Check by the number of forms.}{§ 5. Check by the number of forms.}

The theorems on the number of classes of inequivalent forms belonging to the same determinant, which is also the number of reduced forms, lay well hidden and were extremely difficult to find. I am saving for another occasion the development of the principles that led me to these and similar theorems for more than 3 variables, as well as the further treatment of the subject; here I will give only the general form of the result and the particular form it takes in the simplest cases. In every case, however the determinant may be made up, the number of classes of positive \emph{ternary} forms for determinant $-\boldsymbol{D}$ is reduced to the number of classes of \emph{binary} forms for negative determinants whose absolute values are $\boldsymbol{D}$, $2\boldsymbol{D}$, or \emph{divisors} of these two numbers. If, for short, we denote by $\boldsymbol{H}(\boldsymbol{D})$ the number of inequivalent (reduced) \emph{properly} primitive positive \emph{ternary} forms for the determinant $-\boldsymbol{D}$, by $\boldsymbol{H}'(\boldsymbol{D})$ the corresponding number for the \emph{improperly} primitive forms, and by $h(\boldsymbol{D})$, $h'(\boldsymbol{D})$ the numbers of \emph{properly} and \emph{improperly} primitive inequivalent positive \emph{binary} forms for the determinant $-\boldsymbol{D}$, in that order, then in the simplest cases, when the determinant is taken to have no square divisor, we get:
\begin{align*}
\boldsymbol{H}(\boldsymbol{P}) &= \tfrac{1}{4}(\EISsum h(d) + \EISsum h'(d) + \EISsum h(2d)) + \tfrac{1}{12}(\boldsymbol{P} + \lambda),\\
\boldsymbol{H}(2\boldsymbol{P}) &= \tfrac{1}{2}\EISsum h(d) + \tfrac{1}{4}\EISsum h(2d) + \tfrac{1}{8}(\boldsymbol{P} + \nu),\\
\boldsymbol{H}'(2\boldsymbol{P}) &= \tfrac{1}{4}(\EISsum h(d) + \EISsum h'(d)) + \tfrac{1}{24}(\boldsymbol{P} + \varrho).
\end{align*}
\Pg{41:156} Here $\boldsymbol{P}$ is a product of distinct odd primes, $d$ ranges over all the divisors of $\boldsymbol{P}$ other than 1, including $\boldsymbol{P}$ itself, and the sums on the right are taken over the values of $d$ so defined. The letters $\lambda$, $\nu$, $\varrho$ denote integers that depend only on the residue of $\boldsymbol{P}$ $(\mathrm{mod.}\,12)$: we have $\lambda = 9$, $\lambda = 11$, or $\lambda = 7$ according as $\boldsymbol{P} \equiv 0 \;(\mathrm{mod.}\,3)$, $\boldsymbol{P} \equiv 1 \;(\mathrm{mod.}\,3)$, or $\boldsymbol{P} \equiv 2 \;(\mathrm{mod.}\,3)$; $\nu = 7$ or $= 5$ according as $\boldsymbol{P} \equiv 1$ or $\equiv 3 \;(\mathrm{mod.}\,4)$;
\begin{align*}
\varrho &= -1,\ 9,\ 7,\ 5,\ 3,\ 13 \ \text{for, respectively,}\\
\boldsymbol{P} &\equiv \phantom{-}1,\ 3,\ 5,\ 7,\ 9,\ 11 \;(\mathrm{mod.}\,12).
\end{align*}
With the help of the \emph{Legendre} symbol these cases can be brought together as
\[ \lambda = 9 + 2\EISleg{\boldsymbol{P}}{3}, \quad \nu = 6 + \EISleg{-1}{\boldsymbol{P}} = 6 + (-1)^{\frac{1}{2}(\boldsymbol{P}-1)}, \quad \varrho = 6 - 3(-1)^{\frac{1}{2}(\boldsymbol{P}-1)} - 4\EISleg{\boldsymbol{P}}{3}, \]
where we put $\EISleg{\boldsymbol{P}}{3} = 0$ if $\boldsymbol{P}$ is divisible by 3.

Although these formulas have to be modified in many ways for a determinant with square divisors, the result, as I have already said, always has a similar form: to find $\boldsymbol{H}(\boldsymbol{D})$ we need only know the values of the binary class numbers $h$, $h'$ for all divisors of $2\boldsymbol{D}$. These more complicated cases too can be worked out completely by the principles I used; but I must confess that I have not yet developed them far enough to give all the results here in finished form.

If the determinant happens to be an odd prime $-\boldsymbol{D} = -p$, the theorem $\boldsymbol{H}(p) = \frac{1}{4}(h(p) + h'(p) + h(2p)) + \frac{1}{12}(p + \lambda)$, where $\lambda = 9$ if $p = 3$, and $\lambda = 11$ or 7 according as $p \equiv 1$ or $\equiv 2 \;(\mathrm{mod.}\,3)$, can be put in another form very well suited to checking the table: ``If $\alpha$ denotes the number of reduced forms of determinant $-p$ for which $a = 1$ or $a = 2$, and $\beta$ the number of the remaining reduced forms of the same determinant, for which $a > 2$, then $\alpha + 2\beta = \frac{1}{6}(p + \lambda)$.'' For example, under $\boldsymbol{D} = 67$ we find in the table 9 forms whose first coefficient is 1 or 2, and 2 forms with larger first coefficients ($a = 3, 4$); here $\lambda = 11$, and indeed $\frac{1}{6}(67 + 11) = 13 = 9 + 2\pdot 2$. This theorem is all the more remarkable because it can be separated entirely from the theory of ternary and binary forms and stated simply as a property of combinations of 6 integers $a, a', a'', b, b', b''$ for which \Pg{41:157} the inequalities in §~2 are satisfied and the value of the expression
\[ aa'a'' + 2bb'b'' - ab^2 - a'b'^2 - a''b''^2 \]
is a given odd prime. In passing I want to point out how induction can mislead us here. For a great many primes one finds $h(p) + h'(p) + h(2p) = \frac{1}{3}(p + \lambda)$. This would be a very remarkable theorem, but it is true only when $\beta = 0$, which, to be sure, happens very often at the beginning.

If we bring in \emph{Dirichlet}'s theorems on binary forms, developed in vols.~19 and 21 of this journal, we can eliminate the class numbers $h$, $h'$ from the formulas above altogether. By joining the two theories we get new theorems about $\boldsymbol{H}$ and $\boldsymbol{H}'$, of which, for brevity, I give only two cases as examples: for a prime $p$ of the form $8n + 7$ we get
\[ \boldsymbol{H}(p) = \frac{1}{2}(\boldsymbol{A} - \boldsymbol{B} + \boldsymbol{A}' - \boldsymbol{B}') + \frac{1}{12}(p + \lambda), \]
and for a prime $p = 8n + 3 > 3$ we get
\[ \boldsymbol{H}(p) = \frac{1}{3}(\boldsymbol{A} - \boldsymbol{B}) + \frac{1}{2}(\boldsymbol{A}' - \boldsymbol{B}') + \frac{1}{12}(p + \lambda), \]
where $\boldsymbol{A}$ and $\boldsymbol{B}$ are the numbers of quadratic residues and nonresidues, in that order, below $\frac{1}{2}p$, and $\boldsymbol{A}'$ and $\boldsymbol{B}'$ count the same quantities lying between $\frac{1}{8}p$ and $\frac{3}{8}p$.

For simplicity I give here the results from the larger table not for all determinants but only for $\boldsymbol{D} = \boldsymbol{P}$ and $\boldsymbol{D} = 2\boldsymbol{P}$, listing the values of $\boldsymbol{H}(\boldsymbol{P})$, $\boldsymbol{H}(2\boldsymbol{P})$, and $\boldsymbol{H}'(2\boldsymbol{P})$ for all values $\boldsymbol{P} < 50$; they can be checked in full against the theorems above. To make this comparison easier, I have included the values of $h(\boldsymbol{P})$, $h'(\boldsymbol{P})$, and $h(2\boldsymbol{P})$, as well as those of the numbers $\lambda$, $\nu$, $\varrho$; I leave the comparison to the reader. For example, any number in the second column, $\boldsymbol{H}(\boldsymbol{P})$, must be what we get if, for the corresponding value of $\boldsymbol{P}$ and for all its factors apart from 1, we add the numbers in the 5th, 6th, and 7th columns and add $\frac{1}{12}(\boldsymbol{P} + \lambda)$ to one quarter of their sum:

\begin{EIStable}
\Pg{41:158}\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|c|c|c|c|c|r|c|r}
 & \multicolumn{3}{c|}{Ternary class numbers} & \multicolumn{3}{c|}{Binary class numbers} & \multicolumn{3}{c}{} \\
 & \multicolumn{3}{c|}{\downbracefill} & \multicolumn{3}{c|}{\downbracefill} & \multicolumn{3}{c}{} \\
$\boldsymbol{P}$ & $\boldsymbol{H}(\boldsymbol{P})$ & $\boldsymbol{H}(2\boldsymbol{P})$ & $\boldsymbol{H}'(2\boldsymbol{P})$ & $h(\boldsymbol{P})$ & $h'(\boldsymbol{P})$ & $h(2\boldsymbol{P})$ & \multicolumn{1}{c|}{$\lambda$} & $\nu$ & \multicolumn{1}{c}{$\varrho$} \\
\hline
1 & 1 & 1 & 0 & 1 & 0 & 1 & 11 & 7 & $-1$ \\
3 & 2 & 2 & 1 & 1 & 1 & 2 & 9 & 5 & 9 \\
5 & 2 & 3 & 1 & 2 & 0 & 2 & 7 & 7 & 7 \\
7 & 3 & 3 & 1 & 1 & 1 & 4 & 11 & 5 & 5 \\
11 & 3 & 4 & 2 & 3 & 1 & 2 & 7 & 5 & 13 \\
13 & 4 & 5 & 1 & 2 & 0 & 6 & 11 & 7 & $-1$ \\
15 & 6 & 7 & 3 & 2 & 2 & 4 & 9 & 5 & 9 \\
17 & 4 & 6 & 2 & 4 & 0 & 4 & 7 & 7 & 7 \\
19 & 5 & 6 & 2 & 3 & 1 & 6 & 11 & 5 & 5 \\
21 & 7 & 9 & 3 & 4 & 0 & 4 & 9 & 7 & 3 \\
23 & 5 & 6 & 3 & 3 & 3 & 4 & 7 & 5 & 13 \\
29 & 5 & 8 & 3 & 6 & 0 & 2 & 7 & 7 & 7 \\
31 & 7 & 8 & 3 & 3 & 3 & 8 & 11 & 5 & 5 \\
33 & 9 & 12 & 4 & 4 & 0 & 8 & 9 & 7 & 3 \\
35 & 9 & 12 & 5 & 6 & 2 & 4 & 7 & 5 & 13 \\
37 & 7 & 9 & 2 & 2 & 0 & 10 & 11 & 7 & $-1$ \\
39 & 10 & 12 & 5 & 4 & 4 & 4 & 9 & 5 & 9 \\
41 & 7 & 11 & 4 & 8 & 0 & 4 & 7 & 7 & 7 \\
43 & 8 & 10 & 3 & 3 & 1 & 10 & 11 & 5 & 5 \\
47 & 9 & 11 & 5 & 5 & 5 & 8 & 7 & 5 & 13
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

It seemed desirable to have a larger example before us, one beyond the limits of the table, so I worked out the reduced forms for the determinant $-385 = -5\pdot 7\pdot 11 = -\boldsymbol{P}$ and included them at the end of the larger table. There were 15 forms of determinant $-385$ whose number of transformations is $\delta = 1$, 25 of the same determinant for which $\delta = 2$, then 17 forms with $\delta = 4$, and one each with $\delta = 6$, $\delta = 8$. As for the measure first, we have $\mathfrak{M}(385) = 15 + \frac{25}{2} + \frac{17}{4} + \frac{1}{6} + \frac{1}{8} = \frac{769}{24}$, and the number 769 is indeed, as it must be, $= 2\pdot 385 - 1 = 2\boldsymbol{P} - 1$. To check the total number $59 = \boldsymbol{H}(385)$ of all the reduced forms, we need the values of the binary class numbers $h(d)$, $h'(d)$, $h(2d)$ for the divisors $d = 5, 7, 11, 35, 55, 77, 385$ of 385. We find:
\[
\begin{array}{rcrrrrrrr}
d & = & 5, & 7, & 11, & 35, & 55, & 77, & 385 \\
h(d) & = & 2, & 1, & 3, & 6, & 4, & 8, & 8 \\
h'(d) & = & 0, & 1, & 1, & 2, & 4, & 0, & 0 \\
h(2d) & = & 2, & 4, & 2, & 4, & 12, & 8, & 32 \\
\hline
\mathrm{Sum} & = & \multicolumn{7}{l}{4 + 6 + 6 + 12 + 20 + 16 + 40}.
\end{array}
\]
\Pg{41:159} The sum of all these numbers is $\EISsum\{h(d) + h'(d) + h(2d)\} = 104 = 4\pdot 26$, and since $385 \equiv 1 \;(\mathrm{mod.}\,3)$, so that $\lambda = 11$, $\boldsymbol{P} + \lambda = 396 = 12\pdot 33$, the total must be $26 + 33 = 59$, as indeed it is.

If the table of reduced forms is ever continued beyond its present limits, the theorems above offer one more advantage not to be dismissed in practice: by knowing the \emph{number} of forms, we can tell in advance exactly how much room we need in the table for the forms belonging to each determinant.

For ternary forms, the theorems set out here and others like them, as well as those of the preceding section, leave no doubt about the truth of an assertion that presents such great difficulties for binary forms, where \emph{Gauss} raised it: namely, that the class number grows with the determinant, for the determinants taken individually, in such a way that, given any number beforehand, no matter how large, one can always find a bound beyond which the number of classes for every subsequent determinant is greater than that number. This follows both from the formulas for $\boldsymbol{H}$ themselves and from the fact that obviously $\boldsymbol{H} > \mathfrak{M}$, while for $\mathfrak{M}(\boldsymbol{D})$ in turn we can give a simple increasing function of $\boldsymbol{D}$ as a lower bound. As $\boldsymbol{D}$ grows, of the two parts that make up $\boldsymbol{H}$, the one that contains only a simple function of the determinant is of higher order than the other, which depends on the binary class numbers, and $\boldsymbol{H}$ will eventually grow in proportion to the first part alone;\footnote{For example, for a determinant with no square divisor we always have $\boldsymbol{H}(\boldsymbol{P}) > \frac{1}{12}\boldsymbol{P}$, $\boldsymbol{H}(2\boldsymbol{P}) > \frac{1}{8}\boldsymbol{P}$, and at infinity exactly $\boldsymbol{H}(\boldsymbol{P}) = \frac{1}{12}\boldsymbol{P}$, $\boldsymbol{H}(2\boldsymbol{P}) = \frac{1}{8}\boldsymbol{P}$.} for an infinitely large $\boldsymbol{D}$ we may put $\boldsymbol{H} = \mathfrak{M}$; these and similar approximate or asymptotic laws follow easily from the principles given by \emph{Dirichlet}. The following table shows at a glance how often the individual class numbers occur within the limits of the larger table. The lists of determinants for which $\boldsymbol{H} = 1, 2, 3, 4, 5, 6, 7$ or 8 are to be considered complete for the properly primitive forms, and in extending the table we will find no determinant to which fewer than nine reduced forms belong. To set the bounds as high as possible, we will have to consider the different cases of the determinant separately.

\par\Needspace{5\baselineskip}%
\Pg{41:160}%
\Keep\Sub{Properly primitive forms.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|r|l}
The number & occurs & Product & for the determinants $-\boldsymbol{D}$, with $\boldsymbol{D} =$ \\
\hline
1 & 2 times & 2 & 1, 2. \\
2 & 4 -- & 8 & 3, 4, 5, 6. \\
3 & 4 -- & 12 & 7, 10, 11, 14. \\
4 & 5 -- & 20 & 8, 9, 13, 17, 22. \\
5 & 4 -- & 20 & 19, 23, 26, 29. \\
6 & 7 -- & 42 & 12, 15, 18, 25, 34, 38, 46. \\
7 & 6 -- & 42 & 16, 21, 30, 31, 37, 41. \\
8 & 5 -- & 40 & 20, 43, 53, 58, 62. \\
9 & 8 -- & 72 & 27, 28, 33, 35, 42, 47, 49, 74. \\
10 & 6 -- & 60 & 24, 39, 50, 59, 61, 86. \\
11 & 6 -- & 66 & 51, 54, 67, 71, 82, 94. \\
12 & 8 -- & 96 & 32, 57, 65, 66, 70, 73, 78, 79. \\
13 & 5 -- & 65 & 44, 52, 55, 83, 89. \\
14 & 4 -- & 56 & 36, 40, 69, 77. \\
15 & 4 -- & 60 & 45, 85, 97, 98. \\
16 & 2 -- & 32 & 56, 81. \\
17 & 6 -- & 102 & 64, 68, 87, 91, 93, 95. \\
18 & 1 -- & 18 & 76. \\
19 & 2 -- & 38 & 63, 75. \\
20 & 2 -- & 40 & 48, 88. \\
21 & 2 -- & 42 & 90, 92. \\
22 & 2 -- & 44 & 60, 100. \\
24 & 1 -- & 24 & 99. \\
26 & 1 -- & 26 & 84. \\
28 & 2 -- & 56 & 72, 80. \\
33 & 1 -- & 33 & 96. \\
\cline{1-3}
Sum & 100 -- & 1116 & \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\par\Needspace{5\baselineskip}%
\Pg{41:161}%
\Keep\Sub{Improperly primitive forms.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|r|l}
The number & occurs & Product & \multicolumn{1}{c}{for the determinants $-\boldsymbol{D}$, with $\boldsymbol{D} =$} \\
\hline
1 & 9 times & 9 & 4, 6, 10, 14, 16, 18, 26, 50, 98. \\
2 & 10 - & 20 & 12, 20, 22, 24, 34, 38, 40, 64, 72, 74. \\
3 & 11 - & 33 & 28, 30, 42, 44, 46, 48, 56, 58, 62, 80, 86. \\
4 & 6 - & 24 & 36, 52, 66, 68, 82, 96. \\
5 & 7 - & 35 & 54, 70, 76, 78, 88, 92, 94. \\
6 & 3 - & 18 & 60, 90, 100. \\
7 & 1 - & 7 & 84. \\
\cline{1-3}
Sum & 47 & 146 & \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

All told, then, the table contains 1116 properly and 146 improperly primitive forms, 1262 altogether, so that for the determinants from $-1$ to $-100$ the number of primitive classes of positive ternary forms is 1262.

Once this work has been printed, I intend to apply to the forms in the table the division into \emph{genera,} which I have already discussed fairly fully in vol.~35 of this journal. This new arrangement will be much easier if one has a chance to cut out the forms one by one, which takes at least two copies, since each sheet is printed on the back as well. --- The number of forms in each individual genus can also be given theoretically. For example, if $\boldsymbol{D} = p$ is prime, there are two genera ($\mathfrak{G}\boldsymbol{R}p$ and $\mathfrak{G}\boldsymbol{N}p$, see the place cited), and for both the expression for the number of classes they contain is of the form
\[ \gamma h(p) + \gamma' h(2p) + \gamma'' p + \gamma''', \]
where $\gamma$, $\gamma'$, $\gamma''$, $\gamma'''$ are numerical constants that depend only on the residue of $p \;(\mathrm{mod.}\,24)$.

\par\Needspace{10\baselineskip}%
\Sec{§~6.}{§ 6}

\Keep\Heading{Calculation of the numbers of transformations $\delta$.}

The following two tables are the basis for finding the numbers of transformations (see §~4), a wholly new addition to the table. From them one could easily derive theorems that completely cover the problem of transformation for positive ternary forms, but it is in precisely the form given here that they seem best suited to practical use.

\par\Needspace{5\baselineskip}%
\Pg{41:162}%
\Keep\Heading{I. \emph{Table for the forms} $\begin{pmatrix} a, & a', & a''\\ +b, & +b', & +b'' \end{pmatrix}$ \emph{with positive lower coefficients.}}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|l|c}
\multicolumn{1}{c|}{No.} & \multicolumn{1}{c|}{Conditions.} & $t$ \\
\hline
$\boldsymbol{A}$ (1) & no condition & 1 \\
(2) & $a = 2b' = 2b''$ & 1 \\
(3) & $a = 2b',\ b'' = 2b$ & 1 \\
(4) & $a = 2b'',\ b' = 2b$ & 1 \\
(5) & $a' = 2b,\ b'' = 2b'$ & 1 \\
$\boldsymbol{B}$ (6) & $a = a',\ b = b'$ & 1 \\
(7) & $a' = a'',\ b' = b''$ & 1 \\
(8) & $a = 2b' = 2b'',\ a' = a''$ & 1 \\
(9) & $a = 2b' = 2b'' = 4b,\ a' = a''$ & 2 \\
(10) & $a = a' = 2b = 2b' = 2b''$ & 3 \\
$\boldsymbol{C}$ (11) & $a = a' = a'',\ b = b' = b''$ & 3 \\
(12) & $a = a' = a'' = 2b = 2b' = 2b''$ & 13
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\Heading{II. \emph{Table for the forms} $\begin{pmatrix} a, & a', & a''\\ -b, & -b', & -b'' \end{pmatrix}$ \emph{with nonpositive lower coefficients.}}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{lr|l|c}
 & \multicolumn{1}{c|}{No.} & \multicolumn{1}{c|}{Conditions} & $t$ \\
\hline
 & $\boldsymbol{A}$ (1) & no condition & 1 \\
 & (2) & $a = 2b',\ b'' = 0$ & 1 \\
 & (3) & $a = 2b'',\ b' = 0$ & 1 \\
 & (4) & $a' = 2b,\ b'' = 0$ & 1 \\
$(\sigma)$ & (5) & $a = 2b' + b'',\ a' = 2b + b''$ & 1 \\
 & $\boldsymbol{B}$ (6) & $a = a',\ b = b'$ & 1 \\
 & (7) & $a' = a'',\ b' = b''$ & 1 \\
$(\sigma)$ & (8) & $a = a' = b + b' + b''$ & 1 \\
$(\sigma)$ & (9) & $a = a' = 2b = 2b',\ b'' = 0$ & 2 \\
 & (10) & $a = a' = 2b'',\ b = b' = 0$ & 3 \\
 & (11) & $a' = a'' = 2b,\ b' = b'' = 0$ & 3 \\
$(\sigma)$ & (12) & $a' = a'',\ a = b' + 2b'',\ a' = 2b + b'\Sic{311}$ & 1 \\
$(\sigma)$ & (13) & $a' = a'',\ b' = b'',\ \sigma,\ a = 3b'$ & 2 \\
 & $\boldsymbol{C}$ (14) & $a = a' = a'',\ b = b' = b''$ & 3 \\
$(\sigma)$ & (15) & $a = a' = a'',\ \sigma$ & 2 \\
$(\sigma)$ & (16) & $a = a' = a'',\ \sigma,\ b = b'$ & 2 \\
$(\sigma)$ & (17) & $a = a' = a'',\ \sigma,\ b' = b''$ & 3 \\
$(\sigma)$ & (18) & $a = a' = a'' = 3b = 3b' = 3b''$ & 6
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:163} Here is how to use these two tables. Next to each number except No. (1) is a set or group of conditions on the coefficients of reduced forms. Compare each form under examination with these conditions, in Table I or II according as its three lower coefficients, that is, the coefficients of the double products $2yz$, $2xz$, $2xy$, are positive or not. For every group of conditions that the given form actually satisfies, add the corresponding value of $t$. The resulting sum $\EISsum t$ gives the value of $\delta$ itself if no more than one of the lower coefficients of the form is zero (that is, either none or just one), or else the sum is to be doubled or multiplied by 4 according as two of the lower coefficients or all three are $= 0$. No. (1) (no condition) in both tables serves only to show that there are transformations even if none of the conditions listed under the following numbers is satisfied. We may say, then, that \emph{this} number \emph{at least} always applies, and it must therefore always be counted for every form without further ado. Two points must be kept in mind if this procedure is to be understood correctly. 1) Pay \emph{no} attention to whether one set of conditions is already logically contained in another, more comprehensive one. The form under examination must be compared with every single number in the tables, regardless of whether the conditions of a later number already include all or part of those of an earlier one. For example, the set of conditions next to No. (8) in Table I includes all the conditions of the two earlier numbers (2) and (7). For if $a = 2b' = 2b''$ and $a' = a''$, we can put it this way: first, $a' = a''$ and $b' = b''$, as in (7); second, $a = 2b' = 2b''$, as in (2). Even so, for every form satisfying (8) we must also look separately under (2) and (7), because the values of $t$, as follows from the theoretical considerations behind the tables, refer only to those transformations that arise from the whole set of conditions in that entry, irrespective of how it is broken up into smaller groups. No. (1) might be said to be included in all the numbers that follow, and yet its value $t = 1$ must not be forgotten for any form, whether it satisfies none or ever so many of the following conditions. 2) Bear in mind that to say of a form \Pg{41:164} that a particular number applies to it, it is not enough for the form to satisfy one or more of the conditions listed under that number: it must satisfy them all at the same time. Thus a reduced form may meet many of the conditions in the tables and yet not meet them in such a combination that any number after (1) can be assigned to the form. For example, the three upper coefficients may all be equal, as in the form $\begin{pmatrix} 7, & 7, & 7 \\ -1, & -2, & -3 \end{pmatrix}$, and yet we have only $\delta = 1$. In particular, for forms of the first kind (Table I) it often happens that $a = 2b'$ or $a = 2b''$ or $a' = 2b$ holds by itself, but if no other property of the form accompanies it, we always have only $\delta = 1$. For No. (1), then, instead of ``no condition'', it would have been more apt and more complete to write ``no set of conditions that go together''; but the shorter wording is enough, since all I want here is as practical a way of finding $\delta$ as possible.

The division of each table into $\boldsymbol{A}$, $\boldsymbol{B}$, $\boldsymbol{C}$ has to do with the relations among the three upper coefficients $a$, $a'$, $a''$, and is meant to make the table easier to scan. Thus, for example, a form in which $a$, $a'$, $a''$ are all distinct need only be compared with the conditions under $\boldsymbol{A}$, while those under $\boldsymbol{B}$ and $\boldsymbol{C}$ can be left entirely out of account. If two of those upper coefficients are equal to each other and different from the third, we need only look up the entries under $\boldsymbol{A}$ and $\boldsymbol{B}$ and can ignore those under $\boldsymbol{C}$. The sign $\sigma$ in the second table serves a similar purpose: it indicates the not very common condition $a + a' = 2(b + b' + b'')$ for forms of the second kind. Where it occurs, this case is explicitly marked at the front in the first column of the tables, so that we can pass over those entries at once if, on checking the form under examination for this first, we find that it does \emph{not} satisfy the condition in question ($\sigma$). With a little practice, then, in most cases we can dismiss whole runs of entries in the tables at once and easily pick out those that apply from the few that are left.

Some examples will make these rules clearer. For the form $\begin{pmatrix} 2, & 3, & 4 \\ -1, & 0, & 0 \end{pmatrix}$ none of the listed conditions is met, so all we have is $t = 1$ from No. (1) in Table II. But since two of the lower coefficients are zero, we get $\delta = 2$. For the form $\begin{pmatrix} 3, & 4, & 6 \\ 2, & 1, & 1 \end{pmatrix}$ we do have $a' = 2b$, namely $4 = 2\pdot 2$, but since \Pg{41:165} $b'' = 2b'$ does not hold, No. (5) in Table I, the only one we are led to check, is not satisfied, so (1) alone gives us $t = 1$ and $\delta = 1$. For the form $\begin{pmatrix} 4, & 5, & 6 \\ 1, & 2, & 2 \end{pmatrix}$ we need only check the numbers under $\boldsymbol{A}$ in Table I, and, apart from (1), which goes without saying, only (2), (3), and (4), since (5) is ruled out because we do not have $a' = 2b$, that is, 5 is not twice 1. Those three conditions or groups of conditions really are satisfied, so in all, (1), (2), (3), and (4) are satisfied, and hence $\EISsum t = 1 + 1 + 1 + 1 = 4$, $\delta = 4$. For the form $\begin{pmatrix} 2, & 5, & 8 \\ -1, & -1, & 0 \end{pmatrix}$, which falls under Table II, neither is ($\sigma$) satisfied, since $1 + 1$ is less than half of $2 + 5$, nor are any of the upper coefficients equal. So apart from (1) we check only (2), (3), and (4), and since only (1) and (2) are satisfied, we have $\EISsum t = 1 + 1$, $\delta = 2$. For the form $\begin{pmatrix} 2, & 2, & 3 \\ 1, & 1, & 1 \end{pmatrix}$, (1), (2), (6), and (10) in Table I are satisfied, so $\EISsum t = 1 + 1 + 1 + 3$, $\delta = 6$. For the form $\begin{pmatrix} 4, & 5, & 5 \\ 1, & 1, & 2 \end{pmatrix}$ we do have $a' = a''$ and also $a = 2b''$, and further $b = b'$, but these three properties of the form are not so related that any of the numbers after (1) in Table I applies, so we have only $\delta = 1$. I will add the following forms as brief examples, with the numbers in the two tables that apply to them:
\begin{gather*}
\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix} \;\mathrm{II.}\; (1),\; (4),\; (7),\; (11),\; \EISsum t = 6,\; \delta = 2\EISsum t = 12; \\
\begin{pmatrix} 2, & 2, & 3 \\ -1, & -1, & 0 \end{pmatrix} \;\mathrm{II.}\; (1),\; (2),\; (4),\; (5),\; (6),\; (8),\; (9),\; \delta = \EISsum t \tag*{($\sigma$)} \\
= 1 + 1 + 1 + 1 + 1 + 1 + 2 = 8; \\
\begin{pmatrix} 1, & 1, & 2 \\ 0, & 0, & 0 \end{pmatrix} \;\mathrm{II.}\; (1),\; (6),\; \delta = 4\EISsum t = 4\pdot 2 = 8; \\
\begin{pmatrix} 1, & 1, & 1 \\ 0, & 0, & 0 \end{pmatrix} \;\mathrm{II.}\; (1),\; (6),\; (7),\; (14),\; \EISsum t = 1 + 1 + 1 + 3 = 6, \\
\delta = 4\EISsum t = 24; \\
\begin{pmatrix} 3, & 3, & 3 \\ 1, & 1, & 1 \end{pmatrix} \;\mathrm{I.}\; (1),\; (6),\; (7),\; (11),\; \EISsum t = 1 + 1 + 1 + 3 = 6, \\
\delta = \EISsum t = 6; \\
\begin{pmatrix} 3, & 3, & 4 \\ -1, & -1, & -1 \end{pmatrix} \;\mathrm{II.}\; (1),\; (5),\; (6),\; (8),\; \EISsum t = 4,\; \delta = 4; \tag*{($\sigma$)} \\
\begin{pmatrix} 2, & 2, & 2 \\ 1, & 1, & 1 \end{pmatrix} \;\mathrm{I.}\; (1),\; (2),\; (6),\; (7),\; (8),\; (10),\; (11),\; (12),\; \delta = \EISsum t \\
= 1 + 1 + 1 + 1 + 1 + 3 + 3 + 13 = 24; \\
\begin{pmatrix} 3, & 3, & 3 \\ -1, & -1, & -1 \end{pmatrix} \;\mathrm{II.}\; (1),\; (5),\; (6),\; (7),\; (8),\; (12),\; (13),\; (14),\; (15),\; (16), \tag*{($\sigma$)} \\
(17),\; (18),\; \delta = \EISsum t = 1 + 1 + 1 + 1 + 1 + 1 + 2 + 3 + 2 + 2 + 3 + 6 = 24.
\end{gather*}

\leavevmode \Pg{41:166} If we really had to compare \emph{every one} of the 1262 reduced forms in the larger table with the conditions in the tables above in this way, it would take far too long, and there would be no reliable way to check the work. Luckily these conditions are such that, once we have examined a form, it can serve as a model or pattern for infinitely many others: one can see at once that they satisfy the same conditions and so must agree with it in their number of transformations $\delta$. For example, once we have found the value $\delta = 6$ for the form $\begin{pmatrix} 2, & 2, & 3 \\ 1, & 1, & 1 \end{pmatrix}$, it follows, without consulting the tables again, that for the forms $\begin{pmatrix} 2, & 2, & 4 \\ 1, & 1, & 1 \end{pmatrix}$, $\begin{pmatrix} 2, & 2, & 5 \\ 1, & 1, & 1 \end{pmatrix}$ and in general for all forms $\begin{pmatrix} 2, & 2, & a'' \\ 1, & 1, & 1 \end{pmatrix}$ in which $a'' > 2$ (but not $= 2$), we will also have $\delta = 6$; or, once we have found that for $\begin{pmatrix} 2, & 2, & 3 \\ 0, & 0, & -1 \end{pmatrix}$ we have $\delta = 12$, it follows that for any form like $\begin{pmatrix} 2, & 2, & a'' \\ 0, & 0, & -1 \end{pmatrix}$ in which $a'' > 2$, we must likewise have $\delta = 12$. Since the determinants of such forms make up an arithmetic progression, the forms themselves are easy to find in the larger table and can be marked with their numbers of transformations. We therefore used the tables above only as far as was absolutely necessary, until we reached forms that could be referred back to earlier ones in the way just described. Some later values of $\delta$ were found by going back to earlier ones; we also worked through the whole table of forms from beginning to end, threading through it, so to speak, whole series of equal values of $\delta$ that follow from one another. Besides greatly simplifying the work, this procedure had two advantages. First, it gave us another occasion to go through the arithmetic progressions of §~3 again and make sure that every form was present in the larger table. Second, it gave us as good a check on the individual $\delta$ as one could wish for: any error in finding them had to recur in several places, so that it was at least very unlikely, if not impossible, for $\mathfrak{M} = \EISsum \frac{1}{\delta}$ (§~4) to agree with the theory in all those places at once merely because the errors canceled out.

Notice also the number of transformations for some common special kinds of forms, as given by the above \Pg{41:167} tables. For the forms $\begin{pmatrix} a, & a', & a'' \\ 0, & 0, & 0 \end{pmatrix}$ we get, as \emph{Gauss} already stated, $\delta = 4$, $\delta = 8$, or $\delta = 24$, according as the three upper coefficients are all distinct, two of them are equal to each other and different from the third, or all three are equal. Indeed, for these forms we always put $\delta = 4\EISsum t$, and in Table II\Sic{312}, in the first case only No. (1) is satisfied, in the second either Nos. (1) and (6) or Nos. (1) and (7), and in the third Nos. (1), (6), (7), and (14) all at once. The forms $\begin{pmatrix} a, & a', & a'' \\ -b, & 0, & 0 \end{pmatrix}$, in which $b$ is not zero, give $\delta = 4$ whenever in the binary form $(a', b, a'')$ either $a' = a''$ or $b$ is exactly half of $a'$; they give $\delta = 12$ when both of these conditions occur together, as, for example, in the form $\begin{pmatrix} 1, & 2, & 2 \\ -1, & 0, & 0 \end{pmatrix}$ of determinant $-3$; in all other cases we get $\delta = 2$. For these forms $a = a'$ is inadmissible and contradicts the conditions for being reduced. Much the same holds for the forms $\begin{pmatrix} a, & a', & a'' \\ 0, & -b', & 0 \end{pmatrix}$, $\begin{pmatrix} a, & a', & a'' \\ 0, & 0, & -b'' \end{pmatrix}$ if we consider the binary form $(a, b', a'')$ in the first case and $(a, b'', a')$ in the second. Should $a' = a''$ happen to hold for the forms $\begin{pmatrix} a, & a', & a'' \\ 0, & 0, & -b'' \end{pmatrix}$, this has no effect at all on the number of transformations. These rules alone dispose of the very many forms in which $a = 1$, since only the two kinds $\begin{pmatrix} 1, & a', & a'' \\ 0, & 0, & 0 \end{pmatrix}$ and $\begin{pmatrix} 1, & a', & a'' \\ -b, & 0, & 0 \end{pmatrix}$ occur. The result for these forms is even easier to take in if we note that for $\begin{pmatrix} 1, & 1, & a'' \\ 0, & 0, & 0 \end{pmatrix}$, when $a'' > 1$, we get $\delta = 8$; that $\begin{pmatrix} 1, & a', & a'' \\ 0, & 0, & 0 \end{pmatrix}$, where $a'$ and $a''$ are both $> 1$, gives $\delta = 8$ or $\delta = 4$ according as $a' = a''$ or differs from $a''$; and that the forms $\begin{pmatrix} 1, & a', & a'' \\ -b, & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 1, & a', & a' \\ -b, & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 1, & a', & a'' \\ -\frac{1}{2}a', & 0, & 0 \end{pmatrix}$, $\begin{pmatrix} 1, & a', & a' \\ -\frac{1}{2}a', & 0, & 0 \end{pmatrix}$ give, in that order, $\delta = 2$, $\delta = 4$, $\delta = 4$, $\delta = 12$, if in each of these four forms we assume that the conditions not expressly indicated by the notation itself are not satisfied. The forms with first coefficient $a = 2$, also very common in the table, can all be judged by the following models:
\begin{gather*}
\EISform{6}{2,&2,&3\\1,&1,&1}, \;
\EISform{8}{2,&2,&3\\-1,&-1,&0}, \;
\EISform{12}{2,&2,&3\\0,&0,&-1}, \;
\EISform{4}{2,&2,&3\\0,&-1,&0}, \;
\EISform{8}{2,&2,&3\\0,&0,&0}; \\
\EISform{4}{2,&3,&3\\1,&1,&1}, \;
\EISform{2}{2,&3,&3\\-1,&0,&-1}, \;
\EISform{4}{2,&3,&3\\0,&0,&-1}, \;
\EISform{4}{2,&3,&3\\-1,&0,&0};
\end{gather*}
\Pg{41:168}
\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
\EISform{2}{2,&3,&4\\1,&1,&1}, \EISform{2}{2,&3,&4\\-1,&0,&-1}, \EISform{2}{2,&3,&4\\-1,&-1,&0}, \EISform{4}{2,&3,&4\\0,&0,&-1}, \EISform{4}{2,&3,&4\\0,&-1,&0}, \EISform{2}{2,&3,&4\\-1,&0,&0}, \EISform{4}{2,&3,&4\\0,&0,&0}; \\
\EISform{2}{2,&4,&5\\2,&1,&1}, \EISform{4}{2,&4,&5\\-2,&-1,&0}, \EISform{4}{2,&4,&5\\-2,&0,&0};
\end{gathered}$}\]
$\EISform{4}{2,&4,&4\\2,&1,&1}$, with the exception of the two that stand quite apart at the beginning, $\EISform{24}{2,&2,&2\\1,&1,&1}$ and $\EISform{12}{2,&2,&2\\0,&0,&-1}$. --- Extending the list of cases would present no theoretical difficulties, but it would lose its practical value by overloading the memory. For this last reason, too, treating the forms by means of models that we can inspect directly seems to me far preferable in practice to treating them by descriptive rules.

For the theory, and especially for finding the number of forms, it was important to me to divide the reduced forms into those for which $\delta = 1$ and all the others, for which $\delta > 1$, that is, $\delta = 2, 4, 6, 8$, 12 or 24. The latter, which we may call exceptional forms, have a very remarkable property that the former, with $\delta = 1$, do not: they can always be transformed into an equivalent form, though not necessarily a reduced one, of one of the following two kinds:
\[
ax^2 + \varphi \quad \mathrm{or} \quad a(x^2 + xy) + \varphi,
\]
where $\varphi$ denotes a \emph{binary} form containing only the variables $y$ and $z$, and no longer $x$. These forms correspond to those that \emph{Gauss} called ancipites [ambiguous], and $a$, as is easy to see, is always a divisor of twice the determinant for them.

\EISrule

Let me add, to close, a remark on \emph{indefinite} ternary forms. For these forms the number of classes belonging to a determinant seems to follow an even simpler law than for definite forms (positive and negative forms), at least if the determinant is taken to be an odd number with no square divisor. If it is an odd prime, there seem always to be exactly two classes, and if the determinant is a product of $\mu$ distinct odd primes, the number of classes seems to be $2^{\mu}$.

\EISrule

\par\Needspace{10\baselineskip}%
\Pg{41:169}%
\Keep\Sec{Second Part.}{Second Part.}

\Keep\Sec{Table of reduced positive ternary forms with their numbers of transformations for all determinants from $-1$ to $-100$ and for the single determinant $-385$.}{Table of reduced positive ternary forms with their numbers of transformations for all determinants from -1 to -100 and for the single determinant -385.}

\EISrule

\Heading{I. Table of the properly primitive positive ternary forms for all negative determinants from $-1$ to $-100$.}

\noindent\EIStabstart\begin{adjustbox}{max width=\linewidth}
\begin{tabular}{r|c|l}
$\boldsymbol{D}$ & Number & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
1 & 1 & $\EISform{24}{1,&1,&1\\0,&0,&0}.$ \\
2 & 1 & $\EISform{8}{1,&1,&2\\0,&0,&0}.$ \\
3 & 2 & $\EISform{8}{1,&1,&3\\0,&0,&0}, \EISform{12}{1,&2,&2\\-1,&0,&0}.$ \\
4 & 2 & $\EISform{8}{1,&1,&4\\0,&0,&0}, \EISform{8}{1,&2,&2\\0,&0,&0}.$ \\
5 & 2 & $\EISform{8}{1,&1,&5\\0,&0,&0}, \EISform{4}{1,&2,&3\\-1,&0,&0}.$ \\
6 & 2 & $\EISform{8}{1,&1,&6\\0,&0,&0}, \EISform{4}{1,&2,&3\\0,&0,&0}.$ \\
7 & 3 & $\EISform{8}{1,&1,&7\\0,&0,&0}, \EISform{4}{1,&2,&4\\-1,&0,&0}, \EISform{6}{2,&2,&3\\1,&1,&1}.$ \\
8 & 4 & $\EISform{8}{1,&1,&8\\0,&0,&0}, \EISform{4}{1,&2,&4\\0,&0,&0}, \EISform{4}{1,&3,&3\\-1,&0,&0}, \EISform{8}{2,&2,&3\\-1,&-1,&0}.$ \\
9 & 4 & $\EISform{8}{1,&1,&9\\0,&0,&0}, \EISform{4}{1,&2,&5\\-1,&0,&0}, \EISform{8}{1,&3,&3\\0,&0,&0}, \EISform{12}{2,&2,&3\\0,&0,&-1}.$ \\
10 & 3 & $\EISform{8}{1,&1,&10\\0,&0,&0}, \EISform{4}{1,&2,&5\\0,&0,&0}, \EISform{4}{2,&2,&3\\0,&-1,&0}.$
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:170}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
11 & 3 & $\EISform{8}{1,&1,&11\\0,&0,&0}, \EISform{4}{1,&2,&6\\-1,&0,&0}, \EISform{2}{1,&3,&4\\-1,&0,&0}.$ \\
12 & 6 & $\EISform{8}{1,&1,&12\\0,&0,&0}, \EISform{4}{1,&2,&6\\0,&0,&0}, \EISform{4}{1,&3,&4\\0,&0,&0}, \EISform{12}{1,&4,&4\\-2,&0,&0}, \EISform{8}{2,&2,&3\\0,&0,&0}, \EISform{4}{2,&3,&3\\1,&1,&1}.$ \\
13 & 4 & $\EISform{8}{1,&1,&13\\0,&0,&0}, \EISform{4}{1,&2,&7\\-1,&0,&0}, \EISform{6}{2,&2,&5\\1,&1,&1}, \EISform{2}{2,&3,&3\\-1,&0,&-1}.$ \\
14 & 3 & $\EISform{8}{1,&1,&14\\0,&0,&0}, \EISform{4}{1,&2,&7\\0,&0,&0}, \EISform{2}{1,&3,&5\\-1,&0,&0}.$ \\
15 & 6 & $\EISform{8}{1,&1,&15\\0,&0,&0}, \EISform{4}{1,&2,&8\\-1,&0,&0}, \EISform{4}{1,&3,&5\\0,&0,&0}, \EISform{4}{1,&4,&4\\-1,&0,&0}, \EISform{12}{2,&2,&5\\0,&0,&-1}, \EISform{4}{2,&3,&3\\0,&0,&-1}.$ \\
16 & 7 & $\EISform{8}{1,&1,&16\\0,&0,&0}, \EISform{4}{1,&2,&8\\0,&0,&0}, \EISform{8}{1,&4,&4\\0,&0,&0}, \EISform{4}{1,&4,&5\\-2,&0,&0}, \EISform{8}{2,&2,&5\\-1,&-1,&0}, \EISform{4}{2,&3,&3\\-1,&0,&0},$ \\
 & & $\EISform{24}{3,&3,&3\\-1,&-1,&-1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:171}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
22 & 4 & $\EISform{8}{1,&1,&22\\0,&0,&0}, \EISform{4}{1,&2,&11\\0,&0,&0}, \EISform{2}{2,&3,&4\\-1,&0,&0}, \EISform{2}{2,&3,&5\\1,&1,&1}.$ \\
23 & 5 & $\EISform{8}{1,&1,&23\\0,&0,&0}, \EISform{4}{1,&2,&12\\-1,&0,&0}, \EISform{2}{1,&3,&8\\-1,&0,&0}, \EISform{2}{1,&4,&6\\-1,&0,&0}, \EISform{2}{2,&3,&5\\-1,&0,&-1}.$ \\
24 & 10 & $\EISform{8}{1,&1,&24\\0,&0,&0}, \EISform{4}{1,&2,&12\\0,&0,&0}, \EISform{4}{1,&3,&8\\0,&0,&0}, \EISform{4}{1,&4,&6\\0,&0,&0}, \EISform{4}{1,&4,&7\\-2,&0,&0}, \EISform{4}{1,&5,&5\\-1,&0,&0},$ \\
 & & $\EISform{8}{2,&2,&7\\-1,&-1,&0}, \EISform{4}{2,&3,&4\\0,&0,&0}, \EISform{4}{3,&3,&3\\0,&0,&-1}, \EISform{4}{3,&3,&4\\-1,&-1,&-1}.$ \\
25 & 6 & $\EISform{8}{1,&1,&25\\0,&0,&0}, \EISform{4}{1,&2,&13\\-1,&0,&0}, \EISform{8}{1,&5,&5\\0,&0,&0}, \EISform{6}{2,&2,&9\\1,&1,&1}, \EISform{2}{2,&3,&5\\-1,&-1,&0}, \EISform{4}{2,&3,&5\\0,&0,&-1}.$ \\
26 & 5 & $\EISform{8}{1,&1,&26\\0,&0,&0}, \EISform{4}{1,&2,&13\\0,&0,&0}, \EISform{2}{1,&3,&9\\-1,&0,&0}, \EISform{2}{1,&5,&6\\-2,&0,&0}, \EISform{4}{2,&2,&7\\0,&-1,&0}.$ \\
27 & 9 & $\EISform{8}{1,&1,&27\\0,&0,&0}, \EISform{4}{1,&2,&14\\-1,&0,&0}, \EISform{4}{1,&3,&9\\0,&0,&0}, \EISform{2}{1,&4,&7\\-1,&0,&0}, \EISform{12}{1,&6,&6\\-3,&0,&0}, \EISform{12}{2,&2,&9\\0,&0,&-1},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:172}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
32 & 12 & $\EISform{8}{1,&1,&32\\0,&0,&0},\quad \EISform{4}{1,&2,&16\\0,&0,&0},\quad \EISform{2}{1,&3,&11\\-1,&0,&0},\quad \EISform{4}{1,&4,&8\\0,&0,&0},\quad \EISform{4}{1,&4,&9\\-2,&0,&0},\quad \EISform{4}{1,&6,&6\\-2,&0,&0},$ \\
 & & $\EISform{8}{2,&2,&9\\-1,&-1,&0},\quad \EISform{2}{2,&3,&7\\1,&1,&1},\quad \EISform{4}{2,&4,&5\\-2,&0,&0},\quad \EISform{4}{3,&3,&4\\0,&0,&-1},\quad \EISform{4}{3,&3,&5\\-1,&-1,&-1},\quad \EISform{2}{3,&4,&4\\2,&1,&1}.$ \\
33 & 9 & $\EISform{8}{1,&1,&33\\0,&0,&0},\quad \EISform{4}{1,&2,&17\\-1,&0,&0},\quad \EISform{4}{1,&3,&11\\0,&0,&0},\quad \EISform{4}{1,&6,&7\\-3,&0,&0},\quad \EISform{12}{2,&2,&11\\0,&0,&-1},\quad \EISform{4}{2,&3,&6\\0,&-1,&0},$ \\
 & & $\EISform{2}{2,&3,&7\\-1,&0,&-1},\quad \EISform{2}{2,&4,&5\\-1,&0,&-1},\quad \EISform{2}{3,&3,&4\\0,&-1,&0}.$ \\
34 & 6 & $\EISform{8}{1,&1,&34\\0,&0,&0},\quad \EISform{4}{1,&2,&17\\0,&0,&0},\quad \EISform{2}{1,&5,&7\\-1,&0,&0},\quad \EISform{4}{2,&2,&9\\0,&-1,&0},\quad \EISform{2}{2,&3,&6\\-1,&0,&0},\quad \EISform{2}{2,&4,&5\\-1,&-1,&0}.$ \\
35 & 9 & $\EISform{8}{1,&1,&35\\0,&0,&0},\quad \EISform{4}{1,&2,&18\\-1,&0,&0},\quad \EISform{2}{1,&3,&12\\-1,&0,&0},\quad \EISform{2}{1,&4,&9\\-1,&0,&0},\quad \EISform{4}{1,&5,&7\\0,&0,&0},\quad \EISform{4}{1,&6,&6\\-1,&0,&0},$ \\
 & & $\EISform{4}{2,&3,&7\\0,&0,&-1},\quad \EISform{4}{2,&4,&5\\0,&0,&-1},\quad \EISform{2}{3,&4,&4\\-1,&-1,&-1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:173}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|r|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
39 & see above & $\EISform{12}{2,&2,&13\\0,&0,&-1},\quad \EISform{4}{2,&3,&7\\0,&-1,&0},\quad \EISform{2}{3,&3,&5\\-1,&-1,&0},\quad \EISform{2}{3,&4,&4\\1,&1,&1}.$ \\
40 & 14 & $\EISform{8}{1,&1,&40\\0,&0,&0},\quad \EISform{4}{1,&2,&20\\0,&0,&0},\quad \EISform{4}{1,&4,&10\\0,&0,&0},\quad \EISform{4}{1,&4,&11\\-2,&0,&0},\quad \EISform{4}{1,&5,&8\\0,&0,&0},\quad \EISform{4}{1,&7,&7\\-3,&0,&0},$ \\
 & & $\EISform{8}{2,&2,&11\\-1,&-1,&0},\quad \EISform{2}{2,&3,&7\\-1,&0,&0},\quad \EISform{4}{2,&3,&8\\0,&0,&-1},\quad \EISform{4}{2,&4,&5\\0,&0,&0},\quad \EISform{4}{2,&5,&5\\1,&1,&1},\quad \EISform{4}{3,&3,&5\\0,&0,&-1},$ \\
 & & $\EISform{4}{3,&3,&6\\-1,&-1,&-1},\quad \EISform{2}{3,&4,&4\\0,&-1,&-1}.$ \\
41 & 7 & $\EISform{8}{1,&1,&41\\0,&0,&0},\quad \EISform{4}{1,&2,&21\\-1,&0,&0},\quad \EISform{2}{1,&3,&14\\-1,&0,&0},\quad \EISform{2}{1,&5,&9\\-2,&0,&0},\quad \EISform{2}{1,&6,&7\\-1,&0,&0},\quad \EISform{2}{2,&4,&7\\2,&1,&1},$ \\
 & & $\EISform{1}{3,&4,&4\\-1,&0,&-1}.$ \\
42 & 9 & $\EISform{8}{1,&1,&42\\0,&0,&0},\quad \EISform{4}{1,&2,&21\\0,&0,&0},\quad \EISform{4}{1,&3,&14\\0,&0,&0},\quad \EISform{4}{1,&6,&7\\0,&0,&0},\quad \EISform{4}{2,&2,&11\\0,&-1,&0},\quad \EISform{4}{2,&3,&7\\0,&0,&0},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:174}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|r|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
45 & see above & $\EISform{12}{2,&2,&15\\0,&0,&-1},\quad \EISform{4}{2,&3,&8\\0,&-1,&0},\quad \EISform{4}{2,&3,&9\\0,&0,&-1},\quad \EISform{2}{2,&4,&7\\1,&1,&1},\quad \EISform{4}{2,&5,&5\\0,&0,&-1},\quad \EISform{2}{2,&5,&6\\2,&1,&1},$ \\
 & & $\EISform{8}{3,&3,&5\\0,&0,&0},\quad \EISform{1}{3,&3,&6\\0,&-1,&-1},\quad \EISform{4}{3,&4,&4\\-1,&0,&0}.$ \\
46 & 6 & $\EISform{8}{1,&1,&46\\0,&0,&0},\quad \EISform{4}{1,&2,&23\\0,&0,&0},\quad \EISform{2}{1,&5,&10\\-2,&0,&0},\quad \EISform{2}{2,&3,&8\\-1,&0,&0},\quad \EISform{2}{2,&5,&6\\-2,&0,&-1},$ \\
 & & $\EISform{1}{3,&4,&5\\-1,&-1,&-1}.$ \\
47 & 9 & $\EISform{8}{1,&1,&47\\0,&0,&0},\quad \EISform{4}{1,&2,&24\\-1,&0,&0},\quad \EISform{2}{1,&3,&16\\-1,&0,&0},\quad \EISform{2}{1,&4,&12\\-1,&0,&0},\quad \EISform{2}{1,&6,&8\\-1,&0,&0},\quad \EISform{2}{1,&7,&8\\-3,&0,&0},$ \\
 & & $\EISform{2}{2,&3,&10\\1,&1,&1},\quad \EISform{2}{2,&4,&7\\-1,&0,&-1},\quad \EISform{2}{2,&5,&6\\-2,&-1,&0}.$ \\
48 & 20 & $\EISform{8}{1,&1,&48\\0,&0,&0},\quad \EISform{4}{1,&2,&24\\0,&0,&0},\quad \EISform{4}{1,&3,&16\\0,&0,&0},\quad \EISform{4}{1,&4,&12\\0,&0,&0},\quad \EISform{4}{1,&4,&13\\-2,&0,&0},\quad \EISform{4}{1,&6,&8\\0,&0,&0}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:175}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|r|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
51 & 11 & $\EISform{8}{1,&1,&51\\0,&0,&0}$, $\EISform{4}{1,&2,&26\\-1,&0,&0}$, $\EISform{4}{1,&3,&17\\0,&0,&0}$, $\EISform{2}{1,&4,&13\\-1,&0,&0}$, $\EISform{2}{1,&5,&11\\-2,&0,&0}$, $\EISform{4}{1,&6,&10\\-3,&0,&0}$, \\
 & & $\EISform{12}{2,&2,&17\\0,&0,&-1}$, $\EISform{4}{2,&3,&9\\0,&-1,&0}$, $\EISform{2}{3,&3,&6\\0,&-1,&0}$, $\EISform{1}{3,&4,&5\\0,&-1,&-1}$, $\EISform{2}{4,&4,&5\\2,&2,&1}$. \\
52 & 13 & $\EISform{8}{1,&1,&52\\0,&0,&0}$, $\EISform{4}{1,&2,&26\\0,&0,&0}$, $\EISform{4}{1,&4,&13\\0,&0,&0}$, $\EISform{4}{1,&4,&14\\-2,&0,&0}$, $\EISform{2}{1,&7,&8\\-2,&0,&0}$, $\EISform{8}{2,&2,&13\\0,&0,&0}$, \\
 & & $\EISform{2}{2,&3,&9\\-1,&0,&0}$, $\EISform{2}{2,&3,&11\\1,&1,&1}$, $\EISform{4}{2,&4,&7\\0,&-1,&0}$, $\EISform{2}{2,&5,&6\\-2,&0,&0}$, $\EISform{2}{2,&5,&6\\-1,&0,&-1}$, $\EISform{2}{3,&3,&7\\1,&1,&1}$, \\
 & & $\EISform{1}{3,&4,&5\\-1,&0,&-1}$. \\
53 & 8 & $\EISform{8}{1,&1,&53\\0,&0,&0}$, $\EISform{4}{1,&2,&27\\-1,&0,&0}$, $\EISform{2}{1,&3,&18\\-1,&0,&0}$, $\EISform{2}{1,&6,&9\\-1,&0,&0}$, $\EISform{2}{2,&3,&11\\-1,&0,&-1}$, $\EISform{2}{2,&5,&6\\-1,&-1,&0}$, \\
 & & $\EISform{1}{3,&3,&7\\0,&-1,&-1}$, $\EISform{1}{3,&4,&5\\-1,&-1,&0}$. \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:176}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|r|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
56 & see above & $\EISform{4}{3,&3,&8\\-1,&-1,&-1},\ \EISform{2}{3,&4,&5\\0,&-1,&0},\ \EISform{2}{3,&4,&6\\-2,&-1,&0},\ \EISform{2}{4,&4,&5\\1,&1,&2}.$ \\
57 & 12 & $\EISform{8}{1,&1,&57\\0,&0,&0},\ \EISform{4}{1,&2,&29\\-1,&0,&0},\ \EISform{4}{1,&3,&19\\0,&0,&0},\ \EISform{4}{1,&6,&11\\-3,&0,&0},\ \EISform{12}{2,&2,&19\\0,&0,&-1},\ \EISform{4}{2,&3,&10\\0,&-1,&0},$ \\
 & & $\EISform{2}{2,&3,&12\\1,&1,&1},\ \EISform{2}{2,&5,&7\\-2,&-1,&0},\ \EISform{2}{3,&3,&7\\-1,&-1,&0},\ \EISform{2}{3,&4,&5\\-1,&0,&0},\ \EISform{1}{3,&4,&6\\-1,&-1,&-1},\ \EISform{2}{3,&5,&5\\2,&1,&1}.$ \\
58 & 8 & $\EISform{8}{1,&1,&58\\0,&0,&0},\ \EISform{4}{1,&2,&29\\0,&0,&0},\ \EISform{4}{2,&2,&15\\0,&-1,&0},\ \EISform{2}{2,&3,&10\\-1,&0,&0},\ \EISform{2}{2,&3,&12\\-1,&0,&-1},\ \EISform{2}{2,&5,&6\\-1,&0,&0},$ \\
 & & $\EISform{2}{2,&5,&7\\1,&1,&1},\ \EISform{1}{3,&5,&5\\-2,&0,&-1}.$ \\
59 & 10 & $\EISform{8}{1,&1,&59\\0,&0,&0},\ \EISform{4}{1,&2,&30\\-1,&0,&0},\ \EISform{2}{1,&3,&20\\-1,&0,&0},\ \EISform{2}{1,&4,&15\\-1,&0,&0},\ \EISform{2}{1,&5,&12\\-1,&0,&0},\ \EISform{2}{1,&6,&10\\-1,&0,&0},$ \\
 & & $\EISform{2}{1,&7,&9\\-2,&0,&0},\ \EISform{2}{2,&4,&9\\1,&1,&1},\ \EISform{2}{2,&6,&7\\3,&1,&1},\ \EISform{1}{4,&4,&5\\1,&2,&1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:177}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
62 & see above & $\EISform{2}{2,&5,&7\\-2,&0,&0},\quad \EISform{1}{3,&4,&6\\0,&-1,&-1}.$ \\
63 & 19 & $\EISform{8}{1,&1,&63\\0,&0,&0},\quad \EISform{4}{1,&2,&32\\-1,&0,&0},\quad \EISform{4}{1,&3,&21\\0,&0,&0},\quad \EISform{2}{1,&4,&16\\-1,&0,&0},\quad \EISform{4}{1,&6,&12\\-3,&0,&0},\quad \EISform{4}{1,&7,&9\\0,&0,&0},$ \\
 & & $\EISform{4}{1,&8,&8\\-1,&0,&0},\quad \EISform{2}{1,&8,&9\\-3,&0,&0},\quad \EISform{12}{2,&2,&21\\0,&0,&-1},\quad \EISform{4}{2,&3,&11\\0,&-1,&0},\quad \EISform{2}{2,&3,&13\\-1,&0,&-1},\quad \EISform{4}{2,&4,&9\\0,&0,&-1},$ \\
 & & $\EISform{2}{2,&5,&7\\-1,&-1,&0},\quad \EISform{4}{2,&5,&7\\0,&0,&-1},\quad \EISform{2}{2,&5,&8\\2,&1,&1},\quad \EISform{8}{3,&3,&7\\0,&0,&0},\quad \EISform{1}{3,&4,&6\\-1,&0,&-1},\quad \EISform{4}{3,&5,&5\\-2,&0,&0},$ \\
 & & $\EISform{2}{3,&5,&6\\-2,&-1,&-1}.$ \\
64 & 17 & $\EISform{8}{1,&1,&64\\0,&0,&0},\quad \EISform{4}{1,&2,&32\\0,&0,&0},\quad \EISform{4}{1,&4,&16\\0,&0,&0},\quad \EISform{4}{1,&4,&17\\-2,&0,&0},\quad \EISform{2}{1,&5,&13\\-1,&0,&0},\quad \EISform{8}{1,&8,&8\\0,&0,&0},$ \\
 & & $\EISform{4}{1,&8,&10\\-4,&0,&0},\quad \EISform{8}{2,&2,&17\\-1,&-1,&0},\quad \EISform{2}{2,&3,&11\\-1,&0,&0},\quad \EISform{4}{2,&4,&9\\-2,&0,&0},\quad \EISform{2}{2,&5,&8\\-2,&0,&-1},\quad \EISform{4}{3,&3,&8\\0,&0,&-1},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:178}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
67 & see above & $\EISform{2}{2,&5,&8\\-2,&-1,&0}, \EISform{2}{2,&5,&8\\1,&1,&1}, \EISform{2}{2,&6,&7\\2,&1,&1}, \EISform{1}{3,&5,&5\\-1,&0,&-1}, \EISform{1}{4,&5,&5\\2,&1,&2}.$ \\
68 & 17 & $\EISform{8}{1,&1,&68\\0,&0,&0}, \EISform{4}{1,&2,&34\\0,&0,&0}, \EISform{2}{1,&3,&23\\-1,&0,&0}, \EISform{4}{1,&4,&17\\0,&0,&0}, \EISform{4}{1,&4,&18\\-2,&0,&0}, \EISform{2}{1,&6,&12\\-2,&0,&0},$ \\
 & & $\EISform{2}{1,&7,&11\\-3,&0,&0}, \EISform{2}{1,&8,&9\\-2,&0,&0}, \EISform{8}{2,&2,&17\\0,&0,&0}, \EISform{2}{2,&3,&14\\-1,&0,&-1}, \EISform{4}{2,&4,&9\\0,&-1,&0}, \EISform{2}{2,&5,&7\\-1,&0,&0},$ \\
 & & $\EISform{2}{3,&3,&9\\1,&1,&1}, \EISform{2}{3,&4,&6\\0,&-1,&0}, \EISform{2}{3,&4,&7\\-2,&-1,&0}, \EISform{1}{3,&4,&7\\-1,&-1,&-1}, \EISform{6}{4,&4,&7\\2,&2,&2}.$ \\
69 & 14 & $\EISform{8}{1,&1,&69\\0,&0,&0}, \EISform{4}{1,&2,&35\\-1,&0,&0}, \EISform{4}{1,&3,&23\\0,&0,&0}, \EISform{2}{1,&5,&14\\-1,&0,&0}, \EISform{4}{1,&6,&13\\-3,&0,&0}, \EISform{2}{1,&7,&10\\-1,&0,&0},$ \\
 & & $\EISform{12}{2,&2,&23\\0,&0,&-1}, \EISform{4}{2,&3,&12\\0,&-1,&0}, \EISform{2}{2,&4,&11\\2,&1,&1}, \EISform{2}{2,&6,&7\\-2,&0,&-1}, \EISform{2}{3,&3,&8\\0,&-1,&0}, \EISform{1}{3,&3,&9\\0,&-1,&-1},$ \\
 & & $\EISform{2}{3,&4,&6\\-1,&0,&0}, \EISform{2}{4,&4,&5\\1,&1,&1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:179}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|r|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
72 & see above & $\EISform{4}{3,&3,&9\\0,&0,&-1}, \EISform{4}{3,&3,&10\\-1,&-1,&-1}, \EISform{4}{3,&4,&6\\0,&0,&0}, \EISform{4}{3,&4,&7\\-2,&0,&0}, \EISform{1}{3,&4,&7\\1,&1,&1}, \EISform{4}{3,&5,&5\\-1,&0,&0},$ \\
 & & $\EISform{1}{3,&5,&6\\-2,&0,&-1}, \EISform{2}{4,&4,&5\\-1,&-1,&0}, \EISform{4}{4,&4,&7\\1,&2,&2}, \EISform{8}{5,&5,&5\\-1,&-2,&-2}.$ \\
73 & 12 & $\EISform{8}{1,&1,&73\\0,&0,&0}, \EISform{4}{1,&2,&37\\-1,&0,&0}, \EISform{2}{1,&7,&11\\-2,&0,&0}, \EISform{6}{2,&2,&25\\1,&1,&1}, \EISform{2}{2,&3,&13\\-1,&-1,&0}, \EISform{2}{2,&3,&15\\-1,&0,&-1},$ \\
 & & $\EISform{2}{2,&4,&11\\1,&1,&1}, \EISform{2}{2,&5,&8\\-1,&-1,&0}, \EISform{2}{2,&5,&9\\-2,&0,&-1}, \EISform{2}{2,&7,&7\\-3,&0,&-1}, \EISform{1}{3,&4,&7\\0,&-1,&-1},$ \\
 & & $\EISform{1}{3,&5,&6\\-2,&-1,&0}.$ \\
74 & 9 & $\EISform{8}{1,&1,&74\\0,&0,&0}, \EISform{4}{1,&2,&37\\0,&0,&0}, \EISform{2}{1,&3,&25\\-1,&0,&0}, \EISform{2}{1,&5,&15\\-1,&0,&0}, \EISform{2}{1,&6,&13\\-2,&0,&0}, \EISform{2}{1,&9,&10\\-4,&0,&0},$ \\
 & & $\EISform{4}{2,&2,&19\\0,&-1,&0}, \EISform{1}{3,&4,&7\\-1,&0,&-1}, \EISform{1}{3,&5,&6\\-1,&-1,&-1}.$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:180}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
77 & 14 & $\EISform{8}{1,&1,&77\\0,&0,&0}, \EISform{4}{1,&2,&39\\-1,&0,&0}, \EISform{2}{1,&3,&26\\-1,&0,&0}, \EISform{2}{1,&6,&13\\-1,&0,&0}, \EISform{4}{1,&7,&11\\0,&0,&0}, \EISform{4}{1,&9,&9\\-2,&0,&0},$ \\
 & & $\EISform{2}{2,&3,&16\\1,&1,&1}, \EISform{4}{2,&4,&11\\0,&0,&-1}, \EISform{2}{2,&5,&9\\-2,&-1,&0}, \EISform{4}{2,&6,&7\\0,&0,&-1}, \EISform{1}{3,&3,&10\\0,&-1,&-1},$ \\
 & & $\EISform{1}{3,&4,&7\\-1,&-1,&0}, \EISform{2}{3,&4,&7\\0,&0,&-1}, \EISform{2}{3,&5,&7\\-2,&-1,&-1}.$ \\
78 & 12 & $\EISform{8}{1,&1,&78\\0,&0,&0}, \EISform{4}{1,&2,&39\\0,&0,&0}, \EISform{4}{1,&3,&26\\0,&0,&0}, \EISform{4}{1,&6,&13\\0,&0,&0}, \EISform{4}{2,&3,&13\\0,&0,&0}, \EISform{2}{2,&3,&16\\-1,&0,&-1},$ \\
 & & $\EISform{2}{2,&5,&8\\-1,&0,&0}, \EISform{4}{2,&6,&7\\0,&-1,&0}, \EISform{2}{3,&3,&9\\0,&-1,&0}, \EISform{2}{3,&5,&6\\-2,&0,&0}, \EISform{1}{3,&5,&6\\1,&1,&1}, \EISform{2}{4,&5,&5\\2,&1,&1}.$ \\
79 & 12 & $\EISform{8}{1,&1,&79\\0,&0,&0}, \EISform{4}{1,&2,&40\\-1,&0,&0}, \EISform{2}{1,&4,&20\\-1,&0,&0}, \EISform{2}{1,&5,&16\\-1,&0,&0}, \EISform{2}{1,&8,&10\\-1,&0,&0},$ \\
 & & $\EISform{2}{1,&8,&11\\-3,&0,&0}, \EISform{6}{2,&2,&27\\1,&1,&1}, \EISform{2}{2,&3,&14\\-1,&-1,&0}, \EISform{2}{2,&5,&9\\-1,&0,&-1}, \EISform{1}{3,&4,&8\\-1,&-1,&-1},$ \\
\end{tabular}\end{adjustbox}\EIStabend

\Pg{41:181}%
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|c|l}
$\boldsymbol{D}$ & No. & \multicolumn{1}{c}{Reduced positive ternary forms for the determinant $-\boldsymbol{D}$.} \\
\hline
81 & see above & $\EISform{2}{1,&9,&10\\-3,&0,&0},\ \EISform{12}{2,&2,&27\\0,&0,&-1},\ \EISform{4}{2,&3,&14\\0,&-1,&0},\ \EISform{4}{2,&5,&9\\0,&0,&-1},\ \EISform{2}{2,&5,&10\\2,&1,&1},\ \EISform{2}{2,&6,&9\\3,&1,&1},$ \\
 & & $\EISform{2}{3,&4,&7\\-1,&0,&0},\ \EISform{1}{3,&5,&6\\-1,&0,&-1},\ \EISform{2}{4,&4,&7\\2,&2,&1},\ \EISform{6}{5,&5,&5\\2,&2,&2}.$ \\
82 & 11 & $\EISform{8}{1,&1,&82\\0,&0,&0},\ \EISform{4}{1,&2,&41\\0,&0,&0},\ \EISform{2}{1,&7,&13\\-3,&0,&0},\ \EISform{4}{2,&2,&21\\0,&-1,&0},\ \EISform{2}{2,&3,&14\\-1,&0,&0},\ \EISform{2}{2,&3,&17\\1,&1,&1},$ \\
 & & $\EISform{2}{2,&4,&11\\-1,&-1,&0},\ \EISform{2}{2,&5,&9\\-2,&0,&0},\ \EISform{2}{2,&5,&10\\-2,&0,&-1},\ \EISform{2}{2,&6,&7\\-1,&0,&0},\ \EISform{1}{3,&5,&6\\-1,&-1,&0}.$ \\
83 & 13 & $\EISform{8}{1,&1,&83\\0,&0,&0},\ \EISform{4}{1,&2,&42\\-1,&0,&0},\ \EISform{2}{1,&3,&28\\-1,&0,&0},\ \EISform{2}{1,&4,&21\\-1,&0,&0},\ \EISform{2}{1,&6,&14\\-1,&0,&0},$ \\
 & & $\EISform{2}{1,&7,&12\\-1,&0,&0},\ \EISform{2}{1,&9,&11\\-4,&0,&0},\ \EISform{2}{2,&3,&17\\-1,&0,&-1},\ \EISform{2}{2,&4,&13\\2,&1,&1},\ \EISform{2}{2,&5,&9\\-1,&-1,&0},$ \\
 & & $\EISform{2}{2,&7,&7\\-2,&0,&-1},\ \EISform{1}{3,&4,&8\\1,&1,&1},\ \EISform{1}{4,&5,&6\\2,&1,&2}.$ \\
\end{tabular}%
\end{adjustbox}\EIStabend

\par\Needspace{5\baselineskip}%
\Pg{41:186}%
\Keep\Heading{II. Table of the \emph{improperly} primitive positive ternary forms for all negative determinants from $-2$ to $-100$.\footnote{For those determinants below 100 that do \emph{not} occur in this second table, no \emph{improperly} primitive forms occur. These are all odd numbers and all odd powers of 2.}}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}%
\end{adjustbox}\EIStabend

\EISrule

\par\Needspace{15\baselineskip}%
\Pg{41:190}%
\Keep\Heading{Reduced forms for the determinant $-385 = -5\pdot 7\pdot 11$.}

\Keep\Sub{Number of forms $= 59$.}

\Keep\Heading{15 forms with determinant $-385$ whose number of transformations is $\delta = 1$.}

\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
%
.
\end{gathered}$}\]

\Heading{25 forms for which $\delta = 2$.}

\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
%
.
\end{gathered}$}\]

\Heading{17 forms for which $\delta = 4$.}

\[\adjustbox{max width=\linewidth}{$\displaystyle\begin{gathered}
%
.
\end{gathered}$}\]

\Heading{One each for which $\delta = 6$ and $\delta = 8$, respectively.}

\[ \EISform{6}{2,&2,&129\\1,&1,&1}; \quad \EISform{8}{1,&1,&385\\0,&0,&0}. \]

\begin{center}
(An appendix to these tables will follow in the next issue.)
\end{center}

\EISrule

\Sub{Corrections to this work.}

Page 142, line 12 from the top, \emph{read} upper coefficients \emph{for} coefficients

Page 162, line 7 from the bottom, \emph{read} $b' + 2b''$ \emph{for} $2b' + b''$, \emph{and} $2b + b'$ \emph{for} $2b + b''$

\par\Needspace{18\baselineskip}%
\Paper{E47}{15}{Appendix to the ``Table of the reduced positive ternary quadratic forms, etc.'' in the previous issue}{By Dr.~G. Eisenstein, lecturer at the University of Berlin.}{}{Journal für die reine und angewandte Mathematik 41 (1851), pp.~227--242 (\emph{Mathematische Werke}, no.~37)}{Crelle 41 (1851)}{Appendix to the ``Table of the reduced positive ternary quadratic forms, etc.'' in the previous issue}%
\leavevmode \Pg{41:227} This appendix contains, as supplements to the preceding paper, first some tables on the theory of the transformation of positive ternary forms, which in part supplement §~6; and then an attempt at a table of indefinite or indifferent ternary quadratic forms.

\par\Needspace{10\baselineskip}%
\Sec{A. Tables on how often each number of transformations occurs.}{A. Tables on how often each number of transformations occurs.}

\Keep\Heading{1) \emph{Properly primitive forms.}}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c}{$\delta=$} \\
 & \multicolumn{7}{c|}{\downbracefill} \\
$\boldsymbol{D}$ & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
1 & & & & & & & 1 \\
2 & & & & & 1 & & \\
3 & & & & & 1 & 1 & \\
4 & & & & & 2 & & \\
5 & & & 1 & & 1 & & \\
6 & & & 1 & & 1 & & \\
7 & & & 1 & 1 & 1 & & \\
8 & & & 2 & & 2 & & \\
9 & & & 1 & & 2 & 1 & \\
10 & & & 2 & & 1 & & \\
11 & & 1 & 1 & & 1 & & \\
12 & & & 3 & & 2 & 1 & \\
13 & & 1 & 1 & 1 & 1 & & \\
14 & & 1 & 1 & & 1 & & \\
15 & & & 4 & & 1 & 1 & \\
16 & & & 3 & & 3 & & 1 \\
17 & & 2 & 1 & & 1 & & \\
18 & & 1 & 3 & & 2 & & \\
19 & & 2 & 1 & 1 & 1 & & \\
20 & & 1 & 4 & 1 & 2 & & \\
21 & & 1 & 4 & & 1 & 1 & \\
22 & & 2 & 1 & & 1 & & \\
23 & & 3 & 1 & & 1 & & \\
24 & & & 8 & & 2 & & \\
25 & & 1 & 2 & 1 & 2 & &
\end{tabular}\end{adjustbox}\EIStabend\qquad
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c}{$\delta=$} \\
 & \multicolumn{7}{c|}{\downbracefill} \\
$\boldsymbol{D}$ & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
26 & & 2 & 2 & & 1 & & \\
27 & & 3 & 3 & & 1 & 2 & \\
28 & & 3 & 4 & & 2 & & \\
29 & 1 & 2 & 1 & & 1 & & \\
30 & & 1 & 5 & & 1 & & \\
31 & & 4 & 1 & 1 & 1 & & \\
32 & & 3 & 7 & & 2 & & \\
33 & & 3 & 4 & & 1 & 1 & \\
34 & & 3 & 2 & & 1 & & \\
35 & & 3 & 5 & & 1 & & \\
36 & & 2 & 7 & & 4 & 1 & \\
37 & 1 & 3 & 1 & 1 & 1 & & \\
38 & & 4 & 1 & & 1 & & \\
39 & & 4 & 4 & & 1 & 1 & \\
40 & & 2 & 10 & & 2 & & \\
41 & 1 & 4 & 1 & & 1 & & \\
42 & & 2 & 6 & & 1 & & \\
43 & 1 & 4 & 1 & 1 & 1 & & \\
44 & & 6 & 4 & 1 & 2 & & \\
45 & 1 & 2 & 9 & & 2 & 1 & \\
46 & 1 & 3 & 1 & & 1 & & \\
47 & & 7 & 1 & & 1 & & \\
48 & & 2 & 13 & & 4 & 1 & \\
49 & & 3 & 2 & 2 & 2 & & \\
50 & 1 & 3 & 4 & & 2 & &
\end{tabular}\end{adjustbox}\EIStabend\qquad
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c}{$\delta=$} \\
 & \multicolumn{7}{c|}{\downbracefill} \\
$\boldsymbol{D}$ & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
51 & 1 & 4 & 4 & & 1 & 1 & \\
52 & 1 & 6 & 4 & & 2 & & \\
53 & 2 & 4 & 1 & & 1 & & \\
54 & 1 & 4 & 5 & & 1 & & \\
55 & & 6 & 5 & 1 & 1 & & \\
56 & & 6 & 8 & & 2 & & \\
57 & 1 & 5 & 4 & & 1 & 1 & \\
58 & 1 & 4 & 2 & & 1 & & \\
59 & 1 & 7 & 1 & & 1 & & \\
60 & & 4 & 15 & & 2 & 1 & \\
61 & 2 & 5 & 1 & 1 & 1 & & \\
62 & 1 & 5 & 1 & & 1 & & \\
63 & 1 & 6 & 9 & & 2 & 1 & \\
64 & & 5 & 8 & & 4 & & \\
65 & 2 & 4 & 5 & & 1 & & \\
66 & & 5 & 6 & & 1 & & \\
67 & 2 & 6 & 1 & 1 & 1 & & \\
68 & 1 & 9 & 4 & 1 & 2 & & \\
69 & 1 & 7 & 4 & & 1 & 1 & \\
70 & & 6 & 5 & & 1 & & \\
71 & 2 & 7 & 1 & & 1 & & \\
72 & 2 & 4 & 18 & & 4 & & \\
73 & 2 & 7 & 1 & 1 & 1 & & \\
74 & 2 & 4 & 2 & & 1 & & \\
75 & 1 & 6 & 8 & & 2 & 2 &
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\Pg{41:228}%
\[
\begin{array}{r|c|r|r|c|c|c|c|}
 & \multicolumn{7}{c|}{\overbrace{\hspace{10em}}^{\delta =}} \\
\boldsymbol{D} & 1 & \multicolumn{1}{c|}{2} & \multicolumn{1}{c|}{4} & 6 & 8 & 12 & 24 \\
\hline
76 & 1 & 11 & 4 & & 2 & & \\
77 & 2 & 6 & 5 & & 1 & & \\
78 & 1 & 5 & 5 & & 1 & & \\
79 & 3 & 6 & 1 & 1 & 1 & & \\
80 & & 8 & 16 & & 4 & & \\
81 & 1 & 6 & 5 & 1 & 2 & 1 & \\
82 & 1 & 7 & 2 & & 1 & & \\
83 & 2 & 9 & 1 & & 1 & & \\
84 & 1 & 7 & 15 & & 2 & 1 & \\
85 & 3 & 5 & 5 & 1 & 1 & & \\
86 & 2 & 6 & 1 & & 1 & & \\
87 & 1 & 10 & 4 & & 1 & 1 & \\
88 & 2 & 8 & 8 & & 2 & &
\end{array}
\qquad\qquad
\begin{array}{r|c|r|r|c|c|c|c|}
 & \multicolumn{7}{c|}{\overbrace{\hspace{10em}}^{\delta =}} \\
\boldsymbol{D} & 1 & \multicolumn{1}{c|}{2} & \multicolumn{1}{c|}{4} & 6 & 8 & 12 & 24 \\
\hline
89 & 3 & 8 & 1 & & 1 & & \\
90 & 2 & 4 & 13 & & 2 & & \\
91 & 2 & 8 & 5 & 1 & 1 & & \\
92 & 2 & 12 & 4 & 1 & 2 & & \\
93 & 2 & 9 & 4 & & 1 & 1 & \\
94 & 2 & 7 & 1 & & 1 & & \\
95 & 2 & 9 & 5 & & 1 & & \\
96 & 1 & 7 & 23 & & 2 & & \\
97 & 3 & 9 & 1 & 1 & 1 & & \\
98 & 2 & 8 & 3 & & 2 & & \\
99 & 4 & 8 & 9 & & 2 & 1 & \\
100 & 2 & 7 & 8 & 1 & 4 & & \\
 & & & & & & &
\end{array}
\]

\Heading{2) \emph{Improperly primitive forms}.}

\[
\begin{array}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c|}{\overbrace{\hspace{10em}}^{\delta =}} \\
\boldsymbol{D} & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
4 & & & & & & & 1 \\
6 & & & & & & 1 & \\
10 & & & & 1 & & & \\
12 & & & & & 1 & 1 & \\
14 & & & 1 & & & & \\
16 & & & & 1 & & & \\
18 & & & & & & 1 & \\
20 & & & 1 & & 1 & & \\
22 & & & 1 & 1 & & & \\
24 & & & 1 & & & 1 & \\
26 & & 1 & & & & & \\
28 & & & 1 & 1 & 1 & & \\
30 & & & 2 & & & 1 & \\
34 & & 1 & & 1 & & & \\
36 & & & 1 & & 2 & 1 & \\
38 & & 1 & 1 & & & & \\
40 & & 1 & & 1 & & & \\
42 & & 1 & 1 & & & 1 & \\
44 & & 1 & 1 & & 1 & & \\
46 & & 1 & 1 & 1 & & & \\
48 & & 1 & 1 & & & 1 & \\
50 & & & & 1 & & & \\
52 & & 1 & 1 & 1 & 1 & & \\
54 & & 1 & 1 & 1 & & 2 &
\end{array}
\qquad\qquad
\begin{array}{r|c|c|c|c|c|c|c|}
 & \multicolumn{7}{c|}{\overbrace{\hspace{10em}}^{\delta =}} \\
\boldsymbol{D} & 1 & 2 & 4 & 6 & 8 & 12 & 24 \\
\hline
56 & & 1 & 2 & & & & \\
58 & & 2 & & 1 & & & \\
60 & & & 4 & & 1 & 1 & \\
62 & & 2 & 1 & & & & \\
64 & & 1 & & 1 & & & \\
66 & & 2 & 1 & & & 1 & \\
68 & & 2 & 1 & & 1 & & \\
70 & & 1 & 3 & 1 & & & \\
72 & & & 1 & & & 1 & \\
74 & 1 & 1 & & & & & \\
76 & & 2 & 1 & 1 & 1 & & \\
78 & & 2 & 2 & & & 1 & \\
80 & & 3 & & & & & \\
82 & & 3 & & 1 & & & \\
84 & & 1 & 4 & & 1 & 1 & \\
86 & 1 & 1 & 1 & & & & \\
88 & & 2 & 2 & 1 & & & \\
90 & & 3 & 2 & & & 1 & \\
92 & & 3 & 1 & & 1 & & \\
94 & & 3 & 1 & 1 & & & \\
96 & & 2 & 1 & & & 1 & \\
98 & & & 1 & & & & \\
100 & & 1 & 2 & 1 & 2 & & \\
 & & & & & & &
\end{array}
\]

\leavevmode \Pg{41:229} The numbers in the small tables above were found by the rather laborious work of counting the individual values of $\delta$ in the large table; they show \emph{how many} forms with the determinant in the margin have the number of transformations given at the head of the column. If you add the numbers across a row, starting with the second column, the sum gives the number of forms for the determinant in the first column; if you multiply the numbers in the 2nd, 3rd, 4th, 5th, 6th, 7th, and 8th columns by 24, 12, 6, 4, 3, 2, and 1, in that order, and divide the sum of the products by 24, you get the measure or density for the same determinant.

Of the general theorems that can be drawn from these tables, I will mention just one by way of example: the number of transformations $\delta = 12$ occurs only when the determinant is divisible by 3. It occurs for properly primitive forms \emph{as often} as there are ways of putting $\boldsymbol{D}$ in the form $\boldsymbol{D} = 3mn^2$ with $m$ odd and relatively prime to $n$, and for improperly primitive forms \emph{as often} as there are ways of putting $\boldsymbol{D}$ in the form $\boldsymbol{D} = 6mn^2$ with $n$ odd and relatively prime to $m$.

\EISrule

\Sec{B.\quad Tables for setting up the substitutions by which a reduced positive ternary quadratic form is transformed into itself.}{B. Tables for setting up the substitutions by which a reduced positive ternary quadratic form is transformed into itself.}

The tables given in §~6 let us find the corresponding value of $\delta$ for every reduced form, that is, the \emph{number} of substitutions by which the form can be transformed into itself. That was enough to check the table of reduced forms by finding the measure or density $\EISsum\frac{1}{\delta}$. But since for other purposes it may be important to know \emph{the substitutions themselves}, and not just their number, I add here the fuller tables that serve this purpose. Tables I \emph{b}. and II \emph{b}., which grew out of I \emph{a}. and II \emph{a}. in that order, are used in just the same way as Tables I and II in §~6, except for the notation for the substitution \emph{systems} that occur here, which I will come to in a moment; once again you must look up separately each set of conditions that the form \Pg{41:230} satisfies, and in this way you find all the substitutions belonging to the form, one after another. When the forms are arranged in a table, there are of course advantages like those in §~6. To say a word in passing about transforming \emph{non}-reduced forms as well: you can transform any such form into a reduced one, and by composing the substitution thus found with every substitution of the reduced form into itself and then with the inverse of the first substitution, you find all the transformations of the given form into itself.\footnote{In his work on ternary forms, \emph{Seeber} came extraordinarily close to solving the problem of finding all the substitutions of a reduced form into itself. In proving the theorem that any two equivalent reduced forms must be identical, he first draws up two tables of substitutions that one can assume between the two reduced forms without contradicting certain conditions that suggest themselves at once. He is then content to show that some of the substitutions he has found are impossible because of the further conditions, and that the rest are such that the second reduced form is identical to the first. But he could have gone on to conclude that those of his substitutions that do not turn out to be impossible are precisely the ones by which the first form goes over, not into a form different from it, but into one identical with it, and thus into itself. From this point of view, \emph{Seeber}'s tables on p.~111 ff. and p.~159 ff. of that work might very well have served as the basis for solving the problem at hand, had the great complexity of his treatment not raised very well-founded doubts as to whether the cases listed there were complete. For the purpose \emph{Seeber} had set himself, which was to prove a theorem of a negative kind, leaving out a few cases was admittedly of no great consequence; here, where we are after positive and reliable results, absolute accuracy is required. So it seemed better to do the whole work over from the beginning, in a way that made the cases easier to survey, than to use \emph{Seeber}'s tables; and in fact two cases were missing on p.~160 that are by no means impossible, namely, in his notation, the cases $(1, f, \beta)$ and $(1, f, \gamma)$. That the author in question did not hit upon the exceedingly simple idea just given for solving the problem of transformation is clear, incidentally, from the fact that later in his work (No.~33) he treats the same problem independently of reduced forms, and in a way that does not, to be sure, get any deeper into the heart of the matter: his considerations, which might be called an exposition of the problem rather than a solution, do not even show, for example, that the number of transformations must always be a divisor of 24. But this remark is in no way meant as a criticism of \emph{Seeber}'s work; it is meant only to point out that in \emph{Seeber}'s proof of the theorem on the identity of any two equivalent reduced forms, which by its length has probably put off most mathematicians, the author has \emph{unwittingly} included the elements of still other very useful investigations.}

\par\Needspace{5\baselineskip}%
\Pg{41:231}%
\Keep\Heading{I. \emph{Tables for the forms} $\begin{pmatrix} a, & a', & a''\\ +b, & +b', & +b'' \end{pmatrix}$ \emph{with} \emph{positive} \emph{lower coefficients}.}

Since the only substitution systems $\left(\begin{array}{lll} \alpha, & \beta, & \gamma \\ \alpha', & \beta', & \gamma' \\ \alpha'', & \beta'', & \gamma'' \end{array}\right)$ that occur when these forms are transformed into themselves are those whose three columns $\left\{\begin{array}{l} \alpha \\ \alpha' \\ \alpha'' \end{array}\right.$, $\left\{\begin{array}{l} \beta \\ \beta' \\ \beta'' \end{array}\right.$, and $\left\{\begin{array}{l} \gamma \\ \gamma' \\ \gamma'' \end{array}\right.$ each agree with one or another of the following 12 columns
\[
\begin{array}{cccccc}
(1) & (2) & (3) & (4) & (5) & (6) \\
\left\{\begin{array}{r} 1 \\ 0 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 0 \\ 1 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 0 \\ 0 \\ 1 \end{array}\right., & \left\{\begin{array}{r} 1 \\ -1 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 1 \\ 0 \\ -1 \end{array}\right., & \left\{\begin{array}{r} 0 \\ 1 \\ -1 \end{array}\right., \\
(\overline{1}) & (\overline{2}) & (\overline{3}) & (\overline{4}) & (\overline{5}) & (\overline{6}) \\
\left\{\begin{array}{r} -1 \\ 0 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 0 \\ -1 \\ 0 \end{array}\right., & \left\{\begin{array}{r} 0 \\ 0 \\ -1 \end{array}\right., & \left\{\begin{array}{r} -1 \\ 1 \\ 0 \end{array}\right., & \left\{\begin{array}{r} -1 \\ 0 \\ 1 \end{array}\right., & \left\{\begin{array}{r} 0 \\ -1 \\ 1 \end{array}\right.,
\end{array}
\]
to save space and make the notation clearer I will denote each substitution by just three digits, referring to the columns of substitution coefficients just written. Thus, for example, the symbol $(1, 2, 3)$ will mean the substitution $\left(\begin{array}{ccc} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{array}\right)$, the symbol $(2, \overline{4}, 6)$ the substitution $\left(\begin{array}{rrr} 0, & -1, & 0 \\ 1, & 1, & 1 \\ 0, & 0, & -1 \end{array}\right)$, and so on. The table below now gives, in systematic order, all the substitutions that can occur at all for reduced forms of this kind. There are 29, and they have the following properties: 1) \emph{no} reduced form of this kind can go over into itself by any \emph{other} substitution (with determinant $+1$) than one of these 29; 2) although no one form has all these substitutions together, for each substitution there are infinitely many reduced forms that it transforms into themselves; 3) each of these 29 substitutions applies to \emph{all} reduced forms whose coefficients satisfy the relations listed next to that substitution, and \emph{only} to those forms.

\par\Needspace{5\baselineskip}%
\Pg{41:232}%
\Keep\Heading{I \emph{a}. Table of the possible substitutions, together with the conditions among the coefficients that are necessary and sufficient for a reduced form with \emph{positive} lower coefficients to be transformed into itself by such a substitution.}\NoteText{That is, by the substitution $(1, 2, 3)$, \emph{every} form is transformed into itself.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Substitutions. & \multicolumn{1}{c}{Conditions.} \\
\hline
$(1, 2, 3)$ & no condition.\NoteMark \\
$(\overline{1}, \overline{2}, \overline{5})$ & $a = 2b', \quad b'' = 2b.$ \\
$(\overline{1}, \overline{2}, \overline{6})$ & $a' = 2b, \quad b'' = 2b'.$ \\
$(\overline{1}, \overline{3}, \overline{2})$ & $a' = a'', \quad b' = b''.$ \\
$(1, 3, 4)$ & $a' = a'', \quad a = 2b' = 2b'' = 4b.$ \\
$(\overline{1}, \overline{4}, \overline{3})$ & $a = 2b'', \quad b' = 2b.$ \\
$(1, 4, 5)$ & $a = 2b' = 2b''.$ \\
$(1, 5, 2)$ & $a'\Sic{313} = a'', \quad a = 2b' = 2b'' = 4b.$ \\
$(\overline{1}, \overline{5}, \overline{4})$ & $a' = a'', \quad a = 2b' = 2b''.$ \\
$(\overline{2}, \overline{1}, \overline{3})$ & $a = a', \quad b = b'.$ \\
$(2, 3, 1)$ & $a = a' = a'', \quad b = b' = b''.$ \\
$(\overline{2}, 4, \overline{6})$ & $a = a' = 2b = 2b' = 2b''.$ \\
$(2, 6, \overline{4})$ & $a = a' = a'' = 2b = 2b' = 2b''.$ \\
$(3, 1, 2)$ & $a = a' = a'', \quad b = b' = b''.$ \\
$(\overline{3}, \overline{2}, \overline{1})$ & $a = a' = a'', \quad b = b' = b''.$ \\
$(3, \overline{5}, \overline{6})$ & $a = a' = a'' = 2b = 2b' = 2b''.$ \\
$(\overline{3}, 6, 5)$ & $a = a' = a'' = 2b = 2b' = 2b''.$ \\
$(\overline{4}, \overline{1}, \overline{5})$ & $a = a' = 2b = 2b' = 2b''.$ \\
$(\overline{4}, 2, 6)$ & $a = a' = 2b = 2b' = 2b''.$ \\
\multicolumn{1}{c}{$\left.\begin{array}{c}
(4, 5, 1) \\
(4, \overline{6}, \overline{2}) \\
(5, 1, 4) \\
(5, \overline{3}, 6) \\
(\overline{5}, \overline{4}, \overline{1}) \\
(\overline{5}, \overline{6}, 3) \\
(\overline{6}, \overline{2}, 4) \\
(\overline{6}, 3, \overline{5}) \\
(6, \overline{4}, 2) \\
(6, 5, \overline{3})
\end{array}\right\}$} & $a = a' = a'' = 2b = 2b' = 2b''.$
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:233} Reversing the arrangement, by bringing together in each case all the substitutions that correspond to the same set of conditions, gives the following table:

\Heading{I \emph{b}. Table for setting out all transformations by which a given reduced form with \emph{positive} lower coefficients is transformed into itself.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{l|l}
\multicolumn{1}{c|}{Conditions.} & \multicolumn{1}{c}{Substitutions.} \\
\hline
No condition: & $(1, 2, 3)$. \\
$a = 2b' = 2b''$: & $(1, 4, 5)$. \\
$a = 2b'$, $b'' = 2b$: & $(\overline{1}, \overline{2}, \overline{5})$. \\
$a = 2b''$, $b' = 2b$: & $(\overline{1}, \overline{4}, \overline{3})$. \\
$a' = 2b$, $b'' = 2b'$: & $(\overline{1}, \overline{2}, \overline{6})$. \\
$a = a'$, $b = b'$: & $(\overline{2}, \overline{1}, \overline{3})$. \\
$a'\Sic{314} = a''$, $b' = b''$: & $(\overline{1}, \overline{3}, \overline{2})$. \\
$a' = a''$, $a = 2b' = 2b''$: & $(\overline{1}, \overline{5}, \overline{4})$. \\
$a' = a''$, $a = 2b' = 2b'' = 4b$: & $(1, 3, 4)$, $(1, 5, 2)$. \\
$a = a' = 2b = 2b' = 2b''$: & $(\overline{2}, 4, \overline{6})$, $(\overline{4}, \overline{1}, \overline{5})$, $(\overline{4}, 2, 6)$. \\
$a = a' = a''$, $b = b' = b''$: & $(2, 3, 1)$, $(3, 1, 2)$, $(\overline{3}, \overline{2}, \overline{1})$. \\
\multicolumn{1}{l}{$a = a' = a'' = 2b = 2b' = 2b''$:} & $\left\{\begin{array}{l} (2, 6, \overline{4}), (3, \overline{5}, \overline{6}), (\overline{3}, 6, 5), \\ (4, 5, 1), (4, \overline{6}, \overline{2}), (5, 1, 4), \\ (5, \overline{3}, 6), (\overline{5}, \overline{4}, \overline{1}), (\overline{5}, \overline{6}, 3), \\ (\overline{6}, \overline{2}, 4), (\overline{6}, 3, \overline{5}), (6, \overline{4}, 2), (6, 5, \overline{3}). \end{array}\right.$
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

The 29 substitutions in these tables were all chosen, not without some effort, to give a determinant $= +1$; the substitutions with determinant $-1$ were left out, since they would needlessly double the number of systems. These, by the way, can be found from the 29 above by changing the signs of all nine coefficients in each substitution system. An example of how to use Table I \emph{b}. seems unnecessary, given how very simple it is; I refer instead to the examples for II \emph{b}. for the second case of reduced forms, which comes next, and to §~6.

\par\Needspace{5\baselineskip}%
\Pg{41:234}%
\Keep\Heading{II. \emph{Tables for the forms} $\begin{pmatrix} a, & a', & a''\\ -b, & -b', & -b'' \end{pmatrix}$ \emph{with} \emph{nonpositive} \emph{lower coefficients.}}

Since in these forms the substitution systems contain only columns of coefficients that agree with one of the following 14
\[
\begin{array}{ccccccc}
(1) & (2) & (3) & (4) & (5) & (6) & (7) \\
\left\{\begin{array}{l} 1 \\ 0, \\ 0 \end{array}\right. &
\left\{\begin{array}{l} 0 \\ 1, \\ 0 \end{array}\right. &
\left\{\begin{array}{l} 0 \\ 0, \\ 1 \end{array}\right. &
\left\{\begin{array}{l} 1 \\ 1, \\ 0 \end{array}\right. &
\left\{\begin{array}{l} 1 \\ 0, \\ 1 \end{array}\right. &
\left\{\begin{array}{l} 0 \\ 1, \\ 1 \end{array}\right. &
\left\{\begin{array}{l} 1 \\ 1, \\ 1 \end{array}\right. \\[2ex]
(\overline{1}) & (\overline{2}) & (\overline{3}) & (\overline{4}) & (\overline{5}) & (\overline{6}) & (\overline{7}) \\
\left\{\begin{array}{r} -1 \\ 0, \\ 0 \end{array}\right. &
\left\{\begin{array}{r} 0 \\ -1, \\ 0 \end{array}\right. &
\left\{\begin{array}{r} 0 \\ 0, \\ -1 \end{array}\right. &
\left\{\begin{array}{r} -1 \\ -1, \\ 0 \end{array}\right. &
\left\{\begin{array}{r} -1 \\ 0, \\ -1 \end{array}\right. &
\left\{\begin{array}{r} 0 \\ -1, \\ -1 \end{array}\right. &
\left\{\begin{array}{r} -1 \\ -1, \\ -1, \end{array}\right.
\end{array}
\]
I will, much as above, represent the substitutions by symbols of three digits taken from the series $1, 2, \EISdots{3}$ through $7$ and $\overline{1}, \overline{2}, \EISdots{3}$ through $\overline{7}$. These refer to the combinations of substitution coefficients just given, which are the ones to use here, so that, for example, $(1, 2, \overline{7})$ means the substitution system $\begin{pmatrix} 1, & 0, & -1 \\ 0, & 1, & -1 \\ 0, & 0, & -1 \end{pmatrix}$, and so on.

\Heading{II \emph{a}. Table of the possible substitutions, together with the conditions among the coefficients that are necessary and sufficient for a reduced form with \emph{nonpositive} lower coefficients to be transformed into itself by such a substitution.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Substitutions. & \multicolumn{1}{c}{Conditions.} \\
\hline
$(1, 2, 3)$ & no condition. \\
$(1, \overline{2}, \overline{5})$ & $a = 2b'$, $b'' = 0$. \\
$(\overline{1}, 2, \overline{6})$ & $a' = 2b$, $b'' = 0$. \\
$(\overline{1}, \overline{2}, 7)$ & $a = 2b' + b''$, $a' = 2b + b''$. \\
$(\overline{1}, \overline{3}, \overline{2})$ & $a' = a''$, $b' = b''$. \\
$(1, 3, \overline{6})$ & $a' = a'' = 2b$, $b' = b'' = 0$.
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}\NoteText{For brevity the letter $\sigma$ denotes the condition $a + a' = 2(b + b' + b'')$, as in §~6.}

\begin{EIStable}
\Pg{41:235}\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Substitutions. & \multicolumn{1}{c}{Conditions.} \\
\hline
$(1, 3, \overline{7})$ & $a' = a''$, $b' = b''$, $\sigma$,\NoteMark{} $a = 3b'$. \\
$(1, \overline{4}, \overline{3})$ & $a = 2b''$, $b' = 0$. \\
$(1, 6, \overline{2})$ & $a' = a'' = 2b$, $b' = b'' = 0$. \\
$(\overline{1}, \overline{6}, 3)$ & $a' = a'' = 2b$, $b' = b'' = 0$. \\
$(1, \overline{7}, 2)$ & $a' = a''$, $b' = b''$, $\sigma$, $a = 3b'$. \\
$(\overline{1}, 7, \overline{3})$ & $a' = a''$, $b' = b''$, $\sigma$, $a = 3b'$. \\
$(\overline{2}, \overline{1}, \overline{3})$ & $a = a'$, $b = b'$. \\
$(2, \overline{1}, 5)$ & $a = a' = 2b = 2b'$, $b'' = 0$. \\
$(\overline{2}, 1, 6)$ & $a = a' = 2b = 2b'$, $b'' = 0$. \\
$(2, 1, \overline{7})$ & $a = a'$, $\sigma$. \\
$(2, 3, 1)$ & $a = a' = a''$, $b = b' = b''$. \\
$(\overline{2}, \overline{3}, 7)$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(2, \overline{4}, 3)$ & $a = a' = 2b''$, $b = b' = 0$. \\
$(\overline{2}, 7, \overline{1})$ & $a = a' = a''$, $\sigma$, $b' = b''$. \\
$(2, \overline{7}, 3)$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(3, 1, 2)$ & $a = a' = a''$, $b = b' = b''$. \\
$(\overline{3}, \overline{1}, 7)$ & $a = a' = a''$, $\sigma$, $b' = b''$. \\
$(\overline{3}, \overline{2}, \overline{1})$ & $a = a' = a''$, $b = b' = b''$. \\
$(3, 2, \overline{7})$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(3, \overline{7}, 1)$ & $a = a' = a''$, $\sigma$. \\
$(\overline{3}, 7, \overline{2})$ & $a = a' = a''$, $\sigma$, $b = b'$. \\
$(4, \overline{1}, 3)$ & $a = a' = 2b''$, $b = b' = 0$. \\
$(\overline{4}, 2, \overline{3})$ & $a = a' = 2b''$, $b = b' = 0$. \\
$(7, \overline{1}, \overline{2})$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(\overline{7}, 1, 3)$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(\overline{7}, 2, 1)$ & $a = a' = a'' = 3b = 3b' = 3b''$. \\
$(7, \overline{2}, \overline{3})$ & $a = a' = a''$, $\sigma$, $b' = b''$. \\
$(7, \overline{3}, \overline{1})$ & $a = a' = a''$, $\sigma$, $b = b'$. \\
$(\overline{7}, 3, 2)$ & $a = a' = a''$, $\sigma$.
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:236} Besides the 35 substitutions listed here, we must also admit, unlike in Table I, those that come from them by reversing the signs of all six coefficients in any two columns of the substitution system; for these 105 new substitutions, however, the following very simple conditions must be added. If $(p, q, r)$ is one of the substitutions in the table, then for the substitution $(\overline{p}, \overline{q}, r)$ we must add to the conditions given in the table for $(p, q, r)$ the two conditions $b = b' = 0$; for the substitution $(\overline{p}, q, \overline{r})$ we must add the conditions $b = b'' = 0$; and for the substitution $(p, \overline{q}, \overline{r})$ we must add the conditions $b' = b'' = 0$. As for the notation, a minus sign already over a digit is to be canceled by a newly added---. For example, for a reduced form to go over into itself by the substitution $(\overline{3}, \overline{2}, \overline{1})$, which is in the table, the conditions $a = a' = a''$, $b = b' = b''$ are necessary and sufficient, and none of the three lower coefficients $b$, $b'$, or $b''$ need vanish. But if the substitution $(3, 2, \overline{1})$ is to apply, equality of the upper coefficients and equality of the lower ones are not enough: we must also have $b = b' = 0$, and hence of course $b'' = 0$ as well. For the substitution $(3, \overline{2}, 1)$ we must have $b = b'' = 0$, and hence $b' = 0$ as well; finally, for the substitution $(\overline{3}, 2, 1)$ we must have $b' = b'' = 0$, and hence $b = 0$ as well. Thus a reduced form such as $\begin{pmatrix} a, & a, & a \\ b, & b, & b \end{pmatrix}$ goes over into itself by all four of the substitutions $(\overline{3}, \overline{2}, \overline{1})$, $(3, 2, \overline{1})$, $(3, \overline{2}, 1)$, $(\overline{3}, 2, 1)$ or by the first alone, according as $b = 0$ or differs from zero. The signs of the substitutions in the table were chosen on a principle that ensures that these rules always hold. In the example just worked out, of the four corresponding substitutions with determinant $+1$ that differ only in their signs, only the substitution $(\overline{3}, \overline{2}, \overline{1})$ could be included in the table, because it alone applies to forms such as $\begin{pmatrix} a, & a, & a \\ b, & b, & b \end{pmatrix}$ \emph{in all circumstances}. In certain cases it did not matter which of two of the four corresponding substitutions we chose: namely, when the additional \Pg{41:237}conditions $b = b' = 0$ or $b = b'' = 0$ or $b' = b'' = 0$ were already among the conditions in the table. Examples are the substitutions $(1, 6, \overline{2})$, $(\overline{1}, \overline{6}, 3)$, $(2, \overline{4}, 3)$, and so on, which in the table could have been replaced by $(1, \overline{6}, 2)$, $(\overline{1}, 6, \overline{3})$, $(\overline{2}, 4, 3)$, and so on, in that order. --- Besides the 140 substitutions with determinant $+1$, some in the table and the rest derived from them by the stated changes of sign, there are a further 140 substitutions with determinant $-1$; that these go without saying and have again been left out altogether will surely meet with approval.

By reversing the arrangement of the preceding table, that is, by grouping together the substitutions to which the same set of conditions corresponds, we get the following:

\Heading{II \emph{b}. Table for setting out all transformations by which a reduced form with \emph{nonpositive} lower coefficients is transformed into itself.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{l|l}
\multicolumn{1}{c|}{Conditions.} & \multicolumn{1}{c}{Substitutions.} \\
\hline
No condition. & $(1, 2, 3)$. \\
$a = 2b'$, $b'' = 0$: & $(1, \overline{2}, \overline{5})$. \\
$a = 2b''$, $b' = 0$: & $(1, \overline{4}, \overline{3})$. \\
$a' = 2b$, $b'' = 0$: & $(\overline{1}, 2, \overline{6})$. \\
$a = 2b' + b''$, $a' = 2b + b''$: & $(\overline{1}, \overline{2}, 7)$. \\
$a = a'$, $b = b'$: & $(\overline{2}, \overline{1}, \overline{3})$. \\
$a' = a''$, $b' = b''$: & $(\overline{1}, \overline{3}, \overline{2})$. \\
$a = a'$, $\sigma$ (i.e. $a + a' = 2(b + b' + b'')$): & $(2, 1, \overline{7})$. \\
$a = a' = 2b = 2b'$, $b'' = 0$: & $(2, \overline{1}, 5)$, $(\overline{2}, 1, 6)$. \\
$a = a' = 2b''$, $b = b' = 0$: & $(2, \overline{4}, 3)$, $(4, \overline{1}, 3)$, $(\overline{4}, 2, \overline{3})$. \\
$a' = a'' = 2b$, $b' = b'' = 0$: & $(1, 3, \overline{6})$, $(1, 6, \overline{2})$, $(\overline{1}, \overline{6}, 3)$. \\
$a' = a''$, $b' = b''$, $\sigma$, $a = 3b'$: & $(1, 3, \overline{7})$, $(1, \overline{7}, 2)$, $(\overline{1}, 7, \overline{3})$. \\
$a = a' = a''$, $b = b' = b''$: & $(2, 3, 1)$, $(3, 1, 2)$, $(\overline{3}, \overline{2}, \overline{1})$. \\
$a = a' = a''$, $\sigma$: & $(3, \overline{7}, 1)$, $(\overline{7}, 3, 2)$. \\
$a = a' = a''$, $\sigma$, $b = b'$: & $(\overline{3}, 7, \overline{2})$, $(7, \overline{3}, \overline{1})$. \\
$a = a' = a''$, $\sigma$, $b' = b''$: & $(\overline{2}, 7, \overline{1})$, $(\overline{3}, \overline{1}, 7)$, $(7, \overline{2}, \overline{3})$. \\
\multicolumn{1}{l}{$a = a' = a'' = 3b = 3b' = 3b''$:} & $\left\{\begin{array}{l} (\overline{2}, \overline{3}, 7),\ (2, \overline{7}, 3),\ (3, 2, \overline{7}), \\ (7, \overline{1}, \overline{2}),\ (\overline{7}, 1, 3),\ (\overline{7}, 2, 1). \end{array}\right.$ \\
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\leavevmode \Pg{41:238}If two of the lower coefficients of the form vanish, the number of transformations yielded by this table doubles. To each substitution obtained from the table one must then add a second corresponding one, derived from it by taking with opposite signs the six coefficients of the first and second columns if $b = b' = 0$, the six coefficients of the 1st and 3rd columns if $b = b'' = 0$, and the six coefficients of the 2nd and 3rd columns of the substitution system if $b' = b'' = 0$. It is quite immaterial whether these conditions ($b = b' = 0$, etc.) are already included among those of the table. If all three lower coefficients vanish, so that $b = b' = b'' = 0$, the table gives only one quarter of the substitutions. The rest are obtained by performing, in turn, the change of signs indicated, always in both columns at once: the 1st and 2nd, the 1st and 3rd, and finally the 2nd and 3rd columns of the substitution systems. --- Two examples will help explain the use of the tables. To find all substitutions transforming the form $\begin{pmatrix} 3, & 3, & 4 \\ -1, & -1, & -1 \end{pmatrix}$ into itself, one must, for the use of the table, split the relations (conditions) among the coefficients that hold for it, $a = a'$, $b = b'$, $b' = b''$, $a + a' = 2(b + b' + b'')\;(\sigma)$, into the following groups:
\begin{EIStable}
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{@{}l@{\quad}l@{}}
regardless of the conditions, one obtains the substitution & $(1, 2, 3)$, \\
the group $a = 2b' + b''$, $a' = 2b + b''$ gives \quad - \quad - \quad - & $(\overline{1}, \overline{2}, 7)$, \\
the group $a = a'$, $b = b'$ gives \EISdots{4} \quad - \quad - \quad - & $(\overline{2}, \overline{1}, \overline{3})$, \\
the group $a = a'$, $\sigma$ gives \EISdots{6} \quad - \quad - \quad - & $(2, 1, \overline{7})$,
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}
Thus the given form is transformed into itself by each of the four substitutions
\[
\begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{pmatrix}, \quad
\begin{pmatrix} -1, & 0, & 1 \\ 0, & -1, & 1 \\ 0, & 0, & 1 \end{pmatrix}, \quad
\begin{pmatrix} 0, & -1, & 0 \\ -1, & 0, & 0 \\ 0, & 0, & -1 \end{pmatrix}, \quad
\begin{pmatrix} 0, & 1, & -1 \\ 1, & 0, & -1 \\ 0, & 0, & -1 \end{pmatrix}
\]
with determinant $+1$, and only by these, insofar as it seems superfluous to present separately the four substitutions of determinant $-1$, which are obtained from them by changing the signs of all \emph{nine} substitution coefficients. For the form $\begin{pmatrix} 1, & 4, & 5 \\ -2, & 0, & 0 \end{pmatrix}$, besides the evident substitution $(1, 2, 3)$, one obtains from the group of \Pg{41:239}conditions $a' = 2b$, $b'' = 0$ the further substitution $(\overline{1}, 2, \overline{6})$. But since $b' = b'' = 0$, to these two obtained from the table one must add the following two, $(1, \overline{2}, \overline{3})$, $(\overline{1}, \overline{2}, 6)$, so that the form $\begin{pmatrix} 1, & 4, & 5 \\ -2, & 0, & 0 \end{pmatrix}$ and every form like $\begin{pmatrix} 1, & 4, & a'' \\ -2, & 0, & 0 \end{pmatrix}$ in which $a'' > 4$ can each be transformed into itself by each of the four substitutions with determinant $+1$:
\[ \begin{pmatrix} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{pmatrix}, \quad \begin{pmatrix} -1, & 0, & 0 \\ 0, & 1, & -1 \\ 0, & 0, & -1 \end{pmatrix}, \quad \begin{pmatrix} 1, & 0, & 0 \\ 0, & -1, & 0 \\ 0, & 0, & -1 \end{pmatrix}, \quad \begin{pmatrix} -1, & 0, & 0 \\ 0, & -1, & 1 \\ 0, & 0, & 1 \end{pmatrix} \]
and \emph{only} by these.

\EISrule

\Sec{C. Attempt at a table of the nonequivalent indefinite (indifferent) ternary quadratic forms for determinants below 20 without a square divisor.}{C. Attempt at a table of the nonequivalent indefinite (indifferent) ternary quadratic forms for determinants below 20 without a square divisor.}\NoteText{The forms standing in the second line for the \emph{even} determinants are the \emph{improperly} primitive ones.}

\begin{EIStable}[\nobreak]
\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Determinant. & \multicolumn{1}{c}{Indifferent ternary quadratic forms.} \\
\hline
1 & $\begin{pmatrix} 0, & 0, & 1 \\ 0, & 0, & 1 \end{pmatrix}$. \\
2 & $\begin{pmatrix} 0, & 1, & 2 \\ 0, & 0, & 1 \end{pmatrix}$, \\
 & $\begin{pmatrix} 0, & 0, & 2 \\ 0, & 0, & 1 \end{pmatrix}$.\NoteMark \\
3 & $\begin{pmatrix} 0, & 0, & 3 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 1, & -3 \\ 0, & 0, & 0 \end{pmatrix}$. \\
5 & $\begin{pmatrix} 0, & 0, & 5 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 2, & -2 \\ 1, & 0, & 0 \end{pmatrix}$. \\
6 & $\begin{pmatrix} 0, & 1, & 6 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 1, & -6 \\ 0, & 0, & 0 \end{pmatrix}$, \\
 & $\begin{pmatrix} 0, & 0, & 6 \\ 0, & 0, & 1 \end{pmatrix}$. \\
7 & $\begin{pmatrix} 0, & 0, & 7 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 1, & -7 \\ 0, & 0, & 0 \end{pmatrix}$. \\
10 & $\begin{pmatrix} 0, & 1, & 10 \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 1, & 2, & -5 \\ 0, & 0, & 0 \end{pmatrix}$, \\
 & $\begin{pmatrix} 0, & 0, & 10 \\ 0, & 0, & 1 \end{pmatrix}$.
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

\begin{EIStable}
\Pg{41:240}\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{c|l}
Determinant. & \multicolumn{1}{c}{Indifferent ternary quadratic forms.} \\
\hline
11 & $\begin{pmatrix} 0, & 0, & 11 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 1, & -11 \\ 0, & 0, & 0 \end{pmatrix}.$ \\
13 & $\begin{pmatrix} 0, & 0, & 13 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 2, & -6 \\ 1, & 0, & 0 \end{pmatrix}.$ \\
14 & $\begin{pmatrix} 0, & 1, & 14 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 1, & -14 \\ 0, & 0, & 0 \end{pmatrix},$ \\
 & $\begin{pmatrix} 0, & 0, & 14 \\ 0, & 0, & 1 \end{pmatrix}.$ \\
15 & $\begin{pmatrix} 0, & 0, & 15 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 1, & -15 \\ 0, & 0, & 0 \end{pmatrix},\ \begin{pmatrix} 1, & -3, & 5 \\ 0, & 0, & 0 \end{pmatrix},\ \begin{pmatrix} 1, & 3, & -5 \\ 0, & 0, & 0 \end{pmatrix}.$ \\
17 & $\begin{pmatrix} 0, & 0, & 17 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} -1, & 3, & 6 \\ 1, & 0, & 0 \end{pmatrix}.$ \\
19 & $\begin{pmatrix} 0, & 0, & 19 \\ 0, & 0, & 1 \end{pmatrix},\ \begin{pmatrix} 1, & 1, & -19 \\ 0, & 0, & 0 \end{pmatrix}.$
\end{tabular}\end{adjustbox}\EIStabend
\end{EIStable}

In putting together this small table, which I added while the present paper was already in press, the real work was to prove rigorously that the forms listed here really are exhaustive, that is, that every other indefinite form with the same determinant can be transformed into one of them; for the forms themselves are clearly all inequivalent to one another, since they all belong to different \emph{genera} (cf. vol.~35 of this journal, p.~125 ff.). I will leave an account of the particular devices I used here for another occasion and remark only that the forms above were always chosen to represent their classes in such a way that their first coefficient coincides with the number of least absolute value that the form represents. As for the forms in particular that represent \emph{zero} and whose representatives come first in the table above, a simple reduction shows (cf.~\emph{Gauss}, Disq. arithm., p.~317 of the French translation) that every such form can be transformed into an equivalent one of the following kind
\[ \begin{pmatrix} 0, & a', & a'' \\ b, & 0, & b'' \end{pmatrix}, \]
with the first and fifth coefficients $= 0$,\footnote{This can be seen as a special case of a theorem that \emph{Jacobi} has recently stated, namely that any quadratic form in an arbitrary number of variables can be transformed into an equivalent one in which the only terms present are squares and products of pairs of consecutive variables.} \Pg{41:241} so that the determinant $\varDelta$ comes out simply $= a'' b''^2$, while $a'$ and $b$ can also be made to satisfy particular bounds in terms of $a''$ and $b''$. If the determinant $\varDelta$ has no square divisor, then we must have $b'' = 1$, $a'' = \varDelta$, and for an odd $\varDelta$ all these forms reduce to the single form $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$, and for an even $\varDelta$ to the two forms $\begin{pmatrix} 0, & 1, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$, $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$. If we write $\boldsymbol{F}$ for the adjoint of one of these forms, then $\boldsymbol{F}$ represents the number $+1$, so $\boldsymbol{F}$ is a quadratic residue modulo every prime factor dividing $\varDelta$. Conversely, it follows easily from \emph{Legendre}'s theorem on the solvability of the indeterminate equation
\[ ax^2 + a'y^2 + a''z^2 = 0 \]
and from \emph{Gauss}'s development of that theorem that every ternary form $f$ represents \emph{zero} if its determinant has no square divisor and if $\boldsymbol{F}\boldsymbol{R}\varDelta$, that is, if $\boldsymbol{F}$ is a quadratic residue modulo every prime factor of $\varDelta$. This observation, together with the preceding result that for an odd value of $\varDelta$ with no square divisor all forms that represent zero can be reduced to the single form $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$, led to the remarkable theorem,

``\emph{that for every odd determinant $\varDelta$ with no square divisor, the \textit{genus} of indefinite ternary quadratic forms corresponding to all the adjoint characters contained in $\boldsymbol{F}\boldsymbol{R}\varDelta$ always contains just \textit{one single} class of forms, represented by the form $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$ or, equally, by the equivalent form $\begin{pmatrix} 1, & -1, & \varDelta \\ 0, & 0, & 0 \end{pmatrix} = x^2 - y^2 + \varDelta z^2$}''.\footnote{For an even $\varDelta$ with no square divisor there are two such \emph{genera}, one properly primitive and one improperly primitive, each of which likewise always contains only a single class, the former the class of the form $\begin{pmatrix} 0, & 1, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$, the latter the class of the form $\begin{pmatrix} 0, & 0, & \varDelta \\ 0, & 0, & 1 \end{pmatrix}$.} \Pg{41:242} From this (rigorously proved) theorem came the conjecture stated at the end of the first part, which at least the examples above, few as they admittedly are, do not contradict: that for such a determinant the other \emph{genera} too contain just \emph{one} class of forms, so that the number of classes might agree with the number of \emph{genera} $= 2^{\mu}$. If, for example, the determinant is an odd prime $\varDelta = p$, then there are only 2 \emph{genera} in all, with adjoint characters $\boldsymbol{F}\boldsymbol{R}p$ and $\boldsymbol{F}\boldsymbol{N}p$, and the preceding argument has already proved that the former, $\boldsymbol{F}\boldsymbol{R}p$, contains just \emph{one} class. So it remains to prove the same thing only for the second \emph{genus}; if $p \equiv 3 \;(\mathrm{mod.}\,4)$, this second \emph{genus} certainly contains the form $f = \begin{pmatrix} 1, & 1, & -p \\ 0, & 0, & 0 \end{pmatrix}$ with adjoint $\boldsymbol{F} = \begin{pmatrix} p, & p, & -1 \\ 0, & 0, & 0 \end{pmatrix}$, so that for such a prime the only question left is whether every form for which $\boldsymbol{F}\boldsymbol{N}p$ or $-\boldsymbol{F}\boldsymbol{R}p$ really is equivalent to that form $x^2 + y^2 - pz^2$. A closer study of the difficult problem raised here must, however, be left to further investigations.

\par\Needspace{20\baselineskip}%
\Paper{E48}{}{A new kind of number-theoretic functions that depend on two elements and are defined by certain linear functional equations}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1850, pp.~36--42 (\emph{Mathematische Werke}, no.~38)}{Berlin academy, Bericht 1850}{A new kind of number-theoretic functions that depend on two elements and are defined by certain linear functional equations}%
\leavevmode \Pg{B1850:36} Mr.~\emph{Dirichlet} then presented the following paper by Mr.~\emph{Eisenstein}, which the class resolved to include in the monthly report.

\leavevmode \Pg{B1850:37} Once people began to dispense with the requirement that a function be built up analytically and to take its essence instead to lie in listing a series of corresponding values in a table alongside the values of the variable or (if there are several) of the variables, it became possible to include under that concept functions of another kind as well. These arise from conditions of an arithmetical nature and have a definite meaning only for integer values, or only for certain values and combinations of values of their variables drawn from the natural sequence of numbers, while at intermediate values they are either undetermined and arbitrary or have no meaning at all.

Investigations of the higher reciprocity laws for power residues with arbitrary exponent led the author to a new kind of such number-theoretic functions, which depend on two elements and are defined by certain linear functional equations. Even apart from its use in the theory of higher power residues, the solution of these equations seems, as the first example of its kind, to be interesting enough to warrant a separate communication. The conditions that the function to be treated is to satisfy are the following
\begin{gather*}
f(m, n) = f(m, m + n) + f(m + n, n), \ \text{if} \ m + n \lessgtr \lambda; \tag*{1)} \\
f(m, n) = n, \ \text{if} \ m + n = \lambda; \tag*{2)} \\
f(m, n) = 0, \ \text{if} \ m + n > \lambda, \tag*{3)}
\end{gather*}
where $m$ and $n$ are assumed to be positive integers and $\lambda$ denotes a given odd prime.

The recursive calculation of the values of such a function, which matters for computing it numerically, follows directly from the defining equations. The most convenient way is to start with the largest value of the sum $m + n$ of the two variables and work back toward smaller and smaller values of that sum. For example, for $\lambda = 13$, if the values of the function $f(m, n)$ are arranged in a square and only those values of $m$ and $n$ that are $< \lambda$ are included, the table is as follows: \Pg{B1850:38}
\[
\begin{array}{r|c|c|c|c|c|c|c|c|c|c|c|c}
\multicolumn{1}{r}{} & \multicolumn{12}{l}{n =} \\
 & 1 & 2 & 3 & 4 & 5 & 6 & 7b & 8 & 9 & 10 & 11 & 12 \\
\cline{2-13}
m = 1 & 0 & 6 & 12 & 9 & 5 & 5 & 12 & 12 & 12 & 12 & 12 & 12 \\
\hline
2 & 7 & 0 & 6 & 0 & 11 & 0 & 11 & 0 & 11 & 0 & 11 & 0 \\
\hline
3 & 1 & 7 & 0 & 10 & 5 & 0 & 10 & 0 & 0 & 10 & 0 & 0 \\
\hline
4 & 4 & 0 & 3 & 0 & 9 & 0 & 0 & 0 & 9 & 0 & 0 & 0 \\
\hline
5 & 8 & 2 & 8 & 4 & 0 & 0 & 0 & 8 & 0 & 0 & 0 & 0 \\
\hline
6 & 8 & 0 & 0 & 0 & 0 & 0 & 7 & 0 & 0 & 0 & 0 & 0 \\
\hline
7a & 1 & 2 & 3 & 0 & 0 & 6 & 0c & 0 & 0 & 0 & 0 & 0 \\
\hline
8 & 1 & 0 & 0 & 0 & 5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
\hline
9 & 1 & 2 & 0 & 4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
\hline
10 & 1 & 0 & 3 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
\hline
11 & 1 & 2 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 \\
\hline
12 & 1 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0.
\end{array}
\]
Once all the cells beyond the diagonal line running from lower left to upper right and containing the numbers $1, 2, 3 \EISdots{4}\, \lambda - 1$ obliquely had been filled with zeros, the numbers in the remaining cells were computed by (1.) in \emph{this} order: we worked our way through the transverse lines parallel to that diagonal, one after another, putting together the numbers in them from those already available, until at last we reached the upper left corner. For example, the numbers in the transverse line $ab$, namely $8, 2, 3, 10, 11, 5$, came by addition from the numbers in the two lines $ac$ and $cb$: following the former ($ac$) from left to right and the latter ($cb$) from bottom to top at the same time, we found in turn $1 + 7 = 8$, $2 + 0 = 2$, $3 + 0 = 3$, $0 + 10 = 10$, $0 + 11 = 11$, $6 + 12 = 18 \equiv 5 \;(\mathrm{mod}\,13)$. The nature of the problems in which this function plays a part lets us drop multiples of $\lambda$ when forming the numbers above and keep only the residues $(\mathrm{mod}\,\lambda)$. To check the calculation, note that we always have $f(m, n) + f(n, m) \equiv 0 \;(\mathrm{mod}\,\lambda)$.

Far more difficult than this recursive procedure, which follows immediately from the definition, was finding an explicit law for the function $f(m, n)$, that is, actually solving the functional equations above. If $m$ and $n$ have any common divisor $> 1$, it follows \Pg{B1850:39} easily, once we notice that the sum $m + n$ has that divisor too, that $f(m, n) = 0$ always. The main case, when $m$ is relatively prime to $n$, is more interesting than this subsidiary case. The result for it will be stated here and then verified by actual substitution in equations (1.), (2.), and (3.), since the analysis that led to it is less suited to a short communication.

Let $m^\circ$, $n^\circ$ be the least solutions of the indeterminate equation
\[ \tag*{4)} n m^\circ - m n^\circ = 1, \]
and let $r$ range over all integers satisfying the inequality
\[ \tag*{5)} \frac{n^\circ}{n} < \frac{r}{\lambda} < \frac{m^\circ}{m}. \]
Then
\[ \tag*{6)} f(m, n) = \EISsum \frac{1}{r} \;(\mathrm{mod}\,\lambda), \]
where the sum runs over the values of $r$ just defined, and the denominators in the fractions $\frac{1}{r}$ are to be eliminated by working $\mathrm{mod}\,\lambda$. Thus, in \emph{Gauss}'s notation in Disq. Arithm., $f(m, n) =$ the sum of the numeri socii [associated numbers] of those members of a system of residues $(\mathrm{mod}\,\lambda)$ that lie between the bounds $\frac{n^\circ}{n}\lambda$ and $\frac{m^\circ}{m}\lambda$.

For equation 1) the verification is immediate. The quantities $m^\circ$, $n^\circ$ become $m^\circ$, $m^\circ + n^\circ$ in that order when, with $m$ unchanged, the second element $n$ of the function is changed to $m + n$; conversely, $m^\circ$, $n^\circ$ become $m^\circ + n^\circ$, $n^\circ$ when, with $n$ unchanged, the first element is replaced by $m + n$. This is because 4) can also be written in the two following ways
\begin{gather*}
(m + n)\, m^\circ - m\,(m^\circ + n^\circ) = 1,\\
n\,(m^\circ + n^\circ) - (m + n)\, n^\circ = 1.
\end{gather*}
In keeping with this, the interval from $\frac{n^\circ}{n}$ to $\frac{m^\circ}{m}$ for the values of $\frac{r}{\lambda}$ can be split into the two subintervals from $\frac{n^0}{n}$ to $\frac{m^0 + n^0}{m + n}$ and from $\frac{m^0 + n^0}{m + n}$ to $\frac{m^0}{m}$, \Pg{B1850:40} which, when used for the summation in 6), give $f(m + n, n)$ and $f(m, m + n)$ in that order. For 2), when $m + n = \lambda$, the division of the interval from $\frac{n^0}{n}$ to $\frac{m^0}{m}$ just described gives at the dividing point the fraction $\frac{m^0 + n^0}{m + n} = \frac{r}{\lambda}$ with denominator $\lambda$, for which $r = m^\circ + n^\circ$. And since $n\,(m^\circ + n^{\circ}) - \lambda n^\circ = 1$, as follows from 4), we have $\frac{1}{r} \equiv n \;(\mathrm{mod}\,\lambda)$; this fraction, moreover, is the only one with denominator $\lambda$ lying inside the interval. Finally, for 3), it is known from the theory of continued fractions that between the bounds $\frac{n^0}{n}$ and $\frac{m^0}{m}$ there is \emph{not a single} fraction of the form $\frac{r}{\lambda}$ whose denominator $\lambda$ is smaller than $m + n$. This verification fully takes the place of a proof, since, as the recursive procedure shows, the function $f(m, n)$ is completely determined by 1), 2), 3) and is given for all positive integer values of $m$ and $n$; so a function that can be shown a posteriori to satisfy those conditions must be the only correct one.

In the same way one can show that the sum $\EISsum F(r')$, where $r'$ denotes the whole set of values of $\frac{1}{r} \;(\mathrm{mod}\,\lambda) < \lambda$ and the sum is bounded by the same inequality 5), represents a function that satisfies conditions 1) and 3), while 2) is to be replaced by the more general condition $f(m, n) = F(n)$ when $m + n = \lambda$; $F(n)$ is an arbitrary but given function of one variable. These results need only a slight change if an arbitrary composite number is chosen instead of the prime $\lambda$: in addition to satisfying inequality 5), the values of $r$ must be relatively prime to that number, a restriction that holds automatically for a prime $\lambda$.

The value of $f(1, 2)$ for the function given by 6), or at least its residue $(\mathrm{mod}\,\lambda)$, can be put in a very simple form by actually carrying out the sum. Since in this \Pg{B1850:41} particular case $m = 1$, $n = 2$, and hence $m^{\circ} = 1$, $n^{\circ} = 1$, we have, to begin with, by 6), $f(1, 2) \equiv \EISsum \frac{1}{r}$, where the sum runs from $r = \frac{1}{2}(\lambda + 1\Sic{318})$ to $r = \lambda - 1$. It is easy to rewrite the sum to give
\[ f(1,2) \equiv 1 - \frac{1}{2} + \frac{1}{3} - \frac{1}{4} + \EISdots{3} + \frac{1}{\lambda - 2} - \frac{1}{\lambda - 1} \;(\mathrm{mod}\,\lambda). \]
Now, in general,
\begin{align*}
u - \frac{u^2}{2} + \frac{u^3}{3} - \frac{u^4}{4} + \EISdots{3} + \frac{u^{\lambda-2}}{\lambda - 2} - \frac{u^{\lambda-1}}{\lambda - 1} & \\
\equiv \frac{(1 + u)^{\lambda} - 1 - u^{\lambda}}{\lambda} \;(\mathrm{mod}\,\lambda), &,
\end{align*}
as you can see at once by expanding $(1 + u)^{\lambda}$ by the binomial theorem. So if we set $u = 1$, we get $f(1,2) \equiv \dfrac{(1 + 1)^{\lambda} - 1 - 1}{\lambda} \equiv \dfrac{2^{\lambda} - 2}{\lambda} \;(\mathrm{mod}\,\lambda)$. There was all the more reason not to pass over this result for the particular combination $m = 1$, $n = 2$ because it found a particularly important application in the investigations on the higher reciprocity laws. Of the various matters that might be taken up here, let us single out only the function given by the congruence $u^{\lambda-1} \equiv 1 + \lambda u' \;(\mathrm{mod}\,\lambda^2)$, namely $u' = \Lambda(u)$, which shares the properties of logarithms: $\Lambda(uv) \equiv \Lambda(u) + \Lambda(v) \;(\mathrm{mod}\,\lambda)$, $\Lambda(u^m) \equiv m\Lambda(u) \;(\mathrm{mod}\,\lambda)$, and so on. For this function we also have $\Lambda(u + \lambda v) \equiv \Lambda(u) - \frac{v}{u} \;(\mathrm{mod}\,\lambda)$, and it does not change when $u$ is increased by multiples of $\lambda^2$. All solutions of the congruence $x^{\lambda-1} \equiv 1 \;(\mathrm{mod}\,\lambda^2)$ are contained in the formula $x \equiv u + \lambda u \Lambda(u) \;(\mathrm{mod}\,\lambda^2)$, where $u$ can be taken to be any positive number $< \lambda$. With these properties it is easy to calculate the function $\Lambda(u)$ and at the same time to construct and extend the table Jacobi gave in Crelle's Journal, vol.~3, p.~302.

The peculiar form of formula 1), which tells us to replace the two elements $m, n$ by the three $m, m + n, n$ and join these in neighboring pairs, while those three in turn can be replaced by five others, and so on, gave the author the idea of studying in general a sequence of numbers that comes from two given numbers $m$ and $n$ with no common divisor by repeatedly \Pg{B1850:42}writing the sum of each pair of adjacent numbers already found between them. It turned out that, in the progression formed by this rule and extended by repeated insertions, any number $N$ appears as many times as there are values of $r$ that are relatively prime to $N$ and lie between the bounds $\frac{n^0}{n} N$ and $\frac{m^0}{m} N$, keeping the notation of 4); and that the numbers immediately following $N$ at its several appearances are the values of $\frac{1}{r}\;(\mathrm{mod}\,N)$ for those very values of $r$ between the stated bounds. For instance, in the simplest case, $m = 1$, $n = 2$, we get first 1, 3, 2, then 1, 4, 3, 5, 2, then 1, 5, 4, 7, 3, 8, 5, 7, 2, and next 1, 6, 5, 9, 4, 11, 7, 10, 3, 11, 8, 13, 5, 12, 7, 9, 2. If we carry the insertions far enough, we see that the numbers 1, 2, 3, 4, 5, 6, 7, and so on occur 1, 1, 1, 1, 2, 1, 3 times, and so on, in that order, and that every number $N > 2$ occurs exactly $\frac{1}{2}\,\phi(N)$ times, with $\phi$ taken in the sense of Art. 38 of the Disq. Arithm. As for the numbers immediately before and immediately after each occurrence of $N$, taken together they are all $\phi(N)$ members of a system of relatively prime residues $\mathrm{mod}\,N$; the former, the predecessors of $N$, are those whose numerus socius is $< \frac{1}{2} N$, while the latter, the successors of $N$, are those whose numerus socius is $> \frac{1}{2} N$. The proof of these theorems is contained in the very same analysis that led the author to the solution of the functional equations above.

\par\Needspace{18\baselineskip}%
\Paper{E49}{}{Proof of the most general reciprocity laws between real and complex numbers}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1850, pp.~189--198 (\emph{Mathematische Werke}, no.~39)}{Berlin academy, Bericht 1850}{Proof of the most general reciprocity laws between real and complex numbers}%
\leavevmode \Pg{B1850:189} Mr.~\emph{Jacobi} presented the proof of \emph{the most general reciprocity laws between real and complex numbers}, which Dr.~\emph{Eisenstein} had sent him in the following letter.

Since you think the subject important enough for a separate communication, I give here the proof, as I have lately simplified and completed it, of the case of the general reciprocity law for higher power residues in which one of the two numbers to be compared is \emph{real}.

To follow your notation as closely as possible, let $p$ be an odd prime, $\lambda$ a prime divisor of $p - 1$, $\alpha$ a primitive $\lambda$th root of unity, $x$ a primitive $p$th root of unity, and finally $g$ a primitive root for the modulus $p$. Then \emph{Kummer} has expressed the $\lambda$th power of the series
\[ \alpha x^{g} + \alpha^{2} x^{g^{2}} + \EISdots{4} + \alpha^{p-1} x^{g^{p-1}}, \]
or, equivalently, $\EISsum_{k=1}^{k=p-1}\Sic{319} \alpha^{\mathrm{Ind}\,k} x^{k}$, for which you usually write $(\alpha, x)$, as follows
\begin{align*}
(\alpha, x)^{\lambda} &= \pm\, \alpha^{r} f(\alpha)^{m_1} f(\alpha^{2})^{m_2} \EISdots{3} f(\alpha^{\lambda-1})^{m_{\lambda-1}} \tag*{(1)}\\
&= \pm\, \alpha^{r} \pdot V.
\end{align*}
Here $f(\alpha)$ is a generally ideal complex prime factor, formed from $\lambda$th roots of unity, of
\[ p = f(\alpha) f(\alpha^{2}) \EISdots{3} f(\alpha^{\lambda-1}). \tag*{(2)} \]
Its connection with the primitive root $g$ used in $(\alpha, x)$ is fixed by the congruence
\[ g^{\pi} \equiv \alpha^{-1} \;(\mathrm{mod}\,f(\alpha)), \tag*{(3)} \]
in which, to avoid fractions in the exponents, we have set $p = \lambda\pi + 1$. \Pg{B1850:190} As for the exponents $m_1, m_2, \EISdots{4} m_{\lambda-1}$ in
\[
V = f(\alpha)^{m_1} f(\alpha^2)^{m_2} \EISdots{3} f(\alpha^{\lambda-1})^{m_{\lambda-1}}, \tag*{(4)}
\]
in general $m_k$ is positive, $< \lambda$, and given by the condition $k m_k \equiv 1 \;(\mathrm{mod}\,\lambda)$. I will come back below to how to determine the doubtful sign $\pm$ and especially the unit $\alpha^r$ on the right in (1). \emph{Kummer} has already remarked that the right side of (1) does not change essentially if we replace $f(\alpha)$ by the product of that number with an arbitrary complex unit. For if we put $e(\alpha) f(\alpha)$ in place of $f(\alpha)$, where $e(\alpha)$ denotes any complex unit, and therefore at the same time put $e(\alpha^2) f(\alpha^2)$, $e(\alpha^3\Sic{320}) f(\alpha^3)$, \EISdots{3} in place of $f(\alpha^2)$, $f(\alpha^3) \EISdots{5}$ in order, then the expression $V$ acquires no factor other than a mere power of $\alpha$.

Formula (1), together with (3), which specifies it more closely, forms the basis for all the considerations here. Before going into the general case, I will treat the special case in which $f(\alpha)$ is an \emph{actual} prime factor of $p$, that is, when $p$ can \emph{actually} be factored into the product of $\lambda - 1$ conjugate complex prime factors (2).

\emph{A}) Keeping this assumption throughout the first part of the investigation, let $q$ be a prime different from $p$ and $\lambda$, let $\nu$ be the least exponent for which $q^{\nu} \equiv 1 \;(\mathrm{mod}\,\lambda)$, and let $q^{\nu} = \lambda\varrho + 1$. Raising both sides of equation (1) to the power $\varrho + 1$ gives on the left
\[
(\alpha, x)^{\lambda\varrho+\lambda} = (\alpha, x)^{q^{\nu}} \pdot (\alpha, x)^{\lambda-1}.
\]
The power $(\alpha, x)^{q^{\nu}}$ can be written in the form $(\alpha^{q^{\nu}}, x^{q^{\nu}}) + qT$, where $T$ denotes a polynomial in $\alpha$ and $x$ with integer coefficients. The first part, which by $q^{\nu} \equiv 1 \;(\mathrm{mod}\,\lambda)$ reduces to $(\alpha, x^{q^{\nu}})$, can, as is well known, be replaced by $\alpha^{-\mathrm{Ind}\,(q^{\nu})}(\alpha, x) = \alpha^{-\nu\,\mathrm{Ind}\,q}(\alpha, x)$, since in general $(\alpha, x^n) = \alpha^{-\mathrm{Ind}\,n}(\alpha, x)$; we therefore get on the left, apart from a polynomial divisible by $q$: $\alpha^{-\nu\,\mathrm{Ind}\,q}(\alpha, x)^{\lambda}$. On the right we get $\varepsilon^{\varrho+1} \pdot V^{\varrho+1}$, writing $\varepsilon = \pm\alpha^r$ for short. In the resulting relation between $\alpha^{-\nu\,\mathrm{Ind}\,q}(\alpha, x)^{\lambda}$ and $\varepsilon^{\varrho+1} V^{\varrho+1}$, we replace $(\alpha\Sic{321}, x)^{\lambda}$ by its value $\varepsilon V$. Now a polynomial in $\alpha$ alone, without $x$, that is equal to $q$ times a polynomial \Pg{B1850:191} with integer coefficients in the two quantities $\alpha$ and $x$ must be divisible by $q$; this is the case here for the difference $\alpha^{-\nu\,\mathrm{Ind}\,q}\,\varepsilon{V} - \varepsilon^{\varrho+1}{V}^{\varrho+1}$. Canceling the common factor $\varepsilon{V}$, which has no factor in common with $q$, not even an ideal one, we arrive at the congruence
\[ \alpha^{-\nu\,\mathrm{Ind}\,q} \equiv (\varepsilon{V})^{\varrho}\;(\mathrm{mod}\,q), \tag*{(5)} \]
where $\varrho = \frac{1}{\lambda}(q^{\nu} - 1)$, and from which the desired reciprocity formula will soon follow once we transform its two sides as follows.

From (3), on raising to the power Ind $q$, we get $\alpha^{-\mathrm{Ind}\,q} \equiv g^{\pi\,\mathrm{Ind}\,q} \equiv q^{\pi}\;\bigl(\mathrm{mod}\,f(\alpha)\bigr)$, where $\pi = \frac{1}{\lambda}(p - 1)$. Thus $\alpha^{-\mathrm{Ind}\,q}$ is exactly the power of $\alpha$ that in the theory of $\lambda$th power residues is denoted by the symbol $\EISleg{q}{f(\alpha)}$, and the left side of (5) becomes $= \EISleg{q}{f(\alpha)}^{\nu}$. To express the right side of that congruence by similar symbols, let $\phi(\alpha)$ be one of the ideal complex prime factors of $q$. Since $q$ belongs to the exponent $\nu$, there are $\frac{\lambda-1}{\nu}$ of them, according to \emph{Kummer}. We then have
\[ q^{\nu} = \phi(\alpha)\,\phi(\alpha^{2})\EISdots{4}\phi(\alpha^{\lambda-1}), \tag*{(6)} \]
where the factors are identical in sets of $\nu$, namely those in which the exponents of $\alpha$ belong to the same $\nu$-term period. Congruence (5), which holds $\mathrm{mod}\,q$, will hold \emph{a fortiori} $\mathrm{mod}\,\phi(\alpha)$. Now since $q^{\nu}$ is the product of all $\lambda - 1$ values of $\phi(\alpha)$, and $q^{\nu} - 1 = \lambda\varrho$, the definition of the symbols gives
\[ (\varepsilon{V})^{\varrho} \equiv \EISleg{\varepsilon{V}}{\phi(\alpha)}\;\bigl(\mathrm{mod}\,\phi(\alpha)\bigr), \]
and we see that, when taken $\mathrm{mod}\,\phi(\alpha)$, congruence (5) expresses the following relation between the symbols
\[ \EISleg{q}{f(\alpha)}^{\nu} = \EISleg{\varepsilon{V}}{\phi(\alpha)}. \tag*{(7)} \]

Before I give this equation, which already contains the reciprocity law, its final form, I will have to \Pg{B1850:192} determine the unit $\varepsilon$ that comes in as a factor of the product $V$, or, what comes to the same thing, set a rule for choosing $f(\alpha)$ among its associated numbers (that is, numbers that differ from it by a factor that is a power of $\alpha$). Here is the particular method I use. From (1) we can derive a congruence $\mathrm{mod}\,\lambda$. Since $(\alpha, x)^{\lambda}$ can be put in the form $(\alpha^{\lambda}, x^{\lambda}) + \lambda T = -1 + \lambda T$, the same principle used above for $\mathrm{mod}\,q$ gives $\varepsilon V \equiv -1 \;(\mathrm{mod}\,\lambda)$. So $\varepsilon$ must be chosen to satisfy this congruence. Kummer also mentions this observation as one I communicated to him (Crelle's Journal, vol.~35, p.~363); but this is by no means the final form of the result, only the first step toward it: a relation between $\varepsilon$ and $V$ is not enough, for what we need is a relation between $\varepsilon$ and $f(\alpha)$. I set $1 - \alpha = \eta$. It is well known that $\eta^{\lambda-1}$ is equivalent to $\lambda$ as a modulus, so the congruence just found can be written $\varepsilon V \equiv -1 \;(\mathrm{mod}\,\eta^{\lambda-1})$; I use only the congruence $\varepsilon V \equiv -1 \;(\mathrm{mod}\,\eta^{2})$, which holds \emph{a fortiori}. The factors of $V$ in this congruence can be replaced by simpler quantities as follows. From $1 - \alpha = \eta$ we get $\alpha = 1 - \eta$, and on raising to an arbitrary power $h$ we have $\alpha^{h} = 1 - h\eta + \mathrm{etc.}$, so $\alpha^{h} \equiv 1 - h\eta \;(\mathrm{mod}\,\eta^{2})$. Hence in general, if we set $\psi(\alpha) = a_0 + a_1\alpha + a_2\alpha^2 + \EISdots{5}$, then $\psi(\alpha) \equiv a_0 + a_1 + a_2 + \EISdots{3} - (a_1 + 2a_2 + 3a_3 + \EISdots{3})\eta \;(\mathrm{mod}\,\eta^{2})$, or, more briefly, $\psi(\alpha) \equiv \psi(1) - d\psi(1) \cdot \eta \equiv \psi(1)\,(1 - d\log\psi(1) \cdot \eta) \;(\mathrm{mod}\,\eta^{2})$, where $d\psi(1)$ denotes the value of the derivative $\frac{d\psi(\alpha)}{d\alpha}$ at $\alpha = 1$. From this observation we get $f(\alpha) \equiv f(1)\,(1 - d\log f(1)\,\eta)$, $f(\alpha^2) \equiv f(1)\,(1 - 2d\log f(1)\,\eta)$, \EISdots{3} and in general $f(\alpha^{k}) \equiv f(1)\,(1 - k\,d\log f(1) \cdot \eta) \;(\mathrm{mod}\,\eta^{2})$. Raising both sides of such a congruence to the power $m_k$ gives
\begin{gather*}
f(\alpha^{k})^{m_k} \equiv f(1)^{m_k}(1 - k\,d\log f(1)\,\eta)^{m_k} \equiv f(1)^{m_k}(1 - k m_k\,d\log f(1)\,\eta)\\
\equiv f(1)^{m_k}(1 - d\log f(1)\,\eta) \;(\mathrm{mod}\,\eta^{2}),\quad \text{since } k m_k \equiv 1 \;(\mathrm{mod}\,\lambda).
\end{gather*}
Given how $V$ is put together, it follows that
\begin{gather*}
V = \EISprod f(\alpha^{k})^{m_k} \equiv f(1)^{\EISsum m_k}(1 - d\log f(1)\,\eta)^{\lambda-1}\\
\equiv f(1)^{\frac{\lambda(\lambda-1)}{2}}(1 + d\log f(1) \cdot \eta) \equiv f(1)^{\frac{\lambda-1}{2}}(1 + d\log f(1) \cdot \eta).
\end{gather*}
Substituting \Pg{B1850:193} this last expression for $V$ in the congruence $\varepsilon V \equiv -1$ above and restoring for $\varepsilon$ its value $\pm \alpha^r$, which becomes $\equiv \pm (1 - r\eta)\;(\mathrm{mod}\,\eta^2)$, gives, after a simple reduction,
\[ \pm f(1)^{\frac{\lambda-1}{2}}\, [1 + (d \log f(1) - r)\eta] \equiv -1 \;(\mathrm{mod}\,\eta^2), \]
a congruence that cannot hold unless $f(1)^{\frac{\lambda-1}{2}} \equiv \mp 1$ and $d \log f(1) - r \equiv 0 \;(\mathrm{mod}\,\lambda)$ hold separately. Determining the doubtful sign is of less interest for the theory of $\lambda$th power residues, since $-1$ can be regarded as a $\lambda$th power in the form $(-1)^{\lambda}$ and so can always be dropped under the symbols. By contrast, it is of the greatest importance to determine the exponent $r$ by the congruence $f(1)\pdot r \equiv df(1) \;(\mathrm{mod}\,\lambda)$. In particular, it follows that we have $r \equiv 0 \;(\mathrm{mod}\,\lambda)$, and so $\alpha^r = 1$ and $\varepsilon = \pm 1$, hence $(\alpha, x)^{\lambda} = \pm V$, if and only if $df(1)$ is divisible by $\lambda$; this happens when $f(\alpha)$ is congruent to a real (ordinary) integer $(\mathrm{mod}\,\eta^2)$. In this case $f(\alpha)$ is to be defined as a \emph{primary} number,\footnote{What marks out a \emph{primary} number, then, is that when it is arranged in powers of $\eta = 1 - \alpha$ rather than in powers of $\alpha$, the term containing the first power of $\eta$ drops out.} and note that among any $\lambda - 1$ associated numbers such as $f(\alpha)$, $\alpha f(\alpha)$, $\alpha^2 f(\alpha)$, \EISdots{6}\, $\alpha^{\lambda-2} f(\alpha)$ there is always exactly one of the stated kind.

If we assume a \emph{primary} value of $f(\alpha)$, that is, one that is $\equiv f(1) \;(\mathrm{mod}\,\eta^2)$ and not merely, as goes without saying, $\equiv f(1) \;(\mathrm{mod}\,\eta)$, then (7) becomes simply
\[ \EISleg{q}{f(\alpha)}^{\nu} = \EISleg{V}{\phi(\alpha)} = \EISprod_{k=1}^{k=\lambda-1} \EISleg{f(\alpha^k)}{\phi(\alpha)}^{m_k}. \]
To put this formula in its final form, we must replace the symbols on the right, which have a common denominator and different numerators, by ones with the common numerator $f(\alpha)$. This is easily done by a familiar principle already used often enough for biquadratic residues. The definition of the symbol $\EISleg{f(\alpha^k)}{\phi(\alpha)}$, which for a moment I will denote by $\beta = \alpha^{\tau}$, is the congruence
\[ f(\alpha^k)^{\varrho} \equiv \alpha^{\tau} = \beta \;(\mathrm{mod}\,\phi(\alpha)). \]
\Pg{B1850:194} Since this holds for any primitive $\lambda$th root $\alpha$, we can replace $\alpha$ everywhere, that is, on both sides and in the modulus as well, by $\alpha^{m_k}$. Taking account of $k m_k \equiv 1 \;(\mathrm{mod}\,\lambda)$ gives
\[ f(\alpha)^{\varrho} \equiv \alpha^{m_k \tau} = \beta^{m_k} \;(\mathrm{mod}\,\phi(\alpha^{m_k})). \]
If we now go back to the definition of the symbols, it follows that $\beta^{m_k} = \EISleg{f(\alpha)}{\phi(\alpha^{m_k})}$, that is, $\EISleg{f(\alpha^k)}{\phi(\alpha)}^{m_k} = \EISleg{f(\alpha)}{\phi(\alpha^{m_k})}$. With this transformation the product on the right side of the formula derived from (7) becomes the much simpler $\EISprod_{k} \EISleg{f(\alpha)}{\phi(\alpha^{m_k})}$, which on reordering its factors is the same as $\EISprod_{k} \EISleg{f(\alpha)}{\phi(\alpha^{k})}$ and, by (6), can be written $\EISleg{f(\alpha)}{q^{\nu}} = \EISleg{f(\alpha)}{q}^{\nu}$. Thus $\EISleg{q}{f(\alpha)}^{\nu} = \EISleg{f(\alpha)}{q}^{\nu}$, and if we finally raise both sides to the power $m_{\nu}$ we get the simple reciprocity
\[ \EISleg{q}{f(\alpha)} = \EISleg{f(\alpha)}{q}, \tag*{(8)} \]
in which $f(\alpha)$ is assumed to be primary. That the condition of being primary is quite sufficient for $f(\alpha)$ in this reciprocity formula, and that no further specification of $f(\alpha)$ can be required so long as the comparison is only with a real number $q$, is already clear from the peculiarity of the expression $V$ mentioned at the beginning. We can also show it \emph{a posteriori} by showing that $\EISleg{f(\alpha)}{q}$ in fact remains quite unchanged when $e(\alpha)\, f(\alpha)$ is substituted for $f(\alpha)$, provided only that this product $e(\alpha)\, f(\alpha)$ does not cease to be primary. For that it is enough to show that for a primary unit $e(\alpha)$ we always have $\EISleg{e(\alpha)}{q} = 1$, and this follows immediately from Kummer's observation that $e(\alpha) = e(\alpha^{-1})$. For this gives $\EISleg{e(\alpha)}{q} = \EISleg{e(\alpha^{-1})}{q} = \EISleg{e(\alpha)}{q}^{-1}$, \Pg{B1850:195} hence $\EISleg{e(\alpha)}{q}^2 = 1$, and on raising to the power $\frac{1}{2}(\lambda + 1)$ we get $\EISleg{e(\alpha)}{q}^{\lambda+1} = \EISleg{e(\alpha)}{q} = 1$.

Thinking of related theories (the division of the lemniscate, for example), where the usual principles may not suffice and we might have to look for new ones, I will add that if the reciprocity formula (8) is assumed to be established, we could very well have worked back from it through the chain of deductions above to the law for the exponents $m_k$, and thus to equation (1).

\emph{B}) Now that we have dealt with the case considered so far, suppose that $f(\alpha)$ is not an actual prime factor of $p$ but only an ideal one. Formula (1) then has a merely symbolic meaning, and several essential steps that make up the preceding proof become illusory, in particular the determination of $\alpha^r$, the decomposition of $\EISleg{V}{\phi(\alpha)}$ into the product $\EISleg{f(\alpha)}{\phi(\alpha)}^{m_1} \EISleg{f(\alpha^2)}{\phi(\alpha)}^{m_2} \EISleg{f(\alpha^3)}{\phi(\alpha)}^{m_3} \EISdots{4}$, and the further reduction of that product to $\EISleg{f(\alpha)}{q^{\nu}}$. For an ideal number has meaning only as a \emph{modulus} and therefore cannot appear as a numerator in the symbol (---); for the very same reason, the final result (8) also makes no sense.

To get around these difficulties, which cannot be overcome so long as we stick to the \emph{single} prime $f(\alpha)$ with its norm $p$, I consider several ideal prime factors $f(\alpha)$, $f'(\alpha)$,\EISdots{3} at the same time. They have as their norms the ordinary primes $p$, $p'$,\EISdots{4} (which may be the same or different) of the form $\lambda\pi + 1$, and \emph{their} \emph{product} \emph{is} \emph{actual} and can stand, indeed, for any actual complex number of this kind. Multiplying several formulas like (1) together, I get an equation analogous to (1) in which the ideal number $f(\alpha)$ on the right is replaced by an actual number, even though a composite one. Starting from it, we can then carry the considerations above all the way through in just the same way. Suppose, then, that the product $f(\alpha) f'(\alpha) \EISdots{3} = F(\alpha)$ is \emph{actual} \Pg{B1850:196}, and let $x$, $x'$,\EISdots{5} be primitive roots of the respective equations $x^p = 1$, $x'^{p'} = 1$, etc. Let $g$, $g'$, etc. be primitive roots for the respective moduli $p$, $p'$ etc., related to the ideal prime factors $f(\alpha)$, $f'(\alpha)$ etc. by the congruences
\[ g^{\pi} \equiv \alpha^{-1} \;\bigl(\mathrm{mod}\,f(\alpha)\bigr), \quad g'^{\pi'} \equiv \alpha^{-1} \;\bigl(\mathrm{mod}\,f'(\alpha)\bigr), \ \mathrm{etc.}, \tag*{(9)} \]
where for short we have set $p = \lambda\pi + 1$, $p' = \lambda\pi' + 1$ etc. Then in place of (1) we have, as a consequence of it,
\begin{align*}
[(\alpha, x)\,(\alpha, x')\EISdots{3}]^{\lambda} &= \pm\, \alpha^{r}\, V\pdot\alpha^{r'} V'\EISdots{4} \tag*{(10)} \\
&= \pm\, \alpha^{R}\, F(\alpha)^{m_1}\, F(\alpha^2)^{m_2}\, F(\alpha^3)^{m_3}\EISdots{3} F(\alpha^{\lambda-1})^{m_{\lambda-1}},
\end{align*}
where the meaning of the series $(\alpha, x)$, $(\alpha, x')$,\EISdots{3} multiplied together on the left is unmistakable. Incidentally, since $F(\alpha)$ is assumed to be actual, this generalized formula makes perfect sense even without introducing ideal factors and is easy to derive directly, just as (1) is for an actual $f(\alpha)$.

Treat this equation (10) in the same way as (1) in \emph{A}), and the first thing that comes out on the left is the product of the factors $\alpha^{-\nu\,\mathrm{Ind}\,q}\pdot\alpha^{-\nu\,\mathrm{Ind}'\,q}\EISdots{3}$, where the symbol Ind in each factor refers to a different one of the primitive roots $g$, $g'$,\EISdots{3} and a different one of the moduli $p$, $p'$,\EISdots{3}. By (9), then, this product can be replaced by $\left(\EISleg{q^{\nu}}{f(\alpha)}\right)\left(\EISleg{q^{\nu}}{f'(\alpha)}\right)\EISdots{5} = \left(\EISleg{q^{\nu}}{F(\alpha)}\right)$. On the right, the power $[\pm\, \alpha^{R} \EISprod F(\alpha^{k})^{m_k}]^{\varrho}$ is to be replaced by $\left(\EISleg{\alpha^{R} \EISprod F(\alpha^{k})^{m_k}}{\phi(\alpha)}\right)$. The unit $\alpha^{R}$ is determined exactly as $\alpha^{r}$ was above, with $F(\alpha)$ in place of $f(\alpha)$, and here too it drops out if we take $F(\alpha)$ to be primary. In this way and by further transformation we get, step by step,
\begin{gather*}
\left(\EISleg{q^{\nu}}{F(\alpha)}\right) = \left(\EISleg{q}{F(\alpha)}\right)^{\nu} = \left(\EISleg{\EISprod F(\alpha^{k})^{m_k}}{\phi(\alpha)}\right) = \EISprod \left(\EISleg{F(\alpha^{k})}{\phi(\alpha)}\right)^{m_k} \\
= \EISprod \left(\EISleg{F(\alpha)}{\phi(\alpha^{m_k})}\right) = \EISprod \left(\EISleg{F(\alpha)}{\phi(\alpha^{k})}\right) = \left(\EISleg{F(\alpha)}{q^{\nu}}\right) = \left(\EISleg{F(\alpha)}{q}\right)^{\nu}, \ \text{finally}
\end{gather*}

\[ \left(\EISleg{q}{F(\alpha)}\right) = \left(\EISleg{F(\alpha)}{q}\right), \tag*{(11)} \]
provided we extend, as has often been done already, the meaning of the symbols used here to composite denominators in the way you indicated for Legendre's \Pg{B1850:197}symbols.

\emph{C}) Formula (11) thus holds when $F(\alpha)$ is actual and contains only ideal prime factors $f(\alpha)$ belonging to exponent 1. In the most general case, when $F(\alpha)$ also contains ideal prime factors belonging to higher exponents, the quickest way to the goal is to call on Kummer's observation that, for such a value of $f(\alpha)$, a product of the form $V$ always equals \emph{the} $\lambda$th \emph{power} of an actual complex number. Before using (10), we must then multiply its right side by the values of $V$ for these new ideal prime factors and its left side by the $\lambda$th powers equal to them. The rest is carried out in the same way, except that in putting the result in its final form we must note that we always have $\EISleg{q}{f(\alpha)} = 1$ if $f(\alpha)$ belongs to an exponent $> 1$. For there is then a value of $k$ other than 1 for which $f(\alpha^k) = f(\alpha)$, and for this value $\EISleg{q}{f(\alpha)} = \EISleg{q}{f(\alpha^k)} = \EISleg{q}{f(\alpha)}^{m_k}$, so $\EISleg{q}{f(\alpha)}^{m_k - 1} = 1$, where $m_k - 1$ is not divisible by $\lambda$.

Finally, multiplying several formulas like (11) for different values of $q$ gives the still more general result
\[ \EISleg{Q}{F(\alpha)} = \EISleg{F(\alpha)}{Q}, \tag*{(12)} \]
where $Q$ is an arbitrary real number (not divisible by $\lambda$) that has no common divisor with the primary complex number $F(\alpha)$.

This way of treating the problem covers every case. There is, to be sure, an even simpler way of handling the case of an ideal $f(\alpha)$: before using (1) any further, raise both sides to an exponent $h$ that makes the power $f(\alpha)^h$ actual. If the role of $f(\alpha)$ is then taken by the actual number $f(\alpha)^h$, an argument entirely analogous to the one in \emph{A}) leads to \Pg{B1850:198} the final formula $\EISleg{q}{f(\alpha)^h} = \EISleg{f(\alpha)^h}{q}$. But we must bear in mind that this last formula becomes illusory, or at least useless for the present purpose, if $h$ is divisible by $\lambda$,\footnote{In this case all we can conclude is that $\EISleg{f(\alpha)^h}{q} = \EISleg{q}{f(\alpha)}^h = 1$, so that in general, when $F(\alpha)^\lambda$ is actual but $F(\alpha)$ is only ideal, we still get $\EISleg{F(\alpha)^\lambda}{q} = 1$.} as can happen, according to Kummer, for values of $\lambda$ that divide the numerator of one of the first $\frac{1}{2}(\lambda - 3)$ Bernoulli numbers. In the opposite case, when $h$ is \emph{not divisible by} $\lambda$, we can of course introduce $\EISleg{f(\alpha)}{q}$, by means of \emph{a new definition}, as the value of the power $\EISleg{f(\alpha)^h}{q}^{m_h}$, and then we have $\EISleg{q}{f(\alpha)} = \EISleg{f(\alpha)}{q}$, as for an actual $f(\alpha)$. Here, however, this equation means nothing other than $\EISleg{q}{f(\alpha)} = \EISleg{f(\alpha)^h}{q}^{m_h}$, where as always $hm_h \equiv 1 \;(\mathrm{mod}\,\lambda)$. Since this way of proceeding includes only those complex numbers for which the least exponents that make their ideal prime factors actual numbers are not divisible by $\lambda$, the route I took above, considering several values of $f(\alpha)$ at the same time, seemed preferable to me.

Finally, as for power residues for composite exponents, the corresponding reciprocity laws between real and complex numbers can likewise be derived in full from the formulas of cyclotomy. But the theory of complex numbers formed from roots of unity whose exponents are composite is still almost wholly unexplored, so that carrying the subject all the way through, though it presents no new difficulties of principle, does call for fairly extensive preliminary investigations and is less suited to a short communication.

\Closing{Berlin, May 23, 1850. \hfill G. \emph{Eisenstein}.}

\par\Needspace{18\baselineskip}%
\Paper{E50}{}{On the comparison of ternary quadratic forms that have different determinants}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1852, pp.~350--389 (\emph{Mathematische Werke}, no.~40)}{Berlin academy, Bericht 1852}{On the comparison of ternary quadratic forms that have different determinants}%
\leavevmode \Pg{B1852:350} Mr.~\emph{Eisenstein} read a paper \emph{on the comparison of ternary quadratic forms that have different determinants.}

I. One of the most effective aids in developing the theory of homogeneous functions (forms) is undoubtedly \emph{linear transformation}, first used by Lagrange for binary quadratic forms: that is, replacing the original variables or indeterminate numbers $x$, $y$, $z\EISdots{3}$ with linear homogeneous combinations of those variables, $\alpha x + \beta y + \gamma z\EISdots{3}$, $\alpha' x + \beta' y + \gamma' z\EISdots{3}$, $\alpha'' x + \beta'' y + \gamma'' z\EISdots{3}$, and so on. This is an aid that lets us start from \Pg{B1852:351} a given form and derive infinitely many new ones or, conversely, bring infinitely many forms into a single view. Depending on the nature of the coefficients $\alpha, \beta, \EISdots{3}$ occurring in the substitution, this analytic instrument serves two mathematical disciplines at once, algebra and number theory. In algebra, where we allow completely \emph{arbitrary} values for the substitution coefficients, it opens the way to discovering and investigating those characteristic combinations of coefficients of homogeneous functions that I have called \emph{form determinants}, to distinguish them from ordinary substitution determinants, and that play the most important part in all algebraic investigations. In number theory, the algebraic relations found in this way are assumed as a necessary apparatus. Here, though, the values chosen for $\alpha, \beta, \EISdots{3}$ are of a special kind, so far always integers, and to this are tied the notions of equivalence, classification, and reduction of forms, with their further fruitful developments. And yet, especially in number theory, this principle seems not to have been worked out from every side. For example, substitutions \emph{with merely} \emph{rational} coefficients have \emph{until now} been completely neglected. Introducing them gives us a common point of view, applicable to forms of all degrees, for the very important division into \emph{genera}, whereas the usual basis for classification, by the quadratic and higher relations among the numbers that the forms can represent, has to be modified in a special way \emph{for each degree, indeed for each} number of variables. The following three theorems, with their converses, give an overview of where these different kinds of substitutions fit in the theory of homogeneous functions. The determinant formed from the substitution coefficients $\alpha, \beta, \EISdots{3}$, which we \emph{usually call simply the determinant of the substitution}, will be denoted by $k$ here and in what follows.

``If two forms or homogeneous functions can be transformed into one another by a substitution with any coefficients at all, \Pg{B1852:352} for which $k = 1$, then they belong to the same system of form determinants, and conversely.''

``Any two forms that go over into one another by a substitution with rational coefficients for which $k = 1$ belong to the same genus, and conversely.''

``Any two forms that go over into one another by a substitution with integer coefficients for which $k = 1$ belong to the same class, or are equivalent, and conversely.''

But even without changing the nature of the substitution coefficients, if we restrict ourselves, as we will do throughout what follows, to integer values, we can put the principle of linear transformation to further use, and the investigations in this paper are meant to point out how. With quadratic forms, where, as we know, each form has just a single determinant, as matters now stand linear substitutions are used only to group forms with \emph{the same} determinant into classes, while forms with \emph{different} determinants generally remain quite separate from one another. It is true that one sometimes remarks that a substitution for which $k = m$ takes a quadratic form with determinant $\Delta$ into one with determinant $m^2\Delta$, and Gauss has already looked more closely at this point;\footnote{Disq. Arithm. Art. \emph{213, 214}.} but it is precisely this observation that suggests at first sight that forms can be transformed into one another only in exceptional cases, namely when their determinants are in the ratio of squares. In contrast, I will prove in what follows that at least for \emph{three}, and in general for any \emph{odd} number of variables (indeterminate integers), a very simple procedure lets us link quadratic forms with \emph{arbitrarily different} determinants by linear transformation.

Take, for example, the sum of three squares
\[ x^2 + y^2 + z^2 = \phi, \]
\Pg{B1852:353} a positive ternary quadratic form with determinant $-1$ and at the same time the only one to which all others with the same determinant can be reduced. If we apply an integer substitution for which $k = D^2$ to this form, we arrive first, in the general case, at a ternary form with determinant $-D^4$. Now suppose we arrange the substitution so that all six coefficients of the new form are divisible by $D$. The determinant, a homogeneous function of the third order in those coefficients, then appears as the product of $D^3$ and the determinant of another form with integer coefficients. That is, the result of the substitution is $D$ times a form with determinant $-D$. We have thus related the form $\phi$ to another whose determinant $-D$ is entirely arbitrary. As is easy to see, the method depends on the determinant of the form, viewed as a function of the coefficients, being of odd order. So it can be applied for any odd number of variables, since for quadratic forms the order of the determinant is known to agree with the number of variables. In fact, with $2n + 1$ variables we need only choose the substitution so that $k = D^{n+1}$ and the new form is divisible by $D$; by making the transformation and then dividing by $D$, we go from a form with determinant $-1$ to one with determinant $-D$ or, more generally, from a form with determinant $\Delta$ to one with determinant $D\Delta$. The important questions are whether, conversely, every form with determinant $-D$ can be generated in this way from a given one with determinant $-1$, or whether certain characteristic conditions have to be met, and further which substitutions do this and how many there are. These questions, and finally some consequences of the theory that emerges from their solution, are to be the main subject of the investigations that follow, at least for three variables. Given the nature of the principles used here, a reader familiar with the subject will, by the way, have no doubt that the same principles can be used to solve similar problems with a greater \Pg{B1852:354} number of variables.

II. First I must say a few things about the \emph{composition} of linear transformations, which we will use often in what follows. If, after making a linear substitution, we replace the variables again by linear combinations of those variables, the resulting substitution, which can also be taken as a single one, is said to be \emph{composed} of the two applied in succession, and its determinant is the product of the determinants of the two components. As is well known, the composition of transformations is very like the multiplication of numbers and will also be denoted by the sign for that operation when the substitution systems themselves appear in the calculation as quantities in their own right, so to speak.\footnote{It can also be useful to introduce addition of systems: take the sum of two systems to be the one in which every coefficient is the sum of the corresponding coefficients in the given systems.} The difference is that here the order of the factors must not be interchanged. A few notions attach to the composition of substitutions with integer coefficients that are of the greatest importance for the investigations here and for all others of the same kind. Suppose that in the symbolic relation between linear substitutions with integer coefficients
\[ S \times T = U \]
(which means that the substitution $U$ comes from composing, that is, applying the two substitutions $S$ and $T$ \emph{successively}) the determinant of $T$ is equal to \emph{unity}, or in short $\mathrm{Det}\,(T) = 1$. Then I call $S$ and $U$ \emph{equivalent} substitutions. If, instead, in the same relation $\mathrm{Det}\,(S) = 1$, I call $T$ and $U$ \emph{similar} substitutions. Among all equivalent substitutions, which can be gathered into a class, there is always exactly one, as is easy to prove, whose system of coefficients takes the following form: \Pg{B1852:355}
\[ \begin{pmatrix} \alpha, & 0, & 0, & 0, \EISdots{2} \\ \alpha', & \beta', & 0, & 0, \EISdots{2} \\ \alpha'', & \beta'', & \gamma'', & 0, \EISdots{2} \\ \multicolumn{4}{c}{\EISdots{6}} \end{pmatrix}, \]
with zeros filling all the places beyond the diagonal and with the further condition that in each row the nonzero coefficients are positive and smaller than the one of them on the diagonal. I call such substitutions \emph{reduced}, and their coefficient systems \emph{reduced} systems. All the equivalent substitutions of a class can then be found from the reduced one by composing it in turn with every substitution of determinant 1. The number of classes for the same determinant $k$ is therefore equal to the number of reduced systems with that determinant, and, as is easy to see, the latter number for $n$ variables is $= \EISsum \vartheta_1 \vartheta_2^2 \vartheta_3^3 \EISdots{3} \vartheta_{n-1}^{n-1}$, if in this $n - 1$-fold summation we substitute for each of the letters $\vartheta_1, \vartheta_2, \EISdots{3} \vartheta_{n-1}$, independently of the others, all divisors of $k$. In particular, for three variables the reduced systems take the form
\[ \begin{pmatrix} \alpha, & 0, & 0 \\ \alpha', & \beta', & 0 \\ \alpha'', & \beta'', & \gamma'' \end{pmatrix} (R), \]
where $\alpha\beta'\gamma'' = k$ and $0 \leq \alpha' < \beta'$, $0 \leq \alpha'' < \gamma''$, $0 \leq \beta'' < \gamma''$, or more generally where $\alpha'$ belongs to a fixed system of residues $(\mathrm{mod}\,\beta')$, and $\alpha''$ and $\beta''$ belong to a fixed system of residues $(\mathrm{mod}\,\gamma'')$. I already drew attention to this classification and reduction of linear systems for a given determinant in 1844, at least for two variables (Crelle's Journal, vol.~28, p.~330); \emph{Hermite} in Paris has also worked on the subject. The distinction between the two relations of equivalence and similarity\footnote{The notion of similarity can also be extended to forms of arbitrary degree: a system such as $F_1, F_2, \EISdots{3} F_n$ is called similar to another system $f_1, f_2, \EISdots{3} f_n$ if the relations
\[ F_1 = \alpha f_1 + \beta f_2 + \EISdots{3}, F_2 = \alpha' f_1 + \beta' f_2 + \EISdots{3}, \ \mathrm{etc.} \]
hold, where $\alpha, \beta, \EISdots{3}$ are integer coefficients with determinant $= 1$.} may, however, \Pg{B1852:356}be brought out explicitly here for the first time. Since the distinction rests on the position that the linear substitutions of determinant 1 (substitutions that, because they come up so often, might well deserve a name of their own) can occupy in the composition, one might, to show where these notions come from, call the one relation equivalence \emph{on the right} and the other equivalence \emph{on the left}. But for now the shorter names chosen here will do for this paper, and the rest can be left to the judgment of mathematicians. I will add that either of these two relations can be reduced to the other by transposing the systems, that is, by interchanging the rows and columns of coefficients in the substitutions in question. If two systems are similar, the systems found from them by transposition are equivalent, and conversely. For this reason I also thought it unnecessary to mention the reduction of similar substitutions separately, since with this observation it follows at once from the reduction of equivalent ones.

These notions can now be applied very widely to transformations of forms. If $\Phi$ and $\Psi$ are two forms of arbitrary degree and with an arbitrary number of variables, then all the integer substitutions from $\Phi$ to $\Psi$, if there are any, can be grouped in \emph{two} ways. Let $\Omega$ be the set of all these substitutions, $S$ one of them, and $E$ a substitution with determinant 1. The substitution equivalent to $S$ given by $S \times E$ belongs to $\Omega$ if and only if $E$ is a substitution by which the form $\Psi$ goes over \emph{into itself}. Thus, by composing $S$ in turn with every substitution of $\Psi$ into itself, we get all the substitutions in $\Omega$ equivalent to this one $S$. Once the substitutions found in this way have been removed from $\Omega$, we can do the same with any one of those remaining as we did with $S$. Continuing in this way, we arrange the whole set $\Omega$ of all substitutions \Pg{B1852:357}from $\Phi$ to $\Psi$ in groups so that any two are equivalent or not according as they lie in the same group or in different groups, and so that all the substitutions in a group can be found from any one of them by composing it with all the substitutions of $\Psi$ into itself. On the other hand, we can also arrange those same substitutions so that each group contains the ones that are similar to one another. To do this we need only put together the substitutions that come from one another by composition in which a substitution of $\Phi$ into itself takes the place of the first component. The formula $E \times S$ then yields all the substitutions in $\Omega$, each distinct, when we take for $E$ every substitution of $\Phi$ into itself with determinant 1 and for $S$ a complete set of pairwise dissimilar substitutions from $\Phi$ to $\Psi$. With the first way of grouping them, incidentally, each group has one and only one corresponding reduced substitution, by which $\Phi$ can be transformed, if not into $\Psi$ itself, then into a form equivalent to it. The case where the substitutions of $\Phi$ into itself and those of $\Psi$ into itself are \emph{finite} in number is particularly remarkable. If we denote these numbers by $\delta$ and $\varepsilon$, and the number of all substitutions from $\Phi$ to $\Psi$ by $t$, then in one arrangement there are $\frac{t}{\varepsilon}$ groups of equivalent substitutions with $\varepsilon$ substitutions in each, and in the other $\frac{t}{\delta}$ groups of similar substitutions with $\delta$ substitutions in each, while the total number $t$ is a multiple of both $\varepsilon$ and $\delta$.

III. With these preliminaries in hand, I return to the main subject of this paper, already indicated above, and set about solving the following two problems:

(\emph{A}.) ``Find all \emph{inequivalent} substitutions by which $\phi = x^2 + y^2 + z^2$ can go over into $D$ times a ternary form with determinant $-D$, the form itself being left unspecified.''

(\emph{B}.) ``Given a positive ternary quadratic form $f$, find all \emph{dissimilar} substitutions by which $\phi = x^2 + y^2 + z^2$ goes over into $Df$.''

\leavevmode \Pg{B1852:358} \emph{A}. From what was said above about linear systems, the first problem can be reduced to finding all \emph{reduced} substitutions of determinant $D^2$ that transform $\phi$ into a ternary form divisible by $D$. Given the form of reduced systems in (\emph{R}.) above, the task is therefore to satisfy the congruence
\[ (\alpha x)^2 + (\alpha'x + \beta'y)^2 + (\alpha''x + \beta''y + \gamma''z)^2 \equiv 0 \;(\mathrm{mod}\,D) \]
independently of the variables $x$, $y$, $z$, by integer values of $\alpha$, $\alpha'$ and so on that meet the conditions $\alpha\beta'\gamma'' = D^2$, $0 \leq \alpha' < \beta'$, $0 \leq \alpha'' < \gamma''$, $0 \leq \beta'' < \gamma''$. Since the variable $z$ occurs only in the third square, the congruence condition first gives $\gamma''^2 \equiv \alpha''\gamma'' \equiv \beta''\Sic{323}\gamma'' \equiv 0 \;(\mathrm{mod}\,D)$ and can therefore be replaced by the simpler congruence
\[ (\alpha x)^2 + (\alpha'x + \beta'y)^2 + (\alpha''x + \beta''y)^2 \equiv 0 \;(\mathrm{mod}\,D). \]
The problem is thus always reduced to solving the three very simple congruences of the second degree
\[ \alpha^2 + \alpha'^2 + \alpha''^2 \equiv 0, \; \alpha'\beta' + \alpha''\beta'' \equiv 0, \; \beta'^2 + \beta''^2 \equiv 0 \;(\mathrm{mod}\,D). \]

In this paper I restrict the rest of the investigation to odd values of $D$ with no square divisor, and first give a complete treatment of the special case in which an odd prime $\partial$ is taken in place of $D$. In the case $D = \partial$, since $\alpha\beta'\gamma'' = \partial^2$ and $\gamma''$ must be divisible by $\partial$, the only possibilities for the coefficients $\alpha$, $\beta'$, $\gamma''$ forming the diagonal of the reduced system are the following:

1) $\alpha = 1$, $\beta' = \partial$, $\gamma'' = \partial$. On this assumption the congruences above become $1 + \alpha'^2 + \alpha''^2 \equiv 0$, $\alpha''\beta'' \equiv 0$, $\beta''^2 \equiv 0 \;(\mathrm{mod}\,\partial)$, with the restrictions imposed by the nature of reduced systems, which here amount to requiring that $\alpha'$, $\alpha''$, $\beta''$ be nonnegative and $< \partial$. The second and third congruences give $\beta'' \equiv 0$, and then, since $0 \leq \beta'' < \partial$, we have $\beta'' = 0$. The first congruence, namely $\alpha'^2 + \alpha''^2 \equiv -1 \;(\mathrm{mod}\,\partial)$, gives either $\partial + 1$ or $\partial - 1$ solution pairs $\alpha'$, $\alpha''$, according as $\partial \equiv 3$ or \Pg{B1852:359} $\equiv 1 \;(\mathrm{mod}\,4)$, and thus as many reduced systems of the form
\[ \begin{pmatrix} 1, & 0, & 0 \\ \alpha', & \partial, & 0 \\ \alpha'', & 0, & \partial \end{pmatrix} \]
that meet all the requirements of the problem.

2) $\alpha = \partial$, $\beta' = 1$, $\gamma'' = \partial$. The congruences to be satisfied here, if we omit all terms divisible by $\partial$, become $\alpha'^2 + \alpha''^2 \equiv 0$, $\alpha' + \alpha''\beta'' \equiv 0$, $1 + \beta''^2 \equiv 0$. Since $\alpha'$ must satisfy $0 \leq \alpha' < 1$, that is, must be $= 0$, the first and second become $\alpha''^2 \equiv 0$ and $\alpha''\beta'' \equiv 0$ and show that $\alpha'' \equiv 0$, so that, by the condition $0 \leq \alpha'' < \partial$, we must have $\alpha'' = 0$. Finally, the congruence $1 + \beta''^2 \equiv 0 \;(\mathrm{mod}\,\partial)$ is solvable, and thus this whole assumption is admissible, only if $\partial \equiv 1 \;(\mathrm{mod}\,4)$. For this case alone, then, we get two reduced systems of the form
\[ \begin{pmatrix} \partial, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & \beta'', & \partial \end{pmatrix}, \]
where for $\beta''$ we put the two values of $\sqrt{-1} \;(\mathrm{mod}\,\partial)$. Adding these two systems to the $\partial - 1$ found above, we have, for $\partial \equiv 1 \;(\mathrm{mod}\,4)$ as we already had for $\partial \equiv 3 \;(\mathrm{mod}\,4)$, $\partial + 1$ systems so far that meet the conditions of the problem.

3) $\alpha = 1$, $\beta' = 1$, $\gamma'' = \partial^2$. This assumption is impossible: in this case we would have to set $\alpha' = 0$, which leads to the mutually contradictory congruences $1 + \alpha''^2 \equiv 0$, $\alpha''\beta'' \equiv 0\Sic{324}$, $1 + \beta''^2 \equiv 0$. Thus for every prime $\partial$ there are in all exactly $\partial + 1$ inequivalent substitutions by which the form $\phi$, the sum of three squares, goes over into $\partial$ times a ternary form with determinant $-\partial$.

I turn now to the more general case, in which $D$ is taken to be a product of arbitrarily many distinct odd primes. The first thing to notice is that the congruence $\beta'^2 + \beta''^2 \equiv 0$, for primes of the form $4n + 3$, can be solved only if $\beta' \equiv \beta'' \equiv 0$. So $\beta'$ and $\beta''$ must both be divisible by all the prime factors of this form that $D$ \Pg{B1852:360} contains; now since we are to have $\alpha\beta'\gamma'' = D^2$, and $\gamma''$ alone already has to be divisible by $D$, $\alpha$ cannot contain a single one of these prime factors. The prime factors of the form $4n + 1$, on the other hand, are distributed between $\alpha$ and $\beta'$ in such a way that $\alpha$ contains all those that do not divide $\beta'$, and conversely. For if $p$ is any one of them not contained in $\beta'$, then the congruences
\[ \alpha^2 + \alpha'^2 + \alpha''^2 \equiv 0, \quad \alpha'\beta' + \alpha''\beta'' \equiv 0, \quad \beta'^2 + \beta''^2 \equiv 0 \;(\mathrm{mod}\,p) \]
give, on squaring both sides of the second in the form $\alpha'\beta' \equiv - \alpha''\beta''$ and then substituting for $\beta''^2$ its value $- \beta'^2$ from the third, $\alpha'^2\beta'^2 \equiv - \alpha''^2\beta'^2 \;(\mathrm{mod}\,p)$; or, since we may divide out $\beta'^2$, which by assumption does not contain the modulus, $\alpha'^2 + \alpha''^2 \equiv 0 \;(\mathrm{mod}\,p)$. So finally by the first congruence we have also $\alpha^2 \equiv 0 \;(\mathrm{mod}\,p)$ and $\alpha \equiv 0 \;(\mathrm{mod}\,p)$. Accordingly, let $Q$ denote the product of all prime factors of $D$ of the form $4n + 3$, and write the product of all those of the form $4n + 1$, in an arbitrary decomposition, as $P = P_1 P_2$, so that $D = P_1 P_2 Q$. The most general choice we can make is then $\alpha = P_1$, $\beta' = P_2 Q$, and $\gamma'' = D$, giving the reduced systems the form
\[ \begin{pmatrix} P_1, & 0, & 0 \\ \alpha', & P_2 Q, & 0 \\ \alpha'', & \beta'', & D \end{pmatrix}, \]
where $0 \leq \alpha' < P_2 Q$ and $\alpha''$ and $\beta''$ are nonnegative and $< D$. The congruence conditions on which the solution of the problem depends now split into the following six
\begin{gather*}
\text{(1)}\ \ \alpha'^2 + \alpha''^2 \equiv 0 \;(\mathrm{mod}\,P_1), \quad \text{(2)}\ \ P_1^2 + \alpha'^2 + \alpha''^2 \equiv 0 \;(\mathrm{mod}\,P_2 Q), \\
\text{(3)}\ \ P_2 Q \alpha' + \alpha''\beta'' \equiv 0 \;(\mathrm{mod}\,P_1), \quad \text{(4)}\ \ \alpha''\beta'' \equiv 0 \;(\mathrm{mod}\,P_2 Q), \\
\text{(5)}\ \ P_2^2 Q^2 + \beta''^2 \equiv 0 \;(\mathrm{mod}\,P_1), \quad \text{(6)}\ \ \beta''^2 \equiv 0 \;(\mathrm{mod}\,P_2 Q),
\end{gather*}
if we consider each of the three that hold for the modulus $D$ separately for the two moduli $P_1$ and $P_2 Q$. To satisfy (4) and (6) to begin with, it is necessary and sufficient for $\beta''$ to be a multiple of $P_2 Q$; accordingly, let \Pg{B1852:361} $\beta'' = P_2Q\pdot\lambda$, with $0 \leq \lambda < P_1$. Then (5) and (3) give, in that order,
\[ \tag*{(5$'$)} 1 + \lambda^2 \equiv 0 \;(\mathrm{mod}\,P_1), \qquad \text{(3$'$)}\quad \alpha' + \lambda\alpha'' \equiv 0 \;(\mathrm{mod}\,P_1), \]
and (1), which by (3$'$) can be written in the form $\alpha''^2(1 + \lambda^2) \equiv 0 \;(\mathrm{mod}\,P_1)$, is satisfied automatically by (5$'$). So we need only satisfy the three congruences (2), (5$'$), and (3$'$). Congruence (5$'$) gives for $\lambda$ all values of $\sqrt{-1} \;(\mathrm{mod}\,P_1)$ between the bounds 0 and $P_1$. As is well known, there are $2^{\pi_1}$ of them, where $\pi_1$ denotes the number of prime factors contained in $P_1$, and each of them can in turn be substituted for $\lambda$ in (3$'$). To find the solutions of (2), let $P_2$ be decomposed into its prime factors $= p_2\, p'_2\, p''_2 \EISdots{3}$ and let $Q = q\, q'\, q'' \EISdots{4}$. This gives, for the individual moduli $p_2, p'_2, \EISdots{3}$, respectively $p_2 - 1$, $p'_2 - 1$, \EISdots{3}, and for the individual moduli $q$, $q'$, \EISdots{4}, respectively $q + 1$, $q' + 1$, and so on, incongruent pairs of values of $\alpha'$ and $\alpha''$; then the familiar way of combining the moduli gives
\[ (p_2 - 1)\pdot(p'_2 - 1)\pdot(p''_2 - 1)\EISdots{3}\,(q + 1)\pdot(q' + 1)\pdot(q'' + 1)\EISdots{4} = \Pi \]
solutions of (2), for which $\alpha'$ and $\alpha''$ lie between the bounds 0 and $P_2Q$. But the values of $\alpha''$ have more room, since they need only lie within the wider interval from 0 to $D = P_1\pdot P_2Q$. We can use this leeway to satisfy (3$'$) at the same time by choosing from the terms of the arithmetic progression
\[ \alpha'', \quad \alpha'' + P_2Q, \quad \alpha'' + 2P_2Q, \EISdots{3}, \alpha'' + (P_1 - 1)\,P_2Q \]
the one that works as the value of $\alpha''$. This is always possible, since $\lambda$ is relatively prime to the modulus $P_1$. In this way, for each of the $2^{\pi_1}$ values of $\lambda$ from (5$'$) between 0 and $P_1$, and for each of the $\Pi$ solutions $\alpha'$, $\alpha''$ of (2) between 0 and $P_2Q$ to be combined with it, we find one and only one value of $\alpha''$ from (3$'$) between 0 and $D$. Consequently, in all we get $2^{\pi_1}\Pi$ sets of values of $\alpha'$, $\alpha''$, and $\beta'' = P_2Q\pdot\lambda$ that satisfy all the conditions at once. So there are just as many reduced systems of the above form that correspond to a \emph{particular} decomposition \Pg{B1852:362} $P_1\pdot P_2$ of the product $P$ of the prime factors $4n + 1$ contained in $D = PQ$. Finally, to sum all these numbers for the individual decompositions of $P = P_1\,P_2$, put the expression $2^{\pi_1}\Pi$ just found in the form
\[ 2^{\pi}\pdot(q + 1)\pdot(q' + 1)\pdot(q'' + 1)\EISdots{3}\times\frac{1}{2}(p_2 - 1)\pdot\frac{1}{2}(p'_2 - 1)\pdot\frac{1}{2}(p''_2\Sic{325} - 1)\EISdots{3}, \]
where $\pi$ denotes the number of all prime factors of $P$ and the first factor
\[ 2^{\pi}\pdot(q + 1)\pdot(q' + 1)\pdot(q'' + 1)\EISdots{3} \]
involves nothing that depends on the particular decomposition. We need therefore sum only the second factor
\[ \frac{1}{2}(p_2 - 1)\pdot\frac{1}{2}(p'_2 - 1)\pdot\frac{1}{2}(p''_2 - 1)\EISdots{3}. \]
Write $P = p\,p'p''\EISdots{3}$ and $p = 2g + 1$, $p' = 2g' + 1$, $p'' = 2g'' + 1$, and so on. The factors of the product just written are then nothing but some combination of the numbers $g, g', g''$, \EISdots{3}, and the sum of all the products corresponding to the different decompositions of $P = P_1\,P_2$ is nothing but the expansion of the expression
\[ (1 + g)\pdot(1 + g')\pdot(1 + g'')\EISdots{3}, \]
which, since $g = \frac{1}{2}(p - 1)$, $g' = \frac{1}{2}(p' - 1)$, $g'' = \frac{1}{2}(p'' - 1)$, and so on, takes the value
\begin{gather*}
\frac{1}{2}(p + 1)\pdot\frac{1}{2}(p' + 1)\pdot\frac{1}{2}(p'' + 1)\EISdots{3}, \quad \mathrm{or} \\
\frac{1}{2^{\pi}}\pdot(p + 1)\pdot(p' + 1)\pdot(p'' + 1)\EISdots{3}.
\end{gather*}
Thus the very simple result for the total number of all reduced systems, and hence of all inequivalent substitutions by which the form $\phi$ goes over into $D$ times a ternary form left unspecified, with determinant $-D$, is
\[ (p + 1)\pdot(p' + 1)\EISdots{3}(q + 1)\pdot(q' + 1)\EISdots{3}. \]
In this expression all the prime factors of $D$ enter in the same way, regardless of their relation to modulus 4. So if, without making that distinction, we \Pg{B1852:363} denote the prime factors of $D$ by $\partial$, $\partial'$, $\partial''$, \EISdots{3}, so that we set $D = \partial\,\partial'\,\partial''\EISdots{3}$, the expression comes to the product
\[
(\partial + 1)\pdot(\partial' + 1)\pdot(\partial'' + 1)\EISdots{3},
\]
which, incidentally, agrees with the sum of all the divisors of $D$.

All the reduced substitutions found in this way, which can now also be composed with arbitrary substitutions of determinant 1, give forms of determinant $-D$. But \emph{which} of them, and \emph{how many}, lead to a \emph{given} form or class of determinant $-D$ can be decided only by dealing with the second of the two problems posed above.

$B$. The easiest way to solve this second problem is to reduce it to another, concerning the form \emph{adjoint} to the given one (\emph{forma adjuncta}). Let $a$, $a'$, $a''$, $b$, $b'$, $b''$ be the coefficients of the given positive ternary form $f$, with determinant
\[
-D = ab^2 + a'b'^2 + a''b''^2 - aa'a'' - 2b\,b'b'';
\]
let $F$ be the adjoint form of $f$, and let its coefficients be, as in Gauss,
\begin{align*}
A &= b^2 - a'a'', & A' &= b'^2 - aa'', & A'' &= b''^2 - aa' \\
B &= ab - b'b'', & B' &= a'b' - bb'', & B'' &= a''b'' - bb'.
\end{align*}
Now it follows from the relations Gauss developed in Art. 268 of the \emph{Disq. Arithm.} that transposing any substitution of determinant $k = D^2$ that transforms $\phi$ into $Df$ gives a substitution under which the adjoint form of $Df$, namely $D^2F$, goes over into $-k^2\phi = -D^4\phi$, and hence $F$ itself goes over into $-D^2\phi$. The converse holds as well, and, as noted above, the substitutions we get by transposition are similar or dissimilar according as those they come from are equivalent or not. So clearly, to find all the \emph{dissimilar} substitutions from $\phi$ to $Df$, as the second problem requires, it is enough to look for all the \emph{inequivalent} ones from $F$ to $-D^2\phi$, or, since all forms of determinant $-1$ are equivalent \Pg{B1852:364}to the single form $\phi$, for all the \emph{reduced} substitutions by which $F$ goes over into $-D^2$ times any unspecified form of determinant $-1$. That is, we seek all the \emph{reduced} substitutions of determinant $D^2$ that transform $F$ into $D^2$ times any other form, or, in short, that make $F \equiv 0 \;(\mathrm{mod}\,D^2)$ hold. This reduces the second problem to one entirely analogous to the first, which we have already solved; the only change is that here the form $\phi$ is replaced by $F$, the unspecified form of determinant $-D$ by one of determinant $-1$, and the modulus $D$ by $D^2$. Now to apply a reduced substitution to $F$, we must put the linear combinations
\[ \xi = \alpha x, \quad \eta = \alpha' x + \beta' y, \quad \zeta = \alpha'' x + \beta'' y + \gamma'' z \]
into $F$ in place of its variables $x$, $y$, $z$, assuming, just as above, that $0 \leq \alpha' < \beta'$, $0 \leq \alpha'' < \gamma''$, $0 \leq \beta'' < \gamma''$, $\alpha \beta' \gamma'' = D^2$. To simplify the discussion that follows, it is best first to put the form $f$ in such a shape that $A''$, and $a'$ as well, are relatively prime to $D$. As is well known, these two requirements, if not already met, can always be met by a simple transformation, in particular for odd values of $D$. Under this assumption we may first multiply the congruence $F \equiv 0 \;(\mathrm{mod}\,D^2)$ by $A''$ and take as the starting point for our discussion, in its place, the congruence that follows by known algebraic relations (Art. 267 of the \emph{Disq. Arithm.}):
\[ (A''\zeta + B\eta + B'\xi)^2 + D\pdot(a'\eta^2 + 2b''\xi\eta + a\xi^2) \equiv 0 \;(\mathrm{mod}\,D^2). \]
This congruence has the peculiar form $U^2 + D\pdot V \equiv 0 \;(\mathrm{mod}\,D^2)$. Since the second part of the left-hand side is divisible by $D$, it requires first that $U^2 \equiv 0 \;(\mathrm{mod}\,D)$ and, if we again consider only values of $D$ \emph{without a square divisor}, that $U$ itself be $\equiv 0 \;(\mathrm{mod}\,D)$;\footnote{This inference refers to a theory in which, instead of integers, one considers linear combinations of the variables $x, y, \EISdots{4}$ with integer coefficients, a theory entirely analogous to that of ordinary congruences of the first degree.} this gives $U^2 \equiv 0 \;(\mathrm{mod}\,D^2)$, $DV \equiv 0 \;(\mathrm{mod}\,D^2)$ \Pg{B1852:365} and $V \equiv 0 \;(\mathrm{mod}\,D)$. So we get the two separate conditions
\begin{align*}
A''\zeta &+ B\eta + B'\xi \equiv 0 \;(\mathrm{mod}\,D),\\
a'\eta^2 &+ 2b''\xi\eta + a\xi^2 \equiv 0 \;(\mathrm{mod}\,D),
\end{align*}
which are sufficient and, in the case specified, necessary as well, and which, when separated according to the variables $x$, $y$, $z$, give the following six:
\begin{gather*}
\text{(1)}\ A''\alpha'' + B\alpha' + B'\alpha \equiv 0,\quad \text{(2)}\ A''\beta'' + B\beta' \equiv 0,\quad \text{(3)}\ A''\gamma'' \equiv 0,\\
\text{(4)}\ a'\alpha'^2 + 2b''\alpha\alpha' + a\alpha^2 \equiv 0,\quad \text{(5)}\ a'\alpha'\beta' + b''\alpha\beta' \equiv 0,\quad \text{(6)}\ a'\beta'^2 \equiv 0.
\end{gather*}

From (3) it follows that $\gamma'' \equiv 0$, and from (6), since $a'$ too was assumed relatively prime to $D$, that $\beta' \equiv 0$. Since $\alpha\beta'\gamma'' = D^2$, we must therefore have $\beta' = D$, $\gamma'' = D$, and hence $\alpha = 1$; (5) is then satisfied automatically. From (2) we get $A''\beta'' \equiv 0$, and thus $\beta'' \equiv 0$, so that, since $0 \leq \beta'' < D$, we must have $\beta'' = 0$. The reduced systems therefore have the form
\[
\begin{pmatrix} 1, & 0, & 0 \\ \alpha', & D, & 0 \\ \alpha'', & 0, & D \end{pmatrix},
\]
and the only conditions still to be satisfied by $\alpha'$ and $\alpha''$ are
\[
\text{(1)}\ A''\alpha'' + B\alpha' + B' \equiv 0,\quad \text{(4)}\ a'\alpha'^2 + 2b''\alpha' + a \equiv 0 \;(\mathrm{mod}\,D).
\]
Multiplying the second by $a'$ gives
\[
(a'\alpha' + b'')^2 \equiv b''^2 - aa' = A'' \;(\mathrm{mod}\,D),
\]
which shows that $A''$ must be a \emph{quadratic residue} modulo $D$ if the problem is to have any solution at all. If this \emph{main condition}, $A''\mathrm{R}D$ in \emph{Gauss}'s notation, is met, and if $\mu$ denotes the number of prime factors dividing $D$, then there are $2^{\mu}$ values of $\sqrt{A''} \;(\mathrm{mod}\,D)$. Each gives \emph{one} value of $\alpha'$ from the linear congruence
\[
a'\alpha' + b'' \equiv \sqrt{A''} \;(\mathrm{mod}\,D),
\]
in which the coefficient $a'$ is relatively prime to $D$; finally, the linear congruence (1), in which the coefficient of the unknown $\alpha''$ is likewise relatively prime to the modulus \Pg{B1852:366}, gives one and only one corresponding value of $\alpha''$ for each of these $2^\mu$ values of $\alpha'$. In this case, then, we get $2^\mu$ reduced substitutions that make $F \equiv 0 \;(\mathrm{mod}\,D^2)$ hold, and there are just as many dissimilar substitutions that transform $\phi$ into $Df$. To find the latter, we need only apply the reduced substitutions just found to $F$, actually divide the resulting $2^\mu$ ternary forms divisible by $D^2$ by $-D^2$, and reduce the quotient forms, which have determinant $-1$, to the fundamental form $\phi = x^2 + y^2 + z^2$, using just one way for each. Finally, we compose each of those reduced substitutions with the transformation of determinant 1 that does this last step for it. The results of the composition give the \emph{inequivalent} substitutions from $F$ to $-D^2\phi$ and, if we \emph{transpose} them, the \emph{dissimilar} substitutions from $\phi$ to $Df$. If, in reducing the forms above with determinant $-1$ to the fundamental form $\phi$, we used all the transformations that do this, we would get \emph{all} the substitutions from $\phi$ to $Df$ by this route. As indicated below, though, they can be derived more easily from the dissimilar ones.

The condition indispensable to solving the problem, that $A''$ be a quadratic residue modulo $D$, entails the more general condition that every number representable\Sic{326} by $F$ must be a quadratic residue modulo $D$, or in short that $F$ is a quadratic residue modulo $D$. All forms of this kind belong to the same genus, the \emph{Genus principale}, whose individual characters, expressed in \emph{Legendre's} symbols, are as follows:
\[ \EISleg{F}{\partial} = 1,\; \EISleg{F}{\partial'} = 1,\; \EISleg{F}{\partial''} = 1, \EISdots{4}, \]
where once again, as above, $\partial$, $\partial'$, $\partial''$, \EISdots{4} denote all the $\mu$ prime factors dividing $D$.\footnote{For more on the division of ternary forms into genera, see my paper in Crelle's Journal, vol.~35, p.~126.} So the result of this investigation is that $\phi$ goes over into $D$ times each form $f$ of the \emph{Genus principale} by the \emph{same} number of dissimilar substitutions, namely $2^\mu$ \Pg{B1852:367}, while the forms of the other genera cannot be produced in this way at all.

To find \emph{all} substitutions from $\phi$ to $Df$, we can follow what was said in general in II. about transforming any two forms $\Phi$ and $\Psi$ into one another: compose the substitutions from $\phi$ to itself with the dissimilar ones already found from $\phi$ to $Df$, putting the former (those from $\phi$ to itself) first in the composition. Since there are 24 of these, as is well known (Art. 285 of the \emph{Disq. Arithm.}), if we count only those of determinant $+1$, as goes without saying throughout, we get in all $24\pdot 2^{\mu}$ substitutions from $\phi$ to $Df$, and this holds for every form $f$ of the \emph{Genus principale}. Among these substitutions, equivalent and inequivalent ones are mixed together. To sort them out, we need the substitutions from $f$ to itself. If we denote the number of the latter, which I call the transformation number of the form $f$, by $\delta$, the procedure given in II. gives groups of $\delta$ equivalent substitutions each. So we have to divide the total, $24\pdot 2^{\mu}$, by $\delta$ to get the number of \emph{inequivalent} substitutions from $\phi$ to $Df$, just as, conversely, we got that total from the number of \emph{dissimilar} substitutions by multiplying by 24, the transformation number of the form $\phi$. This result, that the number of inequivalent substitutions from $\phi$ to $Df$, and hence also the number of reduced substitutions that take $\phi$ to $D$ times any form equivalent to $f$, is given by the quotient $\frac{24\pdot 2^{\mu}}{\delta}$, sheds the clearest light on the question raised above of how many of the reduced substitutions listed in (\emph{A}.) fall to each individual class of equivalent forms $f$: they are distributed in inverse proportion to the transformation numbers of these classes, or in direct proportion to their \emph{densities}. The density of a class means the reciprocal of its transformation number; for more on how this notion arose, see the paper cited above (Crelle's Journal, vol.~35).

\leavevmode \Pg{B1852:368} \emph{C.} To draw an important consequence from this observation at once, let
\[ f,\quad f',\quad f'', \EISdots{4} \]
be all the mutually inequivalent positive ternary forms of determinant $-D$ into whose $D$-fold multiples the form $\phi$ can be transformed, that is, all the forms of the \emph{Genus principale,} and let
\[ \delta,\quad \delta',\quad \delta'', \EISdots{4} \]
be their respective transformation numbers. As these representatives of the \emph{Genus principale} we can choose the \emph{reduced} forms I computed down to determinant $-100$ in a separate little book.\footnote{\emph{Table of the reduced positive ternary quadratic forms, with the results of new investigations, etc.}, Berlin, published by Reimer, 1851.} The form $\begin{pmatrix} 1, & 1\Sic{327}, & D \\ 0, & 0, & 0 \end{pmatrix}$, by the way, occurs in the \emph{Genus principale} only when all the prime factors dividing $D$ are $\equiv 1 \;(\mathrm{mod}\,4)$. For determinant $-43$ this genus, with character $\EISleg{F}{43} = 1$, contains the following three reduced forms with their corresponding transformation numbers:
\[ \EISform{4}{1,&2,&22\\-1,&0,&0},\quad \EISform{6}{2,&2,&15\\1,&1,&1},\quad \EISform{2}{2,&3,&9\\-1,&0,&-1}, \]
whereas the other five of the same determinant,
\begin{gather*}
\EISform{8}{1,&1,&43\\0,&0,&0},\quad \EISform{2}{1,&4,&11\\-1,&0,&0},\quad \EISform{2}{2,&3,&8\\-1,&-1,&0},\quad \EISform{2}{2,&5,&5\\-1,&0,&-1}, \\
\EISform{1}{3,&4,&5\\2,&1,&1},
\end{gather*}
belong to the other genus, with character $\EISleg{F}{43} = -1$. The numbers of inequivalent substitutions from $\phi$ to $Df$, from $\phi$ to $Df'$, from $\phi$ to $Df''$, and so on, are now, in that order,
\[ \frac{24\pdot 2^{\mu}}{\delta},\quad \frac{24\pdot 2^{\mu}}{\delta'},\quad \frac{24\pdot 2^{\mu}}{\delta''}, \EISdots{4}. \]
\Pg{B1852:369} It follows that the number of inequivalent substitutions from $\phi$ to $D$ times any unspecified form, a number already found separately by solving the first problem (\emph{A}.), is the sum of all those quotients, and we get the remarkable relation
\begin{gather*}
\frac{24\pdot 2^{\mu}}{\delta} + \frac{24\pdot 2^{\mu}}{\delta'} + \frac{24\pdot 2^{\mu}}{\delta''} + \EISdots{4} = (\partial + 1)\;(\partial' + 1)\pdot(\partial'' + 1)\EISdots{4},\\
\mathrm{or}\qquad \EISsum \frac{1}{\delta} = \frac{1}{24\pdot 2^{\mu}}\pdot(\partial + 1)\;(\partial' + 1)\pdot(\partial'' + 1)\EISdots{4}.
\end{gather*}

This is \emph{one} of the theorems on the \emph{density} of forms belonging to a determinant or a genus, of which I have already given a whole series, though without proof, in the paper in vol.~35 of Crelle's Journal and in the separate little book I mentioned. In fact, this kind of theorem, with its proofs, had already come within my reach seven years ago, when I had been devoting my efforts without success to the apparently much more immediate problem that \emph{Dirichlet} had solved for binary forms: to find the \emph{number} of classes of inequivalent positive ternary forms of a given determinant. And so, as often happens in investigations of difficult points in number theory, my efforts did not go unrewarded even then, though I did not reach the goal I had originally set myself. But it took more unremitting work on the subject and three years of the most strenuous thought before at last, in the summer of 1848, a principle, a very simple one by the way and now applicable to all quadratic forms, gave me the solution of the problem I had started with, and gave it as a mere corollary to the theorems I mentioned, which I had found much earlier. The main idea that let me discover the connection, hidden for so long, between the formulas for the \emph{density} and those for the \emph{class number} was, briefly, to consider \emph{separately} the number of classes of ternary forms for which $\delta$ takes a given value, especially those for \Pg{B1852:370} which $\delta > 1$. If we denote the numbers of classes with transformation numbers
\[ \delta = 1,\ 2,\ 4,\ 6,\ 8,\ 12,\ 24 \]---and no other values of $\delta$ occur---by
\[ \sigma_1,\ \ \sigma_2,\ \ \sigma_4,\ \ \sigma_6,\ \ \sigma_8,\ \ \sigma_{12},\ \ \sigma_{24}, \]
in that order, then plainly the expression for the density $\EISsum\frac{1}{\delta}$ is
\[ \sigma_1 + \frac{1}{2}\sigma_2 + \frac{1}{4}\sigma_4 + \frac{1}{6}\sigma_6 + \frac{1}{8}\sigma_8 + \frac{1}{12}\sigma_{12} + \frac{1}{24}\sigma_{24}, \tag*{($\mathfrak{M}$.)} \]
and that for the total number of classes is
\[ \sigma_1 + \sigma_2 + \sigma_4 + \sigma_6 + \sigma_8 + \sigma_{12} + \sigma_{24}. \tag*{(\textit{H}.)} \]
So if we can determine \emph{all but one} of these numbers $\sigma$ \emph{a priori}, we can eliminate the one still unknown using the formula for the density and in this way determine $H$ completely. Now the values of $\sigma_4$, $\sigma_6$, and so on really can be found from the way the determinant is built up from its factors, while $\sigma_2$ depends on the number of classes of positive \emph{binary} quadratic forms belonging to the determinants $-2D$, $-D$, and all the divisors of $2D$ taken negatively. When it is a question of a particular genus of ternary forms, we must admit only those binary forms with the determinants just specified that themselves belong to particular genera, whose characters can easily be derived from those of the given ternary genus. These results rest on a theorem I proved separately: every positive ternary form that admits more than one\footnote{Namely, the obvious transformation in which the variables remain entirely unchanged.} transformation into itself is equivalent to a form of the following kind:
\[ \begin{pmatrix} a, & a', & a'' \\ b, & 0, & 0 \end{pmatrix} \quad \mathrm{or} \quad \begin{pmatrix} a, & a', & a'' \\ b, & 0, & \frac{1}{2}a \end{pmatrix}. \]
These forms are characterized by the fact that, if we write the first as
\[ a x^2 + \psi \]
\Pg{B1852:371} and twice the second as
\[ \frac{1}{2}\, a\, (2x + y)^2 + \psi, \]
then in the first case $a$, and in the second $\frac{1}{2}\, a$, is a divisor of $D$, and $\psi$ is a binary form of determinant $-\frac{D}{a}$ or $-\frac{2D}{\frac{1}{2}a}$, respectively. Conversely, as we see at once, the ternary forms just written always have $\delta > 1$. The discussion to be carried out for ternary forms of this special kind is then very much like the one \emph{Gauss} undertook for binary forms to determine the number of what he calls \emph{formae ancipites} [ambiguous forms]; I will go into this discussion more closely on a later occasion. To illustrate these remarks here very briefly with an example, I choose the case where $D$ is taken to be a prime $\partial > 3$, and of the two genera that occur I consider only the \emph{Genus principale}, since it is only for this one that the value of $\mathfrak{M}$ was found above. In this case the transformation numbers $\delta = 12$ and $\delta = 24$ do not occur at all, so we must set $\sigma_{12} = \sigma_{24} = 0$ and can simply write
\begin{align*}
\mathfrak{M} &= \sigma_1 + \frac{1}{2}\sigma_2 + \frac{1}{4}\sigma_4 + \frac{1}{6}\sigma_6 + \frac{1}{8}\sigma_8\,, \\
H &= \sigma_1 + \sigma_2 + \sigma_4 + \sigma_6 + \sigma_8.
\end{align*}
On the other hand, there is always one class of forms that go over into themselves by 4 substitutions;\footnote{For $D = \partial\partial'\partial''\EISdots{3} \equiv \pm 1\,(0) \;(\mathrm{mod}\,3)$ there are $2\pdot 3^{\mu - 1} - 1\,(-2)$ such classes.} it can be specified \emph{a priori}, since it has as a representative the form $\begin{pmatrix} 1, & 2, & \frac{1}{2}(\partial + 1) \\ -1, & 0, & 0 \end{pmatrix}$, which belongs to the \emph{Genus principale} or not according as $-2$ is a quadratic residue modulo $\partial$ or not. Thus for this genus $\sigma_4 = 1$ if $\partial \equiv 1, 3 \;(\mathrm{mod}\,8)$, and $\sigma_4 = 0$ if $\partial \equiv 5, 7 \;(\mathrm{mod}\,8)$. Likewise, for every determinant that is a negative prime (and, in general, for every negative determinant without a square divisor), there is a form with transformation number $\delta = 8$, namely the form $\begin{pmatrix} 1, & 1, & \partial \\ 0, & 0, & 0 \end{pmatrix}$, which is in the \emph{Genus principale} if $\partial \equiv 1 \;(\mathrm{mod}\,4)$; whereas $\delta = 6$ occurs only for $\partial \equiv 1 \;(\mathrm{mod}\,3)$, and then only for the one form $\begin{pmatrix} 2, & 2, & \frac{1}{3}(\partial + 2) \\ 1, & 1, & 1 \end{pmatrix}$ \Pg{B1852:372}, which always belongs to the \emph{Genus principale}. The values of $\sigma_6$ and $\sigma_8$ are accordingly
\begin{gather*}
\sigma_6 = 1 \text{ or } 0, \text{ according as } \partial \equiv 1 \text{ or } 2 \;(\mathrm{mod}\,3),\\
\sigma_8 = 1 \text{ or } 0, \text{ according as } \partial \equiv 1 \text{ or } 3 \;(\mathrm{mod}\,4),
\end{gather*}
and so the three numbers $\sigma_4$, $\sigma_6$, $\sigma_8$ are completely determined once the residue of $\partial$ $(\mathrm{mod}\,24)$ is given. Finally, we find
\[
\sigma_2 = \tfrac{1}{2}\mathfrak{H},\ \tfrac{1}{2}\mathfrak{H} - 1,\ \tfrac{1}{2}\mathfrak{H} - 2 \text{ or } \tfrac{1}{2}\mathfrak{H} - 3,
\]
where $\mathfrak{H}$ is the number of classes of properly as well as improperly primitive positive binary forms $\psi$ of determinant $-\partial$ for which $\EISleg{-\psi}{\partial} = 1$, increased by the number of those of determinant $-2\partial$ for which $\EISleg{-2\psi}{\partial} = 1$, and where the four cases refer in order to
\[
\partial \equiv 23 \;(\mathrm{mod}\,24),\ \partial \equiv 7, 5, 11,\ \partial \equiv 13, 17, 19,\ \partial \equiv 1 \;(\mathrm{mod}\,24).
\]
Now if we substitute the values just found for $\sigma_2$, $\sigma_4$, and so on into $\mathfrak{M}$ and $H$, and eliminate $\sigma_1$ with the help of the formula
\[
\mathfrak{M} = \EISsum \frac{1}{\delta} = \tfrac{1}{48}(\partial + 1),
\]
which is the special case $D = \partial$ of the formula proved above, then on bringing together the results for the different residues of $\partial$ $(\mathrm{mod}\,24)$ we find
\[
H = \tfrac{1}{4}\mathfrak{H} + \tfrac{1}{48}(\partial + \theta),
\]
with the following assignments in the respective cases:
\begin{align*}
\partial &\equiv 1,\ \ 5,\ \ 7,\ 11,\ 13,\ 17,\ 19,\ 23 \;(\mathrm{mod}\,24) \text{ resp.}\\
\theta &= 47,\ 19,\ 17,\ 13,\ 35,\ 31,\ 29,\ 1.
\end{align*}
This is the number of inequivalent ternary forms of determinant $-\partial$ belonging to the \emph{Genus principale}, whose $\partial$-fold multiples can therefore be produced from the sum of three squares, as was shown above. If we want to express the value of $\mathfrak{H}$ in this formula in terms of the ordinary binary class numbers that \emph{Dirichlet} determined, the expression will differ according to the residues of $\partial$ $(\mathrm{mod}\,8)$. To do this, let $h(\partial)$ and $h'(\partial)$ denote the numbers of all positive binary classes with determinant $-\partial$ containing properly \Pg{B1852:373} and improperly primitive forms, respectively, and let $h(2\partial)$ denote the number of all positive binary classes with determinant $-2\partial$. Then for $\partial \equiv 1 \;(\mathrm{mod}\,4)$, when, as is well known, $h'(\partial) = 0$, we get
\[ \mathfrak{H} = \frac{1}{2} h(\partial) + \frac{1}{2} h(2\partial); \]
for $\partial \equiv 3 \;(\mathrm{mod}\,8)$, when, as is well known, $h'(\partial) = \frac{1}{3} h(\partial)$, we get
\[ \mathfrak{H} = h'(\partial) + \frac{1}{2} h(2\partial) = \frac{1}{3} h(\partial) + \frac{1}{2} h(2\partial); \]
and finally, for $\partial \equiv 7 \;(\mathrm{mod}\,8)$, we have simply $\mathfrak{H} = \frac{1}{2} h(2\partial)$.

IV. Just as we have now derived the ternary class number from the formula for the density above, if only in outline, so the solution of another problem can be traced back to the same formula, by considerations much more closely connected with the main subject of this paper. This problem concerns the number of representations of a number as the sum of \emph{four} squares. Although \emph{Jacobi} already drew the results on this question from the theory of elliptic functions, and the same great mathematician later clothed the principles of that theory needed for the purpose in the garb of number theory, there was still no proof that was arithmetic in its very nature, no direct method of finding the theorems in question if they were not already known.\footnote{I have recently learned by word of mouth that \emph{Dirichlet} too has such a method, but I am not yet acquainted with it.} The point of view from which the problem is treated here, as an application of the above investigations on ternary forms, seems all the more natural because the reduction to be made is entirely analogous to the one by which \emph{Gauss} reduced the representation of numbers by 3 squares to binary class numbers, and this reduction can be extended with equal success to all quadratic forms. For this reason I will be able to be briefer in some respects; at the same time I will put some of the considerations that come up here in rather more general terms than the present purpose \Pg{B1852:374} calls for, so that I can refer back to them in later work.

To begin with, we assume it is known, or follows from known principles, that every positive quaternary form of determinant $-1$ in the variables $u$, $x$, $y$, $z$ is equivalent to the simplest form of that determinant, $u^2 + x^2 + y^2 + z^2 = u^2 + \phi$. The number of substitutions of this form into itself, and hence also the number of substitutions from $u^2 + \phi$ to any form equivalent to it, is $2^3 \cdot 2 \cdot 3 \cdot 4 = 8 \cdot 24 = 192$, since in general for a sum of $n$ squares the transformation number is given by $2^{n-1} \cdot 2 \cdot 3 \cdot 4 \EISdots{3} n$. Now given any representation of the number $D$ by $u^2 + \phi$, or more generally by any arbitrary form $\Phi$ in the variables $u$, $x$, $y$, $\EISdots{4}$, we can at once transform the given form into an equivalent form $\Psi$ whose \emph{first coefficient} \emph{agrees} with $D$. We need only use a substitution of determinant 1 in which the coefficients of the \emph{first column}, that is, the coefficients of $u$ in the linear expressions to be substituted for the variables $u, x, y, \EISdots{3}$, coincide with the values of the variables in that representation. Conversely, every form $\Psi$ equivalent to the given $\Phi$ and with first coefficient $D$ gives a representation of $D$ by $\Phi$ if we take for the values of the variables the coefficients in the first column of a substitution from $\Phi$ to $\Psi$. We can therefore find all the different representations of $D$ by $\Phi$ by listing all the forms equivalent to this form with first coefficient $D$, then finding all the substitutions that produce these latter forms from $\Phi$, and selecting just one substitution for each given first column. Finally, we set the values of the variables in $\Phi$ equal to the coefficients in the first column of the substitution systems this gives us. It goes without saying that we are speaking throughout only of \emph{primitive} representations, that is, of those in which the values assigned to the variables have no factor common to them all. For as we know, representations \Pg{B1852:375} that do not meet this condition can easily be reduced to the others. For short, call any two substitutions \emph{matching} if the coefficients in the first columns of their respective substitution systems have the same values. Then, by what we have just said, the number of representations of $D$ by $\Phi$ is equal to the number of \emph{nonmatching} substitutions of determinant 1 that take $\Phi$ to forms with first coefficient $D$. All matching substitution systems $V$, that is, all those with a given first column, can be produced from one of them, $U$, by composing it in turn with all systems of the following kind:
\[
\left(\begin{array}{ccccc}
1, & \mathfrak{m}, & \mathfrak{n}, & \mathfrak{p}, & \EISdots{2} \\
0, & \alpha, & \beta, & \gamma, & \EISdots{2} \\
0, & \alpha', & \beta', & \gamma', & \EISdots{2} \\
0, & \alpha'', & \beta'', & \gamma'', & \EISdots{2} \\
\multicolumn{5}{c}{\EISdots{6}}
\end{array}\right), \tag*{(1.)}
\]
where $\mathfrak{m}$, $\mathfrak{n}$, $\mathfrak{p}$, \EISdots{3} denote arbitrary integers, and for the other coefficients left unspecified we can put any system of determinant 1; on this see my paper in Crelle's Journal, vol.~28, p.~328. Each substitution included in (1.) can in turn be seen as the composition of two substitutions: the first transforms the variables $x, y, \EISdots{3}$ by an arbitrary substitution $(S.)$ with coefficients $\alpha, \beta, \EISdots{3}$ and determinant 1, leaving $u$ unchanged, while the second, which I denote in general by $(T.)$, simply puts $u + \mathfrak{m}x + \mathfrak{n}y + \mathfrak{p}z + \EISdots{4}$ in place of $u$. The general formula for matching substitutions is accordingly
\[
V = U \times (S.) \times (T.) \quad \mathrm{or} \quad V = U \times (1.),
\]
and substitutions not included in one and the same formula of this kind do not match either. So it is important in the theory of the representation of numbers, if we want to make it easier to find the \emph{nonmatching} substitutions from $\Phi$ to one or more other \Pg{B1852:376} forms, to group together from the outset, in each case, all those forms with first coefficient $D$ that go over into one another by substitutions like those in (\emph{S}.) or (\emph{T}.), that is, like those included in (1.).

The foregoing applies to forms of any degree. As for quadratic forms in particular, all those with the same first coefficient $D$ can, after we first multiply them by $D$, be expressed as follows:
\[
\Psi = \frac{1}{D} \left((Du + \xi)^2 - F\right), \tag*{(2.)}
\]
where $\xi$ is a linear and $F$ a quadratic combination of the variables $x, y, \EISdots{3}$ with integer coefficients and \emph{without} $u$. For (2.) to give a form $\Psi$ with integer coefficients, the sufficient and necessary condition is that the congruence
\[
\xi^2 \equiv F\;(\mathrm{mod}\,D) \tag*{(3.)}
\]
be satisfied independently of the variables $x, y, \EISdots{3}$; this comes down to requiring $F$ to be a quadratic residue modulo $D$, and thus the form $F$ to belong to the genera specified by this requirement. To each such form $F$ there then correspond infinitely many forms $\Psi$, which we get by putting all the solutions of (3.), congruent as well as incongruent, in place of $\xi$ in (2), one after another. Incidentally, when we are dealing with \emph{positive} quadratic forms in $n$ variables and of determinant $-\Delta$, $F$ is a \emph{negative} form in $n - 1$ variables with determinant $-D^{n-2}\pdot\Delta$, as follows from simple algebraic relations. Now to find which of all the possible forms (2.) belong together, apply the substitutions (\emph{S}.) to (2.), that is, transform $x, y, \EISdots{3}$ into arbitrary linear combinations of these variables with integer coefficients and determinant 1, without changing $u$. Then $F$ runs through the whole series of equivalent forms in a class, and each of these forms appears exactly $\delta$ times, where $\delta$ is the transformation number belonging to the class, that is, the number of transformations of any of its forms into itself, a number that can of course vary from class to class. If, then, in forming the forms $\Psi$ with first coefficient $D$, we admit \Pg{B1852:377} into (2.) only forms $F$ belonging to \emph{different} classes, the only substitutions ($S$.) we still have to consider are those by which $F$ goes over into itself. As for the substitutions ($T$.), in which $u + \mathfrak{m}x + \mathfrak{n}y + \mathfrak{p}z + \EISdots{4}$ is put in place of $u$, their only effect, when applied to (2.)\Sic{329}, is to take $\xi$ to $\xi + D(\mathfrak{m}x + \mathfrak{n}y + \mathfrak{p}z + \EISdots{3})$, and so through the whole series of mutually \emph{congruent} values. So we can simply leave these substitutions out of the investigation by allowing as values of $\xi$ in (2.) only linear combinations of $x, y, \EISdots{3}$ whose coefficients belong to a fixed system of residues $(\mathrm{mod}\,D)$: they might, for instance, lie between $0$ and $D$, or between $-\frac{1}{2}D$ and $\frac{1}{2}D$. The question that now arises is whether the $\delta$ substitutions ($S$.) we still have to examine, by which $F$ goes over into itself and so stays unchanged while they change $\xi$, lead to essentially different forms $\Psi$, or only to forms that can in turn be transformed into one another by one of the substitutions ($T$.): in other words, whether those $\delta$ substitutions give congruent or incongruent values of $\xi$. A closer examination of this question would force us to distinguish a number of tiresome cases. Fortunately, we can get around it by taking the forms $\Psi$ in (2.) belonging to one and the same form $F$ and to incongruent values of $\xi$ \emph{as a whole}, rather than one at a time, when we consider how they arise by transforming a given form $\Phi$. For in distinguishing matching from nonmatching substitutions, which is all that matters here, it makes no difference at all whether the resulting forms are identical or not.

These considerations bring us at last to the following result for representations of the number $D$ by a positive quadratic form $\Phi$ in $n$ variables and of determinant $-\Delta$. Let
\[ F_1,\quad F_2,\quad F_3, \EISdots{4} \]
\Pg{B1852:378} be all the \emph{inequivalent} negative quadratic forms in $n - 1$ variables and of determinant $-D^{n-2}\Delta$ for which congruence (3.) can be solved when they are substituted for $F$. Let
\[ \varpi_1, \quad \varpi_2, \quad \varpi_3, \EISdots{4} \]
be the numbers of incongruent solutions $\xi$ of the respective congruences $\xi^2 \equiv F_1 \;(\mathrm{mod}\,D)$, $\xi^2 \equiv F_2 \;(\mathrm{mod}\,D)$, and so on, that, when substituted in (2.) along with the corresponding form $F$, give forms $\Psi$ in the same class as the given $\Phi$. Thus the total number of forms $\Psi$ with first coefficient $D$ that are equivalent to $\Phi$ is $\varpi_1 + \varpi_2 + \varpi_3 + \EISdots{3}$. Let
\[ \delta_1, \quad \delta_2, \quad \delta_3, \EISdots{4} \]
further be the transformation numbers of the forms $F_1$, $F_2$, $F_3$, \EISdots{3}, in that order, and finally let $\varepsilon$ be the number of transformations of $\Phi$ into itself, and hence also from $\Phi$ to any form equivalent to it. Then there are $\varpi_1\varepsilon$ substitutions from $\Phi$ to one or another of the $\varpi_1$ forms $\Psi$ arising from $F_1$; among these there are always groups of $\delta_1$ matching substitutions (with the same first column of substitution coefficients), some of which may lead to the same form and others to different forms among these $\varpi_1$ forms $\Psi$. Likewise, there are $\varpi_2\varepsilon$ substitutions from $\Phi$ to the $\varpi_2$ forms $\Psi$ arising from $F_2$, with groups of $\delta_2$ matching ones among them; $\varpi_3\varepsilon$ substitutions from $\Phi$ to the $\varpi_3$ forms $\Psi$ arising from $F_3$, in groups of $\delta_3$ matching ones; and so on. And the number of representations of $D$ by $\Phi$, in agreement with the number of nonmatching substitutions from $\Phi$ to the whole collection of $\varpi_1 + \varpi_2 + \varpi_3 + \EISdots{3}$ forms $\Psi$, is
\[ \frac{\varpi_1\varepsilon}{\delta_1} + \frac{\varpi_2\varepsilon}{\delta_2} + \frac{\varpi_3\varepsilon}{\delta_3} + \EISdots{4}. \]

To develop this theory in its full generality, it is important to consider, rather than the number of representations of $D$ by $\Phi$, the quotient we get by dividing that number by $\varepsilon$, or, in other words, the product of the number of representations \Pg{B1852:379}and the density of the class in question. This quotient, or this product, is then given by the formula
\[ \frac{\varpi_1}{\delta_1} + \frac{\varpi_2}{\delta_2} + \frac{\varpi_3}{\delta_3} + \EISdots{4}\ \mathrm{or}\ \EISsum \frac{\varpi}{\delta}. \tag*{(4.)} \]

In the case that alone concerns us here, when $n = 4$ and the given form $\Phi$ coincides with $u^2 + \phi$, $F$ is a negative ternary form of determinant $- D^2$. As follows from purely algebraic properties of the combinations of coefficients of a quaternary form, its adjoint form is a positive ternary form divisible by $D$. If we set it $= Df$, then $- D$ is the determinant of $f$, and $F$ itself in turn is the adjoint form of $f$. Further, since by congruence (3.) $F$ must be a quadratic residue modulo $D$, the form $f$ of determinant $- D$ belongs to the \emph{Genus principale.} So we are dealing here with the very same ternary forms $f$ and their adjoints $F$ that we considered in III. $A$) and $B$) above, where we showed that $Df$ can be obtained from $\phi$, and $- D^2\phi$ from $F$, by transformations of determinant $D^2$. If here too $D$ is taken to be the product of $\mu$ distinct odd primes $\partial$, $\partial'$, $\partial''$, \EISdots{4}, the number of incongruent solutions of congruence (3.) is, for each of the forms $F$, $2^{\mu}$, as follows easily from considerations like those Gauss outlined in Art. 233 of the \emph{Disq. Arithm.} Since all the quaternary forms $\Psi$ of determinant $- 1$ that come from (2.) are without exception equivalent to the one form $u^2 + \phi$, here we have
\[ \varpi_1 = \varpi_2 = \varpi_3 = \EISdots{4} = 2^{\mu}, \]
and putting these values and the value $\varepsilon = 8 \pdot 24$ into the general formula above for the number of representations gives
\[ 8 \pdot 24 \pdot 2^{\mu} \pdot \EISsum \frac{1}{\delta}\,. \]
Finally, since the sum $\EISsum \frac{1}{\delta}$ that occurs here is taken over the \emph{Genus principale} of the positive ternary forms of determinant \Pg{B1852:380}$-D$, and since the density for this very genus was expressed above in III. \emph{C}) by the formula
\[ \EISsum \frac{1}{\delta} = \frac{1}{24\pdot 2^{\mu}}\pdot(\partial + 1)\pdot(\partial' + 1)\pdot(\partial'' + 1)\EISdots{4}, \]
in the end we find
\[ 8\pdot(\partial + 1)\pdot(\partial' + 1)\pdot(\partial'' + 1)\EISdots{4} \]
for the number of representations of the number $D = \partial\partial'\partial''\EISdots{4}$ as the sum of 4 squares, to begin with for the only case worked out fully in this paper, when $D$ is assumed to have no square divisor. To deal with the remaining cases too, we also need to work out problems (\emph{A}.) and (\emph{B}.) in III. more fully. For
\[ D = \partial^{m}\partial'^{m'}\partial''^{m''}\EISdots{4} = N \]
we then find 8 times, for $D = 2N$ 24 times, and for $D = 4N$ 16 times the following expression:
\[ \partial^{m-1}(\partial + 1)\pdot\partial'^{m'-1}(\partial' + 1)\pdot\partial''^{m''-1}(\partial'' + 1)\EISdots{4}, \]
or, written differently,
\[ (\partial^{m} + \partial^{m-1})\pdot(\partial'^{m'} + \partial'^{m'-1})\pdot(\partial''^{m''} + \partial''^{m''-1})\EISdots{4}, \]
as the number of \emph{primitive} representations, that is, the number of representations by 4 squares \emph{without} a common divisor. Numbers divisible by 8 or higher powers of 2 admit no primitive representations at all.

Finally, to derive from this the number of \emph{all} representations, primitive or not, we need only add the formulas corresponding to $D$ itself and to all the numbers that result when $D$ is divided by its square divisors. For example, in the case $D = \partial^{m}$ we get
\[ \partial^{m} + \partial^{m-1},\quad \partial^{m-2} + \partial^{m-3},\quad \partial^{m-4} + \partial^{m-5},\EISdots{5} \]
as one eighth of the numbers of representations corresponding to the square divisors 1, $\partial^{2}$, $\partial^{4}$, \EISdots{4}, in that order. This is a series that ends either with $\partial + 1$ or with 1 according as $m$ is odd or even, and so in either case its sum is
\[ \partial^{m} + \partial^{m-1} + \EISdots{4} + \partial + 1 \]
\Pg{B1852:381} and agrees with the sum of all the divisors of $\partial^m$. In general, for $D = N = \partial^m \partial'^{m'} \partial''^{m''}\EISdots{4}$, we must add all the expressions that come from the product
\[ \Gamma \pdot \Gamma' \pdot \Gamma'' \EISdots{4} \]
when we put in place of $\Gamma$, one by one, all the terms of the series
\[ \partial^m + \partial^{m-1},\quad \partial^{m-2} + \partial^{m-3},\quad \partial^{m-4} + \partial^{m-5}, \EISdots{4}, \tag*{($\Gamma$.)} \]
which ends either with $\partial + 1$ or with 1; in place of $\Gamma'$, one by one, all the terms of the series
\[ \partial'^{m'} + \partial'^{m'-1},\quad \partial'^{m'-2} + \partial'^{m'-3},\quad \partial'^{m'-4} + \partial'^{m'-5}, \EISdots{4}, \tag*{($\Gamma'$.)} \]
which ends either with $\partial' + 1$ or with 1; in place of $\Gamma''$, all the terms of the series
\[ \partial''^{m''} + \partial''^{m''-1},\; \partial''^{m''-2} + \partial''^{m''-3},\; \partial''^{m''-4} + \partial''^{m''-5}, \EISdots{3}, \tag*{($\Gamma''$.)} \]
which ends with $\partial'' + 1$ or 1; and so on. Adding the products that arise by combining the series ($\Gamma$.), ($\Gamma'$.), ($\Gamma''$.) \EISdots{3} obviously gives the same result as simply combining all the terms of the series
\[ \begin{array}{llll}
\partial^m, & \partial^{m-1}, & \partial^{m-2}, \EISdots{5}, & \partial, 1 \\
\partial'^{m'}, & \partial'^{m'-1}, & \partial'^{m'-2}, \EISdots{5}, & \partial', 1 \\
\partial''^{m''}, & \partial''^{m''-1}, & \partial''^{m''-2}, \EISdots{5}, & \partial'', 1 \\
\multicolumn{4}{c}{\EISdotline}
\end{array} \]
by multiplication instead; in both cases we get the product of the sums
\[ \begin{array}{llllll}
\partial^m & + \partial^{m-1} & + \EISdots{5} & + \partial & + 1 \\
\partial'^{m'} & + \partial'^{m'-1} & + \EISdots{5} & + \partial' & + 1 \\
\partial''^{m''} & + \partial''^{m''-1} & + \EISdots{5} & + \partial'' & + 1 \\
\multicolumn{5}{c}{\EISdotline\,,}
\end{array} \]
and so once again the sum of all the divisors of the number $D$. Finally, for even numbers, note that $D = 2^{2\tau+1} \pdot N$, $2^{2\tau+2} \pdot N$ admit exactly as many representations as $D = 2N$, $4N$, respectively. $D = 2N$ is treated like $D = N$, except that all the expressions here must be multiplied by 24 instead of by 8 as there; for $D = 4N$, we must distinguish the square divisors divisible by 4 from the odd square divisors. The former give 8 times, the latter 16 times, the sum of the divisors of the number $N$. \Pg{B1852:382} So all the cases can be stated together: the number of representations of the number $D$ by any four squares is, for odd values of $D$, 8 times, and for even values 24 times, the sum of the \emph{odd} divisors of $D$. This result follows in exactly the same form from the theory of elliptic functions using the relation that expresses the fourth power of the series
\[
1 + 2q + 2q^4 + 2q^9 + 2q^{16} + \EISdots{4}
\]
as a single series, a relation that now, conversely, can itself be deduced from that result.

As presented above, the method used here to find the primitive representations of a number $D$ as the sum of 4 squares appears closely bound up with the theory of positive ternary quadratic forms. But it will not have escaped an attentive reader that, when we put together all the steps that are needed, the whole argument comes down to transforming the form $u^2 + \phi$, that is, $u^2 + x^2 + y^2 + z^2$, into $D$ times that very form. The procedure above begins by transforming the form $u^2 + \phi$ into
\[
\frac{1}{D}\left((Du + \xi)^2 - F\right); \tag*{(2.)}
\]
since in turn $F$ can be transformed into $-D^2\phi$ by the considerations in III. (\emph{B}.), composing the substitutions leads us from $u^2 + \phi$ to the form
\[
\frac{1}{D}\left((Du + \xi')^2 + D^2\phi\right).
\]
Now $\xi'$, the linear expression that comes from $\xi$, must be divisible by $D$, so a simple transformation affecting only $u$ takes this form to
\[
\frac{1}{D}\left((Du)^2 + D^2\phi\right),
\]
or, after actually dividing by $D$, to
\[
D\pdot(u^2 + \phi). \]
\Pg{B1852:383} The familiar formula of \emph{Euler} for the product of two sums of 4 squares already shows that such a transformation from $u^2 + \phi$ to $D\pdot(u^2 + \phi)$ is always possible, and that to every representation of $D$ by the sum of 4 squares there corresponds a suitable substitution, if in this formula we take the squares in one sum to be given numerical values, and only those in the other to be variable. But \emph{Euler}'s formula, seen from this new point of view, already presupposes that we know the representations of the number $D$. It shows us only how to derive from them the transformations from
\[ u^2 + x^2 + y^2 + z^2 \]
to
\[ D\pdot(u^2 + x^2 + y^2 + z^2), \]
whereas the very aim of the investigations undertaken here is to find those transformations independently of the representations and then, conversely, to derive the representations from them. That is the problem we have just solved, step by step, so to speak. A more direct solution, which I will briefly indicate here, would be first to seek all the reduced substitutions by which $u^2 + \phi$ goes over into $D$ times some quaternary form, still left unspecified, of determinant $-1$. That is, we would have to satisfy the congruence
\begin{align*}
&(\alpha u)^2 + (\alpha' u + \beta' x)^2 + (\alpha'' u + \beta'' x + \gamma'' y)^2 \\
&\qquad + (\alpha''' u + \beta''' x + \gamma''' y + \delta''' z)^2 \equiv 0 \;(\mathrm{mod}\,D)
\end{align*}
independently of the variables $u$, $x$, $y$, $z$ by values of $\alpha$, $\alpha'$, \EISdots{5} that meet the conditions
\begin{gather*}
\alpha\beta'\gamma''\delta''' = D^2, \quad 0 \leq \alpha' < \beta', \quad 0 \leq \alpha'' < \gamma'', \quad 0 \leq \beta'' < \gamma'', \\
0 \leq \alpha''' < \delta''', \quad 0 \leq \beta''' < \delta''', \quad 0 \leq \gamma''' < \delta''',
\end{gather*}
a problem analogous to the one treated in III. (\emph{A}.). We would then take the forms that arise from these reduced substitutions followed by division by $D$, forms of determinant $-1$, and reduce them by further substitutions to the form $u^2 + \phi$, to which they are all equivalent. In this way, to each of the \Pg{B1852:384} reduced substitutions there correspond $8\pdot 24$ transformations from $u^2 + \phi$ to $D\pdot(u^2 + \phi)$. But they come in groups of 24, linked by the transformations of $\phi$ into itself, that have the same first column and give only \emph{one} representation. What remains remarkable in these considerations is that the problem of transforming a sum of squares into $D$ times such a sum, and the more general problem, \emph{always} solvable with an \emph{even} number of variables, of transforming any quadratic form into $D$ times another form of the same determinant, stand in direct connection, for 4 and even for 2 variables, with purely algebraic formulas like \emph{Euler}'s, whereas for 6 variables, for instance, there seem to be no such identities for multiplication. On the other hand, some algebraists have recently discovered a relation by which the product of two sums of 8 squares can in general be expressed again as a sum of 8 squares, a result whose extension to the case where the number of squares is any power of 2 is still in question. So it seems that, depending on the number of variables, such transformations sometimes take on a purely arithmetic character, sometimes an algebraic one. But which of these two cases is the rule, and which the exception, can be settled only by further investigations of the subject.

V. Since the substitutions by which a positive ternary quadratic form can be transformed into itself play an essential part in almost all the problems treated in this paper, I add in closing two tables from which these substitutions can be copied straight off for \emph{reduced} forms, to which, as we know, all others can be reduced. I have already drawn up tables of this kind in the separate little book on ternary forms mentioned above; but I hope those appended here will be still clearer and easier to use. To make them easier to understand, let me first repeat briefly the definition of reduced forms, as it was first given by \Pg{B1852:385} \emph{Seeber} and then simplified in a few points by me:

1) The ternary form $\begin{pmatrix} a, & a', & a'' \\ +b, & +b', & +b'' \end{pmatrix}$, in which $a$, $a'$, $a''$, $b$, $b'$, $b''$ are all positive, is called \emph{reduced} if the main conditions
\[ a \leq a' \leq a'', \quad 2b \leq a', \quad 2b' \leq a, \quad 2b'' \leq a \]
hold, and if the subsidiary conditions are also satisfied:
\begin{align*}
b &\leq b', & \text{whenever }\; a &= a',\\
b' &\leq b'', & \text{whenever }\; a' &= a'',\\
b'' &\leq 2b', & \text{whenever }\; 2b &= a',\\
b'' &\leq 2b, & \text{whenever }\; 2b' &= a,\\
b' &\leq 2b, & \text{whenever }\; 2b'' &= a.
\end{align*}

2) The ternary form $\begin{pmatrix} a, & a', & a'' \\ -b, & -b', & -b'' \end{pmatrix}$, in which $a$, $a'$, $a''$ are positive and $b$, $b'$, $b''$ are nonnegative, is called \emph{reduced} if, besides the main conditions
\begin{gather*}
a \leq a' \leq a'', \quad 2b \leq a', \quad 2b' \leq a, \quad 2b'' \leq a,\\
2(b + b' + b'') \leq a + a',
\end{gather*}
the subsidiary conditions
\begin{align*}
b &\leq b', & \text{whenever }\; a &= a',\\
b' &\leq b'', & \text{whenever }\; a' &= a'',\\
b'' &= 0, & \text{whenever }\; 2b &= a',\\
b'' &= 0, & \text{whenever }\; 2b' &= a,\\
b' &= 0, & \text{whenever }\; 2b'' &= a,\\
a &\leq 2b' + b'', & \text{whenever }\; 2(b + b' + b'') &= a + a'
\end{align*}
are satisfied.

Here is how to use the tables that follow. Compare any given reduced ternary form with the groups of conditions on the left, in the first table or the second according as the coefficients of the double products of the variables, which I call the \emph{lower} coefficients here because of the way the form is written, are positive or not. Each such group of conditions gives one or more transformations, in which the three linear expressions on the right in each row are to be substituted for $x$, $y$, $z$, in that order. Go through all the groups of conditions met by the coefficients of the given form in this \Pg{B1852:386} way, and you get \emph{all} the substitutions that take the form into itself. There is, however, one qualification: if two of the lower coefficients, or all three, have the value zero, then the number of substitutions to be taken from the second table is doubled or quadrupled, respectively, by a rule that is easy to understand. If, for example, $b = b' = 0$, to the substitutions read directly from the table we must add those that arise from them by subsequently changing $x$, $y$ to $-x$, $-y$, in that order. For example, in this case to the substitution
\[ -y, \quad -x, \quad -z \]
in the table we must add the corresponding one
\[ y, \quad x, \quad -z, \]
and to the substitution
\[ -x, \quad y-x, \quad -z \]
the corresponding one
\[ x, \quad x-y, \quad -z. \]
The same sort of thing holds in the other cases. Thus if $b = b' = b'' = 0$, the substitution
\[ y, \quad z, \quad x, \]
when it occurs, must be joined by the following three:
\[ \begin{array}{rrr} -y, & z, & -x, \\ y, & -z, & -x, \\ -y, & -z, & x. \end{array} \]

What the substitutions in the first table have in common is that they all come from simple permutations and changes of sign of the variables, combined with substitutions in which the sum of two or all three variables is put in place of one of them. In the second table, on the other hand, apart from simple permutations and changes of sign, only the three differences between the three variables occur in place of one or two of the variables. That under the transformations given in the tables a \Pg{B1852:387} given form really goes over into itself, and so remains unchanged, whenever the relations between the coefficients stated before them hold, is immediately evident from the substitution itself. And in each case one can also write the form so that this is clear at a glance, without further calculation. For example, all forms satisfying the group of conditions $a = 2b' = 2b''$ can be written as follows:
\[ b'(x + y + z)^2 + b'x^2 + a'y^2 + a''z^2 + 2(b - b')yz. \]
We see at once that such a form remains unchanged if we put $x + y + z$, $-y$, $-z$ in place of $x$, $y$, $z$, in that order, because at the same time $x + y + z - y - z$, that is, $x$, takes the place of $x + y + z$. So in the expression symmetric in $s$ and $x$,
\[ b'(s^2 + x^2) + a'y^2 + a''z^2 + 2(b - b')yz, \]
all that happens is that $s$ and $x$ are interchanged and the signs of $y$ and $z$ are changed. The real difficulty is to prove rigorously that the transformations the tables give are also \emph{exhaustive}, that is, that there are no other transformations besides these that also leave a reduced form unchanged. The proof of this converse theorem will have to wait for a later occasion, since I have not yet simplified it enough to present it to the Academy now. Finally, let me refer to the excellent paper by \emph{Dirichlet} in vol.~40 of Crelle's Journal, p.~209 ff., which, though it does not deal specifically with the question before us, is well suited by its way of presenting the subject to shed light in every respect on the nature of reduced forms. (The tables appended to the paper follow overleaf.)

\par\Needspace{5\baselineskip}%
\Pg{B1852:388}%
\Keep\Heading{\emph{Table of transformations by which a reduced form $\begin{pmatrix} a, & a', & a''\\ +b, & +b', & +b'' \end{pmatrix}$ with positive lower coefficients transforms into itself when the conditions listed here are satisfied:}}

\EIStabstart\begin{adjustbox}{max width=\linewidth}\begin{tabular}{lrrr}
\EISleaders & $x,$ & $y,$ & $z.$ \\
$a = 2b' = 2b''$ \EISleaders & $s$\,\footnote{For brevity we have written the sum as $x + y + z = s$.}$,$ & $-y,$ & $-z.$ \\
$a = 2b',\ b'' = 2b$ \EISleaders & $-x-z,$ & $-y,$ & $z.$ \\
$a = 2b'',\ b' = 2b$ \EISleaders & $-x-y,$ & $y,$ & $-z.$ \\
$a' = 2b,\ b'' = 2b'$ \EISleaders & $-x,$ & $-y-z,$ & $z.$ \\
\hline
$a = a',\ b = b'$ \EISleaders & $-y,$ & $-x,$ & $-z.$ \\
$a' = a'',\ b' = b''$ \EISleaders & $-x,$ & $-z,$ & $-y.$ \\
$a = 2b' = 2b'',\ a' = a''$ \EISleaders & $-s,$ & $z,$ & $y.$ \\
$a = 2b' = 2b'' = 4b,\ a' = a''$ \EISleaders & \multicolumn{3}{l}{$\left\{\begin{array}{rrr} x+z, & -z, & y, \\ x+y, & z, & -y. \end{array}\right.$} \\
$a = a' = 2b = 2b' = 2b''$ \EISleaders & \multicolumn{3}{l}{$\left\{\begin{array}{rrr} -x, & s, & -z, \\ -s, & x, & z, \\ y, & -s, & z. \end{array}\right.$} \\
\hline
$a = a' = a'',\ b = b' = b''$ \EISleaders & \multicolumn{3}{l}{$\left\{\begin{array}{rrr} -z, & -y, & -x, \\ z, & x, & y, \\ y, & z, & x. \end{array}\right.$} \\
$a = a' = a'' = 2b = 2b' = 2b''$ \EISleaders & \multicolumn{3}{l}{$\left\{\begin{array}{rrr} -x, & -y, & s, \\ x, & -s, & y, \\ x, & z, & -s, \\ -s, & y, & x, \\ z, & y, & -s, \\ y, & x, & -s, \\ z, & -s, & x, \\ s, & -x, & -y, \\ -y, & s, & -x, \\ s, & -z, & -x, \\ -z, & -x, & s, \\ -y, & -z, & s, \\ -z, & s, & -y. \end{array}\right.$}
\end{tabular}\end{adjustbox}\EIStabend

\par\Needspace{5\baselineskip}%
\Pg{B1852:389}%
\Keep\Heading{\emph{Table of transformations by which a reduced form} $\begin{pmatrix} a, & a', & a''\\ -b, & -b', & -b'' \end{pmatrix}$\\ \emph{with nonpositive lower coefficients transforms into itself:}}

\[
\begin{array}{lrrr}
\EISleaders & x, & y, & z. \\
a = 2b',\ b'' = 0 \EISleaders & x - z, & -y, & -z. \\
a = 2b'',\ b' = 0 \EISleaders & x - y, & -y, & -z. \\
a' = 2b,\ b'' = 0 \EISleaders & -x, & y - z, & -z. \\
a = 2b' + b'',\ a' = 2b + b'' \EISleaders & z - x, & z - y, & z. \\
\hline
a = a',\ b = b' \EISleaders & -y, & -x, & -z. \\
a' = a'',\ b' = b'' \EISleaders & -x, & -z, & -y. \\
a = a' = b + b' + b'' \EISleaders & y - z, & x - z, & -z. \\
a = a' = 2b = 2b',\ b'' = 0 \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} z - y, & x, & z, \\ y, & z - x, & z. \end{array}\right.} \\
a = a' = 2b'',\ b = b' = 0 \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} -x, & y - x, & -z, \\ x - y, & x, & z, \\ -y, & x - y, & z. \end{array}\right.} \\
a' = a'' = 2b,\ b' = b'' = 0 \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} -x, & -y, & z - y, \\ x, & y - z, & y, \\ x, & -z, & y - z. \end{array}\right.} \\
a' = a'' = 2b + b',\ a = 3b' = 3b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} y - x, & y, & y - z, \\ x - y, & z - y, & -y, \\ x - z, & -z, & y - z. \end{array}\right.} \\
\hline
a = a' = a'',\ b = b' = b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} -z, & -y, & -x, \\ y, & z, & x, \\ z, & x, & y. \end{array}\right.} \\
a = a' = a'' = b + b' + b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} -x, & z - x, & y - x, \\ z - y, & -y, & x - y. \end{array}\right.} \\
a = a' = a'' = 2b + b'',\ b = b' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} x - z, & x, & x - y, \\ y, & y - z, & y - x. \end{array}\right.} \\
a = a' = a'' = b + 2b',\ b' = b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} x, & x - y, & x - z, \\ y - z, & y - x, & y, \\ z - y, & z, & z - x. \end{array}\right.} \\
a = a' = a'' = 3b = 3b' = 3b'' \EISleaders & \multicolumn{3}{r}{\left\{\begin{array}{rrr} y - x, & -x, & z - x, \\ z - x, & y - x, & -x, \\ x - y, & x - z, & x, \\ -y, & x - y, & z - y, \\ -z, & y - z, & x - z, \\ z, & z - x, & z - y. \end{array}\right.}
\end{array}
\]

\Paper{E51}{}{Inaugural address in the Berlin Academy}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1852, pp.~427--431 (\emph{Mathematische Werke}, no.~41)}{Berlin academy, Bericht 1852}{Inaugural address in the Berlin Academy}%
\leavevmode \Pg{B1852:427} Mr.~\emph{Eisenstein} then delivered the customary inaugural address:

Your vote, most graciously confirmed by His Majesty the King, has brought me too into your circle, and as its youngest member. And so, as I appear among you today for the first time in public as one of your own, I am filled with the deepest gratitude for the great honor you have thought me worthy of, young as I still am, and for the great confidence you have placed in my scientific endeavors, which are bound to gain new life and strength from the joy of knowing that I now belong to a fellowship of the most distinguished minds.

On this solemn day, when we celebrate the memory of the great mathematician \emph{Leibniz}, a day dedicated more generally to the remembrance of the past, I too feel moved to look back on my own life in science, devoted as it has been to mathematics. I feel moved in particular to remember with gratitude the men whose invigorating influence on my studies has brought within my reach a goal I might never have been able to attain with my own meager powers alone.

Early on I was drawn by the beauties of a field that differs from others not only in its subject; what sets it apart from them all is how much its methods have a character of their own, and how many of them there are. Here it is not enough to lay out the consequences of a single idea in a long chain of deductions: almost every step means overcoming new difficulties and bringing in new principles.

Not much more than fifty years ago, number theory consisted of nothing but isolated theorems. Most mathematicians scarcely knew it, and the few who pursued it did so only on occasion, though \emph{Euler} had already found in it a respite from his other occupations. Thanks to \emph{Gauss} and some of his successors, it has made such strides in \Pg{B1852:428} so short a time that it now stands second to no other mathematical discipline in depth or scope and has had a fruitful influence on many of them. A school has taken shape that counts the most outstanding mathematical talents among its followers, and I too am proud to count myself among its disciples, though I am one of the least of them.

In the preface with which the great Göttingen scholar did me the honor of introducing a collection of some of my own papers, he himself describes the distinctive charms of this branch of mathematics, whose further development has had such an immense influence, though hidden and often unrecognized, on all the mathematical thinking of our time:

``Higher arithmetic---he says---offers an inexhaustible wealth of interesting truths, truths that do not stand alone but are intimately connected and reveal ever new, even unexpected links as the science develops further. Much of what it teaches gains a further charm from this curious feature: induction readily leads us to weighty theorems whose substance can be stated simply, yet their proofs lie so deep that we reach them only after many fruitless attempts, and then usually only along laborious, artificial paths, while the simpler methods remain hidden for a long time.'' --- I believe I have sought to follow the great master in this too, by directing my research toward problems in which number theory and other branches of mathematics, especially the theory of functions and integral calculus, interlock: he himself, after all, was the first to show that such a connection was possible, by solving a problem in elementary geometry that had been considered insoluble since the time of Euclid---with the tools of arithmetic.

But it is not only from afar that such an example has shone for me. From the very beginning I have drawn fresh inspiration, time and again, from your own circle as well, and now I have the great good fortune to be able to carry on, as one of your own, the research I have begun. Sadly, this brings with it the painful thought that just before I took my place among you there should have come \Pg{B1852:429} the irreparable loss that mathematics suffered in the untimely death of the man whose merits will be praised today by a voice worthier than mine. To me, too, he was not only a model to emulate in science but also a dear friend in life, one who often used his influence to win encouraging recognition for my efforts. May it be granted to me to do at least a little toward filling the gap that such a loss has left.

Mr.~\emph{Encke}, as secretary for the mathematical section of the Class of Physics and Mathematics, replied as follows:

The honorable duty that falls to me today by virtue of my office is to welcome you, my esteemed colleague, as a new member of the Academy. It brings to mind, quite unbidden, my unforgettable teacher, Privy Councilor \emph{Gauss} of Göttingen, and does so in two ways: through your field, in particular the branch of mathematics to which you have chiefly devoted your energies, and through the personal ties that you and I both have to that great mathematician. In 1814, when Court Councilor \emph{Gauss} visited his friend Mr. von \emph{Lindenau}, then director of the Seeberg Observatory, I was there too, visiting the observatory's assistant at the time, the late Court Councilor \emph{Nicolai}, who later became director of the Mannheim Observatory. In that small and intimate circle, talk often turned to how the different sciences were related, and in particular to the relationship between pure and applied mathematics. I still remember vividly the extraordinarily strong impression that \emph{Gauss}'s fiery devotion to the theory of numbers made on me. This is the branch of pure mathematics you have made your chief concern since you first came before the public, and whose rich field you have cultivated and extended with such success. Anyone who had done what \emph{Gauss} had done for that field was bound to retain a special fondness for it. In a sense he had been the first to bring scientific order to the theory of numbers and to rework it into a coherent whole; in doing so he had also transformed it so profoundly and enriched it with new advances that we still see the book he wrote in his youth as the true foundational work \Pg{B1852:430}of higher arithmetic. That fondness led him to describe its investigations as the most abstract activity of the mind and the one that gives the clearest expression to the mathematical sense. In time, he thought, this activity would outlast the other branches of mathematics in proportion, if one may put it that way, to its freedom from illustrations that appeal to the senses and from the help they afford. To be sure, that fondness did not tempt him to set aside his outstanding gift for applications altogether, as his work on magnetism over the past twenty years so brilliantly shows. But he always lingered over the speculations that had strengthened his powers in his youth, and returned to them after such a diversion, as one might call it.

And it was this very recollection of the course of his own life that led him, although you pursued your education quite independently of any personal association with him, to take an interest in your fortunes with a warmth he could otherwise have shown only to his own pupils. From your first papers onward, no occasion, whether its connection with you was remote or direct, has passed without his thinking, with the liveliest interest, of you and of the effect that any event, even a chance occurrence quite outside science, might have on the course of your life and on your work.

In a field as specialized as yours, a number of people know the rudiments, to be sure, but very few work in it to such effect that they genuinely extend it and achieve brilliant results. The elderly master's recognition and warm regard for the younger talent, wholly impartial and prompted by no outside influence, are the surest and most honorable testimony to the intrinsic worth of your endeavors, and the testimony that speaks most favorably for you both. In that light I thought I might recall it, however little weight recommendations and appeals to authority should otherwise carry among us.

It is in pure mathematics especially that, with few exceptions, true talent tends to declare itself unmistakably at a very early age, when one is scarcely more than a \Pg{B1852:431} youth, as it did so strikingly in your case; and it is usually in the first years of manhood, too, that the creative mind can show its full power. But there is no shortage of examples, and many great mathematicians have shown that even very advanced age cannot rob inquiry of its suppleness when that suppleness springs from a person's very core. A mathematician has some reason to hope that a long span of years will let them harvest the fruit of the first seeds they themselves have sown. May the same good fortune grant you and the Academy this honorable satisfaction too, and may this day be the beginning of a long period in which, as with earlier members of the Academy in this field, the charm of variety enlivens the novelty, freshness, and thoroughness of research, and in which unremitting and steadfast attention to even the most difficult problems clears the way to their complete solution.

\par\Needspace{18\baselineskip}%
\Paper{E52}{}{On a general property of the series expansions of all algebraic functions}{}{}{Bericht über die Verhandlungen der Königlich Preußischen Akademie der Wissenschaften zu Berlin, 1852, pp.~441--443 (\emph{Mathematische Werke}, no.~42)}{Berlin academy, Bericht 1852}{On a general property of the series expansions of all algebraic functions}%
\leavevmode \Pg{B1852:441} Mr.~\emph{Eisenstein} read \emph{on a general property of the series expansions of all algebraic functions}.

If we expand the square root of $1 + x$ in an infinite series in ascending powers of $x$, say by the binomial theorem for fractional exponents, and try to put the resulting rational coefficients in \emph{lowest terms}, we notice that only powers of 2 remain in their denominators, while all the other factors of the denominator can be canceled against factors of the numerator. Also, the exponent of the power of 2 remaining in the denominator of the general term is always less than twice the exponent of $x$ (by exactly as much, incidentally, as the number of ones \Pg{B1852:442} used to write the exponent of $x$ in the binary system). So it is enough to put $4x$ in place of $x$ to clear all the denominators and turn the coefficients of the series into integers. Thinking about this special case, which has probably been known for a long time, led me to discover a remarkable property common to all algebraic functions. In any series expansion of this kind, provided only that it comes from an \emph{algebraic function}, whether given explicitly or implicitly, only a \emph{finite number of quite definite prime factors} and their powers ever occur in all the coefficients, insofar as these are rational, as necessary denominators, that is, denominators that cannot be canceled any further against factors of the numerator. These primes are at the same time the divisors of a characteristic number easily formed from the algebraic equation that the function satisfies, namely its determinant, as \emph{Gauss} calls it, corresponding to the particular value $x = 0$. As is well known, it must not vanish if a series expansion is to be possible at all. Finally, we can always put in place of $x$ such a multiple of $x$ that all the coefficients of the series become integers. Once I recognized this general property, it was not difficult to prove it by the method of undetermined coefficients and to extend it to the expansions that come from solving a system of arbitrarily many algebraic equations. The most important applications I have made of the theorems thus found are to cases where the algebraic functions are defined as integrals of differential equations, and the differential equations lend themselves to simple series expansion, while the expression in finite form, which may be very complicated, remains entirely unknown and can indeed be left completely out of the picture for this purpose. The details of these investigations may be left for a future communication. Another very simple kind of application rests on the fact that any series expansion with rational coefficients for which the conditions above \Pg{B1852:443}do not hold must certainly come from a transcendental function, that is, one that is \emph{not} algebraic. Since, for example, if we go far enough in the familiar logarithmic series
\[ \log (1 + x) = x - \frac{1}{2} x^2 + \frac{1}{3} x^3 - \EISdots{4}, \]
we come across any prime we like, however large, as the denominator of a coefficient, we conclude that the logarithm is not algebraic but an essentially transcendental function. Something similar holds for the series for $e^x$ and infinitely many others.

\Paper{E53}{}{Extract from a letter to Mr.~Charles Hermite}{By Mr.~Eisenstein.}{}{Journal de mathématiques pures et appliquées 17 (1852), pp.~473--477 (\emph{Mathematische Werke}, no.~43)}{Liouville 17 (1852)}{Extract from a letter to Mr. Charles Hermite}%
\leavevmode \Pg{L17:473} In what you tell me about ternary forms and so on, you have come extremely close to a theory I have thought up for comparing forms whose determinants are \emph{different, whatever they are}. I already dropped you a hint of it when you were in Berlin. With binary forms, rational transformations always give forms whose determinants are in the ratio of \emph{square numbers,} but you will soon see that things are quite different for ternary forms and for all forms in an odd number of indeterminates. Take, for example, the form
\[
x^2 + y^2 + z^2.
\]
If $\mathrm{D}$ is any integer, a substitution $\mathrm{S}$ of determinant $\mathrm{D}^2$ changes it, in general, into a form of determinant $\mathrm{D}^4$; but if we add the condition that all the coefficients of the transformed form be divisible by $\mathrm{D}$, we get $\mathrm{DF}$, the form $\mathrm{F}$ having the number $\mathrm{D}$ as its determinant. This form is then expressed as
\[
\mathrm{F} = \frac{1}{\mathrm{D}}\left[(\alpha x + \beta y + \gamma z)^2 + (\alpha' x + \beta' y + \gamma' z)^2 + (\alpha'' x + \beta'' y + \gamma'' z)^2\right],
\]
with the linear system
\[
\mathrm{S} = \left| \begin{array}{ccc} \alpha, & \beta, & \gamma \\ \alpha', & \beta', & \gamma' \\ \alpha'', & \beta'', & \gamma'' \end{array} \right|
\]
subject to the condition that all the coefficients of $\mathrm{F}$ be integers.

The main question now is this: which forms $\mathrm{F}$ of determinant $\mathrm{D}$ arise from the very simple form
\[
\begin{pmatrix} \frac{1}{\mathrm{D}}, & \frac{1}{\mathrm{D}}, & \frac{1}{\mathrm{D}} \\ 0, & 0, & 0 \end{pmatrix},
\]
and what are the different substitutions for each?

\leavevmode \Pg{L17:474} I find that in general all these forms $\mathrm{F}$ belong to definite genera and that, conversely, all forms of these genera have the property in question; there are very simple theorems about the number of transformations. For brevity I take $\mathrm{D} = pp'p''\EISdots{3}$ to be the product of several distinct primes, excluding 2. In this case we have the theorems that follow. Let us call two systems $\mathrm{S}$ and $\mathrm{T}$ equivalent on the right if we have a relation of the form $\mathrm{S} = \mathrm{T} \times \mathrm{E}$, and equivalent on the left if the systems are linked by a relation of the form $\mathrm{S} = \mathrm{E} \times \mathrm{T}$, where the sign $\times$ denotes composition of systems and $\mathrm{E}$ is any system of determinant 1. We must be careful to distinguish these two notions of equivalence for linear systems, that is, for substitutions or transformations; incidentally, there is something analogous for simultaneous forms of higher degrees. With that understood, I hope you will approve of the following theorems:

\textbf{1}. Every form
\[ \mathrm{F} = \begin{pmatrix} a, & a', & a'' \\ b, & b', & b'' \end{pmatrix} \]
of determinant $\mathrm{D} = pp'p''\EISdots{3}$ with integer coefficients that is derived from the form
\[ \mathrm{G} = \begin{pmatrix} \frac{1}{\mathrm{D}}, & \frac{1}{\mathrm{D}}, & \frac{1}{\mathrm{D}} \\ 0, & 0, & 0 \end{pmatrix} \]
by a transformation of determinant $\mathrm{D}^2$ has the property that one of the three numbers $b^2 - a'a''$, $b'^2 - aa''\Sic{335}$, $b''^2 - aa'$ is a quadratic residue of $\mathrm{D}$; more generally, $\Phi\mathrm{RD}$,\footnote{This is Mr.~Gauss's notation for saying that the form $\Phi$ is a quadratic residue of the number $\mathrm{D}$. \hfill \textsc{Ch.} H.} where $\Phi$ is the adjoint form of $\mathrm{F}$, namely
\[ \Phi = \begin{pmatrix} b^2 - a'a'', & b'^2 - aa'', & b''^2 - aa' \\ ab - b'b''\Sic{336}, & a'b' - bb'', & a''b'' - bb' \end{pmatrix}. \]
In other words, this form combines the characters $\Phi\mathrm{R}p$, $\Phi\mathrm{R}p'$, $\Phi\mathrm{R}p''$, \Pg{L17:475} and every number representable by $\Phi$ and relatively prime to $p$ is a quadratic residue of $p$, every number representable by $\Phi$ and relatively prime to $p'$ is a quadratic residue of $p'$, and so on. Notice that $\Phi$ is a negative form, so
\[
-\Phi = \begin{pmatrix} a'a'' - b^2, \EISdots{3} \\ \EISdots{7} \end{pmatrix}
\]
is a positive form.

\textbf{2}. This condition is necessary, but it is also \emph{sufficient}, and in the genus with the characters $\Phi\mathrm{R}p$, $\Phi\mathrm{R}p'$, $\Phi\mathrm{R}p''$, etc. (the principal genus, if you like), every form is contained in $\mathrm{G}$; so \emph{all the inequivalent forms of this genus come from the same source}.

\textbf{3}. Let $\mathrm{F}$ be any form of this genus. The total number $\mathrm{N}$ of transformations from $\mathrm{G}$ to $\mathrm{F}$ is $= 24 \cdot 2^{\mu}$, where $\mu$ is the number of prime factors $p, p', p'', \EISdots{3}$ of $\mathrm{D}$. It is very remarkable that this number $24 \cdot 2^{\mu}$ is quite independent of the particular class to which the form $\mathrm{F}$ belongs and is always the same for every class in the entire genus. The number of \emph{substitutions inequivalent on the right} comes to only $\frac{24 \cdot 2^{\mu}}{\delta}$,\footnote{In Mr.~Eisenstein's work, the quantity $\delta$ denotes the number of transformations by which a ternary quadratic form goes over into itself. \hfill \textsc{Ch. H.}} with $\delta$ referring to $\mathrm{F}$, for all these $\mathrm{N}$ transformations from $\mathrm{G}$ to $\mathrm{F}$ fall naturally into a number of groups, each containing $\delta$ substitutions equivalent on the right and derived from one another by composing with the transformations of $\mathrm{F}$ into itself, of which there are $\delta$. To get these results, I first take up the problem of finding all the classes of substitutions (or, if you like, all the reduced substitutions) of determinant $\mathrm{D}^2$ that change the adjoint form $\Phi$ of a positive definite form of determinant $\mathrm{D}$ into a form divisible by $\mathrm{D}^2$ (the quotient after division will be some form of determinant $1$ and hence equivalent to \Pg{L17:476} $x^2 + y^2 + z^2$). I find, without the slightest difficulty, that the number of these classes of substitutions that make $\Phi$ divisible by $\mathrm{D}^2$ is equal to $2^\mu$, provided the condition $\Phi\,\mathrm{R}\,\mathrm{D}$ is met; otherwise the problem has no solution. Now you will see that the number of substitutions from $\mathrm{G}$ to $\mathrm{F}$ that are inequivalent on the left is the same as the number of these classes of substitutions, that is, equal to $2^\mu$ (to see this, think of transposing the systems). Finally, this gives the total number $24\cdot 2^{\mu}$ of transformations from $\mathrm{G}$ to $\mathrm{F}$, since 24 is the number of transformations of $\mathrm{G}$ into itself that have to be composed with the $2^\mu$ substitutions already found. In these investigations we must always be careful about the order in which we compose the substitutions.

\textbf{4}. Let $\mathrm{F}, \mathrm{F}', \mathrm{F}'', \EISdots{3}$ be the complete system of inequivalent forms of determinant $\mathrm{D}$ and of the genus in question, and let $\delta, \delta', \delta'', \EISdots{3}$ be the corresponding numbers of transformations of these forms into themselves, well known in each case. From no.~3, the numbers of substitutions inequivalent on the right from $\mathrm{G}$ to $\mathrm{F}, \mathrm{F}', \mathrm{F}'', \EISdots{3}$ are $\frac{24\cdot 2^\mu}{\delta}$, $\frac{24\cdot 2^\mu}{\delta'}$, $\frac{24\cdot 2^\mu}{\delta''}$, etc., respectively, so these substitutions are distributed in proportion to the density.\footnote{This new and important notion in higher arithmetic is set out in the paper entitled \emph{New theorems of higher arithmetic}. \quad \textsc{Ch. H.}}

It follows that the total number of substitutions inequivalent on the right that change $\mathrm{G}$ into \emph{any one} of the forms $\mathrm{F}, \mathrm{F}', \mathrm{F}'', \EISdots{3}$ comes to
\[ \frac{24\cdot 2^\mu}{\delta} + \frac{24\cdot 2^\mu}{\delta'} + \frac{24\cdot 2^\mu\Sic{338}}{\delta''} + \EISdots{3} = 24\cdot 2^\mu \EISsum \frac{1}{\delta}. \]
So this is also the total number of substitutions inequivalent on the right that change the form
\[ x^2 + y^2 + z^2 \]
into a form divisible by $\mathrm{D}$.

\textbf{5}. On the other hand, we can find these substitutions in quite a different way by looking directly for all classes of \Pg{L17:477} substitutions
\[
\left| \begin{array}{ccc} \alpha, & \beta, & \gamma \\ \alpha', & \beta', & \gamma' \\ \alpha'', & \beta'', & \gamma'' \end{array} \right|
\]
(all the reduced substitutions of determinant $\mathrm{D}^2$) satisfying the congruence
\begin{gather*}
(\alpha x + \beta y + \gamma z)^2 + (\alpha' x + \beta' y + \gamma' z)^2 \\
+ (\alpha'' x + \beta'' y + \gamma'' z)^2 \equiv 0 \quad (\mathrm{mod.}\,\mathrm{D}),
\end{gather*}
which we must solve independently of $x$, $y$, $z$; I find that the number of essentially different substitutions, that is, of systems $\alpha$, $\beta$, $\gamma, \EISdots{3}$ inequivalent on the right (or reduced), is equal to
\[
(p + 1)(p' + 1)(p'' + 1)\EISdots{4}.
\]

\textbf{6}. Comparing nos.~\textbf{5} and \textbf{4}, we get this remarkable result:
\[
24 \pdot 2^{\mu} \EISsum \frac{1}{\delta} = (p + 1)(p' + 1)(p'' + 1)\EISdots{3},
\]
so
\[
\EISsum \frac{1}{\delta} = \frac{1}{24 \pdot 2^{\mu}}(p + 1)(p' + 1)(p'' + 1)\EISdots{4}.
\]

There you have the proof of one of my theorems on the quantity $\EISsum \frac{1}{\delta}$,\footnote{\emph{See} the paper cited above. Mr.~Crelle's Journal, vol.~XXXV. \textsc{Ch. H.}} at least for the genus with the characters $\Phi \mathrm{R}\, p$, $\Phi \mathrm{R}\, p'$, $\Phi \mathrm{R}\, p''$, etc.

\textbf{7}. I apply this last result to the theory of quaternary forms by proving that the number of representations of $\mathrm{D}$ by the form
\[
x^2 + y^2 + z^2 + u^2
\]
is equal to
\[
8 \pdot 24 \pdot 2^{\mu} \EISsum \frac{1}{\delta} = 8(p + 1)(p' + 1)(p'' + 1)\EISdots{3},
\]
as Mr.~Jacobi also finds from the theory of elliptic functions.

\par\Needspace{24\baselineskip}%
\Paper{E54}{14}{Extract from a letter of Dr.~Eisenstein in Berlin to Professor Richelot in Königsberg, and from a reply of Professor Richelot to Dr.~Eisenstein}{}{}{Journal für die reine und angewandte Mathematik 44 (1852), pp.~261--272}{Crelle 44 (1852)}{Extract from a letter of Dr. Eisenstein in Berlin to Professor Richelot in Königsberg, and from a reply of Professor Richelot to Dr. Eisenstein}%
\par\Needspace{5\baselineskip}%
\Pg{44:261}%
\Keep\Sec{I.}{I.}

\Closing{Berlin, November 1, 1851.}

\EISdots{4} Here is a curiosity about \emph{Abel}ian integrals of the first class. I came upon it while I was at something quite different, working on linear systems and their determinants. My line of reasoning may be of less importance for the further development of the theory of \emph{Abel}ian integrals, but it seems to me noteworthy for its great simplicity and its entirely elementary point of view.

As you know, every system of $(n+1)(n+1)$ quantities
\[ \left\{\begin{array}{llll} a_1, & b_1, & c_1, & \EISdots{4} \\ a_2, & b_2, & c_2, & \EISdots{4} \\ \multicolumn{4}{l}{\EISdots{13}} \\ a_{n+1}, & b_{n+1}, & c_{n+1}, & \EISdots{4} \end{array}\right\} \quad (\boldsymbol{S}) \]
with a nonzero determinant has a corresponding system,
\[ \left\{\begin{array}{lllll} \alpha_1, & \alpha_2, & \alpha_3, & \EISdots{4} & \alpha_{n+1} \\ \beta_1, & \beta_2, & \beta_3, & \EISdots{4} & \beta_{n+1} \\ \gamma_1, & \gamma_2, & \gamma_3, & \EISdots{4} & \gamma_{n+1} \\ \multicolumn{5}{l}{\EISdots{14}} \end{array}\right\} \quad \left(\frac{1}{\boldsymbol{S}}\right), \]
which I will call the \emph{inverse} or \emph{reciprocal} system of $(\boldsymbol{S})$. It has the property that solving the equations
\begin{align*}
a_1 u_1 + b_1 u_2 + c_1 u_3 + \EISdots{4} &= v_1, \\
a_2 u_1 + b_2 u_2 + c_2 u_3 + \EISdots{4} &= v_2, \quad \mathrm{etc.}
\end{align*}
\Pg{44:262} in reverse gives
\begin{align*}
u_1 &= \alpha_1 v_1 + \alpha_2 v_2 + \alpha_3 v_3 + \EISdots{4},\\
u_2 &= \beta_1 v_1 + \beta_2 v_2 + \beta_3 v_3 + \EISdots{4}, \ \mathrm{etc.}
\end{align*}
As you know, the following equations express how two such systems are related:
\[
a_1 \alpha_1 + a_2 \alpha_2 + a_3 \alpha_3 + \EISdots{4} + a_{n+1} \alpha_{n+1} = 1
\]
or, more briefly,
\[
\EISsum a\alpha = 1, \ \text{further} \ \EISsum a\beta = 0, \ \EISsum b\alpha = 0, \ \EISsum b\beta = 1, \ \text{etc.}
\]
That is, each sum of this kind comes out $= 1$ or $= 0$, according as the Latin letters are multiplied by \emph{corresponding} or \emph{noncorresponding} Greek letters; these relations, known as the usual properties of determinants, are the basis for everything that follows. Indeed, set
\begin{gather*}
p_\mu = a_\mu + b_\mu x \pdot \sqrt{n} + c_\mu x^2 \pdot \sqrt{\left(\frac{n(n-1)}{2}\right)} + d_\mu x^3 \pdot \sqrt{\left(\frac{n(n-1)(n-2)}{2\pdot 3}\right)} + \EISdots{4},\\
\varpi_\mu = \alpha_\mu + \beta_\mu \xi \pdot \sqrt{n} + \gamma_\mu \xi^2 \pdot \sqrt{\left(\frac{n(n-1\Sic{340})}{2}\right)} + \delta_\mu \xi^3 \pdot \sqrt{\left(\frac{n(n-1)(n-2)}{2\pdot 3}\right)} + \EISdots{4}
\end{gather*}
where $\mu$ can stand for any of the integers 1, 2, 3 up to $n + 1$, while $x$ and $\xi$ stand for any two variables whose powers in the respective functions $p$ and $\varpi$ are multiplied not only by the coefficients of the systems above but also by the square roots of the binomial coefficients belonging to the exponent $n$. If we then form the sum of products $\EISsum p\varpi$, namely $p_1 \varpi_1 + p_2 \varpi_2 + p_3 \varpi_3 + \EISdots{4} + p_{n+1} \varpi_{n+1}$, the relations above ($\EISsum a\beta = 0$, $\EISsum b\alpha = 0$, $\EISsum a\gamma = 0$, $\EISsum b\gamma = 0$, etc.) make all the terms in which the exponents of $x$ and $\xi$ are \emph{different} drop out, and the binomial coefficients give us the $n$th power of $1 + x\xi$, so $\EISsum p\varpi = (1 + x\xi)^n$. This algebraic theorem, from which the rest of my argument grew, and which really does no more than sum up the properties of determinants, can be put into words as follows:

``If you multiply the rows of a system of $(n + 1)(n + 1)$ quantities by the successive powers of $x$ (namely 1, $x$, $x^2$, $x^3$, \EISdots{3}) and by the square roots of the binomial coefficients for the exponent $n$, and likewise the columns of the inverse system by the powers of $\xi$ and by the square roots of those same binomial coefficients, and finally multiply the polynomials in $x$ thus formed from the rows of the original system by the corresponding \Pg{44:263} polynomials in $\xi$ formed from the columns of the inverse system, then the sum of these $n + 1$ products ($\EISsum f(x)\varphi(\xi)$) is a perfect power, namely the $n$th power of $1 + x\xi$.''

One could state the theorem more generally still: if we take arbitrary other quantities in place of the binomial coefficients and leave everything else unchanged, what we get is no longer a power of $1 + x\xi$, but it is still a function of the product $x\xi$ alone.

To turn now to the connection with the transformation of \emph{Abel}ian integrals, I will restrict the reasoning above to the case $n = 2$, in which the perfect power of $1 + x\xi$ we have just been talking about becomes a square. In this case, then, we have nine quantities:
\[ \left\{\begin{array}{lll} a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \\ a_3, & b_3, & c_3 \end{array}\right\} \quad \text{and nine others} \quad \left\{\begin{array}{lll} \alpha_1, & \alpha_2, & \alpha_3 \\ \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \end{array}\right\}, \]
the latter forming the inverse system of the former, so that if we set
\[ p_1 = a_1 + \sqrt{2}\pdot b_1 x + c_1 x^2, \quad p_2 = a_2 + \sqrt{2}\pdot b_2 x + c_2 x^2, \quad p_3 = a_3 + \sqrt{2}\pdot b_3 x + c_3 x^2 \]
and
\[ \varpi_1 = \alpha_1 + \sqrt{2}\pdot \beta_1 \xi + \gamma_1 \xi^2, \quad \varpi_2 = \alpha_2 + \sqrt{2}\pdot \beta_2 \xi + \gamma_2 \xi^2, \quad \varpi_3 = \alpha_3 + \sqrt{2}\pdot \beta_3 \xi + \gamma_3 \xi^2, \]
the following identity holds:
\[ p_1\varpi_1 + p_2\varpi_2 + p_3\varpi_3 = (1 + x\xi)^2. \tag*{(1.)} \]
In this equation we can take $x$ and $\xi$ to be two independent variables. I split it into two other equations by setting
\[ p_1\varpi_1 + p_2\varpi_2 = 0, \tag*{(2.)} \]
which automatically gives
\[ p_3\varpi_3 = (1 + x\xi)^2. \tag*{(3.)} \]
With that assumption, $x$ and $\xi$ are no longer independent of one another. Instead, $x$ is given as a function of $\xi$ or the other way around, and their relation is given precisely by equation (2.) or by (3.), which is only another form of (2.). Now from (2.) and (3.) we get just the conclusion that matters for the transformation of \emph{Abel}ian integrals: $\sqrt{(p_1 p_2 p_3)}$ can be expressed rationally in terms of $\sqrt{(\varpi_1\varpi_2\varpi_3)}$. For $\sqrt{(p_1\varpi_1)} = \sqrt{(-p_2\varpi_2)}$ and $\sqrt{(p_3\varpi_3)} = 1 + x\xi$, from which we easily infer
\[ \sqrt{(p_1 p_2 p_3)} = \sqrt{(-\varpi_1\varpi_2\varpi_3)}\cdot\frac{p_1(1 + x\xi)}{\varpi_2\varpi_3}. \]

\emph{Here, then, we can rationally reduce the square root of a function of degree six in $x$, namely $p_1 p_2 p_3$, to the square root of an} \Pg{44:264} \emph{analogous function $\varpi_1\varpi_2\varpi_3$ in $\xi$,} and you will know that in transforming integrals the main task, and the hardest one, is to express the algebraic irrationalities in terms of one another, while comparing the differentials then more or less takes care of itself. To make that comparison, in fact, we need only differentiate the given quadratic equation between $x$ and $\xi$, $\boldsymbol{F}(x, \xi) = 0$, which can be written in the form $p_1\varpi_1 + p_2\varpi_2 = 0$ or in the form $(1 + x\xi)^2 - p_3\varpi_3\Sic{341} = 0$, and use the resulting equation
\[ \boldsymbol{F}'(x)\partial x + \boldsymbol{F}'(\xi)\partial\xi = 0 \]
to express the differential $\partial x$ in terms of the differential $\partial\xi$. Without any further calculation you can then see that the differential expression $\frac{\partial x}{\sqrt{(p_1 p_2 p_3)}}$ can be rewritten as the product of $\frac{\partial\xi}{\sqrt{(\varpi_1\varpi_2\varpi_3)}}$ and another factor rational in both $x$ and $\xi$. And if we substitute for $x$ its two values, which are the roots of the quadratic equation $\boldsymbol{F}(x, \xi) = 0$ and are both functions of $\xi$, then the sum $\EISsum\frac{\partial x}{\sqrt{(p_1 p_2 p_3)}}$, taken over these two values of $x$, comes out $= \frac{\partial\xi}{\sqrt{(\varpi_1\varpi_2\varpi_3)}}$ multiplied by a factor rational in $\xi$ alone; after all, the symmetric rational function of the two values of $x$ that appears on the right-hand side of the equation can in turn be rewritten as a rational function of $\xi$ alone. This hint will surely be enough for you to find everything else on your own; you will also notice that the idea behind this is the same one that guided \emph{Abel} in addition and multiplication, only here it is carried over to transformation. Still, let me briefly show how I carried out the calculation itself in the simplest way.

If, as above, we set $p_1\varpi_1 + p_2\varpi_2 = \boldsymbol{F}(x, \xi)$, then we also have
\[ \boldsymbol{F}(x, \xi) = \vartheta^2 - p_3\varpi_3, \]
where from now on $\vartheta$ is to stand for the expression $1 + x\xi$. Differentiating with respect to $\xi$ gives
\[ \boldsymbol{F}'(\xi) = 2\vartheta\left(\frac{\partial\vartheta}{\partial\xi}\right) - p_3\varpi'_3, \]
and since $p_3 = \frac{\vartheta^2}{\varpi_3}$, we can write this result in the form
\[ \boldsymbol{F}'(\xi) = \frac{\vartheta}{\varpi_3}\left(2\varpi_3\left(\frac{\partial\vartheta}{\partial\xi}\right) - \vartheta\varpi'_3\right). \]
\Pg{44:265} Call the expression $-2\varpi_3\left(\frac{\partial\vartheta}{\partial\xi}\right) + \vartheta\varpi'_3 = -2x\varpi_3 + (1 + x\xi)\varpi'_3$ by the name $\varTheta$ or $\varTheta(x, \xi)$, so that we get $\boldsymbol{F}'(\xi) = -\frac{\vartheta}{\varpi_3}\varTheta$. From $\boldsymbol{F}'(x)\partial x + \boldsymbol{F}'(\xi)\partial\xi = 0$ we then get
\[
\partial x = \frac{\vartheta\pdot\varTheta}{\varpi_3\boldsymbol{F}'(x)}\cdot\partial\xi,
\]
and since $\sqrt{(p_1p_2p_3)} = \sqrt{(-\varpi_1\varpi_2\varpi_3)}\cdot\frac{p_1\vartheta}{\varpi_2\varpi_3}$, we have
\[
\frac{\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\cdot\frac{\varTheta}{\boldsymbol{F}'(x)}\cdot\frac{\varpi_2}{p_1}.
\]
Now let
\[
p_1 = (x - r)(x - s),
\]
and multiply both sides of the equation we just found by $x - s$; this gives
\[
\frac{(x - s)\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\varpi_2\cdot\frac{\varTheta}{\boldsymbol{F}'(x)(x - r)},
\]
and if we now sum over the two values of $x$ that satisfy the quadratic equation
\begin{gather*}
p_1\varpi_1 + p_2\varpi_2 = 0 \quad \mathrm{or} \\
\boldsymbol{F}(x) = 0,
\end{gather*}
we get
\[
\EISsum\frac{(x - s)\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\varpi_2\pdot\EISsum\frac{\varTheta}{\boldsymbol{F}'(x)(x - r)}.
\]

The function $\varTheta$ is of the first degree in $x$, while $\boldsymbol{F}(x)$ is of the second degree, so the theory of decomposition into partial fractions gives
\[
\EISsum\frac{\varTheta}{\boldsymbol{F}'(x)(x - r)} = \frac{\varTheta(r, \xi)}{\boldsymbol{F}(r, \xi)}.
\]
We can also write the right-hand side as $\frac{\varTheta(r, \xi)}{p_2(r)\pdot\varpi_2}$, since $p_1$, and hence the term $p_1\varpi_1$ in $\boldsymbol{F}(x, \xi) = p_1\varpi_1 + p_2\varpi_2$, vanishes at $x = r$; so, canceling $\varpi_2$ from the numerator and denominator, we finally get
\[
\EISsum\frac{(x - s)\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\varTheta(r, \xi)\pdot\partial\xi}{p_2(r)\pdot\sqrt{(-\varpi_1\varpi_2\varpi_3)}}. \tag*{(4.)}
\]

We also get a formula analogous to (4.), either by interchanging $r$ and $s$ or by much the same procedure as before:
\[
\EISsum\frac{(x - r)\partial x}{\sqrt{(p_1p_2p_3)}} = \frac{\varTheta(s, \xi)\partial\xi}{p_2(s)\pdot\sqrt{(-\varpi_1\varpi_2\varpi_3)}}. \tag*{(5.)}
\]
\Pg{44:266} Here $p_2(r)$ and $p_2(s)$ are two constants, namely the values of $p_2$ at $x = r$ and $x = s$, while, to repeat, $r$ and $s$ are the two roots of $p_1 = 0$, and in general we have set
\[ \varTheta(x, \xi) = (1 + x\xi)\varpi'_3 - 2x\varpi_3. \]

To see that formulas (4.) and (5.), which are necessary and sufficient for transforming integrals of the first kind, really do contain, on the right as well, only differentials of \emph{Abel}ian integrals of the \emph{first} kind, we must prove that the function $\varTheta$, which makes up the numerator on the right when we put $r$ in place of $x$, is of the \emph{first} degree not just in $x$ but in $\xi$ too, although it appears to be of the \emph{second} degree. The easiest way to see this is to write the product $\vartheta\pdot\varTheta$ in the form
\[ \vartheta^2\left(\frac{\partial\varpi_3}{\partial\xi}\right) - \varpi_3\left(\frac{\partial(\vartheta^2)}{\partial\xi}\right), \]
which is then not of the third degree but only of the second, since in general the highest-degree terms in an expression like $uv' - vu'$ cancel; carrying out the calculation in full gives
\[ \varTheta(x, \xi) = \beta_3\sqrt{2}\pdot(1 - x\xi) + 2\gamma_3\xi - 2\alpha_3 x. \]
We should also note the formulas
\begin{align*}
\vartheta(r, \xi)\varTheta(r, \xi) &= p_2(r)(\varpi_2\varpi'_3 - \varpi_3\varpi'_2), \quad \text{as well as} \\
\vartheta(s, \xi)\varTheta(s, \xi) &= p_2(s)(\varpi_2\varpi'_3 - \varpi_3\varpi'_2).
\end{align*}

As for the \emph{third} kind, which we can also consider on its own, since the other kinds follow from it by expansion in the parameter, I take the equation that was multiplied above, before summing over $x$, by $x - s = \frac{p_1}{x - r}$, and instead multiply it, more generally, by $\frac{p_1}{x - k}$, where $k$ is an arbitrary parameter. I then sum and get
\[ \EISsum\frac{p_1\,\partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} = \frac{\varpi_2\,\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\cdot\EISsum\frac{\varTheta}{\boldsymbol{F}'(x)(x - k)} = \frac{-\varpi_2\,\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\cdot\frac{\varTheta(k, \xi)}{\boldsymbol{F}(k,\,\xi)}, \]
by the theory of decomposition into partial fractions. Again, by the same theory, if $\overset{1}{\varkappa}$ and $\overset{2}{\varkappa}$ denote the roots of the equation
\[ \boldsymbol{F}(k, \xi) = 0 \quad \mathrm{or} \quad \boldsymbol{F}(k, \varkappa) = 0, \]
we can decompose the fraction $\frac{\varTheta(k, \xi)}{\boldsymbol{F}(k, \xi)}$ into partial fractions with denominators $\xi - \overset{1}{\varkappa}$ and $\xi - \overset{2}{\varkappa}$, which gives
\[ \EISsum\frac{p_1\,\partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} = \frac{-\varpi_2\,\partial\xi}{\sqrt{(-\varpi_1\varpi_2\varpi_3)}}\left(\frac{\varTheta(k, \overset{1}{\varkappa})}{\boldsymbol{F}'(k, \overset{1}{\varkappa})(\xi - \overset{1}{\varkappa})} + \frac{\varTheta(k, \overset{2}{\varkappa})}{\boldsymbol{F}'(k, \overset{2}{\varkappa})(\xi - \overset{2}{\varkappa})}\right). \]
\Pg{44:267} We can simplify this formula further by observing that what we proved above for corresponding values of $x$ and $\xi$ holds for $k$ and $\varkappa$ too. Thus, just as we found above that $\frac{\partial \boldsymbol{F}(x, \xi)}{\partial \xi} = -\frac{\vartheta(x, \xi)\, \varTheta(x, \xi)}{\varpi_3(\xi)}$, so $\frac{\partial \boldsymbol{F}(k, \varkappa)}{\partial \varkappa}$, which we just denoted by $\boldsymbol{F}'(k, \varkappa)$, must be $= -\frac{\vartheta(k, \varkappa)\, \varTheta(k, \varkappa)}{\varpi_3(\varkappa)}$, and so we must have
\[ \frac{\varTheta(k, \varkappa)}{\boldsymbol{F}'(k, \varkappa)} = -\frac{\varpi_3(\varkappa)}{\vartheta(k, \varkappa)} = \frac{-\varpi_3(\varkappa)}{1 + k\varkappa}. \]
Since
\[ \boldsymbol{F}(k, \varkappa) = \vartheta(k, \varkappa)^2 - p_3(k)\, \varpi_3(\varkappa) = 0, \]
we can also substitute the expression $-\frac{\varpi_3(\varkappa)}{\sqrt{(p_3(k)\, \varpi_3(\varkappa))}} = -\sqrt{\frac{\varpi_3(\varkappa)}{p_3(k)}}$. This gives us at last the elegant formula for the third kind:
\begin{gather*}
\EISsum \frac{p_1 \partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} \tag*{(6.)} \\
= \sqrt{\left(\frac{\varpi_3(\overset{1}{\varkappa})}{p_3(k)}\right)} \frac{\varpi_2 \partial \xi}{(\xi - \overset{1}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}} + \sqrt{\left(\frac{\varpi_3(\overset{2}{\varkappa})}{p_3(k)}\right)} \frac{\varpi_2 \partial \xi}{(\xi - \overset{2}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}}.
\end{gather*}

Curiously, the new parameters $\varkappa$ are related to the old one $k$ by the same equation that relates $\xi$ to $x$, just as in the familiar case of the transformation of elliptic integrals. As for the form in which I have given the third kind, with a numerator of degree two instead of the usual constant numerator, it does indeed include the first kind. Besides giving perfect symmetry on both sides, this way of writing the third kind has the further advantage that from the formula
\begin{gather*}
\sqrt{(p_3(k))}\pdot \EISsum \int \frac{p_1 \partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} \tag*{(6'.)} \\
= \sqrt{(\varpi_3(\overset{1}{\varkappa}))}\pdot \int \frac{\varpi_2 \partial \xi}{(\xi - \overset{1}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}} + \sqrt{(\varpi_3(\overset{2}{\varkappa}))}\pdot \int \frac{\varpi_2 \partial \xi}{(\xi - \overset{2}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}}
\end{gather*}
or from its equivalent
\begin{gather*}
\EISsum \int \frac{p_1 \partial x}{(x - k)\sqrt{(p_1 p_2 p_3)}} \tag*{(6''.)} \\
= \frac{\varpi_3(\overset{1}{\varkappa})}{1 + k\overset{1}{\varkappa}} \int \frac{\varpi_2 \partial \xi}{(\xi - \overset{1}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}} + \frac{\varpi_3(\overset{2}{\varkappa})}{1 + k\overset{2}{\varkappa}} \int \frac{\varpi_2 \partial \xi}{(\xi - \overset{2}{\varkappa})\sqrt{(-\varpi_1 \varpi_2 \varpi_3)}}
\end{gather*}
we can get both formulas for the first kind at once if we \Pg{44:268} choose the parameter $k$ so that $x - k$ divides $p_1$, that is, if we set $k = r$ or $k = s$; then the new parameters $\overset{1}{\varkappa}$ and $\overset{2}{\varkappa}$ automatically become the values of $\xi$ for which $\varpi_2 = 0$ holds, and I denote these by $\varrho$ and $\sigma$. This is because the equation $p_1\varpi_1 + p_2\varpi_2 = 0$, when $p_1 = 0$, reduces to $p_2\varpi_2 = 0$ or simply to $\varpi_2 = 0$; so the denominators on the right, $\xi - \overset{1}{\varkappa}$ and $\xi - \overset{2}{\varkappa}$, namely $\xi - \varrho$ and $\xi - \sigma$, both divide $\varpi_2$, and the resulting formulas
\begin{gather*}
\EISsum\int\frac{p_1\partial x}{(x - r)\sqrt{(p_1 p_2 p_3)}} = \frac{\varpi_3(\varrho)}{1 + r\varrho}\int\frac{\varpi_2\partial\xi}{(\xi - \varrho)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} + \frac{\varpi_3(\sigma)}{1 + r\sigma}\int\frac{\varpi_2\partial\xi}{(\xi - \sigma)\sqrt{(-\varpi_1\varpi_2\varpi_3)}}, \\
\EISsum\int\frac{p_1\partial x}{(x - s)\sqrt{(p_1 p_2 p_3)}} = \frac{\varpi_3(\varrho)}{1 + s\varrho}\int\frac{\varpi_2\partial\xi}{(\xi - \varrho)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} + \frac{\varpi_3(\sigma)}{1 + s\sigma}\int\frac{\varpi_2\partial\xi}{(\xi - \sigma)\sqrt{(-\varpi_1\varpi_2\varpi_3)}}
\end{gather*}
contain only integrals of the \emph{first} kind. The constant factors of the integrals can also be written as in (6'.), since of course $(1 + x\xi)^2 = p_3\varpi_3$ when $x$ takes one of the values $r$ or $s$ and $\xi$ at the same time takes one of the values $\varrho$ or $\sigma$; keeping track of the corresponding signs of the square roots, we then get
\begin{gather*}
\sqrt{(p_3(r))}\pdot\EISsum\int\frac{p_1\partial x}{(x - r)\sqrt{(p_1 p_2 p_3)}} \\
= \sqrt{(\varpi_3(\varrho))}\int\frac{\varpi_2\partial\xi}{(\xi - \varrho)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} + \sqrt{(\varpi_3(\sigma))}\int\frac{\varpi_2\partial\xi}{(\xi - \sigma)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} \quad \mathrm{and} \\
\sqrt{(p_3(s))}\pdot\EISsum\int\frac{p_1\partial x}{(x - s)\sqrt{(p_1 p_2 p_3)}} \\
= \sqrt{(\varpi_3(\varrho))}\int\frac{\varpi_2\partial\xi}{(\xi - \varrho)\sqrt{(-\varpi_1\varpi_2\varpi_3)}} - \sqrt{(\varpi_3(\sigma))}\int\frac{\varpi_2\partial\xi}{(\xi - \sigma)\sqrt{(-\varpi_1\varpi_2\varpi_3)}}.
\end{gather*}

I will pass over a few remarks about the repeated application of several such transformations, in which the function $\varpi_1\varpi_2\varpi_3$ will have to be split in different ways into a product of three factors of the second degree, and about the reciprocal transformation, in which $\xi$ is to be treated as a function of $x$.

``To put it briefly, the main result of this discussion is that \emph{Abel}ian integrals are related by algebraic transformation when one square root (in $x$) depends on the rows of coefficients of a linear system of the third order in just the same way as the other square root (in $\xi$) depends on the columns of coefficients of the reciprocal system. Specifically, if
\[
(a_1 + b_1 x\sqrt{2} + c_1\Sic{343} x^2)(a_2 + b_2 x\sqrt{2} + c_2 x^2)(a_3 + b_3 x\sqrt{2} + c_3 x^2)
\]
\Pg{44:269} is the expression under the square root in the integrals to be transformed, the square root in the transformed integral contains the function
\[ (\alpha_1 + \beta_1 \xi \sqrt{2} + \gamma_1 \xi^2)(\alpha_2 + \beta_2 \xi \sqrt{2} + \gamma_2 \xi^2)(\alpha_3 + \beta_3 \xi \sqrt{2} + \gamma_3 \xi^2), \]
where
\[ \left\{\begin{array}{ccc} a_1, & b_1, & c_1 \\ a_2, & b_2, & c_2 \\ a_3, & b_3, & c_3 \end{array}\right\} \times \left\{\begin{array}{ccc} \alpha_1, & \alpha_2, & \alpha_3 \\ \beta_1, & \beta_2, & \beta_3 \\ \gamma_1, & \gamma_2, & \gamma_3 \end{array}\right\} = \left\{\begin{array}{ccc} 1, & 0, & 0 \\ 0, & 1, & 0 \\ 0, & 0, & 1 \end{array}\right\} \]
holds. And the algebraic transformation equation in separated form is
\[ \frac{a_1 + b_1 x \sqrt{2} + c_1 x^2}{a_2 + b_2 x \sqrt{2} + c_2 x^2} + \frac{\alpha_2 + \beta_2 \xi \sqrt{2} + \gamma_2 \xi^2}{\alpha_1 + \beta_1 \xi \sqrt{2} + \gamma_1 \xi^2} = 0, \]
and the equation between the parameters is\NoteText{We can reason along much the same lines as above starting from a relation of the form $p_1\varpi_1 + p_2\varpi_2 + p_3\varpi_3 + p_4\varpi_4 = 0$ if we split it into the two relations $p_1\varpi_1 + p_2\varpi_2 = 0$ and $p_3\varpi_3 + p_4\varpi_4 = 0$; the functions $p$ are here of the third degree, but their product $p_1 p_2 p_3 p_4$ is \emph{not} the most general function of the twelfth degree, since for that relation to be possible the determinant of the 16 coefficients must vanish; the coefficients of the $\varpi$ are then the so-called \emph{minor} determinants.\\ May 1852.}
\[ \frac{a_1 + b_1 k \sqrt{2} + c_1 k^2}{a_2 + b_2 k \sqrt{2} + c_2 k^2} + \frac{\alpha_2 + \beta_2 \varkappa \sqrt{2} + \gamma_2 \varkappa^2}{\alpha_1 + \beta_1 \varkappa \sqrt{2} + \gamma_1 \varkappa^2} = 0.\text{”}\;\NoteMark \]
Hoping you will honor this letter with a kind reply, I take the liberty of signing myself, etc.

\Signed{\emph{G. Eisenstein.}}

\EISrule

\Sec{II.}{II.}

\Closing{Königsberg, November 21, 1851.}

Your kind letter of November 1 gave me great pleasure, and I was keenly interested in the derivation you gave in it. The connection between the second-order transformation equation for the \emph{Abel}ian integral of the first class and the coefficients of two reciprocal systems of linear equations is new, and that is reason enough to publish the work at once, even apart from the further development. Its analogy with \emph{Abel}'s method was familiar to me, to be sure, but in this form, with general coefficients in the substitution, I find it very interesting. As for the theorem itself, please open my old paper at page 18 \Pg{44:270} and look not only at the theorem at the bottom but also at equations 14 and 15, to see for yourself that it agrees with yours. For your product $p_1 p_2 p_3$ can, as I showed earlier, be put in the form
\[
(1 - v^2)(1 - a^2 v^2)(1 - rv)(1 - sv),
\]
and the transformation formula
\[
v^2 = \frac{\boldsymbol{U}}{\boldsymbol{V}} = \frac{m + nt + pt^2}{m_1 + n_1 t + p_1 t^2},
\]
which I use to reduce the integral
\[
\int \frac{\boldsymbol{F}_1(v^2) + v\boldsymbol{F}_2(v^2)}{\sqrt{(1 - v^2)(1 - a^2 v^2)(1 - rv)(1 - sv)}} \partial v
\]
to the sum of two similar integrals with the expression
\[
(c + dt)(e + ft)(\boldsymbol{V} - \boldsymbol{U})(\boldsymbol{V} - a^2 \boldsymbol{U})
\]
under the square root, seems to me no different from the formula
\[
\frac{1 - v^2}{1 - a^2 v^2} = \frac{\boldsymbol{V} - \boldsymbol{U}}{\boldsymbol{V} - a^2 \boldsymbol{U}},
\]
which agrees with yours.

The difficulties I had to overcome in that work concerned above all the limits and the algorithm to be used to compute the integral. So at the time I gave less attention to the underlying algebraic principle. In several papers that have not yet been published, in particular on putting into normal form those cases in which the quantities you denote by $p_1$, $p_2$, $p_3$ cannot all three be split into real linear factors, and especially in a larger paper on transforming the sum of two \emph{Abel}ian integrals of the first degree with independent limits into a similar sum, I was led to pursue the algebraic principle further, but I did not get as far as the source you found. Since getting both papers into print takes time if they are to be done properly and in full, I have not yet been able to do so.

If you have a copy of the mathematical part of your kind letter, my suggestion would be to send it at once to \emph{Crelle,} as a letter to me, for publication; that would also explain by itself why the subject is not developed further. In that case you might think it appropriate to have an extract from my reply follow in \emph{Crelle's} Journal, and for that purpose \Pg{44:271} I will add a simple observation here that would fit well there. It concerns the fundamental theorem of the elliptic transcendental function $\varTheta u$ for four arguments, or rather its derivation from \emph{Euler}'s addition theorem.

As I noted in vol.~36 of \emph{Crelle}'s Journal, the expression
\[ \frac{(1-k\,\mathrm{sin\,am}\,u_1\,\mathrm{sin\,am}\,u_2)(1+k\,\mathrm{sin\,am}\,u_3\,\mathrm{sin\,am}\,u_4)}{(1+k\,\mathrm{sin\,am}\,u_1\,\mathrm{sin\,am}\,u_2)(1-k\,\mathrm{sin\,am}\,u_3\,\mathrm{sin\,am}\,u_4)} \tag*{($\alpha$.)} \]
remains unchanged if we replace the four arguments
\begin{gather*}
u_1,\quad u_2,\quad u_3,\quad u_4,\\
\text{respectively by }\; \boldsymbol{U}_1,\quad \boldsymbol{U}_2,\quad \boldsymbol{U}_3,\quad \boldsymbol{U}_4,
\end{gather*}
the latter being given by the equations
\[ u_1+u_2=\boldsymbol{U}_1+\boldsymbol{U}_2,\quad u_3-u_4=\boldsymbol{U}_3-\boldsymbol{U}_4,\quad u_1-u_2=\boldsymbol{U}_3+\boldsymbol{U}_4,\quad u_3+u_4=\boldsymbol{U}_1-\boldsymbol{U}_2. \tag*{($\beta$.)} \]
For that I used the formula
\[ 1-k\,\mathrm{sin\,am}\,u\,\mathrm{sin\,am}\,v = \frac{(1-k\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u+v))(1+k\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u-v))}{1-k^2\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u+v)\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u-v)}, \]
which follows from the seventh formula of §~18 of the \emph{Fundamenta}, and I will use it here too.

If we add the expression ($\alpha$.) above to 1, use the formula just mentioned to rewrite the denominator we put the sum over, and bear in mind that the product that occurs along the way,
\begin{gather*}
(1+k\,\mathrm{sin}^2\mathrm{am}\,\tfrac{1}{2}(u_1+u_2))(1-k\,\mathrm{sin}^2\mathrm{am}\,\tfrac{1}{2}(u_1-u_2))(1-k\,\mathrm{sin}^2\mathrm{am}\,\tfrac{1}{2}(u_3+u_4))\cdot\\
(1+k\,\mathrm{sin}^2\mathrm{am}\,\tfrac{1}{2}(u_3-u_4)),
\end{gather*}
is unchanged when we substitute the arguments $\boldsymbol{U}_1$, $\boldsymbol{U}_2$, $\boldsymbol{U}_3$, $\boldsymbol{U}_4$, as the four equations ($\beta$.) show, then it follows that the product of the three factors
\[ \left\{\begin{array}{l}
(1-k^2\,\mathrm{sin\,am}\,u_1\,\mathrm{sin\,am}\,u_2\,\mathrm{sin\,am}\,u_3\,\mathrm{sin\,am}\,u_4)\cdot\\
(1-k^2\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u_1+u_2)\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u_1-u_2))\cdot\\
(1-k^2\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u_3+u_4)\,\mathrm{sin}^2\mathrm{am}\,\frac{1}{2}(u_3-u_4))
\end{array}\right. \tag*{(\textit{A}.)} \]
enjoys the same property.

From the definition of the function $\varTheta u$,
\[ \frac{\varTheta u}{\varTheta 0} = e^{\int_{0}^{u} \boldsymbol{Z}u\,\partial u}, \]
where we set $\boldsymbol{Z}u = \boldsymbol{E}\,\mathrm{am}\,u - \frac{u\pdot \boldsymbol{E}}{\boldsymbol{K}\Sic{345}}$, we can derive its fundamental equation \Pg{44:272} for two arguments directly as follows. If, in the equation from §~49 of the \emph{Fundamenta} that follows from \emph{Euler}'s fundamental theorem of the second kind,
\[ 2\boldsymbol{E}\varphi - \boldsymbol{E}\sigma - \boldsymbol{E}\vartheta = \frac{2k^2\sin\varphi\cos\varphi\,\varDelta\varphi\sin^2\alpha}{1 - k^2\sin^2\alpha\sin^2\varphi}, \]
we substitute back the values
\[ \alpha = \mathrm{am}\,a, \quad \varphi = \mathrm{am}\,u, \quad \sigma = \mathrm{am}(u + a), \quad \vartheta = \mathrm{am}(u - a), \]
then on introducing the function $\boldsymbol{Z}$ we get the following equation:
\[ 2\boldsymbol{Z}u - \boldsymbol{Z}(u + a) - \boldsymbol{Z}(u - a) = k^2\,\mathrm{sin}^2\mathrm{am}\,a\,\frac{\dfrac{\partial\,\mathrm{sin}^2\mathrm{am}\,u}{\partial u}}{1 - k^2\,\mathrm{sin}^2\mathrm{am}\,a\,\mathrm{sin}^2\mathrm{am}\,u}. \]
Integrating it with respect to $u$ starting at $u = 0$ gives, once we introduce the function $\varTheta$, the familiar equation
\[ 1 - k^2\,\mathrm{sin}^2\mathrm{am}\,a\,\mathrm{sin}^2\mathrm{am}\,u = \frac{\varTheta(a + u)\,\varTheta(a - u)\,\varTheta 0\,\varTheta 0}{(\varTheta a)^2(\varTheta u)^2}. \]

Using this equation, we can write the last two factors of the product (\emph{A}.) as the following expressions, in order:
\begin{gather*}
\frac{\varTheta u_1\,\varTheta u_2\,\varTheta 0\,\varTheta 0}{(\varTheta\frac{1}{2}(u_1 + u_2))^2(\varTheta\frac{1}{2}(u_1 - u_2))^2}, \\
\frac{\varTheta u_3\,\varTheta u_4\,\varTheta 0\,\varTheta 0}{(\varTheta\frac{1}{2}(u_3 + u_4))^2(\varTheta\frac{1}{2}(u_3 - u_4))^2}.
\end{gather*}
When we substitute them into that same product, the resulting denominator
\[ \varTheta^2\tfrac{1}{2}(u_1 + u_2)\,\varTheta^2\tfrac{1}{2}(u_1 - u_2)\,\varTheta^2\tfrac{1}{2}(u_3 + u_4)\,\varTheta^2\tfrac{1}{2}(u_3 - u_4) \]
again remains unchanged under substitution of the arguments $\boldsymbol{U}_1$, etc. It follows that the product
\[ (1 - k^2\,\mathrm{sin\,am}\,u_1\,\mathrm{sin\,am}\,u_2\,\mathrm{sin\,am}\,u_3\,\mathrm{sin\,am}\,u_4)\,\varTheta u_1\,\varTheta u_2\,\varTheta u_3\,\varTheta u_4 \]
has the same property, or, after introducing the function
\[ \boldsymbol{H}u = \sqrt{k}\,\mathrm{sin\,am}\,u\pdot\varTheta u, \]
that the equation we sought holds:
\begin{align*}
& \varTheta u_1\,\varTheta u_2\,\varTheta u_3\,\varTheta u_4 - \boldsymbol{H}u_1\boldsymbol{H}u_2\boldsymbol{H}u_3\boldsymbol{H}u_4 \\
= {} & \varTheta \boldsymbol{U}_1\,\varTheta \boldsymbol{U}_2\,\varTheta \boldsymbol{U}_3\,\varTheta \boldsymbol{U}_4 - \boldsymbol{H}\boldsymbol{U}_1\boldsymbol{H}\boldsymbol{U}_2\boldsymbol{H}\boldsymbol{U}_3\boldsymbol{H}\boldsymbol{U}_4.
\end{align*}
This fundamental equation for the function $\varTheta$ can probably also be found directly by a \emph{single} integration.

Etc.

\Signed{\emph{F. Richelot.}}